\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[ngerman,french,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{array}
\usepackage{graphicx}
\usepackage{newunicodechar}
\usepackage{needspace}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\makeatletter\g@addto@macro\UrlBreaks{\do\-}\makeatother
\input{glyphtounicode}\pdfgentounicode=1

\newunicodechar{§}{\S{}}
\usepackage{bookmark}
\usepackage{etoolbox}
\usepackage{multicol}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\newcommand{\BookAuthor}{Edmund Landau}
\newcommand{\DestPrefix}{Landau-1909-}
\newcommand{\PdfTitle}{Edmund Landau, Handbuch der Lehre von der Verteilung der Primzahlen, 1909. Original text with an AI translation into English}
\newcommand{\PdfSubject}{The two volumes of Landau's handbook on the distribution of the prime numbers, in German and English. Generated under the coordination of Floris Alderliefste.}
\newcommand{\OrigCode}{de}
\newcommand{\OrigName}{German}
\newcommand{\OrigBabel}{ngerman}

\hypersetup{pdflinkmargin=0pt,pdftitle={\PdfTitle},pdfsubject={\PdfSubject},pdfauthor={\BookAuthor},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\DestPrefix#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\Here}{\OrigCode}\newcommand{\Other}{en}
\newcommand{\HereName}{\OrigName}\newcommand{\OtherName}{English}
\newcommand{\EnterOriginal}{\edef\Here{\OrigCode}\def\Other{en}\let\HereName\OrigName\def\OtherName{English}\expandafter\selectlanguage\expandafter{\OrigBabel}}
\newcommand{\EnterEnglish}{\def\Here{en}\edef\Other{\OrigCode}\def\HereName{English}\let\OtherName\OrigName\selectlanguage{english}}
\newmarks\PaperMarks
\newcommand{\TopID}{\firstmarks\PaperMarks}
\newcommand{\Code}[1]{\uppercase\expandafter{#1}}
\newcommand{\LangCodes}{\ifnum\pdfstrcmp{\Here}{en}=0 \Go{\OrigCode-\Current}{\Code\OrigCode}\hskip.5em{\bfseries EN}\else{\bfseries\Code\OrigCode}\hskip.5em\Go{en-\Current}{EN}\fi}
\newcommand{\UnitName}[3]{\@namedef{U@#1@#2}{#3}}
\newcommand{\UName}[1]{\@nameuse{U@\Here @#1}}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries \BookAuthor}\quad\HereName\enspace\textcolor{Hairline}{/}\enspace\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries \BookAuthor}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}\newlength{\TitleCol}
\AtBeginDocument{\setlength{\TitleCol}{\dimexpr\linewidth-20mm-2\PageCol\relax}}
\newcommand{\PagePair}[1]{\makebox[\PageCol][r]{\sffamily\small\Go{\OrigCode-#1}{\PageFor{\OrigCode-#1}}}\makebox[\PageCol][r]{\sffamily\small\Go{en-#1}{\PageFor{en-#1}}}}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\hfil\makebox[\PageCol][r]{\Code\OrigCode}\makebox[\PageCol][r]{EN}}\par\vskip 6pt\Rule}
\newcommand{\URow}[5]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\color{Ochre}\bfseries \if\relax\detokenize{#2}\relax\else\strut#2\par\vskip 1pt\fi{\normalfont\sffamily\footnotesize\color{Ink}\strut#3\par}}%
\parbox[t]{\TitleCol}{\raggedright\Go{\OrigCode-#1}{\foreignlanguage{\OrigBabel}{\strut#4}}\par\vskip 1pt\Go{en-#1}{\itshape\strut#5\strut}}%
\hfil\PagePair{#1}}\par\vfil\Rule}
\newcommand{\SRow}[4]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\small\color{Ink}\strut\enspace#2\par}%
\parbox[t]{\TitleCol}{\small\raggedright\Go{\OrigCode-s-#1}{\foreignlanguage{\OrigBabel}{\strut#3}}\par\Go{en-s-#1}{\itshape\strut#4\strut}}%
\hfil\PagePair{s-#1}}\par\vfil\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PaperStart}[2]{%
 \ifnum#1=1 \else\par\addvspace{24pt plus 2pt minus 3pt}\Needspace{17\baselineskip}\fi
 \marks\PaperMarks{#1}\nobreak
 \Drop{\Here-#1}{1}{#2}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries \UName{#1}\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\newif\ifAfterTitle
\newcommand{\PartTitle}[2]{\par\nobreak\vskip 14pt{\centering\normalfont\large\color{Ink}#1\par}\nobreak
 \if\relax\detokenize{#2}\relax\else\vskip 7pt\nobreak{\centering\LARGE\color{Ink}\interlinepenalty=10000 #2\par}\nobreak\fi\vskip 7pt\nobreak\global\AfterTitletrue}
\newcommand{\Sect}[4]{\par\ifAfterTitle\global\AfterTitlefalse\nobreak\vskip 11pt\nobreak\else\addvspace{17pt plus 3pt minus 2pt}\needspace{5\baselineskip}\fi
 {\centering\AtKey{\Here-s-#1}\bookmark[dest=\DestPrefix\Here-s-#1,level=2]{#4}\normalfont\large\bfseries\color{Ink}\interlinepenalty=10000 #2\if\relax\detokenize{#3}\relax\else\par\nobreak\vskip 2pt \normalsize #3\fi\par}\nobreak\vskip 6pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\SmallHead}[1]{\par\addvspace{11pt plus 2pt}\needspace{4\baselineskip}{\centering\normalfont\bfseries\color{Ink}#1\par}\nobreak\vskip 4pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\HEAD}[1]{\par\addvspace{16pt plus 3pt}\needspace{5\baselineskip}{\centering\normalfont\Large\color{Ink}#1\par}\nobreak\vskip 8pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\TocLine}[4]{\par{\noindent\hangindent=#1\hangafter=1\rightskip=4.2em plus 1fil\parfillskip=-\rightskip\relax#2#3\nobreak\enspace\leaders\hbox to .6em{\hss.\hss}\hfill\nobreak\makebox[4em][r]{#4}\par}}

\newcommand{\PlacePrint}[4]{\csgappto{Side@#3}{\put(192mm,\dimexpr#4sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-p-#2}{#2}}}}}
\AddToHook{shipout/foreground}{\csname Side@\number\c@page\endcsname}
\newcommand{\Pg}[1]{\AtKey{\Here-p-#1}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X\ignorespaces}
\newcommand{\Example}[1]{\AtKey{\Here-example-#1}}
\newcommand{\Sic}[1]{\hyperlink{sic-#1}{\textcolor{Ochre}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}}
\newcommand{\Mis}[5]{\par\noindent\begin{minipage}{\linewidth}\vskip 2.5pt\small\AtKey{sic-#1}\parbox[t]{.085\linewidth}{\sffamily\Go{\OrigCode-p-#2}{p.~#2}}\parbox[t]{.30\linewidth}{\raggedright\strut #3\strut}\hspace{.01\linewidth}\parbox[t]{.30\linewidth}{\raggedright\strut #4\strut}\hfill\parbox[t]{.29\linewidth}{\raggedright\footnotesize\strut #5\strut}\vskip 2.5pt\end{minipage}\par\nointerlineskip\Rule}
\newcommand{\MisHead}{\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.085\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.29\linewidth][l]{Note}}\par\smallskip\Rule}
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.056\linewidth][l]{No.}\makebox[.378\linewidth][l]{\OrigName\ term}English\hfill
\makebox[.082\linewidth][r]{\OrigName}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\newcommand{\TermRow}[4]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{3.2pt}%
\noindent\AtKey{g-#1}\makebox[.056\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.362\linewidth}{\raggedright\foreignlanguage{\OrigBabel}{\Go{\OrigCode-example-#1}{\bfseries\strut#2}}}%
\hspace{.016\linewidth}\parbox[t]{.376\linewidth}{\raggedright\Go{en-example-#1}{\itshape\strut#3}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{\OrigCode-example-#1}{\PageFor{\OrigCode-example-#1}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-example-#1}{\PageFor{en-example-#1}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.056\linewidth\small\color{Ink}\noindent #4\strut\par\endgroup
\vskip 3pt\Rule\end{minipage}\par\penalty0}
\newcommand{\GRef}[3]{\par\addvspace{5pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 5pt\Rule\end{minipage}\par}
\newcommand{\Sym}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}\raggedright
 \noindent{\color{Ink}\large #2}\hfill{\sffamily\small p.~#1\quad\Go{\OrigCode-p-#1}{\OrigName}\quad\Go{en-p-#1}{English}}\par\smallskip #3\par\vskip 6pt\Rule\end{minipage}\par}

\makeatother
\allowdisplaybreaks
\newunicodechar{–}{--}
\newunicodechar{—}{---}
\newcommand{\Zeta}{\mathrm{Z}}
\newcommand{\Chi}{\mathrm{X}}
\newcommand{\RunIn}[1]{\textit{#1}}
\newcommand{\Abbr}[2]{\ifnum\pdfstrcmp{\Here}{en}=0 #2\else #1\fi}
\newcommand{\FA}[1]{\AtKey{\Here-f-#1}}
\newcommand{\FR}[2]{\Go{\Here-f-#1}{#2}}
\AtBeginDocument{\setlength{\lineskip}{2.4pt}\setlength{\lineskiplimit}{1.6pt}}
\let\NoteText\footnotetext \renewcommand{\footnotetext}[1]{\NoteText{#1}\ignorespaces}
\newcommand{\UnitLevel}[1]{\ifnum#1=1 1\else\ifnum#1<4 2\else\ifnum#1>84 1\else 3\fi\fi\fi}
\newcommand{\SectLevel}[1]{\ifnum#1<4 3\else 4\fi}
\newcommand{\CurUnit}{1}
\newif\ifAfterOpening
\newcommand{\OpenBook}[4]{\clearpage\Drop{\Here-#1}{1}{#4}\vspace*{16mm}{\centering\color{Ink}\interlinepenalty=10000 {\large\textls[60]{#2}\par}\vskip 12pt{\LARGE #3\par}}\nobreak\vskip 12mm\nobreak\global\AfterOpeningtrue}
\newcommand{\OpenPart}[4]{\par\ifAfterOpening\nobreak\else\addvspace{40pt plus 6pt minus 4pt}\Needspace{25\baselineskip}\fi\Drop{\Here-#1}{2}{#4}\nobreak{\centering\color{Ink}\interlinepenalty=10000 {\large #2\par}\nobreak\vskip 7pt\nobreak{\Large\bfseries #3\par}}\nobreak\vskip 12pt\nobreak\global\AfterOpeningtrue}
\makeatletter
\renewcommand{\PaperStart}[2]{%
 \ifnum#1=1 \else\par\ifAfterOpening\nobreak\vskip 6pt\nobreak\else\addvspace{30pt plus 3pt minus 3pt}\Needspace{17\baselineskip}\fi\fi\global\AfterOpeningfalse
 \marks\PaperMarks{#1}\nobreak\gdef\CurUnit{#1}%
 \begingroup\edef\X{\endgroup\noexpand\Drop{\Here-#1}{\UnitLevel{#1}}}\X{#2}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries \UName{#1}\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\renewcommand{\Sect}[4]{\par\ifAfterTitle\global\AfterTitlefalse\nobreak\vskip 11pt\nobreak\else\addvspace{19pt plus 3pt minus 2pt}\needspace{6\baselineskip}\fi
 {\centering\AtKey{\Here-s-#1}\begingroup\edef\X{\endgroup\noexpand\bookmark[dest=\DestPrefix\Here-s-#1,level=\SectLevel{\CurUnit}]}\X{#4}\normalfont\large\bfseries\color{Ink}\interlinepenalty=10000 #2\if\relax\detokenize{#3}\relax\else\par\nobreak\vskip 3pt \normalsize #3\fi\par}\nobreak\vskip 7pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\PlaceSource}[4]{\csgappto{Side@#3}{\put(3.5mm,\dimexpr#4sp-\paperheight\relax){\makebox[14.5mm][r]{\normalfont\sffamily\scriptsize\Go{#1-q-#2}{\ifnum\pdfstrcmp{#1}{en}=0 Sources\else Quellen\fi}}}}}
\newcommand{\SourceMark}[1]{\pdfsavepos\begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlaceSource{\Here}{#1}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X\ignorespaces}
\newcommand{\QHead}[2]{\par\addvspace{11pt plus 2pt}\Needspace{3\baselineskip}\noindent#1{\bfseries #2}\par\nobreak\vskip 2pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\AHead}[1]{\par\addvspace{9pt plus 2pt}\Needspace{3\baselineskip}\noindent{\bfseries\color{Ink}#1}\par\nobreak\vskip 1pt\nobreak}
\newcommand{\BEntry}[3]{\par\noindent\hangindent=2.3em\hangafter=1\makebox[2.3em][l]{\AtKey{\Here-b-#1}\textbf{#2}}#3\par}
\newif\ifRowAfterRow
\newcommand{\ORow}[4]{\par\ifRowAfterRow\nobreak\vskip 9pt\nobreak\else\vskip 0pt plus 1fil\penalty-300\vskip 11pt\Needspace{13\baselineskip}\fi\global\RowAfterRowtrue\noindent
 \parbox[t]{\linewidth}{\raggedright\ifnum\pdfstrcmp{#1}{B}=0 \large\bfseries\else\normalsize\bfseries\fi\Go{\OrigCode-#2}{\foreignlanguage{\OrigBabel}{\strut#3}}\par\vskip 1pt\Go{en-#2}{\mdseries\itshape\strut#4\strut}}\par\nobreak\vskip 3pt\nobreak\Rule\nobreak}
\AtBeginDocument{\let\RowOfUnit\URow \renewcommand{\URow}{\global\RowAfterRowfalse\RowOfUnit}}
\makeatother

\UnitName{de}{1}{Vorwort}
\UnitName{de}{2}{Kapitel 1}
\UnitName{de}{3}{Kapitel 2}
\UnitName{de}{4}{Kapitel 3}
\UnitName{de}{5}{Kapitel 4}
\UnitName{de}{6}{Kapitel 5}
\UnitName{de}{7}{Kapitel 6}
\UnitName{de}{8}{Kapitel 7}
\UnitName{de}{9}{Kapitel 8}
\UnitName{de}{10}{Kapitel 9}
\UnitName{de}{11}{Kapitel 10}
\UnitName{de}{12}{Kapitel 11}
\UnitName{de}{13}{Kapitel 12}
\UnitName{de}{14}{Kapitel 13}
\UnitName{de}{15}{Kapitel 14}
\UnitName{de}{16}{Kapitel 15}
\UnitName{de}{17}{Kapitel 16}
\UnitName{de}{18}{Kapitel 17}
\UnitName{de}{19}{Kapitel 18}
\UnitName{de}{20}{Kapitel 19}
\UnitName{de}{21}{Kapitel 20}
\UnitName{de}{22}{Kapitel 21}
\UnitName{de}{23}{Kapitel 22}
\UnitName{de}{24}{Kapitel 23}
\UnitName{de}{25}{Kapitel 24}
\UnitName{de}{26}{Kapitel 25}
\UnitName{de}{27}{Kapitel 26}
\UnitName{de}{28}{Kapitel 27}
\UnitName{de}{29}{Kapitel 28}
\UnitName{de}{30}{Kapitel 29}
\UnitName{de}{31}{Kapitel 30}
\UnitName{de}{32}{Kapitel 31}
\UnitName{de}{33}{Kapitel 32}
\UnitName{de}{34}{Kapitel 33}
\UnitName{de}{35}{Kapitel 34}
\UnitName{de}{36}{Kapitel 35}
\UnitName{de}{37}{Kapitel 36}
\UnitName{de}{38}{Kapitel 37}
\UnitName{de}{39}{Kapitel 38}
\UnitName{de}{40}{Kapitel 39}
\UnitName{de}{41}{Kapitel 40}
\UnitName{de}{42}{Kapitel 41}
\UnitName{de}{43}{Kapitel 42}
\UnitName{de}{44}{Kapitel 43}
\UnitName{de}{45}{Kapitel 44}
\UnitName{de}{46}{Kapitel 45}
\UnitName{de}{47}{Kapitel 46}
\UnitName{de}{48}{Kapitel 47}
\UnitName{de}{49}{Kapitel 48}
\UnitName{de}{50}{Kapitel 49}
\UnitName{de}{51}{Kapitel 50}
\UnitName{de}{52}{Kapitel 51}
\UnitName{de}{53}{Kapitel 52}
\UnitName{de}{54}{Kapitel 53}
\UnitName{de}{55}{Kapitel 54}
\UnitName{de}{56}{Kapitel 55}
\UnitName{de}{57}{Kapitel 56}
\UnitName{de}{58}{Kapitel 57}
\UnitName{de}{59}{Kapitel 58}
\UnitName{de}{60}{Kapitel 59}
\UnitName{de}{61}{Kapitel 60}
\UnitName{de}{62}{Kapitel 61}
\UnitName{de}{63}{Kapitel 62}
\UnitName{de}{64}{Kapitel 63}
\UnitName{de}{65}{Kapitel 64}
\UnitName{de}{66}{Kapitel 65}
\UnitName{de}{67}{Kapitel 66}
\UnitName{de}{68}{Kapitel 67}
\UnitName{de}{69}{Kapitel 68}
\UnitName{de}{70}{Kapitel 69}
\UnitName{de}{71}{Kapitel 70}
\UnitName{de}{72}{Kapitel 71}
\UnitName{de}{73}{Kapitel 72}
\UnitName{de}{74}{Kapitel 73}
\UnitName{de}{75}{Kapitel 74}
\UnitName{de}{76}{Kapitel 75}
\UnitName{de}{77}{Kapitel 76}
\UnitName{de}{78}{Kapitel 77}
\UnitName{de}{79}{Kapitel 78}
\UnitName{de}{80}{Kapitel 79}
\UnitName{de}{81}{Kapitel 80}
\UnitName{de}{82}{Kapitel 81}
\UnitName{de}{83}{Kapitel 82}
\UnitName{de}{84}{Kapitel 83}
\UnitName{de}{85}{Quellenangaben}
\UnitName{de}{86}{Literaturverzeichnis}
\UnitName{en}{1}{Preface}
\UnitName{en}{2}{Chapter 1}
\UnitName{en}{3}{Chapter 2}
\UnitName{en}{4}{Chapter 3}
\UnitName{en}{5}{Chapter 4}
\UnitName{en}{6}{Chapter 5}
\UnitName{en}{7}{Chapter 6}
\UnitName{en}{8}{Chapter 7}
\UnitName{en}{9}{Chapter 8}
\UnitName{en}{10}{Chapter 9}
\UnitName{en}{11}{Chapter 10}
\UnitName{en}{12}{Chapter 11}
\UnitName{en}{13}{Chapter 12}
\UnitName{en}{14}{Chapter 13}
\UnitName{en}{15}{Chapter 14}
\UnitName{en}{16}{Chapter 15}
\UnitName{en}{17}{Chapter 16}
\UnitName{en}{18}{Chapter 17}
\UnitName{en}{19}{Chapter 18}
\UnitName{en}{20}{Chapter 19}
\UnitName{en}{21}{Chapter 20}
\UnitName{en}{22}{Chapter 21}
\UnitName{en}{23}{Chapter 22}
\UnitName{en}{24}{Chapter 23}
\UnitName{en}{25}{Chapter 24}
\UnitName{en}{26}{Chapter 25}
\UnitName{en}{27}{Chapter 26}
\UnitName{en}{28}{Chapter 27}
\UnitName{en}{29}{Chapter 28}
\UnitName{en}{30}{Chapter 29}
\UnitName{en}{31}{Chapter 30}
\UnitName{en}{32}{Chapter 31}
\UnitName{en}{33}{Chapter 32}
\UnitName{en}{34}{Chapter 33}
\UnitName{en}{35}{Chapter 34}
\UnitName{en}{36}{Chapter 35}
\UnitName{en}{37}{Chapter 36}
\UnitName{en}{38}{Chapter 37}
\UnitName{en}{39}{Chapter 38}
\UnitName{en}{40}{Chapter 39}
\UnitName{en}{41}{Chapter 40}
\UnitName{en}{42}{Chapter 41}
\UnitName{en}{43}{Chapter 42}
\UnitName{en}{44}{Chapter 43}
\UnitName{en}{45}{Chapter 44}
\UnitName{en}{46}{Chapter 45}
\UnitName{en}{47}{Chapter 46}
\UnitName{en}{48}{Chapter 47}
\UnitName{en}{49}{Chapter 48}
\UnitName{en}{50}{Chapter 49}
\UnitName{en}{51}{Chapter 50}
\UnitName{en}{52}{Chapter 51}
\UnitName{en}{53}{Chapter 52}
\UnitName{en}{54}{Chapter 53}
\UnitName{en}{55}{Chapter 54}
\UnitName{en}{56}{Chapter 55}
\UnitName{en}{57}{Chapter 56}
\UnitName{en}{58}{Chapter 57}
\UnitName{en}{59}{Chapter 58}
\UnitName{en}{60}{Chapter 59}
\UnitName{en}{61}{Chapter 60}
\UnitName{en}{62}{Chapter 61}
\UnitName{en}{63}{Chapter 62}
\UnitName{en}{64}{Chapter 63}
\UnitName{en}{65}{Chapter 64}
\UnitName{en}{66}{Chapter 65}
\UnitName{en}{67}{Chapter 66}
\UnitName{en}{68}{Chapter 67}
\UnitName{en}{69}{Chapter 68}
\UnitName{en}{70}{Chapter 69}
\UnitName{en}{71}{Chapter 70}
\UnitName{en}{72}{Chapter 71}
\UnitName{en}{73}{Chapter 72}
\UnitName{en}{74}{Chapter 73}
\UnitName{en}{75}{Chapter 74}
\UnitName{en}{76}{Chapter 75}
\UnitName{en}{77}{Chapter 76}
\UnitName{en}{78}{Chapter 77}
\UnitName{en}{79}{Chapter 78}
\UnitName{en}{80}{Chapter 79}
\UnitName{en}{81}{Chapter 80}
\UnitName{en}{82}{Chapter 81}
\UnitName{en}{83}{Chapter 82}
\UnitName{en}{84}{Chapter 83}
\UnitName{en}{85}{Sources}
\UnitName{en}{86}{Bibliography}

\begin{document}
\Drop{cover}{0}{Edmund Landau}
\noindent\Series{READING EDITION IN TWO LANGUAGES}\hfill{\sffamily\small\color{Sea}1909}\par
\vspace*{12mm}
\noindent{\LARGE\color{Ink}Edmund Landau}\par
\vskip 6mm
\noindent{\fontsize{26}{31}\selectfont\color{Ink}\raggedright Handbuch der Lehre von der Verteilung der Primzahlen\par}
\vskip 5mm
\noindent{\Large\color{Ink}\raggedright Handbook of the Theory of the Distribution of the Prime Numbers\par}
\vskip 8mm\Rule\vskip 7mm
\noindent{\large The two volumes in which Landau set out, with complete proofs, what was known in 1909 about the prime numbers and how they are distributed. The work begins with a history of the subject from Euclid to its own day and leads from elementary methods through the prime number theorem and the zeta function to the primes in arithmetic progressions. The last of its six books is a theory of Dirichlet series. Notes on the sources and a bibliography stand at the end.\par}
\vskip 10mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 9pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 9pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 7pt\Rule
\ReadingChoice{de-1}{Original text}{German, Leipzig and Berlin 1909}
\ReadingChoice{en-1}{English translation}{AI translation of both volumes}
\endgroup
\vskip 10mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{list-1}{The book in German and English}\par\smallskip
\Go{en-2}{The history of the subject}\par\smallskip
\Go{en-86}{Landau's bibliography}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{German--English glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The letters at the top of a page lead to the same chapter in the other language. The numbers in the margin are the page numbers of the print; each leads to the same page in the other language.\par
\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The book in German and English}
\THead
\URow{1}{}{V--X}{Vorwort}{Preface}
\ORow{B}{book-0}{EINLEITUNG. HISTORISCHE ÜBERSICHT ÜBER DIE ENTWICKLUNG DES PRIMZAHLPROBLEMS}{INTRODUCTION. HISTORICAL SURVEY OF THE DEVELOPMENT OF THE PRIME NUMBER PROBLEM}
\URow{2}{1}{3--43}{Entwicklung vor Hadamard}{Development before Hadamard}
\SRow{1}{§~1}{Euklid}{Euclid}
\SRow{2}{§~2}{Legendre}{Legendre}
\SRow{3}{§~3}{Dirichlet}{Dirichlet}
\SRow{4}{§~4}{Tschebyschef}{Chebyshev}
\SRow{5}{§~5}{Riemann}{Riemann}
\SRow{6}{§~6}{Gauß}{Gauss}
\SRow{7}{§~7}{Mertens}{Mertens}
\URow{3}{2}{43--55}{Hadamard und seine Nachfolger}{Hadamard and his successors}
\SRow{8}{§~8}{Hadamard}{Hadamard}
\SRow{9}{§~9}{Von Mangoldt}{Von Mangoldt}
\SRow{10}{§~10}{De la Vallée Poussin}{De la Vallée Poussin}
\SRow{11}{§~11}{Verfasser}{The author}
\ORow{B}{book-1}{ERSTES BUCH. ÜBER DIE ANZAHL DER PRIMZAHLEN UNTER EINER GEGEBENEN GRÖSSE}{BOOK ONE. ON THE NUMBER OF PRIMES BELOW A GIVEN QUANTITY}
\ORow{P}{part-1}{Erster Teil. Anwendung elementarer Methoden}{Part One. Use of elementary methods}
\URow{4}{3}{59--71}{Über die Wahrscheinlichkeit, daß eine Zahl Primzahl ist}{On the probability that a number is prime}
\SRow{12}{§~12}{Bezeichnungen}{Notation}
\SRow{13}{§~13}{Divergenzbeweis der Reihe $\sum\limits_{p}\frac{1}{p}$ und des Produktes $\prod\limits_{p}\frac{1}{1-\frac{1}{p}}$}{Proof of the divergence of the series $\sum\limits_{p}\frac{1}{p}$ and the product $\prod\limits_{p}\frac{1}{1-\frac{1}{p}}$}
\SRow{14}{§~14}{Hilfssatz aus der Zahlentheorie}{A lemma from number theory}
\SRow{15}{§~15}{Beweis des Satzes $\pi(x) = o(x)$}{Proof of the theorem $\pi(x) = o(x)$}
\URow{5}{4}{71--87}{Beweis, daß $\pi(x)$ von der Größenordnung $\frac{x}{\log x}$ ist}{Proof that $\pi(x)$ has order of magnitude $\frac{x}{\log x}$}
\SRow{16}{§~16}{Hilfssatz über $T(x)$}{A lemma on $T(x)$}
\SRow{17}{§~17}{Einführung der Funktionen $\vartheta(x)$, $\psi(x)$ und grundlegende Identität}{Introduction of the functions $\vartheta(x)$, $\psi(x)$ and a fundamental identity}
\SRow{18}{§~18}{Beweis, daß $\psi(x)$ und $\vartheta(x)$ die Größenordnung $x$ haben}{Proof that $\psi(x)$ and $\vartheta(x)$ have order of magnitude $x$}
\SRow{19}{§~19}{Beweis, daß die Quotienten $\frac{\pi(x)\log x}{x}$ und $\frac{\vartheta(x)}{x}$ dieselben Unbestimmtheitsgrenzen haben}{Proof that the quotients $\frac{\pi(x)\log x}{x}$ and $\frac{\vartheta(x)}{x}$ have the same limits of indetermination}
\SRow{20}{§~20}{Folgerungen über die Primzahlmenge zwischen $x$ und $(1 + \varepsilon)x$}{Consequences for the number of primes between $x$ and $(1 + \varepsilon)x$}
\URow{6}{5}{87--95}{Verengerung der Schranken für den Quotienten $\pi(x) : \frac{x}{\log x}$}{Tightening the bounds for the quotient $\pi(x) : \frac{x}{\log x}$}
\SRow{21}{§~21}{Abschätzungen von $U(x)$}{Estimates for $U(x)$}
\SRow{22}{§~22}{Beweis des Bertrandschen Postulats}{Proof of Bertrand's postulate}
\SRow{23}{§~23}{Weitere Verengerung der Schranken}{Tightening the bounds further}
\URow{7}{6}{95--98}{Beweis, daß die Unbestimmtheitsgrenzen von $\pi(x) : \frac{x}{\log x}$ den Wert 1 einschließen}{Proof that the limits of indetermination of $\pi(x) : \frac{x}{\log x}$ enclose the value 1}
\SRow{24}{§~24}{Beweis, daß die obere Unbestimmtheitsgrenze $\geq 1$ ist}{Proof that the upper limit of indetermination is $\geq 1$}
\SRow{25}{§~25}{Beweis, daß die untere Unbestimmtheitsgrenze $\leq 1$ ist}{Proof that the lower limit of indetermination is $\leq 1$}
\URow{8}{7}{98--102}{Über einige von den Primzahlen abhängende Summen}{On some sums that depend on the primes}
\SRow{26}{§~26}{Über die Summe $\sum\limits_{p \leq x} \frac{\log p}{p}$}{On the sum $\sum\limits_{p \leq x} \frac{\log p}{p}$}
\SRow{27}{§~27}{Hilfssatz}{Lemma}
\SRow{28}{§~28}{Über die Summe $\sum\limits_{p\leq x}\frac{1}{p}$}{On the sum $\sum\limits_{p\leq x}\frac{1}{p}$}
\ORow{P}{part-2}{Zweiter Teil. Anwendung der Dirichletschen Reihen mit reellen Variabeln}{Part Two. Application of Dirichlet series with real variables}
\URow{9}{8}{103--125}{Fundamentaleigenschaften der Dirichletschen Reihen}{Fundamental properties of Dirichlet series}
\SRow{29}{§~29}{Definition und Konvergenzgebiet}{Definition and domain of convergence}
\SRow{30}{§~30}{Gleichmäßige Konvergenz, Stetigkeit und Differentiierbarkeit der Dirichletschen Reihen}{Uniform convergence, continuity, and differentiability of Dirichlet series}
\SRow{31}{§~31}{Über die Beziehungen zwischen den Werten einer Dirichletschen Reihe und der summatorischen Funktion ihrer Koeffizienten}{On the relations between the values of a Dirichlet series and the summatory function of its coefficients}
\SRow{32}{§~32}{Darstellung der Konvergenzabszisse einer Dirichletschen Reihe}{A formula for the abscissa of convergence of a Dirichlet series}
\URow{10}{9}{125--140}{Untersuchung einiger spezieller Dirichletscher Reihen}{Investigation of some special Dirichlet series}
\SRow{33}{§~33}{Die zur Funktion $\psi(x)$ gehörige Reihe}{The series associated with the function $\psi(x)$}
\SRow{34}{§~34}{Hilfssätze über $\zeta'(s)$ und $\frac{\zeta'(s)}{\zeta(s)}$ mit Anwendungen auf $\psi(x)$ und $\vartheta(x)$}{Lemmas on $\zeta'(s)$ and $\frac{\zeta'(s)}{\zeta(s)}$, with applications to $\psi(x)$ and $\vartheta(x)$}
\SRow{35}{§~35}{Der Eindeutigkeitssatz der Dirichletschen Reihen}{The uniqueness theorem for Dirichlet series}
\SRow{36}{§~36}{Die Reihe für $\log \zeta(s)$ mit Anwendung auf $\pi(x)$ und $\sum\limits_{p \leq x} \frac{1}{p}$}{The series for $\log \zeta(s)$ with an application to $\pi(x)$ and $\sum\limits_{p \leq x} \frac{1}{p}$}
\URow{11}{10}{140--150}{Über die Unbestimmtheitsgrenzen des Produktes $\frac{\log^q x}{x}\left(\pi(x)-\int\limits_{2}^{x}\frac{du}{\log u}\right)$}{On the limits of indetermination of the product $\frac{\log^q x}{x}\left(\pi(x)-\int\limits_{2}^{x}\frac{du}{\log u}\right)$}
\SRow{37}{§~37}{Erläuterung des Problems und Erledigung des Falles $q=2$}{The problem explained and the case $q=2$ settled}
\SRow{38}{§~38}{Hilfssatz aus der Differentialrechnung}{A lemma from differential calculus}
\SRow{39}{§~39}{Erledigung des allgemeinen Falls}{The general case settled}
\ORow{P}{part-3}{Dritter Teil. Anwendung der Elemente der Theorie der Funktionen komplexer Variabeln}{Part Three. Application of the elements of the theory of functions of a complex variable}
\URow{12}{11}{151--180}{Eigenschaften der Zetafunktion}{Properties of the zeta function}
\SRow{40}{§~40}{Einführung der Zetafunktion}{Introduction of the zeta function}
\SRow{41}{§~41}{Produktdarstellung der Zetafunktion mit Folgerungen}{Representation of the zeta function as a product, with consequences}
\SRow{42}{§~42}{Erste Methode der Fortsetzung von $\zeta(s)$ über die Gerade $\sigma = 1$ hinaus bis zur Achse des Imaginären $\sigma = 0$}{First method of continuing $\zeta(s)$ beyond the line $\sigma = 1$ as far as the imaginary axis $\sigma = 0$}
\SRow{43}{§~43}{Zweite Methode der Fortsetzung von $\zeta(s)$ bis zur Achse des Imaginären und Beweis, daß $(s-1)\zeta(s)$ für $\sigma > 0$ regulär ist}{Second method of continuing $\zeta(s)$ as far as the imaginary axis, and proof that $(s-1)\zeta(s)$ is regular for $\sigma > 0$}
\SRow{44}{§~44}{Darstellung von $\zeta'(s)$ für $\sigma > 0$}{Representation of $\zeta'(s)$ for $\sigma > 0$}
\SRow{45}{§~45}{Beweis des Nichtverschwindens der Zetafunktion auf der Geraden $\sigma = 1$}{Proof of the non-vanishing of the zeta function on the line $\sigma = 1$}
\SRow{46}{§~46}{Obere Abschätzungen für $|\zeta(s)|$ und $|\zeta'(s)|$}{Upper estimates for $|\zeta(s)|$ and $|\zeta'(s)|$}
\SRow{47}{§~47}{Untere Abschätzungen für $|\zeta(s)|$}{Lower estimates for $|\zeta(s)|$}
\SRow{48}{§~48}{Folgerungen über $\frac{\zeta'(s)}{\zeta(s)}$}{Consequences concerning $\frac{\zeta'(s)}{\zeta(s)}$}
\URow{13}{12}{180--197}{Beweis des Primzahlsatzes und der schärferen Abschätzungen für die Primzahlmenge}{Proof of the prime number theorem and of the sharper estimates for the number of primes}
\SRow{49}{§~49}{Berechnung eines speziellen Integrals}{Evaluation of a special integral}
\SRow{50}{§~50}{Darstellung von $\sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n}$ durch ein bestimmtes Integral}{Representation of $\sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n}$ by a definite integral}
\SRow{51}{§~51}{Anwendung des Cauchyschen Integralsatzes}{Application of Cauchy's integral theorem}
\SRow{52}{§~52}{Vorläufiger Abkürzungsweg zum Primzahlsatz ohne genauere Restabschätzung}{A preliminary shortcut to the prime number theorem without a more precise estimate of the remainder}
\SRow{53}{§~53}{Genauere Restabschätzung beim Übergang zu $\psi(x)$ und $\vartheta(x)$}{A more precise estimate of the remainder in passing to $\psi(x)$ and $\vartheta(x)$}
\SRow{54}{§~54}{Übergang von $\vartheta(x)$ zu $\pi(x)$}{Passage from $\vartheta(x)$ to $\pi(x)$}
\URow{14}{13}{197--238}{Folgerungen aus dem Primzahlsatz und den schärferen Relationen über $\pi(x)$}{Consequences of the prime number theorem and of the sharper relations for $\pi(x)$}
\SRow{55}{§~55}{Über $\sum\limits_{p\leq x}\frac{\log p}{p}$, $\sum\limits_{p\leq x}\frac{1}{p}$ und $\sum\limits_{p\leq x}F(p)$ allgemein}{On $\sum\limits_{p\leq x}\frac{\log p}{p}$, $\sum\limits_{p\leq x}\frac{1}{p}$, and $\sum\limits_{p\leq x}F(p)$ in general}
\SRow{56}{§~56}{Über Summen der Gestalt $\sum\limits_{p \leq x} F(p, x)$}{On sums of the form $\sum\limits_{p \leq x} F(p, x)$}
\SRow{57}{§~57}{Die $n$te Primzahl $p_n$}{The $n$th prime $p_n$}
\SRow{58}{§~58}{Verteilung der Primzahlen bis $2x$ auf die zwei Hälften des Intervalls}{Distribution of the primes up to $2x$ between the two halves of the interval}
\SRow{59}{§~59}{Anwendung der Primzahltheorie auf den Verlauf der Funktion $\varphi(x)$}{Application of prime number theory to the behavior of the function $\varphi(x)$}
\SRow{60}{§~60}{Anwendung auf den Verlauf der Teilerzahl $\tau(x)$}{Application to the behavior of the number of divisors $\tau(x)$}
\SRow{61}{§~61}{Anwendung auf die Maximalordnung der Permutationen gegebenen Grades}{Application to the maximum order of permutations of a given degree}
\SRow{62}{§~62}{Eine Eigenschaft der Zahl 30 und ihre Verallgemeinerung}{A property of the number 30 and its generalization}
\SRow{63}{§~63}{Über die Reihe $\sum\limits_{p} \frac{1}{p^{1+ti}}$}{On the series $\sum\limits_{p} \frac{1}{p^{1+ti}}$}
\URow{15}{14}{238--269}{Studien über den obigen Beweis des Primzahlsatzes}{Studies on the proof of the prime number theorem given above}
\SRow{64}{§~64}{Direkter Beweis des Primzahlsatzes ohne den Umweg über $\vartheta(x)$}{A direct proof of the prime number theorem without the detour through $\vartheta(x)$}
\SRow{65}{§~65}{Über den Grad der Wurzel in der Endformel für $\pi(x)$}{On the index of the root in the final formula for $\pi(x)$}
\SRow{66}{§~66}{Beweis des Primzahlsatzes ohne Überschreitung der Geraden $\sigma=1$}{Proof of the prime number theorem without crossing the line $\sigma=1$}
\ORow{P}{part-4}{Vierter Teil. Theorie der Zetafunktion mit Anwendungen auf das Primzahlproblem}{Part Four. Theory of the zeta function with applications to the prime number problem}
\URow{16}{15}{270--299}{Die Fortsetzbarkeit der Zetafunktion in der ganzen Ebene und die Funktionalgleichung}{The possibility of continuation of the zeta function throughout the plane and the functional equation}
\SRow{67}{§~67}{Beweis der Fortsetzbarkeit durch sukzessive partielle Integration}{Proof of the possibility of continuation by successive integration by parts}
\SRow{68}{§~68}{Andere Darstellung des obigen Beweises der Fortsetzbarkeit}{Another presentation of the above proof of the possibility of continuation}
\SRow{69}{§~69}{Eine Hilfsformel aus der Theorie der Thetafunktionen}{An auxiliary formula from the theory of theta functions}
\SRow{70}{§~70}{Beweis der Funktionalgleichung der Zetafunktion}{Proof of the functional equation of the zeta function}
\SRow{71}{§~71}{Einführung der Funktion $\Xi(z)$}{Introduction of the function $\Xi(z)$}
\SRow{72}{§~72}{Anderer Beweis der Fortsetzbarkeit der Zetafunktion über die ganze Ebene und der Funktionalgleichung}{Another proof of the possibility of continuing the zeta function throughout the plane, and of the functional equation}
\URow{17}{16}{299--317}{Über die Existenz der nicht reellen Nullstellen von $\zeta(s)$ und die Produktdarstellung der ganzen Funktion $(s-1)\zeta(s)$}{On the existence of the non-real zeros of $\zeta(s)$ and the representation of the entire function $(s-1)\zeta(s)$ as a product}
\SRow{73}{§~73}{Hilfssatz über den reellen Teil einer analytischen Funktion}{Lemma on the real part of an analytic function}
\SRow{74}{§~74}{Hilfssätze aus der Theorie der ganzen transzendenten Funktionen}{Lemmas from the theory of entire transcendental functions}
\SRow{75}{§~75}{Die Produktdarstellung der speziellen ganzen Funktion $\Xi(\sqrt{x})$}{The representation of the particular entire function $\Xi(\sqrt{x})$ as a product}
\SRow{76}{§~76}{Die Produktdarstellung von $(s-1)\zeta(s)$}{The representation of $(s-1)\zeta(s)$ as a product}
\URow{18}{17}{317--324}{Beweis des Nichtverschwindens von $\zeta(s)$ in einem größtmöglichen Teile des Streifens $0\leq\sigma\leq 1$}{Proof of the non-vanishing of $\zeta(s)$ in as large a part of the strip $0\leq\sigma\leq 1$ as possible}
\SRow{77}{§~77}{Hilfssatz über die Gammafunktion}{Lemma on the gamma function}
\SRow{78}{§~78}{Beweis des Nichtverschwindens von $\zeta(s)$ in einem Gebiet, dessen Dicke von der Ordnung $\frac{1}{\log t}$ ist}{Proof of the non-vanishing of $\zeta(s)$ in a domain whose width is of order $\frac{1}{\log t}$}
\SRow{79}{§~79}{Genauere Abschätzung der Konstanten $a$}{A more precise estimate of the constant $a$}
\URow{19}{18}{324--333}{Anwendung auf das Primzahlproblem}{Application to the prime number problem}
\SRow{80}{§~80}{Abschätzungen von $\zeta(s)$ und $\frac{\zeta'(s)}{\zeta(s)}$}{Estimates for $\zeta(s)$ and $\frac{\zeta'(s)}{\zeta(s)}$}
\SRow{81}{§~81}{Anwendung auf die Primzahlfunktion $\pi(x)$}{Application to the prime-counting function $\pi(x)$}
\URow{20}{19}{333--368}{Beweis genauer Formeln für gewisse endliche über Primzahlen erstreckte Summen}{Proof of exact formulas for certain finite sums over primes}
\SRow{82}{§~82}{Hilfssätze über die Gammafunktion}{Lemmas on the gamma function}
\SRow{83}{§~83}{Abschätzung von $\left|\frac{\zeta'(s)}{\zeta(s)}\right|$}{An estimate for $\left|\frac{\zeta'(s)}{\zeta(s)}\right|$}
\SRow{84}{§~84}{Hilfssätze über die Verteilung der komplexen Nullstellen von $\zeta(s)$}{Lemmas on the distribution of the complex zeros of $\zeta(s)$}
\SRow{85}{§~85}{Weitere Hilfssätze über $\frac{\zeta'(s)}{\zeta(s)}$}{Further lemmas on $\frac{\zeta'(s)}{\zeta(s)}$}
\SRow{86}{§~86}{Über die Darstellung der endlichen Koeffizientensumme einer absolut konvergenten Dirichletschen Reihe durch ein bestimmtes Integral}{On representing the finite sum of coefficients of an absolutely convergent Dirichlet series by a definite integral}
\SRow{87}{§~87}{Anwendung auf die Darstellung und Berechnung von $F(x, r)$}{Application to the representation and calculation of $F(x, r)$}
\SRow{88}{§~88}{Übergang zu $f(x, r)$}{Passing to $f(x, r)$}
\SRow{89}{§~89}{Über die Art der Konvergenz von $\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho}$}{On the nature of the convergence of $\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho}$}
\URow{21}{20}{368--378}{Genauere Abschätzung der Anzahl $N(T)$ der Nullstellen von $\zeta(s)$ im Rechteck $0 < \sigma < 1$, $0 < t \leq T$}{A more precise estimate of the number $N(T)$ of zeros of $\zeta(s)$ in the rectangle $0 < \sigma < 1$, $0 < t \leq T$}
\SRow{90}{§~90}{Hilfssätze über die Gammafunktion}{Lemmas on the gamma function}
\SRow{91}{§~91}{Beweis der Relation für $N(T)$}{Proof of the relation for $N(T)$}
\SRow{92}{§~92}{Studien über den vorangehenden Beweis}{Studies on the preceding proof}
\URow{22}{21}{378--388}{Über die Beziehungen zwischen der oberen Grenze der reellen Teile der Nullstellen der Zetafunktion und der Abschätzung der Primzahlmenge}{On the relations between the least upper bound of the real parts of the zeros of the zeta function and the estimate for the number of primes}
\SRow{93}{§~93}{Beweis eines allgemeinen Satzes über Dirichletsche Reihen}{Proof of a general theorem on Dirichlet series}
\SRow{94}{§~94}{Schärfere Abschätzung für die Zetafunktion im Besonderen}{A sharper estimate in the particular case of the zeta function}
\ORow{B}{book-2}{ZWEITES BUCH. ÜBER DIE PRIMZAHLEN EINER ARITHMETISCHEN PROGRESSION}{BOOK TWO. ON THE PRIMES IN AN ARITHMETIC PROGRESSION}
\ORow{P}{part-5}{Fünfter Teil. Anwendung der Dirichletschen Reihen mit reellen Veränderlichen}{Part Five. Application of Dirichlet series with real variables}
\URow{23}{22}{391--414}{Hilfssätze aus der Zahlentheorie}{Lemmas from number theory}
\SRow{95}{§~95}{Die primitiven Wurzeln modulo einer Primzahl}{Primitive roots modulo a prime}
\SRow{96}{§~96}{Die primitiven Wurzeln modulo der Potenz einer ungeraden Primzahl}{Primitive roots modulo a power of an odd prime}
\SRow{97}{§~97}{Die Restklassen modulo $2^\lambda$}{Residue classes modulo $2^\lambda$}
\SRow{98}{§~98}{Die Restklassen modulo $k$}{Residue classes modulo $k$}
\SRow{99}{§~99}{Einführung der Charaktere}{Introduction of the characters}
\SRow{100}{§~100}{Eigenschaften der Charaktere}{Properties of the characters}
\SRow{101}{§~101}{Einteilung der Charaktere in drei Klassen}{Division of the characters into three classes}
\URow{24}{23}{414--422}{Die Dirichletschen Reihen $L_{\varkappa}(s)$}{The Dirichlet series $L_{\varkappa}(s)$}
\SRow{102}{§~102}{Definition und Konvergenzbereich}{Definition and region of convergence}
\SRow{103}{§~103}{Die grundlegende Identität}{The fundamental identity}
\URow{25}{24}{422--435}{Beweis des Satzes vom Vorhandensein unendlich vieler Primzahlen in der arithmetischen Progression}{Proof of the theorem that there are infinitely many primes in an arithmetic progression}
\SRow{104}{§~104}{Diskussion von $\frac{L'_1(s)}{L_1(s)}$}{Discussion of $\frac{L'_1(s)}{L_1(s)}$}
\SRow{105}{§~105}{Das Nichtverschwinden der komplexen Reihen für $s=1$}{Non-vanishing of the complex series at $s=1$}
\SRow{106}{§~106}{Das Nichtverschwinden der reellen Reihen für $s=1$}{Non-vanishing of the real series at $s=1$}
\URow{26}{25}{435--450}{Zusätze und Folgerungen}{Additions and consequences}
\SRow{107}{§~107}{Darstellung von $L_{\varkappa}(1)$ in geschlossener Form}{Representation of $L_{\varkappa}(1)$ in closed form}
\SRow{108}{§~108}{Elementarer Beweis des Satzes von der arithmetischen Progression für $l = 1$ und $l = k - 1$}{Elementary proof of the theorem on arithmetic progressions for $l = 1$ and $l = k - 1$}
\SRow{109}{§~109}{Über die Reihe $\sum\limits_{p} \frac{\chi(p)}{p}$}{On the series $\sum\limits_{p} \frac{\chi(p)}{p}$}
\SRow{110}{§~110}{Über die Summen $\sum\limits_{\substack{p \equiv l \\ p \leq x}} \frac{\log p}{p}$ und $\sum\limits_{\substack{p \equiv l \\ p \leq x}} \frac{1}{p}$}{On the sums $\sum\limits_{\substack{p \equiv l \\ p \leq x}} \frac{\log p}{p}$ and $\sum\limits_{\substack{p \equiv l \\ p \leq x}} \frac{1}{p}$}
\URow{27}{26}{451--457}{Über die Anzahl der Primzahlen bis $x$ in der Progression}{On the number of primes up to $x$ in the progression}
\SRow{111}{§~111}{Über die Unbestimmtheitsgrenzen von $\frac{\Theta(x)}{x}$ und $\frac{\Pi(x)\log x}{x}$}{On the limits of indetermination of $\frac{\Theta(x)}{x}$ and $\frac{\Pi(x)\log x}{x}$}
\SRow{112}{§~112}{Benutzung einer anderen Identität}{Use of another identity}
\SRow{113}{§~113}{Beweis, daß für $k = 4$ die untere Unbestimmtheitsgrenze positiv ist}{Proof that for $k = 4$ the lower limit of indetermination is positive}
\ORow{P}{part-6}{Sechster Teil. Anwendung der Elemente der Theorie der Funktionen komplexer Variabeln}{Part Six. Applying the elements of the theory of functions of a complex variable}
\URow{28}{27}{458--467}{Eigenschaften der Funktionen $L_\varkappa(s)$ und $K(s)$}{Properties of the functions $L_\varkappa(s)$ and $K(s)$}
\SRow{114}{§~114}{Definition der Funktionen $L_\varkappa(s)$}{Definition of the functions $L_\varkappa(s)$}
\SRow{115}{§~115}{Das Nichtverschwinden der Funktionen $L_\varkappa(s)$ für $\sigma=1$}{Non-vanishing of the functions $L_\varkappa(s)$ for $\sigma=1$}
\SRow{116}{§~116}{Abschätzung von $|L_\varkappa(s)|$ und $|L'_\varkappa(s)|$ nach oben}{Upper estimates for $|L_\varkappa(s)|$ and $|L'_\varkappa(s)|$}
\SRow{117}{§~117}{Abschätzung von $|L_\varkappa(s)|$ nach unten}{Lower estimates for $|L_\varkappa(s)|$}
\SRow{118}{§~118}{Eigenschaften der Funktion $K(s)$}{Properties of the function $K(s)$}
\URow{29}{28}{467--472}{Primzahlgesetze}{Prime number laws}
\SRow{119}{§~119}{Anwendung des Cauchyschen Integralsatzes und Endformeln für $\Theta(x)$ und $\Pi(x)$}{Application of Cauchy's integral theorem and final formulas for $\Theta(x)$ and $\Pi(x)$}
\SRow{120}{§~120}{Interpretation des Resultats}{Interpretation of the result}
\SRow{121}{§~121}{Folgerungen}{Consequences}
\URow{30}{29}{472--474}{Funktionentheoretischer Beweis des Nichtverschwindens der reellen Reihe $L$}{A function-theoretic proof of the non-vanishing of the real series $L$}
\SRow{122}{§~122}{Untersuchung der Dirichletschen Reihe mit dem Koeffizienten $f(n) - L$}{Examining the Dirichlet series with coefficient $f(n) - L$}
\SRow{123}{§~123}{Beweis von $L \neq 0$}{Proof that $L \neq 0$}
\ORow{P}{part-7}{Siebenter Teil. Theorie der verallgemeinerten Zetafunktionen mit Anwendungen auf das Primzahlproblem}{Part Seven. Theory of generalized zeta functions with applications to the prime number problem}
\URow{31}{30}{475--498}{Die Fortsetzbarkeit der Funktionen $L_{\varkappa}(s)$ in der ganzen Ebene und die Funktionalgleichung}{The possibility of continuation of the functions $L_{\varkappa}(s)$ throughout the plane and the functional equation}
\SRow{124}{§~124}{Beweis der Fortsetzbarkeit durch sukzessive partielle Integration}{Proving the possibility of continuation by successive integration by parts}
\SRow{125}{§~125}{Einteilung aller Charaktere in zwei Klassen}{Dividing all characters into two classes}
\SRow{126}{§~126}{Hilfssatz über eigentliche Charaktere}{Lemma on primitive characters}
\SRow{127}{§~127}{Die Funktionen $\Psi(x,\chi)$}{The functions $\Psi(x,\chi)$}
\SRow{128}{§~128}{Die Funktionen $\xi(s,\chi)$ und die Funktionalgleichung für $L(s,\chi)$}{The functions $\xi(s,\chi)$ and the functional equation for $L(s,\chi)$}
\URow{32}{31}{498--511}{Die Produktzerlegung der ganzen Funktionen $L(s, \chi)$ bzw. $(s - 1) L(s, \chi)$ für eigentliche und uneigentliche Charaktere}{The representation of the entire functions $L(s, \chi)$ or $(s - 1) L(s, \chi)$ as a product for primitive and imprimitive characters}
\SRow{129}{§~129}{Hilfssätze über ganze Funktionen}{Lemmas on entire functions}
\SRow{130}{§~130}{Anwendung auf $\xi(s, \chi)$}{Application to $\xi(s, \chi)$}
\URow{33}{32}{511--515}{Beweis des Nichtverschwindens von $L_\varkappa(s)$ in einem gewissen Teile des kritischen Streifens mit Anwendung auf das Primzahlproblem}{Proof of the non-vanishing of $L_\varkappa(s)$ in a certain part of the critical strip, with application to the prime number problem}
\SRow{131}{§~131}{Abgrenzung des Gebietes}{Delimiting the domain}
\SRow{132}{§~132}{Anwendung auf das Primzahlproblem}{Application to the prime number problem}
\URow{34}{33}{516--532}{Die genaue Primzahlformel für die arithmetische Progression}{The exact prime number formula for the arithmetic progression}
\SRow{133}{§~133}{Hilfssatz über $\frac{L'(s)}{L(s)}$}{A lemma on $\frac{L'(s)}{L(s)}$}
\SRow{134}{§~134}{Hilfssätze über $N(T)$}{Lemmas on $N(T)$}
\SRow{135}{§~135}{Die Zahlen $T_g$ und Hilfssatz über $\log L(s)$}{The numbers $T_g$ and a lemma on $\log L(s)$}
\SRow{136}{§~136}{Anwendung des Cauchyschen Integralsatzes}{Application of Cauchy's integral theorem}
\SRow{137}{§~137}{Grenzübergang $z=\infty$}{Passage to the limit $z=\infty$}
\SRow{138}{§~138}{Grenzübergang $g=\infty$ und Endformel}{Passage to the limit $g=\infty$ and final formula}
\URow{35}{34}{532--535}{Genauere Abschätzung von $N(T)$}{A more precise estimate of $N(T)$}
\SRow{139}{§~139}{Reduktion auf $N_0(T)$}{Reduction to $N_0(T)$}
\SRow{140}{§~140}{Beweis des Satzes über $N_0(T)$}{Proof of the theorem on $N_0(T)$}
\ORow{P}{part-8}{Achter Teil. Anwendungen der Theorie der Primzahlen in einer arithmetischen Progression}{Part Eight. Applications of the theory of primes in an arithmetic progression}
\URow{36}{35}{536--555}{Über die Zerlegung der Zahlen in Quadrate}{On the decomposition of numbers into squares}
\SRow{141}{§~141}{Hilfssätze aus der Theorie der definiten binären quadratischen Formen}{Lemmas from the theory of definite binary quadratic forms}
\SRow{142}{§~142}{Hilfssätze über definite ternäre quadratische Formen}{Lemmas on definite ternary quadratic forms}
\SRow{143}{§~143}{Über die Zerlegung der Zahlen in zwei Quadrate}{On the decomposition of numbers into two squares}
\SRow{144}{§~144}{Über die Zerlegung der Zahlen in drei Quadrate}{On the decomposition of numbers into three squares}
\URow{37}{36}{555--559}{Über die Zerlegung der Zahlen in Kuben}{On the decomposition of numbers into cubes}
\SRow{145}{§~145}{Einleitung und Hilfssätze}{Introduction and lemmas}
\SRow{146}{§~146}{Beweis des Satzes}{Proof of the theorem}
\URow{38}{37}{559--564}{Über den größten Primteiler gewisser Produkte}{On the greatest prime divisor of certain products}
\SRow{147}{§~147}{Beweis eines Satzes über die Primteiler des Produktes $(1 + 1^2)(1 + 2^2) \cdots (1 + x^2)$}{Proof of a theorem on the prime divisors of the product $(1 + 1^2)(1 + 2^2) \cdots (1 + x^2)$}
\SRow{148}{§~148}{Anwendung auf eine diophantische Gleichung}{Application to a Diophantine equation}
\SRow{149}{§~149}{Verallgemeinerung des Satzes auf das Produkt $(A + 1^2)(A + 2^2) \cdots (A + x^2)$}{Generalization of the theorem to the product $(A + 1^2)(A + 2^2) \cdots (A + x^2)$}
\ORow{B}{book-3}{DRITTES BUCH. DIE FUNKTION $\mu(n)$ UND DIE VERTEILUNG DER QUADRATFREIEN ZAHLEN}{BOOK THREE. THE FUNCTION $\mu(n)$ AND THE DISTRIBUTION OF SQUARE-FREE NUMBERS}
\ORow{P}{part-9}{Neunter Teil. Historische Einleitung zum dritten Buch}{Part Nine. Historical introduction to Book Three}
\URow{39}{38}{567--574}{Historische Einleitung zum dritten Buch}{Historical introduction to Book Three}
\SRow{150}{§~150}{Historische Einleitung zum dritten Buch}{Historical introduction to Book Three}
\ORow{P}{part-10}{Zehnter Teil. Elementare Methoden (einschließlich der Anwendung reeller Dirichletscher Reihen)}{Part Ten. Elementary methods (including the use of real Dirichlet series)}
\URow{40}{39}{575--582}{Identitäten über $\mu(n)$}{Identities for $\mu(n)$}
\SRow{151}{§~151}{Fundamentaleigenschaften}{Fundamental properties}
\SRow{152}{§~152}{Umkehrungsformeln}{Inversion formulas}
\URow{41}{40}{582--587}{Über die Summen, welche $\mu(n)$ enthalten}{On sums involving $\mu(n)$}
\SRow{153}{§~153}{Über $g(x)$}{On $g(x)$}
\SRow{154}{§~154}{$M(x)$ und $f(x)$}{$M(x)$ and $f(x)$}
\ORow{P}{part-11}{Elfter Teil. Benutzung der klassischen funktionentheoretischen Hilfsmittel}{Part Eleven. Use of the classical tools of the theory of functions}
\URow{42}{41}{588--593}{Elementare Folgerungen aus dem Primzahlsatz}{Elementary consequences of the prime number theorem}
\SRow{155}{§~155}{Beweis von $M(x) = o(x)$}{Proof of $M(x) = o(x)$}
\SRow{156}{§~156}{Beweis von $g(x) = o(1)$}{Proof of $g(x) = o(1)$}
\URow{43}{42}{593--597}{Direkte Anwendung der Zetafunktion}{Direct application of the zeta function}
\SRow{157}{§~157}{Die Funktion $M(x)$}{The function $M(x)$}
\SRow{158}{§~158}{$g(x)$ und $f(x)$}{$g(x)$ and $f(x)$}
\URow{44}{43}{597--604}{Der Primzahlsatz als Folge von $\sum\limits_{n=1}^{\infty} \frac{\mu(n) \log n}{n} = -1$}{The prime number theorem as a consequence of $\sum\limits_{n=1}^{\infty} \frac{\mu(n) \log n}{n} = -1$}
\SRow{159}{§~159}{Die Tragweite dieser Tatsache}{The significance of this fact}
\SRow{160}{§~160}{Beweis des Überganges durch einen allgemeinen Grenzwertsatz}{Proof of the implication by a general limit theorem}
\URow{45}{44}{604--609}{Die Funktion $Q(x)$}{The function $Q(x)$}
\SRow{161}{§~161}{Identitäten und elementare Abschätzungen}{Identities and elementary estimates}
\SRow{162}{§~162}{Genauere Abschätzung von $Q(x)$ mit Hilfe von $M(x)=o(x)$}{A more precise estimate for $Q(x)$ with the aid of $M(x)=o(x)$}
\ORow{P}{part-12}{Zwölfter Teil. Anwendung der Sätze über die Nullstellen der Zetafunktion}{Part Twelve. Application of the theorems on the zeros of the zeta function}
\URow{46}{45}{610--612}{Hilfssätze über $\frac{1}{\zeta(s)}$}{Lemmas on $\frac{1}{\zeta(s)}$}
\SRow{163}{§~163}{Hilfssätze über $\frac{1}{\zeta(s)}$}{Lemmas on $\frac{1}{\zeta(s)}$}
\URow{47}{46}{612--614}{Anwendungen auf $M(x)$, $g(x)$, $f(x)$}{Applications to $M(x)$, $g(x)$, and $f(x)$}
\SRow{164}{§~164}{Anwendungen auf $M(x)$, $g(x)$, $f(x)$}{Applications to $M(x)$, $g(x)$, and $f(x)$}
\URow{48}{47}{614--616}{Weitere Sätze über $\frac{1}{\zeta(s)}$}{Further theorems on $\frac{1}{\zeta(s)}$}
\SRow{165}{§~165}{Weitere Sätze über $\frac{1}{\zeta(s)}$}{Further theorems on $\frac{1}{\zeta(s)}$}
\ORow{P}{part-13}{Dreizehnter Teil. Die Funktion $\lambda(n)$}{Part Thirteen. The function $\lambda(n)$}
\URow{49}{48}{617--620}{Identitäten}{Identities}
\SRow{166}{§~166}{Identitäten}{Identities}
\URow{50}{49}{620--621}{Abschätzungen von $L(x)$ und Folgerungen}{Estimates of $L(x)$ and consequences}
\SRow{167}{§~167}{Abschätzungen von $L(x)$ und Folgerungen}{Estimates of $L(x)$ and consequences}
\ORow{B}{book-4}{VIERTES BUCH. DIE FUNKTION $\mu(n)$ UND DIE VERTEILUNG DER QUADRATFREIEN ZAHLEN IN EINER ARITHMETISCHEN PROGRESSION}{BOOK FOUR. THE FUNCTION $\mu(n)$ AND THE DISTRIBUTION OF SQUARE-FREE NUMBERS IN AN ARITHMETIC PROGRESSION}
\ORow{P}{part-14}{Vierzehnter Teil. Historische Einleitung zum vierten Buch}{Part Fourteen. Historical introduction to Book Four}
\URow{51}{50}{625--626}{Historische Einleitung zum vierten Buch}{Historical introduction to Book Four}
\SRow{168}{§~168}{Historische Einleitung zum vierten Buch}{Historical introduction to Book Four}
\ORow{P}{part-15}{Fünfzehnter Teil. Über die Verteilung der Zeichen $\lambda(n)$ in der arithmetischen Reihe}{Part Fifteen. On the distribution of the signs $\lambda(n)$ in an arithmetic progression}
\URow{52}{51}{627--628}{Reduktion auf ein anderes Problem}{Reduction to another problem}
\SRow{169}{§~169}{Zurückführung von $d > 1$ auf $d = 1$}{Reduction from $d > 1$ to $d = 1$}
\SRow{170}{§~170}{Zurückführung auf eine andere Klasse von Summen}{Reduction to another class of sums}
\URow{53}{52}{629--630}{Hilfssätze über die erzeugende Funktion und Beweis des Hauptsatzes}{Lemmas on the generating function and proof of the main theorem}
\SRow{171}{§~171}{Hilfssätze}{Lemmas}
\SRow{172}{§~172}{Beweis des Satzes}{Proof of the theorem}
\ORow{P}{part-16}{Sechzehnter Teil. Über die Verteilung der Werte von $\mu(n)$ in der arithmetischen Reihe}{Part Sixteen. On the distribution of the values of $\mu(n)$ in an arithmetic progression}
\URow{54}{53}{631--632}{Die Summe $\sum\limits_{n \leq x} \mu(n)$ in der Progression}{The sum $\sum\limits_{n \leq x} \mu(n)$ in the progression}
\SRow{173}{§~173}{Die Summe $\sum\limits_{n \leq x} \mu(n)$ in der Progression}{The sum $\sum\limits_{n \leq x} \mu(n)$ in the progression}
\URow{55}{54}{633--637}{Die quadratfreien Zahlen der Progression}{The square-free numbers in the progression}
\SRow{174}{§~174}{Hilfssatz über $Q(x; k, l)$}{Lemma on $Q(x; k, l)$}
\SRow{175}{§~175}{Anwendung auf die Verteilung der Werte von $\mu(n)$ in der Progression}{Application to the distribution of the values of $\mu(n)$ in the progression}
\ORow{B}{book-5}{FÜNFTES BUCH. ANDERE PRIMZAHLPROBLEME}{BOOK FIVE. OTHER PRIME NUMBER PROBLEMS}
\ORow{P}{part-17}{Siebzehnter Teil. Historische Einleitung zum fünften Buch}{Part Seventeen. Historical introduction to Book Five}
\URow{56}{55}{641--648}{Historische Einleitung zum fünften Buch}{Historical introduction to Book Five}
\SRow{176}{§~176}{Historische Einleitung zum fünften Buch}{Historical introduction to Book Five}
\ORow{P}{part-18}{Achtzehnter Teil. Über die Funktion $\sum\limits_{n=1}^{x} 2^{\nu(n)}\Theta(n)$}{Part Eighteen. On the function $\sum\limits_{n=1}^{x} 2^{\nu(n)}\Theta(n)$}
\URow{57}{56}{649--653}{Die erzeugende Dirichletsche Reihe und ihre analytischen Eigenschaften}{The generating Dirichlet series and its analytic properties}
\SRow{177}{§~177}{Einführung der Dirichletschen Reihe $\mathfrak{F}(s)$}{Introduction of the Dirichlet series $\mathfrak{F}(s)$}
\SRow{178}{§~178}{Beziehung zu $L_\varkappa(s)$}{Relation to $L_\varkappa(s)$}
\SRow{179}{§~179}{Analytische Eigenschaften von $\mathfrak{F}(s)$}{Analytic properties of $\mathfrak{F}(s)$}
\URow{58}{57}{653--667}{Beweis des Hauptsatzes}{Proof of the main theorem}
\SRow{180}{§~180}{Die komplexe Integration}{Complex integration}
\SRow{181}{§~181}{Übergang zur Endformel}{Passage to the final formula}
\URow{59}{58}{667--669}{Erweiterung der Voraussetzungen}{Extension of the hypotheses}
\SRow{182}{§~182}{Andere Definition von $\Theta(n)$}{A different definition of $\Theta(n)$}
\SRow{183}{§~183}{Analoge Behandlung der Summe $\sum\limits_{n=1}^{x} \Theta(n)$}{Analogous treatment of the sum $\sum\limits_{n=1}^{x} \Theta(n)$}
\ORow{P}{part-19}{Neunzehnter Teil. Konvergenzbeweis einiger klassischer Reihen aus der Primzahltheorie}{Part Nineteen. Proof of convergence for some classical series in prime number theory}
\URow{60}{59}{670--673}{Hilfssatz über die Dirichletsche Multiplikation unendlicher Reihen}{A lemma on Dirichlet multiplication of infinite series}
\SRow{184}{§~184}{Begriff der Dirichletschen Multiplikation}{The notion of Dirichlet multiplication}
\SRow{185}{§~185}{Über die Dirichletsche Multiplikation einer konvergenten mit einer absolut konvergenten Reihe}{On Dirichlet multiplication of a convergent series and an absolutely convergent series}
\URow{61}{60}{673--676}{Eulers Reihen}{Euler's series}
\SRow{186}{§~186}{Eulers Reihen}{Euler's series}
\URow{62}{61}{676--677}{Möbius’ Reihen}{Möbius's series}
\SRow{187}{§~187}{Möbius’ Reihen}{Möbius's series}
\URow{63}{62}{677--687}{Cesàros Reihen}{Cesàro's series}
\SRow{188}{§~188}{Reihen mit $\lambda(n)2^{\nu(n)}$}{Series with $\lambda(n)2^{\nu(n)}$}
\SRow{189}{§~189}{Reihen mit $\varphi(n)$}{Series with $\varphi(n)$}
\SRow{190}{§~190}{Reihen mit $2^{\nu(n)}$}{Series with $2^{\nu(n)}$}
\SRow{191}{§~191}{Reihen mit $\lambda(n)f(n)$}{Series with $\lambda(n)f(n)$}
\URow{64}{63}{687--696}{Herrn Kluyvers Reihen}{Mr. Kluyver's series}
\SRow{192}{§~192}{Reduktion auf Charaktere}{Reduction to characters}
\SRow{193}{§~193}{Behandlung des Hauptcharakters}{Treatment of the principal character}
\SRow{194}{§~194}{Behandlung der Nicht-Hauptcharaktere}{Treatment of the non-principal characters}
\SRow{195}{§~195}{Folgerungen}{Consequences}
\ORow{P}{part-20}{Zwanzigster Teil. Ein Satz über Dirichletsche Reihen mit Koeffizienten $\geq 0$ und seine Anwendungen auf die Primzahltheorie}{Part Twenty. A theorem on Dirichlet series with coefficients $\geq 0$ and its applications to prime number theory}
\URow{65}{64}{697--699}{Beweis des Satzes}{Proof of the theorem}
\SRow{196}{§~196}{Erste Formulierung}{First formulation}
\SRow{197}{§~197}{Zweite Formulierung}{Second formulation}
\URow{66}{65}{699--711}{Der Überschuß der Primzahlmenge $4y + 3$ über die Primzahlmenge $4y + 1$}{The excess of the number of primes of the form $4y + 3$ over the number of primes of the form $4y + 1$}
\SRow{198}{§~198}{Hilfssatz über eine Funktion $F(s)$}{A lemma on a function $F(s)$}
\SRow{199}{§~199}{Beweis des Satzes über $P(x)$}{Proof of the theorem on $P(x)$}
\SRow{200}{§~200}{Bemerkungen über beliebige $k$}{Remarks on arbitrary $k$}
\URow{67}{66}{711--719}{Sätze über $\pi(x)$}{Theorems on $\pi(x)$}
\SRow{201}{§~201}{Angabe der Behauptungen}{Statement of the assertions}
\SRow{202}{§~202}{Beweis des ersten Satzes}{Proof of the first theorem}
\SRow{203}{§~203}{Beweis des zweiten Satzes}{Proof of the second theorem}
\SRow{204}{§~204}{Beweis des dritten und vierten Satzes}{Proof of the third and fourth theorems}
\ORow{B}{book-6}{SECHSTES BUCH. THEORIE DER DIRICHLETSCHEN REIHEN}{BOOK SIX. THEORY OF DIRICHLET SERIES}
\ORow{P}{part-21}{Einundzwanzigster Teil. Historische Einleitung zum sechsten Buch}{Part Twenty-One. Historical introduction to Book Six}
\URow{68}{67}{723--725}{Historische Einleitung zum sechsten Buch}{Historical introduction to Book Six}
\SRow{205}{§~205}{Historische Einleitung zum sechsten Buch}{Historical introduction to Book Six}
\ORow{P}{part-22}{Zweiundzwanzigster Teil. Grundlagen der Theorie}{Part Twenty-Two. Foundations of the theory}
\URow{69}{68}{726--735}{Das Konvergenzgebiet einer Dirichletschen Reihe}{The domain of convergence of a Dirichlet series}
\SRow{206}{§~206}{Existenz der Halbebenen bedingter und unbedingter Konvergenz}{Existence of the half-planes of conditional and absolute convergence}
\SRow{207}{§~207}{Über die Lage der Konvergenzabszissen $\alpha$ und $\beta$}{On the location of the abscissas of convergence $\alpha$ and $\beta$}
\URow{70}{69}{735--742}{Die gleichmäßige Konvergenz und der analytische Charakter der Dirichletschen Reihen}{Uniform convergence and the analytic character of Dirichlet series}
\SRow{208}{§~208}{Verhalten im Innern der Konvergenzhalbebene}{Behavior in the interior of the half-plane of convergence}
\SRow{209}{§~209}{Verhalten am Rande des Konvergenzgebietes}{Behavior at the boundary of the domain of convergence}
\URow{71}{70}{742--749}{Die Nullstellen in der Konvergenzhalbebene}{The zeros in the half-plane of convergence}
\SRow{210}{§~210}{Der Eindeutigkeitssatz}{The uniqueness theorem}
\SRow{211}{§~211}{Genauere Sätze über die Lage der Nullstellen}{More precise theorems on the location of the zeros}
\ORow{P}{part-23}{Dreiundzwanzigster Teil. Das Multiplikationsproblem}{Part Twenty-Three. The multiplication problem}
\URow{72}{71}{750--754}{Das Dirichletsche Produkt einer konvergenten und einer absolut konvergenten Reihe}{The Dirichlet product of a convergent series and an absolutely convergent series}
\SRow{212}{§~212}{Der Begriff der Dirichletschen Multiplikation nach einer $\lambda$-Regel}{The concept of Dirichlet multiplication under a $\lambda$-rule}
\SRow{213}{§~213}{Eine hinreichende Bedingung für die Konvergenz des Dirichletschen Produktes}{A sufficient condition for the convergence of the Dirichlet product}
\URow{73}{72}{755--767}{Das Dirichletsche Produkt zweier konvergenter Reihen}{The Dirichlet product of two convergent series}
\SRow{214}{§~214}{Ein allgemeiner Satz}{A general theorem}
\SRow{215}{§~215}{Spezialfälle des allgemeinen Satzes}{Special cases of the general theorem}
\SRow{216}{§~216}{Weitere Sätze für spezielle $\lambda_n$-Folgen}{Further theorems for special $\lambda_n$-sequences}
\SRow{217}{§~217}{Weitere allgemeine Sätze}{Further general theorems}
\URow{74}{73}{767--775}{Eine spezielle Eigenschaft der Zetafunktion mit Anwendung auf das Multiplikationsproblem}{A special property of the zeta function with an application to the multiplication problem}
\SRow{218}{§~218}{Hilfssatz über die Gammafunktion}{A lemma on the gamma function}
\SRow{219}{§~219}{Hilfssätze über Dirichletsche Reihen vom speziellen Typus}{Lemmas on Dirichlet series of the special type}
\SRow{220}{§~220}{Beweis, daß das Produkt zweier in einer Halbebene konvergenter Dirichletscher Reihen vom Typus $\lambda_n = \log n$ nicht stets in derselben Halbebene konvergiert}{Proof that the product of two Dirichlet series of type $\lambda_n = \log n$ that converge in a half-plane does not always converge in the same half-plane}
\ORow{P}{part-24}{Vierundzwanzigster Teil. Ein Mittelwertsatz}{Part Twenty-Four. A mean value theorem}
\URow{75}{74}{776--781}{Der Satz im absoluten Konvergenzbereich}{The theorem in the region of absolute convergence}
\SRow{221}{§~221}{Beweis des Satzes}{Proof of the theorem}
\SRow{222}{§~222}{Spezialfälle des Satzes}{Special cases of the theorem}
\URow{76}{75}{781--799}{Hinreichende Bedingungen für die Gültigkeit des Mittelwertsatzes außerhalb des absoluten Konvergenzbereiches}{Sufficient conditions for the mean value theorem to hold outside the region of absolute convergence}
\SRow{223}{§~223}{Hilfssätze}{Lemmas}
\SRow{224}{§~224}{Vorbereitende Sätze über Dirichletsche Reihen}{Preliminary theorems on Dirichlet series}
\SRow{225}{§~225}{Beweis des Hauptsatzes}{Proof of the main theorem}
\SRow{226}{§~226}{Spezialfälle des Hauptsatzes}{Special cases of the main theorem}
\URow{77}{76}{799--819}{Mittelwerte bei $\zeta(s)$ auf dem Rande und außerhalb des Konvergenzgebietes}{Mean values for $\zeta(s)$ on the boundary of the domain of convergence and outside it}
\SRow{227}{§~227}{Die Dirichletschen Reihen $\frac{1}{\zeta(s)}$ und $\frac{\zeta(2s)}{\zeta(s)}$ für $\sigma = 1$}{The Dirichlet series $\frac{1}{\zeta(s)}$ and $\frac{\zeta(2s)}{\zeta(s)}$ for $\sigma = 1$}
\SRow{228}{§~228}{Die Mittelwerte von $\zeta(s)$ und $\zeta^{(\nu)}(s)$}{The mean values of $\zeta(s)$ and $\zeta^{(\nu)}(s)$}
\ORow{P}{part-25}{Fünfundzwanzigster Teil. Darstellung der endlichen Koeffizientensumme einer Dirichletschen Reihe}{Part Twenty-Five. Representation of the finite sum of the coefficients of a Dirichlet series}
\URow{78}{77}{820--825}{Abschätzung der Dirichletschen Reihen}{Estimates for Dirichlet series}
\SRow{229}{§~229}{Eine vertikale Gerade}{A vertical line}
\SRow{230}{§~230}{Ein Streifen und eine Halbebene}{A strip and a half-plane}
\URow{79}{78}{825--827}{Die Darstellung der Koeffizientensumme für Reihen mit absolutem Konvergenzbereich}{The representation of the sum of the coefficients for series with a region of absolute convergence}
\SRow{231}{§~231}{Die vertikale Gerade im absoluten Konvergenzbereich}{The vertical line in the region of absolute convergence}
\SRow{232}{§~232}{Übergang zu einer anderen vertikalen Geraden im Konvergenzbereich}{Passing to another vertical line in the region of convergence}
\URow{80}{79}{828--837}{Die Darstellung der Koeffizientensumme für allgemeine Dirichletsche Reihen}{The representation of the sum of the coefficients for general Dirichlet series}
\SRow{233}{§~233}{Die Darstellung}{The representation}
\SRow{234}{§~234}{Beweis der Nichtumkehrbarkeit}{Proof that the converse fails}
\ORow{P}{part-26}{Sechsundzwanzigster Teil. Hinreichende Bedingungen für die Entwickelbarkeit von Funktionen in Dirichletsche Reihen}{Part Twenty-Six. Sufficient conditions for the expansion of functions in Dirichlet series}
\URow{81}{80}{838--861}{Hauptgesetze}{Principal laws}
\SRow{235}{§~235}{Problemstellung}{Statement of the problem}
\SRow{236}{§~236}{Hinreichende Bedingungen für die Konvergenz in einer gegebenen Halbebene}{Sufficient conditions for convergence in a given half-plane}
\SRow{237}{§~237}{Hilfssätze aus der Funktionentheorie}{Lemmas from the theory of functions}
\SRow{238}{§~238}{Hinreichende Bedingungen für die Konvergenz in einem Teil einer gegebenen Halbebene}{Sufficient conditions for convergence in part of a given half-plane}
\URow{82}{81}{861--873}{Anwendungen}{Applications}
\SRow{239}{§~239}{Darstellung von Dirichletschen Reihen, welche in einer Halbebene nicht verschwinden}{Representation of Dirichlet series that do not vanish in a half-plane}
\SRow{240}{§~240}{Spezielle Untersuchungen über die Riemannsche Zetafunktion}{Special investigations on the Riemann zeta function}
\ORow{P}{part-27}{Siebenundzwanzigster Teil. Dirichletsche Reihen mit positiven Koeffizienten}{Part Twenty-Seven. Dirichlet series with positive coefficients}
\URow{83}{82}{874--879}{Abschätzung der Koeffizientensumme}{Estimating the sum of the coefficients}
\SRow{241}{§~241}{Satz mit Voraussetzungen auf der Geraden $\sigma = \eta$}{A theorem with hypotheses on the line $\sigma = \eta$}
\SRow{242}{§~242}{Satz mit Voraussetzungen über eine Gerade hinaus}{A theorem with hypotheses extending beyond a line}
\URow{84}{83}{880--882}{Das Verhalten der Funktion auf der Konvergenzgeraden}{The behavior of the function on the line of convergence}
\SRow{243}{§~243}{Existenz eines singulären Punktes auf der Konvergenzgeraden}{Existence of a singular point on the line of convergence}
\SRow{244}{§~244}{Über die Nullstellen auf der Konvergenzgeraden}{On the zeros on the line of convergence}
\URow{85}{}{883--907}{Quellenangaben}{Sources}
\URow{86}{}{908--961}{Literaturverzeichnis}{Bibliography}
\par\vskip 6pt\noindent{\small The two volumes of the print are one work with one numbering of pages, chapters and sections; the second begins with Book Three on p.~565.\par}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterOriginal
\bookmark[dest=\DestPrefix\OrigCode-1,level=0]{\OrigName: the original text}
\setcounter{footnote}{0}\setcounter{footnote}{0}\PaperStart{1}{Vorwort}
\PartTitle{\Pg{V}}{Vorwort.}

Die \Example{82}Lehre von der Verteilung der \Example{109}Primzahlen ist als eines der allerwichtigsten Kapitel der mathematischen Wissenschaft anzusehen; sind doch die Primzahlen die Bausteine, aus denen die \Example{49}ganzen Zahlen zusammengesetzt sind, und die ganzen Zahlen das Fundament, auf dem sich nach Hinzufügung der nicht ganzen Zahlen und der Funktionen das Gebäude der Analysis erhoben hat. Daher sind die Probleme, um welche es sich in diesem Werke handelt, auch dem Laien verständlich; ihre Lösung aber ist den größten Mathematikern des neunzehnten Jahrhunderts nicht gelungen und ist erst einer jüngeren Generation und der Zeit vom letzten Dezennium des verflossenen Jahrhunderts an vorbehalten geblieben. Manches wichtige Problem harrt noch heute seiner Erledigung.

Die Lehre von der Verteilung der Primzahlen entbehrte noch vor kurzem überhaupt der sicheren Grundlage, während es jetzt gelungen ist, eine Reihe von Sätzen zu beweisen, welche man früher nur durch heuristische Begründungen plausibel machen konnte. Der Anstoß dazu wurde durch Herrn Hadamard gegeben; er hat durch seine tiefen \Example{45}funktionentheoretischen Untersuchungen, deren Publikation 1888 begann, die Mittel geschaffen, um die schon von Riemann für den vorliegenden Zweck eingeführte sogenannte \Example{161}Zetafunktion erfolgreich anzuwenden. Die so entstandene, noch junge Disziplin hat eine zusammenhängende Darstellung mit Ausführung der Beweise bisher nicht gefunden. Das ausgezeichnete, 1894 erschienene Lehrbuch der analytischen Zahlentheorie von Herrn Bachmann (Leipzig, Teubner), dem ich seinerzeit die Anregung zur Beschäftigung mit diesem Thema verdankte, konnte noch keine Darstellung jener neueren Methoden und Beweise enthalten, da dieselben damals in der Hauptsache noch nicht veröffentlicht waren. Ferner ist eine ausführliche Monographie über das \Example{113}Primzahlproblem von Herrn Torelli im Jahre 1901 erschienen, unter dem Titel: \emph{Sulla totalità dei numeri primi fino a un limite assegnato} (Atti della Reale Accademia delle Scienze Fisiche e Matematiche, Napoli, Ser. 2, Bd. 11, No. 1). Herr Torelli bespricht zunächst die älteren Arbeiten; er gibt dann eine recht vollständige Übersicht über die in neuerer Zeit (bis zum Jahre 1901) gewonnenen Resultate und führt auch die rein zahlentheoretischen Teile der Beweise größtenteils näher aus. Jedoch erwähnt er die neueren funktionentheoretischen \Example{60}Hilfsmittel meist ohne Beweis und begnügt \Pg{VI}sich bei der Darstellung der Anwendungen der Funktionentheorie auf die \Example{115}Primzahltheorie meist mit einer kurzen Skizze des Beweisganges. Dadurch erleichtert er dem Leser das Studium der Originalabhandlungen; er beabsichtigt aber nicht, ihm die Beweise der Sätze aus der Primzahltheorie ohne Hinzuziehung der Originalabhandlungen zugänglich zu machen.

Das Bedürfnis nach einem Lehrbuch der Primzahltheorie ist also bisher nicht erfüllt worden. Ein um die Wende des Jahrhunderts erschienenes Lehrbuch wäre auch schon veraltet, da seitdem eine Reihe größerer Abhandlungen erschienen ist, welche alle wesentlichen früher erlangten Resultate durch einheitliche Methoden und auf erheblich abgekürzten Wegen herleiteten und eine Reihe weiterer Ergebnisse hinzufügten, die auf den alten Wegen unerreicht geblieben waren. Insbesondere gelang es, ganz bestimmte Vermutungen zu beweisen --- oder zu widerlegen (meist ersteres), welche schon Jahrzehnte hindurch, zum Teil schon seit Euler, in der Literatur ausgesprochen waren. Da jene neueren Abhandlungen fast ausnahmslos einen und denselben Verfasser haben, wird der Leser es diesem nicht verdenken, wenn er hiermit einen langgehegten Plan ausführt, im Zusammenhange die gesicherten Wahrheiten der Primzahltheorie mit vollständigen Beweisen darzustellen.

Bevor ich dies unternahm, habe ich zur gründlichen Durcharbeitung des Stoffes in einer einstündigen Vorlesung an der Berliner Universität „Theorie der Riemann'schen Zetafunction, mit Anwendung auf die Zahlentheorie“ im Sommersemester 1903 und namentlich in zwei vierstündigen Vorlesungen „Über die Verteilung der Primzahlen“ in den Sommersemestern 1908 (Berlin) und 1909 (Göttingen) die Hauptkapitel des vorliegenden Werkes vorgetragen; einer meiner Schüler, der auch die zweite Berliner Vorlesung gehört hat und schon selbst mit Erfolg produktiv in diesem Gebiet tätig war, Herr Dr. Walter Schnee, war so freundlich, mich bei der Durchsicht der Korrekturbogen zu unterstützen. Ich benutze ferner gern diese Gelegenheit, um meinem Freunde und Studiengenossen Dr. Rudolf Ziegel, Dozenten an der Handelshochschule Berlin und Mathematiker der Versicherungsgesellschaft „Victoria“, meinen Dank dafür auszusprechen, daß er sich der liebenswürdigen Mühe unterzogen hat, die Druckbogen nicht nur dieses Werkes, sondern auch meiner sämtlichen mathematischen Abhandlungen von der Dissertation (1899) an bis jetzt durchzusehen. Ich spreche auch der Firma B. G. Teubner in Leipzig meinen besten Dank für die schöne Ausstattung dieses Werkes und für ihr Eingehen auf zahlreiche Wünsche aus.

\Pg{VII}Ich bemerke ausdrücklich, daß ich aus der Zahlentheorie nur die allerersten Anfangsgründe voraussetze: Die Tatsache, daß jede ganze Zahl eindeutig in \Example{103}Primfaktoren zerlegbar ist, und --- vom zweiten Buch an --- die einfachsten Sätze über \Example{72}\Example{73}Kongruenzen. Auch aus der Theorie der Funktionen einer komplexen Variablen setze ich zwar gründliche Beherrschung ihrer Elemente (also des \Example{20}Cauchyschen Integralsatzes mit seinen \Example{69}klassischen Folgerungen) voraus, nicht aber neuere Sätze (wie etwa die Hadamardsche Theorie der \Example{48}ganzen transzendenten Funktionen), welche ich durchweg im Verlaufe meiner Darstellung entwickle, soweit ich sie gebrauche.

In einer langen Einleitung gebe ich eine ausführliche historische Übersicht über die wichtigsten Etappen der Entwicklung des Primzahlproblems und die präzise Formulierung der in der Folge zu beweisenden Hauptsätze. Übrigens bezieht sich diese Einleitung nur auf die zwei ersten Bücher; jedes der vier späteren Bücher erhält seine eigene historische Einleitung.

Das erste Buch beschäftigt sich vor allem damit, einen Satz zu beweisen und in seinen tiefsten Gründen zu beleuchten, welcher kurz als der „\Example{114}Primzahlsatz“ bezeichnet wird und überhaupt als das wichtigste Theorem der Primzahltheorie anzusehen ist; derselbe besteht in der Gleichung
\[\lim_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} = 1,\]
wo $\pi(x)$ die \Example{7}Anzahl der Primzahlen $\leq x$ und $\log x$ den natürlichen Logarithmus von $x$ bezeichnet. Dieser Satz ist schon von Gauß in seiner Jugend vermutet worden; er wurde aber erst im Jahre 1896 bewiesen, und zwar gleichzeitig von Herrn de la Vallée Poussin und Herrn Hadamard (von letzterem in einer etwas anderen Gestalt, die sich leicht in die obige überführen läßt).

Im ersten Teil (dem Beginn des ersten Buches) zeige ich, wie weit man in dieser Richtung mit ganz elementaren Methoden gelangen kann; darunter verstehe ich solche, welche mit endlichen Summen operieren, und nehme natürlich keinen Anstand, zur \Example{1}\Example{2}Abschätzung endlicher Summen die Hilfsmittel der Integralrechnung zu benutzen. Im zweiten Teil zeige ich die Tragweite der Einführung einer bestimmten Klasse \Example{146}unendlicher Reihen mit reeller Variablen; es sind dies die sogenannten \Example{27}Dirichletschen Reihen vom Typus
\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}.\]
\Pg{VIII}Übrigens liefert diese Einführung nicht viel mehr als die elementaren Methoden und macht nur manchen Zusammenhang übersichtlicher. Erst im dritten Teil, der die klassischen Hilfsmittel aus der Theorie der Funktionen einer komplexen Variablen hinzunimmt, beweise ich den Primzahlsatz und noch schärfere Relationen über $\pi(x)$ mit vielen Folgerungen. Für den Beweis des Primzahlsatzes schlage ich einen anderen Weg ein als seine beiden Entdecker und schließe mich an eine von mir im Jahre 1903 veröffentlichte Abhandlung an. Die Methode unterscheidet sich dadurch wesentlich von den beiden älteren, daß ich die Hadamardsche Theorie der ganzen transzendenten Funktionen nicht benutze, sondern um so rascher mit den klassischen funktionentheoretischen Hilfsmitteln allein zum Ziele gelange. Im vierten Teil entwickle ich, soweit ich sie gebrauche, die Hadamardschen Sätze über ganze transzendente Funktionen und deren Anwendungen auf die Verteilung der \Example{94}Nullstellen der Riemannschen Zetafunktion und auf das Primzahlproblem. Bei dieser Gelegenheit beweise ich auch eine von Riemann heuristisch hergeleitete und erst von Herrn von Mangoldt bewiesene Identität für die Anzahl der Primzahlen unter einer gegebenen Größe.

Das zweite Buch behandelt die Primzahlen einer \Example{9}arithmetischen Progression, deren Anfangsglied und Differenz \Example{137}teilerfremd sind. Die zwei ersten Teile des zweiten Buches (Teil 5--6 des Werkes) sind übrigens von dem langen und schwierigen Teil 4 (im ersten Buch) unabhängig und können in unmittelbarem Anschluß an Teil 3 gelesen werden. Teil 5--7 entsprechen in ihrer Anlage den Teilen 2--4 im ersten Buch; auf die Vermeidung Dirichletscher Reihen (wie im Teil 1) habe ich hier als unlohnend verzichtet. Es enthält also Teil 5 die Anwendung der Dirichletschen Reihen mit reellen Variabeln, insbesondere den berühmten Dirichletschen Beweis vom Vorhandensein unendlich vieler Primzahlen in der Progression, Teil 6 die Anwendung der klassischen funktionentheoretischen Hilfsmittel auf die betreffenden Dirichletschen Reihen als Funktionen komplexen Argumentes, Teil 7 das Studium der Verteilung der Nullstellen dieser Funktionen unter Anwendung aller zu Gebote stehenden Hilfsmittel. Insbesondere beweise ich im Teil 6 u. a. für die Anzahl $\Pi(x)$ der Primzahlen $\leq x$ in der Progression $ky + l$ die Relation
\[\lim_{x = \infty} \frac{\Pi(x)}{\frac{x}{\log x}} = \frac{1}{\varphi(k)},\]
welche dem Primzahlsatz entspricht (und wo $\varphi(k)$, wie gewöhnlich, die Anzahl der teilerfremden \Example{126}Restklassen \Example{87}modulo $k$ bezeichnet), im \Pg{IX}Teil 7 u. a. eine genaue Formel für die \Example{111}Primzahlmenge der Progression, welche die Riemannsche verallgemeinert. Teil 8 enthält einige Anwendungen der gefundenen Ergebnisse auf andere mathematische Probleme.

Im dritten Buch, welches ohne Kenntnisnahme des zweiten Buches gelesen werden kann, behandle ich analog zwei mit $\mu(n)$ und $\lambda(n)$ bezeichnete \Example{158}zahlentheoretische Funktionen (die sogenannte Möbiussche und Liouvillesche Funktion) und im vierten Buch dieselben Funktionen für die Zahlen einer arithmetischen Progression.

Im fünften Buch löse ich einige andere Probleme der Primzahltheorie, welche dem Leser, der sich in die Methoden eingearbeitet hat, auch dankbare Stoffe zu eigenem Schaffen bieten können.

Im sechsten Buch untersuche ich im Zusammenhang die Eigenschaften der sogenannten Dirichletschen Reihen vom speziellen Typus
\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s},\]
von denen im vorangehenden schon so manches mitbewiesen war, und vom allgemeineren Typus
\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s},\]
wo die $\lambda_n$ eine beliebige \Example{39}Folge \Example{88}monoton ins Unendliche wachsender Größen sind.

Die Ausführlichkeit der Darstellung soll dem Leser das Eindringen in diese schwierige Materie erleichtern; in den Originalabhandlungen nehmen naturgemäß die entsprechenden Beweisführungen oft einen viel geringeren Raum ein.

Die Titel der im Laufe des Buches benutzten Abhandlungen und vieler weiterer Arbeiten über die Verteilung der Primzahlen und die damit innig verbundene Theorie der Dirichletschen Reihen, insbesondere der Zetafunktion, sind in einem besonderen Literaturverzeichnis zusammengestellt und für jeden Autor chronologisch numeriert. Dabei habe ich auch einige Lehrbücher genannt, von denen natürlich meist nur einzelne Kapitel in Betracht kommen; dagegen habe ich z. B. Primzahltabellen unerwähnt gelassen. Dies Verzeichnis gestattet mir, im Texte der Einleitungskapitel nur die Nummer der betreffenden Abhandlung und die Zahl der Seite zu zitieren; diese Zitate haben übrigens für den Leser, welcher die Primzahltheorie erst kennen lernen will, keine Bedeutung, da es eines Nachschlagens der erwähnten Stellen zum Verständnis des Textes nicht bedarf. Im weiteren Texte --- nach den Einleitungskapiteln --- habe ich grundsätzlich auf solche Be\Pg{X}merkungen und Fußnoten verzichtet, welche die Quellen der einzelnen Methoden, Sätze, \Example{81}Kunstgriffe und Beweise angeben; all dies ist in einem besonderen ausführlichen Anhang „Quellenangaben“ zusammengestellt. Dieser Anhang braucht natürlich von dem Leser, dem es nur auf das Erlernen der Wahrheiten ankommt, nicht durchgesehen zu werden. Benutzte oder historisch erwähnte Arbeiten aus anderen Gebieten sind nicht im Literaturverzeichnis aufgeführt, sondern werden dort, wo sie vorkommen, in extenso zitiert.

Ich würde mich aufrichtig freuen, wenn meine Darstellung ihr Ziel erreicht, die Kenntnis der Beweise für die Gesetze der Primzahlverteilung recht vielen Mathematikern zu vermitteln. Die Schwierigkeit der früher ungelösten Probleme hatte fast jeden von der Primzahltheorie abgeschreckt. Möge es mir gelungen sein, die Wege zu den nunmehr erreichten Zielen so weit geebnet zu haben, daß diese Wege jetzt von vielen betreten und fortgesetzt werden.

Göttingen, den 13. September 1909.

{\raggedleft {Edmund Landau.}\par}

\OpenBook{book-0}{\Pg{1}EINLEITUNG.}{HISTORISCHE ÜBERSICHT ÜBER DIE ENTWICKLUNG DES PRIMZAHLPROBLEMS.}{EINLEITUNG. HISTORISCHE ÜBERSICHT ÜBER DIE ENTWICKLUNG DES PRIMZAHLPROBLEMS}

\setcounter{footnote}{0}\PaperStart{2}{1. Entwicklung vor Hadamard.}
\PartTitle{\Pg{3}Erstes Kapitel.}{Entwicklung vor Hadamard.}

\Sect{1}{§~1.\SourceMark{1}}{Euklid.}{§ 1. Euklid.}

Unter einer Primzahl versteht man eine positive ganze Zahl, welche von 1 verschieden und nur durch 1 und durch sich selbst \Example{136}teilbar ist.

Die Reihe der Primzahlen beginnt mit
\[\begin{gathered} 2, 3, 5, 7, 11, 13, 17, 19, 23, 29, 31, 37, 41, 43, 47, 53, 59, 61, 67, \\ 71, 73, 79, 83, 89, 97, \cdots. \end{gathered}\]

Der \Example{43}Fundamentalsatz der Zahlentheorie besteht darin, daß jede ganze Zahl auf eine und nur eine Weise in Primfaktoren zerlegbar ist. Wenn also
\[p_1 = 2, \quad p_2 = 3, \quad p_3 = 5, \cdots,\]
allgemein $p_n$ gleich der $n$ten Primzahl gesetzt wird und $a > 1$ eine beliebige positive ganze Zahl ist, so ist $a$ auf eine und nur eine Weise in der Form
\[a = p_{\alpha_1}^{b_1} \cdots p_{\alpha_\nu}^{b_\nu}\]
darstellbar, wo $\nu \geq 1$, $1 \leq \alpha_1 < \alpha_2 < \cdots < \alpha_\nu$ ist und die Exponenten $b_1, \cdots, b_\nu$ sämtlich $\geq 1$ sind.

Schon Euklid\footnote{\Go{\Here-b-Euklid-1}{\textbf{1,}} S. 388--391.} hat bewiesen, daß es unendlich viele Primzahlen gibt; aus dem obigen Fundamentalsatz folgt dies noch nicht, da endlich viele Primzahlen infolge der Willkür der Exponenten bereits unendlich viele Zahlen erzeugen. Euklids Beweis ist einfach folgender: Gäbe es nur endlich viele Primzahlen $p_1, p_2, \cdots, p_\varrho$, so müßte jede Zahl $> 1$ durch mindestens eine dieser $\varrho$ Primzahlen teilbar sein; aber das um 1 vermehrte Produkt jener Zahlen
\[p_1 p_2 \cdots p_\varrho + 1\]
ist weder durch $p_1$, noch durch $p_2$, $\cdots$, noch durch $p_\varrho$ teilbar, da es, \Pg{4}durch jede dieser Zahlen geteilt, den Rest 1 läßt. Also gibt es unendlich viele Primzahlen.

Es werde für jedes, auch nicht ganzzahlige, $x$ unter $\pi(x)$ die Anzahl der Primzahlen $\leq x$ verstanden, d. h. für $x < 2$ der Wert 0, für $x \geq 2$ die Anzahl der Primzahlen in der Reihe
\[1, 2, \cdots, [x],\]
wo $[x]$ die größte ganze Zahl $\leq x$ bezeichnet; es ist also
\[\begin{array}{lcr} \pi(x) = 0 & \text{für} & x < 2, \\ \pi(x) = 1 & \text{für} & 2 \leq x < 3, \\ \pi(x) = 2 & \text{für} & 3 \leq x < 5, \\ \dots & \dots & \dots \end{array}\]
allgemein
\[\pi(x) = n \quad \text{für} \quad p_n \leq x < p_{n+1}.\]

$\pi(x)$ ist also eine mit wachsendem $x$ niemals abnehmende Funktion; d. h. für $x_1 < x_2$ ist
\[\pi(x_1) \leq \pi(x_2).\]
Ferner wächst nach dem Euklidschen Satze $\pi(x)$ mit $x$ ins Unendliche. Anders ausgedrückt: wenn $g$ eine beliebige positive Größe ist, so gibt es ein $\xi = \xi(g)$, so daß für alle $x \geq \xi$
\[\pi(x) > g\]
ist. Ich schreibe kurz
\[\lim\limits_{x = \infty} \pi(x) = \infty,\]
indem ich mich gleich bei dieser historischen Übersicht einheitlich der modernen Bezeichnungen bediene.

\Sect{2}{§~2.\SourceMark{2}}{Legendre.}{§ 2. Legendre.}

Das Wachstum der Funktion $\pi(x)$ ist sehr unregelmäßig, und es kann natürlich nicht das Verlangen gestellt werden, $\pi(x)$ durch einen einfachen analytischen Ausdruck genau darzustellen, etwa für ganzzahlige $x$ nur durch Kombination endlich vieler rationaler und trigonometrischer Funktionen. Das Hauptstreben hatte sich von jeher darauf gerichtet, $\pi(x)$ mit einer der einfacheren Funktionen $f(x)$ der positiven Variablen $x$ derart in Zusammenhang zu bringen, daß $\pi(x)$ annähernd durch $f(x)$ dargestellt wird. Diese Redeweise „annähernd“ \Pg{5}scheint auf den ersten Blick einer präzisen Bedeutung bar zu sein; die Fragestellung wird eine ganz präzise, wenn man verlangt, daß der Fehler $\pi(x) - f(x)$ im Verhältnis zum wahren Werte $\pi(x)$ \Example{46}für alle hinreichend großen $x$ \Example{16}beliebig klein wird. Man verlangt also, daß der Quotient
\[\frac{\pi(x) - f(x)}{\pi(x)} = 1 - \frac{f(x)}{\pi(x)}\]
für $x = \infty$ einen \Example{83}Limes besitzt und daß dieser Limes gleich Null ist. Es soll also
\[\lim\limits_{x = \infty} \frac{f(x)}{\pi(x)} = 1\]
sein, oder, was dasselbe besagt,
\FA{2-1}\[\lim\limits_{x = \infty} \frac{\pi(x)}{f(x)} = 1. \tag{1}\]
Mit anderen Worten, es wird eine von den Primzahlen selbst unabhängige Funktion $f(x)$ des positiven Argumentes $x$ gesucht, welche die Eigenschaft besitzt: Zu jeder positiven Größe $\delta$ gibt es ein $\xi = \xi(\delta)$ derart, daß für alle $x \geq \xi$
\[1 - \delta < \frac{\pi(x)}{f(x)} < 1 + \delta,\]
d. h.
\[\left| \frac{\pi(x)}{f(x)} - 1 \right| < \delta\]
ist.

In diesem Sinne ist eine Vermutung zu interpretieren, welche Legendre im Jahre 1798 ausgesprochen und im Jahre 1808 präziser gefaßt hat.

Im Jahre 1798 sagte er\footnote{\Go{\Here-b-Legendre-2}{\textbf{2a,}} S. 19.}, unter $a$ eine positive ganze Zahl und unter $b$ die Anzahl der Primzahlen $\leq a$ verstehend:

„Au reste, il est vraisemblable que la formule rigoureuse qui donne la valeur de $b$ lorsque $a$ est très-grand, est de la forme $b = \frac{a}{A \log. a + B}$, $A$ et $B$ étant des coefficiens constans, et $\log. a$ désignant un logarithme hyperbolique. La détermination exacte de ces coefficiens seroit un problême curieux et digne d'exercer la sagacité des Analystes.“

Im Jahre 1808 äußert er sich folgendermaßen\footnote{\Go{\Here-b-Legendre-2}{\textbf{2b,}} S. 394; \Go{\Here-b-Legendre-4}{\textbf{4}} Bd. 2, S. 65; \Go{\Here-b-Legendre-5}{\textbf{5,}} Bd. 2, S. 65.}:

„Quoique la suite des nombres premiers soit extrêmement irrégulière, on peut cependant trouver avec une précision très-satisfaisante, \Pg{6}combien il y a de ces nombres depuis 1 jusqu'à une limite donnée $x$. La formule qui résout la question est
\[y = \frac{x}{\log. x - 1.08366},\]
$\log. x$ étant un logarithme hyperbolique.“\footnote{Abel schrieb am 4. August 1823 an Holmboe (nach dem Studium von Legendres Buch) diese Formel ab, mit der Vorbemerkung: „Følgende Theorem som findes der og som vistnok er det mærkværdigste i hele Mathematiken kan jeg [ikke] afholde mig fra at afskrive.“ Vgl. S. 5 der Brieftexte (oder auch S. 5 der französischen Übersetzungen) in: \emph{Niels Henrik Abel. Mémorial publié à l'occasion du centenaire de sa naissance.} Kristiania (Dybwad), Paris (Gauthier-Villars), London (Williams \& Norgate), Leipzig (Teubner); 1902. Jener Passus kommt auch am Schluß des Werkes im Faksimile 1 vor.}

Legendre vermutet also, daß die Funktion $A(x)$, welche man durch die Gleichung
\[\pi(x) = \frac{x}{\log x - A(x)}\]
definieren kann, für $x = \infty$ gegen einen Grenzwert
\FA{2-2}\[\lim\limits_{x = \infty} A(x) \tag{2}\]
konvergiert, dessen erste Dezimalen mit 1,08366 übereinstimmen. Das besagt insbesondere wegen
\[\begin{aligned} \frac{\pi(x)}{\frac{x}{\log x}} &= \frac{\pi(x) \log x}{x} \\ &= \frac{1}{1 - \frac{A(x)}{\log x}}, \end{aligned}\]
daß
\FA{2-3}\[\lim\limits_{x = \infty} \frac{\pi(x)}{\frac{x}{\log x}} = 1 \tag{3}\]
ist, d. h., daß die elementare Funktion
\[f(x) = \frac{x}{\log x}\]
der Gleichung \FR{2-1}{(1)} genügt\footnote{Übrigens hält Legendre (\Go{\Here-b-Legendre-2}{\textbf{2b,}} S. 395; \Go{\Here-b-Legendre-4}{\textbf{4,}} Bd. 2, S. 66; \Go{\Here-b-Legendre-5}{\textbf{5,}} Bd. 2, S. 66) auch für möglich, daß bei der Vergleichsfunktion
\[\frac{x}{1,00 \cdots \log x - 1,08366 \cdots}\]
der Koeffizient von $\log x$ nicht genau 1 ist, sondern nur sehr nahe an 1 liegt.}. Natürlich ist für \FR{2-3}{(3)} die Existenz von \FR{2-2}{(2)} nicht nötig; sondern die Gleichungen \FR{2-3}{(3)} und \Pg{7}
\[\lim_{x=\infty} \frac{A(x)}{\log x} = 0\]
sind offenbar entweder beide richtig oder beide falsch.

Legendre war sich sehr wohl bewußt, daß er seine Vermutung nicht beweisen konnte.

Legendre sprach ferner 1808 --- diesmal mit vermeintlichem, aber falschem Beweis --- bei einem anderen Primzahlproblem eine sehr weittragende Vermutung aus. Es seien $k$ und $l$ zwei positive ganze Zahlen. In der Linearform
\[ky + l,\]
wo $y$ alle ganzen Zahlen $\geq 0$ durchläuft, d. h. unter den Zahlen
\[l, \quad k + l, \quad 2k + l, \quad 3k + l, \cdots\]
kann offenbar, wenn $k$ und $l$ einen gemeinsamen Teiler $d > 1$ haben, nur höchstens eine Primzahl vorkommen; denn jede Zahl $ky + l$ ist durch $d$ teilbar. Legendre\footnote{\Go{\Here-b-Legendre-2}{\textbf{2b,}} S. 404; \Go{\Here-b-Legendre-4}{\textbf{4,}} Bd. 2, S. 77; \Go{\Here-b-Legendre-5}{\textbf{5,}} Bd. 2, S. 77. Als bloße Vermutung (ohne vermeintlichen Beweis) hatte Legendre dies schon 1788 ausgesprochen: \Go{\Here-b-Legendre-1}{\textbf{1,}} S. 552.} vermutete nun:

{\itshape Jede arithmetische Progression
\[ky + l,\]
in welcher
\[(k, l) = 1\]
ist\footnote{Ich verstehe unter $(a, b)$ den größten gemeinsamen Teiler von $a$ und $b$.}, stellt unendlich viele Primzahlen dar.\par}

Legendre vermutete 1830 noch genauer das Folgende: Man verteile alle Primzahlen --- mit Ausnahme der endlich vielen in $k$ aufgehenden --- auf die $h = \varphi(k)$ Progressionen $ky + l_\nu (\nu = 1, 2, \cdots, h)$, wo $l_1, \cdots, l_h$ die zu $k$ teilerfremden positiven Zahlen $\leq k$ bezeichnen; es sei $\pi_\nu(x)$ für $\nu = 1, \cdots, h$ die Anzahl der Primzahlen $ky + l_\nu \leq x$. Dann ist für je zwei Indizes $\nu$ und $\nu'$ aus der Reihe $1, \cdots, h$
\FA{2-4}\[\lim_{x=\infty} \frac{\pi_\nu(x)}{\pi_{\nu'}(x)} = 1. \tag{4}\]
Das meint er offenbar mit den Worten\footnote{\Go{\Here-b-Legendre-4}{\textbf{4,}} Bd. 2, S. 99; \Go{\Here-b-Legendre-5}{\textbf{5,}} Bd. 2, S. 97.}:

„Cela posé si on s'arrête à une valeur déterminée du nombre $n$ que nous supposerons très-grand par rapport à $A$, tous les nombres premiers moindres que $nA$, excepté ceux qui divisent $A$, seront compris dans ces diverses progressions, et notre objet est de prouver \Pg{8}qu'ils sont répartis également entre elles, c'est-à-dire que s'il y a $P$ nombres premiers compris dans la progression dont le terme général est $nA - C_p$, et $Q$ nombres premiers compris dans la progression dont le terme général est $nA - C_q$, $n$ étant le même de part et d'autre, le rapport $\frac{P}{Q}$ deviendra aussi peu différent de l'unité qu'on voudra en donnant à $n$ une valeur suffisamment grande.“

Auch diesmal wird Legendres Verdienst durch die Tatsache getrübt, daß er hierfür einen vermeintlichen Beweis angibt, welcher nicht stichhaltig ist, auch nicht unter der Annahme der Richtigkeit seiner vorangehenden Vermutungen.

Im Verein mit \FR{2-3}{(3)} und mit Rücksicht darauf, daß für $x > k$
\[\pi(x) = \pi_1(x) + \cdots + \pi_h(x) + a\]
ist, wo $a$ die Anzahl der in $k$ aufgehenden Primzahlen bezeichnet, vermutet also Legendre\footnote{\Go{\Here-b-Legendre-4}{\textbf{4,}} Bd. 2, S. 101; \Go{\Here-b-Legendre-5}{\textbf{5,}} Bd. 2, S. 100.}, daß
\FA{2-5}\[\lim_{x=\infty} \frac{\pi_1(x)}{\frac{x}{\log x}} = \cdots = \lim_{x=\infty} \frac{\pi_h(x)}{\frac{x}{\log x}} = \frac{1}{h} \tag{5}\]
ist. In der Tat würde aus \FR{2-4}{(4)} für jedes $\nu = 1, \cdots, h$ folgen:
\[\begin{gathered} \begin{aligned} \lim_{x=\infty} \frac{\pi_1(x) + \cdots + \pi_h(x)}{\pi_\nu(x)} &= 1 + 1 + \cdots + 1 \\ &= h, \end{aligned} \\ \lim_{x=\infty} \frac{\pi(x)}{\pi_\nu(x)} = h, \\ \begin{aligned} \lim_{x=\infty} \frac{\pi_\nu(x)}{\frac{x}{\log x}} &= \lim_{x=\infty} \frac{\pi_\nu(x)}{\pi(x)} \cdot \lim_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} \\ &= \frac{1}{h}, \end{aligned} \end{gathered}\]
wie in \FR{2-5}{(5)} ausgesagt wurde.

\Sect{3}{§~3.\SourceMark{3}}{Dirichlet.}{§ 3. Dirichlet.}

In der Einleitung einer Arbeit\footnote{\textbf{2; 4.}}, welche heute als sein größtes Werk anzusehen ist, beginnt Dirichlet mit folgenden Worten:

„Die aufmerksame Betrachtung der natürlichen Reihe der Primzahlen lässt an derselben eine Menge von Eigenschaften wahrnehmen, \Pg{9}deren Allgemeinheit durch fortgesetzte Induction zu jedem beliebigen Grade von Wahrscheinlichkeit erhoben werden kann, während die Auffindung eines Beweises, der allen Anforderungen der Strenge genügen soll, mit den grössten Schwierigkeiten verbunden ist. Eines der merkwürdigsten Resultate dieser Art bietet sich dar, wenn man sämmtliche Glieder der Reihe durch dieselbe übrigens ganz beliebige Zahl dividirt. Nimmt man die Primzahlen aus, die im Divisor aufgehen und mithin unter den ersten Gliedern der Reihe vorkommen, so werden alle übrigen einen Rest lassen, welcher relative Primzahl zum Divisor ist, und das Resultat, welches sich bei fortgesetzter Division herausstellt, besteht darin, dass jeder Rest der genannten Art unaufhörlich wiederkehrt, und zwar so, dass das Verhältniss der Zahlen, welche für irgend zwei solche Reste bezeichnen, wie oft sie bis zu einem gewissen Gliede erschienen sind, bei immer weiter fortgesetzter Division die Einheit zur Grenze hat. Abstrahirt man von der zunehmenden Gleichmässigkeit des Vorkommens der einzelnen Reste und beschränkt das Beobachtungsresultat auf die nie aufhörende Wiederkehr eines jeden derselben, so lässt sich dasselbe in dem Satze aussprechen: »dass jede unbegrenzte arithmetische Reihe, deren erstes »Glied und Differenz keinen gemeinschaftlichen Factor haben, unendlich »viele Primzahlen enthält.«“

Dirichlet schließt sich also den beiden Vermutungen Legendres
\[\lim_{x=\infty} \pi_\nu(x) = \infty\]
und
\[\lim_{x=\infty} \frac{\pi_\nu(x)}{\pi_{\nu'}(x)} = 1\]
über die Primzahlen der arithmetischen Progression an. Der Zweck seiner Arbeit und das große darin erreichte Ziel war nun, die erste derselben (also das im Schlußsatze des Zitates Ausgesprochene) zu beweisen. Dirichlets Beweis ist bald klassisch geworden, und ich werde auch in diesem Werke bis auf einen einzigen Punkt den Satz genau im Anschluß an Dirichlet beweisen. Jener Punkt, dessen Überwindung übrigens das Schwierigste und Bedeutendste bei Dirichlets Leistung war, besteht darin, daß es erforderlich ist, zu zeigen: Die Summen gewisser unendlichen Reihen, deren Konvergenz leicht dargetan werden kann, sind von Null verschieden. Dirichlet bewies\footnote{\Go{\Here-b-Dirichlet-5}{\textbf{5a,}} S. 368--369; \Go{\Here-b-Dirichlet-5}{\textbf{5b,}} S. 460--461.} jenes Nichtverschwinden dadurch, daß er feststellte: Jede unter jenen Reihensummen ist das Produkt einer positiven Größe mit einer gewissen \Pg{10}Anzahl (Klassenanzahl \Example{18}binärer quadratischer Formen einer gewissen \Example{29}Diskriminante), folglich nicht Null.

Um also zu präzisieren: Dirichlet \textbf{bewies}, daß für die Anzahl $\pi_\nu(x)$ der Primzahlen $ky + l_\nu \leq x$
\[\lim_{x=\infty} \pi_\nu(x) = \infty\]
ist, und er \textbf{vermutete} nur, daß für zwei solche Progressionen $ky + l_\nu$, $ky + l_{\nu'}$ mit der Differenz $k$
\[\lim_{x=\infty} \frac{\pi_\nu(x)}{\pi_{\nu'}(x)} = 1\]
ist.

Dirichlet hat also für das tiefere Problem der Primzahlen der arithmetischen Progression das nachgeholt, was für das allgemeine Primzahlproblem schon durch Euklid geleistet war.

Zum allgemeinen Primzahlproblem hat Dirichlet zwar indirekt durch die Einführung der analytischen Methoden in die Zahlentheorie beigetragen; er hat aber von den betreffenden Anwendungen selbst nichts ausgeführt. Sein Passus\footnote{\Go{\Here-b-Dirichlet-3}{\textbf{3a,}} S. 272; \Go{\Here-b-Dirichlet-3}{\textbf{3b,}} S. 372.} vom Jahre 1838 „j'ai fait l'application de ces principes à la démonstration de la formule remarquable que Legendre a donnée pour exprimer d'une manière très-approchée combien il y a de nombres premiers au dessous d'une limite quelconque, mais très-grande“ ist übrigens bei weitem nicht etwa so aufzufassen, daß Dirichlet einen Beweis des Satzes
\[\lim_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} = 1\]
besessen habe. Sein (1889 durch die Werke bekannt gewordener) handschriftlicher Zusatz (hinter „remarquable“) vom Jahre 1838 „qui n'est exacte que dans son premier terme, la véritable expression-limite étant $\sum \frac{1}{\log(n)}$“ in dem an Gauß gesandten Exemplar jener Abhandlung ist auch höchstens so zu verstehen, daß Dirichlet schon richtig (vgl. den Bericht über Tschebyschef im folgenden Paragraphen) erkannt hat, Legendres Formel sei unzutreffend. Er konnte aber nicht etwa beweisen, daß die Funktion
\[f(x) = \sum\limits_{n=2}^{[x]} \frac{1}{\log n}\]
\Pg{11}die Gleichung
\[\lim_{x=\infty} \frac{\pi(x)}{f(x)} = 1\]
erfüllt.

\Sect{4}{§~4.\SourceMark{4}}{Tschebyschef.}{§ 4. Tschebyschef.}

Im allgemeinen Primzahlproblem hat nach Euklid erst Tschebyschef die ersten weiteren sicheren Schritte gemacht und wichtige Sätze bewiesen. Man verdankt ihm zwei grundlegende Arbeiten\footnote{\Go{\Here-b-Tschebyschef-2}{\textbf{2}} und \Go{\Here-b-Tschebyschef-4}{\textbf{4.}} Der Inhalt von \Go{\Here-b-Tschebyschef-2}{\textbf{2}} ist auch 1849 als dritter Anhang (S. 209--229) im Lehrbuche \Go{\Here-b-Tschebyschef-1}{\textbf{1}} erschienen und auch in \Go{\Here-b-Tschebyschef-8}{\textbf{8}} (S. 214--244) italienisch übersetzt. Die deutsche Übersetzung des Werkes \Go{\Here-b-Tschebyschef-1}{\textbf{1}} (von H. Schapira, Berlin (Mayer und Müller); 1889, 2. Ausg. 1902) kommt nicht in Betracht, da auf Wunsch des Verfassers jener Anhang fortgeblieben war.} über den Gegenstand, aus den Jahren\footnote{Ich nenne hier wie stets die den Zeitschriftenbänden vorgedruckten Jahreszahlen, welche natürlich nicht immer das Jahr des Erscheinens des betreffenden Bandes oder gar Heftes wirklich angeben. Tschebyschefs erste Arbeit trägt den Vermerk: Lu le 24 Mai 1848.} 1851 und 1852. Tschebyschef hat sich in seinen Publikationen geringere Ziele gesteckt als den Beweis von
\[\lim_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} = 1\]
zu erbringen; aber jene für die damalige Zeit sehr weit liegenden Ziele hat er auf höchst scharfsinnige Art erreicht, teils durch elementare Summenabschätzungen, teils durch Anwendung dessen, was wir heute Dirichletsche Reihen mit reellen Variablen nennen.

Ehe ich seine Hauptresultate aufzähle, führe ich zu ihrer Erläuterung einige Hilfsrechnungen aus, welche den Leser mit der dabei auftretenden Funktion von $x > 1$
\[\int\limits_2^x \frac{du}{\log u}\]
befreunden sollen und auch die spätere Anwendung\footnote{Vgl. \Go{\Here-s-5}{§~5} und § \Go{\Here-s-12}{12}. Hier mache ich von jenen Zeichen noch keinen Gebrauch.} der Zeichen $O$ und $o$ zur Abkürzung solcher Rechnungen erwünscht erscheinen lassen sollen.

\Pg{12}Ich behaupte zunächst die Richtigkeit der Gleichung
\FA{4-1}\[\lim_{x=\infty} \frac{\int\limits_2^x \frac{du}{\log u}}{\frac{x}{\log x}} = 1, \tag{1}\]
d. h. ich behaupte, daß der Grenzwert des Quotienten auf der linken Seite existiert und den Wert 1 hat.

Zum Beweise werde zunächst das Hilfsmittel der \Example{99}partiellen Integration angewandt. Es ist
\[\int \frac{du}{\log u} = \frac{u}{\log u} + \int \frac{du}{\log^2 u},\]
also für $x > 1$
\FA{4-2}\[\int\limits_2^x \frac{du}{\log u} = \frac{x}{\log x} - \frac{2}{\log 2} + \int\limits_2^x \frac{du}{\log^2 u}. \tag{2}\]
Nun ist für $x \geq 4$
\[\begin{aligned} 0 &< \int\limits_2^x \frac{du}{\log^2 u} \\ &= \int\limits_2^{\sqrt{x}} \frac{du}{\log^2 u} + \int\limits_{\sqrt{x}}^x \frac{du}{\log^2 u} \\ &< \int\limits_2^{\sqrt{x}} \frac{du}{\log^2 2} + \int\limits_{\sqrt{x}}^x \frac{du}{\log^2 (\sqrt{x})} \\ &= \frac{\sqrt{x} - 2}{\log^2 2} + \frac{x - \sqrt{x}}{\frac{1}{4} \log^2 x} \\ &< \frac{\sqrt{x}}{\log^2 2} + \frac{4x}{\log^2 x}, \end{aligned}\]
folglich
\[0 < \frac{\log x}{x} \int\limits_2^x \frac{du}{\log^2 u} < \frac{\log x}{\log^2 2 \cdot \sqrt{x}} + \frac{4}{\log x};\]
da für $\alpha \gtreqless 0$, $\beta > 0$ (hier $\alpha = 1$, $\beta = \frac{1}{2}$) \Pg{13}
\[\lim_{x=\infty} \frac{\log^\alpha x}{x^\beta} = 0\]
ist, ist
\[\lim_{x=\infty} \frac{\log x}{x} \int\limits_2^x \frac{du}{\log^2 u} = 0,\]
so daß sich aus \FR{4-2}{(2)}
\[\lim_{x=\infty} \frac{\log x}{x} \int\limits_2^x \frac{du}{\log u} = 1\]
und damit die Richtigkeit der Behauptung \FR{4-1}{(1)} ergibt.

Durch die Identität
\[\frac{\pi(x)}{\frac{x}{\log x}} = \frac{\pi(x)}{\int\limits_2^x \frac{du}{\log u}} \cdot \frac{\int\limits_2^x \frac{du}{\log u}}{\frac{x}{\log x}}\]
ersieht man also, daß aus jeder der beiden Gleichungen
\FA{4-3}\[\lim_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} = 1 \tag{3}\]
und
\FA{4-4}\[\lim_{x=\infty} \frac{\pi(x)}{\int\limits_2^x \frac{du}{\log u}} = 1 \tag{4}\]
die Richtigkeit der anderen folgen würde.

Ich behaupte ferner, daß für jedes ganzzahlige $q \geq 1$
\FA{4-5}\[\lim_{x=\infty} \frac{\int\limits_2^x \frac{du}{\log u} - \left( \frac{x}{\log x} + \frac{1!\,x}{\log^2 x} + \frac{2!\,x}{\log^3 x} + \cdots + \frac{(q-1)!\,x}{\log^q x} \right)}{\frac{q!\,x}{\log^{q+1} x}} = 1 \tag{5}\]
ist\footnote{Dies bleibt für $q = 0$ richtig und ist dann mit \FR{4-1}{(1)} gleichbedeutend, wenn die Klammer im Zähler der linken Seite von \FR{4-5}{(5)} Null bezeichnet.}. In der Tat ergibt sich durch partielle Integration \Pg{14}
\[\begin{aligned} \int \frac{du}{\log u} &= \frac{u}{\log u} + \int \frac{du}{\log^2 u} \\ &= \frac{u}{\log u} + \frac{1!\,u}{\log^2 u} + 2! \int \frac{du}{\log^3 u} \\ &= \frac{u}{\log u} + \frac{1!\,u}{\log^2 u} + \frac{2!\,u}{\log^3 u} + 3! \int \frac{du}{\log^4 u} \\ &= \ldots \\ &= \frac{u}{\log u} + \frac{1!\,u}{\log^2 u} + \frac{2!\,u}{\log^3 u} + \cdots + \frac{q!\,u}{\log^{q+1} u} + (q+1)! \int \frac{du}{\log^{q+2} u}, \end{aligned}\]
also für $x > 1$
\FA{4-6}\[\begin{aligned} \int\limits_2^x \frac{du}{\log u} &- \left( \frac{x}{\log x} + \frac{1!\,x}{\log^2 x} + \cdots + \frac{(q-1)!\,x}{\log^q x} \right) \\ &= \frac{q!\,x}{\log^{q+1} x} + c + (q+1)! \int\limits_2^x \frac{du}{\log^{q+2} u}, \end{aligned} \tag{6}\]
wo $c$ eine Konstante bezeichnet. Das in \FR{4-6}{(6)} am Ende stehende Integral ist für $x \geq 4$ positiv und
\[\begin{aligned}{}&= \int\limits_2^{\sqrt{x}} \frac{du}{\log^{q+2} u} + \int\limits_{\sqrt{x}}^x \frac{du}{\log^{q+2} u} \\ &< \frac{\sqrt{x} - 2}{\log^{q+2} 2} + \frac{x - \sqrt{x}}{\log^{q+2} (\sqrt{x})} \\ &< \frac{\sqrt{x}}{\log^{q+2} 2} + \frac{2^{q+2} x}{\log^{q+2} x}; \end{aligned}\]
sein Quotient durch
\[\frac{q!\,x}{\log^{q+1} x}\]
hat also für $x = \infty$ den Limes 0, so daß aus \FR{4-6}{(6)} die Behauptung \FR{4-5}{(5)} folgt.

Das Hauptresultat der ersten Tschebyschefschen Arbeit\footnote{„II-ème Théorême\Sic{1}“: \Go{\Here-b-Tschebyschef-1}{\textbf{1a,}} S. 215; \Go{\Here-b-Tschebyschef-1}{\textbf{1b,}} S. 209; \Go{\Here-b-Tschebyschef-2}{\textbf{2a,}} S. 146; \Go{\Here-b-Tschebyschef-2}{\textbf{2b,}} S. 348; \Go{\Here-b-Tschebyschef-2}{\textbf{2c,}} S. 34; \Go{\Here-b-Tschebyschef-8}{\textbf{8,}} S. 224. Die Seitenzahlen in \Go{\Here-b-Tschebyschef-1}{\textbf{1c}} nenne ich hier und im Folgenden nicht besonders, da sie durchweg mit denen von \Go{\Here-b-Tschebyschef-1}{\textbf{1a}} übereinstimmen.} lautet nun:

{\itshape Wenn $q$ eine beliebig große positive ganze Zahl und $\delta$ eine beliebig kleine positive Größe ist, so gibt es immer wieder ein $x$, für welches \Pg{15}
\FA{4-7}\[\pi(x) > \int\limits_2^x \frac{du}{\log u} - \frac{\delta x}{\log^q x} \tag{7}\]
ist, und immer wieder ein $x$, für welches
\FA{4-8}\[\pi(x) < \int\limits_2^x \frac{du}{\log u} + \frac{\delta x}{\log^q x} \tag{8}\]
ist.\par}

D. h. oberhalb jeder \Example{130}Schranke $\xi$ gibt es ein $x_1 = x_1(q, \delta, \xi)$, so daß \FR{4-7}{(7)} erfüllt ist, und ein $x_2 = x_2(q, \delta, \xi)$, welches \FR{4-8}{(8)} befriedigt.

\FR{4-7}{(7)} läßt sich auch so schreiben:
\FA{4-9}\[\frac{\log^q x}{x} \left( \pi(x) - \int\limits_2^x \frac{du}{\log u} \right) > -\delta, \tag{9}\]
und \FR{4-8}{(8)} folgendermaßen:
\FA{4-10}\[\frac{\log^q x}{x} \left( \pi(x) - \int\limits_2^x \frac{du}{\log u} \right) < \delta. \tag{10}\]
Der Tschebyschefsche Satz \FR{4-9}{(9)}, \FR{4-10}{(10)} läßt sich also modern\footnote{Bekanntlich versteht man unter der oberen Unbestimmtheitsgrenze (oder dem oberen Limes) einer für alle reellen $x$ oberhalb einer gewissen Stelle definierten reellen Funktion $f(x)$, in Zeichen unter
\[\limsup\limits_{x = \infty} f(x)\]
oder auch
\[\mathop{\overline{\lim}}\limits_{x = \infty} f(x)\]
(sprich: Limes superior von $f(x)$ für $x = \infty$) die Zahl $z$, welche durch folgenden Schnitt erzeugt wird. Man teilt alle reellen Größen $\alpha$ in zwei Klassen; $\alpha$ kommt in die erste Klasse, wenn immer wieder einmal, d. h. für $x_1 = x_1(\alpha, \xi) > \xi$,
\[f(x) > \alpha\]
ist; $\alpha$ kommt in die zweite Klasse, wenn von einer gewissen Stelle an, d. h. für alle $x \geq \eta = \eta(\alpha)$,
\[f(x) \leq \alpha\]
ist. Hierbei sind die extremen Fälle
\[z = \limsup\limits_{x = \infty} f(x) = -\infty\]
und
\[z = \limsup\limits_{x = \infty} f(x) = +\infty\]
denkbar, in welchen es keine Zahl der ersten Klasse, bzw. keine Zahl der zweiten Klasse gibt. Abgesehen von diesen beiden Fällen ist $z$ endlich und es gehört für $\varepsilon > 0$ jedes $z - \varepsilon$ der ersten Klasse an, wird also immer wieder einmal übertroffen, jedes $z + \varepsilon$ der zweiten Klasse, wird also von einer gewissen Stelle an nicht mehr übertroffen. Ebenso läßt sich $\liminf\limits_{x = \infty} f(x)$ (oder auch $\mathop{\underline{\lim}}\limits_{x = \infty} f(x)$) definieren, bzw. durch die Festsetzung
\[\liminf\limits_{x = \infty} f(x) = -\limsup\limits_{x = \infty} (-f(x))\]
auf den Limes superior zurückführen. Beide Zahlen $\limsup$ und $\liminf$ sind also --- in vorteilhaftem Gegensatze zu $\lim$ --- bei jeder für $x > x_0$ definierten reellen Funktion vorhanden, wenn man die extremen Werte $-\infty$ und $\infty$ zuläßt. Ebenso sind $\limsup$ und $\liminf$ für $x = a$ (statt $x = \infty$) bei Annäherung von einer Seite, sowie bei beiderseitiger Annäherung zu erklären.} \Pg{16}folgendermaßen formulieren: Es ist für jedes ganze $q > 0$, also natürlich\footnote{Da \FR{4-11}{(11)} und \FR{4-12}{(12)} mit einem $q$ für jedes kleinere gelten.} auch für jedes reelle $q$
\FA{4-11}\[\limsup\limits_{x = \infty} \frac{\log^q x}{x} \left( \pi(x) - \int\limits_2^x \frac{du}{\log u} \right) \geq 0 \tag{11}\]
und
\FA{4-12}\[\liminf\limits_{x = \infty} \frac{\log^q x}{x} \left( \pi(x) - \int\limits_2^x \frac{du}{\log u} \right) \leq 0; \tag{12}\]
die \Example{84}obere Unbestimmtheitsgrenze liegt also zwischen $0$ (inkl.) und $\infty$ (inkl.), die untere zwischen $-\infty$ (inkl.) und $0$ (inkl.).

Aus \FR{4-11}{(11)} und \FR{4-12}{(12)} ergibt sich zunächst\footnote{„IV-me Théorème“: \Go{\Here-b-Tschebyschef-1}{\textbf{1a,}} S. 220; \Go{\Here-b-Tschebyschef-1}{\textbf{1b,}} S. 214; \Go{\Here-b-Tschebyschef-2}{\textbf{2a,}} S. 150; \Go{\Here-b-Tschebyschef-2}{\textbf{2b,}} S. 354--355; \Go{\Here-b-Tschebyschef-2}{\textbf{2c,}} S. 40; \Go{\Here-b-Tschebyschef-8}{\textbf{8,}} S. 231--232.} für jedes einzelne $q$: Wenn
\FA{4-13}\[\lim\limits_{x = \infty} \frac{\log^q x}{x} \left( \pi(x) - \int\limits_2^x \frac{du}{\log u} \right) \tag{13}\]
existiert, so ist dieser Grenzwert $= 0$.

Also insbesondere für $q = 1$, wenn \FR{4-1}{(1)} beachtet wird: Entweder
\[\lim\limits_{x = \infty} \frac{\pi(x)}{\frac{x}{\log x}}\]
existiert nicht oder dieser Grenzwert ist $= 1$.

Noch präziser hat für $q = 1$ Tschebyschef durch die Relationen \FR{4-11}{(11)} und \FR{4-12}{(12)} bewiesen:
\FA{4-14}\[\limsup\limits_{x = \infty} \frac{\pi(x)}{\frac{x}{\log x}} \geq 1 \tag{14}\]
\Pg{17}und
\FA{4-15}\[\liminf\limits_{x = \infty} \frac{\pi(x)}{\frac{x}{\log x}} \leq 1. \tag{15}\]
In der Tat folgt aus
\[\lim\limits_{x = \infty} F(x) = \alpha\]
und
\[\limsup\limits_{x = \infty} G(x) = \beta,\]
daß
\[\limsup\limits_{x = \infty} (F(x) + G(x)) = \alpha + \beta\]
ist, und entsprechendes für den $\liminf$ statt des $\limsup$.

Tschebyschef zog aus seinen Sätzen \FR{4-11}{(11)} und \FR{4-12}{(12)} noch eine weitere wichtige Folgerung\footnote{„III-ème Théorème“: \Go{\Here-b-Tschebyschef-1}{\textbf{1a,}} S. 218; \Go{\Here-b-Tschebyschef-1}{\textbf{1b,}} S. 212; \Go{\Here-b-Tschebyschef-2}{\textbf{2a,}} S. 148; \Go{\Here-b-Tschebyschef-2}{\textbf{2b,}} S. 352; \Go{\Here-b-Tschebyschef-2}{\textbf{2c,}} S. 38; \Go{\Here-b-Tschebyschef-8}{\textbf{8,}} S. 229.}, welche Legendres Vermutung über den Grenzwert
\[\lim\limits_{x = \infty} A(x)\]
des \Go{\Here-s-2}{§~2} widerlegte. Tschebyschef bewies: Wenn
\[\lim\limits_{x = \infty} A(x)\]
existiert\footnote{Unter Existenz eines Limes verstehe ich stets, daß der Grenzwert existiert und endlich ist, unbeschadet dessen, daß ich gelegentlich die Schreibweise
\[\lim\limits_{x = \infty} f(x) = \infty\]
anwende.}, so ist dieser Grenzwert $= 1$. Nach der Definition
\[\pi(x) = \frac{x}{\log x - A(x)}\]
ist nämlich zunächst
\[\begin{aligned} A(x) &= \log x - \frac{x}{\pi(x)} \\ &= \frac{x}{\pi(x) \log x} \frac{\log^2 x}{x} \left( \pi(x) - \frac{x}{\log x} \right); \end{aligned}\]
aus der Existenz von
\[\lim\limits_{x = \infty} A(x) = A_0\]
folgt a fortiori
\[\begin{gathered} \lim\limits_{x = \infty} \frac{A(x)}{\log x} = 0, \\ \lim\limits_{x = \infty} \frac{x}{\pi(x) \log x} = 1, \end{gathered}\]
\Pg{18}also
\FA{4-16}\[\lim\limits_{x = \infty} \frac{\log^2 x}{x} \left( \pi(x) - \frac{x}{\log x} \right) = A_0. \tag{16}\]
Nun ist nach \FR{4-5}{(5)}, wenn darin $q = 1$ gesetzt wird,
\[\lim\limits_{x = \infty} \frac{\int\limits_2^x \frac{du}{\log u} - \frac{x}{\log x}}{\frac{x}{\log^2 x}} = 1,\]
\FA{4-17}\[\lim\limits_{x = \infty} \frac{\log^2 x}{x} \left( \int\limits_2^x \frac{du}{\log u} - \frac{x}{\log x} \right) = 1, \tag{17}\]
also, wenn \FR{4-17}{(17)} von \FR{4-16}{(16)} subtrahiert wird,
\[\lim\limits_{x = \infty} \frac{\log^2 x}{x} \left( \pi(x) - \int\limits_2^x \frac{du}{\log u} \right) = A_0 - 1,\]
so daß nach dem Tschebyschefschen Satz über den Grenzwert \FR{4-13}{(13)}
\[\begin{gathered} A_0 - 1 = 0, \\ A_0 = 1 \end{gathered}\]
sein müßte.

Tschebyschef zog aus seinem Satz mit Rücksicht auf die in \FR{4-5}{(5)} für ganzes $q \geq 1$ enthaltene Relation
\[\lim\limits_{x = \infty} \frac{\log^q x}{x} \left( \int\limits_2^x \frac{du}{\log u} - \left( \frac{x}{\log x} + \frac{1!\,x}{\log^2 x} + \cdots + \frac{(q - 1)!\,x}{\log^q x} \right) \right) = 0\]
noch die Folgerung\footnote{Hauptinhalt des „V-ème Théorème“: \Go{\Here-b-Tschebyschef-1}{\textbf{1a,}} S. 223; \Go{\Here-b-Tschebyschef-1}{\textbf{1b,}} S. 217; \Go{\Here-b-Tschebyschef-2}{\textbf{2a,}} S. 152; \Go{\Here-b-Tschebyschef-2}{\textbf{2b,}} S. 358; \Go{\Here-b-Tschebyschef-2}{\textbf{2c,}} S. 43; \Go{\Here-b-Tschebyschef-8}{\textbf{8,}} S. 235.}: Für ein ganzzahliges $q \geq 1$ ist das Produkt
\FA{4-18}\[\frac{\log^q x}{x} \left\{ \pi(x) - \left( \frac{x}{\log x} + \cdots + \frac{(q - 1)!\,x}{\log^q x} \right) \right\} \tag{18}\]
bei gegebenem $\delta > 0$ immer wieder einmal $> -\delta$ und immer wieder einmal $< \delta$, d. h. der $\limsup$ des Ausdrucks \FR{4-18}{(18)} ist $\geq 0$, sein $\liminf$ $\leq 0$, sein $\lim$ also entweder nicht vorhanden oder $0$.

Das Hauptresultat der zweiten Arbeit\footnote{\Go{\Here-b-Tschebyschef-4}{\textbf{4.}} Bei der Aufzählung der Hauptergebnisse dieser Arbeit gebe ich keine genaueren Seitenzahlen an, da die Ergebnisse zum Teil nur zwischen den Zeilen stehen und von Tschebyschef nicht in der pointierten Weise herausgearbeitet sind wie bei seiner ersten Abhandlung.} Tschebyschefs lautet:

\Pg{19}{\itshape Es ist
\[\liminf\limits_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} > 0\]
und sogar
\FA{4-19}\[\liminf\limits_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} \geq a, \tag{19}\]
wo $a$ die numerische Konstante
\[\log \frac{2^{\frac{1}{2}} 3^{\frac{1}{3}} 5^{\frac{1}{5}}}{30^{\frac{1}{30}}} = 0{,}92129 \cdots\]
bezeichnet; andererseits ist
\[\limsup\limits_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} < \infty,\]
(d. h. der $\limsup$ endlich) und sogar
\FA{4-20}\[\begin{aligned} \limsup\limits_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} &\leq \frac{6}{5} a \\ &= 1{,}10555 \cdots. \end{aligned} \tag{20}\]
\par}

In Verbindung mit \FR{4-14}{(14)} und \FR{4-15}{(15)} war durch \FR{4-19}{(19)} und \FR{4-20}{(20)} festgestellt, daß
\FA{4-21}\[0{,}92129 \cdots \leq \liminf\limits_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} \leq 1 \tag{21}\]
und
\FA{4-22}\[1 \leq \limsup\limits_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} \leq 1{,}10555 \cdots \tag{22}\]
ist.

Diese Resultate \FR{4-19}{(19)} und \FR{4-20}{(20)} über den Quotienten
\[\frac{\pi(x)}{\frac{x}{\log x}}\]
bewies Tschebyschef, \Example{65}indem er zunächst für den bequemer zu behandelnden Quotienten
\[\frac{\vartheta(x)}{x},\]
wo
\[\vartheta(x) = \sum\limits_{p \leq x} \log p\]
\Pg{20}(Summe der natürlichen Logarithmen aller Primzahlen $\leq x$) ist, die zu \FR{4-19}{(19)} und \FR{4-20}{(20)} analogen Relationen über seine Unbestimmtheitsgrenzen nachwies:
\FA{4-23}\[\liminf\limits_{x=\infty} \frac{\vartheta(x)}{x} \geq a \tag{23}\]
und
\FA{4-24}\[\limsup\limits_{x=\infty} \frac{\vartheta(x)}{x} \leq \frac{6}{5} a. \tag{24}\]

Von \FR{4-23}{(23)} und \FR{4-24}{(24)} ging er zu \FR{4-19}{(19)} und \FR{4-20}{(20)} über, indem er sich auf die evidente\footnote{In der Tat ist $\frac{\vartheta(n) - \vartheta(n-1)}{\log n} = 1$ oder $= 0$, je nachdem $n$ eine Primzahl oder eine zusammengesetzte Zahl ist.} Identität
\FA{4-25}\[\pi(x) - \pi(l-1) = \sum\limits_{n=l}^{x} \frac{\vartheta(n) - \vartheta(n-1)}{\log n} \qquad (x \geq l \geq 2;\ x \text{ und } l \text{ ganz}) \tag{25}\]
stützte und etwa folgendermaßen schloß: Es sei von einer gewissen Stelle $l-1$, wo $l$ ganz und $\geq 2$ ist, an\footnote{Ich schließe mich hier auch in den Bezeichnungen an Tschebyschef an, um recht klar zu machen, daß Tschebyschef, ohne es auszusprechen, implizite schon bewiesen hat: Falls
\[\lim\limits_{x=\infty} \frac{\vartheta(x)}{x} = 1\]
ist, so ist
\[\lim\limits_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} = 1.\]
}
\[\vartheta_{\mathrm{I}}(x) \geq \vartheta(x) \geq \vartheta_{\mathrm{II}}(x),\]
wo also $\vartheta_{\mathrm{I}}(x)$ und $\vartheta_{\mathrm{II}}(x)$ je eine obere und untere Abschätzungsfunktion von $\vartheta(x)$ ist. Nach der aus \FR{4-25}{(25)} folgenden Identität
\[\pi(x) - \pi(l-1) = \sum\limits_{n=l}^{x} \vartheta(n) \left( \frac{1}{\log n} - \frac{1}{\log(n+1)} \right) - \frac{\vartheta(l-1)}{\log l} + \frac{\vartheta(x)}{\log(x+1)}\]
ist für ganze $x \geq l$
\FA{4-26}\[\begin{aligned} \pi(x) - \pi(l-1) &\geq \sum\limits_{n=l}^{x} \vartheta_{\mathrm{II}}(n) \left( \frac{1}{\log n} - \frac{1}{\log(n+1)} \right) - \frac{\vartheta_{\mathrm{I}}(l-1)}{\log l} + \frac{\vartheta_{\mathrm{II}}(x)}{\log(x+1)} \\ &= \frac{\vartheta_{\mathrm{II}}(l-1) - \vartheta_{\mathrm{I}}(l-1)}{\log l} + \sum\limits_{n=l}^{x} \frac{\vartheta_{\mathrm{II}}(n) - \vartheta_{\mathrm{II}}(n-1)}{\log n} \end{aligned} \tag{26}\]
und \Pg{21}
\FA{4-27}\[\begin{aligned} \pi(x) - \pi(l-1) &\leq \sum\limits_{n=l}^{x} \vartheta_{\mathrm{I}}(n) \left(\frac{1}{\log n} - \frac{1}{\log(n+1)}\right) - \frac{\vartheta_{\mathrm{II}}(l-1)}{\log l} + \frac{\vartheta_{\mathrm{I}}(x)}{\log(x+1)} \\ &= \frac{\vartheta_{\mathrm{I}}(l-1) - \vartheta_{\mathrm{II}}(l-1)}{\log l} + \sum\limits_{n=l}^{x} \frac{\vartheta_{\mathrm{I}}(n) - \vartheta_{\mathrm{I}}(n-1)}{\log n}. \end{aligned} \tag{27}\]

Wenn also für alle $x \geq l-1$
\[\frac{\vartheta(x)}{x} \leq b\]
ist, so kann
\[\begin{aligned} \vartheta_{\mathrm{I}}(x) &= bx, \\ \vartheta_{\mathrm{II}}(x) &= 0 \end{aligned}\]
gesetzt werden, und \FR{4-27}{(27)} liefert für ganze $x \geq l$
\[\begin{aligned} \pi(x) &< c + b \sum\limits_{n=l}^{x} \frac{1}{\log n} \\ &\leq c + b \sum\limits_{n=2}^{x} \frac{1}{\log n} \\ &\leq c + \frac{b}{\log 2} + b \int\limits_{2}^{x} \frac{du}{\log u}, \end{aligned}\]
wo $c$ eine Konstante ist, d. h. für ganze und nicht ganze $x \geq l$
\[\begin{aligned} \pi(x) &= \pi([x]) \\ &\leq c + \frac{b}{\log 2} + b \int\limits_{2}^{[x]} \frac{du}{\log u} \\ &\leq c + \frac{b}{\log 2} + b \int\limits_{2}^{x} \frac{du}{\log u}, \end{aligned}\]
folglich
\[\limsup_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} \leq b.\]
Dies besagt, daß
\[\limsup_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} \leq \limsup_{x=\infty} \frac{\vartheta(x)}{x}\]
ist.

Ebenso ließe sich aus \FR{4-26}{(26)}
\[\liminf_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} \geq \liminf_{x=\infty} \frac{\vartheta(x)}{x}\]
\Pg{22}schließen, was jedoch wegen
\[\begin{aligned} \vartheta(x) &= \sum\limits_{p \leq x} \log p \\ &\leq \sum\limits_{p \leq x} \log x \\ &= \pi(x) \log x, \\ \frac{\vartheta(x)}{x} &\leq \frac{\pi(x)}{\frac{x}{\log x}} \end{aligned}\]
unmittelbar klar ist.

Aus \FR{4-23}{(23)} und \FR{4-24}{(24)} folgen also wirklich \FR{4-19}{(19)} und \FR{4-20}{(20)}, also in Verbindung mit den Resultaten der ersten Tschebyschefschen Abhandlung \FR{4-21}{(21)} und \FR{4-22}{(22)}.

Tschebyschefs zweite Arbeit war durch folgenden Umstand veranlaßt worden: Bertrand\footnote{Auf S. 129 des \emph{Mémoire sur le nombre de valeurs que peut prendre une fonction quand on y permute les lettres qu'elle renferme.} Journal de l'École Royale Polytechnique, Heft 30 (im Bd. 18), S. 123--140; 1845.} hatte bei Gelegenheit einer gruppentheoretischen Untersuchung von dem Satz Gebrauch gemacht, den er nicht beweisen konnte und nur innerhalb der Grenzen der Tabellen verifiziert hatte\footnote{So daß also sein betreffendes gruppentheoretisches Ergebnis von ihm nur als für alle Permutationsgruppen bis zu 6 Millionen Elementen für bewiesen erklärt\Sic{2} wurde.}: „Für jedes ganze $x \geq 7$ gibt es mindestens eine Primzahl $p$, welche dem Intervall
\[\frac{x}{2} < p \leq x - 2\]
angehört.“ Dies beweist man nun nach Tschebyschef folgendermaßen. Wegen \FR{4-23}{(23)} und \FR{4-24}{(24)} ist bei gegebenem $\delta > 0$ von einem gewissen $l = l(\delta)$ an, d. h. für alle $x \geq l$
\FA{4-28}\[a - \delta < \frac{\vartheta(x)}{x} < \frac{6}{5} a + \delta; \tag{28}\]
also ist speziell von einem $l$ an
\[0{,}9 < \frac{\vartheta(x)}{x} < 1{,}2.\]
Daher ist für $x \geq l$, wenn bei $\vartheta(2x)$ die Abschätzung nach unten, bei $\vartheta(x)$ die Abschätzung nach oben benutzt wird,
\[\begin{aligned} \vartheta(2x) - \vartheta(x) &> 0{,}9 \cdot 2x - 1{,}2 \cdot x \\ &= 0{,}6 \cdot x; \end{aligned}\]
\Pg{23}wegen
\[\begin{aligned} \pi(2x) - \pi(x) &= \sum\limits_{x < p \leq 2x} 1 \\ &\geq \sum\limits_{x < p \leq 2x} \frac{\log p}{\log (2x)} \\ &= \frac{1}{\log (2x)} \sum\limits_{x < p \leq 2x} \log p \\ &= \frac{\vartheta(2x) - \vartheta(x)}{\log (2x)} \end{aligned}\]
ist also für $x \geq l$
\[\pi(2x) - \pi(x) > 0{,}6 \frac{x}{\log (2x)} \cdot\]
Es ist daher
\[\lim\limits_{x = \infty} (\pi(2x) - \pi(x)) = \infty;\]
die Primzahlmenge zwischen $x$ (exkl.) und $2x$ (inkl.) wächst also ins Unendliche. \Example{155}Von einer gewissen Stelle an liegt folglich zwischen $\frac{x}{2}$ (exkl.) und $x - 2$ (inkl.) mindestens eine Primzahl, und bis zu jener Stelle brauchte es nur aus den Tabellen verifiziert zu werden. So hat Tschebyschef das Bertrandsche Postulat und zugleich mehr bewiesen.

Noch schärfer konnte Tschebyschef aus \FR{4-28}{(28)} schließen: Falls $\delta > 0$ ist, ist für $x \geq l = l(\delta)$, was auch $\varepsilon > 0$ bedeuten möge,
\FA{4-29}\[\begin{aligned} \vartheta((1 + \varepsilon)x) - \vartheta(x) &> (1 + \varepsilon)(a - \delta)x - (\tfrac{6}{5}a + \delta)x \\ &= \{(1 + \varepsilon - \tfrac{6}{5})a - (2 + \varepsilon)\delta\}x. \end{aligned} \tag{29}\]
Für jedes $\varepsilon > \frac{1}{5}$ ist $\delta > 0$ so klein wählbar, daß die geschweifte Klammer in \FR{4-29}{(29)} positiv ist; für alle $\varepsilon > \frac{1}{5}$ ist also
\[\liminf\limits_{x = \infty} \frac{\vartheta((1 + \varepsilon)x) - \vartheta(x)}{x} > 0,\]
also wegen
\[\begin{gathered} \pi((1 + \varepsilon)x) - \pi(x) \geq \frac{\vartheta((1 + \varepsilon)x) - \vartheta(x)}{\log ((1 + \varepsilon)x)} \\ \lim\limits_{x = \infty} \{\pi((1 + \varepsilon)x) - \pi(x)\} = \infty. \end{gathered}\]
In Worten: Zwischen $x$ (exkl.) und $(1 + \varepsilon)x$ (inkl.) liegen, falls $\varepsilon > \frac{1}{5}$ ist, von einer gewissen Stelle an mindestens eine Primzahl, von einer gewissen Stelle an mindestens zwei Primzahlen, $\cdots$, bei gegebenem $q$ von einer gewissen Stelle an mindestens $q$ Primzahlen.

Es ist damit auch folgendes bewiesen: Wenn $p_n$ die $n$te Primzahl bedeutet, so ist \Pg{24}
\[\limsup\limits_{n = \infty} \frac{p_{n+1}}{p_n} \leq \tfrac{6}{5};\]
denn sonst gäbe es ja ein $\varepsilon > \frac{1}{5}$, so daß unendlich oft
\[\frac{p_{n+1}}{p_n} > 1 + \varepsilon\]
ist, d. h. zwischen $p_n$ (exkl.) und $(1 + \varepsilon)p_n$ (inkl.) keine Primzahl liegt, was dem Obigen widerspricht.

Zum Schluß seiner zweiten Arbeit konstatiert Tschebyschef noch, daß das arithmetische Mittel zwischen $a\frac{x}{\log x}$ und $\frac{6}{5}a\frac{x}{\log x}$, nämlich $\frac{11}{10}a\frac{x}{\log x}$, die Primzahlfunktion $\pi(x)$ mit einem Fehler darstellt, dessen Quotient durch die Näherungsfunktion $\frac{11}{10}a\frac{x}{\log x}$ von einer gewissen Stelle an kleiner als $\frac{1}{10}$ ist. In der Tat ist bei gegebenem $\delta > 0$ nach den Relationen \FR{4-19}{(19)} und \FR{4-20}{(20)} von einer gewissen Stelle an
\FA{4-30}\[\begin{gathered} a - \delta < \frac{\pi(x) \log x}{x} < \tfrac{6}{5}a + \delta, \\ -\tfrac{1}{10}a - \delta < \frac{\pi(x) \log x}{x} - \tfrac{11}{10}a < \tfrac{1}{10}a + \delta, \\ \left| \frac{\pi(x) \log x}{x} - \tfrac{11}{10}a \right| < \tfrac{1}{10}a + \delta, \\ \left| \frac{\pi(x) - \frac{11}{10} \frac{ax}{\log x}}{\frac{11}{10} \frac{ax}{\log x}} \right| < \tfrac{1}{11} + \frac{10}{11a}\delta, \end{gathered} \tag{30}\]
was, wenn nur $\delta$ klein genug gewählt ist, kleiner als $\frac{1}{10}$ ist.

Noch prägnanter ist es, aus \FR{4-30}{(30)} für $0 < \delta < a$ so weiter zu schließen:
\[\begin{gathered} \begin{aligned} \left| \frac{\pi(x) - \frac{11}{10} \frac{ax}{\log x}}{\pi(x)} \right| &< (\tfrac{1}{10}a + \delta) \frac{\frac{x}{\log x}}{\pi(x)} \\ &< (\tfrac{1}{10}a + \delta) \frac{1}{a - \delta}, \end{aligned} \\ \limsup\limits_{x = \infty} \frac{\left| \pi(x) - \frac{11}{10} \frac{ax}{\log x} \right|}{\pi(x)} \leq \tfrac{1}{10}, \end{gathered}\]
d. h.: Der absolut genommene Fehler ist, wenn $\delta > 0$ gegeben ist, im Verhältnis zum wahren Wert von einer gewissen Stelle an $< \frac{1}{10} + \delta$, also z. B. von einer gewissen Stelle an $< \frac{1}{9}$.

\Pg{25}Tschebyschef zog im Verlaufe seiner zweiten Arbeit aus seinen Sätzen \FR{4-23}{(23)} und \FR{4-24}{(24)}, die man ja auch mit Konstanten $A$, $B$
\[Ax < \vartheta(x) < Bx \qquad (x \geq 2)\]
schreiben kann, folgende interessante Folgerung:

Wenn $F(n)$ für alle ganzzahligen $n \geq 2$ definiert und positiv ist, ferner so beschaffen ist, daß
\[\frac{F(n)}{\log n}\]
bei wachsendem $n$ niemals zunimmt, so sind die Reihen
\FA{4-31}\[\sum\limits_{p} F(p) = F(2) + F(3) + F(5) + \cdots \tag{31}\]
und
\FA{4-32}\[\sum\limits_{n=2}^{\infty} \frac{F(n)}{\log n} = \frac{F(2)}{\log 2} + \frac{F(3)}{\log 3} + \frac{F(4)}{\log 4} + \cdots \tag{32}\]
entweder beide konvergent oder beide divergent.

In der Tat ist für ganze $x \geq 2$
\[\begin{aligned} \sum\limits_{p \leq x} F(p) &= \sum\limits_{n=2}^{x} \frac{(\vartheta(n) - \vartheta(n - 1)) F(n)}{\log n} \\ &= \sum\limits_{n=2}^{x} \vartheta(n) \left( \frac{F(n)}{\log n} - \frac{F(n + 1)}{\log (n + 1)} \right) + \frac{\vartheta(x) F(x + 1)}{\log (x + 1)}, \end{aligned}\]
also einerseits, da nach Voraussetzung stets
\[\frac{F(n)}{\log n} - \frac{F(n + 1)}{\log (n + 1)} \geq 0\]
ist,
\FA{4-33}\[\begin{aligned} \sum\limits_{p \leq x} F(p) &< \sum\limits_{n=2}^{x} Bn \left( \frac{F(n)}{\log n} - \frac{F(n + 1)}{\log (n + 1)} \right) + \frac{BxF(x + 1)}{\log (x + 1)} \\ &= B \sum\limits_{n=2}^{x} \frac{F(n)}{\log n} (n - (n - 1)) + \frac{BF(2)}{\log 2} \\ &= B \sum\limits_{n=2}^{x} \frac{F(n)}{\log n} + \frac{BF(2)}{\log 2}, \end{aligned} \tag{33}\]
andererseits
\FA{4-34}\[\begin{aligned} \sum\limits_{p \leq x} F(p) &> \sum\limits_{n=2}^{x} An \left( \frac{F(n)}{\log n} - \frac{F(n + 1)}{\log (n + 1)} \right) + \frac{AxF(x + 1)}{\log (x + 1)} \\ &= A \sum\limits_{n=2}^{x} \frac{F(n)}{\log n} + \frac{AF(2)}{\log 2} \cdot \end{aligned} \tag{34}\]
\Pg{26}Aus \FR{4-33}{(33)} folgt, daß mit \FR{4-32}{(32)} die Reihe \FR{4-31}{(31)} konvergiert, aus \FR{4-34}{(34)} das Umgekehrte.

Natürlich folgt aus dem Bewiesenen die Richtigkeit der Behauptung auch dann, wenn $F(n)$ seine Voraussetzungen
\[\frac{F(n)}{\log n} \geq \frac{F(n + 1)}{\log (n + 1)} > 0\]
nur von einer gewissen Stelle an erfüllt; denn auf die Konvergenz oder Divergenz einer Reihe ist die Abänderung endlich vieler Glieder ohne Einfluß.

Ich habe so lange bei Tschebyschef verweilt, weil er der erste war, dessen Publikationen die allgemeine Primzahltheorie gesicherte Ergebnisse verdankt; wie Tschebyschef die Ungleichungen \FR{4-23}{(23)} und \FR{4-24}{(24)} bewiesen hat, aus denen ich die weiteren Ergebnisse seiner zweiten Abhandlung mit wenigen Strichen entwickeln konnte, wird der Leser später bei der systematischen Darstellung der Primzahltheorie erfahren.

Tschebyschef konnte, wie aus dem Vorangehenden ersichtlich ist, vor allem folgende Fragen nicht lösen, welche in innigem Zusammenhang miteinander stehen.

1. Ist es wahr, daß
\[\lim\limits_{x = \infty} \frac{\pi(x) \log x}{x}\]
und
\[\lim\limits_{x = \infty} \frac{\vartheta(x)}{x}\]
existieren? (Alsdann müssen die beiden Grenzwerte nach den Ergebnissen Tschebyschefs $= 1$ sein und \FR{4-3}{(3)}, \FR{4-4}{(4)} wären bewiesen.)

2. Ist es wahr, daß für alle $\varepsilon > 0$
\[\lim\limits_{x = \infty} \{\pi((1 + \varepsilon)x) - \pi(x)\} = \infty\]
ist, d. h., was offenbar ganz dasselbe bedeutet, daß
\[\lim\limits_{n = \infty} \frac{p_{n+1}}{p_n} = 1\]
ist?

Offenbar liegt die Vermutung 1. noch tiefer als die Vermutung 2., welche durch sie mitbestätigt würde.

Die Vermutung 1. ist nach dem Obigen mit
\[\lim\limits_{x = \infty} \frac{\pi(x)}{\int\limits_{2}^{x} \frac{du}{\log u}} = 1\]
\Pg{27}identisch. Für spätere Zwecke will ich sie noch gleich in folgende Form kleiden:
\[\lim_{x=\infty} \frac{\pi(x)}{\operatorname{Li}(x)} = 1,\]
wo $\operatorname{Li}(x)$ (sprich: \Example{67}Integrallogarithmus von $x$), abgesehen von einer konstanten Differenz mit
\[\int\limits_2^x \frac{du}{\log u}\]
identisch ist. Es gilt nämlich für $x > 1$ bei zu Null abnehmendem positiven $\delta$ die Definition
\FA{4-35}\[\operatorname{Li}(x) = \lim_{\delta=0} \left( \int\limits_0^{1-\delta} \frac{du}{\log u} + \int\limits_{1+\delta}^x \frac{du}{\log u} \right), \tag{35}\]
so daß jene Konstante $= \operatorname{Li}(2)$ ist:
\[\operatorname{Li}(x) = \operatorname{Li}(2) + \int\limits_2^x \frac{du}{\log u}.\]
Daß der Grenzwert \FR{4-35}{(35)} existiert (während
\[\int\limits_0^x \frac{du}{\log u}\]
sinnlos ist), ergibt sich folgendermaßen. Zunächst darf in $u = 0$ hinein integriert werden, da für zu 0 abnehmendes $u$
\[\lim_{u=0} \frac{1}{\log u} = 0\]
ist; ferner ist, wenn
\[u = e^v\]
gesetzt wird, für $0 < \delta < 1$
\[\begin{aligned} \int\limits_0^{1-\delta} \frac{du}{\log u} &= \int\limits_{-\infty}^{\log(1-\delta)} \frac{e^v}{v}\, dv \\ &= \int\limits_{-\infty}^{-1} \frac{e^v}{v}\, dv + \int\limits_{-1}^{\log(1-\delta)} \frac{e^v}{v}\, dv, \end{aligned}\]
sowie
\[\int\limits_{1+\delta}^x \frac{du}{\log u} = \int\limits_{\log(1+\delta)}^{\log x} \frac{e^v}{v}\, dv.\]
\Pg{28}Nun ist
\[\frac{e^v}{v} = \frac{1}{v} + 1 + \frac{v}{2!} + \cdots;\]
die Summe vom zweiten Glied an
\[\frac{e^v - 1}{v} = 1 + \frac{v}{2!} + \cdots\]
darf gewiß in $v = 0$ hinein integriert werden, so daß einfach
\[\lim_{\delta=0} \left( \int\limits_{-1}^{\log(1-\delta)} \frac{e^v - 1}{v}\, dv + \int\limits_{\log(1+\delta)}^{\log x} \frac{e^v - 1}{v}\, dv \right) = \int\limits_{-1}^{\log x} \frac{e^v - 1}{v}\, dv\]
ist, und der Ausdruck
\[\begin{aligned} \int\limits_{-1}^{\log(1-\delta)} \frac{1}{v}\, dv + \int\limits_{\log(1+\delta)}^{\log x} \frac{1}{v}\, dv &= \log(-\log(1-\delta)) + \log \frac{\log x}{\log(1+\delta)} \\ &= \log\log x + \log \frac{-\log(1-\delta)}{\log(1+\delta)} \end{aligned}\]
hat gewiß wegen
\[\begin{aligned} \lim_{\delta=0} \frac{-\log(1-\delta)}{\log(1+\delta)} &= \lim_{\delta=0} \frac{\delta + \frac{\delta^2}{2} + \cdots}{\delta - \frac{\delta^2}{2} + \cdots} \\ &= 1 \end{aligned}\]
einen Limes (nämlich $\log\log x$).

Die Vermutung 1. ist, wie ich mit Rücksicht auf eine oben erwähnte Stelle bei Dirichlet hervorhebe, auch mit
\[\lim_{x=\infty} \frac{\pi(x)}{\sum\limits_{n=2}^{[x]} \frac{1}{\log n}} = 1\]
identisch; denn es ist ja für $x \geq 2$
\[\begin{aligned} \sum\limits_{n=2}^{[x]} \frac{1}{\log n} &> \int\limits_2^{[x]+1} \frac{du}{\log u} \\ &> \int\limits_2^x \frac{du}{\log u} \end{aligned}\]
\Pg{29}und
\[\begin{aligned} \sum\limits_{n=2}^{[x]} \frac{1}{\log n} &< \frac{1}{\log 2} + \int\limits_2^{[x]} \frac{du}{\log u} \\ &\leq \frac{1}{\log 2} + \int\limits_2^x \frac{du}{\log u}, \end{aligned}\]
also
\[\begin{gathered} \left| \sum\limits_{n=2}^{[x]} \frac{1}{\log n} - \int\limits_2^x \frac{du}{\log u} \right| < \frac{1}{\log 2}, \\ \lim_{x=\infty} \frac{\sum\limits_{n=2}^{[x]} \frac{1}{\log n}}{\int\limits_2^x \frac{du}{\log u}} = 1. \end{gathered}\]

\Sect{5}{§~5.\SourceMark{5}}{Riemann.}{§ 5. Riemann.}

Riemann, dem die Primzahltheorie die genialste und fruchtbarste Abhandlung\footnote{\Go{\Here-b-Riemann-1}{\textbf{1}}; \Go{\Here-b-Riemann-2}{\textbf{2.}}} (aus dem Jahre\footnote{Dieselbe ist im Bericht über die Sitzung der Berliner Akademie vom 3. November 1859 abgedruckt.} 1860) verdankt, stellte sich ein verwandtes, aber doch anderes Ziel als Tschebyschef und griff es mit viel kräftigeren Hilfsmitteln an. Sein Ziel war, für eine eng mit $\pi(x)$ zusammenhängende, von der Primzahlverteilung abhängige Funktion einen bestimmten genauen Ausdruck aufzustellen, der ein Glied $\operatorname{Li}(x)$ und unendlich viele andere Glieder enthält. Jener genaue, aber recht komplizierte\footnote{Ich bitte den Leser, sich durch die auf diese Formel bezüglichen komplizierten Darlegungen nicht abschrecken zu lassen. Die Riemannsche Formel ist bei weitem nicht das Wichtigste an der Primzahltheorie und wird erst im Kapitel 19 des Werkes, um dort bewiesen zu werden, wieder erscheinen. Die übrigen im vorliegenden Paragraphen genannten Eigenschaften der Zetafunktion werden auch nicht vor Kapitel 15 wiederkehren.} Ausdruck setzt übrigens gar nicht etwa in Evidenz, daß
\[\lim_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} = 1\]
\Pg{30}ist; man darf also nicht glauben, daß Riemanns Formel, selbst wenn er sie bewiesen hätte, die Tschebyschefschen Probleme gelöst hätte. Nun ist es aber Riemann keineswegs gelungen, die von ihm vermutete „Riemannsche \Example{110}Primzahlformel“ zu beweisen; er hat nur das Werkzeug geschaffen, durch dessen Verfeinerung man später diese Vermutung und vieles andere hat beweisen können. Jenes Werkzeug ist die Anwendung der Theorie der Funktionen eines komplexen Argumentes $s$ auf eine ganz bestimmte Funktion $\zeta(s)$, die „Riemannsche Zetafunktion“, welche in der \Example{57}Halbebene\footnote{Ich verstehe unter $\sigma = \mathfrak{R}(s)$ den reellen Teil der komplexen Zahl $s = \sigma + ti$, unter $t = \mathfrak{J}(s)$ den Koeffizienten von $i$ im rein imaginären Teil.} $\mathfrak{R}(s) > 1$ durch die Reihe
\[\zeta(s) = \sum\limits_{n=1}^{\infty} \frac{1}{n^s}\]
definiert ist, wo $n^s$ die Bedeutung $e^{s \log n}$ bei reellem $\log n$ hat.

Riemann bewies:

{\itshape 1. Die Funktion $\zeta(s)$ ist in der ganzen Ebene \Example{122}regulär bis auf den Punkt $s = 1$, der ein \Example{101}Pol erster \Example{97}Ordnung mit dem \Example{123}Residuum 1 ist; mit anderen Worten:
\[(s - 1)\zeta(s)\]
und
\[\zeta(s) - \frac{1}{s-1}\]
sind ganze transzendente Funktionen.\par}

{\itshape 2. Die Funktion\footnote{Die Eigenschaften der Eulerschen Gammafunktion setze ich als bekannt voraus.}
\[\Gamma\left(\frac{s}{2}\right) \pi^{-\frac{s}{2}} \zeta(s)\]
(welche übrigens in $s = 0$ und $s = 1$ Pole erster Ordnung hat, sonst regulär ist) bleibt ungeändert, wenn $s$ durch $1 - s$ ersetzt wird.\par}

Dies ließ sich durch Benutzung der bekannten \Example{44}Funktionalgleichungen der \Example{47}Gammafunktion in die Gestalt bringen:
\[\zeta(1 - s) = \frac{2}{(2\pi)^s} \cos \frac{s\pi}{2}\, \Gamma(s)\zeta(s)\]
und besagt in dieser oder der ursprünglichen Gestalt, daß der Quotient
\[\frac{\zeta(1-s)}{\zeta(s)}\]
sich durch bekannte Funktionen darstellen läßt, d. h., daß man den \Pg{31}Verlauf der Funktion $\zeta(s)$ in der ganzen Ebene beherrscht, falls man ihn in der Halbebene
\[\sigma \geq \frac{1}{2}\]
verfolgen kann.

Aus diesen Ergebnissen konnte Riemann leicht schließen, daß $\zeta(s)$ für $s = -2$, $s = -4$, $s = -6, \cdots$, allgemein $s = -2q$ (wo $q$ eine positive ganze Zahl ist) von der ersten Ordnung verschwindet, sonst aber für alle reellen $s$, sowie für $\sigma < 0$ und $\sigma > 1$ von Null verschieden ist, so daß alle von $-2q$ verschiedenen etwa vorhandenen Nullstellen dem \Example{134}Streifen $0 \leq \sigma \leq 1$ angehören und nicht reell sind.

Riemann vermutete ferner, ohne mehr als heuristische Gründe für die Richtigkeit anführen zu können, daß die Zetafunktion folgende sechs Eigenschaften besitzt:

{\itshape I. Es gibt unendlich viele Nullstellen von $\zeta(s)$ im Streifen $0 \leq \sigma \leq 1$, die natürlich symmetrisch zur reellen Achse und auch nach der Funktionalgleichung symmetrisch zur Geraden $\sigma = \frac{1}{2}$ verteilt liegen.\par}

II. \emph{Wenn für $T > 0$ unter $N(T)$ die Anzahl\footnote{Dieselbe ist für jedes $T$ endlich, da es sich wegen der Beschränkung $0 \leq \sigma \leq 1$ nur um ein endliches Gebiet der komplexen Ebene handelt.} der Nullstellen (mehrfache mehrfach gezählt) verstanden wird, deren Ordinate zwischen $0$ (exkl.) und $T$ (inkl.) liegt, so ist}
\FA{5-1}\[N(T) = \frac{1}{2\pi} T \log T - \frac{1 + \log(2\pi)}{2\pi} T + O(\log T). \tag{1}\]

Hierbei verstehe ich unter der Bezeichnung $O(\log T)$ eine Funktion von $T$, deren Quotient durch $\log T$ absolut genommen für alle $T$ von einer gewissen Stelle an unterhalb einer festen Schranke liegt. Ich verstehe allgemein, wenn $g(x)$ eine für alle reellen $x$ von einem gewissen Werte an definierte und positive Funktion von $x$ ist und $f(x)$ eine von einem gewissen reellen $x$ an definierte reelle oder komplexe Funktion von $x$, unter der Schreibweise
\[f(x) = O(g(x))\]
(sprich: $O$ von $g(x)$), daß
\[\limsup_{x = \infty} \frac{|f(x)|}{g(x)}\]
endlich ist, d. h., daß es zwei Zahlen $\xi$ und $A$ gibt, für welche bei allen $x \geq \xi$
\[|f(x)| < A g(x)\]
ist.

\Pg{32}Im obigen Falle gibt es natürlich, wenn \FR{5-1}{(1)} überhaupt wahr ist, ein $A$, welches allen $T \geq 2$ entspricht, da ja auf der endlichen Strecke $2 \leq T \leq \xi$ gewiß
\[\frac{\left| N(T) - \frac{1}{2\pi} T \log T - \frac{1 + \log(2\pi)}{2\pi} T\Sic{3} \right|}{\log T}\]
unterhalb einer festen Schranke liegt. Mit anderen Worten, \FR{5-1}{(1)} besagt: Es gibt eine absolute Konstante $A$, so daß für alle $T \geq 2$
\[\left| N(T) - \left( \frac{1}{2\pi} T \log T - \frac{1 + \log(2\pi)}{2\pi} T \right) \right| < A \log T\]
ist.

II. enthält I.; aus II. folgt insbesondere leicht: Wenn $\beta_n + \gamma_n i$ $(n = 1, 2, \cdots)$, nach wachsenden Ordinaten $\gamma_n$ geordnet, die Nullstellen in der oberen Halbebene sind, so ist
\[\sum\limits_{n=1}^{\infty} \frac{1}{\gamma_n^2}\]
konvergent, dagegen
\[\sum\limits_{n=1}^{\infty} \frac{1}{\gamma_n}\]
divergent, d. h.:

{\itshape III. Wenn $\varrho = \beta + \gamma i$ alle nicht reellen \Example{157}Wurzeln von $\zeta(s)$ durchläuft, ist
\[\sum\limits_{\varrho} \frac{1}{|\varrho|^2}\]
konvergent, dagegen
\[\sum\limits_{\varrho} \frac{1}{|\varrho|}\]
divergent.\par}

Aus III. folgt: Das, was wir heute als Weierstraßsche Produktdarstellung der ganzen transzendenten Funktion
\[(s - 1) \frac{s}{2} \Gamma\left(\frac{s}{2}\right) \zeta(s) = (s - 1) \Gamma\left(\frac{s}{2} + 1\right) \zeta(s)\]
bezeichnen, hat die Gestalt:
\FA{5-2}\[(s - 1) \Gamma\left(\frac{s}{2} + 1\right) \zeta(s) = e^{k(s)} \prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}}, \tag{2}\]
wo $k(s)$ eine ganze transzendente Funktion ist. Danach ist, wenn $C$ die \Example{38}Eulersche Konstante bezeichnet, \Pg{33}
\[\begin{aligned} (s - 1) \zeta(s) &= \frac{1}{\Gamma\left(\frac{s}{2} + 1\right)} e^{k(s)} \prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}} \\ &= e^{C \frac{s}{2}} \prod\limits_{q=1}^{\infty} \left(1 + \frac{s}{2q}\right) e^{-\frac{s}{2q}} \cdot e^{k(s)} \prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}}, \end{aligned}\]
also kurz
\FA{5-3}\[(s - 1) \zeta(s) = e^{K(s)} \prod\limits_{\mathfrak{r}} \left(1 - \frac{s}{\mathfrak{r}}\right) e^{\frac{s}{\mathfrak{r}}}, \tag{3}\]
wo $\mathfrak{r}$ alle Wurzeln von $\zeta(s)$ durchläuft und $K(s)$ eine ganze Funktion\footnote{Bei der Ausdrucksweise „ganze Funktion“ oder „ganze transzendente Funktion“ soll der Spezialfall der ganzen rationalen Funktion einschließlich des noch spezielleren Falls der Konstante nicht ausgeschlossen sein.} ist.

Riemann vermutete nun weiter auf Grund heuristischer Erwägungen:

{\itshape IV. Die in \FR{5-2}{(2)} und \FR{5-3}{(3)} auftretenden ganzen transzendenten Funktionen $k(s)$ und $K(s) = k(s) + \frac{C}{2} s$ sind ganze rationale Funktionen ersten Grades, so daß bei beliebiger Anordnung der Wurzeln $\varrho$ bzw. $\mathfrak{r}$
\[(s - 1) \zeta(s) = a e^{bs} \frac{1}{\Gamma\left(\frac{s}{2} + 1\right)} \prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}}\]
und
\[(s - 1) \zeta(s) = A e^{Bs} \prod\limits_{\mathfrak{r}} \left(1 - \frac{s}{\mathfrak{r}}\right) e^{\frac{s}{\mathfrak{r}}}\]
ist, wo $a, b, A, B$ Konstanten sind.\par}

{\itshape V. Die Wurzeln $\varrho$ von $\zeta(s)$, welche dem Streifen $0 \leq \sigma \leq 1$ angehören, haben alle den \Example{121}reellen Teil $\frac{1}{2}$.\par}

{\itshape VI. Es besteht die unten mit \FR{5-5}{(5)} bezeichnete Identität für eine mit $\pi(x)$ eng verwandte Funktion.\par}

Zur Erläuterung von VI. muß hier die Erklärung verschiedener Zeichen vorausgeschickt werden.

Es sei
\[\operatorname{Li}(e^w)\]
(sprich: Integrallogarithmus von $e^w$) für alle nicht reellen $w = u + vi$ \Pg{34}$(v \gtrless 0)$ durch die längs horizontaler Geraden erstreckten Integrale definiert:
\[\begin{aligned} \operatorname{Li}(e^w) &= \int\limits_{-\infty + vi}^{w} \frac{e^s}{s} ds + \pi i \qquad \text{für } v > 0, \\ \operatorname{Li}(e^w) &= \int\limits_{-\infty + vi}^{w} \frac{e^s}{s} ds - \pi i \qquad \text{für } v < 0; \end{aligned}\]
diese Integrale sind jedenfalls wegen
\[\left| \frac{e^s}{s} \right| \leq \frac{e^{\sigma}}{|v|}\]
konvergent. Für positiv-reelle $w$ ist wegen
\[e^w > 1\]
das Zeichen
\[\operatorname{Li}(e^w)\]
schon am Ende von \Go{\Here-s-4}{§~4} definiert. Für reelle $w \leq 0$ werde für den vorliegenden Zweck dem Zeichen kein Sinn beigelegt.

Es bedeute $x^s$ für $x > 1$ und komplexes $s$ den Wert $e^{s \log x}$, wo $\log x$ reell ist. Für die Wurzeln $\varrho$ ist $\varrho \log x$ nicht reell, also
\[\operatorname{Li}(x^{\varrho}) = \operatorname{Li}(e^{\varrho \log x})\]
definiert.

Es bedeute $f(x)$ für nicht ganze $x > 1$ die Funktion
\FA{5-4}\[f(x) = \pi(x) + \frac{1}{2} \pi\left(x^{\frac{1}{2}}\right) + \frac{1}{3} \pi\left(x^{\frac{1}{3}}\right) + \cdots, \tag{4}\]
wo die Reihe rechts von selbst abbricht, da für $y < 2$
\[\pi(y) = 0\]
ist. $f(x)$ ist also für nicht ganze $x > 1$ die Anzahl der Primzahlen bis $x$ plus der halben Anzahl der Primzahlquadrate bis $x$ (d. h. der Primzahlen bis $\sqrt{x}$) plus dem dritten Teil der Anzahl der Primzahlkuben bis $x$ (d. h. der Primzahlen bis $\sqrt[3]{x}$) plus usw. Man kann hierfür auch schreiben
\[f(x) = \sum\limits_{p^m \leq x} \frac{1}{m},\]
eine in der Folge oft benutzte Schreibweise bei Summen, in denen unabhängig $p$ alle Primzahlen, $m$ alle positiven ganzen Zahlen durchläuft, so weit $p^m \leq x$ ist. Für ganze $x$, die weder Primzahl noch Primzahlquadrat noch Primzahlkubus usw. sind, sei $f(x)$ ebenso definiert; wenn \Pg{35}aber $x = p_0^{m_0}$ ist, so sei $f(x)$ gleich obigem Ausdruck \FR{5-4}{(4)} vermindert um $\frac{1}{2}\frac{1}{m_0}$, d. h.
\[\begin{aligned} f(x) &= \sum\limits_{p^m \leq x} \frac{1}{m} - \frac{1}{2}\frac{1}{m_0} \\ &= \sum\limits_{p^m < x} \frac{1}{m} + \frac{1}{2}\frac{1}{m_0}. \end{aligned}\]
Das betreffende $x$ ist also gewissermaßen nur ein halbes Mal berücksichtigt. Man kann auch so definieren: Für diese $x$ ist bei positivem, zu 0 abnehmendem $\delta$
\[f(x) = \lim_{\delta = 0} \frac{f(x + \delta) + f(x - \delta)}{2}\]
(Mittelwert an der Sprungstelle); in der Tat ist bei ganzem $x = p_0^{m_0}$ für $0 < \delta < 1$
\[\begin{aligned} f(x + \delta) &= \sum\limits_{p^m \leq x} \frac{1}{m} \\ &= \sum\limits_{p^m < x} \frac{1}{m} + \frac{1}{m_0}, \\ f(x - \delta) &= \sum\limits_{p^m < x} \frac{1}{m}, \\ \frac{f(x + \delta) + f(x - \delta)}{2} &= \sum\limits_{p^m < x} \frac{1}{m} + \frac{1}{2}\frac{1}{m_0}. \end{aligned}\]
Offenbar ist die Anzahl der nicht verschwindenden Glieder rechts in \FR{5-4}{(4)}
\[O(\log x),\]
da
\[\pi\left(x^{\frac{1}{m}}\right) > 0\]
erfordert:
\[\begin{aligned} x^{\frac{1}{m}} &\geq 2, \\ \frac{1}{m} \log x &\geq 2\Sic{4}, \\ m &\leq \frac{\log x}{\log 2}. \end{aligned}\]
Jedes Glied rechts in \FR{5-4}{(4)} ist höchstens gleich dem vorangehenden. \Pg{36}Also ist, wenn Tschebyschefs Satz\footnote{Vgl. \Go{\Here-s-4}{§~4}, Relation \FR{4-20}{(20)}.}
\[\pi(x) = O\left(\frac{x}{\log x}\right)\]
benutzt wird,
\[\begin{aligned} f(x) - \pi(x) &= \frac{1}{2} \pi\left(x^{\frac{1}{2}}\right) + O\left(\log x \, \pi\left(x^{\frac{1}{3}}\right)\right) \\ &= O\left(\frac{\sqrt{x}}{\log x}\right) + O\left(\log x \frac{\sqrt[3]{x}}{\log x}\right) \\ &= O\left(\frac{\sqrt{x}}{\log x}\right) + O(\sqrt[3]{x}) \\ &= O\left(\frac{\sqrt{x}}{\log x}\right), \end{aligned}\]
also $f(x)$ gleich $\pi(x)$ bis auf einen Fehler von weit geringerer Ordnung als $\pi(x)$.

Riemann stellte nun ohne strengen Beweis für $f(x)$ folgende identische Gleichung\footnote{Ein Rechenfehler im letzten --- konstanten --- Gliede ist berichtigt.} auf:
\FA{5-5}\[f(x) = \operatorname{Li}(x) - \sum\limits_{\varrho', \varrho''} (\operatorname{Li}(x^{\varrho'}) + \operatorname{Li}(x^{\varrho''})) + \int\limits_x^\infty \frac{1}{(y^2 - 1) y \log y} dy - \log 2, \tag{5}\]
wo $\varrho', \varrho''$ alle nicht reellen Wurzelpaare
\[\varrho' = \beta + \gamma i, \quad \varrho'' = 1 - \varrho' = 1 - \beta - \gamma i\]
von $\zeta(s)$, nach wachsendem positivem $\gamma$ geordnet, durchlaufen. Das ist die oben als Vermutung VI. bezeichnete „Riemannsche Primzahlformel.“

Ich betone nochmals, daß, selbst die Richtigkeit dieser Formel vorausgesetzt, daraus noch keineswegs
\FA{5-6}\[\lim_{x = \infty} \frac{\pi(x)}{\operatorname{Li}(x)} = 1, \tag{6}\]
d. h.
\[\lim_{x = \infty} \frac{f(x)}{\operatorname{Li}(x)} = 1\]
folgt. Die Wege zum „Primzahlsatz“ \FR{5-6}{(6)}, den ich als das wichtigste Gesetz über die Verteilung der Primzahlen ansehe, sind aber, wie der weitere geschichtliche Verlauf zeigt, viel einfachere gewesen als die zur Riemannschen Formel \FR{5-5}{(5)}. Wer den Beweis von \FR{5-6}{(6)} kennen lernen will, hat nicht nötig, sich mit dem Beweis oder auch nur dem Sinn der Formel \FR{5-5}{(5)} vertraut zu machen.

\Sect{6}{\Pg{37}§~6.\SourceMark{6}}{Gauß.}{§ 6. Gauß.}

Ich nenne Gauß erst jetzt, weil er selbst nichts über die Primzahltheorie publiziert hat; die näheren Einzelheiten seiner Beschäftigung mit dem Gegenstande wurden erst im Jahre 1863 --- nach dem Erscheinen von Riemanns Abhandlung --- dadurch bekannt, daß im Bd. 2 seiner gesammelten Werke ein hochinteressanter Brief\footnote{\Go{\Here-b-Gauss-1}{\textbf{1.}}} an Encke vom 24. Dezember 1849 abgedruckt ist.\footnote{Vor 1863 hatte man nur ohne nähere Erläuterung in dem 1852 erschienenen Briefwechsel von Olbers und Bessel (\Go{\Here-b-Olbers-1}{\textbf{1,}} S. 234--235) die vage Andeutung gelesen (in einem Briefe von Bessel an Olbers vom 1. September 1810): „Von einer Untersuchung über das berüchtigte Integral $\int \frac{dx}{lx}$ theile ich Ihnen etwas mit, da ich glaube, dass es Sie interessiren wird. Soldner hat vor einiger Zeit eine kleine Schrift über diesen Gegenstand herausgegeben, „Théorie et tables d'une nouvelle Transcendante“; von welcher Gauss und Schumacher uns einmal unterhielten, und welche Gauss veranlasste uns die Bemerkung mitzutheilen, dass das Integral, so weit er es kenne, mit der Anzahl der Primzahlen in Verbindung zu stehen scheine.“} In diesem erzählt Gauß, daß er schon als Knabe\footnote{Gauß ist im Jahre 1777 geboren und spricht im Briefe von den Jahren 1792--1793.} über das Problem nachgedacht hatte und vor Legendre zur Vermutung gelangt war, $\pi(x)$ in bestimmte Beziehung zu elementaren Funktionen von $x$ zu bringen.

Der Brieftext beginnt:

„Die gütige Mittheilung Ihrer Bemerkungen über die Frequenz der Primzahlen ist mir in mehr als einer Beziehung interessant gewesen. Sie haben mir meine eigenen Beschäftigungen mit demselben Gegenstande in Erinnerung gebracht, deren erste Anfänge in eine sehr entfernte Zeit fallen, ins Jahr 1792 oder 1793, wo ich mir die Lambertschen Supplemente zu den Logarithmentafeln angeschafft hatte. Es war noch ehe ich mit feineren Untersuchungen aus der höhern Arithmetik mich befasst hatte eines meiner ersten Geschäfte, meine Aufmerksamkeit auf die abnehmende Frequenz der Primzahlen zu richten, zu welchem Zweck ich dieselben in den einzelnen Chiliaden abzählte, und die Resultate auf einem der angehefteten weissen Blätter verzeichnete. Ich erkannte bald, dass unter allen Schwankungen diese Frequenz durchschnittlich nahe dem Logarithmen verkehrt proportional sei, so dass die Anzahl aller Primzahlen unter einer gegebenen \Pg{38}Grenze $n$ nahe durch das Integral
\[\int \frac{dn}{\log n}\]
ausgedrückt werde, wenn der hyperbolische Logarithm. verstanden werde.“

Damit meint Gauß, daß $\pi(x)$ näherungsweise gleich
\[\int\limits_{2}^{x} \frac{du}{\log u}\]
ist. Daß Gauß diese annähernde Gleichheit in dem ganz präzisen Sinn der Gleichung
\FA{6-1}\[\lim_{x=\infty} \frac{\pi(x)}{\int\limits_{2}^{x} \frac{du}{\log u}} = 1 \tag{1}\]
meint, geht aus einer späteren Stelle seines Briefes hervor.

Gauß knüpft nämlich an Legendres Vermutung an, es sei $\pi(x)$ näherungsweise
\[\frac{x}{\log x - 1{,}08366},\]
d. h. das $A(x)$ des \Go{\Here-s-2}{§~2} habe für $x = \infty$ den Limes $1{,}08\cdots$. Gauß berechnet nun auf Grund der Primzahltabellen den Wert von $A(x)$ für einige große Werte von $x$, findet jedesmal positive Werte für $A$ und fügt hinzu\footnote{Sein $n$ ist unser $x$.}:

„Es scheint, dass bei wachsendem $n$ der (Durchschnitts-) Werth von $A$ abnimmt, ob aber die Grenze beim Wachsen des $n$ ins Unendliche 1 oder eine von 1 verschiedene Grösse sein wird, darüber wage ich keine Vermuthung.“

Gauß glaubt also zunächst, daß
\[\lim_{x=\infty} \frac{A(x)}{\log x} = 0\]
ist und hält damit die Gleichungen \FR{6-1}{(1)} und
\[\lim_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} = 1\]
\Pg{39}für richtig; ferner vermutet er, daß
\[\lim_{x=\infty} A(x)\]
existiert; nur will er keine Vermutung darüber wagen, ob dieser Grenzwert gleich $1$ oder gleich einer anderen Größe ist. In der zweiten Hälfte des nächsten Satzes führt er dennoch die Möglichkeit des ersteren Falles näher aus:

„Ich kann nicht sagen dass eine Befugniss da ist, einen ganz einfachen Grenzwerth zu erwarten; von der andern Seite könnte der Ueberschuss des $A$ über $1$ ganz füglich eine Grösse von der Ordnung $\frac{1}{\log n}$ sein.“

Mit anderen Worten: Es sei nicht unwahrscheinlich, daß $A(x)$ neben der Eigenschaft
\[\lim_{x=\infty} A(x) = 1\]
noch die schärfere hat, daß
\[\frac{A(x) - 1}{\frac{1}{\log x}} = \log x(A(x) - 1)\]
für $x = \infty$ einen Limes besitzt und daß dieser von Null verschieden ist.

Auf diese Vermutungen ist Gauß wohl etwa durch folgende Erwägungen gekommen.

Es werde als wahr angenommen: Die Primzahlmenge $\pi(x)$ wird durch die Funktion
\[\int\limits_{2}^{x} \frac{du}{\log u}\]
so genau dargestellt, daß nicht nur
\[\lim_{x=\infty} \frac{\pi(x) - \int\limits_{2}^{x} \frac{du}{\log u}}{\frac{x}{\log x}} = 0\]
ist, sondern sogar
\[\lim_{x=\infty} \frac{\pi(x) - \int\limits_{2}^{x} \frac{du}{\log u}}{\frac{x}{\log^3 x}} = 0,\]
\Pg{40}d. h.
\FA{6-2}\[\lim_{x=\infty} \frac{\log^3 x}{x} \left( \pi(x) - \int\limits_{2}^{x} \frac{du}{\log u} \right) = 0. \tag{2}\]
Dann wäre
\[\pi(x) = \int\limits_{2}^{x} \frac{du}{\log u} + \frac{x}{\log^3 x} \varepsilon_1(x),\]
wo
\[\lim_{x=\infty} \varepsilon_1(x) = 0\]
ist\footnote{Solche Beziehungen werde ich später durch Einführung der Schreibweise $o(g(x))$ sehr vereinfachen.}. In Verbindung mit der in \Go{\Here-s-4}{§~4} durch \FR{6-5}{(5)} für $q = 2$ bewiesenen Relation
\[\int\limits_{2}^{x} \frac{du}{\log u} = \frac{x}{\log x} + \frac{x}{\log^2 x} + \frac{2x}{\log^3 x} + \frac{x}{\log^3 x} \varepsilon_2(x),\]
wo
\[\lim_{x=\infty} \varepsilon_2(x) = 0\]
ist, ergibt sich also, wenn
\[\varepsilon_1(x) + \varepsilon_2(x) = \varepsilon_3(x)\]
gesetzt wird,
\FA{6-3}\[\begin{aligned} \frac{x}{\log x - A(x)} &= \pi(x) \\ &= \frac{x}{\log x} + \frac{x}{\log^2 x} + \frac{2x}{\log^3 x} + \frac{x}{\log^3 x} \varepsilon_3(x), \end{aligned} \tag{3}\]
wo
\FA{6-4}\[\lim_{x=\infty} \varepsilon_3(x) = 0 \tag{4}\]
ist. Löst man die Gleichung \FR{6-3}{(3)} nach $A(x)$ auf, so erhält man
\FA{6-5}\[\begin{aligned} A(x) &= \log x - \frac{1}{\frac{1}{\log x} + \frac{1}{\log^2 x} + \frac{2}{\log^3 x} + \frac{\varepsilon_3(x)}{\log^3 x}} \\ &= \frac{1 + \frac{1}{\log x} + \frac{2}{\log^2 x} + \frac{\varepsilon_3(x)}{\log^2 x} - 1}{\frac{1}{\log x} + \frac{1}{\log^2 x} + \frac{2}{\log^3 x} + \frac{\varepsilon_3(x)}{\log^3 x}} \\ &= \frac{1 + \frac{2}{\log x} + \frac{\varepsilon_3(x)}{\log x}}{1 + \frac{1}{\log x} + \frac{2}{\log^2 x} + \frac{\varepsilon_3(x)}{\log^2 x}}. \end{aligned} \tag{5}\]
\Pg{41}Hieraus würde zunächst
\[\lim_{x=\infty} A(x) = 1\]
folgen (wobei nur angewendet wird, daß
\[\lim_{x=\infty} \frac{\varepsilon_3(x)}{\log x} = 0\]
ist, was bereits aus der Annahme der Richtigkeit der Gleichung
\[\lim_{x=\infty} \frac{\log^2 x}{x} \left( \pi(x) - \int\limits_{2}^{x} \frac{du}{\log u} \right) = 0\]
folgt, ohne daß \FR{6-2}{(2)} als wahr angenommen wird). Ferner ergibt sich aus \FR{6-5}{(5)}
\[\begin{aligned} \log x(A(x) - 1) &= \log x \left( \frac{1 + \frac{2}{\log x} + \frac{\varepsilon_3(x)}{\log x}}{1 + \frac{1}{\log x} + \frac{2}{\log^2 x} + \frac{\varepsilon_3(x)}{\log^2 x}} - 1 \right) \\ &= \log x \frac{\frac{1}{\log x} - \frac{2}{\log^2 x} + \frac{\varepsilon_3(x)}{\log x} - \frac{\varepsilon_3(x)}{\log^2 x}}{1 + \frac{1}{\log x} + \frac{2}{\log^2 x} + \frac{\varepsilon_3(x)}{\log^2 x}} \\ &= \frac{1 - \frac{2}{\log x} + \varepsilon_3(x) - \frac{\varepsilon_3(x)}{\log x}}{1 + \frac{1}{\log x} + \frac{2}{\log^2 x} + \frac{\varepsilon_3(x)}{\log^2 x}}; \end{aligned}\]
wegen \FR{6-4}{(4)} folgt daraus, daß
\[\lim_{x=\infty} \log x(A(x) - 1) = 1\]
wäre, --- unter der Annahme, daß \FR{6-2}{(2)} wahr ist.

Dies ist wohl ungefähr der Anlaß zu Gauß’ Vermutungen gewesen.

Aber bewiesen hat Gauß nichts; jenen Brief hat er im Alter von 72 Jahren, also gegen Ende seines Lebens geschrieben; der Brief enthält nur eine Erläuterung und Erweiterung der Vermutungen, welche Gauß schon als Knabe gehabt hatte.

\Sect{7}{§~7.\SourceMark{7}}{Mertens.}{§ 7. Mertens.}

Herr Mertens hat im Jahre 1874\footnote{\Go{\Here-b-Mertens-2}{\textbf{2.}}} zunächst die Tschebyschefschen Kunstgriffe verfeinert und zum ersten Male eine Relation be\Pg{42}wiesen, deren Beweis Legendre\footnote{\Go{\Here-b-Legendre-2}{\textbf{2b,}} S. 396--397; \Go{\Here-b-Legendre-4}{\textbf{4,}} Bd. 2, S. 67--68; \Go{\Here-b-Legendre-5}{\textbf{5,}} Bd. 2, S. 67--69.} und Tschebyschef\footnote{\Go{\Here-b-Tschebyschef-1}{\textbf{1a,}} S. 225--229; \Go{\Here-b-Tschebyschef-1}{\textbf{1b,}} S. 219--223; \Go{\Here-b-Tschebyschef-2}{\textbf{2a,}} S. 154--157; \Go{\Here-b-Tschebyschef-2}{\textbf{2b,}} S. 361--365; \Go{\Here-b-Tschebyschef-2}{\textbf{2c,}} S. 45--48; \Go{\Here-b-Tschebyschef-8}{\textbf{8,}} S. 239--244.} erfolglos beschäftigt hatte, nämlich die Existenz von
\[\lim_{x=\infty} \left( \sum\limits_{p \leq x} \frac{1}{p} - \log \log x \right) = g\]
und sogar die noch schärfere Relation
\FA{7-1}\[\sum\limits_{p \leq x} \frac{1}{p} = \log \log x + g + O\left( \frac{1}{\log x} \right). \tag{1}\]

Ein dabei von Herrn Mertens aufgestellter \Example{61}Hilfssatz ist von besonderem Interesse:
\[\sum\limits_{p \leq x} \frac{\log p}{p} = \log x + O(1).\]

In derselben Arbeit beweist Herr Mertens zum erstenmal die Konvergenz einer speziellen schon von Euler\footnote{\Go{\Here-b-Euler-2}{\textbf{2,}} S. 241; \Go{\Here-b-Euler-4}{\textbf{4;}} \Go{\Here-b-Euler-5}{\textbf{5,}} S. 511--513.} unerlaubter Weise benutzten Reihe, nämlich
\[-\frac{1}{3} + \frac{1}{5} - \frac{1}{7} - \frac{1}{11} + \frac{1}{13} + \frac{1}{17} - \frac{1}{19} - \frac{1}{23} + \frac{1}{29} - \cdots,\]
wo die Nenner alle Primzahlen $p \geq 3$ durchlaufen und die Vorzeichen $+1$ oder $-1$ sind, je nachdem $p$, durch $4$ geteilt, den Rest $1$ oder $3$ läßt. Ich schreibe hier diese spezielle Reihe auf; Herr Mertens hat aber auch die Konvergenz einer Klasse analoger Reihen bewiesen, in denen statt $4$ eine beliebige ganze Zahl $k$ steht. Er hat dann --- alles noch in derselben Abhandlung --- seine genannten Sätze und die klassische Dirichletsche Methode benutzt, um für die Primzahlen der arithmetischen Progression $ky + l$, wo
\[(k, l) = 1\]
ist, die Verallgemeinerung\footnote{Um die Formeln nicht zu lang werden zu lassen, lasse ich unter den Summenzeichen den Zusatz mod. $k$ stets fort.} von \FR{7-1}{(1)} zu beweisen:
\[\sum\limits_{\substack{p \equiv l \\ p \leq x}} \frac{1}{p} = \frac{1}{\varphi(k)} \log \log x + G + O\left( \frac{1}{\log x} \right).\]
Aber daraus folgte nicht etwa schon, daß der Quotient der Glieder\Pg{43}zahlen links für zwei solche Reihen $ky+l_\nu$, $ky+l_{\nu'}$, d. h. der Legendresche Quotient
\[\frac{\pi_\nu(x)}{\pi_{\nu'}(x)}\]
für $x=\infty$ den Limes 1 hat. Man konnte aus Herrn Mertens' Resultat (aber auch schon aus Dirichlets Formeln) in Verbindung mit bekannten Grenzwertsätzen nur schließen, daß
\[\lim\limits_{x=\infty}\frac{\pi_\nu(x)}{\pi_{\nu'}(x)}\]
entweder nicht existiert oder $=1$ ist, allerhöchstens, daß
\[\liminf\limits_{x=\infty}\frac{\pi_\nu(x)}{\pi_{\nu'}(x)}\leq 1\]
und
\[\limsup\limits_{x=\infty}\frac{\pi_\nu(x)}{\pi_{\nu'}(x)}\geq 1\]
ist.

Von Herrn Mertens' weiteren bedeutenden Leistungen in der Primzahltheorie ist hier noch insbesondere zu erwähnen, daß er\footnote{\textbf{4; 5; 6; 7; 10.}} zuerst direkte Beweise für das Nichtverschwinden der unendlichen Reihen angegeben hat, welche bei Dirichlets Beweis des Satzes von der arithmetischen Progression gebraucht werden. Die Mertensschen Beweise sind von der Theorie der \Example{70}Klassenzahl der quadratischen Formen unabhängig und völlig elementar.

\setcounter{footnote}{0}\PaperStart{3}{2. Hadamard und seine Nachfolger.}
\PartTitle{Zweites Kapitel.}{Hadamard und seine Nachfolger.}

\Sect{8}{§~8.\SourceMark{8}}{Hadamard.}{§ 8. Hadamard.}

Nachdem Tschebyschef über die Unbestimmtheitsgrenzen des Quotienten
\[\frac{\pi(x)\log x}{x}\]
bewiesen hatte, daß die untere $>0$ (sogar $\geq 0{,}92129\cdots$), die obere \Pg{44}endlich (und $\leq 1{,}10555\cdots$) ist, wurde von verschiedenen Seiten mit der Tschebyschefschen Methode durch Anwendung komplizierterer Ausdrücke der Spielraum dieser Schranken verengert, jede der Schranken etwas näher an 1 herangerückt. Dies bedeutete keinen prinzipiellen Fortschritt; denn mit dem\Sic{5} Tschebyschefschen Mitteln ist es niemand gelungen, das Ziel zu erreichen,
\[\liminf\limits_{x=\infty} \frac{\pi(x)\log x}{x} \geq 1\]
und
\[\limsup\limits_{x=\infty} \frac{\pi(x)\log x}{x} \leq 1,\]
d. h.
\[\lim\limits_{x=\infty} \frac{\pi(x)\log x}{x} = 1\]
zu beweisen. Sylvester\footnote{\Go{\Here-b-Sylvester-3}{\textbf{3,}} S. 247.} beschließt 1881 eine seiner Arbeiten, welche diesem Ziele zustrebt und nichts weiter als eine Verengerung der Tschebyschefschen Schranken erreicht, mit den Worten:

„But to pronounce with certainty upon the existence of such possibility, we shall probably have to wait until some one is born into the world as far surpassing Tchebycheff in insight and penetration as Tchebycheff has proved himself superior in these qualities to the ordinary run of mankind.“

Als Sylvester diese Zeilen schrieb, war Jacques Hadamard schon geboren. Diesem gelang es, das Ziel zu erreichen, und zwar auf dem Wege, welchen schon lange zuvor zu verwandten, aber anderen Zwecken Riemann betreten hatte.

Lange hatten die Riemannschen Ideen nicht nutzbar gemacht werden können; von den Schwierigkeiten, die ihn aufgehalten hatten, war bis zum Jahre 1892 noch keine überwunden. 1892\footnote{\emph{Essai sur l'étude des fonctions données par leur développement de Taylor.} a) Journal de Mathématiques pures et appliquées, Ser. 2\Sic{6}, Bd. 8, S. 101--186; 1892. b) Thèse (86 S.). Paris; 1892.} und 1893\footnote{\Go{\Here-b-Hadamard-1}{\textbf{1.}}} erschienen nun zwei hochbedeutende funktionentheoretische Arbeiten von Herrn Hadamard. Am Schluß\footnote{S. 210--215.} der zweiten bewies er die im \Go{\Here-s-5}{§~5} mit I., III., IV. bezeichneten Riemannschen Vermutungen, also die Existenz der $\varrho$, die Divergenz von
\[\sum\limits_{\varrho} \frac{1}{|\varrho|},\]
\Pg{45}die Konvergenz von
\[\sum\limits_{\varrho} \frac{1}{|\varrho|^2}\]
und die Gleichungen
\FA{8-1}\[(s-1)\zeta(s) = ae^{bs} \frac{1}{\Gamma\left(\frac{s}{2}+1\right)} \prod\limits_{\varrho} \left(1-\frac{s}{\varrho}\right) e^{\frac{s}{\varrho}}, \tag{1}\]
\[(s-1)\zeta(s) = Ae^{Bs} \prod\limits_{\mathfrak{r}} \left(1-\frac{s}{\mathfrak{r}}\right) e^{\frac{s}{\mathfrak{r}}}.\]
Mit berechtigtem Entdeckerstolz durfte Herr Hadamard in dem späteren Bericht\footnote{\Go{\Here-b-Hadamard-7}{\textbf{7,}} S. 10.} über seine Arbeiten schreiben:

„Une fois ces propositions établies, la théorie analytique des nombres premiers put, après un arrêt de trente ans, prendre un nouvel essor; elle n'a cessé, depuis ce moment, de faire de rapides progrès.“

Übrigens betonte Herr Hadamard ausdrücklich, daß er Riemanns Vermutung II. nicht beweisen könne und nicht einmal die Existenz von
\[\lim\limits_{T=\infty} \frac{N(T)}{T\log T};\]
über $N(T)$ erhielt er nur weniger genaue Abschätzungen.

Auf seine ersten Arbeiten gestützt, bewies alsdann\footnote{\Go{\Here-b-Hadamard-4}{\textbf{4.}}} Herr Hadamard im Jahre 1896 durch eine weitere lange Reihe von Schlüssen die Gleichung
\FA{8-2}\[\lim\limits_{x=\infty} \frac{\vartheta(x)}{x} = 1, \tag{2}\]
womit, wie ich im \Go{\Here-s-4}{§~4} schon gezeigt habe, auch der Primzahlsatz
\FA{8-3}\[\lim\limits_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} = 1 \tag{3}\]
mitbewiesen war. Gleichzeitig wurden \FR{8-2}{(2)} und \FR{8-3}{(3)} 1896 auch von Herrn de la Vallée Poussin bewiesen (vgl. \Go{\Here-s-10}{§~10}). Ein wichtiges Hilfsmittel beider Autoren bestand in dem unterwegs erbrachten Nachweis, daß keine Nullstelle von $\zeta(s)$ den reellen Teil 1 besitzt.

\Sect{9}{§~9.\SourceMark{9}}{Von Mangoldt.}{§ 9. Von Mangoldt.}

Zwischen 1893 und 1896 (Jahre des Erscheinens der beiden Hadamardschen Arbeiten über $\zeta(s)$) fällt eine weitere bahnbrechende \Pg{46}Arbeit\footnote{\Go{\Here-b-VonMangoldt-2}{\textbf{2.}}} von Herrn von Mangoldt aus dem Jahre 1895. Von dem Hadamardschen Ergebnis \FR{8-1}{(1)} des \Go{\Here-s-8}{§~8} ausgehend und durch Hinzufügung einer langen Reihe weiterer Schlüsse hat Herr von Mangoldt die Riemannsche Vermutung VI. bewiesen, d. h. die Riemannsche Primzahlformel; die Hauptschwierigkeit lag, wie man sich ja denken kann, in dem Beweise, daß die darin auftretende Summe
\[\sum\limits_{\varrho',\,\varrho''} (\operatorname{Li}(x^{\varrho'}) + \operatorname{Li}(x^{\varrho''}))\]
konvergiert. Eines der von Mangoldtschen Hilfsmittel bestand darin, daß es ihm am Anfang seiner Arbeit gelungen war, die Riemannsche Vermutung II. fast völlig zu beweisen, d. h. völlig mit der etwas ungenaueren Restabschätzung $O(\log^2 T)$ statt $O(\log T)$, also die Formel
\[N(T) = \frac{1}{2\pi} T\log T - \frac{1+\log(2\pi)}{2\pi} T + O(\log^2 T).\]

Ich füge gleich hinzu, daß im Jahre 1905 Herr von Mangoldt\footnote{\Go{\Here-b-VonMangoldt-7}{\textbf{7.}}} die Riemannsche Vermutung II. in vollem Umfange bewiesen hat.

Übrig bleibt allein die Riemannsche Vermutung V., daß alle von den $-2q$ verschiedenen Nullstellen von $\zeta(s)$ den reellen Teil $\frac{1}{2}$ haben. Das ist bis heute unbewiesen und unwiderlegt. Ja noch mehr: Man weiß nicht einmal, ob die \Example{96}obere Grenze der reellen Teile der Nullstellen $= 1$ oder $< 1$ ist. Kleiner als $\frac{1}{2}$ kann sie jedenfalls nicht sein; denn, da $\zeta(s)$ im Streifen $0 \leq \sigma \leq 1$ unendlich viele Nullstellen hat und da in diesem Streifen aus
\[\zeta(s) = 0\]
nach der Riemannschen Funktionalgleichung
\[\zeta(1-s) = 0\]
folgt, so hat $\zeta(s)$ unendlich viele Wurzeln im Streifen
\[\frac{1}{2} \leq \sigma \leq 1,\]
übrigens infolgedessen (nach der Schlußbemerkung des \Go{\Here-s-8}{§~8}) sogar im Streifen
\[\frac{1}{2} \leq \sigma < 1.\]

\Sect{10}{§~10.\SourceMark{10}}{De la Vallée Poussin.}{§ 10. De la Vallée Poussin.}

Auf die erste Hadamardsche Arbeit aus dem Jahre 1893, insbesondere auch auf die Formel \FR{8-1}{(1)} des \Go{\Here-s-8}{§~8} gestützt, hat Herr de la \Pg{47}Vallée Poussin\footnote{\Go{\Here-b-DelaValleePoussin-2}{\textbf{2,}} Première partie (S. 183--256).} etwa gleichzeitig mit Herrn Hadamard und unabhängig von ihm im Jahre 1896 einen Beweis des Satzes
\[\lim_{x=\infty}\frac{\vartheta(x)}{x}=1\]
publiziert und auch ausdrücklich die Folgerung\footnote{\Go{\Here-b-DelaValleePoussin-2}{\textbf{2,}} S. 360--361.}
\[\lim_{x=\infty}\frac{\pi(x)\log x}{x}=1\]
hervorgehoben.

Den nächsten wichtigen Fortschritt in der Primzahltheorie hat aber Herr de la Vallée Poussin --- unter Benutzung der bisherigen Ergebnisse --- allein und als erster gemacht, in einer hochbedeutenden Arbeit\footnote{\Go{\Here-b-DelaValleePoussin-9}{\textbf{9.}}} vom Jahre 1899. Nachdem 1896 bewiesen war, daß $\pi(x)$ zu jeder der beiden Funktionen $\frac{x}{\log x}$ und $\int\limits_2^x\frac{du}{\log u}$ in der Beziehung steht, daß der Quotient für $x=\infty$ den Limes $1$ hat, entstand die weitere Frage, ob $\pi(x)$ durch eine der beiden Funktionen besser dargestellt wird als durch die andere. In dieser Hinsicht war durch Tschebyschef nur bekannt, daß
\[\lim_{x=\infty}\frac{\log^2 x}{x}\left(\pi(x)-\frac{x}{\log x}\right),\]
wenn vorhanden, $=1$, aber
\[\lim_{x=\infty}\frac{\log^2 x}{x}\left(\pi(x)-\int\limits_2^x\frac{du}{\log u}\right),\]
wenn vorhanden, $=0$ ist, und ferner, daß entsprechendes für jeden weiteren „Näherungswert des Integrallogarithmus in endlicher Form“
\[f_q(x)=\frac{x}{\log x}+\frac{1!\,x}{\log^2 x}+\cdots+\frac{(q-2)!\,x}{\log^{q-1}x}\]
gilt. Da nämlich, wie in \Go{\Here-s-4}{§~4} festgestellt wurde,
\[\lim_{x=\infty}\frac{\log^q x}{x}\left(\int\limits_2^x\frac{du}{\log u}-f_q(x)\right)=(q-1)!\]
ist und da nach Tschebyschef \Pg{48}
\FA{10-1}\[\lim_{x=\infty}\frac{\log^q x}{x}\left(\pi(x)-\int\limits_2^x\frac{du}{\log u}\right),\tag{1}\]
wenn vorhanden, $=0$ ist, so ist
\FA{10-2}\[\lim_{x=\infty}\frac{\log^q x}{x}(\pi(x)-f_q(x)),\tag{2}\]
wenn vorhanden\footnote{Und zwar sind \FR{10-1}{(1)} und \FR{10-2}{(2)} entweder beide vorhanden oder beide nicht vorhanden. Vgl. die Erörterungen im \Go{\Here-s-4}{§~4} über den dort mit \FR{4-18}{(18)} bezeichneten Ausdruck.}, $=(q-1)!$; also wird, wenn diese Grenzwerte existieren, $\pi(x)$ besser durch $\int\limits_2^x\frac{du}{\log u}$ als durch $f_q(x)$ dargestellt.

Herr de la Vallée Poussin bewies nun 1899 für jedes $q$ die Relation
\FA{10-3}\[\lim_{x=\infty}\frac{\log^q x}{x}\left(\pi(x)-\int\limits_2^x\frac{du}{\log u}\right)=0.\tag{3}\]
Er hat damit für $q=2$ bewiesen, daß
\[\lim_{x=\infty}\frac{\log^2 x}{x}\left(\pi(x)-\int\limits_2^x\frac{du}{\log u}\right)=0\]
ist, also nach \Go{\Here-s-6}{§~6} die Gaußsche Vermutung
\[\lim_{x=\infty}A(x)=1,\]
ferner, wenn $q=3$ eingesetzt wird,
\[\lim_{x=\infty}\frac{\log^3 x}{x}\left(\pi(x)-\int\limits_2^x\frac{du}{\log u}\right)=0,\]
also nach \Go{\Here-s-6}{§~6} die Gaußsche Vermutung von der Existenz des
\[\lim_{x=\infty}\log x(A(x)-1),\]
der sich natürlich alsdann $=1$ ergeben mußte, und eben für beliebiges $q$ die Relation \FR{10-3}{(3)}, welche besagt, daß $\int\limits_2^x\frac{du}{\log u}$, also auch $\operatorname{Li}(x)$, die Funktion $\pi(x)$ besser darstellt als jedes $f_q(x)$, „besser“ in dem ganz \Pg{49}präzisen Sinn der durch Herrn de la Vallée Poussin für jedes $q$ bewiesenen Relationen \FR{10-3}{(3)} und
\FA{10-4}\[\lim_{x=\infty}\frac{\log^q x}{x}(\pi(x)-f_q(x))=(q-1)!.\tag{4}\]
Es ist --- um die Überlegenheit des $\operatorname{Li}(x)$ über jedes $f_q(x)$ noch prägnanter hervorzuheben --- nach \FR{10-3}{(3)}
\[\lim_{x=\infty}\frac{\log^{q+1}x}{x}(\pi(x)-\operatorname{Li}(x))=0,\]
während nach \FR{10-4}{(4)}
\[\lim_{x=\infty}\frac{\log^{q+1}x}{x}(\pi(x)-f_q(x))=+\infty\]
ist.

Am handlichsten ist es, Herrn de la Vallée Poussins Ergebnis so zu schreiben: Für jedes $q$ ist nach \FR{10-3}{(3)}
\[\pi(x)=\operatorname{Li}(x)+O\left(\frac{x}{\log^q x}\right),\]
also mit Rücksicht auf \Go{\Here-s-4}{§~4}, \FR{4-5}{(5)}
\[\pi(x)=\frac{x}{\log x}+\frac{1!\,x}{\log^2 x}+\cdots+\frac{(q-2)!\,x}{\log^{q-1}x}+O\left(\frac{x}{\log^q x}\right).\]

Dies besagt für $q=2$ als erste der von Herrn de la Vallée Poussin erstiegenen neuen Stufen
\[\pi(x)=\frac{x}{\log x}+O\left(\frac{x}{\log^2 x}\right).\]

Ich bemerke noch, daß Herrn de la Vallée Poussins Ergebnis \FR{10-3}{(3)}, welches zu den wichtigen genannten Folgerungen Anlaß gab, aus der zuvor von ihm in dieser Abhandlung bewiesenen noch schärferen Formel folgt:
\FA{10-5}\[\pi(x)=\int\limits_2^x\frac{du}{\log u}+O\left(xe^{-\alpha\sqrt{\log x}}\right),\tag{5}\]
wo $\alpha$ eine positive Konstante ist. In der Tat ist für jedes $q$
\[\begin{aligned}\lim_{x=\infty}\left(\frac{\log^q x}{x}\cdot xe^{-\alpha\sqrt{\log x}}\right)&=\lim_{x=\infty}\frac{\log^q x}{e^{\alpha\sqrt{\log x}}}\\&=\lim_{y=\infty}\frac{y^{2q}}{e^{\alpha y}}\\&=0.\end{aligned}\]

\Pg{50}Um das $\alpha$ näher zu erläutern, füge ich hinzu, daß es Herrn de la Vallée Poussin zunächst gelungen war, den Satz zu beweisen:

Es existiert eine positive Konstante $a$, für welche das Gebiet
\[\sigma\geq 1-\frac{1}{a\log t},\quad t\geq 2\]
nicht unendlich viele Nullstellen von $\zeta(s)$ enthält, d. h. für welche es ein $t_0$ derart gibt, daß
\FA{10-6}\[\zeta(s)\neq 0\quad\text{für}\quad\sigma\geq 1-\frac{1}{a\log t},\quad t\geq t_0\tag{6}\]
ist.

Mit noch anderen Worten (ohne dabei die Zahl $a$ zu erwähnen): Für die Nullstellen $\beta_n+\gamma_n i$ von $\zeta(s)$ in der oberen Halbebene ist
\[\liminf_{n=\infty}(1-\beta_n)\log\gamma_n>0.\]

Für jedes solche $a$ (er bewies, daß $\frac{1}{a}=0{,}034666\cdots$, d. h. $a=28{,}8\cdots$ diese Eigenschaft hat) folgerte er nun \FR{10-5}{(5)} in dem Sinne, daß $\alpha$ jede Zahl $<\frac{1}{\sqrt{a}}$ bedeuten kann\footnote{Zur Orientierung: \FR{10-6}{(6)} ist besser, je kleiner $a$ ist; \FR{10-5}{(5)} ist besser, je größer $\alpha$ ist.}, also z. B. für
\[\alpha=0{,}186.\]
Um von \FR{10-6}{(6)} zu \FR{10-5}{(5)} überzugehen, machte er nochmals von den Hadamardschen Sätzen über Existenz und Verteilung der Nullstellen von $\zeta(s)$ Gebrauch.

So viel über Herrn de la Vallée Poussins Beiträge zum allgemeinen Primzahlproblem.

Bei dem Problem der Primzahlen der arithmetischen Progression hat er\footnote{\Go{\Here-b-DelaValleePoussin-2}{\textbf{2,}} Deuxième partie (S. 281--362).} durch ganz analoge Methoden in ihrer Anwendung auf Verallgemeinerungen der Riemannschen Zetafunktion den Nachweis geführt, daß für die Anzahl der Primzahlen $ky+l_\nu\leq x$, wo
\[(k,l_\nu)=1\]
ist,
\[\lim_{x=\infty}\frac{\pi_\nu(x)}{\frac{x}{\log x}}=\frac{1}{\varphi(k)}\]
ist, ebenso für die Summe ihrer Logarithmen
\[\vartheta_\nu(x)=\sum\limits_{\substack{p\equiv l_\nu\\p\leq x}}\log p,\]
\Pg{51}daß
\[\lim_{x=\infty}\frac{\vartheta_\nu(x)}{x}=\frac{1}{\varphi(k)}\]
ist; er bewies also insbesondere für zwei solche Progressionen $ky+l_\nu$, $ky+l_{\nu'}$ mit derselben Differenz
\[\lim_{x=\infty}\frac{\pi_\nu(x)}{\pi_{\nu'}(x)}=1,\]
womit die Legendre-Dirichletsche Vermutung bestätigt war.

Gleichzeitig wurden diese Sätze, wenigstens für $\vartheta_\nu(x)$, auch von Herrn Hadamard in der 1896er Arbeit\footnote{\Go{\Here-b-Hadamard-4}{\textbf{4.}}} entwickelt, ohne daß hier die Beweise in allen Einzelheiten ausgeführt wurden. Herr Hadamard bemerkt mit Recht, daß mutatis mutandis alles auch geht, überläßt aber dem Leser sehr viel, während Herr de la Vallée Poussin auf alle jene Einzelheiten eingeht.

\Sect{11}{§~11.\SourceMark{11}}{Verfasser.}{§ 11. Verfasser.}

Die erste meiner Arbeiten, von denen ich hier sprechen muß, ist vom Jahre 1903\footnote{\Go{\Here-b-Landau-10}{\textbf{10.}}}. Sie hat zwei nach derselben neuen Methode bearbeitete Teile, einen auf das Primzahlproblem bezüglichen und einen, der das entsprechende allgemeinere Problem für die \Example{104}Primideale eines algebraischen \Example{159}Zahlkörpers behandelt, wovon in diesem Werke nicht die Rede sein soll.

Der erste Teil enthält kein neues Ergebnis über $\pi(x)$, sondern liefert auf sehr abgekürztem Wege den Primzahlsatz und überhaupt mit Ausschluß der Formel \FR{10-5}{(5)} des \Go{\Here-s-10}{§~10} alle Hadamard-de la Vallée Poussinschen Ergebnisse über $\pi(x)$; an Stelle jener Formel \FR{10-5}{(5)} aber die fast gleich scharfe\footnote{Hierin hätte ich damals 13 ohne weiteres bis zu 10 (exkl.), aber nicht weiter, also gewiß nicht bis zu 2 hin verkleinern können.}
\[\pi(x)=\int\limits_2^x\frac{du}{\log u}+O\left(xe^{-\sqrt[13]{\log x}}\right),\]
welche auch für jedes $q$
\[\lim_{x=\infty}\frac{\log^q x}{x}\left(\pi(x)-\int\limits_2^x\frac{du}{\log u}\right)=0\]
\Pg{52}(Formel \FR{10-3}{(3)} des \Go{\Here-s-10}{§~10}), also alle Konsequenzen daraus liefert. Jene neue Methode, deren Einzelheiten der Leser in der Folge kennen lernen und bei den verschiedensten Problemen mit Erfolg angewendet finden wird, führt erstlich bei dem vorliegenden Problem viel schneller zum Ziel, ab ovo auf wenigen Druckseiten gegenüber den zwei viel längeren älteren Beweisen; dann ist sie prinzipiell einfacher, da sie von den neueren Hadamardschen Sätzen über die ganzen Funktionen im allgemeinen und $(s-1)\zeta(s)$ im besonderen keinen Gebrauch macht, also die Existenz der komplexen Wurzeln von $\zeta(s)$ nicht als bekannt voraussetzt, ja nicht einmal die schon durch Riemann gesicherte Tatsache, daß $\zeta(s)$ in der ganzen Ebene existiert. Ich bleibe beim ganzen Verlauf meines Beweises des Primzahlsatzes
\[\lim_{x=\infty}\frac{\pi(x)}{\frac{x}{\log x}}=1\]
und der allgemeineren Relation
\[\lim_{x=\infty}\frac{\log^q x}{x}\left(\pi(x)-\int\limits_2^x\frac{du}{\log u}\right)=0,\]
soweit ich aus der Halbebene $\sigma>1$ herausgehe, in nächster Nähe der Geraden $\sigma=1$, eben in einer solchen Nähe, von der ich mit den elementarsten Mitteln nachweise, daß $\zeta(s)$ dort keine Nullstelle hat und gewisse Ungleichungen erfüllt.

Im zweiten Teil meiner Arbeit, den ich, wie gesagt, in diesem Werke nicht reproduziere, um nicht den Boden der elementaren Zahlentheorie zu verlassen, habe ich mit meiner Methode überhaupt zum ersten Male den entsprechenden „\Example{105}Primidealsatz“ beweisen können; alle früheren Methoden konnten nicht zum Ziele führen, weil für die betreffende \Example{150}verallgemeinerte Zetafunktion unbekannt war --- und auch heute noch unbekannt ist ---, ob ihr Produkt mit $s-1$ eine ganze transzendente Funktion ist oder auch nur irgendwo links von einer gewissen Geraden existiert. Ich hatte damit eines der sogenannten Hilbertschen\footnote{\Go{\Here-b-Hilbert-2}{\textbf{2a,}} S. 275--276; \Go{\Here-b-Hilbert-2}{\textbf{2b,}} S. 215; \Go{\Here-b-Hilbert-3}{\textbf{3,}} S. 86.} Probleme gelöst. Ich erwähne dies, um dem Leser verständlich zu machen, warum ich solchen Wert auf eine Methode lege, welche bei dem Problem, an dem er sie zunächst kennen lernen soll, kein neues Endergebnis gegenüber den älteren Methoden liefert. Übrigens wird der Leser auch Probleme der Primzahltheorie kennen \Pg{53}lernen, die erst mit den erwähnten, von mir herrührenden Hilfsmitteln bewältigt werden konnten.

In einer anderen Arbeit\footnote{\Go{\Here-b-Landau-13}{\textbf{13.}}} vom Jahre 1903 gelang es mir ganz ebenso mit jenen einfachen Mitteln (die hier umsomehr den Weg abkürzten, als die unnötig gewordenen Hilfssätze über Existenz und Verteilung der Nullstellen der betreffenden Funktionen bei Herrn de la Vallée Poussin einen breiten Raum einnahmen) zu beweisen, daß für die Primzahlen $\leq x$ in der arithmetischen Progression $ky+l_\nu$
\[\lim_{x=\infty}\frac{\pi_\nu(x)}{\frac{x}{\log x}}=\frac{1}{\varphi(k)}\]
ist, und auch (was bei Herrn de la Vallée Poussin noch nicht ausgeführt war), daß für jedes $q$
\FA{11-1}\[\lim_{x=\infty}\frac{\log^q x}{x}\left(\pi_\nu(x)-\frac{1}{\varphi(k)}\int\limits_2^x\frac{du}{\log u}\right)=0\tag{1}\]
ist. Ich bewies nämlich zunächst durch Anwendung des Cauchyschen Integralsatzes\footnote{Dieses klassischen Hilfsmittels konnte ich in keiner meiner Arbeiten entraten, wenn ich sie nicht in ganz unnötiger Weise durch Maskierung desselben hätte in die Länge ziehen wollen.}, daß
\FA{11-2}\[\pi_\nu(x)=\frac{1}{\varphi(k)}\int\limits_2^x\frac{du}{\log u}+O\left(xe^{-\sqrt[\gamma]{\log x}}\right)\tag{2}\]
ist, wo $\gamma$ eine --- übrigens von $k$ abhängige --- Konstante ist. Mit \FR{11-2}{(2)} war wegen
\[\lim_{x=\infty}\left(\log^q x\,e^{-\sqrt[\gamma]{\log x}}\right)=0\]
\FR{11-1}{(1)} bewiesen.

In meinen Abhandlungen seit 1903 habe ich jene Beweise nur unwesentlich vereinfacht und höchstens etwas allgemeiner formulieren können, so daß immer deutlicher wurde, wie wenig die Eigenschaft der $p$, gerade die Primzahlen zu sein, bei den Beweisen benutzt wird. Im Jahre 1908\footnote{\Go{\Here-b-Landau-40}{\textbf{40.}}} bewies ich übrigens zum erstenmal (durch eine neue Hilfsbetrachtung mit meinen elementaren Methoden), daß in \FR{11-2}{(2)} die Zahl $\gamma$ von $k$ und $l_\nu$ unabhängig (z. B. $=9$) gewählt werden kann.

Ich will unter Übergehung einer großen Reihe meiner Abhand\Pg{54}lungen, deren Ergebnisse in das vorliegende Werk hineingearbeitet sind, nur noch zweierlei erwähnen.

I. Kürzlich habe ich\footnote{\Go{\Here-b-Landau-42}{\textbf{42,}} S. 46--53. An einer Stelle von \Go{\Here-b-Landau-34}{\textbf{34}} (S. 239--244) konnte ich den in Betracht kommenden Nachweis nur für alle $\alpha<\frac{1}{2\sqrt{a}}$ führen, in \Go{\Here-b-Landau-42}{\textbf{42}} dann für alle $\alpha<\frac{1}{\sqrt{a}}$.} gezeigt: Man kann, von Herrn de la Vallée Poussins Satz \FR{10-6}{(6)} des \Go{\Here-s-10}{§~10}
\[\zeta(s)\neq 0\text{ für }\sigma\geq 1-\frac{1}{a\log t},\ t\geq t_0\]
ausgehend, ohne nochmals die Existenz der Wurzeln von $\zeta(s)$ anzuwenden (von ihrer Existenz muß man allerdings zur Zeit Gebrauch machen, um ihre Nichtexistenz im Gebiete des genannten Satzes \FR{10-6}{(6)} zu beweisen), den Satz \FR{10-5}{(5)} des \Go{\Here-s-10}{§~10}
\[\pi(x)=\int\limits_2^x\frac{du}{\log u}+O(xe^{-\alpha\sqrt{\log x}})\]
direkt, und zwar auch für alle
\[\alpha<\frac{1}{\sqrt{a}},\]
auf meinem Wege beweisen. Dies ist von großer Tragweite, da das Analoge auch für Zahlklassen gilt, bei denen die Existenz der zugehörigen Funktionen in der ganzen Ebene zweifelhaft ist. Übrigens hatte ich bei jener Gelegenheit auch Herrn de la Vallée Poussins $a$ verkleinert, also $\alpha$ vergrößert und damit die Primzahlmenge genauer abgeschätzt, als bisher geschehen war.

II. Von meinen Arbeiten in der Primzahltheorie hat mir nächst der am Anfang dieses Paragraphen genannten vom Jahre 1903 am meisten eine meiner letzten\footnote{\Go{\Here-b-Landau-35}{\textbf{35.}}} Freude gemacht, in der es mir gelungen ist, den von Mangoldtschen Beweis der Riemannschen Primzahlformel durch einen erheblich kürzeren zu ersetzen; hernach führte ich\footnote{\Go{\Here-b-Landau-41}{\textbf{41.}}} das auch bei einer analogen Formel für die Primzahlen einer arithmetischen Progression aus; die entsprechende Übertragung der von Mangoldtschen Methode war wegen der Kompliziertheit der Betrachtungen, die sich im allgemeinen Fall der Progression noch steigern würde, nie bewerkstelligt worden.

Damit habe ich dem Leser die wichtigsten Marksteine in der \Pg{55}Entwicklung des Primzahlproblems gezeigt, soweit sie sich auf die \Example{10}asymptotischen Gesetze von $\pi(x)$ und die genaue Riemannsche Formel nebst den Analoga bei der arithmetischen Progression beziehen. Ich muß naturgemäß darauf verzichten, weitere Dinge in der Einleitung aufzuführen, die ja nicht eine Aufzählung aller im folgenden zu beweisenden Sätze bieten soll. Im Gegenteil: Alles, was ich bisher besprochen habe, gehört den zwei ersten der folgenden sechs Bücher an, und auch in diesen zweien steht mancher wichtige Satz, den ich im vorhergehenden auch nicht einmal andeutungsweise erwähnt habe; ich werde auch manchen verdienten Forscher noch zu nennen haben, von dem der Leser in diesen Zeilen noch nichts erfahren hat. Aber der Leser, der mir bis hierher getreulich gefolgt ist, wird schon ungeduldig geworden sein, endlich die Beweise für die Sätze kennen zu lernen, die ihm hier aufgezählt wurden. Er wird sich wie ein Wanderer vorkommen, der eine Bergwanderung machen will und statt dessen nur zu hören bekommt, wer zuerst die Berge erstiegen hat und wie er, wenn er einmal auf einer Spitze angelangt sein wird, von da aus auf einen anderen Gipfel direkt in der Höhe steigen kann, ohne inzwischen ins Tal zurückzukehren. Also bitte ich den Leser, jetzt mit mir hinaufzusteigen und sich nicht zu bald wieder nach dem Tale zurückzusehnen. Was er bisher erfahren hat, wird ihm doch, weil es ihm die Ziele im voraus zeigt, bei der Wanderung von Nutzen sein, und die Entwicklung der Wissenschaft ist ja gerade in der Primzahltheorie ähnlich gewesen: Man hatte meist längst in scheinbar greifbarer Nähe die Ziele vor Augen, welche man dann nur langsam erreichen konnte.

\OpenBook{book-1}{\Pg{57}ERSTES BUCH.}{ÜBER DIE ANZAHL DER PRIMZAHLEN UNTER EINER GEGEBENEN GRÖSSE.}{ERSTES BUCH. ÜBER DIE ANZAHL DER PRIMZAHLEN UNTER EINER GEGEBENEN GRÖSSE}

\OpenPart{part-1}{\Pg{59}Erster Teil.}{Anwendung elementarer Methoden.}{Erster Teil. Anwendung elementarer Methoden}

\setcounter{footnote}{0}\PaperStart{4}{3. Über die Wahrscheinlichkeit, daß eine Zahl Primzahl ist.}
\PartTitle{Drittes Kapitel.}{Über die Wahrscheinlichkeit, daß eine Zahl Primzahl ist.}

\Sect{12}{§~12.\SourceMark{12}}{Bezeichnungen.}{§ 12. Bezeichnungen.}

Schon im \Go{\Here-s-5}{§~5} habe ich die Bedeutung der Abkürzung
\[f(x) = O(g(x))\]
erklärt, in welcher $f(x)$ und $g(x)$ für alle (nicht nur ganzzahligen) positiven $x$ von einer gewissen Stelle an definiert sind und $g(x)$ von einem $x$ an positiv sein soll, nämlich:
\[\limsup_{x=\infty} \frac{|f(x)|}{g(x)} < \infty,\]
d. h. es gibt ein $\xi$ und ein $A$, so daß für alle $x \geq \xi$
\[|f(x)| < Ag(x)\]
ist. Eo ipso ist hierbei $A$ positiv.

\textbf{Beispiele:}
\[\begin{aligned} \sqrt{x} &= O(x), \\ x + 1 &= O(x), \\ e^{\sqrt{\log x}} &= O(x), \\ \frac{1}{x^2} &= O\left(\frac{1}{x^{\frac{3}{2}}}\right), \\ x \sin x &= O(x), \\ e^{ix} &= O(1) \end{aligned}\]
usw.

Dies Zeichen $O$ gestattet oftmals bei komplizierten Formeln, welche nur asymptotischen Zwecken, d. h. Limesbeweisen für $x = \infty$, \Pg{60}dienen sollen, von vornherein mehrere Glieder, auf deren genauere Abschätzung es nicht ankommt, in ein abgekürztes Symbol zusammenzuziehen.

Das Zeichen genügt natürlich den Bedingungen:

1. Aus
\[\begin{aligned} f_1(x) &= O(g_1(x)), \\ f_2(x) &= O(g_2(x)) \end{aligned}\]
folgt
\[f_1(x) + f_2(x) = O(g_1(x) + g_2(x)).\]
Denn, wenn für $x \geq \xi_1$
\[|f_1(x)| < A_1 g_1(x),\]
für $x \geq \xi_2$
\[|f_2(x)| < A_2 g_2(x)\]
ist, so ist für $x \geq \xi_3$, wo $\xi_3$ die größere der beiden Zahlen $\xi_1$, $\xi_2$ bezeichnet (d. h. eventuell ihren gemeinsamen Wert, falls sie gleich sind), in Zeichen, wo
\[\xi_3 = \text{Max.}\,(\xi_1, \xi_2)\]
ist,
\[\begin{aligned} |f_1(x) + f_2(x)| &\leq |f_1(x)| + |f_2(x)| \\ &< A_1 g_1(x) + A_2 g_2(x) \\ &< \text{Max.}\,(A_1, A_2) \cdot (g_1(x) + g_2(x)). \end{aligned}\]

Falls hierbei
\[g_1(x) = g_2(x)\]
ist, so ist natürlich
\[\begin{aligned} f_1(x) + f_2(x) &= O(2g_1(x)) \\ &= O(g_1(x)). \end{aligned}\]

2. Überhaupt folgt aus
\[f(x) = O(ag(x)),\]
wo $a$ eine positive Konstante ist, offenbar
\[f(x) = O(g(x)).\]
Denn, wenn für $x \geq \xi$
\[|f(x)| < A \cdot ag(x)\]
ist, so ist eben für jene $x$
\[|f(x)| < Aa \cdot g(x).\]

3. Es folgt aus
\[\begin{aligned} f_1(x) &= O(g_1(x)), \\ f_2(x) &= O(g_2(x)) \end{aligned}\]
\Pg{61}offenbar
\[f_1(x) f_2(x) = O(g_1(x) g_2(x));\]
denn, wenn für $x \geq \xi_1$
\[|f_1(x)| < A_1 g_1(x),\]
für $x \geq \xi_2$
\[|f_2(x)| < A_2 g_2(x)\]
ist, so ist für $x \geq \text{Max.}\,(\xi_1, \xi_2)$
\[|f_1(x) f_2(x)| < A_1 A_2 \cdot g_1(x) g_2(x).\]

Mit $O(1)$ bezeichne ich nach dem Obigen jede Funktion von $x$, welche für alle hinreichend großen $x$ definiert ist und entweder für $x = \infty$ einen endlichen Limes besitzt oder wenigstens dem absoluten Betrage nach für alle hinreichend großen $x$ unterhalb einer festen Schranke verbleibt. Eine reelle Funktion wird also mit $O(1)$ bezeichnet, wenn sie für $x = \infty$ endliche obere und untere Unbestimmtheitsgrenze besitzt, eine komplexe Funktion, wenn dies von ihrem reellen und \Example{63}imaginären Teil einzeln gilt.

\textbf{Beispiele:}
\[\begin{aligned} \sin x &= O(1), \\ \frac{1 + i}{x} &= O(1), \\ \frac{\sin x}{x} &= O(1), \\ \frac{\log x}{x} &= O(1), \\ \frac{x}{x - 10} &= O(1) \end{aligned}\]
usw.

Nicht so häufig, aber mitunter gebrauche ich auch folgendes Zeichen:

\textbf{Definition:} {\itshape Wenn $f(x)$ und $g(x)$ von einem gewissen $x$ an definiert sind und $g(x)$ für alle hinreichend großen $x$ positiv ist, schreibe ich
\[f(x) = o(g(x))\]
(sprich etwa: klein o von $g(x)$), falls
\[\lim_{x=\infty} \frac{f(x)}{g(x)} = 0\]
ist.\par}

$O$ soll an Ordnung, $o$ an „von kleinerer Ordnung“ erinnern.

\Pg{62}Natürlich folgt aus
\[f(x) = o(g(x))\]
a fortiori
\[f(x) = O(g(x));\]
ebenso folgt aus
\[f_1(x) = O(g_1(x))\]
nebst
\[f_2(x) = o(g_2(x))\]
unmittelbar nach Definition, daß
\[f_1(x) f_2(x) = o(g_1(x) g_2(x))\]
ist; denn
\[\begin{gathered} \limsup_{x=\infty} \frac{|f_1(x)|}{g_1(x)} < \infty, \\ \lim_{x=\infty} \frac{f_2(x)}{g_2(x)} = 0 \end{gathered}\]
liefert
\[\lim_{x=\infty} \frac{f_1(x)}{g_1(x)} \cdot \frac{f_2(x)}{g_2(x)} = 0.\]

Ich brauche wohl kaum die evidente Tatsache zu erwähnen, daß es eine Stufenleiter der Ordnungen für das Verhalten der Funktionen bei $x = \infty$ nicht gibt; z. B. von zwei für $x > 0$ definierten und für $x = \infty$ unendlich werdenden reellen Funktionen kann durchaus nicht immer eine als die stärker unendlich werdende bezeichnet werden.

\textbf{Definition:} {\itshape Ich nenne zwei von einem $x$ an positive Funktionen $f_1(x)$ und $f_2(x)$ \Example{11}asymptotisch gleich, wenn
\[\lim_{x=\infty} \frac{f_1(x)}{f_2(x)} = 1\]
ist, und schreibe dafür
\[f_1(x) \sim f_2(x).\]
\par}

Diese Definition erfüllt natürlich die drei Bedingungen, welche für jeden derartigen Begriff erforderlich sind:

1. Sie ist symmetrisch in $f_1(x)$ und $f_2(x)$.

2. Es ist
\[f_1(x) \sim f_1(x).\]

3. Aus
\[\begin{aligned} f_1(x) &\sim f_2(x), \\ f_2(x) &\sim f_3(x) \end{aligned}\]
folgt
\[f_1(x) \sim f_3(x).\]

\Pg{63}(In der Tat folgt aus
\[\lim_{x=\infty}\frac{f_1(x)}{f_2(x)}=1\]
und
\[\lim_{x=\infty}\frac{f_2(x)}{f_3(x)}=1,\]
daß
\[\lim_{x=\infty}\frac{f_1(x)}{f_3(x)}=1\]
ist.)

Hierbei ist stets --- was für meine Zwecke genügt --- nur von Funktionen die Rede, die von einem gewissen $x$ an positiv sind.

\textbf{Beispiele:}
\[\begin{aligned} x&\sim x+\sin x,\\ x+1000\sqrt{x}&\sim x,\\ 1+\frac{1}{\log x}&\sim 1,\\ \sqrt{x}&\sim\sqrt{x+1},\\ \frac{1}{x+\log x}&\sim\frac{1}{x},\\ \int\limits_2^x\frac{du}{\log u}&\sim\frac{x}{\log x} \end{aligned}\]
usw.

\textbf{Definition:} {\itshape Zwei von einem gewissen $x$ an positive Funktionen $f_1(x)$ und $f_2(x)$ haben dieselbe \Example{55}Größenordnung, wenn ihr Quotient
\[\frac{f_1(x)}{f_2(x)}\]
von einem gewissen $x$ an unterhalb einer endlichen und oberhalb einer positiven Schranke verbleibt.\par}

Diese Definition ist offenbar symmetrisch in $f_1(x)$ und $f_2(x)$; es ist eben notwendig und hinreichend, daß
\[f_1(x)=O(f_2(x))\]
und
\[f_2(x)=O(f_1(x))\]
ist. Ferner hat selbstverständlich $f_1(x)$ mit $f_1(x)$ dieselbe Größenordnung, und wenn $f_1(x)$, $f_2(x)$, sowie $f_2(x)$, $f_3(x)$ dieselbe Größenordnung haben, so haben ersichtlich $f_1(x)$ und $f_3(x)$ dieselbe Größenordnung.

\Pg{64}\textbf{Beispiel:} $x$ und $2x+1+x\sin x$ haben dieselbe Größenordnung.

\textbf{Definition:} {\itshape Unter
\[\sum\limits_{n=v}^{w}f(n)\]
verstehe ich, wenn $w\geq v$ ist, mögen diese beiden Zahlen ganz sein oder nicht, die Summe
\[\sum\limits_{n=[v]}^{[w]}f(n),\]
wo also $n$ alle ganzen Zahlen des Intervalls von $[v]$ inkl. bis $[w]$ inkl. durchläuft, deren Anzahl $[w]-[v]+1$ beträgt. Falls $w<v$ ist, möge
\[\sum\limits_{n=v}^{w}f(n)=0\]
sein.\par}

{\itshape Entsprechend sei
\[\prod\limits_{n=v}^{w}f(n)=\prod\limits_{n=[v]}^{[w]}f(n)\]
für $w\geq v$, dagegen
\[\prod\limits_{n=v}^{w}f(n)=1\]
für $w<v$.\par}

\textbf{Beispiel:}
\[\sum\limits_{n=e}^{\pi}\log n=\log 2+\log 3.\]

\textbf{Definition}\footnote{Diese in der Einleitung schon mehrfach benutzte Bezeichnungsweise soll dauernd in diesem Werke verwendet werden.}\textbf{:} {\itshape Unter
\[\sum\limits_{p\leq x}f(p)\]
bzw.
\[\prod\limits_{p\leq x}f(p)\]
verstehe ich eine Summe bzw. ein Produkt, wo $p$ nur alle Primzahlen $\leq x$ durchläuft. In
\[\sum\limits_{p}f(p)\]
und
\[\prod\limits_{p}f(p)\]
\Pg{65}ist gemeint, daß $p$ alle Primzahlen, wachsend geordnet, durchläuft. Entsprechend sind die Angaben $v\leq p\leq w$, $p\geq x$ und dergl. zu verstehen.\par}

\Sect{13}{§~13.\SourceMark{13}}{Divergenzbeweis der Reihe $\sum\limits_{p}\frac{1}{p}$ und des Produktes $\prod\limits_{p}\frac{1}{1-\frac{1}{p}}$.}{§ 13. Divergenzbeweis der Reihe Σ 1/p und des Produktes ∏ 1/(1-1/p).}

\textbf{Satz:} {\itshape Die unendliche Reihe
\[\frac{1}{2}+\frac{1}{3}+\frac{1}{5}+\cdots=\sum\limits_{p}\frac{1}{p}\]
divergiert, d. h.\footnote{Denn eine monoton zunehmende Folge positiver Größen kann nur konvergieren oder zu $+\infty$ divergieren.} es ist
\[\lim_{x=\infty}\sum\limits_{p\leq x}\frac{1}{p}=\infty;\]
das \Example{147}unendliche Produkt
\[\prod\limits_{p}\frac{p}{p-1}=\prod\limits_{p}\frac{1}{1-\frac{1}{p}}\]
divergiert auch, d. h.\footnote{Vgl. die vorige Anmerkung.} es ist
\[\begin{gathered} \lim_{x=\infty}\prod\limits_{p\leq x}\frac{1}{1-\frac{1}{p}}=\infty,\\ \lim_{x=\infty}\prod\limits_{p\leq x}\left(1-\frac{1}{p}\right)=0. \end{gathered}\]
\par}

\textbf{Beweis:} Bekanntlich divergiert die harmonische Reihe
\[1+\frac{1}{2}+\frac{1}{3}+\frac{1}{4}+\cdots=\sum\limits_{n=1}^{\infty}\frac{1}{n},\]
d. h. es ist
\[\lim_{x=\infty}\sum\limits_{n=1}^{x}\frac{1}{n}=\infty.\]
Nach Annahme einer beliebigen positiven Größe $g$ gibt es also ein $\xi=\xi(g)$, so daß
\FA{13-1}\[\sum\limits_{n=1}^{\xi}\frac{1}{n}>g \tag{1}\]
ist.

\Pg{66}Wenn $p$ irgend eine Primzahl ist, so ist
\[\frac{1}{1-\frac{1}{p}}=1+\frac{1}{p}+\frac{1}{p^2}+\cdots,\]
also, wenn diese Gleichung für alle Primzahlen $\leq\xi$ angesetzt und alsdann das Produkt gebildet wird,
\FA{13-2}\[\prod\limits_{p\leq\xi}\frac{1}{1-\frac{1}{p}}=\prod\limits_{p\leq\xi}\left(1+\frac{1}{p}+\frac{1}{p^2}+\cdots\right). \tag{2}\]
Die rechte Seite von \FR{13-2}{(2)} ist aber offenbar, da das formal gebildete Produkt endlich vieler \Example{3}absolut konvergenter Reihen absolut konvergiert und beliebig geordnet werden darf,
\[=\sideset{}{'}\sum\limits_{n=1}^{\infty}\frac{1}{n},\]
wo $n$ alle ganzen Zahlen durchläuft, deren Primfaktoren sämtlich $\leq\xi$ sind. Nun ist aber, da die Zahlen $\leq\xi$ gewiß alle zu diesen $n$ in $\sideset{}{'}\sum$ gehören,
\[\sideset{}{'}\sum\limits_{n=1}^{\infty}\frac{1}{n}\geq\sum\limits_{n=1}^{\xi}\frac{1}{n},\]
also nach \FR{13-1}{(1)}
\[\begin{aligned} \prod\limits_{p\leq\xi}\frac{1}{1-\frac{1}{p}}&=\sideset{}{'}\sum\limits_{n=1}^{\infty}\frac{1}{n}\\ &\geq\sum\limits_{n=1}^{\xi}\frac{1}{n}\\ &>g, \end{aligned}\]
womit die zweite Behauptung des Satzes, nämlich
\[\lim_{x=\infty}\prod\limits_{p\leq x}\frac{1}{1-\frac{1}{p}}=\infty,\]
d. h.
\[\lim_{x=\infty}\prod\limits_{p\leq x}\left(1-\frac{1}{p}\right)=0\]
bewiesen ist.

Daraus folgt aber unmittelbar die Divergenz der Reihe
\[\sum\limits_{p}\frac{1}{p};\]
\Pg{67}denn eine unendliche Reihe
\[\sum\limits_{n=1}^{\infty} u_n\]
mit positiven, sämtlich von $1$ verschiedenen Gliedern ist bekanntlich (dann und) nur dann konvergent, wenn
\[\lim_{n=\infty} (1-u_1)(1-u_2)\cdots(1-u_n)\]
vorhanden und von $0$ verschieden ist.

\Sect{14}{§~14.\SourceMark{14}}{Hilfssatz aus der Zahlentheorie.}{§ 14. Hilfssatz aus der Zahlentheorie.}

\textbf{Satz:} {\itshape Es seien $p', p'', \cdots, p^{(\varrho)}$ irgend $\varrho$ gegebene verschiedene Primzahlen (nicht notwendig die $\varrho$ ersten) und es sei $x > 0$. Dann ist die Anzahl
\[B(x) = B(x; p', p'', \cdots, p^{(\varrho)})\]
der ganzen Zahlen $\leq x$, welche durch keine dieser $\varrho$ Primzahlen teilbar sind,
\[\begin{array}{rll} B(x) = & [x] & \text{(ein Glied)} \\ - & \left[\frac{x}{p'}\right] - \cdots - \left[\frac{x}{p^{(\varrho)}}\right] & (\varrho \text{ Glieder}) \\ + & \left[\frac{x}{p'p''}\right] + \left[\frac{x}{p'p'''}\right] + \cdots + \left[\frac{x}{p^{(\varrho-1)}p^{(\varrho)}}\right] & \left(\binom{\varrho}{2} \text{Glieder}\right) \\ - & \ldots & \\ + & (-1)^k \left[\frac{x}{p'p''\cdots p^{(k)}}\right] + \cdots & \left(\binom{\varrho}{k} \text{Glieder}\right) \\ + & \ldots & \\ + & (-1)^{\varrho} \left[\frac{x}{p'p''\cdots p^{(\varrho)}}\right] & \text{(ein Glied).} \end{array}\]
\par}

Hierin stehen also in der $(k+1)$ten Zeile $(k = 1, \cdots, \varrho)$ die $\binom{\varrho}{k}$ Glieder, die allen Kombinationen der $\varrho$ Primzahlen zu je $k$ entsprechen, jedes mit dem Faktor $(-1)^k$ versehen. Die Anzahl aller Glieder ist also
\[\begin{aligned} 1 + \binom{\varrho}{1} + \binom{\varrho}{2} + \cdots + \binom{\varrho}{k} + \cdots + \binom{\varrho}{\varrho} &= (1+1)^{\varrho} \\ &= 2^{\varrho}. \end{aligned}\]

\textbf{Beweis:} 1. Für $\varrho = 0$ wäre der Satz trivial; wenn keine Prim\Pg{68}zahl gegeben ist, ist die Anzahl aller ganzen Zahlen bis $x$ (inkl.)
\[B(x) = [x].\]

2. Für $\varrho = 1$ ist die gesuchte Anzahl (d. h. die Anzahl aller ganzen Zahlen $\leq x$, die nicht durch $p'$ teilbar sind) mit der Anzahl $[x]$ aller ganzen Zahlen $\leq x$, vermindert um die Anzahl aller Multipla\footnote{Unter Multiplum verstehe ich das Produkt mit einer positiven ganzen Zahl.} von $p'$, welche $\leq x$ sind, identisch.

Nun hat allgemein für jedes $m$ (mag es Primzahl sein oder nicht) die Anzahl seiner Multipla $\leq x$ den Wert
\[\left[\frac{x}{m}\right];\]
denn, wenn
\[ym \leq x\]
sein soll, so muß
\[y \leq \frac{x}{m}\]
sein, und solcher positiver ganzer Zahlen gibt es stets $\left[\frac{x}{m}\right]$ (auch wenn $m > x$ ist, alsdann eben keine).

Daher ist die gesuchte Anzahl
\[B(x) = [x] - \left[\frac{x}{p'}\right],\]
was gerade die Behauptung ist.

3. Für $\varrho = 2$ ist die gesuchte Anzahl: Die Anzahl $[x]$ aller ganzen Zahlen $\leq x$, vermindert um die Anzahl $\left[\frac{x}{p'}\right]$ aller Multipla $\leq x$ von $p'$, vermindert um die Anzahl $\left[\frac{x}{p''}\right]$ aller Multipla $\leq x$ von $p''$, aber zum Schluß noch (da für jede Zahl, die zugleich durch $p'$ und $p''$ teilbar ist, hierdurch zweimal eine Einheit weggenommen war, sie also zur Zeit gewissermaßen statt $0$ mal $-1$ mal gezählt ist) vermehrt um die Anzahl $\left[\frac{x}{p'p''}\right]$ der Multipla $\leq x$ von $p'p''$:
\[B(x) = [x] - \left[\frac{x}{p'}\right] - \left[\frac{x}{p''}\right] + \left[\frac{x}{p'p''}\right].\]

4. Es sei $\varrho \geq 1$ beliebig. Dann bedeutet das allgemeine Glied
\[(-1)^k \left[\frac{x}{p^{(\nu_1)} \cdots p^{(\nu_k)}}\right]\]
des behaupteten Ausdruckes für $B(x)$, daß für jedes Multiplum von $p^{(\nu_1)} \cdots p^{(\nu_k)}$, das $\leq x$ ist, eine Einheit zu- oder abgezählt wird, je nach\Pg{69}dem $k$ gerade oder ungerade ist. Wie oft ist also irgend eine Zahl $\leq x$ berücksichtigt? Wenn sie durch keine der Primzahlen $p', \cdots, p^{(\varrho)}$ teilbar ist, einmal, nämlich im ersten Gliede $[x]$. Wenn sie durch mindestens eine und zwar genau $\gamma$ $(1 \leq \gamma \leq \varrho)$ jener $\varrho$ Primzahlen teilbar ist,
\[\begin{aligned} 1 - \gamma + \binom{\gamma}{2} - \cdots &+ (-1)^k \binom{\gamma}{k} + \cdots + (-1)^{\varrho} \binom{\gamma}{\varrho} \\ &= 1 - \gamma + \binom{\gamma}{2} - \cdots + (-1)^{\gamma} \binom{\gamma}{\gamma} \\ &= (1-1)^{\gamma} \\ &= 0 \end{aligned}\]
Male; denn der $(k+1)$ten Zeile entsprechen gerade $\binom{\gamma}{k}$ Glieder mit dem Vorzeichen $(-1)^k$ (auch für $k > \gamma$, nämlich alsdann $0$ Glieder).

Damit ist der Satz allgemein bewiesen.

\Sect{15}{§~15.\SourceMark{15}}{Beweis des Satzes $\pi(x) = o(x)$.}{§ 15. Beweis des Satzes π(x) = o(x).}

Welches ist die Wahrscheinlichkeit dafür, daß eine positive ganze Zahl eine Primzahl ist?

Diese Frage ist noch nicht präzise gestellt; denn der Begriff der Wahrscheinlichkeit ist nur für endlich viele mögliche Fälle als der Quotient der Anzahl der günstigen durch die Anzahl der möglichen Fälle definiert. Wenn also gefragt wird, mit welcher Wahrscheinlichkeit eine positive ganze Zahl $\leq x$, wo $x \geq 1$ ist, eine Primzahl ist, so lautet die Antwort ohne weiteres
\[\frac{\pi(x)}{[x]};\]
mit der zu Anfang dieses Paragraphen gestellten Frage ohne Hinzufügung des $x$ meint man also natürlich, welches der Limes
\[\lim_{x=\infty} \frac{\pi(x)}{[x]}\]
ist, korrekter ausgedrückt: ob dieser Limes existiert und, wenn ja, welchen Wert er hat. Wegen
\[\lim_{x=\infty} \frac{[x]}{x} = 1\]
ist die Aufgabe identisch mit dem Problem, die Existenz des Limes \Pg{70}
\[\lim_{x=\infty} \frac{\pi(x)}{x}\]
mit etwaiger Wertbestimmung zu untersuchen.

Die Antwort gibt der

\textbf{Satz:} {\itshape Es ist
\[\pi(x) = o(x),\]
d. h.
\[\lim_{x=\infty} \frac{\pi(x)}{x} = 0.\]
\par}

\textbf{Beweis:} Es sei $\delta > 0$ gegeben; nach dem Satz des \Go{\Here-s-13}{§~13} gibt es ein $\varrho$ derart, daß, wenn $p_1, \cdots, p_{\varrho}$ die $\varrho$ ersten Primzahlen sind,
\FA{15-1}\[\prod\limits_{\nu=1}^{\varrho} \left(1 - \frac{1}{p_{\nu}}\right) < \frac{\delta}{2} \tag{1}\]
ist. Ich nehme $x > p_{\varrho}$ an; dann ist offenbar
\[\pi(x) \leq \varrho + B(x; p_1, p_2, \cdots, p_{\varrho});\]
denn die $\pi(x) - \varrho$ von $p_1, \cdots, p_{\varrho}$ verschiedenen Primzahlen $\leq x$ gehören sämtlich zu den $B(x; p_1, p_2, \cdots, p_{\varrho})$ Zahlen $\leq x$, welche weder durch $p_1, \cdots,$ noch durch $p_{\varrho}$ teilbar sind. Nach dem Satz des \Go{\Here-s-14}{§~14} ist also
\[\pi(x) \leq \varrho + [x] - \sum\limits_{\nu=1}^{\varrho} \left[\frac{x}{p_{\nu}}\right] + \sum\limits_{\substack{\nu, \nu'=1 \\ \nu < \nu'}}^{\varrho} \left[\frac{x}{p_{\nu}p_{\nu'}}\right] - \cdots + (-1)^{\varrho} \left[\frac{x}{p_1 \cdots p_{\varrho}}\right],\]
folglich, wenn ich alle $2^{\varrho}$ eckigen Klammern weglasse, was einen absolut genommen unterhalb $2^{\varrho}$ gelegenen Fehler verursacht,
\[\begin{aligned} \pi(x) &< \varrho + 2^{\varrho} + x - \sum\limits_{\nu=1}^{\varrho} \frac{x}{p_{\nu}} + \sum\limits_{\substack{\nu, \nu'=1 \\ \nu < \nu'}}^{\varrho} \frac{x}{p_{\nu}p_{\nu'}} - \cdots + (-1)^{\varrho} \frac{x}{p_1 \cdots p_{\varrho}} \\ &= \varrho + 2^{\varrho} + x \left(1 - \frac{1}{p_1}\right)\left(1 - \frac{1}{p_2}\right) \cdots \left(1 - \frac{1}{p_{\varrho}}\right) \\ &= \varrho + 2^{\varrho} + x \prod\limits_{\nu=1}^{\varrho} \left(1 - \frac{1}{p_{\nu}}\right), \end{aligned}\]
also wegen \FR{15-1}{(1)}
\[\pi(x) < \varrho + 2^{\varrho} + \frac{\delta}{2} x\]

Wird nun $\xi = \xi(\delta)$ so gewählt, daß
\[\xi > p_{\varrho}\]
\Pg{71}und
\[\varrho + 2^{\varrho} < \frac{\delta}{2}\xi\]
ist, so ist für alle $x \geq \xi$
\[\begin{aligned} \pi(x) &< \frac{\delta}{2}\xi + \frac{\delta}{2}x \\ &\leq \frac{\delta}{2}x + \frac{\delta}{2}x \\ &= \delta x, \\ \frac{\pi(x)}{x} &< \delta, \end{aligned}\]
womit die Behauptung
\[\lim_{x=\infty} \frac{\pi(x)}{x} = 0\]
bewiesen ist.

Auf dem Wege zu unserem fernen Ziel
\[\pi(x) \sim \frac{x}{\log x}\]
sind wir also schon so weit gelangt, daß wir wissen: $\pi(x)$ wird zwar mit $x$ unendlich, aber schwächer als $x$.

\setcounter{footnote}{0}\PaperStart{5}{4. Beweis, daß π(x) von der Größenordnung x/(log x) ist.}
\PartTitle{Viertes Kapitel.}{Beweis, daß $\pi(x)$ von der Größenordnung $\frac{x}{\log x}$ ist.}

\Sect{16}{§~16.\SourceMark{16}}{Hilfssatz über $T(x)$.}{§ 16. Hilfssatz über T(x).}

\textbf{Definition:} {\itshape Für alle $x > 0$ sei $T(x)$ durch eine der Gleichungen
\[\begin{aligned} T(x) &= \sum\limits_{n=1}^{x} \log n, \\ T(x) &= \log \prod\limits_{n=1}^{x} n, \\ T(x) &= \log([x]!) \end{aligned}\]
definiert.\par}

Für ganzzahlige $x > 0$ ist also insbesondere
\[T(x) = \log(x!).\]

\Pg{72}\textbf{Satz:} {\itshape Es ist
\[T(x) = x \log x - x + O(\log x).\]
\par}

\textbf{Beweis:} Es ist für $x \geq 1$ einerseits\footnote{Die folgenden Rechnungen sind auch für $1 \leq x < 2$ richtig, da alsdann nach Festsetzung $\sum\limits_{n=1}^{x-1}$ und $\sum\limits_{n=2}^{x}$ den Wert $0$ bedeutet.}
\FA{16-1}\[\begin{aligned} \sum\limits_{n=1}^{x} \log n &= \sum\limits_{n=1}^{x-1} \log n + \log[x] \\ &\leq \sum\limits_{n=1}^{x-1} \int\limits_{n}^{n+1} \log u\,du + \log[x] \\ &= \int\limits_{1}^{[x]} \log u\,du + \log[x] \\ &\leq \int\limits_{1}^{x} \log u\,du + \log x \\ &= x \log x - x + 1 + \log x \\ &= x \log x - x + O(\log x), \end{aligned} \tag{1}\]
andererseits
\FA{16-2}\[\begin{aligned} \sum\limits_{n=1}^{x} \log n &= \sum\limits_{n=2}^{x} \log n \\ &\geq \sum\limits_{n=2}^{x} \int\limits_{n-1}^{n} \log u\,du \\ &= \int\limits_{1}^{[x]} \log u\,du \\ &= \int\limits_{1}^{x} \log u\,du - \int\limits_{[x]}^{x} \log u\,du \\ &\geq \int\limits_{1}^{x} \log u\,du - \log x \\ &= x \log x - x + 1 - \log x \\ &= x \log x - x + O(\log x). \end{aligned} \tag{2}\]
Aus \FR{16-1}{(1)} und \FR{16-2}{(2)} zusammengenommen folgt die Behauptung
\[T(x) = x \log x - x + O(\log x).\]

\Pg{73}Von diesem Satze wird vorläufig nur die weniger scharfe Fassung
\[T(x) = x \log x + O(x)\]
zur Anwendung kommen.

\Sect{17}{§~17.\SourceMark{17}}{Einführung der Funktionen $\vartheta(x)$, $\psi(x)$ und grundlegende Identität.}{§ 17. Einführung der Funktionen ϑ(x), ψ(x) und grundlegende Identität.}

\textbf{Definition:} {\itshape Es sei\footnote{$\vartheta(x)$ war bereits in \Go{\Here-s-4}{§~4} so definiert.} für $x > 0$
\[\vartheta(x) = \sum\limits_{p \leq x} \log p\]
und $\psi(x)$ durch die von selbst abbrechende Reihe erklärt:
\[\begin{aligned} \psi(x) &= \vartheta(x) + \vartheta(\sqrt{x}) + \vartheta(\sqrt[3]{x}) + \cdots \\ &= \sum\limits_{m=1}^{\infty} \vartheta(\sqrt[m]{x}). \end{aligned}\]
\par}

Offenbar ist
\[\psi(x) = \sum\limits_{m=1}^{\left[\frac{\log x}{\log 2}\right]} \vartheta(\sqrt[m]{x});\]
denn
\[\sqrt[m]{x} \geq 2\]
erfordert, daß
\[\frac{1}{m} \log x \geq \log 2\]
ist.

Durch \Example{151}Vertauschung der Summationsfolge kann man für $x \geq 1$ auch schreiben:
\[\begin{aligned} \psi(x) &= \sum\limits_{m=1}^{\infty} \sum\limits_{p \leq \sqrt[m]{x}} \log p \\ &= \sum\limits_{p^m \leq x} \log p \\ &= \sum\limits_{p \leq x} \log p \sum\limits_{m \leq \frac{\log x}{\log p}} 1 \\ &= \sum\limits_{p \leq x} \log p \left[\frac{\log x}{\log p}\right]. \end{aligned}\]
\Pg{74}Also ist $\psi(x)$ für $x \geq 1$ offenbar der Logarithmus des \Example{71}kleinsten gemeinsamen \Example{152}Vielfachen aller ganzen positiven Zahlen bis $x$. Denn $p$ kommt in mindestens einer dieser Zahlen in $\left[\frac{\log x}{\log p}\right]$facher \Example{153}Vielfachheit vor, nämlich in der nicht oberhalb $x$ gelegenen Zahl
\[p^{\left[\frac{\log x}{\log p}\right]},\]
aber in keiner Zahl $\leq x$ mit größerer Vielfachheit, da
\[\begin{aligned} p^{\left[\frac{\log x}{\log p}\right]+1} &> p^{\frac{\log x}{\log p}} \\ &= x \end{aligned}\]
ist.

Trivial ist über $\vartheta(x)$ als obere Abschätzung
\[\vartheta(x) = O(x \log x),\]
da doch gewiß
\FA{17-1}\[\begin{aligned} \vartheta(x) &\leq \sum\limits_{p \leq x} \log x \\ &= \pi(x) \log x \\ &\leq x \log x \end{aligned} \tag{1}\]
ist. Nach dem Ergebnis des vorigen Kapitels kann gleich noch schärfer aus \FR{17-1}{(1)}
\[\vartheta(x) = o(x \log x)\]
geschlossen werden.

Daraus folgt für $\psi(x)$ dieselbe Abschätzung $o(x \log x)$ folgendermaßen: Da
\[\psi(x) = \vartheta(x) + \vartheta(\sqrt{x}) + \vartheta(\sqrt[3]{x}) + \cdots\]
nur $O(\log x)$ Glieder enthält, von denen jedes höchstens gleich dem vorangehenden ist, ist
\FA{17-2}\[\begin{aligned} \psi(x) &= \vartheta(x) + O(\log x\, \vartheta(\sqrt{x})) \\ &= o(x \log x) + o(\log x \cdot \sqrt{x} \log x) \\ &= o(x \log x). \end{aligned} \tag{2}\]

Zum Zwecke genauerer Abschätzungen schicke ich zunächst einige Hilfssätze voraus:

\textbf{Satz:} {\itshape Wenn $x$ und $k$ positiv sind, davon $k$ ganz, ist
\[\left[\frac{[x]}{k}\right] = \left[\frac{x}{k}\right].\]
\par}

\Pg{75}\textbf{Beweis:} Es hat $x$ jedenfalls die Form
\[x = g + \Theta,\]
wo $g$ ganz und
\[0 \leq \Theta < 1\]
ist; $g$ ist eben $[x]$, und die Behauptung lautet
\[\left[\frac{g}{k}\right] = \left[\frac{g + \Theta}{k}\right].\]
Dazu ist nur zu beweisen, daß keine ganze Zahl $y$ den Ungleichungen
\[\frac{g}{k} < y \leq \frac{g + \Theta}{k}\]
genügen kann. In der Tat wäre alsdann
\[\begin{gathered} \frac{g}{k} < y < \frac{g + 1}{k}, \\ g < ky < g + 1, \end{gathered}\]
was gewiß unmöglich ist.

\textbf{Satz:} {\itshape Es ist für alle $x > 0$
\FA{17-3}\[[x]! = \prod\limits_{p \leq x} p^{\left[\frac{x}{p}\right] + \left[\frac{x}{p^2}\right] + \left[\frac{x}{p^3}\right] + \cdots}. \tag{3}\]
\par}

Die Reihe im Exponenten bricht von selbst ab und hat für $x \geq 1$ genau
\[\left[\frac{\log x}{\log p}\right]\]
Glieder, da
\[\frac{x}{p^m} \geq 1\]
nur für
\[m \leq \frac{\log x}{\log p}\]
besteht.

Die Behauptung kann auch
\[\begin{aligned} [x]! &= \prod\limits_{p} p^{\left[\frac{x}{p}\right] + \left[\frac{x}{p^2}\right] + \cdots} \\ &= \prod\limits_{p} p^{\sum\limits_{m=1}^{\infty} \left[\frac{x}{p^m}\right]} \end{aligned}\]
geschrieben werden, wo nicht nur der Exponent eine (scheinbar) unendliche Reihe ist, sondern im Produkt $p$ alle Primzahlen durchläuft; für $p > x$ ist eben der Exponent von selbst $= 0$.

\Pg{76}\textbf{Beweis:} 1. Es sei $x$ ganz. Dann ist zunächst klar, daß bei der Zerlegung von
\[[x]! = x!\]
in Primfaktoren nur Primzahlen $p \leq x$ auftreten. Es fragt sich, wie oft $p$ vorkommt. Die Anzahl der Multipla $\leq x$ von $p$ ist $\left[\frac{x}{p}\right]$. Das ist aber noch nicht die gesuchte Anzahl; denn $p$ geht nicht in jedem Multiplum genau einmal auf. $p$ geht mindestens zweimal in den $\left[\frac{x}{p^2}\right]$ Multipla $\leq x$ von $p^2$ auf usf. Der Exponent von $p$ in \FR{17-3}{(3)}
\[\left[\frac{x}{p}\right] + \left[\frac{x}{p^2}\right] + \left[\frac{x}{p^3}\right] + \cdots\]
ist nun gleich der Anzahl der bis $x$ (inkl.) gelegenen Multipla von $p$ plus der Anzahl der Multipla $\leq x$ von $p^2$ plus $\cdots$. Wenn also eine Zahl bis $x$ durch $p^{\lambda}$, aber nicht durch $p^{\lambda+1}$ teilbar („genau $\lambda$ Male durch $p$ teilbar“) ist, so ist $p$ als Faktor von $x$\Sic{7} genau
\[1 + 1 + \cdots + 1\]
Male berücksichtigt, wo $\lambda$ die Anzahl der Einsen ist. Damit ist \FR{17-3}{(3)} für ganzzahliges $x$ bewiesen.

2. Für nicht ganzzahliges $x$ ist nach 1.
\[[x]! = \prod\limits_{p \leq [x]} p^{\left[\frac{[x]}{p}\right] + \left[\frac{[x]}{p^2}\right] + \cdots};\]
nach dem vorigen Satz können in den Exponenten die eckigen Klammern um $x$ weggelassen werden, da
\[\left[\frac{[x]}{p^m}\right] = \left[\frac{x}{p^m}\right]\]
ist; ferner ist der Multiplikationsbereich $p \leq [x]$ gewiß mit dem Bereich $p \leq x$ identisch. Damit ist der Satz allgemein bewiesen.

Eine für das weitere grundlegende Identität liefert der

\textbf{Satz:} {\itshape Für alle $x > 0$ ist
\[T(x) = \sum\limits_{n=1}^{[x]} \psi\left(\frac{x}{n}\right).\]
\par}

Diese Summe kann natürlich auch bis $n = \left[\frac{x}{2}\right]$ oder auch bis $n = \infty$ erstreckt werden, da für
\[n > \frac{x}{2}\]
\Pg{77}
\[\psi\left(\frac{x}{n}\right) = 0\]
ist.

\textbf{Beweis:} Aus \FR{17-3}{(3)} folgt
\FA{17-4}\[\begin{aligned} T(x) &= \log\,([x]!) \\ &= \log \prod\limits_{p \leq x} p^{\left[\frac{x}{p}\right] + \left[\frac{x}{p^2}\right] + \cdots} \\ &= \sum\limits_{p \leq x} \log p \left(\left[\frac{x}{p}\right] + \left[\frac{x}{p^2}\right] + \cdots\right) \end{aligned} \tag{4}\]
\FA{17-5}\[\begin{aligned}{}&= \sum\limits_{p \leq x} \log p \sum\limits_{m=1}^{\infty} \left[\frac{x}{p^m}\right] \\ &= \sum\limits_{m=1}^{\infty} \sum\limits_{p \leq x} \log p \left[\frac{x}{p^m}\right] \\ &= \sum\limits_{m=1}^{\infty} \sum\limits_{p \leq \sqrt[m]{x}} \log p \left[\frac{x}{p^m}\right]. \end{aligned} \tag{5}\]

Nun ist
\[\sum\limits_{p \leq \sqrt[m]{x}} \log p \left[\frac{x}{p^m}\right] = \sum\limits_{p \leq \sqrt[m]{x}} \log p (1 + 1 + \cdots + 1),\]
wo die Klammer so viele Einsen enthält, als es ganze positive Zahlen $\leq \frac{x}{p^m}$ gibt; man kann also schreiben:
\[\sum\limits_{p \leq \sqrt[m]{x}} \log p \left[\frac{x}{p^m}\right] = \sum\limits_{p \leq \sqrt[m]{x}} \log p \sum\limits_{n=1}^{\frac{x}{p^m}} 1\]
und erhält durch Vertauschung der Summationsfolge
\[\begin{aligned} \sum\limits_{p \leq \sqrt[m]{x}} \log p \left[\frac{x}{p^m}\right] &= \sum\limits_{n=1}^{x} \sum\limits_{p \leq \sqrt[m]{\frac{x}{n}}} \log p \\ &= \sum\limits_{n=1}^{x} \vartheta\left(\sqrt[m]{\frac{x}{n}}\right). \end{aligned}\]
Dies gibt, in \FR{17-5}{(5)} eingesetzt: \Pg{78}
\[\begin{aligned} T(x) &= \sum\limits_{m=1}^{\infty} \sum\limits_{n=1}^{x} \vartheta\left(\sqrt[m]{\frac{x}{n}}\right) \\ &= \sum\limits_{n=1}^{x} \sum\limits_{m=1}^{\infty} \vartheta\left(\sqrt[m]{\frac{x}{n}}\right) \\ &= \sum\limits_{n=1}^{x} \psi\left(\frac{x}{n}\right), \end{aligned}\]
was zu beweisen war.

\textbf{Beispiel:}
\[\begin{aligned} T(10) &= \log 2 + \log 3 + \log 4 + \log 5 + \log 6 + \log 7 + \log 8 + \log 9 + \log 10 \\ &= 8 \log 2 + 4 \log 3 + 2 \log 5 + \log 7, \\ \psi\left(\frac{10}{1}\right) &= \psi(10) \\ &= \vartheta(10) + \vartheta(\sqrt{10}) + \vartheta(\sqrt[3]{10}) \\ &= \vartheta(10) + \vartheta(3) + \vartheta(2) \\ &= \log 2 + \log 3 + \log 5 + \log 7 + \log 2 + \log 3 + \log 2 \\ &= 3 \log 2 + 2 \log 3 + \log 5 + \log 7, \\ \psi\left(\frac{10}{2}\right) &= \psi(5) \\ &= \vartheta(5) + \vartheta(\sqrt{5}) \\ &= \vartheta(5) + \vartheta(2) \\ &= \log 2 + \log 3 + \log 5 + \log 2 \\ &= 2 \log 2 + \log 3 + \log 5, \\ \psi\left(\frac{10}{3}\right) &= \psi(3) \\ &= \vartheta(3) \\ &= \log 2 + \log 3, \\ \psi\left(\frac{10}{4}\right) &= \psi(2) \\ &= \vartheta(2) \\ &= \log 2, \\ \psi\left(\frac{10}{5}\right) &= \psi(2) \\ &= \vartheta(2) \\ &= \log 2, \\ \sum\limits_{n=1}^{10} \psi\left(\frac{10}{n}\right) &= \sum\limits_{n=1}^{5} \psi\left(\frac{10}{n}\right) \\ &= 8 \log 2 + 4 \log 3 + 2 \log 5 + \log 7. \end{aligned}\]

\Sect{18}{\Pg{79}§~18.\SourceMark{18}}{Beweis, daß $\psi(x)$ und $\vartheta(x)$ die Größenordnung $x$ haben.}{§ 18. Beweis, daß ψ(x) und ϑ(x) die Größenordnung x haben.}

In diesem Paragraphen will ich zeigen, daß $\psi(x)$ im Sinne der Definition des \Go{\Here-s-12}{§~12} mit $x$ gleiche Größenordnung hat, ebenso $\vartheta(x)$; mit anderen Worten, daß
\[\begin{gathered} \psi(x) = O(x), \\ \vartheta(x) = O(x), \\ \frac{1}{\psi(x)} = O\left(\frac{1}{x}\right) \end{gathered}\]
und
\[\frac{1}{\vartheta(x)} = O\left(\frac{1}{x}\right)\]
ist; noch anders ausgedrückt, daß die Quotienten
\[\frac{\psi(x)}{x}\]
und
\[\frac{\vartheta(x)}{x}\]
von einer gewissen Stelle an oberhalb einer positiven und unterhalb einer endlichen Schranke liegen. Jene Stelle kann natürlich alsdann $= 2$ angenommen werden, da für jedes $\xi > 2$ auf der endlichen \Example{133}Strecke von $2$ bis $\xi$ die Quotienten gewiß zwischen zwei solchen Schranken liegen. Wegen
\[\vartheta(x) \leq \psi(x)\]
braucht übrigens die obere Abschätzung nur für $\psi(x)$, die untere nur für $\vartheta(x)$ bewiesen zu werden. Es ist aber bequemer, beides direkt für $\psi(x)$ zu beweisen; damit sind die Behauptungen für $\vartheta(x)$ auf Grund der Relation \Go{\Here-s-17}{§~17}, \FR{17-2}{(2)}
\[\begin{aligned} \psi(x) &= \vartheta(x) + O\left(\log x\, \vartheta(\sqrt{x})\right) \\ &= \vartheta(x) + O(\log x \cdot \sqrt{x} \log x) \\ &= \vartheta(x) + o(x), \\ \frac{\psi(x)}{x} &= \frac{\vartheta(x)}{x} + o(1) \end{aligned}\]
mitbewiesen.

Aus der Identität
\[T(x) = \sum\limits_{n=1}^{\infty} \psi\left(\frac{x}{n}\right)\]
\Pg{80}folgt nun für alle $x > 0$
\[T\left(\frac{x}{2}\right) = \sum\limits_{n=1}^{\infty} \psi\left(\frac{x}{2n}\right),\]
also
\[\begin{aligned}{}&T(x) - 2T\left(\frac{x}{2}\right) = \sum\limits_{n=1}^{\infty} \psi\left(\frac{x}{n}\right) - 2\sum\limits_{n=1}^{\infty} \psi\left(\frac{x}{2n}\right) \\ &= \left(\psi(x) + \psi\left(\frac{x}{2}\right) + \psi\left(\frac{x}{3}\right) + \cdots\right) - 2\left(\psi\left(\frac{x}{2}\right) + \psi\left(\frac{x}{4}\right) + \psi\left(\frac{x}{6}\right) + \cdots\right) \\ &= \psi(x) - \psi\left(\frac{x}{2}\right) + \psi\left(\frac{x}{3}\right) - \psi\left(\frac{x}{4}\right) + \cdots \\ &= \sum\limits_{n=1}^{\infty} (-1)^{n+1} \psi\left(\frac{x}{n}\right). \end{aligned}\]
In diesem Ausdruck haben die Glieder, so lange sie nicht $0$ sind, abwechselndes Vorzeichen und es ist absolut genommen jedes nicht größer als das vorangehende. Insbesondere ist
\[\begin{gathered} \psi\left(\frac{x}{3}\right) - \psi\left(\frac{x}{4}\right) \geq 0, \\ \psi\left(\frac{x}{5}\right) - \psi\left(\frac{x}{6}\right) \geq 0, \\ \dots; \end{gathered}\]
daher ist
\FA{18-1}\[0 \leq \psi(x) - \psi\left(\frac{x}{2}\right) \leq T(x) - 2T\left(\frac{x}{2}\right). \tag{1}\]
Wenn andererseits
\[\begin{gathered} -\psi\left(\frac{x}{2}\right) + \psi\left(\frac{x}{3}\right) \leq 0, \\ -\psi\left(\frac{x}{4}\right) + \psi\left(\frac{x}{5}\right) \leq 0, \\ \dots \end{gathered}\]
berücksichtigt wird, so ergibt sich
\FA{18-2}\[\psi(x) \geq T(x) - 2T\left(\frac{x}{2}\right). \tag{2}\]

Nach der im \Go{\Here-s-16}{§~16} bewiesenen Relation
\[T(x) = x \log x + O(x)\]
ist nun
\[\begin{aligned} T\left(\frac{x}{2}\right) &= \frac{x}{2} \log \frac{x}{2} + O\left(\frac{x}{2}\right) \\ &= \frac{x}{2} \log x - \frac{x}{2} \log 2 + O(x) \\ &= \frac{x}{2} \log x + O(x), \end{aligned}\]
\Pg{81}also
\[\begin{aligned} T(x) - 2T\left(\frac{x}{2}\right) &= x \log x + O(x) - 2\left(\frac{x}{2} \log x + O(x)\right) \\ &= O(x). \end{aligned}\]

\FR{18-1}{(1)} liefert also
\[\psi(x) - \psi\left(\frac{x}{2}\right) = O(x).\]
Der nicht negative Quotient
\[\frac{\psi(x) - \psi\left(\frac{x}{2}\right)}{x}\]
liegt also für alle $x > \xi$, wo $\xi > 2$ angenommen sei, unterhalb einer endlichen Schranke; da er für $2 \leq x \leq \xi$ gewiß unterhalb einer festen Schranke liegt und für $0 < x < 2$ gleich Null ist, gibt es ein $A$ derart, daß für alle $x > 0$
\[\frac{\psi(x) - \psi\left(\frac{x}{2}\right)}{x} < A,\]
\FA{18-3}\[\psi(x) - \psi\left(\frac{x}{2}\right) < Ax \tag{3}\]
ist. \FR{18-3}{(3)} liefert, wenn $\frac{x}{2}$ statt $x$ geschrieben wird, für alle $x > 0$
\[\psi\left(\frac{x}{2}\right) - \psi\left(\frac{x}{4}\right) < A\frac{x}{2},\]
dies weiter
\FA{18-4}\[\begin{gathered} \psi\left(\frac{x}{4}\right) - \psi\left(\frac{x}{8}\right) < A\frac{x}{4}, \\ \dots \\ \psi\left(\frac{x}{2^n}\right) - \psi\left(\frac{x}{2^{n+1}}\right) < A\frac{x}{2^n} \end{gathered} \tag{4}\]
bei jedem ganzen $n \geq 0$, alles für $x > 0$. Wird \FR{18-4}{(4)} über $n = 0, 1, 2, \cdots$ summiert, so ergibt sich
\[\begin{aligned} \psi(x) &= \sum\limits_{n=0}^{\infty} \left(\psi\left(\frac{x}{2^n}\right) - \psi\left(\frac{x}{2^{n+1}}\right)\right) \\ &< Ax \sum\limits_{n=0}^{\infty} \frac{1}{2^n} \\ &= 2Ax, \end{aligned}\]
womit
\FA{18-5}\[\psi(x) = O(x) \tag{5}\]
bewiesen ist.

\Pg{82}Um die untere Abschätzung von $\psi(x)$ zu erhalten, wird \FR{18-2}{(2)} benutzt werden; aber hier genügt für $T(x)$ nicht die Abschätzung
\[T(x) = x \log x + O(x),\]
sondern ich schreibe etwas genauer
\[T(x) = x \log x - x + o(x),\]
was ja auch in \Go{\Here-s-16}{§~16} reichlich bewiesen war, da
\[\log x = o(x)\]
ist. Das gibt
\FA{18-6}\[\begin{aligned} T(x) - 2T\left(\frac{x}{2}\right) &= x \log x - x + o(x) - 2\left(\frac{x}{2} \log \frac{x}{2} - \frac{x}{2} + o(x)\right) \\ &= x \log 2 + o(x), \end{aligned} \tag{6}\]
also nach \FR{18-2}{(2)}
\[\begin{aligned} \psi(x) &\geq x \log 2 + o(x), \\ \liminf\limits_{x=\infty} \frac{\psi(x)}{x} &\geq \log 2 \\ &> 0. \end{aligned}\]

Übrigens liefert \FR{18-6}{(6)} auch leicht als präzisere Fassung von \FR{18-5}{(5)} eine numerische obere Schranke für
\[\limsup\limits_{x=\infty} \frac{\psi(x)}{x}.\]
Denn wegen \FR{18-1}{(1)} und \FR{18-6}{(6)} ist nach Annahme von $\delta > 0$ von einem gewissen $\xi = \xi(\delta)$ an, d. h. für alle $x \geq \xi$
\[\psi(x) - \psi\left(\frac{x}{2}\right) < (\log 2 + \delta)x,\]
also für alle $x \geq \xi$ und alle ganzzahligen $n \geq 0$, bei denen
\[\frac{x}{2^n} \geq \xi\]
ist,
\[\psi\left(\frac{x}{2^n}\right) - \psi\left(\frac{x}{2^{n+1}}\right) < (\log 2 + \delta)\frac{x}{2^n},\]
d. h., wenn die ganze Zahl $m$ bei gegebenem $x \geq \xi$ durch
\[\frac{x}{2^m} \geq \xi > \frac{x}{2^{m+1}}\]
bestimmt ist, \Pg{83}
\[\begin{aligned} \psi(x) - \psi\left(\frac{x}{2^{m+1}}\right) &= \sum\limits_{n=0}^{m}\left(\psi\left(\frac{x}{2^n}\right) - \psi\left(\frac{x}{2^{n+1}}\right)\right) \\ &< (\log 2 + \delta)x\sum\limits_{n=0}^{m}\frac{1}{2^n} \\ &< 2(\log 2 + \delta)x, \\ \psi(x) &< 2(\log 2 + \delta)x + \psi\left(\frac{x}{2^{m+1}}\right) \\ &\leq 2(\log 2 + \delta)x + \psi(\xi). \end{aligned}\]
Daher ist
\[\limsup_{x=\infty}\frac{\psi(x)}{x} \leq 2(\log 2 + \delta)\]
für jedes $\delta > 0$, folglich
\[\limsup_{x=\infty}\frac{\psi(x)}{x} \leq 2\log 2.\]

Mit Rücksicht auf
\[\lim_{x=\infty}\frac{\psi(x) - \vartheta(x)}{x} = 0\]
ist
\[\begin{gathered} \liminf_{x=\infty}\frac{\psi(x)}{x} = \liminf_{x=\infty}\frac{\vartheta(x)}{x}, \\ \limsup_{x=\infty}\frac{\psi(x)}{x} = \limsup_{x=\infty}\frac{\vartheta(x)}{x}, \end{gathered}\]
und wir haben also auch gefunden:
\[\liminf_{x=\infty}\frac{\vartheta(x)}{x} \geq \log 2\]
und
\[\limsup_{x=\infty}\frac{\vartheta(x)}{x} \leq 2\log 2.\]

\Sect{19}{§~19.\SourceMark{19}}{Beweis, daß die Quotienten $\frac{\pi(x)\log x}{x}$ und $\frac{\vartheta(x)}{x}$ dieselben Unbestimmtheitsgrenzen haben.}{§ 19. Beweis, daß die Quotienten π(x)log x/x und ϑ(x)/x dieselben Unbestimmtheitsgrenzen haben.}

\textbf{Satz:}
\[\frac{\pi(x)\log x}{x} - \frac{\vartheta(x)}{x} = O\left(\frac{1}{\log x}\right).\]

\textbf{Vorbemerkung:} Dieser Satz besagt insbesondere, daß
\[\frac{\pi(x)\log x}{x} - \frac{\vartheta(x)}{x} = o(1),\]
\Pg{84}d. h.
\[\lim_{x=\infty}\left(\frac{\pi(x)\log x}{x} - \frac{\vartheta(x)}{x}\right) = 0\]
ist, folglich
\[\begin{gathered} \liminf_{x=\infty}\frac{\pi(x)\log x}{x} = \liminf_{x=\infty}\frac{\vartheta(x)}{x}, \\ \limsup_{x=\infty}\frac{\pi(x)\log x}{x} = \limsup_{x=\infty}\frac{\vartheta(x)}{x}, \end{gathered}\]
womit die Überschrift dieses Paragraphen gerechtfertigt ist. Nach dem Resultat des \Go{\Here-s-18}{vorigen Paragraphen} ist also
\[\begin{aligned} \limsup_{x=\infty}\frac{\pi(x)\log x}{x} &\leq 2\log 2 \\ &< \infty, \\ \liminf_{x=\infty}\frac{\pi(x)\log x}{x} &\geq \log 2 \\ &> 0, \end{aligned}\]
wie im Titel dieses Kapitels angekündigt wurde.

\textbf{Beweis:} Ich wende das wichtige, von Abel zuerst mit Erfolg bei Abschätzungen benutzte Hilfsmittel der \Example{100}partiellen Summation an, welches in der Identität
\[\sum\limits_{n=v}^{w}(a_n - a_{n-1})b_n = \sum\limits_{n=v}^{w}a_n(b_n - b_{n+1}) - a_{v-1}b_v + a_w b_{w+1}\]
($v$, $w$ ganz, $w \geq v$) besteht. Damit ergibt sich für $x > 1$
\[\begin{aligned} \pi(x) &= \sum\limits_{p \leq x} 1 \\ &= \sum\limits_{n=2}^{x}\frac{\vartheta(n) - \vartheta(n-1)}{\log n} \\ &= \sum\limits_{n=2}^{x}\vartheta(n)\left(\frac{1}{\log n} - \frac{1}{\log(n+1)}\right) + \frac{\vartheta(x)}{\log([x]+1)} \\ &= \sum\limits_{n=2}^{x}\vartheta(n)\frac{\log\left(1 + \frac{1}{n}\right)}{\log n\log(n+1)} + \frac{\vartheta(x)}{\log x} + \vartheta(x)\left(\frac{1}{\log([x]+1)} - \frac{1}{\log x}\right), \\ \left|\pi(x) - \frac{\vartheta(x)}{\log x}\right| &\leq \sum\limits_{n=2}^{x}\vartheta(n)\frac{\frac{1}{n}}{\log^2 n} + \vartheta(x)\left(\frac{1}{\log x} - \frac{1}{\log(x+1)}\right), \end{aligned}\]
also wegen
\[\vartheta(x) = O(x)\]
\Pg{85}
\[\begin{aligned} \pi(x) - \frac{\vartheta(x)}{\log x} &= O\sum\limits_{n=2}^{x}\frac{1}{\log^2 n} + O\left(x \cdot \frac{\log\left(1 + \frac{1}{x}\right)}{\log^2 x}\right) \\ &= O\left(\frac{1}{\log^2 2} + \int\limits_{2}^{[x]}\frac{du}{\log^2 u}\right) + O\left(x \cdot \frac{\frac{1}{x}}{\log^2 x}\right) \\ &= O(1) + O\int\limits_{2}^{x}\frac{du}{\log^2 u} \\ &= O(1) + O\int\limits_{2}^{\sqrt{x}}\frac{du}{\log^2 u} + O\int\limits_{\sqrt{x}}^{x}\frac{du}{\log^2 u} \\ &= O(1) + O\left(\frac{\sqrt{x}}{\log^2 2}\right) + O\left(\frac{x}{\log^2(\sqrt{x})}\right) \\ &= O\left(\frac{x}{\log^2 x}\right), \end{aligned}\]
und, wenn dies mit $\frac{\log x}{x}$ multipliziert wird,
\[\frac{\pi(x)\log x}{x} - \frac{\vartheta(x)}{x} = O\left(\frac{1}{\log x}\right).\]

\Sect{20}{§~20.\SourceMark{20}}{Folgerungen über die Primzahlmenge zwischen $x$ und $(1 + \varepsilon)x$.}{§ 20. Folgerungen über die Primzahlmenge zwischen x und (1 + ε)x.}

Es sei $x > 0$, $\varepsilon > 0$. Dann ist die Anzahl der Primzahlen zwischen $x$ (exkl.) und $(1 + \varepsilon)x$ (inkl.)
\[\pi((1 + \varepsilon)x) - \pi(x).\]
Nach dem im \Go{\Here-s-19}{§~19} erzielten Ergebnis
\[\log 2 \leq \liminf_{x=\infty}\frac{\pi(x)\log x}{x} \leq \limsup_{x=\infty}\frac{\pi(x)\log x}{x} \leq 2\log 2\]
ist bei gegebenem $\delta > 0$ für alle $x \geq \xi = \xi(\delta)$
\[(\log 2 - \delta)\frac{x}{\log x} < \pi(x) < (2\log 2 + \delta)\frac{x}{\log x},\]
folglich für $x \geq \xi$
\[\pi((1 + \varepsilon)x) - \pi(x) > (\log 2 - \delta)\frac{(1 + \varepsilon)x}{\log(1 + \varepsilon) + \log x} - (2\log 2 + \delta)\frac{x}{\log x}.\]
\Pg{86}Der Quotient der rechten Seite durch $\frac{x}{\log x}$ hat für $x = \infty$ den Limes
\[(\log 2 - \delta)(1 + \varepsilon) - (2\log 2 + \delta);\]
es ist daher bei jedem $\delta > 0$
\[\liminf_{x=\infty}\frac{\pi((1 + \varepsilon)x) - \pi(x)}{\frac{x}{\log x}} \geq (\log 2 - \delta)(1 + \varepsilon) - (2\log 2 + \delta);\]
folglich ist
\[\begin{aligned} \liminf_{x=\infty}\frac{\pi((1 + \varepsilon)x) - \pi(x)}{\frac{x}{\log x}} &\geq \log 2(1 + \varepsilon) - 2\log 2 \\ &= \log 2(\varepsilon - 1). \end{aligned}\]

Im Falle $\varepsilon > 1$ wächst also die Primzahlmenge zwischen $x$ und $(1 + \varepsilon)x$ mit $x$ ins Unendliche.

$\log 2$ ist in diesem Resultat ganz herausgefallen. Offenbar ist das Charakteristische: Weil für die Unbestimmtheitsgrenzen von
\FA{20-1}\[\frac{\pi(x)}{\frac{x}{\log x}} \tag{1}\]
zwei Schranken gefunden waren, deren Quotient 2 ist, ist die obige Tatsache
\[\lim_{x=\infty}\left(\pi((1 + \varepsilon)x) - \pi(x)\right) = \infty\]
für $\varepsilon + 1 > 2$, d. h. für alle $\varepsilon > 1$ bewiesen Dem Schrankenquotienten $\varkappa$ entsprechen alle $\varepsilon > \varkappa - 1$; in der Tat folgt aus
\[A \leq \liminf_{x=\infty}\frac{\pi(x)\log x}{x} \leq \limsup\frac{\pi(x)\log x}{x}\Sic{8} \leq \varkappa A\]
bei gegebenem $\delta > 0$ von einem gewissen $x$ an
\[\begin{gathered} (A - \delta)\frac{x}{\log x} < \pi(x) < (\varkappa A + \delta)\frac{x}{\log x}, \\ \pi((1 + \varepsilon)x) - \pi(x) > (A - \delta)\frac{(1 + \varepsilon)x}{\log(1 + \varepsilon) + \log x} - (\varkappa A + \delta)\frac{x}{\log x}, \\ \liminf_{x=\infty}\frac{\pi((1 + \varepsilon)x) - \pi(x)}{\frac{x}{\log x}} \geq (A - \delta)(1 + \varepsilon) - (\varkappa A + \delta), \end{gathered}\]
also
\[\begin{aligned} \liminf_{x=\infty}\frac{\pi((1 + \varepsilon)x) - \pi(x)}{\frac{x}{\log x}} &\geq A(1 + \varepsilon) - \varkappa A \\ &= A(1 + \varepsilon - \varkappa), \end{aligned}\]
so daß für $\varepsilon > \varkappa - 1$ diese untere Unbestimmtheitsgrenze positiv ist.

\Pg{87}Der Beweis des im \Go{\Here-s-4}{§~4} erwähnten Bertrandschen Postulats erfordert allerdings gerade für $\varepsilon = 1$ die Richtigkeit des soeben für alle $\varepsilon > 1$ bewiesenen Satzes, d. h. er erfordert für die Unbestimmtheitsgrenzen des Quotienten \FR{20-1}{(1)} Schranken, deren Quotient $< 2$ ist. Ich werde im nächsten Kapitel Schranken vom Quotienten $\frac{6}{5}$ herleiten und damit den Satz
\[\lim_{x = \infty} \bigl(\pi((1 + \varepsilon) x) - \pi(x)\bigr) = \infty\]
für alle $\varepsilon > \frac{1}{5}$ beweisen; dabei wird so gerechnet werden, daß sich auch ein nicht zu hohes $x$ ergibt, von dem an die Abschätzungen gelten, so daß das Bertrandsche Postulat für alle erforderlichen $x$ bewiesen werden wird.

\setcounter{footnote}{0}\PaperStart{6}{5. Verengerung der Schranken für den Quotienten π(x) : x/(log x).}
\PartTitle{Fünftes Kapitel.}{Verengerung der Schranken für den Quotienten $\pi(x) : \frac{x}{\log x}$.}

\Sect{21}{§~21.\SourceMark{21}}{Abschätzungen von $U(x)$.}{§ 21. Abschätzungen von U(x).}

In \Go{\Here-s-16}{§~16} war festgestellt, daß für alle (ganzen oder nicht ganzen) $x \geq 1$
\[T(x) \leq x \log x - x + 1 + \log x\]
und
\[T(x) \geq x \log x - x + 1 - \log x\]
ist A fortiori ist also für alle $x \geq 1$
\FA{21-1}\[T(x) = x \log x - x + \Theta(\log x + 1), \tag{1}\]
wo
\[\Theta = \Theta(x)\]
eine Größe bezeichnet, welche die Relation
\[|\Theta| \leq 1\]
erfüllt.

Diese Abschätzung werde auf die Funktion
\[U(x) = T(x) - T\left(\frac{x}{2}\right) - T\left(\frac{x}{3}\right) - T\left(\frac{x}{5}\right) + T\left(\frac{x}{30}\right)\]
angewendet, deren Zweck nachher ersichtlich sein wird. Für alle $x \geq 30$ ergibt sich nach \FR{21-1}{(1)}, da die fünf Argumente $x, \frac{x}{2}, \frac{x}{3}, \frac{x}{5}, \frac{x}{30}$ sämtlich $\geq 1$ sind, \Pg{88}
\[\begin{aligned} U(x) = {} & x \log x - \frac{x}{2} \log \frac{x}{2} - \frac{x}{3} \log \frac{x}{3} - \frac{x}{5} \log \frac{x}{5} + \frac{x}{30} \log \frac{x}{30} \\ & - x + \frac{x}{2} + \frac{x}{3} + \frac{x}{5} - \frac{x}{30} \\ & + \Theta_1 \left(\log x + 1 + \log \frac{x}{2} + 1 + \log \frac{x}{3} + 1 + \log \frac{x}{5} + 1 + \log \frac{x}{30} + 1\right), \end{aligned}\]
wo
\[|\Theta_1| \leq 1\]
ist, also wegen
\[\begin{aligned} 1 - \tfrac{1}{2} - \tfrac{1}{3} - \tfrac{1}{5} + \tfrac{1}{30} &= \frac{30 - 15 - 10 - 6 + 1}{30} \\ &= 0 \end{aligned}\]
\FA{21-2}\[\begin{aligned} U(x) &= x(\tfrac{1}{2} \log 2 + \tfrac{1}{3} \log 3 + \tfrac{1}{5} \log 5 - \tfrac{1}{30} \log 30) + 5\, \Theta_2 (\log x + 1) \\ &= ax + 5\, \Theta_2 (\log x + 1), \end{aligned} \tag{2}\]
wo $a$ die Konstante
\[\log \frac{2^{\frac{1}{2}}\, 3^{\frac{1}{3}}\, 5^{\frac{1}{5}}}{30^{\frac{1}{30}}} = 0{,}92129 \cdots\]
bezeichnet und
\[|\Theta_2| \leq 1\]
ist.

Für die asymptotische Folgerung
\[\lim_{x = \infty} \bigl(\pi((1 + \varepsilon)x) - \pi(x)\bigr) = \infty \qquad (\varepsilon > \tfrac{1}{5})\]
wird es übrigens nachher auf den Wert von $a$ gar nicht ankommen, und, wenn ich hier nur diesen Zweck im Auge hätte, so würde auch die Abschätzung
\[U(x) = ax + o(x)\]
statt \FR{21-2}{(2)} genügen.

\FR{21-2}{(2)} war für alle $x \geq 30$ bewiesen; ich behaupte, daß es bereits für $x \geq 1$ gilt. Auf dem Wege zu \FR{21-2}{(2)} war für
\[y = x, \frac{x}{2}, \frac{x}{3}, \frac{x}{5}, \frac{x}{30}\]
die Relation
\FA{21-3}\[|T(y) - (y \log y - y)| \leq \log y + 1 \tag{3}\]
verwendet, aber nur, um aus ihr die Folgerung
\FA{21-4}\[|T(y) - (y \log y - y)| \leq \log x + 1 \tag{4}\]
zu ziehen. Diese Abschätzung \FR{21-4}{(4)} bleibt aber (bei den genannten fünf Werten von $y$) für $1 \leq x < 30$ gültig. Denn, soweit dabei $y \geq 1$ ist, ist sogar \FR{21-3}{(3)} gültig; soweit $y < 1$ ist, ist wegen \Pg{89}
\[\begin{aligned} \frac{d}{dy}(y - y \log y) &= - \log y \\ &> 0 \end{aligned}\]
\[\begin{aligned} |T(y) - (y \log y - y)| &= y - y \log y \\ &< 1 - 1 \log 1 \\ &= 1 \\ &\leq \log x + 1. \end{aligned}\]

Das Resultat dieses Paragraphen lautet also: Für alle $x \geq 1$ ist
\[ax - 5(\log x + 1) \leq U(x) \leq ax + 5(\log x + 1).\]

\Sect{22}{§~22.\SourceMark{22}}{Beweis des Bertrandschen Postulats.}{§ 22. Beweis des Bertrandschen Postulats.}

Nach der grundlegenden Identität des \Go{\Here-s-17}{§~17}
\[T(x) = \sum\limits_{n=1}^{\infty} \psi\left(\frac{x}{n}\right)\]
ist
\FA{22-1}\[\begin{aligned} U(x) &= T(x) - T\left(\frac{x}{2}\right) - T\left(\frac{x}{3}\right) - T\left(\frac{x}{5}\right) + T\left(\frac{x}{30}\right) \\ &= \sum\limits_{n=1}^{\infty} \psi\left(\frac{x}{n}\right) - \sum\limits_{n=1}^{\infty} \psi\left(\frac{x}{2n}\right) - \sum\limits_{n=1}^{\infty} \psi\left(\frac{x}{3n}\right) - \sum\limits_{n=1}^{\infty} \psi\left(\frac{x}{5n}\right) + \sum\limits_{n=1}^{\infty} \psi\left(\frac{x}{30n}\right) \\ &\left\{ \begin{aligned}{}&= \psi(x) - \psi\left(\frac{x}{6}\right) + \psi\left(\frac{x}{7}\right) - \psi\left(\frac{x}{10}\right) + \psi\left(\frac{x}{11}\right) - \psi\left(\frac{x}{12}\right) + \psi\left(\frac{x}{13}\right) - \psi\left(\frac{x}{15}\right) \\ &+ \psi\left(\frac{x}{17}\right) - \psi\left(\frac{x}{18}\right) + \psi\left(\frac{x}{19}\right) - \psi\left(\frac{x}{20}\right) + \psi\left(\frac{x}{23}\right) - \psi\left(\frac{x}{24}\right) + \psi\left(\frac{x}{29}\right) - \psi\left(\frac{x}{30}\right) + \cdots \end{aligned} \right. \\ &= \sum\limits_{n=1}^{\infty} c_n \psi\left(\frac{x}{n}\right), \end{aligned} \tag{1}\]
wo sich $c_n$ mit der Periode 30 wiederholt, d. h. das Glied $\psi\left(\frac{x}{n}\right)$ zum Koeffizienten hat:
\par\medskip{\centering \begin{tabular}{l|l} & wenn $n$, durch 30 geteilt, den Rest läßt: \\ $c_n = 1$ & 1, 7, 11, 13, 17, 19, 23, 29; \\ $c_n = 0$ & 2, 3, 4, 5, 8, 9, 14, 16, 21, 22, 25, 26, 27, 28; \\ $c_n = -1$ & 6, 10, 12, 15, 18, 20, 24, 30. \end{tabular}\par}\medskip\noindent In der Tat treten die zu der Zahl 30 teilerfremden Zahlen $n$ einmal auf (nur bei $T(x)$), die durch genau eine der Primzahlen 2, 3, 5 \Pg{90}teilbaren $1 - 1 = 0$mal, die durch genau zwei derselben teilbaren $1 - 2 = -1$mal $\Bigl($d. h. einmal mit dem Minuszeichen vor $\psi\left(\frac{x}{n}\right)\Bigr)$, die durch $2 \cdot 3 \cdot 5 = 30$ teilbaren $2 - 3 = -1$mal.

Da in der Reihe \FR{22-1}{(1)} die Vorzeichen der Glieder $\psi\left(\frac{x}{n}\right)$ abwechseln und der absolute Betrag jedes Gliedes höchstens gleich dem des vorangehenden ist, ergibt sich
\FA{22-2}\[\psi(x) \geq U(x) \tag{2}\]
und
\FA{22-3}\[\psi(x) - \psi\left(\frac{x}{6}\right) \leq U(x). \tag{3}\]

\FR{22-2}{(2)} liefert nach der Schlußformel des \Go{\Here-s-21}{vorigen Paragraphen} für alle $x \geq 1$
\FA{22-4}\[\psi(x) \geq ax - 5(\log x + 1), \tag{4}\]
\FR{22-3}{(3)} für alle $x \geq 1$
\FA{22-5}\[\psi(x) - \psi\left(\frac{x}{6}\right) \leq ax + 5(\log x + 1). \tag{5}\]

Aus \FR{22-5}{(5)} folgt für $x \geq 1$ und ganzes $n \geq 0$, so lange $\frac{x}{6^n} \geq 1$ ist,
\[\begin{aligned} \psi\left(\frac{x}{6^n}\right) - \psi\left(\frac{x}{6^{n+1}}\right) &\leq a \frac{x}{6^n} + 5\left(\log \frac{x}{6^n} + 1\right) \\ &\leq a \frac{x}{6^n} + 5(\log x + 1), \end{aligned}\]
also durch Summation über alle diese zu einem $x \geq 1$ gehörigen $n = 0, 1, \cdots, \left[\frac{\log x}{\log 6}\right]$
\FA{22-6}\[\begin{aligned} \psi(x) &= \sum\limits_{n=0}^{\frac{\log x}{\log 6}} \left(\psi\left(\frac{x}{6^n}\right) - \psi\left(\frac{x}{6^{n+1}}\right)\right) \\ &\leq ax \sum\limits_{n=0}^{\frac{\log x}{\log 6}} \frac{1}{6^n} + 5\left(\left[\frac{\log x}{\log 6}\right] + 1\right)(\log x + 1) \\ &< ax \sum\limits_{n=0}^{\infty} \frac{1}{6^n} + 5\left(\frac{\log x}{\log 6} + 1\right)(\log x + 1) \\ &= \tfrac{6}{5} ax + \left(\frac{5}{\log 6} \log x + 5\right)(\log x + 1) \\ &< \tfrac{6}{5} ax + (3 \log x + 5)(\log x + 1). \end{aligned} \tag{6}\]

\Pg{91}Mit \FR{22-4}{(4)} und \FR{22-6}{(6)} ist zunächst bewiesen:
\[\begin{aligned} \limsup_{x=\infty} \frac{\pi(x)\log x}{x} &= \limsup_{x=\infty} \frac{\psi(x)}{x} \\ &\leq \frac{6}{5}a, \\ \liminf_{x=\infty} \frac{\pi(x)\log x}{x} &= \liminf_{x=\infty} \frac{\psi(x)}{x} \\ &\geq a; \end{aligned}\]
für alle
\[\begin{aligned} \varepsilon &> \frac{6}{5} - 1 \\ &= \frac{1}{5} \end{aligned}\]
ist daher
\[\lim_{x=\infty} \left(\pi((1+\varepsilon)x) - \pi(x)\right) = \infty.\]

Für die Funktion $\vartheta(x)$ hat man einerseits wegen
\[\begin{gathered} \psi(x) - 2\psi(\sqrt{x}) = \vartheta(x) - \vartheta(\sqrt{x}) + \vartheta(\sqrt[3]{x}) - \vartheta(\sqrt[4]{x}) + \cdots \\ \vartheta(x) \geq \psi(x) - 2\psi(\sqrt{x}), \end{gathered}\]
andererseits
\[\vartheta(x) \leq \psi(x).\]
Also ergibt sich für alle $x \geq 1$ aus \FR{22-4}{(4)} und \FR{22-6}{(6)}
\[\begin{aligned} \vartheta(x) &> ax - 5(\log x + 1) - 2\left(\frac{6}{5}a\sqrt{x} + \left(\frac{3}{2}\log x + 5\right)\left(\frac{1}{2}\log x + 1\right)\right) \\ &= ax - \frac{12}{5}a\sqrt{x} - \frac{3}{2}\log^2 x - 13\log x - 15, \\ \vartheta(x) &< \frac{6}{5}ax + 3\log^2 x + 8\log x + 5. \end{aligned}\]

Folglich gilt für alle $x \geq \frac{3}{2}$ wegen
\[\begin{aligned} 2x - 2 &\geq 1, \\ \log(2x-2) &< \log(2x) \\ &< \log x + 0{,}7 \end{aligned}\]
die Abschätzung
\[\begin{aligned} \vartheta(2x-2) - \vartheta(x) &> a(2x-2) - \frac{12}{5}a\sqrt{2x-2} - \frac{3}{2}(\log x + 0{,}7)^2 \\ &\quad - 13(\log x + 0{,}7) - 15 - \frac{6}{5}ax - 3\log^2 x - 8\log x - 5 \\ &= \frac{4}{5}ax - \frac{12}{5}a\sqrt{2}\sqrt{x-1} - \frac{9}{2}\log^2 x - 23{,}1\log x - 29{,}835 - 2a \\ &> 0{,}8 \cdot 0{,}92x - \frac{12}{5} \cdot 0{,}93 \cdot \frac{3}{2}\sqrt{x} - \frac{9}{2}\log^2 x - 24\log x - 30 - 2 \\ &> 0{,}7x - 3{,}4\sqrt{x} - 4{,}5\log^2 x - 24\log x - 32. \end{aligned}\]
Diese rechte Seite ist für $x \geq 800$ positiv; denn mit Rücksicht auf
\[\log 800 < 7\]
\Pg{92}ist für $x = 800$ jener Ausdruck
\[\begin{aligned}{}&> 0{,}7 \cdot 800 - 3{,}4 \cdot 29 - 4{,}5 \cdot 49 - 24 \cdot 7 - 32 \\ &= 560 - 98{,}6 - 220{,}5 - 168 - 32 \\ &> 0, \end{aligned}\]
und für $x \geq 800$ ist seine Ableitung
\[\begin{aligned} 0{,}7 - \frac{1{,}7}{\sqrt{x}} - \frac{9\log x}{x} - \frac{24}{x} &\geq 0{,}7 - \frac{1{,}7}{\sqrt{800}} - \frac{9\log 800}{800} - \frac{24}{800} \\ &> 0{,}7 - \frac{1{,}7}{28} - \frac{9 \cdot 7}{800} - \frac{24}{800} \\ &> 0. \end{aligned}\]
Für alle $x \geq 800$ ist daher
\[\vartheta(2x-2) - \vartheta(x) > 0,\]
d. h. zwischen $x$ (exkl.) und $2x-2$ (inkl.) mindestens eine Primzahl gelegen. Man kann sehr schnell verifizieren, daß dies auch für $3\frac{1}{2} \leq x < 800$ wahr ist. Denn für $3\frac{1}{2} \leq x < 5$ leistet dies die Primzahl 5, und es sind die Primzahlen
\[5,\ 7,\ 11,\ 19,\ 31,\ 59,\ 113,\ 223,\ 443,\ 883\]
so beschaffen, daß jede kleiner als das um 2 verminderte Doppelte der vorangehenden ist. Also gibt es in jedem Intervall $x < y \leq 2x-2$, wo $x \geq 3\frac{1}{2}$ ist, mindestens eine Primzahl, womit das Bertrandsche Postulat bewiesen ist.

Nun ist ja $2x-2$ durch das zufällige Bedürfnis des Bertrandschen gruppentheoretischen Problems hereingekommen; wenn dafür $2x$ gesetzt wird, gilt das Ergebnis bereits von $x = 1$ an:

{\itshape Für alle $x \geq 1$ liegt zwischen $x$ (exkl.) und $2x$ (inkl.) mindestens eine Primzahl.\par}

Zugunsten dieses eleganten Wortlauts habe ich in den letzten zwei Paragraphen ausnahmsweise etwas numerisch, ohne die Zeichen $O$ und $o$, gerechnet.

\Sect{23}{§~23.\SourceMark{23}}{Weitere Verengerung der Schranken.}{§ 23. Weitere Verengerung der Schranken.}

Es ist nicht auffallend, daß man durch Benutzung längerer analoger Ausdrücke $U(x)$ an Stelle von
\[U(x) = T(x) - 2T\left(\frac{x}{2}\right)\]
des \Go{\Here-s-18}{§~18} oder an Stelle von
\[U(x) = T(x) - T\left(\frac{x}{2}\right) - T\left(\frac{x}{3}\right) - T\left(\frac{x}{5}\right) + T\left(\frac{x}{30}\right)\]
\Pg{93}des \Go{\Here-s-21}{§~21} zu noch schärferen Abschätzungen für die Unbestimmtheitsgrenzen von
\[\frac{\psi(x)}{x}\]
gelangen kann.

Ein solcher Ausdruck
\[\begin{aligned} U(x) &= a_1 T(x) + a_2 T\left(\frac{x}{2}\right) + a_3 T\left(\frac{x}{3}\right) + \cdots + a_m T\left(\frac{x}{m}\right) \\ &= \sum\limits_{d=1}^{m} a_d T\left(\frac{x}{d}\right) \end{aligned}\]
muß jedenfalls der Bedingung
\[\frac{a_1}{1} + \frac{a_2}{2} + \frac{a_3}{3} + \cdots + \frac{a_m}{m} = 0\]
genügen, damit er, wie erforderlich, $= O(x)$ ist. Es ist nun
\[\begin{aligned} U(x) &= \sum\limits_{d=1}^{m} a_d \sum\limits_{k=1}^{\infty} \psi\left(\frac{x}{kd}\right) \\ &= \sum\limits_{n=1}^{\infty} c_n \psi\left(\frac{x}{n}\right), \end{aligned}\]
wo
\[c_n = \sum a_d\]
ist und hierin $d$ alle diejenigen der Zahlen $\leq m$ durchläuft, welche in $n$ aufgehen. Daß dabei, wie in den bisherigen zwei Fällen, die von Null verschiedenen $c_n$ abwechselnd $+1$ und $-1$ sind, ist nicht einmal erforderlich; periodisch sind die $c_n$ jedenfalls, da für zwei Glieder
\[\psi\left(\frac{x}{n}\right), \quad \psi\left(\frac{x}{n'}\right),\]
bei welchen $n' - n$ durch $m!$ (oder auch nur durch das kleinste gemeinsame Vielfache von $1, 2, \cdots, m$) teilbar ist, die Gesamtheit der in $n$ bzw. $n'$ aufgehenden $d$ dieselbe, also
\[c_n = c_{n'}\]
ist.

Daß jenes Abwechseln der Vorzeichen nicht erforderlich ist, um Schranken für
\[\frac{\psi(x)}{x}\]
zu erhalten, lehrt schon das einfache Beispiel
\[\begin{aligned} U(x) &= T(x) - 3T\left(\frac{x}{3}\right) \\ &= \psi(x) + \psi\left(\frac{x}{2}\right) - 2\psi\left(\frac{x}{3}\right) + \psi\left(\frac{x}{4}\right) + \psi\left(\frac{x}{5}\right) - 2\psi\left(\frac{x}{6}\right) + \cdots. \end{aligned}\]
\Pg{94}Hier ist
\[\begin{aligned} U(x) &= x\log x - x + o(x) - 3\left(\frac{x}{3}\log\frac{x}{3} - \frac{x}{3} + o(x)\right) \\ &= x\log 3 + o(x), \end{aligned}\]
also offenbar einerseits
\[\begin{aligned} \psi(x) - \psi\left(\frac{x}{3}\right) &\leq U(x) \\ &\sim x\log 3, \end{aligned}\]
folglich
\[\begin{aligned} \psi(x) &\leq x\log 3 \sum\limits_{n=0}^{\infty} \frac{1}{3^n} + o(x) \\ &= \frac{3}{2}x\log 3 + o(x), \\ \limsup_{x=\infty} \frac{\psi(x)}{x} &\leq \frac{3}{2}\log 3, \end{aligned}\]
andererseits
\[\begin{aligned} \psi(x) + \psi\left(\frac{x}{2}\right) &\geq U(x) \\ &\sim x\log 3, \\ 2\psi(x) &\geq x\log 3 + o(x), \\ \liminf_{x=\infty} \frac{\psi(x)}{x} &\geq \frac{1}{2}\log 3. \end{aligned}\]

Natürlich liefert dies --- obendrein nach unten recht unscharf verwertete --- $U(x)$ nichts Neues zu unseren früheren Kenntnissen; es sollte nur das Wesen der Methode klar machen.

Übrigens bedarf man gar keines neuen $U(x)$, um die in \Go{\Here-s-22}{§~22} aus
\[U(x) = T(x) - T\left(\frac{x}{2}\right) - T\left(\frac{x}{3}\right) - T\left(\frac{x}{5}\right) + T\left(\frac{x}{30}\right)\]
erhaltenen Schranken zu verschärfen. Aus der damaligen Relation
\[\begin{aligned}{}&\psi(x) - \psi\left(\frac{x}{6}\right) + \psi\left(\frac{x}{7}\right) - \psi\left(\frac{x}{10}\right) + \psi\left(\frac{x}{11}\right) - \psi\left(\frac{x}{12}\right) + \psi\left(\frac{x}{13}\right) - \psi\left(\frac{x}{15}\right) \\ &\quad + \psi\left(\frac{x}{17}\right) - \psi\left(\frac{x}{18}\right) + \psi\left(\frac{x}{19}\right) - \psi\left(\frac{x}{20}\right) + \psi\left(\frac{x}{23}\right) - \psi\left(\frac{x}{24}\right) + \psi\left(\frac{x}{29}\right) \\ &\quad - \psi\left(\frac{x}{30}\right) + \cdots = ax + o(x) \end{aligned}\]
schließe ich nämlich jetzt z. B. so weiter:
\[\psi(x) - \psi\left(\frac{x}{6}\right) + \psi\left(\frac{x}{7}\right) - \psi\left(\frac{x}{10}\right) \leq ax + o(x),\]
\Pg{95}also unter Benutzung von
\[\begin{aligned} \psi(x) &\leq \tfrac{6}{5}ax + o(x), \\ \psi(x) &\geq ax + o(x) \end{aligned}\]
folgendermaßen:
\[\begin{aligned} \psi(x) - \psi\left(\frac{x}{6}\right) &\leq ax + o(x) - \psi\left(\frac{x}{7}\right) + \psi\left(\frac{x}{10}\right) \\ &\leq ax + o(x) - a\frac{x}{7} + \tfrac{6}{5}a\frac{x}{10} \\ &= \tfrac{171}{175}ax + o(x), \end{aligned}\]
folglich
\[\begin{aligned} \psi(x) &\leq \tfrac{171}{175} \cdot \tfrac{6}{5}ax + o(x), \\ \limsup\limits_{x=\infty} \frac{\psi(x)}{x} &\leq \tfrac{171}{175} \cdot \tfrac{6}{5}a, \end{aligned}\]
was besser als $\frac{6}{5}a$ ist.

Die Benutzung jener schärferen Kunstgriffe und jener längeren $U(x)$ führe ich hier nicht weiter aus, da man doch nicht auf diesem elementaren Wege das Ziel erreichen kann, die Abschätzungen der beiden Unbestimmtheitsgrenzen beliebig nahe aneinander zu bringen.

\setcounter{footnote}{0}\PaperStart{7}{6. Beweis, daß die Unbestimmtheitsgrenzen von π(x) : x/(log x) den Wert 1 einschließen.}
\PartTitle{Sechstes Kapitel.}{Beweis, daß die Unbestimmtheitsgrenzen von $\pi(x) : \frac{x}{\log x}$ den Wert 1 einschließen.}

\Sect{24}{§~24.\SourceMark{24}}{Beweis, daß die obere Unbestimmtheitsgrenze $\geq 1$ ist.}{§ 24. Beweis, daß die obere Unbestimmtheitsgrenze ≥1 ist.}

In diesem Kapitel werde ich beweisen, daß der Quotient
\[\frac{\pi(x)\log x}{x}\]
sich jedenfalls keiner von 1 verschiedenen Grenze nähern kann, genauer, daß er nicht von einer Stelle an dauernd $\leq 1 - \delta$ sein kann, wo $\delta$ fest und $> 0$ ist, und analog, daß er für kein $\delta > 0$ von einer gewissen Stelle an $\geq 1 + \delta$ sein kann.

In diesem Paragraphen werde ich ersteres beweisen, mit anderen Worten den

\textbf{Satz:}
\[\limsup\limits_{x=\infty} \frac{\pi(x)\log x}{x} \geq 1.\]

\Pg{96}\textbf{Beweis:} Statt dessen brauche ich nach \Go{\Here-s-18}{§§~18} und \Go{\Here-s-19}{19} nur zu beweisen, daß
\[\limsup\limits_{x=\infty} \frac{\psi(x)}{x} \geq 1\]
ist. D. h.: Aus den Annahmen
\[\begin{gathered} \delta > 0, \\ \psi(x) \leq (1 - \delta)x \end{gathered}\]
für alle $x \geq \xi$ soll ein Widerspruch entwickelt werden; $\xi$ darf $\geq 1$ angenommen werden.

Aus
\[T(x) = \sum\limits_{n=1}^{x} \psi\left(\frac{x}{n}\right)\]
folgt für alle $x \geq \xi$, da bei der Zerlegung
\[T(x) = \sum\limits_{n=1}^{\frac{x}{\xi}} \psi\left(\frac{x}{n}\right) + \sum\limits_{n=\frac{x}{\xi}+1}^{x} \psi\left(\frac{x}{n}\right)\]
in der ersten Summe
\[\begin{aligned} \frac{x}{n} &\geq \frac{x}{\left[\frac{x}{\xi}\right]} \\ &\geq \frac{x}{\frac{x}{\xi}} \\ &= \xi, \end{aligned}\]
in der zweiten
\[\begin{aligned} \frac{x}{n} &\leq \frac{x}{\left[\frac{x}{\xi}\right] + 1} \\ &< \frac{x}{\frac{x}{\xi}} \\ &= \xi \end{aligned}\]
ist,
\[\begin{aligned} T(x) &\leq \sum\limits_{n=1}^{\frac{x}{\xi}} (1 - \delta)\frac{x}{n} + \sum\limits_{n=\frac{x}{\xi}+1}^{x} \psi(\xi) \\ &\leq (1 - \delta)x \sum\limits_{n=1}^{\frac{x}{\xi}} \frac{1}{n} + \psi(\xi) \sum\limits_{n=1}^{x} 1 \end{aligned}\]
\Pg{97}
\[\begin{aligned}{}&\leq (1 - \delta)x \sum\limits_{n=1}^{x} \frac{1}{n} + x\psi(\xi) \\ &\leq (1 - \delta)x \left(1 + \int\limits_{1}^{x} \frac{du}{u}\right) + O(x) \\ &= (1 - \delta)x(1 + \log x) + O(x) \\ &\sim (1 - \delta)x \log x, \\ \limsup\limits_{x=\infty} \frac{T(x)}{x \log x} &\leq 1 - \delta \\ &< 1, \end{aligned}\]
was der in \Go{\Here-s-16}{§~16} bewiesenen Relation
\[T(x) \sim x \log x\]
widerspricht.

\Sect{25}{§~25.\SourceMark{25}}{Beweis, daß die untere Unbestimmtheitsgrenze $\leq 1$ ist.}{§ 25. Beweis, daß die untere Unbestimmtheitsgrenze ≤1 ist.}

\textbf{Satz:} {\itshape Es ist
\[\liminf\limits_{x=\infty} \frac{\pi(x)\log x}{x} \leq 1.\]
\par}

\textbf{Beweis:} Es sei
\[\delta > 0\]
und für alle $x \geq \xi$, wo $\xi \geq 1$ ist,
\[\psi(x) \geq (1 + \delta)x;\]
wenn daraus ein Widerspruch entwickelt wird, ist der Satz bewiesen.

Hier ergibt sich für alle $x \geq \xi$
\[\begin{aligned} T(x) &= \sum\limits_{n=1}^{\frac{x}{\xi}} \psi\left(\frac{x}{n}\right) + \sum\limits_{n=\frac{x}{\xi}+1}^{x} \psi\left(\frac{x}{n}\right) \\ &\geq \sum\limits_{n=1}^{\frac{x}{\xi}} \psi\left(\frac{x}{n}\right) \\ &\geq (1 + \delta)x \sum\limits_{n=1}^{\frac{x}{\xi}} \frac{1}{n} \end{aligned}\]
\Pg{98}
\[\begin{aligned}{}&\geq (1 + \delta)x \int\limits_{1}^{\left[\frac{x}{\xi}\right]+1} \frac{du}{u} \\ &> (1 + \delta)x \int\limits_{1}^{\frac{x}{\xi}} \frac{du}{u} \\ &= (1 + \delta)x \log \frac{x}{\xi} \\ &\sim (1 + \delta)x \log x, \\ \liminf\limits_{x=\infty} \frac{T(x)}{x \log x} &\geq 1 + \delta \\ &> 1, \end{aligned}\]
im Gegensatze zu
\[T(x) \sim x \log x.\]

\setcounter{footnote}{0}\PaperStart{8}{7. Über einige von den Primzahlen abhängende Summen.}
\PartTitle{Siebentes Kapitel.}{Über einige von den Primzahlen abhängende Summen.}

\Sect{26}{§~26.\SourceMark{26}}{Über die Summe $\sum\limits_{p \leq x} \frac{\log p}{p}$.}{§ 26. Über die Summe Σ log p/p.}

Aus der Identität (vgl. \Go{\Here-s-17}{§~17}, \FR{17-4}{(4)})
\[T(x) = \sum\limits_{p \leq x} \log p \left(\left[\frac{x}{p}\right] + \left[\frac{x}{p^2}\right] + \cdots\right)\]
folgt, da
\[\begin{aligned} \sum\limits_{p \leq x} \log p \left(\left[\frac{x}{p^2}\right] + \left[\frac{x}{p^3}\right] + \cdots\right) &\leq \sum\limits_{p \leq x} \log p \left(\frac{x}{p^2} + \frac{x}{p^3} + \cdots \text{ ad inf.}\right) \\ &= x \sum\limits_{p \leq x} \frac{\log p}{p(p - 1)} \end{aligned}\]
ist und die unendliche Reihe
\[\sum\limits_{p} \frac{\log p}{p(p - 1)}\]
\Pg{99}als Teil der Reihe
\[\sum\limits_{n=2}^{\infty}\frac{\log n}{n(n-1)}=\sum\limits_{n=2}^{\infty}O\left(\frac{\log n}{n^2}\right)\]
konvergiert,
\[T(x)=\sum\limits_{p\leq x}\log p\left[\frac{x}{p}\right]+O(x),\]
also mit Rücksicht auf
\[\begin{aligned}T(x)&=x\log x+O(x)\\ \sum\limits_{p\leq x}\log p\left[\frac{x}{p}\right]&=x\log x+O(x).\end{aligned}\]

Die Weglassung der eckigen Klammern links bewirkt einen Fehler
\[\begin{aligned}\leq\sum\limits_{p\leq x}\log p\cdot 1&=\vartheta(x)\\&=O(x);\end{aligned}\]
daher ist
\[\begin{aligned}\sum\limits_{p\leq x}\log p\,\frac{x}{p}+O(x)&=x\log x+O(x),\\ x\sum\limits_{p\leq x}\frac{\log p}{p}&=x\log x+O(x),\\ \sum\limits_{p\leq x}\frac{\log p}{p}&=\log x+O(1).\end{aligned}\]

\Sect{27}{§~27.\SourceMark{27}}{Hilfssatz.}{§ 27. Hilfssatz.}

\textbf{Satz}\footnote{Natürlich könnte in ihm statt 2 auch eine andere Zahl stehen.}: {\itshape Es sei $f(u)$ eine für $u\geq 2$ positive, niemals zunehmende Funktion, welche für $u=\infty$ den Grenzwert $0$ hat; dann existiert
\[\lim\limits_{x=\infty}\left(\sum\limits_{n=2}^{x}f(n)-\int\limits_{2}^{x}f(u)\,du\right)=A,\]
und es ist genauer
\[\sum\limits_{n=2}^{x}f(n)-\int\limits_{2}^{x}f(u)\,du=A+O(f(x)).\]
\par}

\Pg{100}\textbf{Beweis:} Es ist für $x\geq 2$
\[\begin{aligned}\sum\limits_{n=2}^{x}f(n)-\int\limits_{2}^{x}f(u)\,du&=\sum\limits_{n=2}^{x}\left(f(n)-\int\limits_{n}^{n+1}f(u)\,du\right)+\int\limits_{x}^{[x]+1}f(u)\,du\\&=\sum\limits_{n=2}^{x}\int\limits_{n}^{n+1}(f(n)-f(u))\,du+O(f(x));\end{aligned}\]
wegen
\[0\leq\int\limits_{n}^{n+1}(f(n)-f(u))\,du\leq f(n)-f(n+1)\]
konvergiert
\[\sum\limits_{n=2}^{\infty}\int\limits_{n}^{n+1}(f(n)-f(u))\,du=A\]
mit der \Example{124}Restabschätzung
\[\begin{aligned}\sum\limits_{n=2}^{x}\int\limits_{n}^{n+1}(f(n)-f(u))\,du&=A+O\sum\limits_{n=x+1}^{\infty}(f(n)-f(n+1))\\&=A+O(f([x]+1))\\&=A+O(f(x)),\end{aligned}\]
womit der Satz bewiesen ist.

Speziell für
\[f(u)=\frac{1}{u\log u}\]
ist also
\[\begin{aligned}\sum\limits_{n=2}^{x}\frac{1}{n\log n}&=\int\limits_{2}^{x}\frac{du}{u\log u}+A+O\left(\frac{1}{x\log x}\right)\\&=\log\log x+A_0+O\left(\frac{1}{x\log x}\right).\end{aligned}\]

\Sect{28}{§~28.\SourceMark{28}}{Über die Summe $\sum\limits_{p\leq x}\frac{1}{p}$.}{§ 28. Über die Summe Σ 1/p.}

Wenn
\[\begin{aligned}\sum\limits_{p\leq x}\frac{\log p}{p}&=R(x)\\&=\log x+r(x)\end{aligned}\]
gesetzt wird, wo nach \Go{\Here-s-26}{§~26}
\[r(x)=O(1)\]
\Pg{101}und speziell
\[r(1)=0\]
ist, ergibt sich für $x\geq 2$
\FA{28-1}\[\begin{aligned}\sum\limits_{p\leq x}\frac{1}{p}&=\sum\limits_{p\leq x}\frac{\log p}{p}\,\frac{1}{\log p}\\&=\sum\limits_{n=2}^{x}\frac{R(n)-R(n-1)}{\log n}\\&=\sum\limits_{n=2}^{x}\frac{\log n-\log(n-1)}{\log n}+\sum\limits_{n=2}^{x}\frac{r(n)-r(n-1)}{\log n}\\&=-\sum\limits_{n=2}^{x}\frac{\log\left(1-\frac{1}{n}\right)}{\log n}+\sum\limits_{n=2}^{x}r(n)\left(\frac{1}{\log n}-\frac{1}{\log(n+1)}\right)+\frac{r([x])}{\log([x]+1)}\\&=\sum\limits_{n=2}^{x}\frac{\frac{1}{n}}{\log n}+\sum\limits_{n=2}^{x}\frac{-\log\left(1-\frac{1}{n}\right)-\frac{1}{n}}{\log n}+\sum\limits_{n=2}^{x}\frac{r(n)\log\left(1+\frac{1}{n}\right)}{\log n\log(n+1)}+O\left(\frac{1}{\log x}\right).\end{aligned}\tag{1}\]

Wegen der für $n\geq 2$ gültigen Entwicklung
\[\begin{aligned}-\log\left(1-\frac{1}{n}\right)-\frac{1}{n}&=\frac{1}{2n^2}+\frac{1}{3n^3}+\cdots\\&\leq\frac{1}{n^2}+\frac{1}{n^3}+\cdots\\&=\frac{1}{n(n-1)}\\&=O\left(\frac{1}{n^2}\right)\end{aligned}\]
konvergiert
\[\sum\limits_{n=2}^{\infty}\frac{-\log\left(1-\frac{1}{n}\right)-\frac{1}{n}}{\log n}=A_1\]
mit der Restabschätzung
\[\begin{aligned}\sum\limits_{n=2}^{x}\frac{-\log\left(1-\frac{1}{n}\right)-\frac{1}{n}}{\log n}&=A_1+O\sum\limits_{n=x+1}^{\infty}\frac{1}{n^2\log n}\\&=A_1+O\left(\frac{1}{x^2\log x}\right)+O\int\limits_{x}^{\infty}\frac{du}{u^2\log u}\end{aligned}\]
\Pg{102}
\[\begin{aligned}{}&=A_1+O\left(\frac{1}{x^2\log x}\right)+O\left(\frac{1}{\log x}\int\limits_{x}^{\infty}\frac{du}{u^2}\right)\\&=A_1+O\left(\frac{1}{x\log x}\right);\end{aligned}\]
analog ist wegen
\[\begin{aligned}\frac{r(n)\log\left(1+\frac{1}{n}\right)}{\log n\log(n+1)}&=O\left(\frac{1}{n\log^2 n}\right)\\ \sum\limits_{n=2}^{\infty}\frac{r(n)\log\left(1+\frac{1}{n}\right)}{\log n\log(n+1)}&=A_2\end{aligned}\]
konvergent und
\[\begin{aligned}\sum\limits_{n=2}^{x}\frac{r(n)\log\left(1+\frac{1}{n}\right)}{\log n\log(n+1)}&=A_2+O\sum\limits_{n=x+1}^{\infty}\frac{1}{n\log^2 n}\\&=A_2+O\left(\frac{1}{x\log^2 x}\right)+O\int\limits_{x}^{\infty}\frac{du}{u\log^2 u}\\&=A_2+O\left(\frac{1}{\log x}\right).\end{aligned}\]

\FR{28-1}{(1)} liefert also
\[\sum\limits_{p\leq x}\frac{1}{p}=\sum\limits_{n=2}^{x}\frac{1}{n\log n}+A_1+A_2+O\left(\frac{1}{\log x}\right);\]
nach der Schlußformel des \Go{\Here-s-27}{vorigen Paragraphen} ist daher
\[\begin{aligned}\sum\limits_{p\leq x}\frac{1}{p}&=\log\log x+A_0+A_1+A_2+O\left(\frac{1}{\log x}\right)\\&=\log\log x+B+O\left(\frac{1}{\log x}\right).\end{aligned}\]

\OpenPart{part-2}{\Pg{103}Zweiter Teil.}{Anwendung der Dirichletschen Reihen mit reellen Variabeln.}{Zweiter Teil. Anwendung der Dirichletschen Reihen mit reellen Variabeln}

\setcounter{footnote}{0}\PaperStart{9}{8. Fundamentaleigenschaften der Dirichletschen Reihen.}
\PartTitle{Achtes Kapitel.}{Fundamentaleigenschaften der Dirichletschen Reihen.}

\Sect{29}{§~29.\SourceMark{29}}{Definition und \Example{77}Konvergenzgebiet.}{§ 29. Definition und Konvergenzgebiet.}

\textbf{Definition:} {\itshape Unter einer Dirichletschen Reihe versteht man eine unendliche Reihe der Gestalt
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s},\]
wo die $a_n$ konstante reelle Koeffizienten, $s$ eine reelle Variable ist.\par}

Eine solche Reihe kann überall konvergieren, wie z. B.
\[\sum\limits_{n=1}^{\infty} \frac{\frac{1}{n!}}{n^s};\]
in der Tat ist für jedes $s$
\[\begin{aligned} \lim_{n=\infty} \frac{\frac{1}{(n+1)!}}{(n+1)^s} : \frac{\frac{1}{n!}}{n^s} &= \lim_{n=\infty} \frac{1}{n+1} \frac{n^s}{(n+1)^s} \\ &= 0. \end{aligned}\]
Sie kann auch nirgends konvergieren, wie z. B.
\[\sum\limits_{n=1}^{\infty} \frac{n!}{n^s}\]
\Pg{104}wegen
\[\begin{aligned} \lim_{n=\infty} \frac{n!}{n^s} : \frac{(n+1)!}{(n+1)^s} &= \lim_{n=\infty} \frac{1}{n+1} \frac{(n+1)^s}{n^s} \\ &= 0. \end{aligned}\]

Abgesehen von diesen zwei extremen Fällen hat der \Example{76}Konvergenzbereich die durch den folgenden Satz beschriebene Gestalt:

\textbf{Satz:} {\itshape Wenn $f(s)$ weder überall noch nirgends konvergiert, so gibt es eine Zahl $\alpha$ derart, daß die Reihe für $s < \alpha$ divergiert, für $s > \alpha$ konvergiert.\par}

\textbf{Beweis:} Wenn $f(s)$ für ein $s = s_0$ konvergiert oder auch nur zwischen endlichen Schranken oszilliert, so läßt sich zunächst zeigen, daß sie für jedes größere $s$, d. h. für $s = s_0 + \varepsilon$, $\varepsilon > 0$, konvergiert. In der Tat ist, wenn
\[\sum\limits_{n=1}^{x} \frac{a_n}{n^{s_0}} = S(x)\]
gesetzt wird,
\[S(x) = O(1),\]
d. h. für alle $x$
\[|S(x)| < A,\]
folglich für ganze $v, w$ $(w \geq v \geq 1)$
\[\begin{aligned} \sum\limits_{n=v}^{w} \frac{a_n}{n^{s_0+\varepsilon}} &= \sum\limits_{n=v}^{w} \frac{S(n) - S(n-1)}{n^{\varepsilon}} \\ &= \sum\limits_{n=v}^{w} S(n) \left( \frac{1}{n^{\varepsilon}} - \frac{1}{(n+1)^{\varepsilon}} \right) - \frac{S(v-1)}{v^{\varepsilon}} + \frac{S(w)}{(w+1)^{\varepsilon}}, \\ \left| \sum\limits_{n=v}^{w} \frac{a_n}{n^{s_0+\varepsilon}} \right| &< A \sum\limits_{n=v}^{w} \left( \frac{1}{n^{\varepsilon}} - \frac{1}{(n+1)^{\varepsilon}} \right) + \frac{A}{v^{\varepsilon}} + \frac{A}{(w+1)^{\varepsilon}} \\ &= \frac{2A}{v^{\varepsilon}}; \end{aligned}\]
daher ist bei gegebenem $\delta > 0$ für $w \geq v \geq \xi = \xi(\delta)$
\[\left| \sum\limits_{n=v}^{w} \frac{a_n}{n^{s_0+\varepsilon}} \right| < \delta,\]
was die Konvergenz von $f(s_0 + \varepsilon)$ beweist.

\Pg{105}Ich teile nun alle reellen Zahlen in zwei Klassen:

I. diejenigen, für welche $f(s)$ divergiert,

II. diejenigen, für welche $f(s)$ konvergiert.

Nach dem eben Bewiesenen ist jede Zahl der ersten Klasse kleiner als jede Zahl der zweiten Klasse; nach Voraussetzung gibt es Zahlen in beiden Klassen. Also bestimmt der \Example{129}Schnitt eine Zahl $\alpha$ derart, daß $f(s)$ für $s < \alpha$ divergiert, für $s > \alpha$ konvergiert, womit der Satz bewiesen ist.

Für $s = \alpha$ selbst kann sowohl Divergenz als Konvergenz stattfinden, wie folgende zwei Beispiele zeigen:

1. Die Reihe
\FA{29-1}\[\sum\limits_{n=1}^{\infty} \frac{1}{n^s} \tag{1}\]
divergiert bekanntlich für $s \leq 1$ und konvergiert für $s > 1$. Ersteres (Fall $s \leq 1$) folgt am schnellsten aus der für ganzes $w \geq 1$ geltenden Abschätzung
\[\begin{aligned} \sum\limits_{n=1}^{w} \frac{1}{n^s} &\geq \sum\limits_{n=1}^{w} \frac{1}{n} \\ &> \int\limits_{1}^{w} \frac{du}{u} \\ &= \log w, \end{aligned}\]
letzteres (Fall $s > 1$) aus der für ganzes $w \geq 1$ gültigen Rechnung
\[\begin{aligned} \sum\limits_{n=1}^{w} \frac{1}{n^s} &\leq 1 + \int\limits_{1}^{w} \frac{du}{u^s} \\ &= 1 + \frac{1}{s-1} \left( 1 - \frac{1}{w^{s-1}} \right) \\ &< 1 + \frac{1}{s-1}. \end{aligned}\]

Die Summe \FR{29-1}{(1)} wird mit $\zeta(s)$ bezeichnet und ist also --- vorläufig --- eine Funktion (Zetafunktion) des reellen Argumentes $s > 1$.

2. Die Reihe
\[\sum\limits_{n=2}^{\infty} \frac{\frac{1}{\log^2 n}}{n^s} = \sum\limits_{n=2}^{\infty} \frac{1}{n^s \log^2 n}\]
\Pg{106}divergiert für $s < 1$, da dort ($w$ ganz und $\geq 2$)
\[\begin{aligned} \sum\limits_{n=2}^{w} \frac{1}{n^s \log^2 n} &> \int\limits_{2}^{w} \frac{du}{u^s \log^2 u} \\ &\geq \frac{1}{\log^2 w} \int\limits_{2}^{w} \frac{du}{u^s} \\ &= \frac{1}{\log^2 w} \frac{1}{1-s} (w^{1-s} - 2^{1-s}) \end{aligned}\]
ist; sie konvergiert für $s \geq 1$, da dort ($w$ ganz und $\geq 2$)
\[\begin{aligned} \sum\limits_{n=2}^{w} \frac{1}{n^s \log^2 n} &\leq \sum\limits_{n=2}^{w} \frac{1}{n \log^2 n} \\ &\leq \frac{1}{2 \log^2 2} + \int\limits_{2}^{w} \frac{du}{u \log^2 u} \\ &= \frac{1}{2 \log^2 2} + \left( \frac{1}{\log 2} - \frac{1}{\log w} \right) \\ &< \frac{1}{2 \log^2 2} + \frac{1}{\log 2} \end{aligned}\]
ist.

$\alpha$ heiße allgemein der Konvergenzpunkt der Dirichletschen Reihe; dabei mögen die beiden extremen Fälle $\alpha = -\infty$ (Konvergenz für alle $s$) und $\alpha = +\infty$ (Konvergenz für kein $s$) einbezogen werden.

\Sect{30}{§~30.\SourceMark{30}}{\Example{52}Gleichmäßige Konvergenz, Stetigkeit und \Example{25}Differentiierbarkeit der Dirichletschen Reihen.}{§ 30. Gleichmäßige Konvergenz, Stetigkeit und Differentiierbarkeit der Dirichletschen Reihen.}

\textbf{Satz:} {\itshape Wenn eine Dirichletsche Reihe
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
für $s = s_0$ konvergiert, so ist sie für alle $s > s_0$, d. h. für alle $s \geq s_0$ gleichmäßig konvergent.\par}

\textbf{Beweis:} Wenn
\[R(x) = \sum\limits_{n=x}^{\infty} \frac{a_n}{n^{s_0}}\]
\Pg{107}gesetzt wird, ist für $\varepsilon > 0$ und ganzes $v \geq 2$
\[\begin{aligned} \sum\limits_{n=v}^{\infty} \frac{a_n}{n^{s_0+\varepsilon}} &= \sum\limits_{n=v}^{\infty} \frac{R(n) - R(n+1)}{n^{\varepsilon}} \\ &= \sum\limits_{n=v}^{\infty} R(n) \left( \frac{1}{n^{\varepsilon}} - \frac{1}{(n-1)^{\varepsilon}} \right) + \frac{R(v)}{(v-1)^{\varepsilon}}. \end{aligned}\]
Nach Annahme von $\delta > 0$ ist für alle $n \geq \xi = \xi(\delta)$, wo $\xi \geq 2$ gewählt sei,
\[|R(n)| < \delta,\]
also für alle ganzen $v \geq \xi$
\[\begin{aligned} \left| \sum\limits_{n=v}^{\infty} \frac{a_n}{n^{s_0+\varepsilon}} \right| &< \delta \sum\limits_{n=v}^{\infty} \left( \frac{1}{(n-1)^{\varepsilon}} - \frac{1}{n^{\varepsilon}} \right) + \frac{\delta}{(v-1)^{\varepsilon}} \\ &= \frac{2\delta}{(v-1)^{\varepsilon}} \\ &\leq 2\delta, \end{aligned}\]
womit der Satz bewiesen ist.

Aus ihm folgt, daß eine für $s_0$ konvergente Dirichletsche Reihe für alle $s > s_0$ \Example{132}stetig ist und für $s = s_0$ nach rechts stetig. D. h. eine Dirichletsche Reihe ist stetig \Example{64}im Innern des Konvergenzbereiches, und, falls sie dort konvergiert, auch im Konvergenzpunkt nach rechts.

Hinter dem Hauptschluß beim Beweise des Fundamentalsatzes aus dem \Go{\Here-s-29}{§~29} steckt folgender allgemeiner Reihensatz, den es sich empfiehlt, jetzt besonders zu beweisen, um nicht immer denselben Schluß zu wiederholen:

\textbf{Satz:} {\itshape Wenn die Reihe mit reellen Gliedern
\[\sum\limits_{n=1}^{\infty} b_n\]
konvergiert oder auch nur zwischen endlichen Schranken oszilliert und die Zahlenfolge $c_n$ von einer gewissen Stelle $N$ an positiv ist, nicht zunimmt und zu Null strebt:
\[\begin{gathered} c_N \geq c_{N+1} \geq \cdots > 0, \\ \lim\limits_{n=\infty} c_n = 0, \end{gathered}\]
so konvergiert die Reihe
\[\sum\limits_{n=1}^{\infty} b_n c_n.\]
\par}

\Pg{108}\textbf{Beweis:} Wenn
\[\sum\limits_{n=1}^{x} b_n = B_x\]
gesetzt wird, wo also für alle $x$
\[|B_x| < B\]
ist, so ist für $w \geq v \geq N$ ($v$, $w$ ganz)
\[\begin{aligned} \sum\limits_{n=v}^{w} b_n c_n &= \sum\limits_{n=v}^{w} (B_n - B_{n-1}) c_n \\ &= \sum\limits_{n=v}^{w} B_n (c_n - c_{n+1}) - B_{v-1} c_v + B_w c_{w+1}, \\ \left| \sum\limits_{n=v}^{w} b_n c_n \right| &< B \sum\limits_{n=v}^{w} (c_n - c_{n+1}) + B c_v + B c_{w+1} \\ &= 2 B c_v, \end{aligned}\]
womit wegen
\[\lim\limits_{v=\infty} c_v = 0\]
der Satz bewiesen ist.

Er führt leicht zu dem

\textbf{Satz:} {\itshape Wenn
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
für $s_0$ konvergiert, so konvergiert
\[\sum\limits_{n=1}^{\infty} \frac{a_n \log n}{n^s}\]
für $s > s_0$.\par}

\textbf{Beweis:} Es ist
\[\frac{a_n \log n}{n^s} = \frac{a_n}{n^{s_0}} \frac{\log n}{n^{s-s_0}}.\]
Wird hierin
\[\begin{aligned} b_n &= \frac{a_n}{n^{s_0}}, \\ c_n &= \frac{\log n}{n^{s-s_0}} \end{aligned}\]
gesetzt, so sind die Voraussetzungen des vorigen Satzes für $s > s_0$ erfüllt; denn es ist einerseits
\[\lim\limits_{n=\infty} c_n = 0\]
\Pg{109}und andererseits nimmt $c_n$ von einer gewissen Stelle an beständig ab, da
\[\frac{d}{du} \frac{\log u}{u^{s-s_0}} = \frac{1}{u^{s-s_0+1}} - \frac{\log u \cdot (s-s_0)}{u^{s-s_0+1}}\]
für
\[u > e^{\frac{1}{s-s_0}}\]
negativ ist.

\textbf{Satz:} {\itshape Wenn
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
den Konvergenzpunkt $\alpha$ hat, wo $\alpha$ endlich oder $\alpha = -\infty$ ist, so ist $f(s)$ für $s > \alpha$ differentiierbar und dort
\[f'(s) = - \sum\limits_{n=1}^{\infty} \frac{a_n \log n}{n^s}.\]
\par}

\textbf{Beweis:} Die Reihe
\[\sum\limits_{n=1}^{\infty} \frac{a_n \log n}{n^s},\]
deren allgemeines Glied die Ableitung des allgemeinen Gliedes von $-f(s)$ ist, ist nach dem vorigen Satze für $s > s_0$ konvergent, wo $s_0$ irgend eine Zahl $> \alpha$ ist, d. h. für alle $s > \alpha$. Als Dirichletsche Reihe ist sie bei festem $\gamma > \alpha$ für alle $s \geq \gamma$ gleichmäßig konvergent. Daher ist $f(s)$ für alle $s > \alpha$ differentiierbar und dort
\[f'(s) = - \sum\limits_{n=1}^{\infty} \frac{a_n \log n}{n^s}.\]

Durch wiederholte Anwendung dieses Satzes ergibt sich, daß für $s > \alpha$ die Funktion $f(s)$ beliebig oft differentiierbar und
\[f^{(\nu)}(s) = (-1)^{\nu} \sum\limits_{n=1}^{\infty} \frac{a_n \log^{\nu} n}{n^s} \qquad (\nu = 1, 2, \ldots)\]
ist.

\textbf{Beispiel:} Die Reihe
\[\begin{aligned} f(s) &= 1 - \frac{1}{2^s} + \frac{1}{3^s} - \frac{1}{4^s} + \cdots \\ &= \sum\limits_{n=1}^{\infty} \frac{(-1)^{n+1}}{n^s} \end{aligned}\]
\Pg{110}ist für $s > 0$ konvergent, da die Glieder abwechselndes Vorzeichen haben und dem absoluten Betrage nach monoton zu Null abnehmen; also existiert $f^{(\nu)}(s)(\nu = 1, 2, \cdots)$ für $s > 0$, ist stetig und durch die Reihe darstellbar
\[f^{(\nu)}(s) = (-1)^{\nu} \sum\limits_{n=1}^{\infty} \frac{(-1)^{n+1} \log^{\nu} n}{n^s}.\]

Insbesondere ist also für zu 1 abnehmendes $s$
\[\lim\limits_{s=1} f^{(\nu)}(s)\]
vorhanden. Nun ist für $s > 1$ wegen der absoluten Konvergenz
\[\begin{aligned} \left(1 - \frac{2}{2^s}\right) \zeta(s) &= \left(1 - \frac{2}{2^s}\right) \left(1 + \frac{1}{2^s} + \frac{1}{3^s} + \frac{1}{4^s} + \cdots \right) \\ &\begin{array}{llllllll} = & 1 & + \frac{1}{2^s} & + \frac{1}{3^s} & + \frac{1}{4^s} & + \frac{1}{5^s} & + \frac{1}{6^s} & + \cdots \\ & & - \frac{2}{2^s} & & - \frac{2}{4^s} & & - \frac{2}{6^s} & - \cdots \\ = & 1 & - \frac{1}{2^s} & + \frac{1}{3^s} & - \frac{1}{4^s} & + \frac{1}{5^s} & - \frac{1}{6^s} & + \cdots \end{array} \\ &= f(s). \end{aligned}\]
Also existiert für jedes $\nu = 1, 2, \cdots$ bei zu 1 abnehmendem $s$
\[\lim\limits_{s=1} \frac{d^{\nu} \left\{ \left(1 - \frac{2}{2^s}\right) \zeta(s) \right\}}{ds^{\nu}},\]
was ich bald anwenden werde.

Ich will es gleich noch anders formulieren. Die Funktion
\[\begin{aligned} g(s) &= \frac{1 - \frac{2}{2^s}}{s-1} \\ &= \frac{1 - 2^{1-s}}{s-1} \end{aligned}\]
ist für alle $s \gtrless 1$ definiert, $\neq 0$, stetig und beliebig oft differentiierbar. Für alle diese $s \gtrless 1$ ist
\[\begin{aligned} g(s) &= \frac{1 - e^{-(s-1)\log 2}}{s-1} \\ &= \log 2 - \frac{\log^2 2}{2!} (s-1) + \cdots. \end{aligned}\]
Wird
\[g(1) = \log 2\]
\Pg{111}definiert, so ist $g(s)$ für alle reellen $s$ definiert, $\neq 0$, stetig und beliebig oft differentiierbar. Also ist auch die Funktion
\[h(s) = \frac{f(s)}{g(s)},\]
die für $s > 1$ den Wert
\[(s - 1)\zeta(s)\]
hat, für $s > 0$ definiert, stetig und beliebig oft differentiierbar.

\Sect{31}{§~31.\SourceMark{31}}{Über die Beziehungen zwischen den Werten einer Dirichletschen Reihe und der \Example{135}summatorischen Funktion ihrer Koeffizienten.}{§ 31. Über die Beziehungen zwischen den Werten einer Dirichletschen Reihe und der summatorischen Funktion ihrer Koeffizienten.}

Zusammen mit einer Dirichletschen Reihe
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
betrachten wir stets die Summe
\[S(x) = \sum\limits_{n=1}^{x} a_n,\]
welche für alle $x \geq 1$ die Summe ihrer ersten $[x]$ Koeffizienten darstellt.

Hierüber besteht zunächst folgender

\textbf{Satz:} {\itshape Wenn
\FA{31-1}\[\lim\limits_{x=\infty} \frac{S(x)}{x} = A \tag{1}\]
ist, so konvergiert
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
für $s > 1$, und für zu $1$ abnehmendes $s$ ist
\FA{31-2}\[\lim\limits_{s=1} (s - 1) f(s) = A. \tag{2}\]
\par}

Aus der Existenz des Grenzwertes \FR{31-1}{(1)} soll also die des Grenzwertes \FR{31-2}{(2)} erschlossen und überdies festgestellt werden, daß beide einander gleich sind. Natürlich ist es dasselbe, ob man \FR{31-1}{(1)} für ganzzahliges $x$ oder für stetig ins Unendliche wachsendes $x$ ausspricht.

\Pg{112}\textbf{Beweis:} 1. Es werde zunächst der Spezialfall
\[\begin{gathered} a_n = 1, \\ f(s) = \zeta(s) \end{gathered}\]
behandelt, in welchem offenbar die Voraussetzung \FR{31-1}{(1)} mit
\[A = 1\]
erfüllt ist und $f(s)$ für $s > 1$ konvergiert. Für $s > 1$ ergibt sich
\[\begin{gathered} \begin{aligned} \frac{1}{s-1} &= \int\limits_{1}^{\infty} \frac{du}{u^s} \\ &< \sum\limits_{n=1}^{\infty} \frac{1}{n^s} \\ &= \zeta(s) \\ &< 1 + \int\limits_{1}^{\infty} \frac{du}{u^s} \\ &= 1 + \frac{1}{s-1} \\ &= \frac{s}{s-1}, \end{aligned} \\ 1 < (s - 1)\zeta(s) < s \end{gathered}\]
und damit die Richtigkeit der Behauptung
\[\lim\limits_{s=1} (s - 1)\zeta(s) = 1.\]

2. Im allgemeinen Fall folgt zunächst für ganze $v$, $w$ $(1 \leq v \leq w)$ aus
\[\begin{aligned} \sum\limits_{n=v}^{w} \frac{a_n}{n^s} &= \sum\limits_{n=v}^{w} \frac{S(n) - S(n-1)}{n^s} \\ &= \sum\limits_{n=v}^{w} S(n) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) - \frac{S(v-1)}{v^s} + \frac{S(w)}{(w+1)^s}, \end{aligned}\]
da für alle $n$ nach \FR{31-1}{(1)}
\[|S(n)| < Bn\]
ist, \Pg{113}
\[\begin{aligned} \left| \sum\limits_{n=v}^{w} \frac{a_n}{n^s} \right| &< B \sum\limits_{n=v}^{w} n \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) + \frac{B \cdot (v-1)}{v^s} + \frac{Bw}{(w+1)^s} \\ &= B \sum\limits_{n=v}^{w} \frac{1}{n^s} (n - (n-1)) + \frac{2B \cdot (v-1)}{v^s} \\ &< B \sum\limits_{n=v}^{w} \frac{1}{n^s} + \frac{2B}{v^{s-1}}; \end{aligned}\]
wegen der Konvergenz von
\[\zeta(s) = \sum\limits_{n=1}^{\infty} \frac{1}{n^s}\]
für $s > 1$ ist also $f(s)$ für $s > 1$ konvergent.

Weiter ergibt sich, da nach Annahme von $\delta > 0$ für alle $n \geq N = N(\delta)$
\[|S(n) - An| < \delta n\]
ist, für $s > 1$
\[\begin{gathered} \begin{aligned} \sum\limits_{n=N+1}^{\infty} \frac{a_n - A}{n^s} &= \sum\limits_{n=N+1}^{\infty} \frac{(S(n) - An) - (S(n-1) - A \cdot (n-1))}{n^s} \\ &= \sum\limits_{n=N+1}^{\infty} (S(n) - An) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) - \frac{S(N) - AN}{(N+1)^s}, \end{aligned} \\ \begin{aligned} \left| \sum\limits_{n=N+1}^{\infty} \frac{a_n}{n^s} - A \sum\limits_{n=N+1}^{\infty} \frac{1}{n^s} \right| &< \delta \sum\limits_{n=N+1}^{\infty} n \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) + \frac{\delta N}{(N+1)^s} \\ &= \delta \sum\limits_{n=N+1}^{\infty} \frac{1}{n^s} (n - (n-1)) + \frac{2\delta N}{(N+1)^s} \\ &< \delta \sum\limits_{n=N+1}^{\infty} \frac{1}{n^s} + \frac{2\delta}{(N+1)^{s-1}} \\ &< \delta \zeta(s) + 2\delta, \end{aligned} \\ \left| (s-1) \left( \sum\limits_{n=N+1}^{\infty} \frac{a_n}{n^s} - A \sum\limits_{n=N+1}^{\infty} \frac{1}{n^s} \right) \right| < \delta (s-1) \zeta(s) + 2\delta (s-1), \end{gathered}\]
\Pg{114}
\[\begin{aligned} \left| (s-1) \left( \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s} - A \sum\limits_{n=1}^{\infty} \frac{1}{n^s} \right) \right| &< \delta (s-1) \zeta(s) + 2\delta (s-1) + (s-1) \sum\limits_{n=1}^{N} \frac{|a_n|}{n} \\ &\quad + |A| (s-1) \sum\limits_{n=1}^{N} \frac{1}{n}. \end{aligned}\]
Da die rechte Seite wegen
\[\lim\limits_{s=1} (s - 1)\zeta(s) = 1\]
für $s = 1$ den Limes $\delta$ hat, ist $\varepsilon = \varepsilon(\delta)$ so bestimmbar, daß für $1 < s < 1 + \varepsilon$
\[|(s - 1)(f(s) - A\zeta(s))| < 2\delta\]
ist. Dies besagt
\[\lim\limits_{s=1} (s - 1)(f(s) - A\zeta(s)) = 0,\]
also
\[\lim\limits_{s=1} (s - 1) f(s) = A,\]
was zu beweisen war.

Wäre der bewiesene Satz umkehrbar, so würde das ganze Gebäude der Primzahltheorie mit großer Geschwindigkeit errichtet werden können. Er ist aber nicht umkehrbar, d. h. aus \FR{31-2}{(2)} folgt nicht \FR{31-1}{(1)}, wie folgendes Beispiel zeigt:
\[\begin{aligned} f(s) &= \sum\limits_{n=1}^{\infty} \frac{(-1)^{n+1} n}{n^s} \\ &= \frac{1}{1^s} - \frac{2}{2^s} + \frac{3}{3^s} - \cdots \\ &= \frac{1}{1^{s-1}} - \frac{1}{2^{s-1}} + \frac{1}{3^{s-1}} - \cdots. \end{aligned}\]
Diese Reihe (welche schon in \Go{\Here-s-30}{§~30} vorkam und übrigens für $s > 2$ mit
\[(1 - 2^{2-s})\zeta(s - 1)\]
übereinstimmt) ist für $s > 1$ konvergent. Es ist für $s > 1$ ferner wegen der monotonen Abnahme der absolut genommenen Glieder
\[0 < f(s) < 1,\]
also
\[\lim\limits_{s=1} (s - 1) f(s) = 0.\]
Trotzdem ist aber weder
\[\lim\limits_{x=\infty} \frac{S(x)}{x} = 0\]
\Pg{115}noch dieser Grenzwert überhaupt vorhanden. Denn es ist für ganze $w \geq 1$
\[\begin{aligned} S(w) &= a_1 + a_2 + \cdots + a_w \\ &= 1 - 2 + 3 - 4 + \cdots + (-1)^{w+1} w, \end{aligned}\]
d. h.
\[\begin{aligned} S(1) &= 1, \\ S(2) &= 1 - 2 \\ &= -1, \\ S(3) &= -1 + 3 \\ &= 2, \\ S(4) &= 2 - 4 \\ &= -2, \\ \dots & \dots \\ S(2m-1) &= m, \\ S(2m) &= -m, \end{aligned}\]
also
\[\begin{aligned} \lim\limits_{m=\infty} \frac{S(2m-1)}{2m-1} &= \frac{1}{2}, \\ \lim\limits_{m=\infty} \frac{S(2m)}{2m} &= -\frac{1}{2}. \end{aligned}\]
In diesem Beispiel ist offenbar
\[\begin{aligned} \limsup\limits_{x=\infty} \frac{S(x)}{x} &= \frac{1}{2}, \\ \liminf\limits_{x=\infty} \frac{S(x)}{x} &= -\frac{1}{2}. \end{aligned}\]

Dies Intervall $(-\frac{1}{2} \cdots \frac{1}{2})$ schließt nun den Wert
\[\lim\limits_{s=1} (s-1) f(s) = 0\]
ein.

Dahinter steckt der allgemeine

\textbf{Satz:} {\itshape 1. Wenn
\FA{31-3}\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s} \tag{3}\]
für $s > 1$ konvergiert, so ist
\[\limsup\limits_{s=1} (s-1) f(s) \leq \limsup\limits_{x=\infty} \frac{S(x)}{x}.\]
\par}

\Pg{116}{\itshape 2. Wenn \FR{31-3}{(3)} für $s > 1$ konvergiert, ist
\[\liminf\limits_{s=1} (s-1) f(s) \geq \liminf\limits_{x=\infty} \frac{S(x)}{x}.\]
\par}

Bei dieser Verschärfung des vorigen Satzes muß natürlich die Konvergenz von $f(s)$ für $s > 1$ in die Voraussetzung aufgenommen werden; falls allerdings $\frac{S(x)}{x}$ endliche Unbestimmtheitsgrenzen hat, liefert der Anfang des vorangehenden Beweises die Konvergenz von $f(s)$ für $s > 1$.

\textbf{Beweis:} Es genügt, den ersten Teil des Satzes zu beweisen, da der zweite durch Multiplikation mit $-1$ auf ihn zurückführbar ist.

Aus der Konvergenz von $f(s)$ für $s > 1$ schließe ich zunächst für $s > 1$
\FA{31-4}\[\lim\limits_{x=\infty} \frac{S(x)}{x^s} = 0; \tag{4}\]
in der Tat ist, wenn $s > 1$ gegeben und $s_0$ zwischen $1$ und $s$ eingeschoben (z. B. $s_0 = \frac{s+1}{2}$ gesetzt) wird,
\[R(x) = \sum\limits_{n=1}^{x} \frac{a_n}{n^{s_0}} = O(1),\]
folglich für $x \geq 1$
\[\begin{aligned} S(x) &= \sum\limits_{n=1}^{x} \frac{a_n}{n^{s_0}} n^{s_0} \\ &= \sum\limits_{n=1}^{x} (R(n) - R(n-1)) n^{s_0} \\ &= \sum\limits_{n=1}^{x} R(n) (n^{s_0} - (n+1)^{s_0}) + R(x) ([x] + 1)^{s_0} \\ &= O \sum\limits_{n=1}^{x} ((n+1)^{s_0} - n^{s_0}) + O(x^{s_0}) \\ &= O(x^{s_0}), \end{aligned}\]
also \FR{31-4}{(4)} richtig. Aus \FR{31-4}{(4)} folgt wegen der für alle $x \geq 1$ gültigen Identität
\[\begin{aligned} \sum\limits_{n=1}^{x} \frac{a_n}{n^s} &= \sum\limits_{n=1}^{x} \frac{S(n) - S(n-1)}{n^s} \\ &= \sum\limits_{n=1}^{x} S(n) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) + \frac{S(x)}{([x]+1)^s} \end{aligned}\]
\Pg{117}für $s > 1$ weiter\footnote{Übrigens ist in \FR{31-5}{(5)} $f(s)$ durch eine absolut konvergente Reihe dargestellt, da
\[\begin{aligned} S(n) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) &= O \left( n^{\frac{s+1}{2}} \right) O \left( \frac{1}{n^{1+s}} \right) \\ &= O \left( \frac{1}{n^{\frac{1+s}{2}}} \right) \end{aligned}\]
ist.}
\FA{31-5}\[f(s) = \sum\limits_{n=1}^{\infty} S(n) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right). \tag{5}\]

Es werde
\[\limsup\limits_{x=\infty} \frac{S(x)}{x} = A\]
gesetzt; für $A = \infty$ ist die Behauptung des Satzes trivial. Es darf also $A = -\infty$ oder $A$ endlich angenommen werden.

I. Es sei $A = -\infty$. Dann ist nach Annahme jedes $\omega > 0$ für alle $n \geq N = N(\omega)$
\[S(n) < -\omega n,\]
also, wenn $s > 1$ ist,
\[\begin{aligned} f(s) &< \sum\limits_{n=1}^{N-1} S(n) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) - \omega \sum\limits_{n=N}^{\infty} n \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) \\ &= \sum\limits_{n=1}^{N-1} S(n) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) - \omega \sum\limits_{n=N}^{\infty} \frac{1}{n^s} (n - (n-1)) - \frac{\omega (N-1)}{N^s}, \\ (s-1) f(s) &< (s-1) \left| \sum\limits_{n=1}^{N-1} S(n) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) \right| - \omega (s-1) \sum\limits_{n=N}^{\infty} \frac{1}{n^s}; \end{aligned}\]
weil die rechte Seite für $s = 1$ den Limes $-\omega$ hat, ist also für $1 < s < 1 + \varepsilon(\omega)$
\[(s-1) f(s) < -\frac{\omega}{2},\]
d. h., wie behauptet,
\[\limsup\limits_{s=1} (s-1) f(s) = -\infty.\]

II. $A$ sei endlich. Nach Annahme von $\delta > 0$ ist für $n \geq N = N(\delta)$
\[S(n) < (A + \delta) n,\]
folglich, wenn $s > 1$ ist, \Pg{118}
\[\begin{aligned} f(s) &< \sum\limits_{n=1}^{N-1} S(n) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) + (A + \delta) \sum\limits_{n=N}^{\infty} n \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) \\ &= \sum\limits_{n=1}^{N-1} S(n) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) + (A + \delta) \sum\limits_{n=N}^{\infty} \frac{1}{n^s} + \frac{(A + \delta)(N-1)}{N^s}, \end{aligned}\]
also, da das Produkt der rechten Seite mit $s - 1$ für $s = 1$ den Limes $A + \delta$ hat,
\[\begin{aligned} \limsup\limits_{s=1} (s-1) f(s) &\leq A + \delta, \\ \limsup\limits_{s=1} (s-1) f(s) &\leq A, \end{aligned}\]
was zu beweisen war.

Von den vielen möglichen Verallgemeinerungen des letzten Satzes auf Fälle, in denen $S(x)$ mit einer anderen Funktion als $x$, $f(s)$ mit einer anderen Funktion als $s - 1$ in Verbindung gebracht wird, hebe ich noch als für meine Zwecke wichtig hervor den

\textbf{Satz:} {\itshape Wenn
\FA{31-3b}\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s} \tag{3}\]
für $s > 1$ konvergiert, ist
\[\limsup\limits_{s=1} \frac{1}{\log \frac{1}{s-1}} f(s) \leq \limsup\limits_{x=\infty} \frac{S(x)}{\frac{x}{\log x}} = A\]
und
\[\liminf\limits_{s=1} \frac{1}{\log \frac{1}{s-1}} f(s) \geq \liminf\limits_{x=\infty} \frac{S(x)}{\frac{x}{\log x}}.\]
\par}

\textbf{Beweis:} Es genügt wiederum, den ersten Teil zu beweisen, und zwar bloß für $A < \infty$. Da der Leser jetzt hinreichend geübt ist, ziehe ich $A = -\infty$ und $-\infty < A < \infty$ zusammen und schließe unter Benutzung von \FR{31-5}{(5)} so weiter: $B$ sei irgend eine Zahl $> A$. Für $n \geq N = N(B)$ ist
\[S(n) < B \frac{n}{\log n},\]
also, wenn $s > 1$ ist,
\FA{31-6}\[\begin{aligned} f(s) &< \sum\limits_{n=1}^{N-1} S(n) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) + B \sum\limits_{n=N}^{\infty} \frac{n}{\log n} \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) \\ &= B \sum\limits_{n=2}^{\infty} \frac{n}{\log n} \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) + g_1(s), \end{aligned} \tag{6}\]
\Pg{119}wo
\[\lim_{s=1} g_1(s)\]
existiert, also gewiß
\[\lim_{s=1}\left(\frac{1}{\log\frac{1}{s-1}}\,g_1(s)\right)=0\]
ist. Nun ist für $s>1$
\[\begin{aligned}\left|\frac{1}{n^s}-\frac{1}{(n+1)^s}-\frac{s}{n^{s+1}}\right|&=\left|s\int\limits_{n}^{n+1}\frac{du}{u^{s+1}}-\frac{s}{n^{s+1}}\right|\\&<-\frac{s}{(n+1)^{s+1}}+\frac{s}{n^{s+1}}\\&=s(s+1)\int\limits_{n}^{n+1}\frac{du}{u^{s+2}}\\&<\frac{s(s+1)}{n^{s+2}}\\&\leq\frac{s(s+1)}{n^3};\end{aligned}\]
wenn $g_2(s)$ (desgl. $g_3(s),\cdots$) eine Funktion bezeichnet, deren Quotient durch $\log\frac{1}{s-1}$ für zu $1$ abnehmendes $s$ den Limes $0$ hat, so liefert die Relation
\[\left|\sum\limits_{n=2}^{\infty}\frac{n}{\log n}\left(\frac{1}{n^s}-\frac{1}{(n+1)^s}-\frac{s}{n^{s+1}}\right)\right|<s(s+1)\sum\limits_{n=2}^{\infty}\frac{1}{n^2\log n}\]
die Folgerung
\FA{31-7}\[\begin{aligned}\sum\limits_{n=2}^{\infty}\frac{n}{\log n}\left(\frac{1}{n^s}-\frac{1}{(n+1)^s}\right)-s\sum\limits_{n=2}^{\infty}\frac{1}{n^s\log n}&=g_2(s),\\\sum\limits_{n=2}^{\infty}\frac{n}{\log n}\left(\frac{1}{n^s}-\frac{1}{(n+1)^s}\right)&=s\sum\limits_{n=2}^{\infty}\frac{1}{n^s\log n}+g_2(s);\end{aligned}\tag{7}\]
nun ist für $s>1$
\[\begin{aligned}\sum\limits_{n=2}^{\infty}\frac{1}{n^s\log n}&>\int\limits_{2}^{\infty}\frac{du}{u^s\log u},\\\sum\limits_{n=2}^{\infty}\frac{1}{n^s\log n}&<\frac{1}{2^s\log 2}+\int\limits_{2}^{\infty}\frac{du}{u^s\log u},\end{aligned}\]
\Pg{120}also
\[\begin{aligned}\sum\limits_{n=2}^{\infty}\frac{1}{n^s\log n}&=\int\limits_{2}^{\infty}\frac{du}{u^s\log u}+g_3(s)\\&=\int\limits_{\log 2}^{\infty}\frac{e^v\,dv}{e^{vs}v}+g_3(s)\\&=\int\limits_{\log 2}^{\infty}e^{-v(s-1)}\frac{dv}{v}+g_3(s)\\&=\int\limits_{(s-1)\log 2}^{\infty}e^{-w}\frac{dw}{w}+g_3(s)\\&=c+\int\limits_{(s-1)\log 2}^{1}\frac{e^{-w}}{w}\,dw+g_3(s),\end{aligned}\]
also, da
\[\int\limits_{0}^{1}\frac{e^{-w}-1}{w}\,dw\]
existiert,
\FA{31-8}\[\begin{aligned}\sum\limits_{n=2}^{\infty}\frac{1}{n^s\log n}&=\int\limits_{(s-1)\log 2}^{1}\frac{dw}{w}+g_4(s)\\&=-\log\left((s-1)\log 2\right)+g_4(s)\\&=\log\frac{1}{s-1}+g_5(s).\end{aligned}\tag{8}\]

Nach \FR{31-6}{(6)}, \FR{31-7}{(7)} und \FR{31-8}{(8)} ist also
\[\frac{f(s)}{\log\frac{1}{s-1}}<Bs+\frac{g_6(s)}{\log\frac{1}{s-1}},\]
d. h.
\[\limsup_{s=1}\frac{f(s)}{\log\frac{1}{s-1}}\leq B,\]
also, da dies für alle $B>A$ gilt,
\[\limsup_{s=1}\frac{f(s)}{\log\frac{1}{s-1}}\leq A.\]

\Sect{32}{\Pg{121}§~32.\SourceMark{32}}{Darstellung der \Example{75}Konvergenzabszisse einer Dirichletschen Reihe.}{§ 32. Darstellung der Konvergenzabszisse einer Dirichletschen Reihe.}

Zu jeder zahlentheoretischen Funktion $S(n)$, oder, was dasselbe besagt, zu jeder Funktion des stetigen Argumentes $x$, welche für $x<1$ Null und für $g\leq x<g+1$ ($g\geq 1$ ganz) konstant ist, gehört eine bestimmte Dirichletsche Reihe
\[f(s)=\sum\limits_{n=1}^{\infty}\frac{a_n}{n^s},\]
für welche
\[S(x)=\sum\limits_{n=1}^{x}a_n\]
ist. Es braucht ja nur
\[a_n=S(n)-S(n-1)\]
gesetzt zu werden. Die Dirichletsche Reihe braucht natürlich nirgends zu konvergieren. Falls aber
\[S(x)=O(x^c)\]
für irgend ein $c$ ist, ist sicher ihr Grenzpunkt $\alpha<\infty$, da ja alsdann
\[\begin{aligned}a_n&=S(n)-S(n-1)\\&=O(n^c),\\\frac{a_n}{n^{c+2}}&=O\left(\frac{1}{n^2}\right)\end{aligned}\]
ist. Übrigens ist alsdann $\alpha\leq c$, d. h. $f(s)$ für $s>c$ konvergent, wie aus
\[\begin{aligned}\sum\limits_{n=v}^{w}\frac{a_n}{n^s}&=\sum\limits_{n=v}^{w}\frac{S(n)-S(n-1)}{n^s}\\&=\sum\limits_{n=v}^{w}S(n)\left(\frac{1}{n^s}-\frac{1}{(n+1)^s}\right)-\frac{S(v-1)}{v^s}+\frac{S(w)}{(w+1)^s}\end{aligned}\]
wegen
\[S(n)\left(\frac{1}{n^s}-\frac{1}{(n+1)^s}\right)=O\left(n^c\cdot\frac{1}{n^{s+1}}\right)\]
hervorgeht.

Umgekehrt: Falls für irgend ein $s_0$
\FA{32-1}\[f(s_0)=\sum\limits_{n=1}^{\infty}\frac{a_n}{n^{s_0}}\tag{1}\]
\Pg{122}konvergiert, ist im Falle $s_0\leq 0$
\[S(x)=O(1),\]
im Falle $s_0>0$
\[\begin{aligned}\lim_{n=\infty}\frac{a_n}{n^{s_0}}&=0,\\a_n&=O(n^{s_0}),\\S(x)&=O\sum\limits_{n=1}^{x}n^{s_0}\\&=O(x^{s_0+1}),\end{aligned}\]
jedenfalls also
\[S(x)=O(x^c).\]
Übrigens läßt sich aus der Konvergenz von \FR{32-1}{(1)}, wo $s_0\geq 0$ ist, schärfer
\[S(x)=O(x^{s_0})\]
herleiten: Wenn
\[R(x)=\sum\limits_{n=1}^{x}\frac{a_n}{n^{s_0}}\]
gesetzt wird, ist für $x\geq 1$
\[\begin{aligned}S(x)&=\sum\limits_{n=1}^{x}a_n\\&=\sum\limits_{n=1}^{x}(R(n)-R(n-1))n^{s_0}\\&=\sum\limits_{n=1}^{x}R(n)(n^{s_0}-(n+1)^{s_0})+R(x)([x]+1)^{s_0}\\&=O\sum\limits_{n=1}^{x}((n+1)^{s_0}-n^{s_0})+O(x^{s_0})\\&=O(x^{s_0}).\end{aligned}\]

Wenn $\gamma$ die \Example{149}untere Grenze der $c$ ist, für welche
\[S(x)=O(x^c)\]
ist, mit anderen Worten, wenn
\[\gamma=\limsup_{x=\infty}\frac{\log|S(x)|}{\log x}\]
ist\footnote{Daß $\log 0$ sinnlos bzw. $-\infty$ ist, stört bei dieser Definition von $\gamma$ nicht. Falls stets $S(x)=0$ ist (natürlich nicht nur dann), wäre eben $\gamma=-\infty$.}, so haben wir also festgestellt, daß erstens
\[\alpha\leq\gamma\]
\Pg{123}ist und zweitens
\[\gamma \leq \text{Max.}\,(\alpha, 0),\]
und damit insbesondere im Falle $\alpha \geq 0$ den

\textbf{Satz:} {\itshape Wenn der Konvergenzpunkt $\alpha$ von
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
$\geq 0$ ist, so ist
\[\alpha = \limsup\limits_{x=\infty} \frac{\log |S(x)|}{\log x}.\]
\par}

Es genügt, hierbei $x$ ganzzahlig wachsen zu lassen, da
\[\log [x] \sim \log x\]
ist.

Diese Formel ist also z. B. stets dann gültig, wenn
\[\lim\limits_{x=\infty} S(x)\]
nicht existiert, d. h.
\[f(0) = \sum\limits_{n=1}^{\infty} a_n\]
divergiert.

\textbf{Beispiele:} 1. Für
\[a_n = 1\]
ist bei jedem $x \geq 0$
\[S(x) = [x],\]
also
\[\begin{aligned} \lim\limits_{x=\infty} \frac{\log |S(x)|}{\log x} &= \lim\limits_{x=\infty} \frac{\log [x]}{\log x} \\ &= 1, \\ \alpha &= 1. \end{aligned}\]

2. Für
\[a_n = (-1)^{n+1} n\]
ist, wie im \Go{\Here-s-31}{vorigen Paragraphen} ausgerechnet wurde,
\[\begin{aligned} S(2m-1) &= m, \\ S(2m) &= -m, \end{aligned}\]
also bei jedem $x \geq 0$
\[\begin{aligned} S(x) &= (-1)^{[x]+1} \left[\frac{x+1}{2}\right], \\ |S(x)| &\sim \frac{x}{2}, \\ \lim\limits_{x=\infty} \frac{\log |S(x)|}{\log x} &= 1, \\ \alpha &= 1. \end{aligned}\]

\Pg{124}3. Für
\[a_n = (-1)^{n+1}\]
ist
\[\begin{aligned} S(2m-1) &= 1, \\ S(2m) &= 0, \end{aligned}\]
also
\[\frac{\log |S(x)|}{\log x} \left\{ \begin{aligned}{}&= 0 \text{ für ungerades } x \geq 3, \\ &= -\infty \text{ für gerades } x \geq 2, \end{aligned} \right.\]
d. h.
\[\begin{aligned} \limsup\limits_{x=\infty} \frac{\log |S(x)|}{\log x} &= 0, \\ \alpha &= 0. \end{aligned}\]

Im Konvergenzbereiche braucht eine Dirichletsche Reihe nicht absolut zu konvergieren; andererseits ist klar, daß eine für $s_0$ absolut konvergente Dirichletsche Reihe für $s > s_0$ absolut konvergiert, da ja
\[\left|\frac{a_n}{n^s}\right| \leq \left|\frac{a_n}{n^{s_0}}\right|\]
ist. Also gibt es zu jeder Dirichletschen Reihe ein $\beta$ derart, daß die Summe der absoluten Beträge für $s < \beta$ divergiert, für $s > \beta$ konvergiert; hierbei sind die beiden extremen Fälle $\beta = -\infty$ und $\beta = +\infty$ einzubeziehen. Offenbar ist stets
\[\alpha \leq \beta \leq \alpha + 1;\]
denn eine für $s_0$ konvergente Reihe ist für $s > s_0 + 1$ wegen
\[\begin{aligned} \frac{a_n}{n^{s_0}} &= O(1), \\ \frac{a_n}{n^s} &= O\left(\frac{1}{n^{s-s_0}}\right) \end{aligned}\]
absolut konvergent.

Nach dem bewiesenen Satze ergibt sich unmittelbar, daß im Falle $\beta \geq 0$
\[\beta = \limsup\limits_{x=\infty} \frac{\log \sum\limits_{n=1}^{x} |a_n|}{\log x}\]
ist; jener Satz braucht ja nur auf die Dirichletsche Reihe
\[\sum\limits_{n=1}^{\infty} \frac{|a_n|}{n^s}\]
angewendet zu werden.

\Pg{125}Bei einer Dirichletschen Reihe folgen also von links nach rechts eine Strecke mit Divergenz, eine Strecke \Example{15}bedingter Konvergenz und eine Strecke absoluter Konvergenz aufeinander. Die mittlere ist, wenn sie nicht ganz zusammengeschrumpft ist, von positiver endlicher Länge $\leq 1$; auch jede der beiden äußeren (unendlichen) Strecken braucht nicht vorhanden zu sein.

\textbf{Beispiele:} 1. $\alpha = \beta = -\infty$ bei
\[\sum\limits_{n=1}^{\infty} \frac{\frac{1}{n!}}{n^s}.\]

2. $-\infty < \alpha = \beta$ bei
\[\sum\limits_{n=1}^{\infty} \frac{1}{n^s},\]
wo $\alpha = 1$, $\beta = 1$ ist.

3. $-\infty < \alpha < \beta$ bei
\[\sum\limits_{n=1}^{\infty} \frac{(-1)^{n+1}}{n^s},\]
wo $\alpha = 0$, $\beta = 1$ ist.

4. $\alpha = \beta = \infty$ bei
\[\sum\limits_{n=1}^{\infty} \frac{n!}{n^s}.\]

\setcounter{footnote}{0}\PaperStart{10}{9. Untersuchung einiger spezieller Dirichletscher Reihen.}
\PartTitle{Neuntes Kapitel.}{Untersuchung einiger spezieller Dirichletscher Reihen.}

\Sect{33}{§~33.\SourceMark{33}}{Die zur Funktion $\psi(x)$ gehörige Reihe.}{§ 33. Die zur Funktion ψ(x) gehörige Reihe.}

Ich verstehe unter $\psi(x)$ unsere frühere Funktion
\[\sum\limits_{p^m \leq x} \log p\]
und setze von jetzt an dauernd für ganze $n \geq 1$
\[\psi(n) - \psi(n-1) = \Lambda(n),\]
d. h.
\[\begin{aligned}{}&\Lambda(n) = 0 \text{ für } n = 1 \text{ und alle } n > 1, \text{ die nicht Primzahlpotenzen sind,} \\ &\Lambda(n) = \log p \text{ für } n = p^m,\ m \geq 1. \end{aligned}\]
\Pg{126}Zur summatorischen Funktion $\psi(x)$ gehört die Dirichletsche Reihe
\FA{33-1}\[\sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^s}, \tag{1}\]
welche wegen\footnote{Von dem Satz $\psi(x) = O(x)$ des ersten Teils mache ich hier absichtlich keinen Gebrauch.}
\[\Lambda(n) \leq \log n\]
für $s > 1$ konvergiert.

Wir werden nun finden, daß die Reihe \FR{33-1}{(1)} in engem Zusammenhange mit der Zetafunktion steht, und beweisen zu diesem Zweck zunächst den

\textbf{Satz:} {\itshape Für $s > 1$ ist
\[\zeta(s) = \prod\limits_{p} \frac{1}{1 - \frac{1}{p^s}}.\]
\par}

\textbf{Beweis:} Die Konvergenz des unendlichen Produktes steht fest, da
\[\sum\limits_{p} \frac{1}{p^s}\]
als Teilreihe von $\zeta(s)$ konvergiert. Nun ist für $s > 1$
\[\begin{aligned} \prod\limits_{p \leq x} \frac{1}{1 - \frac{1}{p^s}} &= \prod\limits_{p \leq x} \left(1 + \frac{1}{p^s} + \frac{1}{p^{2s}} + \cdots\right) \\ &= \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{1}{n^s}, \end{aligned}\]
wo $n$ in $\sideset{}{'}\sum$ alle Zahlen durchläuft, deren Primfaktoren sämtlich $\leq x$ sind. Da zu diesen alle Zahlen $\leq x$ gehören, ist
\[\begin{aligned} \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{1}{n^s} &= \sum\limits_{n=1}^{x} \frac{1}{n^s} + \sideset{}{'}\sum\limits_{n=x+1}^{\infty} \frac{1}{n^s}, \\ 0 &\leq \prod\limits_{p \leq x} \frac{1}{1 - \frac{1}{p^s}} - \sum\limits_{n=1}^{x} \frac{1}{n^s} \\ &= \sideset{}{'}\sum\limits_{n=x+1}^{\infty} \frac{1}{n^s} \\ &< \sum\limits_{n=x+1}^{\infty} \frac{1}{n^s}, \end{aligned}\]
\Pg{127}also
\[\begin{aligned} \lim_{x=\infty}\left(\prod\limits_{p\leq x}\frac{1}{1-\frac{1}{p^s}}-\sum\limits_{n=1}^{x}\frac{1}{n^s}\right)&=0,\\ \lim_{x=\infty}\prod\limits_{p\leq x}\frac{1}{1-\frac{1}{p^s}}&=\lim_{x=\infty}\sum\limits_{n=1}^{x}\frac{1}{n^s}\\ &=\sum\limits_{n=1}^{\infty}\frac{1}{n^s}\\ &=\zeta(s). \end{aligned}\]

\textbf{Satz:} Für $s>1$ \emph{ist}
\[-\frac{\zeta'(s)}{\zeta(s)}=\sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^s}\cdot\]

\textbf{Beweis:} Für $-1<u<1$ ist
\[1-u=e^{-u-\frac{u^2}{2}-\frac{u^3}{3}-\cdots},\]
also, da für $s>1$ und jede Primzahl $p$
\[0<\frac{1}{p^s}<\frac{1}{2}\]
ist,
\[\begin{aligned} 1-\frac{1}{p^s}&=e^{-\frac{1}{p^s}-\frac{1}{2}\frac{1}{p^{2s}}-\frac{1}{3}\frac{1}{p^{3s}}-\cdots}\\ &=e^{-\sum\limits_{m=1}^{\infty}\frac{1}{mp^{ms}}},\\ \zeta(s)&=\prod\limits_{p}e^{\sum\limits_{m=1}^{\infty}\frac{1}{mp^{ms}}}\\ &=e^{\sum\limits_{p}\sum\limits_{m=1}^{\infty}\frac{1}{mp^{ms}}}, \end{aligned}\]
wo die \Example{30}Doppelreihe mit positiven Gliedern im Exponenten beliebig geordnet werden, z. B. so als Dirichletsche Reihe geschrieben werden kann:
\[\sum\limits_{p,m}\frac{1}{mp^{ms}}=\sum\limits_{n=1}^{\infty}\frac{a_n}{n^s},\]
wo
\[\begin{aligned} a_n&=\frac{1}{m}\text{ für }n=p^m,\\ a_n&=0\text{ sonst} \end{aligned}\]
\Pg{128}ist. Es ist also
\[\log\zeta(s)=\sum\limits_{n=1}^{\infty}\frac{a_n}{n^s},\]
folglich, da nach \Go{\Here-s-30}{§~30} \Example{53}gliedweises Differentiieren einer Dirichletschen Reihe im Konvergenzbereich (hier also gewiß für $s>1$) gestattet ist,
\[\frac{\zeta'(s)}{\zeta(s)}=-\sum\limits_{n=1}^{\infty}\frac{a_n\log n}{n^s}\cdot\]
Nun ist
\[\begin{aligned} a_n\log n&=\frac{1}{m}\log(p^m)=\log p\text{ für }n=p^m,\\ a_n\log n&=0\text{ sonst,} \end{aligned}\]
also stets
\[a_n\log n=\Lambda(n);\]
dadurch erhalten wir
\[\begin{aligned} -\frac{\zeta'(s)}{\zeta(s)}&=\sum\limits_{p,m}\frac{\log p}{p^{ms}},\\ &=\sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^s}\cdot \end{aligned}\]

\Sect{34}{§~34.\SourceMark{34}}{Hilfssätze über $\zeta'(s)$ und $\frac{\zeta'(s)}{\zeta(s)}$ mit Anwendungen auf $\psi(x)$ und $\vartheta(x)$.}{§ 34. Hilfssätze über ζ'(s) und ζ'(s)/ζ(s) mit Anwendungen auf ψ(x) und ϑ(x).}

Über $\zeta(s)$ ist uns aus \Go{\Here-s-31}{§~31} schon bekannt, daß für zu 1 abnehmendes $s$
\FA{34-1}\[\lim_{s=1}(s-1)\zeta(s)=1\tag{1}\]
ist; ich behaupte --- hier, wie meist\footnote{Wenn nichts anderes gesagt ist.} für zu 1 abnehmendes $s$ („Limes von rechts“) --- den

\textbf{Satz:}
\[\lim_{s=1}(s-1)^2\zeta'(s)=-1.\]

\textbf{Beweis:} Für $s>1$ ist
\[\begin{aligned} \zeta'(s)&=-\sum\limits_{n=1}^{\infty}\frac{\log n}{n^s},\\ -\zeta'(s)&=\sum\limits_{n=2}^{\infty}\frac{\log n}{n^s}\cdot \end{aligned}\]
\Pg{129}Die Funktion
\[\frac{\log u}{u^s}\]
nimmt bei festem $s>1$ für $u\geq e$ mit wachsendem $u$ monoton ab, da
\[\frac{d}{du}\frac{\log u}{u^s}=\frac{1}{u^{s+1}}-\frac{s\log u}{u^{s+1}}\]
für
\[u>e^{\frac{1}{s}}\]
negativ ist. Folglich ist
\[\sum\limits_{n=2}^{\infty}\frac{\log n}{n^s}\left\{\begin{aligned}{}&<\frac{\log 2}{2^s}+\frac{\log 3}{3^s}+\int\limits_{3}^{\infty}\frac{\log u}{u^s}du,\\ &>\frac{\log 2}{2^s}+\int\limits_{3}^{\infty}\frac{\log u}{u^s}du; \end{aligned}\right.\]
wegen
\[\begin{aligned} \int\frac{\log u}{u^s}du&=-\frac{1}{s-1}\frac{\log u}{u^{s-1}}+\frac{1}{s-1}\int\frac{du}{u^s}\\ &=-\frac{1}{s-1}\frac{\log u}{u^{s-1}}-\frac{1}{(s-1)^2}\frac{1}{u^{s-1}},\\ \int\limits_{3}^{\infty}\frac{\log u}{u^s}du&=\frac{1}{s-1}\frac{\log 3}{3^{s-1}}+\frac{1}{(s-1)^2}\frac{1}{3^{s-1}} \end{aligned}\]
ist also
\[\begin{aligned} \left|\sum\limits_{n=2}^{\infty}\frac{\log n}{n^s}-\frac{1}{(s-1)^2}\frac{1}{3^{s-1}}\right|&<\frac{\log 2}{2^s}+\frac{\log 3}{3^s}+\frac{1}{s-1}\frac{\log 3}{3^{s-1}},\\ \left|(s-1)^2\sum\limits_{n=2}^{\infty}\frac{\log n}{n^s}-\frac{1}{3^{s-1}}\right|&<(s-1)^2\left(\frac{\log 2}{2^s}+\frac{\log 3}{3^s}\right)+(s-1)\frac{\log 3}{3^{s-1}},\\ \lim_{s=1}\left((s-1)^2\sum\limits_{n=2}^{\infty}\frac{\log n}{n^s}-\frac{1}{3^{s-1}}\right)&=0,\\ \lim_{s=1}(s-1)^2\sum\limits_{n=2}^{\infty}\frac{\log n}{n^s}&=1,\\ \lim_{s=1}(s-1)^2\zeta'(s)&=-1. \end{aligned}\]

\Pg{130}Hieraus in Verbindung mit \FR{34-1}{(1)} ergibt sich
\[\begin{aligned} \lim_{s=1}(s-1)\frac{\zeta'(s)}{\zeta(s)}&=\lim_{s=1}\frac{(s-1)^2\zeta'(s)}{(s-1)\zeta(s)}\\ &=-1,\\ \lim_{s=1}(s-1)\sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^s}&=1, \end{aligned}\]
also nach dem zweiten Satz des \Go{\Here-s-31}{§~31}
\[\begin{aligned} \limsup_{x=\infty}\frac{\psi(x)}{x}&\geq 1,\\ \liminf_{x=\infty}\frac{\psi(x)}{x}&\leq 1, \end{aligned}\]
wie in \Go{\Here-s-24}{§§~24}--\Go{\Here-s-25}{25} auf anderem Wege bewiesen wurde. Hier kommt es weniger künstlich heraus.

Die entsprechenden Relationen für $\vartheta(x)$ ergeben sich direkt aus der zugehörigen Dirichletschen Reihe
\[\sum\limits_{p}\frac{\log p}{p^s}\cdot\]
Es ist
\[\sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^s}=\sum\limits_{p}\frac{\log p}{p^s}+\sum\limits_{m=2}^{\infty}\sum\limits_{p}\frac{\log p}{p^{ms}},\]
also, da die Doppelsumme wegen
\[\begin{aligned} \sum\limits_{m=2}^{\infty}\sum\limits_{p}\frac{\log p}{p^{ms}}&\leq\sum\limits_{k=1}^{\infty}\frac{\log k}{k^{2s}}+\sum\limits_{k=1}^{\infty}\frac{\log k}{k^{3s}}+\cdots\\ &=\sum\limits_{k=1}^{\infty}\frac{\log k}{k^s(k^s-1)}\Sic{9} \end{aligned}\]
eine für $s>\frac{1}{2}$ konvergente Dirichletsche Reihe
\[\sum\limits_{n=1}^{\infty}\frac{b_n}{n^s}\]
darstellt und infolgedessen für $s=1$ einen Limes hat,
\[\lim_{s=1}(s-1)\sum\limits_{p}\frac{\log p}{p^s}=1,\]
\Pg{131}folglich nach \Go{\Here-s-31}{§~31}
\[\limsup\limits_{x=\infty} \frac{\vartheta(x)}{x} \geq 1\]
und
\[\liminf\limits_{x=\infty} \frac{\vartheta(x)}{x} \leq 1.\]

\Sect{35}{§~35.\SourceMark{35}}{Der \Example{35}Eindeutigkeitssatz der Dirichletschen Reihen.}{§ 35. Der Eindeutigkeitssatz der Dirichletschen Reihen.}

Auch die Quelle der grundlegenden Identität des \Go{\Here-s-17}{§~17}
\[T(x) = \sum\limits_{n=1}^{x} \psi\left(\frac{x}{n}\right)\]
wird hier ersichtlich.

Zu $T(x)$ gehört die Dirichletsche Reihe
\[\sum\limits_{n=1}^{\infty} \frac{\log n}{n^s} = -\zeta'(s).\]

Nun ist identisch für $s > 1$
\FA{35-1}\[\begin{aligned} -\zeta'(s) &= -\frac{\zeta'(s)}{\zeta(s)} \cdot \zeta(s), \\ \sum\limits_{n=1}^{\infty} \frac{\log n}{n^s} &= \sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^s} \cdot \sum\limits_{n=1}^{\infty} \frac{1}{n^s} \\ &= \sum\limits_{k=1}^{\infty} \frac{\Lambda(k)}{k^s} \cdot \sum\limits_{l=1}^{\infty} \frac{1}{l^s}. \end{aligned} \tag{1}\]

Beim Ausmultiplizieren zweier absolut konvergenter Dirichletscher Reihen
\[\sum\limits_{n=1}^{\infty} \frac{\alpha_n}{n^s} \cdot \sum\limits_{n=1}^{\infty} \frac{\beta_n}{n^s} = \sum\limits_{k=1}^{\infty} \frac{\alpha_k}{k^s} \cdot \sum\limits_{l=1}^{\infty} \frac{\beta_l}{l^s}\]
entsteht bei folgender Anordnung wieder eine Dirichletsche Reihe:
\[\sum\limits_{n=1}^{\infty} \frac{\gamma_n}{n^s},\]
\Pg{132}wo alle Zahlenpaare $k, l$ zusammengefaßt sind, deren Produkt $n$ ist\footnote{Das Zeichen $k \mid n$ bedeutet, daß $k$ alle Teiler von $n$ durchläuft.}:
\[\begin{aligned} \gamma_n &= \sum\limits_{kl=n} \alpha_k \beta_l \\ &= \sum\limits_{k \mid n} \alpha_k \beta_{\frac{n}{k}} \\ &= \sum\limits_{l \mid n} \alpha_{\frac{n}{l}} \beta_l. \end{aligned}\]

Im vorliegenden Fall werde
\[\begin{aligned} \alpha_k &= \Lambda(k), \\ \beta_l &= 1 \end{aligned}\]
gesetzt; dann ist
\FA{35-2}\[\begin{aligned} \log n &= \sum\limits_{kl=n} \Lambda(k) \cdot 1 \\ &= \gamma_n, \end{aligned} \tag{2}\]
wie direkt festgestellt werden kann\footnote{Für $n = p_1^{\lambda_1} \cdots p_\varrho^{\lambda_\varrho}$ ist nämlich
\[\begin{aligned} \sum\limits_{k \mid n} \Lambda(k) &= (\log p_1 + \cdots + \log p_1) \{\lambda_1 \text{Glieder}\} + \cdots + (\log p_\varrho + \cdots + \log p_\varrho) \{\lambda_\varrho \text{Glieder}\} \\ &= \lambda_1 \log p_1 + \cdots + \lambda_\varrho \log p_\varrho \\ &= \log n. \end{aligned}\]
}, aber aus dem nächsten Satz ohne direkte Verifikation folgt. Also ist
\[\begin{aligned} T(x) &= \sum\limits_{n=1}^{x} \log n \\ &= \sum\limits_{kl \leq x} \Lambda(k) \cdot 1, \end{aligned}\]
wo über alle Paare positiver ganzer Zahlen $k, l$ zu summieren ist, deren Produkt $\leq x$ ist. Das bedeutet, wenn zuerst nach $k$, dann nach $l$ summiert wird,
\[\begin{aligned} T(x) &= \sum\limits_{l=1}^{x} 1 \cdot \sum\limits_{k=1}^{\frac{x}{l}} \Lambda(k) \\ &= \sum\limits_{l=1}^{x} 1 \cdot \psi\left(\frac{x}{l}\right) \\ &= \sum\limits_{n=1}^{x} \psi\left(\frac{x}{n}\right). \end{aligned}\]

\Pg{133}Wenn übrigens in umgekehrter Reihenfolge summiert wird, so ergibt sich ein anderer Satz, den wir aus \Go{\Here-s-17}{§~17} auch schon kennen:
\[\begin{aligned} T(x) &= \sum\limits_{k=1}^{x} \Lambda(k) \sum\limits_{l=1}^{\frac{x}{k}} 1 \\ &= \sum\limits_{k=1}^{x} \Lambda(k) \left[\frac{x}{k}\right] \\ &= \sum\limits_{p \leq x} \log p \left[\frac{x}{p}\right] + \sum\limits_{p \leq \sqrt{x}} \log p \left[\frac{x}{p^2}\right] + \cdots \\ &= \sum\limits_{p \leq x} \log p \left(\left[\frac{x}{p}\right] + \left[\frac{x}{p^2}\right] + \cdots\right). \end{aligned}\]

Um nun ohne jene direkte Verifikation von \FR{35-1}{(1)} auf \FR{35-2}{(2)} schließen zu können, beweise ich folgenden allgemeinen

\textbf{Satz:} {\itshape Wenn für $s > s_0$
\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s} = \sum\limits_{n=1}^{\infty} \frac{b_n}{n^s}\]
ist, so ist
\[\begin{gathered} a_1 = b_1, \\ a_2 = b_2, \\ \dots \end{gathered}\]
allgemein
\[a_n = b_n.\]
\par}

Aus diesem Satz folgt offenbar das Obige, da nach \FR{35-1}{(1)} für $s > 1$
\[\sum\limits_{n=1}^{\infty} \frac{\log n}{n^s} = \sum\limits_{n=1}^{\infty} \frac{\sum\limits_{k \mid n} \Lambda(k)}{n^s}\]
ist.

\textbf{Beweis:} Wenn
\[a_n - b_n = c_n\]
gesetzt wird, so ist zu beweisen: Aus
\[\sum\limits_{n=1}^{\infty} \frac{c_n}{n^s} = 0\]
\Pg{134}für $s > s_0$ folgt
\[\begin{gathered} c_1 = 0, \\ c_2 = 0, \\ \dots. \end{gathered}\]
Es sei dies nicht wahr, sondern zuerst
\[c_N \neq 0,\]
also im Falle $N > 1$ noch
\[c_1 = \cdots = c_{N-1} = 0.\]
Dann ist für alle $s > s_0$
\[-\frac{c_N}{N^s} = \sum\limits_{n=N+1}^{\infty} \frac{c_n}{n^s}.\]
Wegen der Konvergenz von
\[\sum\limits_{n=1}^{\infty} \frac{c_n}{n^{s_0+1}}\]
ist
\[|c_n| < A n^{s_0+1},\]
wo $A$ von $n$ unabhängig ist, also für $s > s_0 + 2$
\[\begin{aligned} \left|\sum\limits_{n=N+1}^{\infty} \frac{c_n}{n^s}\right| &< A \sum\limits_{n=N+1}^{\infty} \frac{n^{s_0+1}}{n^s} \\ &= A \sum\limits_{n=N+1}^{\infty} \frac{1}{n^{s-s_0-1}} \\ &< A \int\limits_{N}^{\infty} \frac{du}{u^{s-s_0-1}} \\ &= \frac{A}{s-s_0-2} \frac{1}{N^{s-s_0-2}}; \end{aligned}\]
also wäre für $s > s_0 + 2$
\[\begin{aligned} |c_N| &< \frac{A}{s-s_0-2} \frac{N^s}{N^{s-s_0-2}} \\ &= \frac{A N^{s_0+2}}{s-s_0-2}, \end{aligned}\]
also, da man sich $s$ beliebig groß denken darf,
\[c_N = 0,\]
gegen die Annahme.

\Sect{36}{\Pg{135}§~36.\SourceMark{36}}{Die Reihe für $\log \zeta(s)$ mit Anwendung auf $\pi(x)$ und $\sum\limits_{p \leq x} \frac{1}{p}$.}{§ 36. Die Reihe für log ζ(s) mit Anwendung auf π(x) und Σ 1/p.}

Zur Funktion $\pi(x)$ gehört folgende Dirichletsche Reihe:
\[\sum\limits_{n=1}^{\infty} \frac{\pi(n) - \pi(n-1)}{n^s} = \sum\limits_{p} \frac{1}{p^s}\cdot\]
Sie hängt mit der Zetafunktion auch eng zusammen. Es ist für $s > 1$ nach \Go{\Here-s-33}{§~33}
\[\begin{aligned} \log \zeta(s) &= \sum\limits_{p,m} \frac{1}{m p^{ms}} \\ &= \sum\limits_{p} \frac{1}{p^s} + \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{1}{m p^{ms}}, \end{aligned}\]
also
\FA{36-1}\[\sum\limits_{p} \frac{1}{p^s} = \log \zeta(s) - \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{1}{m p^{ms}}, \tag{1}\]
wo die Doppelsumme rechts eine für $s > \frac{1}{2}$ konvergente und insbesondere für $s = 1$ nach rechts stetige Dirichletsche Reihe darstellt. Da
\[\lim\limits_{s=1} (s-1)\zeta(s) = 1\]
ist, ist
\[\lim\limits_{s=1} (\log(s-1) + \log \zeta(s)) = 0,\]
also a fortiori
\[\begin{gathered} \lim\limits_{s=1} \left(1 + \frac{\log \zeta(s)}{\log(s-1)}\right) = 0, \\ \lim\limits_{s=1} \frac{\log \zeta(s)}{\log(s-1)} = -1, \\ \lim\limits_{s=1} \frac{\log \zeta(s)}{\log \frac{1}{s-1}} = 1, \\ \lim\limits_{s=1} \frac{\sum\limits_{p} \frac{1}{p^s}}{\log \frac{1}{s-1}} = 1. \end{gathered}\]
\Pg{136}Nach dem dritten Satz des \Go{\Here-s-31}{§~31} ist also
\[\begin{gathered} \limsup\limits_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} \geq 1, \\ \liminf\limits_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} \leq 1. \end{gathered}\]

Ich benutze die obige Formel \FR{36-1}{(1)}, um in der früheren Relation (vgl. \Go{\Here-s-28}{§~28})
\[\sum\limits_{p \leq x} \frac{1}{p} = \log \log x + B + O\left(\frac{1}{\log x}\right)\]
die Konstante
\[B = \lim\limits_{x=\infty} \left(\sum\limits_{p \leq x} \frac{1}{p} - \log \log x\right)\]
zu bestimmen, d. h. durch eine gewisse unendliche Reihe auszudrücken. Es ist, wenn $\varepsilon_1(s)$, $\varepsilon_2(s)$, $\cdots$ Funktionen bezeichnen, die für zu 1 abnehmendes $s$ den Limes 0 haben,
\FA{36-2}\[\begin{aligned} \sum\limits_{p} \frac{1}{p^s} &= \log \zeta(s) - \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{1}{m p^m} + \varepsilon_1(s) \\ &= \log \frac{1}{s-1} - \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{1}{m p^m} + \varepsilon_2(s). \end{aligned} \tag{2}\]

Andererseits ist für $s \geq 1$, $n \geq 2$
\[\begin{gathered} \begin{aligned} \frac{1}{n^s \log n} - \int\limits_{n}^{n+1} \frac{du}{u^s \log u} &= \int\limits_{n}^{n+1} \left(\frac{1}{n^s \log n} - \frac{1}{u^s \log u}\right) du \\ &= \int\limits_{n}^{n+1} du \int\limits_{u}^{n} \frac{d}{dv} \left(\frac{1}{v^s \log v}\right) dv \\ &= \int\limits_{n}^{n+1} du \int\limits_{u}^{n} \left(- \frac{s}{v^{s+1} \log v} - \frac{1}{v^{s+1} \log^2 v}\right) dv, \end{aligned} \\ \left| \frac{1}{n^s \log n} - \int\limits_{n}^{n+1} \frac{du}{u^s \log u} \right| \leq \frac{s}{n^2 \log n} + \frac{1}{n^2 \log^2 n}, \end{gathered}\]
also für $1 \leq s \leq 2$
\[\sum\limits_{n=2}^{\infty} \left(\frac{1}{n^s \log n} - \int\limits_{n}^{n+1} \frac{du}{u^s \log u}\right)\]
\Pg{137}gleichmäßig konvergent, d. h. für zu 1 abnehmendes $s$
\[\begin{aligned} \lim\limits_{s=1} \left(\sum\limits_{n=2}^{\infty} \frac{1}{n^s \log n} - \int\limits_{2}^{\infty} \frac{du}{u^s \log u}\right) &= \lim\limits_{s=1} \sum\limits_{n=2}^{\infty} \left(\frac{1}{n^s \log n} - \int\limits_{n}^{n+1} \frac{du}{u^s \log u}\right) \\ &= \sum\limits_{n=2}^{\infty} \left(\frac{1}{n \log n} - \int\limits_{n}^{n+1} \frac{du}{u \log u}\right) \\ &= \lim\limits_{x=\infty} \sum\limits_{n=2}^{x} \left(\frac{1}{n \log n} - \int\limits_{n}^{n+1} \frac{du}{u \log u}\right) \\ &= \lim\limits_{x=\infty} \left(\sum\limits_{n=2}^{x} \frac{1}{n \log n} - \int\limits_{2}^{[x]+1} \frac{du}{u \log u}\right) \\ &= \lim\limits_{x=\infty} \left(\sum\limits_{n=2}^{x} \frac{1}{n \log n} - \int\limits_{2}^{x} \frac{du}{u \log u}\right), \end{aligned}\]
folglich, wenn
\[\lim\limits_{s=1} \int\limits_{2}^{e} \frac{du}{u^s \log u} = \int\limits_{2}^{e} \frac{du}{u \log u}\]
addiert wird,
\FA{36-3}\[\begin{aligned} \lim\limits_{s=1} \left(\sum\limits_{n=2}^{\infty} \frac{1}{n^s \log n} - \int\limits_{e}^{\infty} \frac{du}{u^s \log u}\right) &= \lim\limits_{x=\infty} \left(\sum\limits_{n=2}^{x} \frac{1}{n \log n} - \int\limits_{e}^{x} \frac{du}{u \log u}\right) \\ &= \lim\limits_{x=\infty} \left(\sum\limits_{n=2}^{x} \frac{1}{n \log n} - \log \log x\right) \\ &= D, \end{aligned} \tag{3}\]
wo diese Konstante $D$ zum Schluß noch herausfallen wird.

Ferner ist für $s > 1$
\[\begin{aligned} \int\limits_{e}^{\infty} \frac{du}{u^s \log u} &= \int\limits_{1}^{\infty} \frac{e^v dv}{e^{sv} v} \\ &= \int\limits_{1}^{\infty} \frac{e^{-v(s-1)} dv}{v} \\ &= \int\limits_{s-1}^{\infty} \frac{e^{-w} dw}{w}; \end{aligned}\]
\Pg{138}nun ist\footnote{Wenn nämlich $C$ als
\[\lim\limits_{x=\infty} \left(\sum\limits_{n=1}^{x} \frac{1}{n} - \log x\right)\]
definiert wird, so setze ich aus der Theorie der Gammafunktion voraus, daß
\[\begin{aligned} -C &= \Gamma'(1) \\ &= \int\limits_{0}^{\infty} e^{-w} \log w \, dw \end{aligned}\]
ist. Nun ist für $h > 0$
\[\begin{aligned} \int\limits_{h}^{\infty} e^{-w} \log w \, dw &= e^{-h} \log h + \int\limits_{h}^{\infty} \frac{e^{-w}}{w} dw \\ &= (e^{-h} - 1) \log h + \left(\int\limits_{h}^{\infty} \frac{e^{-w}}{w} dw - \log \frac{1}{h}\right), \end{aligned}\]
und das erste Glied rechts hat für zu Null abnehmendes $h$ den Limes 0.} die Eulersche Konstante
\[\begin{aligned} C &= \lim\limits_{h=+0} \left(- \int\limits_{h}^{\infty} \frac{e^{-w} dw}{w} + \log \frac{1}{h}\right) \\ &= \lim\limits_{s=1} \left(- \int\limits_{s-1}^{\infty} \frac{e^{-w} dw}{w} + \log \frac{1}{s-1}\right), \end{aligned}\]
folglich
\FA{36-4}\[\int\limits_{e}^{\infty} \frac{du}{u^s \log u} = \log \frac{1}{s-1} - C + \varepsilon_3(s). \tag{4}\]

Nach \FR{36-3}{(3)} und \FR{36-4}{(4)} ergibt sich
\[\sum\limits_{n=2}^{\infty} \frac{1}{n^s \log n} = \log \frac{1}{s-1} + D - C + \varepsilon_4(s),\]
also in Verbindung mit \FR{36-2}{(2)}
\FA{36-5}\[\sum\limits_{p} \frac{1}{p^s} - \sum\limits_{n=2}^{\infty} \frac{1}{n^s \log n} = - \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{1}{m p^m} - D + C + \varepsilon_5(s). \tag{5}\]
Wenn die linke Seite als eine einzige Dirichletsche Reihe angesehen wird, ist dieselbe wegen der Relation des \Go{\Here-s-28}{§~28}
\[\sum\limits_{p \leq x} \frac{1}{p} = \log \log x + B + o(1)\]
\Pg{139}und der Relation
\[\sum\limits_{n=2}^{x}\frac{1}{n\log n}=\log\log x+D+o(1)\]
für $s=1$ konvergent und $=B-D$; daher folgt aus \FR{36-5}{(5)}
\[B-D=-\sum\limits_{m=2}^{\infty}\sum\limits_{p}\frac{1}{mp^m}-D+C;\]
wir finden also, daß in
\FA{36-6}\[\sum\limits_{p\leq x}\frac{1}{p}=\log\log x+B+O\left(\frac{1}{\log x}\right)\tag{6}\]
\FA{36-7}\[B=C-\sum\limits_{m=2}^{\infty}\sum\limits_{p}\frac{1}{mp^m}\tag{7}\]
ist.

Wegen
\[\begin{aligned}\sum\limits_{m=2}^{\infty}\sum\limits_{p>x}\frac{1}{mp^m}&=O\sum\limits_{p>x}\sum\limits_{m=2}^{\infty}\frac{1}{p^m}\\&=O\sum\limits_{p>x}\frac{1}{p(p-1)}\\&=O\sum\limits_{n=x}^{\infty}\frac{1}{n(n-1)}\\&=O\left(\frac{1}{x}\right)\\&=O\left(\frac{1}{\log x}\right)\end{aligned}\]
ist offenbar mit \FR{36-6}{(6)} und \FR{36-7}{(7)} die Relation
\[\sum\limits_{p\leq x}\sum\limits_{m=1}^{\infty}\frac{1}{m}\frac{1}{p^m}=\log\log x+C+O\left(\frac{1}{\log x}\right)\]
bewiesen; aus ihr ergibt sich weiter
\[\begin{aligned}-\sum\limits_{p\leq x}\log\left(1-\frac{1}{p}\right)&=\log\log x+C+O\left(\frac{1}{\log x}\right),\\\prod\limits_{p\leq x}\left(1-\frac{1}{p}\right)&=e^{-(\log\log x+C)}e^{O\left(\frac{1}{\log x}\right)}\\&=\frac{e^{-C}}{\log x}\left\{\left(1+O\left(\frac{1}{\log x}\right)\right.\right\}\Sic{10}\\&=\frac{e^{-C}}{\log x}+O\left(\frac{1}{\log^2 x}\right),\end{aligned}\]
\Pg{140}also in erster Annäherung
\[\prod\limits_{p\leq x}\left(1-\frac{1}{p}\right)\sim\frac{e^{-C}}{\log x}.\]

\setcounter{footnote}{0}\PaperStart{11}{10. Über die Unbestimmtheitsgrenzen des Produktes log q x/x(π(x)-∫ du/(log u)).}
\PartTitle{Zehntes Kapitel.}{Über die Unbestimmtheitsgrenzen des Produktes $\frac{\log^q x}{x}\left(\pi(x)-\int\limits_{2}^{x}\frac{du}{\log u}\right)$.}

\Sect{37}{§~37.\SourceMark{37}}{Erläuterung des Problems und Erledigung des Falles $q=2$.}{§ 37. Erläuterung des Problems und Erledigung des Falles q=2.}

Wegen
\[\lim\limits_{x=\infty}\frac{\log x}{x}\int\limits_{2}^{x}\frac{du}{\log u}=1\]
(vgl. \Go{\Here-s-4}{§~4}, \FR{4-1}{(1)}) lautet das in \Go{\Here-s-24}{§§~24}--\Go{\Here-s-25}{25} und nochmals in \Go{\Here-s-36}{§~36} erzielte Resultat
\[\begin{aligned}\liminf\limits_{x=\infty}\frac{\pi(x)\log x}{x}&\leq 1,\\\limsup\limits_{x=\infty}\frac{\pi(x)\log x}{x}&\geq 1\end{aligned}\]
auch so:
\[\begin{aligned}\liminf\limits_{x=\infty}\frac{\log x}{x}\left(\pi(x)-\int\limits_{2}^{x}\frac{du}{\log u}\right)&\leq 0,\\\limsup\limits_{x=\infty}\frac{\log x}{x}\left(\pi(x)-\int\limits_{2}^{x}\frac{du}{\log u}\right)&\geq 0.\end{aligned}\]
Diese Tatsache, daß $0$ dem Intervall der Unbestimmtheitsgrenzen angehört (also insbesondere, daß der Limes, wenn vorhanden, $=0$ ist), will ich jetzt für jedes konstante $q$ beim Produkt
\[\frac{\log^q x}{x}\left(\pi(x)-\int\limits_{2}^{x}\frac{du}{\log u}\right)\]
nachweisen, d. h. den

\Pg{141}\textbf{Satz:}
\[\begin{aligned}\liminf\limits_{x=\infty}\frac{\log^q x}{x}\left(\pi(x)-\int\limits_{2}^{x}\frac{du}{\log u}\right)&\leq 0,\\\limsup\limits_{x=\infty}\frac{\log^q x}{x}\left(\pi(x)-\int\limits_{2}^{x}\frac{du}{\log u}\right)&\geq 0.\end{aligned}\]

\textbf{Vorbemerkungen:} Für $q<1$ wäre es wegen
\[\pi(x)=O\left(\frac{x}{\log x}\right)\]
nichts Neues, da alsdann der Limes des Produktes $0$ ist.

Es soll also bewiesen werden, daß für jedes $q>1$ und jedes $\delta>0$ jenseits jeder Schranke $\xi$ ein $x=x_1(q,\delta,\xi)$ gefunden werden kann, für das
\FA{37-1}\[\pi(x)>\int\limits_{2}^{x}\frac{du}{\log u}-\frac{\delta x}{\log^q x}\tag{1}\]
ist, und auch ein $x=x_2(q,\delta,\xi)>\xi$, für das
\FA{37-2}\[\pi(x)<\int\limits_{2}^{x}\frac{du}{\log u}+\frac{\delta x}{\log^q x}\tag{2}\]
ist.

Übrigens sind natürlich dann auch \FR{37-1}{(1)} und \FR{37-2}{(2)} jenseits jeder Stelle $\xi$ gleichzeitig erfüllbar; denn, da die Funktion $\pi(x)$ nur Sprünge von der Länge
\[1=o\left(\frac{x}{\log^q x}\right)\]
macht, so kann sie nur dann immer wieder einmal größer als die rechte Seite von \FR{37-1}{(1)} und immer wieder einmal kleiner als die rechte Seite von \FR{37-2}{(2)} sein, wenn sie immer wieder einmal zwischen beiden rechten Seiten liegt.

Wegen der Schwierigkeit des Beweises will ich in diesem Paragraphen den Fall $q=2$ vorausschicken; alsdann braucht der Satz natürlich nur für jedes ganze $q>2$ bewiesen zu werden, da aus seiner Gültigkeit für ein $q$ seine Richtigkeit für jedes kleinere $q$ folgt.

1. Es soll bewiesen werden, daß immer wieder einmal
\[\pi(x)<\int\limits_{2}^{x}\frac{du}{\log u}+\frac{\delta x}{\log^2 x}\]
\Pg{142}ist. Das sei nicht wahr. Dann wäre von einer gewissen Stelle an dauernd
\[\pi(x)\geq\int\limits_{2}^{x}\frac{du}{\log u}+\frac{\delta x}{\log^2 x},\]
also von einer gewissen Stelle an
\[\pi(x)>\sum\limits_{n=2}^{x}\frac{1}{\log n}+\frac{\delta x}{2\log^2 x}.\]

Es ist für $s>1$ infolge \Go{\Here-s-33}{§~33}
\[-\frac{\zeta'(s)}{\zeta(s)}=\sum\limits_{p}\frac{\log p}{p^s}+\sum\limits_{n=1}^{\infty}\frac{c_n}{n^s},\]
wo
\[\sum\limits_{n=1}^{\infty}\frac{c_n}{n^s}\]
für $s>\frac{1}{2}$ konvergiert.

Wird
\[\pi(n)-\pi(n-1)=a_n\]
gesetzt, so ist daher für $s>1$
\[\begin{aligned}\sum\limits_{n=2}^{\infty}\frac{a_n\log n}{n^s}&=\sum\limits_{p}\frac{\log p}{p^s}\\&=-\frac{\zeta'(s)}{\zeta(s)}-\sum\limits_{n=1}^{\infty}\frac{c_n}{n^s},\end{aligned}\]
\FA{37-3}\[\sum\limits_{n=2}^{\infty}\left(a_n-\frac{1}{\log n}\right)\frac{\log n}{n^s}=-\frac{\zeta'(s)}{\zeta(s)}-\zeta(s)-\sum\limits_{n=1}^{\infty}\frac{c_n}{n^s}+1.\tag{3}\]

Ich behaupte, daß die rechte Seite von \FR{37-3}{(3)} für $s=1$ einen Limes hat, d. h. daß
\[\lim\limits_{s=1}\left(\frac{\zeta'(s)}{\zeta(s)}+\zeta(s)\right)\]
existiert. Wegen
\[\frac{\zeta'(s)}{\zeta(s)}+\zeta(s)=\frac{(s-1)\zeta'(s)+(s-1)\zeta^2(s)}{(s-1)\zeta(s)}\]
brauche ich mit Rücksicht auf
\[\lim\limits_{s=1}(s-1)\zeta(s)=1\]
\Pg{143}nur zu beweisen, daß
\FA{37-4}\[\lim\limits_{s=1}((s-1)\zeta'(s)+(s-1)\zeta^2(s)) \tag{4}\]
existiert.

Nach dem Schluß des \Go{\Here-s-30}{§~30} existiert
\FA{37-5}\[\lim\limits_{s=1}\frac{d}{ds}\{(s-1)\zeta(s)\}=\lim\limits_{s=1}\{(s-1)\zeta'(s)+\zeta(s)\} \tag{5}\]
und auch\footnote{In der Tat ist für das $h(s)$ am Ende des \Go{\Here-s-30}{§~30}, welches u. a. im Punkte $s=1$ den Wert 1 hat und für $s>1$ gleich $(s-1)\zeta(s)$ ist,
\[\lim\limits_{s=1}\frac{h(s)-h(1)}{s-1}=h'(1)\]
vorhanden.} der Grenzwert des in der Form $\frac{0}{0}$ auftretenden Quotienten
\[\lim\limits_{s=1}\frac{(s-1)\zeta(s)-1}{s-1}=\lim\limits_{s=1}\left(\zeta(s)-\frac{1}{s-1}\right);\]
daher existiert wegen
\[(s-1)\zeta^2(s)-\zeta(s)=\frac{(s-1)\zeta(s)-1}{s-1}\cdot(s-1)\zeta(s)\]
der Grenzwert
\FA{37-6}\[\lim\limits_{s=1}((s-1)\zeta^2(s)-\zeta(s)), \tag{6}\]
folglich durch Addition der Ausdrücke \FR{37-5}{(5)} und \FR{37-6}{(6)} der Grenzwert \FR{37-4}{(4)}.

Es ist also bewiesen, daß die rechte Seite von \FR{37-3}{(3)} für $s=1$ einen Limes hat. Dasselbe gilt also von der linken Seite. Diese läßt sich,
\[\sum\limits_{n=2}^{x}\left(a_n-\frac{1}{\log n}\right)=R(x)\]
gesetzt, auch so schreiben:
\[\sum\limits_{n=2}^{\infty}(R(n)-R(n-1))\frac{\log n}{n^s}=\sum\limits_{n=2}^{\infty}R(n)\left(\frac{\log n}{n^s}-\frac{\log(n+1)}{(n+1)^s}\right).\]
Also existiert
\FA{37-7}\[\lim\limits_{s=1}\sum\limits_{n=2}^{\infty}R(n)\left(\frac{\log n}{n^s}-\frac{\log(n+1)}{(n+1)^s}\right). \tag{7}\]

Es sei nun --- dies war die ad absurdum zu führende Annahme --- für alle $x\geq N$ (wo $N$ ganz ist)
\[R(x)>\frac{\delta x}{2\log^2 x};\]
\Pg{144}$N$ sei $\geq 3$ gewählt, damit für $n\geq N$ stets die Klammer in \FR{37-7}{(7)} positiv sei.\footnote{In der Tat ist
\[\begin{aligned}\frac{d}{du}\frac{\log u}{u^s}&=\frac{1}{u^{s+1}}-\frac{s\log u}{u^{s+1}}\\&<0\end{aligned}\]
für $u>e^{\frac{1}{s}}$, also gewiß für $u>e$, was auch das $s>1$ sei.} Dann ist
\[\begin{aligned}{}&\sum\limits_{n=N}^{\infty}R(n)\left(\frac{\log n}{n^s}-\frac{\log(n+1)}{(n+1)^s}\right)>\frac{\delta}{2}\sum\limits_{n=N}^{\infty}\frac{n}{\log^2 n}\left(\frac{\log n}{n^s}-\frac{\log(n+1)}{(n+1)^s}\right)\\&\quad=\frac{\delta}{2}\sum\limits_{n=N}^{\infty}\frac{\log n}{n^s}\left(\frac{n}{\log^2 n}-\frac{n-1}{\log^2(n-1)}\right)+\frac{\delta}{2}\frac{(N-1)\log N}{N^s\log^2(N-1)}.\end{aligned}\]
Nun ist
\[\begin{aligned}\frac{n}{\log^2 n}-\frac{(n-1)}{\log^2(n-1)}&=\int\limits_{n-1}^{n}\frac{d}{du}\left(\frac{u}{\log^2 u}\right)du\\&=\int\limits_{n-1}^{n}\left(\frac{1}{\log^2 u}-\frac{2}{\log^3 u}\right)du\\&=\int\limits_{n-1}^{n}\frac{1-\frac{2}{\log u}}{\log^2 u}\,du,\end{aligned}\]
also bei jedem $n\geq N$, wenn $N>e^4+1$ ist (was angenommen werden darf),
\[\begin{aligned}{}&>\frac{1}{2}\int\limits_{n-1}^{n}\frac{du}{\log^2 u}\\&>\frac{1}{2}\frac{1}{\log^2 n},\end{aligned}\]
folglich
\FA{37-8}\[\sum\limits_{n=N}^{\infty}R(n)\left(\frac{\log n}{n^s}-\frac{\log(n+1)}{(n+1)^s}\right)>\frac{\delta}{4}\sum\limits_{n=N}^{\infty}\frac{1}{n^s\log n}. \tag{8}\]
Wenn $s$ zu 1 abnimmt, wächst aber die rechte Seite von \FR{37-8}{(8)} --- im Widerspruch zu der Existenz von \FR{37-7}{(7)} --- über alle Grenzen; denn nach Annahme von $G$ ist für passendes $x$
\[\sum\limits_{n=N}^{x}\frac{1}{n\log n}>G,\]
\Pg{145}also wegen
\[\begin{aligned}\sum\limits_{n=N}^{\infty}\frac{1}{n^s\log n}&>\sum\limits_{n=N}^{x}\frac{1}{n^s\log n}\\\liminf\limits_{s=1}\sum\limits_{n=N}^{\infty}\frac{1}{n^s\log n}&\geq\lim\limits_{s=1}\sum\limits_{n=N}^{x}\frac{1}{n^s\log n}\\&>G.\end{aligned}\]

2. Aus
\[\pi(x)\leq\int\limits_{2}^{x}\frac{du}{\log u}-\frac{\delta x}{\log^2 x}\qquad(x\geq\xi)\]
kommt der Widerspruch ganz ebenso heraus, da von einer gewissen Stelle an
\[R(n)<-\frac{\delta n}{2\log^2 n}\]
wäre.

Damit ist im Spezialfalle $q=2$ der Satz bewiesen.

\Sect{38}{§~38.\SourceMark{38}}{Hilfssatz aus der Differentialrechnung.}{§ 38. Hilfssatz aus der Differentialrechnung.}

Für den allgemeinen Beweis brauche ich den

\textbf{Satz:} {\itshape Es sei $h(s)$ für $s>0$ definiert und beliebig oft differentiierbar; wenn für $s>1$
\[g(s)=\frac{h(s)-h(1)}{s-1}\]
gesetzt wird, so ist für zu 1 abnehmendes $s$ bei jedem $\nu\geq 0$
\[\lim\limits_{s=1}g^{(\nu)}(s)\]
vorhanden.\par}

\textbf{Beweis:} Für $s>1$ ist nach dem Taylorschen Satz mit \Example{125}Restglied $(\nu+2)$ter Ordnung
\FA{38-1}\[h(s)=h(1)+\frac{s-1}{1!}h'(1)+\cdots+\frac{(s-1)^{\nu+1}}{(\nu+1)!}h^{(\nu+1)}(1)+\psi(s), \tag{1}\]
wo
\[\psi(s)=\frac{(s-1)^{\nu+2}}{(\nu+2)!}h^{(\nu+2)}(1+\Theta_0(s-1))\qquad(0<\Theta_0<1)\]
ist; für $s>0$ ist die durch \FR{38-1}{(1)} definierte Funktion $\psi(s)$ beliebig oft \Pg{146}differentiierbar. Die Anwendung des Taylorschen Satzes mit Restglied $(\nu+1)$ter Ordnung auf $h'(s)$ ergibt
\[h'(s)=h'(1)+\frac{s-1}{1!}h''(1)+\cdots+\frac{(s-1)^{\nu}}{\nu!}h^{(\nu+1)}(1)+\psi'(s),\]
wo das Restglied $\psi'(s)$ die Ableitung des alten Restgliedes $\psi(s)$ sein muß und zwar
\[\psi'(s)=\frac{(s-1)^{\nu+1}}{(\nu+1)!}h^{(\nu+2)}(1+\Theta_1(s-1))\qquad(0<\Theta_1<1)\]
ist; die Anwendung auf $h''(s)$ mit Restglied $\nu$ter Ordnung liefert
\[h''(s)=h''(1)+\frac{s-1}{1!}h'''(1)+\cdots+\frac{(s-1)^{\nu-1}}{(\nu-1)!}h^{(\nu+1)}(1)+\psi''(s),\]
wo
\[\psi''(s)=\frac{(s-1)^{\nu}}{\nu!}h^{(\nu+2)}(1+\Theta_2(s-1))\qquad(0<\Theta_2<1)\]
ist, usf. bis zu
\[h^{(\nu)}(s)=h^{(\nu)}(1)+\frac{s-1}{1!}h^{(\nu+1)}(1)+\psi^{(\nu)}(s),\]
wo
\[\psi^{(\nu)}(s)=\frac{(s-1)^2}{2!}h^{(\nu+2)}(1+\Theta_{\nu}(s-1))\qquad(0<\Theta_{\nu}<1)\]
ist.

Nun ist für $s>1$
\[\begin{aligned}g^{(\nu)}(s)&=\frac{d^{\nu}}{ds^{\nu}}\left(\frac{h(s)-h(1)}{s-1}\right)\\&=\frac{d^{\nu}}{ds^{\nu}}\left(h'(1)+\frac{s-1}{2!}h''(1)+\cdots+\frac{(s-1)^{\nu}}{(\nu+1)!}h^{(\nu+1)}(1)+\frac{\psi(s)}{s-1}\right).\end{aligned}\]
Hierin ist
\[\lim\limits_{s=1}\frac{d^{\nu}}{ds^{\nu}}\left(h'(1)+\frac{s-1}{2!}h''(1)+\cdots+\frac{(s-1)^{\nu}}{(\nu+1)!}h^{(\nu+1)}(1)\right)=\frac{h^{(\nu+1)}(1)}{\nu+1};\]
in dem allgemeinen Gliede der rechten Seite von
\[\frac{d^{\nu}}{ds^{\nu}}\left(\frac{\psi(s)}{s-1}\right)=\psi^{(\nu)}(s)\frac{1}{s-1}-\binom{\nu}{1}\psi^{(\nu-1)}(s)\frac{1}{(s-1)^2}+\cdots+(-1)^{\nu}\psi(s)\frac{\nu!}{(s-1)^{\nu+1}}\]
ist wegen
\[\begin{aligned}{}&\frac{\psi^{(\varrho)}(s)}{(s-1)^{\nu-\varrho+1}}=\frac{s-1}{(\nu-\varrho+2)!}h^{(\nu+2)}(1+\Theta_{\varrho}(s-1))\qquad\left(\begin{gathered}\varrho=0,\cdots,\nu\\0<\Theta_{\varrho}<1\end{gathered}\right)\\&\lim\limits_{s=1}\frac{\psi^{(\varrho)}(s)}{(s-1)^{\nu-\varrho+1}}=0;\end{aligned}\]
daher ist
\[\lim\limits_{s=1}\frac{d^{\nu}}{ds^{\nu}}\left(\frac{\psi(s)}{s-1}\right)=0,\]
\Pg{147}also
\[\lim_{s=1} g^{(\nu)}(s)\]
vorhanden $\left(\text{und } = \frac{h^{(\nu+1)}(1)}{\nu+1}\right)$.

\Sect{39}{§~39.\SourceMark{39}}{Erledigung des allgemeinen Falls.}{§ 39. Erledigung des allgemeinen Falls.}

Aus der für $s > 1$ gültigen Gleichung \Go{\Here-s-37}{§~37}, \FR{37-3}{(3)}
\[\sum\limits_{n=2}^{\infty}\left(a_n - \frac{1}{\log n}\right)\frac{\log n}{n^s} = -\frac{\zeta'(s)}{\zeta(s)} - \zeta(s) - \sum\limits_{n=1}^{\infty}\frac{c_n}{n^s} + 1\]
folgt für $s > 1$ und jedes ganze $q > 2$ durch $(q-2)$maliges Differentiieren:
\FA{39-1}\[\sum\limits_{n=2}^{\infty}\left(a_n - \frac{1}{\log n}\right)\frac{\log^{q-1} n}{n^s} = (-1)^{q-1}\frac{d^{q-2}}{ds^{q-2}}\left(\frac{\zeta'(s)}{\zeta(s)} + \zeta(s)\right) + \sum\limits_{n=1}^{\infty}\frac{C_n}{n^s}, \tag{1}\]
wo die letzte Reihe rechts für $s > \frac{1}{2}$ konvergiert, also bei Abnahme von $s$ zu 1 einen Limes hat. Ich behaupte, daß auch
\FA{39-2}\[\lim_{s=1}\frac{d^{q-2}}{ds^{q-2}}\left(\frac{\zeta'(s)}{\zeta(s)} + \zeta(s)\right) \tag{2}\]
existiert; wegen
\[\frac{\zeta'(s)}{\zeta(s)} + \zeta(s) = \frac{(s-1)\zeta'(s) + (s-1)\zeta^2(s)}{(s-1)\zeta(s)}\]
und mit Rücksicht darauf, daß im \Go{\Here-s-30}{§~30} für jedes $\nu$ die Existenz von
\[\lim_{s=1}\frac{d^{\nu}}{ds^{\nu}}((s-1)\zeta(s))\]
festgestellt war, habe ich also nur noch zu beweisen, daß für jedes $\nu$
\[\lim_{s=1}\frac{d^{\nu}}{ds^{\nu}}((s-1)\zeta'(s) + (s-1)\zeta^2(s))\]
existiert.

Es ist
\[\begin{aligned}(s-1)\zeta'(s) + (s-1)\zeta^2(s) &= (s-1)\zeta'(s) + \zeta(s) + \{(s-1)\zeta(s) - 1\}\zeta(s)\\ &= \frac{d}{ds}\{(s-1)\zeta(s)\} + \{(s-1)\zeta(s) - 1\}\zeta(s).\end{aligned}\]
Ich habe also nur für jedes $\nu$ die Existenz von
\[\lim_{s=1}\frac{d^{\nu}}{ds^{\nu}}(\{(s-1)\zeta(s) - 1\}\zeta(s))\]
zu beweisen.

\Pg{148}Wegen
\[\{(s-1)\zeta(s) - 1\}\zeta(s) = \left(\zeta(s) - \frac{1}{s-1}\right)(s-1)\zeta(s)\]
ist nur zu beweisen, daß
\FA{39-3}\[\lim_{s=1}\frac{d^{\nu}}{ds^{\nu}}\left(\zeta(s) - \frac{1}{s-1}\right) \tag{3}\]
existiert.

Dies folgt aus dem Satz des \Go{\Here-s-38}{§~38}, wenn er auf die Funktion $h(s)$ vom Ende des \Go{\Here-s-30}{§~30} angewendet wird, welche u. a. für $s > 1$
\[= (s-1)\zeta(s)\]
war und für $s = 1$ den Wert 1 hat, sowie eben die Voraussetzungen jenes Satzes erfüllt. Wegen
\[\begin{aligned}g(s) &= \frac{(s-1)\zeta(s) - 1}{s-1}\\ &= \zeta(s) - \frac{1}{s-1}\end{aligned}\]
existiert also der Grenzwert \FR{39-3}{(3)} und mithin der Grenzwert \FR{39-2}{(2)}.

Nach \FR{39-1}{(1)} existiert daher für jedes $q \geq 2$
\FA{39-4}\[\lim_{s=1}\sum\limits_{n=2}^{\infty}\left(a_n - \frac{1}{\log n}\right)\frac{\log^{q-1} n}{n^s} = \lim_{s=1}\sum\limits_{n=2}^{\infty} R(n)\left(\frac{\log^{q-1} n}{n^s} - \frac{\log^{q-1}(n+1)}{(n+1)^s}\right). \tag{4}\]
Wäre nun für alle hinreichend großen $x$
\[\pi(x) \geq \int\limits_{2}^{x}\frac{du}{\log u} + \frac{\delta x}{\log^q x}\]
bzw.
\[\pi(x) \leq \int\limits_{2}^{x}\frac{du}{\log u} - \frac{\delta x}{\log^q x},\]
so wäre für alle ganzen $n \geq N$
\FA{39-5}\[R(n) > \frac{\delta}{2}\frac{n}{\log^q n} \tag{5}\]
bzw.
\FA{39-6}\[R(n) < -\frac{\delta}{2}\frac{n}{\log^q n}; \tag{6}\]
$N$ sei $> e^{q-1}$ gewählt, damit für $s > 1$, $n \geq N$ stets
\[\frac{\log^{q-1} n}{n^s} - \frac{\log^{q-1}(n+1)}{(n+1)^s} > 0\]
\Pg{149}sei\footnote{In der Tat ist
\[\begin{aligned}\frac{d}{du}\frac{\log^{q-1} u}{u^s} &= \frac{(q-1)\log^{q-2} u}{u^{s+1}} - \frac{s\log^{q-1} u}{u^{s+1}}\\ &< 0\end{aligned}\]
für
\[u > e^{\frac{q-1}{s}},\]
also gewiß bei allen $s > 1$ für
\[u > e^{q-1}.\]
}. Dann wäre also sowohl im Falle \FR{39-5}{(5)} als auch im Falle \FR{39-6}{(6)}
\[\begin{aligned}{}&\left|\sum\limits_{n=N}^{\infty} R(n)\left(\frac{\log^{q-1} n}{n^s} - \frac{\log^{q-1}(n+1)}{(n+1)^s}\right)\right| > \frac{\delta}{2}\sum\limits_{n=N}^{\infty}\frac{n}{\log^q n}\left(\frac{\log^{q-1} n}{n^s} - \frac{\log^{q-1}(n+1)}{(n+1)^s}\right)\\ &\qquad = \frac{\delta}{2}\sum\limits_{n=N}^{\infty}\frac{\log^{q-1} n}{n^s}\left(\frac{n}{\log^q n} - \frac{n-1}{\log^q(n-1)}\right) + \frac{\delta}{2}\frac{(N-1)\log^{q-1} N}{N^s\log^q(N-1)}.\end{aligned}\]
Nun ist, wenn $N$ überdies $> e^{2q} + 1$ angenommen wird, für $u \geq N - 1$
\[\frac{q}{\log u} < \frac{1}{2},\]
also
\[\begin{aligned}\frac{n}{\log^q n} - \frac{(n-1)}{\log^q(n-1)} &= \int\limits_{n-1}^{n}\frac{d}{du}\frac{u}{\log^q u}\,du\\ &= \int\limits_{n-1}^{n}\left(\frac{1}{\log^q u} - \frac{q}{\log^{q+1} u}\right)du\\ &> \frac{1}{2}\int\limits_{n-1}^{n}\frac{1}{\log^q u}\,du\\ &> \frac{1}{2\log^q n},\end{aligned}\]
\[\begin{aligned}\left|\sum\limits_{n=N}^{\infty} R(n)\left(\frac{\log^{q-1} n}{n^s} - \frac{\log^{q-1}(n+1)}{(n+1)^s}\right)\right| &> \frac{\delta}{2}\sum\limits_{n=N}^{\infty}\frac{\log^{q-1} n}{n^s}\frac{1}{2\log^q n}\\ &= \frac{\delta}{4}\sum\limits_{n=N}^{\infty}\frac{1}{n^s\log n},\end{aligned}\]
was wegen der Divergenz von
\[\sum\limits_{n=2}^{\infty}\frac{1}{n\log n}\]
\Pg{150}mit der Existenz des Grenzwertes auf der rechten Seite von \FR{39-4}{(4)} in Widerspruch steht.

Damit ist der Satz des \Go{\Here-s-37}{§~37} allgemein bewiesen, und damit sind auch die wichtigen Folgerungen begründet, welche in \Go{\Here-s-4}{§~4} daraus gezogen sind:

1. Wenn in
\[\pi(x) = \frac{x}{\log x - A(x)}\]
\[\lim_{x=\infty} A(x)\]
existiert, so ist
\[\lim_{x=\infty} A(x) = 1.\]

2. Es ist für jedes ganze $q \geq 1$
\[\limsup_{x=\infty}\frac{\log^q x}{x}\left(\pi(x) - \left(\frac{x}{\log x} + \cdots + \frac{(q-1)!\,x}{\log^q x}\right)\right) \geq 0,\]
\[\liminf_{x=\infty}\frac{\log^q x}{x}\left(\pi(x) - \left(\frac{x}{\log x} + \cdots + \frac{(q-1)!\,x}{\log^q x}\right)\right) \leq 0.\]

\OpenPart{part-3}{\Pg{151}Dritter Teil.}{Anwendung der Elemente der Theorie der Funktionen komplexer Variabeln.}{Dritter Teil. Anwendung der Elemente der Theorie der Funktionen komplexer Variabeln}

\setcounter{footnote}{0}\PaperStart{12}{11. Eigenschaften der Zetafunktion.}
\PartTitle{Elftes Kapitel.}{Eigenschaften der Zetafunktion.}

\Sect{40}{§~40.\SourceMark{40}}{Einführung der Zetafunktion.}{§ 40. Einführung der Zetafunktion.}

Ich erinnere zunächst an einen grundlegenden, von Weierstraß herrührenden und z. B. ganz schnell mit Hilfe des Cauchyschen Integralsatzes beweisbaren\footnote{Ein solcher Beweis steht z. B. bei H. Burkhardt, \emph{Einführung in die Theorie der analytischen Funktionen einer komplexen Veränderlichen}, 3. Aufl., Leipzig (Veit; 1908), S. 161--163.}

\textbf{Satz:} {\itshape Wenn
\[f_1(s), f_2(s), \cdots, f_n(s), \cdots\]
unendlich viele im Kreise $|s - s_0| < r$ reguläre \Example{6}analytische Funktionen der komplexen Variablen $s$ sind und
\[\sum\limits_{n=1}^{\infty} f_n(s) = f(s)\]
für $|s - s_0| < r$ gleichmäßig konvergiert, so ist $f(s)$ dort eine reguläre analytische Funktion, also gewiß beliebig oft differentiierbar; ferner ist dort für jedes $\nu = 1, 2, \cdots$
\[\sum\limits_{n=1}^{\infty} \frac{d^{\nu} f_n(s)}{ds^{\nu}} = \sum\limits_{n=1}^{\infty} f_n^{(\nu)}(s)\]
konvergent und
\[= f^{(\nu)}(s).\]
\par}

Dieser Satz liefert insbesondere: Wenn die Voraussetzung der gleichmäßigen Konvergenz in einer gewissen kreisförmigen \Example{144}Umgebung \Pg{152}jedes Punktes eines zusammenhängenden \Example{17}Bereiches, in dem die $f_n(s)$ als regulär vorausgesetzt werden (z. B. einer Halbebene) erfüllt ist, so ist $f(s)$ in jenem Bereiche regulär und dort
\[f^{(\nu)}(s) = \sum\limits_{n=1}^{\infty} f_n^{(\nu)}(s).\]

Die komplexe Variable $s$ setze ich stets $= \sigma + ti$, d. h. ich verstehe unter $\sigma$ ihren reellen Teil.

Als erste Anwendung des Satzes betrachte ich die Funktionenfolge:
\[f_n(s) = \frac{1}{n^s} \qquad (n = 1, 2, \cdots),\]
wo ich unter $n^s$ die ganze transzendente Funktion $e^{s \log n}$ verstehe, in der $\log n$ den reellen Wert des Logarithmus bezeichnet. $f_n(s)$ ist dann auch eine ganze transzendente Funktion, also gewiß für jedes $n$ in jedem Bereiche regulär. Es ist
\[\begin{aligned} |n^s| &= |n^{\sigma + ti}| \\ &= |e^{\log n (\sigma + ti)}| \\ &= e^{\log n \cdot \sigma} \\ &= n^{\sigma}, \end{aligned}\]
also
\FA{40-1}\[\sum\limits_{n=1}^{\infty} \frac{1}{n^s} \tag{1}\]
für\footnote{Diese Schreibweise $\sigma > 1$ bedeutet also: In der Halbebene $\Re(s) > 1$.} $\sigma > 1$ (absolut) konvergent; für $\sigma > 1 + \delta$, wo $\delta > 0$ fest ist, ist bei allen $n = 1, 2, \cdots$
\[\left| \frac{1}{n^s} \right| \leq \frac{1}{n^{1+\delta}},\]
also \FR{40-1}{(1)} gleichmäßig konvergent. \FR{40-1}{(1)} definiert also eine für $\sigma > 1 + \delta$ reguläre, d. h., da $\delta > 0$ beliebig war, eine für $\sigma > 1$ reguläre Funktion von $s$, welche mit $\zeta(s)$ bezeichnet werden möge. Die Zetafunktion ist also in der Halbebene $\sigma > 1$ durch die Reihe
\[\zeta(s) = \sum\limits_{n=1}^{\infty} \frac{1}{n^s}\]
definiert, und es ist ebenda
\[\zeta^{(\nu)}(s) = (-1)^{\nu} \sum\limits_{n=1}^{\infty} \frac{\log^{\nu} n}{n^s},\]
\Pg{153}da ja
\[\begin{aligned} \frac{d}{ds} \frac{1}{n^s} &= \frac{d}{ds} e^{-s \log n} \\ &= e^{-s \log n} (-\log n) \\ &= -\frac{\log n}{n^s} \end{aligned}\]
ist.

\Sect{41}{§~41.\SourceMark{41}}{Produktdarstellung der Zetafunktion mit Folgerungen.}{§ 41. Produktdarstellung der Zetafunktion mit Folgerungen.}

Wir hatten schon in \Go{\Here-s-33}{§~33} für $s > 1$ die Identität
\FA{41-1}\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{1}{n^s} &= \zeta(s) \\ &= \prod\limits_{p} \frac{1}{1 - \frac{1}{p^s}}. \end{aligned} \tag{1}\]

\textbf{Satz:} {\itshape Die Identität \FR{41-1}{(1)} gilt für $\sigma > 1$.\par}

\textbf{Beweis:} Zunächst ist für $\sigma > 1$ die Konvergenz des unendlichen Produktes gegen einen von Null verschiedenen Wert klar, da wegen
\[\left| \frac{1}{p^s} \right| = \frac{1}{p^{\sigma}}\]
die Reihe
\[\sum\limits_{p} \frac{1}{p^s}\]
absolut konvergiert und kein Glied $\frac{1}{p^s}$ den Wert 1 hat.

Wegen
\[\begin{aligned} \left| \frac{1}{p^s} \right| &\leq \frac{1}{2^{\sigma}} \\ &< \frac{1}{2} \end{aligned}\]
ist
\[\frac{1}{1 - \frac{1}{p^s}} = 1 + \frac{1}{p^s} + \frac{1}{p^{2s}} + \cdots,\]
also wegen der absoluten Konvergenz dieser Reihe und wegen der für $n_1 > 0$, $n_2 > 0$ offenbar gültigen Relation
\[n_1^s \, n_2^s = (n_1 n_2)^s\]
\Pg{154}
\[\begin{aligned} \prod\limits_{p \leq x} \frac{1}{1 - \frac{1}{p^s}} &= \prod\limits_{p \leq x} \left( 1 + \frac{1}{p^s} + \frac{1}{p^{2s}} + \cdots \right) \\ &= \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{1}{n^s}, \end{aligned}\]
wo $n$ alle Zahlen durchläuft, deren Primfaktoren sämtlich $\leq x$ sind. Daher ist
\[\begin{aligned} \prod\limits_{p \leq x} \frac{1}{1 - \frac{1}{p^s}} - \sum\limits_{n=1}^{x} \frac{1}{n^s} &= \sideset{}{'}\sum\limits_{n=x+1}^{\infty} \frac{1}{n^s}, \\ \left| \prod\limits_{p \leq x} \frac{1}{1 - \frac{1}{p^s}} - \sum\limits_{n=1}^{x} \frac{1}{n^s} \right| &< \sum\limits_{n=x+1}^{\infty} \frac{1}{n^{\sigma}}, \\ \lim\limits_{x = \infty} \left( \prod\limits_{p \leq x} \frac{1}{1 - \frac{1}{p^s}} - \sum\limits_{n=1}^{x} \frac{1}{n^s} \right) &= 0, \\ \prod\limits_{p} \frac{1}{1 - \frac{1}{p^s}} &= \sum\limits_{n=1}^{\infty} \frac{1}{n^s} \\ &= \zeta(s). \end{aligned}\]

Dieser Satz lehrt insbesondere, daß $\zeta(s)$ in der Halbebene $\sigma > 1$ keine Nullstelle hat.

Wie in \Go{\Here-s-33}{§~33} für $s > 1$ beweise ich jetzt allgemeiner den

\textbf{Satz:} {\itshape Es ist für $\sigma > 1$
\[\begin{aligned} -\frac{\zeta'(s)}{\zeta(s)} &= \sum\limits_{p, m} \frac{\log p}{p^{ms}} \\ &= \sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^s}. \end{aligned}\]
\par}

Wegen der absoluten Konvergenz kommt es bei $\sum\limits_{p, m}$ auf die Reihenfolge der Glieder nicht an.

\textbf{Beweis:} Für $|u| < 1$ ist
\[\frac{1}{1 - u} = e^{u + \frac{u^2}{2} + \cdots + \frac{u^m}{m} + \cdots},\]
also für alle Primzahlen $p$ und $\sigma > 1$
\[\frac{1}{1 - \frac{1}{p^s}} = e^{\sum\limits_{m=1}^{\infty} \frac{1}{m} \frac{1}{p^{ms}}},\]
\Pg{155}folglich nach dem vorigen Satz für $\sigma > 1$
\[\begin{aligned} \zeta(s) &= \prod\limits_{p} \frac{1}{1 - \frac{1}{p^s}} \\ &= e^{\sum\limits_{p} \sum\limits_{m=1}^{\infty} \frac{1}{m} \frac{1}{p^{ms}}} \\ &= e^{\sum\limits_{p,m} \frac{1}{m} \frac{1}{p^{ms}}}, \end{aligned}\]
wo die Doppelreihe im Exponenten absolut konvergiert (da die Reihe der absoluten Beträge dieselbe Reihe für die reelle Variable $\sigma$ ist), also beliebig geordnet werden kann. Die Reihe im Exponenten kann z. B. nach wachsendem $p^m$ geordnet werden; dann ist sie eine einfach unendliche Reihe, nämlich
\[\sum\limits_{n=2}^{\infty} \frac{\Lambda(n)}{\log n \cdot n^s},\]
die für $\sigma > 1 + \delta$ $(\delta > 0)$ gleichmäßig konvergiert (weil ihre Glieder absolut genommen $\leq$ den Gliedern für $1 + \delta$ sind), und es ergibt sich\footnote{Man beachte, daß ich jetzt --- obgleich es sehr leicht wäre --- nicht nötig habe, die Konvergenz der Reihe der Ableitungen besonders festzustellen und daß ich --- vorläufig --- hier im Komplexen das Zeichen $\log \zeta(s)$ bei der vorliegenden „logarithmischen Differentiation“ vermeide.} für $\sigma > 1$
\[\begin{aligned} \zeta'(s) &= e^{\sum\limits_{p,m} \frac{1}{m} \frac{1}{p^{ms}}} \frac{d}{ds} \sum\limits_{p,m} \frac{1}{m} \frac{1}{p^{ms}} \\ &= \zeta(s) \cdot \left( - \sum\limits_{p,m} \frac{\log p}{p^{ms}} \right), \\ - \frac{\zeta'(s)}{\zeta(s)} &= \sum\limits_{p,m} \frac{\log p}{p^{ms}} \\ &= \sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^s} \\ &= \sum\limits_{p} \frac{\log p}{p^s} + \sum\limits_{p} \frac{\log p}{p^{2s}} + \cdots \\ &= \sum\limits_{p} \frac{\log p}{p^s - 1}. \end{aligned}\]

\Sect{42}{\Pg{156}§~42.\SourceMark{42}}{Erste Methode der Fortsetzung von $\zeta(s)$ über die Gerade $\sigma = 1$ hinaus bis zur Achse des Imaginären $\sigma = 0$.}{§ 42. Erste Methode der Fortsetzung von ζ(s) über die Gerade σ= 1 hinaus bis zur Achse des Imaginären σ= 0.}

Es fragt sich nun, ob $\zeta(s)$ über die Gerade $\sigma = 1$ hinaus fortgesetzt werden kann oder nicht. Obgleich wir aus \Go{\Here-s-31}{§~31} wissen, daß für zu 1 abnehmendes $s$
\[\lim\limits_{s=1} (s - 1) \zeta(s) = 1\]
ist, so dürfen wir nicht etwa schließen, daß $s = 1$ ein Pol erster Ordnung mit dem Residuum 1 ist. Vielmehr sind wir nur berechtigt, zu sagen: $s = 1$ ist gewiß keine reguläre Stelle; falls $s = 1$ ein Pol ist (was also \Example{40}\Example{42}Fortsetzbarkeit über die Gerade $\sigma = 1$ hinüber in der Nähe der Stelle $s = 1$ bedingt), ist es ein Pol erster Ordnung mit dem Residuum 1.

Daß letzteres wirklich der Fall ist, will ich zunächst unter Benutzung der schon früher behandelten und für reelle $s > 0$ konvergenten Dirichletschen Reihe
\FA{42-1}\[1 - \frac{1}{2^s} + \frac{1}{3^s} - \frac{1}{4^s} + \cdots \tag{1}\]
beweisen. Diese Reihe ist offenbar für $\sigma > 1$ absolut konvergent, für $\sigma > 1 + \delta$ $(\delta > 0)$ gleichmäßig konvergent und für $\sigma > 1$
\[\begin{aligned}{}&= \left( 1 - \frac{2}{2^s} \right) \zeta(s) \\ &= (1 - 2^{1-s}) \zeta(s); \end{aligned}\]
in der Tat ist ja für $\sigma > 1$
\[\begin{array}{rllll} \left( 1 - \frac{2}{2^s} \right) \zeta(s) = 1 & + \frac{1}{2^s} & + \frac{1}{3^s} & + \frac{1}{4^s} & + \cdots \\ & - \frac{2}{2^s} & & - \frac{2}{4^s} & - \cdots \\ = 1 & - \frac{1}{2^s} & + \frac{1}{3^s} & - \frac{1}{4^s} & + \cdots. \end{array}\]

Ich behaupte nun, daß \FR{42-1}{(1)} für $\sigma > 0$ konvergiert und zwar in einer gewissen Umgebung jedes dieser Halbebene angehörigen Punktes gleichmäßig; das bewirkt, daß \FR{42-1}{(1)} eine für $\sigma > 0$ reguläre Funktion darstellt. Hierfür will ich aber, um nicht Versteck zu spielen, gleich die allgemeinen dahinterliegenden Sätze über Dirichletsche Reihen beweisen.

\Pg{157}Unter einer Dirichletschen Reihe verstehe ich jetzt eine Reihe
\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s},\]
wo die Koeffizienten $a_n$ und die Variable $s$ komplex sind.

\textbf{Satz:} {\itshape Es sei
\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
für $s = s_0$ konvergent oder auch nur
\[\sum\limits_{n=1}^{x} \frac{a_n}{n^{s_0}} = O(1).\]
Dann konvergiert die Reihe für alle $s$, deren reeller Teil $\sigma$ größer als der reelle Teil $\sigma_0$ von $s_0 = \sigma_0 + t_0 i$ ist, und zwar gleichmäßig in dem Rechteck
\[\sigma_0 + \delta \leq \sigma \leq \omega, \; -T \leq t \leq T,\]
wo $\delta > 0$, $\omega > \sigma_0 + \delta$, $T > 0$ ist und im übrigen $\delta, \omega, T$ beliebig, aber fest sind. Folglich, da jeder Punkt der Halbebene $\sigma > \sigma_0$ in ein solches Rechteck eingeschlossen werden kann: Die Reihe definiert eine für $\sigma > \sigma_0$ reguläre analytische Funktion.\par}

\textbf{Beweis:} Wenn
\[\sum\limits_{n=1}^{x} \frac{a_n}{n^{s_0}} = S(x)\]
gesetzt wird, ist für ganze $v, w$ $(w \geq v \geq 1)$
\[\begin{aligned} \sum\limits_{n=v}^{w} \frac{a_n}{n^s} &= \sum\limits_{n=v}^{w} \frac{S(n) - S(n-1)}{n^{s-s_0}} \\ &= \sum\limits_{n=v}^{w} S(n) \left( \frac{1}{n^{s-s_0}} - \frac{1}{(n+1)^{s-s_0}} \right) - \frac{S(v-1)}{v^{s-s_0}} + \frac{S(w)}{(w+1)^{s-s_0}}. \end{aligned}\]
Nach Voraussetzung ist für alle $n$
\[|S(n)| < A,\]
also für $\sigma > \sigma_0$
\[\left| \sum\limits_{n=v}^{w} \frac{a_n}{n^s} \right| < A \sum\limits_{n=v}^{w} \left| \frac{1}{n^{s-s_0}} - \frac{1}{(n+1)^{s-s_0}} \right| + \frac{A}{v^{\sigma-\sigma_0}} + \frac{A}{w^{\sigma-\sigma_0}}.\]
\Pg{158}Nun ist
\[\frac{1}{n^{s-s_0}} - \frac{1}{(n+1)^{s-s_0}} = (s - s_0) \int\limits_{n}^{n+1} \frac{du}{u^{s-s_0+1}},\]
da ja
\[\begin{aligned} \frac{d}{du} u^{-(s-s_0)} &= \frac{d}{du} e^{-(s-s_0) \log u} \\ &= e^{-(s-s_0) \log u} \cdot \left( - \frac{s - s_0}{u} \right) \\ &= - (s - s_0) u^{-(s-s_0+1)} \end{aligned}\]
ist. Dies Integral ist das Integral einer komplexen Funktion des reellen\footnote{Es läßt sich natürlich auch als Integral einer analytischen Funktion von $u$ interpretieren ($s$, $s_0$ sind konstant), welche in der Halbebene $\Re(u) > 0$, aber auch in der ganzen durch einen Schnitt von $u = 0$ bis $u = -\infty$ (längs der negativen reellen Achse) aufgetrennten Ebene regulär ist. Daher könnte man auch von $n$ bis $n + 1$ auf beliebiger anderer Bahn in dieser aufgeschnittenen $u$-Ebene gehen.} Argumentes $u$. Es gilt dafür die Abschätzung: Der absolute Betrag des Integrals einer stetigen Funktion ist höchstens gleich der Länge des \Example{68}Integrationsweges mal dem Maximum des absoluten Betrages des Integranden. Der absolute Betrag des Integranden ist
\[\begin{aligned} \frac{1}{|u^{s-s_0+1}|} &= \frac{1}{u^{\Re(s-s_0)+1}} \\ &\leq \frac{1}{n^{\sigma-\sigma_0+1}}; \end{aligned}\]
die Weglänge ist 1. Daher ergibt sich
\[\left| \sum\limits_{n=v}^{w} \frac{a_n}{n^s} \right| < A |s - s_0| \sum\limits_{n=v}^{w} \frac{1}{n^{\sigma-\sigma_0+1}} + \frac{A}{v^{\sigma-\sigma_0}} + \frac{A}{w^{\sigma-\sigma_0}}.\]
Hieraus folgt zunächst bei festem $s$, wo $\sigma > \sigma_0$ ist, wegen der Konvergenz von
\[\sum\limits_{n=1}^{\infty} \frac{1}{n^{\sigma-\sigma_0+1}},\]
daß nach Annahme von $\varepsilon > 0$ für $w \geq v \geq v_0 = v_0(\varepsilon)$
\[\left| \sum\limits_{n=v}^{w} \frac{a_n}{n^s} \right| < \varepsilon\]
ist, d. h.
\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
\Pg{159}konvergiert. Schärfer ergibt sich für alle $s$ des \Example{50}Gebietes $\sigma_0 + \delta \leq \sigma \leq \omega$, $-T \leq t \leq T$
\[\left|\sum\limits_{n=v}^{w} \frac{a_n}{n^s}\right| < A\,(\omega - \sigma_0 + T + |t_0|) \sum\limits_{n=v}^{w} \frac{1}{n^{1+\delta}} + \frac{A}{v^{\delta}} + \frac{A}{w^{\delta}},\]
wo die rechte Seite von $s$ unabhängig ist und für $w \geq v \geq v_0 = v_0(\varepsilon)$ kleiner als $\varepsilon$ ist, was den ausgesprochenen Satz vollständig beweist.

Eine Dirichletsche Reihe, die in einem Punkte konvergiert, konvergiert also in jedem mit Bezug auf die \Example{4}Abszisse (d. h. die Projektion auf die reelle Achse) rechts gelegenen Punkte. Wenn sie daher für jedes reelle $s$ konvergiert, so konvergiert sie für jedes komplexe $s$; \textbf{Beispiel:}
\[\sum\limits_{n=1}^{\infty} \frac{\frac{1}{n!}}{n^s}.\]
Wenn sie für kein reelles $s$ konvergiert, so konvergiert sie für kein komplexes $s$; \textbf{Beispiel:}
\[\sum\limits_{n=1}^{\infty} \frac{n!}{n^s}.\]
Abgesehen von diesen zwei extremen Fällen liefert die Einteilung (Schnitt) aller reellen Punkte in Divergenz- und Konvergenzpunkte ein $\alpha$, so daß die Reihe für $s < \alpha$ divergiert, für $s > \alpha$ konvergiert; alsdann ist sie in der Halbebene $\sigma < \alpha$ divergent, in der Halbebene $\sigma > \alpha$ konvergent. Da (in Bezug auf die Abszisse) zwischen $\alpha$ und ein $s$ der Halbebene $\sigma > \alpha$ ein $s_0$ eingeschoben werden kann, so definiert nach dem zweiten Teil des vorigen Satzes die Reihe eine für $\sigma > \alpha$ reguläre Funktion und kann dort beliebig oft gliedweise differentiiert werden.

In dem einen extremen Fall $\alpha = -\infty$ stellt die Reihe eine ganze transzendente Funktion dar und darf in der ganzen Ebene beliebig oft differentiiert werden.

Im Fall des endlichen $\alpha$ heißt die Gerade $\sigma = \alpha$ die \Example{78}Konvergenzgerade der Dirichletschen Reihe, die Zahl $\alpha$ die Konvergenzabszisse.

Da aus der absoluten Konvergenz einer Dirichletschen Reihe für $s_0$ wegen
\[\left|\frac{a_n}{n^s}\right| \leq \left|\frac{a_n}{n^{s_0}}\right|\]
unmittelbar ihre absolute Konvergenz für $\Re(s) > \Re(s_0)$ folgt, gibt es ebenso eine Gerade $\sigma = \beta$, so daß (abgesehen von den extremen Fäl\Pg{160}len $\beta = -\infty$ und $\beta = \infty$) die Reihe für $\sigma < \beta$ nicht absolut konvergiert, für $\sigma > \beta$ absolut konvergiert, und wie in \Go{\Here-s-32}{§~32} erkennt man, daß entweder
\[\alpha = \beta = -\infty\]
oder
\[\alpha = \beta = +\infty\]
oder $\alpha$ endlich und
\[\alpha \leq \beta \leq \alpha + 1\]
ist. Es folgen in der komplexen Ebene, allgemein gesprochen, von links nach rechts aufeinander: Eine Halbebene mit Divergenz, ein Streifen bedingter Konvergenz, dessen Dicke höchstens $1$ ist, und eine Halbebene absoluter Konvergenz.

Insbesondere für
\[1 - \frac{1}{2^s} + \frac{1}{3^s} - \frac{1}{4^s} + \cdots\]
ist
\[\alpha = 0,\]
da die Reihe für reelle $s > 0$ konvergiert und für $s = 0$ divergiert. Die Reihe konvergiert also für $\sigma > 0$ und stellt dort eine reguläre Funktion dar. Da diese für $\sigma > 1$
\[= (1 - 2^{1-s})\,\zeta(s)\]
ist, ist also $\zeta(s)$ über die Gerade $\sigma = 1$ hinaus mindestens bis zur Geraden $\sigma = 0$ (exkl.) fortsetzbar und in der Halbebene $\sigma > 0$ meromorph, d. h. regulär bis auf etwaige Pole. $\zeta(s)$ ist gewiß regulär für jedes $s$ dieser Halbebene, welches keine Nullstelle der ganzen transzendenten Funktion
\[1 - 2^{1-s} = 1 - e^{(1-s)\log 2}\]
ist. Diese Funktion hat als Nullstellen die Wurzeln von
\[(1 - s)\log 2 = -2\lambda\pi i \quad (\lambda \text{ ganz}),\]
d. h. die Werte
\[s = 1 + \frac{2\lambda\pi}{\log 2}\,i,\]
welche alle den reellen Teil $1$ haben und \Example{95}Nullstellen erster Ordnung sind. Jede dieser Stellen kann ein Pol (aber dann nur erster Ordnung) von $\zeta(s)$ sein, braucht es aber nicht. Genauer: $\zeta(s)$ ist in einem solchen Punkte regulär, wenn dort
\[1 - \frac{1}{2^s} + \frac{1}{3^s} - \frac{1}{4^s} + \cdots = 0\]
\Pg{161}ist, hat aber einen Pol erster Ordnung, wenn dort
\[1 - \frac{1}{2^s} + \frac{1}{3^s} - \frac{1}{4^s} + \cdots \neq 0\]
ist. Letzteres ist für $s = 1$ $(\lambda = 0)$ gewiß der Fall, da
\[1 - \frac{1}{2} + \frac{1}{3} - \frac{1}{4} + \cdots > 0\]
ist. $\zeta(s)$ hat also im Punkte $s = 1$ einen Pol erster Ordnung; dies folgt natürlich auch daraus, daß für zu $1$ abnehmendes $s$
\[\lim_{s=1}\,(s - 1)\,\zeta(s) = 1\]
ist und $s = 1$ nach dem Vorangehenden regulär oder Pol erster Ordnung war.

Ob die Reihe
\[1 - \frac{1}{2^s} + \frac{1}{3^s} - \frac{1}{4^s} + \cdots\]
in den anderen Punkten
\[s = 1 + \frac{2\lambda\pi}{\log 2}\,i \quad (\lambda \gtrless 0)\]
von Null verschieden ist oder nicht, d. h., ob dies Pole von $\zeta(s)$ sind oder nicht, tritt hier nicht ohne weiteres zutage. Aber die im nächsten Paragraphen enthaltene zweite Fortsetzungsmethode wird zeigen, daß $\zeta(s)$ für $\sigma > 0$ nur den Pol $s = 1$ hat, d. h., daß
\[(s - 1)\,\zeta(s)\]
und
\[\zeta(s) - \frac{1}{s-1}\]
für $\sigma > 0$ regulär sind.

\Sect{43}{§~43.\SourceMark{43}}{Zweite Methode der Fortsetzung von $\zeta(s)$ bis zur Achse des Imaginären und Beweis, daß $(s-1)\zeta(s)$ für $\sigma > 0$ regulär ist.}{§ 43. Zweite Methode der Fortsetzung von ζ(s) bis zur Achse des Imaginären und Beweis, daß (s-1)ζ(s) für σ> 0 regulär ist.}

Für $s \neq 1$ und alle ganzen $v \geq 1$ ist
\FA{43-1}\[\begin{aligned} \sum\limits_{n=1}^{v} \int\limits_{n}^{n+1} \frac{du}{u^s} &= \int\limits_{1}^{v+1} \frac{du}{u^s} \\ &= \frac{1}{s-1}\left(1 - \frac{1}{(v+1)^{s-1}}\right). \end{aligned} \tag{1}\]
Wenn $\sigma > 1$ ist, ist
\[\begin{aligned} \lim_{v=\infty} \left|\frac{1}{(v+1)^{s-1}}\right| &= \lim_{v=\infty} \frac{1}{(v+1)^{\sigma-1}} \\ &= 0, \end{aligned}\]
\Pg{162}also
\[\lim_{v=\infty} \frac{1}{(v+1)^{s-1}} = 0.\]
Die rechte Seite von \FR{43-1}{(1)} hat also für $v = \infty$ den Grenzwert $\frac{1}{s-1}$; daher ist für $\sigma > 1$
\[\sum\limits_{n=1}^{\infty} \int\limits_{n}^{n+1} \frac{du}{u^s} = \frac{1}{s-1};\]
diese Gleichung werde gliedweise von
\[\sum\limits_{n=1}^{\infty} \frac{1}{(n+1)^s} = \zeta(s) - 1\]
subtrahiert. Das ergibt für $\sigma > 1$
\FA{43-2}\[\zeta(s) - \frac{1}{s-1} - 1 = \sum\limits_{n=1}^{\infty} \left(\frac{1}{(n+1)^s} - \int\limits_{n}^{n+1} \frac{du}{u^s}\right). \tag{2}\]
Nun liefert die partielle Integration
\[s\int \frac{(u-n)\,du}{u^{s+1}} = -\frac{u-n}{u^s} + \int \frac{du}{u^s},\]
also
\[\begin{gathered} s\int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}} = -\frac{1}{(n+1)^s} + \int\limits_{n}^{n+1} \frac{du}{u^s}, \\ \frac{1}{(n+1)^s} - \int\limits_{n}^{n+1} \frac{du}{u^s} = -s\int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}}. \end{gathered}\]
Aus \FR{43-2}{(2)} ergibt sich also für $\sigma > 1$
\FA{43-3}\[\zeta(s) - \frac{1}{s-1} - 1 = -s\sum\limits_{n=1}^{\infty} \int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}}. \tag{3}\]

Ich behaupte nun, daß die unendliche Reihe auf der rechten Seite von \FR{43-3}{(3)}, deren Glieder gewiß für $\sigma > 0$ reguläre Funktionen sind\footnote{Das allgemeine Glied mal $-s$ ist ja für $s \neq 1$
\[= \frac{1}{(n+1)^s} - \frac{1}{s-1}\left(\frac{1}{n^{s-1}} - \frac{1}{(n+1)^{s-1}}\right),\]
bzw. für $s = 1$ der Limes hiervon
\[\frac{1}{n+1} - \int\limits_{n}^{n+1} \frac{du}{u} = \frac{1}{n+1} - \log \frac{n+1}{n};\]
also ist das allgemeine Glied mal $-s$ eine ganze transzendente Funktion von $s$; da diese für $s = 0$ verschwindet, ist natürlich auch das allgemeine Glied eine ganze transzendente Funktion.}, für \Pg{163}jedes $s$ mit reellem Teil $\sigma > 0$ konvergiert, und zwar in einer gewissen Umgebung jedes solchen $s$ gleichmäßig. Damit wird dann bewiesen sein, daß
\[\zeta(s) - \frac{1}{s-1}\]
für $\sigma > 0$ regulär ist; denn, da die Summe rechts in \FR{43-3}{(3)} dort regulär ist, so ist es auch ihr Produkt mit $-s$. Damit ist dann bewiesen, daß $\zeta(s)$ mindestens für $\sigma > 0$ mit Ausnahme des Poles erster Ordnung $s = 1$, wo das Residuum 1 ist, regulär ist.

Die Behauptung über die Summe in \FR{43-3}{(3)} folgt unmittelbar daraus, daß für $\sigma \geq \delta$ $(\delta > 0)$
\[\begin{aligned} \left| \int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}} \right| &\leq \int\limits_{n}^{n+1} \frac{|u-n|}{|u^{s+1}|}\,du \\ &\leq \int\limits_{n}^{n+1} \frac{1}{n^{\sigma+1}}\,du \\ &= \frac{1}{n^{\sigma+1}} \\ &\leq \frac{1}{n^{1+\delta}} \end{aligned}\]
ist, wo rechts das von $s$ unabhängige allgemeine positive Glied einer konvergenten Reihe steht.

\FR{43-3}{(3)} läßt sich auch so schreiben:
\FA{43-4}\[\zeta(s) - \frac{1}{s-1} = 1 - s \sum\limits_{n=1}^{\infty} \int\limits_{0}^{1} \frac{u\,du}{(n+u)^{s+1}} \tag{4}\]
oder natürlich auch ohne Anwendung der Integralabkürzung für die elementaren Funktionen
\FA{43-5}\[\zeta(s) = 1 + \frac{1}{s-1} + \sum\limits_{n=1}^{\infty} \left\{ \frac{1}{(n+1)^s} + \frac{1}{s-1} \left( \frac{1}{(n+1)^{s-1}} - \frac{1}{n^{s-1}} \right) \right\}. \tag{5}\]

\FR{43-3}{(3)}, \FR{43-4}{(4)}, \FR{43-5}{(5)} stellen also $\zeta(s)$ für $\sigma > 0$ (exkl. $s = 1$) dar.

\Pg{164}Die Einführung der Integrale hatte bisher namentlich den Vorteil, daß mit ihrer Hilfe der Nachweis der Konvergenz der Summe besonders leicht geführt werden konnte.

Es ist für diesen dritten Teil des Werkes unerheblich, ob $\zeta(s)$ über die Achse des Imaginären fortsetzbar ist und ob es bei freier Bahn eine \Example{34}eindeutige Funktion ist. Es hat eben im folgenden $\zeta(s)$ für $\sigma > 0$, $s \neq 1$ den eindeutig bestimmten Wert zu bedeuten, welchen die für $\sigma > 1$ durch die Reihe
\[\sum\limits_{n=1}^{\infty} \frac{1}{n^s}\]
definierte analytische Funktion bei beliebiger ganz in der Halbebene $\sigma > 0$ verlaufender (und natürlich den Pol 1 vermeidender) Bahn im Punkte $s$ annimmt. Dieser Wert wird z. B. durch die Formeln \FR{43-3}{(3)}, \FR{43-4}{(4)}, \FR{43-5}{(5)} dargestellt.

Ich behaupte, daß bei der in der Umgebung von $s = 1$ (mindestens mit dem Radius 1) gültigen Entwicklung
\[\zeta(s) = \frac{1}{s-1} + C_0 + C_1(s-1) + \cdots\]
$C_0$ die Eulersche Konstante ist, d. h., daß
\[\lim_{s=1} \left( \zeta(s) - \frac{1}{s-1} \right) = C\]
ist. In der Tat ist nach \FR{43-3}{(3)}
\[\begin{aligned} \lim_{s=1} \left( \zeta(s) - \frac{1}{s-1} \right) &= 1 + \sum\limits_{n=1}^{\infty} \left( \frac{1}{n+1} - \int\limits_{n}^{n+1} \frac{du}{u} \right) \\ &= 1 + \lim_{x=\infty} \left( \sum\limits_{n=1}^{x-1} \frac{1}{n+1} - \sum\limits_{n=1}^{x-1} \int\limits_{n}^{n+1} \frac{du}{u} \right) \\ &= \lim_{x=\infty} \left( \sum\limits_{n=1}^{x} \frac{1}{n} - \int\limits_{1}^{[x]} \frac{du}{u} \right) \\ &= \lim_{x=\infty} \left( \sum\limits_{n=1}^{x} \frac{1}{n} - \log([x]) \right) \\ &= C. \end{aligned}\]

Aus
\[\zeta(s) = \frac{1}{s-1} + C + C_1(s-1) + \cdots\]
\Pg{165}folgt weiter, mindestens für $0 < |s-1| < 1$,
\[\zeta'(s) = -\frac{1}{(s-1)^2} + C_1 + \cdots,\]
also für hinreichend kleine $|s-1|$ (exkl. $s = 1$)
\[\begin{aligned} \frac{\zeta'(s)}{\zeta(s)} &= \frac{-\dfrac{1}{(s-1)^2} + C_1 + \cdots}{\dfrac{1}{s-1} + C + \cdots} \\ &= -\frac{1}{s-1} + C + D_1(s-1) + D_2(s-1)^2 + \cdots, \end{aligned}\]
d. h.
\[\lim_{s=1} \left( \frac{\zeta'(s)}{\zeta(s)} + \frac{1}{s-1} \right) = C.\]

\Sect{44}{§~44.\SourceMark{44}}{Darstellung von $\zeta'(s)$ für $\sigma > 0$.}{§ 44. Darstellung von ζ'(s) für σ> 0.}

Da in der Umgebung jeder Stelle des zusammenhängenden Gebietes $\sigma > 0$, $s \neq 1$ die unendliche Reihe in den Formeln \FR{43-3}{(3)}, \FR{43-4}{(4)}, \FR{43-5}{(5)} des \Go{\Here-s-43}{vorigen Paragraphen} gleichmäßig konvergiert, darf man gliedweise differentiieren und erhält für $\sigma > 0$, $s \neq 1$ aus \FR{43-5}{(5)}
\FA{44-1}\[\left\{ \begin{aligned}{}&\zeta'(s) = -\frac{1}{(s-1)^2} \\ &+ \sum\limits_{n=1}^{\infty} \left\{ -\frac{\log(n+1)}{(n+1)^s} - \frac{1}{(s-1)^2} \left( \frac{1}{(n+1)^{s-1}} - \frac{1}{n^{s-1}} \right) - \frac{1}{s-1} \left( \frac{\log(n+1)}{(n+1)^{s-1}} - \frac{\log n}{n^{s-1}} \right) \right\}. \end{aligned} \right. \tag{1}\]

Es empfiehlt sich, auch das allgemeine Glied dieser Reihe in Integralform darzustellen. Es ist
\[\begin{aligned} -\int \frac{u\,du}{(n+u)^{s+1}} + s \int \frac{u \log(n+u)\,du}{(n+u)^{s+1}} &= -\int \frac{u\,du}{(n+u)^{s+1}} - \frac{u \log(n+u)}{(n+u)^s} \\ &\quad + \int \frac{du}{(n+u)^s} \left( \log(n+u) + \frac{u}{n+u} \right) \\ &= -\frac{u \log(n+u)}{(n+u)^s} + \int \frac{\log(n+u)}{(n+u)^s}\,du \\ &= -\frac{u \log(n+u)}{(n+u)^s} - \frac{1}{s-1} \frac{\log(n+u)}{(n+u)^{s-1}} + \frac{1}{s-1} \int \frac{du}{(n+u)^s} \\ &= -\frac{u \log(n+u)}{(n+u)^s} - \frac{1}{s-1} \frac{\log(n+u)}{(n+u)^{s-1}} - \frac{1}{(s-1)^2} \frac{1}{(n+u)^{s-1}}, \end{aligned}\]
\Pg{166}also
\[\begin{aligned}{}&-\int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}} + s \int\limits_{n}^{n+1} \frac{(u-n) \log u\,du}{u^{s+1}} = -\int\limits_{0}^{1} \frac{u\,du}{(n+u)^{s+1}} + s \int\limits_{0}^{1} \frac{u \log(n+u)\,du}{(n+u)^{s+1}} \\ &= -\frac{\log(n+1)}{(n+1)^s} - \frac{1}{s-1} \left( \frac{\log(n+1)}{(n+1)^{s-1}} - \frac{\log n}{n^{s-1}} \right) - \frac{1}{(s-1)^2} \left( \frac{1}{(n+1)^{s-1}} - \frac{1}{n^{s-1}} \right), \end{aligned}\]
was mit dem allgemeinen Gliede der Summe in \FR{44-1}{(1)} übereinstimmt. Daher ist für $\sigma > 0$, $s \neq 1$
\FA{44-2}\[\zeta'(s) = -\frac{1}{(s-1)^2} + \sum\limits_{n=1}^{\infty} \left( -\int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}} + s \int\limits_{n}^{n+1} \frac{(u-n) \log u\,du}{u^{s+1}} \right). \tag{2}\]

Das allgemeine Glied dieser Summe ist die durch formales Differentiieren nach $s$ gebildete Ableitung des in der Formel \FR{43-3}{(3)} des \Go{\Here-s-43}{vorigen Paragraphen} auftretenden Ausdrucks
\[-s \int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}}.\]
Um dem Leser die Betrachtungen über die Differentiation eines komplexen Integrals nach einem Parameter zu ersparen, habe ich den längeren, aber elementareren Weg des Textes eingeschlagen.

Da die in \FR{44-2}{(2)} auftretende Summe
\[\sum\limits_{n=1}^{\infty} \left( -\int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}} \right)\]
für sich konvergiert, kann auch geschrieben werden:
\[\zeta'(s) = -\frac{1}{(s-1)^2} - \sum\limits_{n=1}^{\infty} \int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}} + s \sum\limits_{n=1}^{\infty} \int\limits_{n}^{n+1} \frac{(u-n) \log u}{u^{s+1}}\,du.\]

Natürlich darf hier für $\sigma > 0$, $s \neq 1$ beliebig oft weiter differentiiert werden; doch brauche ich diese Formeln nicht.

\Sect{45}{§~45.\SourceMark{45}}{Beweis des \Example{92}Nichtverschwindens der Zetafunktion auf der Geraden $\sigma = 1$.}{§ 45. Beweis des Nichtverschwindens der Zetafunktion auf der Geraden σ= 1.}

In \Go{\Here-s-41}{§~41} war bewiesen worden, daß $\zeta(s)$ für $\sigma > 1$ von Null verschieden ist. Dazu kommt nunmehr der

\textbf{Satz:} {\itshape Es ist für $t \gtrless 0$
\[\zeta(1+ti) \neq 0,\]
\Pg{167}d. h. die Funktion $\zeta(s)$ hat auf der Geraden $\sigma = 1$ keine Nullstelle.\par}

\textbf{Beweis:} Ich gehe von der für $\sigma > 1$ gültigen Darstellung
\[\zeta(s) = e^{\sum\limits_{p,m}\frac{1}{mp^{ms}}}\]
aus. Für $\varepsilon > 0$, $t \gtreqless 0$ ist
\FA{45-1}\[\zeta(1 + \varepsilon + ti) = e^{\sum\limits_{p,m}\frac{1}{mp^{m(1+\varepsilon+ti)}}} \tag{1}\]
und speziell für $\varepsilon > 0$
\FA{45-2}\[\zeta(1 + \varepsilon) = e^{\sum\limits_{p,m}\frac{1}{mp^{m(1+\varepsilon)}}}. \tag{2}\]
Wenn auf beiden Seiten von \FR{45-1}{(1)} der absolute Betrag genommen wird, so ergibt sich wegen
\[\begin{aligned} \left| e^{\sum\limits_{n=1}^{\infty} u_n} \right| &= e^{\Re \sum\limits_{n=1}^{\infty} u_n} \\ &= e^{\sum\limits_{n=1}^{\infty} \Re(u_n)} \end{aligned}\]
und
\[\begin{aligned} \Re \frac{1}{mp^{m(1+\varepsilon+ti)}} &= \Re \frac{\cos(mt\log p) - i\sin(mt\log p)}{mp^{m(1+\varepsilon)}} \\ &= \frac{\cos(mt\log p)}{mp^{m(1+\varepsilon)}} \end{aligned}\]
die Gleichung
\FA{45-3}\[|\zeta(1 + \varepsilon + ti)| = e^{\sum\limits_{p,m}\frac{\cos(mt\log p)}{mp^{m(1+\varepsilon)}}}, \tag{3}\]
also auch, wenn $2t$ statt $t$ geschrieben wird, für $\varepsilon > 0$, $t \gtreqless 0$
\FA{45-4}\[|\zeta(1 + \varepsilon + 2ti)| = e^{\sum\limits_{p,m}\frac{\cos(2mt\log p)}{mp^{m(1+\varepsilon)}}}. \tag{4}\]
Nach \FR{45-2}{(2)}, \FR{45-3}{(3)} und \FR{45-4}{(4)} ist für $\varepsilon > 0$, $t \gtreqless 0$
\[(\zeta(1 + \varepsilon))^3 |\zeta(1 + \varepsilon + ti)|^4 |\zeta(1 + \varepsilon + 2ti)| = e^{\sum\limits_{p,m}\frac{3 + 4\cos(mt\log p) + \cos(2mt\log p)}{mp^{m(1+\varepsilon)}}}.\]
Da für jedes reelle $\varphi$
\[\begin{aligned} 3 + 4\cos\varphi + \cos 2\varphi &= 3 + 4\cos\varphi + 2\cos^2\varphi - 1 \\ &= 2 + 4\cos\varphi + 2\cos^2\varphi \\ &= 2(1 + \cos\varphi)^2 \\ &\geq 0 \end{aligned}\]
\Pg{168}ist, ist im Exponenten jedes Glied $\geq 0$, also
\[(\zeta(1 + \varepsilon))^3 |\zeta(1 + \varepsilon + ti)|^4 |\zeta(1 + \varepsilon + 2ti)| \geq 1,\]
\FA{45-5}\[|\zeta(1 + \varepsilon + ti)| \geq \frac{1}{(\zeta(1 + \varepsilon))^{\frac{3}{4}} |\zeta(1 + \varepsilon + 2ti)|^{\frac{1}{4}}}. \tag{5}\]

Nun ist für $\varepsilon > 0$
\[\begin{aligned} \zeta(1 + \varepsilon) &= \sum\limits_{n=1}^{\infty} \frac{1}{n^{1+\varepsilon}} \\ &< 1 + \int\limits_{1}^{\infty} \frac{du}{u^{1+\varepsilon}} \\ &= 1 + \frac{1}{\varepsilon}, \end{aligned}\]
also für $0 < \varepsilon \leq 1$
\[\zeta(1 + \varepsilon) < \frac{2}{\varepsilon}.\]
Dies gibt, in \FR{45-5}{(5)} eingesetzt, für $0 < \varepsilon \leq 1$, $t \gtreqless 0$
\[|\zeta(1 + \varepsilon + ti)| > \frac{\varepsilon^{\frac{3}{4}}}{2^{\frac{3}{4}} |\zeta(1 + \varepsilon + 2ti)|^{\frac{1}{4}}}\]
\FA{45-6}\[> \frac{\varepsilon^{\frac{3}{4}}}{2 |\zeta(1 + \varepsilon + 2ti)|^{\frac{1}{4}}}. \tag{6}\]

Aus \FR{45-6}{(6)} folgt
\FA{45-7}\[\left| \frac{\zeta(1 + \varepsilon + ti)}{\varepsilon} \right| > \frac{1}{2\varepsilon^{\frac{1}{4}} |\zeta(1 + \varepsilon + 2ti)|^{\frac{1}{4}}}. \tag{7}\]
Wenn nun $t \gtrless 0$ angenommen wird und $\varepsilon$ zu Null abnimmt, so konvergiert der Faktor
\[|\zeta(1 + \varepsilon + 2ti)|^{\frac{1}{4}}\]
des Nenners der rechten Seite von \FR{45-7}{(7)} gegen den endlichen Wert $|\zeta(1 + 2ti)|^{\frac{1}{4}}$, mag derselbe Null\footnote{Da der Satz $\zeta(1 + ti) \neq 0$ im Moment noch nicht bewiesen ist, ist es nicht ausgeschlossen, daß $\zeta(1 + 2ti) = 0$ ist.} oder positiv sein. Wegen des Faktors $\varepsilon^{\frac{1}{4}}$ im Nenner wächst also für zu Null abnehmendes $\varepsilon$ die rechte Seite von \FR{45-7}{(7)} über alle Grenzen, also auch die linke Seite. Daraus folgt, daß
\[\zeta(1 + ti) \neq 0\]
\Pg{169}ist; denn wäre
\[\zeta(1 + ti) = 0,\]
so wäre bei jeder Annäherung
\[\lim\limits_{s=1+ti} \frac{\zeta(s)}{s - (1 + ti)} = \zeta'(1 + ti),\]
also insbesondere für positives, abnehmendes $\varepsilon$
\[\begin{gathered} \lim\limits_{\varepsilon=0} \frac{\zeta(1 + \varepsilon + ti)}{\varepsilon} = \zeta'(1 + ti), \\ \lim\limits_{\varepsilon=0} \left| \frac{\zeta(1 + \varepsilon + ti)}{\varepsilon} \right| = |\zeta'(1 + ti)|, \end{gathered}\]
während nach dem oben Bewiesenen der Limes nicht existiert. Damit ist der Satz bewiesen.

\Sect{46}{§~46.\SourceMark{46}}{Obere Abschätzungen für $|\zeta(s)|$ und $|\zeta'(s)|$.}{§ 46. Obere Abschätzungen für |ζ(s)| und |ζ'(s)|.}

Die Ungleichung \FR{45-6}{(6)} des \Go{\Here-s-45}{vorigen Paragraphen} dient nicht nur dazu, den letzten Satz zu beweisen; sondern sie bildet eine der Grundlagen beim Beweise des Primzahlsatzes. Um sie weiter zu verwerten, soll zunächst der Nenner in \FR{46-6}{(6)} derart vergrößert werden, daß das Funktionszeichen $\zeta$ nicht mehr darin vorkommt. Dies geschieht durch folgenden

\textbf{Satz:} {\itshape Es gibt eine absolute Konstante\footnote{Im folgenden bedeuten $c_1$, $c_2$, $\cdots$ positive Konstanten, welche unabhängig von den Variabeln in den betreffenden Relationen wählbar sind. Übrigens kann jede dieser Konstanten durch jeden größeren Wert ersetzt werden. Es kommt eben nur darauf an, die Existenz einer solchen Konstanten zu beweisen, d. h. festzustellen, daß eine gewisse Funktion der Variabeln, im Falle des Textes der Quotient
\[\frac{|\zeta(\sigma + ti)|}{\log t},\]
für das betreffende Gebiet, hier für $1 \leq \sigma \leq 2$, $t \geq 2$, endlich bleibt. Die im Satz auftretende Zahl 2 bei $\sigma \leq 2$ sowohl als bei $t \geq 2$ könnte übrigens durch jede andere Größe $> 1$ ersetzt werden. Der Wortlaut des Textes genügt mir gerade. Wegen
\[|\zeta(\sigma + ti)| = |\zeta(\sigma - ti)|\]
folgt aus ihm noch unmittelbar, daß für $1 \leq \sigma \leq 2$, $t \leq -2$
\[|\zeta(\sigma + ti)| < c_1 \log(-t)\]
ist.} $c_1$, so daß für $1 \leq \sigma \leq 2$, $t \geq 2$
\[|\zeta(s)| < c_1 \log t\]
ist.\par}

\Pg{170}\textbf{Beweis:} Es ist nach \Go{\Here-s-43}{§~43}, \FR{43-3}{(3)} und \FR{43-5}{(5)} für $\sigma > 0$, $s \neq 1$
\[\zeta(s) = 1 + \frac{1}{s-1} + \sum\limits_{n=1}^{\infty} f_n(s),\]
wo
\FA{46-1}\[f_n(s) = -s \int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}} \tag{1}\]
\FA{46-2}\[= \frac{1}{(n+1)^s} + \frac{1}{s-1} \left( \frac{1}{(n+1)^{s-1}} - \frac{1}{n^{s-1}} \right) \tag{2}\]
ist.

Ich nehme $t \geq 2$ an und wende für $n = 1, 2, \cdots, [t]$ den Ausdruck \FR{46-2}{(2)}, für alle folgenden $n$ den Ausdruck \FR{46-1}{(1)} von $f_n(s)$ an. Dann ergibt sich
\[\begin{aligned} \zeta(s) &= 1 + \frac{1}{s-1} + \sum\limits_{n=1}^{t} \frac{1}{(n+1)^s} + \sum\limits_{n=1}^{t} \frac{1}{s-1} \left( \frac{1}{(n+1)^{s-1}} - \frac{1}{n^{s-1}} \right) \\ &\qquad - s \sum\limits_{n=t+1}^{\infty} \int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}} \\ &= 1 + \frac{1}{s-1} + \sum\limits_{n=1}^{t} \frac{1}{(n+1)^s} + \frac{1}{s-1} \left( \frac{1}{([t]+1)^{s-1}} - 1 \right) - s \sum\limits_{n=t+1}^{\infty} \int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}} \end{aligned}\]
\FA{46-3}\[= \sum\limits_{n=1}^{t+1} \frac{1}{n^s} + \frac{1}{s-1} \frac{1}{([t]+1)^{s-1}} - s \sum\limits_{n=t+1}^{\infty} \int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}}. \tag{3}\]
Aus \FR{46-3}{(3)}\footnote{Für eine spätere Anwendung ist es wichtig, zu beachten, daß in \FR{46-3}{(3)} natürlich statt $t$ irgend eine von $s$ unabhängige Zahl $\geq 0$ stehen könnte.} folgt für $1 \leq \sigma \leq 2$, $t \geq 2$
\[\begin{aligned} |\zeta(s)| &\leq \sum\limits_{n=1}^{t+1} \frac{1}{n^{\sigma}} + \frac{1}{|\sigma - 1 + ti|} \frac{1}{([t]+1)^{\sigma-1}} + |\sigma + ti| \sum\limits_{n=t+1}^{\infty} \int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{\sigma+1}} \\ &< \sum\limits_{n=1}^{t+1} \frac{1}{n} + \frac{1}{t} + (2+t) \sum\limits_{n=t+1}^{\infty} \int\limits_{n}^{n+1} \frac{du}{u^2} \\ &= 1 + \frac{1}{[t]+1} + \sum\limits_{n=2}^{t} \frac{1}{n} + \frac{1}{t} + (2+t) \int\limits_{[t]+1}^{\infty} \frac{du}{u^2} \end{aligned}\]
\Pg{171}
\[\begin{aligned}{}&< 1 + \frac{1}{3} + \int\limits_1^{[t]} \frac{du}{u} + \frac{1}{2} + 2t \int\limits_t^\infty \frac{du}{u^2} \\ &= 1 + \frac{1}{3} + \log [t] + \frac{1}{2} + 2 \\ &< 4 + \log t \\ &\leq \frac{4}{\log 2} \log t + \log t, \end{aligned}\]
also
\[|\zeta(s)| < c_1 \log t,\]
wenn nur
\[c_1 \geq \frac{4}{\log 2} + 1\]
angenommen wird.

Damit ist der Satz bewiesen.

Er gestattet, aus der Relation \Go{\Here-s-45}{§~45}, \FR{45-6}{(6)}
\[|\zeta(1 + \varepsilon + ti)| > \frac{\varepsilon^{\frac{3}{4}}}{2 |\zeta(1 + \varepsilon + 2ti)|^{\frac{1}{4}}} \qquad (0 < \varepsilon \leq 1,\ t \gtreqless 0)\]
für $0 < \varepsilon \leq 1$, $t \geq 2$ weiterzuschließen:
\FA{46-4}\[\begin{aligned} |\zeta(1 + \varepsilon + ti)| &> \frac{\varepsilon^{\frac{3}{4}}}{2 c_1 \log^{\frac{1}{4}} (2t)} \\ &> \frac{\varepsilon^{\frac{3}{4}}}{c_2 \log^{\frac{1}{4}} t}. \end{aligned} \tag{4}\]

Für einen späteren Zweck soll analog für $|\zeta'(s)|$ eine obere Schranke hergeleitet werden. Diese muß sich sogar auf ein Gebiet beziehen, welches über die Gerade $\sigma = 1$ hinüberreicht.

\textbf{Satz:} {\itshape Es ist für $t \geq 3$, $1 - \frac{1}{\log t} \leq \sigma \leq 2$
\[|\zeta'(s)| < c_3 \log^2 t.\]
\par}

Das Gebiet ist nach unten von einem Stück der horizontalen Geraden $t = 3$ begrenzt, nämlich von dem Stück $1 - \frac{1}{\log 3} \leq \sigma \leq 2$, rechts von dem Stück $t \geq 3$ der vertikalen Geraden $\sigma = 2$, links von der Kurve
\[\sigma = 1 - \frac{1}{\log t}, \quad t \geq 3,\]
welche die Gerade $\sigma = 1$ zur Asymptote besitzt.

\Pg{172}\textbf{Beweis:} Es ist für $\sigma > 0$, $s \neq 1$ nach \Go{\Here-s-44}{§~44}, \FR{44-1}{(1)} und \FR{44-2}{(2)}
\[\zeta'(s) = - \frac{1}{(s - 1)^2} + \sum\limits_{n=1}^{\infty} g_n(s),\]
wo
\FA{46-5}\[g_n(s) = - \frac{\log (n + 1)}{(n + 1)^s} - \frac{1}{(s - 1)^2} \left( \frac{1}{(n + 1)^{s-1}} - \frac{1}{n^{s-1}} \right) - \frac{1}{s - 1} \left( \frac{\log (n + 1)}{(n + 1)^{s-1}} - \frac{\log n}{n^{s-1}} \right) \tag{5}\]
\FA{46-6}\[= - \int\limits_n^{n+1} \frac{(u - n)\, du}{u^{s+1}} + s \int\limits_n^{n+1} \frac{(u - n) \log u\, du}{u^{s+1}} \tag{6}\]
ist. $t$ werde $\geq 3$ angenommen. Ich wende am Anfang, bis $n = [t]$, für $g_n(s)$ den Ausdruck \FR{46-5}{(5)} an, von $n = [t] + 1$ an den Ausdruck \FR{46-6}{(6)}. Dadurch ergibt sich
\[\begin{aligned} \zeta'(s) = &- \frac{1}{(s - 1)^2} - \sum\limits_{n=1}^{t} \frac{\log (n + 1)}{(n + 1)^s} - \frac{1}{(s - 1)^2} \sum\limits_{n=1}^{t} \left( \frac{1}{(n + 1)^{s-1}} - \frac{1}{n^{s-1}} \right) \\ &- \frac{1}{s - 1} \sum\limits_{n=1}^{t} \left( \frac{\log (n + 1)}{(n + 1)^{s-1}} - \frac{\log n}{n^{s-1}} \right) - \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{(u - n)\, du}{u^{s+1}} + s \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{(u - n) \log u\, du}{u^{s+1}} \\ = &- \frac{1}{(s - 1)^2} - \sum\limits_{n=1}^{t} \frac{\log (n + 1)}{(n + 1)^s} - \frac{1}{(s - 1)^2} \left( \frac{1}{([t] + 1)^{s-1}} - 1 \right) - \frac{1}{s - 1} \frac{\log ([t] + 1)}{([t] + 1)^{s-1}} \\ &- \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{(u - n)\, du}{u^{s+1}} + s \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{(u - n) \log u\, du}{u^{s+1}} \\ = &- \sum\limits_{n=1}^{t+1} \frac{\log n}{n^s} - \frac{1}{(s - 1)^2} \frac{1}{([t] + 1)^{s-1}} - \frac{1}{s - 1} \frac{\log ([t] + 1)}{([t] + 1)^{s-1}} - \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{(u - n)\, du}{u^{s+1}} \\ &+ s \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{(u - n) \log u\, du}{u^{s+1}}, \end{aligned}\]
also\footnote{In der vorangehenden Relation könnte statt $t$ irgend eine von $s$ unabhängige Zahl $\geq 0$ stehen.}
\FA{46-7}\[\left\{ \begin{aligned} |\zeta'(s)| \leq &\sum\limits_{n=1}^{t+1} \frac{\log n}{n^\sigma} + \frac{1}{(\sigma - 1)^2 + t^2} \frac{1}{([t] + 1)^{\sigma-1}} + \frac{1}{\sqrt{(\sigma - 1)^2 + t^2}} \frac{\log ([t] + 1)}{([t] + 1)^{\sigma-1}} \\ &+ \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{du}{u^{\sigma+1}} + \sqrt{\sigma^2 + t^2} \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{\log u\, du}{u^{\sigma+1}}. \end{aligned} \right. \tag{7}\]

\Pg{173}Wenn nun
\[t \geq 3, \quad 1 - \frac{1}{\log t} \leq \sigma \leq 2\]
ist, so ergibt sich einzeln für die fünf Glieder auf der rechten Seite von \FR{46-7}{(7)}:
\[\begin{aligned} \sum\limits_{n=1}^{t+1} \frac{\log n}{n^\sigma} &\leq \sum\limits_{n=1}^{t+1} \frac{\log n}{n^{1 - \frac{1}{\log t}}} \\ &\leq \log ([t] + 1) \sum\limits_{n=1}^{t+1} \frac{1}{n^{1 - \frac{1}{\log t}}} \\ &\leq \log (t + 1) \sum\limits_{n=1}^{t+1} \frac{n^{\frac{1}{\log t}}}{n} \\ &\leq \log (t + 1) ([t] + 1)^{\frac{1}{\log t}} \sum\limits_{n=1}^{t+1} \frac{1}{n} \\ &< \log (t + 1) (t + 1)^{\frac{1}{\log t}} \left( 1 + \int\limits_1^{t+1} \frac{du}{u} \right) \\ &< \log (t + 1) e^{\frac{\log (t + 1)}{\log t}} (1 + \log (t + 1)) \\ &\sim \log t \cdot e \cdot \log t, \end{aligned} \tag*{1)}\]
also
\[\sum\limits_{n=1}^{t+1} \frac{\log n}{n^\sigma} < c_4 \log^2 t.\]
\[\begin{aligned} \frac{1}{(\sigma - 1)^2 + t^2} \frac{1}{([t] + 1)^{\sigma-1}} &< \frac{1}{t^2} \frac{1}{([t] + 1)^{- \frac{1}{\log t}}} \\ &\leq \frac{1}{t^2} (t + 1)^{\frac{1}{\log t}} \\ &< \frac{c_5}{t^2} \\ &< c_5 \log^2 t. \end{aligned} \tag*{2)}\]
\Pg{174}
\[\begin{aligned} \frac{1}{\sqrt{(\sigma - 1)^2 + t^2}} \frac{\log ([t] + 1)}{([t] + 1)^{\sigma-1}} &< \frac{1}{t} \frac{\log (t + 1)}{([t] + 1)^{- \frac{1}{\log t}}} \\ &\leq \frac{1}{t} \log (t + 1) (t + 1)^{\frac{1}{\log t}} \\ &< \frac{c_6 \log t}{t} \\ &< c_6 \log^2 t. \end{aligned} \tag*{3)}\]
\[\begin{aligned} \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{du}{u^{\sigma+1}} &\leq \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{du}{u^{2 - \frac{1}{\log t}}} \\ &= \int\limits_{[t]+1}^{\infty} \frac{du}{u^{2 - \frac{1}{\log t}}} \\ &< \int\limits_t^{\infty} \frac{du}{u^{2 - \frac{1}{\log t}}} \\ &= \frac{1}{1 - \frac{1}{\log t}} \frac{1}{t^{1 - \frac{1}{\log t}}} \\ &\leq \frac{1}{1 - \frac{1}{\log 3}} \frac{e}{t} \\ &= \frac{c_7}{t} \\ &< c_7 \log^2 t. \end{aligned} \tag*{4)}\]
\[\begin{aligned} \sqrt{\sigma^2 + t^2} \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{\log u\, du}{u^{\sigma+1}} &< (2 + t) \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{\log u\, du}{u^{2 - \frac{1}{\log t}}} \\ &< 2t \int\limits_t^{\infty} \frac{\log u\, du}{u^{2 - \frac{1}{\log t}}} \\ &= 2t \left( \frac{\log t}{\left( 1 - \frac{1}{\log t} \right) t^{1 - \frac{1}{\log t}}} + \frac{1}{\left( 1 - \frac{1}{\log t} \right)^2 t^{1 - \frac{1}{\log t}}} \right) \\ &< 2t \left( \frac{c_8 \log t}{t} + \frac{c_9}{t} \right) \\ &< c_{10} \log t \\ &< c_{10} \log^2 t. \end{aligned} \tag*{5)}\]

\Pg{175}Zusammengenommen liefert also \FR{46-7}{(7)}
\[|\zeta'(s)| < c_4 \log^2 t + c_5 \log^2 t + c_6 \log^2 t + c_7 \log^2 t + c_{10} \log^2 t,\]
also
\FA{46-8}\[|\zeta'(s)| < c_3 \log^2 t \tag{8}\]
für $t \geq 3$, $1 - \frac{1}{\log t} \leq \sigma \leq 2$, womit der Satz bewiesen ist.

\textbf{Satz:} Für $t \geq 3$, $-\frac{1}{\log t} \leq \varepsilon \leq 1$ \emph{ist}
\FA{46-9}\[|\zeta(1 + \varepsilon + ti) - \zeta(1 + ti)| \leq c_3 |\varepsilon| \log^2 t. \tag{9}\]

\textbf{Beweis:} Es ist für jene $t$, $\varepsilon$ bei \Example{51}geradlinigem Integrationsweg
\[\begin{aligned} \zeta(1 + \varepsilon + ti) - \zeta(1 + ti) &= \int\limits_{1+ti}^{1+\varepsilon+ti} \zeta'(s)\,ds \\ &= \int\limits_{1}^{1+\varepsilon} \zeta'(\sigma + ti)\,d\sigma; \end{aligned}\]
weil $\sigma$ dabei zwischen $1 - \frac{1}{\log t}$ und 2 liegt, ist nach \FR{46-8}{(8)} in jedem Punkt des Integrationsweges
\[|\zeta'(\sigma + ti)| < c_3 \log^2 t;\]
also ergibt sich, da die Länge des Weges $|\varepsilon|$ ist,
\[|\zeta(1 + \varepsilon + ti) - \zeta(1 + ti)| \leq c_3 |\varepsilon| \log^2 t.\]

D. h. es ist, wenn man das Ergebnis \FR{46-9}{(9)} für positive und negative $\varepsilon$ einzeln ausspricht und im letzteren Falle
\[\varepsilon = -\eta\]
setzt,
\FA{46-10}\[|\zeta(1 + \varepsilon + ti) - \zeta(1 + ti)| \leq c_3 \varepsilon \log^2 t \qquad \text{für } t \geq 3, 0 \leq \varepsilon \leq 1, \tag{10}\]
\FA{46-11}\[|\zeta(1 - \eta + ti) - \zeta(1 + ti)| \leq c_3 \eta \log^2 t \qquad \text{für } t \geq 3, 0 \leq \eta \leq \frac{1}{\log t}. \tag{11}\]

Aus \FR{46-11}{(11)} folgt noch, da nach dem ersten Satz dieses Paragraphen für $1 \leq \sigma \leq 2$, $t \geq 2$
\FA{46-12}\[|\zeta(s)| < c_1 \log t, \tag{12}\]
also speziell für $t \geq 3$
\[|\zeta(1 + ti)| < c_1 \log t\]
ist, für $t \geq 3$, $0 \leq \eta \leq \frac{1}{\log t}$ \Pg{176}
\[\begin{aligned} |\zeta(1 - \eta + ti)| &= |(\zeta(1 - \eta + ti) - \zeta(1 + ti)) + \zeta(1 + ti)| \\ &\leq |\zeta(1 - \eta + ti) - \zeta(1 + ti)| + |\zeta(1 + ti)| \\ &< c_3 \eta \log^2 t + c_1 \log t \\ &\leq c_3 \log t + c_1 \log t, \end{aligned}\]
also in Verbindung mit \FR{46-12}{(12)} für $t \geq 3$, $1 - \frac{1}{\log t} \leq \sigma \leq 2$
\[|\zeta(s)| < c_{11} \log t.\]
Natürlich könnte dies auch direkt durch die Beweismethode erhalten werden, welche bei beiden Sätzen dieses Paragraphen angewendet wurde.

Da für $\sigma \geq 2$, $t \gtreqless 0$
\[\begin{aligned} |\zeta(s)| &\leq \sum\limits_{n=1}^{\infty} \frac{1}{n^2} \\ &= c_{12} \end{aligned}\]
und
\[\begin{aligned} |\zeta'(s)| &\leq \sum\limits_{n=1}^{\infty} \frac{\log n}{n^2} \\ &= c_{13} \end{aligned}\]
ist, so kann das Hauptergebnis dieses Paragraphen auch so geschrieben werden: Für $t \geq 3$, $\sigma \geq 1 - \frac{1}{\log t}$ ist
\FA{46-13}\[\begin{aligned} |\zeta(s)| &< c_{14} \log t, \\ |\zeta'(s)| &< c_{15} \log^2 t, \end{aligned} \tag{13}\]
also auch für $s_1 = \sigma_1 + ti$, $s_2 = \sigma_2 + ti$, $t \geq 3$, $\sigma_1 \geq 1 - \frac{1}{\log t}$, $\sigma_2 \geq 1 - \frac{1}{\log t}$
\[\begin{aligned} |\zeta(s_1) - \zeta(s_2)| &= \left| \int\limits_{s_2}^{s_1} \zeta'(s)\,ds \right| \\ &\leq |\sigma_2 - \sigma_1| c_{15} \log^2 t. \end{aligned}\]

\Sect{47}{§~47.\SourceMark{47}}{Untere Abschätzungen für $|\zeta(s)|$.}{§ 47. Untere Abschätzungen für |ζ(s)|.}

Aus der Relation \FR{46-4}{(4)} des \Go{\Here-s-46}{vorigen Paragraphen}
\FA{47-1}\[|\zeta(1 + \varepsilon + ti)| > \frac{\varepsilon^{\frac{3}{4}}}{c_2 \log^{\frac{1}{4}} t} \qquad (0 < \varepsilon \leq 1,\ t \geq 2) \tag{1}\]
\Pg{177}folgt in Verbindung mit der Relation \FR{46-10}{(10)}
\[|\zeta(1 + \varepsilon + ti) - \zeta(1 + ti)| \leq c_3 \varepsilon \log^2 t \qquad (0 \leq \varepsilon \leq 1,\ t \geq 3),\]
daß für $0 < \varepsilon \leq 1$, $t \geq 3$
\FA{47-2}\[\begin{aligned} |\zeta(1 + ti)| &= |\zeta(1 + \varepsilon + ti) - (\zeta(1 + \varepsilon + ti) - \zeta(1 + ti))| \\ &\geq |\zeta(1 + \varepsilon + ti)| - |\zeta(1 + \varepsilon + ti) - \zeta(1 + ti)| \\ &> \frac{\varepsilon^{\frac{3}{4}}}{c_2 \log^{\frac{1}{4}} t} - c_3 \varepsilon \log^2 t \\ &= \frac{\varepsilon^{\frac{3}{4}}}{c_2 \log^{\frac{1}{4}} t} (1 - c_2 c_3 \varepsilon^{\frac{1}{4}} \log^{\frac{9}{4}} t) \end{aligned} \tag{2}\]
ist. Die nur nach unten beschränkten Konstanten $c_2$ und $c_3$, sowie alle späteren $c$ können ohne Beschränkung der Allgemeinheit $> 1$ angenommen werden.\footnote{Natürlich kommen sie noch viel größer heraus, wenn man die vorigen Rechnungen numerisch verfolgt.} Ich wähle nun für jedes $t \geq 3$ den speziellen Wert
\[\begin{aligned} \varepsilon &= \left( \frac{1}{2 c_2 c_3 \log^{\frac{9}{4}} t} \right)^4 \\ &= \frac{1}{2^4 c_2^4 c_3^4 \log^9 t}, \end{aligned}\]
der wirklich zwischen 0 und 1 gelegen ist. Dann ergibt sich, da die Klammer in \FR{47-2}{(2)}
\[\begin{aligned}{}&= 1 - c_2 c_3 \frac{1}{2 c_2 c_3 \log^{\frac{9}{4}} t} \log^{\frac{9}{4}} t \\ &= \frac{1}{2} \end{aligned}\]
wird,
\FA{47-3}\[\begin{aligned} |\zeta(1 + ti)| &> \frac{1}{\left( 2 c_2 c_3 \log^{\frac{9}{4}} t \right)^3} \cdot \frac{1}{c_2 \log^{\frac{1}{4}} t} \cdot \frac{1}{2} \\ &= \frac{1}{c_{16} \log^7 t} \qquad (t \geq 3), \end{aligned} \tag{3}\]
was\footnote{Wenn man eine für alle $t \gtreqless 0$ gültige Formel haben will, brauchte man nur statt $\log t$ einzuführen: $\log(2 + |t|)$.} viel präziser ist als die früher festgestellte Tatsache des Nichtverschwindens der Funktion $\zeta(s)$ auf der Geraden $\sigma = 1$.

\Pg{178}Aus \FR{47-3}{(3)} in Verbindung mit den Relationen \FR{46-10}{(10)} und \FR{46-11}{(11)} des \Go{\Here-s-46}{§~46} folgt nunmehr für $t \geq 3$, $1 - \frac{1}{2 c_3 c_{16} \log^9 t} \leq \sigma \leq 1 + \frac{1}{2 c_3 c_{16} \log^9 t}$
\FA{47-4}\[\begin{aligned} |\zeta(\sigma + ti)| &= |\zeta(1 + ti) + (\zeta(\sigma + ti) - \zeta(1 + ti))| \\ &\geq |\zeta(1 + ti)| - |\zeta(\sigma + ti) - \zeta(1 + ti)| \\ &> \frac{1}{c_{16} \log^7 t} - c_3 |\sigma - 1| \log^2 t \\ &\geq \frac{1}{c_{16} \log^7 t} - c_3 \frac{1}{2 c_3 c_{16} \log^9 \mathrm{t}} \log^2 t \\ &= \frac{1}{2 c_{16} \log^7 t}. \end{aligned} \tag{4}\]
Für $t \geq 3$, $1 + \frac{1}{2 c_3 c_{16} \log^9 t} \leq \sigma \leq 2$ ist nach \FR{47-1}{(1)}
\FA{47-5}\[\begin{aligned} |\zeta(\sigma + ti)| &> \frac{(\sigma - 1)^{\frac{3}{4}}}{c_2 \log^{\frac{1}{4}} t} \\ &\geq \frac{1}{(2 c_3 c_{16})^{\frac{3}{4}} c_2 \log^7 t} \\ &= \frac{1}{c_{17} \log^7 t}; \end{aligned} \tag{5}\]
für $t \geq 3$, $\sigma \geq 2$ ist
\FA{47-6}\[\begin{aligned} |\zeta(\sigma + ti)| &= e^{\Re \sum\limits_{p,m} \frac{1}{m p^{m(\sigma + ti)}}} \\ &\geq e^{-\sum\limits_{p,m} \frac{1}{m p^{2m}}} \\ &= \frac{1}{c_{18}} \\ &> \frac{1}{c_{18} \log^7 t}. \end{aligned} \tag{6}\]

\FR{47-4}{(4)}, \FR{47-5}{(5)} und \FR{47-6}{(6)} besagen zusammen, wenn $2 c_3 c_{16} = c_{19}$ und $\operatorname{Max.}(2 c_{16}, c_{17}, c_{18}) = c_{20}$ gesetzt wird: Für $t \geq 3$, $\sigma \geq 1 - \frac{1}{c_{19} \log^9 t}$ ist
\[|\zeta(s)| > \frac{1}{c_{20} \log^7 t},\]
also insbesondere in diesem Gebiet $\zeta(s)$ von Null verschieden.

\Sect{48}{\Pg{179}§~48.\SourceMark{48}}{Folgerungen über $\frac{\zeta'(s)}{\zeta(s)}$.}{§ 48. Folgerungen über ζ'(s)/ζ(s).}

Für $t \geq 3$, $\sigma \geq 1 - \frac{1}{c_{19} \log^9 t}$ ist nach der letzten Formel des \Go{\Here-s-47}{vorigen Paragraphen} in Verbindung mit \Go{\Here-s-46}{§~46}, \FR{46-13}{(13)}
\[\begin{aligned} \left|\frac{\zeta'(s)}{\zeta(s)}\right| &= |\zeta'(s)| \left|\frac{1}{\zeta(s)}\right| \\ &< c_{15} \log^2 t \cdot c_{20} \log^7 t \\ &= c_{21} \log^9 t. \end{aligned}\]

Da sich $\zeta(s)$ im Rechteck $\frac{1}{2} \leq \sigma \leq 1$, $0 \leq t \leq 3$ mit Ausnahme des Poles $s = 1$ regulär verhält und auf der rechten Begrenzungslinie keine Nullstelle besitzt, so gibt es eine Größe $c_{22} > 1$ derart, daß im Rechteck $1 - \frac{1}{c_{22}} \leq \sigma \leq 1$, $0 \leq t \leq 3$ (inkl. des \Example{119}Randes) keine Nullstelle gelegen ist. A fortiori liegt also im Rechteck $1 - \frac{1}{c_{22} \log^9 3} \leq \sigma \leq 1$, $0 \leq t \leq 3$ keine Nullstelle von $\zeta(s)$, d. h. abgesehen von $s = 1$ keine singuläre Stelle von $\frac{\zeta'(s)}{\zeta(s)}$. Der Punkt $s = 1$ ist ein Pol erster Ordnung von $\zeta(s)$, also ein Pol erster Ordnung mit dem Residuum $-1$ von $\frac{\zeta'(s)}{\zeta(s)}$.

Es werde die größere der beiden Zahlen $c_{19}$ und $c_{22}$ mit $c$ bezeichnet, $c_{21}$ jetzt kurz mit $b$. Dann ergibt sich aus allem bisherigen als Hauptresultat der

\textbf{Satz:} {\itshape Die Funktion $\zeta(s)$ verschwindet nicht in dem Teil der Ebene, welcher rechts von der stetigen Kurve
\FA{48-1}\[\left\{\begin{aligned} \sigma &= 1 - \frac{1}{c \log^9 t} & &\text{für } t \geq 3, \\ \sigma &= 1 - \frac{1}{c \log^9 3} & &\text{für } -3 \leq t \leq 3, \\ \sigma &= 1 - \frac{1}{c \log^9 (-t)} & &\text{für } t \leq -3 \end{aligned}\right. \tag{1}\]
liegt, inkl. der Kurve selbst, und es ist für $t \geq 3$, $\sigma \geq 1 - \frac{1}{c \log^9 t}$
\FA{48-2}\[\left|\frac{\zeta'(s)}{\zeta(s)}\right| < b \log^9 t. \tag{2}\]
\par}

{\itshape Mit anderen Worten: Die für $\sigma > 1$ durch die Reihe
\[-\sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^s}\]
\Pg{180}dargestellte Funktion
\[\frac{\zeta'(s)}{\zeta(s)}\]
ist auf der Kurve \FR{48-1}{(1)} und rechts davon bis auf den Pol erster Ordnung $s = 1$ mit dem Residuum $-1$ regulär und genügt der Relation \FR{48-2}{(2)} für $t \geq 3$, $\sigma \geq 1 - \frac{1}{c \log^9 t}$.\par}

\setcounter{footnote}{0}\PaperStart{13}{12. Beweis des Primzahlsatzes und der schärferen Abschätzungen für die Primzahlmenge.}
\PartTitle{Zwölftes Kapitel.}{Beweis des Primzahlsatzes und der schärferen Abschätzungen für die Primzahlmenge.}

\Sect{49}{§~49.\SourceMark{49}}{Berechnung eines speziellen Integrals.}{§ 49. Berechnung eines speziellen Integrals.}

Mit Hilfe des Cauchyschen Satzes soll nunmehr eine wichtige spezielle Integralformel bewiesen werden, welche alsbald Anwendung finden wird.

Es sei $w$ eine reelle Konstante und es werde das Integral
\[\int \frac{e^{ws}}{s^2}\, ds\]
über ein beliebiges Stück der Geraden $s = 2 + ti$ von $2 + ai$ bis $2 + bi$ erstreckt. Der Integrand hat im Punkt $s = 0$ einen Pol zweiter Ordnung mit dem Residuum $w$ und ist sonst überall regulär. Das Integral
\[\int\limits_{2+ai}^{2+bi} \frac{e^{ws}}{s^2}\, ds\]
hat also gewiß einen Sinn. Ich behaupte, daß es für $a = -\infty$, $b = \infty$ einen Limes hat, d. h., daß
\[J(w) = \int\limits_{2-\infty i}^{2+\infty i} \frac{e^{ws}}{s^2}\, ds\]
konvergiert. Dies folgt unmittelbar aus
\[\left|\frac{e^{ws}}{s^2}\right| = \frac{e^{2w}}{4 + t^2},\]
\Pg{181}da
\[\int\limits_{-\infty}^{\infty} \frac{dt}{4 + t^2}\]
konvergiert.

Der Wert des Integrals $J(w)$ bestimmt sich durch den

\textbf{Satz:} {\itshape 1. Für $w \leq 0$ ist
\[J(w) = 0.\]
\par}

{\itshape 2. Für $w \geq 0$ ist
\[J(w) = 2\pi i w.\]
\par}

\textbf{Beweis:} Ich setze bei positivem $T$
\[J(w, T) = \int\limits_{2-Ti}^{2+Ti} \frac{e^{ws}}{s^2}\, ds;\]
dann ist
\[J(w) = \lim\limits_{T=\infty} J(w, T).\]

1. Es sei $w \leq 0$. Ich wende den Cauchyschen Satz auf das Gebiet an, welches von der Strecke $2 - Ti$ bis $2 + Ti$ und dem über ihr als Durchmesser nach rechts beschriebenen Halbkreise begrenzt ist. Da in diesem Gebiet $\frac{e^{ws}}{s^2}$ regulär ist, ergibt sich
\[J(w, T) = \int\limits_{2-Ti}^{2+Ti} \frac{e^{ws}}{s^2}\, ds,\]
wo rechts der Halbkreis
\[s = 2 + Te^{\varphi i}, \; -\frac{\pi}{2} \leq \varphi \leq \frac{\pi}{2}\]
gemeint ist. Die Länge dieses Weges ist $\pi T$, der Integrand in jedem Punkte des Weges mit Rücksicht auf $\sigma \geq 2$, $|s| \geq T$ absolut genommen
\[\leq \frac{e^{2w}}{T^2};\]
daher ist
\[|J(w, T)| \leq \frac{\pi e^{2w}}{T},\]
also
\[\begin{aligned} J(w) &= \lim\limits_{T=\infty} J(w, T) \\ &= 0. \end{aligned}\]

2. Es sei $w \geq 0$. Ich nehme $T > 2$ an und wende den Cauchyschen Satz auf das Gebiet an, welches von der Strecke $2 - Ti$ bis \Pg{182}$2 + Ti$ und dem über diesem Durchmesser nach links geschlagenen Halbkreise begrenzt ist. In diesem Gebiet liegt der Pol $s = 0$ mit dem Residuum $w$; daher ist
\[J(w, T) - 2\pi i w = \int\limits_{2-Ti}^{2+Ti} \frac{e^{ws}}{s^2}\, ds,\]
wo die Integration sich auf den Halbkreis
\[s = 2 + Te^{\varphi i}, \; \frac{3\pi}{2} \geq \varphi \geq \frac{\pi}{2}\]
bezieht. Die Länge dieses Halbkreises ist $\pi T$, der absolute Betrag des Integranden wegen $\sigma \leq 2$, $|s| \geq T - 2$ gleichmäßig
\[\leq \frac{e^{2w}}{(T - 2)^2};\]
dies gibt
\[\begin{aligned} |J(w, T) - 2\pi i w| &\leq \frac{\pi e^{2w} T}{(T - 2)^2}, \\ J(w) &= \lim\limits_{T=\infty} J(w, T) \\ &= 2\pi i w. \end{aligned}\]

Aus dem bewiesenen Satz folgt nachträglich für $J(w, T)$ eine noch genauere und für alle $T > 0$ gültige Abschätzung, als unterwegs gefunden war. Es ist nämlich für alle $w \gtreqless 0$
\[\begin{aligned} \left|\int\limits_{2+Ti}^{2+\infty i} \frac{e^{ws}}{s^2}\, ds\right| &\leq \int\limits_{T}^{\infty} \frac{e^{2w}}{t^2}\, dt \\ &= \frac{e^{2w}}{T}, \end{aligned}\]
ebenso
\[\begin{aligned} \left|\int\limits_{2-\infty i}^{2-Ti} \frac{e^{ws}}{s^2}\, ds\right| &\leq \int\limits_{-\infty}^{-T} \frac{e^{2w}}{t^2}\, dt \\ &= \frac{e^{2w}}{T}, \end{aligned}\]
also
\[|J(w) - J(w, T)| \leq \frac{2e^{2w}}{T},\]
d. h.
\FA{49-1}\[|J(w, T)| \leq \frac{2e^{2w}}{T} \quad \text{für } w \leq 0, \tag{1}\]
\FA{49-2}\[|J(w, T) - 2\pi i w| \leq \frac{2e^{2w}}{T} \quad \text{für } w \geq 0. \tag{2}\]

\Pg{183}Der bewiesene Satz läßt sich auch in folgender Form schreiben. Wenn für $y > 0$
\[y^s = e^{ws}\]
gesetzt ist, wo $w$ den reellen Wert von $\log y$ bezeichnet, so ergibt sich
\[\frac{1}{2\pi i}\int\limits_{2-\infty i}^{2+\infty i}\frac{y^s}{s^2}\,ds \left\{\begin{array}{ll} = 0 & \text{für } 0 < y \leq 1, \\ = \log y & \text{für } 1 \leq y, \end{array}\right.\]
und \FR{49-1}{(1)}, \FR{49-2}{(2)} liefern (wegen $\pi > 1$), falls $T > 0$ ist,
\FA{49-3}\[\left|\frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s^2}\,ds\right| < \frac{y^2}{T} \quad \text{für } 0 < y \leq 1, \tag{3}\]
\FA{49-4}\[\left|\frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s^2}\,ds - \log y\right| < \frac{y^2}{T} \quad \text{für } 1 \leq y. \tag{4}\]
Eine komplexe, von $T$ und $y$ abhängige Zahl, deren absoluter Betrag $< \frac{y^2}{T}$ ist, kann mit
\[\Theta\,\frac{y^2}{T} = \Theta(T, y)\,\frac{y^2}{T}\]
bezeichnet werden, wo
\[|\Theta| = |\Theta(T, y)| < 1\]
ist. Also ist nach \FR{49-3}{(3)} und \FR{49-4}{(4)}, wenn $T > 0$ angenommen wird,
\[\frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s^2}\,ds \left\{\begin{array}{ll} = \Theta(T, y)\,\frac{y^2}{T} & \text{für } 0 < y \leq 1, \\ = \log y + \Theta(T, y)\,\frac{y^2}{T} & \text{für } y \geq 1, \end{array}\right.\]
wo
\[|\Theta| < 1\]
ist.

\Sect{50}{§~50.\SourceMark{50}}{Darstellung von $\sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n}$ durch ein bestimmtes Integral.}{§ 50. Darstellung von Σ Λ(n) log x/n durch ein bestimmtes Integral.}

$x$ bezeichne eine beliebige positive Zahl, die nicht ganz zu sein braucht. Die für $\sigma > 1$ gültige Gleichung
\[-\frac{\zeta'(s)}{\zeta(s)} = \sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^s}\]
\Pg{184}werde mit $\frac{x^s}{s^2}$ multipliziert:
\FA{50-1}\[-\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)} = \sum\limits_{n=1}^{\infty}\frac{x^s}{s^2}\frac{\Lambda(n)}{n^s}. \tag{1}\]
Auf der geradlinigen Strecke $\sigma = 2$, $-T \leq t \leq T$, wo $T > 0$ sei, ist die Reihe auf der rechten Seite von \FR{50-1}{(1)} gleichmäßig konvergent, da dort
\[\left|\frac{x^s}{s^2}\frac{\Lambda(n)}{n^s}\right| = \frac{x^2}{4+t^2}\frac{\Lambda(n)}{n^2}\]
ist. Die Reihe darf also auf der geraden Bahn von $2 - Ti$ bis $2 + Ti$ gliedweise integriert werden; dadurch ergibt sich, wenn gleich noch durch $2\pi i$ dividiert wird:
\[\begin{aligned} -\frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}\,ds &= \frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\sum\limits_{n=1}^{\infty}\frac{x^s}{s^2}\frac{\Lambda(n)}{n^s}\,ds \\ &= \frac{1}{2\pi i}\sum\limits_{n=1}^{\infty}\int\limits_{2-Ti}^{2+Ti}\frac{x^s}{s^2}\frac{\Lambda(n)}{n^s}\,ds \\ &= \sum\limits_{n=1}^{\infty}\Lambda(n)\frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\frac{\left(\frac{x}{n}\right)^s}{s^2}\,ds. \end{aligned}\]
Nun ist für $n \leq x$
\[y = \frac{x}{n} \geq 1,\]
für $n \geq x$
\[0 < y = \frac{x}{n} \leq 1;\]
nach den Relationen \FR{49-3}{(3)} und \FR{49-4}{(4)} des \Go{\Here-s-49}{vorigen Paragraphen} ist also in den Gliedern $n = 1, 2, \cdots, [x]$
\[\left|\frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\frac{\left(\frac{x}{n}\right)^s}{s^2}\,ds - \log\frac{x}{n}\right| < \frac{x^2}{Tn^2},\]
in den Gliedern $n = [x] + 1, [x] + 2, \cdots$
\[\left|\frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\frac{\left(\frac{x}{n}\right)^s}{s^2}\,ds\right| < \frac{x^2}{Tn^2};\]
\Pg{185}daher ergibt sich
\FA{50-2}\[\begin{aligned}{}&\left|-\frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}\,ds - \sum\limits_{n=1}^{x}\Lambda(n)\log\frac{x}{n}\right| \\ &= \left|\sum\limits_{n=1}^{x}\Lambda(n)\left(\frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\frac{\left(\frac{x}{n}\right)^s}{s^2}\,ds - \log\frac{x}{n}\right) + \sum\limits_{n=x+1}^{\infty}\Lambda(n)\frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\frac{\left(\frac{x}{n}\right)^s}{s^2}\,ds\right| \\ &< \sum\limits_{n=1}^{\infty}\Lambda(n)\frac{x^2}{Tn^2} \\ &= \frac{x^2}{T}\sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^2}. \end{aligned} \tag{2}\]

Da die rechte Seite von \FR{50-2}{(2)} für $T = \infty$ den Limes $0$ hat, ist also
\[-\frac{1}{2\pi i}\lim\limits_{T=\infty}\int\limits_{2-Ti}^{2+Ti}\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}\,ds = \sum\limits_{n=1}^{x}\Lambda(n)\log\frac{x}{n}.\]
Es kann dafür einfach
\[\sum\limits_{n=1}^{x}\Lambda(n)\log\frac{x}{n} = -\frac{1}{2\pi i}\int\limits_{2-\infty i}^{2+\infty i}\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}\,ds\]
geschrieben werden, da das Integral rechts wegen
\[\left|\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}\right| \leq \frac{x^2}{4+t^2}\sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^2}\]
konvergiert.

Damit ist
\[\sum\limits_{n=1}^{x}\Lambda(n)\log\frac{x}{n}\]
genau durch ein Integral mit unendlichem Wege dargestellt. Für das Folgende ist eine Näherungsformel mit Hilfe eines Integrals über einen endlichen Weg praktischer. Es folgt, $T = x^2$ gesetzt, aus \FR{50-2}{(2)}
\[\left|-\frac{1}{2\pi i}\int\limits_{2-x^2i}^{2+x^2i}\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}\,ds - \sum\limits_{n=1}^{x}\Lambda(n)\log\frac{x}{n}\right| < \sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^2},\]
also
\[\sum\limits_{n=1}^{x}\Lambda(n)\log\frac{x}{n} = -\frac{1}{2\pi i}\int\limits_{2-x^2i}^{2+x^2i}\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}\,ds + O(1).\]

\Sect{51}{\Pg{186}§~51.\SourceMark{51}}{Anwendung des Cauchyschen Integralsatzes.}{§ 51. Anwendung des Cauchyschen Integralsatzes.}

Ich wende nun, $x > \sqrt{3}$ angenommen, den Cauchyschen Satz auf den Integranden
\[\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}\]
und den geschlossenen Integrationsweg $ABCDEFA$ an, wo
\[\begin{aligned} A &= 2 - x^2i, \\ B &= 2 + x^2i, \\ C &= 1 - \frac{1}{c\log^9(x^2)} + x^2i, \\ D &= 1 - \frac{1}{c\log^9 3} + 3i, \\ E &= 1 - \frac{1}{c\log^9 3} - 3i, \\ F &= 1 - \frac{1}{c\log^9(x^2)} - x^2i \end{aligned}\]
ist, $c$ die Konstante des \Go{\Here-s-48}{§~48} bedeutet, die Strecken $AB$, $BC$, $DE$, $FA$ geradlinig sind, $CD$ das Kurvenstück
\[\sigma = 1 - \frac{1}{c\log^9 t}, \quad x^2 \geq t \geq 3\]
und $EF$ das Kurvenstück
\[\sigma = 1 - \frac{1}{c\log^9(-t)}, \quad -3 \geq t \geq -x^2\]
bezeichnet.

$\frac{x^s}{s^2}$ ist in diesem Gebiete und auf dem Rande regulär und hat für $s = 1$ den von Null verschiedenen Wert $x$. Die Funktion $\frac{\zeta'(s)}{\zeta(s)}$ ist nach dem Satz des \Go{\Here-s-48}{§~48} in diesem Gebiete und auf dem Rande regulär mit Ausnahme des innen gelegenen Punktes $s = 1$, welcher Pol erster Ordnung mit dem Residuum $-1$ ist. Also ist der Integrand
\[\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}\]
auf dem Rande und im Innern regulär mit Ausnahme des Punktes $s = 1$, welcher Pol erster Ordnung mit dem Residuum $-x$ ist. Die Anwendung des Cauchyschen Satzes ergibt also \Pg{187}
\[\begin{aligned}{}&\int\limits_{A}^{B} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds + \int\limits_{B}^{C} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds + \int\limits_{C}^{D} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds + \int\limits_{D}^{E} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds \\ &\qquad\qquad + \int\limits_{E}^{F} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds + \int\limits_{F}^{A} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds = - 2\pi i x, \end{aligned}\]
also für das in der Schlußformel des \Go{\Here-s-50}{vorigen Paragraphen} auftretende Integral
\FA{51-1}\[\begin{aligned}{}&\qquad\qquad \int\limits_{2-x^2 i}^{2+x^2 i} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds = \int\limits_{A}^{B} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds \\ &\left\{ \begin{aligned}{}&= - 2\pi i x + \int\limits_{A}^{F} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds + \int\limits_{F}^{E} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds + \int\limits_{E}^{D} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds \\ &\qquad\qquad + \int\limits_{D}^{C} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds + \int\limits_{C}^{B} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds. \end{aligned} \right. \end{aligned} \tag{1}\]

1. Hierin ist zunächst, da auf dem Wege $ED$, dessen Länge 6 ist,
\[\left| \frac{1}{s^2} \frac{\zeta'(s)}{\zeta(s)} \right|\]
unterhalb einer von $x$ unabhängigen Konstanten liegt und dort
\[| x^s | = x^{1-\frac{1}{c \log^9 3}}\]
ist,
\FA{51-2}\[\int\limits_{E}^{D} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds = O\left( x^{1-\frac{1}{c \log^9 3}} \right). \tag{2}\]

2. Ferner ist unter Berücksichtigung der Ungleichung \FR{48-2}{(2)} des \Go{\Here-s-48}{§~48} und der Symmetrie der oberen und unteren Halbebene
\[\begin{aligned} \left| \int\limits_{C}^{B} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds \right| &= \left| \int\limits_{A}^{F} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds \right| \\ &= \left| \int\limits_{1-\frac{1}{c \log^9 (x^2)}}^{2} \frac{x^{\sigma + x^2 i}}{(\sigma + x^2 i)^2} \frac{\zeta'(\sigma + x^2 i)}{\zeta(\sigma + x^2 i)} d\sigma \right| \end{aligned}\]
\Pg{188}
\FA{51-3}\[\begin{aligned}{}&< b \log^9 (x^2) \int\limits_{1-\frac{1}{c \log^9 (x^2)}}^{2} \frac{x^\sigma}{\sigma^2 + x^4} d\sigma \\ &< b \log^9 (x^2) \int\limits_{0}^{2} \frac{x^2}{x^4} d\sigma \\ &= 2b \frac{\log^9 (x^2)}{x^2} \\ &= O\left( \frac{\log^9 x}{x^2} \right). \end{aligned} \tag{3}\]

3. Unter Berücksichtigung derselben Ungleichung ergibt sich außerdem
\FA{51-4}\[\begin{aligned}{}&\qquad\qquad \left| \int\limits_{D}^{C} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds \right| = \left| \int\limits_{F}^{E} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds \right| \\ &= \left| \int\limits_{3}^{x^2} \frac{x^{1-\frac{1}{c \log^9 t}+ti}}{\left( 1 - \frac{1}{c \log^9 t} + ti \right)^2} \frac{\zeta'\left( 1 - \frac{1}{c \log^9 t} + ti \right)}{\zeta\left( 1 - \frac{1}{c \log^9 t} + ti \right)} \left( \frac{9}{ct \log^{10} t} + i \right) dt \right| \\ &< \int\limits_{3}^{x^2} \frac{x^{1-\frac{1}{c \log^9 t}}}{t^2} b \log^9 t \left( \frac{9}{c \cdot 3 \log^{10} 3} + 1 \right) dt \\ &= O \int\limits_{3}^{x^2} \frac{x^{1-\frac{1}{c \log^9 t}}}{t^2} \log^9 t \, dt \\ &= O\left( x \log^9 x \int\limits_{3}^{x^2} \frac{x^{-\frac{1}{c \log^9 t}}}{t^2} dt \right). \end{aligned} \tag{4}\]
Von einer gewissen Stelle an ist
\[3 < e^{\sqrt[10]{\log x}} < x^2;\]
$x$ werde oberhalb dieser Stelle angenommen; das ist erlaubt, da es ja nur auf das Verhalten aller dieser Integrale für ins Unendliche wachsendes $x$ ankommt. Das Integral in \FR{51-4}{(4)} werde in zwei durch $e^{\sqrt[10]{\log x}}$ geschiedene Teile zerlegt; dann ergibt sich \Pg{189}
\[\begin{aligned} \int\limits_{3}^{x^2} \frac{x^{-\frac{1}{c \log^9 t}}}{t^2} dt &= \int\limits_{3}^{e^{\sqrt[10]{\log x}}} \frac{x^{-\frac{1}{c \log^9 t}}}{t^2} dt + \int\limits_{e^{\sqrt[10]{\log x}}}^{x^2} \frac{x^{-\frac{1}{c \log^9 t}}}{t^2} dt \\ &< x^{-\frac{1}{c \log^9 \left( e^{\sqrt[10]{\log x}} \right)}} \int\limits_{3}^{e^{\sqrt[10]{\log x}}} \frac{dt}{t^2} + \int\limits_{e^{\sqrt[10]{\log x}}}^{x^2} \frac{dt}{t^2} \\ &< x^{-\frac{1}{c \log^{\frac{9}{10}} x}} \int\limits_{3}^{\infty} \frac{dt}{t^2} + \int\limits_{e^{\sqrt[10]{\log x}}}^{\infty} \frac{dt}{t^2} \\ &= O\left( e^{-\frac{\log x}{c \log^{\frac{9}{10}} x}} \right) + O\left( e^{-\sqrt[10]{\log x}} \right) \\ &= O\left( e^{-\frac{1}{c} \sqrt[10]{\log x}} \right) + O\left( e^{-\sqrt[10]{\log x}} \right) \\ &= O\left( e^{-\frac{1}{c} \sqrt[10]{\log x}} \right), \end{aligned}\]
also, wenn dies in \FR{51-4}{(4)} eingesetzt wird,
\FA{51-5}\[\begin{aligned} \left| \int\limits_{D}^{C} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds \right| &= \left| \int\limits_{F}^{E} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds \right| \\ &= O\left( x \log^9 x \, e^{-\frac{1}{c} \sqrt[10]{\log x}} \right) \\ &= O\left( x e^{-\sqrt[11]{\log x}} \right); \end{aligned} \tag{5}\]
in der Tat ist sogar
\[\begin{aligned} \lim\limits_{x=\infty} \frac{\log^9 x \, e^{-\frac{1}{c} \sqrt[10]{\log x}}}{e^{-\sqrt[11]{\log x}}} &= \lim\limits_{y=\infty} \frac{y^9 e^{-\frac{1}{c} \sqrt[10]{y}}}{e^{-\sqrt[11]{y}}} \\ &= \lim\limits_{z=\infty} \frac{z^{990} e^{-\frac{1}{c} z^{11}}}{e^{-z^{10}}} \\ &= \lim\limits_{z=\infty} \frac{z^{990} e^{(z^{10})}}{e^{\frac{1}{c} z^{11}}} \\ &= 0. \end{aligned}\]

\Pg{190}\FR{51-2}{(2)}, \FR{51-3}{(3)} und \FR{51-5}{(5)} ergeben, in \FR{51-1}{(1)} eingesetzt,
\[\begin{aligned} \int\limits_{2-x^2 i}^{2+x^2 i} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds &= - 2\pi i x + O\left( x^{1-\frac{1}{c \log^9 3}} \right) + O\left( \frac{\log^9 x}{x^2} \right) + O\left( x e^{-\sqrt[11]{\log x}} \right) \\ &= - 2\pi i x + O\left( x e^{-\sqrt[11]{\log x}} \right), \end{aligned}\]
also in Verbindung mit der Schlußformel des \Go{\Here-s-50}{vorigen Paragraphen}
\FA{51-6}\[\sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n} = x + O\left( x e^{-\sqrt[11]{\log x}} \right). \tag{6}\]

\Sect{52}{§~52.\SourceMark{52}}{Vorläufiger Abkürzungsweg zum Primzahlsatz ohne genauere Restabschätzung.}{§ 52. Vorläufiger Abkürzungsweg zum Primzahlsatz ohne genauere Restabschätzung.}

In der Schlußformel \FR{51-6}{(6)} des \Go{\Here-s-51}{vorigen Paragraphen} liegt speziell das \Example{91}nicht triviale Resultat
\[\sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n} = O(x)\]
enthalten. Allerdings folgt dies auch leicht aus der elementar beweisbaren Formel des \Go{\Here-s-18}{§~18}
\[\begin{aligned} \sum\limits_{n=1}^{x} \Lambda(n) &= \psi(x) \\ &= O(x) \end{aligned}\]
durch die für $x \geq 1$ gültige Transformation
\FA{52-1}\[\begin{aligned} \sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n} &= \sum\limits_{n=1}^{x} (\psi(n) - \psi(n-1)) \log \frac{x}{n} \\ &= \sum\limits_{n=1}^{x} \psi(n) \left( \log \frac{x}{n} - \log \frac{x}{n+1} \right) + \psi(x) \log \frac{x}{[x]+1} \\ &= \sum\limits_{n=1}^{x} \psi(n) \log \left( 1 + \frac{1}{n} \right) + \psi(x) \log \frac{x}{[x]+1} \\ &= O \sum\limits_{n=1}^{x} n \cdot \frac{1}{n} + O\left( x \cdot \log \frac{x+1}{x} \right) \\ &= O(x) + O(1) \\ &= O(x). \end{aligned} \tag{1}\]

\Pg{191}Aber es ist ganz interessant, umgekehrt darauf aufmerksam zu machen, daß, wenn das Ergebnis des \Go{\Here-s-51}{vorigen Paragraphen} in der Genauigkeit
\[\sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n} \sim x\]
verwendet wird, wegen
\[\log\left(1 + \frac{1}{n}\right) = \frac{1}{n} + O\left(\frac{1}{n^2}\right)\]
aus der Identität \FR{52-1}{(1)} folgt\footnote{Die triviale Abschätzung
\[\psi(n) = O(n \log n)\]
(statt $O(n)$) im zweiten und dritten Gliede der nächsten rechten Seite genügt.}:
\[\begin{aligned} x + o(x) &= \sum\limits_{n=1}^{x} \psi(n) \frac{1}{n} + O \sum\limits_{n=1}^{x} \psi(n) \frac{1}{n^2} + O\left(\psi(x) \cdot \log \frac{x+1}{x}\right) \\ &= \sum\limits_{n=1}^{x} \frac{\psi(n)}{n} + O \sum\limits_{n=1}^{x} n \log n \cdot \frac{1}{n^2} + O\left(x \log x \cdot \frac{1}{x}\right) \\ &= \sum\limits_{n=1}^{x} \frac{\psi(n)}{n} + O(\log^2 x) + O(\log x), \end{aligned}\]
\FA{52-2}\[\sum\limits_{n=1}^{x} \frac{\psi(n)}{n} = x + o(x). \tag{2}\]

Das ist für uns hier ein neues Resultat, welches für sich allein gestattet, elementar zum Primzahlsatz weiter zu gelangen: Es sei $\delta > 0$ gegeben. Dann ist nach \FR{52-2}{(2)}
\[\begin{aligned} \sum\limits_{n=1}^{x+\delta x} \frac{\psi(n)}{n} &= x + \delta x + o(x + \delta x) \\ &= x + \delta x + o(x), \end{aligned}\]
also, wenn \FR{52-2}{(2)} hiervon subtrahiert wird,
\[\sum\limits_{n=x+1}^{x+\delta x} \frac{\psi(n)}{n} = \delta x + o(x).\]
Nun ist
\[\sum\limits_{n=x+1}^{x+\delta x} \frac{\psi(n)}{n} \left\{ \begin{aligned}{}&\leq \psi(x + \delta x) \sum\limits_{n=x+1}^{x+\delta x} \frac{1}{n}, \\ &\geq \psi(x) \sum\limits_{n=x+1}^{x+\delta x} \frac{1}{n}; \end{aligned} \right.\]
\Pg{192}also ist wegen\footnote{Dies folgt aus den Relationen ($v, w$ ganz, $w \geq v - 1 \geq 1$)
\[\sum\limits_{n=v}^{w} \frac{1}{n} \left\{ \begin{aligned}{}&\leq \int\limits_{v-1}^{w} \frac{du}{u} = \log \frac{w}{v-1}, \\ &\geq \int\limits_{v}^{w+1} \frac{du}{u} = \log \frac{w+1}{v} \end{aligned} \right.\]
für $v = [x] + 1$, $w = [x + \delta x]$ mit Rücksicht auf
\[\begin{aligned} [x + \delta x] &\sim (1 + \delta)[x], \\ [x + \delta x] + 1 &\sim (1 + \delta)([x] + 1). \end{aligned}\]
}
\[\sum\limits_{n=x+1}^{x+\delta x} \frac{1}{n} = \log(1 + \delta) + o(1)\]
\[\begin{aligned} \psi(x)(\log(1 + \delta) + o(1)) &\leq \delta x + o(x), \\ \psi(x + \delta x)(\log(1 + \delta) + o(1)) &\geq \delta x + o(x), \end{aligned}\]
folglich
\FA{52-3}\[\begin{aligned} \psi(x) &\leq x \cdot \frac{\delta + o(1)}{\log(1 + \delta) + o(1)} \\ &= \frac{\delta}{\log(1 + \delta)} x + o(x), \end{aligned} \tag{3}\]
\FA{52-4}\[\psi(x + \delta x) \geq \frac{\delta}{\log(1 + \delta)} x + o(x), \tag{4}\]
oder, wenn in \FR{52-4}{(4)} $x$ durch $\frac{x}{1 + \delta}$ ersetzt wird,
\FA{52-5}\[\psi(x) \geq \frac{\delta}{\log(1 + \delta)} \frac{x}{1 + \delta} + o(x). \tag{5}\]

\FR{52-3}{(3)} besagt
\[\limsup_{x=\infty} \frac{\psi(x)}{x} \leq \frac{\delta}{\log(1 + \delta)}\]
für alle $\delta > 0$, also wegen
\[\lim_{\delta=0} \frac{\delta}{\log(1 + \delta)} = 1\]
\FA{52-6}\[\limsup_{x=\infty} \frac{\psi(x)}{x} \leq 1. \tag{6}\]

\FR{52-5}{(5)} besagt
\[\liminf_{x=\infty} \frac{\psi(x)}{x} \geq \frac{\delta}{\log(1 + \delta)} \frac{1}{1 + \delta},\]
\FA{52-7}\[\liminf_{x=\infty} \frac{\psi(x)}{x} \geq 1. \tag{7}\]

\Pg{193}Folglich ist wegen \FR{52-6}{(6)} und \FR{52-7}{(7)}
\[\lim_{x=\infty} \frac{\psi(x)}{x} = 1,\]
also (vgl. \Go{\Here-s-18}{§§~18} und \Go{\Here-s-19}{19})
\[\lim_{x=\infty} \frac{\vartheta(x)}{x} = 1,\]
\[\lim_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} = 1,\]
womit der Primzahlsatz bewiesen ist.

\Sect{53}{§~53.\SourceMark{53}}{Genauere Restabschätzung beim Übergang zu $\psi(x)$ und $\vartheta(x)$.}{§ 53. Genauere Restabschätzung beim Übergang zu ψ(x) und ϑ(x).}

Ich kehre zur Schlußformel \FR{51-6}{(6)} des \Go{\Here-s-51}{§~51}
\FA{53-1}\[\sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n} = x + O\left(x e^{-\sqrt[11]{\log x}}\right) \tag{1}\]
zurück und setze
\[\delta = \delta(x) = e^{-\sqrt[12]{\log x}};\]
das ist eine für $x > 1$ zwischen $0$ und $1$ gelegene und monoton zu Null abnehmende Funktion.

Aus \FR{53-1}{(1)} folgt, wenn $(1 + \delta)x$ statt $x$ geschrieben wird,
\[\sum\limits_{n=1}^{x+\delta x} \Lambda(n) \log \frac{x + \delta x}{n} = x + \delta x + O\left((x + \delta x) e^{-\sqrt[11]{\log(x + \delta x)}}\right),\]
also wegen
\[(x + \delta x) e^{-\sqrt[11]{\log(x + \delta x)}} < 2x e^{-\sqrt[11]{\log x}}\]
\[\sum\limits_{n=1}^{x+\delta x} \Lambda(n) \log \frac{x + \delta x}{n} = x + \delta x + O\left(x e^{-\sqrt[11]{\log x}}\right),\]
\[\sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x + \delta x}{n} + \sum\limits_{n=x+1}^{x+\delta x} \Lambda(n) \log \frac{x + \delta x}{n} = x + \delta x + O\left(x e^{-\sqrt[11]{\log x}}\right),\]
folglich, wenn \FR{53-1}{(1)} hiervon subtrahiert wird, wegen
\[\log \frac{x + \delta x}{n} - \log \frac{x}{n} = \log(1 + \delta)\]
\[\log(1 + \delta) \sum\limits_{n=1}^{x} \Lambda(n) + \sum\limits_{n=x+1}^{x+\delta x} \Lambda(n) \log \frac{x + \delta x}{n} = \delta x + O\left(x e^{-\sqrt[11]{\log x}}\right).\]
\Pg{194}Hierin ist
\[\begin{aligned} 0 &\leq \sum\limits_{n=x+1}^{x+\delta x} \Lambda(n) \log \frac{x + \delta x}{n} \\ &\leq \sum\limits_{n=x+1}^{x+\delta x} \Lambda(n) \log \frac{x + \delta x}{x} \\ &= \log(1 + \delta) \sum\limits_{n=x+1}^{x+\delta x} \Lambda(n) \\ &\leq \log(1 + \delta) \sum\limits_{n=x+1}^{x+\delta x} \log n \\ &\leq \log(1 + \delta) \sum\limits_{n=x+1}^{x+\delta x} \log(2x) \\ &= \log(1 + \delta) \log(2x)([x + \delta x] - [x]) \\ &< \log(1 + \delta) \log(2x)(\delta x + 1) \\ &= O(\log(1 + \delta) \log(2x) \delta x) \\ &= O(\delta^2 x \log x); \end{aligned}\]
daher ergibt sich
\[\begin{aligned} \log(1 + \delta) \sum\limits_{n=1}^{x} \Lambda(n) &= \delta x + O\left(x e^{-\sqrt[11]{\log x}}\right) + O(\delta^2 x \log x) \\ &= \delta x + O(\delta^2 x \log x), \end{aligned}\]
da
\[\begin{aligned} e^{-\sqrt[11]{\log x}} &= o\left(e^{-2\sqrt[12]{\log x}} \log x\right) \\ &= o(\delta^2 \log x) \end{aligned}\]
ist. Ich schließe hieraus weiter:
\[\begin{aligned} \psi(x) &= \sum\limits_{n=1}^{x} \Lambda(n) \\ &= \frac{\delta}{\log(1 + \delta)} x + O\left(\frac{\delta^2}{\log(1 + \delta)} x \log x\right) \\ &= \frac{\delta}{\log(1 + \delta)} x + O(\delta x \log x). \end{aligned}\]
\Pg{195}Nun ist
\[\begin{aligned} \lim_{\varepsilon=0}\left(\frac{\varepsilon}{\log(1+\varepsilon)}-1\right)\frac{1}{\varepsilon} &= \lim_{\varepsilon=0}\frac{\varepsilon-\log(1+\varepsilon)}{\log(1+\varepsilon)}\,\frac{1}{\varepsilon} \\ &= \lim_{\varepsilon=0}\frac{\varepsilon-\varepsilon+\dfrac{\varepsilon^2}{2}-\cdots}{\varepsilon-\dfrac{\varepsilon^2}{2}+\cdots}\cdot\frac{1}{\varepsilon} \\ &= \lim_{\varepsilon=0}\frac{\frac{1}{2}-\cdots}{1-\cdots} \\ &= \tfrac{1}{2}, \end{aligned}\]
also
\[\begin{aligned} \frac{\delta}{\log(1+\delta)} &= 1+O(\delta) \\ \{ &= 1+O(\delta(x))\}; \end{aligned}\]
das ergibt
\[\begin{aligned} \psi(x) &= x+O(\delta x)+O(\delta x\log x) \\ &= x+O(\delta x\log x) \\ &= x+O(xe^{-\sqrt[12]{\log x}}\log x) \\ &= x+O\left(xe^{-\sqrt[13]{\log x}}\right), \end{aligned}\]
was viel mehr besagt als das Ergebnis
\[\psi(x)=x+o(x)\]
des \Go{\Here-s-52}{vorigen Paragraphen}.

Es besagt insbesondere für jedes konstante $q$
\[\lim_{x=\infty}\frac{\log^q x}{x}(\psi(x)-x)=0.\]

Von $\psi(x)$ schließe ich für $\vartheta(x)$ mit Rücksicht auf
\[\begin{aligned} \psi(x) &= \vartheta(x)+\vartheta(\sqrt{x})+\vartheta(\sqrt[3]{x})+\cdots \\ &= \vartheta(x)+O(\sqrt{x}\log x) \end{aligned}\]
weiter:
\[\vartheta(x)=x+O\left(xe^{-\sqrt[13]{\log x}}\right).\]

\Sect{54}{§~54.\SourceMark{54}}{Übergang von $\vartheta(x)$ zu $\pi(x)$.}{§ 54. Übergang von ϑ(x) zu π(x).}

Aus
\[\vartheta(x)-x=O\left(xe^{-\sqrt[13]{\log x}}\right)\]
\Pg{196}ergibt sich für $x\geq 2$
\[\begin{aligned} \pi(x) &= \sum\limits_{n=2}^{x}\frac{\vartheta(n)-\vartheta(n-1)}{\log n} \\ &= \sum\limits_{n=2}^{x}\frac{1}{\log n}+\sum\limits_{n=2}^{x}\frac{\vartheta(n)-n-(\vartheta(n-1)-(n-1))}{\log n} \\ &= \sum\limits_{n=2}^{x}\frac{1}{\log n}+\sum\limits_{n=2}^{x}(\vartheta(n)-n)\left(\frac{1}{\log n}-\frac{1}{\log(n+1)}\right)+\frac{1}{\log 2}+\frac{\vartheta(x)-[x]}{\log([x]+1)} \\ &= \int\limits_{2}^{x}\frac{du}{\log u}+O(1)+O\sum\limits_{n=2}^{x}ne^{-\sqrt[13]{\log n}}\frac{1}{n\log^2 n}+O\left(\frac{xe^{-\sqrt[13]{\log x}}}{\log x}\right) \\ &= \int\limits_{2}^{x}\frac{du}{\log u}+O\sum\limits_{n=2}^{x}e^{-\sqrt[13]{\log n}}+O\left(xe^{-\sqrt[13]{\log x}}\right) \\ &= \int\limits_{2}^{x}\frac{du}{\log u}+O\int\limits_{1}^{\sqrt{x}}e^{-\sqrt[13]{\log u}}\,du+O\int\limits_{\sqrt{x}}^{x}e^{-\sqrt[13]{\log u}}\,du+O\left(xe^{-\sqrt[13]{\log x}}\right) \\ &= \int\limits_{2}^{x}\frac{du}{\log u}+O(\sqrt{x}\cdot 1)+O\left(xe^{-\sqrt[13]{\log(\sqrt{x})}}\right)+O\left(xe^{-\sqrt[13]{\log x}}\right) \\ &= \int\limits_{2}^{x}\frac{du}{\log u}+O\left(xe^{-\frac{1}{\sqrt[13]{2}}\sqrt[13]{\log x}}\right) \\ &= \int\limits_{2}^{x}\frac{du}{\log u}+O\left(xe^{-\sqrt[14]{\log x}}\right). \end{aligned}\]

Damit ist für jedes $q$ bewiesen, daß
\[\lim_{x=\infty}\frac{\log^q x}{x}\left(\pi(x)-\int\limits_{2}^{x}\frac{du}{\log u}\right)=0\]
ist, und nun hat der Leser alle in \Go{\Here-s-10}{§~10} der Einleitung daraus gezogenen Folgerungen in seinen Besitz gebracht, insbesondere die Kette der Relationen
\[\begin{aligned} \pi(x) &= \frac{x}{\log x}+O\left(\frac{x}{\log^2 x}\right), \\ \pi(x) &= \frac{x}{\log x}+\frac{x}{\log^2 x}+o\left(\frac{x}{\log^2 x}\right), \end{aligned}\]
\Pg{197}
\[\begin{aligned} \pi(x) &= \frac{x}{\log x}+\frac{x}{\log^2 x}+O\left(\frac{x}{\log^3 x}\right), \\ \pi(x) &= \frac{x}{\log x}+\frac{x}{\log^2 x}+\frac{2x}{\log^3 x}+o\left(\frac{x}{\log^3 x}\right) \end{aligned}\]
usw.

\setcounter{footnote}{0}\PaperStart{14}{13. Folgerungen aus dem Primzahlsatz und den schärferen Relationen über π(x).}
\PartTitle{Dreizehntes Kapitel.}{Folgerungen aus dem Primzahlsatz und den schärferen Relationen über $\pi(x)$.}

\Sect{55}{§~55.\SourceMark{55}}{Über $\sum\limits_{p\leq x}\frac{\log p}{p}$, $\sum\limits_{p\leq x}\frac{1}{p}$ und $\sum\limits_{p\leq x}F(p)$ allgemein.}{§ 55. Über Σ log p/p, Σ 1/p und Σ F(p) allgemein.}

Ich will nun eine Reihe von weiteren, in der Einleitung noch nicht erwähnten Folgerungen aus dem Primzahlsatz und seiner genaueren Fassung ziehen und beginne mit einer Verschärfung der in \Go{\Here-s-26}{§~26} und § \Go{\Here-s-28}{28} elementar hergeleiteten Relationen über
\[\sum\limits_{p\leq x}\frac{\log p}{p}\]
und
\[\sum\limits_{p\leq x}\frac{1}{p},\]
die damals lauteten:
\[\sum\limits_{p\leq x}\frac{\log p}{p}=\log x+O(1)\]
und
\[\sum\limits_{p\leq x}\frac{1}{p}=\log\log x+B+O\left(\frac{1}{\log x}\right);\]
hierin war nach \Go{\Here-s-36}{§~36}
\[B=C-\sum\limits_{m=2}^{\infty}\sum\limits_{p}\frac{1}{mp^m}.\]

Es ist nun \Pg{198}
\[\begin{aligned} \sum\limits_{p\leq x}\frac{\log p}{p} &= \sum\limits_{n=2}^{x}\frac{\vartheta(n)-\vartheta(n-1)}{n} \\ &= \sum\limits_{n=2}^{x}\frac{1}{n}+\sum\limits_{n=2}^{x}\frac{(\vartheta(n)-n)-(\vartheta(n-1)-(n-1))}{n} \\ &= \log x+C-1+O\left(\frac{1}{x}\right)+\sum\limits_{n=2}^{x}O\left(ne^{-\sqrt[13]{\log n}}\right)\left(\frac{1}{n}-\frac{1}{n+1}\right)+\frac{1}{2}+O\left(\frac{xe^{-\sqrt[13]{\log x}}}{x}\right) \\ &= \log x+C-\frac{1}{2}+O\left(\frac{1}{x}\right)+\sum\limits_{n=2}^{x}O\left(\frac{e^{-\sqrt[13]{\log n}}}{n}\right)+O\left(e^{-\sqrt[13]{\log x}}\right). \end{aligned}\]
Hierin ist wegen
\[\frac{e^{-\sqrt[13]{\log n}}}{n}=O\left(\frac{1}{n\log^2 n}\right)\]
die Reihe
\[\sum\limits_{n=2}^{\infty}O\left(\frac{e^{-\sqrt[13]{\log n}}}{n}\right)\]
konvergent; genauer ist, wenn die Summe mit $D$ bezeichnet wird,
\[\begin{aligned} \sum\limits_{n=2}^{x}O\left(\frac{e^{-\sqrt[13]{\log n}}}{n}\right) &= D+O\int\limits_{x}^{\infty}\frac{e^{-\sqrt[13]{\log u}}}{u}\,du \\ &= D+O\int\limits_{\log x}^{\infty}e^{-\sqrt[13]{v}}\,dv \\ &= D+O\int\limits_{\log x}^{\infty}e^{-\sqrt[14]{v}}e^{-\sqrt[14]{v}}\,dv \\ &= D+O\left(e^{-\sqrt[14]{\log x}}\int\limits_{\log x}^{\infty}e^{-\sqrt[14]{v}}\,dv\right) \\ &= D+O\left(e^{-\sqrt[14]{\log x}}\right); \end{aligned}\]
daraus ergibt sich
\[\sum\limits_{p\leq x}\frac{\log p}{p}=\log x+E+O\left(e^{-\sqrt[14]{\log x}}\right),\]
also für alle $q$
\FA{55-1}\[\sum\limits_{p\leq x}\frac{\log p}{p}=\log x+E+O\left(\frac{1}{\log^q x}\right). \tag{1}\]

\Pg{199}Der Wert der Konstanten $E$ ist leicht darzustellen. Es ist für zu $1$ abnehmendes $s$ nach \Go{\Here-s-43}{§~43}
\[\begin{aligned} \sum\limits_{p,m} \frac{\log p}{p^{ms}} &= \sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^s} \\ &= -\frac{\zeta'(s)}{\zeta(s)} \\ &= \frac{1}{s-1} - C + \varepsilon_1(s) \end{aligned}\]
und
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{1}{n^s} &= \zeta(s) \\ &= \frac{1}{s-1} + C + \varepsilon_2(s), \end{aligned}\]
wo
\[\lim_{s=1} \varepsilon_1(s) = 0\]
und
\[\lim_{s=1} \varepsilon_2(s) = 0\]
ist; daher ist
\[\lim_{s=1} \sum\limits_{n=1}^{\infty} \frac{\Lambda(n)-1}{n^s} = -2C.\]

Nach \FR{55-1}{(1)} und mit Rücksicht auf
\[\sum\limits_{\substack{p,m \\ p^m \leq x \\ m \geq 2}} \frac{\log p}{p^m} = \sum\limits_{p} \frac{\log p}{p(p-1)} + o(1)\]
nebst
\[\sum\limits_{n=1}^{x} \frac{1}{n} = \log x + C + o(1)\]
ist
\[\begin{aligned} \sum\limits_{n=1}^{x} \frac{\Lambda(n)-1}{n} &= \sum\limits_{p \leq x} \frac{\log p}{p} + \sum\limits_{\substack{p,m \\ p^m \leq x \\ m \geq 2}} \frac{\log p}{p^m} - \sum\limits_{n=1}^{x} \frac{1}{n} \\ &= \log x + E + o(1) + \sum\limits_{p} \frac{\log p}{p(p-1)} - \log x - C \\ &= E - C + \sum\limits_{p} \frac{\log p}{p(p-1)} + o(1), \end{aligned}\]
\Pg{200}d. h. es ist die Reihe
\[\sum\limits_{n=1}^{\infty} \frac{\Lambda(n)-1}{n} = E - C + \sum\limits_{p} \frac{\log p}{p(p-1)}\]
konvergent. Nach dem Stetigkeitssatz Dirichletscher Reihen ist also
\[\begin{aligned} -2C &= E - C + \sum\limits_{p} \frac{\log p}{p(p-1)}, \\ E &= -C - \sum\limits_{p} \frac{\log p}{p(p-1)}, \end{aligned}\]
also für alle $q$ infolge \FR{55-1}{(1)}
\[\sum\limits_{p \leq x} \frac{\log p}{p} = \log x - C - \sum\limits_{p} \frac{\log p}{p(p-1)} + O\left(\frac{1}{\log^q x}\right),\]
was sich wegen
\[\sum\limits_{p \leq x} \frac{\log p}{p(p-1)} = \sum\limits_{p} \frac{\log p}{p(p-1)} + O \sum\limits_{n=x}^{\infty} \frac{\log n}{n^2}\]
auch so schreiben läßt:
\[\sum\limits_{p \leq x} \frac{\log p}{p-1} = \log x - C + O\left(\frac{1}{\log^q x}\right).\]

Es ist sehr interessant, daß die beiden Grenzwerte
\[\lim_{x=\infty} \left(\sum\limits_{n=1}^{x} \frac{1}{n} - \log x\right)\]
und
\[\lim_{x=\infty} \left(\log x - \sum\limits_{p \leq x} \frac{\log p}{p-1}\right)\]
denselben Wert haben.

Für
\[\sum\limits_{p \leq x} \frac{1}{p}\]
ergibt sich
\[\begin{aligned} \sum\limits_{p \leq x} \frac{1}{p} &= \sum\limits_{n=2}^{x} \frac{\vartheta(n)-\vartheta(n-1)}{n \log n} \\ &= \sum\limits_{n=2}^{x} \frac{1}{n \log n} + \sum\limits_{n=2}^{x} O\left(n e^{-\sqrt[13]{\log n}}\right) \left(\frac{1}{n \log n} - \frac{1}{(n+1)\log(n+1)}\right) + \frac{1}{2 \log 2} + O\left(\frac{x e^{-\sqrt[13]{\log x}}}{x \log x}\right) \\ &= \log \log x + A_0 + O\left(\frac{1}{x \log x}\right) + \sum\limits_{n=2}^{x} O\left(\frac{e^{-\sqrt[13]{\log n}}}{n}\right) + \frac{1}{2 \log 2} + O\left(e^{-\sqrt[13]{\log x}}\right), \end{aligned}\]
\Pg{201}also nach der obigen Rechnung
\[\begin{aligned}{}&= \log \log x + B + O\left(e^{-\sqrt[14]{\log x}}\right) \\ &= \log \log x + B + O\left(\frac{1}{\log^q x}\right) \end{aligned}\]
für alle $q$.

Ebenso behandelt man allgemein eine Summe von der Gestalt
\[\sum\limits_{p \leq x} F(p),\]
wo die Funktion $F(u)$ für alle $u \geq 2$ so definiert ist oder definiert werden kann, daß sie z. B. folgende Bedingungen erfüllt:

1. $\frac{F(u)}{\log u}$ ist von einer gewissen Stelle $\gamma$ an, welche ganz und $\geq 2$ angenommen werde, positiv, niemals zunehmend und hat für $u = \infty$ den Limes $0$.

2.
\[\int\limits_{\gamma}^{\infty} \frac{F(u)}{\log u} du\]
divergiert.

3.
\FA{55-2}\[\int\limits_{\gamma}^{\infty} \frac{F(u)}{\log u} e^{-\sqrt[14]{\log u}} du \tag{2}\]
konvergiert.

Alsdann ergibt sich nämlich, wenn $x$ von Anfang an $> \gamma$ angenommen wird,
\[\begin{aligned} \sum\limits_{p \leq x} F(p) &= \sum\limits_{p < \gamma} F(p) + \sum\limits_{\gamma \leq p \leq x} F(p) \\ &= \sum\limits_{p < \gamma} F(p) + \sum\limits_{n=\gamma}^{x} (\vartheta(n) - \vartheta(n-1)) \frac{F(n)}{\log n} \\ &= A + \sum\limits_{n=\gamma}^{x} \frac{F(n)}{\log n} + \sum\limits_{n=\gamma}^{x} O\left(n e^{-\sqrt[13]{\log n}}\right) \left(\frac{F(n)}{\log n} - \frac{F(n+1)}{\log(n+1)}\right) + O\left(\frac{x e^{-\sqrt[13]{\log x}} F(x)}{\log x}\right). \end{aligned}\]
Hierin ist
\[\sum\limits_{n=\gamma}^{x} \frac{F(n)}{\log n} = A_1 + \int\limits_{\gamma}^{x} \frac{F(u)}{\log u} du + O\left(\frac{F(x)}{\log x}\right).\]
Ferner ist nach der vorausgesetzten Konvergenz des Integrals \FR{55-2}{(2)}, dessen Integrand positiv ist und niemals zunimmt, \Pg{202}
\FA{55-3}\[\lim_{u=\infty} u e^{-\sqrt[14]{\log u}} \frac{F(u)}{\log u} = 0.\footnotemark{} \tag{3}\postdisplaypenalty10000 \]\footnotetext{In der Tat ist unter jenen Annahmen, wenn $G(u)$ den Integranden bezeichnet, für $u \geq 2\gamma$
\[\int\limits_{\frac{u}{2}}^{u} G(v)\,dv \geq \frac{u}{2} G(u),\]
also
\[\lim_{u=\infty} u\,G(u) = 0.\]
}
Nach der Identität ($w \geq v \geq 2$; $w, v$ ganz)
\[\begin{aligned} \sum\limits_{n=v}^{w} n e^{-\sqrt[13]{\log n}} \left(\frac{F(n)}{\log n} - \frac{F(n+1)}{\log(n+1)}\right) &= \sum\limits_{n=v}^{w} \frac{F(n)}{\log n} \left(n e^{-\sqrt[13]{\log n}} - (n-1) e^{-\sqrt[13]{\log(n-1)}}\right) \\ &\quad + \frac{F(v)}{\log v} (v-1) e^{-\sqrt[13]{\log(v-1)}} - \frac{F(w+1)}{\log(w+1)} w e^{-\sqrt[13]{\log w}} \end{aligned}\]
und mit Rücksicht auf
\[\begin{aligned} n e^{-\sqrt[13]{\log n}} - (n-1) e^{-\sqrt[13]{\log(n-1)}} &= \int\limits_{n-1}^{n} \frac{d}{du} \left(u e^{-\sqrt[13]{\log u}}\right) du \\ &= \int\limits_{n-1}^{n} \left(e^{-\sqrt[13]{\log u}} - \frac{1}{13} e^{-\sqrt[13]{\log u}} \frac{1}{\log^{\frac{12}{13}} u}\right) du \\ &= O\left(e^{-\sqrt[13]{\log n}}\right) \end{aligned}\]
sowie \FR{55-3}{(3)} ist
\[\sum\limits_{n=\gamma}^{\infty} O\left(n e^{-\sqrt[13]{\log n}}\right) \left(\frac{F(n)}{\log n} - \frac{F(n+1)}{\log(n+1)}\right) = A_2\]
konvergent und
\[\begin{aligned}{}&\sum\limits_{n=\gamma}^{x} O\left(n e^{-\sqrt[13]{\log n}}\right) \left(\frac{F(n)}{\log n} - \frac{F(n+1)}{\log(n+1)}\right) + O\left(\frac{x e^{-\sqrt[13]{\log x}} F(x)}{\log x}\right) \\ &= A_2 + O \sum\limits_{n=x+1}^{\infty} n e^{-\sqrt[13]{\log n}} \left(\frac{F(n)}{\log n} - \frac{F(n+1)}{\log(n+1)}\right) + O\left(\frac{x e^{-\sqrt[13]{\log x}} F(x)}{\log x}\right) \\ &= A_2 + O \sum\limits_{n=x+1}^{\infty} \frac{F(n)}{\log n} e^{-\sqrt[13]{\log n}} + O\left(\frac{F(x)}{\log x} x e^{-\sqrt[13]{\log x}}\right) \end{aligned}\]
\Pg{203}
\[\begin{aligned}{}&= A_2 + O\int\limits_x^\infty \frac{F(u)}{\log u} e^{-\sqrt[13]{\log u}}\, du + O\left(\frac{F(x)}{\log x} x e^{-\sqrt[14]{\log x}} e^{-\sqrt[14]{\log x}}\right) \\ &= A_2 + O\int\limits_x^\infty \frac{F(u)}{\log u} e^{-\sqrt[14]{\log u}} e^{-\sqrt[14]{\log u}}\, du + O\left(e^{-\sqrt[14]{\log x}}\right) \\ &= A_2 + O\left(e^{-\sqrt[14]{\log x}} \int\limits_x^\infty \frac{F(u)}{\log u} e^{-\sqrt[14]{\log u}}\, du\right) + O\left(e^{-\sqrt[14]{\log x}}\right) \\ &= A_2 + O\left(e^{-\sqrt[14]{\log x}}\right). \end{aligned}\]
Daher ergibt sich
\[\sum\limits_{p \leq x} F(p) = \int\limits_\gamma^x \frac{F(u)}{\log u}\, du + A_3 + O\left(e^{-\sqrt[14]{\log x}}\right).\]

In unseren obigen zwei Fällen war
\[F(u) = \frac{\log u}{u}\]
und
\[F(u) = \frac{1}{u}.\]

\Sect{56}{§~56.\SourceMark{56}}{Über Summen der Gestalt $\sum\limits_{p \leq x} F(p, x)$.}{§ 56. Über Summen der Gestalt Σ F(p, x).}

Allein unter Benutzung des Primzahlsatzes, d. h. von
\[\vartheta(x) \sim x\]
(ohne die genauere Restabschätzung) soll nunmehr zum Zwecke einiger Anwendungen (bei denen es mir nur auf die Ermittelung der höchsten Glieder ankommt) der Satz bewiesen werden:

\textbf{Satz:} {\itshape $F(u, x)$ sei eine Funktion der zwei reellen Argumente $u$ und $x$, wo $2 \leq u \leq x$ ist, mit folgenden Eigenschaften:\par}

1. $F(u, x) \geq 0$,

{\itshape 2. Bei festem $x > 2$ nimmt
\[\frac{F(u, x)}{\log u}\]
von $u = 2$ an bis $u = x$ mit wachsendem $u$ niemals zu.\par}

\Pg{204}{\itshape 3. Es ist
\[F(2, x) = o\int\limits_2^x \frac{F(u, x)}{\log u}\, du.\]
\par}

{\itshape Dann ist
\[\sum\limits_{p \leq x} F(p, x) \sim \int\limits_2^x \frac{F(u, x)}{\log u}\, du.\]
\par}

\textbf{Beweis:} Es werde
\[\vartheta(x) = x + x\varepsilon(x)\]
gesetzt, wo also
\[\varepsilon(x) = o(1)\]
ist. Dann ist für $x \geq 2$
\[\begin{aligned}{}&\sum\limits_{p \leq x} F(p, x) = \sum\limits_{n=2}^{x} \frac{\vartheta(n) - \vartheta(n-1)}{\log n} F(n, x) \\ &= \sum\limits_{n=2}^{x} \frac{1}{\log n} F(n, x) + \sum\limits_{n=2}^{x} \frac{n\varepsilon(n) - (n-1)\varepsilon(n-1)}{\log n} F(n, x) \\ &= \sum\limits_{n=2}^{x} \frac{F(n, x)}{\log n} + \sum\limits_{n=2}^{x-1} n\varepsilon(n)\left(\frac{F(n, x)}{\log n} - \frac{F(n+1, x)}{\log(n+1)}\right) + \frac{F(2, x)}{\log 2} + [x]\varepsilon([x])\frac{F([x], x)}{\log[x]}. \end{aligned}\]
Nach den Voraussetzungen ist
\[\sum\limits_{n=2}^{x} \frac{F(n, x)}{\log n} + \frac{F(2, x)}{\log 2} = \int\limits_2^x \frac{F(u, x)}{\log u}\, du + o\int\limits_2^x \frac{F(u, x)}{\log u}\, du.\]
Nach Annahme von $\delta > 0$ ist für alle $u \geq \omega = \omega(\delta)$
\[|\varepsilon(u)| < \delta,\]
also für $x \geq 2$, $x \geq \omega + 1$
\[\begin{aligned}{}&\left|\sum\limits_{n=2}^{x-1} n\varepsilon(n)\left(\frac{F(n, x)}{\log n} - \frac{F(n+1, x)}{\log(n+1)}\right) + [x]\varepsilon([x])\frac{F([x], x)}{\log[x]}\right| \\ &< O(F(2, x)) + \delta\sum\limits_{n=\omega}^{x-1} n\left(\frac{F(n, x)}{\log n} - \frac{F(n+1, x)}{\log(n+1)}\right) + \delta[x]\frac{F([x], x)}{\log[x]} \\ &= \delta\sum\limits_{n=\omega}^{x} \frac{F(n, x)}{\log n} + O(F(2, x)) \\ &= \delta\int\limits_2^x \frac{F(u, x)}{\log u}\, du + o\int\limits_2^x \frac{F(u, x)}{\log u}\, du; \end{aligned}\]
\Pg{205}da dies für jedes $\delta > 0$ gilt, ist
\[\sum\limits_{n=2}^{x-1} n\varepsilon(n)\left(\frac{F(n, x)}{\log n} - \frac{F(n+1, x)}{\log(n+1)}\right) + [x]\varepsilon([x])\frac{F([x], x)}{\log[x]} = o\int\limits_2^x \frac{F(u, x)}{\log u}\, du.\]
Daher ergibt sich
\[\begin{aligned} \sum\limits_{p \leq x} F(p, x) &= \int\limits_2^x \frac{F(u, x)}{\log u}\, du + o\int\limits_2^x \frac{F(u, x)}{\log u}\, du \\ &\sim \int\limits_2^x \frac{F(u, x)}{\log u}\, du, \end{aligned}\]
wie behauptet.

Hiervon mache ich folgende Anwendungen:

I. Die Anzahl $\pi_2(x)$ der Zahlen bis $x$, welche aus zwei verschiedenen Primfaktoren zusammengesetzt sind, ist gleich der halben Anzahl der Lösungen von
\FA{56-1}\[pq \leq x, \tag{1}\]
wo $p, q$ verschiedene Primzahlen sind. Also ist offenbar
\[2\pi_2(x) = \sum\limits_{p \leq x} \pi\left(\frac{x}{p}\right) - \pi(\sqrt{x});\]
denn
\[\sum\limits_{p \leq x} \pi\left(\frac{x}{p}\right)\]
ist die Anzahl der Primzahllösungspaare von \FR{56-1}{(1)}, wobei nicht $p \neq q$ vorgeschrieben ist, $\pi(\sqrt{x})$ die Anzahl der Lösungspaare, wo $p = q$ ist. Das gibt
\FA{56-2}\[2\pi_2(x) = \sum\limits_{p \leq x} \pi\left(\frac{x}{p}\right) + O\left(\frac{\sqrt{x}}{\log x}\right). \tag{2}\]
Auf
\[F(p, x) = \pi\left(\frac{x}{p}\right)\]
passen offenbar die Voraussetzungen des vorigen Satzes. Denn

1. Es ist stets für $2 \leq u \leq x$
\[\pi\left(\frac{x}{u}\right) \geq 0.\]

\Pg{206}2. Bei festem $x$ nimmt $\pi\left(\frac{x}{u}\right)$, also a fortiori
\[\frac{\pi\left(\frac{x}{u}\right)}{\log u}\]
mit wachsendem $u \geq 2$ niemals zu.

3. Es ist
\[\pi\left(\frac{x}{2}\right) = o\int\limits_2^x \frac{F(u, x)}{\log u}\, du,\]
d. h.
\[\frac{x}{\log x} = o\int\limits_2^x \frac{\pi\left(\frac{x}{u}\right)}{\log u}\, du,\]
wie sich zugleich mit der weiterhin erforderlichen asymptotischen Abschätzung von
\[\int\limits_2^x \frac{F(u, x)}{\log u}\, du = \int\limits_2^x \frac{\pi\left(\frac{x}{u}\right)}{\log u}\, du\]
ergeben wird.

Es ist
\[\begin{aligned} \int\limits_2^x \frac{\pi\left(\frac{x}{u}\right)}{\log u}\, du &= \int\limits_2^{\frac{x}{2}} \frac{\pi\left(\frac{x}{u}\right)}{\log u}\, du \\ &= x\int\limits_2^{\frac{x}{2}} \frac{\pi(v)}{\log x - \log v}\, \frac{dv}{v^2}. \end{aligned}\]
Nach Annahme von $\delta > 0$ ist für $v \geq \omega = \omega(\delta)$
\[\left|\pi(v) - \frac{v}{\log v}\right| < \delta\, \frac{v}{\log v},\]
also für $x > 2\omega$
\[\left|\int\limits_\omega^{\frac{x}{2}} \frac{\pi(v)}{\log x - \log v}\, \frac{dv}{v^2} - \int\limits_\omega^{\frac{x}{2}} \frac{\frac{v}{\log v}}{\log x - \log v}\, \frac{dv}{v^2}\right| < \delta\int\limits_\omega^{\frac{x}{2}} \frac{\frac{v}{\log v}}{\log x - \log v}\, \frac{dv}{v^2},\]
\Pg{207}
\[\left|\int\limits_{2}^{\frac{x}{2}} \frac{\pi(v)}{\log x - \log v}\,\frac{dv}{v^2} - \int\limits_{2}^{\frac{x}{2}} \frac{\frac{v}{\log v}}{\log x - \log v}\,\frac{dv}{v^2}\right| < \delta \int\limits_{2}^{\frac{x}{2}} \frac{\frac{v}{\log v}}{\log x - \log v}\,\frac{dv}{v^2} + O\left(\frac{1}{\log x}\right);\]
wegen
\[\begin{aligned}{}&\int\limits_{2}^{\frac{x}{2}} \frac{\frac{v}{\log v}}{\log x - \log v}\,\frac{dv}{v^2} = \int\limits_{\log 2}^{\log x - \log 2} \frac{dw}{w(\log x - w)} \\ &= \frac{1}{\log x} \int\limits_{\log 2}^{\log x - \log 2} \left(\frac{1}{w} + \frac{1}{\log x - w}\right) dw \\ &= \frac{1}{\log x} \{\log(\log x - \log 2) - \log\log 2 - \log\log 2 + \log(\log x - \log 2)\} \\ &\sim \frac{2\log\log x}{\log x} \end{aligned}\]
ist daher für alle hinreichend großen $x$
\[\begin{aligned} \left|\frac{\int\limits_{2}^{\frac{x}{2}} \frac{\pi(v)}{\log x - \log v}\,\frac{dv}{v^2}}{\int\limits_{2}^{\frac{x}{2}} \frac{\frac{v}{\log v}}{\log x - \log v}\,\frac{dv}{v^2}} - 1\right| &< \delta + \delta \\ &= 2\delta, \end{aligned}\]
d. h.
\[\begin{aligned} \int\limits_{2}^{\frac{x}{2}} \frac{\pi(v)}{\log x - \log v}\,\frac{dv}{v^2} &\sim \int\limits_{2}^{\frac{x}{2}} \frac{\frac{v}{\log v}}{\log x - \log v}\,\frac{dv}{v^2} \\ &\sim \frac{2\log\log x}{\log x}, \\ \int\limits_{2}^{x} \frac{\pi\left(\frac{x}{u}\right)}{\log u}\,du &\sim \frac{2x\log\log x}{\log x}. \end{aligned}\]

\Pg{208}Nach dem vorher bewiesenen Satz und der Identität \FR{56-2}{(2)} ist also
\[\pi_2(x) \sim \frac{x\log\log x}{\log x}.\]

II. Es sei ebenso $\pi_\nu(x)$ als die Anzahl der \Example{117}quadratfreien Zahlen $\leq x$ definiert, welche aus $\nu$ Primfaktoren zusammengesetzt sind. Dann behaupte ich, daß
\[\pi_\nu(x) \sim \frac{1}{(\nu - 1)!}\,\frac{x(\log\log x)^{\nu-1}}{\log x}\]
ist, und werde es durch vollständige Induktion beweisen; für $\nu = 1$ ist es ja der Primzahlsatz und für $\nu = 2$ soeben schon festgestellt. Es sei für $1, 2, \cdots, \nu$ $(\nu \geq 2)$ wahr und soll für $\nu + 1$ bewiesen werden.

Es ist offenbar, wenn die Anzahl der Lösungen von
\[pQ \leq x\]
abgezählt wird, wo $Q$ eine beliebige quadratfreie aus $\nu$ Primfaktoren zusammengesetzte Zahl bezeichnet, diese Anzahl einerseits
\[\sum\limits_{p \leq x} \pi_\nu\left(\frac{x}{p}\right),\]
andererseits
\[= (\nu + 1)\pi_{\nu+1}(x) + g(x),\]
wo $g(x)$ die Anzahl der Zahlen $\leq x$ ist, welche $\nu - 1$ Primzahlen je einmal und eine genau zweimal enthalten. Für $g(x)$ ergibt sich
\[\begin{aligned} g(x) &= O\sum\limits_{p \leq \sqrt{\frac{x}{2}}} \pi_{\nu-1}\left(\frac{x}{p^2}\right) \\ &= O\sum\limits_{n=1}^{\sqrt{\frac{x}{2}}} \pi_{\nu-1}\left(\frac{x}{n^2}\right) \\ &= O\sum\limits_{n=1}^{\sqrt{\frac{x}{2}}} \frac{x}{n^2}\,\frac{(\log\log x)^{\nu-2}}{\log\frac{x}{n^2}} \\ &= O\left(x(\log\log x)^{\nu-2} \sum\limits_{n=1}^{\sqrt{\frac{x}{2}}} \frac{1}{n^2\log\frac{x}{n^2}}\right), \end{aligned}\]
also wegen \Pg{209}
\[\begin{aligned} \sum\limits_{n=1}^{\sqrt{\frac{x}{2}}} \frac{1}{n^2\log\frac{x}{n^2}} &= O\sum\limits_{n=1}^{\sqrt[4]{x}} \frac{1}{n^2}\,\frac{1}{\log\frac{x}{\sqrt{x}}} + O\sum\limits_{n=\sqrt[4]{x}+1}^{\sqrt{\frac{x}{2}}} \frac{1}{n^2}\,\frac{1}{\log 2} \\ &= O\left(\frac{1}{\log x}\right) + O\left(\frac{1}{\sqrt[4]{x}}\right) \\ &= O\left(\frac{1}{\log x}\right) \\ g(x) &= O\left(\frac{x(\log\log x)^{\nu-2}}{\log x}\right) \\ &= o(\pi_\nu(x)); \end{aligned}\]
daher ist
\[(\nu + 1)\pi_{\nu+1}(x) \sim \sum\limits_{p \leq x} \pi_\nu\left(\frac{x}{p}\right).\]

Nach dem allgemeinen Satz am Anfang dieses Paragraphen, dessen dritte Voraussetzung durch das im Verlaufe des Folgenden sich ergebende Resultat
\[\frac{x(\log\log x)^{\nu-1}}{\log x} = o\int\limits_{2}^{x} \frac{\pi_\nu\left(\frac{x}{u}\right)}{\log u}\,du\]
auch gerechtfertigt wird, ist also
\FA{56-3}\[\begin{aligned} (\nu + 1)\pi_{\nu+1}(x) &\sim \int\limits_{2}^{\frac{x}{2}} \frac{\pi_\nu\left(\frac{x}{u}\right)}{\log u}\,du \\ &= x\int\limits_{2}^{\frac{x}{2}} \frac{\pi_\nu(v)}{\log x - \log v}\,\frac{dv}{v^2} \\ &\sim x\int\limits_{2}^{\frac{x}{2}} \frac{v(\log\log v)^{\nu-1}}{(\nu - 1)!\log v}\,\frac{dv}{(\log x - \log v)v^2},\footnotemark{} \end{aligned} \tag{3}\postdisplaypenalty10000 \]\footnotetext{Diese asymptotische Gleichung ist wie oben beim Problem I. zu rechtfertigen: Wenn $\delta > 0$ gegeben ist, so ist für $v \geq \omega = \omega(\delta)$
\[\left|\pi_\nu(v) - \frac{v(\log\log v)^{\nu-1}}{(\nu - 1)!\log v}\right| < \delta\,\frac{v(\log\log v)^{\nu-1}}{(\nu - 1)!\log v},\]
also der beim Ersatze von $\pi_\nu(v)$ durch $\frac{v(\log\log v)^{\nu-1}}{(\nu - 1)!\log v}$ im Integral von \FR{56-3}{(3)} gemachte Fehler absolut genommen
\[< O\left(\frac{1}{\log x}\right) + \delta\int\limits_{2}^{\frac{x}{2}} \frac{v(\log\log v)^{\nu-1}\,dv}{(\nu - 1)!\log v\,(\log x - \log v)v^2}.\]
} \Pg{210}
\[\begin{aligned} \frac{(\nu - 1)!\,(\nu + 1)\,\pi_{\nu+1}(x)}{x} &\sim \int\limits_{2}^{\frac{x}{2}} \frac{(\log\log v)^{\nu-1}\,dv}{v\log v\,(\log x - \log v)} \\ &= \int\limits_{\log 2}^{\log x - \log 2} \frac{\log^{\nu-1} w\,dw}{w(\log x - w)} \\ &= \int\limits_{1}^{\log x - 1} \frac{\log^{\nu-1} w\,dw}{w(\log x - w)} + O\left(\frac{(\log\log x)^{\nu-1}}{\log x}\right) \\ = \frac{1}{\log x}\int\limits_{1}^{\log x - 1} \frac{\log^{\nu-1} w}{w}\,dw &+ \frac{1}{\log x}\int\limits_{1}^{\log x - 1} \frac{\log^{\nu-1} w}{\log x - w}\,dw + O\left(\frac{(\log\log x)^{\nu-1}}{\log x}\right). \end{aligned}\]
Hierin ist das erste Integral
\[\begin{aligned} \int\limits_{1}^{\log x - 1} \frac{\log^{\nu-1} w}{w}\,dw &= \frac{1}{\nu}\,(\log(\log x - 1))^\nu \\ &\sim \frac{1}{\nu}\,(\log\log x)^\nu \end{aligned}\]
und das zweite Integral
\[\begin{aligned}{}&\int\limits_{1}^{\log x - 1} \frac{\log^{\nu-1} w}{\log x - w}\,dw = \int\limits_{1}^{\frac{\log x}{2}} \frac{\log^{\nu-1} w}{\log x - w}\,dw + \int\limits_{\frac{\log x}{2}}^{\log x - 1} \frac{\log^{\nu-1} w}{\log x - w}\,dw \\ &= O\left(\log x\,\frac{(\log\log x)^{\nu-1}}{\log x}\right) + \log^{\nu-1}(\log x - \frac{\Theta}{2}\log x)\int\limits_{\frac{\log x}{2}}^{\log x - 1} \frac{dw}{\log x - w}, \end{aligned}\]
wo
\[0 < \Theta \leq 1\]
ist, also wegen
\[\log^{\nu-1}(\log x - \frac{\Theta}{2}\log x) \sim (\log\log x)^{\nu-1}\]
nebst
\[\begin{aligned} \int\limits_{\frac{\log x}{2}}^{\log x - 1} \frac{dw}{\log x - w} &= \log\frac{\log x - \frac{\log x}{2}}{\log x - (\log x - 1)} \\ &= \log\frac{\log x}{2} \\ &\sim \log\log x \\ \int\limits_{1}^{\log x - 1} \frac{\log^{\nu-1} w}{\log x - w}\,dw &\sim (\log\log x)^\nu. \end{aligned}\]

\Pg{211}Zusammengenommen erhalte ich also
\[\begin{gathered} \frac{(\nu-1)!(\nu+1)\pi_{\nu+1}(x)}{x} \sim \left(\frac{1}{\nu}+1\right)\frac{(\log\log x)^{\nu}}{\log x}, \\ \pi_{\nu+1}(x) \sim \frac{1}{\nu!}\,\frac{x(\log\log x)^{\nu}}{\log x}, \end{gathered}\]
was zu beweisen war.

III. Es sei $\varrho_{\nu}(x)$ die Anzahl der Zahlen $\leq x$, welche durch genau $\nu$ verschiedene Primzahlen teilbar sind, wobei jede in beliebiger Vielfachheit auftreten darf. Ich behaupte, daß
\FA{56-4}\[\varrho_{\nu}(x) \sim \frac{1}{(\nu-1)!}\,\frac{x(\log\log x)^{\nu-1}}{\log x} \tag{4}\]
ist, also denselben asymptotischen Wert hat als $\pi_{\nu}(x)$.

Es sei $\sigma_{\nu}(x)$ die Anzahl der Zahlen $\leq x$, welche aus $\nu$ Primfaktoren bestehen, wobei mehrfache Primfaktoren in ihrer Vielfachheit gezählt werden. Ich behaupte, daß auch
\FA{56-5}\[\sigma_{\nu}(x) \sim \frac{1}{(\nu-1)!}\,\frac{x(\log\log x)^{\nu-1}}{\log x} \tag{5}\]
ist.

\FR{56-4}{(4)} und \FR{56-5}{(5)} beweise ich gleichzeitig durch vollständige Induktion. Für $\nu = 1$ sind die Behauptungen wahr, da
\[\begin{aligned} \sigma_1(x) &= \pi(x) \\ &= \pi_1(x) \end{aligned}\]
und
\[\begin{aligned} \varrho_1(x) &= \pi(x) + \pi(\sqrt{x}) + \pi(\sqrt[3]{x}) + \cdots \\ &\sim \pi(x) \\ &= \pi_1(x) \end{aligned}\]
ist. Es seien \FR{56-4}{(4)} und \FR{56-5}{(5)} bis zu $\nu$ bewiesen. Dann ergeben sich diese beiden Relationen für $\nu + 1$ folgendermaßen.

1. Es enthält jede aus $\nu + 1$ Primfaktoren bestehende Zahl, wenn diese nicht alle verschieden sind, 1 oder $2 \cdots$ oder $\nu$ verschiedene Primfaktoren; daher ist
\[\begin{aligned} 0 &\leq \sigma_{\nu+1}(x) - \pi_{\nu+1}(x) \\ &\leq \varrho_1(x) + \varrho_2(x) + \cdots + \varrho_{\nu}(x) \\ &= O\left(\frac{x}{\log x}\right) + O\left(\frac{x\log\log x}{\log x}\right) + \cdots + O\left(\frac{x(\log\log x)^{\nu-1}}{\log x}\right) \\ &= o\left(\frac{x(\log\log x)^{\nu}}{\log x}\right) \\ &= o(\pi_{\nu+1}(x)), \end{aligned}\]
\Pg{212}also
\[\begin{aligned} \sigma_{\nu+1}(x) &\sim \pi_{\nu+1}(x) \\ &\sim \frac{1}{\nu!}\,\frac{x(\log\log x)^{\nu}}{\log x}. \end{aligned}\]

2. Jede der $\varrho_{\nu+1}(x)$ Zahlen, welche durch genau $\nu + 1$ verschiedene Primzahlen teilbar sind, enthält entweder jede in der ersten Potenz (ist also bei $\pi_{\nu+1}(x)$ berücksichtigt) oder sie hat die Gestalt $p^{\alpha}r$, wo $\alpha \geq 2$ ist und $r$ durch genau $\nu$ verschiedene Primzahlen teilbar ist. Die Lösungszahl von
\[p^{\alpha} \cdot r \leq x\]
bei festem $r$, wenn obendrein die Primfaktoren von $r$ auch noch für $p$ zulässig sind, ist
\[\begin{aligned}{}&= \pi\left(\sqrt{\frac{x}{r}}\right) + \pi\left(\sqrt[3]{\frac{x}{r}}\right) + \cdots \\ &= O\left(\sqrt{\frac{x}{r}}\right), \end{aligned}\]
und es ist natürlich eine absolute Konstante $A$ derart vorhanden, daß für jedes $x \geq 1$ nebst jedem $r \leq x$
\[\pi\left(\sqrt{\frac{x}{r}}\right) + \pi\left(\sqrt[3]{\frac{x}{r}}\right) + \cdots < A\sqrt{\frac{x}{r}}\]
ist. Daher ergibt sich
\[\begin{aligned} 0 &\leq \varrho_{\nu+1}(x) - \pi_{\nu+1}(x) \\ &\leq O\left(\sqrt{x}\sum\limits_{r \leq x}\frac{1}{\sqrt{r}}\right), \end{aligned}\]
wo $r$ alle seine Werte durchläuft, deren Anzahl
\[\varrho_{\nu}(x) = O\left(\frac{x(\log\log x)^{\nu-1}}{\log x}\right)\]
ist. Also ist für $x \geq 1$
\[\begin{aligned} \sum\limits_{r \leq x}\frac{1}{\sqrt{r}} &= \sum\limits_{n=1}^{x}\frac{\varrho_{\nu}(n) - \varrho_{\nu}(n-1)}{\sqrt{n}} \\ &= \sum\limits_{n=1}^{x}\varrho_{\nu}(n)\left(\frac{1}{\sqrt{n}} - \frac{1}{\sqrt{n+1}}\right) + \frac{\varrho_{\nu}(x)}{\sqrt{[x]+1}} \\ &= O\sum\limits_{n=3}^{x}\frac{n(\log\log n)^{\nu-1}}{\log n}\,\frac{1}{n^{\frac{3}{2}}} + O\left(\frac{\sqrt{x}(\log\log x)^{\nu-1}}{\log x}\right) \end{aligned}\]
\Pg{213}
\[\begin{aligned}{}&= O\int\limits_{3}^{x}\frac{(\log\log u)^{\nu-1}}{\sqrt{u}\log u}\,du + O\left(\frac{\sqrt{x}(\log\log x)^{\nu-1}}{\log x}\right) \\ &= O\left((\log\log x)^{\nu-1}\int\limits_{3}^{x}\frac{du}{\sqrt{u}\log u}\right) + O\left(\frac{\sqrt{x}(\log\log x)^{\nu-1}}{\log x}\right). \end{aligned}\]
Hierin ist
\[\begin{aligned} \int\limits_{3}^{x}\frac{du}{\sqrt{u}\log u} &= \int\limits_{\sqrt{3}}^{\sqrt{x}}\frac{v\,dv}{v\log v} \\ &= \int\limits_{\sqrt{3}}^{\sqrt{x}}\frac{dv}{\log v} \\ &= O\left(\frac{\sqrt{x}}{\log x}\right); \end{aligned}\]
dies liefert
\[\sum\limits_{r \leq x}\frac{1}{\sqrt{r}} = O\left(\frac{\sqrt{x}(\log\log x)^{\nu-1}}{\log x}\right),\]
folglich
\[\begin{aligned} \varrho_{\nu+1}(x) - \pi_{\nu+1}(x) &= O\left(\frac{x(\log\log x)^{\nu-1}}{\log x}\right) \\ &= o(\pi_{\nu+1}(x)), \\ \varrho_{\nu+1}(x) &\sim \pi_{\nu+1}(x) \\ &\sim \frac{1}{\nu!}\,\frac{x(\log\log x)^{\nu}}{\log x}. \end{aligned}\]

\Sect{57}{§~57.\SourceMark{57}}{Die $n$te Primzahl $p_n$.}{§ 57. Die nte Primzahl pn.}

Schon in \Go{\Here-s-4}{§~4} war hervorgehoben, daß mit dem Primzahlsatz für alle $\varepsilon > 0$ die Gleichung
\[\lim\limits_{x=\infty}(\pi((1+\varepsilon)x) - \pi(x)) = \infty,\]
also
\[\lim\limits_{n=\infty}\frac{p_{n+1}}{p_n} = 1\]
bewiesen ist.

Ich behaupte genauer den

\Pg{214}\textbf{Satz:}
\[\lim\limits_{n=\infty}\frac{p_n}{n\log n} = 1.\]

Die $n$te Primzahl ist also asymptotisch gleich $n\log n$.

\textbf{Beweis:} Aus
\[\lim\limits_{x=\infty}\frac{\pi(x)\log x}{x} = 1\]
folgt, wenn $p_n$ für $x$ eingesetzt wird, bei ganzzahlig ins Unendliche wachsendem $n$ wegen
\[\pi(p_n) = n\]
\FA{57-1}\[\lim\limits_{n=\infty}\frac{n\log p_n}{p_n} = 1, \tag{1}\]
also
\[\lim\limits_{n=\infty}(\log n + \log\log p_n - \log p_n) = 0.\]
A fortiori ergibt sich, wenn die Größe unter dem Limeszeichen durch $\log p_n$ dividiert wird,
\[\lim\limits_{n=\infty}\left(\frac{\log n}{\log p_n} + \frac{\log\log p_n}{\log p_n} - 1\right) = 0\]
und, da
\[\lim\limits_{n=\infty}\frac{\log\log p_n}{\log p_n} = 0\]
ist,
\FA{57-2}\[\lim\limits_{n=\infty}\frac{\log n}{\log p_n} = 1, \tag{2}\]
folglich, wenn \FR{57-1}{(1)} mit \FR{57-2}{(2)} multipliziert wird,
\[\begin{gathered} \lim\limits_{n=\infty}\frac{n\log n}{p_n} = 1, \\ \lim\limits_{n=\infty}\frac{p_n}{n\log n} = 1, \end{gathered}\]
wie behauptet.

Aus
\[\pi(x) = \frac{x}{\log x} + O\left(\frac{x}{\log^2 x}\right)\]
folgt ebenso
\[\begin{aligned} n &= \frac{p_n}{\log p_n} + O\left(\frac{p_n}{\log^2 p_n}\right) \\ &= \frac{p_n}{\log p_n} + O\left(\frac{n\log n}{\log^2 n}\right), \end{aligned}\]
\Pg{215}
\[\frac{p_n}{\log p_n} = n\left(1 + O\left(\frac{1}{\log n}\right)\right),\]
\FA{57-3}\[p_n = n\left(1 + O\left(\frac{1}{\log n}\right)\right)\log p_n; \tag{3}\]
wegen
\[\lim\limits_{n=\infty} \frac{p_n}{n \log n} = 1\]
ist
\[\begin{aligned} \log p_n &= \log n + \log\log n + o(1) \\ &= \log n\left(1 + \frac{\log\log n}{\log n} + o\left(\frac{1}{\log n}\right)\right), \end{aligned}\]
also, wenn dies in \FR{57-3}{(3)} eingesetzt wird,
\[\begin{aligned} p_n &= n\left(1 + O\left(\frac{1}{\log n}\right)\right)\log n\left(1 + \frac{\log\log n}{\log n} + o\left(\frac{1}{\log n}\right)\right) \\ &= n\log n\left(1 + \frac{\log\log n}{\log n} + O\left(\frac{1}{\log n}\right)\right) \\ &= n(\log n + \log\log n + O(1)). \end{aligned}\]

Diese Rechnung kann man unter Benutzung der weiteren Werte von $q$ in
\[\pi(x) = \frac{x}{\log x} + \frac{1!\,x}{\log^2 x} + \cdots + \frac{(q-1)!\,x}{\log^q x} + O\left(\frac{x}{\log^{q+1} x}\right)\]
fortführen, was keine Schwierigkeiten macht, sondern nur zu komplizierten Reihen von Zahlenkoeffizienten führt, deren Rekursionsformeln man aufstellen kann.

\Sect{58}{§~58.\SourceMark{58}}{Verteilung der Primzahlen bis $2x$ auf die zwei Hälften des Intervalls.}{§ 58. Verteilung der Primzahlen bis 2x auf die zwei Hälften des Intervalls.}

Eine alte Frage bestand darin, ob es zwischen $1$ und $x$ (inkl.) oder zwischen $x$ (exkl.) und $2x$ (inkl.) mehr Primzahlen gibt, mit der Vermutung, daß die erstere Zahl für alle hinreichend großen $x$ überwiegt. Diese Fragestellung verrät schon gründliche Kenntnis der Primzahlverteilung. Denn die beiden in Betracht kommenden Anzahlen $\pi(x)$ und $\pi(2x) - \pi(x)$ sind nach dem Primzahlsatz asymptotisch gleich, da
\[\pi(x) = \frac{x}{\log x} + o\left(\frac{x}{\log x}\right),\]
\Pg{216}
\[\begin{aligned} \pi(2x) - \pi(x) &= \frac{2x}{\log(2x)} + o\left(\frac{x}{\log x}\right) - \frac{x}{\log x} + o\left(\frac{x}{\log x}\right) \\ &= \frac{2x}{\log x} + o\left(\frac{x}{\log x}\right) - \frac{x}{\log x} \\ &= \frac{x}{\log x} + o\left(\frac{x}{\log x}\right) \end{aligned}\]
ist. Erst schärfere Sätze als der Primzahlsatz konnten die Lösung des Problems liefern.

Aus
\[\pi(x) = \frac{x}{\log x} + \frac{x}{\log^2 x} + o\left(\frac{x}{\log^2 x}\right)\]
folgt nun in der Tat
\[\begin{aligned}{}&(\pi(2x) - \pi(x)) - \pi(x) = \pi(2x) - 2\pi(x) \\ &= \frac{2x}{\log x + \log 2} + \frac{2x}{(\log x + \log 2)^2} + o\left(\frac{x}{\log^2 x}\right) - \frac{2x}{\log x} - \frac{2x}{\log^2 x} \\ &= \frac{2x}{\log x} - \frac{2\log 2 \cdot x}{\log^2 x} + \frac{2x}{\log^2 x} - \frac{2x}{\log x} - \frac{2x}{\log^2 x} + o\left(\frac{x}{\log^2 x}\right) \\ &= -\frac{2\log 2 \cdot x}{\log^2 x} + o\left(\frac{x}{\log^2 x}\right), \end{aligned}\]
\[\lim\limits_{x=\infty} (\pi(2x) - 2\pi(x)) = -\infty,\]
womit entschieden ist, daß von einer gewissen Stelle $x$ an das Intervall $(1 \cdots x)$ mehr Primzahlen enthält als das Intervall $(x \cdots 2x)$.

\Sect{59}{§~59.\SourceMark{59}}{Anwendung der Primzahltheorie auf den Verlauf der Funktion $\varphi(x)$.}{§ 59. Anwendung der Primzahltheorie auf den Verlauf der Funktion φ(x).}

Für die Eulersche Funktion ganzzahligen positiven Argumentes $\varphi(x)$, welche die Anzahl der bis $x$ gelegenen, zu $x$ teilerfremden positiven ganzen Zahlen bezeichnet, läßt sich, was die obere Abschätzung der Größenordnung anbetrifft, offenbar nichts genaueres als
\[\varphi(x) = O(x)\]
und
\[\limsup\limits_{x=\infty} \frac{\varphi(x)}{x} = 1\]
aussagen; denn es ist immer wieder einmal --- nämlich für Primzahlen ---
\[\varphi(x) = x - 1.\]

\Pg{217}Durch Anwendung der Primzahltheorie, bereits in dem elementar erhaltenen Umfange, läßt sich $\varphi(x)$ auch nach unten mit einer elementaren Funktion positiven Argumentes in Verbindung bringen, durch den

\textbf{Satz:} {\itshape Es ist
\[\liminf\limits_{x=\infty} \frac{\varphi(x)}{\frac{x}{\log\log x}} = e^{-C},\]
wo $C$ die Eulersche Konstante bezeichnet.\par}

\textbf{Beweis:} 1. Ich behaupte, daß es zu jedem $\delta > 0$ und jedem $\xi$ ein $x = x(\delta, \xi) > \xi$ derart gibt, daß
\[\varphi(x) < (1 + \delta)e^{-C}\frac{x}{\log\log x}\]
ist.

Ich verstehe nämlich unter $x$ bei noch zu bestimmendem $n$ das Produkt der $n$ ersten Primzahlen
\[\begin{aligned} x &= p_1 p_2 \cdots p_n \\ &= \prod\limits_{\varrho=1}^{n} p_\varrho; \end{aligned}\]
dann ist
\[\varphi(x) = x\prod\limits_{\varrho=1}^{n}\left(1 - \frac{1}{p_\varrho}\right),\]
also nach der Schlußformel des \Go{\Here-s-36}{§~36} für große $n$, d. h. für in unserer Zahlenfolge unendlich wachsendes $x$
\[\varphi(x) \sim x\frac{e^{-C}}{\log p_n}.\]
Wie hängt nun
\[y = y(x) = p_n = p_{n(x)}\]
von $x$ ab? Es ist
\[\begin{aligned} \log x &= \sum\limits_{\varrho=1}^{n} \log p_\varrho \\ &= \vartheta(p_n) \\ &= \vartheta(y), \end{aligned}\]
also für alle in Betracht kommenden $x (= 2, 6, 30, 210, \cdots)$ bei passender Wahl zweier positiver Konstanten $\alpha$ und $\beta$ nach \Go{\Here-s-18}{§~18}
\[\begin{gathered} \alpha\log x < y < \beta\log x, \\ \log\alpha + \log\log x < \log y < \log\beta + \log\log x, \end{gathered}\]
\Pg{218}folglich
\[\log\log x \sim \log y.\]
Also ist für jene speziellen $x$
\[\varphi(x) \sim \frac{e^{-C}x}{\log\log x},\]
d. h. nach Annahme von $\delta > 0$ und $\xi$ für ein $x = x(\delta, \xi) > \xi$
\[\varphi(x) < (1 + \delta)e^{-C}\frac{x}{\log\log x}.\]

2. Ich behaupte, daß es zu jedem $\delta > 0$ ein $\xi = \xi(\delta)$ derart gibt, daß für alle $x \geq \xi$
\[\varphi(x) > (1 - \delta)e^{-C}\frac{x}{\log\log x}\]
ist; $\delta$ darf $< 1$ angenommen werden.

Es sei, in Primfaktoren zerlegt,
\[x = \prod\limits_{p \mid x} p^{\nu_p}.\]
Dann ist
\[\frac{\varphi(x)}{x} = \prod\limits_{p \mid x}\left(1 - \frac{1}{p}\right).\]
Dies Produkt zerlege ich in zwei Teile:
\[\begin{aligned} \frac{\varphi(x)}{x} &= \prod\limits_{\substack{p \leq \log x \\ p \mid x}}\left(1 - \frac{1}{p}\right)\prod\limits_{\substack{p > \log x \\ p \mid x}}\left(1 - \frac{1}{p}\right) \\ &= \prod\nolimits_1 \prod\nolimits_2. \end{aligned}\]
Unter $\Pi_1$ bzw. $\Pi_2$ ist natürlich $1$ zu verstehen, falls $x$ keinen Primfaktor $\leq \log x$ bzw. $> \log x$ enthält.

Für $\Pi_1$ ergibt sich
\[\begin{aligned} \prod\nolimits_1 &\leq \prod\limits_{p \leq \log x}\left(1 - \frac{1}{p}\right)\Sic{11} \\ &\sim \frac{e^{-C}}{\log\log x}, \end{aligned}\]
also von einer gewissen Stelle an
\[\prod\nolimits_1 > \frac{1 - \delta}{1 - \frac{\delta}{2}}\,\frac{e^{-C}}{\log\log x}.\]

\Pg{219}Für $\Pi_2$ ergibt sich, wenn $\gamma = \gamma(x)$ seine Faktorenzahl bezeichnet,
\[\prod\nolimits_2 \geq \left(1 - \frac{1}{\log x}\right)^{\gamma}.\]
Nun ist für $x \geq 3$
\[\gamma = \gamma(x) \leq \frac{\log x}{\log \log x},\]
da das Produkt von mehr als $\frac{\log x}{\log \log x}$ oberhalb $\log x$ gelegenen Zahlen
\[> (\log x)^{\frac{\log x}{\log \log x}} = x\]
ist. Für $x \geq 3$ ist also
\[\begin{aligned} \prod\nolimits_2 &\geq \left(1 - \frac{1}{\log x}\right)^{\frac{\log x}{\log \log x}} \\ &= e^{\frac{\log x}{\log \log x} \log \left(1 - \frac{1}{\log x}\right)} \\ &= e^{O\left(\frac{1}{\log \log x}\right)}, \end{aligned}\]
folglich von einem gewissen $x$ an
\[\prod\nolimits_2 > 1 - \frac{\delta}{2}.\]

Für alle $x \geq \xi = \xi(\delta)$ ist also
\[\begin{aligned} \frac{\varphi(x)}{x} &= \prod\nolimits_1 \prod\nolimits_2 \\ &> \frac{1 - \delta}{1 - \frac{\delta}{2}} \frac{e^{-C}}{\log \log x} \left(1 - \frac{\delta}{2}\right) \\ &= (1 - \delta) \frac{e^{-C}}{\log \log x}, \\ \varphi(x) &> (1 - \delta) e^{-C} \frac{x}{\log \log x}, \end{aligned}\]
womit der Satz vollständig bewiesen ist.

\Sect{60}{§~60.\SourceMark{60}}{Anwendung auf den Verlauf der \Example{139}Teilerzahl $\tau(x)$.}{§ 60. Anwendung auf den Verlauf der Teilerzahl τ(x).}

Wenn $\tau(x)$ die Anzahl der ganzen positiven Teiler der ganzen positiven Zahl $x$ ist, so ist --- umgekehrt wie bei $\varphi(x)$ --- nach unten die Abschätzung trivial, da immer wieder einmal --- für Primzahlen ---
\[\tau(x) = 2\]
ist. Nach oben gilt nun der

\Pg{220}\textbf{Satz:} {\itshape Es ist
\[\limsup_{x = \infty} \frac{\log \tau(x)}{\frac{\log x}{\log \log x}} = \log 2,\]
d. h. 1. für ein zu $\delta > 0$, $\xi > 0$ passend wählbares $x = x(\delta, \xi) > \xi$
\[\tau(x) > 2^{(1 - \delta) \frac{\log x}{\log \log x}},\]
2. für ein zu $\delta > 0$ passend wählbares $\xi = \xi(\delta)$ und alle ganzen $x \geq \xi$
\[\tau(x) < 2^{(1 + \delta) \frac{\log x}{\log \log x}}.\]
\par}

\textbf{Beweis:} Für
\[x = \prod\limits_{p | x} p^{\nu_p}\]
ist bekanntlich
\[\tau(x) = \prod\limits_{p | x} (\nu_p + 1).\]

1. Es sei nun speziell $x$ das Produkt der $n$ ersten Primzahlen:
\[x = p_1 \cdots p_n,\]
also für
\[\begin{aligned} y &= p_n \\ \log x &= \vartheta(y) \\ &\sim y, \\ n &= \pi(p_n) \\ &= \pi(y). \end{aligned}\]
Dann ist
\[\begin{aligned} \tau(x) &= 2^n, \\ \log \tau(x) &= n \log 2 \\ &\sim \log 2 \frac{y}{\log y} \\ &\sim \log 2 \frac{\log x}{\log \log x}, \end{aligned}\]
also nach Annahme von $\delta > 0$ für unendlich viele unserer speziellen $x$
\[\tau(x) > 2^{(1 - \delta) \frac{\log x}{\log \log x}}.\]

2. Es sei $\delta > 0$ gegeben; wir wählen $\varepsilon$ und $\eta$ so, daß
\[0 < \varepsilon < \delta\]
und
\[0 < \eta < \frac{\varepsilon}{1 + \varepsilon}\]
\Pg{221}ist. Es sei $x$ irgend eine ganze Zahl $\geq 3$. Es werde zur Abkürzung
\[\omega = \omega(x) = (1 + \varepsilon) \frac{\log 2}{\log \log x}\]
und
\[\Omega = \Omega(x) = (\log x)^{1 - \eta}\]
gesetzt. Wegen
\[\begin{aligned} (1 - \eta)(1 + \varepsilon) &= 1 + \varepsilon - \eta(1 + \varepsilon) \\ &> 1 \end{aligned}\]
ist
\[\begin{aligned} \Omega^{\omega} &= e^{(1 - \eta)(1 + \varepsilon) \log 2} \\ &> 2. \end{aligned}\]
Es ist
\[\begin{aligned} \tau(x) &= \prod\limits_{p | x} (\nu_p + 1), \\ \frac{\tau(x)}{x^{\omega}} &= \prod\limits_{p | x} \frac{\nu_p + 1}{p^{\nu_p \omega}} \\ &= \prod\limits_{\substack{p \leq \Omega \\ p | x}} \frac{\nu_p + 1}{p^{\nu_p \omega}} \prod\limits_{\substack{p > \Omega \\ p | x}} \frac{\nu_p + 1}{p^{\nu_p \omega}} \\ &= \Pi_1 \Pi_2. \end{aligned}\]

In $\Pi_2$ ist, da für alle $\nu \geq 1$
\[\frac{\nu + 1}{2^{\nu}} \leq 1\]
ist, jeder Faktor
\[\begin{aligned} \frac{\nu_p + 1}{p^{\nu_p \omega}} &< \frac{\nu_p + 1}{\Omega^{\nu_p \omega}} \\ &< \frac{\nu_p + 1}{2^{\nu_p}} \\ &\leq 1; \end{aligned}\]
also ist
\[\Pi_2 \leq 1.\]

$\Pi_1$ hat höchstens
\[\pi(\Omega) \sim \frac{(\log x)^{1 - \eta}}{(1 - \eta) \log \log x}\]
Faktoren; jeder Faktor ist
\[\begin{aligned}{}&\leq \frac{\nu_p + 1}{2^{\nu_p \omega}} \\ &< \frac{\nu_p}{2^{\nu_p \omega}} + 1; \end{aligned}\]
\Pg{222}daher ist, weil
\[\frac{u}{2^{u \omega}}\]
bei festem $\omega$ das Maximum
\[\frac{1}{e \omega \log 2},\]
$\Big($bei
\[u = \frac{1}{\omega \log 2},\]
Wurzel von
\[\begin{aligned} 0 &= \frac{d}{du} \frac{u}{2^{u \omega}} \\ &= \frac{1}{2^{u \omega}} - \frac{u \omega \log 2}{2^{u \omega}} \Big) \end{aligned}\]
hat, jeder Faktor
\[< \frac{1}{e \omega \log 2} + 1;\]
folglich ist
\[\begin{aligned} \log \Pi_1 &\leq \log \left(\frac{1}{e \omega \log 2} + 1\right) \pi(\Omega) \\ &\sim \log \log \log x \frac{(\log x)^{1 - \eta}}{(1 - \eta) \log \log x} \\ &= o\left(\frac{\log x}{\log \log x}\right), \end{aligned}\]
also von einem gewissen $x$ an
\[\begin{aligned} \log \tau(x) &= \omega \log x + \log \Pi_1 + \log \Pi_2 \\ &< (1 + \varepsilon) \log 2 \frac{\log x}{\log \log x} + (\delta - \varepsilon) \log 2 \frac{\log x}{\log \log x} \\ &= (1 + \delta) \log 2 \frac{\log x}{\log \log x}, \\ \tau(x) &< 2^{(1 + \delta) \frac{\log x}{\log \log x}}, \end{aligned}\]
was zu beweisen war.

\Sect{61}{§~61.\SourceMark{61}}{Anwendung auf die Maximalordnung der Permutationen gegebenen Grades.}{§ 61. Anwendung auf die Maximalordnung der Permutationen gegebenen Grades.}

Dieser Paragraph ist nur für solche Leser bestimmt, welche die betreffenden algebraïschen Vorkenntnisse haben.

Die Ordnung einer Permutation $n$ten Grades, d. h. der Exponent der niedrigsten Potenz einer Permutation von $n$ Elementen, welche \Pg{223}gleich der identischen Permutation ist, ergibt sich bekanntlich auf folgendem Wege aus der Zerlegung in Zyklen ohne gemeinsame Elemente. Da die Ordnung einer zyklischen Permutation gleich der Anzahl der Elemente des Zyklus ist, ist die Ordnung einer beliebigen Permutation gleich dem kleinsten gemeinsamen Vielfachen der Gliederzahlen der Zyklen. Fragt man also nach derjenigen Permutation (oder denjenigen Permutationen) von $n$ Elementen, deren Ordnung möglichst groß ist, anders ausgedrückt, nach der Maximalordnung der zyklischen Untergruppen der symmetrischen Gruppe von $n$ Elementen, so hat man zu untersuchen, welches bei allen Zerlegungen der Zahl $n$ in positive Summanden
\[n = a_1 + \cdots + a_\varrho\]
der größte Wert des kleinsten gemeinsamen Vielfachen der Summanden ist.

Das Maximum des kleinsten gemeinsamen Vielfachen von $a_1, a_2, \cdots, a_\varrho$ bei allen möglichen Zerlegungen von $n$ in $\varrho = 1, 2, \cdots, n$ positive Summanden werde mit $f(n)$ bezeichnet. Für die ersten Werte von $n$ findet man
\[\begin{aligned} f(1) &= 1, \\ f(2) &= 2, \\ f(3) &= 3, \\ f(4) &= 4, \\ f(5) &= 6, \\ f(6) &= 6, \\ f(7) &= 12, \\ \dots &\dots. \end{aligned}\]
Die entsprechenden Zerlegungen sind
\[\begin{aligned} 1 &= 1, \\ 2 &= 2, \\ 3 &= 3, \\ 4 &= 4, \\ 5 &= 2 + 3, \\ 6 &= 1 + 2 + 3 \text{ oder } 6 = 6, \\ 7 &= 3 + 4, \\ \dots &\dots. \end{aligned}\]
Hier sieht man schon, daß dem Maximum $f(n)$ nicht notwendig eine einzige Zerlegung entspricht. Unter den möglicherweise vorhandenen \Pg{224}verschiedenen Darstellungen von $n$ als Summe von Zahlen, deren kleinstes gemeinsames Vielfaches $f(n)$ ist, läßt sich aber auf folgendem Wege eine kanonische Darstellung hervorheben. Ist für
\[n = a_1 + \cdots + a_\varrho\]
das Maximum $f(n)$ erreicht und ist einer der Summanden $a$ in zwei teilerfremde Faktoren $b > 1$, $c > 1$ zerlegbar:
\[a = bc,\]
so bleibt das kleinste gemeinsame Vielfache aller Summanden ungeändert, indem man an Stelle von $a$ schreibt
\[b + c + 1 + 1 + \cdots + 1,\]
wo die Anzahl $bc - (b + c)$ der Einsen wegen
\[\begin{aligned} bc - (b + c) &= (b - 1)(c - 1) - 1 \\ &> 1 \cdot 1 - 1 \\ &= 0 \end{aligned}\]
stets positiv ist. $f(n)$ ist also auch bei einer passend gewählten Darstellung von $n$ als Summe von Einsen und \Example{112}Primzahlpotenzen erreichbar, wobei Primzahlen zu den Primzahlpotenzen gerechnet werden; von den Potenzen jeder Primzahl braucht nur eine, die größte vorkommende, beibehalten zu werden, während die anderen ohne Verminderung des kleinsten gemeinsamen Vielfachen der Summanden durch lauter Einsen ersetzbar sind.

$f(n)$ ist daher auch bei einer Darstellung
\[n = \sum p^\nu + 1 + 1 + \cdots + 1\]
erreichbar, wie jede Primzahl\Sic{12} höchstens als Basis einer Potenz vorkommt und die Anzahl der Einsen $\geq 0$ ist; es ist alsdann
\[f(n) = \prod p^\nu.\]
Diese Zerlegung von $n$ ist nun (abgesehen von der Reihenfolge der Faktoren\Sic{13}) eindeutig, da ja das System der Primzahlpotenzen $p^\nu$ eindeutig durch $f(n)$ bestimmt ist.

Das Problem ist also auf folgende Form gebracht. Es soll das Maximum $f(x)$ der Funktion $\prod p^\nu$ berechnet werden, wo die $p^\nu$ ein System von zu je zweien teilerfremden Primzahlpotenzen bilden, deren Summe nicht größer als die ganze Zahl $x$ ist:
\[\left\{ \begin{aligned}{}&\sum p^\nu \leq x \\ &\prod p^\nu = \text{Maximum}. \end{aligned} \right.\]

\Pg{225}Bei der unregelmäßigen Verteilung der Primzahlen kann natürlich nicht verlangt werden, $f(x)$ explizit durch $x$ auszudrücken; es handelt sich nur um den Vergleich für $x = \infty$ mit elementaren Funktionen. Wenn noch
\[\log f(x) = g(x)\]
gesetzt wird, so besteht der

\textbf{Satz:}
\[\lim_{x = \infty} \frac{g(x)}{\sqrt{x \log x}} = 1.\]

\textbf{Beweis:} Es ist offenbar hinreichend, zweierlei zu beweisen:

1. Wenn von Anfang an möglichst viele Primzahlen genommen werden, so daß ihre Summe $x$ nicht übersteigt, d. h., wenn $y = y(x)$ die größte ganze Zahl ist, bei der
\[\sum\limits_{p \leq y} p \leq x\]
ist, so ist nach Annahme von $\delta > 0$ für alle hinreichend großen $x$ $(x \geq \xi = \xi(\delta))$
\[\sum\limits_{p \leq y} \log p > (1 - \delta) \sqrt{x \log x}.\]

2. Nach Annahme von $\delta > 0$ gibt es ein $\xi = \xi(\delta)$, so daß für alle $x \geq \xi$ und jede Zerlegung
\[\begin{gathered} x = \sum p^\nu + 1 + \cdots + 1 \\ \sum \log (p^\nu) < (1 + \delta) \sqrt{x \log x} \end{gathered}\]
ist.

In der Tat bedeutet 1., daß
\[\liminf_{x = \infty} \frac{g(x)}{\sqrt{x \log x}} \geq 1\]
ist, 2., daß
\[\limsup_{x = \infty} \frac{g(x)}{\sqrt{x \log x}} \leq 1\]
ist, also beides zusammen, daß
\[\lim_{x = \infty} \frac{g(x)}{\sqrt{x \log x}} = 1\]
ist.

1. In
\[\sum\limits_{p \leq y} p \leq x,\]
\FA{61-1}\[\sum\limits_{p \leq y + 1} p > x \tag{1}\]
genügt die eindeutig bestimmte ganze Zahl $y$ von einem gewissen $x$ an der Relation
\[y > \left(1 - \frac{\delta}{2}\right) \sqrt{x \log x}.\]
\Pg{226}Denn es ist\footnote{$F(u) = u$ gehört nicht zu den in \Go{\Here-s-55}{§~55} behandelten Funktionen; natürlich ist es nur ein Typus einer anderen mit denselben Mitteln angreifbaren Summandenklasse.}
\[\begin{aligned} \sum\limits_{p \leq z} p &= \sum\limits_{n = 1}^{z} (\pi(n) - \pi(n - 1)) n \\ &= \sum\limits_{n = 1}^{z} \pi(n) (n - (n + 1)) + \pi(z) ([z] + 1) \\ &= - \sum\limits_{n = 1}^{z} \pi(n) + \pi(z) ([z] + 1), \end{aligned}\]
also wegen
\[\begin{aligned} \sum\limits_{n = 1}^{z} \pi(n) &\sim \int\limits_{2}^{z} \frac{u}{\log u} \, du \\ &= \frac{z^2}{2 \log z} - \frac{2^2}{2 \log 2} + \frac{1}{2} \int\limits_{2}^{z} \frac{u}{\log^2 u} \, du \\ &= \frac{z^2}{2 \log z} + O\left(z \cdot \frac{z}{\log^2 z}\right) \\ &= \frac{z^2}{2 \log z} + O\left(\frac{z^2}{\log^2 z}\right) \\ &\sim \frac{z^2}{2 \log z} \end{aligned}\]
\[\begin{aligned} \sum\limits_{p \leq z} p &\sim - \frac{z^2}{2 \log z} + \frac{z^2}{\log z} \\ &= \frac{z^2}{2 \log z}; \end{aligned}\]
für
\[z = \left(1 - \frac{\delta}{2}\right) \sqrt{x \log x} + 1\]
ist also, $0 < \delta < 2$ vorausgesetzt,\footnote{Was erlaubt ist.}
\[\begin{aligned} \sum\limits_{p \leq z} p &\sim \frac{\left(1 - \frac{\delta}{2}\right)^2 x \log x}{\log x} \\ &= \left(1 - \frac{\delta}{2}\right)^2 x \\ &< x, \end{aligned}\]
\Pg{227}so daß nach \FR{61-1}{(1)} für alle hinreichend großen $x$
\[\begin{aligned} y+1&>\left(1-\frac{\delta}{2}\right)\sqrt{x\log x}+1,\\ y&>\left(1-\frac{\delta}{2}\right)\sqrt{x\log x}\end{aligned}\]
sein muß.

Daher ist
\[\begin{aligned}\sum\limits_{p\leq y}\log p&\geq\vartheta\left(\left(1-\frac{\delta}{2}\right)\sqrt{x\log x}\right)\\ &\sim\left(1-\frac{\delta}{2}\right)\sqrt{x\log x},\end{aligned}\]
also, wie behauptet, für alle hinreichend großen $x$
\[\sum\limits_{p\leq y}\log p>(1-\delta)\sqrt{x\log x}.\]

2. Es sei $x>1$ und
\FA{61-2}\[\sum p^{\nu}\leq x,\tag{2}\]
wo die $p^{\nu}$ teilerfremde Primzahlpotenzen sind. Es werde
\[\prod p^{\nu}\]
in zwei durch $[\sqrt{x}\log x]$ geschiedene Teile zerlegt:
\[\prod p^{\nu}=\prod\nolimits_1\prod\nolimits_2,\]
wo in $\Pi_1$
\[p^{\nu}\leq\sqrt{x}\log x,\]
in $\Pi_2$
\[\sqrt{x}\log x<p^{\nu}\leq x\]
ist und natürlich $p^{\nu}$ nur die in \FR{61-2}{(2)} vorkommenden Primzahlpotenzen durchläuft.

Zu untersuchen ist der Wert von
\[\begin{aligned}\log\Pi_1+\log\Pi_2&=\sum\limits_{\varrho=1}^{\beta}\log k_{\varrho}+\sum\limits_{\varrho=1}^{\gamma}\log l_{\varrho}\\ &=\sum\nolimits_1+\sum\nolimits_2,\end{aligned}\]
wo $k_{\varrho}$ die $p^{\nu}$ in $\Pi_1$, $l_{\varrho}$ die $p^{\nu}$ in $\Pi_2$ durchläuft und $\beta$, $\gamma$ die Anzahlen bezeichnen.

Es ist
\[\begin{aligned}x&\geq\sum\limits_{\varrho=1}^{\beta}k_{\varrho}+\sum\limits_{\varrho=1}^{\gamma}l_{\varrho}\\ &\geq\sum\limits_{\varrho=1}^{\gamma}l_{\varrho}\\ &\geq\gamma\sqrt{x}\log x,\end{aligned}\]
\Pg{228}
\[\gamma\leq\frac{\sqrt{x}}{\log x},\]
also
\[\begin{aligned}\sum\nolimits_2&\leq\sum\limits_{\varrho=1}^{\gamma}\log x\\ &=\gamma\log x\\ &\leq\sqrt{x}.\end{aligned}\]

Andererseits ist
\[\begin{aligned}\sum\nolimits_1&\leq\sum\limits_{\varrho=1}^{\beta}\log\left(\sqrt{x}\log x\right)\\ &=\beta\log\left(\sqrt{x}\log x\right)\\ &\leq(\beta+\gamma)\log\left(\sqrt{x}\log x\right).\end{aligned}\]
$\beta+\gamma$ ist die Gesamtzahl der Summanden $p^{\nu}$ in der gegebenen Ungleichung \FR{61-2}{(2)}. Nun ist die Anzahl der Primzahlpotenzen bis $z$ (inkl.)
\[\sim\frac{z}{\log z}.\]
Daher ist die Summe der Primzahlpotenzen bis $z$ (inkl.)
\FA{61-3}\[\sim\frac{z^2}{2\log z}\tag{3}\]
und die $n$te Primzahlpotenz
\FA{61-4}\[\sim n\log n;\tag{4}\]
beides ergibt sich wörtlich ebenso wie oben und im \Go{\Here-s-57}{§~57} der Nachweis, daß die Summe der Primzahlen $\leq z$ asymptotisch gleich $\frac{z^2}{2\log z}$ und die $n$te Primzahl $\sim n\log n$ ist. Für alle hinreichend großen $x$ ist also bei allen Lösungen von \FR{61-2}{(2)}, wo die $p^{\nu}$ teilerfremde Primzahlpotenzen sind, die Gliederzahl
\[\beta+\gamma\leq(2+\delta)\sqrt{\frac{x}{\log x}};\]
denn die Summe von mehr als
\[(2+\delta)\sqrt{\frac{x}{\log x}}\]
verschiedenen Primzahlpotenzen ist $\geq$ der Summe der
\[\left[(2+\delta)\sqrt{\frac{x}{\log x}}\right]\]
\Pg{229}ersten Primzahlpotenzen, und die höchste dieser Primzahlpotenzen ist nach \FR{61-4}{(4)}
\[\begin{aligned}{}&\sim(2+\delta)\sqrt{\frac{x}{\log x}}\cdot\frac{1}{2}\log x\\ &=\left(1+\frac{\delta}{2}\right)\sqrt{x\log x},\end{aligned}\]
also ihre Summe nach \FR{61-3}{(3)}
\[\begin{aligned}{}&\sim\frac{\left(1+\frac{\delta}{2}\right)^2x\log x}{2\cdot\frac{1}{2}\log x}\\ &=\left(1+\frac{\delta}{2}\right)^2x,\end{aligned}\]
folglich von einem gewissen $x$ an größer als $x$.

Aus
\[\beta+\gamma\leq(2+\delta)\sqrt{\frac{x}{\log x}}\]
folgt weiter für alle hinreichend großen $x$
\[\begin{aligned}\log\Pi_1+\log\Pi_2&\leq(2+\delta)\sqrt{\frac{x}{\log x}}\log\left(\sqrt{x}\log x\right)+\sqrt{x}\\ &\sim\left(1+\frac{\delta}{2}\right)\sqrt{x\log x},\end{aligned}\]
also von einer gewissen Stelle an
\[\log\Pi_1+\log\Pi_2<(1+\delta)\sqrt{x\log x}.\]

\Sect{62}{§~62.\SourceMark{62}}{Eine Eigenschaft der Zahl 30 und ihre Verallgemeinerung.}{§ 62. Eine Eigenschaft der Zahl 30 und ihre Verallgemeinerung.}

Die Zahl 30 hat die Eigenschaft, daß in den $\varphi(30)$ unter ihr liegenden zu ihr teilerfremden Zahlen
\[1,\ 7,\ 11,\ 13,\ 17,\ 19,\ 23,\ 29\]
keine \Example{162}zusammengesetzte Zahl vorkommt, sondern abgesehen von der Einheit nur Primzahlen. Von den Zahlen $x<30$ haben, wie man sich leicht überzeugt, neun dieselbe Eigenschaft, daß keine unter $x$ liegende zusammengesetzte Zahl zu $x$ teilerfremd ist, nämlich --- wenn die $\varphi(x)$ teilerfremden Zahlen $\leq x$ in Klammern dahintergesetzt werden --- \Pg{230}
\[\begin{array}{rrl}x=&1&(1),\\ x=&2&(1),\\ x=&3&(1,\ 2),\\ x=&4&(1,\ 3),\\ x=&6&(1,\ 5),\\ x=&8&(1,\ 3,\ 5,\ 7),\\ x=&12&(1,\ 5,\ 7,\ 11),\\ x=&18&(1,\ 5,\ 7,\ 11,\ 13,\ 17),\\ x=&24&(1,\ 5,\ 7,\ 11,\ 13,\ 17,\ 19,\ 23).\end{array}\]
Die anderen $x<30$ kommen nicht in Betracht, nämlich $x=5$, $x=7$ und alle späteren ungeraden $x<30$ nicht wegen 4, schließlich $x=10$, $x=14$, $x=16$, $x=20$, $x=22$, $x=26$, $x=28$ nicht wegen 9.

Es besteht nun der

\textbf{Satz:} {\itshape Es gibt keine Zahl $>30$, für welche die $\varphi(x)-1$ von 1 verschiedenen relativen Primzahlen\footnote{Zu $x$.} $<x$ absolute Primzahlen sind.\par}

\textbf{Beweise:} Offenbar ist es nur nötig, zu beweisen, daß es für $x>30$ eine nicht in $x$ aufgehende Primzahl gibt, für welche
\[p^2<x,\]
d. h.
\[p<\sqrt{x}\]
ist.

1. Unter Benutzung des in \Go{\Here-s-22}{§~22} bewiesenen Satzes
\[p_{n+1}<2p_n\]
ergibt sich dies sehr schnell folgendermaßen: Wäre $x$ durch alle Primzahlen $<\sqrt{x}$ teilbar, so wäre, wenn $p_{\nu}$ die größte derselben ist,
\[p_1\cdots p_{\nu}\leq x\]
und
\[p_{\nu+1}\geq\sqrt{x},\]
also
\[\begin{aligned}x&\leq p_{\nu+1}\cdot p_{\nu+1}\\ &<2p_{\nu}\cdot2p_{\nu}\\ &<2p_{\nu}\cdot4p_{\nu-1},\\ p_1\cdots p_{\nu-2}p_{\nu-1}p_{\nu}&<8p_{\nu-1}p_{\nu},\\ p_1\cdots p_{\nu-2}&<8.\end{aligned}\]
\Pg{231}Es muß also, da schon
\[2 \cdot 3 \cdot 5 > 8\]
ist,
\[\nu \leq 4\]
sein, also
\[\begin{aligned} x &\leq p_5^2 \\ &= 121. \end{aligned}\]
Unter den Zahlen zwischen 30 (exkl.) und 121 (inkl.) hat aber keine die Eigenschaft; denn dies $x$ müßte durch 2, 3, 5 teilbar sein, und 60 sowie 90 und 120 haben gewiß wegen der zu ihnen teilerfremden Zahl 49 nicht die Eigenschaft.

2. Ohne Benutzung des obigen Satzes aus der Primzahltheorie geht der Beweis auch zu führen. Es genügt die Feststellung, daß für $\nu \geq 4$
\FA{62-1}\[p_{\nu+1}^2 < p_1 \cdots p_\nu \tag{1}\]
ist; denn dann kann ja
\[p_1 \cdots p_\nu \leq x \leq p_{\nu+1}^2\]
nur für gewisse
\[\begin{aligned} x &\leq p_4^2 \\ &= 49 \end{aligned}\]
bestehen.\footnote{\FR{62-1}{(1)} ist nach dem Primzahlsatz von einer gewissen Stelle an reichlich erfüllt, da ja der Logarithmus der rechten Seite
\[\begin{aligned} \vartheta(p_\nu) &\sim p_\nu \\ &\sim \nu \log \nu, \end{aligned}\]
der Logarithmus der linken Seite
\[2 \log p_{\nu+1} \sim 2 \log \nu\]
ist.}

Es ist
\[p_1 \cdots p_\nu = \left(p_1 \cdots p_{\left[\frac{\nu}{2}\right]}\right) \cdot \left(p_{\left[\frac{\nu}{2}\right]+1} \cdots p_\nu\right),\]
also, da rechts die erste Klammer höchstens so viele Faktoren hat als die zweite,
\[p_1 \cdots p_\nu \geq \left(p_1 \cdots p_{\left[\frac{\nu}{2}\right]}\right)^2.\]
\FR{62-1}{(1)} ist für $\nu = 4$ und $\nu = 5$ wegen
\[\begin{aligned} 11^2 &< 2 \cdot 3 \cdot 5 \cdot 7, \\ 13^2 &< 2 \cdot 3 \cdot 5 \cdot 7 \cdot 11 \end{aligned}\]
\Pg{232}richtig. Alles ist also bewiesen, wenn für $\nu \geq 6$
\[p_1 \cdots p_{\left[\frac{\nu}{2}\right]} > p_{\nu+1},\]
d. h., wenn für $\lambda \geq 3$
\[p_1 \cdots p_\lambda > p_{2\lambda+2}\]
gezeigt wird, mit anderen Worten, wenn festgestellt wird: Es gibt für $\lambda \geq 3$ zwischen $p_\lambda$ (exkl.) und $p_1 \cdots p_\lambda$ mehr als $\lambda + 1$ Primzahlen.

Es mögen die Zahlen
\[l \cdot p_1 \cdots p_{\lambda-1} - 1\]
betrachtet werden, wo $l$ die Werte $1, 2, \cdots, p_\lambda$ durchläuft. Ihre Anzahl ist $p_\lambda$ und alle sind zu $p_1 \cdots p_{\lambda-1}$ teilerfremd. Durch $p_\lambda$ kann höchstens eine dieser Zahlen teilbar sein, durch $p_{\lambda+1}, p_{\lambda+2}, \cdots$ desgleichen, da ja
\[(l p_1 \cdots p_{\lambda-1} - 1) - (l' p_1 \cdots p_{\lambda-1} - 1) = (l - l') p_1 \cdots p_{\lambda-1}\]
ist. Wenn also
\FA{62-2}\[p_1 \cdots p_\lambda \leq p_{2\lambda+2}, \tag{2}\]
d. h.
\[p_1 \cdots p_\lambda < p_{2\lambda+2}\]
ist, so ist jede jener $p_\lambda$ Zahlen unterhalb $p_{2\lambda+2}$ gelegen, folglich durch mindestens eine der Primzahlen $p_\lambda, p_{\lambda+1}, \cdots, p_{2\lambda+1}$ teilbar; alsdann ist daher
\[p_\lambda \leq \lambda + 2.\]
Andererseits ist
\[\begin{aligned} p_4 &= 7 \\ &> 6 \\ &= 4 + 2, \end{aligned}\]
also a fortiori für $\lambda \geq 4$
\[p_\lambda > \lambda + 2,\]
da der Abstand zweier konsekutiver Primzahlen von 3 an mindestens 2 ist. Aus \FR{62-2}{(2)} folgt also
\[\lambda \leq 3\]
und somit wegen
\[\begin{aligned} p_1 p_2 p_3 &= 30 \\ &> 19 \\ &= p_8 \\ \lambda &< 3, \end{aligned}\]
was zu beweisen war.

\Pg{233}Allgemeiner gilt der

\textbf{Satz:} {\itshape Bei festem $r$ gibt es nur endlich viele Zahlen $x$, für welche alle $\varphi(x)$ zu $x$ teilerfremden Zahlen $\leq x$ höchstens $r$ Primfaktoren enthalten (wobei mehrfache Primfaktoren mehrfach gezählt sind).\par}

\textbf{Beweise:} Es ist nur nötig zu zeigen, daß bei festem $r$ für alle hinreichend großen $\nu$
\FA{62-3}\[p_{\nu+1}^{r+1} < p_1 \cdots p_\nu \tag{3}\]
ist. Denn jedes $x$, welches die obige Eigenschaft hat, ist durch alle Primzahlen $p \leq \sqrt[r+1]{x}$ teilbar, da sonst $p^{r+1}$ zu $x$ teilerfremd und kleiner als $x$, ferner aus $r + 1$ Primfaktoren zusammengesetzt wäre. Für hinreichend große $x$ ist aber, wenn $p_\nu$ die größte Primzahl $\leq \sqrt[r+1]{x}$ ist, dies mit \FR{62-3}{(3)} unverträglich, also der Satz bewiesen.

1. Nun folgt aus dem Gegenteil von \FR{62-3}{(3)}
\[\begin{aligned} p_1 \cdots p_\nu &\leq p_{\nu+1}^{r+1} \\ &= p_{\nu+1} \cdot p_{\nu+1} \cdots p_{\nu+1} \end{aligned}\]
für $\nu > r$
\[\begin{aligned} p_1 \cdots p_\nu &< 2 p_\nu \cdot 2^2 p_{\nu-1} \cdots 2^{r+1} p_{\nu-r}, \\ p_1 \cdots p_{\nu-r-1} &< 2^{1+2+\cdots+(r+1)}, \end{aligned}\]
was für alle hinreichend großen $\nu$ nicht mehr möglich ist. Für alle $\nu \geq N = N(r)$ gilt also \FR{62-3}{(3)}.

2. Ohne Benutzung jenes Satzes aus der Primzahltheorie geht der Schluß so auszuführen. Aus
\[p_1 \cdots p_\nu \leq p_{\nu+1}^{r+1}\]
folgt
\[\begin{aligned} \left(p_1 \cdots p_{\left[\frac{\nu}{r+1}\right]}\right)^{r+1} &\leq p_1 \cdots p_\nu \\ &\leq p_{\nu+1}^{r+1}, \\ p_1 \cdots p_{\left[\frac{\nu}{r+1}\right]} &\leq p_{\nu+1}; \end{aligned}\]
es ist also nur nötig, zu beweisen, daß bei gegebenem $r$ für alle hinreichend großen $\lambda$
\[p_1 \cdots p_\lambda > p_{(r+1)(\lambda+1)}\]
ist, d. h., daß
\FA{62-4}\[p_1 \cdots p_\lambda < p_{(r+1)(\lambda+1)} \tag{4}\]
für alle hinreichend großen $\lambda$ zu einem Widerspruch führt.

\Pg{234}Die Betrachtung der $p_\lambda$ Zahlen
\[l p_1 \cdots p_{\lambda-1} - 1 \qquad (l = 1, 2, \cdots, p_\lambda)\]
liefert wie oben, daß höchstens je eine dieser Zahlen durch $p_\lambda, p_{\lambda+1}, \cdots$ teilbar ist. Nach \FR{62-4}{(4)} ist also
\[\begin{aligned} p_\lambda &\leq (r + 1)(\lambda + 1) - \lambda \\ &= r\lambda + (r + 1). \end{aligned}\]
Dies steht aber für alle hinreichend großen $\lambda$ im Widerspruch damit, daß
\[\lim_{x=\infty} \frac{\pi(x)}{x} = 0,\]
also
\[\begin{aligned} \lim_{\lambda=\infty} \frac{\lambda}{p_\lambda} &= 0, \\ \lim_{\lambda=\infty} \frac{p_\lambda}{\lambda} &= \infty \end{aligned}\]
ist.

\Sect{63}{§~63.\SourceMark{63}}{Über die Reihe $\sum\limits_{p} \frac{1}{p^{1+ti}}$.}{§ 63. Über die Reihe Σ 1/(p¹+ti).}

In diesem letzten Paragraphen der Anwendungen soll von einer Reihe mit komplexen Gliedern die Rede sein. Unter Benutzung der früheren Sätze (vgl. \Go{\Here-s-18}{§§~18}, \Go{\Here-s-26}{26}, \Go{\Here-s-45}{45})
\[\begin{gathered} \psi(x) = O(x), \\ \sum\limits_{n=1}^{x} \frac{\Lambda(n)}{n} = \log x + O(1), \\ \zeta(1 + ti) \neq 0 \text{ für } t \gtrless 0 \end{gathered}\]
(also ohne den Primzahlsatz) wird sich die Konvergenz der Reihe
\[\sum\limits_{p} \frac{1}{p^s}\]
für $\sigma = 1$ (exkl. $s = 1$), d. h. für $s = 1 + ti$, $t \gtrless 0$ ergeben. Es müssen einige andere an sich sehr interessante Sätze vorausgeschickt werden:

\textbf{Satz:} {\itshape Es ist, wenn die Abschätzung sich auf $x$ bezieht, bei festem $s = 1 + ti$ ($t \gtrless 0$)
\[\sum\limits_{n=1}^{x} \frac{1}{n^s} = \zeta(s) - \frac{1}{s-1} \frac{1}{x^{s-1}} + O\left(\frac{1}{x}\right).\]
\par}

\Pg{235}Hierin liegt übrigens enthalten, daß die Reihe
\[\sum\limits_{n=1}^{\infty}\frac{1}{n^s}\]
divergiert, aber in einem endlichen Gebiete oszilliert:
\[\sum\limits_{n=1}^{x}\frac{1}{n^s}=O(1).\]

\textbf{Beweis:} $x$ sei $\geq 1$. Es ist nach \Go{\Here-s-46}{§~46} für $\sigma>0$ exkl. $s=1$
\[\zeta(s)=\sum\limits_{n=1}^{x}\frac{1}{n^s}+\frac{1}{s-1}\frac{1}{[x]^{s-1}}-s\sum\limits_{n=x}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}},\]
folglich für $s=1+ti$ bei festem $t\gtrless 0$ mit Rücksicht auf
\[\begin{aligned}\frac{1}{[x]^{s-1}}-\frac{1}{x^{s-1}}&=\frac{1}{(x-\Theta)^{s-1}}-\frac{1}{x^{s-1}}\qquad(0\leq\Theta<1)\\&=(s-1)\int\limits_{x-\Theta}^{x}\frac{du}{u^s}\\&=O\left(\frac{1}{x}\right)\end{aligned}\]
\[\begin{aligned}\zeta(s)&=\sum\limits_{n=1}^{x}\frac{1}{n^s}+\frac{1}{s-1}\frac{1}{x^{s-1}}+O\left(\frac{1}{x}\right)+O\sum\limits_{n=x}^{\infty}\frac{1}{n^2}\\&=\sum\limits_{n=1}^{x}\frac{1}{n^s}+\frac{1}{s-1}\frac{1}{x^{s-1}}+O\left(\frac{1}{x}\right),\end{aligned}\]
womit der Satz bewiesen ist.

\textbf{Satz:} {\itshape Für festes $s=1+ti$, $t\gtrless 0$ ist
\[\sum\limits_{n=1}^{x}\frac{\log n}{n^s}=-\zeta'(s)-\frac{1}{(s-1)^2}\frac{1}{x^{s-1}}-\frac{1}{s-1}\frac{\log x}{x^{s-1}}+O\left(\frac{\log x}{x}\right).\]
\par}

\textbf{Beweis:} Es sei $x\geq 1$. Für $\sigma>0$ (exkl. $s=1$) ist nach \Go{\Here-s-46}{§~46}
\[\begin{aligned}\zeta'(s)=&-\sum\limits_{n=1}^{x}\frac{\log n}{n^s}-\frac{1}{(s-1)^2}\frac{1}{[x]^{s-1}}-\frac{1}{s-1}\frac{\log[x]}{[x]^{s-1}}-\sum\limits_{n=x}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}}\\&+s\sum\limits_{n=x}^{\infty}\int\limits_{0}^{1}\frac{u\log(n+u)\,du}{(n+u)^{s+1}};\end{aligned}\]
\Pg{236}hierin ist für $s=1+ti$, $t\gtrless 0$
\[\begin{aligned}\frac{1}{[x]^{s-1}}&=\frac{1}{x^{s-1}}+O\left(\frac{1}{x}\right),\\\frac{\log[x]}{[x]^{s-1}}&=\left(\log x+O\left(\frac{1}{x}\right)\right)\left(\frac{1}{x^{s-1}}+O\left(\frac{1}{x}\right)\right)\\&=\frac{\log x}{x^{s-1}}+O\left(\frac{\log x}{x}\right),\end{aligned}\]
\[\begin{aligned}\sum\limits_{n=x}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}}&=O\sum\limits_{n=x}^{\infty}\frac{1}{n^2}\\&=O\left(\frac{1}{x}\right),\\\sum\limits_{n=x}^{\infty}\int\limits_{0}^{1}\frac{u\log(n+u)\,du}{(n+u)^{s+1}}&=O\sum\limits_{n=x}^{\infty}\frac{\log n}{n^2}\\&=O\left(\frac{\log x}{x}\right),\end{aligned}\]
womit die Behauptung bewiesen ist.

\textbf{Satz:} {\itshape Es ist bei festem $t\gtrless 0$
\[\sum\limits_{p\leq x}\frac{\log p}{p^{1+ti}}=O(1).\]
\par}

\textbf{Beweis:} Nach der für $\sigma>1$ gültigen Identität
\[-\zeta'(s)=-\frac{\zeta'(s)}{\zeta(s)}\zeta(s),\]
\[\sum\limits_{n=1}^{\infty}\frac{\log n}{n^s}=\sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^s}\sum\limits_{n=1}^{\infty}\frac{1}{n^s}\]
ist für alle komplexen $s$ und alle $x\geq 1$
\[\sum\limits_{n=1}^{x}\frac{\log n}{n^s}=\sum\limits_{n=1}^{x}\frac{\Lambda(n)}{n^s}\sum\limits_{k=1}^{\frac{x}{n}}\frac{1}{k^s},\]
also nach dem ersten Satz dieses Paragraphen für $s=1+ti$, $t\gtrless 0$
\[\sum\limits_{n=1}^{x}\frac{\log n}{n^s}=\sum\limits_{n=1}^{x}\frac{\Lambda(n)}{n^s}\left(\zeta(s)-\frac{1}{s-1}\frac{1}{\left(\frac{x}{n}\right)^{s-1}}\right)+O\sum\limits_{n=1}^{x}\frac{\Lambda(n)}{n}\frac{n}{x}\]
\Pg{237}
\[\begin{aligned}{}&=\zeta(s)\sum\limits_{n=1}^{x}\frac{\Lambda(n)}{n^s}-\frac{1}{s-1}\frac{1}{x^{s-1}}\sum\limits_{n=1}^{x}\frac{\Lambda(n)}{n}+O\left(\frac{1}{x}\psi(x)\right)\\&=\zeta(s)\sum\limits_{n=1}^{x}\frac{\Lambda(n)}{n^s}-\frac{1}{s-1}\frac{1}{x^{s-1}}\log x+O(1)+O(1),\end{aligned}\]
folglich nach dem vorigen Satz\footnote{Der nicht einmal in vollem Umfang zur Anwendung kommt.}
\[\begin{aligned}-\zeta'(s)-\frac{1}{(s-1)^2}\frac{1}{x^{s-1}}-\frac{1}{s-1}\frac{\log x}{x^{s-1}}+O\left(\frac{\log x}{x}\right)=\zeta(s)&\sum\limits_{n=1}^{x}\frac{\Lambda(n)}{n^s}\\&-\frac{1}{s-1}\frac{\log x}{x^{s-1}}+O(1),\end{aligned}\]
\[\begin{aligned}\zeta(s)\sum\limits_{n=1}^{x}\frac{\Lambda(n)}{n^s}&=-\zeta'(s)-\frac{1}{(s-1)^2}\frac{1}{x^{s-1}}+O(1)\\&=O(1),\end{aligned}\]
also wegen
\[\zeta(s)\neq 0\]
\[\sum\limits_{n=1}^{x}\frac{\Lambda(n)}{n^s}=O(1),\]
folglich wegen
\[\sum\limits_{\substack{p^m\leq x\\m\geq 2}}\frac{\log p}{p^{ms}}=O(1)\]
\FA{63-1}\[\sum\limits_{p\leq x}\frac{\log p}{p^s}=O(1).\tag{1}\]

\textbf{Satz:} {\itshape Die unendliche Reihe
\[\sum\limits_{p}\frac{1}{p^{1+ti}}\]
konvergiert für $t\gtrless 0$, und es ist
\[\sum\limits_{p\leq x}\frac{1}{p^{1+ti}}=\sum\limits_{p}\frac{1}{p^{1+ti}}+O\left(\frac{1}{\log x}\right).\]
\par}

\textbf{Beweis:} Aus \FR{63-1}{(1)} folgt die Konvergenz der vorgelegten Reihe nach dem zweiten Satz des \Go{\Here-s-30}{§~30}; da er des damaligen Zweckes wegen bloß für reelle Reihen ausgesprochen ist, ist er hier einzeln auf den reellen und imaginären Teil anzuwenden. Genauer ergibt sich, wenn
\[\sum\limits_{p\leq x}\frac{\log p}{p^{1+ti}}=g(x)\]
\Pg{238}gesetzt wird, die Restabschätzung
\[\begin{aligned}\sum\limits_{p>x}\frac{1}{p^{1+ti}}&=\sum\limits_{n=x+1}^{\infty}\frac{g(n)-g(n-1)}{\log n}\\&=\sum\limits_{n=x+1}^{\infty}g(n)\left(\frac{1}{\log n}-\frac{1}{\log(n+1)}\right)-\frac{g(x)}{\log([x]+1)}\\&=O\sum\limits_{n=x+1}^{\infty}\left(\frac{1}{\log n}-\frac{1}{\log(n+1)}\right)+O\left(\frac{1}{\log x}\right)\\&=O\left(\frac{1}{\log x}\right).\end{aligned}\]

Natürlich ist nach dem Stetigkeitssatz der Dirichletschen Reihen für festes $s=1+ti$, $t\gtrless 0$ und zu 0 abnehmendes positives $\varepsilon$
\[\begin{aligned}\sum\limits_{p}\frac{1}{p^s}&=\lim_{\varepsilon=0}\sum\limits_{p}\frac{1}{p^{s+\varepsilon}}\\&=\lim_{\varepsilon=0}\left(\log\zeta(s+\varepsilon)-\sum\limits_{m=2}^{\infty}\frac{1}{m}\sum\limits_{p}\frac{1}{p^{m(s+\varepsilon)}}\right)\\&=\log\zeta(s)-\sum\limits_{m=2}^{\infty}\frac{1}{m}\sum\limits_{p}\frac{1}{p^{ms}},\end{aligned}\]
d. h. die Gleichung
\[\zeta(s)=\prod\limits_{p}\frac{1}{1-\frac{1}{p^s}}\]
ist auch für $s=1+ti$, $t\gtrless 0$ gültig.

\setcounter{footnote}{0}\PaperStart{15}{14. Studien über den obigen Beweis des Primzahlsatzes.}
\PartTitle{Vierzehntes Kapitel.}{Studien über den obigen Beweis des Primzahlsatzes.}

\Sect{64}{§~64.\SourceMark{64}}{Direkter Beweis des Primzahlsatzes ohne den Umweg über $\vartheta(x)$.}{§ 64. Direkter Beweis des Primzahlsatzes ohne den Umweg über ϑ(x).}

An Stelle des im zwölften Kapitel gegebenen Beweises des Primzahlsatzes läßt sich, von denselben Hilfssätzen des elften Kapitels über $\zeta(s)$ ausgehend, durch Benutzung des Integranden
\[\frac{x^s}{s^2}\log\zeta(s)\]
\Pg{239}an Stelle von
\[\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}\]
folgendermaßen der Primzahlsatz (in der verschärften Form) etwas direkter beweisen; allerdings werden dabei die funktionentheoretischen Überlegungen etwas schwieriger.

Es bezeichne $\Zeta(s)$ diejenige analytische Funktion, welche für $\sigma > 1$ durch die Dirichletsche Reihe
\[\sum\limits_{p,m}\frac{1}{mp^{ms}} = \log\zeta(s)\]
definiert ist. Dann ist $\Zeta(s)$ regulär in dem Gebiet des Satzes aus \Go{\Here-s-48}{§~48}, wenn dasselbe zuvor von $1 - \frac{1}{c\log^9 3}$ bis $1$ geradlinig \Example{13}aufgeschnitten ist. An beiden \Example{143}Ufern dieses Schnittes (exkl. $s = 1$) ist $\Zeta(s)$ auch regulär und unterscheidet sich dort um $2\pi i$ derart, daß der Wert unten gleich dieser Größe plus dem Werte oben ist. Ferner ist für $|t| \geq 3$, $1 - \frac{1}{c\log^9|t|} \leq \sigma \leq 2$ nach jenem Satz
\[\begin{aligned} |\Zeta(s)| &= |\Zeta(2 + ti) + \int\limits_{2+ti}^{s}\frac{\zeta'(u)}{\zeta(u)}\,du| \\ &\leq \Zeta(2) + 2b\log^9|t|; \end{aligned}\]
da für $\sigma \geq 2$
\[|\Zeta(s)| \leq \Zeta(2)\]
ist, ist also für $|t| \geq 3$, $\sigma \geq 1 - \frac{1}{c\log^9|t|}$
\[|\Zeta(s)| < A\log^9|t|.\]

Es ist wegen der Konvergenz von
\[\int\limits_{-\infty}^{\infty}\frac{|x^{2+ti}|}{|2+ti|^2}\sum\limits_{p,m}\frac{1}{m|p^{m(2+ti)}|}\,dt = \int\limits_{-\infty}^{\infty}\frac{x^2}{4+t^2}\sum\limits_{p,m}\frac{1}{mp^{2m}}\,dt\]
bei gerader Integrationsbahn
\[\begin{aligned} \frac{1}{2\pi i}\int\limits_{2-\infty i}^{2+\infty i}\frac{x^s}{s^2}\Zeta(s)\,ds &= \frac{1}{2\pi i}\int\limits_{2-\infty i}^{2+\infty i}\frac{x^s}{s^2}\sum\limits_{p,m}\frac{1}{mp^{ms}}\,ds \\ &= \frac{1}{2\pi i}\sum\limits_{p,m}\frac{1}{m}\int\limits_{2-\infty i}^{2+\infty i}\frac{\left(\frac{x}{p^m}\right)^s}{s^2}\,ds \\ &= \sum\limits_{p^m \leq x}\frac{1}{m}\log\frac{x}{p^m}, \end{aligned}\]
\Pg{240}also
\FA{64-1}\[\begin{aligned} \sum\limits_{p^m \leq x}\frac{1}{m}\log\frac{x}{p^m} &= \frac{1}{2\pi i}\int\limits_{2-x^2 i}^{2+x^2 i}\frac{x^s}{s^2}\Zeta(s)\,ds + O\int\limits_{x^2}^{\infty}\frac{x^2\,dt}{t^2} \\ &= \frac{1}{2\pi i}\int\limits_{2-x^2 i}^{2+x^2 i}\frac{x^s}{s^2}\Zeta(s)\,ds + O(1), \\ \sum\limits_{p \leq x}\log\frac{x}{p} &= \sum\limits_{p^m \leq x}\frac{1}{m}\log\frac{x}{p^m} - \sum\limits_{\substack{p^m \leq x \\ m \geq 2}}\frac{1}{m}\log\frac{x}{p^m} \\ &= \sum\limits_{p^m \leq x}\frac{1}{m}\log\frac{x}{p^m} + O(\log x\sum\limits_{\substack{p^m \leq x \\ m \geq 2}}1) \\ &= \sum\limits_{p^m \leq x}\frac{1}{m}\log\frac{x}{p^m} + O\left(\log x \cdot \pi(\sqrt{x})\right) \\ &= \sum\limits_{p^m \leq x}\frac{1}{m}\log\frac{x}{p^m} + O(\log x \cdot \sqrt{x}) \\ &= \frac{1}{2\pi i}\int\limits_{2-x^2 i}^{2+x^2 i}\frac{x^s}{s^2}\Zeta(s)\,ds + O(\sqrt{x}\log x). \end{aligned}\tag{1}\]

Ich wende nun den Cauchyschen Integralsatz auf den Weg $ABCDGHGEFA$ an, der aus dem Wege des \Go{\Here-s-51}{§~51} dadurch entsteht, daß an der Stelle
\[G = 1 - \frac{1}{c\log^9 3}\]
erst an einem Ufer des Schnitts bis
\[H = 1\]
und dann am andern Ufer zurück bis $G$ gegangen wird, ehe der senkrechte Weg weiter fortgesetzt wird. Hierbei kann ruhig in den \Example{131}singulären Punkt $H$ hinein integriert werden, da er nur eine \Example{85}logarithmische \Example{148}Unendlichkeitsstelle ist, so daß für das Integral über den Kreis um $1$ mit dem Radius $\delta$ von $1 - \delta$ oben bis $1 - \delta$ unten
\[\lim_{\delta = 0}\int\frac{x^s}{s^2}\Zeta(s)\,ds = 0\]
ist. Dadurch erhalte ich für das in \FR{64-1}{(1)} vorkommende Integral
\[\int\limits_{2-x^2 i}^{2+x^2 i} = \int\limits_{A}^{F} + \int\limits_{F}^{E} + \int\limits_{E}^{G} + \int\limits_{G}^{H} + \int\limits_{H}^{G} + \int\limits_{G}^{D} + \int\limits_{D}^{C} + \int\limits_{C}^{B}.\]

\Pg{241}Hierin ist genau so wie im \Go{\Here-s-51}{§~51}, da $\Zeta(s)$ einer ebensolchen Ungleichung genügt wie dort $\frac{\zeta'(s)}{\zeta(s)}$,
\[\int\limits_{A}^{F} + \int\limits_{F}^{E} + \int\limits_{E}^{G} + \int\limits_{G}^{D} + \int\limits_{D}^{C} + \int\limits_{C}^{B} = O\left(xe^{-\sqrt[11]{\log x}}\right),\]
und es ergibt sich vorläufig
\[\sum\limits_{p \leq x}\log\frac{x}{p} = O\left(xe^{-\sqrt[11]{\log x}}\right) + \frac{1}{2\pi i}\int\limits_{G}^{H} + \frac{1}{2\pi i}\int\limits_{H}^{G},\]
oder, da der Integrand sich um $2\pi i\,\frac{x^s}{s^2}$ an beiden Ufern unterscheidet,
\[\begin{aligned} \sum\limits_{p \leq x}\log\frac{x}{p} &= O\left(xe^{-\sqrt[11]{\log x}}\right) + \int\limits_{1-\frac{1}{c\log^9 3}}^{1}\frac{x^s}{s^2}\,ds \\ &= \int\limits_{\frac{1}{2}}^{1}\frac{x^s}{s^2}\,ds + O\left(xe^{-\sqrt[11]{\log x}}\right). \end{aligned}\]

Hieraus folgt weiter, wenn
\[\delta = \delta(x) = e^{-\sqrt[12]{\log x}}\]
gesetzt wird,
\[\sum\limits_{p \leq (1+\delta)x}\log\frac{(1+\delta)x}{p} = \int\limits_{\frac{1}{2}}^{1}\frac{(x+\delta x)^s}{s^2}\,ds + O\left(xe^{-\sqrt[11]{\log x}}\right),\]
also durch Subtraktion
\[\begin{aligned} \log(1+\delta)\sum\limits_{p \leq x}1 + \sum\limits_{x < p \leq (1+\delta)x}\log\frac{(1+\delta)x}{p} &= \int\limits_{\frac{1}{2}}^{1}\frac{(x+\delta x)^s - x^s}{s^2}\,ds + O\left(xe^{-\sqrt[11]{\log x}}\right), \\ \log(1+\delta)\pi(x) &= \int\limits_{\frac{1}{2}}^{1}\frac{(1+\delta)^s - 1}{s^2}x^s\,ds + O\left(xe^{-\sqrt[11]{\log x}}\right) \\ &\quad + O\sum\limits_{x < p \leq (1+\delta)x}\log(1+\delta) \\ &= \int\limits_{\frac{1}{2}}^{1}\frac{(1+\delta)^s - 1}{s^2}x^s\,ds + O\left(xe^{-\sqrt[11]{\log x}}\right) + O(\delta \cdot \delta x) \\ &= \int\limits_{\frac{1}{2}}^{1}\frac{(1+\delta)^s - 1}{s^2}x^s\,ds + O(\delta^2 x). \end{aligned}\]
\Pg{242}Nun ist nach dem Taylorschen Satz
\[(1+\delta)^s = 1 + \delta s + \frac{\delta^2}{2}s(s-1)(1+\Theta\delta)^{s-2},\]
wo
\[0 < \Theta = \Theta(\delta, s) < 1\]
ist, also für $\frac{1}{2} \leq s \leq 1$
\[\begin{aligned} |(1+\delta)^s - 1 - \delta s| &\leq \frac{\delta^2}{2}s|s-1| \\ &< \delta^2, \end{aligned}\]
folglich
\[\begin{aligned} \int\limits_{\frac{1}{2}}^{1}\frac{(1+\delta)^s - 1}{s^2}x^s\,ds &= \delta\int\limits_{\frac{1}{2}}^{1}\frac{x^s}{s}\,ds + O\left(\delta^2\int\limits_{\frac{1}{2}}^{1}x^s\,ds\right) \\ &= \delta\int\limits_{\sqrt{x}}^{x}\frac{du}{\log u} + O(\delta^2 x) \\ &= \delta\int\limits_{2}^{x}\frac{du}{\log u} + O(\delta^2 x), \\ \log(1+\delta)\pi(x) &= \delta\int\limits_{2}^{x}\frac{du}{\log u} + O(\delta^2 x), \\ \pi(x) &= \frac{\delta}{\log(1+\delta)}\int\limits_{2}^{x}\frac{du}{\log u} + O\left(\frac{\delta^2 x}{\log(1+\delta)}\right) \\ &= (1 + O(\delta))\int\limits_{2}^{x}\frac{du}{\log u} + O(\delta x) \\ &= \int\limits_{2}^{x}\frac{du}{\log u} + O(\delta x) \\ &= \int\limits_{2}^{x}\frac{du}{\log u} + O\left(xe^{-\sqrt[12]{\log x}}\right). \end{aligned}\]

\Sect{65}{§~65.\SourceMark{65}}{Über den Grad der Wurzel in der Endformel für $\pi(x)$.}{§ 65. Über den Grad der Wurzel in der Endformel für π(x).}

Es ist ganz unwesentlich, daß in der letzten Formel der Grad der Wurzel aus $\log x$ ein besserer (kleinerer), nämlich 12, ist als \Pg{243}beim ersten Beweise, wo in \Go{\Here-s-54}{§~54} die Zahl 14 herauskam. Denn, wenn es auf ein möglichst kleines $\gamma$ in
\FA{65-1}\[\pi(x) = \int\limits_2^x \frac{du}{\log u} + O\left(x e^{-\sqrt[\gamma]{\log x}}\right) \tag{1}\]
ankommt (wo natürlich für nicht ganzes $\gamma$ unter $\sqrt[\gamma]{u}$ $(u > 0)$ der Wert $u^{\frac{1}{\gamma}}$ zu verstehen ist), so liefert offenbar die eine wie die andere Methode \FR{65-1}{(1)} für jedes $\gamma > 10$. Denn die Zahl 14 war damals entstanden, indem zu 10 sukzessive die größeren Zahlen 11, 12, 13, 14 genommen waren; dies leisten auch $10 + \varepsilon$, $10 + 2\varepsilon$, $10 + 3\varepsilon$, $10 + 4\varepsilon$ für jedes noch so kleine positive $\varepsilon$. Ebenso kann bei der Methode des \Go{\Here-s-64}{vorigen Paragraphen} 12 durch jedes $\gamma > 10$ ersetzt werden.

Weiter als bis 10 kann man bei keiner der beiden Beweisanordnungen in der vorliegenden Form kommen; denn, wenn man bei dem Hauptschluß des \Go{\Here-s-51}{§~51}, nämlich beim Studium des Weges $DC$, die Teilung der Strecke $3 \cdots x^2$ durch $e^{\sqrt[\nu]{\log x}}$ bei vorläufig unbestimmt gelassenem $\nu$ bewirkt, so ergibt sich
\[\begin{aligned} \int\limits_3^{x^2} \frac{x^{-\frac{1}{c \log^9 t}}}{t^2} dt &< x^{-\frac{1}{c \log^9 \left(e^{\sqrt[\nu]{\log x}}\right)}} \int\limits_3^{e^{\sqrt[\nu]{\log x}}} \frac{dt}{t^2} + \int\limits_{e^{\sqrt[\nu]{\log x}}}^{x^2} \frac{dt}{t^2} \\ &= O\left(e^{-\frac{1}{c} \log^{1 - \frac{9}{\nu}} x}\right) + O\left(e^{-\log^{\frac{1}{\nu}} x}\right), \end{aligned}\]
so daß offenbar $\nu = 10$ die günstigste Wahl ist, da für $\nu > 10$
\[\frac{1}{\nu} < \frac{1}{10},\]
für $\nu < 10$
\[1 - \frac{9}{\nu} < \frac{1}{10}\]
ist. Ein Blick auf den damaligen Beweis lehrt, daß diese Zahl 10 als $9 + 1$ hereingekommen ist, wo 9 der Exponent in
\[\sigma = 1 - \frac{1}{c \log^9 t}\]
ist; daß 9 auch in
\[\left| \frac{\zeta'(s)}{\zeta(s)} \right| < b \log^9 t\]
\Pg{244}auftrat, war ganz unwesentlich, da dort
\[\log^9 x e^{-\frac{1}{c} \sqrt[10]{\log x}} = O\left(e^{-\sqrt[11]{\log x}}\right)\]
gesetzt wurde und allgemein für $\varrho > 0$ und jedes $\delta > 0$
\[\log^A x e^{-\frac{1}{c} \sqrt[\varrho]{\log x}} = O\left(e^{-\sqrt[\varrho + \delta]{\log x}}\right)\]
ist, wie groß auch $A$ sei.

Wenn also im Wortlaut des Satzes aus dem \Go{\Here-s-48}{§~48} bei der Kurve \FR{65-1}{(1)} die Zahl 9 durch die kleinere positive Größe $\beta$ ersetzt werden kann, in \FR{65-2}{(2)} die Zahl 9 durch $A$, so kommt für alle $\gamma > \beta + 1$
\[\pi(x) = \int\limits_2^x \frac{du}{\log u} + O\left(x e^{-\sqrt[\gamma]{\log x}}\right)\]
heraus; denn der \Example{21}charakteristische Schluß, der zum ungünstigsten (höchsten) Gliede führt, lautet eben:
\[\begin{aligned} \left| \int\limits_D^C \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds \right| &= O \int\limits_3^{x^2} x^{1 - \frac{1}{c \log^\beta t}} \frac{\log^A t}{t^2} dt \\ &= O\left(x \log^A x \int\limits_3^{x^2} \frac{x^{-\frac{1}{c \log^\beta t}}}{t^2} dt\right) \\ &= O\left(x \log^A x \int\limits_3^{e^{\sqrt[\beta + 1]{\log x}}} x^{-\frac{1}{c (\log x)^{\frac{\beta}{\beta + 1}}}} \frac{dt}{t^2}\right) + O\left(x \log^A x \int\limits_{e^{\sqrt[\beta + 1]{\log x}}}^{\infty} \frac{dt}{t^2}\right) \\ &= O\left(x \log^A x e^{-\frac{1}{c} \sqrt[\beta + 1]{\log x}}\right) + O\left(x \log^A x e^{-\sqrt[\beta + 1]{\log x}}\right) \\ &= O\left(x e^{-\sqrt[\beta + 1 + \varepsilon]{\log x}}\right), \end{aligned}\]
für jedes $\varepsilon > 0$.

Es ist also für die Primzahltheorie wichtig, das $\beta$ in
\[\left| \frac{\zeta'(s)}{\zeta(s)} \right| < b \log^A t \quad \text{für} \quad t \geq 3, \; \sigma \geq 1 - \frac{1}{c \log^\beta t}\]
zu verkleinern, wobei es ganz gleichgültig ist, wie groß dabei die Konstanten $b$, $A$, $c$ werden, wenn es nur Konstanten bleiben.

\Pg{245}Durch folgende Methode ist es nun möglich, das $\beta$ unter 9 zu verkleinern.

Im \Go{\Here-s-45}{§~45} war folgende trigonometrische Ungleichung benutzt:
\[3 + 4 \cos \varphi + \cos 2\varphi \geq 0.\]

Es sei nun
\[g(\varphi) = a_0 + a_1 \cos \varphi + a_2 \cos 2\varphi\]
irgend eine Funktion derart, daß
\[0 < a_0 < a_1, \; a_2 \geq 0\]
und für alle reellen $\varphi$
\[g(\varphi) \geq 0\]
ist. Dann ist für $\varepsilon > 0$, $t \gtreqless 0$
\[\begin{aligned} (\zeta(1 + \varepsilon))^{a_0} |\zeta(1 + \varepsilon + ti)|^{a_1} |\zeta(1 + \varepsilon + 2ti)|^{a_2} &= e^{\sum\limits_{p, m} \frac{a_0 + a_1 \cos (mt \log p) + a_2 \cos (2mt \log p)}{m p^{m(1 + \varepsilon)}}} \\ &\geq 1, \end{aligned}\]
also
\[|\zeta(1 + \varepsilon + ti)| \geq \frac{1}{(\zeta(1 + \varepsilon))^{\frac{a_0}{a_1}} |\zeta(1 + \varepsilon + 2ti)|^{\frac{a_2}{a_1}}},\]
folglich, wenn $b_1, b_2, \cdots$ absolute Konstanten bezeichnen, die alle $> 1$ gewählt sein können, für $0 < \varepsilon \leq 1$, $t \gtreqless 0$
\[|\zeta(1 + \varepsilon + ti)| > \frac{\varepsilon^{\frac{a_0}{a_1}}}{b_1 |\zeta(1 + \varepsilon + 2ti)|^{\frac{a_2}{a_1}}},\]
also ebenda nach dem ersten Satz des \Go{\Here-s-46}{§~46} für $0 < \varepsilon \leq 1$, $t \geq 3$
\FA{65-2}\[|\zeta(1 + \varepsilon + ti)| > \frac{\varepsilon^{\frac{a_0}{a_1}}}{b_2 \log^{\frac{a_2}{a_1}} t}, \tag{2}\]
folglich nach \Go{\Here-s-46}{§~46}, \FR{46-9}{(9)} für $0 < \varepsilon \leq 1$, $t \geq 3$
\[\begin{aligned} |\zeta(1 + ti)| &\geq |\zeta(1 + \varepsilon + ti)| - |\zeta(1 + ti) - \zeta(1 + \varepsilon + ti)| \\ &> \frac{\varepsilon^{\frac{a_0}{a_1}}}{b_2 \log^{\frac{a_2}{a_1}} t} - b_3 \varepsilon \log^2 t \\ &= \frac{\varepsilon^{\frac{a_0}{a_1}}}{b_2 \log^{\frac{a_2}{a_1}} t} (1 - b_2 b_3 \varepsilon^{\frac{a_1 - a_0}{a_1}} \log^{\frac{2a_1 + a_2}{a_1}} t). \end{aligned}\]
\Pg{246}Wird hierin $\varepsilon$ durch
\[b_2 b_3 \varepsilon^{\frac{a_1 - a_0}{a_1}} \log^{\frac{2a_1 + a_2}{a_1}} t = \frac{1}{2}\]
bestimmt, d. h. bei konstantem $g < 1$
\[\varepsilon = \frac{g}{\log^{\frac{2a_1 + a_2}{a_1 - a_0}} t}\]
gesetzt, so ergibt sich für $t \geq 3$
\[\begin{aligned} |\zeta(1 + ti)| &> \frac{1}{b_4} \frac{1}{\log^{\frac{a_0}{a_1} \frac{2a_1 + a_2}{a_1 - a_0} + \frac{a_2}{a_1}} t} \\ &= \frac{1}{b_4} \frac{1}{\log^{\frac{2a_0 + a_2}{a_1 - a_0}} t} \end{aligned}\]
und hieraus nach der Relation \FR{46-9}{(9)} des \Go{\Here-s-46}{§~46} weiter für $t \geq 3$, $1 - \frac{1}{2 b_3 b_4 \log^{2 + \frac{2a_0 + a_2}{a_1 - a_0}} t} \leq \sigma \leq 1 + \frac{1}{2 b_3 b_4 \log^{2 + \frac{2a_0 + a_2}{a_1 - a_0}} t}$
\[\begin{aligned} |\zeta(s)| &> |\zeta(1 + ti)| - b_3 |\sigma - 1| \log^2 t \\ &> \frac{1}{b_4} \frac{1}{\log^{\frac{2a_0 + a_2}{a_1 - a_0}} t} - \frac{1}{2} \frac{1}{b_4} \frac{1}{\log^{\frac{2a_0 + a_2}{a_1 - a_0}} t} \\ &= \frac{1}{b_5} \frac{1}{\log^{\frac{2a_0 + a_2}{a_1 - a_0}} t}; \end{aligned}\]
für $t \geq 3$, $1 + \frac{1}{2 b_3 b_4 \log^{2 + \frac{2a_0 + a_2}{a_1 - a_0}} t} \leq \sigma \leq 2$ ist nach \FR{65-2}{(2)}
\[\begin{aligned} |\zeta(s)| &> \frac{1}{b_6} \frac{1}{\log^{\frac{a_0}{a_1} \left(2 + \frac{2a_0 + a_2}{a_1 - a_0}\right) + \frac{a_2}{a_1}} t} \\ &= \frac{1}{b_6} \frac{1}{\log^{\frac{2a_0 + a_2}{a_1 - a_0}} t}, \end{aligned}\]
endlich für $t \geq 3$, $\sigma \geq 2$
\[\begin{aligned} |\zeta(s)| &> \frac{1}{b_7} \\ &> \frac{1}{b_7} \frac{1}{\log^{\frac{2a_0 + a_2}{a_1 - a_0}} t}; \end{aligned}\]
\Pg{247}zusammengenommen ergibt sich also für
\[t \geq 3,\ \sigma \geq 1 - \frac{1}{2b_3b_4\log^{2+\frac{2a_0+a_2}{a_1-a_0}} t} = 1 - \frac{1}{2b_3b_4\log^{\frac{2a_1+a_2}{a_1-a_0}} t}\]
die Abschätzung
\[\begin{aligned} |\zeta(s)| &> \frac{1}{b_8}\,\frac{1}{\log^{\frac{2a_0+a_2}{a_1-a_0}} t}, \\ \left|\frac{\zeta'(s)}{\zeta(s)}\right| &< b_9 \log^{2+\frac{2a_0+a_2}{a_1-a_0}} t \\ &= b_9 \log^{\frac{2a_1+a_2}{a_1-a_0}} t; \end{aligned}\]
d. h., unser $\beta$ kann
\[= \frac{2a_1+a_2}{a_1-a_0}\]
genommen werden, und es ist
\FA{65-1b}\[\pi(x) = \int\limits_2^x \frac{du}{\log u} + O\left(xe^{-\sqrt[\gamma]{\log x}}\right) \tag{1}\]
für alle
\[\gamma > \frac{2a_1+a_2}{a_1-a_0} + 1,\]
wenn nur $a_0$, $a_1$, $a_2$ drei reelle Zahlen sind, die den Bedingungen
\FA{65-3}\[\left\{\begin{aligned} 0 < {} & a_0 < a_1, \\ & a_2 \geq 0, \\ & a_0 + a_1 \cos\varphi + a_2 \cos 2\varphi \geq 0 \end{aligned}\right. \tag{3}\]
genügen. Es ist also \FR{65-1b}{(1)} bewiesen für jedes $\gamma$ oberhalb der unteren Grenze von
\[\frac{2a_1+a_2}{a_1-a_0} + 1\]
für alle Systeme $a_0$, $a_1$, $a_2$, welche \FR{65-3}{(3)} erfüllen. Welches ist nun diese untere Grenze? Sie ist jedenfalls $\leq 10$; dieser Wert entsprach der Ungleichung des \Go{\Here-s-45}{§~45}, wo
\[a_0 = 3,\ a_1 = 4,\ a_2 = 1\]
ist.

Die quadratische Funktion von $x = \cos\varphi$
\[\begin{aligned} g(\varphi) &= a_0 + a_1 \cos\varphi + a_2 \cos 2\varphi \\ &= a_0 + a_1x + a_2(2x^2 - 1) \\ &= (a_0 - a_2) + a_1x + 2a_2x^2 \\ &= f(x), \end{aligned}\]
\Pg{248}wo
\[\begin{aligned} 0 &< a_0 < a_1, \\ a_2 &\geq 0 \end{aligned}\]
ist, wird als $\geq 0$ für $-1 \leq x \leq 1$ vorausgesetzt. $a_2 = 0$ kommt nicht in Betracht, da alsdann
\[\begin{aligned} f(-1) &= a_0 - a_1 \\ &\geq 0, \end{aligned}\]
also
\[a_0 \geq a_1\]
wäre; es ist also
\[a_2 > 0.\]

1. Die Diskriminante $D$ der quadratischen Funktion $f(x)$ sei $\leq 0$:
\[a_1^2 - 8a_2(a_0 - a_2) \leq 0.\]
Dann ist
\[\begin{aligned} 8a_0a_2 &\geq a_1^2 + 8a_2^2, \\ a_2(8a_0 - 6a_1 + a_2) &\geq a_1^2 - 6a_1a_2 + 9a_2^2 \\ &= (a_1 - 3a_2)^2 \\ &\geq 0, \end{aligned}\]
also
\[\begin{aligned} 8a_0 - 6a_1 + a_2 &\geq 0, \\ 2a_1 + a_2 &\geq 8(a_1 - a_0), \\ \frac{2a_1+a_2}{a_1-a_0} + 1 &\geq 9. \end{aligned}\]
Dieser Wert 9 ist die untere Grenze im Falle
\[D \leq 0\]
und wird wirklich bei
\[\begin{aligned} a_1 &= 3a_2, \\ a_0 &= \frac{17}{8}a_2 \end{aligned}\]
erreicht, also z. B. ($a_2 = 8$) für
\[\begin{aligned} g(\varphi) &= 17 + 24\cos\varphi + 8\cos 2\varphi \\ &= 9 + 24x + 16x^2 \\ &= (3 + 4x)^2 \\ &\geq 0. \end{aligned}\]

2) Es sei
\[D > 0;\]
\Pg{249}dann muß jede der beiden verschiedenen reellen Wurzeln $x_1$, $x_2$ (wo $x_2 > x_1$ sei) von
\[f(x) = 0\]
so beschaffen sein, daß sie $\leq -1$ ist. Denn $f(x)$ ist zwischen ihnen negativ; sie könnten also nur beide $\leq -1$ oder beide $\geq 1$ sein, und letzteres ist ausgeschlossen, da ihre Summe $-\frac{a_1}{2a_2}$ negativ ist. Es ist daher
\[x_1 < x_2 \leq -1,\]
also, wenn
\[\begin{aligned} x_1 &= -1 - \xi_1, \\ x_2 &= -1 - \xi_2 \end{aligned}\]
gesetzt wird,
\[0 \leq \xi_2 < \xi_1.\]
Nun ist
\[\begin{aligned} a_0 - a_2 &= 2a_2x_1x_2, \\ a_1 &= -2a_2(x_1 + x_2), \end{aligned}\]
also
\[\begin{aligned} 9a_0 - 7a_1 + a_2 &= a_2(9 + 18x_1x_2 + 14x_1 + 14x_2 + 1) \\ &= 2a_2(5 + 7x_1 + 7x_2 + 9x_1x_2) \\ &= 2a_2(5 - 7 - 7\xi_1 - 7 - 7\xi_2 + 9 + 9\xi_1 + 9\xi_2 + 9\xi_1\xi_2) \\ &= 2a_2(2\xi_1 + 2\xi_2 + 9\xi_1\xi_2) \\ &> 0, \\ 2a_1 + a_2 &> 9(a_1 - a_0), \\ \frac{2a_1+a_2}{a_1-a_0} + 1 &> 10 \\ &> 9. \end{aligned}\]

Die gesuchte untere Grenze von
\[\frac{2a_1+a_2}{a_1-a_0} + 1\]
mit Nebenbedingungen ist also 9; daß sie erreicht wird, kann übrigens aus Stetigkeitsgründen von vornherein eingesehen werden. Ich habe damit bewiesen, daß für alle $\gamma > 9$
\[\pi(x) = \int\limits_2^x \frac{du}{\log u} + O\left(xe^{-\sqrt[\gamma]{\log x}}\right)\]
ist.

\Pg{250}Statt von einer quadratischen Funktion kann man allgemeiner von einer ganzen rationalen Funktion $n$ten Grades
\[f(x) = e_0 + e_1x + \cdots + e_nx^n\]
ausgehen, welche die Eigenschaften hat: Sie ist $\geq 0$ für $-1 \leq x \leq 1$, und die Koeffizienten der durch die Substitution
\[x = \cos\varphi\]
aus ihr entstehenden Funktion
\[\begin{aligned} g(\varphi) &= f(\cos\varphi) \\ &= a_0 + a_1\cos\varphi + a_2\cos 2\varphi + \cdots + a_n\cos n\varphi \end{aligned}\]
sind $\geq 0$, insbesondere dabei
\[0 < a_0 < a_1.\]

Dann ergibt sich für $\varepsilon > 0$, $t \gtreqless 0$
\[\begin{aligned} (\zeta(1+\varepsilon))^{a_0}\,|\zeta(1+\varepsilon+ti)|^{a_1} &\cdots |\zeta(1+\varepsilon+nti)|^{a_n} \\ &= e^{\sum\limits_{p,\,m}\frac{a_0+a_1\cos(mt\log p)+\cdots+a_n\cos(nmt\log p)}{mp^{m(1+\varepsilon)}}} \\ &\geq 1, \\ |\zeta(1+\varepsilon+ti)| &\geq \frac{1}{(\zeta(1+\varepsilon))^{\frac{a_0}{a_1}}\,|\zeta(1+\varepsilon+2ti)|^{\frac{a_2}{a_1}} \cdots |\zeta(1+\varepsilon+nti)|^{\frac{a_n}{a_1}}}, \end{aligned}\]
also für $0 < \varepsilon \leq 1$, $t \geq 3$
\[|\zeta(1+\varepsilon+ti)| > \frac{\varepsilon^{\frac{a_0}{a_1}}}{b_{10}\log^{\frac{a_2+\cdots+a_n}{a_1}} t};\]
hiernach folgt alles wörtlich weiter wie oben im Falle der quadratischen Funktion, nur daß $a_2 + \cdots + a_n$ an Stelle von $a_2$ getreten ist. Es ergibt sich also, daß
\[\beta = \frac{2a_1+a_2+\cdots+a_n}{a_1-a_0}\]
gesetzt werden kann, daß also für alle
\[\begin{aligned} \gamma &> \frac{2a_1+a_2+\cdots+a_n}{a_1-a_0} + 1 \\ &= \frac{a_0+a_1+a_2+\cdots+a_n}{a_1-a_0} + 2 \\ &= \frac{g(0)}{a_1-a_0} + 2 \\ &= \frac{f(1)}{a_1-a_0} + 2 \end{aligned}\]
\Pg{251}
\[\pi(x) = \int\limits_2^x \frac{du}{\log u} + O\left(x e^{-\sqrt[\gamma]{\log x}}\right)\]
ist.

Es entsteht nun die Frage, welches hier für alle $n$ das günstigste $\beta$ ist, d. h. welches die untere Grenze $U$ von
\[\frac{a_0 + a_1 + a_2 + \cdots + a_n}{a_1 - a_0}\]
mit den Nebenbedingungen
\[\begin{gathered} a_0 + a_1 \cos \varphi + \cdots + a_n \cos n\varphi \geq 0, \\ 0 < a_0 < a_1,\ a_2 \geq 0,\ \cdots,\ a_n \geq 0 \end{gathered}\]
ist, wo $n$ nicht gegeben ist, sondern irgend einen positiv-ganzzahligen Wert bedeuten kann. Die Antwort kenne ich nicht, bin aber imstande, das obige Ergebnis $U \leq 7$ schon durch Angabe einer kubischen Funktion zu $U \leq 6$ zu verschärfen: Für
\[n = 3,\ a_0 = 5,\ a_1 = 8,\ a_2 = 4,\ a_3 = 1\]
ist
\[\begin{aligned} g(\varphi) &= 5 + 8 \cos \varphi + 4 \cos 2\varphi + \cos 3\varphi \\ &= 5 + 8 \cos \varphi + 4(2 \cos^2 \varphi - 1) + (4 \cos^3 \varphi - 3 \cos \varphi) \\ &= 1 + 5 \cos \varphi + 8 \cos^2 \varphi + 4 \cos^3 \varphi \\ &= 1 + 5x + 8x^2 + 4x^3 \\ &= (1 + x)(1 + 4x + 4x^2) \\ &= (1 + x)(1 + 2x)^2 \\ &\geq 0 \end{aligned}\]
für $-1 \leq x \leq 1$, d. h. für alle reellen $\varphi$. Ferner ist
\[\begin{aligned} \frac{a_0 + a_1 + a_2 + a_3}{a_1 - a_0} &= \frac{18}{3} \\ &= 6, \end{aligned}\]
also für alle $\delta > 0$
\[\pi(x) = \int\limits_2^x \frac{du}{\log u} + O\left(x e^{-\sqrt[8+\delta]{\log x}}\right).\]

Übrigens ist sogar
\[\pi(x) = \int\limits_2^x \frac{du}{\log u} + O\left(x e^{-\sqrt[8]{\log x}}\right).\]
Hierzu ist nur
\[U < 6\]
\Pg{252}zu beweisen, d. h. ein Beispiel anzugeben, wo
\[\frac{a_0 + a_1 + a_2 + \cdots + a_n}{a_1 - a_0} < 6\]
ist. Dies leistet die Funktion
\[\begin{aligned}{}&\qquad (1 + \cos \varphi)^2 (1 + 2 \cos \varphi)^2 (8 + (3 - 2 \cos \varphi)^2) \\ &= (1 + \cos \varphi)^2 (1 + 2 \cos \varphi)^2 (17 - 12 \cos \varphi + 4 \cos^2 \varphi) \\ &= (1 + 3 \cos \varphi + 2 \cos^2 \varphi)^2 (17 - 12 \cos \varphi + 4 \cos^2 \varphi) \\ &= (2 + 3 \cos \varphi + \cos 2\varphi)^2 (19 - 12 \cos \varphi + 2 \cos 2\varphi) \\ &= (4 + 9 \cos^2 \varphi + \cos^2 2\varphi + 12 \cos \varphi + 4 \cos 2\varphi + 6 \cos \varphi \cos 2\varphi) \\ &\qquad\qquad \cdot (19 - 12 \cos \varphi + 2 \cos 2\varphi) \\ &= (4 + \frac{9}{2} + \frac{9}{2} \cos 2\varphi + \frac{1}{2} + \frac{1}{2} \cos 4\varphi + 12 \cos \varphi + 4 \cos 2\varphi + 3 \cos \varphi + 3 \cos 3\varphi) \\ &\qquad\qquad \cdot (19 - 12 \cos \varphi + 2 \cos 2\varphi) \\ &= (9 + 15 \cos \varphi + \frac{17}{2} \cos 2\varphi + 3 \cos 3\varphi + \frac{1}{2} \cos 4\varphi)(19 - 12 \cos \varphi + 2 \cos 2\varphi) \\ &= 171 + 285 \cos \varphi + \frac{323}{2} \cos 2\varphi + 57 \cos 3\varphi + \frac{19}{2} \cos 4\varphi - 108 \cos \varphi \\ &- 90 - 90 \cos 2\varphi - 51 \cos \varphi - 51 \cos 3\varphi - 18 \cos 2\varphi - 18 \cos 4\varphi \\ &- 3 \cos 3\varphi - 3 \cos 5\varphi + 18 \cos 2\varphi + 15 \cos \varphi + 15 \cos 3\varphi + \frac{17}{2} \\ &\qquad + \frac{17}{2} \cos 4\varphi + 3 \cos \varphi + 3 \cos 5\varphi + \frac{1}{2} \cos 2\varphi + \frac{1}{2} \cos 6\varphi \\ &= \frac{179}{2} + 144 \cos \varphi + 72 \cos 2\varphi + 18 \cos 3\varphi + \frac{1}{2} \cos 6\varphi, \end{aligned}\]
\[\begin{aligned} \frac{a_0 + a_1 + a_2 + a_3 + a_4 + a_5 + a_6}{a_1 - a_0} &= \frac{324}{\frac{109}{2}} \\ &= \frac{648}{109} \\ &= 5{,}94 \cdots. \end{aligned}\]

Es ist wichtig, festzustellen, daß
\[U \geq 5\]
ist. Dies geschieht folgendermaßen. Es ist beständig
\[\begin{aligned} 3 - 4 \cos \varphi + \cos 2\varphi &= 2 - 4 \cos \varphi + 2 \cos^2 \varphi \\ &= 2(1 - \cos \varphi)^2 \\ &\geq 0, \end{aligned}\]
also bei jedem $g(\varphi)$, welches die obigen Bedingungen erfüllt,
\[\begin{aligned} 0 &\leq \int\limits_{-\pi}^{\pi} g(\varphi)(3 - 4 \cos \varphi + \cos 2\varphi) d\varphi \\ &= \int\limits_{-\pi}^{\pi} (a_0 + a_1 \cos \varphi + \cdots + a_n \cos n\varphi)(3 - 4 \cos \varphi + \cos 2\varphi) d\varphi \\ &= a_0 \cdot 6\pi - a_1 \cdot 4\pi + a_2 \cdot \pi, \end{aligned}\]
\Pg{253}
\[\begin{aligned} a_2 &\geq 4a_1 - 6a_0, \\ a_0 + a_1 + a_2 &\geq 5a_1 - 5a_0 \\ &= 5(a_1 - a_0), \\ \frac{a_0 + a_1 + a_2}{a_1 - a_0} &\geq 5, \end{aligned}\]
also a fortiori
\[\frac{a_0 + a_1 + a_2 + \cdots + a_n}{a_1 - a_0} \geq 5,\]
d. h.
\[U \geq 5.\]

Die angewandte Methode ist also z. B. nicht imstande,
\[\pi(x) = \int\limits_2^x \frac{du}{\log u} + O\left(x e^{-\sqrt[7]{\log x}}\right)\]
zu beweisen, was im vierten Teil auf anderem Wege nachgewiesen werden wird.

Es ist nicht uninteressant zu konstatieren, daß 5 bei allen Funktionen beliebigen Grades die genaue untere Grenze von
\[\frac{a_0 + a_1 + a_2}{a_1 - a_0}\]
ist (nicht aber etwa von
\[\left. \frac{a_0 + a_1 + a_2 + \cdots + a_n}{a_1 - a_0} \right);\]
dazu ist nur nötig, bei gegebenem $\delta > 0$ ein $g(\varphi)$ zu konstruieren, für das
\[\frac{a_0 + a_1 + a_2}{a_1 - a_0} < 5 + \delta\]
ist. Unter den quadratischen Funktionen kann man gewiß nach dem Obigen nicht für $\delta \leq 2$ ein solches $g(\varphi)$ finden; man gelangt aber folgendermaßen zum Ziel. Es ist für
\[0 < r < 1\]
\[\begin{aligned} \Re\left(\frac{1 + re^{\varphi i}}{1 - re^{\varphi i}}\right) &= \Re\left(\frac{(1 + r \cos \varphi + ri \sin \varphi)(1 - r \cos \varphi + ri \sin \varphi)}{(1 - r \cos \varphi - ri \sin \varphi)(1 - r \cos \varphi + ri \sin \varphi)}\right) \\ &= \frac{1 - r^2}{1 - 2r \cos \varphi + r^2} \\ &> 0, \end{aligned}\]
\Pg{254}also, da für $|z| < 1$
\FA{65-4}\[\frac{1 + z}{1 - z} = 1 + 2z + 2z^2 + \cdots \tag{4}\]
ist,
\[1 + 2r \cos \varphi + 2r^2 \cos 2\varphi + \cdots > 0,\]
also wegen der gleichmäßigen Konvergenz der \Example{102}Potenzreihe \FR{65-4}{(4)} auf dem Kreise $|x| = r$\Sic{14} bei passender Wahl der nur von $r$ abhängigen Zahl $n$ identisch in $\varphi$
\[1 + 2r \cos \varphi + 2r^2 \cos 2\varphi + \cdots + 2r^n \cos n\varphi > 0.\]
Hierin ist
\[\frac{a_0 + a_1 + a_2}{a_1 - a_0} = \frac{1 + 2r + 2r^2}{2r - 1}.\]
Dies hat für $r = 1$ den Limes 5; $r$ kann also so nahe an 1 gewählt und alsdann $n$ so fixiert werden, daß
\[\frac{a_0 + a_1 + a_2}{a_1 - a_0} < 5 + \delta\]
ist.

Durch etwas kompliziertere Abschätzungen will ich zum Schluß noch zeigen, daß
\[U > 5{,}224\]
ist. Es ist
\FA{65-5}\[\begin{aligned} a_0 &= \frac{1}{2\pi} \int\limits_{-\pi}^{\pi} g(\varphi) d\varphi, \\ a_1 &= \frac{1}{\pi} \int\limits_{-\pi}^{\pi} g(\varphi) \cos \varphi \, d\varphi, \\ a_1 - a_0 &= \frac{1}{2\pi} \int\limits_{-\pi}^{\pi} g(\varphi)(2 \cos \varphi - 1) d\varphi \\ &= \frac{1}{\pi} \int\limits_0^{\pi} g(\varphi)(2 \cos \varphi - 1) d\varphi. \end{aligned} \tag{5}\]
Wegen
\[g(\varphi) \geq 0\]
ist der Integrand von \FR{65-5}{(5)} $\geq 0$ im Intervall $0 \leq \varphi \leq \frac{\pi}{3}$, sonst $\leq 0$. Daher ist \Pg{255}
\[\begin{aligned} \pi(a_1-a_0) &\leq \int\limits_0^{\frac{\pi}{3}} g(\varphi)(2\cos\varphi-1)d\varphi \\ &= \int\limits_0^{\frac{\pi}{3}} \sum\limits_{\nu=0}^{n} a_\nu \cos\nu\varphi(2\cos\varphi-1)d\varphi \\ &= \sum\limits_{\nu=0}^{n} a_\nu \int\limits_0^{\frac{\pi}{3}} \cos\nu\varphi(2\cos\varphi-1)d\varphi \\ &= \sum\limits_{\nu=0}^{n} a_\nu d_\nu, \end{aligned}\]
wo
\[d_\nu = \int\limits_0^{\frac{\pi}{3}} \cos\nu\varphi(2\cos\varphi-1)d\varphi\]
gesetzt ist. Hierin ist
\[\begin{aligned} d_0 &= \int\limits_0^{\frac{\pi}{3}} (2\cos\varphi-1)d\varphi \\ &= 2\sin\frac{\pi}{3}-\frac{\pi}{3} \\ &= \sqrt{3}-\frac{\pi}{3} \\ &= 1,7320\cdots-1,0471\cdots \\ &= 0,684\cdots, \\ d_1 &= \int\limits_0^{\frac{\pi}{3}} \cos\varphi(2\cos\varphi-1)d\varphi \\ &= \int\limits_0^{\frac{\pi}{3}} (\cos 2\varphi-\cos\varphi+1)d\varphi \\ &= \frac{\sin\frac{2\pi}{3}}{2}-\frac{\sin\frac{\pi}{3}}{1}+\frac{\pi}{3} \\ &= \frac{1}{4}\sqrt{3}-\frac{1}{2}\sqrt{3}+\frac{\pi}{3} \end{aligned}\]
\Pg{256}
\[\begin{aligned}{}&= \frac{\pi}{3}-\frac{1}{4}\sqrt{3} \\ &= 1,0471\cdots-0,4330\cdots \\ &= 0,614\cdots, \\ d_2 &= \int\limits_0^{\frac{\pi}{3}} \cos 2\varphi(2\cos\varphi-1)d\varphi \\ &= \int\limits_0^{\frac{\pi}{3}} (\cos 3\varphi-\cos 2\varphi+\cos\varphi)d\varphi \\ &= \frac{\sin\frac{3\pi}{3}}{3}-\frac{\sin\frac{2\pi}{3}}{2}+\frac{\sin\frac{\pi}{3}}{1} \\ &= 0-\frac{1}{4}\sqrt{3}+\frac{1}{2}\sqrt{3} \\ &= \frac{1}{4}\sqrt{3} \\ &= 0,433\cdots. \end{aligned}\]
Von allen folgenden $d_\nu(\nu\geq 3)$ behaupte ich
\[d_\nu \leq d_2.\]
(Übrigens wird sogar
\[d_\nu \leq \frac{1}{2}d_2\]
herauskommen; aber das nützt nichts weiter.) Es ist für $\nu\geq 3$
\[\begin{aligned} d_\nu &= \int\limits_0^{\frac{\pi}{3}} \cos\nu\varphi(2\cos\varphi-1)d\varphi \\ &= \int\limits_0^{\frac{\pi}{3}} (\cos(\nu+1)\varphi-\cos\nu\varphi+\cos(\nu-1)\varphi)d\varphi \\ &= \frac{\sin\frac{(\nu+1)\pi}{3}}{\nu+1}-\frac{\sin\frac{\nu\pi}{3}}{\nu}+\frac{\sin\frac{(\nu-1)\pi}{3}}{\nu-1}, \end{aligned}\]
also für $\nu\equiv 0 \pmod{3}$, $\nu\geq 3$
\[\begin{aligned} d_\nu &= \pm\left(\frac{\frac{1}{2}\sqrt{3}}{\nu+1}+\frac{-\frac{1}{2}\sqrt{3}}{\nu-1}\right), \\ |d_\nu| &= \frac{1}{2}\sqrt{3}\left(\frac{1}{\nu-1}-\frac{1}{\nu+1}\right) \\ &= \sqrt{3}\frac{1}{\nu^2-1} \\ &\leq \frac{\sqrt{3}}{8}, \end{aligned}\]
\Pg{257}für $\nu\equiv 1 \pmod{3}$, $\nu\geq 4$
\[\begin{aligned} d_\nu &= \pm\left(\frac{\frac{1}{2}\sqrt{3}}{\nu+1}-\frac{\frac{1}{2}\sqrt{3}}{\nu}\right), \\ |d_\nu| &= \frac{1}{2}\sqrt{3}\left(\frac{1}{\nu}-\frac{1}{\nu+1}\right) \\ &= \frac{1}{2}\sqrt{3}\frac{1}{\nu(\nu+1)} \\ &\leq \frac{\sqrt{3}}{40}, \end{aligned}\]
für $\nu\equiv 2 \pmod{3}$, $\nu\geq 5$
\[\begin{aligned} d_\nu &= \pm\left(-\frac{\frac{1}{2}\sqrt{3}}{\nu}+\frac{\frac{1}{2}\sqrt{3}}{\nu-1}\right), \\ |d_\nu| &= \frac{1}{2}\sqrt{3}\left(\frac{1}{\nu-1}-\frac{1}{\nu}\right) \\ &= \frac{1}{2}\sqrt{3}\frac{1}{(\nu-1)\nu} \\ &\leq \frac{\sqrt{3}}{40}. \end{aligned}\]
Mit Rücksicht auf
\[d_2 \geq d_\nu \qquad (\nu\geq 3)\]
folgt aus
\[\pi(a_1-a_0) \leq d_0a_0+d_1a_1+d_2a_2+\cdots+d_na_n\]
weiter
\[\begin{aligned}{}&\pi(a_1-a_0) \leq d_0a_0+d_1a_1+d_2(a_2+\cdots+a_n) \\ &= \frac{d_0+d_1}{2}(a_0+a_1+a_2+\cdots+a_n)+\frac{d_0-d_1}{2}(a_0-a_1) \\ &\qquad -\left(\frac{d_0+d_1}{2}-d_2\right)(a_2+\cdots+a_n), \\ &\left(\pi+\frac{d_0-d_1}{2}\right)(a_1-a_0) \leq \frac{d_0+d_1}{2}(a_0+a_1+a_2+\cdots+a_n) \\ &\qquad -\left(\frac{d_0+d_1}{2}-d_2\right)(a_2+\cdots+a_n). \end{aligned}\]
Nun ist einerseits
\[\frac{d_0+d_1}{2}-d_2 > 0,\]
andererseits wegen
\[\begin{aligned} 0 &\leq g(\pi) \\ &= a_0-a_1+a_2-a_3+\cdots \\ a_1-a_0 &\leq a_2-a_3+\cdots \\ &\leq a_2+a_3+\cdots+a_n. \end{aligned}\]
\Pg{258}Daher ergibt sich weiter
\[\begin{aligned}{}&\left(\pi+\frac{d_0-d_1}{2}\right)(a_1-a_0) \leq \frac{d_0+d_1}{2}(a_0+\cdots+a_n)-\left(\frac{d_0+d_1}{2}-d_2\right)(a_1-a_0), \\ &\left(\pi+\frac{d_0-d_1}{2}+\frac{d_0+d_1}{2}-d_2\right)(a_1-a_0) \leq \frac{d_0+d_1}{2}(a_0+\cdots+a_n), \\ &\begin{aligned} \frac{a_0+\cdots+a_n}{a_1-a_0} &\geq \frac{\pi+d_0-d_2}{\frac{d_0+d_1}{2}} \\ &= \frac{\pi+\sqrt{3}-\frac{\pi}{3}-\frac{1}{4}\sqrt{3}}{\frac{3}{8}\sqrt{3}} \\ &= \frac{\frac{2\pi}{3}+\frac{3}{4}\sqrt{3}}{\frac{3}{8}\sqrt{3}} \\ &= 2+\frac{16}{9}\frac{\pi}{\sqrt{3}} \\ &= 5,2245\cdots. \end{aligned} \end{aligned}\]
Daher ist
\[U > 5,224.\]

\Sect{66}{§~66.\SourceMark{66}}{Beweis des Primzahlsatzes ohne Überschreitung der Geraden $\sigma=1$.}{§ 66. Beweis des Primzahlsatzes ohne Überschreitung der Geraden σ=1.}

Für den Beweis des Primzahlsatzes ist es, wie ich jetzt darlegen will, in Wirklichkeit nur wesentlich, daß
\[\frac{\zeta'(s)}{\zeta(s)}\]
auf der Geraden $\sigma=1$ regulär und für große $t$ dort und rechts davon (d. h. für $\sigma\geq 1$ gleichmäßig)
\[O(t^{\varkappa})\]
ist, wo $\varkappa$ eine Konstante ist, dagegen unerheblich, wie weit links von $\sigma=1$ eine solche Abschätzung gilt, und auch unerheblich, daß dieselbe sogar
\[O(\log^{A}t)\]
lautet. Dies alles besagt folgender allgemeiner

\textbf{Satz:} {\itshape Es sei die Dirichletsche Reihe mit reellen Koeffizienten
\FA{66-1}\[\sum\limits_{n=1}^{\infty}\frac{b_n}{n^s} \tag{1}\]
\Pg{259}für $\sigma > 1$ konvergent. Es sei
\[\liminf\limits_{n=\infty} b_n\]
endlich, d. h. für alle $n$
\[b_n \geq -g.\]
Es sei die für $\sigma > 1$ durch \FR{66-1}{(1)} definierte Funktion $f(s)$ für $\sigma = 1$ regulär und erfülle für $\sigma \geq 1$ die Relation
\[f(s) = O(t^{\varkappa}).\]
Dann ist
\[\lim\limits_{x=\infty} \frac{\sum\limits_{n=1}^{x} b_n}{x} = 0.\]
\par}

Das ist eine wichtige Ergänzung des zweiten Satzes aus dem \Go{\Here-s-31}{§~31}, welcher nur liefert, daß
\[\liminf\limits_{x=\infty} \frac{\sum\limits_{n=1}^{x} b_n}{x} \leq 0\]
und
\[\limsup\limits_{x=\infty} \frac{\sum\limits_{n=1}^{x} b_n}{x} \geq 0\]
ist.

Der ausgesprochene Satz enthält den Primzahlsatz als ganz speziellen Fall; denn für
\[b_n = \Lambda(n) - 1\]
ist stets
\[b_n \geq -1,\]
ferner für $\sigma \geq 1$
\[f(s) = -\frac{\zeta'(s)}{\zeta(s)} - \zeta(s)\]
regulär und nach dem vorigen Paragraphen
\[f(s) = O(\log^7 t)\]
(eine Genauigkeit, die bei weitem nicht nötig ist). Der Satz liefert also
\[\lim\limits_{x=\infty} \frac{\psi(x) - x}{x} = 0\]
und damit den Primzahlsatz.

Dem Beweise des Satzes mögen, um seinen Kern recht deutlich zu machen, fünf Hilfssätze allgemeinerer Art vorausgeschickt werden.

\AtKey{\Here-th-722}\Pg{260}\textbf{Hilfssatz 1:} {\itshape Die reelle Funktion $F(x)$ sei für alle $x > 0$ definiert, stetig und $\geq 0$. Es sei $F(x)$ für alle nicht ganzzahligen $x > 0$ differentiierbar; für alle (auch ganzzahlige) $x > 0$ existiere der vordere Differentialquotient $F'_+(x)$ und sei $\geq 0$. Es nehme $xF'_+(x)$ mit wachsendem $x$ niemals ab. Es sei schließlich
\[\lim\limits_{x=\infty} \frac{F(x)}{x} = 1.\]
Dann existiert
\[\lim\limits_{x=\infty} F'_+(x),\]
und es ist
\[\lim\limits_{x=\infty} F'_+(x) = 1.\]
\par}

\textbf{Beweis:} $\delta > 0$ sei gegeben. Dann ist
\[\lim\limits_{x=\infty} \frac{F(x + \delta x)}{x + \delta x} = 1,\]
also
\[\begin{aligned} \lim\limits_{x=\infty} \frac{F(x + \delta x)}{x} &= 1 + \delta, \\ \lim\limits_{x=\infty} \frac{F(x + \delta x) - F(x)}{x} &= 1 + \delta - 1 \\ &= \delta, \\ \lim\limits_{x=\infty} \frac{F(x + \delta x) - F(x)}{\delta x} &= 1, \end{aligned}\]
also für $x \geq \xi = \xi(\delta)$
\FA{66-2}\[\frac{1}{1 + \delta} < \frac{F(x + \delta x) - F(x)}{\delta x} < 1 + \delta. \tag{2}\]
Auf der Strecke $x < y < x + \delta x$ mögen, wachsend geordnet, die ganzen Zahlen $y_1, \cdots, y_n$ liegen. Dann ist nach dem Mittelwertsatz
\[\begin{aligned} F(x + \delta x) - F(y_n) &= (x + \delta x - y_n) F'(\eta_n), \\ F(y_n) - F(y_{n-1}) &= (y_n - y_{n-1}) F'(\eta_{n-1}), \\ \dots &\dots \\ F(y_2) - F(y_1) &= (y_2 - y_1) F'(\eta_1), \\ F(y_1) - F(x) &= (y_1 - x) F'(\eta_0), \end{aligned}\]
wo $\eta_0, \eta_1, \cdots, \eta_n$ je einen Punkt innerhalb der betreffenden Teilstrecke bezeichnet. Wegen des vorausgesetzten beständigen Nichtabnehmens von $xF'_+(x)$ ist für jedes auftretende $\eta_\nu (\nu = 0, \cdots, n)$ \Pg{261}
\[\begin{gathered} xF'_+(x) \leq \eta_\nu F'_+(\eta_\nu) \leq (x + \delta x) F'_+(x + \delta x), \\ xF'_+(x) \leq \eta_\nu F'(\eta_\nu) \leq (x + \delta x) F'_+(x + \delta x), \\ \frac{x}{\eta_\nu} F'_+(x) \leq F'(\eta_\nu) \leq \frac{x + \delta x}{\eta_\nu} F'_+(x + \delta x), \\ \frac{1}{1 + \delta} F'_+(x) \leq F'(\eta_\nu) \leq (1 + \delta) F'_+(x + \delta x), \end{gathered}\]
also,
\[y_0 = x, \quad y_{n+1} = x + \delta x\]
gesetzt, für $\nu = 0, 1, \cdots, n$
\[(y_{\nu+1} - y_\nu) \frac{1}{1 + \delta} F'_+(x) \leq F(y_{\nu+1}) - F(y_\nu) \leq (y_{\nu+1} - y_\nu)(1 + \delta) F'_+(x + \delta x),\]
folglich, wenn über alle diese $\nu$ addiert wird,
\[\begin{gathered} \delta x \frac{1}{1 + \delta} F'_+(x) \leq F(x + \delta x) - F(x) \leq \delta x (1 + \delta) F'_+(x + \delta x), \\ \frac{1}{1 + \delta} F'_+(x) \leq \frac{F(x + \delta x) - F(x)}{\delta x} \leq (1 + \delta) F'_+(x + \delta x), \end{gathered}\]
also mit Rücksicht auf \FR{66-2}{(2)} für $x \geq \xi = \xi(\delta)$
\[\frac{1}{1 + \delta} F'_+(x) < 1 + \delta\]
und
\[\frac{1}{1 + \delta} < (1 + \delta) F'_+(x + \delta x),\]
d. h.
\FA{66-3}\[F'_+(x) < (1 + \delta)^2 \tag{3}\]
und
\FA{66-4}\[\frac{1}{(1 + \delta)^2} < F'_+(x + \delta x). \tag{4}\]

\FR{66-3}{(3)} bedeutet
\[\begin{gathered} \limsup\limits_{x=\infty} F'_+(x) \leq (1 + \delta)^2, \\ \limsup\limits_{x=\infty} F'_+(x) \leq 1; \end{gathered}\]
\FR{66-4}{(4)} besagt
\[\begin{aligned} \liminf\limits_{x=\infty} F'_+(x + \delta x) &\geq \frac{1}{(1 + \delta)^2}, \\ \liminf\limits_{x=\infty} F'_+(x) &\geq \frac{1}{(1 + \delta)^2}, \\ \liminf\limits_{x=\infty} F'_+(x) &\geq 1. \end{aligned}\]
Daher ist
\[\lim\limits_{x=\infty} F'_+(x) = 1.\]

\AtKey{\Here-th-725}\Pg{262}\textbf{Hilfssatz 2:} {\itshape Es sei
\[e_n \geq 0 \qquad (n = 1, 2, 3, \cdots)\]
und $\lambda$ eine ganze Zahl $\geq 0$. Es sei
\FA{66-5}\[\lim\limits_{x=\infty} \frac{1}{x} \frac{1}{(\lambda + 1)!} \sum\limits_{n=1}^{x} e_n \log^{\lambda+1}\left(\frac{x}{n}\right) = 1. \tag{5}\]
Dann existiert
\[\lim\limits_{x=\infty} \frac{1}{x} \frac{1}{\lambda!} \sum\limits_{n=1}^{x} e_n \log^{\lambda}\left(\frac{x}{n}\right),\]
und es ist
\[\lim\limits_{x=\infty} \frac{1}{x} \frac{1}{\lambda!} \sum\limits_{n=1}^{x} e_n \log^{\lambda}\left(\frac{x}{n}\right) = 1.\]
\par}

Im Falle $\lambda = 0$ ist hierbei unter $\log^{\lambda}\left(\frac{x}{n}\right)$ der Wert 1 zu verstehen, auch für $n = x$.

Durch wiederholte Anwendung dieses Satzes ergibt sich: Wenn \FR{66-5}{(5)} für irgendein ganzes $\lambda \geq 0$ gilt, so ist
\[\lim\limits_{x=\infty} \frac{1}{x} \sum\limits_{n=1}^{x} e_n = 1,\]
d. h.
\[\sum\limits_{n=1}^{x} e_n \sim x.\]

\textbf{Beweis:} Es werde zur Abkürzung für alle $x > 0$
\[\frac{1}{(\lambda + 1)!} \sum\limits_{n=1}^{x} e_n \log^{\lambda+1}\left(\frac{x}{n}\right) = F(x)\]
gesetzt. Für nicht ganzes $x$ ist offenbar $F(x)$ differentiierbar und
\[\begin{aligned} F'(x) &= \frac{1}{(\lambda + 1)!} \sum\limits_{n=1}^{x} e_n \frac{d}{dx} \log^{\lambda+1}\left(\frac{x}{n}\right) \\ &= \frac{1}{x} \frac{1}{\lambda!} \sum\limits_{n=1}^{x} e_n \log^{\lambda}\left(\frac{x}{n}\right). \end{aligned}\]
Wenn $x$ ganzzahlig ist, ist für $0 < h < 1$
\[F(x + h) - F(x) = \frac{1}{(\lambda + 1)!} \sum\limits_{n=1}^{x} e_n \left(\log^{\lambda+1}\left(\frac{x + h}{n}\right) - \log^{\lambda+1}\left(\frac{x}{n}\right)\right);\]
\Pg{263}daher ist auch für ganze $x$
\[\begin{aligned} F'_{+}(x) &= \frac{1}{(\lambda+1)!} \sum\limits_{n=1}^{x} e_n \frac{d}{dx} \log^{\lambda+1}\left(\frac{x}{n}\right) \\ &= \frac{1}{x} \frac{1}{\lambda!} \sum\limits_{n=1}^{x} e_n \log^{\lambda}\left(\frac{x}{n}\right). \end{aligned}\]
Übrigens ist, wenn $x$ ganzzahlig ist, für $0 > h > -1$
\[F(x+h) - F(x) = \frac{1}{(\lambda+1)!} \sum\limits_{n=1}^{x-1} e_n \left(\log^{\lambda+1}\left(\frac{x+h}{n}\right) - \log^{\lambda+1}\left(\frac{x}{n}\right)\right),\]
also der hintere Differentialquotient
\[\begin{aligned} F'_{-}(x) &= \frac{1}{(\lambda+1)!} \sum\limits_{n=1}^{x-1} e_n \frac{d}{dx} \log^{\lambda+1}\left(\frac{x}{n}\right) \\ &= \frac{1}{x} \frac{1}{\lambda!} \sum\limits_{n=1}^{x-1} e_n \log^{\lambda}\left(\frac{x}{n}\right) \end{aligned}\]
auch vorhanden. Jedenfalls konstatiere ich, daß $F(x)$ überall stetig ist. $F(x)$ erfüllt offenbar auch alle übrigen Voraussetzungen des Hilfssatzes \Go{\Here-th-722}{1}. Denn es ist für alle $x > 0$
\[F(x) \geq 0\]
und
\[F'_{+}(x) \geq 0;\]
ferner nimmt
\[x F'_{+}(x) = \frac{1}{\lambda!} \sum\limits_{n=1}^{x} e_n \log^{\lambda}\left(\frac{x}{n}\right)\]
mit wachsendem $x$ nie ab, da bei zunehmendem $x$ jedes einem festen $n$ entsprechende Glied nicht abnimmt und kein $n$ abhanden kommt, sondern höchstens welche hinzutreten; endlich ist nach Voraussetzung
\[\lim_{x=\infty} \frac{F(x)}{x} = 1.\]
Der Hilfssatz \Go{\Here-th-722}{1} ergibt also
\[\lim_{x=\infty} F'_{+}(x) = 1,\]
was gerade unsere Behauptung ist.

\AtKey{\Here-th-729}\Pg{264}\textbf{Hilfssatz 3:} {\itshape Es sei $b_1, b_2, \cdots$ eine Folge reeller Zahlen mit endlicher unterer Grenze, d. h.
\[b_n \geq -g \qquad (n = 1, 2, 3, \cdots),\]
wo $g$ eine Konstante ist; es sei $\lambda$ eine ganze Zahl $\geq 0$. Es sei ferner
\FA{66-6}\[\lim_{x=\infty} \frac{1}{x} \sum\limits_{n=1}^{x} b_n \log^{\lambda+1}\left(\frac{x}{n}\right) = 0. \tag{6}\]
Dann existiert
\[\lim_{x=\infty} \frac{1}{x} \sum\limits_{n=1}^{x} b_n,\]
und es ist
\[\lim_{x=\infty} \frac{1}{x} \sum\limits_{n=1}^{x} b_n = 0.\]
\par}

\textbf{Beweis:} $g$ darf beim Beweise positiv angenommen werden. Es ist
\FA{66-7}\[\begin{aligned} \sum\limits_{n=1}^{x} \log^{\lambda+1}\left(\frac{x}{n}\right) &= O(\log^{\lambda+1} x) + \int\limits_{1}^{x} \log^{\lambda+1}\left(\frac{x}{u}\right) du \\ &= O(\log^{\lambda+1} x) - x \int\limits_{x}^{1} \log^{\lambda+1} v \frac{dv}{v^2} \\ &= O(\log^{\lambda+1} x) + x \int\limits_{1}^{x} \log^{\lambda+1} v \frac{dv}{v^2} \\ &\sim x \int\limits_{1}^{\infty} \log^{\lambda+1} v \frac{dv}{v^2} \\ &= x \int\limits_{0}^{\infty} e^{-w} w^{\lambda+1} dw \\ &= x \Gamma(\lambda+2) \\ &= x(\lambda+1)!. \end{aligned} \tag{7}\]
Aus \FR{66-6}{(6)} und \FR{66-7}{(7)} folgt, wenn
\[\frac{b_n}{g} + 1 = e_n\]
gesetzt wird, wo stets
\[e_n \geq 0\]
ist, \Pg{265}
\[\begin{aligned} \lim_{x=\infty} \frac{1}{x} \sum\limits_{n=1}^{x} e_n \log^{\lambda+1}\left(\frac{x}{n}\right) &= \frac{0}{g} + 1 \cdot (\lambda+1)! \\ &= (\lambda+1)!, \\ \lim_{x=\infty} \frac{1}{x} \frac{1}{(\lambda+1)!} \sum\limits_{n=1}^{x} e_n \log^{\lambda+1}\left(\frac{x}{n}\right) &= 1. \end{aligned}\]
Nach dem Hilfssatz \Go{\Here-th-725}{2} ist also
\[\begin{aligned} \lim_{x=\infty} \frac{1}{x} \sum\limits_{n=1}^{x} e_n &= 1, \\ \lim_{x=\infty} \frac{1}{x} \left(\frac{1}{g} \sum\limits_{n=1}^{x} b_n + [x]\right) &= 1, \\ \lim_{x=\infty} \frac{1}{x} \sum\limits_{n=1}^{x} b_n &= 0. \end{aligned}\]

\AtKey{\Here-th-731}\textbf{Hilfssatz 4:} {\itshape Es sei $f(s)$ eine analytische Funktion, welche für alle endlichen $s$ mit dem reellen Teil 1 regulär und so beschaffen ist, daß das geradlinige Integral
\[\int\limits_{1-\infty i}^{1+\infty i} f(s) ds\]
absolut konvergiert. Dann ist für positives $x$
\[\lim_{x=\infty} \frac{1}{x} \int\limits_{1-\infty i}^{1+\infty i} x^s f(s) ds = 0.\]
\par}

\textbf{Beweis:} Da
\[\int\limits_{1-\infty i}^{1+\infty i} x^{s-1} f(s) ds = \int\limits_{-\infty}^{\infty} x^{ti} f(1+ti) i dt\]
wegen
\[|x^{ti} f(1+ti) i| = |f(1+ti)|\]
gleichmäßig für alle $x > 0$ konvergiert, genügt es, bei festem $T > 0$ nachzuweisen, daß
\[\lim_{x=\infty} \int\limits_{1-Ti}^{1+Ti} x^{s-1} f(s) ds = 0\]
ist. $\delta > 0$ sei gegeben. Der Cauchysche Integralsatz werde auf das Rechteck mit den \Example{32}Ecken $\Theta \pm Ti$, $1 \pm Ti$ angewendet, wo \Pg{266}$\Theta = \Theta(\delta) < 1$ so nahe an 1 gewählt sei, daß für $\Theta \leq \sigma \leq 1$, $-T \leq t \leq T$ die Funktion $f(s)$ regulär und
\[\begin{gathered} \int\limits_{\Theta}^{1} |f(\sigma+Ti)| d\sigma < \delta, \\ \int\limits_{\Theta}^{1} |f(\sigma-Ti)| d\sigma < \delta \end{gathered}\]
ist. Dann ergibt sich für alle $x \geq 1$
\[\begin{aligned} \int\limits_{1-Ti}^{1+Ti} x^{s-1} f(s) ds &= \int\limits_{1-Ti}^{\Theta-Ti} x^{s-1} f(s) ds + \int\limits_{\Theta-Ti}^{\Theta+Ti} x^{s-1} f(s) ds + \int\limits_{\Theta+Ti}^{1+Ti} x^{s-1} f(s) ds, \\ \left| \int\limits_{1-Ti}^{1+Ti} x^{s-1} f(s) ds \right| &\leq \int\limits_{\Theta}^{1} x^{1-1} |f(\sigma-Ti)| d\sigma + \int\limits_{-T}^{T} x^{\Theta-1} |f(\Theta+ti)| dt + \int\limits_{\Theta}^{1} x^{1-1} |f(\sigma+Ti)| d\sigma \\ &< 2\delta + x^{\Theta-1} \int\limits_{-T}^{T} |f(\Theta+ti)| dt, \end{aligned}\]
also für alle $x \geq \xi = \xi(\delta)$
\[\left| \int\limits_{1-Ti}^{1+Ti} x^{s-1} f(s) ds \right| < 3\delta,\]
womit der Satz bewiesen ist.

\AtKey{\Here-th-733}\textbf{Hilfssatz 5:} {\itshape Es sei $\nu$ eine ganze Zahl $\geq 2$, $y > 0$. Dann ist, wenn über die vertikale Gerade $s = 2 + ti$ integriert wird,
\[\int\limits_{2-\infty i}^{2+\infty i} \frac{y^s}{s^{\nu}} ds \left\{ \begin{array}{lll} = 0 & \text{für} & 0 < y \leq 1, \\ = \frac{2\pi i}{(\nu-1)!} \log^{\nu-1} y & \text{für} & y \geq 1. \end{array} \right.\]
\par}

Für $\nu = 2$ hatten wir das schon im \Go{\Here-s-49}{§~49}.

\textbf{Beweis:} Die Konvergenz des Integrals steht wegen
\[\left| \frac{y^s}{s^{\nu}} \right| = \frac{y^2}{(4+t^2)^{\frac{\nu}{2}}}\]
von vornherein fest.

1. Wenn $0 < y \leq 1$ ist, werde der Cauchysche Satz auf das Rechteck mit den Ecken $2 \pm Ti$, $2 + T \pm Ti$ angewendet, wo $T > 0$ sei. Da in ihm
\[\frac{y^s}{s^{\nu}}\]
\Pg{267}regulär ist, ergibt sich bei geraden Wegen
\[\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s^\nu}ds=\int\limits_{2-Ti}^{2+T-Ti}\frac{y^s}{s^\nu}ds+\int\limits_{2+T-Ti}^{2+T+Ti}\frac{y^s}{s^\nu}ds+\int\limits_{2+T+Ti}^{2+Ti}\frac{y^s}{s^\nu}ds,\]
also
\[\begin{aligned}\left|\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s^\nu}ds\right|&\leq T\cdot\frac{1}{T^\nu}+2T\cdot\frac{1}{T^\nu}+T\cdot\frac{1}{T^\nu}\\&=\frac{4}{T^{\nu-1}},\\\int\limits_{2-\infty i}^{2+\infty i}\frac{y^s}{s^\nu}ds&=\lim_{T=\infty}\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s^\nu}ds\\&=0.\end{aligned}\]

2. Wenn $y\geq 1$ ist, werde der Cauchysche Satz auf das Rechteck mit den Ecken $2\pm Ti$, $-T\pm Ti$ angewendet, wo $T>2$ sei. Da der Integrand in diesem Rechteck den Pol $\nu$ter Ordnung $s=0$ mit dem Residuum $\frac{1}{(\nu-1)!}\log^{\nu-1}y$ hat, ergibt sich
\[\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s^\nu}ds-\frac{2\pi i}{(\nu-1)!}\log^{\nu-1}y=\int\limits_{2-Ti}^{-T-Ti}\frac{y^s}{s^\nu}ds+\int\limits_{-T-Ti}^{-T+Ti}\frac{y^s}{s^\nu}ds+\int\limits_{-T+Ti}^{2+Ti}\frac{y^s}{s^\nu}ds,\]
\[\begin{aligned}\left|\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s^\nu}ds-\frac{2\pi i}{(\nu-1)!}\log^{\nu-1}y\right|&\leq(2+T)\frac{y^2}{T^\nu}+2T\frac{y^2}{T^\nu}+(2+T)\frac{y^2}{T^\nu}\\&<6T\frac{y^2}{T^\nu}\\&=\frac{6y^2}{T^{\nu-1}},\\\int\limits_{2-\infty i}^{2+\infty i}\frac{y^s}{s^\nu}ds&=\lim_{T=\infty}\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s^\nu}ds\\&=\frac{2\pi i}{(\nu-1)!}\log^{\nu-1}y.\end{aligned}\]

\textbf{Beweis des Satzes am Anfang dieses Paragraphen:} Nach Voraussetzung konvergiert
\FA{66-1b}\[\sum\limits_{n=1}^{\infty}\frac{b_n}{n^s}\tag{1}\]
\Pg{268}für $\sigma>1$, und es ist
\[b_n\geq-g.\]
Also ist
\FA{66-8}\[\sum\limits_{n=1}^{\infty}\frac{b_n+g}{n^s}\tag{8}\]
für $\sigma>1$ konvergent; da alle Koeffizienten $\geq 0$ sind, ist also \FR{66-8}{(8)} und daher auch \FR{66-1b}{(1)} für $\sigma>1$ absolut konvergent, insbesondere also für $\sigma=2$. $\nu$ sei ganz, $\geq 2$ und $>\varkappa+1$ gewählt. Das Integral
\[\int\limits_{-\infty}^{\infty}\left|\frac{x^{2+ti}}{(2+ti)^\nu}\right|\sum\limits_{n=1}^{\infty}\left|\frac{b_n}{n^{2+ti}}\right|dt\]
ist wegen
\[\left|\frac{x^{2+ti}}{(2+ti)^\nu}\right|\sum\limits_{n=1}^{\infty}\left|\frac{b_n}{n^{2+ti}}\right|=\frac{x^2}{(4+t^2)^{\frac{\nu}{2}}}\sum\limits_{n=1}^{\infty}\frac{|b_n|}{n^2}\]
konvergent; daher ist
\[\int\limits_{2-\infty i}^{2+\infty i}\frac{x^s}{s^\nu}f(s)ds=\int\limits_{2-\infty i}^{2+\infty i}\frac{x^s}{s^\nu}\sum\limits_{n=1}^{\infty}\frac{b_n}{n^s}ds\]
konvergent und
\[=\sum\limits_{n=1}^{\infty}b_n\int\limits_{2-\infty i}^{2+\infty i}\frac{\left(\frac{x}{n}\right)^s}{s^\nu}ds,\]
ferner nach dem Hilfssatz \Go{\Here-th-733}{5}
\FA{66-9}\[\begin{aligned}{}&=\sum\limits_{n=1}^{x}b_n\frac{2\pi i}{(\nu-1)!}\log^{\nu-1}\left(\frac{x}{n}\right)\\&=\frac{2\pi i}{(\nu-1)!}\sum\limits_{n=1}^{x}b_n\log^{\nu-1}\left(\frac{x}{n}\right).\end{aligned}\tag{9}\]

Andererseits ist das Integral
\[\int\limits_{1-\infty i}^{1+\infty i}\frac{x^s}{s^\nu}f(s)ds\]
wegen
\[|x^s|=x\]
\Pg{269}und
\[\begin{aligned}\frac{f(s)}{s^\nu}&=O\left(\frac{t^\varkappa}{t^\nu}\right)\\&=O\left(\frac{1}{t^{\nu-\varkappa}}\right)\end{aligned}\]
mit Rücksicht auf $\nu>\varkappa+1$ absolut konvergent. Es ist auch
\FA{66-10}\[\int\limits_{1-\infty i}^{1+\infty i}\frac{x^s}{s^\nu}f(s)ds=\int\limits_{2-\infty i}^{2+\infty i}\frac{x^s}{s^\nu}f(s)ds;\tag{10}\]
denn, wenn zuvor der Cauchysche Satz auf das Rechteck mit den Ecken $1\pm Ti$, $2\pm Ti$ angewendet wird, so hat auf den horizontalen Strecken (deren Länge $=1$ ist) der Integrand gleichmäßig für $T=\infty$ den Limes $0$. Also ist wegen \FR{66-9}{(9)} und \FR{66-10}{(10)}
\[\frac{2\pi i}{(\nu-1)!}\sum\limits_{n=1}^{x}b_n\log^{\nu-1}\left(\frac{x}{n}\right)=\int\limits_{1-\infty i}^{1+\infty i}x^s\frac{f(s)}{s^\nu}ds.\]
Der Hilfssatz \Go{\Here-th-731}{4} ist also, wenn in ihm
\[\frac{f(s)}{s^\nu}\]
statt $f(s)$ geschrieben wird, anwendbar und liefert
\[\lim_{x=\infty}\frac{1}{x}\int\limits_{1-\infty i}^{1+\infty i}x^s\frac{f(s)}{s^\nu}ds=0,\]
\[\lim_{x=\infty}\frac{1}{x}\sum\limits_{n=1}^{x}b_n\log^{\nu-1}\left(\frac{x}{n}\right)=0.\]

Nach dem Hilfssatz \Go{\Here-th-729}{3} folgt hieraus
\[\lim_{x=\infty}\frac{1}{x}\sum\limits_{n=1}^{x}b_n=0,\]
was zu beweisen war.

\OpenPart{part-4}{\Pg{270}Vierter Teil.}{Theorie der Zetafunktion mit Anwendungen auf das Primzahlproblem.}{Vierter Teil. Theorie der Zetafunktion mit Anwendungen auf das Primzahlproblem}

\setcounter{footnote}{0}\PaperStart{16}{15. Die Fortsetzbarkeit der Zetafunktion in der ganzen Ebene und die Funktionalgleichung.}
\PartTitle{Fünfzehntes Kapitel.}{Die \Example{41}Fortsetzbarkeit der Zetafunktion in der ganzen Ebene und die Funktionalgleichung.}

\Sect{67}{§~67.\SourceMark{67}}{Beweis der Fortsetzbarkeit durch sukzessive partielle Integration.}{§ 67. Beweis der Fortsetzbarkeit durch sukzessive partielle Integration.}

In \Go{\Here-s-43}{§~43} hatten wir mit Hilfe der, zunächst für $\sigma>1$, dann aber auch auf Grund des Studiums der rechten Seite für $\sigma>0$ gültigen Identität
\[\zeta(s)-1-\frac{1}{s-1}=-s\sum\limits_{n=1}^{\infty}\int\limits_0^1\frac{u\,du}{(n+u)^{s+1}},\]
d. h.
\FA{67-1}\[(s-1)(\zeta(s)-1)-1=-(s-1)s\sum\limits_{n=1}^{\infty}\int\limits_0^1\frac{u\,du}{(n+u)^{s+1}}\tag{1}\]
bewiesen, daß $(s-1)\zeta(s)$ für $\sigma>0$ regulär ist. Nun ergibt sich weiter
\[\begin{aligned}\int\frac{u\,du}{(n+u)^{s+1}}&=\frac{u^2}{2(n+u)^{s+1}}+\frac{s+1}{2}\int\frac{u^2du}{(n+u)^{s+2}},\\\int\limits_0^1\frac{u\,du}{(n+u)^{s+1}}&=\frac{1}{2(n+1)^{s+1}}+\frac{s+1}{2}\int\limits_0^1\frac{u^2du}{(n+u)^{s+2}},\end{aligned}\]
also für $\sigma>0$, da die Summe links und die Summe des ersten Gliedes rechts über $n=1,2,\cdots$ konvergiert,
\FA{67-2}\[\sum\limits_{n=1}^{\infty}\int\limits_0^1\frac{u\,du}{(n+u)^{s+1}}=\frac{1}{2}\sum\limits_{n=1}^{\infty}\frac{1}{(n+1)^{s+1}}+\frac{s+1}{2}\sum\limits_{n=1}^{\infty}\int\limits_0^1\frac{u^2du}{(n+u)^{s+2}}.\tag{2}\]
\Pg{271}Nun ist die zweite Summe auf der rechten Seite von \FR{67-2}{(2)} für $\sigma > -1$ konvergent und zwar für $\sigma > -1 + \delta\,(\delta > 0)$ gleichmäßig, da
\[\left|\int\limits_0^1 \frac{u^2\,du}{(n+u)^{s+2}}\right| \leq \frac{1}{n^{\sigma+2}}\]
ist; das zweite Glied stellt also eine für $\sigma > -1$ reguläre Funktion dar, sein Produkt mit $-(s-1)s$ also ebenfalls. Das erste Glied rechts in \FR{67-2}{(2)} ist
\[\frac{1}{2}(\zeta(s+1)-1),\]
also für $\sigma > -1$ nach dem Früheren regulär bis auf den Pol erster Ordnung $s = 0$. Sein Produkt mit $-(s-1)s$ ist also für $\sigma > -1$ regulär. Aus \FR{67-1}{(1)} und \FR{67-2}{(2)} folgt daher
\FA{67-3}\[(s-1)(\zeta(s)-1)-1 = -\frac{(s-1)s}{2}(\zeta(s+1)-1) - \frac{(s-1)s(s+1)}{2}\sum\limits_{n=1}^{\infty}\int\limits_0^1 \frac{u^2\,du}{(n+u)^{s+2}}, \tag{3}\]
wo die rechte Seite für $\sigma > -1$ regulär ist. Damit ist $\zeta(s)$ bis $\sigma = -1$ fortgesetzt und bewiesen, daß
\[(s-1)\zeta(s),\]
also auch
\[\zeta(s) - \frac{1}{s-1}\]
für $\sigma > -1$ regulär ist.

Weiter ist
\[\begin{aligned} \int \frac{u^2\,du}{(n+u)^{s+2}} &= \frac{u^3}{3(n+u)^{s+2}} + \frac{s+2}{3}\int \frac{u^3\,du}{(n+u)^{s+3}}, \\ \int\limits_0^1 \frac{u^2\,du}{(n+u)^{s+2}} &= \frac{1}{3(n+1)^{s+2}} + \frac{s+2}{3}\int\limits_0^1 \frac{u^3\,du}{(n+u)^{s+3}}, \end{aligned}\]
also, zunächst für $\sigma > -1$, die in \FR{67-3}{(3)} auftretende Summe
\[\sum\limits_{n=1}^{\infty}\int\limits_0^1 \frac{u^2\,du}{(n+u)^{s+2}} = \frac{1}{3}(\zeta(s+2)-1) + \frac{s+2}{3}\sum\limits_{n=1}^{\infty}\int\limits_0^1 \frac{u^3\,du}{(n+u)^{s+3}}.\]
Die Summe rechts stellt wegen
\[\left|\int\limits_0^1 \frac{u^3\,du}{(n+u)^{s+3}}\right| \leq \frac{1}{n^{\sigma+3}}\]
eine für $\sigma > -2$ reguläre Funktion dar, das Produkt
\[-\frac{(s-1)s(s+1)}{2}\,\frac{1}{3}(\zeta(s+2)-1)\]
\Pg{272}ebenfalls (da die kritische Stelle $-1$ nicht schadet), das erste Glied der rechten Seite von \FR{67-3}{(3)}
\[-\frac{(s-1)s}{2}(\zeta(s+1)-1)\]
nach dem schon Bewiesenen ebenfalls; also ergibt sich für $\sigma > -2$ die Existenz von $(s-1)\zeta(s)$ und die Formel
\[\begin{aligned} (s-1)(\zeta(s)-1)-1 = &-\frac{(s-1)s}{2!}(\zeta(s+1)-1) - \frac{(s-1)s(s+1)}{3!}(\zeta(s+2)-1) \\ &-\frac{(s-1)s(s+1)(s+2)}{3!}\sum\limits_{n=1}^{\infty}\int\limits_0^1 \frac{u^3\,du}{(n+u)^{s+3}}. \end{aligned}\]

Durch Wiederholung dieses Verfahrens erhält man, zunächst in der Halbebene $\sigma > 1$, für jedes $q = 1, 2, \cdots$ die Identität
\FA{67-4}\[\left\{\begin{aligned}{}&(s-1)(\zeta(s)-1)-1 = -\frac{(s-1)s}{2!}(\zeta(s+1)-1) - \frac{(s-1)s(s+1)}{3!}(\zeta(s+2)-1) \\ &-\frac{(s-1)s(s+1)(s+2)}{4!}(\zeta(s+3)-1) - \cdots - \frac{(s-1)s\cdots(s+q)}{(q+2)!}(\zeta(s+q+1)-1) \\ &-\frac{(s-1)s\cdots(s+q+1)}{(q+2)!}\sum\limits_{n=1}^{\infty}\int\limits_0^1 \frac{u^{q+2}\,du}{(n+u)^{s+q+2}}. \end{aligned}\right. \tag{4}\]
Wenn nun die Regularität von $(s-1)\zeta(s)$ für $\sigma > -q$ schon bewiesen ist, so stellen in \FR{67-4}{(4)} für $\sigma > -q-1$ alle Glieder der rechten Seite reguläre Funktionen dar. Denn $\zeta$ kommt rechts nur mit solchen Augumenten\Sic{15} vor, deren Abszisse für $\sigma > -q-1$ größer als $-q$ ist; jedes $\zeta$ hat das um 1 verminderte Argument als Faktor, und außerdem stellt das letzte Glied in \FR{67-4}{(4)} wegen
\[\left|\int\limits_0^1 \frac{u^{q+2}\,du}{(n+u)^{s+q+2}}\right| \leq \frac{1}{n^{\sigma+q+2}}\]
eine für $\sigma > -q-1$ reguläre Funktion dar. $(s-1)\zeta(s)$ ist also für $\sigma > -q-1$ regulär.

Damit ist durch vollständige Induktion bewiesen, daß $(s-1)\zeta(s)$ eine ganze transzendente Funktion ist.

Also ist auch
\[\zeta(s) - \frac{1}{s-1}\]
eine ganze transzendente Funktion.

\Sect{68}{\Pg{273}§~68.\SourceMark{68}}{Andere Darstellung des obigen Beweises der Fortsetzbarkeit.}{§ 68. Andere Darstellung des obigen Beweises der Fortsetzbarkeit.}

Der im \Go{\Here-s-67}{vorigen Paragraphen} eingeschlagene Weg ist der natürlichste, der zur Fortsetzung von $\zeta(s)$ in der ganzen Ebene führt; ich habe ihn schrittweise ausgeführt. Der Beweis läßt sich auch so darstellen, daß er nur eine einzige Formel entwickelt und aus ihr sukzessive Schlüsse zieht.

Nach dem binomischen Satz ist für $n \geq 2$ und alle komplexen $s$
\[\begin{aligned} \frac{1}{(n-1)^{s-1}} - \frac{1}{n^{s-1}} &= \frac{1}{n^{s-1}}\left\{\left(1-\frac{1}{n}\right)^{-(s-1)} - 1\right\} \\ &= \frac{1}{n^{s-1}}\left(\frac{s-1}{n} + \frac{(s-1)s}{2!}\,\frac{1}{n^2} + \frac{(s-1)s(s+1)}{3!}\,\frac{1}{n^3} + \cdots\right) \\ &= \frac{s-1}{1!}\,\frac{1}{n^s} + \frac{(s-1)s}{2!}\,\frac{1}{n^{s+1}} + \frac{(s-1)s(s+1)}{3!}\,\frac{1}{n^{s+2}} + \cdots. \end{aligned}\]
Für $\sigma > 1$ ist die Summe der linken Seite
\[\frac{1}{(n-1)^{s-1}} - \frac{1}{n^{s-1}}\]
über $n = 2, 3, \cdots$ konvergent und $= 1$, also
\FA{68-1}\[\begin{aligned} 1 &= \sum\limits_{n=2}^{\infty}\left(\frac{s-1}{1!}\,\frac{1}{n^s} + \frac{(s-1)s}{2!}\,\frac{1}{n^{s+1}} + \frac{(s-1)s(s+1)}{3!}\,\frac{1}{n^{s+2}} + \cdots\right) \\ &= \sum\limits_{n=2}^{\infty}\sum\limits_{q=0}^{\infty}\frac{(s-1)s\cdots(s+q-1)}{(q+1)!}\,\frac{1}{n^{s+q}}. \end{aligned} \tag{1}\]

Ich behaupte, daß, wenn man die rechte Seite von \FR{68-1}{(1)} als Doppelreihe
\[\sum\limits_{n,q}\]
auffaßt, sie für $\sigma > 1$ absolut konvergiert, so daß insbesondere aus \FR{68-1}{(1)} folgt:
\FA{68-2}\[\begin{aligned} 1 &= \sum\limits_{q=0}^{\infty}\frac{(s-1)s\cdots(s+q-1)}{(q+1)!}\sum\limits_{n=2}^{\infty}\frac{1}{n^{s+q}} \\ &= \sum\limits_{q=0}^{\infty}\frac{(s-1)s\cdots(s+q-1)}{(q+1)!}(\zeta(s+q)-1). \end{aligned} \tag{2}\]
\Pg{274}Hierzu ist es hinreichend, die Konvergenz von
\[\sum\limits_{q=0}^{\infty}\frac{|(s-1)s\cdots(s+q-1)|}{(q+1)!}\sum\limits_{n=2}^{\infty}\frac{1}{n^{\sigma+q}}\]
zu beweisen, und diese ergibt sich aus
\[\begin{aligned} \frac{|(s-1)s\cdots(s+q-1)|}{(q+1)!} &\leq |s-1|\,\frac{|s|(|s|+1)\cdots(|s|+q-1)}{q!} \\ &= |s-1|\binom{-|s|}{q}(-1)^q \end{aligned}\]
nebst
\[\begin{aligned} \sum\limits_{n=2}^{\infty}\frac{1}{n^{\sigma+q}} &< \frac{1}{2^{\sigma+q}} + \int\limits_2^{\infty}\frac{du}{u^{\sigma+q}} \\ &= \frac{1}{2^{\sigma+q}} + \frac{1}{\sigma+q-1}\,\frac{1}{2^{\sigma+q-1}} \\ &< \frac{1}{2^{1+q}} + \frac{1}{\sigma-1}\,\frac{1}{2^q} \\ &< \frac{1}{2^q} + \frac{1}{\sigma-1}\,\frac{1}{2^q} \\ &= \frac{\sigma}{\sigma-1}\,\frac{1}{2^q}, \end{aligned}\]
da hiernach
\[\frac{|(s-1)s\cdots(s+q-1)|}{(q+1)!}\sum\limits_{n=2}^{\infty}\frac{1}{n^{\sigma+q}} < \frac{\sigma}{\sigma-1}|s-1|\binom{-|s|}{q}(-\frac{1}{2})^q\]
ist, wo die Summe der rechten Seite über alle $q$ konvergiert, weil
\[\sum\limits_{q=0}^{\infty}\binom{-|s|}{q}(-\frac{1}{2})^q = (1-\frac{1}{2})^{-|s|}\]
eine konvergente \Example{19}Binomialreihe ist.

Aus \FR{68-2}{(2)} folgt nun für $\sigma > 1$
\FA{68-3}\[\begin{gathered} 1 = (s-1)(\zeta(s)-1) + \sum\limits_{q=1}^{\infty}\frac{(s-1)s\cdots(s+q-1)}{(q+1)!}(\zeta(s+q)-1), \\ (s-1)(\zeta(s)-1)-1 = -\sum\limits_{q=1}^{\infty}\frac{(s-1)s\cdots(s+q-1)}{(q+1)!}(\zeta(s+q)-1). \end{gathered} \tag{3}\]

Allgemein sei schon bewiesen, daß $(s-1)\zeta(s)$ für $\sigma > -a$, wo $a = -1$ oder $= 0$ oder positiv-ganz ist, regulär ist. Dann wird \FR{68-3}{(3)} lehren, daß $(s-1)\zeta(s)$ für $\sigma > -a-1$ regulär ist.

\Pg{275}In der Tat ist zunächst klar, daß jedes Glied der rechten Seite für $\sigma > -a-1$ regulär ist, da alle auftretenden Argumente von $\zeta$ größer als $-a$ sind und $\zeta(s+q)$ jedesmal den Faktor $s+q-1$ hat. Ferner ist leicht einzusehen, daß die Reihe auf der rechten Seite von \FR{68-3}{(3)} in dem endlichen Gebiet
\[\sigma > -a-1, \quad |s| < r,\]
wo $r > 0$ fest ist, gleichmäßig konvergiert. In der Tat ist für $q > a+2$
\[\begin{aligned} |\zeta(s+q)-1| &= \left|\sum\limits_{n=2}^{\infty} \frac{1}{n^{s+q}}\right| \\ &\leq \sum\limits_{n=2}^{\infty} \frac{1}{n^{\sigma+q}} \\ &< \sum\limits_{n=2}^{\infty} \frac{1}{n^{q-a-1}} \\ &< \frac{1}{2^{q-a-1}} + \int\limits_{2}^{\infty} \frac{du}{u^{q-a-1}} \\ &= \frac{1}{2^{q-a-1}} + \frac{1}{q-a-2} \frac{1}{2^{q-a-2}} \\ &< \frac{1}{2^{q-a-2}} + \frac{1}{2^{q-a-2}} \\ &= \frac{2^{a+3}}{2^{q}}, \end{aligned}\]
also
\[\begin{aligned} \left|\frac{(s-1)s\cdots(s+q-1)}{(q+1)!}(\zeta(s+q)-1)\right| &\leq (r+1)\frac{r(r+1)\cdots(r+q-1)}{q!}\frac{2^{a+3}}{2^{q}} \\ &= 2^{a+3}(r+1)\binom{-r}{q}\left(-\frac{1}{2}\right)^{q}, \end{aligned}\]
wo die rechte Seite das allgemeine, von $s$ unabhängige Glied einer konvergenten Binomialreihe darstellt.

\FR{68-3}{(3)} lehrt also durch vollständige Induktion, daß $(s-1)\zeta(s)$ eine ganze transzendente Funktion ist.

Aus \FR{68-3}{(3)}, aber auch schon aus der Formel \FR{67-4}{(4)} des \Go{\Here-s-67}{vorigen Paragraphen}, ersieht man durch vollständige Induktion, daß
\[\zeta(0), \; \zeta(-1), \; \zeta(-2), \; \cdots\]
rationale Zahlen sind. In der Tat ergibt \FR{68-3}{(3)} für $s = 0$ \Pg{276}
\[\begin{aligned} -(\zeta(0)-1)-1 &= \frac{1}{2}, \\ \zeta(0) &= -\frac{1}{2}, \end{aligned}\]
alsdann für $s = -1$
\[\begin{aligned} -2(\zeta(-1)-1)-1 &= -\frac{(-2)(-1)}{2}\left(-\frac{1}{2}-1\right) - \frac{(-2)(-1)}{6}, \\ -2\zeta(-1)+1 &= \frac{3}{2}-\frac{1}{3}, \\ \zeta(-1) &= -\frac{1}{2}\left(-1+\frac{3}{2}-\frac{1}{3}\right) \\ &= -\frac{1}{12}, \end{aligned}\]
alsdann für $s = -2$
\[\begin{gathered} -3(\zeta(-2)-1)-1 \\ = -\frac{(-3)(-2)}{2}\left(-\frac{1}{12}-1\right) - \frac{(-3)(-2)(-1)}{6}\left(-\frac{1}{2}-1\right) - \frac{(-3)(-2)(-1)}{24}, \\ \begin{aligned} -3\zeta(-2)+2 &= \frac{13}{4}-\frac{3}{2}+\frac{1}{4} \\ &= 2, \\ \zeta(-2) &= 0 \end{aligned} \end{gathered}\]
usw. Hier begnüge ich mich damit, darauf aufmerksam zu machen, daß sich so $\zeta(-a)$ für ganzes $a \geq 0$ sukzessive als rationale Zahl ergibt. Den independenten Ausdruck werden wir später\footnote{In \Go{\Here-s-70}{§~70}.} auf bequemerem Wege herstellen.

\Sect{69}{§~69.\SourceMark{69}}{Eine Hilfsformel aus der Theorie der \Example{141}Thetafunktionen.}{§ 69. Eine Hilfsformel aus der Theorie der Thetafunktionen.}

Auf viel künstlicherem, aber weiter tragendem Wege läßt sich die Fortsetzbarkeit durch eine andere Methode erweisen, welche zugleich eine wichtige Funktionalgleichung zwischen $\zeta(s)$ und $\zeta(1-s)$ liefert. In dieser Funktionalgleichung wird sich der Quotient
\[\frac{\zeta(1-s)}{\zeta(s)}\]
als durch die klassischen analytischen Funktionen ausdrückbar herausstellen.

In diesem Paragraphen schicke ich den Beweis einer Identität voraus, welche eigentlich in die Theorie der linearen Transformation der Thetafunktionen gehört, aus der (wie überhaupt aus der Theorie der elliptischen Funktionen) ich nichts voraussetze.

\Pg{277}Da es genau dieselbe Mühe macht, beweise ich die Identität hier gleich in einer etwas allgemeineren Fassung, welche erst bei späterer Gelegenheit zur vollen Anwendung kommen wird.

Ich brauche hier für alle $x > 0$ die Identität
\[1 + 2\sum\limits_{n=1}^{\infty} e^{-n^2\pi x} = \frac{1}{\sqrt{x}}\left(1 + 2\sum\limits_{n=1}^{\infty} e^{-\frac{n^2\pi}{x}}\right),\]
d. h.
\FA{69-1}\[\sum\limits_{n=-\infty}^{\infty} e^{-n^2\pi x} = \frac{1}{\sqrt{x}} \sum\limits_{n=-\infty}^{\infty} e^{-\frac{n^2\pi}{x}} \tag{1}\]
und beweise gleich allgemeiner den

\textbf{Satz:} {\itshape Für alle $x > 0$ und alle reellen $\alpha$ ist
\FA{69-2}\[\sum\limits_{n=-\infty}^{\infty} e^{-(n+\alpha)^2\pi x} = \frac{1}{\sqrt{x}} \sum\limits_{n=-\infty}^{\infty} e^{-\frac{n^2\pi}{x}} \cos(2n\pi\alpha). \tag{2}\]
\par}

$\sqrt{x}$ bedeutet natürlich hierin den positiven Wert, und \FR{69-1}{(1)} ist für $\alpha = 0$ in \FR{69-2}{(2)} enthalten. Die (absolute) Konvergenz beider Seiten von \FR{69-2}{(2)} ist von vornherein klar.

\textbf{Beweis:} Die Behauptung \FR{69-2}{(2)} läßt sich auch so schreiben:
\FA{69-3}\[\sum\limits_{n=-\infty}^{\infty} e^{-n^2\pi x-2n\pi\alpha x} = \frac{1}{\sqrt{x}} e^{\pi\alpha^2 x} \sum\limits_{n=-\infty}^{\infty} e^{-n^2\frac{\pi}{x}-2n\pi i\alpha}; \tag{3}\]
denn die rechts hinzugefügte Summe
\[\sum\limits_{n=-\infty}^{\infty} e^{-n^2\frac{\pi}{x}} i\sin(2n\pi\alpha)\]
verschwindet natürlich, da der Summand eine ungerade Funktion von $n$ ist.

Wenn $s = \sigma + ti$ eine komplexe Variable ist, ist
\[e^{-\pi x s^2-2\pi\alpha x s}\]
eine ganze transzendente Funktion von $s$, also
\[\frac{e^{-\pi x s^2-2\pi\alpha x s}}{e^{2\pi i s}-1}\]
eine meromorphe Funktion von $s$, welche alle ganzen Zahlen $s = n$ (und nur diese) zu Polen hat, und zwar ist $s = n$ ein Pol erster Ordnung mit dem Residuum
\[\frac{1}{2\pi i} e^{-n^2\pi x-2n\pi\alpha x};\]
\Pg{278}das ist, abgesehen vom Faktor $\frac{1}{2\pi i}$, das allgemeine Glied der zu untersuchenden Reihe auf der linken Seite von \FR{69-3}{(3)}; den Wert dieser linken Seite nenne ich $\Omega(x)$.

Die Anwendung des Cauchyschen Integralsatzes auf das Rechteck mit den Ecken $N+\frac{1}{2} \pm i$, $-\left(N+\frac{1}{2}\right) \pm i$, wo $N$ eine positive ganze Zahl ist, ergibt also bei Integration im positiven Sinne
\[\int \frac{e^{-\pi x s^2-2\pi\alpha x s}}{e^{2\pi i s}-1}\, ds = \sum\limits_{n=-N}^{N} e^{-n^2\pi x-2n\pi\alpha x}.\]
Die rechte Seite konvergiert für $N = \infty$ gegen $\Omega(x)$. Ich behaupte, daß die Integrale über die senkrechten Rechtecksseiten jedes einzeln den Limes $0$ haben und daß über jede horizontale Seite einzeln vom Unendlichen ins Unendliche integriert werden kann. In der Tat hat erstens jede der senkrechten Strecken die Länge $2$, und wegen
\[\begin{aligned} e^{2\pi i s} &= e^{\pm 2\pi i\left(N+\frac{1}{2}\right)} e^{-2\pi t} \\ &= -e^{-2\pi t} \end{aligned}\]
ist auf jeder senkrechten Strecke $\left(s = \pm\left(N+\frac{1}{2}\right)+ti, \; -1 \leq t \leq 1\right)$
\[\begin{aligned} \left|\frac{e^{-\pi x s^2-2\pi\alpha x s}}{e^{2\pi i s}-1}\right| &= \frac{e^{-\pi x \Re\left\{\left(\pm\left(N+\frac{1}{2}\right)+ti\right)^2\right\} \mp 2\pi\alpha x\left(N+\frac{1}{2}\right)}}{1+e^{-2\pi t}} \\ &< e^{-\pi x\left(N+\frac{1}{2}\right)^2+\pi x t^2+2\pi|\alpha|x\left(N+\frac{1}{2}\right)} \\ &< e^{-\pi x N^2+\pi x+2\pi|\alpha|x\left(N+\frac{1}{2}\right)}, \end{aligned}\]
was unabhängig von $t$ ist und für $N = \infty$ zu $0$ strebt, so daß der Integrand gleichmäßig gegen Null konvergiert, also die senkrechten Integrale gegen Null konvergieren. Zweitens ist das Integral über die Geraden $t = \pm 1$ von $\sigma = -\infty$ bis $\sigma = \infty$ konvergent (sogar absolut), weil dort
\[\left|\frac{e^{-\pi x s^2-2\pi\alpha x s}}{e^{2\pi i s}-1}\right| \left\{ \begin{aligned}{}&\leq \frac{e^{-\pi x\sigma^2+\pi x+2\pi|\alpha|x|\sigma|}}{1-e^{-2\pi}} \text{ für } t = 1, \\ &\leq \frac{e^{-\pi x\sigma^2+\pi x+2\pi|\alpha|x|\sigma|}}{e^{2\pi}-1} \text{ für } t = -1 \end{aligned} \right.\]
ist. Daher ergibt sich bei geraden Wegen
\FA{69-4}\[\Omega(x) = \int\limits_{-\infty-i}^{\infty-i} \frac{e^{-\pi x s^2-2\pi\alpha x s}}{e^{2\pi i s}-1}\, ds - \int\limits_{-\infty+i}^{\infty+i} \frac{e^{-\pi x s^2-2\pi\alpha x s}}{e^{2\pi i s}-1}\, ds. \tag{4}\]

\Pg{279}Im ersten Integral ist
\[\begin{aligned} \left|e^{2\pi is}\right| &= e^{2\pi} \\ &> 1, \end{aligned}\]
also
\[\begin{aligned} \frac{1}{e^{2\pi is}-1} &= \sum\limits_{n=-1}^{-\infty} e^{2n\pi is}, \\ \frac{e^{-\pi xs^2-2\pi\alpha xs}}{e^{2\pi is}-1} &= \sum\limits_{n=-1}^{-\infty} e^{-\pi xs^2-2\pi\alpha xs+2n\pi is}. \end{aligned}\]
Die gliedweise Integration dieser geometrischen Reihe über die unendliche Gerade ist gestattet, da die Summe der absoluten Beträge
\[\begin{aligned} \sum\limits_{n=-1}^{-\infty} \left|e^{-\pi xs^2-2\pi\alpha xs}\right| e^{2n\pi} &= \frac{\left|e^{-\pi xs^2-2\pi\alpha xs}\right|}{e^{2\pi}-1} \\ &\leq \frac{e^{-\pi x\sigma^2+\pi x+2\pi|\alpha|x|\sigma|}}{e^{2\pi}-1} \end{aligned}\]
ist, also von $\sigma = -\infty$ bis $\sigma = \infty$ integriert werden kann. Also ist
\[\int\limits_{-\infty-i}^{\infty-i} \frac{e^{-\pi xs^2-2\pi\alpha xs}}{e^{2\pi is}-1}\,ds = \sum\limits_{n=-1}^{-\infty} \int\limits_{-\infty-i}^{\infty-i} e^{-\pi xs^2-2\pi(\alpha x-ni)s}\,ds.\]

Ebenso ergibt sich für das zweite Integral in \FR{69-4}{(4)}, da dort
\[\begin{aligned} \left|e^{2\pi is}\right| &= e^{-2\pi} \\ &< 1, \end{aligned}\]
also
\[\frac{1}{e^{2\pi is}-1} = -\sum\limits_{n=0}^{\infty} e^{2n\pi is}\]
ist,
\[\int\limits_{-\infty+i}^{\infty+i} \frac{e^{-\pi xs^2-2\pi\alpha xs}}{e^{2\pi is}-1}\,ds = -\sum\limits_{n=0}^{\infty} \int\limits_{-\infty+i}^{\infty+i} e^{-\pi xs^2-2\pi(\alpha x-ni)s}\,ds.\]

Zusammengefaßt ist also
\[\Omega(x) = \sum\limits_{n=-\infty}^{\infty} \int\limits_{-\infty\pm i}^{\infty\pm i} e^{-\pi xs^2-2\pi(\alpha x-ni)s}\,ds,\]
wo für $n < 0$ das untere, für $n \geq 0$ das obere Zeichen gilt, also
\FA{69-5}\[\Omega(x) = \sum\limits_{n=-\infty}^{\infty} e^{\pi x\left(\alpha-\frac{ni}{x}\right)^2} \int\limits_{-\infty\pm i}^{\infty\pm i} e^{-\pi x\left(s+\alpha-\frac{ni}{x}\right)^2}\,ds. \tag{5}\]

\Pg{280}Ich behaupte, daß alle in \FR{69-5}{(5)} auftretenden Integrale denselben Wert haben. In der Tat hat jedes,
\[s+\alpha-\frac{ni}{x} = u\]
gesetzt, die Gestalt
\FA{69-6}\[\int e^{-\pi xu^2}\,du, \tag{6}\]
wo $u$ eine horizontale unendliche Gerade der $u$-Ebene von links nach rechts durchläuft. Das Integral \FR{69-6}{(6)} ist von der Ordinate dieser Geraden unabhängig; denn, wenn der Cauchysche Satz auf das Rechteck mit den Ecken $\pm w+t_1i$, $\pm w+t_2i$ angewendet wird, wo $w > 0$ ist, so hat bei festen $t_1$, $t_2$, wenn $w$ unendlich wird, der Integrand auf jeder der beiden senkrechten Rechtecksseiten mit den Abszissen $\pm w$ von endlicher Länge $(|t_1-t_2|)$ gleichmäßig für $w = \infty$ den Limes $0$, wegen
\[\begin{aligned} \left|e^{-\pi x(\pm w+ti)^2}\right| &= e^{-\pi xw^2+\pi xt^2} \\ &\leq e^{-\pi xw^2+\pi x(\text{Max.}(|t_1|,\,|t_2|))^2}. \end{aligned}\]
Also ist jedes der unendlich vielen Integrale in \FR{69-5}{(5)} gleich dem reellen Integral
\[\begin{aligned} \int\limits_{-\infty}^{\infty} e^{-\pi xu^2}\,du &= \frac{1}{\sqrt{\pi x}} \int\limits_{-\infty}^{\infty} e^{-v^2}\,dv \\ &= \frac{2}{\sqrt{\pi x}} \int\limits_{0}^{\infty} e^{-v^2}\,dv \\ &= \frac{1}{\sqrt{\pi x}} \int\limits_{0}^{\infty} e^{-z} z^{-\frac{1}{2}}\,dz \\ &= \frac{1}{\sqrt{\pi x}}\,\Gamma(\tfrac{1}{2}) \\ &= \frac{1}{\sqrt{x}}. \end{aligned}\]
\FR{69-5}{(5)} liefert also
\[\begin{aligned} \Omega(x) &= \frac{1}{\sqrt{x}} \sum\limits_{n=-\infty}^{\infty} e^{\pi x\left(\alpha-\frac{ni}{x}\right)^2} \\ &= \frac{1}{\sqrt{x}}\,e^{\pi\alpha^2x} \sum\limits_{n=-\infty}^{\infty} e^{-n^2\frac{\pi}{x}-2n\pi i\alpha}, \end{aligned}\]
womit \FR{69-3}{(3)}, also \FR{69-2}{(2)} und \FR{69-1}{(1)} bewiesen sind.

\Sect{70}{\Pg{281}§~70.\SourceMark{70}}{Beweis der Funktionalgleichung der Zetafunktion.}{§ 70. Beweis der Funktionalgleichung der Zetafunktion.}

\textbf{Satz:} {\itshape Es ist
\[\frac{s(s-1)}{2}\,\Gamma\left(\frac{s}{2}\right)\pi^{-\frac{s}{2}}\zeta(s) = \xi(s)\]
eine ganze transzendente Funktion und genügt der Funktionalgleichung
\[\xi(1-s) = \xi(s).\]
\par}

\textbf{Beweis:} Für reelle $s > 0$ ist
\[\Gamma(s) = \int\limits_{0}^{\infty} e^{-y}y^{s-1}\,dy,\]
also, wenn $n$ positiv ist,
\FA{70-1}\[\begin{aligned} \Gamma\left(\frac{s}{2}\right) &= \int\limits_{0}^{\infty} e^{-y}y^{\frac{s}{2}-1}\,dy \\ &= \int\limits_{0}^{\infty} e^{-n^2\pi x}(n^2\pi x)^{\frac{s}{2}-1}n^2\pi\,dx, \\ \frac{1}{n^s}\,\Gamma\left(\frac{s}{2}\right)\pi^{-\frac{s}{2}} &= \int\limits_{0}^{\infty} e^{-n^2\pi x}x^{\frac{s}{2}-1}\,dx. \end{aligned} \tag{1}\]
Wenn $s > 1$ ist, ist die Summe der linken Seite von \FR{70-1}{(1)} über $n = 1, 2, \cdots$ konvergent, also auch die Summe der rechten Seite. Da alle Elemente positiv sind, darf rechts die Summation mit der Integration vertauscht werden, und es ergibt sich für $s > 1$
\[\Gamma\left(\frac{s}{2}\right)\pi^{-\frac{s}{2}}\zeta(s) = \int\limits_{0}^{\infty} x^{\frac{s}{2}-1} \sum\limits_{n=1}^{\infty} e^{-n^2\pi x}\,dx,\]
also, wenn
\[\sum\limits_{n=1}^{\infty} e^{-n^2\pi x} = \omega(x)\]
gesetzt wird,
\[\begin{aligned} \Gamma\left(\frac{s}{2}\right)\pi^{-\frac{s}{2}}\zeta(s) &= \int\limits_{0}^{\infty} x^{\frac{s}{2}-1}\omega(x)\,dx \\ &= \int\limits_{0}^{1} x^{\frac{s}{2}-1}\omega(x)\,dx + \int\limits_{1}^{\infty} x^{\frac{s}{2}-1}\omega(x)\,dx. \end{aligned}\]
\Pg{282}Nun ist nach der Formel \FR{69-1}{(1)} des \Go{\Here-s-69}{vorigen Paragraphen} für $x > 0$
\[\begin{aligned} 1+2\omega(x) &= \frac{1}{\sqrt{x}}\left(1+2\omega\left(\frac{1}{x}\right)\right), \\ \omega(x) &= \frac{1}{\sqrt{x}}\,\omega\left(\frac{1}{x}\right)-\frac{1}{2}+\frac{1}{2\sqrt{x}}, \end{aligned}\]
also, wenn dies in $\int\limits_{0}^{1}$ eingeführt wird,
\[\Gamma\left(\frac{s}{2}\right)\pi^{-\frac{s}{2}}\zeta(s) = \int\limits_{0}^{1} x^{\frac{s}{2}-1}\left(\frac{1}{\sqrt{x}}\,\omega\left(\frac{1}{x}\right)-\frac{1}{2}+\frac{1}{2\sqrt{x}}\right)dx + \int\limits_{1}^{\infty} x^{\frac{s}{2}-1}\omega(x)\,dx,\]
folglich, da die Integrale
\[\begin{aligned} \int\limits_{0}^{1} x^{\frac{s}{2}-1}\,dx &= \frac{1}{\frac{s}{2}} \\ &= \frac{2}{s} \end{aligned}\]
und
\[\begin{aligned} \int\limits_{0}^{1} x^{\frac{s}{2}-1}\frac{1}{\sqrt{x}}\,dx &= \frac{1}{\frac{s}{2}-\frac{1}{2}} \\ &= \frac{2}{s-1} \end{aligned}\]
existieren,
\FA{70-2}\[\begin{aligned} \Gamma\left(\frac{s}{2}\right)\pi^{-\frac{s}{2}}\zeta(s) &= -\frac{1}{s}+\frac{1}{s-1}+\int\limits_{0}^{1} x^{\frac{s}{2}-\frac{3}{2}}\omega\left(\frac{1}{x}\right)dx + \int\limits_{1}^{\infty} x^{\frac{s}{2}-1}\omega(x)\,dx \\ &= \frac{1}{s(s-1)}+\int\limits_{\infty}^{1} \left(\frac{1}{x}\right)^{\frac{s}{2}-\frac{3}{2}}\omega(x)\left(-\frac{dx}{x^2}\right) + \int\limits_{1}^{\infty} x^{\frac{s}{2}-1}\omega(x)\,dx, \\ \Gamma\left(\frac{s}{2}\right)\pi^{-\frac{s}{2}}\zeta(s)-\frac{1}{s(s-1)} &= \int\limits_{1}^{\infty} \left(x^{\frac{1-s}{2}-1}+x^{\frac{s}{2}-1}\right)\omega(x)\,dx. \end{aligned} \tag{2}\]

Dies gilt für reelle $s > 1$. Ich behaupte nun, daß die rechte Seite von \FR{70-2}{(2)} für alle komplexen $s$ konvergiert und eine ganze transzendente Funktion darstellt; damit ist dann zunächst u. a. die Fortsetzbarkeit von $\zeta(s)$ in der ganzen Ebene von neuem bewiesen.

Zunächst ist klar, daß für jedes feste endliche $\eta > 1$ das Integral
\FA{70-3}\[\int\limits_{1}^{\eta} \left(x^{\frac{1-s}{2}-1}+x^{\frac{s}{2}-1}\right)\omega(x)\,dx \tag{3}\]
\Pg{283}eine ganze transzendente Funktion von $s$ ist; denn es ist der Integrand die ganze Funktion
\[\begin{aligned} \left(x^{\frac{1-s}{2}-1} + x^{\frac{s}{2}-1}\right)\omega(x) &= e^{-\frac{s}{2}\log x}\, x^{-\frac{1}{2}}\omega(x) + e^{\frac{s}{2}\log x}\, x^{-1}\omega(x) \\ &= \sum\limits_{n=0}^{\infty} \frac{s^n}{n!}\left\{(-\tfrac{1}{2}\log x)^n x^{-\frac{1}{2}}\omega(x) + (\tfrac{1}{2}\log x)^n x^{-1}\omega(x)\right\}, \end{aligned}\]
und die Integration nach $x$, welche (wegen der gleichmäßigen Konvergenz für $1 \leq x \leq \eta$) gliedweise gestattet ist, ergibt als Koeffizienten von $s^n$
\[\frac{1}{n!}\int\limits_{1}^{\eta}\left\{(-\tfrac{1}{2}\log x)^n x^{-\frac{1}{2}}\omega(x) + (\tfrac{1}{2}\log x)^n x^{-1}\omega(x)\right\}dx,\]
was, wenn $A$ eine obere Schranke für $\omega(x)$ im Intervall $(1 \cdots \eta)$ bezeichnet, absolut genommen
\[< \frac{2\eta A(\log \eta)^n}{n!}\]
ist, also absolut kleiner als der Koeffizient einer beständig konvergenten Potenzreihe.

Andererseits ist in jedem endlichen Gebiet der $s$-Ebene das Integral in \FR{70-2}{(2)} die gleichmäßige Grenze des Integrals \FR{70-3}{(3)} für $\eta = \infty$, da ja in jenem endlichen Gebiet für alle $x \geq 1$
\[\begin{aligned} \left| x^{\frac{1-s}{2}-1} + x^{\frac{s}{2}-1} \right| &\leq x^{-\frac{\sigma}{2}} + x^{\frac{\sigma}{2}} \\ &< 2x^a \end{aligned}\]
($a$ konstant) ist und
\[\int\limits_{1}^{\infty} 2x^a \omega(x)\,dx\]
wegen
\[\begin{aligned} \omega(x) &< \sum\limits_{n=1}^{\infty} e^{-n\pi x} \\ &= \frac{1}{e^{\pi x} - 1} \end{aligned}\]
konvergiert.

Daher ist die rechte Seite von \FR{70-2}{(2)} eine ganze Funktion von $s$, also auch die linke Seite
\FA{70-4}\[\Gamma\left(\frac{s}{2}\right)\pi^{-\frac{s}{2}}\zeta(s) - \frac{1}{s(s-1)}; \tag{4}\]
\Pg{284}da nun die rechte Seite von \FR{70-2}{(2)} ersichtlich ungeändert bleibt, wenn $s$ durch $1 - s$ ersetzt wird, so gilt dies auch von der Funktion \FR{70-4}{(4)}, also, da
\[s(s-1) = -s(1-s)\]
die gleiche Eigenschaft hat, von der ganzen Funktion
\[\frac{s(s-1)}{2}\Gamma\left(\frac{s}{2}\right)\pi^{-\frac{s}{2}}\zeta(s) = \xi(s),\]
womit der Satz bewiesen ist.

Was bedeutet er für $\zeta(s)$? Zunächst, daß $\zeta(s)$ meromorph in der ganzen Ebene ist und der Funktionalgleichung
\FA{70-5}\[\Gamma\left(\frac{s}{2}\right)\pi^{-\frac{s}{2}}\zeta(s) = \Gamma\left(\frac{1-s}{2}\right)\pi^{-\frac{1-s}{2}}\zeta(1-s) \tag{5}\]
genügt. Ferner, da
\[\begin{aligned} (s-1)\zeta(s) &= \frac{1}{\frac{s}{2}\Gamma\left(\frac{s}{2}\right)}\pi^{\frac{s}{2}}\xi(s) \\ &= \frac{1}{\Gamma\left(\frac{s}{2}+1\right)}\pi^{\frac{s}{2}}\xi(s) \end{aligned}\]
ist und
\[\frac{1}{\Gamma\left(\frac{s}{2}+1\right)}\pi^{\frac{s}{2}}\]
eine ganze Funktion ist, daß
\[(s-1)\zeta(s)\]
ganz ist.

Weiter: $\zeta(s)$ verschwindet bekanntlich nicht für $\sigma > 1$, die rechte Seite von \FR{70-5}{(5)} also nicht für $\sigma < 0$, da die Gammafunktion nirgends verschwindet; also verschwindet auch die linke Seite nicht für $\sigma < 0$. Dort hat $\Gamma\left(\frac{s}{2}\right)$ die Pole erster Ordnung $s = -2,\ -4,\ \cdots$, allgemein $-2q$ ($q$ positiv-ganz). Das sind also Nullstellen erster Ordnung von $\zeta(s)$, und $\zeta(s)$ hat, da die linke Seite von \FR{70-5}{(5)} nicht verschwindet, sonst keine Nullstelle in der Halbebene $\sigma < 0$. Außer den Nullstellen $-2q$ gehören daher alle etwa vorhandenen Nullstellen von $\zeta(s)$ dem Streifen
\[0 \leq \sigma \leq 1\]
an. Der Punkt $s = 0$ ist keine Nullstelle, da sonst die linke Seite von \FR{70-5}{(5)} dort regulär wäre, was für die rechte Seite nicht zutrifft.

\Pg{285}Übrigens wissen wir aus \Go{\Here-s-45}{§~45}, daß für jede Nullstelle
\[\sigma < 1\]
ist; die Funktionalgleichung \FR{70-5}{(5)} lehrt also, daß für jede von den Nullstellen $-2q$ verschiedene Nullstelle
\[0 < \sigma < 1\]
ist. Doch ist diese Kenntnis für die nächstfolgenden Betrachtungen ohne Nutzen.

Ich erwähne noch, daß für $0 < s < 1$ wegen
\[\begin{aligned} \zeta(s) &= 1 + \frac{1}{s-1} - s\sum\limits_{n=1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}} \\ &= -\frac{s}{1-s} - s\sum\limits_{n=1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}} \end{aligned}\]
oder auch wegen
\[\begin{aligned} (1 - 2^{1-s})\zeta(s) &= 1 - \frac{1}{2^s} + \frac{1}{3^s} - \cdots \\ &> 0 \end{aligned}\]
die Funktion $\zeta(s)$ negativ, also
\[\zeta(s) \neq 0\]
ist. Die etwaigen Nullstellen des Streifens gehören also dem Inneren der oberen oder unteren Halbebene an.

Die Funktionalgleichung \FR{70-5}{(5)} läßt sich auf Grund bekannter Eigenschaften der Gammafunktion in eine bestimmte andere Form überführen:

\textbf{Satz:} {\itshape Es ist
\[\zeta(1-s) = \frac{2}{(2\pi)^s}\cos\frac{s\pi}{2}\Gamma(s)\zeta(s).\]
\par}

\textbf{Beweis:} Bekanntlich ist
\[\Gamma(s)\Gamma(1-s) = \frac{\pi}{\sin \pi s}\]
und
\[\Gamma(s)\Gamma(s+\tfrac{1}{2}) = 2\sqrt{\pi} \cdot 2^{-2s}\Gamma(2s);\]
also ergibt sich aus \FR{70-5}{(5)}
\[\begin{aligned} \zeta(1-s) &= \frac{\Gamma\left(\frac{s}{2}\right)}{\Gamma\left(\frac{1-s}{2}\right)}\pi^{\frac{1}{2}-s}\zeta(s) \\ &= \Gamma\left(\frac{s}{2}\right)\Gamma\left(\frac{1+s}{2}\right)\frac{\sin\left(\pi\frac{1-s}{2}\right)}{\pi}\pi^{\frac{1}{2}-s}\zeta(s) \end{aligned}\]
\Pg{286}
\[\begin{aligned}{}&= 2\sqrt{\pi} \cdot 2^{-s}\Gamma(s)\frac{\cos\frac{s\pi}{2}}{\pi}\pi^{\frac{1}{2}-s}\zeta(s) \\ &= \frac{2}{(2\pi)^s}\cos\frac{s\pi}{2}\Gamma(s)\zeta(s). \end{aligned}\]

Mit Hilfe dieser Funktionalgleichung will ich den Wert von $\zeta(s)$ für negative ganze $s$ bestimmen, von dem wir übrigens schon aus \Go{\Here-s-68}{§~68} wissen, daß er rational ist. Für gerades negatives $s$ hatten wir schon oben Null gefunden; für $s = -(2q-1)$, wo $q$ ganz und $q \geq 1$ ist, ergibt sich
\[\begin{aligned} \zeta(-(2q-1)) &= \zeta(1-2q) \\ &= \frac{2}{(2\pi)^{2q}}\cos q\pi\,\Gamma(2q)\zeta(2q) \\ &= \frac{2}{(2\pi)^{2q}}(-1)^q(2q-1)!\sum\limits_{n=1}^{\infty}\frac{1}{n^{2q}}. \end{aligned}\]

Nun ist bekanntlich, wie z. B. aus
\[\begin{aligned} \sin s &= s\prod\limits_{n=1}^{\infty}\left(1 - \frac{s^2}{\pi^2 n^2}\right), \\ \operatorname{ctg} s &= \frac{\frac{d}{ds}\sin s}{\sin s} \\ &= \frac{1}{s} + \sum\limits_{n=1}^{\infty}\frac{\frac{-2s}{\pi^2 n^2}}{1 - \frac{s^2}{\pi^2 n^2}} \\ &= \frac{1}{s} - 2s\sum\limits_{n=1}^{\infty}\frac{1}{\pi^2 n^2 - s^2} \\ &= \frac{1}{s} - 2s\sum\limits_{n=1}^{\infty}\frac{1}{\pi^2 n^2}\,\frac{1}{1 - \frac{s^2}{\pi^2 n^2}} \\ &= \frac{1}{s} - 2s\sum\limits_{n=1}^{\infty}\sum\limits_{q=1}^{\infty}\frac{s^{2(q-1)}}{(\pi^2 n^2)^q} \qquad (0 < |s| < \pi) \\ &= \frac{1}{s} - 2s\sum\limits_{q=1}^{\infty}\frac{s^{2(q-1)}}{\pi^{2q}}\sum\limits_{n=1}^{\infty}\frac{1}{n^{2q}} \end{aligned}\]
in Verbindung mit \Pg{287}
\[\begin{aligned} \operatorname{ctg} s &= \frac{1 - \frac{s^2}{2!} + \cdots}{s - \frac{s^3}{3!} + \cdots} \\ &= \frac{1}{s} + A_1 s + A_3 s^3 + \cdots \qquad (0 < |s| < \pi) \end{aligned}\]
durch Koeffizientenvergleichung folgt,
\[\frac{1}{\pi^{2q}} \sum\limits_{n=1}^{\infty} \frac{1}{n^{2q}}\]
eine rationale Zahl, welche mit
\[\frac{2^{2q-1} B_q}{(2q)!}\]
bezeichnet zu werden pflegt, wo $B_q$ die $q$te Bernoullische Zahl heißt; daher ist
\[\begin{aligned} \zeta(-(2q-1)) &= \frac{2}{2^{2q}} (-1)^q (2q-1)! \frac{2^{2q-1} B_q}{(2q)!} \\ &= \frac{(-1)^q B_q}{2q}, \end{aligned}\]
d. h.
\[\begin{aligned} \zeta(-1) &= \frac{-\frac{1}{6}}{2} \\ &= -\frac{1}{12}, \\ \zeta(-3) &= \frac{\frac{1}{30}}{4} \\ &= \frac{1}{120}, \\ \zeta(-5) &= \frac{-\frac{1}{42}}{6} \\ &= -\frac{1}{252}, \\ \zeta(-7) &= \frac{\frac{1}{30}}{8} \\ &= \frac{1}{240} \end{aligned}\]
usw.

\Sect{71}{§~71.\SourceMark{71}}{Einführung der Funktion $\Xi(z)$.}{§ 71. Einführung der Funktion Ξ(z).}

Wird in der ganzen Funktion $\xi(s)$ statt $s$ eine neue komplexe Variable $z$ durch die Gleichung
\[s = \frac{1}{2} + zi\]
\Pg{288}eingeführt und
\[\begin{aligned} \xi(s) &= \xi(\frac{1}{2} + zi) \\ &= \Xi(z) \end{aligned}\]
gesetzt, so geht wegen
\[\begin{aligned} \xi(1-s) &= \xi(\frac{1}{2} - zi) \\ &= \Xi(-z) \end{aligned}\]
die Funktionalgleichung
\[\xi(1-s) = \xi(s)\]
in
\[\Xi(-z) = \Xi(z)\]
über, d. h. $\Xi(z)$ ist eine gerade ganze Funktion
\[\Xi(z) = \sum\limits_{n=0}^{\infty} a_n z^{2n}.\]

Was wissen wir über die Nullstellen von $\xi(s)$, d. h. von $\Xi(z)$? Wegen
\[\frac{s(s-1)}{2} \Gamma\left(\frac{s}{2}\right) \pi^{-\frac{s}{2}} \zeta(s) = \xi(s)\]
ist jede Nullstelle von $\xi(s)$ Nullstelle eines Faktors links. $\Gamma\left(\frac{s}{2}\right) \pi^{-\frac{s}{2}}$ hat keine Nullstelle; weder $s = 0$ noch $s = 1$ ist eine Nullstelle von $\xi(s)$, da $\Gamma\left(\frac{s}{2}\right)$ bzw. $\zeta(s)$ dort einen Pol hat; die negativen Nullstellen (erster Ordnung) $-2q$ von $\zeta(s)$ auch nicht, da $\Gamma\left(\frac{s}{2}\right)$ dort einen Pol hat. Resultat: Die Nullstellen von $\xi(s)$ sind identisch mit den dem Streifen $0 \leq \sigma \leq 1$ angehörigen, übrigens nicht reellen und nicht auf dem Rande des Streifens gelegenen Nullstellen von $\zeta(s)$; natürlich tritt jede mehrfache Nullstelle in derselben Vielfachheit bei beiden Funktionen auf. Insbesondere ist
\[\xi(\frac{1}{2}) \neq 0,\]
d. h.
\[a_0 = \Xi(0) \neq 0.\]

$\Xi(z)$ hat also nur nicht rein imaginäre Nullstellen $z_0$, deren imaginärer Teil zwischen $-\frac{1}{2}$ und $\frac{1}{2}$ liegt (sogar exkl. der Grenzen), und die Nullstellen $s_0$ von $\zeta(s)$ im Streifen $0 \leq \sigma \leq 1$ sind eben die Punkte
\[s_0 = \frac{1}{2} + z_0 i.\]

Ob es nun wirklich Nullstellen von $\Xi(z)$, d. h. nicht negative Nullstellen von $\zeta(s)$ gibt, werden wir bald entscheiden.

\Pg{289}Vorläufig begnügen wir uns damit, festzustellen, daß $\Xi(z)$, d. h. $\xi(s)$, jedenfalls nicht konstant und auch keine ganze rationale Funktion ist. Denn in diesem Falle wäre für ein gewisses $m$ bei positivem $s$
\[\lim\limits_{s=\infty} \frac{\xi(s)}{s^m} = 0;\]
es ist aber für $s > 1$
\[\begin{aligned} \xi(s) &= \frac{s(s-1)}{2} \Gamma\left(\frac{s}{2}\right) \pi^{-\frac{s}{2}} \zeta(s) \\ &> \frac{s(s-1)}{2} \int\limits_0^{\infty} e^{-u} u^{\frac{s}{2}-1} du \cdot \pi^{-\frac{s}{2}} \cdot 1 \\ &> \frac{s(s-1)}{2} \int\limits_s^{\infty} e^{-u} u^{\frac{s}{2}-1} du \cdot \pi^{-\frac{s}{2}} \\ &> \frac{s(s-1)}{2} s^{\frac{s}{2}-1} \int\limits_s^{\infty} e^{-u} du \cdot \pi^{-\frac{s}{2}} \\ &= \frac{s-1}{2} s^{\frac{s}{2}} e^{-s} \pi^{-\frac{s}{2}} \\ &= e^{\log(s-1) - \log 2 + \frac{s}{2} \log s - s - \frac{s}{2} \log \pi}, \end{aligned}\]
was $s^m$ von einer gewissen Stelle an übertrifft.

In
\[\Xi(z) = \sum\limits_{n=0}^{\infty} a_n z^{2n}\]
sind also unendlich viele $a_n$ von Null verschieden; wird noch
\[z^2 = x\]
gesetzt, so geht $\Xi(z)$ in eine ganze, nicht rationale Funktion von $x$ über:
\[\begin{aligned} \Xi(z) &= g(x) \\ &= \sum\limits_{n=0}^{\infty} a_n x^n. \end{aligned}\]

Ich bemerke noch, daß die $a_n$ sämtlich reell sind. In der Tat ist
\[\xi(s) = \xi(1-s),\]
also speziell für reelles $v$
\[\xi(\frac{1}{2} + vi) = \xi(\frac{1}{2} - vi);\]
da andererseits $\xi(\frac{1}{2} + vi)$ zu $\xi(\frac{1}{2} - vi)$ konjugiert ist, ist $\xi(\frac{1}{2} + vi)$ reell, folglich $\Xi(z)$ für reelle $z$ reell.

\Sect{72}{\Pg{290}§~72.\SourceMark{72}}{Anderer Beweis der Fortsetzbarkeit der Zetafunktion über die ganze Ebene und der Funktionalgleichung.}{§ 72. Anderer Beweis der Fortsetzbarkeit der Zetafunktion über die ganze Ebene und der Funktionalgleichung.}

Im allgemeinen gebe ich für alle auftretenden Sätze nur einen Beweis und werde z. B. für den Primzahlsatz sowohl den Hadamardschen als auch den de la Vallée Poussinschen Beweis unerwähnt lassen; aber wegen der Wichtigkeit der beiden Grundeigenschaften der Zetafunktion und wegen der Einfachheit des Folgenden will ich hier noch je einen anderen Beweis derselben angeben; namentlich der für die Funktionalgleichung ist sehr interessant, weil er zwar länger, aber durch Vermeidung der \Example{140}Thetaformel elementarer ist als der im \Go{\Here-s-70}{§~70} gegebene.

\RunIn{Anderer Beweis der Fortsetzbarkeit:} Für $s > 0$, $n > 0$ ist
\[\begin{aligned} \Gamma(s) &= \int\limits_0^{\infty} e^{-x} x^{s-1} dx \\ &= \int\limits_0^{\infty} e^{-nx} (nx)^{s-1} n dx, \\ \frac{1}{n^s} &= \frac{1}{\Gamma(s)} \int\limits_0^{\infty} e^{-nx} x^{s-1} dx, \end{aligned}\]
also für $s > 1$ bei Summation über $n$, da alle Elemente positiv sind,
\FA{72-1}\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{1}{n^s} &= \frac{1}{\Gamma(s)} \int\limits_0^{\infty} x^{s-1} \sum\limits_{n=1}^{\infty} e^{-nx} dx, \\ \zeta(s) &= \frac{1}{\Gamma(s)} \int\limits_0^{\infty} \frac{x^{s-1}}{e^x - 1} dx. \end{aligned} \tag{1}\]

Das Integral konvergiert offenbar in jedem endlichen Gebiet der Halbebene $\sigma > 1$ gleichmäßig; das Integral stellt also, da
\[\int\limits_0^{\eta} \frac{x^{s-1}}{e^x - 1} dx \qquad (\eta > 0)\]
offenbar für $\sigma > 1$ regulär ist, eine für $\sigma > 1$ reguläre Funktion dar. $\frac{1}{\Gamma(s)}$ ist eine ganze Funktion; also ist \FR{72-1}{(1)} für $\sigma > 1$ gültig\footnote{Was auch direkt festgestellt werden kann, wenn man die Integralgestalt der Gammafunktion auch für komplexe $s$ der Halbebene $\sigma > 1$ verwendet.}. Um $\zeta(s)$ fortzusetzen, ist es nur nötig, die für $\sigma > 1$ durch \Pg{291}
\[\int\limits_0^\infty \frac{x^{s-1}}{e^x-1}dx\]
definierte Funktion fortzusetzen. (Natürlich soll herauskommen, daß diese Funktion in der ganzen Ebene meromorph ist und in jedem von $1, 0, -1, -3, -5, \cdots$ verschiedenen Punkte regulär ist.)

Für $\sigma > 1$ ist
\[\int\limits_0^\infty \frac{x^{s-1}}{e^x-1}dx = \int\limits_0^1 \frac{x^{s-1}}{e^x-1}dx + \int\limits_1^\infty \frac{x^{s-1}}{e^x-1}dx.\]

Hierin konvergiert offenbar
\FA{72-2}\[\int\limits_1^\infty \frac{x^{s-1}}{e^x-1}dx \tag{2}\]
für alle $s$ und ist in jedem endlichen Gebiet die gleichmäßige Grenze der ganzen Funktion
\[\int\limits_1^\eta \frac{x^{s-1}}{e^x-1}dx\]
für $\eta = \infty$. \FR{72-2}{(2)} stellt also eine ganze Funktion dar.

Nun ist für $0 < |x| < 2\pi$
\[\frac{1}{e^x-1}\]
eine reguläre analytische Funktion von $x$, die für $x = 0$ einen Pol erster Ordnung hat. Daher ist für $0 < |x| < 2\pi$
\[\frac{1}{e^x-1} = \frac{c}{x} + c_0 + c_1x + c_2x^2 + \cdots;\]
dies gilt insbesondere für $0 < x \leq 1$ und zwar so, daß die Reihe
\[c_0 + c_1x + c_2x^2 + \cdots\]
für $0 \leq x \leq 1$ gleichmäßig konvergiert. Für $\sigma > 1$ ist also in
\[\int\limits_0^1 \frac{x^{s-1}}{e^x-1}dx = \int\limits_0^1 (cx^{s-2} + c_0x^{s-1} + c_1x^s + c_2x^{s+1} + \cdots)dx\]
gliedweise Integration gestattet, also
\[\int\limits_0^1 \frac{x^{s-1}}{e^x-1}dx = \frac{c}{s-1} + \frac{c_0}{s} + \frac{c_1}{s+1} + \frac{c_2}{s+2} + \cdots.\]

\Pg{292}Hierin ist noch
\[c_0 = -\frac{1}{2},\quad c_2 = c_4 = c_6 = \cdots = 0,\]
da
\[\frac{1}{e^x-1} + \frac{1}{2}\]
eine ungerade Funktion von $x$ ist:
\[\begin{aligned} \frac{1}{e^{-x}-1} + \frac{1}{2} &= \frac{e^x}{1-e^x} + \frac{1}{2} \\ &= -1 + \frac{1}{1-e^x} + \frac{1}{2} \\ &= -\frac{1}{e^x-1} - \frac{1}{2}. \end{aligned}\]
In der Gleichung
\FA{72-3}\[\int\limits_0^1 \frac{x^{s-1}}{e^x-1}dx = \frac{c}{s-1} + \frac{c_0}{s} + \frac{c_1}{s+1} + \frac{c_3}{s+3} + \frac{c_5}{s+5} + \cdots \tag{3}\]
ist nun die rechte Seite in jedem endlichen Gebiet der Ebene gleichmäßig konvergent, wenn aus ihm die Punkte $1, 0, -1, -3, -5, \cdots$, soweit ihm angehörig, herausgenommen werden. Denn es hat ja die Potenzreihe
\[c_0 + c_1x + c_2x^2 + \cdots\]
den Konvergenzradius $2\pi$, so daß
\[\sum\limits_{n=0}^{\infty} |c_n|\]
konvergiert. Also stellt die rechte Seite von \FR{72-3}{(3)} eine in der ganzen Ebene meromorphe Funktion dar, die in jedem von $1, 0, -1, -3, -5, \cdots$ verschiedenen Punkte regulär ist und in jedem dieser Ausnahmepunkte höchstens einen Pol erster Ordnung hat. Die durch
\[\frac{1}{\Gamma(s)}\int\limits_0^1 \frac{x^{s-1}}{e^x-1}dx\]
für $\sigma > 1$ definierte Funktion ist also in der ganzen Ebene mit Ausnahme von $s = 1$ regulär, die durch
\[\frac{1}{\Gamma(s)}\int\limits_0^\infty \frac{x^{s-1}}{e^x-1}dx\]
für $\sigma > 1$ definierte Funktion $\zeta(s)$ also ebenfalls.

\Pg{293}Aus der gefundenen, in der ganzen Ebene gültigen Darstellung
\[\zeta(s) = \frac{1}{\Gamma(s)}\left(\frac{c}{s-1} + \frac{c_0}{s} + \frac{c_1}{s+1} + \frac{c_3}{s+3} + \frac{c_5}{s+5} + \cdots\right) + \frac{1}{\Gamma(s)}\int\limits_1^\infty \frac{x^{s-1}}{e^x-1}dx\]
ergeben sich nochmals die uns schon bekannten Werte von $\zeta(-m)$ für ganzes $m \geq 0$: Bekanntlich ist\footnote{Dies stimmt mit der Bezeichnung $B_q$ im \Go{\Here-s-70}{§~70} bei den Koeffizienten der Reihe
\[\operatorname{ctg} s = \frac{1}{s} - 2s\sum\limits_{q=1}^{\infty} \frac{2^{2q-1}B_q}{(2q)!}s^{2(q-1)} \qquad (0 < |s| < \pi)\]
überein; denn aus dieser Gleichung folgt, $s = -\frac{xi}{2}$ gesetzt, im Gebiet $0 < |x| < 2\pi$
\[\begin{aligned} \operatorname{ctg}\left(-\frac{xi}{2}\right) &= \frac{2i}{x} - \sum\limits_{q=1}^{\infty} \frac{2^{2q}B_q}{(2q)!}\frac{(-xi)^{2q-1}}{2^{2q-1}}, \\ i\frac{e^x+1}{e^x-1} &= \frac{2i}{x} + \sum\limits_{q=1}^{\infty} (-1)^{q-1}\frac{B_q}{(2q)!}2ix^{2q-1}, \\ \frac{1}{e^x-1} &= -\frac{1}{2} + \frac{1}{x} + \sum\limits_{q=1}^{\infty} \frac{(-1)^{q-1}B_q}{(2q)!}x^{2q-1}. \end{aligned}\]
} in
\[\begin{aligned} \frac{1}{e^x-1} &= \frac{c}{x} + \sum\limits_{n=0}^{\infty} c_nx^n \qquad (0 < |x| < 2\pi) \\ c &= 1, \\ c_0 &= -\frac{1}{2} \end{aligned}\]
und für ganzes $q \geq 1$
\[\begin{aligned} c_{2q} &= 0, \\ c_{2q-1} &= (-1)^{q-1}\frac{B_q}{(2q)!}. \end{aligned}\]
Ferner hat $\Gamma(s)$ im Pol $-m$ das Residuum $\frac{(-1)^m}{m!}$, da
\[\begin{aligned} \Gamma(s) &= \frac{\pi}{\Gamma(1-s)\sin \pi s}, \\ \lim\limits_{s=-m}(s+m)\Gamma(s) &= \frac{\pi}{\Gamma(1+m)}\lim\limits_{s=-m}\frac{s+m}{\sin \pi s} \\ &= \frac{(-1)^m}{m!} \end{aligned}\]
\Pg{294}ist. Daher ergibt sich
\[\begin{aligned} \lim\limits_{s=1}(s-1)\zeta(s) &= 1, \\ \zeta(0) &= -\frac{1}{2} \end{aligned}\]
und für ganzes $q \geq 1$
\[\begin{aligned} \zeta(-2q) &= 0, \\ \zeta(-(2q-1)) &= \frac{(2q-1)!}{-1}(-1)^{q-1}\frac{B_q}{(2q)!} \\ &= \frac{(-1)^qB_q}{2q}, \end{aligned}\]
wie wir schon in \Go{\Here-s-70}{§~70} gefunden hatten.

\textbf{Beweis der Funktionalgleichung:} Es ist für $0 < s < 2$
\[\int\limits_0^\infty \frac{x^{s-1}}{1+x^2}dx = \frac{\pi}{2\sin\frac{s\pi}{2}},\]
wie sich folgendermaßen ergibt. Nach einer schon in \Go{\Here-s-70}{§~70} benutzten Formel ist in der ganzen Ebene
\[\begin{aligned} \operatorname{ctg} s &= \frac{1}{s} - 2s\sum\limits_{n=1}^{\infty} \frac{1}{\pi^2n^2-s^2} \\ &= \frac{1}{s} + \sum\limits_{n=1}^{\infty}\left(-\frac{1}{n\pi-s} + \frac{1}{n\pi+s}\right), \end{aligned}\]
also
\[\operatorname{ctg} s = \frac{1}{s} - \frac{1}{\pi-s} + \frac{1}{\pi+s} - \frac{1}{2\pi-s} + \frac{1}{2\pi+s} - \cdots\]
(was natürlich nur noch bedingt konvergiert), folglich
\[\begin{aligned} \operatorname{tg} s &= \operatorname{ctg}\left(\frac{\pi}{2}-s\right) \\ &= \frac{1}{\frac{\pi}{2}-s} - \frac{1}{\frac{\pi}{2}+s} + \frac{1}{3\frac{\pi}{2}-s} - \frac{1}{3\frac{\pi}{2}+s} + \cdots, \\ \frac{\frac{\pi}{2}}{\sin\frac{s\pi}{2}} &= \frac{\pi}{2}\frac{1+\operatorname{tg}^2\frac{s\pi}{4}}{2\operatorname{tg}\frac{s\pi}{4}} \\ &= \frac{\pi}{4}\operatorname{tg}\frac{s\pi}{4} + \frac{\pi}{4}\operatorname{ctg}\frac{s\pi}{4} \\ &= \left(\frac{1}{2-s} - \frac{1}{2+s} + \frac{1}{6-s} - \frac{1}{6+s} + \cdots\right) + \left(\frac{1}{s} - \frac{1}{4-s} + \frac{1}{4+s} - \frac{1}{8-s} + \frac{1}{8+s} - \cdots\right) \\ &= \frac{1}{s} + \frac{1}{2-s} - \frac{1}{2+s} - \frac{1}{4-s} + \frac{1}{4+s} + \frac{1}{6-s} - \frac{1}{6+s} - \frac{1}{8-s} + \frac{1}{8+s} + \cdots. \end{aligned}\]
\Pg{295}Andererseits ist für $0 < s < 2$
\[\int\limits_0^\infty \frac{x^{s-1}}{1+x^2}\,dx\]
offenbar konvergent und
\[\begin{aligned}{}&= \int\limits_0^1 \frac{x^{s-1}}{1+x^2}\,dx + \int\limits_1^\infty \frac{x^{s-1}}{1+x^2}\,dx \\ &= \int\limits_0^1 \frac{x^{s-1}}{1+x^2}\,dx + \int\limits_1^0 \frac{\left(\frac{1}{y}\right)^{s-1}}{1+\frac{1}{y^2}} \left(-\frac{dy}{y^2}\right) \\ &= \int\limits_0^1 \frac{x^{s-1}}{1+x^2}\,dx + \int\limits_0^1 \frac{x^{1-s}}{1+x^2}\,dx \\ &= \int\limits_0^1 (x^{s-1} - x^{s+1} + x^{s+3} - \cdots)\,dx + \int\limits_0^1 (x^{1-s} - x^{3-s} + x^{5-s} - \cdots)\,dx. \end{aligned}\]
Die gliedweise Integration beider Reihen bis 1 hinein ist nach dem Abelschen Stetigkeitssatz über Potenzreihen erlaubt, da die unbestimmt integrierten Reihen
\[\frac{x^s}{s} - \frac{x^{s+2}}{s+2} + \frac{x^{s+4}}{s+4} - \cdots\]
und
\[\frac{x^{2-s}}{2-s} - \frac{x^{4-s}}{4-s} + \frac{x^{6-s}}{6-s} - \cdots\]
abgesehen vom Faktor $x^s$ bzw. $x^{-s}$ gewöhnliche Potenzreihen sind, welche für $x = 1$ konvergieren. Es ergibt sich also
\[\begin{aligned} \int\limits_0^\infty \frac{x^{s-1}}{1+x^2}\,dx &= \left(\frac{1}{s} - \frac{1}{s+2} + \frac{1}{s+4} - \cdots\right) + \left(\frac{1}{2-s} - \frac{1}{4-s} + \frac{1}{6-s} - \cdots\right) \\ &= \frac{1}{s} + \frac{1}{2-s} - \frac{1}{2+s} - \frac{1}{4-s} + \frac{1}{4+s} + \frac{1}{6-s} - \cdots \\ &= \frac{\pi}{2\sin\frac{s\pi}{2}}. \end{aligned}\]

\Pg{296}Nun ist
\[\begin{aligned} \int\limits_0^\infty \frac{x^{s-1}}{1+x^2}\,dx &= \int\limits_\infty^0 \frac{\left(\frac{1}{y}\right)^{s-1}}{1+\frac{1}{y^2}} \left(-\frac{dy}{y^2}\right) \\ &= \int\limits_0^\infty \frac{y^{1-s}}{1+y^2}\,dy, \end{aligned}\]
also für jedes ganzzahlige $n \geq 1$
\[\begin{aligned} \frac{\pi}{2\sin\frac{s\pi}{2}} &= \int\limits_0^\infty \frac{y^{1-s}}{1+y^2}\,dy \\ &= \int\limits_0^\infty \frac{\left(\frac{x}{n}\right)^{1-s}}{1+\left(\frac{x}{n}\right)^2}\,\frac{dx}{n} \\ &= n^s \int\limits_0^\infty \frac{x^{1-s}}{n^2+x^2}\,dx, \\ \frac{1}{n^s} &= \frac{2\sin\frac{s\pi}{2}}{\pi} \int\limits_0^\infty \frac{x^{1-s}}{n^2+x^2}\,dx. \end{aligned}\]
Dies galt für $0 < s < 2$ und liefert für $1 < s < 2$ weiter, da die Summe der linken Seite über $n = 1, 2, \cdots$ konvergiert
\[\begin{aligned} \zeta(s) &= \sum\limits_{n=1}^\infty \frac{1}{n^s} \\ &= \frac{2\sin\frac{s\pi}{2}}{\pi} \sum\limits_{n=1}^\infty \int\limits_0^\infty \frac{x^{1-s}}{n^2+x^2}\,dx. \end{aligned}\]
Diese Gleichung gilt auch im komplexen Streifen $1 < \sigma < 2$, wo ja für ein solches $s = \sigma + ti$ die Summe der Integrale der absoluten Beträge rechts mit der obigen Summe für $s = \sigma$ identisch ist, und es darf wegen der Konvergenz von
\[\sum\limits_{n=1}^\infty \int\limits_0^\infty \left|\frac{x^{1-s}}{n^2+x^2}\right|\,dx\]
\Pg{297}auch die Summation mit der Integration vertauscht werden. Für $1 < \sigma < 2$ ist also
\[\zeta(s) = \frac{2\sin\frac{s\pi}{2}}{\pi} \int\limits_0^\infty x^{1-s} \sum\limits_{n=1}^\infty \frac{1}{n^2+x^2}\,dx.\]

Nun ist bekanntlich\footnote{Dies ist mit der Formel
\[\operatorname{ctg} s = \frac{1}{s} - 2s \sum\limits_{n=1}^\infty \frac{1}{\pi^2 n^2 - s^2}\]
identisch; in dieser braucht nur $s = \pi i x$ gesetzt zu werden.} überall auf dem Integrationsweg
\[\pi\,\frac{e^{2\pi x}+1}{e^{2\pi x}-1} = \frac{1}{x} + 2x \sum\limits_{n=1}^\infty \frac{1}{n^2+x^2},\]
also
\[\sum\limits_{n=1}^\infty \frac{1}{n^2+x^2} = \left(\pi\,\frac{e^{2\pi x}+1}{e^{2\pi x}-1} - \frac{1}{x}\right) \frac{1}{2x},\]
folglich für $1 < \sigma < 2$
\FA{72-4}\[\begin{aligned} \zeta(s) &= \frac{\sin\frac{s\pi}{2}}{\pi} \int\limits_0^\infty \left(\pi\,\frac{e^{2\pi x}+1}{e^{2\pi x}-1} - \frac{1}{x}\right) x^{-s}\,dx \\ &= \frac{\sin\frac{s\pi}{2}}{\pi} \int\limits_0^\infty \left(\pi\,\frac{e^x+1}{e^x-1} - \frac{2\pi}{x}\right) \left(\frac{x}{2\pi}\right)^{-s} \frac{dx}{2\pi} \\ &= (2\pi)^{s-1} \sin\frac{s\pi}{2} \int\limits_0^\infty \left(\frac{e^x+1}{e^x-1} - \frac{2}{x}\right) x^{-s}\,dx \\ &= (2\pi)^{s-1} \sin\frac{s\pi}{2} \left(\int\limits_0^1 \left(\frac{e^x+1}{e^x-1} - \frac{2}{x}\right) x^{-s}\,dx + \int\limits_1^\infty \left(\frac{e^x+1}{e^x-1} - \frac{2}{x}\right) x^{-s}\,dx\right). \end{aligned} \tag{4}\]

Andererseits ist für $\sigma > 1$, wie oben festgestellt wurde,
\FA{72-5}\[\begin{aligned} \zeta(s) &= \frac{1}{\Gamma(s)} \int\limits_0^\infty \frac{x^{s-1}}{e^x-1}\,dx \\ &= \frac{1}{2\Gamma(s)} \left(\int\limits_0^1 \frac{2x^{s-1}}{e^x-1}\,dx + \int\limits_1^\infty \frac{2x^{s-1}}{e^x-1}\,dx\right) \end{aligned} \tag{5}\]
\Pg{298}und für $0 < |x| < 2\pi$
\[\frac{1}{e^x-1} = \frac{1}{x} - \frac{1}{2} + c_1 x + c_3 x^3 + c_5 x^5 + \cdots,\]
also,
\[2c_n = b_n\]
gesetzt,
\FA{72-6}\[\frac{2}{e^x-1} = \frac{2}{x} - 1 + b_1 x + b_3 x^3 + b_5 x^5 + \cdots, \tag{6}\]
\FA{72-7}\[\frac{e^x+1}{e^x-1} - \frac{2}{x} = b_1 x + b_3 x^3 + b_5 x^5 + \cdots, \tag{7}\]
wo
\[|b_1| + |b_3| + |b_5| + \cdots\]
konvergiert.

Für $\sigma < 2$ ist nach \FR{72-7}{(7)} das in \FR{72-4}{(4)} zuerst auftretende Integral
\FA{72-8}\[\begin{aligned} \int\limits_0^1 \left(\frac{e^x+1}{e^x-1} - \frac{2}{x}\right) x^{-s}\,dx &= \int\limits_0^1 \sum\limits_{n=1}^\infty b_{2n-1} x^{2n-1} x^{-s}\,dx \\ &= \sum\limits_{n=1}^\infty \frac{b_{2n-1}}{2n-s}; \end{aligned} \tag{8}\]
für $\sigma > 1$ ist das erste in \FR{72-5}{(5)} auftretende Integral nach \FR{72-6}{(6)}
\FA{72-9}\[\begin{aligned} \int\limits_0^1 \frac{2x^{s-1}}{e^x-1}\,dx &= \int\limits_0^1 \left(\frac{2}{x} - 1 + \sum\limits_{n=1}^\infty b_{2n-1} x^{2n-1}\right) x^{s-1}\,dx \\ &= \frac{2}{s-1} - \frac{1}{s} + \sum\limits_{n=1}^\infty \frac{b_{2n-1}}{s+2n-1}; \end{aligned} \tag{9}\]
ferner ist für $\sigma > 1$ das in \FR{72-4}{(4)} zuletzt auftretende Integral
\FA{72-10}\[\begin{aligned} \int\limits_1^\infty \left(\frac{e^x+1}{e^x-1} - \frac{2}{x}\right) x^{-s}\,dx &= \int\limits_1^\infty \left(\frac{2}{e^x-1} - \frac{2}{x} + 1\right) x^{-s}\,dx \\ &= \int\limits_1^\infty \frac{2x^{-s}}{e^x-1}\,dx - \frac{1}{1-s} - \frac{2}{s}. \end{aligned} \tag{10}\]

Die rechten Seiten von \FR{72-8}{(8)} und \FR{72-9}{(9)} stellen in der ganzen Ebene meromorphe Funktionen dar, das zweite Integral in \FR{72-5}{(5)} und das Integral in \FR{72-10}{(10)} ganze Funktionen; also ergibt sich in der ganzen Ebene (exkl. der Pole) aus \FR{72-4}{(4)}, \FR{72-8}{(8)} und \FR{72-10}{(10)} \Pg{299}
\FA{72-11}\[\zeta(s) = (2\pi)^{s-1} \sin\frac{s\pi}{2} \left( \sum\limits_{n=1}^{\infty} \frac{b_{2n-1}}{2n-s} - \frac{1}{1-s} - \frac{2}{s} + 2 \int\limits_{1}^{\infty} \frac{x^{-s}}{e^x - 1}\, dx \right), \tag{11}\]
aus \FR{72-5}{(5)} und \FR{72-9}{(9)}
\FA{72-12}\[\zeta(s) = \frac{1}{2\Gamma(s)} \left( \sum\limits_{n=1}^{\infty} \frac{b_{2n-1}}{s+2n-1} - \frac{1}{s} - \frac{2}{1-s} + 2 \int\limits_{1}^{\infty} \frac{x^{s-1}}{e^x - 1}\, dx \right). \tag{12}\]
Die Klammerausdrücke in \FR{72-11}{(11)} und \FR{72-12}{(12)} gehen ineinander über, wenn man $s$ durch $1 - s$ ersetzt; daher ist
\[\begin{aligned} \frac{\zeta(s)}{(2\pi)^{s-1} \sin\frac{s\pi}{2}} &= \zeta(1-s)\, 2\Gamma(1-s), \\ \zeta(1-s) &= \frac{\zeta(s)}{2(2\pi)^{s-1} \sin\frac{s\pi}{2}\, \Gamma(1-s)} \\ &= \frac{\zeta(s)}{2(2\pi)^{s-1} \sin\frac{s\pi}{2}}\, \frac{\Gamma(s) \sin s\pi}{\pi} \\ &= \frac{2}{(2\pi)^s} \cos\frac{s\pi}{2}\, \Gamma(s)\, \zeta(s). \end{aligned}\]

\setcounter{footnote}{0}\PaperStart{17}{16. Über die Existenz der nicht reellen Nullstellen von ζ(s) und die Produktdarstellung der ganzen Funktion (s-1)ζ(s).}
\PartTitle{Sechzehntes Kapitel.}{Über die Existenz der \Example{90}nicht reellen Nullstellen von $\zeta(s)$ und die Produktdarstellung der ganzen Funktion $(s-1)\zeta(s)$.}

\Sect{73}{§~73.\SourceMark{73}}{Hilfssatz über den reellen Teil einer analytischen Funktion.}{§ 73. Hilfssatz über den reellen Teil einer analytischen Funktion.}

\textbf{Satz:} {\itshape Es sei die analytische Funktion $F(s)$ für $|s - s_0| \leq r$ regulär und $A$ das Maximum von $\Re F(s)$ für $|s - s_0| = r$, d. h. für $|s - s_0| \leq r$. Es werde
\[F(s_0) = \beta + \gamma i\]
gesetzt, d. h.
\[\begin{aligned} \Re F(s_0) &= \beta, \\ \Im F(s_0) &= \gamma. \end{aligned}\]
Es sei
\[0 < \varrho < r.\]
\Pg{300}Dann ist für $|s - s_0| \leq \varrho$
\[|F(s)| \leq |\gamma| + |\beta| \frac{r+\varrho}{r-\varrho} + 2A \frac{\varrho}{r-\varrho}\]
und
\[|\Re F(s)| \leq |\beta| \frac{r+\varrho}{r-\varrho} + 2A \frac{\varrho}{r-\varrho}.\]
\par}

\textbf{Beweis:} 1. Wenn $F(s)$ konstant ist, ist
\[\begin{aligned} \beta &= A, \\ |\Re F(s)| &= |\beta| \\ &= |\beta| \frac{r+\varrho}{r-\varrho} - 2|\beta| \frac{\varrho}{r-\varrho} \\ &\leq |\beta| \frac{r+\varrho}{r-\varrho} + 2A \frac{\varrho}{r-\varrho}, \\ |F(s)| &\leq |\gamma| + |\Re F(s)| \\ &\leq |\gamma| + |\beta| \frac{r+\varrho}{r-\varrho} + 2A \frac{\varrho}{r-\varrho}. \end{aligned}\]

2. Wenn $F(s)$ nicht konstant ist, ist bekanntlich
\[\beta < A,\]
also die Funktion
\[\begin{aligned} H(s) &= \frac{F(s) - \beta - \gamma i}{F(s) + \beta - \gamma i - 2A} \\ &= \frac{F(s) - A - (\beta + \gamma i - A)}{F(s) - A + (\beta - \gamma i - A)} \end{aligned}\]
für $|s - s_0| \leq r$ regulär, da ein Verschwinden des Nenners
\[\begin{aligned} 0 &= \Re F(s) - A + \beta - A \\ &\leq A - A + \beta - A, \\ A &\leq \beta \end{aligned}\]
bedingen würde. Ferner ist
\[H(s_0) = 0\]
und für $|s - s_0| \leq r$
\[|H(s)| \leq 1;\]
letzteres ersieht man daraus, daß, wenn $\bar{z}_0$ die zu $z_0$ konjugierte Zahl bezeichnet, aus
\[z = u + vi, \quad u \leq 0\]
nebst
\[z_0 = u_0 + v_0 i, \quad u_0 < 0\]
\Pg{301}
\[\begin{aligned} \left| \frac{z - z_0}{z + \bar{z}_0} \right|^2 &= \frac{(u - u_0)^2 + (v - v_0)^2}{(u + u_0)^2 + (v - v_0)^2} \\ &\leq 1 \end{aligned}\]
folgt, da der Nenner gleich dem Zähler plus $4uu_0$ ist.

Folglich ist
\[\frac{H(s)}{s - s_0}\]
für $|s - s_0| \leq r$ regulär, und es ist für $|s - s_0| = r$
\[\left| \frac{H(s)}{s - s_0} \right| \leq \frac{1}{r};\]
wenn $0 < \varrho < r$ ist, ist also\footnote{Dies ist der Hauptwitz beim Beweise.} für $|s - s_0| = \varrho$
\FA{73-1}\[\begin{aligned} \left| \frac{H(s)}{s - s_0} \right| &\leq \frac{1}{r}, \\ |H(s)| &\leq \frac{\varrho}{r}. \end{aligned} \tag{1}\]
\FR{73-1}{(1)} gilt also auch für $|s - s_0| \leq \varrho$.

Nun ist nach der Definition von $H(s)$
\FA{73-2}\[\begin{aligned} F(s) &= \frac{\beta + \gamma i + (\beta - \gamma i - 2A) H(s)}{1 - H(s)} \\ &= \beta + \gamma i - \frac{2(A - \beta) H(s)}{1 - H(s)}, \end{aligned} \tag{2}\]
also für $|s - s_0| \leq \varrho$
\[\begin{aligned} |F(s)| &\leq |\beta| + |\gamma| + \frac{2(A - \beta) \frac{\varrho}{r}}{1 - \frac{\varrho}{r}} \\ &\leq |\beta| + |\gamma| + \frac{2A\varrho}{r - \varrho} + \frac{2|\beta|\varrho}{r - \varrho} \\ &= |\gamma| + |\beta| \frac{r+\varrho}{r-\varrho} + 2A \frac{\varrho}{r-\varrho}. \end{aligned}\]

Andererseits läßt sich aus \FR{73-2}{(2)} so weiter schließen:
\[\begin{aligned} \Re F(s) &= \beta - 2(A - \beta) \Re \left( \frac{H(s)}{1 - H(s)} \right), \\ |\Re F(s)| &\leq |\beta| + 2(A - \beta) \left| \frac{H(s)}{1 - H(s)} \right| \\ &\leq |\beta| + 2(A + |\beta|) \frac{\frac{\varrho}{r}}{1 - \frac{\varrho}{r}} \\ &= |\beta| \frac{r+\varrho}{r-\varrho} + 2A \frac{\varrho}{r-\varrho}. \end{aligned}\]

\Pg{302}Der bewiesene Satz liefert insbesondere für $\varrho = \frac{r}{2}$
\FA{73-3}\[|F(s)| \leq |\gamma| + 3|\beta| + 2A, \tag{3}\]
d. h.: Kennt man eine obere Abschätzung von $\Re F(s)$ auf dem Kreise $|s - s_0| = r$ und den Wert der Funktion im Mittelpunkt, so hat man eine obere Abschätzung des absoluten Betrages (d. h. außer der gegebenen oberen Abschätzung des reellen Teils eine untere Abschätzung des reellen Teils, sowie eine obere und untere Abschätzung des imaginären Teils) auf dem Kreise $|s - s_0| = \frac{r}{2}$.

Von den Folgerungen betone ich besonders den

\textbf{Satz:} {\itshape Es sei $F(s)$ eine ganze Funktion; es sei die Konstante $\Theta$ so beschaffen, daß auf unendlich vielen Kreisen $|s| = r$, unter denen beliebig große vorkommen, durchweg (d. h. für alle zugehörigen \Example{5}Amplituden)
\[\Re F(s) < ar^{\Theta}\]
ist, wo $a$ eine weitere Konstante ist. Dann ist $F(s)$ eine ganze rationale Funktion, deren Grad $\Theta$ nicht übersteigt.\par}

Der Satz besagt insbesondere im Falle $\Theta < 1$, daß $F(s)$ eine Konstante ist.

\textbf{Beweis:} Nach \FR{73-3}{(3)} ist für jene unendlich vielen $r$, worunter beliebig große vorkommen, da
\[\begin{aligned} A &= A(r) \\ &< ar^{\Theta} \end{aligned}\]
vorausgesetzt wird, auf dem Kreise $|s| = \frac{r}{2}$
\[|F(s)| < |\gamma| + 3|\beta| + 2ar^{\Theta},\]
also in
\FA{73-4}\[\begin{aligned} F(s) &= \sum\limits_{n=0}^{\infty} e_n s^n \\ |e_n| &< \frac{|\gamma| + 3|\beta| + 2ar^{\Theta}}{\left( \frac{r}{2} \right)^n}. \end{aligned} \tag{4}\]
Für jedes $n > \Theta$ muß also, da die rechte Seite von \FR{73-4}{(4)} für alle hinreichend großen $r$ beliebig klein ist und die linke Seite von $r$ unabhängig ist,
\[e_n = 0\]
sein; d. h. $F(s)$ ist eine ganze rationale Funktion, deren Grad $\leq \Theta$ ist.

\Sect{74}{\Pg{303}§~74.\SourceMark{74}}{Hilfssätze aus der Theorie der ganzen transzendenten Funktionen.}{§ 74. Hilfssätze aus der Theorie der ganzen transzendenten Funktionen.}

\textbf{Satz:} {\itshape Es sei $\xi_1$, $\xi_2, \cdots$ eine Folge von unendlich vielen komplexen Zahlen\footnote{Mehrfache sind mehrfach zu berücksichtigen.}, unter denen keine $0$ ist, und für welche,
\[|\xi_\nu| = r_\nu\]
gesetzt,
\[\sum\limits_{\nu=1}^{\infty} \frac{1}{r_\nu^\eta}\]
für alle $\eta > \vartheta$ konvergiert, wo $\vartheta < 1$ ist, so daß
\[h(x) = \prod\limits_{\nu=1}^{\infty} \left(1 - \frac{x}{\xi_\nu}\right)\]
eine ganze Funktion ist. Dann gibt es zu jedem $\Theta > \vartheta$ unendlich viele Kreise $|x| = r$, darunter solche mit beliebig großem Radius, auf welchen durchweg
\[|h(x)| > e^{-r^\Theta}\]
ist.\par}

Anders ausgedrückt: Zu jedem $\Theta > \vartheta$ und jedem $\omega$ gibt es ein $r = r(\Theta, \omega) > \omega$ mit der behaupteten Eigenschaft.

\textbf{Beweis:} Es darf angenommen werden, daß die $\xi_\nu$ nach wachsenden $r_\nu$ angeordnet sind:
\[0 < r_1 \leq r_2 \leq r_3 \leq \cdots.\]
Nach Voraussetzung konvergiert,
\[\eta = 1\]
gesetzt,
\FA{74-1}\[\sum\limits_{n=1}^{\infty} \frac{1}{r_n}; \tag{1}\]
daher ist für unendlich viele $n$
\[r_{n+1} > r_n + 2,\]
d. h. es gibt zum Mittelpunkt $0$ immer wieder einen von Wurzeln freien Kreisring der Dicke $2$. Denn, wäre für alle $n \geq N$
\[r_{n+1} \leq r_n + 2,\]
\Pg{304}so wäre für alle $l \geq 0$
\[r_{N+l} \leq r_N + 2l,\]
also \FR{74-1}{(1)} divergent.

Es sei ferner $q = q(r)$ für alle $r \geq \frac{r_1}{2}$ als die kleinste positive ganze Zahl definiert, für welche
\[r_q \leq 2r \leq r_{q+1}\]
ist. $q$ nimmt mit wachsendem $r$ niemals ab und wird mit $r$ unendlich. Da
\[\sum\limits_{n=1}^{\infty} \frac{1}{r_n^\eta}\]
für alle $\eta > \vartheta$ konvergiert, ist\footnote{Daß aus der Konvergenz von $\sum\limits_{n=1}^{\infty} a_n$ bei $a_n \geq a_{n+1}$, $a_n > 0$
\[\lim\limits_{n=\infty} n\,a_n = 0\]
folgt, ergibt sich unmittelbar aus
\[\sum\limits_{\nu=\frac{n}{2}}^{n} a_\nu \geq \sum\limits_{\nu=\frac{n}{2}}^{n} a_n = \left(n - \left[\frac{n}{2}\right] + 1\right) a_n > \frac{1}{2}\, n a_n.\]
} für jedes $\eta > \vartheta$
\[\lim\limits_{n=\infty} \frac{n}{r_n^\eta} = 0,\]
also bei gegebenem $\eta > \vartheta$ von einem gewissen $n$ an
\[n < r_n^\eta;\]
von einem gewissen $r$ an ist also
\[\begin{aligned} q &< r_q^\eta \\ &\leq (2r)^\eta. \end{aligned}\]

Es ist nun ein
\[\Theta > \vartheta\]
gegeben; ich verstehe unter $\eta$ irgend eine Zahl, für welche
\[\eta < 1\]
und
\[\vartheta < \eta < \Theta\]
ist. Dann gibt es unendlich viele $r$, darunter beliebig große, für welche folgende vier Bedingungen erfüllt sind: \Pg{305}
\[r > \frac{1}{2},\]
\[q < (2r)^\eta,\]
\FA{74-2}\[(2r)^\eta \log(2r) + (2r)^\eta \sum\limits_{\nu=1}^{\infty} \frac{1}{r_\nu^\eta} < r^\Theta, \tag{2}\]
\[|x - \xi_\nu| > 1 \text{ für } |x| = r \text{ und alle } \nu \geq 1.\]
Denn die drei ersten dieser Bedingungen sind für alle hinreichend großen $r$ erfüllt, die vierte für jedes
\[r = \frac{r_n + r_{n+1}}{2},\]
wenn
\[r_{n+1} > r_n + 2\]
ist, was nach dem Obigen unendlich oft vorkommt.

Es werde nun für jedes solche $r$ das Produkt
\[h(x) = \prod\limits_{\nu=1}^{\infty} \left(1 - \frac{x}{\xi_\nu}\right),\]
wo $|x| = r$ ist, in zwei durch $\nu = q$ geschiedene Teile zerlegt:
\[\begin{aligned} h(x) &= \prod\limits_{\nu=1}^{q} \left(1 - \frac{x}{\xi_\nu}\right) \prod\limits_{\nu=q+1}^{\infty} \left(1 - \frac{x}{\xi_\nu}\right) \\ &= \prod\nolimits_1 \prod\nolimits_2. \end{aligned}\]

In $\prod\nolimits_1$ ist jeder Faktor
\[\begin{aligned} \left|1 - \frac{x}{\xi_\nu}\right| &= \frac{|x - \xi_\nu|}{|\xi_\nu|} \\ &> \frac{1}{|\xi_\nu|} \\ &= \frac{1}{r_\nu}; \end{aligned}\]
also ist
\[\begin{aligned} \left|\prod\nolimits_1\right| &> \frac{1}{r_1 \cdots r_q} \\ &\geq \frac{1}{r_q^q} \\ &\geq \frac{1}{(2r)^q} \\ &> \frac{1}{(2r)^{(2r)^\eta}} \\ &= e^{-(2r)^\eta \log(2r)}. \end{aligned}\]

\Pg{306}In $\prod\nolimits_2$ ist infolge der Definition von $q$
\[\begin{aligned} \left|\frac{x}{\xi_\nu}\right| &= \frac{r}{r_\nu} \\ &\leq \frac{r}{r_{q+1}} \\ &\leq \frac{1}{2}, \end{aligned}\]
also, da für $0 < u \leq \frac{1}{2}$
\[\begin{aligned} 1 - u &= e^{-u-\frac{u^2}{2}-\frac{u^3}{3}-\cdots} \\ &> e^{-u-u^2-u^3-\cdots} \\ &= e^{-\frac{u}{1-u}} \\ &\geq e^{-2u} \end{aligned}\]
ist,
\[\begin{aligned} \left|1 - \frac{x}{\xi_\nu}\right| &\geq 1 - \frac{r}{r_\nu} \\ &> e^{-2\frac{r}{r_\nu}}; \end{aligned}\]
daher ist
\[\begin{aligned} \left|\prod\nolimits_2\right| &> e^{-2r\sum\limits_{\nu=q+1}^{\infty} \frac{1}{r_\nu}} \\ &= e^{-2r\sum\limits_{\nu=q+1}^{\infty} \frac{1}{r_\nu^\eta} \frac{1}{r_\nu^{1-\eta}}} \\ &> e^{-\frac{2r}{r_{q+1}^{1-\eta}} \sum\limits_{\nu=q+1}^{\infty} \frac{1}{r_\nu^\eta}} \\ &> e^{-\frac{2r}{(2r)^{1-\eta}} \sum\limits_{\nu=1}^{\infty} \frac{1}{r_\nu^\eta}} \\ &= e^{-(2r)^\eta \sum\limits_{\nu=1}^{\infty} \frac{1}{r_\nu^\eta}}, \\ |h(x)| &= \left|\prod\nolimits_1\right| \left|\prod\nolimits_2\right| \\ &> e^{-(2r)^\eta \log(2r) - (2r)^\eta \sum\limits_{\nu=1}^{\infty} \frac{1}{r_\nu^\eta}}, \end{aligned}\]
also nach \FR{74-2}{(2)}
\[|h(x)| > e^{-r^\Theta},\]
was zu beweisen war.

\Pg{307}\textbf{Satz:} {\itshape Es sei $g(x)$ eine ganze, nicht rationale Funktion und
\[g(0) \neq 0.\]
Es existiere ein $\vartheta < 1$, so daß für alle $r \geq 0$ und alle reellen $\varphi$
\FA{74-3}\[|g(re^{\varphi i})| < Be^{r^{\vartheta}} \tag{3}\]
ist, wo $B$ eine Konstante bezeichnet. Dann hat $g(x)$ unendlich viele Nullstellen $\xi_1, \xi_2, \cdots$, für welche
\[\sum\limits_{\nu=1}^{\infty} \frac{1}{|\xi_\nu|}\]
konvergiert, und es ist überdies
\[g(x) = g(0) \prod\limits_{\nu=1}^{\infty} \left(1 - \frac{x}{\xi_\nu}\right).\]
\par}

Die Voraussetzung \FR{74-3}{(3)} lautet kurz: Es ist auf dem Kreise $|x| = r$ gleichmäßig
\[g(x) = O(e^{r^{\vartheta}});\]
natürlich muß deswegen $\vartheta$ positiv sein, da sonst $g(x)$ konstant wäre.

\textbf{Beweis:} 1. $g(x)$ habe keine oder endlich viele Nullstellen. Dann ist
\[g(x) = e^{k(x)}\]
bzw.
\[g(x) = e^{k(x)} \prod\limits_{\nu=1}^{n} \left(1 - \frac{x}{\xi_\nu}\right),\]
wo $k(x)$ eine ganze Funktion ist. Jedenfalls ist für alle hinreichend großen $r$
\[|g(x)| \geq |e^{k(x)}| \cdot 1,\]
also
\[\begin{aligned} e^{\Re k(x)} &\leq |g(x)| \\ &< Be^{r^{\vartheta}}, \\ \Re k(x) &< \log B + r^{\vartheta}, \end{aligned}\]
also für alle hinreichend großen $r$
\[\Re k(x) < 2r^{\vartheta}.\]
Nach dem Satz am Schlusse des \Go{\Here-s-73}{vorigen Paragraphen}, dessen Voraussetzungen hier sogar in unnötigem Umfange (für alle hinreichend großen $r$ statt bloß für passend gewählte beliebig große $r$) erfüllt sind, ist also wegen
\[\vartheta < 1\]
\Pg{308}$k(x)$ eine Konstante; d. h. $g(x)$ wäre eine ganze rationale Funktion, gegen die Voraussetzung.

2. $g(x)$ hat also unendlich viele Nullstellen. Ich zeige zunächst, daß
\[\sum\limits_{\nu=1}^{\infty} \frac{1}{|\xi_\nu|}\]
und sogar
\[\sum\limits_{\nu=1}^{\infty} \frac{1}{|\xi_\nu|^{\eta}}\]
für alle $\eta > \vartheta$ konvergiert. Die Nullstellen seien nach wachsenden absoluten Beträgen geordnet; d. h. es sei,
\[|\xi_\nu| = r_\nu\]
gesetzt,
\[0 < r_1 \leq r_2 \leq \cdots.\]
$n$ sei irgend eine ganze Zahl $\geq 1$. Wird
\[\left(1 - \frac{x}{\xi_1}\right) \cdots \left(1 - \frac{x}{\xi_n}\right) = G(x)\]
gesetzt, so ist
\[\frac{g(x)}{G(x)}\]
eine ganze Funktion. Auf dem Kreise
\[|x| = 3r_n\]
ist nach Voraussetzung
\[|g(x)| < Be^{(3r_n)^{\vartheta}},\]
ferner
\[\begin{aligned} |G(x)| &= \prod\limits_{\nu=1}^{n} \left|1 - \frac{x}{\xi_\nu}\right| \\ &\geq \prod\limits_{\nu=1}^{n} \left(\frac{3r_n}{r_\nu} - 1\right) \\ &\geq \prod\limits_{\nu=1}^{n} (3 - 1) \\ &= 2^n, \end{aligned}\]
also
\[\left|\frac{g(x)}{G(x)}\right| < \frac{Be^{(3r_n)^{\vartheta}}}{2^n};\]
\Pg{309}es ist nun
\[|g(0)| = \left|\frac{g(0)}{G(0)}\right|\]
nicht größer als das Maximum von
\[\left|\frac{g(x)}{G(x)}\right|\]
für
\[|x| = 3r_n,\]
also
\[\begin{aligned} |g(0)| &< B \frac{e^{(3r_n)^{\vartheta}}}{2^n}, \\ n \log 2 + \log |g(0)| - \log B &< (3r_n)^{\vartheta}. \end{aligned}\]
Für alle $n$ von einer gewissen Stelle an ist also
\[\begin{aligned} (3r_n)^{\vartheta} &> \frac{n}{2}, \\ r_n^{\vartheta} &> \frac{n}{3^{\vartheta} \cdot 2} \\ &> \frac{n}{6}, \\ \frac{1}{r_n} &< \left(\frac{6}{n}\right)^{\frac{1}{\vartheta}}. \end{aligned}\]
Für $\eta > \vartheta$ ist von jener Stelle an
\[\frac{1}{r_n^{\eta}} < \frac{6^{\frac{\eta}{\vartheta}}}{n^{\frac{\eta}{\vartheta}}},\]
also
\[\sum\limits_{n=1}^{\infty} \frac{1}{r_n^{\eta}}\]
konvergent.

Insbesondere ist
\[\sum\limits_{n=1}^{\infty} \frac{1}{r_n}\]
konvergent, also
\[g(x) = e^{k(x)} \prod\limits_{\nu=1}^{\infty} \left(1 - \frac{x}{\xi_\nu}\right),\]
\Pg{310}wo $k(x)$ eine ganze Funktion ist. Es bleibt zu beweisen, daß $k(x)$ konstant, also
\[e^{k(x)} = g(0)\]
ist.

Es werde $\Theta$ so gewählt, daß
\[\vartheta < \Theta < 1\]
ist; alsdann kann nach dem ersten Satz dieses Paragraphen eine Schar ins Unendliche wachsender Kreise $|x| = r$ gefunden werden, auf denen
\[\left|\prod\limits_{\nu=1}^{\infty} \left(1 - \frac{x}{\xi_\nu}\right)\right| > e^{-r^{\Theta}}\]
ist; auf ihnen ist
\[\begin{aligned} Be^{r^{\vartheta}} &> |g(x)| \\ &= e^{\Re k(x)} \left|\prod\limits_{\nu=1}^{\infty} \left(1 - \frac{x}{\xi_\nu}\right)\right| \\ &> e^{\Re k(x)} e^{-r^{\Theta}}, \\ \Re k(x) &< \log B + r^{\vartheta} + r^{\Theta}; \end{aligned}\]
für unendlich viele $r$, unter denen es beliebig große gibt, ist also auf dem Kreise $|x| = r$
\[\Re k(x) < 2r^{\Theta}.\]
Nach dem letzten Satz des \Go{\Here-s-73}{§~73} ist also $k(x)$ konstant, womit die Behauptung
\[g(x) = g(0) \prod\limits_{\nu=1}^{\infty} \left(1 - \frac{x}{\xi_\nu}\right)\]
bewiesen ist.

\Sect{75}{§~75.\SourceMark{75}}{Die Produktdarstellung der speziellen ganzen Funktion $\Xi(\sqrt{x})$.}{§ 75. Die Produktdarstellung der speziellen ganzen Funktion Ξ(√x).}

Ich behaupte, daß die Voraussetzungen des zuletzt bewiesenen Satzes für diejenige ganze Funktion $g(x)$ erfüllt sind, welche mit $\zeta(s)$ im \Go{\Here-s-71}{§~71} durch die Gleichungen
\[\begin{aligned} s &= \frac{1}{2} + zi, \\ \frac{s(s-1)}{2} \zeta(s) \Gamma\left(\frac{s}{2}\right) \pi^{-\frac{s}{2}} &= \Xi(z), \\ z^2 &= x, \\ \Xi(z) &= g(x), \end{aligned}\]
\Pg{311}d. h.
\[s = \frac{1}{2} + \sqrt{x}\, i,\]
\FA{75-1}\[\frac{s(s-1)}{2}\, \zeta(s)\, \Gamma\left(\frac{s}{2}\right) \pi^{-\frac{s}{2}} = g(x) \tag{1}\]
verbunden war. Jedem $x \neq 0$ entsprechen zwei verschiedene $s$, deren Summe 1 ist; aber die linke Seite von \FR{75-1}{(1)} hat eben für zwei solche $s$ denselben Wert.

Schon in \Go{\Here-s-71}{§~71} war festgestellt, daß $g(x)$ eine ganze transzendente, nicht rationale Funktion ist und daß
\[g(0) \neq 0\]
ist. Ich habe also zu verifizieren, daß es ein $\vartheta < 1$ und ein $B$ derart gibt, daß identisch
\FA{75-2}\[|g(x)| < Be^{r^{\vartheta}} \tag{2}\]
ist, wo
\[r = |x|\]
gesetzt ist. Es wird sich für jedes $\vartheta > \frac{1}{2}$ (bei passender Wahl des zugehörigen $B$) die Richtigkeit von \FR{75-2}{(2)}, d. h. die Relation
\[g(x) = O(e^{r^{\vartheta}})\]
ergeben.

Es werde gleich $|x| = r > 10$ angenommen. Da die linke Seite von \FR{75-1}{(1)} für beide zu $x$ gehörigen
\[s = \frac{1}{2} + \sqrt{x}\, i\]
denselben Wert hat, wähle ich das $s$ so, daß
\[\sigma \geq \frac{1}{2}\]
ist, was ich stets kann. Überdies ist
\[\begin{aligned} |s| &\geq \sqrt{|x|} - \frac{1}{2} \\ &> 2 \end{aligned}\]
und
\[\begin{aligned} |s| &\leq \frac{1}{2} + \sqrt{|x|} \\ &= \frac{1}{2} + \sqrt{r} \\ &< 2\sqrt{r}, \end{aligned}\]
also, da $\sigma \geq \frac{1}{2} > 0$ ist,
\[|\zeta(s)| = \left| 1 + \frac{1}{s-1} - s \sum\limits_{n=1}^{\infty} \int\limits_{0}^{1} \frac{u\,du}{(n+u)^{s+1}} \right|\]
\Pg{312}
\[\begin{aligned}{}&< 1 + \frac{1}{2-1} + 2\sqrt{r} \sum\limits_{n=1}^{\infty} \frac{1}{n^{\frac{3}{2}}} \\ &< a_1 \sqrt{r}. \end{aligned}\]
Ferner ist für $\sigma \geq \frac{1}{2}$
\[\begin{aligned} \left| \Gamma\left(\frac{s}{2}\right) \right| &= \left| \int\limits_{0}^{\infty} e^{-u} u^{\frac{s}{2}-1}\, du \right| \\ &\leq \int\limits_{0}^{\infty} e^{-u} u^{\frac{\sigma}{2}-1}\, du \\ &= \int\limits_{0}^{1} e^{-u} u^{\frac{\sigma}{2}-1}\, du + \int\limits_{1}^{\infty} e^{-u} u^{\frac{\sigma}{2}-1}\, du \\ &< \int\limits_{0}^{1} e^{-u} u^{-\frac{3}{4}}\, du + \int\limits_{1}^{\infty} e^{-u} u^{\sigma-1}\, du \\ &< a_2 + \int\limits_{1}^{\infty} e^{-u} u^{[\sigma]}\, du \\ &< a_2 + \Gamma([\sigma]+1) \\ &= a_2 + [\sigma]!, \end{aligned}\]
also für $\frac{1}{2} \leq \sigma < 1$
\[\left| \Gamma\left(\frac{s}{2}\right) \right| < a_2 + 1,\]
für $\sigma \geq 1$
\[\begin{aligned} \left| \Gamma\left(\frac{s}{2}\right) \right| &< a_2 + [\sigma]^{[\sigma]} \\ &\leq a_2 + \sigma^{\sigma}, \end{aligned}\]
zusammengefaßt für $\sigma \geq \frac{1}{2}$
\[\left| \Gamma\left(\frac{s}{2}\right) \right| < a_3 + \sigma^{\sigma}.\]
Für unser Gebiet $|x| = r > 10$, $\sigma \geq \frac{1}{2}$ ist daher
\[\begin{aligned} \left| \Gamma\left(\frac{s}{2}\right) \right| &< a_3 + |s|^{\sigma} \\ &< a_3 + (2\sqrt{r})^{\sigma} \\ &\leq a_3 + (2\sqrt{r})^{|s|} \\ &< a_3 + (2\sqrt{r})^{2\sqrt{r}} \\ &= a_3 + e^{2\sqrt{r}\,(\log 2 + \frac{1}{2} \log r)}, \end{aligned}\]
\Pg{313}also für jedes $\delta > 0$
\[\left| \Gamma\left(\frac{s}{2}\right) \right| < a_4 e^{r^{\frac{1}{2}+\delta}};\]
für $r > 10$ ist daher
\[\begin{aligned} |g(x)| &= \left| \frac{s(s-1)}{2}\, \zeta(s)\, \Gamma\left(\frac{s}{2}\right) \pi^{-\frac{s}{2}} \right| \\ &< \frac{2\sqrt{r}(2\sqrt{r}+1)}{2}\, a_1 \sqrt{r}\, a_4 e^{r^{\frac{1}{2}+\delta}} \pi^{-\frac{1}{4}} \\ &< a_5 e^{r^{\frac{1}{2}+2\delta}}; \end{aligned}\]
d. h. für $\vartheta > \frac{1}{2}$ ist
\[g(x) = O\left(e^{r^{\vartheta}}\right).\]
Daher hat nach dem letzten Satz des \Go{\Here-s-74}{§~74} die Funktion $g(x)$ unendlich viele Nullstellen, und es ist
\[g(x) = g(0) \prod\limits_{\nu=1}^{\infty} \left(1 - \frac{x}{\xi_{\nu}}\right),\]
wo
\[\sum\limits_{\nu=1}^{\infty} \frac{1}{|\xi_{\nu}|}\]
und sogar
\[\sum\limits_{\nu=1}^{\infty} \frac{1}{|\xi_{\nu}|^{\eta}}\]
für alle $\eta > \frac{1}{2}$ konvergiert.

\Sect{76}{§~76.\SourceMark{76}}{Die Produktdarstellung von $(s-1)\zeta(s)$.}{§ 76. Die Produktdarstellung von (s-1)ζ(s).}

Da die komplexen Nullstellen
\[\varrho = \beta + \gamma i\]
von $\zeta(s)$ mit den Nullstellen $\xi = \xi_{\nu}$ von $g(x)$ durch die Gleichung
\[\varrho = \frac{1}{2} + \sqrt{\xi}\, i\]
verbunden sind, wo jedem $\xi$ zwei $\varrho$ entsprechen, und da
\[|\varrho| \geq \sqrt{|\xi|} - \frac{1}{2}\]
\Pg{314}ist, so ist bewiesen, daß $\zeta(s)$ unendlich viele komplexe Nullstellen $\varrho$ im Streifen
\[0 \leq \sigma \leq 1\]
hat, für welche
\[\sum\limits_{\varrho} \frac{1}{|\varrho|^2}\]
und sogar
\[\sum\limits_{\varrho} \frac{1}{|\varrho|^{\varkappa}}\]
für alle $\varkappa > 1$ konvergiert\footnote{Übrigens wird sich später ergeben, daß
\[\sum\limits_{\varrho} \frac{1}{|\varrho|}\]
divergiert.}.

Ferner ist
\[\begin{aligned} \zeta(s) &= \frac{2}{s(s-1)} \frac{1}{\Gamma\left(\frac{s}{2}\right)} \pi^{\frac{s}{2}} g(x) \\ &= \frac{1}{s-1} \frac{1}{\Gamma\left(\frac{s}{2}+1\right)} \pi^{\frac{s}{2}} g(-(s-\tfrac{1}{2})^2) \\ &= \frac{1}{s-1} \frac{1}{\Gamma\left(\frac{s}{2}+1\right)} \pi^{\frac{s}{2}} g(0) \prod\limits_{\nu=1}^{\infty} \left(1 + \frac{(s-\frac{1}{2})^2}{\xi_{\nu}}\right) \\ &= \frac{1}{s-1} \frac{1}{\Gamma\left(\frac{s}{2}+1\right)} \pi^{\frac{s}{2}} g(0) \prod\limits_{\nu=1}^{\infty} \left(1 + \frac{s-\frac{1}{2}}{-\sqrt{\xi_{\nu}}\, i}\right) \left(1 + \frac{s-\frac{1}{2}}{\sqrt{\xi_{\nu}}\, i}\right), \end{aligned}\]
wo $-\sqrt{\xi_{\nu}}$ und $\sqrt{\xi_{\nu}}$ die beiden Werte in irgend einer Reihenfolge bezeichnen. Wenn die von $-2$, $-4$, $\cdots$ verschiedenen Wurzeln von $\zeta(s)$ in der Anordnung mit $\varrho_1$, $\varrho_2$, $\cdots$ bezeichnet werden, daß $\frac{1}{2} \pm \sqrt{\xi_{\nu}}\, i$ den $(2\nu-1)$ten und $2\nu$ten Platz einnehmen, ist
\[\begin{aligned} \prod\limits_{\nu=1}^{\infty} \left(1 + \frac{s-\frac{1}{2}}{-\sqrt{\xi_{\nu}}\, i}\right) \left(1 + \frac{s-\frac{1}{2}}{\sqrt{\xi_{\nu}}\, i}\right) &= \prod\limits_{\nu=1}^{\infty} \left(1 - \frac{s-\frac{1}{2}}{\varrho_{2\nu-1}-\frac{1}{2}}\right) \left(1 - \frac{s-\frac{1}{2}}{\varrho_{2\nu}-\frac{1}{2}}\right) \\ &= \prod\limits_{\nu=1}^{\infty} \frac{\varrho_{2\nu-1}-s}{\varrho_{2\nu-1}-\frac{1}{2}} \cdot \frac{\varrho_{2\nu}-s}{\varrho_{2\nu}-\frac{1}{2}} \\ &= \prod\limits_{n=1}^{\infty} \frac{\varrho_n-s}{\varrho_n-\frac{1}{2}} \\ &= \prod\limits_{n=1}^{\infty} \frac{\varrho_n}{\varrho_n-\frac{1}{2}} \left(1 - \frac{s}{\varrho_n}\right). \end{aligned}\]
\Pg{315}Da
\[\sum\limits_{\nu=1}^{\infty}\frac{1}{|\xi_\nu|}\]
konvergiert und
\[\begin{aligned}\frac{1}{\varrho_{2\nu-1}}+\frac{1}{\varrho_{2\nu}}&=\frac{1}{\frac{1}{2}+\sqrt{\xi_\nu}\,i}+\frac{1}{\frac{1}{2}-\sqrt{\xi_\nu}\,i}\\&=\frac{1}{\frac{1}{4}+\xi_\nu}\end{aligned}\]
ist, ist
\[\sum\limits_{n=1}^{\infty}\frac{1}{\varrho_n}\]
konvergent; da ferner
\[\sum\limits_{n=1}^{\infty}\frac{1}{|\varrho_n|^2}\]
konvergiert, so konvergiert
\[\prod\limits_{n=1}^{\infty}\frac{1}{1-\frac{1}{2\varrho_n}}=\prod\limits_{n=1}^{\infty}\frac{\varrho_n}{\varrho_n-\frac{1}{2}},\]
und es ist
\[\zeta(s)=\frac{c}{s-1}\,\frac{1}{\Gamma\left(\frac{s}{2}+1\right)}\,\pi^{\frac{s}{2}}\prod\limits_{n=1}^{\infty}\left(1-\frac{s}{\varrho_n}\right),\]
wo sich aus
\[\begin{gathered}\zeta(0)=-\frac{1}{2}\\c=\frac{1}{2}\end{gathered}\]
ergibt.

Es ist bequemer, das Produkt so zu schreiben, daß es sicher unabhängig von der Reihenfolge der Faktoren konvergiert. Die Hinzufügung der dies bewirkenden Faktoren
\[e^{\frac{s}{\varrho_n}}\]
erfordert vor dem Produkt die Hinzufügung des Faktors
\[e^{-s\sum\limits_{n=1}^{\infty}\frac{1}{\varrho_n}}\]
und liefert also
\FA{76-1}\[(s-1)\,\zeta(s)=\frac{1}{2}\,e^{bs}\,\frac{1}{\Gamma\left(\frac{s}{2}+1\right)}\prod\limits_{\varrho}\left(1-\frac{s}{\varrho}\right)e^{\frac{s}{\varrho}},\tag{1}\]
\Pg{316}wo $b$ eine Konstante $\left(\frac{1}{2}\log\pi-\sum\limits_{n=1}^{\infty}\frac{1}{\varrho_n}\right)$ bezeichnet und $\varrho$ in irgend einer Reihenfolge alle nicht reellen Wurzeln $\beta+\gamma i$ von $\zeta(s)$ durchläuft. Wegen
\[\begin{gathered}\frac{1}{\Gamma(s)}=e^{Cs}\,s\prod\limits_{n=1}^{\infty}\left(1+\frac{s}{n}\right)e^{-\frac{s}{n}},\\\begin{aligned}\frac{1}{\Gamma\left(\frac{s}{2}+1\right)}&=\frac{1}{\frac{s}{2}\,\Gamma\left(\frac{s}{2}\right)}\\&=e^{\frac{C}{2}s}\prod\limits_{n=1}^{\infty}\left(1+\frac{s}{2n}\right)e^{-\frac{s}{2n}}\end{aligned}\end{gathered}\]
lautet also die Weierstraßsche Produktzerlegung der ganzen Funktion $(s-1)\,\zeta(s)$
\[(s-1)\,\zeta(s)=\frac{1}{2}\,e^{Bs}\prod\limits_{n=1}^{\infty}\left(1+\frac{s}{2n}\right)e^{-\frac{s}{2n}}\prod\limits_{\varrho}\left(1-\frac{s}{\varrho}\right)e^{\frac{s}{\varrho}},\]
wo
\[B=b+\frac{C}{2}\]
gesetzt ist.

Am bequemsten für die Anwendungen ist \FR{76-1}{(1)}. Diese Relation liefert weiter:
\FA{76-2}\[\frac{\zeta'(s)}{\zeta(s)}=b-\frac{1}{s-1}-\frac{1}{2}\,\frac{\Gamma'\left(\frac{s}{2}+1\right)}{\Gamma\left(\frac{s}{2}+1\right)}+\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right),\tag{2}\]
wo rechts die Summe absolut konvergiert. An den Nullstellen und am Pol von $\zeta(s)$ haben eben beide Seiten von \FR{76-2}{(2)} einen Pol erster Ordnung.

Auf den Wert der Konstanten $b$ kommt es im folgenden gar nicht an. Er läßt sich aber leicht bestimmen. Denn für $s=0$ liefert \FR{76-2}{(2)}
\[\begin{aligned}\frac{\zeta'(0)}{\zeta(0)}&=b+1-\frac{1}{2}\,\frac{\Gamma'(1)}{\Gamma(1)},\\-2\zeta'(0)&=b+1+\frac{1}{2}C,\end{aligned}\]
und der Wert von $\zeta'(0)$ ergibt sich leicht aus der Funktionalgleichung
\[\zeta(1-s)=\frac{2}{(2\pi)^s}\cos\frac{s\pi}{2}\,\Gamma(s)\,\zeta(s);\]
\Pg{317}denn diese liefert
\[-\frac{\zeta'(1-s)}{\zeta(1-s)}=-\log 2\pi-\frac{\pi}{2}\operatorname{tg}\frac{s\pi}{2}+\frac{\Gamma'(s)}{\Gamma(s)}+\frac{\zeta'(s)}{\zeta(s)},\]
also, da in der Umgebung von $s=1$
\[\begin{aligned}\operatorname{tg}\frac{s\pi}{2}&=-\frac{2}{\pi}\,\frac{1}{s-1}+A_1(s-1)+A_3(s-1)^3+\cdots,\\\frac{\zeta'(s)}{\zeta(s)}&=-\frac{1}{s-1}+C+\cdots\end{aligned}\]
ist,
\[\begin{aligned}-\frac{\zeta'(0)}{\zeta(0)}&=-\log 2\pi-C+C,\\2\,\zeta'(0)&=-\log 2\pi,\\b&=\log 2\pi-1-\frac{1}{2}C.\end{aligned}\]

\setcounter{footnote}{0}\PaperStart{18}{17. Beweis des Nichtverschwindens von ζ(s) in einem größtmöglichen Teile des Streifens 0≤σ≤1.}
\PartTitle{Siebzehntes Kapitel.}{Beweis des Nichtverschwindens von $\zeta(s)$ in einem größtmöglichen Teile des Streifens $0\leq\sigma\leq 1$.}

\Sect{77}{§~77.\SourceMark{77}}{Hilfssatz über die Gammafunktion.}{§ 77. Hilfssatz über die Gammafunktion.}

\textbf{Satz:} {\itshape Für $0\leq\sigma\leq 2$, $t\geq 2$ ist
\[\left|\frac{\Gamma'(s)}{\Gamma(s)}\right|<c_1+\log t,\]
also a fortiori
\[\left|\frac{\Gamma'(s)}{\Gamma(s)}\right|<c_2\log t.\]
\par}

Die zweite Abschätzung genügt für die allernächsten Anwendungen.

\textbf{Beweis:} Aus
\[\frac{1}{\Gamma(s)}=e^{Cs}\,s\prod\limits_{n=1}^{\infty}\left(1+\frac{s}{n}\right)e^{-\frac{s}{n}}\]
folgt
\[\begin{aligned}-\frac{\Gamma'(s)}{\Gamma(s)}&=C+\frac{1}{s}+\sum\limits_{n=1}^{\infty}\left(\frac{1}{s+n}-\frac{1}{n}\right)\\&=C+\frac{1}{s}-s\sum\limits_{n=1}^{\infty}\frac{1}{n(s+n)}.\end{aligned}\]
\Pg{318}Für $0\leq\sigma\leq 2$, $t\geq 2$ ist daher
\[\begin{aligned}\left|\frac{\Gamma'(s)}{\Gamma(s)}\right|&<C+\frac{1}{2}+(\sigma+t)\sum\limits_{n=1}^{\infty}\frac{1}{n\sqrt{(\sigma+n)^2+t^2}}\\&<1+1+(2+t)\sum\limits_{n=1}^{\infty}\frac{1}{n\sqrt{n^2+t^2}}\\&<2+(2+t)\sum\limits_{n=1}^{t}\frac{1}{n\sqrt{t^2}}+(2+t)\sum\limits_{n=t+1}^{\infty}\frac{1}{n\sqrt{n^2}}\\&=2+\frac{2+t}{t}\sum\limits_{n=1}^{t}\frac{1}{n}+(2+t)\sum\limits_{n=t+1}^{\infty}\frac{1}{n^2}\\&=2+\left(1+O\left(\frac{1}{t}\right)\right)(\log t+O(1))+O\left(t\cdot\frac{1}{t}\right)\\&=\log t+O(1),\end{aligned}\]
was zu beweisen war.

\Sect{78}{§~78.\SourceMark{78}}{Beweis des Nichtverschwindens von $\zeta(s)$ in einem Gebiet, dessen Dicke von der Ordnung $\frac{1}{\log t}$ ist.}{§ 78. Beweis des Nichtverschwindens von ζ(s) in einem Gebiet, dessen Dicke von der Ordnung 1/(log t) ist.}

Aus der Gleichung \FR{76-2}{(2)} des \Go{\Here-s-76}{§~76} folgt für $\sigma>1$
\[\sum\limits_{p,m}\frac{\log p}{p^{ms}}=-b+\frac{1}{s-1}+\frac{1}{2}\,\frac{\Gamma'\left(\frac{s}{2}+1\right)}{\Gamma\left(\frac{s}{2}+1\right)}-\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right),\]
also, wenn der reelle Teil genommen wird,
\FA{78-1}\[\left\{\begin{aligned}{}&\sum\limits_{p,m}\frac{\log p\cos(mt\log p)}{p^{m\sigma}}=-b+\frac{\sigma-1}{(\sigma-1)^2+t^2}\\&\quad+\frac{1}{2}\Re\left(\frac{\Gamma'\left(\frac{\sigma}{2}+1+\frac{t}{2}i\right)}{\Gamma\left(\frac{\sigma}{2}+1+\frac{t}{2}i\right)}\right)-\sum\limits_{\varrho}\left(\frac{\sigma-\beta}{(\sigma-\beta)^2+(t-\gamma)^2}+\frac{\beta}{\beta^2+\gamma^2}\right).\end{aligned}\right.\tag{1}\]

Für $1<\sigma\leq 2$, $t\geq 4$ ist, da
\[\begin{gathered}0<\frac{3}{2}<\frac{\sigma}{2}+1\leq 2,\\\frac{t}{2}\geq 2\end{gathered}\]
\Pg{319}ist, nach dem Satz des \Go{\Here-s-77}{§~77}
\[\begin{aligned} \tfrac{1}{2}\Re\left(\frac{\Gamma'\left(\frac{\sigma}{2}+1+\frac{t}{2}i\right)}{\Gamma\left(\frac{\sigma}{2}+1+\frac{t}{2}i\right)}\right) &\leq \tfrac{1}{2}\left|\frac{\Gamma'\left(\frac{\sigma}{2}+1+\frac{t}{2}i\right)}{\Gamma\left(\frac{\sigma}{2}+1+\frac{t}{2}i\right)}\right| \\ &< \tfrac{1}{2}c_2\log\frac{t}{2} \\ &< c_2\log t; \end{aligned}\]
also ist für $1<\sigma\leq 2$, $t\geq 2$
\[\tfrac{1}{2}\Re\left(\frac{\Gamma'\left(\frac{\sigma}{2}+1+\frac{t}{2}i\right)}{\Gamma\left(\frac{\sigma}{2}+1+\frac{t}{2}i\right)}\right) < c_3\log t\]
und daher nach \FR{78-1}{(1)} für $1<\sigma\leq 2$, $t\geq 2$
\FA{78-2}\[\sum\limits_{p,m}\frac{\log p\cos(mt\log p)}{p^{m\sigma}} < c_4\log t-\sum\limits_{\varrho}\left(\frac{\sigma-\beta}{(\sigma-\beta)^2+(t-\gamma)^2}+\frac{\beta}{\beta^2+\gamma^2}\right). \tag{2}\]

Nun ist in $\sum\limits_{\varrho}$ jedes Glied $\geq 0$, da
\[0\leq\beta\leq 1\]
ist; also ist die ganze Summe $\geq 0$ und folglich für $1<\sigma\leq 2$, $t\geq 2$
\[\sum\limits_{p,m}\frac{\log p\cos(mt\log p)}{p^{m\sigma}} < c_4\log t,\]
\FA{78-3}\[-\Re\left(\frac{\zeta'(\sigma+ti)}{\zeta(\sigma+ti)}\right) < c_4\log t. \tag{3}\]

Es bezeichne nun $\beta+\gamma i$ eine bestimmte Nullstelle von $\zeta(s)$, für welche $\gamma\geq 2$ ist, und es werde in \FR{78-2}{(2)} $t=\gamma$ gesetzt. Dann hat $\sum\limits_{\varrho}$ ein Glied
\[\frac{\sigma-\beta}{(\sigma-\beta)^2}+\frac{\beta}{\beta^2+\gamma^2}\geq\frac{1}{\sigma-\beta};\]
da alle anderen Glieder $\geq 0$ sind, ist also für $1<\sigma\leq 2$
\[\sum\limits_{p,m}\frac{\log p\cos(m\gamma\log p)}{p^{m\sigma}} < c_4\log\gamma-\frac{1}{\sigma-\beta},\]
\[\frac{1}{\sigma-\beta} < c_4\log\gamma-\sum\limits_{p,m}\frac{\log p\cos(m\gamma\log p)}{p^{m\sigma}},\]
wo also $c_4$ unabhängig von der speziellen Nullstellenordinate $\gamma$ ($\geq 2$) ist.

Nun ist identisch
\[-\cos\varphi\leq\tfrac{3}{4}+\tfrac{1}{4}\cos 2\varphi;\]
\Pg{320}also ist für $1<\sigma\leq 2$ und alle Nullstellen $\beta+\gamma i$ mit $\gamma\geq 2$
\[\begin{aligned} \frac{1}{\sigma-\beta} &< c_4\log\gamma+\tfrac{3}{4}\sum\limits_{p,m}\frac{\log p}{p^{m\sigma}}+\tfrac{1}{4}\sum\limits_{p,m}\frac{\log p\cos(2m\gamma\log p)}{p^{m\sigma}} \\ &= c_4\log\gamma-\tfrac{3}{4}\frac{\zeta'(\sigma)}{\zeta(\sigma)}-\tfrac{1}{4}\Re\left(\frac{\zeta'(\sigma+2\gamma i)}{\zeta(\sigma+2\gamma i)}\right). \end{aligned}\]

Nach \FR{78-3}{(3)} ist
\[\begin{aligned} -\tfrac{1}{4}\Re\left(\frac{\zeta'(\sigma+2\gamma i)}{\zeta(\sigma+2\gamma i)}\right) &< \tfrac{1}{4}c_4\log(2\gamma) \\ &< c_5\log\gamma. \end{aligned}\]
Ferner ist für $1<\sigma\leq 2$
\[-\frac{\zeta'(\sigma)}{\zeta(\sigma)} < \frac{1}{\sigma-1}+c_6;\]
also ist für $1<\sigma\leq 2$
\FA{78-4}\[\frac{1}{\sigma-\beta} < \tfrac{3}{4}\frac{1}{\sigma-1}+c_7\log\gamma. \tag{4}\]

\FR{78-4}{(4)} lehrt zunächst nochmals (was wir in \Go{\Here-s-45}{§~45} viel einfacher schon gelernt hatten), daß
\[\beta<1\]
ist; in der Tat könnte im Falle
\[\beta=1\]
\FR{78-4}{(4)} für kleine $\sigma-1$ nicht mehr gültig bleiben.

Ferner ergibt sich aus \FR{78-4}{(4)}, wenn
\[\sigma=1+\frac{g}{\log\gamma}\]
gesetzt wird, wo
\[0<\frac{g}{\log 2}\leq 1\]
ist (damit
\[1<\sigma\leq 2\]
ist) und über die Konstante $g$ noch genauer verfügt werden wird,
\[\frac{1}{1-\beta+\frac{g}{\log\gamma}} < \left(\frac{3}{4g}+c_7\right)\log\gamma,\]
\[1-\beta+\frac{g}{\log\gamma} > \frac{1}{\frac{3}{4g}+c_7}\frac{1}{\log\gamma},\]
\[\begin{aligned} 1-\beta &> \left(\frac{1}{\frac{3}{4g}+c_7}-g\right)\frac{1}{\log\gamma} \\ &= \frac{\frac{1}{4}-c_7g}{\frac{3}{4g}+c_7}\frac{1}{\log\gamma}. \end{aligned}\]
\Pg{321}Für alle hinreichend kleinen $g$ ist der Faktor von $\frac{1}{\log \gamma}$ rechts positiv; also ist der \textbf{Satz} bewiesen:

{\itshape Es gibt eine positive Konstante $a$ derart, daß im Gebiete
\[\begin{gathered} t \geq 2, \quad \sigma \geq 1 - \frac{1}{a} \frac{1}{\log t} \\ \zeta(s) \neq 0 \end{gathered}\]
ist.\par}

\Sect{79}{§~79.\SourceMark{79}}{Genauere Abschätzung der Konstanten $a$.}{§ 79. Genauere Abschätzung der Konstanten a.}

Schon der Beweis des Primzahlsatzes aus dem zwölften Kapitel läßt vermuten\footnote{Selbstverständlich ist dies nicht, da damals in dem Gebiet außer
\[\zeta(s) \neq 0\]
noch eine bestimmte obere Abschätzung von $\left|\frac{\zeta'(s)}{\zeta(s)}\right|$ verlangt wurde.}, daß die Abschätzung der Primzahlfunktion $\pi(x)$ um so genauer sein wird, je kleiner die Konstante $a$ des vorigen Satzes ist, wobei die untere Schranke 2 für $t$ ruhig durch irgend eine größere Zahl $t_0$ ersetzt werden kann. Wir suchen also ein möglichst kleines $a$ derart, daß es zu ihm ein solches $t_0$ gibt, daß für
\[\begin{gathered} t \geq t_0, \quad \sigma \geq 1 - \frac{1}{a} \frac{1}{\log t} \\ \zeta(s) \neq 0 \end{gathered}\]
ist. Mit anderen Worten: Wir suchen ein möglichst kleines $a$ derart, daß das Gebiet
\[t \geq 2, \quad \sigma \geq 1 - \frac{1}{a} \frac{1}{\log t}\]
nicht unendlich viele Nullstellen von $\zeta(s)$ enthält.

Ich bin weit entfernt davon, die untere Grenze der $a$ mit dieser Eigenschaft angeben zu können oder auch nur sagen zu können, ob sie $> 0$ oder $= 0$ ist. Ich will aber die Untersuchung wenigstens bis zur Angabe eines bestimmten $a$ durchführen, welches kleiner ist als die bisher in der Literatur vorgekommenen, und werde dabei gleich von dem allgemeinen Ansatz ausgehen, zu welchem eine beliebige Cosinusungleichung im Sinne des \Go{\Here-s-65}{§~65} Anlaß gibt:
\[a_0 + a_1 \cos \varphi + \cdots + a_n \cos n\varphi \geq 0,\]
wo
\[0 < a_0 < a_1, \; a_2 \geq 0, \; \cdots, \; a_n \geq 0\]
ist.

\Pg{322}Aus der Relation \FR{78-1}{(1)} des \Go{\Here-s-78}{vorigen Paragraphen} folgt, wenn ich jetzt die schärfere Fassung des Satzes aus \Go{\Here-s-77}{§~77} anwende, für $1 < \sigma \leq 2$, $t \geq 2$
\FA{79-1}\[\sum\limits_{p,m} \frac{\log p \cos (m t \log p)}{p^{m\sigma}} < \frac{1}{2} \log t + b_1 - \sum\limits_{\varrho} \left( \frac{\sigma - \beta}{(\sigma - \beta)^2 + (t - \gamma)^2} + \frac{\beta}{\beta^2 + \gamma^2} \right), \tag{1}\]
also zunächst
\FA{79-2}\[- \Re \left( \frac{\zeta'(\sigma + ti)}{\zeta(\sigma + ti)} \right) < \frac{1}{2} \log t + b_1. \tag{2}\]

\FR{79-1}{(1)} liefert weiter für $t = \gamma \geq 2$, wo $\gamma$ die Ordinate eines $\varrho$ ist, im Intervall $1 < \sigma \leq 2$
\[\begin{gathered} \sum\limits_{p,m} \frac{\log p \cos (m\gamma \log p)}{p^{m\sigma}} < \frac{1}{2} \log \gamma + b_1 - \frac{1}{\sigma - \beta}, \\ \frac{1}{\sigma - \beta} < \frac{1}{2} \log \gamma + b_1 - \sum\limits_{p,m} \frac{\log p \cos (m\gamma \log p)}{p^{m\sigma}} \\ \leq \frac{1}{2} \log \gamma + b_1 + \sum\limits_{p,m} \frac{\log p \left( \frac{a_0}{a_1} + \frac{a_2}{a_1} \cos (2m\gamma \log p) + \cdots + \frac{a_n}{a_1} \cos (nm\gamma \log p) \right)}{p^{m\sigma}} \\ = \frac{1}{2} \log \gamma + b_1 - \frac{a_0}{a_1} \frac{\zeta'(\sigma)}{\zeta(\sigma)} - \frac{a_2}{a_1} \Re \left( \frac{\zeta'(\sigma + 2\gamma i)}{\zeta(\sigma + 2\gamma i)} \right) - \cdots - \frac{a_n}{a_1} \Re \left( \frac{\zeta'(\sigma + n\gamma i)}{\zeta(\sigma + n\gamma i)} \right), \end{gathered}\]
also, da $n$ fest ist, nach \FR{79-2}{(2)} für $1 < \sigma \leq 2$
\[\begin{aligned} \frac{1}{\sigma - \beta} &< b_2 + \left( \frac{1}{2} + \frac{1}{2} \frac{a_2}{a_1} + \cdots + \frac{1}{2} \frac{a_n}{a_1} \right) \log \gamma + \frac{a_0}{a_1} \frac{1}{\sigma - 1} \\ &= b_2 + \frac{a_0}{a_1} \frac{1}{\sigma - 1} + \frac{a_1 + a_2 + \cdots + a_n}{2a_1} \log \gamma. \end{aligned}\]

Wird
\[\varkappa = \frac{a_0}{a_1}\]
gesetzt und unter $\lambda$ eine beliebige Zahl $> \frac{a_1 + a_2 + \cdots + a_n}{2a_1}$ verstanden, so ist für alle hinreichend großen Nullstellenordinaten $\gamma$ und $1 < \sigma \leq 2$
\FA{79-3}\[\frac{1}{\sigma - \beta} < \varkappa \frac{1}{\sigma - 1} + \lambda \log \gamma. \tag{3}\]

Hierin werde
\[\sigma = 1 + \frac{g}{\log \gamma}\]
gesetzt, wo über die positive Konstante $g$ noch verfügt werden wird. Jedes $g$ hat die Eigenschaft, daß $1 < \sigma \leq 2$ für alle hinreichend großen $\gamma$ ist, also alsdann \FR{79-3}{(3)} angewendet werden kann: \Pg{323}
\[\begin{aligned} \frac{1}{1 - \beta + \frac{g}{\log \gamma}} &< \left( \frac{\varkappa}{g} + \lambda \right) \log \gamma, \\ 1 - \beta + \frac{g}{\log \gamma} &> \frac{1}{\frac{\varkappa}{g} + \lambda} \frac{1}{\log \gamma}, \\ 1 - \beta &> \left( \frac{1}{\frac{\varkappa}{g} + \lambda} - g \right) \frac{1}{\log \gamma} \\ &= \frac{1 - \varkappa - \lambda g}{\frac{\varkappa}{g} + \lambda} \frac{1}{\log \gamma}. \end{aligned}\]

Ich wähle nun die Konstante $g$ so, daß
\[\frac{1 - \varkappa - \lambda g}{\frac{\varkappa}{g} + \lambda} = \frac{1}{\frac{\varkappa}{g} + \lambda} - g\]
möglichst groß ist. Aus
\[\begin{aligned} 0 &= \frac{d}{dg} \left( \frac{1}{\frac{\varkappa}{g} + \lambda} - g \right) \\ &= \frac{1}{\left( \frac{\varkappa}{g} + \lambda \right)^2} \frac{\varkappa}{g^2} - 1 \end{aligned}\]
folgt
\[\begin{aligned} \frac{\varkappa}{(\varkappa + \lambda g)^2} &= 1, \\ g &= \frac{\sqrt{\varkappa} - \varkappa}{\lambda}, \end{aligned}\]
eine wegen
\[0 < a_0 < a_1\]
positive Größe. Das Maximum ist
\[\frac{1 - \sqrt{\varkappa}}{\lambda} - \frac{\sqrt{\varkappa} - \varkappa}{\lambda} = \frac{(1 - \sqrt{\varkappa})^2}{\lambda};\]
für alle hinreichend großen $\gamma (\gamma \geq t_0)$ ist also
\[1 - \beta > \frac{(1 - \sqrt{\varkappa})^2}{\lambda} \frac{1}{\log \gamma};\]
mit anderen Worten: Das $a$ unseres Problems kann jede Zahl
\[\begin{aligned}{}&> \frac{\frac{a_1 + a_2 + \cdots + a_n}{2a_1}}{\left( 1 - \sqrt{\frac{a_0}{a_1}} \right)^2} \\ &= \frac{a_1 + a_2 + \cdots + a_n}{2 (\sqrt{a_1} - \sqrt{a_0})^2} \end{aligned}\]
\Pg{324}bedeuten. Im vorigen Paragraphen war
\[\begin{gathered} n = 2, \; a_0 = 3, \; a_1 = 4, \; a_2 = 1, \\ \begin{aligned} \frac{a_1 + a_2}{2 (\sqrt{a_1} - \sqrt{a_0})^2} &= \frac{5}{2 (2 - \sqrt{3})^2} \\ &= \frac{5 (2 + \sqrt{3})^2}{2} \\ &= \frac{5}{2} (7 + 4 \sqrt{3}) \\ &= \frac{35}{2} + 10 \sqrt{3} \\ &= 34, 82 \cdots. \end{aligned} \end{gathered}\]

Unter Benutzung der kubischen Ungleichung aus \Go{\Here-s-65}{§~65}
\[5 + 8 \cos \varphi + 4 \cos 2\varphi + \cos 3\varphi \geq 0\]
ergibt sich, daß $a$ jede Zahl
\[\begin{aligned}{}&> \frac{13}{2 (\sqrt{8} - \sqrt{5})^2} \\ &= \frac{13}{2 (13 - 4 \sqrt{10})} \\ &= \frac{13 (13 + 4 \sqrt{10})}{18} \\ &= 18, 52 \cdots \end{aligned}\]
bedeuten kann.

\setcounter{footnote}{0}\PaperStart{19}{18. Anwendung auf das Primzahlproblem.}
\PartTitle{Achtzehntes Kapitel.}{Anwendung auf das Primzahlproblem.}

\Sect{80}{§~80.\SourceMark{80}}{Abschätzungen von $\zeta(s)$ und $\frac{\zeta'(s)}{\zeta(s)}$.}{§ 80. Abschätzungen von ζ(s) und ζ'(s)/ζ(s).}

Es sei die Zahl $a > 0$ so beschaffen, daß für
\[\begin{gathered} t \geq t_0, \quad \sigma \geq 1 - \frac{1}{a} \frac{1}{\log t} \\ \zeta(s) \neq 0 \end{gathered}\]
ist. Das Ziel dieses Kapitels ist, zu beweisen, daß alsdann für alle
\[\alpha < \frac{1}{\sqrt{a}}\]
\FA{80-1}\[\pi(x) = \operatorname{Li}(x) + O\left(x e^{-\alpha \sqrt{\log x}}\right) \tag{1}\]
ist.

\Pg{325}Da überhaupt ein $a$ nach dem Vorangehenden vorhanden ist, so wird \FR{80-1}{(1)} für ein gewisses $\alpha > 0$ bewiesen sein, also für jedes $\delta > 0$ die Richtigkeit der Relation
\[\pi(x) = \operatorname{Li}(x) + O\left(xe^{-\sqrt[2+\delta]{\log x}}\right),\]
was die Ergebnisse des \Go{\Here-s-65}{§~65} verschärft.

In diesem Paragraphen müssen einige Hilfssätze über $\zeta(s)$ und $\frac{\zeta'(s)}{\zeta(s)}$ vorangeschickt werden.

\textbf{Satz:} {\itshape Wenn $c$ irgend eine positive Konstante bezeichnet, ist für
\[\begin{gathered} t \geq 3,\ \sigma \geq 1 - \frac{c}{\log t} \\ |\zeta(s)| < c_1 \log t. \end{gathered}\]
\par}

\textbf{Beweis:} $t_0 \geq 3$ sei so gewählt, daß
\[\frac{c}{\log t_0} < 1\]
ist; dann gilt für $t \geq t_0$, $\sigma \geq 1 - \frac{c}{\log t}$ wegen $\sigma > 0$ nach \Go{\Here-s-46}{§~46} die Gleichung
\[\zeta(s) = \sum\limits_{n=1}^{t+1} \frac{1}{n^s} + \frac{1}{s-1} \frac{1}{([t]+1)^{s-1}} - s \sum\limits_{n=t+1}^{\infty} \int\limits_0^1 \frac{u\,du}{(n+u)^{s+1}};\]
für $t \geq t_0$, $1 - \frac{c}{\log t} \leq \sigma \leq 2$ ist also
\[\begin{aligned} |\zeta(s)| &< \sum\limits_{n=1}^{t+1} \frac{1}{n^{1-\frac{c}{\log t}}} + \frac{1}{t} \frac{1}{([t]+1)^{-\frac{c}{\log t}}} + (2+t) \sum\limits_{n=t+1}^{\infty} \int\limits_0^1 \frac{du}{(n+u)^{2-\frac{c}{\log t}}} \\ &= O((t+1)^{\frac{c}{\log t}} \log t) + O\left(\frac{1}{t}(t+1)^{\frac{c}{\log t}}\right) + O\left(t \int\limits_t^{\infty} \frac{du}{u^{2-\frac{c}{\log t}}}\right) \\ &= O(\log t) + O\left(t \frac{1}{1-\frac{c}{\log t}} \frac{1}{t^{1-\frac{c}{\log t}}}\right) \\ &= O(\log t) + O(1) \\ &= O(\log t). \end{aligned}\]
Für $\sigma \geq 2$ ist $|\zeta(s)|$ sogar unterhalb einer endlichen Schranke gelegen und im endlichen Gebiet
\[3 \leq t \leq t_0,\ 1 - \frac{c}{\log t} \leq \sigma \leq 2\]
desgleichen.

\Pg{326}\textbf{Satz:} {\itshape Wenn für $t \geq t_0$ (wo $t_0 \geq 3$ ist), $\sigma \geq 1 - \frac{1}{a} \frac{1}{\log t}$
\[\zeta(s) \neq 0\]
ist, so ist nach Annahme irgend eines positiven
\[b < \frac{1}{a}\]
für $t \geq t_0$, $\sigma \geq 1 - \frac{b}{\log t}$
\[\left|\frac{\zeta'(s)}{\zeta(s)}\right| < c_2 \log^3 t.\]
\par}

Auf die 3 im Exponenten der Behauptung kommt es in der Folge nicht an; es wäre nutzlos, sie zu verkleinern. Wesentlich ist, daß es überhaupt für jedes positive
\[b < \frac{1}{a}\]
eine endliche Potenz von $\log t$ gibt, welche eine obere Schranke für
\[\left|\frac{\zeta'(s)}{\zeta(s)}\right|\]
im Gebiete der Behauptung darstellt.

\textbf{Beweis:} Zwischen $b$ und $\frac{1}{a}$ mögen zwei Zahlen $b_1$ und $b_2$ eingeschoben werden:
\[b < b_1 < b_2 < \frac{1}{a}.\]

Die für $\sigma > 1$ durch die Dirichletsche Reihe
\[\sum\limits_{p,m} \frac{1}{mp^{ms}}\]
definierte Funktion
\[\Zeta(s) = \log \zeta(s)\]
ist auch für $t \geq t_0$, $1 \geq \sigma \geq 1 - \frac{1}{a} \frac{1}{\log t}$ regulär. Die Ungleichung des ersten Satzes aus \Go{\Here-s-73}{§~73}
\FA{80-2}\[|F(s)| \leq |\gamma| + |\beta| \frac{r+\varrho}{r-\varrho} + 2A \frac{\varrho}{r-\varrho} \tag{2}\]
wende ich auf
\[\begin{aligned} F(s) &= \Zeta(s), \\ s_0 &= 2 + ti, \\ r &= 1 + \frac{b_2}{\log t}, \\ \varrho &= 1 + \frac{b_1}{\log t} \end{aligned}\]
\Pg{327}an. Das kann ich für alle hinreichend großen $t$. Denn alle Punkte $u + vi$ des Kreises $|s - s_0| \leq r$ gehören für hinreichend große $t$ (für $t \geq t_1$) dem Gebiet
\[v \geq t_0,\ u \geq 1 - \frac{1}{a} \frac{1}{\log v}\]
an, weil
\[t - 1 - \frac{b_2}{\log t} \leq v \leq t + 1 + \frac{b_2}{\log t}\]
und
\FA{80-3}\[u \geq 1 - \frac{b_2}{\log t} \tag{3}\]
ist, wo die rechte Seite von \FR{80-3}{(3)} gewiß für alle hinreichend großen $t$ den Wert
\[1 - \frac{1}{a} \frac{1}{\log\left(t + 1 + \frac{b_2}{\log t}\right)}\]
übertrifft.

Für $t \geq t_1$ liefert also \FR{80-2}{(2)}, da mit Rücksicht auf
\[\Re \Zeta(s) = \log |\zeta(s)|\]
nach dem vorigen Satz
\[\begin{aligned} A &< c_3 + \log \log \left(t + 1 + \frac{b_2}{\log t}\right) \\ &< c_4 \log \log t \end{aligned}\]
ist und
\[\begin{aligned} |\beta| &\leq \log \zeta(2) \\ &= c_5, \\ |\gamma| &\leq \log \zeta(2) \\ &= c_5 \end{aligned}\]
ist, im Kreise $|s - s_0| \leq \varrho$, d. h. im Kreise $|s - (2 + ti)| \leq 1 + \frac{b_1}{\log t}$, d. h. insbesondere für $s = \sigma + ti$, $1 - \frac{b_1}{\log t} \leq \sigma \leq 2$
\[\begin{aligned} |\Zeta(s)| &< c_5 + c_5 \frac{r+\varrho}{r-\varrho} + 2c_4 \log \log t \frac{\varrho}{r-\varrho} \\ &= c_5 + c_5 \frac{2 + \frac{b_1+b_2}{\log t}}{\frac{b_2-b_1}{\log t}} + 2c_4 \log \log t \frac{1 + \frac{b_1}{\log t}}{\frac{b_2-b_1}{\log t}} \\ &< c_6 \log t \log \log t \\ &< c_6 \log^2 t. \end{aligned}\]
Also ist für $s = \sigma + ti$, $t \geq t_0$, $\sigma \geq 1 - \frac{b_1}{\log t}$
\[|\Zeta(s)| < c_7 \log^2 t.\]

\Pg{328}Für $\sigma \geq 1 - \frac{b}{\log t}$ gehört nun der Kreis um $s$ mit dem Radius $\frac{b_1-b}{2 \log t}$ dem Gebiet
\[v \geq t_0,\ u \geq 1 - \frac{b_1}{\log v}\]
an, wenn nur $t$ hinreichend groß ist ($t \geq t_2$), da
\[\begin{gathered} t - \frac{b_1-b}{2 \log t} \leq v \leq t + \frac{b_1-b}{2 \log t}, \\ \begin{aligned} u &\geq 1 - \frac{b}{\log t} - \frac{b_1-b}{2 \log t} \\ &= 1 - \frac{b+b_1}{2} \frac{1}{\log t} \end{aligned} \end{gathered}\]
ist, was von einem gewissen $t$ an
\[> 1 - b_1 \frac{1}{\log\left(t + \frac{b_1-b}{2 \log t}\right)}\]
ist. Für $t \geq t_2$, $\sigma \geq 1 - \frac{b}{\log t}$ ist also
\[|\Zeta'(s)| = \left|\frac{\zeta'(s)}{\zeta(s)}\right|\]
höchstens gleich dem Maximum von $|\Zeta(s)|$ auf dem Kreise um $s$ mit dem Radius $\frac{b_1-b}{2 \log t}$, dividiert durch den Radius, d. h.
\[\begin{aligned} \left|\frac{\zeta'(s)}{\zeta(s)}\right| &< \frac{c_7 \log^2 \left(t + \frac{b_1-b}{2} \frac{1}{\log t}\right)}{\frac{b_1-b}{2} \frac{1}{\log t}} \\ &< c_8 \log^3 t. \end{aligned}\]
Also ist für $t \geq t_0$, $\sigma \geq 1 - \frac{b}{\log t}$
\[\left|\frac{\zeta'(s)}{\zeta(s)}\right| < c_2 \log^3 t,\]
was zu beweisen war.

\Sect{81}{§~81.\SourceMark{81}}{Anwendung auf die Primzahlfunktion $\pi(x)$.}{§ 81. Anwendung auf die Primzahlfunktion π(x).}

Aus den in \Go{\Here-s-65}{§~65} angestellten Überlegungen in Verbindung mit dem Satz des \Go{\Here-s-78}{§~78} und dem zweiten Satz des \Go{\Here-s-80}{§~80} folgt schon, daß für alle $\delta > 0$
\[\pi(x) = \operatorname{Li}(x) + O\left(xe^{-\sqrt[2+\delta]{\log x}}\right)\]
\Pg{329}ist. Es besteht nun aber genauer und beim gegenwärtigen Stande der Wissenschaft am genauesten der

\textbf{Satz:} {\itshape Die Konstante $a$ sei so beschaffen, daß für $t \geq t_0$, $\sigma \geq 1 - \frac{1}{a}\,\frac{1}{\log t}$
\[\zeta(s) \neq 0\]
ist; es sei z. B.\footnote{Oder $a = 18{,}53$. Vgl. den Schluß des \Go{\Here-s-79}{§~79}.} $a = 20$. Dann ist für alle
\[\begin{gathered} \alpha < \frac{1}{\sqrt{a}} \\ \pi(x) = \operatorname{Li}(x) + O\left(xe^{-\alpha\sqrt{\log x}}\right); \end{gathered}\]
es ist also z. B.
\[\pi(x) = \operatorname{Li}(x) + O\left(xe^{-\frac{1}{5}\sqrt{\log x}}\right).\]
\par}

\textbf{Beweis:} $t_0$ darf $\geq 3$ angenommen werden. Es sei
\[\alpha < \frac{1}{\sqrt{a}}\]
fest gegeben. Es mögen zwischen $\alpha^2$ und $\frac{1}{a}$ zwei Zahlen $b_0$ und $b$ eingeschoben werden:
\[\alpha^2 < b_0 < b < \frac{1}{a}.\]

Nach dem zweiten Satz des \Go{\Here-s-80}{vorigen Paragraphen} ist für $t \geq t_0$, $\sigma \geq 1 - \frac{b}{\log t}$
\[\left|\frac{\zeta'(s)}{\zeta(s)}\right| < c_2 \log^3 t,\]
also für $|t| \geq t_0$, $\sigma \geq 1 - \frac{b}{\log |t|}$
\[\left|\frac{\zeta'(s)}{\zeta(s)}\right| < c_2 \log^3 |t|.\]

$\Theta$ werde so gewählt, daß
\[\begin{gathered} 0 < \Theta < 1, \\ \Theta > 1 - \frac{b}{\log t_0} \end{gathered}\]
ist und daß für $-t_0 \leq t \leq t_0$, $\sigma \geq \Theta$
\[\zeta(s) \neq 0,\]
also, exkl. $s = 1$, $\frac{\zeta'(s)}{\zeta(s)}$ dort regulär ist.

\Pg{330}Es ist (vgl. \Go{\Here-s-50}{§~50})
\[2\pi i \sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n} = -\int\limits_{2-x^2 i}^{2+x^2 i} \frac{x^s}{s^2}\,\frac{\zeta'(s)}{\zeta(s)}\,ds + O(1).\]

Es werde, $x > \sqrt{t_0}$ vorausgesetzt, der Cauchysche Satz auf den Integranden
\[\frac{x^s}{s^2}\,\frac{\zeta'(s)}{\zeta(s)}\]
und folgenden Integrationsweg $ABCDEFGHA$ angewendet, auf und in welchem nach dem Bewiesenen der Integrand bis auf den Pol $s = 1$ mit dem Residuum $-x$ regulär ist:
\[\begin{aligned} A &= 2 - x^2 i, \\ B &= 2 + x^2 i = \bar{A}, \\ C &= 1 - \frac{b}{\log(x^2)} + x^2 i, \\ D &= 1 - \frac{b}{\log t_0} + t_0 i, \\ E &= \Theta + t_0 i, \\ F &= \Theta - t_0 i = \bar{E}, \\ G &= 1 - \frac{b}{\log t_0} - t_0 i = \bar{D}, \\ H &= 1 - \frac{b}{\log(x^2)} - x^2 i = \bar{C}, \end{aligned}\]
wo $AB$, $BC$, $DE$, $EF$, $FG$, $HA$ geradlinig sind und $CD$, $GH$ auf der Kurve
\[\sigma = 1 - \frac{b}{\log |t|}\]
verlaufen. Dann ist
\FA{81-1}\[2\pi i \sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n} = 2\pi i x + \int\limits_{B}^{C} + \int\limits_{C}^{D} + \int\limits_{D}^{E} + \int\limits_{E}^{F} + \int\limits_{F}^{G} + \int\limits_{G}^{H} + \int\limits_{H}^{A} + O(1). \tag{1}\]

Hierin ist
\[\begin{gathered} \int\limits_{D}^{E} + \int\limits_{E}^{F} + \int\limits_{F}^{G} = O(x^{\Theta}), \\ \left|\int\limits_{B}^{C}\right| = \left|\int\limits_{H}^{A}\right| \end{gathered}\]
\Pg{331}
\[\begin{aligned}{}&= O\int\limits_{1-\frac{b}{\log t_0}}^{2} \frac{x^2}{x^4} \log^3 x\, d\sigma \\ &= O\left(\frac{\log^3 x}{x^2}\right), \\ \left|\int\limits_{C}^{D}\right| &= \left|\int\limits_{G}^{H}\right| \\ &= O\int\limits_{t_0}^{x^2} \frac{x^{1-\frac{b}{\log t}}}{t^2} \log^3 t\, dt \\ &= O\left(x \log^3 x \int\limits_{2}^{x^2} \frac{x^{-\frac{b}{\log t}}}{t^2}\, dt\right). \end{aligned}\]
Nun ist
\[\int\limits_{2}^{x^2} \frac{x^{-\frac{b}{\log t}}}{t^2}\, dt = \int\limits_{2}^{x^2} \frac{x^{-\frac{b}{\log t}}}{t^{1-\frac{1}{\log x}}}\,\frac{dt}{t^{1+\frac{1}{\log x}}};\]
bei festem $x > e$ hat die Funktion von $t$
\[\frac{x^{-\frac{b}{\log t}}}{t^{1-\frac{1}{\log x}}} = e^{-\frac{b\log x}{\log t}-\left(1-\frac{1}{\log x}\right)\log t},\]
welche für $t > 1$ positiv ist und für $\lim\limits_{t=1}$ sowie $\lim\limits_{t=\infty}$ verschwindet, ihr Maximum bei der Wurzel von
\[\begin{aligned} 0 &= \frac{d}{dt}\left(\frac{b\log x}{\log t} + \left(1 - \frac{1}{\log x}\right)\log t\right) \\ &= -\frac{b\log x}{t\log^2 t} + \frac{1-\frac{1}{\log x}}{t}, \\ \log^2 t &= \frac{b\log x}{1-\frac{1}{\log x}}, \\ \log t &= \sqrt{\frac{b\log x}{1-\frac{1}{\log x}}}; \end{aligned}\]
\Pg{332}das Maximum ist
\[\begin{aligned} e^{-b\log x\sqrt{\frac{1-\frac{1}{\log x}}{b\log x}}-\left(1-\frac{1}{\log x}\right)\sqrt{\frac{b\log x}{1-\frac{1}{\log x}}}} &= e^{-2\sqrt{b}\sqrt{\log x}\sqrt{1-\frac{1}{\log x}}} \\ &= O\left(e^{-2\sqrt{b}\sqrt{\log x}}\right), \end{aligned}\]
da
\[\begin{aligned} \sqrt{\log x}\sqrt{1-\frac{1}{\log x}} &= \sqrt{\log x}\left(1 + O\left(\frac{1}{\log x}\right)\right) \\ &= \sqrt{\log x} + O\left(\frac{1}{\sqrt{\log x}}\right) \\ &= \sqrt{\log x} + O(1) \end{aligned}\]
ist; daher ist
\[\begin{aligned} \int\limits_{2}^{x^2} \frac{x^{-\frac{b}{\log t}}}{t^2}\, dt &= O\left(e^{-2\sqrt{b}\sqrt{\log x}} \int\limits_{2}^{x^2} \frac{dt}{t^{1+\frac{1}{\log x}}}\right) \\ &= O\left(e^{-2\sqrt{b}\sqrt{\log x}} \int\limits_{1}^{\infty} \frac{dt}{t^{1+\frac{1}{\log x}}}\right) \\ &= O\left(\log x\, e^{-2\sqrt{b}\sqrt{\log x}}\right), \end{aligned}\]
also, wenn alle Integralabschätzungen in \FR{81-1}{(1)} eingesetzt werden,
\[\begin{aligned} \sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n} &= x + O\left(x \log^4 x\, e^{-2\sqrt{b}\sqrt{\log x}}\right), \\ &= x + O\left(xe^{-2\sqrt{b_0}\sqrt{\log x}}\right). \end{aligned}\]

Hieraus folgt, wenn
\[\delta = \delta(x) = e^{-\sqrt{b_0}\sqrt{\log x}}\]
gesetzt wird,
\[\begin{gathered} \sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n} = x + O(\delta^2 x), \\ \sum\limits_{n=1}^{x+\delta x} \Lambda(n) \log \frac{x+\delta x}{n} = x + \delta x + O(\delta^2 x), \\ \log(1+\delta) \sum\limits_{n=1}^{x} \Lambda(n) + \sum\limits_{n=x+1}^{x+\delta x} \Lambda(n) \log \frac{x+\delta x}{n} = \delta x + O(\delta^2 x), \end{gathered}\]
\Pg{333}
\[\begin{aligned} \log(1+\delta)\psi(x) &= \delta x + O(\delta^2 x) + O\sum\limits_{n=x+1}^{x+\delta x}\log n\log(1+\delta) \\ &= \delta x + O(\delta^2 x) + O(\delta x\log(x+\delta x)\cdot\delta) \\ &= \delta x + O(\delta^2 x) + O(\delta^2 x\log x) \\ &= \delta x + O(\delta^2 x\log x), \\ \psi(x) &= \frac{\delta}{\log(1+\delta)}x + O(\delta x\log x) \\ &= x + O(\delta x) + O(\delta x\log x) \\ &= x + O\left(xe^{-\sqrt{b_0}\sqrt{\log x}}\log x\right), \end{aligned}\]
also wegen
\[\begin{gathered} \alpha < \sqrt{b_0} \\ \psi(x) = x + O\left(xe^{-\alpha\sqrt{\log x}}\right), \\ \vartheta(x) = x + O\left(xe^{-\alpha\sqrt{\log x}}\right); \end{gathered}\]
daraus folgt schließlich
\[\begin{aligned} \pi(x) &= \sum\limits_{n=2}^{x}\frac{1}{\log n} + O\sum\limits_{n=2}^{x}ne^{-\alpha\sqrt{\log n}}\left(\frac{1}{\log n} - \frac{1}{\log(n+1)}\right) + O\left(\frac{xe^{-\alpha\sqrt{\log x}}}{\log x}\right) \\ &= \operatorname{Li}(x) + O\left(xe^{-\alpha\sqrt{\log x}}\right) + O\int\limits_{1}^{x}e^{-\alpha\sqrt{\log u}}du \\ &= \operatorname{Li}(x) + O\left(xe^{-\alpha\sqrt{\log x}}\right) + O\int\limits_{1}^{xe^{-\alpha\sqrt{\log x}}}e^{-\alpha\sqrt{\log u}}du + O\int\limits_{xe^{-\alpha\sqrt{\log x}}}^{x}e^{-\alpha\sqrt{\log u}}du \\ &= \operatorname{Li}(x) + O\left(xe^{-\alpha\sqrt{\log x}}\right) + O\left(xe^{-\alpha\sqrt{\log x}}\right) + O\left(xe^{-\alpha\sqrt{\log x-\alpha\sqrt{\log x}}}\right) \\ &= \operatorname{Li}(x) + O\left(xe^{-\alpha\sqrt{\log x}}\right). \end{aligned}\]

\setcounter{footnote}{0}\PaperStart{20}{19. Beweis genauer Formeln für gewisse endliche über Primzahlen erstreckte Summen.}
\PartTitle{Neunzehntes Kapitel.}{Beweis genauer Formeln für gewisse endliche über Primzahlen erstreckte Summen.}

\Sect{82}{§~82.\SourceMark{82}}{Hilfssätze über die Gammafunktion.}{§ 82. Hilfssätze über die Gammafunktion.}

In diesem Kapitel wird u. a. die genaue Formel für $f(x)$ aus \Go{\Here-s-5}{§~5} der Einleitung bewiesen werden und auch zugleich eine allgemeinere für \Pg{334}
\[f(x, r) = \sideset{}{'}\sum\limits_{p^m \leq x}\frac{1}{m}\frac{1}{p^{mr}},\]
wo $r$ ein komplexer Parameter ist (der bei $f(x)$ den Wert $0$ hat) und wo der Strich in $\sideset{}{'}\sum$ anzeigt, daß im Falle $x = p_0^{m_0}$ das letzte Glied nur $\frac{1}{2}$mal zu zählen ist. Ebenso werde ich unterwegs eine Formel für
\[\begin{aligned} -\frac{\partial}{\partial r}f(x, r) &= F(x, r) \\ &= \sideset{}{'}\sum\limits_{p^m \leq x}\frac{\log p}{p^{mr}} \end{aligned}\]
entwickeln, wo auch bei $x = p_0^{m_0}$ das letzte Glied den Faktor $\frac{1}{2}$ enthält, also insbesondere ($r = 0$)
\[F(x, 0)\left\{\begin{array}{ll} = \psi(x) & \text{für } x \neq p^m \text{ bei allen } p, m, \\ = \psi(x) - \frac{1}{2}\log p_0 & \text{für } x = p_0^{m_0} \end{array}\right.\]
ist.

Diese genauen Formeln sind übrigens nicht die wichtigsten Gesetze der Primzahltheorie; denn sie sind entsprechend kompliziert und enthalten unendliche Reihen, in welchen die Nullstellen von $\zeta(s)$ auftreten, über welche man noch recht wenig orientiert ist. Das Problem, diese Formeln zu beweisen, ist mehr durch die Schwierigkeit berühmt, bei diesen geringen Kenntnissen über die komplexen Nullstellen $\varrho$ doch die Richtigkeit der Resultate festzustellen, als durch die aus den Formeln zur Zeit fließenden Aufklärungen über das Primzahlgesetz, welches in der asymptotischen, aber dafür so kurzen Gleichung
\[\pi(x) \sim \frac{x}{\log x}\]
einen viel prägnanteren Ausdruck hat.

In diesem Paragraphen will ich nur einen Hilfssatz über die Gammafunktion beweisen, der zum Teil schon früher (im \Go{\Here-s-77}{§~77}) vorkam.

\textbf{Satz:} {\itshape Für $-1 \leq \sigma \leq 2$, $t \geq 2$ und für $\sigma \geq 2$, $t \geq 0$ ist
\[\left|\frac{\Gamma'(s)}{\Gamma(s)}\right| < c_1\log|s|.\]
\par}

\textbf{Beweis:} Aus
\[\frac{\Gamma'(s)}{\Gamma(s)} = -C - \frac{1}{s} + s\sum\limits_{n=1}^{\infty}\frac{1}{n(s+n)}\]
folgt für obige $s$, die ja alle einen absoluten Betrag $\geq 2$ haben,
\[\left|\frac{\Gamma'(s)}{\Gamma(s)}\right| < 1 + \frac{1}{2} + |s|\sum\limits_{n=1}^{\infty}\frac{1}{n|s+n|},\]
\Pg{335}also, da durchweg
\[\begin{aligned} |s+n| &\geq |s+1|, \\ |s+n| &\geq n-1 \end{aligned}\]
ist,
\[\begin{aligned} \left|\frac{\Gamma'(s)}{\Gamma(s)}\right| &< 2 + |s|\sum\limits_{n=1}^{|s|}\frac{1}{n|s+1|} + |s|\sum\limits_{n=|s|+1}^{\infty}\frac{1}{n(n-1)} \\ &< 2 + \frac{|s|}{|s+1|}c_2\log|s| + |s|\frac{c_3}{|s|} \\ &< c_1\log|s|. \end{aligned}\]

Ich füge noch einen Hilfssatz über die Funktion $\operatorname{ctg}$ hinzu:

\textbf{Satz:} {\itshape 1. Für $t \leq -1$ und 2. für $t \leq 0$, $\sigma = -z$, wo $z$ eine ungerade ganze Zahl $\geq 3$ ist, ist
\[\left|\operatorname{ctg}\frac{s\pi}{2}\right| < c_4.\]
\par}

Hierbei soll $c_4$ auch von $z$ unabhängig sein.

\textbf{Beweis:} Es ist
\[\begin{aligned} \operatorname{ctg}\frac{s\pi}{2} &= \frac{\cos\frac{s\pi}{2}}{\sin\frac{s\pi}{2}} \\ &= i\,\frac{e^{\frac{s\pi}{2}i} + e^{-\frac{s\pi}{2}i}}{e^{\frac{s\pi}{2}i} - e^{-\frac{s\pi}{2}i}} \\ &= i\,\frac{e^{s\pi i} + 1}{e^{s\pi i} - 1}, \\ \left|\operatorname{ctg}\frac{s\pi}{2}\right| &= \left|\frac{e^{\pi i(\sigma+ti)} + 1}{e^{\pi i(\sigma+ti)} - 1}\right|. \end{aligned}\]

1. Für $t \leq -1$ ist also
\[\begin{aligned} \left|\operatorname{ctg}\frac{s\pi}{2}\right| &\leq \frac{e^{-\pi t} + 1}{e^{-\pi t} - 1} \\ &\leq \frac{e^{\pi} + 1}{e^{\pi} - 1}. \end{aligned}\]

2. Für $\sigma = -z\,(z = 3,5, \cdots)$, $t \leq 0$ ist
\[e^{\pi i(\sigma+ti)} = -e^{-\pi t},\]
also
\[\begin{aligned} \left|\operatorname{ctg}\frac{s\pi}{2}\right| &= \frac{e^{-\pi t} - 1}{e^{-\pi t} + 1} \\ &< 1. \end{aligned}\]

\Sect{83}{\Pg{336}§~83.\SourceMark{83}}{Abschätzung von $\left|\frac{\zeta'(s)}{\zeta(s)}\right|$.}{§ 83. Abschätzung von |ζ'(s)/ζ(s)|.}

\textbf{Satz:} {\itshape 1. Für $\sigma \leq -1$, $|t| \geq 1$ und 2. für $\sigma = -z\,(z = 3, 5, \cdots)$, $t \gtreqless 0$ ist
\[\left|\frac{\zeta'(s)}{\zeta(s)}\right| < c_5\log|s|.\]
\par}

\textbf{Beweis:} Nach der Funktionalgleichung
\[\zeta(1-s) = \frac{2}{(2\pi)^s}\cos\frac{s\pi}{2}\,\Gamma(s)\zeta(s)\]
ist
\[\begin{gathered} \zeta(s) = \frac{2}{(2\pi)^{1-s}}\sin\frac{s\pi}{2}\,\Gamma(1-s)\zeta(1-s), \\ \frac{\zeta'(s)}{\zeta(s)} = \log(2\pi) + \frac{\pi}{2}\operatorname{ctg}\frac{s\pi}{2} - \frac{\Gamma'(1-s)}{\Gamma(1-s)} - \frac{\zeta'(1-s)}{\zeta(1-s)}. \end{gathered}\]
Aus Symmetriegründen genügt es, 1. die Viertelebene $\sigma \leq -1$, $t \leq -1$ und 2. die \Example{58}Halbgeraden $\sigma = -z$, $t \leq 0$ zu betrachten. Alsdann gehört $s$ dem Gebiet an, für welches der zweite Satz des \Go{\Here-s-82}{§~82} bewiesen ist, $1-s$ dem Bereich, für welchen der erste Satz des \Go{\Here-s-82}{§~82} gilt. Ferner ist für $\sigma \leq -1$ (also gewiß für alle in Betracht kommenden $s$)
\[\left|\frac{\zeta'(1-s)}{\zeta(1-s)}\right| \leq \sum\limits_{p,m}\frac{\log p}{p^{2m}};\]
daher ist für alle $s$ der Behauptung
\[\begin{aligned} \left|\frac{\zeta'(s)}{\zeta(s)}\right| &< \log(2\pi) + \frac{\pi}{2}c_4 + c_1\log|1-s| + c_6 \\ &< c_7\log|1-s|, \end{aligned}\]
und dies ist
\[< c_5\log|s|,\]
da in jenem Gebiet die Größe
\[\left|\frac{1-s}{s}\right|\]
unter einer endlichen Schranke $c_8$ liegt, also
\[\begin{aligned} \log|1-s| &< \log(c_8|s|) \\ &= \log c_8 + \log|s| \\ &< c_9\log|s| \end{aligned}\]
ist.

\Sect{84}{\Pg{337}§~84.\SourceMark{84}}{Hilfssätze über die Verteilung der komplexen Nullstellen von $\zeta(s)$.}{§ 84. Hilfssätze über die Verteilung der komplexen Nullstellen von ζ(s).}

\textbf{Satz:} {\itshape Es sei $T > 0$, $N(T)$ die Anzahl der Nullstellen
\[\varrho = \beta + \gamma i\]
von $\zeta(s)$, deren Ordinate $\gamma$ dem Intervall
\[0 < \gamma \leq T\]
angehört. Dann ist
\[N(T + 1) - N(T) = O(\log T).\]
\par}

\textbf{Beweis:} In \Go{\Here-s-76}{§~76} war die Identität bewiesen:
\[\frac{\zeta'(s)}{\zeta(s)} = b - \frac{1}{s - 1} - \frac{1}{2} \frac{\Gamma'\left(\frac{s}{2} + 1\right)}{\Gamma\left(\frac{s}{2} + 1\right)} + \sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right),\]
d. h.
\FA{84-1}\[\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) = \frac{\zeta'(s)}{\zeta(s)} - b + \frac{1}{s - 1} + \frac{1}{2} \frac{\Gamma'\left(\frac{s}{2} + 1\right)}{\Gamma\left(\frac{s}{2} + 1\right)}. \tag{1}\]
Für $s = 2 + Ti$ ist
\[\left| \frac{\zeta'(s)}{\zeta(s)} \right| \leq - \frac{\zeta'(2)}{\zeta(2)}\]
und nach dem ersten Satz des \Go{\Here-s-82}{§~82}, der wegen
\[\frac{s}{2} + 1 = 2 + \frac{T}{2} i\]
für $T \geq 4$ anwendbar ist,
\[\frac{\Gamma'\left(\frac{s}{2} + 1\right)}{\Gamma\left(\frac{s}{2} + 1\right)} = O(\log T);\]
also ist für $s = 2 + Ti$
\[\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) = O(\log T),\]
somit a fortiori
\[\sum\limits_{\varrho} \Re \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) = O(\log T)\]
und daher wegen \Pg{338}
\[\begin{aligned} \Re \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) &= \frac{2 - \beta}{(2 - \beta)^2 + (T - \gamma)^2} + \frac{\beta}{\beta^2 + \gamma^2} \\ &\geq \frac{2 - \beta}{(2 - \beta)^2 + (T - \gamma)^2} \\ &> \frac{1}{4 + (T - \gamma)^2} \\ &\geq \frac{1}{4} \frac{1}{1 + (T - \gamma)^2} \end{aligned}\]
\FA{84-2}\[\sum\limits_{\varrho} \frac{1}{1 + (T - \gamma)^2} = O(\log T). \tag{2}\]
In der Summe links gibt es
\[N(T + 1) - N(T)\]
Glieder, für welche
\[T < \gamma \leq T + 1\]
ist; jedes derselben ist
\[\begin{aligned}{}&\geq \frac{1}{1 + 1} \\ &= \frac{1}{2}. \end{aligned}\]
Daher ist diese Teilsumme
\[\geq \frac{N(T + 1) - N(T)}{2},\]
also
\[N(T + 1) - N(T) = O(\log T).\]

Aus dem bewiesenen Satz folgt für konstantes $A \gtreqless 0$ und konstantes $B > A$
\FA{84-3}\[\begin{aligned} N(T + B) - N(T + A) &= \sum\limits_{n = 0}^{B - A - 1} \{N(T + A + n + 1) - N(T + A + n)\} \\ &\quad + \{N(T + B) - N(T + A + [B - A])\} \\ &= O(\log T), \end{aligned} \tag{3}\]
ferner
\[\begin{aligned} N(T) &= N(1) + \sum\limits_{n = 2}^{T} \{N(n) - N(n - 1)\} + \{N(T) - N([T])\} \\ &= O \sum\limits_{n = 2}^{T} \log n + O(\log T) \\ &= O(T \log T). \end{aligned}\]

\textbf{Satz:} {\itshape Wenn $\varrho$ in $\sideset{}{'}\sum\limits_{\varrho}$ nur alle diejenigen Wurzeln durchläuft, für welche
\[| T - \gamma | \geq 1\]
\Pg{339}ist, ist
\[\sideset{}{'}\sum\limits_{\varrho} \frac{1}{(T - \gamma)^2} = O(\log T).\]
\par}

\textbf{Beweis:} Es ist
\[\begin{aligned} \sum\limits_{\varrho} \frac{1}{1 + (T - \gamma)^2} &\geq \sideset{}{'}\sum\limits_{\varrho} \frac{1}{1 + (T - \gamma)^2} \\ &\geq \sideset{}{'}\sum\limits_{\varrho} \frac{1}{(T - \gamma)^2 + (T - \gamma)^2} \\ &= \frac{1}{2} \sideset{}{'}\sum\limits_{\varrho} \frac{1}{(T - \gamma)^2}, \end{aligned}\]
womit nach \FR{84-2}{(2)} die Behauptung bewiesen ist.

\textbf{Satz:} {\itshape Es ist für $s = \sigma + Ti$, $-1 \leq \sigma \leq 2$
\[\sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) = O(\log T).\]
\par}

\textbf{Beweis:} Nach der aus \FR{84-1}{(1)} folgenden Gleichung
\[\sum\limits_{\varrho} \left(\frac{1}{s + 3 - \varrho} + \frac{1}{\varrho}\right) = \frac{\zeta'(s + 3)}{\zeta(s + 3)} - b + \frac{1}{s + 2} + \frac{1}{2} \frac{\Gamma'\left(\frac{s}{2} + \frac{5}{2}\right)}{\Gamma\left(\frac{s}{2} + \frac{5}{2}\right)}\]
ist für obige $s$, da
\[\begin{gathered} \Re(s + 3) \geq 2, \\ \Re\left(\frac{s}{2} + \frac{5}{2}\right) \geq 2 \end{gathered}\]
ist,
\[\begin{aligned} \left| \sum\limits_{\varrho} \left(\frac{1}{s + 3 - \varrho} + \frac{1}{\varrho}\right) \right| &< c_{10} + \frac{1}{2} c_1 \log \left| \frac{s}{2} + \frac{5}{2} \right| \\ &< c_{11} \log | s |. \end{aligned}\]
Die Glieder dieser $\sum\limits_{\varrho}$, welche nicht zu $\sideset{}{'}\sum\limits_{\varrho}$ gehören, haben nach \FR{84-3}{(3)} eine Anzahl
\[\begin{aligned}{}&\leq N(T + 1) - N(T - 1) \\ &= O(\log T); \end{aligned}\]
jedes jener Glieder ist absolut
\[\begin{aligned}{}&\leq 1 + \frac{1}{| \varrho |} \\ &\leq 1 + c_{12}, \end{aligned}\]
da es für $\frac{1}{| \varrho |}$ eine feste obere Schranke $c_{12}$ gibt. Daher ist \Pg{340}
\[\begin{aligned} \left| \sum\limits_{\varrho} \left(\frac{1}{s + 3 - \varrho} + \frac{1}{\varrho}\right) - \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s + 3 - \varrho} + \frac{1}{\varrho}\right) \right| &< c_{13} \log | s |, \\ \left| \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s + 3 - \varrho} + \frac{1}{\varrho}\right) \right| &< c_{11} \log | s | + c_{13} \log | s | \\ &= c_{14} \log | s |, \end{aligned}\]
also
\[\begin{aligned} \left| \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) \right| &= \left| \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s + 3 - \varrho} + \frac{1}{\varrho}\right) + \left( \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) - \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s + 3 - \varrho} + \frac{1}{\varrho}\right) \right) \right| \\ &\leq \left| \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s + 3 - \varrho} + \frac{1}{\varrho}\right) \right| + \left| \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} - \frac{1}{s + 3 - \varrho}\right) \right| \\ &< c_{14} \log | s | + \sideset{}{'}\sum\limits_{\varrho} \frac{3}{| s - \varrho | | s + 3 - \varrho |} \\ &\leq c_{14} \log | s | + \sideset{}{'}\sum\limits_{\varrho} \frac{3}{| \Im(s - \varrho) | | \Im(s + 3 - \varrho) |} \\ &= c_{14} \log | s | + \sideset{}{'}\sum\limits_{\varrho} \frac{3}{| T - \gamma | | T - \gamma |} \\ &= c_{14} \log | s | + 3 \sideset{}{'}\sum\limits_{\varrho} \frac{1}{(T - \gamma)^2}, \end{aligned}\]
also nach dem vorigen Satz
\[\begin{aligned} \left| \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) \right| &< c_{14} \log | s | + O(\log T) \\ &< c_{14} \log (2 + T) + c_{15} \log T \\ &< c_{16} \log T, \\ \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) &= O(\log T). \end{aligned}\]

\Sect{85}{§~85.\SourceMark{85}}{Weitere Hilfssätze über $\frac{\zeta'(s)}{\zeta(s)}$.}{§ 85. Weitere Hilfssätze über ζ'(s)/ζ(s).}

Nach dem ersten Satz des \Go{\Here-s-84}{§~84} gibt es speziell eine Konstante $c_{17}$, so daß für jedes ganze $g \geq 2$ das Ordinatenintervall
\[g < t < g + 1\]
höchstens $c_{17} \log g - 1$ Nullstellen enthält. Teilt man das Intervall $(g \cdots g + 1)$ in $[c_{17} \log g]$ gleiche Teile, so muß also mindestens eines dieser Teilintervalle in seinem Innern kein $\gamma$ haben. Wird der Mittel\Pg{341}punkt je eines solchen Intervalls mit $T_g$ bezeichnet --- womit je eine Zahl $T_2$, $T_3$, $\cdots$ eingeführt ist --- so ist also für jedes $g \geq 2$ und jede Nullstellenordinate $\gamma$
\[\begin{aligned} |T_g - \gamma| &\geq \frac{1}{2[c_{17} \log g]} \\ &\geq \frac{1}{2 c_{17} \log g} \\ &> \frac{1}{2 c_{17} \log T_g} \\ &= \frac{1}{c_{18} \log T_g}. \end{aligned}\]
$c_{18}$ ist von $g$ und $\gamma$ unabhängig.

Die Zahlen $T_g$ seien nun ein für alle Male fest gewählt. Dann gilt der

\textbf{Satz:} {\itshape Für $t = T_g$ ist
\[\left|\frac{\zeta'(s)}{\zeta(s)}\right| < c_{19} \log^2 |s|.\]
\par}

\textbf{Beweis:} 1. Für $\sigma \leq -1$, $t = T_g$ ist schon nach dem Satz des \Go{\Here-s-83}{§~83}
\[\begin{aligned} \left|\frac{\zeta'(s)}{\zeta(s)}\right| &< c_5 \log |s| \\ &< c_{20} \log^2 |s|. \end{aligned}\]

2. Für $-1 \leq \sigma \leq 2$, $t = T_g$ ist
\[\frac{\zeta'(s)}{\zeta(s)} = b - \frac{1}{s - 1} - \frac{1}{2} \frac{\Gamma'\left(\frac{s}{2} + 1\right)}{\Gamma\left(\frac{s}{2} + 1\right)} + \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) + \sideset{}{''}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right),\]
wo $\sum\limits_{\varrho}$ so in $\sideset{}{'}\sum\limits_{\varrho} + \sideset{}{''}\sum\limits_{\varrho}$ eingeteilt ist, daß
\[\begin{aligned} |T_g - \gamma| &\geq 1 \text{ in } \sideset{}{'}\sum, \\ |T_g - \gamma| &< 1 \text{ in } \sideset{}{''}\sum \end{aligned}\]
ist. $\sideset{}{''}\sum\limits_{\varrho}$ umfaßt nach \Go{\Here-s-84}{§~84}, \FR{84-3}{(3)} nur $O(\log T_g)$ Glieder\footnote{Das Zeichen $O$ bezieht sich auf eine Funktion der ganzzahligen Variablen $g$.}, deren jedes wegen
\[|s - \varrho| \geq |T_g - \gamma|\]
nach Definition der $T_g$-Zahlen
\[\begin{aligned}{}&< c_{18} \log T_g + \frac{1}{|\varrho|} \\ &\leq c_{18} \log T_g + c_{12} \end{aligned}\]
\Pg{342}ist; daher ist gleichmäßig für $-1 \leq \sigma \leq 2$
\[\sideset{}{''}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) = O(\log^2 T_g);\]
ferner ist nach dem ersten Satz des \Go{\Here-s-82}{§~82}
\[\frac{\Gamma'\left(\frac{s}{2} + 1\right)}{\Gamma\left(\frac{s}{2} + 1\right)} = O(\log T_g),\]
nach dem letzten Satz des \Go{\Here-s-84}{§~84}
\[\sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) = O(\log T_g);\]
daraus folgt
\[\begin{aligned} \frac{\zeta'(s)}{\zeta(s)} &= O(1) + O\left(\frac{1}{T_g}\right) + O(\log T_g) + O(\log T_g) + O(\log^2 T_g) \\ &= O(\log^2 T_g), \\ \left|\frac{\zeta'(s)}{\zeta(s)}\right| &< c_{21} \log^2 |s|. \end{aligned}\]

3. Für $\sigma \geq 2$, $t = T_g$ ist
\[\begin{aligned} \left|\frac{\zeta'(s)}{\zeta(s)}\right| &\leq -\frac{\zeta'(2)}{\zeta(2)} \\ &= c_{22} \\ &< c_{22} \log^2 |s|. \end{aligned}\]

\Sect{86}{§~86.\SourceMark{86}}{Über die Darstellung der endlichen Koeffizientensumme einer absolut konvergenten Dirichletschen Reihe durch ein bestimmtes Integral.}{§ 86. Über die Darstellung der endlichen Koeffizientensumme einer absolut konvergenten Dirichletschen Reihe durch ein bestimmtes Integral.}

\textbf{Satz:} {\itshape Es ist für $a > 0$, $T > 0$, $U > 0$, wenn $V = \operatorname{Min.}(T, U)$ die kleinere der beiden Zahlen $T$, $U$ ist (eventuell ihr gemeinsamer Wert, wenn sie gleich sind),\par}

{\itshape 1. falls $y > 1$ ist,
\[\left|\int\limits_{a - Ui}^{a + Ti} \frac{y^s}{s} ds - 2\pi i\right| \leq \frac{2}{V} \frac{y^a}{\log y},\]
\par}

\Pg{343}{\itshape 2. falls $0 < y < 1$ ist,
\[\begin{aligned} \left|\int\limits_{a - Ui}^{a + Ti} \frac{y^s}{s} ds\right| &\leq \frac{2}{V} \frac{y^a}{-\log y} \\ &= \frac{2}{V} \frac{y^a}{\log \frac{1}{y}}. \end{aligned}\]
\par}

\textbf{Beweis:} 1. Es sei
\[y > 1.\]
Ich wende den Cauchyschen Satz auf
\[\int \frac{y^s}{s} ds\]
und das Rechteck mit den Ecken $a - Ui$, $a + Ti$, $b + Ti$, $b - Ui$ an, wo $b < 0$ ist. Dann ist, da der Pol $s = 0$ mit dem Residuum 1 darin liegt,
\[\begin{aligned} \int\limits_{a - Ui}^{a + Ti} \frac{y^s}{s} ds - 2\pi i &= \int\limits_{a - Ui}^{b - Ui} \frac{y^s}{s} ds + \int\limits_{b - Ui}^{b + Ti} \frac{y^s}{s} ds + \int\limits_{b + Ti}^{a + Ti} \frac{y^s}{s} ds, \\ \left|\int\limits_{a - Ui}^{a + Ti} \frac{y^s}{s} ds - 2\pi i\right| &\leq \int\limits_{b}^{a} \frac{y^\sigma}{U} d\sigma + (T + U) \frac{y^b}{-b} + \int\limits_{b}^{a} \frac{y^\sigma}{T} d\sigma \\ &\leq \frac{2}{V} \int\limits_{b}^{a} y^\sigma d\sigma + (T + U) \frac{y^b}{-b} \\ &\leq \frac{2}{V} \int\limits_{-\infty}^{a} y^\sigma d\sigma + (T + U) \frac{y^b}{-b} \\ &= \frac{2}{V} \frac{y^a}{\log y} + (T + U) \frac{y^b}{-b}, \end{aligned}\]
also, da dies für alle $b < 0$ gilt, wenn zur Grenze $b = -\infty$ übergegangen wird,
\[\left|\int\limits_{a - Ui}^{a + Ti} \frac{y^s}{s} ds - 2\pi i\right| \leq \frac{2}{V} \frac{y^a}{\log y}.\]

2. Es sei
\[0 < y < 1.\]
Ich wende den Cauchyschen Satz auf das obige Rechteck an, wo aber $b$ eine Zahl $> a$ bedeutet. Dann ist, da der Pol des Integranden außerhalb dieses Rechtecks liegt, \Pg{344}
\[\begin{aligned} \int\limits_{a - Ui}^{a + Ti} \frac{y^s}{s} ds &= \int\limits_{a - Ui}^{b - Ui} \frac{y^s}{s} ds + \int\limits_{b - Ui}^{b + Ti} \frac{y^s}{s} ds + \int\limits_{b + Ti}^{a + Ti} \frac{y^s}{s} ds, \\ \left|\int\limits_{a - Ui}^{a + Ti} \frac{y^s}{s} ds\right| &\leq \int\limits_{a}^{b} \frac{y^\sigma}{U} d\sigma + (T + U) \frac{y^b}{b} + \int\limits_{a}^{b} \frac{y^\sigma}{T} d\sigma \\ &\leq \frac{2}{V} \int\limits_{a}^{b} y^\sigma d\sigma + (T + U) \frac{y^b}{b} \\ &\leq \frac{2}{V} \int\limits_{a}^{\infty} y^\sigma d\sigma + (T + U) \frac{y^b}{b} \\ &= \frac{2}{V} \frac{y^a}{-\log y} + (T + U) \frac{y^b}{b}, \end{aligned}\]
also, wenn zur Grenze $b = \infty$ übergegangen wird,
\[\left|\int\limits_{a - Ui}^{a + Ti} \frac{y^s}{s} ds\right| \leq \frac{2}{V} \frac{y^a}{-\log y}.\]

Aus diesem Satze folgt, daß das unendliche Integral
\[\int\limits_{a - \infty i}^{a + \infty i} \frac{y^s}{s} ds = \lim_{\substack{T = \infty \\ U = \infty}} \int\limits_{a - Ui}^{a + Ti} \frac{y^s}{s} ds,\]
wo $a > 0$ ist, für $y > 1$ und $0 < y < 1$ konvergiert und den Wert hat:
\[\int\limits_{a - \infty i}^{a + \infty i} \frac{y^s}{s} ds \left\{ \begin{array}{ll} = 2\pi i & \text{für } y > 1, \\ = 0 & \text{für } 0 < y < 1. \end{array} \right.\]

Für $y = 1$ ist das Integral gewiß nicht konvergent, da
\[\begin{aligned} \int\limits_{a - Ui}^{a + Ti} \frac{ds}{s} &= \int\limits_{-U}^{T} \frac{i dt}{a + ti} \\ &= \int\limits_{-U}^{T} \frac{t dt}{a^2 + t^2} + ia \int\limits_{-U}^{T} \frac{dt}{a^2 + t^2} \end{aligned}\]
ist, wo der reelle Teil für $T = \infty$, $U = \infty$ keinen Limes hat, wenn $T$ und $U$ unabhängig ins Unendliche rücken; wenn jedoch von vornherein $U = T$ gesetzt wird, so hat \Pg{345}
\[\begin{aligned} \int\limits_{a-Ti}^{a+Ti} \frac{ds}{s} &= \int\limits_{-T}^{T} \frac{t\,dt}{a^2+t^2} + ia \int\limits_{-T}^{T} \frac{dt}{a^2+t^2} \\ &= ia \int\limits_{-T}^{T} \frac{dt}{a^2+t^2} \end{aligned}\]
für $T = \infty$ den Limes
\[\begin{aligned} ia \int\limits_{-\infty}^{\infty} \frac{dt}{a^2+t^2} &= ia \int\limits_{-\infty}^{\infty} \frac{a\,du}{a^2+(au)^2} \\ &= i \int\limits_{-\infty}^{\infty} \frac{du}{1+u^2} \\ &= 2i \int\limits_{0}^{\infty} \frac{du}{1+u^2} \\ &= \pi i, \end{aligned}\]
und zwar gilt die Restabschätzung
\[\begin{aligned} \left| \int\limits_{a-Ti}^{a+Ti} \frac{ds}{s} - \pi i \right| &= \left| ia \int\limits_{T}^{\infty} \frac{dt}{a^2+t^2} + ia \int\limits_{-\infty}^{-T} \frac{dt}{a^2+t^2} \right| \\ &\leq 2a \int\limits_{T}^{\infty} \frac{dt}{a^2+t^2} \\ &< 2a \int\limits_{T}^{\infty} \frac{dt}{t^2} \\ &= \frac{2a}{T}. \end{aligned}\]

Für alle $y > 0$ haben wir also gefunden:
\[\lim_{T=\infty} \int\limits_{a-Ti}^{a+Ti} \frac{y^s}{s}\,ds\]
existiert und ist
\FA{86-1}\[= 2\pi i \quad \text{für } y > 1, \tag{1}\]
\FA{86-2}\[= \pi i \quad \text{für } y = 1, \tag{2}\]
\[= 0 \quad \text{für } 0 < y < 1,\]
\Pg{346}und zwar ist für $y > 1$
\[\left| \int\limits_{a-Ti}^{a+Ti} \frac{y^s}{s}\,ds - 2\pi i \right| \leq \frac{2}{T} \frac{y^a}{\log y},\]
für $y = 1$
\[\left| \int\limits_{a-Ti}^{a+Ti} \frac{y^s}{s}\,ds - \pi i \right| \leq \frac{2}{T} a,\]
für $y < 1$
\FA{86-3}\[\left| \int\limits_{a-Ti}^{a+Ti} \frac{y^s}{s}\,ds \right| \leq \frac{2}{T} \frac{y^a}{-\log y}. \tag{3}\]

\textbf{Satz:} {\itshape Es sei $a > 0$,
\[\sum\limits_{n=1}^{\infty} \frac{|b_n|}{n^a}\]
konvergent, also
\[D(s) = \sum\limits_{n=1}^{\infty} \frac{b_n}{n^s}\]
eine für $\sigma = a$ absolut konvergente Dirichletsche Reihe und $x > 0$. Es werde
\[f(x) \left\{ \begin{aligned}{}&= \sum\limits_{n=1}^{x} b_n && \text{für nicht ganze } x, \\ &= \sum\limits_{n=1}^{x} b_n - \frac{b_x}{2} && \text{für ganze } x \end{aligned} \right.\]
gesetzt. Dann ist
\[\lim_{T=\infty} \int\limits_{a-Ti}^{a+Ti} \frac{x^s}{s} D(s)\,ds = 2\pi i f(x).\]
\par}

Übrigens braucht $D(s)$ auf der in Betracht kommenden Geraden $\sigma = a$ nicht regulär zu sein; nur für $\sigma > a$ folgt dies aus den Voraussetzungen.

Die Betrachtungen des \Go{\Here-s-50}{§~50} zeigen nur die wegen der absoluten Konvergenz des Integrals viel leichter beweisbare Relation
\[\int\limits_{a-\infty i}^{a+\infty i} \frac{x^s}{s^2} D(s)\,ds = 2\pi i \sum\limits_{n=1}^{x} b_n \log \frac{x}{n}.\]

\Pg{347}\textbf{Beweis:} Da von $a - Ti$ bis $a + Ti$ wegen der gleichmäßigen Konvergenz gliedweise integriert werden darf, ist
\[\begin{aligned} \int\limits_{a-Ti}^{a+Ti} \frac{x^s}{s} D(s)\,ds &= \int\limits_{a-Ti}^{a+Ti} \frac{x^s}{s} \sum\limits_{n=1}^{\infty} \frac{b_n}{n^s}\,ds \\ &= \sum\limits_{n=1}^{\infty} b_n \int\limits_{a-Ti}^{a+Ti} \frac{\left(\frac{x}{n}\right)^s}{s}\,ds \\ &= \sum\limits_{n=1}^{x} b_n \int\limits_{a-Ti}^{a+Ti} \frac{\left(\frac{x}{n}\right)^s}{s}\,ds + \sum\limits_{n=x+1}^{\infty} b_n \int\limits_{a-Ti}^{a+Ti} \frac{\left(\frac{x}{n}\right)^s}{s}\,ds. \end{aligned}\]

Nun ist nach \FR{86-1}{(1)} in den Gliedern der ersten Summe, für welche $n < x$ ist (d. h. in allen mit eventueller Ausnahme des letzten, falls nämlich $x$ ganz ist),
\[\lim_{T=\infty} \int\limits_{a-Ti}^{a+Ti} \frac{\left(\frac{x}{n}\right)^s}{s}\,ds = 2\pi i,\]
nach \FR{86-2}{(2)} in dem etwaigen Gliede $n = x$ (das für ganzes $x$ auftritt)
\[\lim_{T=\infty} \int\limits_{a-Ti}^{a+Ti} \frac{\left(\frac{x}{n}\right)^s}{s}\,ds = \pi i.\]
Jedenfalls ist daher
\[\begin{aligned} \lim_{T=\infty} \sum\limits_{n=1}^{x} b_n \int\limits_{a-Ti}^{a+Ti} \frac{\left(\frac{x}{n}\right)^s}{s}\,ds &= \sum\limits_{n=1}^{x} b_n \lim_{T=\infty} \int\limits_{a-Ti}^{a+Ti} \frac{\left(\frac{x}{n}\right)^s}{s}\,ds \\ &= 2\pi i f(x), \end{aligned}\]
und die Behauptung des Satzes reduziert sich auf
\[\lim_{T=\infty} \sum\limits_{n=x+1}^{\infty} b_n \int\limits_{a-Ti}^{a+Ti} \frac{\left(\frac{x}{n}\right)^s}{s}\,ds = 0.\]

Nun ist nach \FR{86-3}{(3)}, da hier
\[0 < \frac{x}{n} < 1\]
\Pg{348}ist, für $n \geq [x] + 1$
\[\begin{aligned} \left| \int\limits_{a-Ti}^{a+Ti} \frac{\left(\frac{x}{n}\right)^s}{s}\,ds \right| &\leq \frac{2}{T} \frac{\left(\frac{x}{n}\right)^a}{-\log \frac{x}{n}} \\ &\leq \frac{2}{T} \frac{x^a}{\log \left(\frac{[x]+1}{x}\right)} \frac{1}{n^a}, \end{aligned}\]
also
\[\left| \sum\limits_{n=x+1}^{\infty} b_n \int\limits_{a-Ti}^{a+Ti} \frac{\left(\frac{x}{n}\right)^s}{s}\,ds \right| \leq \frac{2}{T} \frac{x^a}{\log \left(\frac{[x]+1}{x}\right)} \sum\limits_{n=x+1}^{\infty} \frac{|b_n|}{n^a},\]
wo die rechte Seite für $T = \infty$ den Limes $0$ hat.

\Sect{87}{§~87.\SourceMark{87}}{Anwendung auf die Darstellung und Berechnung von $F(x, r)$.}{§ 87. Anwendung auf die Darstellung und Berechnung von F(x, r).}

Für die in \Go{\Here-s-82}{§~82} eingeführte Funktion $F(x, r)$, in der ich vorläufig $r$ reell annehme, ergibt sich also, da die zugehörige Dirichletsche Reihe
\[\begin{aligned} \sum\limits_{p, m} \frac{\frac{\log p}{p^{mr}}}{p^{ms}} &= \sum\limits_{n=1}^{\infty} \frac{\frac{\Lambda(n)}{n^r}}{n^s} \\ &= \sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^{r+s}} \\ &= -\frac{\zeta'(r+s)}{\zeta(r+s)} \end{aligned}\]
für $\sigma > 1 - r$ sicherlich absolut konvergiert, folgendes: Wenn
\[a = \operatorname{Max.}(1, 2 - r),\]
d. h.
\[\begin{aligned} a &= 1 && \text{für } r \geq 1, \\ a &= 2 - r && \text{für } r \leq 1 \end{aligned}\]
gesetzt wird (so daß $a > 0$ und $a > 1 - r$ ist), dann ist für $x > 0$ \Pg{349}
\[\begin{aligned} -2\pi i F(x, r) &= -2\pi i \sideset{}{'}\sum\limits_{p^m \leq x} \frac{\log p}{p^{mr}} \\ &= \lim_{T=\infty} \int\limits_{a-Ti}^{a+Ti} \frac{x^s}{s} \frac{\zeta'(r+s)}{\zeta(r+s)} ds \\ &= \lim_{T=\infty} \int\limits_{a+r-Ti}^{a+r+Ti} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds \\ &= \lim_{T=\infty} \int\limits_{b-Ti}^{b+Ti} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds, \end{aligned}\]
wo
\[b = \operatorname{Max.}(2, 1+r)\]
ist, d. h.
\[\begin{array}{lll} b = 1+r & \text{für} & r \geq 1, \\ b = 2 & \text{für} & r \leq 1. \end{array}\]
Daraus folgt ganz speziell, wenn $T$ nur die diskrete Wertfolge $T_g (g = 2, 3, \cdots)$ durchläuft,
\FA{87-1}\[-2\pi i F(x, r) = \lim_{g=\infty} \int\limits_{b-T_g i}^{b+T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds. \tag{1}\]

Ich nehme nun vorläufig das reelle $r$ verschieden von $1, -2, -4, -6, \cdots$ an; die Fälle $r = 1, -2, -4, -6, \cdots$ werden sich, da die linke Seite von \FR{87-1}{(1)} stetig ist, durch \Example{54}Grenzübergang nachträglich aus der Endformel ergeben.

Es sei $x > 1$. Ich wende den Cauchyschen Integralsatz auf den Integranden in \FR{87-1}{(1)} und das Rechteck mit den Ecken $b \pm T_g i$, $-z \pm T_g i$ an, wo $z$ eine ungerade ganze Zahl ist, welche $\geq 3$ und $\geq -r+1$ gewählt sei. Dies Rechteck enthält gewiß auf dem Rande keine singuläre Stelle des in der ganzen Ebene meromorphen Integranden. Denn der Pol erster Ordnung $s = r$ mit dem Residuum
\[\frac{\zeta'(r)}{\zeta(r)}\]
($r$ war von den Polen von $\frac{\zeta'(s)}{\zeta(s)}$ verschieden vorausgesetzt) liegt wegen
\[-z \leq r-1 < r < b\]
im Rechteck, und, da $-z$ keine Nullstelle von $\zeta(s)$ ist und auch die Ordinaten $\pm T_g$ frei von solchen sind, liegt auf dem Rande keine \Pg{350}singuläre Stelle des Integranden. Im Innern liegen folgende singuläre Stellen, sämtlich Pole erster Ordnung:

1) $s = r$ mit dem Residuum $\frac{\zeta'(r)}{\zeta(r)}$,

2) $s = 1$ mit dem Residuum $-\frac{x^{1-r}}{1-r}$,

3) $s = -2, -4, \cdots, -z+1$, d. h. $s = -2q$ für $q = 1, 2, \cdots, \left[\frac{z}{2}\right]$ mit dem Residuum
\[\frac{x^{-2q-r}}{-2q-r},\]

4) die nicht reellen $\varrho$, für welche
\[-T_g < \gamma < T_g\]
ist, mit dem Residuum
\[\frac{x^{\varrho-r}}{\varrho-r}.\]

Daher ergibt sich
\FA{87-2}\[\left\{\begin{aligned}{}&\frac{1}{2\pi i} \int\limits_{b-T_g i}^{b+T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds = -\frac{x^{1-r}}{1-r} + \sum\limits_{q=1}^{\frac{z}{2}} \frac{x^{-2q-r}}{-2q-r} + \sum\limits_{-T_g < \gamma < T_g} \frac{x^{\varrho-r}}{\varrho-r} + \frac{\zeta'(r)}{\zeta(r)} \\ &+ \frac{1}{2\pi i} \int\limits_{b-T_g i}^{-z-T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds + \frac{1}{2\pi i} \int\limits_{-z-T_g i}^{-z+T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds + \frac{1}{2\pi i} \int\limits_{-z+T_g i}^{b+T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds. \end{aligned}\right. \tag{2}\]

In \FR{87-2}{(2)} lasse ich nun $z$ --- durch ungerade Werte --- unendlich werden und behaupte, daß jedes der vier in Betracht kommenden (von $z$ abhängigen) Glieder rechts einen Limes hat.

Was nämlich zunächst das vorletzte Integral rechts anbetrifft, so hat der Weg die feste Länge $2T_g$, und auf ihm ist nach dem Satz des \Go{\Here-s-83}{§~83}
\[\begin{aligned} \left|\frac{\zeta'(s)}{\zeta(s)}\right| &< c_5 \log|s|, \\ \left|\frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)}\right| &< \frac{x^{-z-r}}{z+r} c_5 \log|s| \\ &< \frac{x^{-z-r}}{1} c_5 \log(z+T_g), \end{aligned}\]
was von den Punkten $s$ des Integrationsweges unabhängig ist und für $z = \infty$ den Limes $0$ hat. Daher ist
\[\lim_{z=\infty} \int\limits_{-z-T_g i}^{-z+T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds = 0.\]

\Pg{351}Bei den zwei anderen Integralen rechts in \FR{87-2}{(2)} ist, soweit $\sigma \leq -1$ ist, auch nach dem Satz des \Go{\Here-s-83}{§~83}
\[\begin{aligned} \left|\frac{\zeta'(s)}{\zeta(s)}\right| &< c_5 \log|s|, \\ \left|\frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)}\right| &< \frac{x^{\sigma-r}}{|s-r|} c_5 \log|s|; \end{aligned}\]
da für $s = \sigma \pm T_g i$
\[\lim_{\sigma=-\infty} \frac{\log|s|}{|s-r|} = 0\]
ist, liegt a fortiori auf der Strecke $\sigma \leq -1$ der Geraden $t = T_g$ oder $t = -T_g$
\[\frac{\log|s|}{|s-r|}\]
unter einer endlichen Schranke; da
\[\int\limits_{-\infty}^{-1} x^{\sigma} d\sigma\]
konvergiert, dürfen jene zwei Integrale bis $\sigma = -\infty$ erstreckt werden, haben also gewiß für durch ungerade Werte wachsendes $z$ einen Limes.

Endlich ist wegen $x > 1$
\[\lim_{z=\infty} \sum\limits_{q=1}^{\frac{z}{2}} \frac{x^{-2q-r}}{-2q-r} = -\sum\limits_{q=1}^{\infty} \frac{x^{-2q-r}}{2q+r}\]
vorhanden.

Der Grenzübergang $z = \infty$ liefert also
\FA{87-3}\[\left\{\begin{aligned} \frac{1}{2\pi i} \int\limits_{b-T_g i}^{b+T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds = &-\frac{x^{1-r}}{1-r} - \sum\limits_{q=1}^{\infty} \frac{x^{-2q-r}}{2q+r} + \sum\limits_{-T_g < \gamma < T_g} \frac{x^{\varrho-r}}{\varrho-r} + \frac{\zeta'(r)}{\zeta(r)} \\ &-\frac{1}{2\pi i} \int\limits_{-\infty-T_g i}^{b-T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds + \frac{1}{2\pi i} \int\limits_{-\infty+T_g i}^{b+T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds. \end{aligned}\right. \tag{3}\]

Jetzt lasse ich $g$ (durch ganze Zahlen) unendlich werden. Für die von $g$ abhängige Summe rechts in \FR{87-3}{(3)} kann ich zwar nicht direkt zeigen, daß sie einen Limes hat, wohl aber für die linke Seite und die zwei von $g$ abhängigen Integrale rechts. Daraus folgt dann eben, daß auch jene Summe
\[\sum\limits_{-T_g < \gamma < T_g} \frac{x^{\varrho-r}}{\varrho-r}\]
einen Limes hat.

\Pg{352}Zunächst nähert sich nach \FR{87-1}{(1)} die linke Seite von \FR{87-3}{(3)} dem Limes $-F(x, r)$. Ferner ist in beiden Integralen rechts nach dem Satz des \Go{\Here-s-85}{§~85}
\[\begin{aligned} \left|\frac{\zeta'(s)}{\zeta(s)}\right| &< c_{19} \log^2|s|, \\ \left|\frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)}\right| &< c_{19} x^{\sigma-r} \frac{\log^2|s|}{|s-r|}, \end{aligned}\]
also, wenn nur
\[g > 2|r|\]
ist, wegen
\[\begin{aligned} |s| &> 2|r|, \\ |s-r| &\geq |s| - |r| \\ &> \frac{|s|}{2} \\ \left|\frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)}\right| &< 2c_{19} x^{\sigma-r} \frac{\log^2|s|}{|s|}, \end{aligned}\]
also, da $\frac{\log^2 y}{y}$ für $y > e^2$ mit wachsendem $y$ abnimmt und
\[|s| \geq T_g\]
ist, für $g > \operatorname{Max.}(2|r|, 8)$
\[\left|\frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)}\right| < 2c_{19} x^{\sigma-r} \frac{\log^2 T_g}{T_g},\]
\FA{87-4}\[\left|\int\limits_{-\infty+T_g i}^{b+T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds\right| < 2c_{19} \frac{\log^2 T_g}{T_g} x^{-r} \int\limits_{-\infty}^{b} x^{\sigma} d\sigma \tag{4}\]
und ebenso
\FA{87-5}\[\left|\int\limits_{-\infty-T_g i}^{b-T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds\right| < 2c_{19} \frac{\log^2 T_g}{T_g} x^{-r} \int\limits_{-\infty}^{b} x^{\sigma} d\sigma. \tag{5}\]
Die (gemeinsame) rechte Seite von \FR{87-4}{(4)} und \FR{87-5}{(5)} hat für $g = \infty$ den Limes $0$. Daher haben die beiden Integrale rechts in \FR{87-3}{(3)} den Limes $0$.

Der Grenzübergang $g = \infty$ liefert also aus \FR{87-3}{(3)}:
\FA{87-6}\[F(x, r) = \frac{x^{1-r}}{1-r} + \sum\limits_{q=1}^{\infty} \frac{x^{-2q-r}}{2q+r} - \lim_{g=\infty} \sum\limits_{-T_g < \gamma < T_g} \frac{x^{\varrho-r}}{\varrho-r} - \frac{\zeta'(r)}{\zeta(r)}. \tag{6}\]

Jetzt ist es leicht, zu beweisen, daß die unendliche, nach absolut wachsenden Ordinaten\footnote{Wobei die Reihenfolge der $\varrho$ mit absolut gleicher Ordinate unerheblich ist.} geordnete Reihe \Pg{353}
\FA{87-7}\[\sum\limits_{\varrho}\frac{x^{\varrho-r}}{\varrho-r}\tag{7}\]
konvergiert. Da die Existenz von
\[\lim_{g=\infty}\sum\limits_{-T_g<\gamma<T_g}\frac{x^{\varrho-r}}{\varrho-r}\]
feststeht, ist es hinreichend, außerdem nachzuweisen, daß
\FA{87-8}\[\lim_{g=\infty}\sum\limits_{g\leq|\gamma|\leq g+1}\left|\frac{x^{\varrho-r}}{\varrho-r}\right|=0\tag{8}\]
ist. Denn jede Folge konsekutiver Glieder (von Anfang an)
\[\sum\limits_{n=1}^{\nu}\frac{x^{\varrho_n-r}}{\varrho_n-r},\]
wo die Ordinate von $\varrho_\nu$ absolut größer als 2 ist, unterscheidet sich ja von einem
\[\sum\limits_{-T_g<\gamma<T_g}\frac{x^{\varrho-r}}{\varrho-r}\]
um einen Gliederkomplex, der ganz einem Streckenpaar $-(g+1)\leq\gamma\leq-g$, $g\leq\gamma\leq g+1$ angehört. Nun hat
\[\sum\limits_{g\leq|\gamma|\leq g+1}\left|\frac{x^{\varrho-r}}{\varrho-r}\right|\]
nur $O(\log g)$ Glieder; jedes ist $\leq\frac{x^{1-r}}{g}$, woraus die Behauptung \FR{87-8}{(8)} folgt und damit die Konvergenz\footnote{Natürlich ergibt sich aus \FR{87-8}{(8)} auch, daß die Reihe \FR{87-7}{(7)} nach wachsenden absoluten Beträgen der $\varrho$ geordnet werden darf, wobei die Reihenfolge der $\varrho$ mit gleichem absoluten Betrage unerheblich ist. Denn dem Kreise $|s|\leq r$ gehören für $r>1$, da er die Gerade $\sigma=0$ in den Punkten $\pm ri$, die Gerade $\sigma=1$ in den Punkten $1\pm\sqrt{r^2-1}\cdot i$ schneidet, alle $\varrho$ an, für die $|\gamma|\leq\sqrt{r^2-1}$ ist, und alle dem Kreise angehörigen $\varrho$ haben ihr $|\gamma|\leq r$. Da nach \FR{87-8}{(8)} gewiß
\[\lim_{r=\infty}\sum\limits_{\sqrt{r^2-1}\leq|\gamma|\leq r}\left|\frac{x^{\varrho-r}}{\varrho-r}\right|=0\]
ist, ist die Behauptung bewiesen.} von \FR{87-7}{(7)} und aus \FR{87-6}{(6)} die Endformel
\FA{87-9}\[F(x,r)=\frac{x^{1-r}}{1-r}+\sum\limits_{q=1}^{\infty}\frac{x^{-2q-r}}{2q+r}-\sum\limits_{\varrho}\frac{x^{\varrho-r}}{\varrho-r}-\frac{\zeta'(r)}{\zeta(r)},\tag{9}\]
\Pg{354}für alle reellen $r$, bei welchen
\[\frac{\zeta'(r)}{\zeta(r)}\]
einen Sinn hat, d. h. mit Ausschluß von $r=1,-2,-4,-6,\cdots$.

Nun ist die linke Seite von \FR{87-9}{(9)} für alle reellen $r$ definiert und stetig. Der Wert für $r=1$ und $r=-2q_0$ ist also gleich dem Limes der rechten Seite für Annäherung von $r$ an diesen Wert $r_0$. Die Summe
\[\sum\limits_{\varrho}\frac{x^{\varrho-r}}{\varrho-r}\]
ist in jedem endlichen Intervall von $r$
\[r_1\leq r\leq r_2\]
gleichmäßig konvergent, da
\[\frac{x^{\varrho-r}}{\varrho-r}=x^{-r}\frac{x^{\varrho}}{\varrho}+\frac{x^{\varrho-r}r}{\varrho(\varrho-r)}\]
und
\[\left|\frac{x^{\varrho-r}r}{\varrho(\varrho-r)}\right|\leq\frac{x^{1-r_1}\operatorname{Max.}(|r_1|,|r_2|)}{|\gamma|\cdot|\gamma|}\]
ist, wo die rechte Seite das allgemeine, von $r$ unabhängige, positive Glied einer konvergenten Reihe darstellt. Es ist also
\[\lim_{r=r_0}\sum\limits_{\varrho}\frac{x^{\varrho-r}}{\varrho-r}=\sum\limits_{\varrho}\frac{x^{\varrho-r_0}}{\varrho-r_0}.\]
Auch ist auf jeder endlichen Strecke
\[r_1\leq r\leq r_2\]
die Reihe
\[\sideset{}{'}\sum\limits_{q=1}^{\infty}\frac{x^{-2q-r}}{2q+r}\]
gleichmäßig konvergent, wobei der Strich andeuten soll, daß von der Summierung alle diejenigen Glieder auszuschließen sind, für welche $2q+r$ dem Intervall $(r_1\cdots r_2)$ angehört; es ist nämlich für $q>\operatorname{Max.}(|r_1|,|r_2|)$
\[\frac{x^{-2q-r}}{2q+r}<\frac{x^{-2q-r_1}}{q}.\]
Daher ist
\FA{87-10}\[\begin{aligned}F(x,1)&=\lim_{r=1}F(x,r)\\&=\sum\limits_{q=1}^{\infty}\frac{x^{-2q-1}}{2q+1}-\sum\limits_{\varrho}\frac{x^{\varrho-1}}{\varrho-1}+\lim_{r=1}\left(\frac{x^{1-r}}{1-r}-\frac{\zeta'(r)}{\zeta(r)}\right)\end{aligned}\tag{10}\]
\Pg{355}und für $q_0=1,2,3,\cdots$
\FA{87-11}\[\begin{aligned}F(x,-2q_0)&=\lim_{r=-2q_0}F(x,r)\\&=\frac{x^{1+2q_0}}{1+2q_0}+\sum\limits_{\substack{q=1\\q\neq q_0}}^{\infty}\frac{x^{-2q+2q_0}}{2q-2q_0}-\sum\limits_{\varrho}\frac{x^{\varrho+2q_0}}{\varrho+2q_0}+\lim_{r=-2q_0}\left(\frac{x^{-2q_0-r}}{2q_0+r}-\frac{\zeta'(r)}{\zeta(r)}\right).\end{aligned}\tag{11}\]
Mit anderen Worten: Es ist \FR{87-9}{(9)} für alle reellen $r$ gültig, wenn man im Falle $r=1$ und $r=-2q_0$ unter der Summe der zwei sinnlosen Glieder den Limes bei Annäherung von $r$ an den betreffenden Wert versteht.

Übrigens ist in \FR{87-10}{(10)}
\[\begin{aligned}{}&\lim_{r=1}\left(\frac{x^{1-r}}{1-r}-\frac{\zeta'(r)}{\zeta(r)}\right)\\&=\lim_{r=1}\left(\left(-\frac{1}{r-1}+\log x-\frac{\log^2 x}{2}(r-1)+\cdots\right)+\left(\frac{1}{r-1}-C+e_1(r-1)+\cdots\right)\right)\\&=\log x-C\end{aligned}\]
und in \FR{87-11}{(11)}, wenn
\[\lim_{r=-2q_0}\left(-\frac{\zeta'(r)}{\zeta(r)}+\frac{1}{2q_0+r}\right)=B_{-2q_0}\]
gesetzt wird,
\[\begin{aligned}\lim_{r=-2q_0}\left(\frac{x^{-2q_0-r}}{2q_0+r}-\frac{\zeta'(r)}{\zeta(r)}\right)&=\lim_{r=-2q_0}\left(\left(\frac{1}{2q_0+r}-\log x+\cdots\right)-\left(\frac{1}{2q_0+r}-B_{-2q_0}+\cdots\right)\right)\\&=-\log x+B_{-2q_0}.\end{aligned}\]

Es ist leicht einzusehen, daß die Formel \FR{87-9}{(9)} für $F(x,r)$ mit demselben granum salis auch gültig ist, wenn $r$ irgend eine komplexe Zahl bedeutet. Die linke Seite $F(x,r)$ von \FR{87-9}{(9)} ist nämlich bei festem $x$ eine ganze transzendente Funktion von $r$. Ferner sind offenbar in jedem endlichen Kreis
\[|r|<c\]
der $r$-Ebene beide Reihen auf der rechten Seite von \FR{87-9}{(9)}, falls in ihnen die Glieder weggelassen werden, für welche $2q+r$ bzw. $\varrho-r$ jenem Kreise angehört, gleichmäßig konvergent. Denn bei
\[\frac{x^{\varrho-r}}{\varrho-r}=x^{-r}\frac{x^{\varrho}}{\varrho}+\frac{x^{\varrho-r}r}{\varrho(\varrho-r)}\]
ist, wenn nur $|\gamma|$ hinreichend groß ist, im Kreise $|r|<c$ der absolute Betrag des zweiten Gliedes
\[\left|\frac{x^{\varrho-r}r}{\varrho(\varrho-r)}\right|<\frac{x^{1+c}c}{|\gamma|\left|\frac{\gamma}{2}\right|},\]
\Pg{356}woraus die gleichmäßige Konvergenz von
\[\sideset{}{'}\sum\limits_{\varrho}\frac{x^{\varrho-r}r}{\varrho(\varrho-r)},\]
also von
\[\sideset{}{'}\sum\limits_{\varrho}\frac{x^{\varrho-r}}{\varrho-r}=x^{-r}\sideset{}{'}\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho}+\sideset{}{'}\sum\limits_{\varrho}\frac{x^{\varrho-r}r}{\varrho(\varrho-r)}\]
folgt, und bei der Reihe
\[\sideset{}{'}\sum\limits_{q=1}^{\infty}\frac{x^{-2q-r}}{2q+r}\]
ist von einem gewissen $q$ an
\[\left|\frac{x^{-2q-r}}{2q+r}\right|<\frac{x^{-2q+c}}{q}.\]
Die rechte Seite von \FR{87-9}{(9)} stellt also in der ganzen Ebene, aus der die Pole von $\frac{\zeta'(r)}{\zeta(r)}$ herausgenommen sind, eine reguläre Funktion dar; folglich gilt \FR{87-9}{(9)} auch in dieser punktierten Ebene. Und zum Schluß sehen wir, daß \FR{87-9}{(9)} auch richtig bleibt, wenn $r$ mit $\nu$ Nullstellen $\varrho_0$ (einer Nullstelle $\nu$ter Ordnung, $\nu\geq 1$) der Zetafunktion zusammenfällt, falls nur dem für $r=\varrho_0$ sinnlosen Bestandteil
\[-\nu\frac{x^{\varrho_0-r}}{\varrho_0-r}-\frac{\zeta'(r)}{\zeta(r)}\]
der Sinn
\[\lim_{r=\varrho_0}\left(-\nu\frac{x^{\varrho_0-r}}{\varrho_0-r}-\frac{\zeta'(r)}{\zeta(r)}\right)\]
beigelegt wird, d. h. der Wert
\[-\nu\log x+B_{\varrho_0},\]
wo
\[B_{\varrho_0}=\lim_{r=\varrho_0}\left(-\frac{\zeta'(r)}{\zeta(r)}+\frac{\nu}{-\varrho_0+r}\right)\]
gesetzt ist.

Also gilt \FR{87-9}{(9)} für alle komplexen $r$, wenn im Falle
\[r=1,\;-2q_0,\;\varrho\]
der auftretende Komplex endlich vieler sinnloser Glieder seinen Limes bedeutet.

\Sect{88}{\Pg{357}§~88.\SourceMark{88}}{Übergang zu $f(x, r)$.}{§ 88. Übergang zu f(x, r).}

Es war nach Definition
\[\begin{aligned} f(x, r) &= \sideset{}{'}\sum\limits_{p^m \leq x} \frac{1}{m p^{mr}}, \\ F(x, r) &= \sideset{}{'}\sum\limits_{p^m \leq x} \frac{\log p}{p^{mr}}, \end{aligned}\]
wo beidemal das etwaige Glied mit $p_0^{m_0} = x$ den Faktor $\frac{1}{2}$ erhält. Es ist
\[F(x, r) = -\frac{\partial}{\partial r} f(x, r),\]
also für reelle $R$
\[f(x, R) = -\int\limits_0^R F(x, r)\, dr + c(x),\]
wo sich die Integrationskonstante (in bezug auf $r$) $c(x)$ leicht aus
\[\begin{aligned} \lim\limits_{R = \infty} f(x, R) &= 0 \\ &= -\int\limits_0^\infty F(x, r)\, dr + c(x) \end{aligned}\]
als
\[c(x) = \int\limits_0^\infty F(x, r)\, dr\]
bestimmt, so daß
\[f(x, R) = \int\limits_R^\infty F(x, r)\, dr\]
ist. Insbesondere ist also
\[\begin{aligned} f(x) &= f(x, 0) \\ &= \int\limits_0^\infty F(x, r)\, dr. \end{aligned}\]

$x$ sei $> 1$.

I. Ich will $f(x, R)$ zunächst für $-2 < R < 1$ explizit darstellen. Es gilt die Identität \FR{87-9}{(9)} des \Go{\Here-s-87}{vorigen Paragraphen} auf dem Wege von $r = R$ bis $r = \infty$ mit Ausnahme des oberhalb $R$ gelegenen Punktes $r = 1$. Nun ist für positives, zu Null abnehmendes $h$
\[f(x, R) = \lim\limits_{h = 0} \left( \int\limits_R^{1 - h} F(x, r)\, dr + \int\limits_{1 + h}^\infty F(x, r)\, dr \right),\]
also, da in jener Identität \FR{87-9}{(9)}
\[F(x, r) = \frac{x^{1 - r}}{1 - r} + \sum\limits_{q = 1}^\infty \frac{x^{-2q - r}}{2q + r} - \sum\limits_{\varrho} \frac{x^{\varrho - r}}{\varrho - r} - \frac{\zeta'(r)}{\zeta(r)}\]
\Pg{358}jede der zwei Summen auch im Punkte $r = 1$ einen Sinn hat, also hier die vorläufige Einführung des $h$ unnötig ist,
\FA{88-1}\[\left\{ \begin{aligned} f(x, R) = {} & \lim\limits_{h = 0} \left( \int\limits_R^{1 - h} \left( \frac{x^{1 - r}}{1 - r} - \frac{\zeta'(r)}{\zeta(r)} \right) dr + \int\limits_{1 + h}^\infty \left( \frac{x^{1 - r}}{1 - r} - \frac{\zeta'(r)}{\zeta(r)} \right) dr \right) \\ & + \int\limits_R^\infty \left( \sum\limits_{q = 1}^\infty \frac{x^{-2q - r}}{2q + r} - \sum\limits_{\varrho} \frac{x^{\varrho - r}}{\varrho - r} \right) dr; \end{aligned} \right. \tag{1}\]
denn die Integration bis $\infty$ ist sowohl bei $\frac{x^{1 - r}}{1 - r}$ als auch bei $\frac{\zeta'(r)}{\zeta(r)}$, also auch bei der Differenz beider, erlaubt. Es ist
\[\begin{aligned} \int\limits_{1 + h}^\infty \frac{\zeta'(r)}{\zeta(r)}\, dr &= -\int\limits_{1 + h}^\infty \sum\limits_{p, m} \frac{\log p}{p^{mr}}\, dr \\ &= -\sum\limits_{p, m} \frac{1}{m p^{m(1 + h)}} \\ &= -\log \zeta(1 + h) \\ &= -\Zeta(1 + h). \end{aligned}\]
Es ist ferner, wenn $\Zeta(R)$ den Wert bezeichnet, welchen die für $\sigma > 1$ eindeutige Funktion
\[\begin{aligned} \Zeta(s) &= \log \zeta(s) \\ &= \sum\limits_{p, m} \frac{1}{m p^{ms}} \end{aligned}\]
bei Fortsetzung längs der reellen Achse mit \Example{14}Ausbuchtung nach oben zur Vermeidung des singulären Punktes $s = 1$ im Punkte $R$ annimmt,
\FA{88-2}\[-\Zeta(R) = \lim\limits_{h = 0} \left( \int\limits_R^{1 - h} \frac{\zeta'(r)}{\zeta(r)}\, dr + \int\limits_{1 - h}^{1 + h} \frac{\zeta'(r)}{\zeta(r)}\, dr + \int\limits_{1 + h}^\infty \frac{\zeta'(r)}{\zeta(r)}\, dr \right), \tag{2}\]
wo das erste und dritte Integral geradlinig erstreckt sind, das zweite über den Halbkreis nach oben mit dem Radius $h$. Da nun
\[\begin{aligned} \lim\limits_{h = 0} \int\limits_{1 - h}^{1 + h} \frac{\zeta'(r)}{\zeta(r)}\, dr &= -\lim\limits_{h = 0} \int\limits_{1 - h}^{1 + h} \frac{dr}{r - 1} \\ &= -\lim\limits_{h = 0} \int\limits_{\pi}^{0} \frac{h e^{\varphi i} i\, d\varphi}{h e^{\varphi i}} \\ &= -\lim\limits_{h = 0} (-\pi i) \\ &= \pi i \end{aligned}\]
\Pg{359}ist, ist nach \FR{88-2}{(2)} der Bestandteil der rechten Seite von \FR{88-1}{(1)}
\[\begin{aligned} \lim\limits_{h = 0} \left( -\int\limits_R^{1 - h} \frac{\zeta'(r)}{\zeta(r)}\, dr - \int\limits_{1 + h}^\infty \frac{\zeta'(r)}{\zeta(r)}\, dr \right) &= \Zeta(R) + \pi i \\ &= \log \zeta(R) + \pi i; \end{aligned}\]
diese reelle Zahl ist gleich dem reellen Werte von
\[\log (-\zeta(R)).\]
Ferner ist
\[\begin{aligned} \lim\limits_{h = 0} \left( \int\limits_R^{1 - h} \frac{x^{1 - r}}{1 - r}\, dr + \int\limits_{1 + h}^\infty \frac{x^{1 - r}}{1 - r}\, dr \right) &= \lim\limits_{h = 0} \left( \int\limits_{-\infty}^{-h} \frac{x^y}{y}\, dy + \int\limits_h^{1 - R} \frac{x^y}{y}\, dy \right) \\ &= \lim\limits_{h = 0} \left( \int\limits_0^{x^{-h}} \frac{du}{\log u} + \int\limits_{x^h}^{x^{1 - R}} \frac{du}{\log u} \right), \end{aligned}\]
also, da
\[\begin{aligned} \lim\limits_{h = 0} \int\limits_{2 - x^{-h}}^{x^h} \frac{du}{\log u} &= \lim\limits_{h = 0} \int\limits_{1 + h \log x + \cdots}^{1 + h \log x + \cdots} \frac{du}{\log u} \\ &= 0 \end{aligned}\]
ist,
\[\begin{aligned} \lim\limits_{h = 0} \left( \int\limits_R^{1 - h} \frac{x^{1 - r}}{1 - r}\, dr + \int\limits_{1 + h}^\infty \frac{x^{1 - r}}{1 - r}\, dr \right) &= \lim\limits_{h = 0} \left( \int\limits_0^{x^{-h}} \frac{du}{\log u} + \int\limits_{2 - x^{-h}}^{x^{1 - R}} \frac{du}{\log u} \right) \\ &= \lim\limits_{\delta = 0} \left( \int\limits_0^{1 - \delta} \frac{du}{\log u} + \int\limits_{1 + \delta}^{x^{1 - R}} \frac{du}{\log u} \right), \end{aligned}\]
d. h. nach der Definition in \Go{\Here-s-4}{§~4}
\[= \operatorname{Li}(x^{1 - R}).\]

Ich behaupte ferner, daß jede der beiden unendlichen Reihen $\sum\limits_{q = 1}^\infty \frac{x^{-2q - r}}{2q + r}$ und $\sum\limits_{\varrho} \frac{x^{\varrho - r}}{\varrho - r}$ einzeln und zwar gliedweise von $r = R$ bis $r = \infty$ integriert werden kann. Für
\[\sum\limits_{\varrho} \frac{x^{\varrho - r}}{\varrho - r}\]
folgt dies aus
\[\frac{x^{\varrho - r}}{\varrho - r} = x^{-r} \frac{x^{\varrho}}{\varrho} + \frac{x^{\varrho - r} r}{\varrho(\varrho - r)};\]
\Pg{360}denn der erste Summand rechts liefert, da $x^{-r}$ heraustritt,
\[\int\limits_R^\infty x^{-r} \sum\limits_{\varrho} \frac{x^{\varrho}}{\varrho}\, dr = \sum\limits_{\varrho} \frac{x^{\varrho}}{\varrho} \int\limits_R^\infty x^{-r}\, dr,\]
und der zweite darf wegen
\[\left| \frac{x^{\varrho - r} r}{\varrho(\varrho - r)} \right| \leq \frac{x^{1 - r} |r|}{\gamma^2}\]
bis $r = \infty$, und zwar gliedweise, integriert werden, da
\[\int\limits_R^\infty x^{-r} |r|\, dr\]
konvergiert. Für
\[\sum\limits_{q = 1}^\infty \frac{x^{-2q - r}}{2q + r}\]
folgt dies noch einfacher aus
\[\left| \frac{x^{-2q - r}}{2q + r} \right| \leq \frac{x^{-2q}}{2q + R} x^{-r}.\]

Also erhalte ich aus \FR{88-1}{(1)}
\[f(x, R) = \operatorname{Li}(x^{1 - R}) + \log (-\zeta(R)) + \sum\limits_{q = 1}^\infty \int\limits_R^\infty \frac{x^{-2q - r}}{2q + r}\, dr - \sum\limits_{\varrho} \int\limits_R^\infty \frac{x^{\varrho - r}}{\varrho - r}\, dr.\]

Hierin vereinfacht sich noch manches. Es ist, wenn die Erklärung von $\operatorname{Li}(e^w)$ aus \Go{\Here-s-5}{§~5} berücksichtigt wird,
\[\begin{aligned} \int\limits_R^\infty \frac{x^{\varrho - r}}{\varrho - r}\, dr &= \int\limits_{-\infty + \gamma i}^{\varrho - R} \frac{x^y}{y}\, dy \\ &= \int\limits_{-\infty + \gamma i \log x}^{(\varrho - R) \log x} \frac{e^s}{s}\, ds \\ &= \operatorname{Li}(x^{\varrho - R}) \mp \pi i, \end{aligned}\]
wo das Zeichen $-$ für $\gamma > 0$, das Zeichen $+$ für $\gamma < 0$ gilt.

Endlich ist
\[\begin{aligned} \sum\limits_{q = 1}^\infty \int\limits_R^\infty \frac{x^{-2q - r}}{2q + r}\, dr &= \sum\limits_{q = 1}^\infty \int\limits_{2q + R}^\infty \frac{x^{-s}}{s}\, ds \\ &= \sum\limits_{q = 1}^\infty \int\limits_1^\infty \frac{x^{-(2q + R) u}}{u}\, du, \end{aligned}\]
\Pg{361}also, da alle Elemente positiv sind und folglich die Vertauschung der Summation mit der Integration erlaubt ist,
\[\begin{aligned} \sum\limits_{q=1}^{\infty}\int\limits_{R}^{\infty}\frac{x^{-2q-r}}{2q+r}dr &= \int\limits_{1}^{\infty}\sum\limits_{q=1}^{\infty}\frac{x^{-(2q+R)u}}{u}du \\ &= \int\limits_{1}^{\infty}\frac{x^{-Ru}}{u}\frac{x^{-2u}}{1-x^{-2u}}du \\ &= \int\limits_{1}^{\infty}\frac{x^{-Ru}}{u}\frac{1}{x^{2u}-1}du \\ &= \int\limits_{x}^{\infty}\frac{y^{-R}}{y\log y(y^2-1)}dy. \end{aligned}\]

Also kommt für $-2<R<1$ heraus:
\FA{88-3}\[\left\{\begin{aligned}{}&f(x,R)=\operatorname{Li}(x^{1-R})+\log(-\zeta(R)) \\ &-\sum\limits_{\varrho}\left(\operatorname{Li}(x^{\varrho-R})\mp\pi i\right)+\int\limits_{x}^{\infty}\frac{y^{-R}}{y\log y(y^2-1)}dy. \end{aligned}\right. \tag{3}\]

Insbesondere für $R=0$ ergibt sich wegen
\[-\zeta(0)=\frac{1}{2}\]
\[\begin{aligned} f(x)&=f(x,0) \\ &=\operatorname{Li}(x)-\sum\limits_{\varrho}\left(\operatorname{Li}(x^{\varrho})\mp\pi i\right)+\int\limits_{x}^{\infty}\frac{dy}{(y^2-1)y\log y}-\log 2, \end{aligned}\]
also, wenn die Wurzeln $\varrho$ in Paare $\varrho',\varrho''$, wo $\varrho''=1-\varrho'$ ist, zusammengefaßt werden,
\[f(x)=\operatorname{Li}(x)-\sum\limits_{\varrho',\varrho''}\left(\operatorname{Li}(x^{\varrho'})+\operatorname{Li}(x^{\varrho''})\right)+\int\limits_{x}^{\infty}\frac{1}{(y^2-1)y\log y}dy-\log 2,\]
wie schon in \Go{\Here-s-5}{§~5} der Einleitung angekündigt stand.

Ebenso will ich jetzt $f(x,R)$ für alle komplexen $R$ darstellen und zwar direkt\footnote{Natürlich ließe es sich auch aus $f(x,R)$, $-2<R<1$, ableiten, da $f(x,R)$ eine ganze Funktion von $R$ ist und nur alle Glieder rechts in \FR{88-3}{(3)} als analytische Funktionen von $R$ studiert und auf simultanen Wegen fortgesetzt zu werden brauchen.} auf demselben Wege aus $F(x,r)$. Es genügt, ein $R$ zu betrachten, das von 1 und von allen $-2q$ und $\varrho$ verschieden \Pg{362}ist; für ein solches ausgenommenes $R$ ist $f(x,R)$ eben der Limes des sonst gültigen Ausdrucks\footnote{Natürlich ist leicht festzustellen, daß diese Vorsichtsmaßregel nur bei endlich vielen Gliedern nötig ist, während in den anderen $R$ glatt eingesetzt werden kann.}.

II. Es sei zunächst $R$ reell, $<-2$ und von $-4,-6,\cdots,-2q,\cdots$ verschieden. $q_0$ sei die ganze Zahl, für welche
\[-2(q_0+1)<R<-2q_0\]
ist.

Dann ist
\[\begin{aligned} f(x,R)&=\int\limits_{R}^{\infty}F(x,r)dr \\ &=\int\limits_{R}^{\infty}\left(\frac{x^{1-r}}{1-r}+\sum\limits_{q=1}^{\infty}\frac{x^{-2q-r}}{2q+r}-\sum\limits_{\varrho}\frac{x^{\varrho-r}}{\varrho-r}-\frac{\zeta'(r)}{\zeta(r)}\right)dr \\ &=\int\limits_{R}^{\infty}\left(\frac{x^{1-r}}{1-r}+\sum\limits_{q=1}^{q_0}\frac{x^{-2q-r}}{2q+r}-\frac{\zeta'(r)}{\zeta(r)}\right)dr+\sum\limits_{q=q_0+1}^{\infty}\int\limits_{R}^{\infty}\frac{x^{-2q-r}}{2q+r}dr-\sum\limits_{\varrho}\int\limits_{R}^{\infty}\frac{x^{\varrho-r}}{\varrho-r}dr. \end{aligned}\]

Hierin ist
\[\begin{aligned}{}&\int\limits_{R}^{\infty}\left(\frac{x^{1-r}}{1-r}+\sum\limits_{q=1}^{q_0}\frac{x^{-2q-r}}{2q+r}-\frac{\zeta'(r)}{\zeta(r)}\right)dr \\ &=\lim\limits_{h=0}\left(\int\limits_{R}^{1-h}\frac{x^{1-r}}{1-r}dr+\int\limits_{1+h}^{\infty}\frac{x^{1-r}}{1-r}dr\right)+\sum\limits_{q=1}^{q_0}\left(\int\limits_{R}^{-2q-h}\frac{x^{-2q-r}}{2q+r}dr+\int\limits_{-2q+h}^{\infty}\frac{x^{-2q-r}}{2q+r}dr\right) \\ &-\lim\limits_{h=0}\left(\int\limits_{R}^{-2q_0-h}\frac{\zeta'(r)}{\zeta(r)}dr+\int\limits_{-2q_0+h}^{-2(q_0-1)-h}\frac{\zeta'(r)}{\zeta(r)}dr+\cdots+\int\limits_{-4+h}^{-2-h}\frac{\zeta'(r)}{\zeta(r)}dr+\int\limits_{-2+h}^{1-h}\frac{\zeta'(r)}{\zeta(r)}dr+\int\limits_{1+h}^{\infty}\frac{\zeta'(r)}{\zeta(r)}dr\right) \\ &=\operatorname{Li}(x^{1-R})-\sum\limits_{q=1}^{q_0}\operatorname{Li}(x^{-2q-R})+\log\zeta(R)-(q_0-1)\pi i, \end{aligned}\]
wo $\log\zeta(R)$ den Wert bei Fortsetzung längs der reellen Achse mit Ausbuchtungen nach oben um die singulären Punkte bezeichnet.

Ferner ist
\[\int\limits_{R}^{\infty}\frac{x^{\varrho-r}}{\varrho-r}dr=\operatorname{Li}(x^{\varrho-R})\mp\pi i,\]
\Pg{363}wo das Zeichen $-$ für $\gamma>0$, das Zeichen $+$ für $\gamma<0$ gilt. Endlich ist
\[\begin{aligned} \sum\limits_{q=q_0+1}^{\infty}\int\limits_{R}^{\infty}\frac{x^{-2q-r}}{2q+r}dr&=\int\limits_{1}^{\infty}\sum\limits_{q=q_0+1}^{\infty}\frac{x^{-(2q+R)u}}{u}du \\ &=\int\limits_{1}^{\infty}\frac{x^{-(2q_0+R)u}}{u}\frac{x^{-2u}}{1-x^{-2u}}du \\ &=\int\limits_{x}^{\infty}\frac{y^{-2q_0-R}}{y\log y(y^2-1)}dy. \end{aligned}\]

Also kommt heraus:
\[\begin{aligned}{}&f(x,R)=\operatorname{Li}(x^{1-R})-\sum\limits_{q=1}^{q_0}\operatorname{Li}(x^{-2q-R})+\log\zeta(R) \\ &-(q_0-1)\pi i-\sum\limits_{\varrho}\left(\operatorname{Li}(x^{\varrho-R})\mp\pi i\right)+\int\limits_{x}^{\infty}\frac{y^{-2q_0-R}}{y\log y(y^2-1)}dy. \end{aligned}\]
Eo ipso ist aus Realitätsgründen (und direkt) ersichtlich, daß hierin
\[\log\zeta(R)-(q_0-1)\pi i=\log|\zeta(R)|\]
ist, wo rechts $\log$ den reellen Wert bezeichnet.

III. Für $R>1$ ergibt das Verfahren
\[f(x,R)=\int\limits_{R}^{\infty}\frac{x^{1-r}}{1-r}dr+\log\zeta(R)-\sum\limits_{\varrho}\left(\operatorname{Li}(x^{\varrho-R})\mp\pi i\right)+\int\limits_{x}^{\infty}\frac{y^{-R}}{y\log y(y^2-1)}dy,\]
wo sich noch die beiden Integrale zusammenziehen lassen:
\[\begin{aligned} \int\limits_{R}^{\infty}\frac{x^{1-r}}{1-r}dr&=\int\limits_{-\infty}^{1-R}\frac{x^s}{s}ds \\ &=-\int\limits_{1}^{\infty}\frac{x^{-(R-1)u}}{u}du \\ &=-\int\limits_{x}^{\infty}\frac{y^{-(R-1)}}{y\log y}dy, \end{aligned}\]
\[\int\limits_{R}^{\infty}\frac{x^{1-r}}{1-r}dr+\int\limits_{x}^{\infty}\frac{y^{-R}}{y\log y(y^2-1)}dy=\int\limits_{x}^{\infty}\frac{y^{-R}}{y\log y}\left(\frac{1}{y^2-1}-y\right)dy.\]

\Pg{364}IV. Für nicht reelles, von allen $\varrho$ verschiedenes $R=R_1+R_2i$ ergibt sich, wenn zur Ordinate $R_2$ kein $\varrho$ gehört, bei horizontaler Integration
\[\begin{aligned} f(x,R)&=\int\limits_{R}^{\infty+R_2i}F(x,r)dr \\ &=\int\limits_{R}^{\infty+R_2i}\frac{x^{1-r}}{1-r}dr+\sum\limits_{q=1}^{\infty}\int\limits_{R}^{\infty+R_2i}\frac{x^{-2q-r}}{2q+r}dr-\sum\limits_{\varrho}\int\limits_{R}^{\infty+R_2i}\frac{x^{\varrho-r}}{\varrho-r}dr-\int\limits_{R}^{\infty+R_2i}\frac{\zeta'(r)}{\zeta(r)}dr \\ &=\left(\operatorname{Li}(x^{1-R})\mp\pi i\right)-\sum\limits_{q=1}^{\infty}\left(\operatorname{Li}(x^{-2q-R})\mp\pi i\right)-\sum\limits_{\varrho}\left(\operatorname{Li}(x^{\varrho-R})\mp\pi i\right)+\log\zeta(R), \end{aligned}\]
wo $-$ oder $+$ gilt, je nachdem der Exponent von $x$ im vorangehenden $\operatorname{Li}$ positive oder negative Ordinate hat, und wo $\log\zeta(R)$ den Wert bei direkter Fortsetzung längs der Ordinate $R_2$ bedeutet.

V. Endlich ergibt sich für $R=R_1+R_2i$, wenn zur Ordinate $R_2$ die von $R$ verschieden vorausgesetzten Wurzeln
\[\varrho=\varrho'_1,\cdots,\varrho'_{\alpha}\]
mit Abszisse $<R_1$ und
\[\varrho=\varrho''_1,\cdots,\varrho''_{\beta}\]
mit Abszisse $>R_1$ gehören (wo $\alpha$ oder $\beta=0$ sein kann, so daß die betreffenden Glieder dann nicht auftreten), falls $\sideset{}{'}\sum\limits_{\varrho}$ auf die übrigen $\varrho$ bezüglich ist,
\[\begin{aligned}{}&f(x,R)=\left(\operatorname{Li}(x^{1-R})\mp\pi i\right)-\sum\limits_{q=1}^{\infty}\left(\operatorname{Li}(x^{-2q-R})\mp\pi i\right) \\ &-\sideset{}{'}\sum\limits_{\varrho}\left(\operatorname{Li}(x^{\varrho-R})\mp\pi i\right)-\sum\limits_{\nu=1}^{\alpha}\int\limits_{-\infty}^{\varrho'_{\nu}-R}\frac{x^s}{s}ds-\sum\limits_{\nu=1}^{\beta}\operatorname{Li}(x^{\varrho''_{\nu}-R})+\log\zeta(R)-\beta\pi i, \end{aligned}\]
wo $\log\zeta(R)$ den Wert bei Fortsetzung längs der Ordinate $R_2$ mit Ausbuchtungen nach oben bezeichnet.

\Sect{89}{§~89.\SourceMark{89}}{Über die Art der Konvergenz von $\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho}$.}{§ 89. Über die Art der Konvergenz von Σ xϱ/(ϱ).}

Da bei $F(x,r)$ nicht erst die Integrale auftreten, lege ich diese Formel als die übersichtlichere den folgenden Erwägungen zu Grunde. Es genügt, $r=0$ zu nehmen, da die Reihe \Pg{365}
\[\sum\limits_{\varrho}\frac{x^{\varrho-r}}{\varrho-r},\]
die im allgemeinen Fall auftritt, sich von
\[x^{-r}\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho}\]
doch nur um einen für $x_0 \leq x \leq x_1$, wo $x_1 > x_0 > 1$ ist, bei festem $r$ gleichmäßig konvergenten Ausdruck
\[\sum\limits_{\varrho}\frac{x^{\varrho-r}r}{\varrho(\varrho-r)}\]
unterscheidet; in der Tat ist ja
\[\begin{aligned}\left|\frac{x^{\varrho-r}r}{\varrho(\varrho-r)}\right| &\leq \frac{x^{1-\Re(r)}|r|}{|\varrho||\varrho-r|}\\ &\leq \frac{|r|\operatorname{Max.}(x_0^{1-\Re(r)}, x_1^{1-\Re(r)})}{|\varrho||\varrho-r|}.\end{aligned}\]
Ich betrachte also die Formel
\[\begin{aligned}F(x, 0) &= x + \sum\limits_{q=1}^{\infty}\frac{x^{-2q}}{2q} - \sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho} - \frac{\zeta'(0)}{\zeta(0)}\\ &= x - \frac{1}{2}\log\left(1 - \frac{1}{x^2}\right) - \log 2\pi - \sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho}.\end{aligned}\]
Die linke Seite ist für Nichtprimzahlpotenzen die Funktion $\psi(x)$, für $x = p_0^{m_0}$ gleich $\psi(x) - \frac{1}{2}\log p_0$. Sie ist also für nicht ganze $x > 1$ stetig, für ganze Nichtprimzahlpotenzen auch stetig, für Primzahlpotenzen nach beiden Seiten unstetig. Dies gilt also auch von der nach absolut wachsenden Ordinaten geordneten Reihe\footnote{Übrigens konvergiert diese Reihe nach \Go{\Here-s-76}{§~76} auch für $x = 1$, ist aber dort nach rechts unstetig, da bei zu 1 abnehmendem $x$
\[\lim\limits_{x=1}\log\left(1 - \frac{1}{x^2}\right) = -\infty\]
ist. Sie konvergiert auch für $0 < x < 1$, da
\[\frac{x^{\varrho}}{\varrho} = \frac{\left(\frac{1}{x}\right)^{-\varrho}}{\varrho} = x\frac{\left(\frac{1}{x}\right)^{1-\varrho}}{\varrho} = -x\frac{\left(\frac{1}{x}\right)^{1-\varrho}}{1-\varrho} + x\frac{\left(\frac{1}{x}\right)^{1-\varrho}}{\varrho(1-\varrho)}\]
ist und $1 - \varrho$ mit $\varrho$ alle komplexen Wurzeln durchläuft.}
\[\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho}.\]
\Pg{366}Da diese Reihe eine für alle Primzahlpotenzen beiderseitig unstetige Funktion darstellt, ist sie in jedem Intervall $x_0 \leq x \leq x_1$, das mindestens eine Primzahlpotenz im Innern oder am Ende enthält, nicht gleichmäßig konvergent. Ob in einem von Primzahlpotenzen freien Intervall die Reihe gleichmäßig konvergiert oder nicht, läßt sich auf Grund der oben konstatierten Tatsache, daß die Reihensumme stetig ist, nicht entscheiden, soll aber jetzt allgemein im bejahenden Sinne beantwortet werden.

Es sei also
\[1 < x_0 < x_1\]
und das Intervall
\[x_0 \leq x \leq x_1\]
von Primzahlpotenzen frei. Dann ist nach dem ersten Satz des \Go{\Here-s-86}{§~86} für $T > 0$
\[\begin{aligned}{}&\left|\int\limits_{2-Ti}^{2+Ti}\frac{x^s}{s}\sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^s}\,ds - 2\pi i F(x, 0)\right|\\ &\quad\leq \left|\sum\limits_{n=1}^{x}\Lambda(n)\left(\int\limits_{2-Ti}^{2+Ti}\frac{\left(\frac{x}{n}\right)^s}{s}\,ds - 2\pi i\right)\right| + \left|\sum\limits_{n=x+1}^{\infty}\Lambda(n)\int\limits_{2-Ti}^{2+Ti}\frac{\left(\frac{x}{n}\right)^s}{s}\,ds\right|\\ &\quad\leq \sum\limits_{n<x_0}\Lambda(n)\frac{2}{T}\frac{\left(\frac{x}{n}\right)^2}{\log\frac{x}{n}} + \sum\limits_{n>x_1}\Lambda(n)\frac{2}{T}\frac{\left(\frac{x}{n}\right)^2}{\log\frac{n}{x}};\end{aligned}\]
wenn $\eta$ positiv und kleiner gewählt ist als der Abstand des Intervalls $(x_0 \cdots x_1)$ von 1 und der nächstgelegenen Primzahlpotenz, ist in den nicht verschwindenden Gliedern der ersten Summe rechts
\[\frac{1}{\log\frac{x}{n}} < \frac{1}{\log\frac{x_0}{x_0-\eta}},\]
der zweiten
\[\frac{1}{\log\frac{n}{x}} < \frac{1}{\log\frac{x_1+\eta}{x_1}};\]
daher ist
\[\left|\int\limits_{2-Ti}^{2+Ti}\frac{x^s}{s}\sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^s}\,ds - 2\pi i F(x, 0)\right| < \frac{2x_1^2}{T}\frac{1}{\log\frac{x_0}{x_0-\eta}}\sum\limits_{n<x_0}\frac{\Lambda(n)}{n^2} + \frac{2x_1^2}{T}\frac{1}{\log\frac{x_1+\eta}{x_1}}\sum\limits_{n>x_1}\frac{\Lambda(n)}{n^2},\]
so daß die linke Seite gleichmäßig im Intervall $x_0 \leq x \leq x_1$ gegen 0 konvergiert, wenn $T$ ins Unendliche rückt.

\Pg{367}In der Formel \FR{87-3}{(3)} des \Go{\Here-s-87}{§~87}, wo
\[r = 0,\ b = 2\]
zu setzen ist, konvergiert also im Intervall $(x_0 \cdots x_1)$ die linke Seite für $g = \infty$ gleichmäßig gegen $-F(x, 0)$. Alles ist also bewiesen, wenn ich zeige, daß die beiden Integrale in jener Formel \FR{87-3}{(3)}
\[\int\limits_{-\infty \pm T_g i}^{2 \pm T_g i}\frac{x^s}{s}\frac{\zeta'(s)}{\zeta(s)}\,ds\]
gleichmäßig gegen Null konvergieren, wenn $g$ ganzzahlig ins Unendliche rückt. In der Tat ist nach \Go{\Here-s-87}{§~87}, \FR{87-4}{(4)} und \FR{87-5}{(5)}
\[\begin{aligned}\left|\int\limits_{-\infty \pm T_g i}^{2 \pm T_g i}\frac{x^s}{s}\frac{\zeta'(s)}{\zeta(s)}\,ds\right| &< 2c_{19}\frac{\log^2 T_g}{T_g}\int\limits_{-\infty}^{2}x^{\sigma}d\sigma\\ &= 2c_{19}\frac{\log^2 T_g}{T_g}\frac{x^2}{\log x}\\ &< 2c_{19}\frac{\log^2 T_g}{T_g}\frac{x_1^2}{\log x_0},\end{aligned}\]
woraus die Behauptung folgt; es ist wohl kaum nötig zu betonen, daß aus der hiermit zunächst bewiesenen gleichmäßigen Existenz von
\[\lim\limits_{g=\infty}\sum\limits_{-T_g<\gamma<T_g}\frac{x^{\varrho}}{\varrho}\]
die gleichmäßige Konvergenz von
\[\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho}\]
wegen der gleichmäßigen Existenz\footnote{Diese folgt aus
\[\left|\frac{x^{\varrho}}{\varrho}\right| \leq \frac{x_1}{g}.\]
} von
\[\lim\limits_{g=\infty}\sum\limits_{g \leq |\gamma| \leq g+1}\left|\frac{x^{\varrho}}{\varrho}\right| = 0\]
wirklich folgt.

Diese Tatsache, daß
\[\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho}\]
\Pg{368}gerade in der Nähe der Primzahlen und der höheren Primzahlpotenzen und sonst in der Nähe keiner Stelle $> 1$ ungleichmäßig konvergiert, deutet auf einen arithmetischen Zusammenhang zwischen den komplexen Wurzeln $\varrho$ der Zetafunktion und den Primzahlen $p$ hin. Ich habe keine Ahnung, worin derselbe besteht.

\setcounter{footnote}{0}\PaperStart{21}{20. Genauere Abschätzung der Anzahl N(T) der Nullstellen von ζ(s) im Rechteck 0 < σ< 1, 0 < t ≤T.}
\PartTitle{Zwanzigstes Kapitel.}{Genauere Abschätzung der Anzahl $N(T)$ der Nullstellen von $\zeta(s)$ im Rechteck $0 < \sigma < 1$, $0 < t \leq T$.}

\Sect{90}{§~90.\SourceMark{90}}{Hilfssätze über die Gammafunktion.}{§ 90. Hilfssätze über die Gammafunktion.}

Nach \Go{\Here-s-84}{§~84} ist
\[N(T) = O(T\log T).\]

Ich werde nun in diesem Kapitel beweisen, daß genauer
\[N(T) = \frac{1}{2\pi}T\log T - \frac{1+\log(2\pi)}{2\pi}T + O(\log T)\]
ist.

Dazu muß ich zunächst die Gammafunktion viel genauer abschätzen, als bisher erforderlich war.

\AtKey{\Here-th-993}\textbf{Satz 1:} {\itshape Für positives $\omega$ ist
\[\Re\left(\frac{\Gamma'(\omega i)}{\Gamma(\omega i)}\right) = \log\omega + O\left(\frac{1}{\omega}\right).\]
\par}

\textbf{Beweis:} Aus
\[\frac{\Gamma'(s)}{\Gamma(s)} = -C - \frac{1}{s} + \sum\limits_{n=1}^{\infty}\left(\frac{1}{n} - \frac{1}{s+n}\right)\]
folgt
\[\begin{aligned}\Re\left(\frac{\Gamma'(\omega i)}{\Gamma(\omega i)}\right) &= -C + \sum\limits_{n=1}^{\infty}\left(\frac{1}{n} - \frac{n}{n^2+\omega^2}\right)\\ &= -C + \sum\limits_{n=1}^{\omega^2}\left(\frac{1}{n} - \frac{n}{n^2+\omega^2}\right) + \omega^2\sum\limits_{n=\omega^2+1}^{\infty}\frac{1}{n(n^2+\omega^2)}\\ &= -C + \sum\limits_{n=1}^{\omega^2}\frac{1}{n} - \sum\limits_{n=1}^{\omega^2}\frac{n}{n^2+\omega^2} + O\left(\omega^2\sum\limits_{n=\omega^2+1}^{\infty}\frac{1}{n^3}\right)\\ &= -C + 2\log\omega + C + O\left(\frac{1}{\omega^2}\right) - \int\limits_{0}^{\omega^2}\frac{u\,du}{u^2+\omega^2} + O\left(\frac{1}{\omega}\right) + O\left(\frac{\omega^2}{\omega^4}\right)\end{aligned}\]
\Pg{369}(da $\frac{u}{u^2+\omega^2}$ für $u=\omega$ das Maximum $\frac{1}{2\omega}$ hat)
\[\begin{aligned}{}&= 2\log\omega + O\left(\frac{1}{\omega}\right) - \frac{1}{2}\log(\omega^4+\omega^2) + \frac{1}{2}\log(\omega^2) \\ &= 2\log\omega + O\left(\frac{1}{\omega}\right) - 2\log\omega + O\left(\frac{1}{\omega^2}\right) + \log\omega \\ &= \log\omega + O\left(\frac{1}{\omega}\right). \end{aligned}\]

\AtKey{\Here-th-995}\textbf{Satz 2:} Für $-1 \leq \sigma \leq 2$ \emph{ist gleichmäßig}
\[\frac{\Gamma'(\sigma+\omega i)}{\Gamma(\sigma+\omega i)} = O(\log\omega).\]
Dies war schon in \Go{\Here-s-82}{§~82} bewiesen.

\AtKey{\Here-th-996}\textbf{Satz 3:} {\itshape Für festes $\sigma_0$ auf der Strecke $-1 \leq \sigma \leq 2$ ist
\[\int\limits_{1}^{\omega} \Re\left(\frac{\Gamma'(\sigma_0+ti)}{\Gamma(\sigma_0+ti)}\right) dt = \omega\log\omega - \omega + O(\log\omega).\]
\par}

\textbf{Beweis:} 1. Für $\sigma_0 = 0$ ergibt sich nach Satz \Go{\Here-th-993}{1}
\[\begin{aligned} \int\limits_{1}^{\omega} \Re\left(\frac{\Gamma'(ti)}{\Gamma(ti)}\right) dt &= \int\limits_{1}^{\omega} \left(\log t + O\left(\frac{1}{t}\right)\right) dt \\ &= \int\limits_{1}^{\omega} \log t\,dt + O\int\limits_{1}^{\omega} \frac{dt}{t} \\ &= \omega\log\omega - \omega + O(\log\omega). \end{aligned}\]

2. Für ein anderes $\sigma$ im Intervall $(-1 \cdots 2)$ werde der Cauchysche Satz auf das Rechteck mit den Ecken $\sigma_0+i$, $\sigma_0+\omega i$, $\omega i$, $i$ angewendet:
\[\int\limits_{\sigma_0+i}^{\sigma_0+\omega i} \frac{\Gamma'(s)}{\Gamma(s)}\,ds = \int\limits_{\sigma_0+i}^{i} \frac{\Gamma'(s)}{\Gamma(s)}\,ds + \int\limits_{i}^{\omega i} \frac{\Gamma'(s)}{\Gamma(s)}\,ds + \int\limits_{\omega i}^{\sigma_0+\omega i} \frac{\Gamma'(s)}{\Gamma(s)}\,ds.\]

Im dritten Integral rechts, dessen Weglänge $\leq 2$ ist, ist der Integrand nach Satz \Go{\Here-th-995}{2} gleichmäßig $O(\log\omega)$; daher ist dies Integral $= O(\log\omega)$; das erste Integral ist von $\omega$ unabhängig. Also ergibt sich
\[\begin{gathered} \int\limits_{\sigma_0+i}^{\sigma_0+\omega i} \frac{\Gamma'(s)}{\Gamma(s)}\,ds = \int\limits_{i}^{\omega i} \frac{\Gamma'(s)}{\Gamma(s)}\,ds + O(\log\omega), \\ \Im\int\limits_{\sigma_0+i}^{\sigma_0+\omega i} \frac{\Gamma'(s)}{\Gamma(s)}\,ds = \Im\int\limits_{i}^{\omega i} \frac{\Gamma'(s)}{\Gamma(s)}\,ds + O(\log\omega), \end{gathered}\]
\Pg{370}
\[\int\limits_{1}^{\omega} \Re\left(\frac{\Gamma'(\sigma_0+ti)}{\Gamma(\sigma_0+ti)}\right) dt = \int\limits_{1}^{\omega} \Re\left(\frac{\Gamma'(ti)}{\Gamma(ti)}\right) dt + O(\log\omega),\]
also nach dem Ergebnis des ersten Falles
\[\int\limits_{1}^{\omega} \Re\left(\frac{\Gamma'(\sigma_0+ti)}{\Gamma(\sigma_0+ti)}\right) dt = \omega\log\omega - \omega + O(\log\omega).\]

Ich erinnere ferner an den im \Go{\Here-s-84}{§~84} bewiesenen Satz
\FA{90-1}\[N(T+1) - N(T) = O(\log T), \tag{1}\]
ferner an den ebenda bewiesenen Satz: Wenn $s = \sigma + Ti$, $-1 \leq \sigma \leq 2$ ist und $\sideset{}{'}\sum$ bedeutet, daß $|T-\gamma| \geq 1$ ist, so ist gleichmäßig
\FA{90-2}\[\sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right) = O(\log T). \tag{2}\]

\Sect{91}{§~91.\SourceMark{91}}{Beweis der Relation für $N(T)$.}{§ 91. Beweis der Relation für N(T).}

Zum Beweise der Relation für $N(T)$ darf angenommen werden, daß zur Ordinate $T$ keine Nullstelle gehört. (Überhaupt folgt aus der Formel \FR{90-1}{(1)} des \Go{\Here-s-90}{vorigen Paragraphen}, daß es genügen würde, die Abschätzung für je ein $T$ des Intervalls $g \leq T \leq g+1$ bei jedem ganzzahligen $g \geq 2$ zu beweisen.)

Dann ist
\[2\pi i N(T) = \int \frac{\zeta'(s)}{\zeta(s)}\,ds,\]
erstreckt im positiven Sinne über das Rechteck mit den Ecken $2$, $2+Ti$, $-1+Ti$, $-1$, wo bei der unteren Seite $1$ durch einen kleinen Halbkreis nach oben vermieden wird. Das untere Stück $(-1 \cdots 2)$ ist von $T$ unabhängig; beim rechten Stück $(2 \cdots 2+Ti)$ ist
\[\begin{aligned} \int\limits_{2}^{2+Ti} \frac{\zeta'(s)}{\zeta(s)}\,ds &= \sum\limits_{p,m} \frac{1}{mp^{m(2+Ti)}} - \sum\limits_{p,m} \frac{1}{mp^{2m}} \\ &= O(1); \end{aligned}\]
also ist
\[2\pi i N(T) = \int\limits_{2+Ti}^{-1+Ti} \frac{\zeta'(s)}{\zeta(s)}\,ds + \int\limits_{-1+Ti}^{-1} \frac{\zeta'(s)}{\zeta(s)}\,ds + O(1),\]
\Pg{371}folglich, da $N(T)$ reell ist,
\FA{91-1}\[2\pi N(T) = \Im\int\limits_{2+Ti}^{-1+Ti} \frac{\zeta'(s)}{\zeta(s)}\,ds + \Im\int\limits_{-1+Ti}^{-1} \frac{\zeta'(s)}{\zeta(s)}\,ds + O(1). \tag{1}\]

Auf das vertikale Stück $(-1+Ti \cdots -1)$ werde die Funktionalgleichung
\[\zeta(s) = \frac{\Gamma\left(\frac{1-s}{2}\right)}{\Gamma\left(\frac{s}{2}\right)} \pi^{-\frac{1}{2}+s} \zeta(1-s)\]
angewendet; nach ihr ist
\[\begin{gathered} \frac{\zeta'(s)}{\zeta(s)} = -\frac{1}{2} \frac{\Gamma'\left(\frac{1-s}{2}\right)}{\Gamma\left(\frac{1-s}{2}\right)} - \frac{1}{2} \frac{\Gamma'\left(\frac{s}{2}\right)}{\Gamma\left(\frac{s}{2}\right)} + \log\pi - \frac{\zeta'(1-s)}{\zeta(1-s)}, \\ \frac{\zeta'(-1+ti)}{\zeta(-1+ti)} = -\frac{1}{2} \frac{\Gamma'\left(1-\frac{t}{2}i\right)}{\Gamma\left(1-\frac{t}{2}i\right)} - \frac{1}{2} \frac{\Gamma'\left(-\frac{1}{2}+\frac{t}{2}i\right)}{\Gamma\left(-\frac{1}{2}+\frac{t}{2}i\right)} + \log\pi - \frac{\zeta'(2-ti)}{\zeta(2-ti)}, \\ \Im\int\limits_{-1+Ti}^{-1} \frac{\zeta'(s)}{\zeta(s)}\,ds = \int\limits_{T}^{0} \Re\left(\frac{\zeta'(-1+ti)}{\zeta(-1+ti)}\right) dt \\ = -\frac{1}{2}\int\limits_{T}^{0} \Re\left(\frac{\Gamma'\left(1-\frac{t}{2}i\right)}{\Gamma\left(1-\frac{t}{2}i\right)}\right) dt - \frac{1}{2}\int\limits_{T}^{0} \Re\left(\frac{\Gamma'\left(-\frac{1}{2}+\frac{t}{2}i\right)}{\Gamma\left(-\frac{1}{2}+\frac{t}{2}i\right)}\right) dt - T\log\pi + \Im\int\limits_{2-Ti}^{2} \frac{\zeta'(s)}{\zeta(s)}\,ds \\ = \int\limits_{0}^{\frac{T}{2}} \Re\left(\frac{\Gamma'(1-ui)}{\Gamma(1-ui)}\right) du + \int\limits_{0}^{\frac{T}{2}} \Re\left(\frac{\Gamma'(-\frac{1}{2}+ui)}{\Gamma(-\frac{1}{2}+ui)}\right) du - T\log\pi + O(1). \end{gathered}\]

Nach dem Satz \Go{\Here-th-996}{3} des \Go{\Here-s-90}{vorigen Paragraphen} ist
\[\begin{aligned} \int\limits_{0}^{\frac{T}{2}} \Re\left(\frac{\Gamma'(1-ui)}{\Gamma(1-ui)}\right) du &= \int\limits_{0}^{\frac{T}{2}} \Re\left(\frac{\Gamma'(1+ui)}{\Gamma(1+ui)}\right) du \\ &= \frac{T}{2}\log\frac{T}{2} - \frac{T}{2} + O(\log T) \end{aligned}\]
und
\[\int\limits_{0}^{\frac{T}{2}} \Re\left(\frac{\Gamma'(-\frac{1}{2}+ui)}{\Gamma(-\frac{1}{2}+ui)}\right) du = \frac{T}{2}\log\frac{T}{2} - \frac{T}{2} + O(\log T);\]
\Pg{372}für das zweite in \FR{91-1}{(1)} auftretende Integral erhalte ich also
\[\Im\int\limits_{-1+Ti}^{-1} \frac{\zeta'(s)}{\zeta(s)}\,ds = T\log\frac{T}{2} - T - T\log\pi + O(\log T).\]
Daher ist
\[N(T) = \frac{1}{2\pi} T\log T - \frac{1+\log(2\pi)}{2\pi} T + O(\log T) + \frac{1}{2\pi} \Im\int\limits_{2+Ti}^{-1+Ti} \frac{\zeta'(s)}{\zeta(s)}\,ds,\]
und die in \Go{\Here-s-5}{§~5} der Einleitung sowie zu Anfang des \Go{\Here-s-90}{§~90} angekündigte Formel für $N(T)$ ist bewiesen, wenn ich noch den Nachweis führe, daß
\[\Im\int\limits_{2+Ti}^{-1+Ti} \frac{\zeta'(s)}{\zeta(s)}\,ds = O(\log T)\]
ist.

Nun ist nach \Go{\Here-s-76}{§~76}
\[\frac{\zeta'(s)}{\zeta(s)} = b - \frac{1}{s-1} - \frac{1}{2} \frac{\Gamma'\left(\frac{s}{2}+1\right)}{\Gamma\left(\frac{s}{2}+1\right)} + \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right) + \sideset{}{''}\sum\limits_{\varrho} \left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right),\]
wo $|T-\gamma| \geq 1$ in $\sideset{}{'}\sum\limits_{\varrho}$ und $|T-\gamma| < 1$ in $\sideset{}{''}\sum\limits_{\varrho}$ ist. Hierin ist auf dem Wege gleichmäßig das erste Glied $O(1)$, das zweite $O\left(\frac{1}{T}\right)$, das dritte $O(\log T)$ nach \Go{\Here-s-90}{§~90}, Satz \Go{\Here-th-995}{2}, das vierte nach \Go{\Here-s-90}{§~90}, \FR{90-2}{(2)} auch $O(\log T)$, also a fortiori der imaginäre Teil des Integrals über diese vier Glieder $O(\log T)$. Das fünfte Glied liefert, da die Gliederzahl $O(\log T)$ ist und
\[\left|\Im\int\limits_{2+Ti}^{-1+Ti} \frac{1}{s-\varrho}\,ds\right| < \pi\]
ist, den Beitrag
\[\Im\int\limits_{2+Ti}^{-1+Ti} \sideset{}{''}\sum\limits_{\varrho} \left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right) ds = O(\log T),\]
womit alles bewiesen ist.

\Sect{92}{§~92.\SourceMark{92}}{Studien über den vorangehenden Beweis.}{§ 92. Studien über den vorangehenden Beweis.}

Der tiefste Schluß bei dem vorangehenden Beweis liegt in dem Nachweise, daß
\FA{92-1}\[\Im\int\limits_{2+Ti}^{-1+Ti} \frac{\zeta'(s)}{\zeta(s)}\,ds = O(\log T) \tag{1}\]
\Pg{373}ist, d. h., wenn $\log\zeta(s)$ den für $\sigma > 1$ durch die Dirichletsche Reihe
\[\sum\limits_{m}\frac{1}{mp^{ms}}\Sic{16}\]
definierten \Example{163}Zweig bezeichnet, daß bei Fortsetzung längs der Ordinate $T$
\[\Im\log\zeta(-1+Ti) = O(\log T)\]
ist.

Hierzu war, auch nachdem
\FA{92-2}\[N(T+1) - N(T) = O(\log T) \tag{2}\]
festgestellt war, nochmals die Partialbruchzerlegung von $\frac{\zeta'(s)}{\zeta(s)}$, d. h. insbesondere die Existenz von $\zeta(s)$ in der ganzen Ebene herangezogen. Ich mache nun darauf aufmerksam, daß man aus \FR{92-2}{(2)} allein zum Ziele \FR{92-1}{(1)} gelangen kann, auch ohne die Existenz von $\zeta(s)$ in der ganzen Ebene zu kennen, wenn man nur irgendwoher weiß\footnote{D. h. der Satz gilt auch für jede andere Funktion an Stelle von $\zeta(s)$, wenn sie nur die Voraussetzungen erfüllt, mag sie in der ganzen Ebene existieren oder nicht.}, daß $\zeta(s)$ für $\sigma \geq -\frac{3}{2}$ regulär\footnote{Natürlich ist die Zahl $-\frac{3}{2}$ nicht wesentlich; sie könnte durch jede andere Zahl $< -1$ ersetzt werden.} und
\[= O(t^a)\]
ist\footnote{Dies ist wegen der für $\sigma > -2$ gültigen Relation aus \Go{\Here-s-67}{§~67}
\[\zeta(s) - 1 - \frac{1}{s-1} = -\frac{s}{2!}(\zeta(s+1)-1) - \frac{s(s+1)}{3!}(\zeta(s+2)-1) - \frac{s(s+1)(s+2)}{3!}\sum\limits_{n=1}^{\infty}\int\limits_{0}^{1}\frac{u^3\,du}{(n+u)^{s+3}}\]
gewiß erfüllt, da für $\sigma \geq -\frac{3}{2}$ die letzte Summe $= O(1)$ ist. Denn es ergibt sich aus jener Relation zunächst für $\sigma \geq \frac{1}{2}$
\[\begin{aligned}\zeta(s) &= O(t) + O(t^2) + O(t^3)\\ &= O(t^3),\end{aligned}\]
alsdann für $\sigma \geq -\frac{1}{2}$
\[\begin{aligned}\zeta(s) &= O(t\cdot t^3) + O(t^2) + O(t^3)\\ &= O(t^4)\end{aligned}\]
und schließlich für $\sigma \geq -\frac{3}{2}$
\[\begin{aligned}\zeta(s) &= O(t\cdot t^4) + O(t^2\cdot t^3) + O(t^3)\\ &= O(t^5).\end{aligned}\]
Genauere Abschätzungen sind hier ohne Belang.}, auch, daß alle Nullstellen in dieser Halbebene dem Streifen $0 \leq \sigma \leq 1$ angehören und eben so beschaffen sind, daß die Anzahl derselben mit Ordinate zwischen $T$ (exkl.) und $T+1$ (inkl.)
\[N(T+1) - N(T) = O(\log T)\]
\Pg{374}ist, ferner, daß für einen in der Halbebene $\sigma > 1$ eindeutig definierten Zweig von $\log\zeta(s)$
\[\log\zeta(2+Ti) = O(\log T)\]
ist.\footnote{Übrigens ist sogar
\[\log\zeta(2+Ti) = O(1).\]
Für andere Funktionen wird aber eben nur $O(\log T)$ verlangt.}

Dem Beweise schicke ich einen Hilfssatz voraus:

\textbf{Satz:} {\itshape Die ganze rationale Funktion
\[F(x) = x^n + a_1x^{n-1} + \cdots + a_n\]
mit reellen Koeffizienten kann für $-2 \leq x \leq 2$ nicht beständig die Relationen
\[-2 < F(x) < 2\]
erfüllen.\par}

\textbf{Beweis:} Es ist bekanntlich $\cos ny$ eine ganze rationale Funktion von $\cos y$ und zwar
\[\cos ny = 2^{n-1}\cos^n y + b_1\cos^{n-1} y + \cdots + b_n,\]
also
\[\begin{aligned}G(x) &= 2\cos\left(n \operatorname{arc\,cos}\frac{x}{2}\right)\\ &= x^n + c_1x^{n-1} + \cdots + c_n.\end{aligned}\]
Für
\[x = 2, \quad 2\cos\frac{\pi}{n}, \quad 2\cos\frac{2\pi}{n}, \cdots, \quad 2\cos\frac{\lambda\pi}{n}, \cdots, \quad 2\cos\frac{n\pi}{n} = -2\]
ist
\[G(x) = 2, \quad -2, \quad 2, \cdots, \quad 2(-1)^{\lambda}, \cdots, \quad 2(-1)^n.\]
Wäre nun bei der gegebenen Funktion $F(x)$ für $-2 \leq x \leq 2$ beständig
\[|F(x)| < 2,\]
so wäre für obige $n+1$ spezielle $x$ abwechselnd
\[F(x) < G(x), \quad F(x) > G(x), \quad F(x) < G(x), \cdots.\]
Die Funktion $(n-1)$ten oder geringeren Grades $F(x) - G(x)$ hätte also in jedem der $n$ Intervalle mindestens eine Wurzel, was nicht möglich ist.

\textbf{Folgerung:} {\itshape In jedem gegebenen Intervall $x_0 \leq x \leq x_0+4$ gibt es ein $x$, für das
\[|F(x)| \geq 2\]
ist.\par}

\Pg{375}In der Tat transformiert sich durch die Substitution
\[x = x_0 + 2 + z\]
$F(x)$ in eine ganze rationale Funktion $n$ten Grades von $z$ mit höchstem Koeffizienten 1.

Ich gehe nun zur Ausführung der Andeutungen am Anfang dieses Paragraphen über, die ich allgemein so formuliere:

\textbf{Satz:} {\itshape Die analytische Funktion $f(s)$ sei für $\sigma \geq -\frac{3}{2}$, $t \geq 1$ regulär\footnote{Auch die Zahl 1 hier ist natürlich nicht wesentlich.}. Dort sei gleichmäßig
\[f(s) = O(t^a).\]
Alle jenem Gebiet etwa angehörigen Wurzeln mögen ihre Abszisse zwischen 0 (inkl.) und 1 (inkl.) haben. $N(T)$ sei die Anzahl jener Wurzeln, deren Ordinate zwischen 1 (inkl.) und $T$ (inkl.) liegt. Es sei
\[N(T+1) - N(T) = O(\log T).\]
Es sei ferner, wenn $\log f(s)$ irgend einen für $\sigma > 1$, $t \geq 1$ eindeutigen Zweig bezeichnet,
\[\log f(2+Ti) = O(\log T),\]
d. h. es sei bei irgend einem Wege in jenem Gebiete
\[\int\limits_{2+i}^{2+Ti}\frac{f'(s)}{f(s)}ds = O(\log T).\]
\par}

{\itshape Alsdann ist bei gerader, wurzelfrei vorausgesetzter Bahn
\[\Im\int\limits_{2+Ti}^{-1+Ti}\frac{f'(s)}{f(s)}ds = O(\log T),\]
mit anderen Worten: Wenn längs der Ordinate $T$ fortgesetzt wird, ist
\[\Im\log f(-1+Ti) = O(\log T),\]
d. h.
\[\text{Amplitude von } f(-1+Ti) = O(\log T).\]
\par}

\textbf{Beweis:} Es sei $T \geq 9$; es seien $s_1, \cdots, s_n$ die etwa vorhandenen Wurzeln von $f(s)$ (mehrfache mehrfach gezählt), die der Halbebene $\sigma \geq -\frac{3}{2}$, d. h. dem Streifen $0 \leq \sigma \leq 1$ angehören und deren Ordinaten außerdem zwischen $T-8$ (inkl.) und $T+8$ (inkl.) liegen; $n = n(T)$ \Pg{376}hängt von $T$ ab und ist $\geq 0$. Es seien $t_1, \cdots, t_n$ die Ordinaten dieser Nullstellen. Nach der Voraussetzung
\[N(T+1) - N(T) = O(\log T)\]
ist
\[n = n(T) = O(\log T).\]

Nach der Folgerung aus dem vorigen Satze kann ich für jedes $T \geq 9$, wenn das zugehörige $n \geq 1$ ist, ein $T_1 = T_1(T)$ zwischen $T-8$ (inkl.) und $T-4$ (inkl.) so wählen, daß
\[\begin{aligned}|(T_1-t_1)\cdots(T_1-t_n)| &\geq 2\\ &> 1\end{aligned}\]
ist, da ja
\[(x-t_1)\cdots(x-t_n)\]
eine ganze rationale Funktion von $x$ mit höchstem Koeffizienten 1 ist. A fortiori ist für $s = \sigma + T_1i$, $-\frac{3}{2} \leq \sigma \leq \frac{11}{2}$
\FA{92-3}\[|(s-s_1)\cdots(s-s_n)| \geq 1. \tag{3}\]
Im Falle $n = 0$ möge $T_1$ irgend eine Zahl zwischen $T-8$ und $T-4$ bedeuten. Ebenso wähle ich $T_2 = T_2(T)$ im Falle $n \geq 1$ so, daß
\FA{92-4}\[T+4 \leq T_2 \leq T+8 \tag{4}\]
und
\[\begin{aligned}|(T_2-t_1)\cdots(T_2-t_n)| &\geq 2\\ &> 1\end{aligned}\]
ist; für $s = \sigma + T_2i$, $-\frac{3}{2} \leq \sigma \leq \frac{11}{2}$ ist dann a fortiori \FR{92-3}{(3)} erfüllt. Im Falle $n = 0$ sei $T_2$ beliebig im Intervall \FR{92-4}{(4)} gewählt.

Ich betrachte nun die Funktion
\[g(s) = \frac{f(s)}{(s-s_1)\cdots(s-s_n)};\]
für $n = 0$ bedeute $g(s)$ einfach $f(s)$, d. h. der Nenner 1, so daß \FR{92-3}{(3)} auf den obigen Strecken richtig bleibt. $g(s)$ ist regulär und von Null verschieden für $\sigma > 1$, $t \geq 1$, sowie in dem anstoßenden Rechteck mit den Ecken $-\frac{3}{2} + (T \pm 8)i$, $1 + (T \pm 8)i$ einschließlich des Randes. Es bezeichne
\[\begin{aligned}h(s) &= \log g(s)\\ &= \log f(s) - \sum\limits_{\nu=1}^{n}\log(s-s_{\nu})\end{aligned}\]
einen dort eindeutigen regulären Zweig. Auf den Geraden $\sigma = -\frac{3}{2}$, $\sigma = \frac{11}{2}$ ist, da die Abszisse jeder Nullstelle $s_1, \cdots, s_n$ zwischen 0 (inkl.) und 1 (inkl.) liegt,
\[|s-s_1| > 1, \cdots, |s-s_n| > 1,\]
\Pg{377}also \FR{92-3}{(3)} auch gültig. Es ist daher auf dem ganzen Rande des Rechtecks mit den Ecken $-\frac{3}{2}+T_1i$, $-\frac{3}{2}+T_2i$, $\frac{11}{2}+T_1i$, $\frac{11}{2}+T_2i$
\[|g(s)|\leq|f(s)|,\]
also, da nach Voraussetzung u. a. dort
\[f(s)=O(T^a)\]
ist,
\[g(s)=O(T^a),\]
also für alle $T\geq 9$ auf dem Rande des genannten Rechtecks
\[\begin{aligned}\Re h(s)&=\log|g(s)|\\&<c_1\log T,\end{aligned}\]
wo $c_1$ von $T$ unabhängig ist. Daher ist auch im Innern dieses Rechtecks
\[\Re h(s)<c_1\log T;\]
diese Ungleichung gilt also speziell auf dem Kreise
\[|s-2-Ti|=\frac{7}{2},\]
welcher nirgends aus jenem Rechteck herausreicht. Im Mittelpunkt dieses Kreises ist nach Voraussetzung
\[\log f(2+Ti)=O(\log T),\]
also
\[\begin{aligned}|h(2+Ti)|&=|\log f(2+Ti)-\sum\limits_{\nu=1}^{n}\log(2+Ti-s_\nu)|\\&\leq O(\log T)+\sum\limits_{\nu=1}^{n}|\log(2+Ti-s_\nu)|\\&=O(\log T),\end{aligned}\]
da
\[n=O(\log T)\]
ist und für jedes $\nu$ wegen
\[\sqrt{8^2+2^2}\geq|2+Ti-s_\nu|\geq 1\]
gleichmäßig
\[|\log(2+Ti-s_\nu)|<c_2\]
ist.

Nach dem Satze des \Go{\Here-s-73}{§~73}
\[|F(s)|\leq|\gamma|+|\beta|\frac{r+\varrho}{r-\varrho}+2A\frac{\varrho}{r-\varrho}\]
ist also, wenn \Pg{378}
\[\begin{aligned}F(s)&=h(s),\\s_0&=2+Ti,\\r&=\frac{7}{2},\\\varrho&=3\end{aligned}\]
gesetzt wird, für
\[\begin{aligned}|s-s_0|&\leq\varrho\\|h(s)|&<c_3\log T+c_4\log T+c_5\log T\\&=c_6\log T,\end{aligned}\]
also insbesondere im Punkte $-1+Ti$
\[\begin{aligned}|\Im h(-1+Ti)|&\leq|h(-1+Ti)|\\&<c_6\log T,\\|\Im\log f(-1+Ti)-\Im\log(-1+Ti-s_1)-\cdots-\Im\log(-1+Ti-s_n)|&<c_6\log T,\end{aligned}\]
also wegen der gleichmäßig gültigen Ungleichung
\[|\Im\log(-1+Ti-s_\nu)|<c_7\]
nebst
\[\begin{aligned}n&=O(\log T)\\\Im\log f(-1+Ti)&=O(\log T),\\\Im\int\limits_{2+Ti}^{-1+Ti}\frac{f'(s)}{f(s)}\,ds&=O(\log T),\end{aligned}\]
was zu beweisen war.\footnote{Übrigens ergibt sich gleichzeitig sogar
\[\log f(-1+Ti)=O(\log T);\]
doch ist für den vorliegenden Zweck nur der Wortlaut des Textes erforderlich.}

\setcounter{footnote}{0}\PaperStart{22}{21. Über die Beziehungen zwischen der oberen Grenze der reellen Teile der Nullstellen der Zetafunktion und der Abschätzung der Primzahlmenge.}
\PartTitle{Einundzwanzigstes Kapitel.}{Über die Beziehungen zwischen der oberen Grenze der reellen Teile der Nullstellen der Zetafunktion und der Abschätzung der Primzahlmenge.}

\Sect{93}{§~93.\SourceMark{93}}{Beweis eines allgemeinen Satzes über Dirichletsche Reihen.}{§ 93. Beweis eines allgemeinen Satzes über Dirichletsche Reihen.}

Über die Lage der nicht reellen Nullstellen von $\zeta(s)$ wissen wir, daß sie alle dem Streifen $0<\sigma<1$ angehören und sogar dem Gebiet
\[\frac{1}{b\log(2+|t|)}\leq\sigma\leq 1-\frac{1}{b\log(2+|t|)},\]
\Pg{379}wo $b$ eine gewisse positive Konstante ist. Ob es nun Nullstellen gibt, deren Abszisse beliebig nahe an $1$ liegt oder nicht, weiß man nicht. Über die obere Grenze $\Theta$ ihrer reellen Teile weiß man nur, daß
\[\frac{1}{2}\leq\Theta\leq 1\]
ist; falls
\[\Theta=\frac{1}{2}\]
ist, haben alle $\varrho$ den reellen Teil $\frac{1}{2}$.

Es sei nun andererseits $\Theta'$ die untere Grenze der Zahlen $\eta$, für welche
\[\pi(x)=\operatorname{Li}(x)+O(x^\eta)\]
ist; dann werde ich in diesem Paragraphen den Satz
\[\Theta'=\Theta\]
beweisen.

Die eine Hälfte
\[\Theta\leq\Theta'\]
dieses Satzes ist fast trivial. Denn aus
\[\pi(x)=\operatorname{Li}(x)+O(x^\eta)\]
folgt zunächst, daß $\eta\geq 0$ ist und die Dirichletsche Reihe
\[\begin{aligned}\sum\limits_{n=1}^{\infty}\frac{a_n}{n^s}&=\log\zeta(s)-\sum\limits_{m=2}^{\infty}\sum\limits_{p}\frac{1}{mp^{ms}}-\int\limits_{s}^{\infty}(\zeta(u)-1)\,du\\&=\sum\limits_{p}\frac{1}{p^s}-\sum\limits_{n=2}^{\infty}\frac{1}{n^s\log n},\end{aligned}\]
wo
\[\begin{aligned}a_1&=0,\\a_n&=1-\frac{1}{\log n}\text{ für }n=p,\\a_n&=\phantom{1}-\frac{1}{\log n}\text{ sonst}\end{aligned}\]
ist, für $\sigma>\eta$ konvergiert; daher ist
\[\log\zeta(s)-\sum\limits_{m=2}^{\infty}\sum\limits_{p}\frac{1}{mp^{ms}}\]
für $\sigma>\eta$ (exkl. $s=1$) regulär; also ist
\[\eta\geq\frac{1}{2},\]
da
\[\sum\limits_{m=2}^{\infty}\sum\limits_{p}\frac{1}{mp^{ms}}=\frac{1}{2}\sum\limits_{p}\frac{1}{p^{2s}}+\sum\limits_{m=3}^{\infty}\sum\limits_{p}\frac{1}{mp^{ms}}\]
\Pg{380}für $s=\frac{1}{2}$ singulär ist. Für $\sigma>\eta$ (exkl. $s=1$) ist daher
\[\log\zeta(s)\]
regulär; folglich ist für $\sigma>\eta$
\[\zeta(s)\neq 0;\]
das bedeutet
\[\Theta\leq\eta,\]
d. h., da dies für alle $\eta>\Theta'$ galt,
\[\Theta\leq\Theta'.\]

Die (nur im Falle $\Theta=1$ triviale) andere Hälfte
\[\Theta'\leq\Theta\]
ist viel schwerer zu beweisen. Es liegt ihr folgender allgemeiner Satz über Dirichletsche Reihen zugrunde, bei dem die Existenz der betreffenden Funktion in der ganzen Ebene nicht einmal gebraucht wird:

\textbf{Satz:} {\itshape Es durchlaufe $p$ eine Klasse von ganzen Zahlen\footnote{Es brauchen nicht die Primzahlen zu sein.}, bei der jede $>1$ ist und in endlicher Vielfachheit auftreten darf, jedoch so, daß
\[\sum\limits_{p}\frac{1}{p^s}\]
für $s>1$ konvergiert. Es ist daher für $\sigma>1$
\FA{93-1}\[\begin{aligned}\prod\limits_{p}\frac{1}{1-\frac{1}{p^s}}&=\prod\limits_{p}\left(1+\frac{1}{p^s}+\frac{1}{p^{2s}}+\cdots\right)\\&=\sum\limits_{n=1}^{\infty}\frac{b_n}{n^s}\end{aligned}\tag{1}\]
eine absolut konvergente Dirichletsche Reihe. Die durch \FR{93-1}{(1)} definierte, für $\sigma>1$ reguläre und nicht verschwindende Funktion $f(s)$ möge im Punkte $s=1$ einen Pol erster Ordnung haben, sonst für $\sigma>\eta$, wo
\[\frac{1}{2}\leq\eta<1\]
ist, regulär und von Null verschieden sein und für $\sigma>\eta$ die Relation
\[f(s)=O(t^c)\]
erfüllen, wo $c$ eine Konstante ist. Dann ist für alle $\delta>0$ die Anzahl der $p\leq x$
\[\pi(x)=\int\limits_{2}^{x}\frac{du}{\log u}+O(x^{\eta+\delta})\]
\Pg{381}und sogar
\[\pi(x) = \int\limits_2^x \frac{du}{\log u} + O(x^{\eta} \log^3 x).\]
\par}

\textbf{Beweis:} Nach Voraussetzung ist für $\sigma > \eta$, $t \geq 2$
\[\Zeta(s) = \log f(s)\]
regulär und
\[\begin{aligned} \Re \Zeta(s) &= \log |f(s)| \\ &< c_1 \log t. \end{aligned}\]
Es sei
\[x \geq 3,\]
so daß stets
\[\log x > 1\]
ist. Dann ist für
\[t \geq 4, \; s_0 = 2 + ti, \; r = 2 - \eta - \frac{1}{4 \log x}, \; \varrho = 2 - \eta - \frac{1}{2 \log x}\]
im Kreise $|s - s_0| \leq \varrho$ (da alle Punkte des Kreises $|s - s_0| \leq r$ Abszissen $> \eta$ und Ordinaten $\geq 2$ haben)
\FA{93-2}\[\begin{aligned} |\Zeta(s)| &< |\Zeta(2 + ti)| + |\Zeta(2 + ti)| \frac{r + \varrho}{r - \varrho} + 2 c_1 \log(t + 2) \frac{\varrho}{r - \varrho} \\ &< c_2 + c_2 \frac{r + \varrho}{r - \varrho} + c_3 \log t \frac{\varrho}{r - \varrho} \\ &< c_2 + c_2 \frac{4}{\frac{1}{4 \log x}} + c_3 \log t \frac{2}{\frac{1}{4 \log x}} \\ &< c_4 \log x \log t, \end{aligned} \tag{2}\]
wo alle auftretenden Konstanten von $t (\geq 4)$ und $x (\geq 3)$ unabhängig sind. \FR{93-2}{(2)} gilt insbesondere für
\[t \geq 4, \; \eta + \frac{1}{2 \log x} \leq \sigma \leq 2,\]
und es ist daher für
\FA{93-3}\[\begin{gathered} t \geq 4, \; \sigma \geq \eta + \frac{1}{2 \log x} \\ |\Zeta(s)| < c_5 \log x \log t. \end{gathered} \tag{3}\]

Für $t \geq 5$, $\sigma \geq \eta + \frac{1}{\log x}$ wende ich \FR{93-3}{(3)} auf den Kreis um $s$ mit dem Radius $\frac{1}{2 \log x}$ an, was ich darf, da alle seine Punkte Abszissen $\geq \eta + \frac{1}{2 \log x}$ und Ordinaten $> 4$ haben; das gibt \Pg{382}
\FA{93-4}\[\begin{aligned} |\Zeta'(s)| &= \left| \frac{f'(s)}{f(s)} \right| \\ &< \frac{c_5 \log x \log (t + 1)}{\frac{1}{2 \log x}} \\ &< c_6 \log^2 x \log t. \end{aligned} \tag{4}\]

Nun ist nach \Go{\Here-s-86}{§~86}, wenn
\[\begin{aligned} -\frac{\Zeta'(s)}{\Zeta(s)} &= \sum\limits_{p, m} \frac{\log p}{p^{ms}} \\ &= \sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^s} \end{aligned}\]
gesetzt wird\footnote{Dies $\Lambda(n)$ ist also eine Verallgemeinerung des gewöhnlichen $\Lambda(n)$, nämlich $\sum\limits_{p^m = n} \log p$.} und unser $x \geq 3$ ganz ist,
\[\begin{aligned}{}&\left| -\int\limits_{4 - x^4 i}^{4 + x^4 i} \frac{x^s}{s} \frac{\Zeta'(s)}{\Zeta(s)} ds - 2 \pi i \sum\limits_{n=1}^{x-1} \Lambda(n) - \pi i \Lambda(x) \right| \leq \left| \sum\limits_{n=1}^{x-1} \Lambda(n) \left( \int\limits_{4 - x^4 i}^{4 + x^4 i} \frac{x^s}{s} \frac{1}{n^s} ds - 2 \pi i \right) \right| \\ &\qquad + \left| \Lambda(x) \left( \int\limits_{4 - x^4 i}^{4 + x^4 i} \frac{x^s}{s} \frac{1}{x^s} ds - \pi i \right) \right| + \left| \sum\limits_{n=x+1}^{\infty} \Lambda(n) \int\limits_{4 - x^4 i}^{4 + x^4 i} \frac{x^s}{s} \frac{1}{n^s} ds \right| \\ &\qquad \leq \sum\limits_{n=1}^{x-1} \Lambda(n) \frac{2 \left( \frac{x}{n} \right)^4}{x^4 \log \frac{x}{n}} + \Lambda(x) \frac{8}{x^4} + \sum\limits_{n=x+1}^{\infty} \Lambda(n) \frac{2 \left( \frac{x}{n} \right)^4}{x^4 \log \frac{n}{x}} \\ &\qquad = 2 \sum\limits_{n=1}^{x-1} \frac{\Lambda(n)}{n^4} \frac{1}{\log \frac{x}{n}} + \frac{8 \Lambda(x)}{x^4} + 2 \sum\limits_{n=x+1}^{\infty} \frac{\Lambda(n)}{n^4} \frac{1}{\log \frac{n}{x}}; \end{aligned}\]
wegen der Konvergenz von
\[\sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^2}\]
ist
\[\Lambda(n) = O(n^2),\]
also für ganzzahlig wachsendes $x$ \Pg{383}
\[\begin{aligned}{}&-\int\limits_{4 - x^4 i}^{4 + x^4 i} \frac{x^s}{s} \frac{\Zeta'(s)}{\Zeta(s)} ds - 2 \pi i \sum\limits_{n=1}^{x-1} \Lambda(n) - \pi i \Lambda(x) \\ &= O \sum\limits_{n=1}^{x-1} \frac{1}{n^2} \frac{1}{\log \frac{x}{n}} + O \left( \frac{1}{x^2} \right) + O \sum\limits_{n=x+1}^{\infty} \frac{1}{n^2} \frac{1}{\log \frac{n}{x}} \\ &= O \sum\limits_{n=1}^{\frac{x}{2}} \frac{1}{n^2} \frac{1}{\log \frac{x}{n}} + O \sum\limits_{n=\frac{x}{2}+1}^{x-1} \frac{1}{n^2} \frac{1}{\log \frac{x}{n}} + O \sum\limits_{n=x+1}^{\frac{3}{2}x} \frac{1}{n^2} \frac{1}{\log \frac{n}{x}} + O \sum\limits_{n=\frac{3}{2}x+1}^{\infty} \frac{1}{n^2} \frac{1}{\log \frac{n}{x}} + O \left( \frac{1}{x^2} \right) \\ &= O \sum\limits_{n=1}^{\frac{x}{2}} \frac{1}{n^2} \frac{1}{\log 2} + O \left( \frac{1}{x^2} \sum\limits_{n=\frac{x}{2}+1}^{x-1} \frac{1}{\log \frac{x}{n}} \right) + O \left( \frac{1}{x^2} \sum\limits_{n=x+1}^{\frac{3}{2}x} \frac{1}{\log \frac{n}{x}} \right) \\ &\qquad\qquad + O \sum\limits_{n=\frac{3}{2}x+1}^{\infty} \frac{1}{n^2} \frac{1}{\log \frac{3}{2}} + O \left( \frac{1}{x^2} \right) \\ &= O(1) + O \left( \frac{1}{x^2} \sum\limits_{k=1}^{\frac{x}{2}} \frac{1}{\log \frac{x}{x - k}} \right) + O \left( \frac{1}{x^2} \sum\limits_{k=1}^{\frac{x}{2}} \frac{1}{\log \frac{x + k}{x}} \right) + O \left( \frac{1}{x} \right) + O \left( \frac{1}{x^2} \right) \\ &= O(1) + O \left( \frac{1}{x^2} \sum\limits_{k=1}^{\frac{x}{2}} \frac{1}{-\log \left( 1 - \frac{k}{x} \right)} \right) + O \left( \frac{1}{x^2} \sum\limits_{k=1}^{\frac{x}{2}} \frac{1}{\log \left( 1 + \frac{k}{x} \right)} \right) \\ &= O(1) + O \left( \frac{1}{x^2} \sum\limits_{k=1}^{\frac{x}{2}} \frac{1}{\frac{k}{x}} \right) + O \left( \frac{1}{x^2} \sum\limits_{k=1}^{\frac{x}{2}} \frac{1}{\frac{k}{x}} \right) \\ &= O(1) + O \left( \frac{1}{x^2} x \log x \right) + O \left( \frac{1}{x^2} x \log x \right) \\ &= O(1). \end{aligned}\]

Wenn also für ganze $x$
\[\sideset{}{'}\sum\limits_{n=1}^{x} \Lambda(n) = \sum\limits_{n=1}^{x-1} \Lambda(n) + \frac{1}{2} \Lambda(x)\]
gesetzt wird, ist
\[\sideset{}{'}\sum\limits_{n=1}^{x} \Lambda(n) = -\frac{1}{2 \pi i} \int\limits_{4 - x^4 i}^{4 + x^4 i} \frac{x^s}{s} \frac{\Zeta'(s)}{\Zeta(s)} ds + O(1).\]

\Pg{384}Es werde nun für ganze $x \geq 3$ der Cauchysche Satz auf das Rechteck mit den Ecken $4 \pm x^4 i$, $\eta + \frac{1}{\log x} \pm x^4 i$ angewendet, auf und in welchem für alle hinreichend großen\footnote{Es braucht ja nur
\[\eta + \frac{1}{\log x} < 1\]
zu sein.} $x$ bis auf den darin liegenden Pol $s = 1$ mit dem Residuum $-x$ der Integrand
\[\frac{x^s}{s} \frac{\Zeta'(s)}{\Zeta(s)}\]
regulär ist. Das gibt
\[\begin{aligned} \sideset{}{'}\sum\limits_{n=1}^{x} \Lambda(n) = x + O(1) &- \frac{1}{2 \pi i} \int\limits_{4 - x^4 i}^{\eta + \frac{1}{\log x} - x^4 i} \frac{x^s}{s} \frac{\Zeta'(s)}{\Zeta(s)} ds - \frac{1}{2 \pi i} \int\limits_{\eta + \frac{1}{\log x} - x^4 i}^{\eta + \frac{1}{\log x} + x^4 i} \frac{x^s}{s} \frac{\Zeta'(s)}{\Zeta(s)} ds \\ &- \frac{1}{2 \pi i} \int\limits_{\eta + \frac{1}{\log x} + x^4 i}^{4 + x^4 i} \frac{x^s}{s} \frac{\Zeta'(s)}{\Zeta(s)} ds. \end{aligned}\]
Rechts hat das erste und dritte Integral eine Weglänge $< 4$, und der Integrand ist dort nach \FR{93-4}{(4)} absolut genommen
\[\begin{aligned}{}&< \frac{x^4}{x^4} c_6 \log^2 x \log (x^4) \\ &= O(\log^3 x); \end{aligned}\]
die Integrale sind also
\[= O(\log^3 x).\]
Das zweite Integral ist nach \FR{93-4}{(4)}
\[\begin{aligned}{}&= O \int\limits_1^{x^4} \frac{x^{\eta + \frac{1}{\log x}}}{t} \log^2 x \log t \, dt \\ &= O \left( x^{\eta} \log^2 x \int\limits_1^{x^4} \frac{\log t}{t} dt \right) \\ &= O(x^{\eta} \log^2 x \log^2 (x^4)) \\ &= O(x^{\eta} \log^4 x); \end{aligned}\]
\Pg{385}daher ergibt sich für ganze $x$
\[\sideset{}{'}\sum\limits_{n=1}^{x} \Lambda(n) = x + O(x^{\eta} \log^4 x).\]

Für stetig wachsendes $x$ ist daher wegen
\[\begin{gathered} \sideset{}{'}\sum\limits_{n=1}^{[x]} \Lambda(n) \leq \sum\limits_{n=1}^{x} \Lambda(n) \leq \sideset{}{'}\sum\limits_{n=1}^{[x]+1} \Lambda(n) \\ \sum\limits_{n=1}^{x} \Lambda(n) = x + O(x^{\eta} \log^4 x), \\ \sum\limits_{p^m \leq x} \log p = x + O(x^{\eta} \log^4 x), \end{gathered}\]
folglich zunächst
\[\sum\limits_{p \leq x} \log p = O(x)\]
und schärfer
\[\begin{aligned} \sum\limits_{p \leq x} \log p &= \sum\limits_{p^m \leq x} \log p - \left( \sum\limits_{p \leq \sqrt{x}} \log p + \sum\limits_{p \leq \sqrt[3]{x}} \log p + \cdots \right) \\ &= \sum\limits_{p^m \leq x} \log p + O\left(\log x \sum\limits_{p \leq \sqrt{x}} \log p\right) \\ &= \sum\limits_{p^m \leq x} \log p + O\left(\log x \cdot \sqrt{x}\right) \\ &= x + O(x^{\eta} \log^4 x) + O\left(\sqrt{x} \log x\right) \\ &= x + O(x^{\eta} \log^4 x). \end{aligned}\]

Hieraus folgt schließlich
\[\begin{aligned} \pi(x) &= \sum\limits_{n=2}^{x} \frac{1}{\log n} + O \sum\limits_{n=2}^{x} n^{\eta} \log^4 n \left( \frac{1}{\log n} - \frac{1}{\log (n+1)} \right) + O\left( \frac{x^{\eta} \log^4 x}{\log x} \right) \\ &= \int\limits_{2}^{x} \frac{du}{\log u} + O\left(\log^2 x \sum\limits_{n=2}^{x} n^{\eta-1}\right) + O(x^{\eta} \log^3 x) \\ &= \int\limits_{2}^{x} \frac{du}{\log u} + O(x^{\eta} \log^3 x). \end{aligned}\]

\Sect{94}{§~94.\SourceMark{94}}{Schärfere Abschätzung für die Zetafunktion im Besonderen.}{§ 94. Schärfere Abschätzung für die Zetafunktion im Besonderen.}

Im speziellen Fall der Primzahlen und der Zetafunktion kann man, falls
\[\frac{1}{2} \leq \Theta < 1\]
\Pg{386}ist, d. h. ein $\eta < 1$ existiert, die Endformel des \Go{\Here-s-93}{vorigen Paragraphen} zu
\[\pi(x) = \int\limits_{2}^{x} \frac{du}{\log u} + O(x^{\eta} \log x)\]
folgendermaßen verschärfen.

Nach den Formeln des \Go{\Here-s-86}{§~86} ist, wenn $x > 1$ ganz und $T > 0$ ist,
\[\begin{aligned}{}&\left| -\int\limits_{2-Ti}^{2+Ti} \frac{x^s}{s} \frac{\zeta'(s)}{\zeta(s)} ds - 2\pi i F(x, 0) \right| \leq \sum\limits_{n=1}^{x-1} \Lambda(n) \frac{2}{T} \frac{\left(\frac{x}{n}\right)^2}{\log \frac{x}{n}} + \frac{4\Lambda(x)}{T} + \sum\limits_{n=x+1}^{\infty} \Lambda(n) \frac{2}{T} \frac{\left(\frac{x}{n}\right)^2}{\log \frac{n}{x}} \\ &= \frac{2x^2}{T} \sum\limits_{n=1}^{x-1} \frac{\Lambda(n)}{n^2} \frac{1}{\log \frac{x}{n}} + \frac{4\Lambda(x)}{T} + \frac{2x^2}{T} \sum\limits_{n=x+1}^{\infty} \frac{\Lambda(n)}{n^2} \frac{1}{\log \frac{n}{x}}. \end{aligned}\]
Dies ist
\[< c_7 \frac{x^2}{T},\]
wo $c_7$ von $x$ und $T$ unabhängig ist; denn es ergibt sich einzeln unter Benutzung einer Hilfsbetrachtung des \Go{\Here-s-93}{vorigen Paragraphen}
\[\begin{aligned} \sum\limits_{n=1}^{x-1} \frac{\Lambda(n)}{n^2} \frac{1}{\log \frac{x}{n}} &\leq \sum\limits_{n=1}^{x-1} \frac{\log n}{n^2} \frac{1}{\log \frac{x}{n}} \\ &\leq \sum\limits_{n=1}^{\frac{x}{2}} \frac{\log n}{n^2} \frac{1}{\log 2} + \sum\limits_{n=\frac{x}{2}+1}^{x-1} \frac{\log n}{n^2} \frac{1}{\log \frac{x}{n}} \\ &= O(1) + O\left( \frac{\log x}{x^2} \sum\limits_{n=\frac{x}{2}+1}^{x-1} \frac{1}{\log \frac{x}{n}} \right) \\ &= O(1) + O\left( \frac{\log x}{x^2} \cdot x \log x \right) \\ &= O(1), \\ \Lambda(x) &\leq \log x \\ &= O(x^2), \end{aligned}\]
\Pg{387}
\[\begin{aligned} \sum\limits_{n=x+1}^{\infty} \frac{\Lambda(n)}{n^2} \frac{1}{\log \frac{n}{x}} &\leq \sum\limits_{n=x+1}^{\infty} \frac{\log n}{n^2} \frac{1}{\log \frac{n}{x}} \\ &\leq \sum\limits_{n=x+1}^{\frac{3}{2}x} \frac{\log n}{n^2} \frac{1}{\log \frac{n}{x}} + \sum\limits_{n=\frac{3}{2}x+1}^{\infty} \frac{\log n}{n^2} \frac{1}{\log \frac{3}{2}} \\ &= O\left( \frac{\log x}{x^2} \sum\limits_{n=x+1}^{\frac{3}{2}x} \frac{1}{\log \frac{n}{x}} \right) + O \int\limits_{\frac{3}{2}x}^{\infty} \frac{\log u \, du}{u^2} \\ &= O\left( \frac{\log x}{x^2} \cdot x \log x \right) + O\left( \frac{\log x}{x} \right) \\ &= O\left( \frac{\log^2 x}{x} \right) \\ &= O(1). \end{aligned}\]
Wir finden also für ganzes $x > 1$ nebst $T > 0$
\[\left| -\int\limits_{2-Ti}^{2+Ti} \frac{x^s}{s} \frac{\zeta'(s)}{\zeta(s)} ds - 2\pi i F(x, 0) \right| < c_7 \frac{x^2}{T}.\]

Nun werde unter $T$ die $T_g$-Zahl (im Sinne von \Go{\Here-s-85}{§~85}) des Intervalls $x^2 < T < x^2 + 1$ verstanden. Dann ergibt sich
\[F(x, 0) = -\frac{1}{2\pi i} \int\limits_{2-T_{x^2}i}^{2+T_{x^2}i} \frac{x^s}{s} \frac{\zeta'(s)}{\zeta(s)} ds + O(1),\]
also nach \Go{\Here-s-87}{§~87}, \FR{87-3}{(3)}
\FA{94-1}\[\left\{ \begin{aligned} |F(x, 0) - x| \leq O(1) &+ \sum\limits_{q=1}^{\infty} \frac{x^{-2q}}{2q} + \left| \sum\limits_{-T_{x^2} < \gamma < T_{x^2}} \frac{x^{\varrho}}{\varrho} \right| + \left| \frac{\zeta'(0)}{\zeta(0)} \right| \\ &+ \left| \int\limits_{-\infty-T_{x^2}i}^{2-T_{x^2}i} \frac{x^s}{s} \frac{\zeta'(s)}{\zeta(s)} ds \right| + \left| \int\limits_{-\infty+T_{x^2}i}^{2+T_{x^2}i} \frac{x^s}{s} \frac{\zeta'(s)}{\zeta(s)} ds \right|. \end{aligned} \right. \tag{1}\]
Hierin ist nach \Go{\Here-s-87}{§~87}, \FR{87-4}{(4)} und \FR{87-5}{(5)} jedes der beiden Integrale absolut genommen
\[\begin{aligned}{}&< c_8 \frac{\log^2 (x^2)}{x^2} \int\limits_{-\infty}^{2} x^{\sigma} d\sigma \\ &= 4 c_8 \log x. \end{aligned}\]
\Pg{388}Aus \FR{94-1}{(1)} folgt also
\[\begin{aligned} F(x, 0) &= x + O(1) + O\left( \frac{1}{x^2} \right) + O \sum\limits_{0 < \gamma \leq x^2+1} \frac{x^{\eta}}{\gamma} + O(1) + O(\log x) \\ &= x + O(\log x) + O\left( x^{\eta} \sum\limits_{0 < \gamma \leq x^2+1} \frac{1}{\gamma} \right); \end{aligned}\]
da die Anzahl der $\gamma$ im Intervall $n \leq \gamma \leq n + 1$
\[O(\log n)\]
ist, ist
\[\begin{aligned} \sum\limits_{0 < \gamma \leq x^2+1} \frac{1}{\gamma} &= O \sum\limits_{n=1}^{x^2} \frac{\log n}{n} \\ &= O(\log^2 x); \end{aligned}\]
es kommt also heraus:
\[F(x, 0) = x + O(x^{\eta} \log^2 x),\]
zunächst für ganze $x$, also auch für stetig wachsendes $x$. Daher ist
\[\begin{aligned} \psi(x) &= x + O(x^{\eta} \log^2 x), \\ \vartheta(x) &= x + O(x^{\eta} \log^2 x), \end{aligned}\]
und daraus folgt schließlich
\[\begin{aligned} \pi(x) &= \sum\limits_{n=2}^{x} \frac{1}{\log n} + O \sum\limits_{n=2}^{x} n^{\eta} \log^2 n \left( \frac{1}{\log n} - \frac{1}{\log (n+1)} \right) + O\left( \frac{x^{\eta} \log^2 x}{\log x} \right) \\ &= \operatorname{Li}(x) + O \sum\limits_{n=2}^{x} n^{\eta-1} + O(x^{\eta} \log x) \\ &= \operatorname{Li}(x) + O(x^{\eta} \log x). \end{aligned}\]

Insbesondere hat sich also ergeben: Wenn es wahr ist, daß alle nicht reellen Nullstellen von $\zeta(s)$ den reellen Teil $\frac{1}{2}$ haben, so ist die Anzahl der Primzahlen bis $x$
\[\begin{aligned} \pi(x) &= \operatorname{Li}(x) + O\left(\sqrt{x} \log x\right) \\ &= \int\limits_{2}^{x} \frac{du}{\log u} + O\left(\sqrt{x} \log x\right) \\ &= \sum\limits_{n=2}^{x} \frac{1}{\log n} + O\left(\sqrt{x} \log x\right). \end{aligned}\]

\OpenBook{book-2}{\Pg{389}ZWEITES BUCH.}{ÜBER DIE PRIMZAHLEN EINER ARITHMETISCHEN PROGRESSION.}{ZWEITES BUCH. ÜBER DIE PRIMZAHLEN EINER ARITHMETISCHEN PROGRESSION}

\OpenPart{part-5}{\Pg{391}Fünfter Teil.}{Anwendung der Dirichletschen Reihen mit reellen Veränderlichen.}{Fünfter Teil. Anwendung der Dirichletschen Reihen mit reellen Veränderlichen}

\setcounter{footnote}{0}\PaperStart{23}{22. Hilfssätze aus der Zahlentheorie.}
\PartTitle{Zweiundzwanzigstes Kapitel.}{Hilfssätze aus der Zahlentheorie.}

\Sect{95}{§~95.\SourceMark{95}}{Die \Example{107}primitiven Wurzeln modulo einer Primzahl.}{§ 95. Die primitiven Wurzeln modulo einer Primzahl.}

Aus den Elementen der Zahlentheorie setze ich als bekannt voraus: Wenn $p$ eine Primzahl ist, so gibt es (mindestens) eine nicht durch $p$ teilbare ganze Zahl $g$ derart, daß die Potenzen
\[g^0, g^1, g^2, \cdots, g^{p-2}\]
modulo $p$ zu je zweien inkongruent sind, also abgesehen von der Reihenfolge kongruent zu
\[1, 2, 3, \cdots, p - 1\]
sind, d. h. die
\[\varphi(p) = p - 1\]
zu $p$ \Example{138}teilerfremden Restklassen modulo $p$ repräsentieren.

Jede zu $p$ teilerfremde (d. h. nicht durch $p$ teilbare) ganze Zahl liefert also ein bestimmtes $\nu$, so daß
\FA{95-1}\[n \equiv g^{\nu} \pmod{p}, \tag{1}\]
\FA{95-2}\[0 \leq \nu \leq p - 2 \tag{2}\]
ist. Wenn $\nu$ nur der Kongruenz \FR{95-1}{(1)} ohne die Nebenbedingungen \FR{95-2}{(2)} unterworfen ist, ist $\nu$ modulo $\varphi(p) = p - 1$ eindeutig bestimmt; denn aus
\[g^{\nu'} \equiv g^{\nu} \pmod{p}\]
folgt, wenn
\[\nu' > \nu\]
ist, \Pg{392}
\[\begin{aligned} g^{\nu} g^{\nu'-\nu} &\equiv g^{\nu} \pmod{p}, \\ g^{\nu'-\nu} &\equiv 1 \pmod{p}, \\ \nu' - \nu &\equiv 0 \pmod{p - 1}, \end{aligned}\]
und umgekehrt ist für
\[\begin{aligned} \nu' &> \nu, \\ \nu' - \nu &\equiv 0 \pmod{p - 1} \end{aligned}\]
die Kongruenz
\[g^{\nu'} \equiv g^{\nu} \pmod{p}\]
erfüllt.

Ein solches zu $p$ teilerfremdes $g$, für welches
\[g^0, g^1, \cdots, g^{p-2}\]
inkongruent sind, oder, was ganz dasselbe bedeutet, für welches unter allen Potenzen von $g$ mit positivem Exponenten zuerst
\[g^{p-1} \equiv 1 \pmod{p}\]
ist, heißt eine primitive Wurzel modulo $p$.

Ich will nicht aus der Zahlentheorie als bekannt voraussetzen, für welche zusammengesetzte Moduln $k$ es eine ähnliche Darstellung der $\varphi(k)$ Klassen teilerfremder Zahlen gibt; sondern ich will diese Betrachtungen, soweit sie hier nötig sind, mit Beweisen entwickeln.

\Sect{96}{§~96.\SourceMark{96}}{Die primitiven Wurzeln modulo der Potenz einer ungeraden Primzahl.}{§ 96. Die primitiven Wurzeln modulo der Potenz einer ungeraden Primzahl.}

Es sei $p$ eine ungerade Primzahl und $\lambda \geq 2$, also
\[k = p^{\lambda}\]
eine Potenz, deren Exponent mindestens 2 ist, von einer ungeraden Primzahl. Dann gilt der

\textbf{Satz:} {\itshape Es gibt eine zu $p^{\lambda}$ teilerfremde Zahl $G$, so daß die
\[\begin{aligned} \varphi(k) &= \varphi(p^{\lambda}) \\ &= p^{\lambda-1}(p - 1) \end{aligned}\]
Zahlen
\FA{96-1}\[1, G, G^2, \cdots, G^{p^{\lambda-1}(p-1)-1} \tag{1}\]
zu je zweien inkongruent modulo $p^{\lambda}$ sind, also alle Klassen teilerfremder Zahlen modulo $p^{\lambda}$ repräsentieren.\par}

Ein solches $G$ heißt primitive Wurzel modulo $p^{\lambda}$.

\Pg{393}\textbf{Beweis:} Es genügt, zu zeigen, daß ein $G$ existiert, so daß $\varphi(p^{\lambda}) = p^{\lambda-1}(\lambda - 1)\Sic{17}$ der kleinste positive Exponent $\nu$ ist, für den
\FA{96-2}\[G^{\nu} \equiv 1 \pmod{p^{\lambda}} \tag{2}\]
ist. Denn \FR{96-2}{(2)} ist für $\nu = \varphi(p^{\lambda})$ nach dem Fermatschen Satz jedenfalls erfüllt, und, wenn es für kein kleineres positives $\nu$ gilt, so können gewiß keine zwei Zahlen der Reihe \FR{96-1}{(1)} kongruent sein, da aus
\[\begin{gathered} G^{\nu_1} \equiv G^{\nu_2} \pmod{p^{\lambda}}, \\ 0 \leq \nu_1 < \nu_2 \leq \varphi(p^{\lambda}) - 1 \end{gathered}\]
folgen würde:
\[G^{\nu_2-\nu_1} \equiv 1 \pmod{p^{\lambda}},\]
wo
\[1 \leq \nu_2 - \nu_1 \leq \varphi(p^{\lambda}) - 1\]
ist; dies würde der Annahme widersprechen, daß kein $\nu < \varphi(p^{\lambda})$ die Kongruenz \FR{96-2}{(2)} erfüllt.

$g$ sei eine primitive Wurzel modulo $p$. Es ist leicht zu beweisen, daß ein ganzzahliges $m$ vorhanden ist, für welches
\[(g + mp)^{p-1} - 1\]
zwar durch $p$ teilbar ist (was für alle $m$ aus
\[g^{p-1} - 1 \equiv 0 \pmod{p}\]
folgt), aber nicht durch $p^2$. Denn es ist für jedes $m$
\[\begin{aligned} (g + mp)^{p-1} - 1 &= g^{p-1} + (p - 1)g^{p-2}mp + \binom{p-1}{2}g^{p-3}m^2p^2 + \cdots - 1 \\ &\equiv g^{p-1} - 1 + (p - 1)g^{p-2}mp \pmod{p^2}, \end{aligned}\]
also
\[\frac{(g + mp)^{p-1} - 1}{p} \equiv \frac{g^{p-1} - 1}{p} + (p - 1)g^{p-2}m \pmod{p}.\]
Da $(p - 1)g^{p-2}$ zu $p$ teilerfremd ist, ist die Kongruenz
\[\frac{g^{p-1} - 1}{p} + (p - 1)g^{p-2}m \equiv 1 \pmod{p}\]
auflösbar nach $m$; für ein solches $m$ ist also
\[\frac{(g + mp)^{p-1} - 1}{p} \equiv 1 \pmod{p},\]
d. h. gewiß
\[\begin{aligned} \frac{(g + mp)^{p-1} - 1}{p} &\not\equiv 0 \pmod{p}, \\ (g + mp)^{p-1} - 1 &\not\equiv 0 \pmod{p^2}, \\ (g + mp)^{p-1} &\not\equiv 1 \pmod{p^2}. \end{aligned}\]

\Pg{394}Wird
\[g + mp = G\]
gesetzt, so haben wir damit eine Zahl, welche zwei Bedingungen genügt:

1. Es ist $\nu = p - 1$ die kleinste positive Zahl, für welche
\[G^{\nu} \equiv 1 \pmod{p}\]
ist, d. h. $G$ gehört modulo $p$ zum Exponenten $p - 1$.

2. Es ist
\[G^{p-1} \not\equiv 1 \pmod{p^2}.\]

Ich behaupte: Dies $G$ erfüllt für $\lambda = 2$ und auch für jedes größere $\lambda$ die Bedingungen des zu beweisenden Satzes, dessen Richtigkeit damit festgestellt ist. Zu beweisen ist: Für jedes positive
\[\nu < \varphi(p^{\lambda}) = p^{\lambda-1}(p - 1)\]
ist
\[G^{\nu} \not\equiv 1 \pmod{p^{\lambda}}.\]
Es sei nun $\nu = \eta$ der kleinste positive Exponent, für den
\[G^{\nu} \equiv 1 \pmod{p^{\lambda}}\]
ist; dann ist
\[\varphi(p^{\lambda}) \equiv 0 \pmod{\eta},\]
da sonst
\[\varphi(p^{\lambda}) = q\eta + q_1, \quad 1 \leq q_1 \leq \eta - 1,\]
also wegen
\[\begin{aligned} G^{q\eta} G^{q_1} &= G^{\varphi(p^{\lambda})} \\ &\equiv 1 \pmod{p^{\lambda}} \end{aligned}\]
schon
\[G^{q_1} \equiv 1 \pmod{p^{\lambda}}\]
wäre. Die Behauptung lautet nun: Es ist
\[\eta = \varphi(p^{\lambda}).\]

Andernfalls wäre $\eta$ ein \Example{31}echter Teiler von $p^{\lambda-1}(p - 1)$; andererseits müßte $\eta$ ein Multiplum von $p - 1$ sein, da $G$ modulo $p$ zum Exponenten $p - 1$ gehört. Also hätte $\eta$ die Form
\FA{96-3}\[\eta = p^{\varkappa}(p - 1), \quad 0 \leq \varkappa \leq \lambda - 2. \tag{3}\]

Da
\[G^{p-1} \not\equiv 1 \pmod{p^2},\]
also gewiß
\[G^{p-1} \not\equiv 1 \pmod{p^{\lambda}}\]
ist, wäre in \FR{96-3}{(3)} sogar
\[1 \leq \varkappa \leq \lambda - 2.\]
\Pg{395}Jedenfalls wäre
\[p^{\lambda-2}(p-1) \equiv 0 \pmod{\eta},\]
also
\FA{96-4}\[G^{p^{\lambda-2}(p-1)} \equiv 1 \pmod{p^\lambda}. \tag{4}\]

Nun ist
\[G^{p-1} = 1 + h_0 p \qquad (h_0 \not\equiv 0 \pmod{p}).\]
Daraus folgt durch Erheben in die $p$te Potenz
\[\begin{aligned} G^{p(p-1)} &= (1 + h_0 p)^p \\ &= 1 + p h_0 p + \frac{p(p-1)}{2} h_0^2 p^2 + \cdots \\ &= 1 + h_0 p^2 + k p^3, \end{aligned}\]
wo alle Glieder der $p$ten Potenz des Binoms vom dritten an zu $k p^3$ zusammengefaßt sind; jedes ist ja ein Multiplum von $p^3$. Da
\[h_0 + k p = h_1\]
nicht durch $p$ teilbar ist, ist also
\[G^{p(p-1)} = 1 + h_1 p^2 \qquad (h_1 \not\equiv 0 \pmod{p}).\]
Ich behaupte, daß für alle $\varrho \geq 0$
\FA{96-5}\[G^{p^{\varrho}(p-1)} = 1 + h_\varrho p^{\varrho+1} \qquad (h_\varrho \not\equiv 0 \pmod{p}) \tag{5}\]
ist. Gesetzt, dies sei schon für ein bestimmtes $\varrho \geq 1$ bewiesen, so folgt durch Erheben von \FR{96-5}{(5)} in die $p$te Potenz
\[\begin{aligned} G^{p^{\varrho+1}(p-1)} &= (1 + h_\varrho p^{\varrho+1})^p \\ &= 1 + h_\varrho p^{\varrho+2} + k_{\varrho+1} p^{2(\varrho+1)}, \end{aligned}\]
also, wenn
\[h_\varrho + k_{\varrho+1} p^{\varrho} = h_{\varrho+1}\]
gesetzt wird,
\[G^{p^{\varrho+1}(p-1)} = 1 + h_{\varrho+1} p^{\varrho+2} \qquad (h_{\varrho+1} \equiv 0 \pmod{p}\Sic{18}),\]
womit \FR{96-5}{(5)} allgemein bewiesen ist. Für
\[\varrho = \lambda - 2,\]
was $\geq 0$ ist, folgt aus \FR{96-5}{(5)}
\[G^{p^{\lambda-2}(p-1)} \not\equiv 1 \pmod{p^\lambda},\]
während aus der Annahme
\[\eta < \varphi(p^\lambda)\]
durch \FR{96-4}{(4)} sich das Gegenteil ergeben hatte. Diese Annahme war also unzulässig, und damit ist der Satz bewiesen.

\Pg{396}Jeder zu $p^\lambda$ teilerfremden Restklasse modulo $p^\lambda$ entspricht also eine modulo $\varphi(p^\lambda)$ eindeutig bestimmte Zahl $\nu$, für welche jede Zahl der Restklasse
\[\equiv G^\nu \pmod{p^\lambda}\]
ist.

\Sect{97}{§~97.\SourceMark{97}}{Die Restklassen modulo $2^\lambda$.}{§ 97. Die Restklassen modulo 2λ.}

Für die Primzahlpotenzen
\[k = 2^\lambda\]
verhält es sich, falls $\lambda \geq 3$ ist, anders.

Für $\lambda = 2$, d. h. $k = 4$ lassen sich noch die Restklassen $4M + 1$, $4M + 3$ durch
\[3^0, \; 3^1\]
repräsentieren.

Für $\lambda = 3$, d. h. $k = 8$ gibt es bereits keine zu 8 teilerfremde Zahl mehr, für welche erst die 4te ($\varphi(k)$te) Potenz $\equiv 1 \pmod{8}$ ist; denn es ist
\[1^2 \equiv 1, \; 3^2 \equiv 1, \; 5^2 \equiv 1, \; 7^2 \equiv 1 \pmod{8}.\]

Allgemein ist für $\lambda \geq 3$ jede ungerade Zahl $n$ so beschaffen, daß
\FA{97-1}\[\begin{aligned} n^{2^{\lambda-2}} &= n^{\frac{1}{2}\varphi(2^\lambda)} \\ &\equiv 1 \pmod{2^\lambda} \end{aligned} \tag{1}\]
ist, so daß es unmöglich ist, alle $\varphi(2^\lambda)$ teilerfremden Restklassen durch die Potenzen einer von ihnen zu repräsentieren. In der Tat ist \FR{97-1}{(1)} oben für $\lambda = 3$ festgestellt; es sei für $\lambda$ richtig; dann ergibt sich die allgemeine Gültigkeit folgendermaßen durch den Schluß von $\lambda$ auf $\lambda + 1$. Es ist
\[n^{2^{\lambda-2}} = 1 + M 2^\lambda,\]
also
\[\begin{aligned} n^{2^{\lambda-1}} &= (1 + M 2^\lambda)^2 \\ &= 1 + M 2^{\lambda+1} + M^2 2^{2\lambda} \\ &\equiv 1 \pmod{2^{\lambda+1}}. \end{aligned}\]

Aber es besteht für $\lambda \geq 3$ der folgende Satz, welcher wenigstens gestattet, die Hälfte $2^{\lambda-2}$ aller $2^{\lambda-1} = \varphi(2^\lambda)$ zu $2^\lambda$ teilerfremden Restklassen durch die Potenzen einer einzigen Zahl darzustellen.

\textbf{Satz:} {\itshape Je zwei der Zahlen
\[5^0, \; 5^1, \; \cdots, \; 5^{2^{\lambda-2}-1}\]
sind inkongruent modulo $2^\lambda$.\par}

\Pg{397}\textbf{Beweis:} Hierzu ist es hinreichend zu zeigen, daß die kleinste positive Zahl $\nu = \eta$, für welche
\[5^\nu \equiv 1 \pmod{2^\lambda}\]
ist, $2^{\lambda-2}$ ist.

In der Tat erhält man sukzessive durch Quadrieren
\[\begin{aligned} 5 &= 1 + 1 \cdot 2^2 \\ &= 1 + h_0 2^2 \qquad (h_0 \equiv 1 \pmod{2}), \\ 5^2 &= 1 + 2 h_0 2^2 + h_0^2 2^4 \\ &= 1 + h_1 2^3 \qquad (h_1 \equiv 1 \pmod{2}), \\ 5^4 &= 1 + 2 h_1 2^3 + h_1^2 2^6 \\ &= 1 + h_2 2^4 \qquad (h_2 \equiv 1 \pmod{2}), \\ &\ldots \end{aligned}\]
Es sei schon bewiesen, daß
\FA{97-2}\[5^{2^{\varrho}} = 1 + h_\varrho 2^{\varrho+2} \qquad (h_\varrho \equiv 1 \pmod{2}) \tag{2}\]
ist. Dann ergibt sich daraus durch Quadrieren
\[\begin{aligned} 5^{2^{\varrho+1}} &= 1 + 2 h_\varrho 2^{\varrho+2} + h_\varrho^2 2^{2\varrho+4} \\ &= 1 + h_{\varrho+1} 2^{\varrho+3} \qquad (h_{\varrho+1} \equiv 1 \pmod{2}), \end{aligned}\]
so daß \FR{97-2}{(2)} allgemein gilt. Für $\varrho = \lambda - 2$ folgt aus \FR{97-2}{(2)}
\[5^{2^{\lambda-2}} \equiv 1 \pmod{2^\lambda},\]
was uns schon von vorhin bekannt ist; für $\varrho = \lambda - 3$ folgt aus \FR{97-2}{(2)}
\[5^{2^{\lambda-3}} = 1 + h_{\lambda-3} 2^{\lambda-1} \qquad (h_{\lambda-3} \equiv 1 \pmod{2}),\]
also
\FA{97-3}\[5^{2^{\lambda-3}} \not\equiv 1 \pmod{2^\lambda}. \tag{3}\]
Daher ist $\eta = 2^{\lambda-2}$; denn ein Teiler von $2^{\lambda-2}$ ist $\eta$ jedenfalls, also von der Form $2^\varkappa$, wo $\varkappa \leq \lambda - 2$ ist, und aus
\[5^{2^{\varkappa}} \equiv 1 \pmod{2^\lambda}\]
würde für $\varkappa \leq \lambda - 3$ folgen:
\[5^{2^{\lambda-3}} \equiv 1 \pmod{2^\lambda},\]
im Gegensatz zu \FR{97-3}{(3)}.

Damit ist der Satz bewiesen.

Alle $2^{\lambda-1}$ teilerfremden Zahlklassen modulo $2^\lambda$ lassen sich mit Hilfe des folgenden Satzes darstellen:

\Pg{398}\textbf{Satz:} {\itshape Die $2^{\lambda-1}$ ungeraden Zahlen
\FA{97-4}\[\left\{ \begin{array}{rrrcr} 5^0, & 5^1, & 5^2, & \cdots, & 5^{2^{\lambda-2}-1}, \\ -5^0, & -5^1, & -5^2, & \cdots, & -5^{2^{\lambda-2}-1} \end{array} \right. \tag{4}\]
sind zu je zweien inkongruent modulo $2^\lambda$.\par}

\textbf{Beweis:} Für zwei Zahlen der ersten Zeile von \FR{97-4}{(4)} ist dies durch den vorigen Satz bewiesen; für zwei Zahlen der zweiten Zeile von \FR{97-4}{(4)} folgt es auch aus ihm, da
\[-5^{\nu_1} \equiv -5^{\nu_2} \pmod{2^\lambda}\]
die Kongruenz
\[5^{\nu_1} \equiv 5^{\nu_2} \pmod{2^\lambda}\]
ergibt. Wäre endlich eine Zahl der ersten Zeile einer der zweiten Zeile kongruent:
\[5^{\nu_1} \equiv -5^{\nu_2} \pmod{2^\lambda},\]
so ergäbe dies wegen $\lambda \geq 3 > 2$, modulo 4 betrachtet, den Widerspruch
\[1 \equiv -1 \pmod{4}.\]

Jede zu $2^\lambda$ teilerfremde, d. h. ungerade Zahl $n$ ist also für $\lambda \geq 3$ in der Form darstellbar
\FA{97-5}\[n \equiv (-1)^\alpha 5^\beta \pmod{2^\lambda}. \tag{5}\]
Dabei sind $\alpha$ und $\beta$ eindeutig bestimmt, wenn
\FA{97-6}\[0 \leq \alpha \leq 1, \tag{6}\]
\FA{97-7}\[0 \leq \beta \leq 2^{\lambda-2} - 1 \tag{7}\]
sein soll.

Jedem ungeraden $n$ ist so eindeutig ein Zahlenpaar $\alpha$, $\beta$ zugeordnet, zwei modulo $2^\lambda$ kongruenten ungeraden Zahlen $n_1$ und $n_2$ natürlich dasselbe Zahlenpaar. Also ist jeder teilerfremden Restklasse mod. $2^\lambda$ ein Zahlenpaar $\alpha$, $\beta$ aus der Reihe \FR{97-6}{(6)} bzw. \FR{97-7}{(7)} zugeordnet und umgekehrt jedem Zahlenpaar aus den Reihen \FR{97-6}{(6)}, \FR{97-7}{(7)} eine teilerfremde Restklasse.

Vergleicht man das Resultat des einfacheren Falles $\lambda = 2$, d. h. $2^\lambda = 4$, hiermit, so ist es hierin enthalten, da
\[n \equiv (-1)^\alpha \pmod{2^2}, \quad \alpha = 0 \text{ oder } 1\]
ist und nach \FR{97-7}{(7)} $\beta$ eben nur den Wert 0 annehmen kann.

Wenn man alle Lösungen $\alpha$, $\beta$ von \FR{97-5}{(5)} ohne die Nebenbedingungen \FR{97-6}{(6)}, \FR{97-7}{(7)} haben will, so ist offenbar $\alpha$ modulo 2 und $\beta$ modulo $2^{\lambda-2} = \frac{1}{2}\varphi(2^\lambda)$ eindeutig bestimmt. Denn aus
\[(-1)^{\alpha'} 5^{\beta'} \equiv (-1)^{\alpha''} 5^{\beta''} \pmod{2^\lambda}\]
\Pg{399}folgt, wenn $\alpha_1$ bzw. $\beta_1$ und $\alpha_2$ bzw. $\beta_2$ die kleinsten Reste von $\alpha'$ bzw. $\beta'$ und $\alpha''$ bzw. $\beta''$ modulo 2 bzw. $2^{\lambda-2}$ sind,
\[\begin{gathered}(-1)^{\alpha_1}5^{\beta_1} \equiv (-1)^{\alpha_2}5^{\beta_2} \pmod{2^{\lambda}},\\ \alpha_1 = \alpha_2,\\ \beta_1 = \beta_2.\end{gathered}\]

\Sect{98}{§~98.\SourceMark{98}}{Die Restklassen modulo $k$.}{§ 98. Die Restklassen modulo k.}

Es sei nun $k$ eine beliebige positive ganze Zahl, also das Produkt beliebig vieler Primzahlpotenzen\footnote{Wo Primzahlen mit zu den Primzahlpotenzen gerechnet werden.}, unter denen auch eine Potenz von 2 vorkommen kann. $k$ hat also die Form
\[k = 2^{\lambda} p_1^{\lambda_1} \cdots p_r^{\lambda_r},\]
wo $p_1, \cdots, p_r$ die ungeraden verschiedenen Primfaktoren bezeichnen und $\lambda$ auch Null sein kann.

In den vorigen Paragraphen sind die Fälle erledigt:
\[\lambda = 0,\ r = 1 \text{ (ungerade Primzahl oder Potenz einer solchen)}\]
und
\[\lambda \geq 1,\ r = 0 \text{ (Primzahl 2 oder Potenz davon).}\]
Überdies ist der Fall
\[\lambda = 0,\ r = 0 \qquad (k = 1)\]
trivial. Immerhin will ich diese Spezialfälle nochmals in den allgemeinen Fall einbeziehen. $k$ soll also eine beliebige ganze Zahl $\geq 1$ sein.

$n$ sei eine beliebige zu $k$ teilerfremde Zahl. Dann ist $n$ zu jeder in $k$ aufgehenden Primzahl teilerfremd.

Es werde nach \Go{\Here-s-95}{§§~95}--\Go{\Here-s-96}{96} für jede der Potenzen (mit Exponent $\geq 1$) ungerader Primzahlen $p_1^{\lambda_1}, \cdots, p_r^{\lambda_r}$ eine primitive Wurzel $G_1$, bzw. $G_2, \cdots, G_r$ ausgewählt, in beliebiger Weise, die aber nunmehr festgehalten wird. (Es sei etwa jedesmal $G_1, G_2, \cdots$ die kleinste positive primitive Wurzel.) Falls natürlich $k = 2^{\lambda}$ ist, also $r = 0$, so sind diese Zahlen nicht einzuführen.

Wenn nun $n$ eine beliebige zu $k$ teilerfremde Zahl ist, ist ein System ganzer Zahlen $\alpha_1, \cdots, \alpha_r$ nach \Go{\Here-s-95}{§§~95}--\Go{\Here-s-96}{96} eindeutig dadurch bestimmt, daß \Pg{400}
\FA{98-1}\[\left\{\begin{array}{ll} n \equiv G_1^{\alpha_1} \pmod{p_1^{\lambda_1}}, & 0 \leq \alpha_1 \leq \varphi(p_1^{\lambda_1}) - 1, \\ \dots & \dots \\ n \equiv G_r^{\alpha_r} \pmod{p_r^{\lambda_r}}, & 0 \leq \alpha_r \leq \varphi(p_r^{\lambda_r}) - 1 \end{array}\right. \tag{1}\]
ist.

Ebenso sind, falls $\lambda \geq 3$ ist, $\alpha$ und $\beta$ eindeutig durch die Kongruenz mit Nebenbedingungen
\FA{98-2}\[n \equiv (-1)^{\alpha} 5^{\beta} \pmod{2^{\lambda}},\ 0 \leq \alpha \leq 1,\quad 0 \leq \beta \leq \frac{1}{2}\varphi(2^{\lambda}) - 1 \tag{2}\]
bestimmt. Falls $\lambda = 2$ ist, ist $\alpha$ eindeutig durch
\FA{98-3}\[n \equiv (-1)^{\alpha} \pmod{2^{\lambda}},\quad 0 \leq \alpha \leq 1 \tag{3}\]
bestimmt. Falls $\lambda = 1$ oder $\lambda = 0$ ist, ist hier nichts zu bemerken, da alsdann die teilerfremden Reste modulo 2 bzw. 1 nur eine Klasse bilden.

Auf diese Weise entspricht jeder Zahl $n$, die zu $k$ teilerfremd ist, ein System von $r$, $r + 1$ oder $r + 2$ Zahlen
\FA{98-4}\[\alpha_1,\ \alpha_2,\ \cdots,\ \alpha_r,\ \alpha,\ \beta. \tag{4}\]
Hierbei tritt eben für $\lambda = 2$ die Zahl $\beta$ nicht auf; für $\lambda = 1$ und $\lambda = 0$ treten die Zahlen $\alpha$ und $\beta$ beide nicht auf. Für $r = 0$, $\lambda \geq 3$ stehen nur $\alpha$ und $\beta$ da; für $r = 0$, $\lambda = 2$ steht nur $\alpha$ da, für $r = 0$, $\lambda = 1$ (d. h. $k = 2$) und $r = 0$, $\lambda = 0$ (d. h. $k = 1$) gar nichts. Übrigens sind die letzten Fälle $k = 2$ und $k = 1$, wo die Reihe \FR{98-4}{(4)} nichts enthält, trivial; denn die Primzahlen $\equiv 1 \pmod{2}$ sind alle Primzahlen bis auf 2, die Primzahlen $\equiv 1 \pmod{1}$ sind alle Primzahlen, so daß in diesen beiden Fällen nicht mehr zu beweisen ist, als schon durch die allgemeine Primzahltheorie bekannt ist.

Die Zahlenreihe \FR{98-4}{(4)} möge das \Example{66}Indexsystem von $n$ modulo $k$ genannt werden. Zwei modulo $k$ kongruenten, zu $k$ teilerfremden Zahlen entspricht dasselbe Indexsystem, da sie a fortiori modulo $p_1^{\lambda_1}$, modulo $p_2^{\lambda_2}, \cdots,$ modulo $p_r^{\lambda_r}$, modulo $2^{\lambda}$ kongruent sind. Die Zahlklassen teilerfremder Zahlen modulo $k$ und die Indexsysteme entsprechen sich gegenseitig eindeutig; denn umgekehrt entspricht jedem Indexsystem eine Zahlklasse modulo $k$, da die $r$ bzw. $r + 1$ Kongruenzen \FR{98-1}{(1)} und \FR{98-2}{(2)} bei gegebenem Indexsystem, d. h. gegebenen rechten Seiten stets nach der Unbekannten $n$ auflösbar sind.

Die Anzahl der Zahlklassen teilerfremder Zahlen modulo $k$ beträgt $\varphi(k)$, was natürlich mit der Anzahl
\[\varphi(p_1^{\lambda_1}) \cdots \varphi(p_r^{\lambda_r})\varphi(2^{\lambda})\]
der Indexsysteme übereinstimmt.

\Pg{401}Wenn die Zahlen \FR{98-4}{(4)} nur den Kongruenzen in \FR{98-1}{(1)}, \FR{98-2}{(2)}, \FR{98-3}{(3)} ohne die Ungleichungen daneben unterworfen sind, so ist eindeutig bestimmt: $\alpha_1$ modulo $\varphi(p_1^{\lambda_1}), \cdots, \alpha_r$ modulo $\varphi(p_r^{\lambda_r})$, $\alpha$ modulo 2, $\beta$ modulo $\frac{1}{2}\varphi(2^{\lambda})$; umgekehrt liefert jedes System \FR{98-4}{(4)} ohne die Ungleichungen eine Restklasse modulo $k$.

Ich setze jetzt stets zur Abkürzung
\[\varphi(k) = h.\]

\Sect{99}{§~99.\SourceMark{99}}{Einführung der Charaktere.}{§ 99. Einführung der Charaktere.}

Nunmehr definiere ich (bei fest gegebenem $k$) $h$ zahlentheoretische Funktionen von $n$, d. h. Funktionen, welche für jedes ganzzahlige positive $n$ eindeutig bestimmt sind. Verschieden nenne ich natürlich zwei Funktionen, welche nicht für sämtliche ganzzahligen positiven $n$ übereinstimmen. Vorläufig werden übrigens diese $h$ Funktionen außer von $k$ noch von der Wahl der Zahlen $G_1, \cdots, G_r$ abhängig erscheinen; später wird sich zeigen, daß sie durch $k$ allein eindeutig bestimmt sind.

Ich will also so viele Funktionen definieren, als es Indexsysteme gibt, und drücke dies vorläufig so aus, daß ich an das Funktionszeichen $\chi(n)$ das beliebige Indexsystem\footnote{Mit Absicht schreibe ich hier andere Buchstaben als im \Go{\Here-s-98}{vorigen Paragraphen}.}
\[a_1,\ a_2,\ \cdots,\ a_r,\ a,\ b,\]
wo also
\[\begin{aligned}{}&0 \leq a_1 \leq \varphi(p_1^{\lambda_1}) - 1,\\ &\dots\\ &0 \leq a_r \leq \varphi(p_r^{\lambda_r}) - 1,\\ &0 \leq a \leq 1,\\ &0 \leq b \leq \frac{1}{2}\varphi(2^{\lambda}) - 1 \end{aligned}\]
ist, heransetze, also irgend eine beliebige der $h$ Funktionen mit
\[\chi_{(a_1, a_2, \cdots, a_r, a, b)}(n)\]
bezeichne. Diese beliebige Funktion sei nun folgendermaßen definiert.

Es werde zur Abkürzung
\[\begin{aligned}{}&\varrho_1 = e^{\frac{2\pi i}{\varphi\left(p_1^{\lambda_1}\right)}},\\ &\dots\\ &\varrho_r = e^{\frac{2\pi i}{\varphi\left(p_r^{\lambda_r}\right)}} \end{aligned}\]
\Pg{402}und außerdem, falls $\lambda \geq 2$ ist,
\[\varrho_{r+1} = -1\]
und, falls $\lambda \geq 3$ ist,
\[\begin{aligned} \varrho_{r+2} &= e^{\frac{2\pi i}{\frac{1}{2}\varphi(2^{\lambda})}}\\ &= e^{\frac{2\pi i}{2^{\lambda-2}}} \end{aligned}\]
gesetzt\footnote{Ich erwähne von jetzt ab nicht mehr immer besonders, daß in den einfacheren Fällen $r = 0$ und $\lambda < 3$ gewisse Glieder gar nicht auftreten.}. $\varrho_1$ ist also eine $\varphi(p_1^{\lambda_1})$te \Example{36}Einheitswurzel, und zwar eine solche, deren Potenzen
\[\varrho_1^0,\ \varrho_1^1,\ \cdots,\ \varrho_1^{\varphi\left(p_1^{\lambda_1}\right)-1}\]
alle $\varphi(p_1^{\lambda_1})$ten Einheitswurzeln darstellen, eine sogenannte \Example{106}primitive $\varphi(p_1^{\lambda_1})$te Einheitswurzel, und zwar die, deren Amplitude positiv und möglichst klein ist, $\cdots$, $\varrho_{r+1}$ die primitive 2te Einheitswurzel, $\varrho_{r+2}$ eine spezielle primitive $\frac{1}{2}\varphi(2^{\lambda})$te Einheitswurzel (die mit kleinster positiver Amplitude).

Dann lautet die Definition von $\chi_{(a_1, a_2, \cdots, a_r, a, b)}(n)$:

1) Für alle $n$, die mit $k$ einen gemeinsamen Teiler besitzen, ist
\[\chi_{(a_1\, a_2, \cdots, a_r, a, b)}(n) = 0.\]

2) Wenn $n$ zu $k$ teilerfremd ist und das Indexsystem
\[\alpha_1,\ \alpha_2,\ \cdots,\ \alpha_r,\ \alpha,\ \beta\]
besitzt, so ist
\[\chi_{(a_1, a_2, \cdots, a_r, a, b)}(n) = \varrho_1^{a_1\alpha_1}\varrho_2^{a_2\alpha_2} \cdots \varrho_r^{a_r\alpha_r}\varrho_{r+1}^{a\alpha}\varrho_{r+2}^{b\beta}.\]

Damit sind die $h$ Funktionen eindeutig definiert; ich habe nur zu beweisen, daß sie verschieden sind. D. h. ich behaupte: Wenn ich zwei unter ihnen
\[\chi_{(a_1, a_2, \cdots, a_r, a, b)}(n)\]
und
\[\chi_{(a'_1, a'_2, \cdots, a'_r, a', b')}(n)\]
habe, wo nicht zugleich
\[a_1 = a'_1,\ \cdots,\ a_r = a'_r,\ a = a',\ b = b'\]
ist, so gibt es eine ganze Zahl $n$ derart, daß
\[\chi_{(a_1, a_2, \cdots, a_r, a, b)}(n) \neq \chi_{(a'_1, a'_2, \cdots, a'_r, a', b')}(n)\]
ist.

\Pg{403}In der Tat:

I. Es seien unter den ersten $r$ Indizes zwei entsprechende verschieden:
\[a_\nu \gtrless a'_\nu, \quad 0 \leq a_\nu \leq \varphi(p_\nu^{\lambda_\nu}) - 1, \quad 0 \leq a'_\nu \leq \varphi(p_\nu^{\lambda_\nu}) - 1.\]
Dann wähle ich eine Zahl $n$, welche der Kongruenz
\[n \equiv G_\nu \pmod{p_\nu^{\lambda_\nu}}\]
und den Kongruenzen
\[\begin{aligned} n &\equiv 1 \pmod{p_\mu^{\lambda_\mu}} \qquad (1 \leq \mu \leq r, \; \mu \gtrless \nu), \\ n &\equiv 1 \pmod{2^\lambda} \end{aligned}\]
genügt. Dies $n$ hat das Indexsystem
\[\alpha_\nu = 1; \; \alpha_\mu = 0 \text{ für } 1 \leq \mu \leq r, \; \mu \gtrless \nu; \; \alpha = 0; \; \beta = 0.\]
Also ist für diese Zahl $n$
\[\begin{aligned} \chi_{(a_1, a_2, \cdots, a_r, a, b)}(n) &= \varrho_\nu^{a_\nu}, \\ \chi_{(a'_1, a'_2, \cdots, a'_r, a', b')}(n) &= \varrho_\nu^{a'_\nu}, \end{aligned}\]
und diese beiden Ausdrücke sind eben verschieden, da unter den Potenzen
\[\varrho_\nu^0, \; \varrho_\nu^1, \; \cdots, \; \varrho_\nu^{\varphi(p_\nu^{\lambda_\nu}) - 1}\]
keine zwei gleiche vorkommen.

II. Es sei $\lambda \geq 2$ und
\[a \gtrless a', \; 0 \leq a \leq 1, \; 0 \leq a' \leq 1.\]
Dann wähle ich $n$ so, daß
\[\begin{aligned} n &\equiv 1 \pmod{p_\nu^{\lambda_\nu}} \qquad (\nu = 1, 2, \cdots, r), \\ n &\equiv -1 \pmod{2^\lambda} \end{aligned}\]
ist. Dann ist
\[\alpha_1 = 0, \; \cdots, \; \alpha_r = 0, \; \alpha = 1, \; \beta = 0,\]
also
\[\begin{aligned} \chi_{(a_1, a_2, \cdots, a_r, a, b)}(n) &= \varrho_{r+1}^{a}, \\ \chi_{(a'_1, a'_2, \cdots, a'_r, a', b')}(n) &= \varrho_{r+1}^{a'}, \end{aligned}\]
was nicht übereinstimmt.

III. Es sei $\lambda \geq 3$ und
\[b \gtrless b', \; 0 \leq b \leq \frac{1}{2}\varphi(2^\lambda) - 1, \; 0 \leq b' \leq \frac{1}{2}\varphi(2^\lambda) - 1.\]
Ich wähle $n$ so, daß
\[\begin{aligned} n &\equiv 1 \pmod{p_\nu^{\lambda_\nu}} \qquad (\nu = 1, 2, \cdots, r), \\ n &\equiv 5 \pmod{2^\lambda} \end{aligned}\]
\Pg{404}ist, also das Indexsystem
\[\alpha_1 = 0, \; \cdots, \; \alpha_r = 0, \; \alpha = 0, \; \beta = 1\]
hat. Dann ist
\[\chi_{(a_1, a_2, \cdots, a_r, a, b)}(n) = \varrho_{r+2}^{b}\]
verschieden von
\[\chi_{(a'_1, a'_2, \cdots, a'_r, a', b')}(n) = \varrho_{r+2}^{b'}.\]

Da nach Voraussetzung mindestens einer der drei Fälle I., II., III. eintritt, ist die Behauptung bewiesen, daß die $h$ eingeführten Funktionen verschieden sind.

Diese $h$ zahlentheoretischen Funktionen will ich nunmehr kurz mit
\FA{99-1}\[\chi_1(n), \; \chi_2(n), \; \cdots, \; \chi_h(n) \tag{1}\]
bezeichnen, die allgemeine mit
\[\chi_\varkappa(n) \qquad (\varkappa = 1, \; \cdots, \; h)\]
und, wo kein Mißverständnis entstehen kann, sogar noch kürzer mit
\[\chi(n);\]
ich werde über sie vier Sätze mit sehr kurzem und elegantem Wortlaut beweisen. Alsdann darf der Leser bald die recht komplizierte Definition dieser Funktionen vollkommen vergessen und braucht sich nur zu merken, daß die Existenz eines Systems von $h$ verschiedenen Funktionen bewiesen worden ist, welche die vier Eigenschaften besitzen. Die Numerierung \FR{99-1}{(1)} sei fast ganz beliebig und nur so gewählt, daß die Funktion
\[\chi_{(0, 0, \cdots, 0)}(n)\]
an erster Stelle steht. Dies $\chi_1(n)$ ist also $0$, wenn
\[(n, k) > 1\]
ist, dagegen $1$, wenn
\[(n, k) = 1\]
ist.

Die $h$ Funktionen $\chi_\varkappa(n)$ werden Charaktere genannt, $\chi_1(n)$ der \Example{59}Hauptcharakter.

In den beiden (trivialen) Fällen $k = 1$ und $k = 2$, wo es nur eine teilerfremde Restklasse gibt, d. h. $h = 1$ ist, ist eine einzige Funktion $\chi_1(n)$ (Hauptcharakter) einzuführen, welche bei $k = 1$ für alle $n$ den Wert $1$ hat und bei $k = 2$ für alle zu $2$ teilerfremden, d. h. ungeraden $n$ den Wert $1$, sonst den Wert $0$ hat.

\Sect{100}{\Pg{405}§~100.\SourceMark{100}}{Eigenschaften der Charaktere.}{§ 100. Eigenschaften der Charaktere.}

\AtKey{\Here-th-1109}\textbf{Satz 1:} {\itshape Es ist für zwei ganze positive\footnote{Die Funktionen sind von selbst auch für alle $n \leq 0$ durch die Restklasse definiert; doch wird dies in der Folge nur gelegentlich einmal verwendet werden, in \Go{\Here-s-127}{§~127}. Natürlich bleiben alle Eigenschaften erhalten.} Zahlen $n$, $n'$
\FA{100-1}\[\chi(nn') = \chi(n)\chi(n'). \tag{1}\]
\par}

Von jeder der $h$ Funktionen wird also dies „Multiplikationsgesetz“ behauptet.

\textbf{Beweis:} 1. Wenn mindestens eine der Zahlen $n$ und $n'$ mit $k$ einen gemeinsamen Teiler besitzt, hat auch $nn'$ mit $k$ einen gemeinsamen Teiler; also ist \FR{100-1}{(1)} erfüllt, weil beide Seiten Null sind.

2. Wenn die Zahlen $n$ und $n'$ beide zu $k$ teilerfremd sind, ist auch $nn'$ zu $k$ teilerfremd. Es habe $n$ das Indexsystem
\[\alpha_1, \cdots, \alpha_r, \alpha, \beta,\]
$n'$ das Indexsystem
\[\alpha'_1, \cdots, \alpha'_r, \alpha', \beta'.\]
Dann ist also
\[\begin{array}{ll} n \equiv G_1^{\alpha_1} \pmod{p_1^{\lambda_1}}, & n' \equiv G_1^{\alpha'_1} \pmod{p_1^{\lambda_1}}, \\ \dots & \dots \\ n \equiv G_r^{\alpha_r} \pmod{p_r^{\lambda_r}}, & n' \equiv G_r^{\alpha'_r} \pmod{p_r^{\lambda_r}}, \\ n \equiv (-1)^\alpha 5^\beta \pmod{2^\lambda}, & n' \equiv (-1)^{\alpha'} 5^{\beta'} \pmod{2^\lambda}. \end{array}\]
Daraus folgt
\[\begin{array}{l} nn' \equiv G_1^{\alpha_1 + \alpha'_1} \pmod{p_1^{\lambda_1}}, \\ \dots \\ nn' \equiv G_r^{\alpha_r + \alpha'_r} \pmod{p_r^{\lambda_r}}, \\ nn' \equiv (-1)^{\alpha + \alpha'} 5^{\beta + \beta'} \pmod{2^\lambda}. \end{array}\]
$nn'$ hat also das Indexsystem
\[\alpha''_1, \; \alpha''_2, \; \cdots, \; \alpha''_r, \; \alpha'', \; \beta'',\]
wo
\FA{100-2}\[\left\{ \begin{array}{ll} \alpha''_1 \equiv \alpha_1 + \alpha'_1 \pmod{\varphi(p_1^{\lambda_1})}, & 0 \leq \alpha''_1 \leq \varphi(p_1^{\lambda_1}) - 1, \\ \dots & \dots \\ \alpha''_r \equiv \alpha_r + \alpha'_r \pmod{\varphi(p_r^{\lambda_r})}, & 0 \leq \alpha''_r \leq \varphi(p_r^{\lambda_r}) - 1, \\ \alpha'' \equiv \alpha + \alpha' \pmod{2}, & 0 \leq \alpha'' \leq 1, \\ \beta'' \equiv \beta + \beta' \pmod{\frac{1}{2}\varphi(2^\lambda)}, & 0 \leq \beta'' \leq \frac{1}{2}\varphi(2^\lambda) - 1 \end{array} \right. \tag{2}\]
\Pg{406}ist. Aus den Kongruenzen \FR{100-2}{(2)} folgt, da $\varrho_1, \cdots, \varrho_{r+1}, \varrho_{r+2}$ bzw. $\varphi(p_1^{\lambda_1})$te, $\cdots$, $2$te, $\frac{1}{2}\varphi(2^\lambda)$te Einheitswurzeln sind,
\FA{100-3}\[\left\{ \begin{aligned} \varrho_1^{\alpha''_1} &= \varrho_1^{\alpha_1 + \alpha'_1} \\ &= \varrho_1^{\alpha_1} \varrho_1^{\alpha'_1}, \\ \dots &\dots \\ \varrho_r^{\alpha''_r} &= \varrho_r^{\alpha_r + \alpha'_r} \\ &= \varrho_r^{\alpha_r} \varrho_r^{\alpha'_r}, \\ \varrho_{r+1}^{\alpha''} &= \varrho_{r+1}^{\alpha + \alpha'} \\ &= \varrho_{r+1}^{\alpha} \varrho_{r+1}^{\alpha'}, \\ \varrho_{r+2}^{\beta''} &= \varrho_{r+2}^{\beta + \beta'} \\ &= \varrho_{r+2}^{\beta} \varrho_{r+2}^{\beta'}. \end{aligned} \right. \tag{3}\]
Da nun nach Definition
\[\begin{aligned} \chi_{(a_1, \cdots, a_r, a, b)}(n) &= \varrho_1^{a_1 \alpha_1} \cdots \varrho_r^{a_r \alpha_r} \varrho_{r+1}^{a \alpha} \varrho_{r+2}^{b \beta}, \\ \chi_{(a_1, \cdots, a_r, a, b)}(n') &= \varrho_1^{a_1 \alpha'_1} \cdots \varrho_r^{a_r \alpha'_r} \varrho_{r+1}^{a \alpha'} \varrho_{r+2}^{b \beta'}, \\ \chi_{(a_1, \cdots, a_r, a, b)}(nn') &= \varrho_1^{a_1 \alpha''_1} \cdots \varrho_r^{a_r \alpha''_r} \varrho_{r+1}^{a \alpha''} \varrho_{r+2}^{b \beta''} \end{aligned}\]
ist, so sieht man mit Hilfe der Gleichungen \FR{100-3}{(3)} die Richtigkeit der Behauptung
\[\chi(nn') = \chi(n)\chi(n')\]
ein.

\AtKey{\Here-th-1113}\textbf{Satz 2:} {\itshape Es ist für $n \equiv n' \pmod{k}$
\[\chi(n) = \chi(n').\]
\par}

\textbf{Beweis:} 1. Wenn eine der beiden Zahlen $n$ und $n'$ mit $k$ einen gemeinsamen Teiler besitzt, hat auch die andere mit $k$ einen gemeinsamen Teiler, und es ist
\[\begin{aligned} \chi(n) &= 0 \\ &= \chi(n'). \end{aligned}\]

2. Wenn $n$ und $n'$ zu $k$ teilerfremd sind, so ist, weil $n$ und $n'$ dasselbe Indexsystem haben, nach Definition
\[\chi(n) = \chi(n').\]

\AtKey{\Here-th-1116}\textbf{Satz 3:} {\itshape Wenn $n$ ein vollständiges \Example{127}Restsystem modulo $k$ durchläuft, ist für $\varkappa = 1$, d. h. für den Hauptcharakter
\[\sum\limits_{n} \chi_\varkappa(n) = h,\]
\Pg{407}dagegen für $\varkappa = 2, \cdots, h$, d. h. für alle übrigen Charaktere
\[\sum\limits_{n} \chi_\varkappa(n) = 0.\]
\par}

\textbf{Beweis:} 1. Im Falle $\varkappa = 1$ ist nach Definition
\[\chi_\varkappa(n) = 0\]
für solche $n$, die mit $k$ einen Teiler gemeinsam haben, dagegen
\[\chi_\varkappa(n) = 1\]
für die zu $k$ teilerfremden $n$. Solcher teilerfremden $n$ gibt es in einem vollständigen Restsystem $h$; also ist
\[\sum\limits_{n} \chi_1(n) = h.\]

2. Es sei $\varkappa > 1$, das heißt, mindestens eine der Zahlen
\[a_1, \cdots, a_r, a, b\]
in
\[\chi_\varkappa(n) = \chi_{(a_1, \cdots, a_r, a, b)}(n)\]
sei $> 0$. Es ist
\[\chi_\varkappa(n) = 0\]
für die zu $k$ nicht teilerfremden $n$; sonst ist es ein Produkt von Einheitswurzeln der Grade $\varphi(p_1^{\lambda_1}), \cdots, \varphi(p_r^{\lambda_r}), 2, \frac{1}{2}\varphi(2^\lambda)$, also jedenfalls selbst eine $h$te Einheitswurzel. In
\[\sum\limits_{n} \chi_\varkappa(n)\]
bleiben also genau $h$ von Null verschiedene Summanden stehen, und zwar ergibt sich
\[\sum\limits_{n} \chi_\varkappa(n) = \sum\limits_{\alpha_1=0}^{\varphi(p_1^{\lambda_1})-1} \cdots \sum\limits_{\alpha_r=0}^{\varphi(p_r^{\lambda_r})-1} \sum\limits_{\alpha=0}^{1} \sum\limits_{\beta=0}^{\frac{1}{2}\varphi(2^\lambda)-1} \varrho_1^{a_1\alpha_1} \cdots \varrho_r^{a_r\alpha_r} \varrho_{r+1}^{a\alpha} \varrho_{r+2}^{b\beta}.\]
Da die Summationen von einander unabhängig sind, läßt sich diese Summe als Produkt von Einzelsummen schreiben:
\FA{100-4}\[\sum\limits_{n} \chi_\varkappa(n) = \sum\limits_{\alpha_1=0}^{\varphi(p_1^{\lambda_1})-1} (\varrho_1^{a_1})^{\alpha_1} \cdots \sum\limits_{\alpha_r=0}^{\varphi(p_r^{\lambda_r})-1} (\varrho_r^{a_r})^{\alpha_r} \cdot \sum\limits_{\alpha=0}^{1} (\varrho_{r+1}^{a})^{\alpha} \cdot \sum\limits_{\beta=0}^{\frac{1}{2}\varphi(2^\lambda)-1} (\varrho_{r+2}^{b})^{\beta}. \tag{4}\]

Wenn nun $\varrho$ eine $m$te Einheitswurzel ist, so ist
\FA{100-5}\[\sum\limits_{\mu=0}^{m-1} \varrho^\mu \left\{ \begin{array}{ll} = 1 + 1 + \cdots + 1 = m & \text{für } \varrho = 1, \\ = \frac{1 - \varrho^m}{1 - \varrho} = 0 & \text{für } \varrho \neq 1. \end{array} \right. \tag{5}\]
\Pg{408}In \FR{100-4}{(4)} hat jede Summe rechts die Form \FR{100-5}{(5)}; da $a_1, \cdots, b$ nicht alle $0$ sind, ist mindestens eine der Einheitswurzeln $\varrho_1^{a_1}, \cdots, \varrho_{r+2}^{b} \neq 1$, also die entsprechende Summe rechts $= 0$. Daraus folgt, wie behauptet,
\[\sum\limits_{n} \chi_\varkappa(n) = 0.\]

Dieser Beweis im Falle $\varkappa > 1$ läßt sich auch so führen: Da $\chi_\varkappa(n)$ nicht der Hauptcharakter ist, gibt es ein zu $k$ teilerfremdes $n'$ derart, daß
\[\chi_\varkappa(n') \neq 1\]
ist. Da $nn'$ mit $n$ ein vollständiges Restsystem durchläuft, ist
\[\begin{aligned} \chi_\varkappa(n') \sum\limits_{n} \chi_\varkappa(n) &= \sum\limits_{n} \chi_\varkappa(nn') \\ &= \sum\limits_{n} \chi_\varkappa(n), \\ (\chi_\varkappa(n') - 1) \sum\limits_{n} \chi_\varkappa(n) &= 0, \\ \sum\limits_{n} \chi_\varkappa(n) &= 0. \end{aligned}\]

\AtKey{\Here-th-1121}\textbf{Satz 4:} {\itshape Wenn $n$ festgehalten und die Summe
\FA{100-6}\[\sum\limits_{\varkappa=1}^{h} \chi_\varkappa(n) \tag{6}\]
über alle $h$ Funktionen erstreckt wird, so ist
\[\sum\limits_{\varkappa=1}^{h} \chi_\varkappa(n) = h \text{ für } n \equiv 1 \pmod{k},\]
dagegen
\[\sum\limits_{\varkappa=1}^{h} \chi_\varkappa(n) = 0 \text{ für } n \not\equiv 1 \pmod{k},\]
also für alle $k - 1$ übrigen Restklassen modulo $k$.\par}

\textbf{Beweis:} Der Nachweis ist ganz analog dem Nachweise des Satzes \Go{\Here-th-1116}{3}, wegen der Symmetrie der Definition der Funktionen $\chi(n)$ (für zu $k$ teilerfremde $n$) in den beiden Zahlenreihen $a_1, \cdots, a_r, a, b$ und $\alpha_1, \cdots, \alpha_r, \alpha, \beta$.

1. Es sei
\[(n, k) > 1;\]
dann verschwindet jedes Glied der Summe \FR{100-6}{(6)}; also ist deren Wert $= 0$.

2. Es sei
\[n \equiv 1 \pmod{k}.\]
Dann hat $n$ das Indexsystem
\[\alpha_1 = 0, \alpha_2 = 0, \cdots, \alpha_r = 0, \alpha = 0, \beta = 0.\]
\Pg{409}Folglich ist für jede der $h$ Funktionen
\[\begin{aligned} \chi_{(a_1, a_2, \cdots, a_r, a, b)}(n) &= \varrho_1^{a_1\alpha_1} \cdots \varrho_{r+2}^{b\beta} \\ &= 1, \end{aligned}\]
also
\[\sum\limits_{\varkappa=1}^{h} \chi_\varkappa(n) = h.\]

3. Es sei zwar
\[(n, k) = 1,\]
aber
\[n \not\equiv 1 \pmod{k}.\]
Dann sind die Indizes von $n$ nicht sämtlich $0$, und es ergibt sich
\[\begin{aligned} \sum\limits_{\varkappa=1}^{h} \chi_\varkappa(n) &= \sum\limits_{a_1=0}^{\varphi(p_1^{\lambda_1})-1} \cdots \sum\limits_{a_r=0}^{\varphi(p_r^{\lambda_r})-1} \sum\limits_{a=0}^{1} \sum\limits_{b=0}^{\frac{1}{2}\varphi(2^\lambda)-1} \varrho_1^{a_1\alpha_1} \cdots \varrho_r^{a_r\alpha_r} \varrho_{r+1}^{a\alpha} \varrho_{r+2}^{b\beta} \\ &= \sum\limits_{a_1=0}^{\varphi(p_1^{\lambda_1})-1} (\varrho_1^{\alpha_1})^{a_1} \cdots \sum\limits_{a_r=0}^{\varphi(p_r^{\lambda_r})-1} (\varrho_r^{\alpha_r})^{a_r} \cdot \sum\limits_{a=0}^{1} (\varrho_{r+1}^{\alpha})^{a} \cdot \sum\limits_{b=0}^{\frac{1}{2}\varphi(2^\lambda)-1} (\varrho_{r+2}^{\beta})^{b}. \end{aligned}\]
Da mindestens eine der Zahlen
\[\varrho_1^{\alpha_1}, \cdots, \varrho_{r+2}^{\beta}\]
von $1$ verschieden ist, verschwindet mindestens eine der Summen rechts; also ist
\[\sum\limits_{\varkappa=1}^{h} \chi_\varkappa(n) = 0,\]
was zu beweisen war.

Ich behaupte nun\footnote{Übrigens brauche ich dies im folgenden gar nicht; es wirft aber ein deutlicheres Licht auf die Charaktere.}, daß die Gesamtheit unserer $h$ Funktionen von der Wahl von $G_1, \cdots, G_r$ unabhängig ist, und habe dazu (a fortiori) offenbar nur nötig, den Satz zu beweisen:

\textbf{Satz:} {\itshape Wenn irgend eine zahlentheoretische Funktion $\chi(n)$ den Sätzen \Go{\Here-th-1109}{1} und \Go{\Here-th-1113}{2} genügt und für jedes zu $k$ nicht teilerfremde $n$ Null, für $n = 1$ von Null verschieden ist, so ist $\chi(n)$ eine unserer $h$ obigen, aus einem beliebig gewählten System $G_1, \cdots, G_r$ entspringenden Funktionen
\[\chi_1(n), \cdots, \chi_h(n).\]
\par}

\textbf{Beweis:} Es wird also vorausgesetzt, daß allen Zahlen einer Restklasse modulo $k$ derselbe Wert von $\chi(n)$ entspricht, und zwar jeder \Pg{410}nicht teilerfremden Restklasse Null, der Klasse $n = 1 + Mk$ nicht Null, ferner, daß
\[\chi(nn') = \chi(n)\chi(n')\]
ist.

Es seien $r + 2$ (bzw. $r, r + 1$) Zahlen\footnote{Diese Zahlen kamen schon in \Go{\Here-s-99}{§~99} vor.}
\[n_1, \cdots, n_r, n_{r+1}, n_{r+2}\]
durch die Bedingungen definiert:
\[\begin{array}{ll} n_1 \equiv G_1 \pmod{p_1^{\lambda_1}}, & n_1 \equiv 1 \pmod{p_2^{\lambda_2} \cdots p_r^{\lambda_r} 2^\lambda}, \\ \dots & \dots \\ n_r \equiv G_r \pmod{p_r^{\lambda_r}}, & n_r \equiv 1 \pmod{p_1^{\lambda_1} \cdots p_{r-1}^{\lambda_{r-1}} 2^\lambda}, \end{array}\]
wo $G_1, \cdots, G_r$ unser altes System primitiver Wurzeln mod. $p_1^{\lambda_1}, \cdots, p_r^{\lambda_r}$ ist;
\[\begin{array}{ll} n_{r+1} \equiv -1 \pmod{2^\lambda}, & n_{r+1} \equiv 1 \pmod{p_1^{\lambda_1} \cdots p_r^{\lambda_r}}, \\ n_{r+2} \equiv 5 \pmod{2^\lambda}, & n_{r+2} \equiv 1 \pmod{p_1^{\lambda_1} \cdots p_r^{\lambda_r}}. \end{array}\]
Dann ist
\[n_1^{\varphi(p_1^{\lambda_1})} \equiv 1 \pmod{p_1^{\lambda_1}}\]
und
\[n_1^{\varphi(p_1^{\lambda_1})} \equiv 1 \pmod{p_2^{\lambda_2} \cdots p_r^{\lambda_r} 2^\lambda},\]
also
\[n_1^{\varphi(p_1^{\lambda_1})} \equiv 1 \pmod{k},\]
ebenso
\[\begin{aligned} n_2^{\varphi(p_2^{\lambda_2})} &\equiv 1 \pmod{k}, \\ \dots &\dots \\ n_r^{\varphi(p_r^{\lambda_r})} &\equiv 1 \pmod{k}, \\ n_{r+1}^2 &\equiv 1 \pmod{k}, \\ n_{r+2}^{\frac{1}{2}\varphi(2^\lambda)} &\equiv 1 \pmod{k}. \end{aligned}\]
Wegen
\[\begin{aligned} \chi(1) &= \chi(1 \cdot 1) \\ &= \chi(1)\chi(1) \end{aligned}\]
und
\[\chi(1) \neq 0\]
ist
\[\chi(1) = 1;\]
daher ist
\[\begin{aligned} (\chi(n_1))^{\varphi(p_1^{\lambda_1})} &= \chi\left(n_1^{\varphi(p_1^{\lambda_1})}\right) \\ &= \chi(1) \\ &= 1, \end{aligned}\]
\Pg{411}also $\chi(n_1)$ eine $\varphi(p_1^{\lambda_1})$te Einheitswurzel, folglich
\[\chi(n_1) = \varrho_1^{a_1},\]
wo
\[0 \leq a_1 \leq \varphi(p_1^{\lambda_1}) - 1\]
ist. Ebenso ergibt sich
\[\begin{array}{rl} \chi(n_2) = \varrho_2^{a_2}, & 0 \leq a_2 \leq \varphi(p_2^{\lambda_2}) - 1, \\ \dots & \dots \\ \chi(n_r) = \varrho_r^{a_r}, & 0 \leq a_r \leq \varphi(p_r^{\lambda_r}) - 1, \\ \chi(n_{r+1}) = \varrho_{r+1}^{a}, & 0 \leq a \leq 1, \\ \chi(n_{r+2}) = \varrho_{r+2}^{b}, & 0 \leq b \leq \frac{1}{2}\varphi(2^{\lambda}) - 1. \end{array}\]

Wenn nun $n$ eine beliebige zu $k$ teilerfremde Zahl ist, die das Indexsystem
\[\alpha_1, \cdots, \alpha_r, \alpha, \beta\]
hat, so ist wegen
\[\begin{aligned} n &\equiv G_1^{\alpha_1} \pmod{p_1^{\lambda_1}}, \\ \dots &\dots \\ n &\equiv G_r^{\alpha_r} \pmod{p_r^{\lambda_r}}, \\ n &\equiv (-1)^{\alpha} 5^{\beta} \pmod{2^{\lambda}} \end{aligned}\]
offenbar
\[n \equiv n_1^{\alpha_1} \cdots n_r^{\alpha_r} n_{r+1}^{\alpha} n_{r+2}^{\beta} \pmod{k},\]
also
\[\begin{aligned} \chi(n) &= \chi(n_1^{\alpha_1}) \cdots \chi(n_r^{\alpha_r}) \chi(n_{r+1}^{\alpha}) \chi(n_{r+2}^{\beta}) \\ &= \varrho_1^{a_1 \alpha_1} \cdots \varrho_r^{a_r \alpha_r} \varrho_{r+1}^{a \alpha} \varrho_{r+2}^{b \beta}; \end{aligned}\]
daher ist $\chi(n)$ wirklich eine unserer alten $h$ Funktionen.

Übrigens leisten die soeben mit
\[n_1, \cdots, n_r, n_{r+1}, n_{r+2}\]
bezeichneten Zahlen auch noch folgendes. Der Ausdruck
\[n_1^{\alpha_1} \cdots n_{r+2}^{\beta}\]
stellt alle zu $k$ teilerfremden Zahlklassen und jede nur einmal dar, wenn $\alpha_1, \cdots, \beta$ unabhängig ihren Spielraum durchlaufen. Daß man überhaupt alle diese Klassen durch Potenzprodukte gewisser darstellen kann, wäre trivial, nämlich, wenn diese gewissen Klassen alle $h$ Klassen sind. Aber die obige Darstellung ist bei Beschränkung der Exponenten auf je ein bestimmtes Intervall eindeutig.

\Sect{101}{\Pg{412}§~101.\SourceMark{101}}{Einteilung der Charaktere in drei Klassen.}{§ 101. Einteilung der Charaktere in drei Klassen.}

Es gibt also zu $k$ ein ganz bestimmtes System von $h$ Charakteren. Man teilt nun diese $h$ zahlentheoretischen Funktionen in drei Klassen ein, von denen für alle $k$ mit Ausnahme von 1, 2, 3, 4, 6, 8, 12, 24 jedenfalls alle drei vorhanden sind, während für $k = 3$, $k = 4$, $k = 6$, $k = 8$, $k = 12$ und $k = 24$ die dritte fehlt und in den trivialen Fällen $k = 1$, $k = 2$ nur die erste vorhanden ist.

1. Die erste Klasse wird vom „Hauptcharakter“ $\chi_1(n)$ allein gebildet, der stets 0 oder 1 ist.

2. Die zweite Klasse wird von denjenigen Charakteren gebildet, welche für jedes $n$ reell (also $= 0, \pm 1$) sind, aber nicht stets $= 0$ oder $+ 1$. Mit anderen Worten: es sind die vom Hauptcharakter verschiedenen reellen (d. h. durchweg reellen) Charaktere. Für sie ist eben die Auswahl der Einheitswurzeln
\[\varrho_1^{a_1}, \cdots, \varrho_r^{a_r}, \varrho_{r+1}^{a}, \varrho_{r+2}^{b}\]
so zu treffen, daß dieselben reell, d. h. $= \pm 1$ und nicht alle $+ 1$ sind. Mit anderen Worten, es muß
\[\begin{aligned} a_1 &= 0 \text{ oder } \frac{1}{2}\varphi(p_1^{\lambda_1}), \\ \dots &\dots \\ a_r &= 0 \text{ oder } \frac{1}{2}\varphi(p_r^{\lambda_r}), \\ a &= 0 \text{ oder } 1, \\ b &= 0 \text{ oder } \frac{1}{4}\varphi(2^{\lambda}) \end{aligned}\]
sein, wobei nicht stets der Wert 0 gewählt ist.

3. Die dritte Klasse wird von den „komplexen“ Charakteren gebildet; darunter werden diejenigen verstanden, welche nicht durchweg reell sind, d. h. für mindestens ein $n$ (also für mindestens eine Restklasse) nicht reell sind. Diese komplexen Charaktere lassen sich paarweise einander durch folgende Bemerkung zuordnen. Wird für einen komplexen Charakter
\[\chi_{\varkappa}(n) = u_{\varkappa}(n) + i v_{\varkappa}(n)\]
gesetzt, wo $u_{\varkappa}(n)$ der reelle Bestandteil ist, so ist offenbar für ein gewisses anderes $\varkappa'$
\[\chi_{\varkappa'}(n) = u_{\varkappa}(n) - i v_{\varkappa}(n),\]
d. h. der Charakter $\chi_{\varkappa'}(n)$ durchweg konjugiert zu $\chi_{\varkappa}(n)$. Es sei nämlich für das $n$ mit dem Indexsystem $\alpha_1, \cdots, \beta$
\[\begin{aligned} \chi_{\varkappa}(n) &= \chi_{(a_1, a_2, \cdots, a_r, a, b)}(n) \\ &= \varrho_1^{a_1 \alpha_1} \cdots \varrho_{r+2}^{b \beta}; \end{aligned}\]
\Pg{413}$\varkappa$ entspreche also dem System $a_1, \cdots, b$. Alsdann werde
\[\begin{aligned} a_1' &= \left\{ \begin{array}{ll} \varphi(p_1^{\lambda_1}) - a_1 & \text{für } 1 \leq a_1 \leq \varphi(p_1^{\lambda_1}) - 1, \\ 0 & \text{für } a_1 = 0, \end{array} \right. \\ \dots &\dots \\ a' &= \left\{ \begin{array}{ll} 2 - a & \text{für } a = 1, \\ 0 & \text{für } a = 0, \end{array} \right. \\ b' &= \left\{ \begin{array}{ll} \frac{1}{2}\varphi(2^{\lambda}) - b & \text{für } 1 \leq b \leq \frac{1}{2}\varphi(2^{\lambda}) - 1, \\ 0 & \text{für } b = 0 \end{array} \right. \end{aligned}\]
gesetzt. Da zu einer Einheitswurzel $\varrho$ die Zahl $\varrho^{-1}$ konjugiert und hier
\[\begin{array}{lll} \varrho_1^{a_1'} & = \varrho_1^{-a_1} & \text{für } 0 \leq a_1 \leq \varphi(p_1^{\lambda_1}) - 1, \\ \dots & \dots & \dots \\ \varrho_{r+2}^{b'} & = \varrho_{r+2}^{-b} & \text{für } 0 \leq b \leq \frac{1}{2}\varphi(2^{\lambda}) - 1 \end{array}\]
ist, so ist
\[\chi_{(a_1', \cdots, b')}(n) = \varrho_1^{a_1' \alpha_1} \cdots \varrho_{r+2}^{b' \beta}\]
wirklich für alle zu $k$ teilerfremden $n$ der Zahl
\[\chi_{(a_1, \cdots, b)}(n) = \varrho_1^{a_1 \alpha_1} \cdots \varrho_{r+2}^{b \beta}\]
konjugiert, und für die anderen $n$ sind ja beide Funktionen 0, also gewiß konjugiert komplex.

Diese zwei Funktionen $\chi_{\varkappa}(n)$ und $\chi_{\varkappa'}(n)$ eines solchen Paares sind verschieden, weil nach Voraussetzung $\chi_{\varkappa}(n)$ (als Charakter dritter Art) für mindestens ein $n$ nicht reell, also verschieden von seinem konjugiert komplexen Wert ist.

Daß die Funktion
\[u_{\varkappa}(n) - i v_{\varkappa}(n)\]
zugleich mit
\[u_{\varkappa}(n) + i v_{\varkappa}(n)\]
ein Charakter ist, ergibt sich übrigens auch daraus, daß sie den Sätzen \Go{\Here-th-1109}{1} und \Go{\Here-th-1113}{2} des \Go{\Here-s-100}{§~100} genügt, für $(n, k) > 1$ Null und für $n = 1$ nicht Null ist.

Wenn $\chi(n)$ ein Charakter ist, so verstehe ich allgemein unter $\bar{\chi}(n)$ den \Example{74}konjugierten Charakter. Für \Example{22}Charaktere erster und zweiter Art ist eben
\[\bar{\chi}(n) = \chi(n).\]

Daß in den von 1, 2, 3, 4, 6, 8, 12, 24 verschiedenen Fällen alle drei Klassen vorhanden sind (wie am Anfang dieses Paragraphen \Pg{414}angekündigt wurde), ergibt sich so: Die dritte Klasse ist vorhanden, sobald bei einer in $k$ aufgehenden Primzahlpotenz $p^{\lambda}$
\[\varphi(p^{\lambda}) = p^{\lambda - 1}(p - 1) > 2\]
oder für das in $k$ aufgehende $2^{\lambda}$
\[\frac{1}{2}\varphi(2^{\lambda}) = 2^{\lambda - 2} > 2\]
ist. Wenn die dritte Klasse fehlt, darf also von Primzahlen nur vorkommen: 3 und zwar höchstens einmal, ferner 2 und zwar höchstens dreimal. Die Zahlen $2^{\lambda}\, 3^{\lambda'}$, wo $0 \leq \lambda \leq 3$, $0 \leq \lambda' \leq 1$ ist, ergeben die obigen Ausnahmefälle.

\setcounter{footnote}{0}\PaperStart{24}{23. Die Dirichletschen Reihen Lϰ(s).}
\PartTitle{Dreiundzwanzigstes Kapitel.}{Die Dirichletschen Reihen $L_{\varkappa}(s)$.}

\Sect{102}{§~102.\SourceMark{102}}{Definition und Konvergenzbereich.}{§ 102. Definition und Konvergenzbereich.}

Ich betrachte nun für reelle $s > 1$, den $h$ Charakteren entsprechend, die $h$ unendlichen Reihen
\FA{102-1}\[L_{\varkappa}(s) = \sum\limits_{n=1}^{\infty} \frac{\chi_{\varkappa}(n)}{n^s}. \tag{1}\]

Wegen
\[\left| \frac{\chi_{\varkappa}(n)}{n^s} \right| \leq \frac{1}{n^s}\]
ist jede dieser Reihen für $s > 1$ konvergent.

Die Reihen \FR{102-1}{(1)} unterscheide ich je nach den zu ihrer Bildung benutzten Charakteren in Reihen erster, zweiter und dritter Art.

Die Reihe erster Art ist
\[L_1(s) = \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{1}{n^s},\]
wo das Zeichen $\sum'$ bezeichnet, daß nur die zu $k$ teilerfremden $n$ aufzunehmen sind. Sie ist für $s = 1$ offenbar divergent, da bereits die Partialreihe (die den $n \equiv 1 \pmod{k}$ entspricht)
\[\frac{1}{1} + \frac{1}{k + 1} + \frac{1}{2k + 1} + \cdots\]
\Pg{415}beziehlich nicht kleinere Glieder hat als die divergente Reihe
\[\frac{1}{k} + \frac{1}{2k} + \frac{1}{3k} + \cdots,\]
welche durch Multiplikation aller Glieder der divergenten harmonischen Reihe mit $\frac{1}{k}$ entsteht.

Aus der Divergenz von
\[\sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{1}{n}\]
folgt leicht, daß, wenn $s$ von rechts an $1$ heranrückt, die Funktion (reellen Argumentes) $L_1(s)$ über alle Grenzen wächst. Denn wenn ein $g > 0$ gegeben ist, gibt es ein $x$, so daß
\[\sideset{}{'}\sum\limits_{n=1}^{x} \frac{1}{n} > 2g\]
ist. Da nun
\[\lim_{s=1} \sideset{}{'}\sum\limits_{n=1}^{x} \frac{1}{n^s} = \sideset{}{'}\sum\limits_{n=1}^{x} \frac{1}{n}\]
ist, so gibt es ein $\varepsilon = \varepsilon(g)$, so daß für alle $s$ zwischen $1$ (exkl.) und $1 + \varepsilon$ (exkl.)
\[\sideset{}{'}\sum\limits_{n=1}^{x} \frac{1}{n^s} > \sideset{}{'}\sum\limits_{n=1}^{x} \frac{1}{n} - g,\]
folglich
\[\sideset{}{'}\sum\limits_{n=1}^{x} \frac{1}{n^s} > g\]
ist. Für jene $s$ folgt a fortiori
\[\begin{aligned} L_1(s) &= \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{1}{n^s} \\ &> \sideset{}{'}\sum\limits_{n=1}^{x} \frac{1}{n^s} \\ &> g, \end{aligned}\]
d. h. $L_1(s)$ wächst mit zu $1$ abnehmendem $s$ über alle Grenzen.

Für die Reihen zweiter und dritter Art gilt nun der

\Pg{416}\textbf{Satz:} {\itshape Falls $\varkappa = 2, \cdots, h$ ist, ist die Reihe
\[L_\varkappa(s) = \sum\limits_{n=1}^{\infty} \frac{\chi_\varkappa(n)}{n^s}\]
für alle $s > 0$ konvergent, ist dort stetig und differentiierbar und darf dort gliedweise differentiiert werden; ferner ist $L'_\varkappa(s)$ für $s > 0$ stetig.\par}

Hierbei handelt es sich im Falle einer Reihe dritter Art um eine komplexe Funktion der reellen Variablen $s$; d. h., wenn
\[\begin{gathered} \chi_\varkappa(n) = u_\varkappa(n) + i v_\varkappa(n), \\ \sum\limits_{n=1}^{\infty} \frac{u_\varkappa(n)}{n^s} = U_\varkappa(s), \\ \sum\limits_{n=1}^{\infty} \frac{v_\varkappa(n)}{n^s} = V_\varkappa(s) \end{gathered}\]
gesetzt wird, so zerfällt die Behauptung
\FA{102-2}\[L'_\varkappa(s) = - \sum\limits_{n=1}^{\infty} \frac{\chi_\varkappa(n) \log n}{n^s} \tag{2}\]
in die beiden
\FA{102-3}\[U'_\varkappa(s) = - \sum\limits_{n=1}^{\infty} \frac{u_\varkappa(n) \log n}{n^s} \tag{3}\]
und
\FA{102-4}\[V'_\varkappa(s) = - \sum\limits_{n=1}^{\infty} \frac{v_\varkappa(n) \log n}{n^s}, \tag{4}\]
und es wird ferner --- alles für $s > 0$ --- die Stetigkeit der beiden reellen Funktionen $U'_\varkappa(s)$ und $V'_\varkappa(s)$ behauptet. Es handelt sich eben hier um Dirichletsche Reihen mit komplexen Koeffizienten und vorläufig noch reeller Variabeln.

\textbf{Beweis:} Für $s = 0$ ist die Reihe $L_\varkappa(s)$ gewiß divergent, da das allgemeine Glied $\chi_\varkappa(n)$ nicht den Limes $0$ hat. Es ist jedoch
\[\sum\limits_{n=1}^{x} \chi_\varkappa(n) = O(1),\]
da nach dem Satz \Go{\Here-th-1116}{3} des \Go{\Here-s-100}{§~100} die Summe von je $k$ konsekutiven Gliedern $\chi_\varkappa(n)$ verschwindet. Folglich ist
\[\sum\limits_{n=1}^{x} u_\varkappa(n) = O(1)\]
\Pg{417}und\footnote{Für Reihen zweiter Art ist einfach
\[\begin{gathered} v_\varkappa(n) = 0, \\ V_\varkappa(s) = 0. \end{gathered}\]
}
\[\sum\limits_{n=1}^{x} v_\varkappa(n) = O(1).\]
Nach \Go{\Here-s-29}{§§~29}--\Go{\Here-s-30}{30} sind also die Reihen $U_\varkappa(s)$ und $V_\varkappa(s)$ für $s > 0$ konvergent und stetige Funktionen; die Reihe $L_\varkappa(s)$ ist also ebenda konvergent und stetig.

Nach den allgemeinen Eigenschaften Dirichletscher Reihen in \Go{\Here-s-30}{§~30} sind ferner $U'_\varkappa(s)$ und $V'_\varkappa(s)$ für $s > 0$ vorhanden, durch die Gleichungen \FR{102-3}{(3)} und \FR{102-4}{(4)} darstellbar und stetig. Folglich gilt \FR{102-2}{(2)} für $s > 0$, und $L'_\varkappa(s)$ ist dort stetig.

Damit ist der Satz bewiesen; er liefert insbesondere bei zu $1$ abnehmendem $s$
\FA{102-5}\[\lim_{s=1} L_\varkappa(s) = \sum\limits_{n=1}^{\infty} \frac{\chi_\varkappa(n)}{n} \tag{5}\]
und
\FA{102-6}\[\lim_{s=1} L'_\varkappa(s) = - \sum\limits_{n=1}^{\infty} \frac{\chi_\varkappa(n) \log n}{n}. \tag{6}\]

\Sect{103}{§~103.\SourceMark{103}}{Die grundlegende Identität.}{§ 103. Die grundlegende Identität.}

Analog zu $\zeta(s)$ lassen sich die $L_\varkappa(s)$ $(\varkappa = 1, \cdots, h)$ durch unendliche Produkte darstellen. Ich behaupte den

\textbf{Satz:} {\itshape Für $s > 1$ ist
\[L_\varkappa(s) = \prod\limits_{p} \frac{1}{1 - \frac{\chi_\varkappa(p)}{p^s}}.\]
\par}

\textbf{Beweis:} Es ist für komplexe $u$, wenn $|u| < 1$ ist,
\[\frac{1}{1 - u} = 1 + u + u^2 + u^3 + \cdots,\]
also für $s > 1$, da
\[\left| \frac{\chi_\varkappa(p)}{p^s} \right| < \frac{1}{2}\]
ist, \Pg{418}
\[\begin{aligned} \frac{1}{1 - \frac{\chi_\varkappa(p)}{p^s}} &= \sum\limits_{m=1}^{\infty} \frac{(\chi_\varkappa(p))^m}{p^{ms}}\Sic{19} \\ &= \sum\limits_{m=1}^{\infty} \frac{\chi_\varkappa(p^m)}{p^{ms}}, \\ \prod\limits_{p \leq x} \frac{1}{1 - \frac{\chi_\varkappa(p)}{p^s}} &= \prod\limits_{p \leq x} \sum\limits_{m=1}^{\infty} \frac{\chi_\varkappa(p^m)}{p^{ms}}. \end{aligned}\]
Das Produkt endlich vieler absolut konvergenter Reihen darf beliebig geordnet werden; wegen
\[\chi_\varkappa(n) \chi_\varkappa(n') = \chi_\varkappa(nn')\]
ist also
\[\prod\limits_{p \leq x} \sum\limits_{m=1}^{\infty} \frac{\chi_\varkappa(p^m)}{p^{ms}} = \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\chi_\varkappa(n)}{n^s},\]
wo $n$ alle Zahlen durchläuft, deren Primfaktoren sämtlich $\leq x$ sind. Nun ist
\[\sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\chi_\varkappa(n)}{n^s} = \sum\limits_{n=1}^{x} \frac{\chi_\varkappa(n)}{n^s} + \sideset{}{'}\sum\limits_{n=x+1}^{\infty} \frac{\chi_\varkappa(n)}{n^s},\]
folglich
\[\begin{gathered} \prod\limits_{p \leq x} \frac{1}{1 - \frac{\chi_\varkappa(p)}{p^s}} - \sum\limits_{n=1}^{x} \frac{\chi_\varkappa(n)}{n^s} = \sideset{}{'}\sum\limits_{n=x+1}^{\infty} \frac{\chi_\varkappa(n)}{n^s}, \\ \left| \prod\limits_{p \leq x} \frac{1}{1 - \frac{\chi_\varkappa(p)}{p^s}} - \sum\limits_{n=1}^{x} \frac{\chi_\varkappa(n)}{n^s} \right| < \sum\limits_{n=x+1}^{\infty} \frac{1}{n^s}, \\ \lim_{x=\infty} \left( \prod\limits_{p \leq x} \frac{1}{1 - \frac{\chi_\varkappa(p)}{p^s}} - \sum\limits_{n=1}^{x} \frac{\chi_\varkappa(n)}{n^s} \right) = 0, \\ \prod\limits_{p} \frac{1}{1 - \frac{\chi_\varkappa(p)}{p^s}} = L_\varkappa(s). \end{gathered}\]

Dieser Satz lehrt u. a., daß für $s > 1$
\[L_\varkappa(s) \neq 0\]
ist. Das ist nur für $\varkappa = 1$ trivial.

\Pg{419}Ich bemerke ausdrücklich, daß auch für Reihen zweiter und dritter Art die Konvergenz des Produktes
\[\prod\limits_{p}\frac{1}{1-\frac{\chi_{\varkappa}(p)}{p^s}}\]
hier nur für $s>1$ behauptet und bewiesen ist. Für $s=1$ läßt sie sich noch beweisen\footnote{Vgl. \Go{\Here-s-109}{§~109}.}; ob sie für irgend ein $s<1$ vorhanden ist, läßt sich beim heutigen Stande der Wissenschaft nicht in Bezug auf einen einzigen Wert von $k$ sagen.

\textbf{Satz:} Für $s>1$ \emph{ist}
\[L_{\varkappa}(s)=e^{\sum\limits_{p,m}\frac{1}{m}\frac{\chi_{\varkappa}(p^m)}{p^{ms}}}.\]

\textbf{Beweis:} Die Doppelreihe im Exponenten ist jedenfalls wegen
\[\left|\frac{1}{m}\frac{\chi_{\varkappa}(p^m)}{p^{ms}}\right|\leq\frac{1}{m}\frac{1}{p^{ms}}\]
für $s>1$ absolut konvergent. Mit Rücksicht auf die für $|u|<1$ (wo $u$ komplex ist) gültige Identität
\[\frac{1}{1-u}=e^{\sum\limits_{m=1}^{\infty}\frac{u^m}{m}}\]
ist also
\[\begin{aligned} e^{\sum\limits_{p,m}\frac{1}{m}\frac{\chi_{\varkappa}(p^m)}{p^{ms}}}&=e^{\sum\limits_{p}\sum\limits_{m=1}^{\infty}\frac{1}{m}\frac{\chi_{\varkappa}(p^m)}{p^{ms}}}\\ &=\prod\limits_{p}e^{\sum\limits_{m=1}^{\infty}\frac{1}{m}\left(\frac{\chi_{\varkappa}(p)}{p^s}\right)^m}\\ &=\prod\limits_{p}\frac{1}{1-\frac{\chi_{\varkappa}(p)}{p^s}}\\ &=L_{\varkappa}(s). \end{aligned}\]

Wenn man die Doppelreihe im Exponenten als Dirichletsche Reihe anordnet, ist
\[\sum\limits_{p,m}\frac{\chi_{\varkappa}(p^m)}{mp^{ms}}=\sum\limits_{n=1}^{\infty}\frac{H(n)}{n^s},\]
\Pg{420}wo
\[\begin{aligned} H(1)&=0,\\ H(n)&=\frac{\chi_{\varkappa}(n)}{m}\quad\text{für } n=p^m,\ m\geq 1,\\ H(n)&=0\qquad\text{sonst} \end{aligned}\]
ist. Aus
\[L_{\varkappa}(s)=e^{\sum\limits_{n=1}^{\infty}\frac{H(n)}{n^s}}\]
folgt für $s>1$
\FA{103-1}\[\begin{aligned} L'_{\varkappa}(s)&=-e^{\sum\limits_{n=1}^{\infty}\frac{H(n)}{n^s}}\sum\limits_{n=1}^{\infty}\frac{H(n)\log n}{n^s},\\ \frac{L'_{\varkappa}(s)}{L_{\varkappa}(s)}&=-\sum\limits_{n=1}^{\infty}\frac{H(n)\log n}{n^s}\\ &=-\sum\limits_{p,m}\frac{\chi_{\varkappa}(p^m)\log p}{p^{ms}}, \end{aligned}\tag{1}\]
bei willkürlicher Anordnung der Glieder.

$l$ sei nun eine beliebige zu $k$ teilerfremde positive Zahl; das Ziel dieses ganzen und des nächsten Kapitels ist, nachzuweisen, daß in der Reihe $ky+l$ $(y=0,1,\cdots)$ unendlich viele Primzahlen enthalten sind. Dabei ist es keine Einschränkung der Allgemeinheit,
\[1\leq l\leq k\]
anzunehmen.

$b$ werde so bestimmt, daß
\[bl\equiv 1\pmod{k}\]
ist, und es werde die Gleichung \FR{103-1}{(1)}, wo $s>1$ angenommen wird, für jedes $\varkappa$ mit $\chi_{\varkappa}(b)$ multipliziert; alsdann addiere man diese $h$ Gleichungen. Das gibt
\FA{103-2}\[\begin{aligned} \sum\limits_{\varkappa=1}^{h}\chi_{\varkappa}(b)\frac{L'_{\varkappa}(s)}{L_{\varkappa}(s)}&=-\sum\limits_{\varkappa=1}^{h}\chi_{\varkappa}(b)\sum\limits_{p,m}\frac{\chi_{\varkappa}(p^m)\log p}{p^{ms}}\\ &=-\sum\limits_{p,m}\frac{\log p}{p^{ms}}\sum\limits_{\varkappa=1}^{h}\chi_{\varkappa}(bp^m). \end{aligned}\tag{2}\]
Nun ist nach Satz \Go{\Here-th-1121}{4} des \Go{\Here-s-100}{§~100}
\[\sum\limits_{\varkappa=1}^{h}\chi_{\varkappa}(n)\]
\Pg{421}dann und nur dann von Null verschieden, und alsdann $=h$, wenn
\[n\equiv 1\pmod{k}\]
ist. Also ist nach \FR{103-2}{(2)} für $s>1$
\FA{103-3}\[\begin{aligned}{}&-\sum\limits_{\varkappa=1}^{h}\chi_{\varkappa}(b)\frac{L'_{\varkappa}(s)}{L_{\varkappa}(s)}=h\sideset{}{'}\sum\limits_{p,m}\frac{\log p}{p^{ms}}\\ &=h\sideset{}{'}\sum\limits_{p}\frac{\log p}{p^s}+h\sideset{}{'}\sum\limits_{p}\frac{\log p}{p^{2s}}+\cdots+h\sideset{}{'}\sum\limits_{p}\frac{\log p}{p^{ms}}+\cdots, \end{aligned}\tag{3}\]
wo $p$ in der ersten Summe alle etwa vorhandenen Primzahlen durchläuft, für welche $pb\equiv 1\pmod{k}$ ist, d. h. welche $\equiv l\pmod{k}$ sind, $\cdots$, in der $m$ten Summe alle etwa vorhandenen Primzahlen, für welche $p^mb\equiv 1\pmod{k}$, d. h. $p^m\equiv l\pmod{k}$ ist. Ob es solche Primzahlen gibt, bleibt vorläufig dahingestellt. Daß die erste Summe unendlich viele Glieder enthält, ist gerade die Behauptung, zu deren Nachweis die Grundformel \FR{103-3}{(3)} den Schlüssel liefert. Ich schreibe \FR{103-3}{(3)} mit Rücksicht auf
\[\begin{aligned} \chi_{\varkappa}(b)\chi_{\varkappa}(l)&=\chi_{\varkappa}(1)\\ &=1 \end{aligned}\]
kurz so:
\FA{103-4}\[-\sum\limits_{\varkappa=1}^{h}\frac{1}{\chi_{\varkappa}(l)}\frac{L'_{\varkappa}(s)}{L_{\varkappa}(s)}=h\sum\limits_{p^m\equiv l}\frac{\log p}{p^{ms}};\tag{4}\]
das bedeutet eben, daß $p$, $m$ alle positiven ganzen Wertepaare durchlaufen, für welche $p$ Primzahl und
\[p^m\equiv l\pmod{k}\]
ist.

Ehe ich diese Formel \FR{103-4}{(4)} mit Erfolg verwerten kann, muß ich weit ausholen. Es handelt sich darum, das Material zu liefern, um das Verhalten der linken Seite von \FR{103-4}{(4)} für zu 1 abnehmendes $s$ zu übersehen.

Im \Go{\Here-s-104}{§~104} werde ich beweisen, daß das erste Glied der linken Seite von \FR{103-4}{(4)}, nämlich
\[-\frac{1}{\chi_1(l)}\frac{L'_1(s)}{L_1(s)}=-\frac{L'_1(s)}{L_1(s)},\]
dabei ins Unendliche wächst. Im \Go{\Here-s-105}{§~105} werde ich zeigen, daß die den Charakteren dritter Art entsprechenden Glieder für $s=1$ einen endlichen Grenzwert haben. Nach den Formeln \FR{102-5}{(5)} und \FR{102-6}{(6)} des \Go{\Here-s-102}{§~102} ist es hierfür hinreichend,
\FA{103-5}\[\sum\limits_{n=1}^{\infty}\frac{\chi_{\varkappa}(n)}{n}\neq 0\tag{5}\]
\Pg{422}zu zeigen. Im \Go{\Here-s-106}{§~106} werde ich dasselbe für die Reihen beweisen, die den Charakteren zweiter Art entsprechen. Dieser Nachweis von \FR{103-5}{(5)} für reelle Charaktere ist die Hauptschwierigkeit des ganzen Beweises des Satzes von der arithmetischen Progression. Mit den Resultaten der \Go{\Here-s-104}{§§~104}--\Go{\Here-s-106}{106} ist festgestellt, daß
\[\lim\limits_{s=1}\left(-\sum\limits_{\varkappa=1}^{h}\frac{1}{\chi_{\varkappa}(l)}\frac{L'_{\varkappa}(s)}{L_{\varkappa}(s)}\right)=+\infty\]
ist, also nach \FR{103-4}{(4)}
\[\lim\limits_{s=1}\sum\limits_{p^m\equiv l}\frac{\log p}{p^{ms}}=+\infty.\]
Da nun
\[\sum\limits_{\substack{p^m\equiv l\\ m\geq 2}}\frac{\log p}{p^{ms}}\]
eine für $s>\frac{1}{2}$ konvergente Dirichletsche Reihe ist, also für $s=1$ einen endlichen Grenzwert besitzt, steht nunmehr fest:
\[\lim\limits_{s=1}\sum\limits_{p\equiv l}\frac{\log p}{p^s}=+\infty;\]
das beweist aber, daß die Reihe
\[\sum\limits_{p\equiv l}\frac{\log p}{p^s}\]
unendlich viele Glieder enthält, das heißt:

{\itshape Es gibt unendlich viele Primzahlen in der arithmetischen Progression $ky+l$.\par}

\setcounter{footnote}{0}\PaperStart{25}{24. Beweis des Satzes vom Vorhandensein unendlich vieler Primzahlen in der arithmetischen Progression.}
\PartTitle{Vierundzwanzigstes Kapitel.}{Beweis des Satzes vom Vorhandensein unendlich vieler Primzahlen in der arithmetischen Progression.}

\Sect{104}{§~104.\SourceMark{104}}{Diskussion von $\frac{L'_1(s)}{L_1(s)}$.}{§ 104. Diskussion von L'1(s)/L1(s).}

Nach der Identität \FR{103-1}{(1)} in \Go{\Here-s-103}{§~103} ist für $s>1$
\[-\frac{L'_1(s)}{L_1(s)}=\sideset{}{'}\sum\limits_{p,m}\frac{\log p}{p^{ms}},\]
\Pg{423}wo $p$ alle nicht in $k$ aufgehenden Primzahlen durchläuft. Es ist also
\[\begin{aligned} -\frac{L'_1(s)}{L_1(s)} &= -\frac{\zeta'(s)}{\zeta(s)} - \sum\limits_{\substack{p,m \\ p|k}} \frac{\log p}{p^{ms}} \\ &= -\frac{\zeta'(s)}{\zeta(s)} - \sum\limits_{p|k} \frac{\log p}{p^s-1}, \end{aligned}\]
was natürlich auch aus
\[\begin{aligned} L_1(s) &= \prod\limits_{p} \frac{1}{1-\frac{\chi_1(p)}{p^s}} \\ &= \sideset{}{'}\prod\limits_{p} \frac{1}{1-\frac{1}{p^s}} \\ &= \prod\limits_{p} \frac{1}{1-\frac{1}{p^s}} \prod\limits_{p|k} \left(1-\frac{1}{p^s}\right) \\ &= \zeta(s) \prod\limits_{p|k} \left(1-\frac{1}{p^s}\right) \end{aligned}\]
folgt. Die endliche Summe
\[\sum\limits_{p|k} \frac{\log p}{p^s-1}\]
nähert sich für $s=1$ dem Grenzwert
\[\sum\limits_{p|k} \frac{\log p}{p-1};\]
$-\frac{\zeta'(s)}{\zeta(s)}$ wird unendlich, wie wir schon aus \Go{\Here-s-34}{§~34} wissen; daher ist
\[\begin{aligned}{}&\lim_{s=1} \left(-\frac{L'_1(s)}{L_1(s)}\right) = +\infty, \\ &\lim_{s=1} \left(-\frac{1}{\chi_1(l)} \frac{L'_1(s)}{L_1(s)}\right) = +\infty. \end{aligned}\]

Es ist für das Folgende erforderlich, die Tatsache des Unendlichwerdens von $L_1(s)$ für $s=1$ noch zu verschärfen.

\textbf{Satz:} {\itshape Es ist für zu 1 abnehmendes $s$
\[\lim_{s=1} (s-1) L_1(s) = \frac{h}{k}.\]
\par}

Übrigens würde es für den Beweis des Satzes von der arithmetischen Progression genügen, zu konstatieren, daß
\[\limsup_{s=1} (s-1) L_1(s)\]
endlich ist.

\Pg{424}\textbf{Beweis:} Es ist
\[(s-1) L_1(s) = (s-1) \zeta(s) \cdot \prod\limits_{p|k} \left(1-\frac{1}{p^s}\right),\]
also
\[\begin{aligned} \lim_{s=1} (s-1) L_1(s) &= \lim_{s=1} (s-1) \zeta(s) \cdot \lim_{s=1} \prod\limits_{p|k} \left(1-\frac{1}{p^s}\right) \\ &= 1 \cdot \prod\limits_{p|k} \left(1-\frac{1}{p}\right) \\ &= \frac{\varphi(k)}{k} \\ &= \frac{h}{k}. \end{aligned}\]

\Sect{105}{§~105.\SourceMark{105}}{Das Nichtverschwinden der komplexen Reihen für $s=1$.}{§ 105. Das Nichtverschwinden der komplexen Reihen für s=1.}

\textbf{Satz:} {\itshape Für jede Reihe dritter Art ist
\[\begin{aligned} L_\varkappa(1) &= \sum\limits_{n=1}^{\infty} \frac{\chi_\varkappa(n)}{n} \\ &\neq 0. \end{aligned}\]
\par}

\textbf{Beweis:} Es werde die dem konjugierten Charakter entsprechende Reihe mit $L_\lambda(s)$ bezeichnet. Wird
\[\begin{aligned} \chi_\varkappa(n) &= u(n) + iv(n), \\ \sum\limits_{n=1}^{\infty} \frac{u(n)}{n^s} &= U(s), \\ \sum\limits_{n=1}^{\infty} \frac{v(n)}{n^s} &= V(s) \end{aligned}\]
gesetzt, so ist
\[\begin{aligned} \chi_\lambda(n) &= u(n) - iv(n), \\ L_\varkappa(s) &= U(s) + iV(s), \\ L_\lambda(s) &= U(s) - iV(s). \end{aligned}\]

Da $U(s)$ und $V(s)$ im Punkte 1 differentiierbar sind, so ist, wie sich durch Zusammensetzung der beiden Gleichungen
\[\lim_{s=1} \frac{\sum\limits_{n=1}^{\infty} \frac{u(n)}{n^s} - \sum\limits_{n=1}^{\infty} \frac{u(n)}{n}}{s-1} = U'(1)\]
\Pg{425}und
\[\lim_{s=1} \frac{\sum\limits_{n=1}^{\infty} \frac{v(n)}{n^s} - \sum\limits_{n=1}^{\infty} \frac{v(n)}{n}}{s-1} = V'(1)\]
ergibt,
\[\lim_{s=1} \frac{L_\varkappa(s) - L_\varkappa(1)}{s-1} = L'_\varkappa(1)\]
vorhanden, ebenso
\[\lim_{s=1} \frac{L_\lambda(s) - L_\lambda(1)}{s-1} = L'_\lambda(1).\]

Gesetzt nun, es sei
\[L_\varkappa(1) = 0;\]
dann wäre
\[\begin{aligned} U(1) &= 0, \\ V(1) &= 0, \\ L_\lambda(1) &= 0; \end{aligned}\]
die beiden Grenzwerte
\[\lim_{s=1} \frac{L_\varkappa(s)}{s-1} = L'_\varkappa(1)\]
und
\[\lim_{s=1} \frac{L_\lambda(s)}{s-1} = L'_\lambda(1)\]
wären also vorhanden.

Das Produkt
\[L_2(s) L_3(s) \cdots L_h(s),\]
in welchem jeder Faktor für $s=1$ einen Limes hat, enthielte also mindestens zwei Faktoren, deren Quotient durch $s-1$ einen Limes hat. Also existierte
\[\lim_{s=1} \frac{L_2(s) \cdots L_h(s)}{(s-1)^2}.\]
Da ferner nach \Go{\Here-s-104}{§~104}
\[\lim_{s=1} (s-1) L_1(s)\]
existiert, so wäre wegen
\[\begin{aligned} L_1(s) L_2(s) \cdots L_h(s) &= (s-1) \cdot (s-1) L_1(s) \cdot \frac{L_2(s) \cdots L_h(s)}{(s-1)^2} \\ \lim_{s=1} L_1(s) L_2(s) \cdots L_h(s) &= 0 \cdot \lim_{s=1} (s-1) L_1(s) \cdot \lim_{s=1} \frac{L_2(s) \cdots L_h(s)}{(s-1)^2} \\ &= 0. \end{aligned}\]
\Pg{426}Nun ist aber nach dem zweiten Satz des \Go{\Here-s-103}{§~103} für $s>1$ und $\varkappa = 1, \cdots, h$
\[L_\varkappa(s) = e^{\sum\limits_{p,m} \frac{\chi_\varkappa(p^m)}{mp^{ms}}},\]
also für $s>1$
\[\begin{aligned} L_1(s) \cdots L_h(s) &= \prod\limits_{\varkappa=1}^{h} L_\varkappa(s) \\ &= e^{\sum\limits_{p,m} \frac{1}{mp^{ms}} \sum\limits_{\varkappa=1}^{h} \chi_\varkappa(p^m)}; \end{aligned}\]
folglich ist, da die innere Summe dann und nur dann von Null verschieden, und zwar $=h$ ist, wenn
\[p^m \equiv 1 \pmod{k}\]
ist, das Produkt
\FA{105-1}\[\begin{aligned} L_1(s) \cdots L_h(s) &= e^{h \sum\limits_{p^m \equiv 1} \frac{1}{mp^{ms}}} \\ &> e^0 \\ &= 1, \end{aligned} \tag{1}\]
kann also nicht für $s=1$ den Limes Null haben.

Damit ist der Satz bewiesen.

Die bei dieser Gelegenheit bewiesene Identität \FR{105-1}{(1)}, die übrigens mit dem Spezialfall $l=1$ der Identität \FR{103-4}{(4)} aus \Go{\Here-s-103}{§~103} völlig gleichwertig ist, zeigt, da im Exponenten rechts jedes Glied mit abnehmendem $s$ zunimmt, daß in Wahrheit entweder
\[\lim_{s=1} L_1(s) \cdots L_h(s) = +\infty\]
ist, oder daß ein endlicher, positiver Grenzwert
\[\lim_{s=1} L_1(s) \cdots L_h(s)\]
vorhanden ist.

\Sect{106}{§~106.\SourceMark{106}}{Das Nichtverschwinden der reellen Reihen für $s=1$.}{§ 106. Das Nichtverschwinden der reellen Reihen für s=1.}

Für Reihen zweiter Art folgt aus der zuletzt hervorgehobenen Tatsache gar nichts; denn im Falle
\[L_\varkappa(1) = 0\]
\Pg{427}bei einer Reihe zweiter Art hat man keine andere Reihe, deren Verschwinden daraus folgen würde, und aus der Existenz von
\[\lim\limits_{s=1} L_1(s)L_2(s) \cdots L_h(s) = \lim\limits_{s=1}(s-1)L_1(s)\frac{L_2(s)\cdots L_h(s)}{s-1}\]
folgt kein Widerspruch; es ergibt sich bloß, daß von der Alternative am Schluß des \Go{\Here-s-105}{§~105} der zweite Fall eintreten würde.

Ich werde nunmehr zwei bis zu einer gewissen Stelle gemeinsam verlaufende Beweisanordnungen für den Satz angeben:

\textbf{Satz:} {\itshape Wenn $\chi(n)$ ein reeller, vom Hauptcharakter verschiedener Charakter ist, ist
\[\begin{aligned} L = {} & \sum\limits_{n=1}^{\infty}\frac{\chi(n)}{n} \\ \neq {} & 0. \end{aligned}\]
\par}

\textbf{Beweise:} Es wird nur benutzt, daß $\chi(n)$ eine zahlentheoretische Funktion ist, welche folgende 4 Bedingungen erfüllt:

1. Wenn $n$ zu $k$ teilerfremd ist, ist
\[\chi(n) = \pm 1.\]

2. Wenn $n$ mit $k$ einen gemeinsamen Teiler hat, ist
\[\chi(n) = 0.\]

3. Es ist
\[\chi(nn') = \chi(n)\chi(n').\]

4. Es ist
\[\sum\limits_{n}\chi(n) = 0,\]
wenn $n$ ein vollständiges Restsystem modulo $k$ durchläuft.

Aus 1. und 3. folgt
\[\begin{aligned} \chi(1) &= \chi(1)\chi(1), \\ \chi(1) &= 1. \end{aligned}\]

Es werde nun zur Abkürzung die von $\chi(n)$ abhängige zahlentheoretische Funktion
\[\sum\limits_{d|n}\chi(d)\]
mit $f(n)$ bezeichnet. Wenn $n$ und $n'$ teilerfremd sind, ist offenbar
\[f(nn') = f(n)f(n').\]
Denn alle Teiler von $nn'$ entstehen, indem unabhängig je ein Teiler $d$ und $d'$ von $n$ und $n'$ miteinander multipliziert werden, so daß also \Pg{428}
\[\begin{aligned} f(nn') &= \sum\limits_{\substack{d|n \\ d'|n'}}\chi(dd') \\ &= \sum\limits_{\substack{d|n \\ d'|n'}}\chi(d)\chi(d') \\ &= \sum\limits_{d|n}\chi(d)\sum\limits_{d'|n'}\chi(d') \\ &= f(n)f(n') \end{aligned}\]
ist.

Also ist für
\[n = p_1^{\lambda_1} \cdots p_{\varrho}^{\lambda_{\varrho}},\]
wo $p_1, \cdots, p_{\varrho}$ die verschiedenen in $n$ aufgehenden Primzahlen sind (die Primzahl 2 bei geradem $n$ mit dazu gerechnet),
\FA{106-1}\[f(n) = f(p_1^{\lambda_1}) \cdots f(p_{\varrho}^{\lambda_{\varrho}}). \tag{1}\]

Ein solcher Faktor $f(p^{\lambda})$ läßt sich leicht nach der Definition von $f(n)$ explizit darstellen. Es ist nach Definition zunächst
\[f(p^{\lambda}) = \chi(1) + \chi(p) + \cdots + \chi(p^{\lambda}).\]

1) Wenn nun $\chi(p) = 1$ ist, ist
\[\begin{aligned} f(p^{\lambda}) &= 1 + 1 + \cdots + 1 \\ &= \lambda + 1. \end{aligned}\]

2) Wenn $\chi(p) = -1$ ist, ist
\[f(p^{\lambda}) = 1 - 1 + 1 - 1 + \cdots + (-1)^{\lambda},\]
also
\[\begin{aligned} f(p^{\lambda}) &= 1 \text{ für gerades } \lambda, \\ f(p^{\lambda}) &= 0 \text{ für ungerades } \lambda. \end{aligned}\]

3) Wenn $\chi(p) = 0$ ist, ist
\[\begin{aligned} f(p^{\lambda}) &= 1 + 0 + \cdots + 0 \\ &= 1. \end{aligned}\]

Daraus folgt, daß in allen Fällen
\[f(p^{\lambda}) \geq 0,\]
also nach \FR{106-1}{(1)} in allen Fällen
\FA{106-2}\[f(n) \geq 0 \tag{2}\]
ist. Zugleich ergibt sich, daß für alle quadratischen $n$
\FA{106-3}\[f(n) \geq 1 \tag{3}\]
ist; denn dann ist ja jedes $\lambda$ gerade, so daß für kein $p^{\lambda}$ der zweite Unterfall von 2) eintreten kann, in welchem allein $f(p^{\lambda})$ verschwindet.

\Pg{429}Andererseits folgt aus der Eigenschaft 4. von $\chi(n)$, daß
\[\sum\limits_{n=1}^{x}\chi(n) = S(x)\]
für jedes $x$ der Ungleichung
\FA{106-4}\[|S(x)| \leq k \tag{4}\]
genügt\footnote{Natürlich ist sogar
\[|S(x)| \leq \frac{h}{2} < \frac{k}{2}\cdot\]
}. Daher ist für ganze $x \geq 1$
\FA{106-5}\[\begin{aligned} \sum\limits_{n=x}^{\infty}\frac{\chi(n)}{n} &= \sum\limits_{n=x}^{\infty}\frac{S(n)-S(n-1)}{n} \\ &= \sum\limits_{n=x}^{\infty}S(n)\left(\frac{1}{n}-\frac{1}{n+1}\right) - \frac{S(x-1)}{x}, \\ \left|\sum\limits_{n=x}^{\infty}\frac{\chi(n)}{n}\right| &\leq k\sum\limits_{n=x}^{\infty}\left(\frac{1}{n}-\frac{1}{n+1}\right) + \frac{k}{x} \\ &= \frac{2k}{x}\cdot \end{aligned} \tag{5}\]

Von hier an schlage ich zwei verschiedene Wege ein, die beide zum Ziel führen.

I. Aus \FR{106-4}{(4)} folgt für ganze $x \geq 1$
\FA{106-6}\[\begin{aligned} \sum\limits_{n=1}^{x}n\chi(n) &= \sum\limits_{n=1}^{x}n(S(n)-S(n-1)) \\ &= \sum\limits_{n=1}^{x-1}S(n)(n-(n+1)) + xS(x) \\ &= -\sum\limits_{n=1}^{x-1}S(n) + xS(x), \\ \left|\sum\limits_{n=1}^{x}n\chi(n)\right| &\leq \sum\limits_{n=1}^{x-1}k + kx \\ &< 2kx. \end{aligned} \tag{6}\]

Es werde aus $f(n)$ eine neue zahlentheoretische\footnote{Es ist unnötig, $g(n)$ für nicht ganze $n$ zu betrachten.} Funktion $g(n)$ durch die Gleichung definiert:
\[\begin{aligned} g(n) &= \sum\limits_{\nu=1}^{n}2(n-\nu)f(\nu) \\ &= 2(n-1)f(1) + 2(n-2)f(2) + \cdots + 2(n-n)f(n). \end{aligned}\]
\Pg{430}Es ist nach \FR{106-2}{(2)} und \FR{106-3}{(3)}
\[\begin{aligned} g(n) &\geq \sum\limits_{q=1}^{\sqrt{n}}2(n-q^2)\cdot 1 \\ &\geq \sum\limits_{q=1}^{\sqrt{\frac{n}{2}}}2\left(n-\frac{n}{2}\right) \\ &= n\left[\sqrt{\frac{n}{2}}\right], \end{aligned}\]
also von einer gewissen Stelle an
\FA{106-7}\[g(n) > \frac{1}{2}n\sqrt{n}. \tag{7}\]

Andererseits ist für alle $n \geq 1$
\[\begin{aligned} g(n) &= \sum\limits_{\nu=1}^{n}2(n-\nu)\sum\limits_{d|\nu}\chi(d) \\ &= \sum\limits_{cd\leq n}2(n-cd)\chi(d), \end{aligned}\]
wo $c$, $d$ alle Paare positiver ganzer Zahlen durchlaufen, deren Produkt $\leq n$ ist. Diese Paare zähle ich folgendermaßen ab. Erstens durchlaufe $c$ die Werte $1, 2, \cdots, [n^{\frac{1}{3}}]$ und $d$ für jedes $c$ die Werte $1, 2, \cdots, \left[\frac{n}{c}\right]$; zweitens sei $d = 1, 2, \cdots, [n^{\frac{2}{3}}]$ und entsprechend $c = 1, 2, \cdots, \left[\frac{n}{d}\right]$; drittens sind die --- bisher doppelt berücksichtigten --- Paare in Abrechnung zu bringen, für welche zugleich $c \leq [n^{\frac{1}{3}}]$ und $d \leq [n^{\frac{2}{3}}]$ ist. Hierdurch ergibt sich
\[g(n) = \sum\nolimits_1 + \sum\nolimits_2 - \sum\nolimits_3,\]
wo
\[\begin{aligned} \sum\nolimits_1 &= \sum\limits_{c=1}^{n^{\frac{1}{3}}}\sum\limits_{d=1}^{\frac{n}{c}}2(n-cd)\chi(d), \\ \sum\nolimits_2 &= \sum\limits_{d=1}^{n^{\frac{2}{3}}}\sum\limits_{c=1}^{\frac{n}{d}}2(n-cd)\chi(d), \\ \sum\nolimits_3 &= \sum\limits_{c=1}^{n^{\frac{1}{3}}}\sum\limits_{d=1}^{n^{\frac{2}{3}}}2(n-cd)\chi(d) \end{aligned}\]
ist.

\Pg{431}Unter Benutzung von \FR{106-4}{(4)} und \FR{106-6}{(6)} erhält man
\[\begin{aligned} \sum\nolimits_1 &= \sum\limits_{c=1}^{n^{\frac{1}{3}}} \left( 2n \sum\limits_{d=1}^{\frac{n}{c}} \chi(d) - 2c \sum\limits_{d=1}^{\frac{n}{c}} d\chi(d) \right) \\ &< \sum\limits_{c=1}^{n^{\frac{1}{3}}} \left( 2nk + 2c \cdot 2k \left[ \frac{n}{c} \right] \right) \\ &\leq \sum\limits_{c=1}^{n^{\frac{1}{3}}} 6nk \\ &\leq 6kn^{\frac{4}{3}}. \end{aligned}\]

Ferner ist
\[\begin{aligned} \sum\nolimits_2 &= \sum\limits_{d=1}^{n^{\frac{2}{3}}} \chi(d) \sum\limits_{c=1}^{\frac{n}{d}} (2n - 2cd) \\ &= \sum\limits_{d=1}^{n^{\frac{2}{3}}} \chi(d) \left( 2n \left[ \frac{n}{d} \right] - d \left[ \frac{n}{d} \right]^2 - d \left[ \frac{n}{d} \right] \right), \end{aligned}\]
also, wenn
\[\left[ \frac{n}{d} \right] = \frac{n}{d} - \vartheta\]
gesetzt wird, wo
\[0 \leq \vartheta = \vartheta(n, d) < 1\]
ist,
\[\begin{aligned} \sum\nolimits_2 &= \sum\limits_{d=1}^{n^{\frac{2}{3}}} \chi(d) \left\{ 2n \left( \frac{n}{d} - \vartheta \right) - d \left( \frac{n^2}{d^2} - \frac{2n\vartheta}{d} + \vartheta^2 \right) - d \left( \frac{n}{d} - \vartheta \right) \right\} \\ &= \sum\limits_{d=1}^{n^{\frac{2}{3}}} \chi(d) \left( \frac{n^2}{d} - n + d(\vartheta - \vartheta^2) \right) \\ &= n^2 \sum\limits_{d=1}^{n^{\frac{2}{3}}} \frac{\chi(d)}{d} - n \sum\limits_{d=1}^{n^{\frac{2}{3}}} \chi(d) + \sum\limits_{d=1}^{n^{\frac{2}{3}}} \chi(d) d(\vartheta - \vartheta^2) \\ &< Ln^2 - n^2 \sum\limits_{d=n^{\frac{2}{3}}+1}^{\infty} \frac{\chi(d)}{d} + kn + \sum\limits_{d=1}^{n^{\frac{2}{3}}} d, \end{aligned}\]
\Pg{432}also nach \FR{106-5}{(5)}
\[\begin{aligned} \sum\nolimits_2 &< Ln^2 + n^2 \frac{2k}{[n^{\frac{2}{3}}] + 1} + kn + \frac{1}{2}([n^{\frac{2}{3}}]^2 + [n^{\frac{2}{3}}]) \\ &< Ln^2 + n^2 \frac{2k}{n^{\frac{2}{3}}} + kn^{\frac{4}{3}} + \frac{k}{2}(n^{\frac{4}{3}} + n^{\frac{4}{3}}) \\ &= Ln^2 + 4kn^{\frac{4}{3}}. \end{aligned}\]

Endlich ist nach \FR{106-4}{(4)} und \FR{106-6}{(6)}
\[\begin{aligned} \sum\nolimits_3 &= 2n \sum\limits_{c=1}^{n^{\frac{1}{3}}} 1 \sum\limits_{d=1}^{n^{\frac{2}{3}}} \chi(d) - 2 \sum\limits_{c=1}^{n^{\frac{1}{3}}} c \sum\limits_{d=1}^{n^{\frac{2}{3}}} d\chi(d) \\ &> 2n[n^{\frac{1}{3}}](-k) - 2 \cdot \frac{1}{2}([n^{\frac{1}{3}}]^2 + [n^{\frac{1}{3}}])2k[n^{\frac{2}{3}}] \\ &\geq -2kn \cdot n^{\frac{1}{3}} - (n^{\frac{2}{3}} + n^{\frac{2}{3}})2kn^{\frac{2}{3}} \\ &= -6kn^{\frac{4}{3}}. \end{aligned}\]

Also ergibt sich für alle $n \geq 1$
\[\begin{aligned} g(n) &= \sum\nolimits_1 + \sum\nolimits_2 - \sum\nolimits_3 \\ &< 6kn^{\frac{4}{3}} + Ln^2 + 4kn^{\frac{4}{3}} + 6kn^{\frac{4}{3}} \\ &= Ln^2 + 16kn^{\frac{4}{3}}; \end{aligned}\]
dies liefert in Verbindung mit \FR{106-7}{(7)}, daß für alle hinreichend großen $n$
\[\begin{gathered} \frac{1}{2}n\sqrt{n} < Ln^2 + 16kn^{\frac{4}{3}}, \\ \frac{1}{2}n^{\frac{1}{6}} < Ln^{\frac{2}{3}} + 16k \end{gathered}\]
ist. Das ist aber im Falle
\[L = 0\]
unmöglich, da für alle $n \geq 32^6k^6$
\[\frac{1}{2}n^{\frac{1}{6}} \geq 16k\]
ist. Also ist
\[L \neq 0,\]
was zu beweisen war.

Übrigens ergibt sich gleichzeitig sogar
\[L > 0;\]
aber das ist nunmehr nichts Neues; denn für $s > 1$ ist
\[\begin{aligned} L(s) &= \prod\limits_{p} \frac{1}{1 - \frac{\chi(p)}{p^s}} \\ &> 0, \end{aligned}\]
\Pg{433}so daß von vornherein aus Stetigkeitsgründen nur die Fälle
\[L = 0\]
und
\[L > 0\]
denkbar gewesen wären.

II. Die zweite Beweisanordnung geht von \FR{106-5}{(5)} ab so weiter. Es sei $x$ stetig veränderlich. Nach \FR{106-4}{(4)} ist
\[\sum\limits_{n=1}^{x} \chi(n) = O(1),\]
nach \FR{106-5}{(5)}
\[\sum\limits_{n=x}^{\infty} \frac{\chi(n)}{n} = O\left( \frac{1}{x} \right);\]
außerdem ist, da
\[\sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s}\]
für $s > 0$ konvergiert,
\[\sum\limits_{n=1}^{x} \frac{\chi(n)}{\sqrt{n}} = O(1)\]
und
\[\begin{aligned} \sum\limits_{n=x}^{\infty} \frac{\chi(n)}{\sqrt{n}} &= \sum\limits_{n=x}^{\infty} \frac{S(n) - S(n-1)}{\sqrt{n}} \\ &= \sum\limits_{n=x}^{\infty} S(n) \left( \frac{1}{\sqrt{n}} - \frac{1}{\sqrt{n+1}} \right) - \frac{S(x-1)}{\sqrt{[x]}} \\ &= O \sum\limits_{n=x}^{\infty} \left( \frac{1}{\sqrt{n}} - \frac{1}{\sqrt{n+1}} \right) + O\left( \frac{1}{\sqrt{x}} \right) \\ &= O\left( \frac{1}{\sqrt{x}} \right). \end{aligned}\]
Ferner ist nach der allgemeinen Betrachtung von \Go{\Here-s-27}{§~27}
\[\sum\limits_{n=1}^{x} \frac{1}{\sqrt{n}} = 2\sqrt{x} + B + O\left( \frac{1}{\sqrt{x}} \right),\]
wo $B$ eine Konstante ist\footnote{Dies folgt auch unmittelbar aus
\[\begin{aligned} \sqrt{n} - \sqrt{n-1} &= \sqrt{n} \left( 1 - \left( 1 - \frac{1}{n} \right)^{\frac{1}{2}} \right) \\ &= \frac{1}{2\sqrt{n}} + O\left( \frac{1}{n^{\frac{3}{2}}} \right). \end{aligned}\]
}.

\Pg{434}Ich betrachte nun (an Stelle des $g(n)$ des vorigen Beweises) die Funktion
\[G(x) = \sum\limits_{n=1}^{x} \frac{f(n)}{\sqrt{n}}.\]

Einerseits ist wegen \FR{106-2}{(2)} und \FR{106-3}{(3)}
\[\begin{aligned} G(x) &\geq \sum\limits_{q=1}^{\sqrt{x}} \frac{1}{\sqrt{q^2}} \\ &= \sum\limits_{q=1}^{\sqrt{x}} \frac{1}{q}, \end{aligned}\]
also
\[\lim\limits_{x=\infty} G(x) = +\infty.\]

Andererseits ist
\[\begin{aligned} G(x) &= \sum\limits_{n=1}^{x} \frac{1}{\sqrt{n}} \sum\limits_{d|n} \chi(d) \\ &= \sum\limits_{cd \leq x} \frac{\chi(d)}{\sqrt{cd}} \\ &= \sum\limits_{c=1}^{\sqrt{x}} \frac{1}{\sqrt{c}} \sum\limits_{d=1}^{\frac{x}{c}} \frac{\chi(d)}{\sqrt{d}} + \sum\limits_{d=1}^{\sqrt{x}} \frac{\chi(d)}{\sqrt{d}} \sum\limits_{c=1}^{\frac{x}{d}} \frac{1}{\sqrt{c}} - \sum\limits_{c=1}^{\sqrt{x}} \frac{1}{\sqrt{c}} \sum\limits_{d=1}^{\sqrt{x}} \frac{\chi(d)}{\sqrt{d}} \\ &= \sum\limits_{c=1}^{\sqrt{x}} \frac{1}{\sqrt{c}} \sum\limits_{d=\sqrt{x}+1}^{\frac{x}{c}} \frac{\chi(d)}{\sqrt{d}} + \sum\limits_{d=1}^{\sqrt{x}} \frac{\chi(d)}{\sqrt{d}} \sum\limits_{c=1}^{\frac{x}{d}} \frac{1}{\sqrt{c}} \\ &= O \sum\limits_{c=1}^{\sqrt{x}} \frac{1}{\sqrt{c}} \frac{1}{\sqrt[4]{x}} + \sum\limits_{d=1}^{\sqrt{x}} \frac{\chi(d)}{\sqrt{d}} \left( 2\sqrt{\frac{x}{d}} + B \right) + O \sum\limits_{d=1}^{\sqrt{x}} \frac{1}{\sqrt{d}} \sqrt{\frac{d}{x}} \\ &= O\left( \frac{1}{\sqrt[4]{x}} \sqrt[4]{x} \right) + 2\sqrt{x} \sum\limits_{d=1}^{\sqrt{x}} \frac{\chi(d)}{d} + B \cdot O(1) + O\left( \frac{1}{\sqrt{x}} \sqrt{x} \right) \\ &= 2\sqrt{x} \left( L + O\left( \frac{1}{\sqrt{x}} \right) \right) + O(1) \\ &= 2L\sqrt{x} + O(1). \end{aligned}\]

Daher ist
\[\lim\limits_{x=\infty} (2L\sqrt{x} + O(1)) = \infty\]
\Pg{435}was mit
\[L = 0\]
unverträglich wäre.

Damit ist, wie schon am Schlusse des \Go{\Here-s-103}{§~103} ausgeführt worden ist, der Satz von der arithmetischen Progression bewiesen, und sogar etwas mehr, nämlich
\[\lim_{s=1} \sum\limits_{p \equiv l} \frac{\log p}{p^s} = + \infty,\]
also die Divergenz von
\[\sum\limits_{p \equiv l} \frac{\log p}{p}.\]
Dies ist etwas mehr; denn mit dem Vorhandensein unendlich vieler Primzahlen in der Progression wäre es verträglich, daß
\[\sum\limits_{p \equiv l} \frac{\log p}{p}\]
konvergiert.

\setcounter{footnote}{0}\PaperStart{26}{25. Zusätze und Folgerungen.}
\PartTitle{Fünfundzwanzigstes Kapitel.}{Zusätze und Folgerungen.}

\Sect{107}{§~107.\SourceMark{107}}{Darstellung von $L_{\varkappa}(1)$ in geschlossener Form.}{§ 107. Darstellung von Lϰ(1) in geschlossener Form.}

Es ist nicht uninteressant festzustellen, daß für jeden Charakter zweiter oder dritter Art die Zahl
\[L_{\varkappa}(1) = \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n}\]
sich in geschlossener Form darstellen läßt, d. h. aus klassischen Konstanten und elementaren Funktionen in endlicher Kombination; allerdings läßt sich diesem Ausdruck nicht einmal das Nichtverschwinden ansehen.

Es ist nach dem Abelschen Stetigkeitssatze über Potenzreihen\footnote{„Wenn $\sum\limits_{n=0}^{\infty} a_n$ konvergiert, so ist für zu 1 wachsendes $x$
\[\lim_{x=1} \sum\limits_{n=0}^{\infty} a_n x^n = \sum\limits_{n=0}^{\infty} a_n.\text{“}\]
} für zu 1 wachsendes $x$ \Pg{436}
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n} &= \lim_{x=1} \sum\limits_{n=1}^{\infty} \frac{\chi(n) x^n}{n} \\ &= \lim_{x=1} \int\limits_0^x \sum\limits_{n=1}^{\infty} \chi(n) u^{n-1} du \\ &= \int\limits_0^1 \sum\limits_{n=1}^{\infty} \chi(n) u^{n-1} du \\ &= \int\limits_0^1 \sum\limits_{l=1}^{k} \chi(l) \sum\limits_{m=0}^{\infty} u^{l+mk-1} du \\ &= \int\limits_0^1 \sum\limits_{l=1}^{k} \chi(l) \frac{u^{l-1}}{1 - u^k} du \\ &= \int\limits_0^1 \frac{\sum\limits_{l=1}^{k} \chi(l) u^{l-1}}{1 - u^k} du; \end{aligned}\]
dies Integral einer rationalen Funktion mit Einheitswurzeln als Koeffizienten liefert natürlich einen Ausdruck der behaupteten Art; es hat für uns kein Interesse, denselben aufzuschreiben.

\Sect{108}{§~108.\SourceMark{108}}{Elementarer Beweis des Satzes von der arithmetischen Progression für $l = 1$ und $l = k - 1$.}{§ 108. Elementarer Beweis des Satzes von der arithmetischen Progression für l = 1 und l = k - 1.}

Für $l = 1$ und $l = k - 1$, d. h. bei jedem $k$ für die Progressionen
\[ky + 1\]
und
\[ky' + (k - 1) = ky - 1\]
läßt sich das Vorhandensein unendlich vieler Primzahlen ohne die Dirichletsche Methode der unendlichen Reihen nachweisen.

Es müssen zunächst der Erledigung des Falles $l = 1$ einige ganz einfache Hilfsbetrachtungen über die Wurzeln der Gleichung
\[x^k = 1\]
vorangeschickt werden. In diesem analytischen Werk mag ruhig mit den Wurzeln
\[x = e^{\frac{2 \lambda \pi i}{k}} \qquad (\lambda = 0, 1, \cdots, k - 1)\]
\Pg{437}operiert werden; anderwärts wäre es von Interesse, das Transzendente vom Algebraischen zu trennen. Jede dieser Wurzeln ist so beschaffen, daß unter ihren Potenzen
\[x, x^2, x^3, \cdots\]
zuerst die $n$te den Wert 1 hat, wo $1 \leq n \leq k$ ist; dies $n$ ist die kleinste positive Zahl, für welche
\[k \mid n \lambda,\]
d. h.
\[\frac{k}{(k, \lambda)} \Big| n \frac{\lambda}{(k, \lambda)},\]
also
\[\frac{k}{(k, \lambda)} \Big| n\]
ist; daher ist
\[n = \frac{k}{(k, \lambda)}\]
und jedenfalls
\[n \mid k.\]
Natürlich ist umgekehrt für $n \mid k$ jede $n$te Einheitswurzel auch eine $k$te Einheitswurzel. Im Falle $\lambda = 1$ (und überhaupt für $(k, \lambda) = 1$) ist $n = k$; d. h. mindestens eine Wurzel von
\[x^k = 1\]
gehört zum Exponenten $k$. Wenn zum Exponenten $n$ die Wurzeln $\xi_1, \cdots, \xi_{\nu}$ gehören und
\[(x - \xi_1) \cdots (x - \xi_{\nu}) = F_n(x)\]
gesetzt wird, ist offenbar
\[x^k - 1 = \prod\limits_{n \mid k} F_n(x),\]
also
\[x^k - 1 = F_k(x) G_k(x),\]
wo
\[G_k(x) = \prod\limits_{\substack{n \mid k \\ n < k}} F_n(x)\]
gesetzt ist. Die ganze Funktion ersten oder höheren Grades\footnote{Natürlich hat sie den Grad $\varphi(k)$.} $F_k(x)$ hat ganze rationale Koeffizienten, z. B. weil $G_k(x)$ das kleinste gemeinsame Vielfache mit höchstem Koeffizienten 1 aller Funktionen
\[x^n - 1\]
für $n \mid k$, $n < k$ ist.

\Pg{438}Wenn $x$ eine ganze Zahl und weder $+1$ noch $-1$ ist, so sind wegen
\[F_k(x) G_k(x) \neq 0\]
$F_k(x)$ und $G_k(x)$ ganze, von Null verschiedene Zahlen.

\AtKey{\Here-th-1224}\textbf{Hilfssatz 1:} {\itshape Wenn $n \mid k$, $n < k$ (d. h. $n$ ein echter Teiler von $k$) ist und $x$ eine von $\pm 1$ verschiedene ganze Zahl ist, geht jeder gemeinsame Teiler der beiden Zahlen $\frac{x^k - 1}{x^n - 1}$ und $x^n - 1$ in $k$ auf.\par}

\textbf{Beweis:} Wird
\[\begin{aligned} \frac{k}{n} &= d, \\ x^n - 1 &= y \end{aligned}\]
gesetzt, so ist
\[\begin{aligned} \frac{x^k - 1}{x^n - 1} &= \frac{(y + 1)^d - 1}{y} \\ &= y^{d-1} + \binom{d}{1} y^{d-2} + \cdots + \binom{d}{2} y + d \\ &\equiv d \pmod{y = x^n - 1}, \end{aligned}\]
also
\[\begin{aligned} \left(\frac{x^k - 1}{x^n - 1}, x^n - 1\right) \Big| d, \\ \left(\frac{x^k - 1}{x^n - 1}, x^n - 1\right) \Big| k. \end{aligned}\]

\AtKey{\Here-th-1226}\textbf{Hilfssatz 2:} {\itshape Wenn $x$ eine ganze, von $+1$ und $-1$ verschiedene Zahl ist, so geht jeder gemeinsame Primfaktor von $F_k(x)$ und $G_k(x)$ in $k$ auf.\par}

\textbf{Beweis:} Aus
\[p \mid G_k(x) = \prod\limits_{\substack{n \mid k \\ n < k}} F_n(x)\]
folgt für mindestens einen echten Teiler $n$ von $k$
\[p \mid F_n(x),\]
also
\[p \mid x^n - 1.\]
Andererseits folgt aus
\[p \mid F_k(x)\]
wegen
\[F_k(x) \Big| \frac{x^k - 1}{x^n - 1},\]
daß
\[p \Big| \frac{x^k - 1}{x^n - 1}\]
\Pg{439}ist; nach dem Hilfssatz \Go{\Here-th-1224}{1} ist also
\[p \mid k,\]
womit der Hilfssatz \Go{\Here-th-1226}{2} bewiesen ist.

Nunmehr ergibt sich folgender

\textbf{Beweis des Satzes von der arithmetischen Progression für} $l = 1$: Es sei
\[k > 1\]
gegeben. Aus dem Hilfssatz \Go{\Here-th-1226}{2} folgt, daß für jedes durch $k$ teilbare positive $x$
\[(F_k(x),\ G_k(x)) = 1\]
ist; denn wegen
\[\begin{aligned} F_k(x)\,G_k(x) &= x^k - 1 \\ &\equiv -1 \pmod{k} \end{aligned}\]
enthält gewiß weder $F_k(x)$ noch $G_k(x)$ einen in $k$ aufgehenden Primfaktor. $x$ werde nun als ein solches Multiplum von $k$ gewählt, daß zugleich
\[F_k(x) \neq 1\]
und
\[F_k(x) \neq -1\]
ist; das ist möglich, da jede der beiden Gleichungen
\[F_k(x) = 1\]
und
\[F_k(x) = -1\]
überhaupt nur endlich viele Wurzeln hat. Alsdann enthält $F_k(x)$ mindestens einen Primfaktor $p$; dieser teilt $G_k(x)$ nicht. D. h. für jeden echten Teiler $n$ von $k$ ist
\[x^n - 1 \not\equiv 0 \pmod{p}.\]
$x$ gehört also modulo $p$ zum Exponenten $k$. Nach dem Fermatschen Satz ist daher
\[\begin{gathered} k \mid p - 1, \\ p \equiv 1 \pmod{k}. \end{gathered}\]

Die Progression $ky + 1$ enthält also bei jedem gegebenen $k$ mindestens eine Primzahl $p$. Wendet man dies auf die Progression
\[k'y' + 1 = pky' + 1 \qquad (k' = pk)\]
an, so enthält diese eine Primzahl $p'$, welche eo ipso von $p$ verschieden und auch $\equiv 1 \pmod{k}$ ist. Nunmehr liefert
\[k''y'' + 1 = pp'ky'' + 1 \qquad (k'' = p'k')\]
\Pg{440}eine neue Primzahl $\equiv 1 \pmod{k}$ und so fort. Daher gibt es unendlich viele Primzahlen
\[ky + 1.\]

Dem elementaren Beweise des Satzes von der arithmetischen Progression für $l = k - 1$ mögen auch mehrere Hilfssätze vorangeschickt werden.

\AtKey{\Here-th-1232}\textbf{Hilfssatz 3:} {\itshape Es sei
\[\Phi(x) = c_0 x^n + \cdots + c_n\]
eine ganze ganzzahlige Funktion. Es möge die Gleichung
\[\Phi(x) = 0\]
mindestens eine reelle Wurzel von ungerader Vielfachheit haben. Dann hat die Form $\Phi$ unendlich viele \Example{108}Primteiler
\[4y - 1,\]
d. h. für unendlich viele Primzahlen
\[p \equiv -1 \pmod{4}\]
hat die Kongruenz
\[\Phi(x) \equiv 0 \pmod{p}\]
eine ganzzahlige Lösung.\par}

\textbf{Beweis:} Ohne Beschränkung der Allgemeinheit darf
\[c_0 > 0\]
angenommen werden. Nach Voraussetzung ist $\Phi(x)$ für reelle $x$ negativer Werte fähig, also auch für rationale $x$. Es gibt daher ein Paar ganzer Zahlen $r$, $R$, wo
\[R > 0\]
ist, derart, daß
\[\Phi\left(\frac{r}{R}\right) < 0\]
ist, also
\[\begin{aligned} R^n\,\Phi\left(\frac{r}{R}\right) &= c_0 r^n + c_1 R r^{n-1} + \cdots + c_n R^n \\ &< 0. \end{aligned}\]
Die ganze ganzzahlige Funktion von $x$
\[\Psi(x) = c_0 x^n + c_1 R x^{n-1} + \cdots + c_n R^n\]
ist also für $x = r$ negativ:
\[\Psi(r) < 0.\]
\Pg{441}Wir führen noch die Funktion von $x$
\[\begin{aligned} H(x) &= \frac{\Psi(-\Psi(r)x + r)}{-\Psi(r)} \\ &= H_0 x^n + H_1 x^{n-1} + \cdots + H_n \end{aligned}\]
ein, deren Koeffizienten ganze rationale Zahlen sind und den Bedingungen
\[\begin{aligned} H_0 &= c_0(-\Psi(r))^{n-1} \\ &> 0, \\ H_n &= -1 \end{aligned}\]
genügen.

Jeder Primteiler der Form $H$ ist auch ein Primteiler der Form $\Psi$ (natürlich nicht notwendig für dasselbe $x$). Denn
\[p \mid H(x)\]
liefert
\[p \mid -H(x)\,\Psi(r) = \Psi(-\Psi(r)x + r).\]

Andererseits folgt aus
\[\begin{aligned} \Psi(xR) &= c_0(xR)^n + c_1 R(xR)^{n-1} + \cdots + c_n R^n \\ &= R^n(c_0 x^n + c_1 x^{n-1} + \cdots + c_n) \\ &= R^n\,\Phi(x), \end{aligned}\]
daß jeder in $R$ nicht aufgehende Primteiler der Form $\Psi$ auch Primteiler der Form $\Phi$ ist. Denn aus
\[\begin{gathered} \Psi(x_1) \equiv 0 \pmod{p}, \\ (p, R) = 1 \end{gathered}\]
folgt, da $x_2$ gemäß
\[x_2 R \equiv x_1 \pmod{p}\]
bestimmbar ist,
\[\begin{aligned} \Psi(x_2 R) &\equiv 0 \pmod{p}, \\ R^n\,\Phi(x_2) &\equiv 0 \pmod{p}, \\ \Phi(x_2) &\equiv 0 \pmod{p}. \end{aligned}\]

Daher sind alle Primteiler der Form $H$, welche nicht in $R$ aufgehen, Primteiler der Form $\Phi$.

Nun ist für jedes ganzzahlige $T > 0$
\[\begin{aligned} H(4T) &\equiv H_n \pmod{4T} \\ &\equiv -1 \pmod{4T}, \end{aligned}\]
also $H(4T)$ durch eine Primzahl $4y - 1$ teilbar, da jede Zahl $4m - 1$ mindestens eine solche Primzahl enthält. Die Form $H$ enthält also unendlich viele Primteiler $4y - 1$; denn, wenn die Existenz von
\[p_1, \cdots, p_\varrho\]
\Pg{442}schon feststeht, nehme man $T$ durch diese $\varrho$ Primzahlen teilbar an; dann enthält $H(4T)$ gewiß einen neuen Primfaktor $4y - 1$.

Da nun nach dem Obigen alle Primteiler der Form $H$ bis auf endlich viele auch Primteiler der Form $\Phi$ sind, gibt es unendlich viele Primteiler $4y - 1$ der Form $\Phi$, und der Hilfssatz \Go{\Here-th-1232}{3} ist bewiesen.

Es mögen nun für jedes positive ganzzahlige $m$ zwei ganze ganzzahlige Funktionen $U_m(x)$ und $V_m(x)$ durch die Gleichung
\[(x + i)^m = U_m(x) + i\,V_m(x)\]
erklärt werden, so daß
\[\begin{aligned} U_m(x) &= \frac{(x + i)^m + (x - i)^m}{2}, \\ V_m(x) &= \frac{(x + i)^m - (x - i)^m}{2i} \end{aligned}\]
ist. Dann gelten folgende Sätze.

\AtKey{\Here-th-1240}\textbf{Hilfssatz 4:} {\itshape Wenn $m \mid q$ ist, ist jeder Primteiler der Form $V_m$ ein Primteiler der Form $V_q$, und zwar für dasselbe $x$.\par}

\textbf{Beweis:} Es ist, wenn
\[\frac{q}{m} = d\]
gesetzt wird,
\[\begin{aligned} U_q(x) + i\,V_q(x) &= (x + i)^q \\ &= ((x + i)^m)^d \\ &= (U_m(x) + i\,V_m(x))^d, \end{aligned}\]
also
\[V_q(x) = V_m(x)\left(\binom{d}{1}(U_m(x))^{d-1} - \binom{d}{3}(U_m(x))^{d-3}(V_m(x))^2 + \cdots\right),\]
folglich die Funktion $V_q(x)$ durch die Funktion $V_m(x)$ teilbar und für jedes $x$ die Zahl $V_q(x)$ ein Multiplum der Zahl $V_m(x)$.

\AtKey{\Here-th-1242}\textbf{Hilfssatz 5:} {\itshape Wenn eine Primzahl
\[p \equiv -1 \pmod{4}\]
ist, so kann sie nicht für dasselbe $x$ in $U_m(x)$ und $V_m(x)$ aufgehen.\par}

\textbf{Beweis:} Aus
\[\begin{aligned}{}&p \mid U_m(x), \\ &p \mid V_m(x) \end{aligned}\]
würde folgen:
\[\begin{aligned}{}&p \mid (U_m(x))^2 + (V_m(x))^2, \\ &p \mid (x^2 + 1)^m, \\ &p \mid x^2 + 1, \end{aligned}\]
\Pg{443}was mit
\[p \equiv -1 \pmod{4}\]
unverträglich ist.

\AtKey{\Here-th-1244}\textbf{Hilfssatz 6:} {\itshape Wenn eine Primzahl
\[p \equiv -1 \pmod{4}\]
so beschaffen ist, daß sie für dasselbe $x$ in $V_n(x)$ und in $\frac{V_k(x)}{V_n(x)}$ aufgeht, wo $n$ ein echter Teiler von $k$ ist, so ist
\[p \mid k.\]
\par}

\textbf{Beweis:} Wenn
\[\frac{k}{n} = d\]
gesetzt wird, ist nach dem Obigen
\[\frac{V_k(x)}{V_n(x)} = d(U_n(x))^{d-1} - \binom{d}{3}(U_n(x))^{d-3}(V_n(x))^2 + \cdots\]
Aus den Voraussetzungen
\[p \mid V_n(x)\]
und
\[p \left| \frac{V_k(x)}{V_n(x)} \right.\]
folgt also
\[p \mid d(U_n(x))^{d-1}.\]
Nach dem Hilfssatz \Go{\Here-th-1242}{5} ist wegen der Annahme
\[\begin{gathered} p \equiv -1 \pmod{4} \\ U_n(x) \not\equiv 0 \pmod{p}, \end{gathered}\]
also
\[\begin{gathered} p \mid d, \\ p \mid k. \end{gathered}\]

\AtKey{\Here-th-1246}\textbf{Hilfssatz 7:} {\itshape Es sei die Primzahl
\[p \equiv -1 \pmod{4}.\]
Dann ist für jedes $x$
\[V_{p+1}(x) \equiv 0 \pmod{p}.\]
\par}

\textbf{Beweis:} Es ist
\[\begin{aligned} V_{p+1}(x) &= \frac{(x+i)^{p+1} - (x-i)^{p+1}}{2i} \\ &= \binom{p+1}{1}x^p - \binom{p+1}{3}x^{p-2} + \cdots - \binom{p+1}{p}x, \end{aligned}\]
\Pg{444}also, da alle dazwischenliegenden Binomialkoeffizienten durch $p$ teilbar sind,
\[\begin{aligned} V_{p+1}(x) &\equiv \binom{p+1}{1}x^p - \binom{p+1}{p}x & &\pmod{p} \\ &\equiv (p+1)x^p - (p+1)x & &\pmod{p} \\ &\equiv x^p - x & &\pmod{p} \\ &\equiv 0 & &\pmod{p}. \end{aligned}\]

\AtKey{\Here-th-1248}\textbf{Hilfssatz 8:} {\itshape Es sei die Primzahl
\[p \equiv -1 \pmod{4}\]
so beschaffen, daß sie für ein bestimmtes $x$ zwar in $V_k(x)$ aufgeht, aber in jedem $V_n(x)$, wo $n$ irgend ein echter Teiler von $k$ ist, nicht aufgeht. Dann ist
\[p \equiv -1 \pmod{k}.\]
\par}

\textbf{Beweis:} Es werde
\[(p+1, k) = n\]
gesetzt. Dann ist
\[n \mid k.\]
Zwei positive ganze Zahlen $u$ und $v$ sind so bestimmbar, daß
\[u(p+1) - vk = n,\]
d. h.
\[n + vk = u(p+1)\]
ist. Nun ist
\[\begin{aligned} (U_n(x) + iV_n(x))(U_{vk}(x) + iV_{vk}(x)) &= (x+i)^n(x+i)^{vk} \\ &= (x+i)^{n+vk} \\ &= (x+i)^{u(p+1)} \\ &= U_{u(p+1)}(x) + iV_{u(p+1)}(x), \end{aligned}\]
also
\FA{108-1}\[U_n(x)V_{vk}(x) + V_n(x)U_{vk}(x) = V_{u(p+1)}(x). \tag{1}\]
Nach dem Hilfssatz \Go{\Here-th-1246}{7} ist
\[p \mid V_{p+1}(x),\]
nach dem Hilfssatz \Go{\Here-th-1240}{4} infolgedessen
\[p \mid V_{u(p+1)}(x).\]
Wegen der Voraussetzung
\[p \mid V_k(x)\]
ist nach Hilfssatz \Go{\Here-th-1240}{4}
\[p \mid V_{vk}(x),\]
nach Hilfssatz \Go{\Here-th-1242}{5}
\[U_{vk}(x) \not\equiv 0 \pmod{p}.\]
\Pg{445}Aus \FR{108-1}{(1)} folgt daher
\[\begin{gathered} p \mid V_n(x)U_{vk}(x), \\ p \mid V_n(x). \end{gathered}\]
Da dies nach Voraussetzung für keinen echten Teiler $n$ von $k$ zutreffen soll, ist
\[\begin{gathered} n = k, \\ (p+1, k) = k, \\ k \mid p+1, \\ p \equiv -1 \pmod{k}, \end{gathered}\]
wie behauptet.

Daraus ergibt sich folgender

\textbf{Beweis des Satzes von der arithmetischen Progression für} $l = k - 1$: Es bezeichne $W_k(x)$ das kleinste gemeinsame Vielfache der Funktionen $V_n(x)$ für alle echten Teiler $n$ von $k$, der Eindeutigkeit wegen dasjenige mit ganzzahligen teilerfremden Koeffizienten, von denen der höchste positiv ist. Es werde die ganze Funktion
\[\Phi(x) = c\frac{V_k(x)}{W_k(x)}\]
betrachtet, wo die von $0$ verschiedene Konstante $c$ so bestimmt ist, daß $\Phi(x)$ ganzzahlige Koeffizienten hat. Die Gleichung
\[V_m(x) = 0\]
besagt
\[\begin{aligned} (x+i)^m - (x-i)^m &= 0, \\ \left(\frac{x+i}{x-i}\right)^m &= 1. \end{aligned}\]
Daher hat die Gleichung
\[\Phi(x) = 0\]
zu Wurzeln diejenigen $x$, welche durch
\[\begin{aligned} \frac{x+i}{x-i} &= \varrho, \\ x &= i\frac{\varrho+1}{\varrho-1} \end{aligned}\]
bei primitiver $k$ter Einheitswurzel $\varrho$ bestimmt sind; sie hat daher mindestens eine reelle einfache Wurzel (sogar nur solche)\footnote{Die genaue Anzahl ist $\varphi(k)$.}. Nach dem Hilfssatz \Go{\Here-th-1232}{3} hat also die Form $\Phi$ unendlich viele Primteiler
\[p \equiv -1 \pmod{4}.\]
\Pg{446}Diese sind, wenn $n$ irgend einen echten Teiler von $k$ bezeichnet, wegen
\[\Phi(x)\frac{W_k(x)}{V_n(x)} = c\frac{V_k(x)}{V_n(x)}\]
bis auf endlich viele auch Teiler der Form $\frac{V_k}{V_n}$ für dasselbe $x$. Nach dem Hilfssatz \Go{\Here-th-1244}{6} können nur endlich viele dieser Primzahlen für dasselbe $x$ in $V_n(x)$ aufgehen. Die Form $V_k$ besitzt also unendlich viele Primteiler $p \equiv -1 \pmod{4}$, die für dasselbe $x$ in keinem $V_n(x)$ aufgehen. Diese Primzahlen $p$ genügen nach Hilfssatz \Go{\Here-th-1248}{8} sämtlich der Kongruenz
\[p \equiv -1 \pmod{k}.\]
Daher gibt es unendlich viele Primzahlen
\[ky - 1.\]

Offenbar liefern diese elementaren Methoden zwar das Vorhandensein von unendlich vielen Primzahlen $ky + 1$ und $ky - 1$, aber nicht die im vorigen Kapitel bewiesene Divergenz von
\[\sum\limits_{p \equiv 1 \pmod{k}} \frac{\log p}{p}\]
und
\[\sum\limits_{p \equiv -1 \pmod{k}} \frac{\log p}{p}.\]

\Sect{109}{§~109.\SourceMark{109}}{Über die Reihe $\sum\limits_{p} \frac{\chi(p)}{p}$.}{§ 109. Über die Reihe Σ χ(p)/p.}

\textbf{Satz:} {\itshape Für jeden vom Hauptcharakter verschiedenen \Example{23}Charakter modulo $k$ konvergiert die Reihe
\[\sum\limits_{p} \frac{\chi(p)}{p}.\]
\par}

Man muß sich vor folgender Begründung hüten, auf welche mancher Autor hereingefallen ist und die im Falle ihrer Berechtigung die ganze Primzahltheorie in wenige Schlüsse zusammenziehen würde. Für $s > 1$ ist das zugehörige
\[\begin{aligned} L(s) &= e^{\sum\limits_{p,m} \frac{\chi(p^m)}{m p^{ms}}} \\ &= e^{\sum\limits_{p} \frac{\chi(p)}{p^s} + \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{\chi(p^m)}{m p^{ms}}}; \end{aligned}\]
\Pg{447}also sei wegen der Existenz von
\[\lim_{s=1} \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{\chi(p^m)}{m\,p^{ms}} = \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{\chi(p^m)}{m\,p^m}\]
und wegen
\[\begin{gathered} L(1) \neq 0 \\ \sum\limits_{p} \frac{\chi(p)}{p} \end{gathered}\]
konvergent. In Wahrheit darf man natürlich nur schließen: Es ist
\[\begin{aligned} \lim_{s=1} \sum\limits_{p,m} \frac{\chi(p^m)}{m\,p^{ms}} &= \lim_{s=1} \int\limits_{\infty}^{s} \frac{L'(u)}{L(u)}\,du \\ &= \int\limits_{\infty}^{1} \frac{L'(u)}{L(u)}\,du \end{aligned}\]
vorhanden, also der Grenzwert
\[\lim_{s=1} \sum\limits_{p} \frac{\chi(p)}{p^s}\]
vorhanden und, \textbf{falls}
\[\sum\limits_{p} \frac{\chi(p)}{p}\]
\textbf{konvergiert,} diese Summe gleich jenem Grenzwert.

\textbf{Beweis:} Es ist für $s > 1$
\[\begin{gathered} -L'(s) = -\frac{L'(s)}{L(s)}\,L(s), \\ \sum\limits_{n=1}^{\infty} \frac{\chi(n)\log n}{n^s} = \sum\limits_{p,m} \frac{\chi(p^m)\log p}{p^{ms}} \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s}, \end{gathered}\]
d. h. nach dem Eindeutigkeitssatz\footnote{Er war für Reihen mit reellen Koeffizienten in \Go{\Here-s-35}{§~35} bewiesen und gilt infolgedessen auch für Reihen mit komplexen Koeffizienten.} (wie auch ohne Einführung der Dirichletschen Reihen direkt verifiziert werden kann)
\[\begin{aligned} \sum\limits_{n=1}^{x} \frac{\chi(n)\log n}{n} &= \sum\limits_{p^m n \leq x} \frac{\chi(p^m)\log p\;\chi(n)}{p^m n} \\ &= \sum\limits_{p^m \leq x} \frac{\chi(p^m)\log p}{p^m} \sum\limits_{n=1}^{\frac{x}{p^m}} \frac{\chi(n)}{n}, \end{aligned}\]
\Pg{448}also wegen
\[\begin{aligned} \sum\limits_{n=1}^{x} \frac{\chi(n)}{n} &= L + O\left(\frac{1}{x}\right) \\ \sum\limits_{n=1}^{x} \frac{\chi(n)\log n}{n} &= L \sum\limits_{p^m \leq x} \frac{\chi(p^m)\log p}{p^m} + O \sum\limits_{p^m \leq x} \frac{\log p}{p^m}\,\frac{p^m}{x} \\ &= L \sum\limits_{p^m \leq x} \frac{\chi(p^m)\log p}{p^m} + O\left(\frac{1}{x} \sum\limits_{p^m \leq x} \log p\right), \end{aligned}\]
folglich wegen
\[\begin{aligned} \psi(x) &= O(x) \\ \sum\limits_{n=1}^{x} \frac{\chi(n)\log n}{n} &= L \sum\limits_{p^m \leq x} \frac{\chi(p^m)\log p}{p^m} + O\left(\frac{1}{x}\,\psi(x)\right) \\ &= L \sum\limits_{p \leq x} \frac{\chi(p)\log p}{p} + L \sum\limits_{\substack{p^m \leq x \\ m \geq 2}} \frac{\chi(p^m)\log p}{p^m} + O(1) \\ &= L \sum\limits_{p \leq x} \frac{\chi(p)\log p}{p} + O(1). \end{aligned}\]
Nun ist
\[\sum\limits_{n=1}^{x} \frac{\chi(n)\log n}{n} = O(1);\]
also folgt
\[L \sum\limits_{p \leq x} \frac{\chi(p)\log p}{p} = O(1).\]
Wegen
\[L \neq 0\]
ist daher
\[\sum\limits_{p \leq x} \frac{\chi(p)\log p}{p} = O(1);\]
folglich ist nach dem allgemeinen Reihensatz im \Go{\Here-s-30}{§~30}
\[\sum\limits_{p} \frac{\chi(p)}{p}\]
konvergent und natürlich genauer
\[\sum\limits_{p \leq x} \frac{\chi(p)}{p} = \sum\limits_{p} \frac{\chi(p)}{p} + O\left(\frac{1}{\log x}\right).\]

Insbesondere konvergiert also die Reihe ($k = 4$)
\[-\frac{1}{3} + \frac{1}{5} - \frac{1}{7} - \frac{1}{11} + \frac{1}{13} + \frac{1}{17} - \cdots.\]

\Pg{449}Jetzt darf man weiterschließen:
\[\sum\limits_{p} \frac{\chi(p)}{p} = \lim_{s=1} \sum\limits_{p} \frac{\chi(p)}{p^s},\]
also wegen
\[\begin{aligned} \sum\limits_{p} \sum\limits_{m=2}^{\infty} \frac{\chi(p^m)}{m\,p^m} &= \lim_{s=1} \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{\chi(p^m)}{m\,p^{ms}} \\ \sum\limits_{p} \sum\limits_{m=1}^{\infty} \frac{\chi(p^m)}{m\,p^m} &= \lim_{s=1} \sum\limits_{p,m} \frac{\chi(p^m)}{m\,p^{ms}}, \\ e^{\sum\limits_{p} \sum\limits_{m=1}^{\infty} \frac{\chi(p^m)}{m\,p^m}} &= \lim_{s=1} e^{\sum\limits_{p,m} \frac{\chi(p^m)}{m\,p^{ms}}} \\ &= \lim_{s=1} L(s) \\ &= L(1), \\ L(1) &= \prod\limits_{p} e^{\sum\limits_{m=1}^{\infty} \frac{\chi(p^m)}{m\,p^m}} \\ &= \prod\limits_{p} \frac{1}{1 - \frac{\chi(p)}{p}}, \end{aligned}\]
wie schon in \Go{\Here-s-103}{§~103} angekündigt war.

Insbesondere ($k = 4$) ist also
\[\begin{aligned} \frac{1}{1 + \frac{1}{3}}\,\frac{1}{1 - \frac{1}{5}}\,\frac{1}{1 + \frac{1}{7}}\,\frac{1}{1 + \frac{1}{11}} \cdots &= 1 - \frac{1}{3} + \frac{1}{5} - \frac{1}{7} + \frac{1}{9} - \cdots \\ &= \frac{\pi}{4} \end{aligned}\]

\Sect{110}{§~110.\SourceMark{110}}{Über die Summen $\sum\limits_{\substack{p \equiv l \\ p \leq x}} \frac{\log p}{p}$ und $\sum\limits_{\substack{p \equiv l \\ p \leq x}} \frac{1}{p}$.}{§ 110. Über die Summen Σ log p/p und Σ 1/p.}

Wir fanden im \Go{\Here-s-109}{vorigen Paragraphen} für jeden \Example{89}Nicht-Hauptcharakter
\[\sum\limits_{p \leq x} \frac{\chi_{\varkappa}(p)\log p}{p} = O(1).\]
\Pg{450}Nach \Go{\Here-s-26}{§~26} ist für den Hauptcharakter
\[\begin{aligned} \sum\limits_{p \leq x} \frac{\chi_1(p)\log p}{p} &= \sum\limits_{p \leq x} \frac{\log p}{p} - \sum\limits_{p | k} \frac{\log p}{p} + o(1) \\ &= \log x + O(1). \end{aligned}\]
Durch Multiplikation mit $\frac{1}{\chi_{\varkappa}(l)}$ und Addition über alle Charaktere ($\varkappa = 1, \cdots, h$) ergibt sich also, da für
\[\begin{gathered} bl \equiv 1 \pmod{k} \\ \frac{1}{\chi_{\varkappa}(l)} = \chi_{\varkappa}(b) \end{gathered}\]
ist,
\[\begin{aligned} \sum\limits_{\varkappa=1}^{h} \frac{1}{\chi_{\varkappa}(l)} \sum\limits_{p \leq x} \frac{\chi_{\varkappa}(p)\log p}{p} &= \log x + O(1), \\ \sum\limits_{p \leq x} \frac{\log p}{p} \sum\limits_{\varkappa=1}^{h} \frac{\chi_{\varkappa}(p)}{\chi_{\varkappa}(l)} &= \log x + O(1), \\ h \sum\limits_{\substack{p \equiv l \\ p \leq x}} \frac{\log p}{p} &= \log x + O(1), \\ \sum\limits_{\substack{p \equiv l \\ p \leq x}} \frac{\log p}{p} &= \frac{1}{h} \log x + O(1). \end{aligned}\]

Ebenso folgt aus der im \Go{\Here-s-109}{vorigen Paragraphen} bewiesenen Relation
\[\sum\limits_{p \leq x} \frac{\chi_{\varkappa}(p)}{p} = A_{\varkappa} + O\left(\frac{1}{\log x}\right) \qquad (\varkappa = 2, \cdots, h)\]
nebst der in \Go{\Here-s-28}{§~28} bewiesenen Formel
\[\sum\limits_{p \leq x} \frac{1}{p} = \log\log x + B + O\left(\frac{1}{\log x}\right),\]
da letztere
\[\sum\limits_{p \leq x} \frac{\chi_1(p)}{p} = \log\log x + A_1 + O\left(\frac{1}{\log x}\right)\]
lehrt,
\[\begin{aligned} \sum\limits_{\varkappa=1}^{h} \frac{1}{\chi_{\varkappa}(l)} \sum\limits_{p \leq x} \frac{\chi_{\varkappa}(p)}{p} &= \log\log x + \sum\limits_{\varkappa=1}^{h} \frac{A_{\varkappa}}{\chi_{\varkappa}(l)} + O\left(\frac{1}{\log x}\right), \\ \sum\limits_{\substack{p \equiv l \\ p \leq x}} \frac{1}{p} &= \frac{1}{h} \log\log x + A + O\left(\frac{1}{\log x}\right). \end{aligned}\]

\setcounter{footnote}{0}\PaperStart{27}{26. Über die Anzahl der Primzahlen bis x in der Progression.}
\PartTitle{\Pg{451}Sechsundzwanzigstes Kapitel.}{Über die Anzahl der Primzahlen bis $x$ in der Progression.}

\Sect{111}{§~111.\SourceMark{111}}{Über die Unbestimmtheitsgrenzen von $\frac{\Theta(x)}{x}$ und $\frac{\Pi(x)\log x}{x}$.}{§ 111. Über die Unbestimmtheitsgrenzen von Θ(x)/x und Π(x)log x/x.}

Es werde
\[\Theta(x) = \sum\limits_{\substack{p \equiv l \\ p \leq x}} \log p\]
und
\[\Pi(x) = \sum\limits_{\substack{p \equiv l \\ p \leq x}} 1\]
gesetzt; $\Pi(x)$ ist also die Anzahl der Primzahlen bis $x$ in der Progression, $\Theta(x)$ die Summe ihrer Logarithmen.

Aus der Identität \FR{103-4}{(4)} des \Go{\Here-s-103}{§~103}
\[-\sum\limits_{\varkappa=1}^{h} \frac{1}{\chi_\varkappa(l)} \frac{L'_\varkappa(s)}{L_\varkappa(s)} = h \sum\limits_{p^m \equiv l} \frac{\log p}{p^{ms}}\]
folgt, da wegen
\[\begin{gathered} -\frac{L'_1(s)}{L_1(s)} = -\frac{\zeta'(s)}{\zeta(s)} - \sum\limits_{p \mid k} \frac{\log p}{p^s - 1} \\ \lim\limits_{s=1} (s-1) \frac{L'_1(s)}{L_1(s)} = -1 \end{gathered}\]
und wegen
\[L_\varkappa(1) \neq 0 \qquad (\varkappa = 2, \cdots, h)\]
für $\varkappa = 2, \cdots, h$
\[\begin{aligned} \lim\limits_{s=1} (s-1) \frac{L'_\varkappa(s)}{L_\varkappa(s)} &= 0 \cdot \frac{L'_\varkappa(1)}{L_\varkappa(1)} \\ &= 0 \end{aligned}\]
ist,
\[\begin{gathered} \lim\limits_{s=1} (s-1) \sum\limits_{p^m \equiv l} \frac{\log p}{p^{ms}} = \frac{1}{h}, \\ \lim\limits_{s=1} (s-1) \sum\limits_{p \equiv l} \frac{\log p}{p^s} = \frac{1}{h}. \end{gathered}\]
Daher ist nach dem zweiten Satz des \Go{\Here-s-31}{§~31}
\[\begin{gathered} \liminf\limits_{x=\infty} \frac{\Theta(x)}{x} \leq \frac{1}{h}, \\ \limsup\limits_{x=\infty} \frac{\Theta(x)}{x} \geq \frac{1}{h}, \end{gathered}\]
\Pg{452}also
\[\lim\limits_{x=\infty} \frac{\Theta(x)}{x}\]
entweder nicht vorhanden oder $= \frac{1}{h}$.

Außerdem ist natürlich wegen
\[\begin{gathered} \Theta(x) \leq \vartheta(x) \\ \limsup\limits_{x=\infty} \frac{\Theta(x)}{x} < \infty. \end{gathered}\]

Ferner sieht man wörtlich wie in \Go{\Here-s-19}{§~19} durch die damalige partielle Summation, bei der ja die Definition der Zahlen $p$ nicht benutzt wurde, daß
\[\frac{\Pi(x)\log x}{x} - \frac{\Theta(x)}{x} = O\left(\frac{1}{\log x}\right)\]
ist; daher ist
\[\begin{gathered} \liminf\limits_{x=\infty} \frac{\Pi(x)}{\frac{x}{\log x}} = \liminf\limits_{x=\infty} \frac{\Theta(x)}{x}, \\ \limsup\limits_{x=\infty} \frac{\Pi(x)}{\frac{x}{\log x}} = \limsup\limits_{x=\infty} \frac{\Theta(x)}{x}, \\ \liminf\limits_{x=\infty} \frac{\Pi(x)}{\frac{x}{\log x}} \leq \frac{1}{h} \leq \limsup\limits_{x=\infty} \frac{\Pi(x)}{\frac{x}{\log x}} < \infty. \end{gathered}\]

\Sect{112}{§~112.\SourceMark{112}}{Benutzung einer anderen Identität.}{§ 112. Benutzung einer anderen Identität.}

Dies Ergebnis, daß die Unbestimmtheitsgrenzen von
\[\frac{\Pi(x)\log x}{x}\]
den Wert $\frac{1}{h}$ einschließen, folgt auch direkt aus der für $s > 1$ gültigen Identität
\[\begin{aligned} \sum\limits_{\varkappa=1}^{h} \frac{1}{\chi_\varkappa(l)} \log L_\varkappa(s) &= \sum\limits_{\varkappa=1}^{h} \frac{1}{\chi_\varkappa(l)} \sum\limits_{p,m} \frac{\chi_\varkappa(p^m)}{m p^{ms}} \\ &= h \sum\limits_{p^m \equiv l} \frac{1}{m p^{ms}}, \end{aligned}\]
wo $\log L_\varkappa(s)$ die eindeutig definierte Reihe
\[\sum\limits_{p,m} \frac{\chi_\varkappa(p^m)}{m p^{ms}}\]
\Pg{453}bezeichnet. Denn für $\varkappa = 2, \cdots, h$ existiert bei zu 1 abnehmendem $s$
\[\lim\limits_{s=1} \log L_\varkappa(s) = \int\limits_{\infty}^{1} \frac{L'_\varkappa(s)}{L_\varkappa(s)} \, ds;\]
für $\varkappa = 1$ ist nach \Go{\Here-s-36}{§~36}
\[\begin{aligned} \lim\limits_{s=1} \frac{\log L_\varkappa(s)}{\log \frac{1}{s-1}} &= \lim\limits_{s=1} \frac{\sum\limits_{p} \frac{1}{p^s}}{\log \frac{1}{s-1}} \\ &= 1, \end{aligned}\]
so daß
\[\begin{gathered} \lim\limits_{s=1} \frac{\sum\limits_{p^m \equiv l} \frac{1}{m p^{ms}}}{\log \frac{1}{s-1}} = \frac{1}{h}, \\ \lim\limits_{s=1} \frac{\sum\limits_{p \equiv l} \frac{1}{p^s}}{\log \frac{1}{s-1}} = \frac{1}{h} \end{gathered}\]
ist, woraus die Behauptung nach dem dritten Satz des \Go{\Here-s-31}{§~31} folgt.

\Sect{113}{§~113.\SourceMark{113}}{Beweis, daß für $k = 4$ die untere Unbestimmtheitsgrenze positiv ist.}{§ 113. Beweis, daß für k = 4 die untere Unbestimmtheitsgrenze positiv ist.}

Aus \Go{\Here-s-18}{§~18} ist erinnerlich, daß der Nachweis von
\[\liminf\limits_{x=\infty} \frac{\vartheta(x)}{x} > 0\]
ganz besondere Kunstgriffe erforderte. Analog zu damals soll wenigstens für $k = 4$ (in den beiden Fällen $l = 1$ und $l = 3$) hier der entsprechende Nachweis von
\[\liminf\limits_{x=\infty} \frac{\Theta(x)}{x} > 0,\]
d. h. von
\[\liminf\limits_{x=\infty} \frac{\Pi(x)}{\frac{x}{\log x}} > 0\]
geführt werden.

\Pg{454}Um die Fälle $4y + 1$ und $4y + 3$ zu unterscheiden (welche gleichzeitig behandelt werden müssen), werde gesetzt:
\[\begin{aligned} \sum\limits_{\substack{p \equiv 1 \\ p \leq x}} \log p &= \Theta_1(x), \\ \sum\limits_{\substack{p \equiv 3 \\ p \leq x}} \log p &= \Theta_2(x), \end{aligned}\]
ferner
\[\begin{aligned} \sum\limits_{3 \leq p \leq x} \log p &= \Theta_1(x) + \Theta_2(x) \\ &= \Omega(x), \\ \sum\limits_{q=1}^{\infty} \Omega(\sqrt[q]{x}) &= \Phi(x) \end{aligned}\]
und
\[\begin{aligned} \Phi(\sqrt{x}) + \sum\limits_{q=1}^{\infty} \Theta_1(\sqrt[2q-1]{x}) &= \Theta_1(x) + \left(\Theta_1(\sqrt{x}) + \Theta_2(\sqrt{x})\right) + \Theta_1(\sqrt[3]{x}) \\ &\quad + \left(\Theta_1(\sqrt[4]{x}) + \Theta_2(\sqrt[4]{x})\right) + \cdots \\ &= \Psi_1(x), \\ \sum\limits_{q=1}^{\infty} \Theta_2(\sqrt[2q-1]{x}) &= \Theta_2(x) + \Theta_2(\sqrt[3]{x}) + \cdots \\ &= \Psi_2(x); \end{aligned}\]
dann sind die beiden Behauptungen wegen
\[\begin{aligned} \Psi_1(x) &= \Theta_1(x) + o(x), \\ \Psi_2(x) &= \Theta_2(x) + o(x) \end{aligned}\]
mit
\[\begin{gathered} \liminf\limits_{x=\infty} \frac{\Psi_1(x)}{x} > 0, \\ \liminf\limits_{x=\infty} \frac{\Psi_2(x)}{x} > 0 \end{gathered}\]
identisch.

Die Definitionsgleichungen ergeben, wenn $\chi(n)$ den Nicht-Hauptcharakter modulo 4 bezeichnet,
\[\begin{aligned}{}&\sum\limits_{p^m \leq x} \chi(p^m) \log p = \sum\limits_{p \leq x} \chi(p) \log p + \sum\limits_{p \leq \sqrt{x}} \chi(p^2) \log p + \cdots \\ &= \left(\Theta_1(x) - \Theta_2(x)\right) + \left(\Theta_1(\sqrt{x}) + \Theta_2(\sqrt{x})\right) + \left(\Theta_1(\sqrt[3]{x}) - \Theta_2(\sqrt[3]{x})\right) + \cdots \\ &= \left(\Theta_1(x) - \Theta_2(x)\right) + \Omega(\sqrt{x}) + \left(\Theta_1(\sqrt[3]{x}) - \Theta_2(\sqrt[3]{x})\right) + \Omega(\sqrt[4]{x}) + \cdots \\ &= \left(\Theta_1(x) + \Theta_1(\sqrt[3]{x}) + \cdots\right) - \left(\Theta_2(x) + \Theta_2(\sqrt[3]{x}) + \cdots\right) + \Phi(\sqrt{x}) \\ &= \Psi_1(x) - \Psi_2(x). \end{aligned}\]

\Pg{455}Aus der Relation (vgl. \Go{\Here-s-109}{§~109})
\[\sum\limits_{n=1}^{\infty}\frac{\chi(n)\log n}{n^s}=\sum\limits_{p,m}\frac{\chi(p^m)\log p}{p^{ms}}\cdot\sum\limits_{n=1}^{\infty}\frac{\chi(n)}{n^s}\]
folgt
\[\begin{aligned}\sum\limits_{n=1}^{x}\chi(n)\log n&=\sum\limits_{n=1}^{x}\chi(n)\sum\limits_{p^m\leq\frac{x}{n}}\chi(p^m)\log p\\&=\sum\limits_{n=1}^{x}\chi(n)\left(\Psi_1\left(\frac{x}{n}\right)-\Psi_2\left(\frac{x}{n}\right)\right).\end{aligned}\]
Offenbar ist für $x\geq 1$, wenn $y$ die größte ungerade Zahl $\leq x$ ist,
\[\begin{aligned}\left|\sum\limits_{n=1}^{x}\chi(n)\log n\right|&=|\log 1-\log 3+\log 5-\cdots\pm\log y|\\&\leq\log y\\&\leq\log x,\end{aligned}\]
also
\[-\log x\leq\sum\limits_{n=1}^{x}\chi(n)\left(\Psi_1\left(\frac{x}{n}\right)-\Psi_2\left(\frac{x}{n}\right)\right)\leq\log x.\]

Da $\Psi_1(x)$ und $\Psi_2(x)$ mit wachsendem $x$ niemals abnehmen, ist
\FA{113-1}\[\begin{aligned}\Psi_1(x)&\geq\Psi_1(x)-\Psi_1\left(\frac{x}{3}\right)+\Psi_1\left(\frac{x}{5}\right)-\cdots\\&=\sum\limits_{n=1}^{x}\chi(n)\,\Psi_1\left(\frac{x}{n}\right)\\&=\sum\limits_{n=1}^{x}\chi(n)\,\Psi_2\left(\frac{x}{n}\right)+\sum\limits_{n=1}^{x}\chi(n)\left(\Psi_1\left(\frac{x}{n}\right)-\Psi_2\left(\frac{x}{n}\right)\right)\\&\geq\Psi_2(x)-\Psi_2\left(\frac{x}{3}\right)-\log x\end{aligned}\tag{1}\]
und ebenso
\FA{113-2}\[\Psi_2(x)\geq\Psi_1(x)-\Psi_1\left(\frac{x}{3}\right)-\log x.\tag{2}\]

Da offenbar, wenn $\psi(x)$ die alte Bedeutung hat,
\[\begin{aligned}\Psi_1(x)+\Psi_2(x)&=\sum\limits_{q=1}^{\infty}\Theta_1(\sqrt[q]{x})+\sum\limits_{q=1}^{\infty}\Theta_2(\sqrt[q]{x})\\&=\sum\limits_{q=1}^{\infty}\Omega(\sqrt[q]{x})\\&=\psi(x)-\log 2\left[\frac{\log x}{\log 2}\right]\\&=\psi(x)+o(x)\end{aligned}\]
\Pg{456}und nach \Go{\Here-s-22}{§~22}
\[\begin{aligned}\psi(x)&>ax+o(x),\\\psi(x)&<\frac{6}{5}ax+o(x)\end{aligned}\]
ist, ergibt sich
\FA{113-3}\[\Psi_1(x)+\Psi_2(x)>ax+o(x),\tag{3}\]
\FA{113-4}\[\Psi_1(x)+\Psi_2(x)<\frac{6}{5}ax+o(x).\tag{4}\]
Nach \FR{113-1}{(1)} und \FR{113-4}{(4)} ist
\[\frac{6}{5}ax+o(x)>2\Psi_2(x)-\Psi_2\left(\frac{x}{3}\right),\]
\FA{113-5}\[\Psi_2(x)-\frac{1}{2}\Psi_2\left(\frac{x}{3}\right)<\frac{3}{5}ax+o(x),\tag{5}\]
nach \FR{113-2}{(2)} und \FR{113-4}{(4)} ebenso
\FA{113-6}\[\Psi_1(x)-\frac{1}{2}\Psi_1\left(\frac{x}{3}\right)<\frac{3}{5}ax+o(x);\tag{6}\]
nach \FR{113-1}{(1)} und \FR{113-3}{(3)} ist
\[2\Psi_1(x)>ax-\Psi_2\left(\frac{x}{3}\right)+o(x),\]
\FA{113-7}\[\Psi_1(x)>\frac{a}{2}x-\frac{1}{2}\Psi_2\left(\frac{x}{3}\right)+o(x),\tag{7}\]
nach \FR{113-2}{(2)} und \FR{113-3}{(3)}
\FA{113-8}\[\Psi_2(x)>\frac{a}{2}x-\frac{1}{2}\Psi_1\left(\frac{x}{3}\right)+o(x).\tag{8}\]

$\delta>0$ sei gegeben. Von einer gewissen Stelle an $(x\geq\xi=\xi(\delta))$ ist nach \FR{113-6}{(6)}
\[\Psi_1(x)-\frac{1}{2}\Psi_1\left(\frac{x}{3}\right)<\left(\frac{3}{5}a+\delta\right)x;\]
also ist, wenn $n$ die größte ganze Zahl bezeichnet, für welche
\[\frac{x}{3^n}\geq\xi\]
ist,
\[\begin{aligned}\frac{1}{2}\Psi_1\left(\frac{x}{3}\right)-\frac{1}{4}\Psi_1\left(\frac{x}{3^2}\right)&<\left(\frac{3}{5}a+\delta\right)\frac{1}{2}\frac{x}{3},\\\dots&\dots\\\frac{1}{2^n}\Psi_1\left(\frac{x}{3^n}\right)-\frac{1}{2^{n+1}}\Psi_1\left(\frac{x}{3^{n+1}}\right)&<\left(\frac{3}{5}a+\delta\right)\frac{1}{2^n}\frac{x}{3^n},\end{aligned}\]
also durch Addition
\[\begin{aligned}\Psi_1(x)-\frac{1}{2^{n+1}}\Psi_1\left(\frac{x}{3^{n+1}}\right)&<\left(\frac{3}{5}a+\delta\right)x\sum\limits_{\nu=0}^{n}\frac{1}{6^\nu}\\&=\left(\frac{3}{5}a+\delta\right)x\sum\limits_{\nu=0}^{\infty}\frac{1}{6^\nu}+o(x),\end{aligned}\]
\Pg{457}
\[\begin{aligned}\Psi_1(x)&<\left(\frac{3}{5}a+\delta\right)x\cdot\frac{6}{5}+o(x)+\frac{1}{2^{n+1}}\Psi_1(\xi)\\&=\left(\frac{18}{25}a+\frac{6}{5}\delta\right)x+o(x);\end{aligned}\]
daher ist
\[\Psi_1(x)<\frac{18}{25}ax+o(x);\]
aus \FR{113-5}{(5)} folgt ebenso
\[\Psi_2(x)<\frac{18}{25}ax+o(x).\]

Nach \FR{113-7}{(7)} ist also
\[\begin{aligned}\Psi_1(x)&>\left(\frac{1}{2}-\frac{3}{25}\right)ax+o(x)\\&=\frac{19}{50}ax+o(x),\\\liminf\limits_{x=\infty}\frac{\Psi_1(x)}{x}&\geq\frac{19}{50}a\\&>0,\end{aligned}\]
nach \FR{113-8}{(8)} ebenso
\[\begin{aligned}\liminf\limits_{x=\infty}\frac{\Psi_2(x)}{x}&\geq\frac{19}{50}a\\&>0,\end{aligned}\]
womit alles bewiesen ist.

\OpenPart{part-6}{\Pg{458}Sechster Teil.}{Anwendung der Elemente der Theorie der Funktionen komplexer Variabeln.}{Sechster Teil. Anwendung der Elemente der Theorie der Funktionen komplexer Variabeln}

\setcounter{footnote}{0}\PaperStart{28}{27. Eigenschaften der Funktionen Lϰ(s) und K(s).}
\PartTitle{Siebenundzwanzigstes Kapitel.}{Eigenschaften der Funktionen $L_\varkappa(s)$ und $K(s)$.}

\Sect{114}{§~114.\SourceMark{114}}{Definition der Funktionen $L_\varkappa(s)$.}{§ 114. Definition der Funktionen Lϰ(s).}

Es sei $s=\sigma+ti$ eine komplexe Variable. Dann ist die Reihe
\[L_\varkappa(s)=\sum\limits_{n=1}^{\infty}\frac{\chi_\varkappa(n)}{n^s}\]
als Dirichletsche Reihe im Fall $\varkappa=1$ für $\sigma>1$, in den Fällen $\varkappa=2,\cdots,h$ für $\sigma>0$ konvergent, definiert dort eine analytische Funktion und darf dort gliedweise differentiiert werden. Dies folgt nach \Go{\Here-s-42}{§~42} daraus, daß, wie wir in \Go{\Here-s-102}{§~102} festgestellt haben, $L_1(s)$ für reelle $s>1$ konvergiert und $L_2(s),\cdots,L_h(s)$ für reelle $s>0$ konvergieren.

Für $\sigma>1$ ist bei allen $\varkappa=1,\cdots,h$
\[L_\varkappa(s)=\prod\limits_{p}\frac{1}{1-\frac{\chi_\varkappa(p)}{p^s}};\]
denn wegen
\[\left|\frac{\chi_\varkappa(p)}{p^s}\right|\leq\frac{1}{p^\sigma}\]
ist das Produkt dort konvergent, und aus
\[\begin{aligned}\prod\limits_{p\leq x}\frac{1}{1-\frac{\chi_\varkappa(p)}{p^s}}&=\prod\limits_{p\leq x}\left(1+\frac{\chi_\varkappa(p)}{p^s}+\frac{\chi_\varkappa(p^2)}{p^{2s}}+\cdots\right)\\&=\sideset{}{'}\sum\limits_{n=1}^{\infty}\frac{\chi_\varkappa(n)}{n^s}\end{aligned}\]
\Pg{459}folgt, wie in \Go{\Here-s-103}{§~103} für $s>1$, hier für $\sigma>1$
\[\begin{aligned}\lim\limits_{x=\infty}\prod\limits_{p\leq x}\frac{1}{1-\frac{\chi_\varkappa(p)}{p^s}}&=\sum\limits_{n=1}^{\infty}\frac{\chi_\varkappa(n)}{n^s}\\&=L_\varkappa(s).\end{aligned}\]

Es ist also für $\sigma>1$
\[L_\varkappa(s)\neq 0.\]

Bei der ersten Funktion ist insbesondere für $\sigma>1$
\[\begin{aligned}L_1(s)&=\prod\limits_{p|k}\left(1-\frac{1}{p^s}\right)\prod\limits_{p}\frac{1}{1-\frac{1}{p^s}}\\&=\prod\limits_{p|k}\left(1-\frac{1}{p^s}\right)\zeta(s);\end{aligned}\]
also ist nach den in \Go{\Here-s-43}{§~43} entwickelten Eigenschaften der Zetafunktion die für $\sigma>1$ durch die Reihe
\[\sum\limits_{n=1}^{\infty}\frac{\chi_1(n)}{n^s}\]
definierte analytische Funktion $L_1(s)$ für $\sigma>0$ bis auf den Pol erster Ordnung $s=1$ mit dem Residuum $\frac{h}{k}$ regulär.

Für alle $\varkappa$ $(=1,\cdots,h)$ ist ferner in der Halbebene $\sigma>1$
\[\begin{aligned}L_\varkappa(s)&=\prod\limits_{p}\frac{1}{1-\frac{\chi_\varkappa(p)}{p^s}}\\&=\prod\limits_{p}e^{\sum\limits_{m=1}^{\infty}\frac{\chi_\varkappa(p^m)}{mp^{ms}}}\\&=e^{\sum\limits_{p,m}\frac{\chi_\varkappa(p^m)}{mp^{ms}}},\end{aligned}\]
wo die Reihe im Exponenten absolut konvergiert.

\Sect{115}{§~115.\SourceMark{115}}{Das Nichtverschwinden der Funktionen $L_\varkappa(s)$ für $\sigma=1$.}{§ 115. Das Nichtverschwinden der Funktionen Lϰ(s) für σ=1.}

\textbf{Satz:} \emph{Für} $\sigma=1$ \emph{ist}
\[L_\varkappa(s)\neq 0.\]

\textbf{Beweis:} 1. Beim Hauptcharakter $\varkappa=1$ folgt dies wegen
\[L_1(s)=\prod\limits_{p|k}\left(1-\frac{1}{p^s}\right)\zeta(s)\]
\Pg{460}aus dem Nichtverschwinden\footnote{Die Nullstellen von $1-\frac{1}{p^s}$ sind $s=\frac{2n\pi}{\log p}i$, wo $n\gtreqless 0$ ganz ist.} von
\[1-\frac{1}{p^s}\]
auf der Geraden $\sigma=1$ und dem in \Go{\Here-s-45}{§~45} festgestellten Nichtverschwinden von $\zeta(s)$ auf jener Geraden.

2. Es sei $\varkappa=2,\cdots,h$. Für $s=1$ ist das Nichtverschwinden in \Go{\Here-s-105}{§§~105}--\Go{\Here-s-106}{106} bewiesen; es sei also $s=1+ti$, $t\gtrless 0$. Es ist für $\sigma>1$, $t\gtreqless 0$
\[\begin{aligned}L_\varkappa(s)&=e^{\sum\limits_{p,m}\frac{\chi_\varkappa(p^m)}{mp^{ms}}},\\|L_\varkappa(s)|&=e^{\Re\sum\limits_{p,m}\frac{\chi_\varkappa(p^m)}{mp^{ms}}}\\&=e^{\sum\limits_{p,m}\frac{\Re(\chi_\varkappa(p^m)p^{-mti})}{mp^{m\sigma}}}.\end{aligned}\]

Es hat für alle zu $k$ teilerfremden $p^m$ der Charakter $\chi_\varkappa(p^m)$ die Gestalt
\[\chi_\varkappa(p^m)=e^{\omega(p^m)i},\]
wo $\omega(p^m)$ reell ist\footnote{Übrigens ist $\frac{\omega(p^m)}{\pi}$ rational.}. Das gibt
\[\chi_\varkappa(p^m)p^{-mti}=e^{(\omega(p^m)-mt\log p)i}.\]
Daher ist, wenn $\sideset{}{'}\sum$ bezeichnet, daß nur die nicht in $k$ \Example{12}aufgehenden $p$ in Betracht kommen,
\[|L_\varkappa(s)|=e^{\sideset{}{'}\sum\limits_{p,m}\frac{\cos(\omega(p^m)-mt\log p)}{mp^{m\sigma}}}.\]

Nun ist, wie schon in \Go{\Here-s-45}{§~45} zu ähnlichem Zweck benutzt wurde, für alle reellen $\varphi$
\[\cos\varphi\geq-\frac{3}{4}-\frac{1}{4}\cos 2\varphi;\]
dies gibt für $\sigma>1$, $t\gtreqless 0$
\[|L_\varkappa(s)|\geq e^{-\frac{3}{4}\sideset{}{'}\sum\limits_{p,m}\frac{1}{mp^{m\sigma}}-\frac{1}{4}\sideset{}{'}\sum\limits_{p,m}\frac{\cos(2\omega(p^m)-2mt\log p)}{mp^{m\sigma}}};\]
hierin ist
\[\begin{aligned}e^{-\sideset{}{'}\sum\limits_{p,m}\frac{1}{mp^{m\sigma}}}&\geq e^{-\sum\limits_{p,m}\frac{1}{mp^{m\sigma}}}\\&=\frac{1}{\zeta(\sigma)},\end{aligned}\]
\Pg{461}
\[\begin{aligned}e^{-\sideset{}{'}\sum\limits_{p,m}\frac{\cos(2\omega(p^m)-2mt\log p)}{mp^{m\sigma}}}&=e^{-\sideset{}{'}\sum\limits_{p,m}\Re\left(\frac{e^{2i\omega(p^m)}}{mp^{m(\sigma+2ti)}}\right)}\\&=e^{-\sum\limits_{p,m}\Re\left(\frac{\chi_\varkappa^2(p^m)}{mp^{m(\sigma+2ti)}}\right)}\\&=e^{-\Re\sum\limits_{p,m}\frac{\chi_\varkappa^2(pm)\Sic{20}}{mp^{m(\sigma+2ti)}}}\\&=\frac{1}{\left|e^{\sum\limits_{p,m}\frac{\chi_\varkappa^2(p^m)}{mp^{m(\sigma+2ti)}}}\right|}.\end{aligned}\]
Nun ist
\[\chi_\varkappa^2(n)\]
offenbar auch einer der $h$ Charaktere, z. B. (ohne an die genauere Definition zu denken), weil diese Funktion die Voraussetzungen des letzten Satzes aus \Go{\Here-s-100}{§~100} erfüllt. Es sei
\[\chi_\varkappa^2(n)=\chi_\lambda(n),\]
wo also $\lambda$ eine der Zahlen $1,\cdots,h$ ist, die übrigens von $\varkappa$ verschieden ist, da sonst $\chi_\varkappa(n)$ der Hauptcharakter wäre. Dann ist
\[e^{-\sideset{}{'}\sum\limits_{p,m}\frac{\cos(2\omega(p^m)-2mt\log p)}{mp^{m\sigma}}}=\frac{1}{|L_\lambda(\sigma+2ti)|},\]
also für $\sigma>1$, $t\gtreqless 0$
\[|L_\varkappa(s)|\geq\frac{1}{(\zeta(\sigma))^{\frac{3}{4}}|L_\lambda(\sigma+2ti)|^{\frac{1}{4}}},\]
folglich für $1<\sigma\leq 2$, $t\gtreqless 0$
\FA{115-1}\[\begin{aligned}|L_\varkappa(s)|&>\frac{(\sigma-1)^{\frac{3}{4}}}{2^{\frac{3}{4}}|L_\lambda(\sigma+2ti)|^{\frac{1}{4}}},\\\frac{|L_\varkappa(s)|}{\sigma-1}&>\frac{1}{2(\sigma-1)^{\frac{1}{4}}|L_\lambda(\sigma+2ti)|^{\frac{1}{4}}}.\end{aligned}\tag{1}\]

Wenn hierin $t\gtrless 0$ fest ist und $\sigma$ zu 1 abnimmt, wächst\footnote{Natürlich ist nicht monotones Wachsen gemeint, sondern nur $\lim\limits_{\sigma=1}=\infty$.} die rechte Seite über alle Grenzen, da der Nenner den Limes
\[2\cdot 0\cdot|L_\lambda(1+2ti)|^{\frac{1}{4}}=0\]
\Pg{462}hat; andererseits wäre im Falle
\[\begin{gathered}L_\varkappa(1+ti)=0\\\lim\limits_{\sigma=1}\frac{|L_\varkappa(\sigma+ti)|}{\sigma-1}=|L'_\varkappa(1+ti)|\end{gathered}\]
endlich, so daß nur
\[L_\varkappa(1+ti)\neq 0\]
möglich ist.

\Sect{116}{§~116.\SourceMark{116}}{Abschätzung von $|L_\varkappa(s)|$ und $|L'_\varkappa(s)|$ nach oben.}{§ 116. Abschätzung von |Lϰ(s)| und |L'ϰ(s)| nach oben.}

\textbf{Satz:} \emph{Für} $\sigma\geq 1-\frac{1}{\log t}$ ist
\[\begin{aligned}L_\varkappa(s)&=O(\log t),\\L'_\varkappa(s)&=O(\log^2 t).\end{aligned}\]

\textbf{Beweis:} Falls $t>e$ ist, ist gewiß $L_\varkappa(s)$ im Gebiet $\sigma>1-\frac{1}{\log t}$ definiert.

1. Bei $\varkappa=1$ ist wegen
\[L_\varkappa(s)=\zeta(s)\prod\limits_{p|k}\left(1-\frac{1}{p^s}\right)\]
die Behauptung auf Grund der früheren entsprechenden Eigenschaften von $\zeta(s)$ (vgl. \Go{\Here-s-46}{§~46}) bewiesen; denn der hinzutretende Faktor
\[\prod\limits_{p|k}\left(1-\frac{1}{p^s}\right)\]
ist eine Dirichletsche Reihe mit endlich vielen Gliedern, also nebst Ableitung für $\sigma>0$ von der Gestalt
\[O(1).\]

2. Bei $\varkappa=2,\cdots,h$ ist
\[\begin{aligned}|S(x)|&=\left|\sum\limits_{n=1}^{x}\chi_\varkappa(n)\right|\\&\leq k,\end{aligned}\]
also für $t>e$, $2\geq\sigma\geq 1-\frac{1}{\log t}$
\[\begin{aligned}L_\varkappa(s)&=\sum\limits_{n=1}^{\infty}\frac{\chi_\varkappa(n)}{n^s}\\&=\sum\limits_{n=1}^{t}\frac{\chi_\varkappa(n)}{n^s}+\sum\limits_{n=t+1}^{\infty}S(n)\left(\frac{1}{n^s}-\frac{1}{(n+1)^s}\right)-\frac{S(t)}{([t]+1)^s}\end{aligned}\]
\Pg{463}
\[\begin{aligned}{}&= O\sum\limits_{n=1}^{t}\frac{1}{n^{1-\frac{1}{\log t}}} + O\left(t\sum\limits_{n=t+1}^{\infty}\frac{1}{n^{2-\frac{1}{\log t}}}\right) + O\left(\frac{1}{t^{1-\frac{1}{\log t}}}\right) \\ &= O(\log t) + O(1) + O\left(\frac{1}{t}\right) \\ &= O(\log t), \end{aligned}\]
folglich, da für $\sigma \geq 2$
\[\begin{aligned} |L_\varkappa(s)| &\leq \sum\limits_{n=1}^{\infty}\frac{1}{n^2} \\ &= O(1) \end{aligned}\]
ist, für $\sigma \geq 1 - \frac{1}{\log t}$
\[L_\varkappa(s) = O(\log t).\]

Was
\[L'_\varkappa(s) = -\sum\limits_{n=1}^{\infty}\frac{\chi_\varkappa(n)\log n}{n^s}\]
betrifft, so ist für $x \geq 1$
\[\begin{aligned} R(x) &= \sum\limits_{n=1}^{x}\chi(n)\log n\Sic{21} \\ &= \sum\limits_{n=1}^{x}(S(n) - S(n-1))\log n \\ &= \sum\limits_{n=1}^{x}S(n)(\log n - \log(n+1)) + S(x)\log([x]+1) \\ &= O\sum\limits_{n=1}^{x}(\log(n+1) - \log n) + O(\log x) \\ &= O(\log x), \end{aligned}\]
folglich für $t > e$, $2 \geq \sigma \geq 1 - \frac{1}{\log t}$
\[\begin{aligned} -L'_\varkappa(s) &= \sum\limits_{n=1}^{t}\frac{\chi_\varkappa(n)\log n}{n^s} + \sum\limits_{n=t+1}^{\infty}R(n)\left(\frac{1}{n^s} - \frac{1}{(n+1)^s}\right) - \frac{R(t)}{([t]+1)^s} \\ &= O\sum\limits_{n=1}^{t}\frac{\log n}{n^{1-\frac{1}{\log t}}} + O\left(t\sum\limits_{n=t+1}^{\infty}\frac{\log n}{n^{2-\frac{1}{\log t}}}\right) + O\left(\frac{\log t}{t^{1-\frac{1}{\log t}}}\right) \\ &= O(\log^2 t) + O\left(t\cdot\frac{\log t}{t}\right) + O\left(\frac{\log t}{t}\right) \\ &= O(\log^2 t), \end{aligned}\]
\Pg{464}also für $\sigma \geq 1 - \frac{1}{\log t}$
\[L'_\varkappa(s) = O(\log^2 t).\]

Der zweite Teil des bewiesenen Satzes läßt sich auch so schreiben: Es gibt eine (bei fest gegebenem $k$) absolute Konstante $c_1$, so daß für $\varkappa = 1, 2, \cdots, h$ im Gebiete $t \geq 3$, $\sigma \geq 1 - \frac{1}{\log t}$
\[|L'_\varkappa(s)| < c_1\log^2 t\]
ist. Daraus folgt für $t \geq 3$, $\sigma_1 \geq 1 - \frac{1}{\log t}$, $\sigma_2 \geq 1 - \frac{1}{\log t}$
\[\begin{aligned} |L_\varkappa(\sigma_2 + ti) - L_\varkappa(\sigma_1 + ti)| &= \left|\int\limits_{\sigma_1+ti}^{\sigma_2+ti}L'_\varkappa(s)\,ds\right| \\ &\leq c_1|\sigma_2 - \sigma_1|\log^2 t. \end{aligned}\]

\Sect{117}{§~117.\SourceMark{117}}{Abschätzung von $|L_\varkappa(s)|$ nach unten.}{§ 117. Abschätzung von |Lϰ(s)| nach unten.}

Ich könnte von der Formel \FR{115-1}{(1)} des \Go{\Here-s-115}{§~115} ausgehen; ich will jedoch, um etwas schärfere Abschätzungen zu erhalten, im Sinne der Entwicklungen des \Go{\Here-s-65}{§~65} eine andere Hilfsformel zugrunde legen.

Es sei $\varkappa = 1, \cdots, h$. Stets sind
\[\chi_\varkappa^2(n)\]
und
\[\chi_\varkappa^3(n)\]
auch Charaktere modulo $k$; es sei etwa
\[\begin{aligned} \chi_\varkappa^2(n) &= \chi_\lambda(n), \\ \chi_\varkappa^3(n) &= \chi_\nu(n). \end{aligned}\]
Für zu $k$ teilerfremde $p^m$ werde
\[\chi_\varkappa(p^m) = e^{\omega(p^m)i}\]
gesetzt; dann ist $\omega(p^m)$ reell und
\[\begin{aligned} e^{2\omega(p^m)i} &= \chi_\lambda(p^m), \\ e^{3\omega(p^m)i} &= \chi_\nu(p^m). \end{aligned}\]

Im Gebiet $\sigma > 1$, $t \gtreqless 0$ ist
\[\begin{aligned} |L_\varkappa(s)| &= e^{\Re\sum\limits_{p,m}\frac{\chi_\varkappa(p^m)}{mp^{ms}}} \\ &= e^{\sideset{}{'}\sum\limits_{p,m}\frac{\cos(\omega(p^m) - mt\log p)}{mp^{m\sigma}}}. \end{aligned}\]
\Pg{465}Für alle reellen $\varphi$ ist (vgl. \Go{\Here-s-65}{§~65})
\[\cos\varphi \geq -\frac{5}{8} - \frac{1}{2}\cos 2\varphi - \frac{1}{8}\cos 3\varphi;\]
im obigen Gebiet ist also
\[\begin{aligned} |L_\varkappa(s)| &\geq e^{-\frac{5}{8}\sideset{}{'}\sum\limits_{p,m}\frac{1}{mp^{m\sigma}} - \frac{1}{2}\sideset{}{'}\sum\limits_{p,m}\frac{\cos(2\omega(p^m) - 2mt\log p)}{mp^{m\sigma}} - \frac{1}{8}\sideset{}{'}\sum\limits_{p,m}\frac{\cos(3\omega(p^m) - 3mt\log p)}{mp^{m\sigma}}} \\ &\geq \frac{1}{(\zeta(\sigma))^{\frac{5}{8}}|L_\lambda(\sigma + 2ti)|^{\frac{1}{2}}|L_\nu(\sigma + 3ti)|^{\frac{1}{8}}}; \end{aligned}\]
für $t \geq 3$, $1 < \sigma \leq 2$ ist also, wenn der erste Teil des Satzes aus \Go{\Here-s-116}{§~116} zu Hilfe genommen wird,
\FA{117-1}\[\begin{aligned} |L_\varkappa(s)| &> \frac{(\sigma - 1)^{\frac{5}{8}}}{c_2\log^{\frac{1}{2}}(2t)\log^{\frac{1}{8}}(3t)} \\ &> \frac{(\sigma - 1)^{\frac{5}{8}}}{c_3\log^{\frac{5}{8}}t}, \end{aligned} \tag{1}\]
also, wenn die Schlußformel des \Go{\Here-s-116}{vorigen Paragraphen} benutzt wird,
\[\begin{aligned} |L_\varkappa(1 + ti)| &\geq |L_\varkappa(\sigma + ti)| - |L_\varkappa(\sigma + ti) - L_\varkappa(1 + ti)| \\ &> \frac{(\sigma - 1)^{\frac{5}{8}}}{c_3\log^{\frac{5}{8}}t} - c_1(\sigma - 1)\log^2 t \\ &= \frac{(\sigma - 1)^{\frac{5}{8}}}{c_3\log^{\frac{5}{8}}t}(1 - c_1c_3(\sigma - 1)^{\frac{3}{8}}\log^{\frac{21}{8}}t). \end{aligned}\]
Hierin bestimme ich $\sigma$ durch
\[c_1c_3(\sigma - 1)^{\frac{3}{8}}\log^{\frac{21}{8}}t = \frac{1}{2},\]
d. h. setze
\[\sigma = 1 + \frac{1}{(2c_1c_3)^{\frac{8}{3}}}\frac{1}{\log^7 t},\]
was wirklich, wenn $c_1$ und $c_3$ größer als 1 gewählt sind, für alle $t \geq 3$ kleiner als 2 ist. Das gibt bei passender Wahl eines $c_4 > 1$
\FA{117-2}\[\begin{aligned} |L_\varkappa(1 + ti)| &> \frac{1}{c_4}\frac{1}{\log^{\frac{35}{8}}t}\frac{1}{\log^{\frac{5}{8}}t} \\ &= \frac{1}{c_4}\frac{1}{\log^5 t}, \end{aligned} \tag{2}\]
also
\[\frac{1}{L_\varkappa(1 + ti)} = O(\log^5 t).\]

\Pg{466}Aus \FR{117-2}{(2)} folgt weiter für $t \geq 3$, $1 - \frac{1}{2c_1c_4}\frac{1}{\log^7 t} \leq \sigma \leq 1 + \frac{1}{2c_1c_4}\frac{1}{\log^7 t}$
\[\begin{aligned} |L_\varkappa(s)| &\geq |L_\varkappa(1 + ti)| - |L_\varkappa(s) - L_\varkappa(1 + ti)| \\ &> \frac{1}{c_4}\frac{1}{\log^5 t} - |\sigma - 1|c_1\log^2 t \\ &\geq \frac{1}{c_4}\frac{1}{\log^5 t} - \frac{1}{2c_4}\frac{1}{\log^5 t} \\ &= \frac{1}{2c_4}\frac{1}{\log^5 t}. \end{aligned}\]
Für $t \geq 3$, $1 + \frac{1}{2c_1c_4}\frac{1}{\log^7 t} \leq \sigma \leq 2$ ist nach \FR{117-1}{(1)}
\[\begin{aligned} |L_\varkappa(s)| &> \frac{1}{(2c_1c_4)^{\frac{5}{8}}}\frac{1}{\log^{\frac{35}{8}}t}\frac{1}{c_3}\frac{1}{\log^{\frac{5}{8}}t} \\ &= \frac{1}{c_5}\frac{1}{\log^5 t}, \end{aligned}\]
für $t \geq 3$, $\sigma \geq 2$
\[\begin{aligned} \left|\frac{1}{L_\varkappa(s)}\right| &\leq \sum\limits_{n=1}^{\infty}\frac{1}{n^2}, \\ |L_\varkappa(s)| &> \frac{1}{c_6} \\ &> \frac{1}{c_6}\frac{1}{\log^5 t}. \end{aligned}\]

Also hat sich ergeben: Für $t \geq 3$, $\sigma \geq 1 - \frac{1}{c_7}\frac{1}{\log^7 t}$ ist
\[|L_\varkappa(s)| > \frac{1}{c_8\log^5 t};\]
darin liegt insbesondere, daß $L_\varkappa(s)$ in jenem Teil der Ebene nicht verschwindet, und es ergibt sich, $c_7 > 1$ angenommen, dort weiter
\[\begin{aligned} \left|\frac{L'_\varkappa(s)}{L_\varkappa(s)}\right| &< c_1c_8\log^7 t \\ &= c_9\log^7 t. \end{aligned}\]

Natürlich können alle auftretenden Konstanten gleichmäßig für alle $\varkappa = 1, \cdots, h$ gewählt werden. Alsdann ist für $t \leq -3$, $\sigma \geq 1 - \frac{1}{c_7}\frac{1}{\log^7(-t)}$
\[\left|\frac{L'_\varkappa(s)}{L_\varkappa(s)}\right| < c_9\log^7(-t),\]
da
\[\frac{L'_\varkappa(\sigma + ti)}{L_\varkappa(\sigma + ti)}\]
\Pg{467}konjugiert zu einem gewissen
\[\frac{L'_{\varrho}(\sigma - ti)}{L_{\varrho}(\sigma - ti)}\]
ist.

\Sect{118}{§~118.\SourceMark{118}}{Eigenschaften der Funktion $K(s)$.}{§ 118. Eigenschaften der Funktion K(s).}

Es bezeichne $K(s)$ die für $\sigma > 1$ durch die Dirichletsche Reihe
\[\sum\limits_{p \equiv l} \frac{\log p}{p^s}\]
definierte analytische Funktion. Es ist für $\sigma > 1$
\[\sum\limits_{p^m \equiv l} \frac{\log p}{p^{ms}} = - \frac{1}{h} \sum\limits_{\varkappa = 1}^{h} \frac{1}{\chi_{\varkappa}(l)} \frac{L'_{\varkappa}(s)}{L_{\varkappa}(s)};\]
die linke Seite unterscheidet sich von $K(s)$ um eine Funktion, welche für $\sigma > \frac{3}{4}$ (als für $\sigma > \frac{1}{2}$ absolut konvergente Dirichletsche Reihe)
\[= O(1)\]
ist. Daher besagt die am Schluß des \Go{\Here-s-117}{vorigen Paragraphen} gefundene Abschätzung von $\left| \frac{L'_{\varkappa}(s)}{L_{\varkappa}(s)} \right|$ in Verbindung mit dem Nichtverschwinden von $L_{\varkappa}(1 + ti)$ und dem bekannten Verhalten für $s = 1$:

{\itshape 1. $K(s)$ hat für $s = 1$ einen Pol erster Ordnung mit dem Residuum $\frac{1}{h}$.\par}

{\itshape 2. $K(s)$ ist für $\sigma = 1$ sonst regulär.\par}

{\itshape 3. Es gibt zwei positive Konstanten $c$ und $b$ derart, daß für $|t| \geq 3$, $\sigma \geq 1 - \frac{1}{c} \frac{1}{\log^7 |t|}$
\[|K(s)| < b \log^7 |t|\]
ist.\par}

\setcounter{footnote}{0}\PaperStart{29}{28. Primzahlgesetze.}
\PartTitle{Achtundzwanzigstes Kapitel.}{Primzahlgesetze.}

\Sect{119}{§~119.\SourceMark{119}}{Anwendung des Cauchyschen Integralsatzes und Endformeln für $\Theta(x)$ und $\Pi(x)$.}{§ 119. Anwendung des Cauchyschen Integralsatzes und Endformeln für Θ(x) und Π(x).}

Die Funktion $K(s)$ erfüllt also bis auf das veränderte Residuum $\frac{1}{h}$ (gegenüber damals) genau die Bedingungen, denen die Funktion \Pg{468}$\frac{\zeta'(s)}{\zeta(s)}$ durch den Satz am Schluß des \Go{\Here-s-48}{§~48} genügte, wo noch 9 hier durch das schärfere 7 ersetzt ist (was bei $\frac{\zeta'(s)}{\zeta(s)}$ in \Go{\Here-s-65}{§~65} nachgeholt war); es bleibt also bei der damaligen Anwendung des Cauchyschen Integralsatzes und dem folgenden Übergang zu $\Theta(x)$ und $\Pi(x)$ bis auf den beim Hauptglied hinzutretenden Zahlenfaktor $\frac{1}{h}$ alles unverändert. Es ergibt sich daher für alle $\gamma > 8$
\[\Theta(x) = \frac{1}{h} x + O\left(x e^{-\sqrt[\gamma]{\log x}}\right)\]
und für alle $\gamma > 8$
\[\begin{aligned} \Pi(x) &= \frac{1}{h} \int\limits_{2}^{x} \frac{du}{\log u} + O\left(x e^{-\sqrt[\gamma]{\log x}}\right) \\ &= \frac{1}{h} \operatorname{Li}(x) + O\left(x e^{-\sqrt[\gamma]{\log x}}\right) \\ &= \frac{1}{h} \sum\limits_{n = 2}^{x} \frac{1}{\log n} + O\left(x e^{-\sqrt[\gamma]{\log x}}\right). \end{aligned}\]

Unterwegs führt eben die Anwendung des Cauchyschen Integralsatzes wörtlich wie damals zunächst für alle $\gamma > 8$ zu
\[\sum\limits_{\substack{p \equiv l \\ p \leq x}} \log p \log \frac{x}{p} = \frac{1}{h} x + O\left(x e^{-\sqrt[\gamma]{\log x}}\right),\]
woraus alles weitere wörtlich wie damals folgt, bis auf den überall auftretenden Faktor $\frac{1}{h}$.

Natürlich kann hierin die Zahl 8 durch die Konstante $U + 2$ ersetzt werden, wo $U$ die Bedeutung des \Go{\Here-s-65}{§~65} hat; denn man kann ja jede Cosinus-Ungleichung im damaligen Sinne zugrunde legen.

\Sect{120}{§~120.\SourceMark{120}}{Interpretation des Resultats.}{§ 120. Interpretation des Resultats.}

Es ist nunmehr bewiesen, daß für jedes $q$
\[\lim\limits_{x = \infty} \frac{\log^q x}{x} \left( \Pi(x) - \frac{1}{h} \operatorname{Li}(x) \right) = 0\]
ist, in erster Annäherung, daß \Pg{469}
\[\begin{aligned} \Pi(x) &\sim \frac{1}{h} \operatorname{Li}(x) \\ &\sim \frac{1}{h} \frac{x}{\log x} \end{aligned}\]
ist. Es ist daher die am Schluß des \Go{\Here-s-10}{§~10} der Einleitung angegebene Folgerung
\[\lim\limits_{x = \infty} \frac{\pi_{\nu}(x)}{\pi_{\nu'}(x)} = 1\]
in den Besitz des Lesers übergegangen.

Es gibt also z. B. asymptotisch gleich viele Primzahlen $4y + 1$ und $4y + 3$. Überhaupt ist das Beispiel $k = 4$ zur Illustration aller Betrachtungen des zweiten Buches besonders geeignet. Es gibt dann zwei Charaktere mit den zugehörigen Reihen
\[\begin{aligned} L_1(s) &= 1 + \frac{1}{3^s} + \frac{1}{5^s} + \frac{1}{7^s} + \cdots, \\ L_2(s) &= 1 - \frac{1}{3^s} + \frac{1}{5^s} - \frac{1}{7^s} + \cdots. \end{aligned}\]
Übrigens ist auch nicht eines der asymptotischen Gesetze im Fall $k = 4$ einfacher zu beweisen als im allgemeinen Fall, abgesehen natürlich von dem hier trivialen Nichtverschwinden der Reihe
\[L_2(1) = 1 - \frac{1}{3} + \frac{1}{5} - \frac{1}{7} + \cdots.\]

\Sect{121}{§~121.\SourceMark{121}}{Folgerungen.}{§ 121. Folgerungen.}

Aus
\[\Pi(x) \sim \frac{1}{h} \frac{x}{\log x}\]
folgt insbesondere, daß für $\varepsilon > 0$
\[\Pi(x + \varepsilon x) - \Pi(x) \sim \frac{1}{h} \frac{\varepsilon x}{\log x}\]
ist, so daß die Anzahl der Primzahlen $ky + l$ zwischen $x$ (exkl.) und $(1 + \varepsilon)x$ (inkl.) mit $x$ ins Unendliche wächst.

Ferner beweise ich den

\textbf{Satz:} {\itshape Für jeden vom Hauptcharakter verschiedenen Charakter, jedes reelle $q$ und jedes reelle $t$ ist
\[\sum\limits_{p} \frac{\chi(p) \log^q p}{p^{1 + ti}}\]
konvergent.\par}

\Pg{470}In \Go{\Here-s-109}{§~109} war für $q = 1$, $t = 0$ die Endlichkeit, also für $q < 1$, $t = 0$ die Konvergenz bewiesen. Für $q < 0$ ist die Behauptung wegen der nach \Go{\Here-s-4}{§~4} (Reihen \FR{4-31}{(31)} und \FR{4-32}{(32)}) absoluten Konvergenz trivial.

\textbf{Beweis:} Es darf beim Beweise $q > 0$ angenommen werden; mit jedem $q$ ist ja die Behauptung für jedes kleinere $q$ bewiesen. Wenn
\[\Chi(x) = \sum\limits_{p \leq x} \chi(p)\]
gesetzt wird, ergibt sich
\[\Chi(x) = \sum\limits_{l = 1}^{k} \chi(l) \, \Pi_l(x),\]
wo $\Pi_l(x)$ die Anzahl der Primzahlen $ky + l \leq x$ ist, also mit konstantem $\gamma$ (z. B. $\gamma = 8$)
\[\Chi(x) = \sum\limits_{l = 1}^{h} \chi(l)\Sic{22} \left( \frac{1}{h} \operatorname{Li}(x) + O\left(x e^{-\sqrt[\gamma]{\log x}}\right) \right);\]
in der Tat ist für $(k, l) = 1$
\[\Pi_l(x) = \frac{1}{h} \operatorname{Li}(x) + O\left(x e^{-\sqrt[\gamma]{\log x}}\right),\]
für $(k, l) > 1$
\[\chi(l) = 0.\]
Es folgt weiter
\[\begin{aligned} \Chi(x) &= \frac{1}{h} \operatorname{Li}(x) \sum\limits_{l = 1}^{h} \chi(l)\Sic{23} + O\left(x e^{-\sqrt[\gamma]{\log x}}\right) \\ &= O\left(x e^{-\sqrt[\gamma]{\log x}}\right). \end{aligned}\]
Bei gegebenem $q$ ist also, wenn
\[\Psi(x) = \sum\limits_{p \leq x} \chi(p) \log^q p\]
gesetzt wird, für $x \geq 2$
\[\begin{aligned} \Psi(x) &= \sum\limits_{n = 2}^{x} (\Chi(n) - \Chi(n - 1)) \log^q n \\ &= \sum\limits_{n = 2}^{x} \Chi(n) (\log^q n - \log^q (n + 1)) + \Chi(x) \log^q ([x] + 1) \\ &= O\left(x e^{-\sqrt[\gamma]{\log x}} \sum\limits_{n = 2}^{x} (\log^q (n + 1) - \log^q n)\right) + O\left(x e^{-\sqrt[\gamma]{\log x}} \log^q x\right) \\ &= O\left(x e^{-\sqrt[\gamma]{\log x}} \log^q x\right), \end{aligned}\]
\Pg{471}wovon ich nur
\[\Psi(x) = O\left(\frac{x}{\log^2 x}\right)\]
gebrauche.

Zu beweisen ist die Konvergenz von
\[\sum\limits_{n=1}^{\infty} \frac{\Psi(n) - \Psi(n-1)}{n^s}\]
für $\sigma = 1$. In der Tat ist dort für ganzzahlige $v, w$ $(w \geq v \geq 2)$
\[\begin{aligned} \sum\limits_{n=v}^{w} \frac{\Psi(n) - \Psi(n-1)}{n^s} &= \sum\limits_{n=v}^{w} \Psi(n) \left(\frac{1}{n^s} - \frac{1}{(n+1)^s}\right) - \frac{\Psi(v-1)}{v^s} + \frac{\Psi(w)}{(w+1)^s} \\ &= \sum\limits_{n=v}^{w} O\left(\frac{n}{\log^2 n}\right) O\left(\frac{1}{n^2}\right) + \frac{O\left(\frac{v}{\log^2 v}\right)}{v} + \frac{O\left(\frac{w}{\log^2 w}\right)}{w}, \end{aligned}\]
was wegen der Konvergenz von
\[\sum\limits_{n=2}^{\infty} \frac{1}{n \log^2 n}\]
für $v = \infty$, $w = \infty$ den Limes $0$ hat.

Natürlich ist nach \Go{\Here-s-30}{§~30} nunmehr
\[\sum\limits_{p} \frac{\chi(p) \log^q p}{p^{1+ti}} = \lim_{\varepsilon=0} \sum\limits_{p} \frac{\chi(p) \log^q p}{p^{1+\varepsilon+ti}};\]
also ist insbesondere für $t \gtreqless 0$ und ganzzahliges $q \geq 0$, wenn $\sum\limits_{p,m}$ links nach wachsendem $p^m$ geordnet ist, bei Annäherung von rechts
\[\begin{aligned} \sum\limits_{p,m} \frac{\chi(p^m) \log^q p \cdot m^{q-1}}{p^{m(1+ti)}} &= \sum\limits_{p} \frac{\chi(p) \log^q p}{p^{1+ti}} + \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{\chi(p^m) \log^q p \cdot m^{q-1}}{p^{m(1+ti)}} \\ &= \lim_{s=1+ti} \sum\limits_{p} \frac{\chi(p) \log^q p}{p^s} + \lim_{s=1+ti} \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{\chi(p^m) \log^q p \cdot m^{q-1}}{p^{ms}} \\ &= \lim_{s=1+ti} \sum\limits_{p,m} \frac{\chi(p^m) \log^q p \cdot m^{q-1}}{p^{ms}} \\ &= (-1)^q \lim_{s=1+ti} \frac{d^q}{ds^q} \log L(s), \end{aligned}\]
also, wenn
\[\log L(s) = Z(s)\]
gesetzt wird, \Pg{472}
\[\sum\limits_{p,m} \frac{\chi(p^m) \log^q p \cdot m^{q-1}}{p^{m(1+ti)}} = (-1)^q Z^{(q)}(1+ti),\]
z. B. $(q = 1,\ t \gtreqless 0)$
\[\sum\limits_{p,m} \frac{\chi(p^m) \log p}{p^{m(1+ti)}} = -\frac{L'(1+ti)}{L(1+ti)},\]
noch spezieller $(q = 1,\ t = 0)$
\[\sum\limits_{p,m} \frac{\chi(p^m) \log p}{p^m} = -\frac{L'(1)}{L(1)};\]
in \Go{\Here-s-109}{§~109} war für die Reihe links nur die Endlichkeit, nicht die Konvergenz bewiesen.

\setcounter{footnote}{0}\PaperStart{30}{29. Funktionentheoretischer Beweis des Nichtverschwindens der reellen Reihe L.}
\PartTitle{Neunundzwanzigstes Kapitel.}{Funktionentheoretischer Beweis des Nichtverschwindens der reellen Reihe $L$.}

\Sect{122}{§~122.\SourceMark{122}}{Untersuchung der Dirichletschen Reihe mit dem Koeffizienten $f(n) - L$.}{§ 122. Untersuchung der Dirichletschen Reihe mit dem Koeffizienten f(n) - L.}

Unter Benutzung funktionentheoretischer Mittel läßt sich das Nichtverschwinden der einem reellen Nicht-Hauptcharakter entsprechenden Reihe
\[L = \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n}\]
noch einfacher (nicht kürzer, aber weniger künstlich) beweisen als oben in \Go{\Here-s-106}{§~106}.

Es werde wie dort
\[f(n) = \sum\limits_{d|n} \chi(d)\]
gesetzt. Dann ist für $\sigma > 1$
\[\sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s} \sum\limits_{n=1}^{\infty} \frac{1}{n^s} = \sum\limits_{n=1}^{\infty} \frac{f(n)}{n^s},\]
\Pg{473}also für $\sigma > 1$
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{f(n)}{n^s} &= L(s)\zeta(s) \\ &= \prod\limits_{p} \frac{1}{1 - \frac{\chi(p)}{p^s}} \prod\limits_{p} \frac{1}{1 - \frac{1}{p^s}}. \end{aligned}\]
Werden die Primzahlen $p$ mit $p'$, $p''$, $p'''$ bezeichnet, je nachdem
\[\begin{aligned} \chi(p') &= 1, \\ \chi(p'') &= -1, \\ \chi(p''') &= 0 \end{aligned}\]
ist, so ist für $\sigma > 1$
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{f(n)}{n^s} &= \prod\limits_{p'} \frac{1}{1 - \frac{1}{p'^s}} \prod\limits_{p''} \frac{1}{1 + \frac{1}{p''^s}} \prod\limits_{p'} \frac{1}{1 - \frac{1}{p'^s}} \prod\limits_{p''} \frac{1}{1 - \frac{1}{p''^s}} \prod\limits_{p'''} \frac{1}{1 - \frac{1}{p'''^s}} \\ &= \prod\limits_{p'} \frac{1}{\left(1 - \frac{1}{p'^s}\right)^2} \prod\limits_{p''} \frac{1}{1 - \frac{1}{p''^{2s}}} \prod\limits_{p'''} \frac{1}{1 - \frac{1}{p'''^s}} \\ &= \prod\limits_{p'} \left(1 + \frac{1}{p'^s} + \frac{1}{p'^{2s}} + \cdots\right)^2 \prod\limits_{p''} \left(1 + \frac{1}{p''^{2s}} + \frac{1}{p''^{4s}} + \cdots\right) \prod\limits_{p'''} \left(1 + \frac{1}{p'''^s} + \frac{1}{p'''^{2s}} + \cdots\right), \end{aligned}\]
was das in \Go{\Here-s-106}{§~106} ausgerechnete Ergebnis
\[\begin{aligned} f(n) &\geq 0, \\ f(q^2) &\geq 1 \qquad (q = 1, 2, 3, \cdots) \end{aligned}\]
in Evidenz setzt.

Wenn
\[\sum\limits_{n=1}^{x} \chi(n) = S(x)\]
gesetzt wird, so ist wegen
\[S(x) = O(1)\]
\[\sum\limits_{n=1}^{x} \frac{\chi(n)}{n} = L + O\left(\frac{1}{x}\right)\]
und
\[\begin{aligned} \sum\limits_{n=1}^{x} f(n) &= \sum\limits_{cd \leq x} \chi(c) \cdot 1 \\ &= \sum\limits_{c=1}^{\sqrt{x}} \chi(c) \left[\frac{x}{c}\right] + \sum\limits_{d=1}^{\sqrt{x}} \sum\limits_{c=1}^{\frac{x}{d}} \chi(c) - \sum\limits_{c=1}^{\sqrt{x}} \chi(c) \sum\limits_{d=1}^{\sqrt{x}} 1 \end{aligned}\]
\Pg{474}
\[\begin{aligned}{}&= \sum\limits_{c=1}^{\sqrt{x}} \chi(c) \frac{x}{c} + O \sum\limits_{c=1}^{\sqrt{x}} 1 + O \sum\limits_{d=1}^{\sqrt{x}} 1 + O(1 \cdot \sqrt{x}) \\ &= x\left(L + O\left(\frac{1}{\sqrt{x}}\right)\right) + O(\sqrt{x}) \\ &= Lx + O(\sqrt{x}), \\ \sum\limits_{n=1}^{x} (f(n) - L) &= O(\sqrt{x}). \end{aligned}\]

Die für $\sigma > 1$ absolut konvergente Dirichletsche Reihe
\[\sum\limits_{n=1}^{\infty} \frac{f(n) - L}{n^s}\]
konvergiert daher nach \Go{\Here-s-32}{§~32} für $s > \frac{1}{2}$, also für $\sigma > \frac{1}{2}$. Sie stimmt für $\sigma > 1$, also für $\sigma > \frac{1}{2}$ mit
\[L(s)\zeta(s) - L\zeta(s) = (L(s) - L(1))\zeta(s)\]
überein.

\Sect{123}{§~123.\SourceMark{123}}{Beweis von $L \neq 0$.}{§ 123. Beweis von L ≠0.}

Wäre nun
\[L = 0,\]
so wäre für $\sigma > \frac{1}{2}$
\[L(s)\zeta(s) = \sum\limits_{n=1}^{\infty} \frac{f(n)}{n^s},\]
also für reelle $s > \frac{1}{2}$
\[\begin{aligned} L(s)\zeta(s) &\geq \sum\limits_{q=1}^{\infty} \frac{1}{q^{2s}} \\ &= \zeta(2s). \end{aligned}\]
Wenn aber $s$ zu $\frac{1}{2}$ abnimmt, existiert links
\[\lim_{s=\frac{1}{2}} L(s)\zeta(s) = L(\tfrac{1}{2})\zeta(\tfrac{1}{2}),\]
während rechts
\[\lim_{s=\frac{1}{2}} \zeta(2s) = +\infty\]
ist. Daher kann nur
\[L \neq 0\]
sein.

\OpenPart{part-7}{\Pg{475}Siebenter Teil.}{Theorie der verallgemeinerten Zetafunktionen mit Anwendungen auf das Primzahlproblem.}{Siebenter Teil. Theorie der verallgemeinerten Zetafunktionen mit Anwendungen auf das Primzahlproblem}

\setcounter{footnote}{0}\PaperStart{31}{30. Die Fortsetzbarkeit der Funktionen Lϰ(s) in der ganzen Ebene und die Funktionalgleichung.}
\PartTitle{Dreißigstes Kapitel.}{Die Fortsetzbarkeit der Funktionen $L_{\varkappa}(s)$ in der ganzen Ebene und die Funktionalgleichung.}

\Sect{124}{§~124.\SourceMark{124}}{Beweis der Fortsetzbarkeit durch sukzessive partielle Integration.}{§ 124. Beweis der Fortsetzbarkeit durch sukzessive partielle Integration.}

$k$ ist stets fest gegeben. Über die Fortsetzbarkeit der dem Hauptcharakter entsprechenden Funktion
\[L_1(s) = \prod\limits_{p \mid k} \left(1 - \frac{1}{p^s}\right) \zeta(s)\]
sind wir durch die frühere Theorie der Zetafunktion völlig unterrichtet; $L_1(s)$ hat im Punkte $s = 1$ einen Pol erster Ordnung mit dem Residuum $\frac{h}{k}$ und ist sonst überall regulär; d. h.
\[(s - 1) L_1(s)\]
und
\[L_1(s) - \frac{\frac{h}{k}}{s - 1}\]
sind ganze Funktionen.

Bei allen übrigen, für $\sigma > 0$ durch
\[\sum\limits_{n=1}^{\infty} \frac{\chi_{\varkappa}(n)}{n^s}\]
definierten Funktionen $L_{\varkappa}(s)$ $(\varkappa = 2, \cdots, h)$ behaupte ich den

\textbf{Satz:} {\itshape $L_{\varkappa}(s)$ $(\varkappa = 2, \cdots, h)$ ist eine ganze transzendente Funktion.\par}

\Pg{476}\textbf{Beweis:} Da für $\sigma > 1$
\[\begin{aligned} L_{\varkappa}(s) &= \sum\limits_{l=1}^{k-1} \chi_{\varkappa}(l) \sum\limits_{n=0}^{\infty} \frac{1}{(l + nk)^s} \\ &= \frac{1}{k^s} \sum\limits_{l=1}^{k-1} \chi_{\varkappa}(l) \sum\limits_{n=0}^{\infty} \frac{1}{\left(n + \frac{l}{k}\right)^s} \end{aligned}\]
ist, ist es offenbar hinreichend, zu beweisen: Die für jedes konstante $\vartheta$, wo $0 \leq \vartheta < 1$ ist, in der Halbebene $\sigma > 1$ absolut konvergente, in der Halbebene $\sigma > 1 + \delta$ $(\delta > 0)$ gleichmäßig konvergente Reihe
\[\sum\limits_{n=1}^{\infty} \frac{1}{(n + \vartheta)^s}\]
definiert eine Funktion $\mathfrak{z}(s)$, welche für $s = 1$ einen Pol erster Ordnung mit dem Residuum $1$ hat und sonst in der ganzen Ebene regulär ist. Denn dann hat
\[\sum\limits_{n=1}^{\infty} \frac{1}{\left(n + \frac{l}{k}\right)^s}\]
für jedes in Betracht kommende $l$ diese Eigenschaft; $L_{\varkappa}(s)$ ist also überall mit etwaiger Ausnahme von $s = 1$ regulär; dieser Punkt ist aber wegen
\[\sum\limits_{l=1}^{k-1} \chi_{\varkappa}(l) = 0\]
(oder nach dem Früheren) auch ein regulärer Punkt.

$\mathfrak{z}(s)$ ist also zunächst für $\sigma > 1$ regulär und durch die Reihe
\[\mathfrak{z}(s) = \sum\limits_{n=1}^{\infty} \frac{1}{(n + \vartheta)^s}\]
definiert.

Nun ist für $s \neq 1$, $n = 1, 2, 3, \cdots$
\[\begin{aligned} -s \int \frac{u\,du}{(n + \vartheta + u)^{s+1}} &= \frac{u}{(n + \vartheta + u)^s} - \int \frac{du}{(n + \vartheta + u)^s} \\ &= \frac{u}{(n + \vartheta + u)^s} + \frac{1}{s - 1} \frac{1}{(n + \vartheta + u)^{s-1}}, \\ -s \int\limits_0^1 \frac{u\,du}{(n + \vartheta + u)^{s+1}} &= \frac{1}{(n + \vartheta + 1)^s} - \frac{1}{s - 1} \left(\frac{1}{(n + \vartheta)^{s-1}} - \frac{1}{(n + \vartheta + 1)^{s-1}}\right), \end{aligned}\]
\Pg{477}also für $\sigma > 1$
\FA{124-1}\[-s \sum\limits_{n=1}^{\infty} \int\limits_0^1 \frac{u\,du}{(n + \vartheta + u)^{s+1}} = \mathfrak{z}(s) - \frac{1}{(\vartheta + 1)^s} - \frac{1}{s - 1} \frac{1}{(\vartheta + 1)^{s-1}}. \tag{1}\]
Die linke Seite von \FR{124-1}{(1)} stellt eine für $\sigma > 0$ reguläre Funktion dar, da für $\sigma > \delta$ $(\delta > 0)$ wegen
\[\left| \int\limits_0^1 \frac{u\,du}{(n + \vartheta + u)^{s+1}} \right| \leq \frac{1}{n^{\sigma+1}}\]
die Reihe gleichmäßig konvergiert; daher ist die rechte Seite für $\sigma > 0$ regulär, also auch
\[\mathfrak{z}(s) - \frac{1}{s - 1} \frac{1}{(\vartheta + 1)^{s-1}},\]
folglich
\[\mathfrak{z}(s) - \frac{1}{s - 1}\]
ebenfalls.

Nun ergibt sich weiter
\[\begin{aligned} \int \frac{u\,du}{(n + \vartheta + u)^{s+1}} &= \frac{u^2}{2(n + \vartheta + u)^{s+1}} + \frac{s + 1}{2} \int \frac{u^2\,du}{(n + \vartheta + u)^{s+2}}, \\ \int\limits_0^1 \frac{u\,du}{(n + \vartheta + u)^{s+1}} &= \frac{1}{2(n + \vartheta + 1)^{s+1}} + \frac{s + 1}{2} \int\limits_0^1 \frac{u^2\,du}{(n + \vartheta + u)^{s+2}}, \end{aligned}\]
also, zunächst für $\sigma > 0$,
\[\mathfrak{z}(s) - \frac{1}{(\vartheta + 1)^s} - \frac{1}{s - 1} \frac{1}{(\vartheta + 1)^{s-1}} = -\frac{s}{2} \left(\mathfrak{z}(s + 1) - \frac{1}{(\vartheta + 1)^{s+1}}\right) - \frac{s(s + 1)}{2} \sum\limits_{n=1}^{\infty} \int\limits_0^1 \frac{u^2\,du}{(n + \vartheta + u)^{s+2}}.\]
Rechts ist das erste Glied nach dem Ergebnis des vorigen Schrittes für $\sigma > -1$ regulär; das zweite Glied ist es ebenfalls wegen
\[\left| \int\limits_0^1 \frac{u^2\,du}{(n + \vartheta + u)^{s+2}} \right| \leq \frac{1}{n^{\sigma+2}}.\]
Folglich ist
\[\mathfrak{z}(s) - \frac{1}{s - 1}\]
für $\sigma > -1$ regulär.

Allgemein gelangt man so für jedes ganze $q \geq 0$ zu der zunächst im Gebiet $\sigma > 1$ gültigen Identität \Pg{478}
\[\begin{aligned}{}&\mathfrak{z}(s) - \frac{1}{(\vartheta + 1)^s} - \frac{1}{s - 1} \frac{1}{(\vartheta + 1)^{s-1}} = -\frac{s}{2!} \left(\mathfrak{z}(s + 1) - \frac{1}{(\vartheta + 1)^{s+1}}\right) \\ &- \frac{s(s + 1)}{3!} \left(\mathfrak{z}(s + 2) - \frac{1}{(\vartheta + 1)^{s+2}}\right) - \cdots - \frac{s(s + 1) \cdots (s + q)}{(q + 2)!} \left(\mathfrak{z}(s + q + 1) - \frac{1}{(\vartheta + 1)^{s+q+1}}\right) \\ &- \frac{s(s + 1) \cdots (s + q + 1)}{(q + 2)!} \sum\limits_{n=1}^{\infty} \int\limits_0^1 \frac{u^{q+2}\,du}{(n + \vartheta + u)^{s+q+2}}. \end{aligned}\]
Es sei schon bewiesen, daß $(s - 1)\mathfrak{z}(s)$ für $\sigma > -q$ regulär ist. Dann lehrt diese Identität wegen
\[\left| \int\limits_0^1 \frac{u^{q+2}\,du}{(n + \vartheta + u)^{s+q+2}} \right| \leq \frac{1}{n^{\sigma+q+2}},\]
daß $(s - 1)\mathfrak{z}(s)$ für $\sigma > -q - 1$ regulär ist. Daher ist $(s - 1)\mathfrak{z}(s)$, also auch
\[\mathfrak{z}(s) - \frac{1}{s - 1},\]
eine ganze Funktion, folglich
\[L_{\varkappa}(s)\]
für $\varkappa = 2, \cdots, h$ ebenfalls, und der zu Anfang dieses Paragraphen ausgesprochene Satz ist bewiesen.

\Sect{125}{§~125.\SourceMark{125}}{Einteilung aller Charaktere in zwei Klassen.}{§ 125. Einteilung aller Charaktere in zwei Klassen.}

Jetzt soll nach einem ganz anderen Gesichtspunkt als früher eine Einteilung aller $h$ Charaktere
\[\chi_1(n), \cdots, \chi_h(n)\]
in zwei Klassen vorgenommen werden, welche eigentliche und \Example{145}uneigentliche Charaktere heißen.

Es sei $\chi(n)$ ein Charakter modulo $k$ und $K$ ein echter Teiler von $k$:
\[K \mid k,\ K < k;\]
dann entsprechen jeder Restklasse modulo $K$ mehrere, nämlich $\frac{k}{K}$, Restklassen modulo $k$. Eine zu $k$ teilerfremde Restklasse modulo $k$ ist Bestandteil einer zu $K$ teilerfremden Restklasse modulo $K$; jede mit $K$ gemeinteilige Restklasse modulo $K$ zerfällt in lauter mit $k$ gemeinteilige Restklassen modulo $k$. Aber umgekehrt brauchen die Zahlen einer zu $K$ teilerfremden Restklasse modulo $K$ nicht alle zu $k$ \Pg{479}teilerfremd zu sein. Beispiel: $k = 15$, $K = 5$, Restklasse $z \equiv 2 \pmod{5}$; hier sind 2 und 7 zu 15 teilerfremd, 12 nicht. Jedenfalls kommen in jeder zu $K$ teilerfremden Restklasse modulo $K$
\[z \equiv K_0 \pmod{K}\]
zu $k$ teilerfremde Zahlen vor; denn, wenn $p, p', \cdots$ diejenigen etwa vorhandenen Primfaktoren von $k$ bezeichnen, welche nicht in $K$ aufgehen, so sind die Kongruenzen
\[\begin{aligned} z &\equiv K_0 \pmod{K}, \\ z &\equiv 1 \pmod{pp' \cdots} \end{aligned}\]
verträglich, und jede so bestimmte Zahl $z$ ist zu $k$ teilerfremd.

Jede Restklasse modulo $K$ liefert, wie bemerkt, mehrere Restklassen modulo $k$; die Zahlen der gegebenen Restklasse modulo $K$ zerfallen in \Example{154}volle Restklassen modulo $k$, die zu $k$ teilerfremd sind oder nicht. Ferner ist, wie bewiesen wurde, die erste Kategorie dann und nur dann vorhanden, wenn die gegebene Restklasse modulo $K$ zu $K$ teilerfremd ist; in diesem Falle ist also für die Zahlen $n$ der Restklasse modulo $K$ teils
\[(n, k) > 1,\]
d. h.
\[\chi(n) = 0,\]
teils
\[(n, k) = 1,\]
d. h.
\[|\chi(n)| = 1,\]
aber nicht stets\footnote{Natürlich kann durchweg $|\chi(n)| = 1$ sein, wenn nämlich $K$ jeden Primfaktor von $k$ enthält.}
\[\chi(n) = 0.\]
Wenn nun für alle jene Zahlen, soweit sie zu $k$ teilerfremd sind, $\chi(n)$ einen und denselben Wert hat, sagt man: $\chi(n)$ ist ein uneigentlicher Charakter modulo $k$. Die präzise --- etwas schwierig aufzufassende --- Definition lautet also:

\textbf{Definition:} {\itshape $\chi(n)$ heißt ein uneigentlicher Charakter modulo $k$, wenn es einen echten Teiler $K$ von $k$ derart gibt, daß für
\[n \equiv n' \pmod{K}, \ (n, k) = 1, \ (n', k) = 1\]
stets
\[\chi(n) = \chi(n')\]
ist. Sonst --- wenn es kein derartiges $K$ gibt --- heißt $\chi(n)$ ein \Example{33}eigentlicher Charakter modulo $k$.\par}

\Pg{480}\textbf{Beispiele:} 1. Es sei $k = 1$. 1 hat keinen echten Teiler; also ist der --- einzige --- Charakter (welcher zugleich der Hauptcharakter ist) ein eigentlicher Charakter.

2. Es sei $k > 1$. Dann ist der Hauptcharakter uneigentlich; denn $K = 1$ hat die Eigenschaft, daß für
\[\begin{gathered} n \equiv n' \pmod{1}, \ (n, k) = 1, \ (n', k) = 1 \\ \chi(n) = \chi(n') \end{gathered}\]
ist; in der Tat ist für $(n, k) = 1$, $(n', k) = 1$
\[\begin{aligned} \chi(n) &= 1, \\ \chi(n') &= 1. \end{aligned}\]

3. Es sei $k$ irgend eine Primzahl. Dann ist jeder vom Hauptcharakter verschiedene Charakter eigentlich. Denn sonst wäre $K = 1$, also für $(n, k) = 1$, $(n', k) = 1$
\[\chi(n) = \chi(n'),\]
d. h. für $(n, k) = 1$
\[\begin{aligned} \chi(n) &= \chi(1) \\ &= 1. \end{aligned}\]

4. Es sei $k = 8$. Dann ist der Charakter
\[\chi(n) = 0, 1, 0, -1, 0, 1, 0, -1 \text{ für } n \equiv 0, 1, 2, 3, 4, 5, 6, 7 \pmod{8}\]
uneigentlich. Denn $K = 4$ hat die Eigenschaft: Für
\[n \equiv n' \pmod{4}, \ (n, 8) = 1, \ (n', 8) = 1\]
ist
\[\chi(n) = \chi(n');\]
in der Tat ist
\[\begin{aligned} \chi(1) &= \chi(5), \\ \chi(3) &= \chi(7). \end{aligned}\]

Jeder uneigentliche Charakter $\chi(n)$ modulo $k$ führt, wenn der echte Teiler $K$ von $k$ die betreffende Eigenschaft hat, daß für
\[\begin{gathered} n \equiv n' \pmod{K}, \ (n, k) = 1, \ (n', k) = 1 \\ \chi(n) = \chi(n') \end{gathered}\]
ist, durch folgende ergänzende Erklärung zu einem bestimmten Charakter $\Chi(n)$ modulo $K$. Es werde definiert:

1. Für jede Zahl $n$ jeder zu $K$ gemeinteiligen Restklasse modulo $K$
\[\Chi(n) = 0.\]

\Pg{481}2. Für jede Zahl $n$ einer zu $K$ teilerfremden Restklasse modulo $K$
$\Chi(n) =$ dem gemeinsamen Werte von $\chi(n)$ für alle zu $k$ teilerfremden Zahlen, welche jener Restklasse angehören.\footnote{Es gibt nach dem Obigen solche Zahlen.}

Dann ist $\Chi(n)$ ein Charakter modulo $K$. Denn es ist erstens offenbar
\[\Chi(n) = \Chi(n') \text{ für } n \equiv n' \pmod{K},\]
zweitens offenbar
\[\begin{aligned} \Chi(1) &= 1 \\ &\neq 0. \end{aligned}\]
Drittens ist für zwei beliebige $n_1$, $n_2$
\[\Chi(n_1 n_2) = \Chi(n_1) \Chi(n_2).\]
Denn, wenn $n_1 n_2$ mit $K$ gemeinteilig ist, sind beide Seiten $0$. Wenn dagegen
\[(n_1, K) = 1\]
und
\[(n_2, K) = 1\]
ist, werde $n_3$ so gewählt, daß
\[n_3 \equiv n_1 \pmod{K}, \ (n_3, k) = 1\]
ist, und $n_4$ so, daß
\[n_4 \equiv n_2 \pmod{K}, \ (n_4, k) = 1\]
ist; dann ist
\[n_3 n_4 \equiv n_1 n_2 \pmod{K}, \ (n_3 n_4, k) = 1,\]
also
\[\begin{aligned} \Chi(n_1 n_2) &= \chi(n_3 n_4) \\ &= \chi(n_3) \chi(n_4) \\ &= \Chi(n_1) \Chi(n_2). \end{aligned}\]

Wenn $\chi(n)$ uneigentlicher Charakter modulo $k$ ist, so kann es mehrere echte Teiler $K_\nu (\nu = 1, 2, \cdots)$ mit der Eigenschaft geben: Für
\[n \equiv n' \pmod{K_\nu}, \ (n, k) = 1, \ (n', k) = 1\]
ist
\[\chi(n) = \chi(n').\]
Unter allen solchen $K_\nu$ gibt es ein kleinstes; von diesem kleinsten $K_\nu = K$ gilt nun der

\textbf{Satz:} {\itshape Der oben mit $\Chi(n)$ bezeichnete Charakter modulo $K$ ist eigentlicher Charakter modulo $K$.\footnote{Übrigens läßt sich auch beweisen, daß nur für diesen einen Teiler von $k$ das zugehörige $\Chi(n)$ eigentlich ist. Doch brauchen wir das nicht.}\par}

\Pg{482}\textbf{Beweis:} Sonst gäbe es einen echten Teiler $K'$ von $K$, so daß für
\[\begin{gathered} n \equiv n' \pmod{K'}, \ (n, K) = 1, \ (n', K) = 1 \\ \Chi(n) = \Chi(n') \end{gathered}\]
ist. Daraus würde für
\[n \equiv n' \pmod{K'}, \ (n, k) = 1, \ (n', k) = 1\]
folgen:
\[\begin{aligned} \Chi(n) &= \Chi(n'), \\ \chi(n) &= \chi(n'); \end{aligned}\]
$K$ wäre also nicht der kleinste Teiler von $k$ mit der betreffenden Eigenschaft.

Jeder uneigentliche Charakter modulo $k$ gehört also, wenn $K$ jenen Minimalteiler bezeichnet, zu einem bestimmten eigentlichen Charakter modulo $K$.

Der Hauptcharakter modulo $k$ gehört zum Charakter modulo $K = 1$. Jeder andere uneigentliche Charakter modulo $k$ führt auf ein $K > 1$ und liefert modulo dieses $K$, von dem $\Chi(n)$ eigentlicher Charakter ist, gewiß nicht den Hauptcharakter.

Es sei nun
\[L_\varkappa(s) = \sum\limits_{n=1}^{\infty} \frac{\chi_\varkappa(n)}{n^s}\]
die dem Charakter $\chi(n) = \chi_\varkappa(n)$ entsprechende Funktion; es ist jetzt bequemer, um die Charaktere in die Bezeichnung aufzunehmen,
\[L(s, \chi)\]
zu schreiben, und nur, wenn kein Mißverständnis zu befürchten ist, wie früher kurz
\[L(s).\]

Wenn $\bar{\chi}$ den zu $\chi$ konjugierten Charakter bezeichnet, ist offenbar aus Symmetriegründen, wenn $\chi$ eigentlich ist, $\bar{\chi}$ eigentlich, wenn $\chi$ uneigentlich ist und zu $K$ gehört, $\bar{\chi}$ uneigentlich und auch zu $K$ gehörig, derart, daß der zu $\Chi$ konjugierte Charakter $\bar{\Chi}$ dem $\bar{\chi}$ entspricht.

Wenn $\chi(n)$ ein uneigentlicher Charakter modulo $k$ ist und zu $K$ gehört, ist offenbar für $\sigma > 1$
\[\begin{aligned} L(s, \chi) &= \prod\limits_{p} \frac{1}{1 - \frac{\chi(p)}{p^s}} \\ &= \prod\limits_{p} \frac{1}{1 - \frac{\Chi(p)}{p^s}} \prod\limits_{p|k} \left(1 - \frac{\Chi(p)}{p^s}\right) \\ &= \prod\limits_{p|k} \left(1 - \frac{\Chi(p)}{p^s}\right) \sum\limits_{n=1}^{\infty} \frac{\Chi(n)}{n^s}, \end{aligned}\]
\Pg{483}also
\[=\prod\limits_{\nu=1}^{\mathfrak{c}}\left(1-\frac{\varepsilon_\nu}{p_\nu^s}\right)L_0(s,X),\]
wo $L_0(s,X)$ eine unserer $L$-Funktionen modulo $K$ bezeichnet, die zum eigentlichen Charakter $X(n)$ modulo $K$ gehört, und wo das Produkt vorn genau so viele Faktoren enthält, als es Primzahlen gibt, die in $k$, aber nicht in $K$ aufgehen. (Denn für die Primfaktoren von $K$ ist $X(p)=0$, also die Hinzufügung des betreffenden Faktors unnötig.) Die $p_\nu$ sind hierin Primzahlen, die $\varepsilon_\nu$ Einheitswurzeln. $\mathfrak{c}$ kann auch $=0$ sein, nämlich dann, wenn $K$ alle Primfaktoren von $k$ enthält; dann bedeutet das Produkt $1$.

Damit ist die Theorie der Funktionen $L(s,\chi)$ auf die Theorie dieser Funktionen mit eigentlichem Charakter zurückgeführt. Für $k=1$ ist dies durch $\zeta(s)$ erledigt. Wir sind also berechtigt, jetzt anzunehmen, daß in
\[\begin{aligned}L(s)&=L(s,\chi)\\&=\sum\limits_{n=1}^{\infty}\frac{\chi(n)}{n^s}\end{aligned}\]
$k>1$ und $\chi(n)$ ein eigentlicher, also gewiß vom Hauptcharakter verschiedener Charakter ist. Eo ipso ist hierbei $k\geq 3$.

\Sect{126}{§~126.\SourceMark{126}}{Hilfssatz über eigentliche Charaktere.}{§ 126. Hilfssatz über eigentliche Charaktere.}

\textbf{Satz:} {\itshape Es sei $\chi(n)$ ein eigentlicher Charakter modulo $k$ und
\[(k,m)>1.\]
Dann ist
\[\sum\limits_{n=1}^{k}\chi(n)e^{\frac{2\pi mni}{k}}=0,\]
d. h.,
\[e^{\frac{2\pi mi}{k}}=\eta\]
gesetzt,
\[\sum\limits_{n=1}^{k}\chi(n)\eta^n=0.\]
\par}

Die Voraussetzungen verlangen u. a., daß
\[k>2\]
\Pg{484}und $\chi(n)$ nicht der Hauptcharakter ist. Für
\[k\mid m\]
ist die Behauptung nicht neu, sondern mit der bekannten Formel
\[\sum\limits_{n=1}^{k}\chi(n)=0\]
gleichbedeutend.

\textbf{Beweis:} Nach Voraussetzung gibt es ein $K$, so daß zugleich
\[K\mid k,\ K<k\]
und
\[\eta^K=1\]
ist.

Es sei
\FA{126-1}\[(r,k)=1. \tag{1}\]
Dann ist, da mit $n$ auch $nr$ ein vollständiges Restsystem modulo $k$ durchläuft,
\[\begin{aligned}\sum\limits_{n=1}^{k}\chi(n)\eta^n&=\sum\limits_{n=1}^{k}\chi(nr)\eta^{nr}\\&=\chi(r)\sum\limits_{n=1}^{k}\chi(n)\eta^{nr}.\end{aligned}\]
Es sei außer \FR{126-1}{(1)} noch
\[r\equiv 1\pmod{K}.\]
Dann ist
\FA{126-2}\[\begin{gathered}\eta^r=\eta,\\\sum\limits_{n=1}^{k}\chi(n)\eta^n=\chi(r)\sum\limits_{n=1}^{k}\chi(n)\eta^n,\\(1-\chi(r))\sum\limits_{n=1}^{k}\chi(n)\eta^n=0.\end{gathered} \tag{2}\]

Es sei nun
\FA{126-3}\[\sum\limits_{n=1}^{k}\chi(n)\eta^n\neq 0; \tag{3}\]
dann werde ich zeigen: $\chi(n)$ wäre ein uneigentlicher Charakter modulo $k$, womit der Satz bewiesen ist. Aus \FR{126-3}{(3)} folgt nach \FR{126-2}{(2)}
\[\chi(r)=1\]
für
\[(r,k)=1,\ r\equiv 1\pmod{K}.\]

Ich behaupte: Für
\[n\equiv n'\pmod{K},\ (n,k)=1,\ (n',k)=1\]
\Pg{485}wäre
\[\chi(n)=\chi(n').\]
In der Tat sei $n_1$ so gewählt, daß
\[nn_1\equiv 1\pmod{k}\]
ist. Dann ist
\[\begin{aligned}(n_1,k)&=1,\$nn_1,k)&=1,\\nn_1&\equiv 1\pmod{K}.\end{aligned}\]
\(nn_1$ ist also ein $r$ im obigen Sinne; daher ist
\[\begin{aligned}\chi(nn_1)&=1,\\\chi(n)\chi(n_1)&=1.\end{aligned}\]
Ebenso ist
\[(n'n_1,k)=1\]
und
\[\begin{aligned}n'n_1&\equiv nn_1\pmod{K}\\&\equiv 1\pmod{K},\end{aligned}\]
also $n'n_1$ ein $r$:
\[\begin{aligned}\chi(n'n_1)&=1,\\\chi(n')\chi(n_1)&=1\\&=\chi(n)\chi(n_1),\\\chi(n)&=\chi(n').\end{aligned}\]
$\chi(n)$ wäre also ein uneigentlicher Charakter, und der Satz ist bewiesen.

Was die Summe
\[\sum\limits_{n=1}^{k}\chi(n)e^{\frac{2\pi mni}{k}}\]
für eigentliches $\chi(n)$ und solche $m$ betrifft, bei denen
\[(k,m)=1\]
ist, so ergibt sich
\[\begin{aligned}\sum\limits_{n=1}^{k}\chi(n)e^{\frac{2\pi mni}{k}}&=\frac{1}{\chi(m)}\sum\limits_{n=1}^{k}\chi(mn)e^{\frac{2\pi mni}{k}}\\&=\bar{\chi}(m)\sum\limits_{n=1}^{k}\chi(n)e^{\frac{2\pi ni}{k}},\end{aligned}\]
wo
\[\sum\limits_{n=1}^{k}\chi(n)e^{\frac{2\pi ni}{k}}\]
eine allein durch $k$ und $\chi$ bestimmte Konstante $\tau(k,\chi)$ ist.

\Pg{486}Daher ist in allen Fällen, mag $k$ zu $m$ teilerfremd sein oder nicht,
\[\sum\limits_{n=1}^{k}\chi(n)e^{\frac{2\pi mni}{k}}=\bar{\chi}(m)\tau(k,\chi),\]
da im Falle
\[(k,m)>1\]
der Faktor
\[\bar{\chi}(m)=0\]
ist.

\Sect{127}{§~127.\SourceMark{127}}{Die Funktionen $\Psi(x,\chi)$.}{§ 127. Die Funktionen Ψ(x,χ).}

Ich erinnere zunächst an die für den vorliegenden Zweck im \Go{\Here-s-69}{§~69} bewiesene, für $x>0$, $\alpha\gtreqless 0$ gültige Identität
\FA{127-1}\[\sum\limits_{m=-\infty}^{\infty}e^{-(m+\alpha)^2\pi x}=\frac{1}{\sqrt{x}}\sum\limits_{m=-\infty}^{\infty}e^{-\frac{m^2\pi}{x}}\cos(2m\pi\alpha). \tag{1}\]
Die linke Seite nenne ich $\psi_1(\alpha,x)$:
\[\psi_1(\alpha,x)=\sum\limits_{m=-\infty}^{\infty}e^{-(m+\alpha)^2\pi x}.\]

Ich definiere ferner, gleichfalls für $x>0$, $\alpha\gtreqless 0$, die Funktion $\psi_2(\alpha,x)$ durch die dort offenbar konvergente Reihe
\[\psi_2(\alpha,x)=\sum\limits_{m=-\infty}^{\infty}(m+\alpha)e^{-(m+\alpha)^2\pi x}.\]

Diese Reihe konvergiert bei festem $x$ auf jeder endlichen $\alpha$-Strecke gleichmäßig, da bei gegebener endlicher $\alpha$-Strecke für alle absolut genommen hinreichend großen $m$
\[|(m+\alpha)e^{-(m+\alpha)^2\pi x}|<2|m|e^{-\left(\frac{m}{2}\right)^2\pi x}\]
ist. Daher ist
\[\psi_2(\alpha,x)=-\frac{1}{2\pi x}\frac{\partial}{\partial\alpha}\psi_1(\alpha,x).\]

Auch die rechte Seite von \FR{127-1}{(1)} darf gliedweise nach $\alpha$ differentiiert werden, da die entstehende Reihe
\[\sum\limits_{m=-\infty}^{\infty}e^{-\frac{m^2\pi}{x}}(-2m\pi\sin(2m\pi\alpha))\]
wegen
\[|\sin(2m\pi\alpha)|\leq 1\]
\Pg{487}auf jeder $\alpha$-Strecke gleichmäßig konvergiert. Daher ist
\[\begin{aligned} \psi_2(\alpha, x) &= -\frac{1}{2\pi x}(-2\pi)\frac{1}{\sqrt{x}}\sum\limits_{m=-\infty}^{\infty} m e^{-\frac{m^2\pi}{x}}\sin(2m\pi\alpha) \\ &= \frac{1}{x\sqrt{x}}\sum\limits_{m=-\infty}^{\infty} m e^{-\frac{m^2\pi}{x}}\sin(2m\pi\alpha), \end{aligned}\]
also, da der Summand eine gerade Funktion von $m$ ist und für $m = 0$ verschwindet,
\[\psi_2(\alpha, x) = \frac{2}{x\sqrt{x}}\sum\limits_{m=1}^{\infty} m e^{-\frac{m^2\pi}{x}}\sin(2m\pi\alpha).\]

Es sei nun $k > 1$ und $\chi(n)$ ein eigentlicher Charakter modulo $k$. Die ganze folgende Untersuchung verläuft verschieden, je nachdem
\[\chi(k-1) = 1\]
oder
\[\chi(k-1) = -1\]
ist; einer dieser beiden Fälle muß vorliegen, da
\[\begin{aligned} (\chi(k-1))^2 &= \chi((k-1)^2) \\ &= \chi(k^2 - 2k + 1) \\ &= \chi(1) \\ &= 1 \end{aligned}\]
ist.

Es möge für $x > 0$ und jedes solche $\chi(n)$ eine Funktion von $x$ durch die offenbar konvergenten Reihen definiert werden:
\[\begin{aligned} \Psi(x) = \Psi(x, \chi) &= 2\sum\limits_{m=1}^{\infty}\chi(m) e^{-\frac{m^2\pi x}{k}} & &\text{für } \chi(k-1) = 1, \\ \Psi(x) = \Psi(x, \chi) &= 2\sum\limits_{m=1}^{\infty}\chi(m) m e^{-\frac{m^2\pi x}{k}} & &\text{für } \chi(k-1) = -1. \end{aligned}\]
Diese Funktion ist gewiß nicht identisch $0$, da für große $x$ das erste Glied überwiegt.

$\Psi(x, \chi)$ genügt nun einer Funktionalgleichung, bei deren Entwicklung die beiden Fälle getrennt zu behandeln sind.

Ich mache zunächst darauf aufmerksam, daß mit $\chi(n)$ auch $\bar{\chi}(n)$ eigentlich ist und daß aus Realitätsgründen
\[\bar{\chi}(k-1) = \chi(k-1)\]
ist.

\Pg{488}Wenn für $m \leq 0$ dem Zeichen $\chi(m)$ der durch die Restklasse modulo $k$ fixierte Sinn beigelegt wird, läßt sich die obige Alternative auch
\[\chi(-1) = \pm 1\]
schreiben. Mit Rücksicht auf
\[\begin{aligned} \chi(0) &= \chi(k) \\ &= 0, \\ \chi(-m) &= \chi(-1)\chi(m) \end{aligned}\]
lauten alsdann die Definitionsgleichungen von $\Psi(x)$ auch folgendermaßen:
\[\begin{aligned} \Psi(x) = \Psi(x, \chi) &= \sum\limits_{m=-\infty}^{\infty}\chi(m) e^{-\frac{m^2\pi x}{k}} & &\text{für } \chi(-1) = 1, \\ \Psi(x) = \Psi(x, \chi) &= \sum\limits_{m=-\infty}^{\infty}\chi(m) m e^{-\frac{m^2\pi x}{k}} & &\text{für } \chi(-1) = -1; \end{aligned}\]
in der Tat ist im ersten Fall $\chi(m)$, im zweiten $m\chi(m)$ eine gerade, für $m = 0$ verschwindende Funktion von $m$.

1. Es sei
\[\chi(-1) = 1.\]
Dann ist
\[\begin{aligned} \Psi(x, \chi) &= \sum\limits_{n=1}^{k}\chi(n)\sum\limits_{\lambda=-\infty}^{\infty} e^{-\frac{(n+\lambda k)^2\pi x}{k}} \\ &= \sum\limits_{n=1}^{k}\chi(n)\sum\limits_{\lambda=-\infty}^{\infty} e^{-\left(\lambda+\frac{n}{k}\right)^2\pi k x} \\ &= \sum\limits_{n=1}^{k}\chi(n)\psi_1\left(\frac{n}{k}, kx\right), \end{aligned}\]
also nach der Funktionalgleichung von $\psi_1$
\[\begin{aligned} \Psi(x, \chi) &= \sum\limits_{n=1}^{k}\chi(n)\frac{1}{\sqrt{kx}}\sum\limits_{m=-\infty}^{\infty} e^{-\frac{m^2\pi}{kx}}\cos\left(\frac{2nm\pi}{k}\right) \\ &= \frac{1}{\sqrt{kx}}\sum\limits_{n=1}^{k}\chi(n)\left(1 + 2\sum\limits_{m=1}^{\infty} e^{-\frac{m^2\pi}{kx}}\cos\left(\frac{2nm\pi}{k}\right)\right), \end{aligned}\]
\Pg{489}folglich mit Rücksicht auf
\[\begin{aligned} \sum\limits_{n=1}^{k}\chi(n) &= 0 \\ \Psi(x, \chi) &= \frac{2}{\sqrt{kx}}\sum\limits_{n=1}^{k}\chi(n)\sum\limits_{m=1}^{\infty} e^{-\frac{m^2\pi}{kx}}\cos\left(\frac{2nm\pi}{k}\right) \\ &= \frac{2}{\sqrt{kx}}\sum\limits_{m=1}^{\infty} e^{-\frac{m^2\pi}{kx}}\sum\limits_{n=1}^{k}\chi(n)\cos\left(\frac{2nm\pi}{k}\right). \end{aligned}\]
Nun ist
\[\sum\limits_{n=1}^{k}\chi(n)\sin\left(\frac{2nm\pi}{k}\right) = 0,\]
da wegen
\[\begin{aligned} \chi(k-n) &= \chi(-n) \\ &= \chi(-1)\chi(n) \\ &= \chi(n) \end{aligned}\]
die Glieder $n$ und $k - n$ sich aufheben und da das bei geradem $k$ vorhandene Glied $n = \frac{k}{2}$ jedenfalls verschwindet. Also ist
\[\Psi(x, \chi) = \frac{2}{\sqrt{kx}}\sum\limits_{m=1}^{\infty} e^{-\frac{m^2\pi}{kx}}\sum\limits_{n=1}^{k}\chi(n) e^{\frac{2nm\pi i}{k}},\]
folglich nach dem Ergebnis des \Go{\Here-s-126}{vorigen Paragraphen}, wenn kurz $\tau(\chi)$ statt $\tau(k, \chi)$ geschrieben wird,
\[\begin{aligned} \Psi(x, \chi) &= \frac{2\tau(\chi)}{\sqrt{kx}}\sum\limits_{m=1}^{\infty}\bar{\chi}(m) e^{-\frac{m^2\pi}{kx}} \\ &= \frac{\tau(\chi)}{\sqrt{kx}}\Psi\left(\frac{1}{x}, \bar{\chi}\right) \\ &= \frac{\varepsilon(\chi)}{\sqrt{x}}\Psi\left(\frac{1}{x}, \bar{\chi}\right), \end{aligned}\]
wo
\[\varepsilon(\chi) = \frac{\tau(\chi)}{\sqrt{k}}\]
eine von $x$ unabhängige Konstante ist. Ich behaupte, daß dieselbe den absoluten Betrag $1$ hat. Nach der gefundenen Funktionalgleichung ist, wenn man sie auf
\[\Psi(x, \bar{\chi})\]
anwendet, \Pg{490}
\[\Psi(x, \bar{\chi}) = \frac{\varepsilon(\bar{\chi})}{\sqrt{x}}\Psi\left(\frac{1}{x}, \chi\right),\]
also, falls man hierin $x$ durch $\frac{1}{x}$ ersetzt,
\[\Psi\left(\frac{1}{x}, \bar{\chi}\right) = \varepsilon(\bar{\chi})\sqrt{x}\,\Psi(x, \chi)\]
und daher
\[\begin{aligned} \Psi(x, \chi) &= \frac{\varepsilon(\chi)}{\sqrt{x}}\varepsilon(\bar{\chi})\sqrt{x}\,\Psi(x, \chi) \\ &= \varepsilon(\chi)\varepsilon(\bar{\chi})\Psi(x, \chi), \end{aligned}\]
also, da $\Psi(x, \chi)$ nicht identisch $0$ ist,
\[\varepsilon(\chi)\varepsilon(\bar{\chi}) = 1.\]
Nun ist $\varepsilon(\bar{\chi})$ zu $\varepsilon(\chi)$ konjugiert; es ist nämlich
\[\begin{aligned} \tau(\chi) &= \sum\limits_{n=1}^{k}\chi(n) e^{\frac{2\pi n i}{k}} \\ &= \sum\limits_{n=1}^{k}\chi(n)\cos\frac{2n\pi}{k} \end{aligned}\]
konjugiert zu
\[\begin{aligned} \sum\limits_{n=1}^{k}\bar{\chi}(n)\cos\frac{2n\pi}{k} &= \sum\limits_{n=1}^{k}\bar{\chi}(n) e^{\frac{2\pi n i}{k}} \\ &= \tau(\bar{\chi}) \end{aligned}\]
und
\[\begin{aligned} \varepsilon(\chi) &= \frac{\tau(\chi)}{\sqrt{k}}, \\ \varepsilon(\bar{\chi}) &= \frac{\tau(\bar{\chi})}{\sqrt{k}}. \end{aligned}\]
Daher ist
\[\begin{aligned} 1 &= \varepsilon(\chi)\varepsilon(\bar{\chi}) \\ &= |\varepsilon(\chi)|\Sic{24}, \end{aligned}\]
wie behauptet.

2. Es sei
\[\chi(-1) = -1.\]
Dann ist
\[\begin{aligned} \Psi(x, \chi) &= \sum\limits_{n=1}^{k}\chi(n)\sum\limits_{\lambda=-\infty}^{\infty}(n + \lambda k) e^{-\frac{(n+\lambda k)^2\pi x}{k}} \\ &= k\sum\limits_{n=1}^{k}\chi(n)\sum\limits_{\lambda=-\infty}^{\infty}\left(\lambda + \frac{n}{k}\right) e^{-\left(\lambda+\frac{n}{k}\right)^2\pi k x} \end{aligned}\]
\Pg{491}
\[\begin{aligned}{}&= k\sum\limits_{n=1}^{k}\chi(n)\,\psi_2\left(\frac{n}{k}, kx\right) \\ &= k\sum\limits_{n=1}^{k}\chi(n)\frac{2}{kx\sqrt{kx}}\sum\limits_{m=1}^{\infty} m e^{-\frac{m^2\pi}{kx}}\sin\left(\frac{2nm\pi}{k}\right) \\ &= \frac{2}{x\sqrt{kx}}\sum\limits_{m=1}^{\infty} m e^{-\frac{m^2\pi}{kx}}\sum\limits_{n=1}^{k}\chi(n)\sin\left(\frac{2nm\pi}{k}\right). \end{aligned}\]
Nun ist
\[\sum\limits_{n=1}^{k}\chi(n)\cos\left(\frac{2nm\pi}{k}\right) = 0;\]
denn die Glieder $n$ und $k-n$ heben sich auf, und das bei geradem $k$ vorhandene Glied $n = \frac{k}{2}$ hat wegen
\[\begin{aligned} \left(\frac{k}{2}, k\right) &= \frac{k}{2} \\ &> 1 \end{aligned}\]
den verschwindenden Faktor $\chi\left(\frac{k}{2}\right)$. Daher ist
\[\begin{aligned} \Psi(x,\chi) &= \frac{2}{ix\sqrt{kx}}\sum\limits_{m=1}^{\infty} m e^{-\frac{m^2\pi}{kx}}\sum\limits_{n=1}^{k}\chi(n)e^{\frac{2nm\pi i}{k}} \\ &= -\frac{2i\tau(\chi)}{x\sqrt{kx}}\sum\limits_{m=1}^{\infty}\bar{\chi}(m) m e^{-\frac{m^2\pi}{kx}} \\ &= \frac{-i\tau(\chi)}{x\sqrt{kx}}\Psi\left(\frac{1}{x},\bar{\chi}\right) \\ &= \frac{\varepsilon(\chi)}{x\sqrt{x}}\Psi\left(\frac{1}{x},\bar{\chi}\right), \end{aligned}\]
wo
\[\varepsilon(\chi) = \frac{-i\tau(\chi)}{\sqrt{k}}\]
gesetzt ist. In dieser Funktionalgleichung ist auch
\[|\varepsilon(\chi)| = 1;\]
denn aus ihr folgt
\[\begin{aligned} \Psi\left(\frac{1}{x},\bar{\chi}\right) &= \varepsilon(\bar{\chi})x\sqrt{x}\,\Psi(x,\chi), \\ \Psi(x,\chi) &= \frac{\varepsilon(\chi)}{x\sqrt{x}}\varepsilon(\bar{\chi})x\sqrt{x}\,\Psi(x,\chi) \\ &= \varepsilon(\chi)\varepsilon(\bar{\chi})\Psi(x,\chi), \end{aligned}\]
\Pg{492}also, weil $\Psi(x,\chi)$ nicht identisch verschwindet,
\[\varepsilon(\chi)\varepsilon(\bar{\chi}) = 1,\]
und $\varepsilon(\bar{\chi})$ ist auch hier zu $\varepsilon(\chi)$ konjugiert, wie folgende Überlegung ergibt. Es ist
\[\begin{aligned} \tau(\chi) &= \sum\limits_{n=1}^{k}\chi(n)e^{\frac{2\pi ni}{k}} \\ &= i\sum\limits_{n=1}^{k}\chi(n)\sin\frac{2n\pi}{k} \end{aligned}\]
konjugiert zu
\[\begin{aligned} -i\sum\limits_{n=1}^{k}\bar{\chi}(n)\sin\frac{2n\pi}{k} &= -\sum\limits_{n=1}^{k}\bar{\chi}(n)e^{\frac{2\pi ni}{k}} \\ &= -\tau(\bar{\chi}), \end{aligned}\]
also
\[\varepsilon(\chi) = \frac{-i\tau(\chi)}{\sqrt{k}}\]
konjugiert zu
\[\begin{aligned} \frac{i(-\tau(\chi))}{\sqrt{k}}\Sic{25} &= \frac{-i\tau(\bar{\chi})}{\sqrt{k}} \\ &= \varepsilon(\bar{\chi}). \end{aligned}\]

In beiden Fällen läßt sich übrigens die Gleichung
\[|\varepsilon(\chi)| = 1,\]
d. h.
\[\begin{gathered} \frac{|\tau(\chi)|}{\sqrt{k}} = 1, \\ \left|\sum\limits_{n=1}^{k}\chi(n)e^{\frac{2\pi ni}{k}}\right| = \sqrt{k} \end{gathered}\]
folgendermaßen direkt beweisen. Es werde für jede $k$te Einheitswurzel
\[\eta_m = e^{\frac{2m\pi i}{k}} \qquad (m = 0, 1, \cdots, k-1)\]
die Summe
\[\sum\limits_{n=1}^{k}\chi(n)\eta_m^n = f(\eta_m)\]
gesetzt. Zu beweisen ist
\[|f(\eta_1)|^2 = k,\]
d. h.
\[\sum\limits_{n=1}^{k}\chi(n)\eta_1^n \cdot \sum\limits_{n=1}^{k}\bar{\chi}(n)\eta_1^{-n} = k.\]

\Pg{493}Wir betrachten nun für jedes $m = 0, 1, \cdots, k-1$ den entsprechenden Ausdruck
\[\begin{aligned} g(\eta_m) &= |f(\eta_m)|^2 \\ &= \sum\limits_{n=1}^{k}\chi(n)\eta_m^n \cdot \sum\limits_{n=1}^{k}\bar{\chi}(n)\eta_m^{-n} \\ &= \sum\limits_{n=1}^{k}\chi(n)\eta_m^n \cdot \sum\limits_{q=1}^{k}\bar{\chi}(q)\eta_m^{-q}. \end{aligned}\]

Wenn für
\[(q, k) = 1\]
jedesmal $q'$ durch die Kongruenz
\[qq' \equiv 1 \pmod{k}\]
bestimmt wird, so ist
\[\begin{aligned} \chi(q)\chi(q') &= 1, \\ \bar{\chi}(q) &= \chi(q'); \end{aligned}\]
daher ist
\[g(\eta_m) = \sum\limits_{n}\chi(n)\eta_m^n \cdot \sum\limits_{q}\chi(q')\eta_m^{-q},\]
wo $n$ und $q$ je ein Restsystem zu $k$ teilerfremder Zahlen modulo $k$ durchlaufen, also
\FA{127-2}\[g(\eta_m) = \sum\limits_{n,q}\chi(nq')\eta_m^{n-q}. \tag{2}\]

Nun ist, wie in \Go{\Here-s-126}{§~126} festgestellt wurde, für jedes $m = 0, 1, \cdots, k-1$
\[f(\eta_m) = \bar{\chi}(m)f(\eta_1),\]
also
\[g(\eta_m) = |f(\eta_m)|^2 \left\{\begin{array}{ll} = 0 & \text{für } (m, k) > 1, \\ = g(\eta_1) & \text{für } (m, k) = 1. \end{array}\right.\]
Daher ist
\FA{127-3}\[\sum\limits_{m=0}^{k-1}g(\eta_m) = \varphi(k)g(\eta_1). \tag{3}\]

Andererseits ist nach \FR{127-2}{(2)}
\[\sum\limits_{m=0}^{k-1}g(\eta_m) = \sum\limits_{n,q}\chi(nq')\sum\limits_{m=0}^{k-1}\eta_m^{n-q}.\]
Bekanntlich ist
\[\sum\limits_{m=0}^{k-1}\eta_m^r \left\{\begin{array}{l} = k \text{ für } r \equiv 0 \pmod{k}, \\ = 0 \text{ für } r \not\equiv 0 \pmod{k}. \end{array}\right.\]
\Pg{494}Daher ergibt sich
\[\begin{aligned} \sum\limits_{m=0}^{k-1}g(\eta_m) &= k\sum\limits_{n}\chi(nn') \\ &= k\sum\limits_{n}\chi(1) \\ &= k\varphi(k), \end{aligned}\]
also in Verbindung mit \FR{127-3}{(3)}
\[\begin{aligned} \varphi(k)g(\eta_1) &= k\varphi(k), \\ g(\eta_1) &= k, \end{aligned}\]
was zu beweisen war.

\Sect{128}{§~128.\SourceMark{128}}{Die Funktionen $\xi(s,\chi)$ und die Funktionalgleichung für $L(s,\chi)$.}{§ 128. Die Funktionen ξ(s,χ) und die Funktionalgleichung für L(s,χ).}

Es sei immer noch $\chi$ ein eigentlicher Charakter modulo $k > 2$.

1. Es sei
\[\chi(-1) = 1.\]
Für $\sigma > 1$ folgt aus
\[\begin{aligned} \Gamma\left(\frac{s}{2}\right) &= \int\limits_{0}^{\infty}e^{-x}x^{\frac{s}{2}-1}\,dx \\ &= \int\limits_{0}^{\infty}e^{-\frac{n^2\pi x}{k}}\left(\frac{n^2\pi x}{k}\right)^{\frac{s}{2}-1}\frac{n^2\pi}{k}\,dx \end{aligned}\]
die Gleichung
\FA{128-1}\[\left(\frac{\pi}{k}\right)^{-\frac{s}{2}}\Gamma\left(\frac{s}{2}\right)\frac{1}{n^s} = \int\limits_{0}^{\infty}e^{-\frac{n^2\pi x}{k}}x^{\frac{s}{2}-1}\,dx, \tag{1}\]
also durch Multiplikation mit $\chi(n)$ und Summation, da alles absolut konvergiert,
\[\left(\frac{\pi}{k}\right)^{-\frac{s}{2}}\Gamma\left(\frac{s}{2}\right)L(s,\chi) = \int\limits_{0}^{\infty}x^{\frac{s}{2}-1}\sum\limits_{n=1}^{\infty}\chi(n)e^{-\frac{n^2\pi x}{k}}\,dx.\]
Es werde --- vorläufig für $\sigma > 1$ --- die analytische Funktion $\xi(s,\chi)$ von $s$ (im vorliegenden Falle 1.) durch
\[\xi(s,\chi) = \left(\frac{\pi}{k}\right)^{-\frac{s}{2}}\Gamma\left(\frac{s}{2}\right)L(s,\chi)\]
\Pg{495}definiert; dann ist also dort
\[\xi(s, \chi) = \frac{1}{2}\int\limits_{0}^{\infty} \Psi(x, \chi) x^{\frac{s}{2}-1}\,dx.\]

2. Es sei
\[\chi(-1) = -1.\]
Dann ist für $\sigma > 1$, wenn in \FR{128-1}{(1)} $s + 1$ statt $s$ geschrieben wird,
\[\left(\frac{\pi}{k}\right)^{-\frac{s+1}{2}} \Gamma\left(\frac{s+1}{2}\right) \frac{1}{n^s} = \int\limits_{0}^{\infty} n e^{-\frac{n^2 \pi x}{k}} x^{\frac{s-1}{2}}\,dx,\]
also, wenn mit $\chi(n)$ multipliziert und summiert wird, wegen der Konvergenz des Integrals der Summe der absoluten Beträge
\[\left(\frac{\pi}{k}\right)^{-\frac{s+1}{2}} \Gamma\left(\frac{s+1}{2}\right) L(s, \chi) = \int\limits_{0}^{\infty} x^{\frac{s-1}{2}} \sum\limits_{n=1}^{\infty} \chi(n)\, n e^{-\frac{n^2 \pi x}{k}}\,dx.\]
Es werde --- vorläufig für $\sigma > 1$ --- die analytische Funktion $\xi(s, \chi)$ (im vorliegenden Falle 2.) durch
\[\xi(s, \chi) = \left(\frac{\pi}{k}\right)^{-\frac{s+1}{2}} \Gamma\left(\frac{s+1}{2}\right) L(s, \chi)\]
definiert; dann ist für $\sigma > 1$
\[\xi(s, \chi) = \frac{1}{2}\int\limits_{0}^{\infty} \Psi(x, \chi) x^{\frac{s-1}{2}}\,dx.\]

Von nun an kann ich beide Fälle in einen zusammenfassen. Ich definiere
\[\begin{aligned} \mathfrak{a} &= 0 \text{ im Falle } \chi(-1) = 1, \\ \mathfrak{a} &= 1 \text{ im Falle } \chi(-1) = -1, \end{aligned}\]
setze also in beiden Fällen für $\sigma > 1$
\[\left(\frac{\pi}{k}\right)^{-\frac{s+\mathfrak{a}}{2}} \Gamma\left(\frac{s+\mathfrak{a}}{2}\right) L(s, \chi) = \xi(s, \chi)\]
und habe in beiden Fällen für $\sigma > 1$ gefunden:
\FA{128-2}\[\xi(s, \chi) = \frac{1}{2}\int\limits_{0}^{\infty} \Psi(x, \chi) x^{\frac{s+\mathfrak{a}}{2}-1}\,dx. \tag{2}\]
\Pg{496}Die Funktionalgleichung für $\Psi$ in beiden Fällen läßt sich jetzt so als eine Formel schreiben:
\FA{128-3}\[\Psi(x, \chi) = \frac{\varepsilon(\chi)}{x^{\frac{1}{2}+\mathfrak{a}}} \Psi\left(\frac{1}{x}, \bar{\chi}\right), \tag{3}\]
wo
\[|\varepsilon(\chi)| = 1\]
ist.

Die rechte Seite von \FR{128-2}{(2)} werde nun in
\[\xi(s, \chi) = \frac{1}{2}\int\limits_{0}^{1} \Psi(x, \chi) x^{\frac{s+\mathfrak{a}}{2}-1}\,dx + \frac{1}{2}\int\limits_{1}^{\infty} \Psi(x, \chi) x^{\frac{s+\mathfrak{a}}{2}-1}\,dx\]
zerlegt. Nach \FR{128-3}{(3)} ist hierin
\[\begin{aligned} \int\limits_{0}^{1} \Psi(x, \chi) x^{\frac{s+\mathfrak{a}}{2}-1}\,dx &= \varepsilon(\chi)\int\limits_{0}^{1} \Psi\left(\frac{1}{x}, \bar{\chi}\right) x^{\frac{s+\mathfrak{a}}{2}-1-\frac{1}{2}-\mathfrak{a}}\,dx \\ &= \varepsilon(\chi)\int\limits_{\infty}^{1} \Psi(y, \bar{\chi}) y^{-\frac{s+\mathfrak{a}}{2}+1+\frac{1}{2}+\mathfrak{a}} \left(-\frac{dy}{y^2}\right) \\ &= \varepsilon(\chi)\int\limits_{1}^{\infty} \Psi(x, \bar{\chi}) x^{\frac{1-s+\mathfrak{a}}{2}-1}\,dx, \end{aligned}\]
also
\FA{128-4}\[\xi(s, \chi) = \frac{1}{2}\int\limits_{1}^{\infty} \Psi(x, \chi) x^{\frac{s+\mathfrak{a}}{2}-1}\,dx + \frac{1}{2}\varepsilon(\chi)\int\limits_{1}^{\infty} \Psi(x, \bar{\chi}) x^{\frac{1-s+\mathfrak{a}}{2}-1}\,dx. \tag{4}\]

Nun ist die rechte Seite von \FR{128-4}{(4)} in jedem endlichen Gebiet der $s$-Ebene die gleichmäßige Grenze einer ganzen Funktion (nämlich der mit den oberen Integralgrenzen $\eta$ statt $\infty$ entstehenden Funktion für $\eta = \infty$); $\xi(s, \chi)$ ist also eine ganze Funktion, folglich
\[L(s, \chi) = \left(\frac{\pi}{k}\right)^{\frac{s+\mathfrak{a}}{2}} \frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} \xi(s, \chi)\]
ebenfalls, was wir im \Go{\Here-s-124}{§~124} auf anderem Wege schon bewiesen hatten.

Zugleich ersieht man, daß im Falle $\mathfrak{a} = 0$ die Funktion $L(s, \chi)$ für
\[s = 0, -2, -4, \cdots\]
verschwindet, im Falle $\mathfrak{a} = 1$ für
\[s = -1, -3, -5, \cdots,\]
\Pg{497}und zwar von der ersten Ordnung plus der etwaigen Ordnung der Nullstelle von $\xi(s, \chi)$ in dem betreffenden Punkt. Ferner: Die übrigen etwaigen Nullstellen von $L(s, \chi)$ sind mit denen von $\xi(s, \chi)$ identisch.

Nun die Hauptsache! $\xi(s, \chi)$, also $L(s, \chi)$ genügt einer Funktionalgleichung. Wenn man nämlich in \FR{128-4}{(4)} $1 - s$ statt $s$ und zugleich $\bar{\chi}$ statt $\chi$ schreibt, so bekommt man
\[\begin{aligned} \xi(1 - s, \bar{\chi}) &= \frac{1}{2}\int\limits_{1}^{\infty} \Psi(x, \bar{\chi}) x^{\frac{1-s+\mathfrak{a}}{2}-1}\,dx + \frac{1}{2}\varepsilon(\bar{\chi})\int\limits_{1}^{\infty} \Psi(x, \chi) x^{\frac{s+\mathfrak{a}}{2}-1}\,dx \\ &= \frac{1}{\varepsilon(\chi)} \xi(s, \chi), \end{aligned}\]
da ja
\[\frac{1}{\varepsilon(\chi)} = \varepsilon(\bar{\chi})\]
ist. Also ist
\FA{128-5}\[\xi(s, \chi) = \varepsilon(\chi)\xi(1 - s, \bar{\chi}), \tag{5}\]
d. h.:

{\itshape Die Funktion $\xi$ bleibt bis auf einen konstanten Faktor vom absoluten Betrage $1$ ungeändert, wenn zugleich $s$ durch $1 - s$ und $\chi$ durch $\bar{\chi}$ ersetzt wird.\par}

Da $L(s, \chi)$ sich nur um triviale (d. h. zu den klassischen analytischen Funktionen gehörende) Faktoren von $\xi(s, \chi)$ unterscheidet, so ist dies also eine Funktionalgleichung zwischen $L(s, \chi)$ und $L(1 - s, \bar{\chi})$.

Aus \FR{128-5}{(5)} folgt, da für $\sigma > 1$
\[L(s, \chi) \neq 0,\]
also
\[\begin{gathered} \xi(s, \chi) \neq 0, \\ \xi(s, \bar{\chi}) \neq 0 \end{gathered}\]
ist, daß für $\sigma < 0$
\[\xi(s, \chi) \neq 0\]
ist. Alle Nullstellen von $\xi(s, \chi)$ gehören also dem Streifen
\[0 \leq \sigma \leq 1\]
an. Übrigens ist
\[L(1, \chi) \neq 0,\]
also
\[\begin{gathered} \xi(1, \chi) \neq 0, \\ \xi(1, \bar{\chi}) \neq 0, \\ \xi(0, \chi) \neq 0. \end{gathered}\]
\Pg{498}$L(s, \chi)$ hat also in der Halbebene $\sigma < 0$ nur die trivialen Wurzeln erster Ordnung
\[\begin{array}{rll} -2q & (q \geq 1 \text{ und ganz}) & \text{für } \mathfrak{a} = 0, \\ -(2q - 1) & (q \geq 1 \text{ und ganz}) & \text{für } \mathfrak{a} = 1, \end{array}\]
zusammengefaßt
\[\mathfrak{a} - 2q \qquad (q \geq 1 \text{ und ganz});\]
außerdem hat $L(s)$ für $\mathfrak{a} = 0$ die Nullstelle erster Ordnung $0$. Alle anderen etwaigen Nullstellen von $L(s)$ gehören dem Streifen
\[0 \leq \sigma \leq 1\]
an und sind von $0$ und $1$ verschieden.

Übrigens ist --- was aber für das nächstfolgende unerheblich ist --- nach \Go{\Here-s-115}{§~115} für $\sigma = 1$
\[L(s, \chi) \neq 0,\]
also für $\sigma = 1$
\[\begin{gathered} \xi(s, \chi) \neq 0, \\ \xi(s, \bar{\chi}) \neq 0, \end{gathered}\]
folglich für $\sigma = 0$
\[\xi(s, \chi) \neq 0,\]
also für $\sigma = 0$, $t \gtrless 0$
\[L(s, \chi) \neq 0.\]

Alle nicht trivialen (d. h. von $\mathfrak{a} - 2q$ nebst $0$ für $\mathfrak{a} = 0$ verschiedenen) Nullstellen von $L(s, \chi)$ gehören also dem Streifen
\[0 < \sigma < 1\]
an.

\setcounter{footnote}{0}\PaperStart{32}{31. Die Produktzerlegung der ganzen Funktionen L(s, χ) bzw. (s - 1) L(s, χ) für eigentliche und uneigentliche Charaktere.}
\PartTitle{Einunddreißigstes Kapitel.}{Die Produktzerlegung der ganzen Funktionen $L(s, \chi)$ bzw. $(s - 1) L(s, \chi)$ für eigentliche und uneigentliche Charaktere.}

\Sect{129}{§~129.\SourceMark{129}}{Hilfssätze über ganze Funktionen.}{§ 129. Hilfssätze über ganze Funktionen.}

\textbf{Satz:} {\itshape Es sei
\[1 \leq \vartheta < 2,\]
$\xi_1, \xi_2, \cdots$ eine Folge von unendlich vielen von Null verschiedenen komplexen Zahlen derart, daß bei allen $\delta > 0$ \Pg{499}
\[\sum\limits_{n=1}^{\infty}\frac{1}{|\xi_n|^{\vartheta+\delta}}=\sum\limits_{n=1}^{\infty}\frac{1}{r_n^{\vartheta+\delta}}\]
konvergiert. Dann genügt die ganze Funktion
\[f(x)=\prod\limits_{n=1}^{\infty}\left(1-\frac{x}{\xi_n}\right)e^{\frac{x}{\xi_n}}\]
bei jedem $\delta>0$ für alle hinreichend großen $r=|x|$ und alle zugehörigen Amplituden der Ungleichung
\[|f(x)|<e^{r^{\vartheta+\delta}}.\]
\par}

\textbf{Beweis:} Ohne Beschränkung der Allgemeinheit sei
\[0<r_1\leq r_2\leq r_3\leq\cdots.\]
Es werde $q=q(r)$ für $r\geq\frac{r_1}{2}$ als die kleinste ganze Zahl definiert, welche den Ungleichungen
\[r_q\leq 2r\leq r_{q+1}\]
genügt, und das Produkt $f(x)$, welches bekanntlich eine ganze Funktion definiert, werde in
\[\begin{aligned} f(x)&=\prod\limits_{n=1}^{q}\left(1-\frac{x}{\xi_n}\right)e^{\frac{x}{\xi_n}}\prod\limits_{n=q+1}^{\infty}\left(1-\frac{x}{\xi_n}\right)e^{\frac{x}{\xi_n}}\\ &=\Pi_1\Pi_2 \end{aligned}\]
zerlegt. Dann ist
\[\begin{aligned} |\Pi_1|&\leq\prod\limits_{n=1}^{q}\left(1+\frac{r}{r_n}\right)e^{\frac{r}{r_n}}\\ &<\prod\limits_{n=1}^{q}e^{\frac{r}{r_n}}e^{\frac{r}{r_n}}\\ &=e^{2r\sum\limits_{n=1}^{q}\frac{1}{r_n}}\\ &=e^{2r\sum\limits_{n=1}^{q}\frac{1}{r_n^{\vartheta+\frac{\delta}{4}}}r_n^{\vartheta-1+\frac{\delta}{4}}}\\ &\leq e^{2r\,r_q^{\vartheta-1+\frac{\delta}{4}}\sum\limits_{n=1}^{q}\frac{1}{r_n^{\vartheta+\frac{\delta}{4}}}} \end{aligned}\]
\Pg{500}
\[\begin{aligned}{}&\leq e^{2r(2r)^{\vartheta-1+\frac{\delta}{4}}\sum\limits_{n=1}^{q}\frac{1}{r_n^{\vartheta+\frac{\delta}{4}}}}\\ &<e^{(2r)^{\vartheta+\frac{\delta}{4}}\sum\limits_{n=1}^{\infty}\frac{1}{r_n^{\vartheta+\frac{\delta}{4}}}}, \end{aligned}\]
also von einem gewissen $r$ an
\[|\Pi_1|<e^{r^{\vartheta+\frac{\delta}{2}}}.\]

Ferner ist für $|u|\leq\frac{1}{2}$
\[\begin{aligned} |(1-u)e^u|&=\left|e^{-\frac{u^2}{2}-\frac{u^3}{3}-\cdots}\right|\\ &\leq e^{|u|^2+|u|^3+\cdots}\\ &=e^{\frac{|u|^2}{1-|u|}}\\ &\leq e^{2|u|^2}. \end{aligned}\]
In $\Pi_2$ ist stets
\[\begin{aligned} \left|\frac{x}{\xi_n}\right|&=\frac{r}{r_n}\\ &\leq\frac{1}{2}; \end{aligned}\]
daher ist
\FA{129-1}\[|\Pi_2|\leq e^{2\sum\limits_{n=q+1}^{\infty}\left(\frac{r}{r_n}\right)^2}.\tag{1}\]
Im Falle\footnote{Übrigens würde es genügen, diesen Fall zu betrachten, da die Behauptung des Satzes mit jedem $\delta$ für jedes größere gilt.}
\[\vartheta+\frac{\delta}{4}<2\]
ist daher
\[\begin{aligned} |\Pi_2|&<e^{2\sum\limits_{n=q+1}^{\infty}\left(\frac{r}{r_n}\right)^{\vartheta+\frac{\delta}{4}}}\\ &=e^{2r^{\vartheta+\frac{\delta}{4}}\sum\limits_{n=q+1}^{\infty}\frac{1}{r_n^{\vartheta+\frac{\delta}{4}}}}\\ &<e^{2r^{\vartheta+\frac{\delta}{4}}\sum\limits_{n=1}^{\infty}\frac{1}{r_n^{\vartheta+\frac{\delta}{4}}}}, \end{aligned}\]
\Pg{501}also von einem gewissen $r$ an
\[|\Pi_2|<e^{r^{\vartheta+\frac{\delta}{2}}}.\]
Im Falle
\[\vartheta+\frac{\delta}{4}\geq 2\]
ergibt sich aus \FR{129-1}{(1)} für $r\geq 1$ weiter
\[\begin{aligned} |\Pi_2|&<e^{2r^2\sum\limits_{n=1}^{\infty}\frac{1}{r_n^2}}\\ &\leq e^{2r^{\vartheta+\frac{\delta}{4}}\sum\limits_{n=1}^{\infty}\frac{1}{r_n^2}}, \end{aligned}\]
also auch von einem gewissen $r$ an
\[|\Pi_2|<e^{r^{\vartheta+\frac{\delta}{2}}}.\]

Für alle hinreichend großen $r$ ist daher in jedem Falle
\[\begin{aligned} |f(x)|&=|\Pi_1||\Pi_2|\\ &<e^{2r^{\vartheta+\frac{\delta}{2}}}, \end{aligned}\]
was von einem gewissen $r$ an
\[<e^{r^{\vartheta+\delta}}\]
ist.

\textbf{Satz:} {\itshape Es sei $g(x)$ eine ganze Funktion,
\[g(0)\neq 0\]
und
\[g(x)=O(e^{r^{\vartheta}}),\]
wo
\[1\leq\vartheta<2\]
ist. Dann ist entweder
\[g(x)=Ae^{Bx}\]
oder
\[\begin{aligned} g(x)&=Ae^{Bx}\prod\limits_{n=1}^{\nu}\left(1-\frac{x}{\xi_n}\right)e^{\frac{x}{\xi_n}}\\ &=Ae^{B'x}\prod\limits_{n=1}^{\nu}\left(1-\frac{x}{\xi_n}\right), \end{aligned}\]
\Pg{502}oder $g(x)$ hat unendlich viele Wurzeln $\xi_n$, für welche
\FA{129-2}\[\sum\limits_{n=1}^{\infty}\frac{1}{r_n^{\vartheta+\delta}}\tag{2}\]
bei jedem $\delta>0$ konvergiert, und es ist
\[g(x)=Ae^{Bx}\prod\limits_{n=1}^{\infty}\left(1-\frac{x}{\xi_n}\right)e^{\frac{x}{\xi_n}},\]
d. h. in der \Example{116}Produktzerlegung genügen nicht nur im Produkt konvergenzerzeugende Faktoren ersten Grades (was aus der Konvergenz von \FR{129-2}{(2)} für $\delta=2-\vartheta$ folgt), sondern vor dem Produkt steht alsdann auch nur eine lineare Funktion im Exponenten.\par}

\textbf{Beweis:} Ich zeige zunächst, daß im Falle unendlich vieler Wurzeln die Reihe \FR{129-2}{(2)} konvergiert. Die Wurzeln seien nach wachsenden absoluten Beträgen geordnet. Für irgend ein festes $n$ werde
\[G(x)=\left(1-\frac{x}{\xi_1}\right)\cdots\left(1-\frac{x}{\xi_n}\right)\]
gesetzt. Dann ist für $|x|=3r_n$ nach Voraussetzung
\[\begin{aligned} |g(x)|&<ae^{(3r_n)^{\vartheta}},\\ \left|\frac{g(x)}{G(x)}\right|&<\frac{ae^{(3r_n)^{\vartheta}}}{2^n}, \end{aligned}\]
also
\[\begin{aligned} |g(0)|&<\frac{ae^{(3r_n)^{\vartheta}}}{2^n},\\ n\log 2+\log|g(0)|&<\log a+(3r_n)^{\vartheta}\\ &<\log a+9r_n^{\vartheta}, \end{aligned}\]
also von einem gewissen $n$ an
\[\begin{aligned} 9r_n^{\vartheta}&>\frac{n}{2},\\ r_n^{\vartheta}&>\frac{n}{18},\\ \frac{1}{r_n}&<\frac{18^{\frac{1}{\vartheta}}}{n^{\frac{1}{\vartheta}}}, \end{aligned}\]
\Pg{503}folglich für $\delta > 0$
\[\frac{1}{r_n^{\vartheta+\delta}} < \frac{18^{\frac{\vartheta+\delta}{\vartheta}}}{n^{\frac{\vartheta+\delta}{\vartheta}}},\]
womit die Konvergenz von \FR{129-2}{(2)} für alle $\delta > 0$ bewiesen ist.

Da hiernach speziell
\[\sum\limits_{n=1}^{\infty} \frac{1}{r_n^2}\]
konvergiert, ist also im Falle unendlich vieler Wurzeln
\FA{129-3}\[g(x) = e^{k(x)} \prod\limits_{n=1}^{\infty} \left(1 - \frac{x}{\xi_n}\right) e^{\frac{x}{\xi_n}}, \tag{3}\]
wo $k(x)$ eine ganze Funktion ist; im Falle endlich vieler Wurzeln ist jedenfalls
\FA{129-4}\[g(x) = e^{k(x)} \prod\limits_{n=1}^{\nu} \left(1 - \frac{x}{\xi_n}\right), \tag{4}\]
im Falle keiner Wurzel
\FA{129-5}\[g(x) = e^{k(x)}, \tag{5}\]
wo $k(x)$ jedesmal ganz ist. Es bleibt zu beweisen, daß in \FR{129-3}{(3)}, \FR{129-4}{(4)} und \FR{129-5}{(5)} $k(x)$ eine lineare Funktion ist.

Es werde in jedem der drei Fälle
\[g(x) = e^{k(x)} f(x)\]
gesetzt.

Im Falle unendlich vieler Wurzeln ist also
\[f(x) = \prod\limits_{n=1}^{\infty} \left(1 - \frac{x}{\xi_n}\right) e^{\frac{x}{\xi_n}}\]
und infolgedessen
\[\begin{aligned} f(x) f(-x) &= \prod\limits_{n=1}^{\infty} \left( \left(1 - \frac{x}{\xi_n}\right) e^{\frac{x}{\xi_n}} \left(1 + \frac{x}{\xi_n}\right) e^{-\frac{x}{\xi_n}} \right) \\ &= \prod\limits_{n=1}^{\infty} \left(1 - \frac{x^2}{\xi_n^2}\right) \end{aligned}\]
eine ganze Funktion von $y = x^2$, nämlich
\[\prod\limits_{n=1}^{\infty} \left(1 - \frac{y}{\xi_n^2}\right);\]
\Pg{504}dieselbe hat die Wurzeln $y = \xi_n^2$, für welche die Summe der reziproken $\left(\frac{\vartheta}{2} + \delta\right)$ten Potenzen bei jedem $\delta > 0$ absolut konvergiert. $\frac{\vartheta}{2}$ ist kleiner als 1. Deshalb gibt es bei gegebenem $\delta > 0$ nach dem ersten Satz des \Go{\Here-s-74}{§~74} unendlich viele Kreise um $y = 0$, d. h. unendlich viele Kreise um $x = 0$, unter denen beliebig große vorkommen, so daß
\[\left| \prod\limits_{n=1}^{\infty} \left(1 - \frac{y}{\xi_n^2}\right) \right| > e^{-|y|^{\frac{\vartheta}{2} + \frac{\delta}{2}}},\]
d. h.
\[|f(x)| |f(-x)| > e^{-r^{\vartheta+\delta}}\]
ist. Ferner ist nach dem vorigen Satz für alle hinreichend großen $r$
\[|f(x)| < e^{r^{\vartheta+\delta}},\]
also auch
\[|f(-x)| < e^{r^{\vartheta+\delta}};\]
folglich ist für passend gewählte beliebig große $r$
\[\begin{aligned} |f(x)| &> \frac{e^{-r^{\vartheta+\delta}}}{|f(-x)|} \\ &> e^{-2r^{\vartheta+\delta}}. \end{aligned}\]
Im Falle endlich vieler Wurzeln ist gewiß für alle hinreichend großen $r$
\[\begin{aligned} |f(x)| &= \left| \prod\limits_{n=1}^{\nu} \left(1 - \frac{x}{\xi_n}\right) \right| \\ &> 1 \\ &> e^{-2r^{\vartheta+\delta}}, \end{aligned}\]
im Falle keiner Wurzel für alle $r > 0$
\[\begin{aligned} |f(x)| &= 1 \\ &> e^{-2r^{\vartheta+\delta}}. \end{aligned}\]

In jedem Falle ist also für passend gewählte beliebig große $r$
\[|f(x)| > e^{-2r^{\vartheta+\delta}}.\]
Auf diesen Kreisen ist
\[\begin{aligned} a e^{r^{\vartheta+\delta}} &> |g(x)| \\ &= e^{\Re k(x)} |f(x)| \\ &> e^{\Re k(x)} e^{-2r^{\vartheta+\delta}}, \\ \Re k(x) &< 3 r^{\vartheta+\delta} + \log a. \end{aligned}\]
\Pg{505}Nach dem Schlußsatz des \Go{\Here-s-73}{§~73} ist also in
\[k(x) = \sum\limits_{n=0}^{\infty} k_n x^n\]
für alle $n \geq 2$
\[k_n = 0,\]
was zu beweisen war.

\Sect{130}{§~130.\SourceMark{130}}{Anwendung auf $\xi(s, \chi)$.}{§ 130. Anwendung auf ξ(s, χ).}

Ich behaupte, daß die einem eigentlichen Charakter modulo $k > 1$ entsprechende Funktion
\[\xi(s, \chi),\]
welche nach \Go{\Here-s-128}{§~128} ganz ist und für $s = 0$ nicht verschwindet, die Voraussetzung des letzten Satzes erfüllt, sogar für alle $\vartheta > 1$. Ich behaupte also, daß für jedes $\vartheta > 1$, $|s| = r$ gesetzt,
\FA{130-1}\[\xi(s, \chi) = O(e^{r^{\vartheta}}) \tag{1}\]
ist.

Wegen
\[\xi(s, \chi) = \varepsilon(\chi) \xi(1 - s, \bar{\chi})\]
brauche ich \FR{130-1}{(1)} nur für $\sigma \geq \frac{1}{2}$ zu konstatieren. Nun ist
\[\xi(s, \chi) = \left(\frac{\pi}{k}\right)^{-\frac{s+\mathfrak{a}}{2}} \Gamma\left(\frac{s+\mathfrak{a}}{2}\right) L(s, \chi),\]
also für $\sigma \geq \frac{1}{2}$
\[\xi(s, \chi) = \left(\frac{\pi}{k}\right)^{-\frac{s+\mathfrak{a}}{2}} \Gamma\left(\frac{s+\mathfrak{a}}{2}\right) \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s}.\]
Hierin ist für $\sigma \geq \frac{1}{2}$
\[\left(\frac{\pi}{k}\right)^{-\frac{s+\mathfrak{a}}{2}}\Sic{26} \leq e^{\frac{r+1}{2} \left| \log \frac{\pi}{k} \right|},\]
ferner nach \Go{\Here-s-75}{§~75}, falls nur bei gegebenem $\delta > 0$ die Zahl $r$ hinreichend groß ist,
\[\begin{aligned} \left| \Gamma\left(\frac{s+\mathfrak{a}}{2}\right) \right| &\leq \Gamma\left(\frac{\sigma+\mathfrak{a}}{2}\right) \\ &< e^{r^{1+\delta}}. \end{aligned}\]
\Pg{506}Endlich ist für $\sigma \geq \frac{1}{2}$
\[\begin{aligned} \left| \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s} \right| &= \left| \sum\limits_{n=1}^{\infty} S(n) \left(\frac{1}{n^s} - \frac{1}{(n+1)^s}\right) \right| \\ &\leq |s| \sum\limits_{n=1}^{\infty} k \frac{1}{n^{\frac{3}{2}}} \\ &= k \zeta(\tfrac{3}{2}) r. \end{aligned}\]
Dies besagt
\[\xi(s, \chi) = O\left(e^{r^{1+2\delta}}\right),\]
also für alle $\vartheta > 1$
\[\xi(s, \chi) = O\left(e^{r^{\vartheta}}\right).\]

Nach dem zweiten Satz des \Go{\Here-s-129}{vorigen Paragraphen} ist also
\FA{130-2}\[\xi(s, \chi) = A e^{Bs} \prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}}, \tag{2}\]
wo im Falle unendlich vieler $\varrho$
\[\sum\limits_{\varrho} \frac{1}{|\varrho|^{1+\delta}}\]
für alle $\delta > 0$ konvergiert.

Es ist leicht einzusehen, daß unendlich viele $\varrho$ vorhanden sind. Denn sonst wäre nach \FR{130-2}{(2)} für ein konstantes $c_1$
\[\xi(s, \chi) = O(e^{c_1 r});\]
wegen
\[\left| \frac{1}{L(s, \chi)} \right| < c_2 \text{ für } s \geq 2\]
wäre also für reelles, ins Unendliche wachsendes $s$
\[\begin{aligned} \Gamma\left(\frac{s+\mathfrak{a}}{2}\right) &= \xi(s, \chi) \left(\frac{\pi}{k}\right)^{\frac{s+\mathfrak{a}}{2}} \frac{1}{L(s, \chi)} \\ &= O(e^{c_3 s}), \end{aligned}\]
d. h.
\[\Gamma(s) = O(e^{c_4 s}),\]
während doch z. B. für ganze $s > 0$
\[\begin{aligned} \Gamma(s) &= (s-1)! \\ &= e^{\log((s-1)!)} \\ &= e^{s \log s + O(s)} \end{aligned}\]
ist.

\Pg{507}Damit ist auch die Existenz unendlich vieler nicht \Example{142}trivialer Nullstellen von $L(s, \chi)$ bewiesen.

Ob nicht vielleicht schon
\FA{130-3}\[\sum\limits_{\varrho} \frac{1}{|\varrho|} \tag{3}\]
konvergiert, d. h. im Produkt die konvergenzerzeugenden Faktoren ersten Grades unnötig sind, bleibe vorläufig dahingestellt. Es wird bald als Nebenresultat herausfallen, daß \FR{130-3}{(3)} divergiert.

Aus \FR{130-2}{(2)} folgt für das zugehörige $L(s, \chi)$
\FA{130-4}\[\begin{aligned} L(s, \chi) &= \left(\frac{\pi}{k}\right)^{\frac{s+\mathfrak{a}}{2}} \frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} A e^{Bs} \prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}} \\ &= a e^{bs} \frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} \prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}}. \end{aligned} \tag{4}\]
Wenn man die kanonische Produktzerlegung der ganzen Funktion $L(s, \chi)$ haben will, so hat man für $\mathfrak{a} = 0$ zu setzen:
\[\begin{aligned} \frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} &= \frac{1}{\Gamma\left(\frac{s}{2}\right)} \\ &= e^{\frac{Cs}{2}} \frac{s}{2} \prod\limits_{n=1}^{\infty} \left(1 + \frac{s}{2n}\right) e^{-\frac{s}{2n}}; \end{aligned}\]
für $\mathfrak{a} = 1$ ist
\[\begin{aligned} \frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} &= \frac{1}{\Gamma\left(\frac{s+1}{2}\right)} \\ &= e^{\frac{C(s+1)}{2}} \frac{s+1}{2} \prod\limits_{n=1}^{\infty} \left(1 + \frac{s+1}{2n}\right) e^{-\frac{s+1}{2n}} \\ &= e^{\frac{C(s+1)}{2}} \frac{s+1}{2} \prod\limits_{n=1}^{\infty} \left(1 + \frac{s}{2n+1}\right) e^{-\frac{s}{2n} + \log \frac{2n+1}{2n} - \frac{1}{2n}} \\ &= e^{\frac{C(s+1)}{2}} \frac{s+1}{2} e^{s \sum\limits_{n=1}^{\infty} \left(\frac{1}{2n+1} - \frac{1}{2n}\right) + \sum\limits_{n=1}^{\infty} \left(\log \left(1 + \frac{1}{2n}\right) - \frac{1}{2n}\right)} \prod\limits_{n=1}^{\infty} \left(1 + \frac{s}{2n+1}\right) e^{-\frac{s}{2n+1}} \\ &= a_0 e^{b_0 s} \prod\limits_{n=0}^{\infty} \left(1 + \frac{s}{2n+1}\right) e^{-\frac{s}{2n+1}}; \end{aligned}\]
\Pg{508}daher ist jedenfalls
\FA{130-5}\[L(s, \chi) = \mathfrak{A} e^{\mathfrak{B}s} s^{1-\mathfrak{a}} \prod\limits_{n=1}^{\infty} \left(1 - \frac{s}{s_n}\right) e^{\frac{s}{s_n}}, \tag{5}\]
wo $s_n$ alle von $0$ verschiedenen Wurzeln von $L(s, \chi)$ in beliebiger Reihenfolge durchläuft.

\FR{130-5}{(5)} ist die kanonische Produktdarstellung von $L(s, \chi)$; aber \FR{130-4}{(4)} ist für das Folgende viel praktischer, da die trivialen Wurzeln $\leq 0$ von den mysteriösen Wurzeln im Streifen
\[0 < \sigma < 1\]
(deren Existenz bewiesen wurde, deren genauere Lage aber ins tiefste Dunkel gehüllt ist) getrennt sind.

Für einen beliebigen Nicht-Hauptcharakter, auch, wenn er uneigentlich ist, haben wir in \Go{\Here-s-125}{§~125} konstatiert, daß
\[L(s, \chi) = \prod\limits_{\nu=1}^{\mathfrak{c}} \left(1 - \frac{\varepsilon_\nu}{p_\nu^s}\right) L_0(s, \Chi)\]
ist, wo $L_0$ ein $L$ im obigen Sinne ist, für das also \FR{130-4}{(4)} und \FR{130-5}{(5)} gelten. Jeder der endlich vielen Faktoren
\[1 - \frac{\varepsilon_\nu}{p_\nu^s}\]
ist offenbar
\[= O(e^{cr}),\]
hat also --- wie man natürlich bei der übersichtlichen Lage der Wurzeln auch direkter beweisen kann --- nach dem zweiten Satz des \Go{\Here-s-129}{§~129} im Falle $\varepsilon_\nu \neq 1$ die Produktgestalt
\[A_0 e^{B_0 s} \prod\limits_{n=1}^{\infty} \left(1 - \frac{s}{z_n}\right) e^{\frac{s}{z_n}},\]
im Falle $\varepsilon_\nu = 1$ die Produktgestalt
\[A_0 e^{B_0 s} s \prod\limits_{n=1}^{\infty} \left(1 - \frac{s}{z_n}\right) e^{\frac{s}{z_n}}.\]
Daher ist hier\footnote{Ich schreibe wieder $a$, $b$, $\mathfrak{A}$ und $\mathfrak{B}$ an der betreffenden Stelle.} nach \FR{130-4}{(4)} und in Verallgemeinerung von \FR{130-4}{(4)}
\FA{130-6}\[L(s, \chi) = a e^{bs} \frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} s^{\mathfrak{d}} \prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}}, \tag{6}\]
\Pg{509}wo $\mathfrak{d}$ die Anzahl der $\varepsilon_\nu = 1$ bezeichnet und $\varrho$ in beliebiger Reihenfolge alle diejenigen Nullstellen von $L(s, \chi)$ durchläuft, welche von $0$ und allen Nullstellen von $\frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)}$ verschieden sind; ferner ist nach \FR{130-5}{(5)} und diese Relation \FR{130-5}{(5)} enthaltend
\FA{130-7}\[L(s, \chi) = \mathfrak{A} e^{\mathfrak{B}s} s^{1-\mathfrak{a}+\mathfrak{d}} \prod\limits_{n=1}^{\infty} \left(1 - \frac{s}{s_n}\right) e^{\frac{s}{s_n}}, \tag{7}\]
wo $s_n$ in beliebiger Reihenfolge alle von Null verschiedenen Nullstellen von $L(s, \chi)$ durchläuft.

\FR{130-6}{(6)} und \FR{130-7}{(7)} gelten also für jeden Nicht-Hauptcharakter modulo $k$.

Nun genügt zufolge der Funktionalgleichung des \Go{\Here-s-128}{§~128} für $L_0(s, \Chi)$ unser allgemeines $L(s, \chi)$ folgender Funktionalgleichung. Es möge der Nicht-Hauptcharakter $\chi$ den eigentlichen Charakter $\Chi$ modulo $K \mid k$ liefern, der eo ipso gleichfalls Nicht-Hauptcharakter ist\footnote{Wenn $\chi$ selbst schon eigentlich ist, ist eben $K = k$.}; jedenfalls ist
\[\Chi(-1) = \chi(-1).\]
Es bedeute $\mathfrak{a}$ den Wert $0$ oder $1$, je nachdem $\chi(-1) = 1$ oder $= -1$ ist. Wird dann
\FA{130-8}\[L(s, \chi) = \prod\limits_{\nu=1}^{\mathfrak{c}} \left(1 - \frac{\varepsilon_\nu}{p_\nu^s}\right) \left(\frac{\pi}{K}\right)^{\frac{s+\mathfrak{a}}{2}} \frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} \xi(s, \chi) \tag{8}\]
gesetzt, so ist
\[\xi(s, \chi) = \varepsilon(\chi) \xi(1 - s, \bar{\chi}),\]
wo
\[|\varepsilon(\chi)| = 1\]
ist. Das ist eben eine Funktionalgleichung zwischen $L(s, \chi)$ und $L(1 - s, \bar{\chi})$.

Um nun auch den Hauptcharakter in die Formeln einzubeziehen, so ist für ihn
\[L(s, \chi) = \prod\limits_{p \mid k} \left(1 - \frac{1}{p^s}\right) \zeta(s).\]
Hierin ist das Produkt vorn auch von der Gestalt
\[\prod\limits_{\nu=1}^{\mathfrak{c}} \left(1 - \frac{\varepsilon_\nu}{p_\nu^s}\right).\]
\Pg{510}Über $\zeta(s)$ hatten wir in \Go{\Here-s-70}{§~70} bewiesen, daß die Funktion
\[\begin{aligned} \frac{s(s-1)}{2} \zeta(s) \Gamma\left(\frac{s}{2}\right) \pi^{-\frac{s}{2}} &= \xi(s) \\ &= \xi(s, \chi) \end{aligned}\]
eine ganze Funktion ist, die bei der Vertauschung von $s$ mit $1 - s$ ungeändert bleibt, also gewiß die Relation
\[\xi(s, \chi) = \varepsilon(\chi) \xi(1 - s, \bar{\chi})\]
mit
\[|\varepsilon(\chi)| = 1\]
erfüllt. Also gilt für den Hauptcharakter das Analogon zu \FR{130-8}{(8)}, wenn rechts noch der Faktor $\frac{2}{s(s-1)}$ hinzutritt. Für den Hauptcharakter ist eben mit $K = 1$, $\mathfrak{a} = 0$
\[L(s, \chi) = \prod\limits_{\nu=1}^{\mathfrak{c}} \left(1 - \frac{\varepsilon_\nu}{p_\nu^s}\right) \left(\frac{\pi}{K}\right)^{\frac{s+\mathfrak{a}}{2}} \frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} \xi(s, \chi) \frac{2}{s(s-1)};\]
es sind nach den Sätzen des \Go{\Here-s-76}{§~76} auch die Analoga zu \FR{130-6}{(6)} und \FR{130-7}{(7)} gültig, wenn rechts der Faktor $\frac{1}{s(s-1)}$ hinzutritt.

Um nun zum Schluß für alle $h$ Charaktere eine einzige Formel aufzustellen, definiere ich
\[\begin{aligned} \mathfrak{b} &= 1 \text{ für den Hauptcharakter,} \\ \mathfrak{b} &= 0 \text{ für alle anderen Charaktere,} \end{aligned}\]
schreibe wieder $L_\chi(s)$ oder noch kürzer $L(s)$ statt $L(s, \chi)$, auch $\xi(s)$ statt $\xi(s, \chi)$ und habe somit als Gesamtergebnis dieses Kapitels gefunden:

{\itshape Es ist
\FA{130-9}\[L(s) = \frac{2^{\mathfrak{b}}}{s^{\mathfrak{b}}(s-1)^{\mathfrak{b}}} \prod\limits_{\nu=1}^{\mathfrak{c}} \left(1 - \frac{\varepsilon_\nu}{p_\nu^s}\right) \left(\frac{\pi}{K}\right)^{\frac{s+\mathfrak{a}}{2}} \frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} \xi(s), \tag{9}\]
worin die Buchstaben folgende Bedeutung haben:
\[\begin{gathered} \mathfrak{a} = 0 \text{ oder } 1, \\ \mathfrak{b} = 0 \text{ oder } 1, \\ \mathfrak{c} \geq 0 \text{ und ganz,} \\ K \mid k, \\ \text{die } p_\nu \text{ Primzahlen,} \\ \text{die } \varepsilon_\nu \text{ Einheitswurzeln,} \end{gathered}\]
\Pg{511}$\xi(s)$ eine ganze Funktion mit der Funktionalgleichung
\[\xi(s) = \varepsilon\bar{\xi}(1 - s),\]
wo $\bar{\xi}(s)$ die dem $L(s)$ mit zu $\chi$ konjugiertem Charakter entsprechende Funktion und $\varepsilon$ eine Konstante vom absoluten Betrage 1 ist.\par}

{\itshape Es ist
\FA{130-10}\[L(s) = \frac{1}{s^{\mathfrak{b}}(s-1)^{\mathfrak{b}}}\, a e^{bs} \frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)}\, s^{\mathfrak{d}} \prod\limits_{\varrho}\left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}}, \tag{10}\]
wo $\mathfrak{d}$ die Anzahl\footnote{Wenn man an die Entstehung der $\varepsilon_\nu$ denkt, so sieht man: $\mathfrak{d}$ ist die Anzahl der Primfaktoren $p$ von $k$, für welche
\[\Chi(p) = 1\]
ist.} der $\varepsilon_\nu = 1$ ist und $\varrho$ alle Nullstellen von $L(s)$ durchläuft, welche nicht $\leq 0$ sind.\par}

{\itshape Es ist
\[L(s) = \frac{1}{s^{\mathfrak{b}}(s-1)^{\mathfrak{b}}}\, \mathfrak{A} e^{\mathfrak{B}s} s^{1-\mathfrak{a}+\mathfrak{d}} \prod\limits_{n=1}^{\infty}\left(1 - \frac{s}{s_n}\right) e^{\frac{s}{s_n}},\]
wo $s_n$ alle von Null verschiedenen Nullstellen von $L(s)$ durchläuft.\par}

Der Nenner $s$ für den Hauptcharakter tritt natürlich nur scheinbar auf, da er sich gegen die Nullstelle von $\frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)}$ forthebt.

Aus der Funktionalgleichung folgt noch
\[\begin{aligned} \xi'(s) &= -\varepsilon\bar{\xi}'(1 - s), \\ \frac{\xi'(s)}{\xi(s)} &= -\frac{\bar{\xi}'(1 - s)}{\bar{\xi}(1 - s)}. \end{aligned}\]

\setcounter{footnote}{0}\PaperStart{33}{32. Beweis des Nichtverschwindens von Lϰ(s) in einem gewissen Teile des kritischen Streifens mit Anwendung auf das Primzahlproblem.}
\PartTitle{Zweiunddreißigstes Kapitel.}{Beweis des Nichtverschwindens von $L_\varkappa(s)$ in einem gewissen Teile des kritischen Streifens mit Anwendung auf das Primzahlproblem.}

\Sect{131}{§~131.\SourceMark{131}}{Abgrenzung des Gebietes.}{§ 131. Abgrenzung des Gebietes.}

Aus der zuletzt mit \FR{130-10}{(10)} bezeichneten Formel folgt für jede einzelne der $h$ Funktionen $L_\varkappa(s)$ $(\varkappa = 1, \cdots, h)$ \Pg{512}
\[\frac{L'(s)}{L(s)} = \frac{\mathfrak{d}-\mathfrak{b}}{s} - \frac{\mathfrak{b}}{s-1} + b - \frac{1}{2}\frac{\Gamma'\left(\frac{s+\mathfrak{a}}{2}\right)}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} + \sum\limits_{\varrho}\left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right),\]
wo $\varrho$ alle Nullstellen von $L(s)$ im Streifen $0 \leq \sigma \leq 1$ exkl. der (eventuell vorhandenen) Nullstelle $s = 0$ durchläuft. Also ist für $1 < \sigma \leq 2$, $t \geq 2$ nach dem Satz des \Go{\Here-s-77}{§~77}
\FA{131-1}\[\begin{aligned} \Re \sum\limits_{p,\,m} \frac{\chi(p^m)\log p}{p^{ms}} &= \Re\left(-\frac{L'(s)}{L(s)}\right) \\ &= \sum\limits_{p,\,m} \frac{\log p\,\Re\left(\chi(p^m)p^{-mti}\right)}{p^{m\sigma}} \\ &< -\sum\limits_{\varrho}\Re\left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right) + \frac{1}{2}\log t + c_1 \\ &= -\sum\limits_{\varrho}\left(\frac{\sigma-\beta}{(\sigma-\beta)^2+(t-\gamma)^2} + \frac{\beta}{\beta^2+\gamma^2}\right) + \frac{1}{2}\log t + c_1. \end{aligned} \tag{1}\]

Hieraus folgt zunächst wegen
\[\frac{\sigma-\beta}{(\sigma-\beta)^2+(t-\gamma)^2} + \frac{\beta}{\beta^2+\gamma^2} > 0\]
für $1 < \sigma \leq 2$, $t \geq 2$
\FA{131-2}\[\Re\left(-\frac{L'(s)}{L(s)}\right) < \frac{1}{2}\log t + c_1. \tag{2}\]
$c_1$, $c_2$ usw. seien gleich so gewählt, daß dieselben Konstanten für alle $h$ Funktionen $L(s)$ gelten.

Ferner sei $\beta + \gamma i$ eine bestimmte Wurzel mit $\gamma \geq 2$. Dann ist für $1 < \sigma \leq 2$ nach \FR{131-1}{(1)}
\[\Re\left(-\frac{L'(\sigma+\gamma i)}{L(\sigma+\gamma i)}\right) < -\frac{1}{\sigma-\beta} + \frac{1}{2}\log\gamma + c_1,\]
also
\[\frac{1}{\sigma-\beta} < \frac{1}{2}\log\gamma + c_1 - \sum\limits_{p,\,m} \frac{\log p\,\Re\left(\chi(p^m)p^{-m\gamma i}\right)}{p^{m\sigma}}.\]

Nun sei
\[a_0 + a_1\cos\varphi + \cdots + a_n\cos n\varphi \geq 0\]
eine beliebige Cosinus-Ungleichung im Sinne der \Go{\Here-s-65}{§§~65} und \Go{\Here-s-79}{79}, also identisch erfüllt und den Nebenbedingungen
\[0 < a_0 < a_1, \; a_2 \geq 0, \; \cdots, \; a_n \geq 0\]
genügend. Es werde für $(N, k) = 1$
\[\chi(N) = e^{\omega(N)i}\]
\Pg{513}gesetzt, wo $\omega(N)$ bis auf ein willkürliches additives Vielfaches von $2\pi$ bestimmt ist. Es möge nun für $(N, k) = 1$
\[\begin{aligned} \chi_{(2)}(N) &= \chi^2(N) = e^{2\omega(N)i}, \\ \dots &\dots \\ \chi_{(n)}(N) &= \chi^n(N) = e^{n\omega(N)i} \end{aligned}\]
definiert werden und für $(N, k) > 1$
\[\begin{aligned} \chi_{(2)}(N) &= \chi^2(N) = 0, \\ \dots &\dots \\ \chi_{(n)}(N) &= \chi^n(N) = 0 \end{aligned}\]
gesetzt werden. Dann sind offenbar
\[\chi_{(2)}(N), \; \cdots, \; \chi_{(n)}(N)\]
auch Charaktere modulo $k$. Nunmehr ergibt sich, wenn die zugehörigen Funktionen\footnote{Unter diesen können selbstverständlich gleiche vorkommen.} mit
\[L_{(2)}(s), \; \cdots, \; L_{(n)}(s)\]
bezeichnet werden, für $1 < \sigma \leq 2$, wenn in $\sideset{}{'}\sum$ nur die nicht in $k$ aufgehenden Primzahlen aufgenommen werden,
\[\begin{aligned}{}&\frac{1}{\sigma-\beta} < \frac{1}{2}\log\gamma + c_1 - \sideset{}{'}\sum\limits_{p,\,m} \frac{\log p\cos\left(\omega(p^m) - m\gamma\log p\right)}{p^{m\sigma}} \\ &\leq \frac{1}{2}\log\gamma + c_1 + \sideset{}{'}\sum\limits_{p,\,m} \frac{\log p\left(\frac{a_0}{a_1} + \frac{a_2}{a_1}\cos\left(2\omega(p^m) - 2m\gamma\log p\right) + \cdots + \frac{a_n}{a_1}\cos\left(n\omega(p^m) - nm\gamma\log p\right)\right)}{p^{m\sigma}} \\ &= \frac{1}{2}\log\gamma + c_1 + \frac{a_0}{a_1}\sideset{}{'}\sum\limits_{p,\,m}\frac{\log p}{p^{m\sigma}} + \frac{a_2}{a_1}\Re\sideset{}{'}\sum\limits_{p,\,m}\frac{\log p\,\chi_{(2)}(p^m)}{p^{m(\sigma+2\gamma i)}} + \cdots + \frac{a_n}{a_1}\Re\sideset{}{'}\sum\limits_{p,\,m}\frac{\log p\,\chi_{(n)}(p^m)}{p^{m(\sigma+n\gamma i)}} \\ &\leq \frac{1}{2}\log\gamma + c_1 - \frac{a_0}{a_1}\frac{\zeta'(\sigma)}{\zeta(\sigma)} - \frac{a_2}{a_1}\Re\left(\frac{L'_{(2)}(\sigma+2\gamma i)}{L_{(2)}(\sigma+2\gamma i)}\right) - \cdots - \frac{a_n}{a_1}\Re\left(\frac{L'_{(n)}(\sigma+n\gamma i)}{L_{(n)}(\sigma+n\gamma i)}\right). \end{aligned}\]
Auf jede der Funktionen $L_{(2)}(s), \cdots, L_{(n)}(s)$ ist \FR{131-2}{(2)} anwendbar. Für alle Wurzeln des gegebenen $L(s)$ mit $\gamma \geq 2$ und für $1 < \sigma \leq 2$ ist also
\[\frac{1}{\sigma-\beta} < c_2 + \frac{a_0}{a_1}\frac{1}{\sigma-1} + \frac{a_1+a_2+\cdots+a_n}{2a_1}\log\gamma.\]
Daraus folgt wörtlich wie in \Go{\Here-s-79}{§~79}: Für jedes
\[a > \frac{a_1+a_2+\cdots+a_n}{2\left(\sqrt{a_1}-\sqrt{a_0}\right)^2}\]
\Pg{514}gibt es ein $t_0$, so daß für $\varkappa = 1, \cdots, h$, $t \geq t_0$, $\sigma \geq 1 - \frac{1}{a}\frac{1}{\log t}$
\[L(s) \neq 0\]
ist. Aus Symmetriegründen ist auch für $t \leq -t_0$, $\sigma \geq 1 - \frac{1}{a}\frac{1}{\log(-t)}$
\[L(s) \neq 0.\]

Es hat also nach \Go{\Here-s-79}{§~79} z. B.
\[a = 20\]
diese Eigenschaft.

\Sect{132}{§~132.\SourceMark{132}}{Anwendung auf das Primzahlproblem.}{§ 132. Anwendung auf das Primzahlproblem.}

\textbf{Satz:} {\itshape Wenn $b > 0$ ist, ist für $\varkappa = 1, \cdots, h$, $t \geq 2$, $\sigma \geq 1 - \frac{b}{\log t}$
\[|L(s)| < c_3\log t.\]
\par}

\textbf{Beweis:} Für $\varkappa = 1$ folgt dies aus dem ersten Satz des \Go{\Here-s-80}{§~80} wegen
\[L(s) = \prod\limits_{p|k}\left(1 - \frac{1}{p^s}\right)\zeta(s).\]

Für $\varkappa = 2, \cdots, h$ ist von einem gewissen $t$ an (und zwar für $t > e^b$) im obigen Gebiete $\sigma > 0$, also
\[\begin{aligned} L(s) &= \sum\limits_{n=1}^{\infty}\frac{\chi(n)}{n^s} \\ &= \sum\limits_{n=1}^{t}\frac{\chi(n)}{n^s} + \sum\limits_{n=t+1}^{\infty}\frac{S(n)-S(n-1)}{n^s} \\ &= \sum\limits_{n=1}^{t}\frac{\chi(n)}{n^s} + \sum\limits_{n=t+1}^{\infty}S(n)\left(\frac{1}{n^s} - \frac{1}{(n+1)^s}\right) - \frac{S(t)}{([t]+1)^s} \\ &= O\sum\limits_{n=1}^{t}\frac{1}{n^{1-\frac{b}{\log t}}} + O\left(t\sum\limits_{n=t+1}^{\infty}\frac{1}{n^{2-\frac{b}{\log t}}}\right) + O\left(\frac{1}{t^{1-\frac{b}{\log t}}}\right) \\ &= O(\log t) + O(1) + O\left(\frac{1}{t}\right) \\ &= O(\log t), \end{aligned}\]
wie behauptet.

\Pg{515}Nunmehr folgt wörtlich wie in \Go{\Here-s-80}{§~80}, daß, wenn ein positives $a$ die Eigenschaft am Ende des \Go{\Here-s-131}{§~131} hat (was z. B. $a = 20$ leistet) und $t_0 \geq 3$ ist, für jedes $b < \frac{1}{a}$ im Gebiete $t \geq t_0$, $\sigma \geq 1 - \frac{b}{\log t}$
\[\left|\frac{L'(s)}{L(s)}\right| < c_4 \log^3 t\]
ist; $t_0$ werde $> e^{2b}$ gewählt, damit dies Gebiet der Halbebene $\sigma > \frac{1}{2}$ angehört.

Es sei nun $(k, l) = 1$ und die Progression $ky + l$ gegeben. Aus der für $\sigma > 1$ gültigen Relation (vgl. \Go{\Here-s-118}{§~118})
\[\begin{aligned} K(s) &= \sum\limits_{p \equiv l} \frac{\log p}{p^s} \\ &= -\frac{1}{h} \sum\limits_{\varkappa = 1}^{h} \frac{1}{\chi_\varkappa(l)} \frac{L'_\varkappa(s)}{L_\varkappa(s)} - \sum\limits_{\substack{p^m \equiv l \\ m \geq 2}} \frac{\log p}{p^{ms}} \end{aligned}\]
folgt, daß bei jedem $b < \frac{1}{a}$ für $|t| \geq t_0$, $\sigma \geq 1 - \frac{b}{\log |t|}$ die Funktion $K(s)$ regulär und
\[|K(s)| < c_5 \log^3 |t|\]
ist; ferner hat $K(s)$ nach \Go{\Here-s-118}{§~118} für $s = 1$ einen Pol erster Ordnung mit dem Residuum $\frac{1}{h}$ und ist sonst für $\sigma = 1$ regulär.

Wörtlich wie in \Go{\Here-s-81}{§~81} ergibt sich also hier, daß für jedes $\alpha < \frac{1}{\sqrt{a}}$
\[\begin{aligned} \Theta(x) &= \frac{1}{h} x + O\left(x e^{-\alpha \sqrt{\log x}}\right), \\ \Pi(x) &= \frac{1}{h} \operatorname{Li}(x) + O\left(x e^{-\alpha \sqrt{\log x}}\right) \end{aligned}\]
ist.

Es ist also z. B.
\[\Pi(x) = \frac{1}{h} \operatorname{Li}(x) + O\left(x e^{-\sqrt[3]{\log x}}\right)\]
und sogar
\[\Pi(x) = \frac{1}{h} \operatorname{Li}(x) + O\left(x e^{-0,2 \sqrt{\log x}}\right).\]

\setcounter{footnote}{0}\PaperStart{34}{33. Die genaue Primzahlformel für die arithmetische Progression.}
\PartTitle{\Pg{516}Dreiunddreißigstes Kapitel.}{Die genaue Primzahlformel für die arithmetische Progression.}

\Sect{133}{§~133.\SourceMark{133}}{Hilfssatz über $\frac{L'(s)}{L(s)}$.}{§ 133. Hilfssatz über L'(s)/L(s).}

Ich will nun analog zum Kapitel 19 eine genaue Formel für die mit $\Pi(x)$ eng verwandte Funktion entwickeln:
\FA{133-1}\[\sideset{}{'}\sum\limits_{\substack{p \equiv l\Sic{27} \\ p^m \leq x}} \frac{1}{m}, \tag{1}\]
wo für $x = p_0^{m_0}$ das letzte Glied nur $\frac{1}{2}$ mal zu zählen ist. Zur Abwechselung schlage ich dabei einen etwas anderen Weg ein. Ich mache nicht den Umweg über die zu $F(x, r)$ analogen Summen, muß aber dafür bei der Anwendung des Cauchyschen Satzes vorsichtiger sein, da der Integrand in dem betreffenden Rechteck nicht eindeutig ist.

Statt \FR{133-1}{(1)} braucht nur für jeden Charakter
\[f(x) = f(x, \chi) = \sideset{}{'}\sum\limits_{p^m \leq x} \frac{\chi(p^m)}{m}\]
betrachtet zu werden, da ja der Ausdruck \FR{133-1}{(1)}
\[= \frac{1}{h} \sum\limits_{\varkappa = 1}^{h} \frac{1}{\chi_\varkappa(l)} f(x, \chi_\varkappa)\]
ist.

Es ist für $\sigma > 1$
\[\log L(s) = \sum\limits_{p, m} \frac{\chi(p^m)}{m p^{ms}}\]
eine eindeutige reguläre Funktion und nach \Go{\Here-s-86}{§~86} für $x > 0$
\[2 \pi i f(x) = \lim\limits_{T = \infty} \int\limits_{2 - Ti}^{2 + Ti} \frac{x^s}{s} \log L(s) ds.\]

\textbf{Satz:} {\itshape Für $\sigma \leq -1$, $|t| \geq 1$ und für $\sigma = -z + \mathfrak{a}$ $(z = 3, 5, 7, \cdots)$ ist
\[\left|\frac{L'(s)}{L(s)}\right| < c_1 \log |s|.\]
\par}

\Pg{517}\textbf{Beweis:} Nach der Formel \FR{130-9}{(9)} des \Go{\Here-s-130}{§~130} ist
\[\begin{aligned} \frac{L'(s)}{L(s)} &= \frac{1}{2} \log \frac{\pi}{K} - \frac{\mathfrak{b}}{s} - \frac{\mathfrak{b}}{s - 1} + \sum\limits_{\nu = 1}^{\mathfrak{c}} \frac{\varepsilon_\nu \log p_\nu}{p_\nu^s - \varepsilon_\nu} - \frac{1}{2} \frac{\Gamma'\left(\frac{s + \mathfrak{a}}{2}\right)}{\Gamma\left(\frac{s + \mathfrak{a}}{2}\right)} + \frac{\xi'(s)}{\xi(s)}, \\ \frac{L'(1 - s)}{L(1 - s)} &= \frac{1}{2} \log \frac{\pi}{K} + \frac{\mathfrak{b}}{s - 1} + \frac{\mathfrak{b}}{s} + \sum\limits_{\nu = 1}^{\mathfrak{c}} \frac{\varepsilon_\nu \log p_\nu}{p_\nu^{1 - s} - \varepsilon_\nu} - \frac{1}{2} \frac{\Gamma'\left(\frac{1 - s + \mathfrak{a}}{2}\right)}{\Gamma\left(\frac{1 - s + \mathfrak{a}}{2}\right)} + \frac{\xi'(1 - s)}{\xi(1 - s)}, \end{aligned}\]
also unter Benutzung der Funktionalgleichung
\[\frac{\xi'(1 - s)}{\xi(1 - s)} = -\frac{\bar{\xi}'(s)}{\bar{\xi}(s)},\]
wenn $\bar{L}(s)$ die dem konjugierten Charakter entsprechende Funktion bezeichnet,
\FA{133-2}\[\begin{aligned} \frac{L'(1 - s)}{L(1 - s)} &= \frac{1}{2} \log \frac{\pi}{K} + \frac{\mathfrak{b}}{s - 1} + \frac{\mathfrak{b}}{s} + \sum\limits_{\nu = 1}^{\mathfrak{c}} \frac{\varepsilon_\nu \log p_\nu}{p_\nu^{1 - s} - \varepsilon_\nu} - \frac{1}{2} \frac{\Gamma'\left(\frac{1 - s + \mathfrak{a}}{2}\right)}{\Gamma\left(\frac{1 - s + \mathfrak{a}}{2}\right)} \\ &\quad + \frac{1}{2} \log \frac{\pi}{K} - \frac{\mathfrak{b}}{s} - \frac{\mathfrak{b}}{s - 1} + \sum\limits_{\nu = 1}^{\mathfrak{c}} \frac{\bar{\varepsilon}_\nu \log p_\nu}{p_\nu^s - \bar{\varepsilon}_\nu} - \frac{1}{2} \frac{\Gamma'\left(\frac{s + \mathfrak{a}}{2}\right)}{\Gamma\left(\frac{s + \mathfrak{a}}{2}\right)} - \frac{\bar{L}'(s)}{\bar{L}(s)} \\ &= \log \frac{\pi}{K} + \sum\limits_{\nu = 1}^{\mathfrak{c}} \frac{\varepsilon_\nu \log p_\nu}{p_\nu^{1 - s} - \varepsilon_\nu} + \sum\limits_{\nu = 1}^{\mathfrak{c}} \frac{\bar{\varepsilon}_\nu \log p_\nu}{p_\nu^s - \bar{\varepsilon}_\nu} - \frac{1}{2} \frac{\Gamma'\left(\frac{1 - s + \mathfrak{a}}{2}\right)}{\Gamma\left(\frac{1 - s + \mathfrak{a}}{2}\right)} - \frac{1}{2} \frac{\Gamma'\left(\frac{s + \mathfrak{a}}{2}\right)}{\Gamma\left(\frac{s + \mathfrak{a}}{2}\right)} - \frac{\bar{L}'(s)}{\bar{L}(s)}. \end{aligned} \tag{2}\]

Nun ist
\[\begin{aligned} \frac{\Gamma\left(\frac{s + \mathfrak{a}}{2}\right)}{\Gamma\left(\frac{1 - s + \mathfrak{a}}{2}\right)} &= \frac{1}{\pi} \Gamma\left(\frac{s + \mathfrak{a}}{2}\right) \Gamma\left(\frac{1 + s - \mathfrak{a}}{2}\right) \sin \left(\pi \left(\frac{1 - s + \mathfrak{a}}{2}\right)\right) \\ &= \frac{1}{\pi} \Gamma\left(\frac{s + \mathfrak{a}}{2}\right) \Gamma\left(\frac{1 + s - \mathfrak{a}}{2}\right) \cos \frac{(s - \mathfrak{a}) \pi}{2} \\ &= \frac{1}{\pi} \Gamma\left(\frac{s}{2}\right) \Gamma\left(\frac{1 + s}{2}\right) \cos \frac{(s - \mathfrak{a}) \pi}{2} \\ &= \frac{1}{\pi} \frac{2 \sqrt{\pi}}{2^s} \Gamma(s) \cos \frac{(s - \mathfrak{a}) \pi}{2} \\ &= \frac{\Gamma(s) \cos \frac{(s - \mathfrak{a}) \pi}{2}}{2^{s - 1} \sqrt{\pi}}, \end{aligned}\]
\Pg{518}also der in \FR{133-2}{(2)} auftretende Ausdruck
\[-\frac{1}{2} \frac{\Gamma'\left(\frac{1 - s + \mathfrak{a}}{2}\right)}{\Gamma\left(\frac{1 - s + \mathfrak{a}}{2}\right)} - \frac{1}{2} \frac{\Gamma'\left(\frac{s + \mathfrak{a}}{2}\right)}{\Gamma\left(\frac{s + \mathfrak{a}}{2}\right)} = -\frac{\Gamma'(s)}{\Gamma(s)} + \frac{\pi}{2} \operatorname{tg} \frac{(s - \mathfrak{a}) \pi}{2} + \log 2.\]
Hierin ist, wenn die Abschätzung sich auf wachsendes $|s|$ bezieht, für $\sigma \geq 2$ nach \Go{\Here-s-82}{§~82}
\[-\frac{\Gamma'(s)}{\Gamma(s)} = O(\log |s|);\]
ferner ist für $t \leq -1$
\[\begin{aligned} \left|\operatorname{tg} \frac{(s - \mathfrak{a}) \pi}{2}\right| &= \left|\frac{e^{\pi i (\sigma - \mathfrak{a} + ti)} - 1}{e^{\pi i (\sigma - \mathfrak{a} + ti)} + 1}\right| \\ &\leq \frac{e^{-\pi t} + 1}{e^{-\pi t} - 1} \\ &\leq \frac{e^\pi + 1}{e^\pi - 1}, \end{aligned}\]
für $t \geq 1$ also ebenfalls
\[\left|\operatorname{tg} \frac{(s - \mathfrak{a}) \pi}{2}\right| \leq \frac{e^\pi + 1}{e^\pi - 1},\]
und für $\sigma = 4 - \mathfrak{a}, 6 - \mathfrak{a}, \cdots, 1 + z - \mathfrak{a}, \cdots$ nebst $t \leq 0$ ist
\[\begin{aligned} \left|\operatorname{tg} \frac{(s - \mathfrak{a}) \pi}{2}\right| &= \frac{e^{-\pi t} - 1}{e^{-\pi t} + 1} \\ &< 1, \end{aligned}\]
für $\sigma = 1 + z - \mathfrak{a}$ $(z = 3, 5, \cdots)$, $t \geq 0$ also ebenfalls
\[\left|\operatorname{tg} \frac{(s - \mathfrak{a}) \pi}{2}\right| < 1.\]
Ferner ist für $\sigma \geq 2$
\[\begin{aligned} \left|\sum\limits_{\nu = 1}^{\mathfrak{c}} \frac{\varepsilon_\nu \log p_\nu}{p_\nu^{1 - s} - \varepsilon_\nu}\right| &\leq \sum\limits_{\nu = 1}^{\mathfrak{c}} \frac{\log p_\nu}{1 - \frac{1}{p_\nu}}, \\ \left|\sum\limits_{\nu = 1}^{\mathfrak{c}} \frac{\bar{\varepsilon}_\nu \log p_\nu}{p_\nu^s - \bar{\varepsilon}_\nu}\right| &\leq \sum\limits_{\nu = 1}^{\mathfrak{c}} \frac{\log p_\nu}{p_\nu^2 - 1} \end{aligned}\]
\Pg{519}und
\[\left|-\frac{\overline{L}'(s)}{\overline{L}(s)}\right| \leq \sum\limits_{p,m} \frac{\log p}{p^{2m}}.\]

\FR{133-2}{(2)} liefert also für $\sigma \geq 2$, $|t| \geq 1$ und für $\sigma = 1 + z - \mathfrak{a}$, $t \gtreqless 0$
\[\frac{L'(1-s)}{L(1-s)} = O(\log|s|),\]
folglich für $\sigma \leq -1$, $|t| \geq 1$ und für $\sigma = -z + \mathfrak{a}$, $t \gtreqless 0$
\[\begin{aligned} \frac{L'(s)}{L(s)} &= O(\log|1-s|) \\ &= O(\log|s|), \end{aligned}\]
was zu beweisen war.

\Sect{134}{§~134.\SourceMark{134}}{Hilfssätze über $N(T)$.}{§ 134. Hilfssätze über N(T).}

Es sei jetzt $N(T)$ die Anzahl der Nullstellen $\varrho$ von $L(s)$, deren Ordinate zwischen $0$ (exkl.) und $T$ (inkl.) liegt. Zwar liegen jetzt die Nullstellen nicht symmetrisch zur reellen Achse; aber es genügt doch, die Nullstellen in der oberen Halbebene zu betrachten, da ja auf der reellen Achse zwischen $0$ und $1$ keine oder nur endlich viele liegen und die Nullstellen in der unteren Halbebene konjugiert zu denen von $\overline{L}(s)$ in der oberen Halbebene sind.

\AtKey{\Here-th-1468}\textbf{Satz 1:} {\itshape Es ist
\[N(T+1) - N(T) = O(\log T).\]
\par}

Daraus folgt, daß auch im Ordinatenintervall $-T$ (exkl.) bis $-(T+1)$ (inkl.) nur $O(\log T)$ Nullstellen liegen.

\textbf{Beweis:} Nach der schon in \Go{\Here-s-131}{§~131} für einen anderen Zweck benutzten Identität
\FA{134-1}\[\frac{L'(s)}{L(s)} = \frac{\mathfrak{d}-\mathfrak{b}}{s} - \frac{\mathfrak{b}}{s-1} + b - \frac{1}{2}\frac{\Gamma'\left(\frac{s+\mathfrak{a}}{2}\right)}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} + \sum\limits_{\varrho}\left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right) \tag{1}\]
ist
\[\sum\limits_{\varrho}\left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right) = \frac{L'(s)}{L(s)} + \frac{\mathfrak{b}-\mathfrak{d}}{s} + \frac{\mathfrak{b}}{s-1} - b + \frac{1}{2}\frac{\Gamma'\left(\frac{s+\mathfrak{a}}{2}\right)}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)}.\]
\Pg{520}Für $s = 2 + Ti$ ist also
\[\sum\limits_{\varrho}\left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right) = O(\log T).\]

Daraus folgt wörtlich wie in \Go{\Here-s-84}{§~84} der Satz \Go{\Here-th-1468}{1} und auch die beiden folgenden Sätze:

\AtKey{\Here-th-1472}\textbf{Satz 2:}
\[\sum\limits_{|T-\gamma| \geq 1} \frac{1}{(T-\gamma)^2} = O(\log T).\]

\AtKey{\Here-th-1473}\textbf{Satz 3:} Für $s = \sigma + Ti$, $-1 \leq \sigma \leq 2$ \emph{ist}
\[\sum\limits_{|T-\gamma| \geq 1}\left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right) = O(\log T).\]

Aus Symmetriegründen ist auch für $s = \sigma - Ti$, $-1 \leq \sigma \leq 2$
\[\sum\limits_{|-T-\gamma| \geq 1}\left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right) = O(\log T).\]

\Sect{135}{§~135.\SourceMark{135}}{Die Zahlen $T_g$ und Hilfssatz über $\log L(s)$.}{§ 135. Die Zahlen Tg und Hilfssatz über log L(s).}

Nun mögen wie in \Go{\Here-s-85}{§~85} Zahlen $T_g$ $(g = 2, 3, \cdots)$ eingeführt werden, wo $g < T_g < g + 1$ ist; hier ist darauf zu achten, daß $T_g$ und $-T_g$ von jeder Nullstellenordinate mindestens den Abstand $\frac{1}{c_2 \log T_g}$ haben, was eben nach dem Satz \Go{\Here-th-1468}{1} des \Go{\Here-s-134}{§~134} erreichbar ist.

Nachdem ich diese Zahlen fixiert gedacht habe, beweise ich den

\textbf{Satz:} {\itshape 1. Wenn man die für $\sigma > 1$ reguläre Funktion
\[\log L(s) = \sum\limits_{p,m} \frac{\chi(p^m)}{m\, p^{ms}}\]
längs der Ordinate $T_g$ $(g = 2, 3, \cdots)$ oder der Ordinate $-T_g$ nach links fortsetzt, ist für $\sigma \leq 2$, $t = T_g$ bzw. $\sigma \leq 2$, $t = -T_g$
\[|\log L(s)| < c_3 (3 - \sigma) \log^2|s|.\]
2. Wenn man für ungerades $z \geq 3$ den gefundenen Wert von
\[\log L(-z + \mathfrak{a} + T_g i)\]
längs der Vertikalen $\sigma = -(z - \mathfrak{a})$ nach unten fortsetzt, ist für $\sigma = -z + \mathfrak{a}$, $T_g \geq t \geq -T_g$
\[|\log L(s)| < c_4 (z + T_g) \log^2(z + T_g).\]
\par}

\Pg{521}\textbf{Beweis:} 1. Für $-1 \leq \sigma \leq 2$, $t = \pm T_g$ ist nach der Formel \FR{134-1}{(1)} des \Go{\Here-s-134}{§~134}
\[\frac{L'(s)}{L(s)} = \frac{\mathfrak{d}-\mathfrak{b}}{s} - \frac{\mathfrak{b}}{s-1} + b - \frac{1}{2}\frac{\Gamma'\left(\frac{s+\mathfrak{a}}{2}\right)}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} + \sideset{}{'}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right) + \sideset{}{''}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right),\]
wo $|\pm T_g - \gamma| \geq 1$ in $\sideset{}{'}\sum$, $< 1$ in $\sideset{}{''}\sum$ ist. Rechts sind die drei ersten Glieder $O(1)$, das vierte $O(\log|s|)$, das fünfte nach dem Satz \Go{\Here-th-1473}{3} des \Go{\Here-s-134}{vorigen Paragraphen} auch $O(\log|s|)$; das sechste hat nach Satz \Go{\Here-th-1468}{1} des \Go{\Here-s-134}{vorigen Paragraphen} $O(\log T_g)$ Glieder, die nach Definition der $T_g$-Zahlen gleichmäßig $O(\log T_g)$ sind. Daher ist für $-1 \leq \sigma \leq 2$, $t = \pm T_g$
\[\left|\frac{L'(s)}{L(s)}\right| < c_5 \log^2|s|.\]

Für $\sigma \leq -1$, $t = \pm T_g$ ist nach dem Satz des \Go{\Here-s-133}{§~133}
\[\begin{aligned} \left|\frac{L'(s)}{L(s)}\right| &< c_1 \log|s| \\ &< c_6 \log^2|s|. \end{aligned}\]

Für $\sigma \leq 2$, $t = \pm T_g$ ist also
\[\left|\frac{L'(s)}{L(s)}\right| < c_7 \log^2|s|.\]

Nun ist
\[|\log L(s)| = \left|\log L(2 \pm T_g i) + \int\limits_{2 \pm T_g i}^{s} \frac{L'(u)}{L(u)}\, du\right|;\]
auf dem Wege von $s$ nach $2 \pm T_g i$ ist der absolute Betrag des Integranden
\[\begin{aligned}{}&< c_7 \log^2(\operatorname{Max.}(|s|, |2 \pm T_g i|)) \\ &< c_8 \log^2|s|, \end{aligned}\]
also
\[\begin{aligned} |\log L(s)| &< c_9 + (2 - \sigma) c_8 \log^2|s| \\ &< c_3 (3 - \sigma) \log^2|s|. \end{aligned}\]

2. Für $\sigma = -z + \mathfrak{a}$, $T_g \geq t \geq -T_g$ ist daher, wenn der Satz des \Go{\Here-s-133}{§~133} nochmals angewendet wird,
\[\begin{aligned}{}&|\log L(s)| = \left|\log L(-z + \mathfrak{a} + T_g i) + \int\limits_{-z+\mathfrak{a}+T_g i}^{s} \frac{L'(u)}{L(u)}\, du\right| \\ &< c_3 (3 + z - \mathfrak{a}) \log^2|-z + \mathfrak{a} + T_g i| + 2 T_g c_1 \log|-z + \mathfrak{a} + T_g i| \\ &< c_4 (z + T_g) \log^2(z + T_g), \end{aligned}\]
wo, wie erforderlich, $c_4$ von $z$ und $g$ unabhängig ist.

\Sect{136}{\Pg{522}§~136.\SourceMark{136}}{Anwendung des Cauchyschen Integralsatzes.}{§ 136. Anwendung des Cauchyschen Integralsatzes.}

Es sei nun $x > 1$, $g$ eine ganze Zahl $\geq 2$, $z$ eine ungerade Zahl $\geq 3$. Der Cauchysche Satz werde auf den Integranden $\frac{x^s}{s} \log L(s)$ und bei positivem Umlauf auf das Rechteck mit den Ecken $2 \pm T_g i$, $-z + \mathfrak{a} \pm T_g i$ angewendet, welches längs jeder Horizontalen $t = \gamma$ $(\gamma \gtrless 0)$ im Ordinatenintervall $(-T_g \cdots T_g)$, welche mindestens eine Nullstelle von $L(s)$ enthält, von $-z + \mathfrak{a} + \gamma i$ bis zu der am weitesten rechts gelegenen Nullstelle aufgeschnitten ist, längs der reellen Achse von $-z + \mathfrak{a}$ im Falle des Hauptcharakters bis $1$, im Falle eines Nicht-Hauptcharakters bis $0$ oder bis zu der größten positiven Nullstelle, falls es welche gibt. Dann ist der Integrand im Innern dieses einfach zusammenhängenden Bereiches regulär. Auf dem Rande hat er den Pol (für $1 - \mathfrak{a} + \mathfrak{d} - \mathfrak{b} = 0$) bzw. (für $1 - \mathfrak{a} + \mathfrak{d} - \mathfrak{b} > 0$) die algebraisch-logarithmische Unendlichkeitsstelle $s = 0$ und als logarithmische Unendlichkeitsstellen:

1. Für den Hauptcharakter $s = 1$ (sonst nicht),

2. die etwa vorhandenen reellen Nullstellen von $L(s)$ zwischen $0$ (exkl.) und $1$ (exkl.),

3. $s = -2 + \mathfrak{a}, -4 + \mathfrak{a}, \cdots, -2\left[\frac{z}{2}\right] + \mathfrak{a} = -z + 1 + \mathfrak{a}$,

4. die $\varrho$, für welche $-T_g < \gamma < 0$ oder $0 < \gamma < T_g$ ist.

Bei der Anwendung des Cauchyschen Satzes darf, wenn beide Ufer jedes Schnittes durchlaufen werden, in jede logarithmische Verzweigungsstelle (also in die Punkte obiger vier Kategorien) hinein integriert werden; nur beim Punkt $0$ ist nach oben und unten ein Umweg zu machen; d. h. er werde nach oben und unten durch je einen Halbkreis (um ihn) mit dem Radius $\delta$ vermieden, wo $\delta$ so klein gewählt sei, daß jede andere singuläre Stelle außerhalb bleibt.

Der Cauchysche Satz gibt für den Gesamtumlauf
\[\int \frac{x^s}{s} \log L(s)\, ds = 0.\]

Es mögen auf dem Schnitt mit positiver oder negativer Ordinate $\gamma$ gleich allgemein, von links nach rechts betrachtet, die verschiedenen Nullstellen $\varrho_1, \cdots, \varrho_\nu$ mit den Ordnungen $\lambda_1, \cdots, \lambda_\nu$ liegen. Da
\[\log L(s) - \lambda_n \log(s - \varrho_n) \qquad (n = 1, \cdots, \nu)\]
\Pg{523}in $\varrho_n$ regulär ist, so lautet, wenn $\varrho_0$ den Endpunkt $-z+\mathfrak{a}+\gamma i$ des Schnittes bezeichnet, der auf beide Ufer der Teilstrecke von $\varrho_{n-1}$ bis $\varrho_n$ bezügliche Beitrag zum Integral
\[2\pi i(\lambda_n+\lambda_{n+1}+\cdots+\lambda_\nu)\int\limits_{\varrho_{n-1}}^{\varrho_n}\frac{x^s}{s}ds;\]
das Integral über beide Ufer des ganzen Schnittes ist also
\[2\pi i\left(\lambda_1\int\limits_{-z+\mathfrak{a}+\gamma i}^{\varrho_1}\frac{x^s}{s}ds+\cdots+\lambda_\nu\int\limits_{-z+\mathfrak{a}+\gamma i}^{\varrho_\nu}\frac{x^s}{s}ds\right)=2\pi i\sum\limits_{\varrho}\int\limits_{-z+\mathfrak{a}+\gamma i}^{\varrho}\frac{x^s}{s}ds,\]
über alle $\varrho$ mit der Ordinate $\gamma$ erstreckt, wobei mehrfache $\varrho$ entsprechend oft zu zählen sind.

Beim Schnitt längs der reellen Achse bewirkt jede negative Nullstelle $-2q+\mathfrak{a}\left(q=1,\cdots,\left[\frac{z}{2}\right]\right)$ auch den entsprechenden Beitrag
\[2\pi i\int\limits_{-z+\mathfrak{a}}^{-2q+\mathfrak{a}}\frac{x^s}{s}ds;\]
für jede rechts von $0$ gelegene Nullstelle $\mathfrak{r}$ (wo mehrfache $\mathfrak{r}$ mehrfach zu zählen sind) liefert die Strecke $-z+\mathfrak{a}$ bis $\mathfrak{r}$ (exkl. $-\delta$ bis $\delta$) ebenso den Beitrag
\FA{136-1}\[2\pi i\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{\mathfrak{r}}\frac{x^s}{s}ds\right);\tag{1}\]
für $1$ tritt, da
\[\log L(s)+\mathfrak{b}\log(s-1)\]
dort regulär ist, der Beitrag
\FA{136-2}\[-2\pi i\mathfrak{b}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{1}\frac{x^s}{s}ds\right)\tag{2}\]
auf. Außerdem ist für den Punkt $0$, welcher Nullstelle $(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})$ter Ordnung von $L(s)$ ist\footnote{Natürlich kann $1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b}=0$ sein, nämlich für $\mathfrak{a}=0$, $\mathfrak{b}=1$, $\mathfrak{d}=0$ und für $\mathfrak{a}=1$, $\mathfrak{b}=0$, $\mathfrak{d}=0$.}, der Beitrag
\FA{136-3}\[2\pi i(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds\tag{3}\]
\Pg{524}zum horizontalen Schnitt in Anrechnung zu bringen. Endlich ist für die beiden Halbkreise um $0$ hinzuzufügen:
\FA{136-4}\[\int\limits_{-\delta}^{\delta}\frac{x^s}{s}\log L(s)ds+\int\limits_{\delta}^{-\delta}\frac{x^s}{s}\log L(s)ds,\tag{4}\]
wo im ersten Integral der obere, im zweiten der untere Halbkreis gemeint ist (während die obigen Integrale
\[\int\frac{x^s}{s}ds\]
alle geradlinig zu verstehen sind).

Der horizontale Schnitt (inkl. der beiden Halbkreise) liefert also, da das Resultat von $\delta$ unabhängig ist und da für zu $0$ abnehmendes $\delta$ der Ausdruck \FR{136-1}{(1)} und der Ausdruck \FR{136-2}{(2)}, also auch die Summe der Ausdrücke \FR{136-3}{(3)}, \FR{136-4}{(4)} einen Limes hat, den Beitrag
\FA{136-5}\[\left\{\begin{aligned}{}&\qquad\qquad 2\pi i\sum\limits_{q=1}^{\frac{z}{2}}\int\limits_{-z+\mathfrak{a}}^{-2q+\mathfrak{a}}\frac{x^s}{s}ds\\&+2\pi i\sum\limits_{\mathfrak{r}}\lim\limits_{\delta=0}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{\mathfrak{r}}\frac{x^s}{s}ds\right)-2\pi i\mathfrak{b}\lim\limits_{\delta=0}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{1}\frac{x^s}{s}ds\right)\\&+\lim\limits_{\delta=0}\left(\int\limits_{-\delta}^{\delta}\frac{x^s}{s}\log L(s)ds+\int\limits_{\delta}^{-\delta}\frac{x^s}{s}\log L(s)ds+2\pi i(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds\right).\end{aligned}\right.\tag{5}\]

Was den letzten $\lim\limits_{\delta=0}$ in \FR{136-5}{(5)} betrifft, so läßt er sich zunächst im Falle $1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b}=0$ folgendermaßen berechnen. Er lautet dann
\[\lim\limits_{\delta=0}\left(\int\limits_{-\delta}^{\delta}\frac{x^s}{s}\log L(s)ds+\int\limits_{\delta}^{-\delta}\frac{x^s}{s}\log L(s)ds\right);\]
$L(0)$ ist nicht $0$, jeder Zweig $\log L(s)$ also in der Nähe von $s=0$ regulär; $\log L(0)$ bezeichne den Wert, welchen die Funktion bei Fortsetzung längs der reellen Achse aus der Halbebene $\sigma>1$ heraus und bei Vermeidung der etwa vorhandenen singulären Punkte $1$ und $\mathfrak{r}$ durch Umwege nach oben annimmt. Dann ist in der Nähe von $s=0$ beim ersten Integral
\[\log L(s)=\log L(0)+\alpha_1s+\alpha_2s^2+\cdots,\]
\Pg{525}beim zweiten, wenn $\mathfrak{e}$ die Anzahl der positiven Nullstellen von $L(s)$ bezeichnet,
\[\log L(s)=\log L(0)-2(\mathfrak{e}-\mathfrak{b})\pi i+\alpha_1s+\alpha_2s^2+\cdots,\]
also beim ersten Integral
\[\frac{x^s}{s}\log L(s)=\frac{\log L(0)}{s}+\beta_0+\beta_1s+\cdots,\]
beim zweiten
\[\frac{x^s}{s}\log L(s)=\frac{\log L(0)-2(\mathfrak{e}-\mathfrak{b})\pi i}{s}+\gamma_0+\gamma_1s+\cdots;\]
daher hat das erste Integral den Grenzwert
\[\begin{aligned}\lim\limits_{\delta=0}\int\limits_{-\delta}^{\delta}\frac{x^s}{s}\log L(s)ds&=\lim\limits_{\delta=0}\log L(0)\int\limits_{-\delta}^{\delta}\frac{ds}{s}\\&=-\log L(0)\pi i,\end{aligned}\]
das zweite den Grenzwert
\[\begin{aligned}\lim\limits_{\delta=0}\int\limits_{\delta}^{-\delta}\frac{x^s}{s}\log L(s)ds&=\lim\limits_{\delta=0}(\log L(0)-2(\mathfrak{e}-\mathfrak{b})\pi i)\int\limits_{\delta}^{-\delta}\frac{ds}{s}\\&=-(\log L(0)-2(\mathfrak{e}-\mathfrak{b})\pi i)\pi i.\end{aligned}\]
Der letzte Limes in \FR{136-5}{(5)} ist also im Falle $L(0)\neq 0$
\[2\pi i(-\log L(0)+(\mathfrak{e}-\mathfrak{b})\pi i).\]

Im Falle
\[L(0)=0,\]
d. h.
\[1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b}>0\]
ist in der Umgebung von $s=0$ oben
\[\log L(s)=(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\log s+\lambda+\alpha_1s+\alpha_2s^2+\cdots,\]
wo $\log s$ den Wert oben bezeichnet und
\[\begin{aligned}\lambda&=\lim\limits_{s=0}\log\frac{L(s)}{s^{1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b}}}\\&=\lim\limits_{s=0}(\log L(s)-(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\log s)\end{aligned}\]
bei Fortsetzung längs der reellen Achse nach $0$ hin mit Ausbuchtungen nach oben um die vorangehenden etwaigen singulären Punkte ist. In der Umgebung von $s=0$ ist unten
\[\log L(s)=(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\log s+(\lambda-2(\mathfrak{e}-\mathfrak{b})\pi i)+\alpha_1s+\alpha_2s^2+\cdots,\]
\Pg{526}wo $\log s$ den Wert unten bezeichnet. Daher ist oben
\[\frac{x^s}{s}\log L(s)=(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\frac{x^s}{s}\log s+\frac{\lambda}{s}+\beta_0+\beta_1s+\cdots,\]
unten
\[\frac{x^s}{s}\log L(s)=(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\frac{x^s}{s}\log s+\frac{\lambda-2(\mathfrak{e}-\mathfrak{b})\pi i}{s}+\gamma_0+\gamma_1s+\cdots.\]
Also ist der letzte Limes in \FR{136-5}{(5)}
\[2\pi i(-\lambda+(\mathfrak{e}-\mathfrak{b})\pi i)+(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\lim\limits_{\delta=0}\left(\int\limits_{-\delta}^{-\delta}\frac{x^s}{s}\log s ds+2\pi i\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds\right).\]
Hierin ist
\[\begin{aligned}\lim\limits_{\delta=0}\left(\int\limits_{-\delta}^{-\delta}\frac{x^s}{s}\log s ds+2\pi i\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds\right)&=\lim\limits_{\delta=0}\left(\int\limits_{-\delta}^{-\delta}\frac{\log s}{s}ds+2\pi i\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds\right)\\&=\lim\limits_{\delta=0}\left(\int\limits_{\pi}^{-\pi}\frac{\log\delta+\varphi i}{\delta e^{\varphi i}}\delta e^{\varphi i}id\varphi+2\pi i\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds\right)\\&=\lim\limits_{\delta=0}\left(i\int\limits_{\pi}^{-\pi}(\log\delta+\varphi i)d\varphi+2\pi i\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds\right)\\&=2\pi i\lim\limits_{\delta=0}\left(-\log\delta+\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds\right).\end{aligned}\]

Der Gesamtbeitrag des horizontalen Schnittes mit Halbkreisen ist also in jedem Fall, wenn $\mathfrak{r}$ die reellen Wurzeln $\geq 0$ von $L(s)$ durchläuft, unter denen $\mathfrak{e}$ positiv seien,
\[\begin{aligned}{}&2\pi i\sum\limits_{q=1}^{\frac{z}{2}}\int\limits_{-z+\mathfrak{a}}^{-2q+\mathfrak{a}}\frac{x^s}{s}ds+2\pi i\sum\limits_{\mathfrak{r}}\lim\limits_{\delta=0}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{\mathfrak{r}}\frac{x^s}{s}ds\right)\\&-2\pi i\mathfrak{b}\lim\limits_{\delta=0}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{1}\frac{x^s}{s}ds\right)+2\pi i(-\log L(0)+(\mathfrak{e}-\mathfrak{b})\pi i),\end{aligned}\]
wo im Falle
\[L(0)=0\]
\Pg{527}unter dem sinnlosen, dem Gliede oder den Gliedern $\mathfrak{r}=0$ entsprechenden Komplex
\[\sum\limits_{\mathfrak{r}=0}\lim_{\delta=0}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{\mathfrak{r}}\frac{x^s}{s}ds\right)-\log L(0)\]
zu verstehen ist:
\[\lim_{\delta=0}\left(\sum\limits_{\mathfrak{r}=0}\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds-\log L(\delta)\right).\]
In der Tat tritt im Falle
\[L(0)=0\]
an Stelle jenes Komplexes der Ausdruck auf:
\[\begin{aligned}{}&-\lambda+(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\lim_{\delta=0}\left(-\log\delta+\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds\right)\\ &=-\lim_{\delta=0}(\log L(\delta)-(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\log\delta)+(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\lim_{\delta=0}\left(-\log\delta+\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds\right)\\ &=\lim_{\delta=0}\left((1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds-\log L(\delta)\right)\\ &=\lim_{\delta=0}\left(\sum\limits_{\mathfrak{r}=0}\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds-\log L(\delta)\right).\end{aligned}\]

Es mögen von jetzt ab unter $\varrho$ nur die nicht reellen Wurzeln verstanden werden, also die $\mathfrak{r}$ ausgesondert bleiben. Dann hat die Anwendung des Cauchyschen Satzes ergeben: Falls I, II, III, IV, von $2-T_g i$ an nach oben gerechnet, die vier Rechteckseiten bedeuten, dabei III ohne die inzwischen zu durchlaufenden Schnitte, so ist
\FA{136-6}\[\left\{\begin{aligned}{}&-\int\limits_{\mathrm{I}}-\int\limits_{\mathrm{II}}-\int\limits_{\mathrm{III}}-\int\limits_{\mathrm{IV}}=2\pi i\sum\limits_{-T_g<\gamma<T_g}\int\limits_{-z+\mathfrak{a}+\gamma i}^{\varrho}\frac{x^s}{s}ds+2\pi i\sum\limits_{q=1}^{\frac{z}{2}}\int\limits_{-z+\mathfrak{a}}^{-2q+\mathfrak{a}}\frac{x^s}{s}ds\\ &+2\pi i\sum\limits_{\mathfrak{r}}\lim_{\delta=0}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{\mathfrak{r}}\frac{x^s}{s}ds\right)-2\pi i\mathfrak{b}\lim_{\delta=0}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{1}\frac{x^s}{s}ds\right)\\ &+2\pi i(-\log L(0)+(\mathfrak{e}-\mathfrak{b})\pi i),\end{aligned}\right.\tag{6}\]
wo im Falle
\[L(0)=0\]
\Pg{528}der Punkt $0$ nach den früheren Festsetzungen $(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})$mal als $\mathfrak{r}$ gerechnet wird ($\mathfrak{e}$ aber doch nur die Anzahl der $\mathfrak{r}>0$ bezeichnet) und unter dem alsdann sinnlosen Komplex
\[(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\lim_{\delta=0}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{0}\frac{x^s}{s}ds\right)-\log L(0)\]
der Grenzwert
\[\lim_{\delta=0}\left((1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds-\log L(\delta)\right)\]
für positives abnehmendes $\delta$ verstanden wird, wo $\log L(\delta)$ den Wert am oberen Ufer bezeichnet.

\Sect{137}{§~137.\SourceMark{137}}{Grenzübergang $z=\infty$.}{§ 137. Grenzübergang z=∞.}

Ich gehe nun in der Formel \FR{136-6}{(6)} des \Go{\Here-s-136}{vorigen Paragraphen} zur Grenze $z=\infty$ über, wo $z$ ungerade Werte durchläuft. I ist von $z$ unabhängig. Auf III bezeichnet $\log L(s)$ den Wert beim zweiten Teile des Satzes aus \Go{\Here-s-135}{§~135} mit einem Fehler, der absolut genommen höchstens das $2\pi$fache der Wurzelzahl im Rechteck, d. h.
\[<2\pi\left(N(T_g)+\bar{N}(T_g)+\frac{z}{2}+\mathfrak{e}+1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b}\right),\]
ist, wo $\bar{N}(T_g)$ die Anzahl der Nullstellen von $\bar{L}(s)$ mit positiver Ordinate $<T_g$ bezeichnet. Daher ist auf III
\[\begin{aligned}{}&\left|\frac{x^s}{s}\log L(s)\right|\\ &<\frac{x^{-z+\mathfrak{a}}}{|s|}(c_4(z+T_g)\log^2(z+T_g)+2\pi N(T_g)+2\pi\bar{N}(T_g)+\pi z+2\pi(\mathfrak{e}+1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b}))\\ &<c_{10}x^{-z+\mathfrak{a}}((z+T_g)\log^2(z+T_g)+N(T_g)+\bar{N}(T_g)).\end{aligned}\]
Der Integrand hat also gleichmäßig für $z=\infty$ den Limes $0$; da die Weglänge von $z$ unabhängig ist, hat das Integral den Limes $0$.

Ich behaupte ferner, daß die Integrale über II und IV für $z=\infty$ je einen Limes besitzen und einfach über die unendlichen Geraden $t=\pm T_g$ von $\sigma=2$ bis $\sigma=-\infty$ erstreckt werden können. In der Tat ist nach dem ersten Teil des Satzes aus \Go{\Here-s-135}{§~135} für $t=\pm T_g$, $\sigma\leq 2$
\FA{137-1}\[\begin{aligned}\left|\frac{x^s}{s}\log L(s)\right|&<\frac{x^{\sigma}}{|s|}c_3(3-\sigma)\log^2|s|\\ &<c_{11}x^{\sigma}(3-\sigma).\end{aligned}\tag{1}\]

\Pg{529}Ferner konvergiert in der Formel \FR{136-6}{(6)} des \Go{\Here-s-136}{vorigen Paragraphen} rechts jedes der endlich vielen Glieder
\[\int\limits_{-z+\mathfrak{a}+\gamma i}^{\varrho}\frac{x^s}{s}ds\]
gegen
\[\int\limits_{-\infty+\gamma i}^{\varrho}\frac{x^s}{s}ds=\operatorname{Li}(x^{\varrho})\mp\pi i,\]
je nachdem $\gamma>0$ oder $\gamma<0$ ist, desgleichen jedes der endlich vielen Glieder
\[\lim_{\delta=0}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{\mathfrak{r}}\frac{x^s}{s}ds\right)\]
gegen
\[\operatorname{Li}(x^{\mathfrak{r}}).\]
Ferner konvergiert
\[\lim_{\delta=0}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{1}\frac{x^s}{s}ds\right)\]
gegen
\[\operatorname{Li}(x).\]
Endlich ist, da alle Elemente negativ sind,
\[\begin{aligned}\lim_{z=\infty}\sum\limits_{q=1}^{\frac{z}{2}}\int\limits_{-z+\mathfrak{a}}^{-2q+\mathfrak{a}}\frac{x^s}{s}ds&=\sum\limits_{q=1}^{\infty}\int\limits_{-\infty}^{-2q+\mathfrak{a}}\frac{x^s}{s}ds\\ &=-\sum\limits_{q=1}^{\infty}\int\limits_{1}^{\infty}\frac{x^{(-2q+\mathfrak{a})u}}{u}du\\ &=-\int\limits_{1}^{\infty}\frac{x^{\mathfrak{a}u}du}{u(x^{2u}-1)}\\ &=-\int\limits_{x}^{\infty}\frac{y^{\mathfrak{a}}dy}{y\log y(y^2-1)}\\ &=-\int\limits_{x}^{\infty}\frac{dy}{y^{1-\mathfrak{a}}\log y(y^2-1)}.\end{aligned}\]

\Pg{530}Der Grenzübergang $z=\infty$ hat also ergeben:
\FA{137-2}\[\left\{\begin{aligned}{}&-\mathfrak{b}\operatorname{Li}(x)+\sum\limits_{-T_g<\gamma<T_g}(\operatorname{Li}(x^{\varrho})\mp\pi i)-\int\limits_{x}^{\infty}\frac{dy}{y^{1-\mathfrak{a}}\log y(y^2-1)}\\ &+\sum\limits_{\mathfrak{r}}\operatorname{Li}(x^{\mathfrak{r}})-\log L(0)+(\mathfrak{e}-\mathfrak{b})\pi i\\ &=-\frac{1}{2\pi i}\left(\int\limits_{-\infty-T_g i}^{2-T_g i}\frac{x^s}{s}\log L(s)ds+\int\limits_{2-T_g i}^{2+T_g i}\frac{x^s}{s}\log L(s)ds+\int\limits_{2+T_g i}^{-\infty+T_g i}\frac{x^s}{s}\log L(s)ds\right).\end{aligned}\right.\tag{2}\]
Hierin bedeutet im Falle
\[L(0)=0\]
der sinnlose Komplex
\[(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\operatorname{Li}(x^0)-\log L(0)\]
den Grenzwert
\[\lim_{\delta=0}\left((1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\int\limits_{-\infty}^{-\delta}\frac{x^s}{s}ds-\log L(\delta)\right);\]
derselbe kann auch in die Form
\[\lim_{\delta=0}((1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\operatorname{Li}(x^{\delta})-\log L(\delta))\]
gesetzt werden; in der Tat ist\footnote{Denn es ist
\[\operatorname{Li}(x^{\delta})=\lim_{\varepsilon=0}\left(\int\limits_{-\infty}^{-\varepsilon}\frac{x^s}{s}ds+\int\limits_{\varepsilon}^{\delta}\frac{x^s}{s}ds\right),\]
also
\[\int\limits_{-\infty}^{-\delta}\frac{x^s}{s}ds-\operatorname{Li}(x^{\delta})=-\lim_{\varepsilon=0}\left(\int\limits_{-\delta}^{-\varepsilon}\frac{x^s}{s}ds+\int\limits_{\varepsilon}^{\delta}\frac{x^s}{s}ds\right);\]
dies hat für $\delta=0$ den Limes $0$, da für $\delta>0$, $\varepsilon>0$
\[\int\limits_{-\delta}^{-\varepsilon}\frac{ds}{s}+\int\limits_{\varepsilon}^{\delta}\frac{ds}{s}=0\]
ist.}
\[\lim_{\delta=0}\left(\int\limits_{-\infty}^{-\delta}\frac{x^s}{s}ds-\operatorname{Li}(x^{\delta})\right)=0.\]

\Sect{138}{§~138.\SourceMark{138}}{Grenzübergang $g=\infty$ und Endformel.}{§ 138. Grenzübergang g=∞ und Endformel.}

Jetzt gehe ich zur Grenze $g=\infty$ über. Das zweite Integral auf der rechten Seite von \Go{\Here-s-137}{§~137}, \FR{137-2}{(2)} konvergiert nach \Go{\Here-s-133}{§~133} gegen $2\pi i f(x)$. \Pg{531}Das erste und dritte Integral rechts konvergieren gegen Null, da nach \Go{\Here-s-137}{§~137}, \FR{137-1}{(1)} auf dem Wege
\[\begin{aligned}\left|\frac{x^s}{s}\log L(s)\right| &< \frac{x^\sigma}{|s|}\,c_3(3-\sigma)\log^2|s| \\ &< c_{12}\,\frac{\log^2 T_g}{T_g}\,x^\sigma(3-\sigma),\end{aligned}\]
also der Wert jedes der beiden Integrale absolut genommen
\[< c_{12}\,\frac{\log^2 T_g}{T_g}\int\limits_{-\infty}^{2} x^\sigma(3-\sigma)\,d\sigma\]
ist, was für $g=\infty$ den Limes $0$ hat.

Daher erhalte ich
\[\begin{aligned}f(x) = {}&\mathfrak{b}\operatorname{Li}(x) - \lim_{g=\infty}\sum\limits_{-T_g<\gamma<T_g}(\operatorname{Li}(x^\varrho)\mp\pi i) \\ &+\int\limits_{x}^{\infty}\frac{dy}{y^{1-\mathfrak{a}}\log y\,(y^2-1)} - \sum\limits_{\mathfrak{r}}\operatorname{Li}(x^{\mathfrak{r}}) + \log L(0) + (\mathfrak{b}-\mathfrak{e})\pi i;\end{aligned}\]
da hiermit die Existenz von
\[\lim_{g=\infty}\sum\limits_{-T_g<\gamma<T_g}(\operatorname{Li}(x^\varrho)\mp\pi i)\]
bewiesen ist, folgt nunmehr leicht die Konvergenz der nach absolut wachsenden $\gamma$ geordneten Reihe
\[\sum\limits_{\varrho}(\operatorname{Li}(x^\varrho)\mp\pi i);\]
denn es ist
\[\lim_{g=\infty}\sum\limits_{g\leq|\gamma|\leq g+1}|\operatorname{Li}(x^\varrho)\mp\pi i| = 0\]
wegen
\[\begin{aligned}|\operatorname{Li}(x^\varrho)\mp\pi i| &= \left|\int\limits_{-\infty+\gamma i}^{\varrho}\frac{x^s}{s}\,ds\right| \\ &\leq \int\limits_{-\infty}^{1}\frac{x^\sigma}{g}\,d\sigma \\ &= \frac{x}{g\log x}\end{aligned}\]
und Satz \Go{\Here-th-1468}{1} des \Go{\Here-s-134}{§~134}.

\Pg{532}Damit ist die Endformel bewiesen:
\[\begin{aligned}f(x) = {}&\mathfrak{b}\operatorname{Li}(x) - \sum\limits_{\varrho}(\operatorname{Li}(x^\varrho)\mp\pi i) + \int\limits_{x}^{\infty}\frac{dy}{y^{1-\mathfrak{a}}\log y\,(y^2-1)} \\ &-\sum\limits_{\mathfrak{r}}\operatorname{Li}(x^{\mathfrak{r}}) + \log L(0) + (\mathfrak{b}-\mathfrak{e})\pi i,\end{aligned}\]
wo, um es nochmals zu sagen, im Falle
\[L(0)=0\]
unter
\[-(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\operatorname{Li}(x^0)+\log L(0)\]
der Grenzwert
\[\lim_{\delta=0}(-(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\operatorname{Li}(x^\delta)+\log L(\delta))\]
zu verstehen ist und $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{d}$, $\mathfrak{e}$ folgende Bedeutungen haben:

$\mathfrak{a}=0$ für $\chi(-1)=1$,

$\mathfrak{a}=1$ für $\chi(-1)=-1$;

$\mathfrak{b}=1$ für den Hauptcharakter,

$\mathfrak{b}=0$ für jeden anderen Charakter;

$\mathfrak{d}=$ der Anzahl derjenigen in $k$ aufgehenden Primzahlen, für welche $\Chi(p)=1$ ist;

$\mathfrak{e}=$ der Anzahl der positiven Wurzeln von $L(s)$,
und wo $\log L(0)$ bzw. $\log L(\delta)$ den Wert bei Fortsetzung längs der reellen Achse mit Ausbuchtungen nach oben um die singulären Punkte bezeichnet.

\setcounter{footnote}{0}\PaperStart{35}{34. Genauere Abschätzung von N(T).}
\PartTitle{Vierunddreißigstes Kapitel.}{Genauere Abschätzung von $N(T)$.}

\Sect{139}{§~139.\SourceMark{139}}{Reduktion auf $N_0(T)$.}{§ 139. Reduktion auf N0(T).}

Ich will jetzt $N(T)$ analog zum Kapitel 20 möglichst genau abschätzen. Für den Hauptcharakter ist offenbar $N(T)$ das alte $N(T)$ plus der Anzahl der Wurzeln der endlich vielen Faktoren
\[1-\frac{1}{p^s}\]
mit positiver Ordinate $\leq T$; da jeder solche Faktor
\[\frac{\log p}{2\pi}\,T+O(1)\]
\Pg{533}Nullstellen im Ordinatenintervall
\[0<t\leq T\]
hat, ist
\[N(T)=\frac{1}{2\pi}\,T\log T-\frac{1+\log(2\pi)-\sum\limits_{\nu=1}^{\mathfrak{c}}\log p_\nu}{2\pi}\,T+O(\log T).\]

Dasselbe Resultat
\[N(T)=\frac{1}{2\pi}\,T\log T+AT+O(\log T)\]
mit konstantem $A$ werde ich für jedes andere $L(s)$ erhalten. Da die Anzahl der Nullstellen von
\[\prod\limits_{\nu=1}^{\mathfrak{c}}\left(1-\frac{\varepsilon_\nu}{p_\nu^s}\right)\]
im Ordinatenintervall
\[0<t\leq T\]
offenbar
\[\frac{\sum\limits_{\nu=1}^{\mathfrak{c}}\log p_\nu}{2\pi}\,T+O(1)\]
ist, habe ich also nur zu beweisen, daß die Anzahl $N_0(T)$ der Nullstellen $\varrho$ von $\xi(s)$ mit positiver Ordinate $\leq T$ die Gestalt hat:
\[N_0(T)=\frac{1}{2\pi}\,T\log T+A_0T+O(\log T),\]
wo $A_0$ eine Konstante ist, die ich überdies bestimmen werde.

Darin liegt speziell enthalten, daß
\[\sum\limits_{\varrho}\frac{1}{|\varrho|},\]
über alle Wurzeln von $\xi(s)$ erstreckt, divergiert, wie in \Go{\Here-s-130}{§~130} angekündigt wurde und sich im übrigen auch direkt beweisen ließe\footnote{Im Falle der Konvergenz jener Reihe wäre nämlich, $|s|=r$ gesetzt,
\[\begin{aligned}\left|\prod\limits_{\varrho}\left(1-\frac{s}{\varrho}\right)\right| &\leq \prod\limits_{\varrho}\left(1+\frac{r}{|\varrho|}\right) \\ &\leq e^{r\sum\limits_{\varrho}\frac{1}{|\varrho|}},\end{aligned}\]
also nach \Go{\Here-s-130}{§~130}, \FR{130-2}{(2)}
\[\xi(s,\chi)=O\left(e^{c_1r}\right),\]
woraus wie dort ein Widerspruch folgt.}.

\Sect{140}{\Pg{534}§~140.\SourceMark{140}}{Beweis des Satzes über $N_0(T)$.}{§ 140. Beweis des Satzes über N0(T).}

Es darf ohne Beschränkung der Allgemeinheit angenommen werden, daß $T$ keine Nullstellenordinate ist. $\delta>0$ sei kleiner als alle positiven Nullstellenordinaten gewählt. Dann ist
\[2\pi N_0(T)=\Im\int\frac{\xi'(s)}{\xi(s)}\,ds,\]
wo das Integral in positivem Sinne über das Rechteck mit den Ecken $2+\delta i$, $2+Ti$, $-1+Ti$, $-1+\delta i$ erstreckt ist.

Das untere Stück $(-1+\delta i\cdots 2+\delta i)$ ist von $T$ unabhängig.

Auf dem rechten Stück $(2+\delta i\cdots 2+Ti)$ ist wegen der aus \Go{\Here-s-130}{§~130}, \FR{130-9}{(9)} fließenden Identität ($\mathfrak{b}$ ist hier $0$)
\FA{140-1}\[\frac{L'(s)}{L(s)}=\frac{1}{2}\log\frac{\pi}{K}+\sum\limits_{\nu=1}^{\mathfrak{c}}\sum\limits_{m=1}^{\infty}\frac{\varepsilon_\nu^m\log p_\nu}{p_\nu^{ms}}-\frac{1}{2}\,\frac{\Gamma'\left(\frac{s+\mathfrak{a}}{2}\right)}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)}+\frac{\xi'(s)}{\xi(s)}\tag{1}\]
nach dem Satz \Go{\Here-th-996}{3} des \Go{\Here-s-90}{§~90} über $\Gamma(s)$ und, weil $\frac{L'(s)}{L(s)}$ links und das zweite Glied rechts absolut konvergente Dirichletsche Reihen sind,
\[\begin{aligned}\Im\int\limits_{2+\delta i}^{2+Ti}\frac{\xi'(s)}{\xi(s)}\,ds &= O(1)+\Im\int\limits_{2}^{2+Ti}\frac{\xi'(s)}{\xi(s)}\,ds \\ &= -\frac{1}{2}\,T\log\frac{\pi}{K}+\frac{T}{2}\log\frac{T}{2}-\frac{T}{2}+O(\log T).\end{aligned}\]

Auf dem linken Stück $(-1+Ti\cdots-1+\delta i)$ ist wegen
\[\frac{\xi'(s)}{\xi(s)}=-\frac{\bar{\xi}'(1-s)}{\bar{\xi}(1-s)}\]
\[\begin{aligned}\Im\int\limits_{-1+Ti}^{-1+\delta i}\frac{\xi'(s)}{\xi(s)}\,ds &= O(1)+\Im\int\limits_{-1+Ti}^{-1}\frac{\xi'(s)}{\xi(s)}\,ds \\ &= O(1)-\Im\int\limits_{-1+Ti}^{-1}\frac{\bar{\xi}'(1-s)}{\bar{\xi}(1-s)}\,ds \\ &= O(1)+\Im\int\limits_{2-Ti}^{2}\frac{\bar{\xi}'(s)}{\bar{\xi}(s)}\,ds,\end{aligned}\]
\Pg{535}also nach der obigen Rechnung, die natürlich in der unteren Halbebene ebenso verläuft,
\[= -\frac{1}{2} T \log \frac{\pi}{K} + \frac{T}{2} \log \frac{T}{2} - \frac{T}{2} + O(\log T).\]

Auf dem horizontalen Stück oben $(2 + Ti \cdots -1 + Ti)$ ist, wenn $\varrho$ alle Wurzeln von $\xi(s)$ durchläuft, nach \Go{\Here-s-130}{§~130}, \FR{130-2}{(2)}
\[\begin{aligned} \frac{\xi'(s)}{\xi(s)} &= B + \sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) \\ &= B + \sum\limits_{|T - \gamma| \geq 1} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) + \sum\limits_{|T - \gamma| < 1} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right). \end{aligned}\]
Nach \FR{140-1}{(1)} ist für $s = 2 + Ti$
\[\begin{aligned} \frac{\xi'(s)}{\xi(s)} &= O(\log T), \\ \sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) &= O(\log T), \end{aligned}\]
also, obgleich hier $\varrho$ im Gegensatz zu \Go{\Here-s-134}{§~134} nur die Wurzeln von $\xi(s)$, nicht auch die von
\[\prod\limits_{\nu = 1}^{c} \left(1 - \frac{\varepsilon_{\nu}}{p_{\nu}^{s}}\right)\]
(exkl. eventuell $s = 0$) durchläuft, hier (wie beim Satz 3 dort) auf dem horizontalen Wege
\[\sum\limits_{|T - \gamma| \geq 1} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) = O(\log T);\]
ferner hat
\[\sum\limits_{|T - \gamma| < 1} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right)\]
nur $O(\log T)$ Glieder, so daß
\[\begin{aligned} \Im \int\limits_{2 + Ti}^{-1 + Ti} \sum\limits_{|T - \gamma| < 1} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) ds &= \sum\limits_{|T - \gamma| < 1} \left(\Im \int\limits_{2 + Ti}^{-1 + Ti} \frac{ds}{s - \varrho} + \Im \left(\frac{-3}{\varrho}\right)\right) \\ &= O(\log T) \end{aligned}\]
ist. Das obere Stück liefert also den Beitrag
\[O(\log T)\]
und damit die Endformel
\[N_0(T) = \frac{1}{2\pi} T \log T - \frac{1 + \log \frac{2\pi}{K}}{2\pi} T + O(\log T).\]

\OpenPart{part-8}{\Pg{536}Achter Teil.}{Anwendungen der Theorie der Primzahlen in einer arithmetischen Progression.}{Achter Teil. Anwendungen der Theorie der Primzahlen in einer arithmetischen Progression}

\setcounter{footnote}{0}\PaperStart{36}{35. Über die Zerlegung der Zahlen in Quadrate.}
\PartTitle{Fünfunddreißigstes Kapitel.}{Über die Zerlegung der Zahlen in Quadrate.}

\Sect{141}{§~141.\SourceMark{141}}{Hilfssätze aus der Theorie der definiten binären quadratischen Formen.}{§ 141. Hilfssätze aus der Theorie der definiten binären quadratischen Formen.}

In diesem Kapitel und in den zwei nächsten, welche ja nur Beispiele für die Anwendbarkeit der Primzahltheorie sein sollen und später nicht weiter benutzt werden, mache ich ausnahmsweise Gebrauch von der --- in jedem Lehrbuche der niederen Zahlentheorie behandelten --- Theorie der \Example{118}quadratischen Reste. Aus einem in den elementaren Lehrbüchern nicht behandelten Kapitel, dem von der Reduktion der definiten ternären quadratischen Formen, entwickle ich in extenso alles, was ich hier brauche; da ich zur Einführung doch aus der Theorie der definiten binären quadratischen Formen das Erforderliche analog beweise, braucht dem Leser über binäre quadratische Formen (wenngleich sie in den Elementen behandelt zu werden pflegen) nichts bekannt zu sein.

\textbf{Definition:} {\itshape Wenn $a, b, c$ ganze Zahlen, $x$ und $y$ ganzzahlige Variable sind, heißt
\[ax^2 + 2bxy + cy^2\]
eine binäre quadratische Form und wird mit
\[(a, b, c)\]
bezeichnet\footnote{Es liegt wohl keine Gefahr der Verwechselung mit der Bezeichnung $(u, v)$ des größten gemeinsamen Teilers zweier Zahlen vor.}.\par}

Führt man statt $x$ und $y$ neue Variable durch die Gleichungen mit ganzzahligen Koeffizienten
\[\begin{aligned} x &= \alpha\xi + \beta\eta, \\ y &= \gamma\xi + \delta\eta \end{aligned}\]
\Pg{537}ein, so wird
\[\begin{aligned}{}& ax^2 + 2bxy + cy^2 = a(\alpha\xi + \beta\eta)^2 + 2b(\alpha\xi + \beta\eta)(\gamma\xi + \delta\eta) + c(\gamma\xi + \delta\eta)^2 \\ & = (a\alpha^2 + 2b\alpha\gamma + c\gamma^2)\xi^2 + 2(a\alpha\beta + b(\alpha\delta + \beta\gamma) + c\gamma\delta)\xi\eta + (a\beta^2 + 2b\beta\delta + c\delta^2)\eta^2; \end{aligned}\]
d. h. durch die Substitution
\[\begin{pmatrix} \alpha & \beta \\ \gamma & \delta \end{pmatrix}\]
geht die Form $(a, b, c)$ in $(a', b', c')$ über, wo zur Abkürzung
\[\begin{aligned} a' &= a\alpha^2 + 2b\alpha\gamma + c\gamma^2, \\ b' &= a\alpha\beta + b(\alpha\delta + \beta\gamma) + c\gamma\delta, \\ c' &= a\beta^2 + 2b\beta\delta + c\delta^2 \end{aligned}\]
gesetzt ist. In der Sprache des Matrizenkalküls schreibt man dafür kürzer und eleganter
\FA{141-1}\[\begin{pmatrix} a' & b' \\ b' & c' \end{pmatrix} = \begin{pmatrix} \alpha & \gamma \\ \beta & \delta \end{pmatrix} \begin{pmatrix} a & b \\ b & c \end{pmatrix} \begin{pmatrix} \alpha & \beta \\ \gamma & \delta \end{pmatrix}, \tag{1}\]
kurz
\[\begin{pmatrix} a' & b' \\ b' & c' \end{pmatrix} = S' \begin{pmatrix} a & b \\ b & c \end{pmatrix} S,\]
wo $S'$ die aus $S$ transponierte Substitution bezeichnet; in der Tat ist ja
\[\begin{aligned} a' &= \alpha(a\alpha + b\gamma) + \gamma(b\alpha + c\gamma), \\ b' &= \alpha(a\beta + b\delta) + \gamma(b\beta + c\delta) \\ &= \beta(a\alpha + b\gamma) + \delta(b\alpha + c\gamma), \\ c' &= \beta(a\beta + b\delta) + \delta(b\beta + c\delta). \end{aligned}\]

Wenn
\[D = \begin{vmatrix} a & b \\ b & c \end{vmatrix}\]
die Diskriminante\footnote{Es ist für die folgende Anwendung auf ternäre Formen zweckmäßig, hier $ac - b^2$ statt des in der niederen Zahlentheorie üblichen $bc - a^2$\Sic{28} als Diskriminante zu bezeichnen.} der Form $(a, b, c)$ genannt wird, ist also für die Form $(a', b', c')$
\[D' = \begin{vmatrix} a & b \\ b & c \end{vmatrix} \begin{vmatrix} \alpha & \beta \\ \gamma & \delta \end{vmatrix}^2.\]
Insbesondere: Wenn die Substitutionsdeterminante
\[\begin{vmatrix} \alpha & \beta \\ \gamma & \delta \end{vmatrix} = 1\]
\Pg{538}ist, ist
\[D' = D.\]

\textbf{Definition:} {\itshape Zwei Formen $(a, b, c)$, $(a', b', c')$ heißen \Example{8}äquivalent, wenn es eine Substitution
\[S = \begin{pmatrix} \alpha & \beta \\ \gamma & \delta \end{pmatrix}\]
mit der Determinante 1 gibt, durch welche die erste in die zweite übergeht.\par}

Diese Definition ist offenbar symmetrisch; denn aus \FR{141-1}{(1)} folgt im Falle
\[D = 1\Sic{29},\]
da alsdann
\[\begin{aligned} \begin{pmatrix} \alpha & \beta \\ \gamma & \delta \end{pmatrix}^{-1} &= \begin{pmatrix} \delta & -\beta \\ -\gamma & \alpha \end{pmatrix}, \\ \begin{pmatrix} \alpha & \gamma \\ \beta & \delta \end{pmatrix}^{-1} &= \begin{pmatrix} \delta & -\gamma \\ -\beta & \alpha \end{pmatrix} \end{aligned}\]
ist, die Gleichung
\[\begin{pmatrix} a & b \\ c & d \end{pmatrix}\Sic{30} = \begin{pmatrix} \delta & -\gamma \\ -\beta & \alpha \end{pmatrix} \begin{pmatrix} a' & b' \\ b' & c' \end{pmatrix} \begin{pmatrix} \delta & -\beta \\ -\gamma & \alpha \end{pmatrix},\]
wo auch
\[\begin{vmatrix} \delta & -\beta \\ -\gamma & \alpha \end{vmatrix} = 1\]
ist. Nach dem Vorangehenden haben äquivalente Formen jedenfalls dieselbe Diskriminante.

Die Definition der Äquivalenz erfüllt ferner die Bedingung, daß jede Form sich selbst äquivalent ist; denn $(a, b, c)$ geht durch die Substitution $\begin{pmatrix} 1 & 0 \\ 0 & 1 \end{pmatrix}$ in sich über:
\[\begin{pmatrix} 1 & 0 \\ 0 & 1 \end{pmatrix} \begin{pmatrix} a & b \\ b & c \end{pmatrix} \begin{pmatrix} 1 & 0 \\ 0 & 1 \end{pmatrix} = \begin{pmatrix} a & b \\ b & c \end{pmatrix}.\]

Es besteht ferner der

\textbf{Satz:} {\itshape Wenn zwei Formen einer dritten äquivalent sind, sind sie untereinander äquivalent.\par}

\textbf{Beweis:} Es seien $(a, b, c)$, $(a', b', c')$, $(a'', b'', c'')$ die Formen. Die Substitution $S$ führe $(a, b, c)$ in $(a', b', c')$ über; die Substitution $T$ führe $(a', b', c')$ in $(a'', b'', c'')$ über. $S$ und $T$ sollen die Determinante 1 haben. Dann ergibt sich \Pg{539}
\[\begin{aligned} \begin{pmatrix} a' & b' \\ b' & c' \end{pmatrix} &= S' \begin{pmatrix} a & b \\ c & d \end{pmatrix} S,\Sic{31} \\ \begin{pmatrix} a'' & b'' \\ b'' & c'' \end{pmatrix} &= T' \begin{pmatrix} a' & b' \\ c' & d' \end{pmatrix}\Sic{32} T \\ &= T'S' \begin{pmatrix} a & b \\ c & d \end{pmatrix} ST \\ &= (ST)' \begin{pmatrix} a & b \\ c & d \end{pmatrix} ST, \end{aligned}\]
wo $ST$ eine ganzzahlige Substitution mit der Determinante $1$ ist.

Alle Formen der Diskriminante $D$ zerfallen also in Klassen äquivalenter Formen.

Zwei äquivalente Formen stellen gewiß dieselben Zahlen dar.

Uns interessiert hier nur der Fall
\[D > 0,\]
d. h.
\[ac - b^2 > 0.\]
Alsdann ist stets
\[a \neq 0,\ c \neq 0,\]
ferner
\[\begin{aligned} a(ax^2 + 2bxy + cy^2) &= (ax + by)^2 + Dy^2 \\ &\geq 0; \end{aligned}\]
die quadratische Form stellt also außer $0$ entweder nur positive oder nur negative Zahlen dar, je nach dem Vorzeichen von $a$; sie stellt $0$ nur für $x = 0$, $y = 0$ dar. Es genügt, den ersteren Fall zu betrachten, da mit $(a, b, c)$ die Form $(-a, -b, -c)$ dieselbe Diskriminante hat. Umgekehrt ist ausschließlich im Falle
\[D > 0,\ a > 0\]
die Form so beschaffen, daß sie nur Zahlen $\geq 0$ darstellt und die Zahl $0$ nur für das eine Wertsystem
\[x = 0,\ y = 0;\]
dies folgt unmittelbar aus
\[a(ax^2 + 2bxy + cy^2) = (ax + by)^2 + Dy^2.\]

Im Falle
\[D > 0,\ a > 0\]
sprechen wir von definit-positiven (binären ganzzahligen quadratischen), kurz definiten Formen positiver Diskriminante\footnote{Definit-positiv, d. h. beständig $\geq 0$ wäre jede Form, die den Bedingungen $D \geq 0$, $a > 0$ oder $D = 0$, $a = 0$, $c \geq 0$ genügt.}.

\Pg{540}\textbf{Satz:} {\itshape Jede definite Form $(a, b, c)$ positiver Diskriminante ist äquivalent zu mindestens einer Form $(a', b', c')$, wo
\[2|b'| \leq a' \leq c'\]
ist.\par}

\textbf{Beweis:} Es sei $a''$ die kleinste positive durch die gegebene Form \Example{24}darstellbare Zahl. Dann gibt es zwei ganze Zahlen $\alpha$, $\gamma$, so daß
\[a'' = a\alpha^2 + 2b\alpha\gamma + c\gamma^2\]
ist. Hierin sind $\alpha$ und $\gamma$ teilerfremd; denn, wenn sie einen gemeinsamen Teiler $d > 1$ hätten, so wäre
\[\frac{a''}{d^2} = a\left(\frac{\alpha}{d}\right)^2 + 2b\,\frac{\alpha}{d}\,\frac{\gamma}{d} + c\left(\frac{\gamma}{d}\right)^2\]
durch die gegebene Form darstellbar, also $a''$ nicht die kleinste solche Zahl.

Es sind daher $\beta$ und $\delta$ so bestimmbar, daß
\[\alpha\delta - \beta\gamma = 1\]
ist. Durch die Substitution $\begin{pmatrix} \alpha & \beta \\ \gamma & \delta \end{pmatrix}$ geht also $(a, b, c)$ in $(a'', b'', c'')$ über, wo $a''$ die kleinste positive darstellbare Zahl ist. Nun werde auf $(a'', b'', c'')$ eine Substitution $\begin{pmatrix} 1 & \beta'' \\ 0 & 1 \end{pmatrix}$ angewendet, die jedenfalls die Determinante $1$ hat und in der über $\beta''$ noch verfügt werden wird. Sie liefert $(a', b', c')$, wo
\[\begin{aligned} a' &= a'', \\ b' &= a''\beta'' + b'' \end{aligned}\]
ist. Der erste Koeffizient $a'$ bleibt also die kleinste darstellbare Zahl. Ich kann über $\beta''$ so verfügen, daß
\[\begin{aligned} |b'| &\leq \frac{a''}{2} \\ &= \frac{a'}{2} \end{aligned}\]
ist. Da $c''$\Sic{33} durch $(a', b', c')$ darstellbar ist, ist
\[a' \leq c';\]
daher ist
\[2|b'| \leq a' \leq c';\]
also sind die verlangten Ungleichungen erfüllt.

\Pg{541}\textbf{Definition:} {\itshape Eine definite Form $(a, b, c)$ positiver Diskriminante heißt reduziert, wenn
\[2|b| \leq a \leq c\]
ist.\par}

Wir haben also bewiesen, daß jede Form mindestens einer reduzierten äquivalent ist, d. h., daß jede Klasse mindestens eine \Example{120}reduzierte Form enthält.

\textbf{Satz:} {\itshape In jeder reduzierten Form ist
\[a \leq \frac{2}{\sqrt{3}} \sqrt{D}.\]
\par}

\textbf{Beweis:} Aus
\[ac - b^2 = D\]
folgt nach den Reduktionsrelationen
\[\begin{aligned} a^2 &\leq ac \\ &= b^2 + D \\ &\leq \frac{a^2}{4} + D, \\ \tfrac{3}{4}\,a^2 &\leq D, \\ a &\leq \frac{2}{\sqrt{3}} \sqrt{D}. \end{aligned}\]

Speziell für
\[D = 1\]
ist also bei jeder reduzierten Form
\[\begin{aligned} a &\leq \frac{2}{\sqrt{3}}, \\ a &= 1, \\ |b| &\leq \frac{a}{2} \\ &= \frac{1}{2}, \\ b &= 0, \\ c &= \frac{b^2 + 1}{a} \\ &= 1; \end{aligned}\]
d. h. es gibt nur eine reduzierte Form der Diskriminante $1$, nämlich $(1, 0, 1)$. Jede durch eine Form der Diskriminante $1$ darstellbare positive Zahl ist daher durch die Form $x^2 + y^2$ darstellbar, d. h. in zwei Quadrate zerlegbar.

\Pg{542}Das genügt für uns; um aber nicht an der interessantesten Stelle dieser Theorie abzubrechen, möchte ich doch dem in der Theorie der quadratischen Formen nicht bewanderten Leser mitteilen, daß der letzte Satz wegen
\[\begin{aligned} 2|b| &\leq a \\ &\leq \frac{2}{\sqrt{3}} \sqrt{D}, \\ c &= \frac{b^2 + D}{a} \end{aligned}\]
unmittelbar liefert: Zu jedem $D > 0$ gibt es nur endlich viele reduzierte Formen; folglich ist die Klassenzahl der zu einer gegebenen positiven Diskriminante gehörigen definiten binären quadratischen Formen endlich.

\Sect{142}{§~142.\SourceMark{142}}{Hilfssätze über definite ternäre quadratische Formen.}{§ 142. Hilfssätze über definite ternäre quadratische Formen.}

\textbf{Definition:} {\itshape Wenn
\[\begin{pmatrix} a_{11} & a_{12} & a_{13} \\ a_{21} & a_{22} & a_{23} \\ a_{31} & a_{32} & a_{33} \end{pmatrix}\]
eine symmetrische Matrix ist, in der also
\[a_{12} = a_{21},\ a_{13} = a_{31},\ a_{23} = a_{32}\]
ist, heißt
\[\sum\limits_{\mu,\nu=1}^{3} a_{\mu\nu}x_{\mu}x_{\nu} = a_{11}x_1^2 + 2a_{12}x_1x_2 + a_{22}x_2^2 + 2a_{13}x_1x_3 + 2a_{23}x_2x_3 + a_{33}x_3^2\]
eine ternäre quadratische Form.\par}

Koeffizienten und Variable sind bei den vorliegenden Betrachtungen ganze Zahlen.

Durch die Substitution
\[S = \begin{pmatrix} \alpha_{11} & \alpha_{12} & \alpha_{13} \\ \alpha_{21} & \alpha_{22} & \alpha_{23} \\ \alpha_{31} & \alpha_{32} & \alpha_{33} \end{pmatrix},\]
deren Elemente ganzzahlig seien, d. h. durch die Gleichungen
\[\begin{aligned} x_1 &= \alpha_{11}\xi_1 + \alpha_{12}\xi_2 + \alpha_{13}\xi_3, \\ x_2 &= \alpha_{21}\xi_1 + \alpha_{22}\xi_2 + \alpha_{23}\xi_3, \\ x_3 &= \alpha_{31}\xi_1 + \alpha_{32}\xi_2 + \alpha_{33}\xi_3 \end{aligned}\]
\Pg{543}geht die Form in die neue Form
\[\sum\limits_{\mu,\nu=1}^{3} a'_{\mu\nu}\xi_\mu\xi_\nu\]
über, wo
\FA{142-1}\[\begin{pmatrix} a'_{11} & a'_{12} & a'_{13} \\ a'_{21} & a'_{22} & a'_{23} \\ a'_{31} & a'_{32} & a'_{33} \end{pmatrix} = S' \begin{pmatrix} a_{11} & a_{12} & a_{13} \\ a_{21} & a_{22} & a_{23} \\ a_{31} & a_{32} & a_{33} \end{pmatrix} S \tag{1}\]
ist, wie aus
\[\begin{gathered} \sum\limits_{\mu,\nu=1}^{3} a_{\mu\nu}x_\mu x_\nu = \sum\limits_{\mu,\nu=1}^{3} a_{\mu\nu} \sum\limits_{\varrho=1}^{3} \alpha_{\mu\varrho}\xi_\varrho \sum\limits_{\sigma=1}^{3} \alpha_{\nu\sigma}\xi_\sigma, \\ a'_{\varrho\sigma} = \sum\limits_{\mu,\nu=1}^{3} \alpha_{\mu\varrho} a_{\mu\nu} \alpha_{\nu\sigma} \end{gathered}\]
unmittelbar ersichtlich ist.

Wenn
\[\begin{vmatrix} a_{11} & a_{12} & a_{13} \\ a_{21} & a_{22} & a_{23} \\ a_{31} & a_{32} & a_{33} \end{vmatrix} = D\]
gesetzt und die Diskriminante der Form genannt wird, ist im Falle
\[|S| = 1\]
die Diskriminante der neuen Form
\[\begin{aligned} D' &= 1 \cdot D \cdot 1 \\ &= D. \end{aligned}\]

\textbf{Definition:} {\itshape Zwei Formen heißen äquivalent, wenn es eine Substitution der Determinante 1 gibt, welche die eine in die andere überführt.\par}

Äquivalente Formen haben also dieselbe Diskriminante; in der Definition der Äquivalenz treten beide Formen gleichberechtigt auf, da aus \FR{142-1}{(1)} offenbar
\[\begin{pmatrix} a_{11} & a_{12} & a_{13} \\ a_{21} & a_{22} & a_{23} \\ a_{31} & a_{32} & a_{33} \end{pmatrix} = (S^{-1})' \begin{pmatrix} a'_{11} & a'_{12} & a'_{13} \\ a'_{21} & a'_{22} & a'_{23} \\ a'_{31} & a'_{32} & a'_{33} \end{pmatrix} S^{-1}\]
folgt und
\[|S^{-1}| = 1\]
ist.

Wie bei binären Formen erfüllt auch hier die Definition der Äquivalenz die ferneren Bedingungen:

\Pg{544}1. Jede Form ist zu sich selbst äquivalent.

2. Zwei Formen, die einer dritten äquivalent sind, sind unter einander äquivalent.

Alle Formen der Diskriminante $D$ zerfallen also in Klassen äquivalenter Formen.

Zwei äquivalente Formen stellen natürlich dieselben Zahlen dar.

Es sei nun eine gegebene Form
\[F(x_1, x_2, x_3) = \sum\limits_{\mu,\nu=1}^{3} a_{\mu\nu}x_\mu x_\nu\]
so beschaffen, daß sie nur Zahlen $\geq 0$ darstellt und die Zahl $0$ nur für das eine Wertsystem
\[x_1 = 0,\ x_2 = 0,\ x_3 = 0.\]
Wann tritt dies ein? Es ist
\[\begin{aligned} a_{11}F = (a_{11}x_1 + a_{12}x_2 + a_{13}x_3)^2 &+ (a_{11}a_{22} - a_{12}^2)x_2^2 \\ &+ 2(a_{11}a_{23} - a_{12}a_{13})x_2x_3 + (a_{11}a_{33} - a_{13}^2)x_3^2. \end{aligned}\]
Notwendig ist
\[a_{11} > 0;\]
denn $a_{11}$ ist eine darstellbare Zahl, also $\geq 0$, und, wenn
\[a_{11} = 0\]
wäre, so wäre $0$ auch für
\[x_1 = 1,\ x_2 = 0,\ x_3 = 0\]
darstellbar. Es muß ferner
\[(a_{11}a_{22} - a_{12}^2)x_2^2 + 2(a_{11}a_{23} - a_{12}a_{13})x_2x_3 + (a_{11}a_{33} - a_{13}^2)x_3^2\]
eine definite positive binäre Form mit positiver Diskriminante sein; denn, wäre diese Form einmal $\leq 0$, ohne daß $x_2$ und $x_3$ beide verschwinden, so träte dies gewiß auch für ein solches System ein, für das
\[a_{11}x_1 + a_{12}x_2 + a_{13}x_3 = 0\]
nach $x_1$ ganzzahlig auflösbar wäre; $F$ wäre also entweder negativer Werte fähig oder, ohne daß gleichzeitig
\[x_1 = x_2 = x_3 = 0\]
ist, des Wertes $0$ fähig. Folglich ist notwendig:
\[\begin{array}{ll} 1) & a_{11} > 0, \\ 2) & a_{11}a_{22} - a_{12}^2 > 0, \\ 3) & \text{Die Diskriminante der quadratischen Form } > 0. \end{array}\]

\Pg{545}Offenbar sind diese Bedingungen 1), 2), 3) zusammen auch hinreichend.

Die Diskriminante der quadratischen Form ist
\[\begin{aligned}{}&(a_{11}a_{22} - a_{12}^2)(a_{11}a_{33} - a_{13}^2) - (a_{11}a_{23} - a_{12}a_{13})^2 \\ &= a_{11}^2a_{22}a_{33} - a_{11}a_{12}^2a_{33} - a_{11}a_{22}a_{13}^2 + a_{12}^2a_{13}^2 - a_{11}^2a_{23}^2 + 2a_{11}a_{12}a_{13}a_{23} - a_{12}^2a_{13}^2 \\ &= a_{11}(a_{11}a_{22}a_{33} - a_{11}a_{23}^2 + 2a_{12}a_{13}a_{23} - a_{12}^2a_{33} - a_{13}^2a_{22}) \\ &= a_{11}D. \end{aligned}\]
Die Bedingungen lauten also:
\[\begin{array}{ll} 1) & a_{11} > 0, \\ 2) & \begin{vmatrix} a_{11} & a_{12} \\ a_{21} & a_{22} \end{vmatrix} > 0, \\ 3) & \begin{vmatrix} a_{11} & a_{12} & a_{13} \\ a_{21} & a_{22} & a_{23} \\ a_{31} & a_{32} & a_{33} \end{vmatrix} > 0. \end{array}\]

\textbf{Satz:} {\itshape Jede ternäre Form, welche nur dann verschwindet, wenn alle Variabeln $0$ sind, und sonst positiv ist, ist mindestens einer Form
\[F(\xi_1, \xi_2, \xi_3) = \sum\limits_{\mu,\nu=1}^{3} a_{\mu\nu}\xi_\mu\xi_\nu\]
äquivalent, wo
\[\begin{aligned} a_{11} &\leq \frac{4}{3}\sqrt[3]{D}, \\ 2|a_{12}| &\leq a_{11}, \\ 2|a_{13}| &\leq a_{11} \end{aligned}\]
ist und
\[a_{11}F - (a_{11}\xi_1 + a_{12}\xi_2 + a_{13}\xi_3)^2\]
eine reduzierte quadratische Form ist.\par}

\textbf{Beweis:} Man kann zunächst die gegebene Form durch eine ersetzen, in welcher der erste Koeffizient die kleinste darstellbare positive Zahl ist. Denn, wenn $a'_{11}$ diese Zahl ist, so sind die darstellenden Zahlen $\alpha_{11}$, $\alpha_{21}$, $\alpha_{31}$ in
\[a'_{11} = F(\alpha_{11}, \alpha_{21}, \alpha_{31})\]
teilerfremd, da sonst schon
\[\frac{a'_{11}}{d^2} \qquad (d > 1)\]
\Pg{546}darstellbar wäre. Hierzu sind also die sechs anderen $\alpha_{\mu\nu}$ so bestimmbar, daß
\[\begin{pmatrix} \alpha_{11} & \alpha_{12} & \alpha_{13} \\ \alpha_{21} & \alpha_{22} & \alpha_{23} \\ \alpha_{31} & \alpha_{32} & \alpha_{33} \end{pmatrix}\]
eine Substitution mit der Determinante 1 ist. Denn, wenn der \Example{56}größte gemeinsame Teiler von $\alpha_{11}$ und $\alpha_{21}$
\[(\alpha_{11}, \alpha_{21}) = g\]
gesetzt wird, so bestimme man zunächst $\alpha_{12}$ und $\alpha_{22}$ so, daß
\[\alpha_{11}\alpha_{22} - \alpha_{12}\alpha_{21} = g\]
ist, und, was wegen
\[(g, \alpha_{31}) = 1\]
möglich ist, $k$ und $q$ so, daß
\[gk - \alpha_{31}q = 1\]
ist. Dann ist
\[\begin{aligned} \begin{vmatrix} \alpha_{11} & \alpha_{12} & \frac{\alpha_{11}}{g}q \\ \alpha_{21} & \alpha_{22} & \frac{\alpha_{21}}{g}q \\ \alpha_{31} & 0 & k \end{vmatrix} &= \alpha_{31}\left(\frac{\alpha_{12}\alpha_{21}}{g}q - \frac{\alpha_{11}\alpha_{22}}{g}q\right) + k(\alpha_{11}\alpha_{22} - \alpha_{12}\alpha_{21}) \\ &= kg - q\alpha_{31} \\ &= 1. \end{aligned}\]

Die gegebene Form ist also einer Form
\[G = \sum\limits_{\mu,\nu=1}^{3} a'_{\mu\nu}x_\mu x_\nu\]
äquivalent, in der $a'_{11}$ die kleinste darstellbare positive Zahl ist. Auf $G$ wende ich nun eine Substitution
\[\begin{pmatrix} 1 & r & s \\ 0 & \alpha & \beta \\ 0 & \gamma & \delta \end{pmatrix}\]
an, wo
\[\alpha\delta - \beta\gamma = 1\]
ist; sie hat die Determinante 1, was auch $r$ und $s$ seien. In der aus $G$ entstehenden Form
\[F = \sum\limits_{\mu,\nu=1}^{3} a_{\mu\nu}\xi_\mu\xi_\nu\]
\Pg{547}ist insbesondere
\[\begin{aligned} a_{11} &= a'_{11}, \\ a_{12} &= ra'_{11} + \alpha a'_{12} + \gamma a'_{13}, \\ a_{13} &= sa'_{11} + \beta a'_{12} + \delta a'_{13}, \end{aligned}\]
also
\[a_{11}\xi_1 + a_{12}\xi_2 + a_{13}\xi_3 = a'_{11}x_1 + a'_{12}x_2 + a'_{13}x_3.\]
Es ist
\[\begin{aligned} a'_{11}G(x_1, x_2, x_3) &= (a'_{11}x_1 + a'_{12}x_2 + a'_{13}x_3)^2 + \text{einer definiten quadratischen} \\ &\qquad \text{Form in } x_2, x_3 \text{ mit positiver Diskriminante,} \\ a_{11}F(\xi_1, \xi_2, \xi_3) &= (a_{11}\xi_1 + a_{12}\xi_2 + a_{13}\xi_3)^2 + \text{einer definiten quadratischen} \\ &\qquad \text{Form in } \xi_2, \xi_3 \text{ mit positiver Diskriminante;} \end{aligned}\]
durch die Substitution $\begin{pmatrix} \alpha & \beta \\ \gamma & \delta \end{pmatrix}$ geht jene quadratische Form von $x_2, x_3$ in diese quadratische Form von $\xi_2$, $\xi_3$ über. Über $\alpha$, $\beta$, $\gamma$, $\delta$ kann so verfügt werden, daß diese quadratische Form in $\xi_2$, $\xi_3$
\[(a_{11}a_{22} - a_{12}^2)\xi_2^2 + 2(a_{11}a_{23} - a_{12}a_{13})\xi_2\xi_3 + (a_{11}a_{33} - a_{13}^2)\xi_3^2\]
reduziert ist. Da sie die Diskriminante $a_{11}D$ hat, ist alsdann
\[\begin{gathered} 2|a_{11}a_{23} - a_{12}a_{13}| \leq a_{11}a_{22} - a_{12}^2 \leq a_{11}a_{33} - a_{13}^2, \\ a_{11}a_{22} - a_{12}^2 \leq \frac{2}{\sqrt{3}}\sqrt{a_{11}D}. \end{gathered}\]
Alsdann kann man $r$ so bestimmen, daß
\[\begin{aligned} |a_{12}| &= |ra'_{11} + \alpha a'_{12} + \gamma a'_{13}| \\ &\leq \frac{1}{2}a'_{11} \\ &= \frac{1}{2}a_{11} \end{aligned}\]
ist, und $s$ so, daß
\[\begin{aligned} |a_{13}| &= |sa'_{11} + \beta a'_{12} + \delta a'_{13}| \\ &\leq \frac{1}{2}a'_{11} \\ &= \frac{1}{2}a_{11} \end{aligned}\]
ist. Da $a_{11}$ die kleinste darstellbare positive Zahl und $a_{22}$ auch darstellbar ist, ist
\[a_{11} \leq a_{22},\]
\Pg{548}folglich
\[\begin{aligned} a_{11}^2 &\leq a_{11}a_{22} \\ &= a_{11}a_{22} - a_{12}^2 + a_{12}^2 \\ &\leq \frac{2}{\sqrt{3}}\sqrt{a_{11}D} + \frac{1}{4}a_{11}^2, \\ \frac{3}{4}a_{11}^2 &\leq \frac{2}{\sqrt{3}}\sqrt{a_{11}D}, \\ a_{11}^{\frac{3}{2}} &\leq \frac{8}{3\sqrt{3}}D^{\frac{1}{2}}, \\ a_{11} &\leq \frac{4}{3}\sqrt[3]{D}. \end{aligned}\]

Damit ist der Satz bewiesen; er liefert natürlich die Endlichkeit der Klassenzahl; denn er läßt bei gegebenem $D$ nur endlich viele Systeme $a_{11}$, $a_{12}$, $a_{13}$ zu und alsdann nach der Theorie der binären Formen für
\[a_{11}a_{22} - a_{12}^2,\ a_{11}a_{23} - a_{12}a_{13},\ a_{11}a_{33} - a_{13}^2,\]
also für $a_{22}$, $a_{23}$, $a_{33}$ nur endlich viele Wertsysteme.

Wir brauchen aber nur den Fall $D = 1$.

\textbf{Satz:} {\itshape Jede ternäre Form der Diskriminante 1 von $x_1$, $x_2$, $x_3$, welche nur dann verschwindet, wenn $x_1 = x_2 = x_3 = 0$ ist, und sonst positiv ist, ist der Form $\xi_1^2 + \xi_2^2 + \xi_3^2$ äquivalent; d. h. jede durch eine solche Form darstellbare Zahl ist in drei Quadrate zerlegbar.\par}

\textbf{Beweis:} Die gegebene Form ist nach dem vorigen Satz einer Form $F$ äquivalent, in der
\[0 < a_{11} \leq \frac{4}{3},\]
also
\[a_{11} = 1,\]
ferner
\[\begin{aligned} 2|a_{12}| &\leq 1, \\ 2|a_{13}| &\leq 1, \end{aligned}\]
also
\[\begin{aligned} a_{12} &= 0, \\ a_{13} &= 0 \end{aligned}\]
ist und überdies
\[a_{11}F - (a_{11}\xi_1 + a_{12}\xi_2 + a_{13}\xi_3)^2 = a_{22}\xi_2^2 + 2a_{23}\xi_2\xi_3 + a_{33}\xi_3^2\]
eine reduzierte quadratische Form der Diskriminante 1 ist. Nach \Go{\Here-s-141}{§~141} kann also nur \Pg{549}
\[\begin{aligned} a_{22} &= 1, \\ a_{23} &= 0, \\ a_{33} &= 1, \end{aligned}\]
d. h.
\[F = \xi_1^2 + \xi_2^2 + \xi_3^2\]
sein.

\Sect{143}{§~143.\SourceMark{143}}{Über die Zerlegung der Zahlen in zwei Quadrate.}{§ 143. Über die Zerlegung der Zahlen in zwei Quadrate.}

Die Sätze dieses Paragraphen lassen sich ohne die Theorie der quadratischen Formen beweisen; zur Vorbereitung auf das folgende gebe ich jedoch mit Absicht die vorliegenden Beweise.

\textbf{Satz:} {\itshape Wenn eine positive ganze Zahl in zwei Quadrate zerlegbar, d. h. durch die Form $x^2 + y^2$ darstellbar ist, enthält sie keinen Primfaktor $4m + 3$ in ungerader Potenz.\par}

\textbf{Beweis:} Wenn
\[x^2 + y^2 \equiv 0 \pmod{p^w}\]
ist, wo
\[p \equiv 3 \pmod{4}\]
und
\[w \geq 1\]
ist, so sind $x$ und $y$ durch $p$ teilbar. Denn sonst wäre keine beider Zahlen durch $p$ teilbar, also, wenn $z$ durch
\[yz \equiv 1 \pmod{p}\]
bestimmt wird,
\[\begin{gathered} (xz)^2 + 1 \equiv 0 \pmod{p}, \\ \left(\frac{-1}{p}\right) = 1. \end{gathered}\]
Es ist also,
\[\begin{aligned} x &= p\xi, \\ y &= p\eta \end{aligned}\]
gesetzt,
\[x^2 + y^2 = p^2(\xi^2 + \eta^2),\]
also $x^2 + y^2$ durch $p^2$ teilbar. Wenn noch
\[\xi^2 + \eta^2 \equiv 0 \pmod{p}\]
ist, ergibt sich ebenso: $\xi^2 + \eta^2$ ist durch $p^2$, also $x^2 + y^2$ durch $p^4$ teilbar usw. $x^2 + y^2$ kann also nicht genau durch eine ungerade Potenz von $p$ teilbar sein.

\Pg{550}Umgekehrt gilt der

\textbf{Satz:} {\itshape Wenn die positive Zahl $n$ keinen Primfaktor $4m + 3$ in ungerader Potenz enthält, ist $n$ in zwei Quadrate zerlegbar:
\[n = x^2 + y^2.\]
\par}

\textbf{Beweis:} $n$ hat nach Voraussetzung die Gestalt $v^2n_1$, wo $n_1$ keinen Primfaktor $4m + 3$ und überhaupt kein Primzahlquadrat enthält. $-1$ ist also quadratischer Rest von $n_1$; d. h. die Kongruenz
\[-1 \equiv z^2 \pmod{n_1}\]
ist lösbar:
\[\begin{gathered} n_1n_2 - 1 = z^2, \\ n_1n_2 - z^2 = 1. \end{gathered}\]
Folglich ist $(n_1, z, n_2)$ eine quadratische Form der Diskriminante 1, also äquivalent zu $(1, 0, 1)$; da $n_1$ durch erstere darstellbar ist, ist $n_1$ durch letztere darstellbar:
\[n_1 = x_1^2 + y_1^2.\]
Daher ist
\[\begin{aligned} n &= (vx_1)^2 + (vy_1)^2 \\ &= x^2 + y^2. \end{aligned}\]

\Sect{144}{§~144.\SourceMark{144}}{Über die Zerlegung der Zahlen in drei Quadrate.}{§ 144. Über die Zerlegung der Zahlen in drei Quadrate.}

\textbf{Satz:} {\itshape Wenn $n$ in drei Quadrate zerlegbar ist, hat $n$ nicht die Gestalt $8m + 7$, auch nicht $4(8m + 7)$, $4^2(8m + 7)$, $\cdots$, $4^a(8m + 7)$.\par}

\textbf{Beweis:} 1) $n = 8m + 7$ ist nicht durch die Form $x^2 + y^2 + z^2$ darstellbar, da jedes Quadrat modulo 8 einen der Reste 0, 1, 4 läßt und die Summe von drei Quadraten modulo 8 nur kongruent sein kann zu:
\[\begin{aligned} 0 + 0 + 0 &\equiv 0, \\ 0 + 0 + 1 &\equiv 1, \\ 0 + 1 + 1 &\equiv 2, \\ 1 + 1 + 1 &\equiv 3, \\ 0 + 0 + 4 &\equiv 4, \\ 0 + 4 + 4 &\equiv 0, \\ 4 + 4 + 4 &\equiv 4, \\ 1 + 1 + 4 &\equiv 6, \\ 1 + 4 + 4 &\equiv 1, \\ 0 + 1 + 4 &\equiv 5, \end{aligned}\]
also nie $\equiv 7$ sein kann.

\Pg{551}2) Wenn für ein $a \geq 1$
\[n = 4^a(8m + 7) = x^2 + y^2 + z^2\]
ist, so zeigt die obige Tabelle, daß $x$, $y$, $z$ gerade sein müssen; also wäre
\[\begin{aligned} 4^{a-1}(8m + 7) &= x_1^2 + y_1^2 + z_1^2, \\ \dots &\dots \\ 8m + 7 &= x_a^2 + y_a^2 + z_a^2. \end{aligned}\]

Umgekehrt besteht der

\textbf{Satz:} {\itshape Wenn die positive Zahl $n$ nicht die Gestalt $4^a(8m + 7)$ $(a \geq 0)$ hat, ist $n$ in drei Quadrate zerlegbar.\par}

\textbf{Beweis:} Ohne Beschränkung der Allgemeinheit darf $n$ als ungerade oder als das Doppelte einer ungeraden Zahl angenommen werden; denn mit $n$ ist die Behauptung für $4n$, $16n$, $\cdots$ bewiesen. Es darf also ohne Beschränkung der Allgemeinheit angenommen werden:
\[n \equiv 1, 2, 3, 5, 6 \pmod{8}.\]

Es ist nach \Go{\Here-s-142}{§~142} nur nötig, zu beweisen, daß es eine nur für $x_1 = x_2 = x_3 = 0$ verschwindende, sonst positive ternäre Form
\[\sum\limits_{\mu, \nu = 1}^{3} a_{\mu\nu} x_\mu x_\nu\]
der Diskriminante 1 gibt, durch die $n$ darstellbar ist; denn dann ist $n$ durch $\xi_1^2 + \xi_2^2 + \xi_3^2$ darstellbar. Es sollen also die vier Relationen erfüllt sein:
\[\left\{ \begin{gathered} n = a_{11}x_1^2 + 2a_{12}x_1x_2 + a_{22}x_2^2 + 2a_{13}x_1x_3 + 2a_{23}x_2x_3 + a_{33}x_3^2, \\ \begin{aligned} a_{11} &> 0, \\ a_{11}a_{22} - a_{12}^2 &> 0, \\ \begin{vmatrix} a_{11} & a_{12} & a_{13} \\ a_{21} & a_{22} & a_{23} \\ a_{31} & a_{32} & a_{33} \end{vmatrix} &= 1. \end{aligned} \end{gathered} \right.\]

Es wird sogar mit
\[a_{13} = 1,\ a_{23} = 0,\ x_1 = 0,\ x_2 = 0,\ x_3 = 1\]
gehen. Dann muß sein:
\[\left\{ \begin{aligned} n &= a_{33}, \\ a_{11} &> 0, \\ a_{11}a_{22} - a_{12}^2 &> 0, \\ \begin{vmatrix} a_{11} & a_{12} & 1 \\ a_{21} & a_{22} & 0 \\ 1 & 0 & a_{33} \end{vmatrix} &= (a_{11}a_{22} - a_{12}^2)n - a_{22} = 1, \end{aligned} \right.\]
\Pg{552}d. h.
\[\left\{ \begin{aligned} a_{11} &> 0, \\ \Delta = a_{11}a_{22} - a_{12}^2 &> 0, \\ a_{22} &= \Delta n - 1. \end{aligned} \right.\]
Hierin ist noch für $n > 1$ (der Wert $n = 1$ ist trivial)
\[a_{11} > 0\]
eine Folge der beiden anderen Relationen, da aus
\[\Delta > 0\]
folgt:
\[\begin{aligned} a_{22} &= \Delta n - 1 \\ &> 0, \\ a_{11}a_{22} &> 0, \\ a_{11} &> 0. \end{aligned}\]
Es soll also sein:
\[\left\{ \begin{aligned} \Delta &= a_{11}a_{22} - a_{12}^2 > 0, \\ a_{22} &= \Delta n - 1. \end{aligned} \right.\]
Das sind zwei Bestimmungsrelationen mit ganzzahligen Unbekannten. Die erste sagt bloß aus: $\Delta$ ist $> 0$ und $-\Delta$ ist quadratischer Rest von $a_{22}$. Ich habe also lediglich zu beweisen:

Es gibt bei gegebenem $n$, falls $n > 1$ ist und modulo 8 einen der Reste 1, 2, 3, 5, 6 läßt, ein $\Delta > 0$ derart, daß $-\Delta$ quadratischer Rest von $\Delta n - 1$ ist.

1. Es sei
\[n \equiv 2 \text{ oder } 6 \pmod{8}.\]
Dann werde ich sogar zeigen: Es gibt eine ungerade Primzahl
\[p = \Delta n - 1,\]
wo $\Delta$ ungerade ist, derart, daß
\[\left(\frac{-\Delta}{p}\right) = 1\]
ist.

Da $\Delta$ ungerade sein soll, ist jedenfalls erforderlich, daß
\[p \equiv 1 \pmod{4}\]
ist; für jedes solche $p$ ist
\[\begin{aligned} \left(\frac{-\Delta}{p}\right) &= \left(\frac{\Delta}{p}\right) \\ &= \left(\frac{p}{\Delta}\right) \end{aligned}\]
\Pg{553}
\[\begin{aligned}{}&= \left(\frac{\Delta n - 1}{\Delta}\right) \\ &= \left(\frac{-1}{\Delta}\right). \end{aligned}\]
Es ist also nur nötig,
\[\Delta = 4v + 1\]
so zu wählen, daß
\[\begin{aligned} \Delta n - 1 &= (4v + 1)n - 1 \\ &= 4nv + n - 1 \end{aligned}\]
eine Primzahl ist, und das ist wegen
\[(4n, n - 1) = 1\]
nach dem Satz von der arithmetischen Progression möglich.

2. Es sei
\[n \equiv 1 \text{ oder } 3 \text{ oder } 5 \pmod{8}.\]
Dann werde ich zeigen: Es gibt eine ungerade Primzahl $p$, so daß
\[2p = \Delta n - 1\]
nnd\Sic{34} $-\Delta$ quadratischer Rest von $p$, also auch von $2p$ ist, d. h., daß
\[\left(\frac{-\Delta}{p}\right) = 1\]
ist.

Damit überhaupt $\Delta n - 1$ das Doppelte einer ungeraden Zahl ist, muß modulo 8 gewählt werden:
\[\begin{aligned} \Delta &\equiv 3 \text{ oder } 7 & \text{für } n &\equiv 1, \\ \Delta &\equiv 1 \text{ oder } 5 & \text{für } n &\equiv 3, \\ \Delta &\equiv 7 \text{ oder } 3 & \text{für } n &\equiv 5. \end{aligned}\]
Für das in jeder der drei letzten Zeilen erstgenannte $\Delta$ ist jedesmal
\[p \equiv 1 \pmod{4},\]
für das letztgenannte
\[p \equiv 3 \pmod{4}.\]
Jedenfalls ist wegen
\[\begin{aligned} \left(\frac{-\Delta}{p}\right) &= (-1)^{\frac{p-1}{2}} \left(\frac{\Delta}{p}\right) \\ &= (-1)^{\frac{p-1}{2} + \frac{p-1}{2}\frac{\Delta-1}{2}} \left(\frac{p}{\Delta}\right) \\ &= (-1)^{\frac{p-1}{2} + \frac{p-1}{2}\frac{\Delta-1}{2} + \frac{\Delta^2-1}{8}} \left(\frac{2p}{\Delta}\right) \end{aligned}\]
\Pg{554}
\[\begin{aligned}{}&= (-1)^{\frac{p-1}{2}\frac{\Delta+1}{2} + \frac{\Delta^2-1}{8}} \left(\frac{\Delta n - 1}{\Delta}\right) \\ &= (-1)^{\frac{p-1}{2}\frac{\Delta+1}{2} + \frac{\Delta^2-1}{8} + \frac{\Delta-1}{2}} \end{aligned}\]
\[\begin{aligned}{}&\text{für } n \equiv 1 \pmod{8},\ \Delta \equiv 3 \pmod{8}\colon\ p \equiv 1 \pmod{4},\ \left(\frac{-\Delta}{p}\right) = 1; \\ &\text{für } n \equiv 3 \pmod{8},\ \Delta \equiv 1 \pmod{8}\colon\ p \equiv 1 \pmod{4},\ \left(\frac{-\Delta}{p}\right) = 1; \\ &\text{für } n \equiv 5 \pmod{8},\ \Delta \equiv 3 \pmod{8}\colon\ p \equiv 3 \pmod{4},\ \left(\frac{-\Delta}{p}\right) = 1. \end{aligned}\]
In jedem der drei Fälle ist somit
\[\left(\frac{-\Delta}{p}\right) = 1.\]
Es ist also nur zu zeigen, daß in der Zahlklasse
\[\frac{1}{2}(\Delta n - 1),\]
wo $\Delta$ seine Werte $8v + \varepsilon$ ($\varepsilon = 1$ bzw. $\varepsilon = 3$) durchläuft, d. h. unter den Zahlen
\[4vn + \frac{1}{2}(n\varepsilon - 1)\]
eine Primzahl vorkommt. Das folgt aus dem Satz von der Existenz unendlich vieler Primzahlen in jeder arithmetischen Progression $ky + l$ mit teilerfremden $k$, $l$; es ist hier wirklich
\[(4n, \frac{1}{2}(n\varepsilon - 1)) = 1;\]
denn
\[(4n, \frac{1}{2}(n\varepsilon - 1)) = d\]
gibt, da $\frac{n\varepsilon - 1}{2}$ ungerade ist,
\[\begin{aligned}{}&d \mid n, \\ &d \mid n\varepsilon - 1, \\ &d \mid 1, \\ &d = 1. \end{aligned}\]

Der behauptete Satz ist also vollständig bewiesen.

Aus ihm folgt leicht, daß jede positive Zahl $n$ in vier Quadrate zerlegbar ist (was übrigens direkt viel leichter zu beweisen geht); denn, wenn $n$ nicht die Form $4^a(8m + 7)$ hat, ist $n$ sogar in drei Quadrate zerlegbar; wenn
\[n = 8m + 7\]
\Pg{555}ist, ist gewiß $n-1$ nach dem vorigen Satz in drei Quadrate zerlegbar, also $n$ in vier Quadrate; wenn
\[n=4^a(8m+7)\]
ist, ist nach dem soeben Bewiesenen
\[\frac{n}{4^a}=\frac{n}{(2^a)^2}\]
in vier Quadrate zerlegbar, also auch $n$.

Für das Folgende mache ich noch besonders darauf aufmerksam, daß nach dem Bewiesenen die positiven Zahlen folgender zwölf Restklassen modulo 16 sämtlich in drei Quadrate zerlegbar sind:
\[n\equiv 1, 2, 3, 4, 5, 6, 8, 9, 10, 11, 13, 14 \pmod{16}.\]
In der Tat sind die Zahlen $\equiv 1, 3, 5, 9, 11, 13$ ungerade und nicht von der Form $8m+7$, die Zahlen $\equiv 2, 6, 10, 14$ Doppelte von ungeraden Zahlen, die Zahlen $\equiv 4, 8$ das Vierfache einer Zahl $4\nu+1$, $4\nu+2$, also gewiß nicht von der Gestalt $4^a(8m+7)$.

\setcounter{footnote}{0}\PaperStart{37}{36. Über die Zerlegung der Zahlen in Kuben.}
\PartTitle{Sechsunddreißigstes Kapitel.}{Über die Zerlegung der Zahlen in Kuben.}

\Sect{145}{§~145.\SourceMark{145}}{Einleitung und Hilfssätze.}{§ 145. Einleitung und Hilfssätze.}

Unter Benutzung des Satzes aus \Go{\Here-s-144}{§~144} und der tiefsten Eigenschaften der Primzahlen der arithmetischen Progression werde ich in diesem Kapitel den Satz beweisen:

\textbf{Satz:} {\itshape Jede positive ganze Zahl von einer gewissen Stelle an ist als Summe von höchstens 8 positiven Kuben darstellbar.\par}

Ich schicke in diesem Paragraphen zwei Hilfssätze voraus.

\AtKey{\Here-th-1602}\textbf{Hilfssatz 1:} Wenn $p$ eine Primzahl und
\[p\equiv 2 \pmod{3}\]
ist, ist jede nicht durch $p$ teilbare Zahl kubischer Rest\footnote{Ich gebrauche natürlich nicht die Theorie der kubischen Reste, sondern nur den Begriff: Die Kongruenz
\[v\equiv z^3 \pmod{p^3}\]
ist auflösbar.} mod. $p^3$.

\Pg{556}\textbf{Beweis:} Wenn $a_1, a_2, \cdots, a_{\varphi(p^3)}$ die zu $p^3$ teilerfremden Restklassen modulo $p^3$ bezeichnen, repräsentieren $a_1^3, \cdots, a_{\varphi(p^3)}^3$ wieder $\varphi(p^3)$ teilerfremde Restklassen modulo $p^3$. Es ist nur nötig, zu beweisen, daß diese verschieden sind, d. h., daß aus
\FA{145-1}\[a^3\equiv b^3 \pmod{p^3},\ (a,p)=1,\ (b,p)=1 \tag{1}\]
\[a\equiv b \pmod{p^3}\]
folgt, um sagen zu können: Jede teilerfremde Restklasse ist der \Example{80}Kubus einer (teilerfremden) Restklasse. In der Tat folgt nun aus \FR{145-1}{(1)}, wenn $c$ durch
\[a\equiv bc \pmod{p^3}\]
bestimmt ist,
\FA{145-2}\[c^3\equiv 1 \pmod{p^3}. \tag{2}\]
$c$ gehört jedenfalls zu einem Exponenten, der in
\[\varphi(p^3)=p^2(p-1),\]
aber nach \FR{145-2}{(2)} auch in 3 aufgeht. Wegen
\[p\equiv 2 \pmod{3}\]
ist derselbe 1; d. h. es ist\footnote{Anderer Beweis: Es ist
\[p^3\mid (c-1)(c^2+c+1).\]
Wäre $c-1$ nicht durch $p^3$ teilbar, so wäre
\[p\mid c^2+c+1;\]
für $p=2$ ist dies unmöglich, und für $p>3$ würde aus
\[p\mid 4c^2+4c+4=(2c+1)^2+3\]
folgen:
\[\left(\frac{-3}{p}\right)=1,\]
was nicht der Fall ist.}
\[c\equiv 1 \pmod{p^3}.\]

\AtKey{\Here-th-1604}\textbf{Hilfssatz 2:} Zu jeder Zahl $a$ gibt es ein $\gamma$ derart, daß $a-\gamma^3$ modulo 96 einen der Reste
\[6, 12, 18, 24, 30, 36, 48, 54, 60, 66, 78, 84\]
läßt.

\Pg{557}\textbf{Beweis:} Man setze
\par\medskip{\centering \begin{tabular}{r|rrrrrrrrrrrr} $\gamma=$ & \multicolumn{12}{l}{für $a\equiv$} \\ 0 & 6, & 12, & 18, & 24, & 30, & 36, & 48, & 54, & 60, & 66, & 78, & 84; \\ 1 & 7, & 13, & 19, & 25, & 31, & 37, & 49, & 55, & 61, & 67, & 79, & 85; \\ 2 & 14, & 20, & 26, & 32, & 38, & 44, & 56, & 62, & 68, & 74, & 86, & 92; \\ 3 & 33, & 39, & 45, & 51, & 57, & 63, & 75, & 81, & 87, & 93, & 9, & 15; \\ 4 & 70, & 76, & 82, & 88, & 94, & 4, & 16, & 22, & 28, & 34, & 46, & 52; \\ 5 & 35, & 41, & 47, & 53, & 59, & 65, & 77, & 83, & 89, & 95, & 11, & 17; \\ 6 & 42, & 72, & 90; & & & & & & & & & \\ 7 & 73, & 91, & 43; & & & & & & & & & \\ 8 & 50, & 80, & 2; & & & & & & & & & \\ 9 & 69, & 21, & 27; & & & & & & & & & \\ 10 & 58, & 64, & 10; & & & & & & & & & \\ 11 & 5, & 23, & 71; & & & & & & & & & \\ 13 & 1; & & & & & & & & & & & \\ 14 & 8; & & & & & & & & & & & \\ 15 & 3; & & & & & & & & & & & \\ 17 & 29; & & & & & & & & & & & \\ 18 & 0; & & & & & & & & & & & \\ 22 & 40. & & & & & & & & & & & \end{tabular}\par}\medskip\noindent 

\Sect{146}{§~146.\SourceMark{146}}{Beweis des Satzes.}{§ 146. Beweis des Satzes.}

Aus \Go{\Here-s-121}{§~121} wissen wir: Wenn
\[(k,l)=1\]
ist und $\varepsilon>0$ gegeben ist, so wächst die Anzahl der Primzahlen $ky+l$ zwischen $x$ (exkl.) und $x+\varepsilon x$ (inkl.) mit $x$ ins Unendliche.

Speziell, für $k=3$, $l=2$, $\varepsilon=\sqrt[9]{\frac{12}{8}}-1$: Für alle hinreichend großen ganzen $n$ gibt es mindestens zehn Primzahlen $p$, welche die Bedingungen
\FA{146-1}\[\sqrt[9]{\frac{n}{12}}<p\leq\sqrt[9]{\frac{n}{8}}, \tag{1}\]
\FA{146-2}\[p\equiv 2 \pmod{3} \tag{2}\]
erfüllen. Von je zehn solchen Primzahlen geht für alle hinreichend großen $n$ mindestens eine nicht in $n$ auf, da ihr Produkt $>\left(\frac{n}{12}\right)^{\frac{10}{9}}$, also von einer gewissen Stelle an $>n$ ist. $p$ bezeichne eine solche Primzahl, die also nicht in $n$ aufgeht und \FR{146-1}{(1)}, \FR{146-2}{(2)} erfüllt.

\Pg{558}Aus \FR{146-1}{(1)} folgt
\[8p^9\leq n<12p^9,\]
aus \FR{146-2}{(2)} nach dem Hilfssatz \Go{\Here-th-1602}{1} des \Go{\Here-s-145}{§~145}, daß $n$ kubischer Rest modulo $p^3$ ist. Es gibt also ein $\beta$ derart, daß
\[0<\beta<p^3\]
und
\[n-\beta^3=p^3M\]
ist. Hierin ist
\[\begin{aligned}{}&7p^9<p^3M<12p^9,\\ &7p^6<M<12p^6. \end{aligned}\]

Es werde nun
\[M=6p^6+M_1\]
gesetzt:
\[p^6<M_1<6p^6.\]
Nach dem Hilfssatz \Go{\Here-th-1604}{2} des \Go{\Here-s-145}{§~145} läßt sich von $M_1$ ein $\gamma^3$ $(0\leq\gamma<96)$ subtrahieren, so daß
\[M_1-\gamma^3=M_2\]
modulo 96 einen der Reste
\[6, 12, 18, 24, 30, 36, 48, 54, 60, 66, 78, 84\]
läßt. Es ist
\[\begin{aligned} M_2&\leq M_1\\ &<6p^6 \end{aligned}\]
und für alle hinreichend großen $n$
\[\begin{aligned} M_2&>p^6-96^3\\ &>0. \end{aligned}\]
Da
\[\begin{aligned} \frac{M_2}{6}&=M_3\\ &\equiv 1, 2, 3, 4, 5, 6, 8, 9, 10, 11, 13, 14 \pmod{16} \end{aligned}\]
ist, ist das für alle hinreichend großen $n$ positive $M_3$ nach der Schlußbemerkung des \Go{\Here-s-144}{§~144} in drei Quadrate zerlegbar:
\[M_3=A^2+B^2+C^2,\]
wo wegen
\[M_3<p^6\]
die Ungleichungen
\[\begin{aligned}{}&-p^3<A<p^3,\\ &-p^3<B<p^3,\\ &-p^3<C<p^3 \end{aligned}\]
erfüllt sind.

\Pg{559}Alsdann ist
\[\begin{aligned} n &= \beta^3 + p^3 M \\ &= \beta^3 + p^3(6p^6 + M_1) \\ &= \beta^3 + p^3(6p^6 + \gamma^3 + M_2) \\ &= \beta^3 + p^3(6p^6 + \gamma^3 + 6M_3) \\ &= \beta^3 + (p\gamma)^3 + p^3(6p^6 + 6A^2 + 6B^2 + 6C^2) \\ &= \beta^3 + (p\gamma)^3 + (p^3 + A)^3 + (p^3 - A)^3 + (p^3 + B)^3 + (p^3 - B)^3 \\ &\qquad\qquad + (p^3 + C)^3 + (p^3 - C)^3, \end{aligned}\]
also die gegebene Zahl $n$ in 8 nicht negative Kuben zerlegbar.

\setcounter{footnote}{0}\PaperStart{38}{37. Über den größten Primteiler gewisser Produkte.}
\PartTitle{Siebenunddreißigstes Kapitel.}{Über den größten Primteiler gewisser Produkte.}

\Sect{147}{§~147.\SourceMark{147}}{Beweis eines Satzes über die Primteiler des Produktes $(1 + 1^2)(1 + 2^2) \cdots (1 + x^2)$.}{§ 147. Beweis eines Satzes über die Primteiler des Produktes (1 + 1²)(1 + 2²) …(1 + x²).}

\textbf{Satz:} {\itshape Es sei $x$ eine ganze Zahl $\geq 1$. Wenn $P_x$ der größte Primteiler von
\FA{147-1}\[\prod\limits_{n=1}^{x}(1 + n^2) = (1 + 1^2)(1 + 2^2) \cdots (1 + x^2) \tag{1}\]
ist, so ist
\[\lim\limits_{x=\infty} \frac{P_x}{x} = \infty.\]
\par}

\textbf{Beweis:} Da die Kongruenz
\[y^2 \equiv -1 \pmod{p}\]
für $p \equiv 3 \pmod{4}$ keine Wurzel, für $p = 2$ eine Wurzel modulo $p$ und für $p \equiv 1 \pmod{4}$ zwei Wurzeln modulo $p$ hat, so ist die Anzahl der Faktoren des Produktes \FR{147-1}{(1)}, welche durch $p$ teilbar sind,
1. im Falle $p \equiv 3 \pmod{4}$
\[0,\]
2. im Falle $p = 2$
\[\leq \frac{x+1}{2},\]
\Pg{560}3. im Falle $p \equiv 1 \pmod{4}$
\[\begin{aligned}{}&\leq 2\left(\left[\frac{x}{p}\right] + 1\right) \\ &\leq \frac{2x}{p} + 2. \end{aligned}\]
Für $p^m$ $(m > 1)$ ist die Anzahl der durch diese Zahl teilbaren Faktoren von \FR{147-1}{(1)} (da die Kongruenzwurzelzahlen modulo $p^m$ die Werte 0, 0, 2 haben)
1. im Falle $p \equiv 3 \pmod{4}$
\[0,\]
2. im Falle $p = 2$
\[0,\]
3. im Falle $p \equiv 1 \pmod{4}$
\[\begin{aligned}{}&\leq 2\left(\left[\frac{x}{p^m}\right] + 1\right) \\ &\leq \frac{2x}{p^m} + 2. \end{aligned}\]

Daher ist, wenn --- gegen die Voraussetzung --- bei festem $g$ für unendlich viele $x$
\[P_x \leq gx\]
wäre, für diese $x$
\[\begin{aligned} \log \prod\limits_{n=1}^{x}(1 + n^2) &= \sum\limits_{n=1}^{x} \log(1 + n^2) \\ &\leq \log 2\, \frac{x+1}{2} + \sum\limits_{\substack{p \equiv 1 \\ p \leq gx}} \log p \left(\left(\frac{2x}{p} + 2\right) + \left(\frac{2x}{p^2} + 2\right) + \cdots\right), \end{aligned}\]
wo die Klammer nur so weit fortzusetzen ist, als
\[p^m \leq 1 + x^2\]
ist, also höchstens
\[\frac{\log(1 + x^2)}{\log p}\]
Glieder hat. Daher wäre für jene unendlich vielen $x$
\[\begin{aligned} \log \prod\limits_{n=1}^{x}(1 + n^2) &\leq O(x) + \sum\limits_{\substack{p \equiv 1 \\ p \leq gx}} \log p \left(\frac{2x}{p} + \frac{2x}{p^2} + \cdots \text{ad inf.}\right) + O \sum\limits_{p \leq gx} \log p\, \frac{\log x}{\log p} \\ &= O(x) + 2x \sum\limits_{\substack{p \equiv 1 \\ p \leq gx}} \frac{\log p}{p - 1} + O(\log x\, \pi(gx)) \\ &= O(x) + 2x \sum\limits_{\substack{p \equiv 1 \\ p \leq gx}} \frac{\log p}{p} + O\left(\log x\, \frac{x}{\log x}\right); \end{aligned}\]
\Pg{561}nach \Go{\Here-s-110}{§~110} ist
\[\sum\limits_{\substack{p \equiv 1 \\ p \leq gx}} \frac{\log p}{p} = \frac{1}{2} \log x + O(1);\]
daher wäre für jene unendlich vielen $x$
\[\sum\limits_{n=1}^{x} \log(1 + n^2) \leq x \log x + O(x).\]
Andererseits ist
\[\begin{aligned} \sum\limits_{n=1}^{x} \log(1 + n^2) &\geq 2 \sum\limits_{n=1}^{x} \log n \\ &\sim 2x \log x, \end{aligned}\]
und es hat sich ein Widerspruch ergeben.

\Sect{148}{§~148.\SourceMark{148}}{Anwendung auf eine diophantische Gleichung\footnote{In diesem Paragraphen mache ich von den Elementen der Theorie der ganzen komplexen Zahlen $a + bi$ Gebrauch.}.}{§ 148. Anwendung auf eine diophantische Gleichung.}

\textbf{Satz:} {\itshape Die Zahl
\[i(i - 1)(i - 2) \cdots (i - x)\]
kann nur für endlich viele positiv-ganzzahlige $x$ reell oder rein imaginär sein.\par}

\textbf{Beweis:} Wenn für ein $x$ jene Zahl reell oder rein imaginär ist, so ist auch
\[(-i)(-i - 1)(-i - 2) \cdots (-i - x),\]
also auch
\[(1 + i)(2 + i) \cdots (x + i)\]
reell oder rein imaginär; es ist alsdann
\[(1 + i)(2 + i) \cdots (x + i) = \pm (1 - i)(2 - i) \cdots (x - i).\]
Das Produkt
\[Q_n = (1 + n)(2 + n) \cdots (x + n),\]
wo $1 \leq n \leq x$ ist, ist also
\[\begin{aligned}{}&\equiv (1 - i)(2 - i) \cdots (x - i) && \pmod{n + i} \\ &\equiv \pm (1 + i)(2 + i) \cdots (x + i) && \pmod{n + i} \\ &\equiv 0 && \pmod{n + i}. \end{aligned}\]
Die reelle Zahl $Q_n$ wäre also durch $n + i$ teilbar.

\Pg{562}Es sei nun $p$ eine reelle Primzahl und
\[p \mid (1 + 1^2)(1 + 2^2) \cdots (1 + x^2);\]
dann gibt es ein $n$, so daß
\[1 \leq n \leq x\]
und
\[p \mid 1 + n^2,\]
d. h.
\[p \mid (n + i)(n - i)\]
ist; wenn die \Example{160}Zerlegung von $p$ in komplexe Primfaktoren
\[p = \mathfrak{p}\bar{\mathfrak{p}}\]
lautet, kann die Anordnung der beiden Faktoren so gewählt werden, daß
\[\mathfrak{p} \mid n + i\]
ist. Alsdann ist nach dem Obigen
\[\mathfrak{p} \mid Q_n = (1 + n) \cdots (x + n),\]
also auch
\[p \mid (1 + n) \cdots (x + n),\]
folglich
\[p \leq 2x.\]
Jeder Primfaktor von
\[(1 + 1^2)(1 + 2^2) \cdots (1 + x^2)\]
ist also $\leq 2x$, was nach dem Satze des \Go{\Here-s-147}{vorigen Paragraphen} für alle hinreichend großen $x$ unmöglich ist.

\Sect{149}{§~149.\SourceMark{149}}{Verallgemeinerung des Satzes auf das Produkt $(A + 1^2)(A + 2^2) \cdots (A + x^2)$.}{§ 149. Verallgemeinerung des Satzes auf das Produkt (A + 1²)(A + 2²) …(A + x²).}

\textbf{Satz:} {\itshape $A$ sei $\geq 1$, $x \geq 1$. Wenn $P_x$ der größte Primfaktor von
\[\prod\limits_{n=1}^{x}(A + n^2)\]
ist, ist
\[\lim\limits_{x=\infty} \frac{P_x}{x} = \infty.\]
\par}

\textbf{Beweis:} Es sei $g$ eine Konstante und unendlich oft
\FA{149-1}\[P_x \leq gx. \tag{1}\]
Daraus soll ein Widerspruch entwickelt werden.

\Pg{563}Die Kongruenz
\[y^2 \equiv -A \pmod{p^m}\]
ist bekanntlich\footnote{In diesem Paragraphen, dessen Ergebnis im folgenden nie benutzt wird, mache ich von mehr zahlentheoretischen Vorkenntnissen Gebrauch als gewöhnlich. Übrigens würde bereits die Kenntnis genügen, daß die Kongruenz für die Primzahlen mindestens einer jener $h$ Restklassen unlösbar ist; denn mit $h - 1$ statt $\frac{h}{2}$ kommt der folgende Beweis auch zum Ziel.} für die Primzahlen der Hälfte der $h = \varphi(4A)$ zu $4A$ teilerfremden Restklassen lösbar, in der anderen Hälfte unlösbar; im Falle der Lösbarkeit hat sie zwei Lösungen modulo $p^m$.

Die Potenzen $p^m (m \geq 1)$ der endlich vielen in $4A$ aufgehenden Primzahlen liefern bei der Zerlegung von
\[\log \prod\limits_{n=1}^{x} (A + n^2) = \sum\limits_{n=1}^{x} \log (A + n^2)\]
nur einen Beitrag $O(x)$. Denn bei festem $A$ und festem $p$ liegt die Lösungszahl modulo $p^m$ von
\[y^2 \equiv -A \pmod{p^m}\]
unterhalb einer von $m$ unabhängigen Schranke\footnote{Wenn nämlich $p = 2$ und $A$ ungerade ist, hat die Kongruenz bekanntlich nicht mehr als vier Wurzeln modulo $p^m$. Wenn dagegen die Primzahl $p \geq 2$ in $A$ aufgeht, sind zwei Fälle zu unterscheiden. Falls $p$ in ungerader Vielfachheit aufgeht, ist die Kongruenz von einem gewissen $m$ an unlösbar. Falls $p$ genau zur $2v$ten Potenz in $A = p^{2v} B$ vorkommt, geht für $m > 2v$ die Kongruenz, $y = p^v z$ gesetzt, in
\[z^2 \equiv -B \pmod{p^{m-2v}}\]
über, hat also alsdann höchstens vier Wurzeln $y$ modulo $p^v \cdot p^{m-2v} = p^{m-v}$ d. h. höchstens $4p^v$ Wurzeln modulo $p^m$.} $C_p$; daher ist der Beitrag jeder solchen Primzahl
\[\begin{aligned}{}&\leq C_p \log p \sum\limits_{m=1}^{\frac{\log (A + x^2)}{\log p}} \left( \left[ \frac{x}{p^m} \right] + 1 \right) \\ &= O \sum\limits_{m=1}^{\infty} \frac{x}{p^m} + O(\log x) \\ &= O(x). \end{aligned}\]

Es ergibt sich also, wenn $x$ durch die Lösungen von \FR{149-1}{(1)} läuft und $\sideset{}{'}\sum$ sich auf die $\frac{h}{2}$ Restklassen bezieht, denen Primzahlen entsprechen, \Pg{564}
\[\begin{aligned} \sum\limits_{n=1}^{x} \log (A + n^2) &\leq O(x) + \sideset{}{'}\sum\limits_{p \leq gx} \log p \left( \left( \frac{2x}{p} + 2 \right) + \left( \frac{2x}{p^2} + 2 \right) + \cdots \right) \\ &\leq O(x) + 2x \sideset{}{'}\sum\limits_{p \leq gx} \frac{\log p}{p - 1} + O \sum\limits_{p \leq gx} \log p \, \frac{\log x}{\log p} \\ &= O(x) + 2x \sideset{}{'}\sum\limits_{p \leq gx} \frac{\log p}{p} + O(\log x \, \pi(gx)) \\ &= O(x) + 2x \sideset{}{'}\sum\limits_{p \leq gx} \frac{\log p}{p}; \end{aligned}\]
nach \Go{\Here-s-110}{§~110} ist für jede teilerfremde Restklasse modulo $4A$
\[\sum\limits_{\substack{p \equiv l \\ p \leq gx}} \frac{\log p}{p} = \frac{1}{h} \log x + O(1);\]
also ergibt sich, wenn $x$ die Lösungen von \FR{149-1}{(1)} durchläuft,
\[\begin{aligned} \sum\limits_{n=1}^{x} \log (A + n^2) &\leq O(x) + 2x \left( \frac{h}{2} \cdot \frac{1}{h} \log x + O(1) \right) \\ &= x \log x + O(x), \end{aligned}\]
was mit
\[\begin{aligned} \sum\limits_{n=1}^{x} \log (A + n^2) &\geq 2 \sum\limits_{n=1}^{x} \log n \\ &\sim 2x \log x \end{aligned}\]
in Widerspruch steht.

\OpenBook{book-3}{\Pg{565}DRITTES BUCH.}{DIE FUNKTION $\mu(n)$ UND DIE VERTEILUNG DER QUADRATFREIEN ZAHLEN.}{DRITTES BUCH. DIE FUNKTION μ(n) UND DIE VERTEILUNG DER QUADRATFREIEN ZAHLEN}

\OpenPart{part-9}{\Pg{567}Neunter Teil.}{Historische Einleitung zum dritten Buch.}{Neunter Teil. Historische Einleitung zum dritten Buch}

\setcounter{footnote}{0}\PaperStart{39}{38. Historische Einleitung zum dritten Buch.}
\PartTitle{Achtunddreißigstes Kapitel.}{Historische Einleitung zum dritten Buch.}

\Sect{150}{§~150.\SourceMark{150}}{Historische Einleitung zum dritten Buch.}{§ 150. Historische Einleitung zum dritten Buch.}

\textbf{Definition:} {\itshape Eine quadratfreie Zahl ist eine positive ganze Zahl, welche durch kein von $1$ verschiedenes Quadrat, d. h. durch kein Primzahlquadrat teilbar ist:
\[1,\ 2,\ 3,\ 5,\ 6,\ \cdots.\]
\par}

\textbf{Definition:} {\itshape Es bezeichnet $\mu(n)$ folgende zahlentheoretische Funktion:
\[\begin{array}{ll} \mu(1) = 1, & \\ \mu(n) = 0 & \text{für nicht quadratfreie } n, \\ \mu(n) = (-1)^{\varrho} & \text{für ein quadratfreies } n, \text{ welches} \end{array}\]
aus $\varrho$ verschiedenen Primfaktoren besteht.\par}

Es ist also
\[\begin{aligned} \mu(1) &= 1, \\ \mu(2) &= -1, \\ \mu(3) &= -1, \\ \mu(4) &= 0, \\ \mu(5) &= -1, \\ \mu(6) &= 1, \\ \mu(7) &= -1, \\ \mu(8) &= 0, \\ \mu(9) &= 0, \\ \mu(10) &= 1 \end{aligned}\]
usw.

\Pg{568}Euler\footnote{\Go{\Here-b-Euler-2}{\textbf{2,}} S. 229.} vermutete 1748 mit heuristischem Beweis, daß die Reihe
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n} = 1 - \frac{1}{2} - \frac{1}{3} - \frac{1}{5} + \frac{1}{6} - \cdots\]
konvergiert und $= 0$ ist.

Möbius\footnote{\Go{\Here-b-Mobius-1}{\textbf{1a,}} S. 122; \Go{\Here-b-Mobius-1}{\textbf{1b,}} S. 611.} vermutete 1832, daß
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n) \log n}{n}\]
konvergiert und $= -1$ ist, gleichfalls mit heuristischer Begründung.

Herr Gram\footnote{\Go{\Here-b-Gram-1}{\textbf{1,}} S. 197--198.} bewies 1884, daß
\[\sum\limits_{n=1}^{x} \frac{\mu(n)}{n} = O(1)\]
ist.

Erst 1897, unter Benutzung der Hadamardschen Sätze über die Produktzerlegung von
\[(s-1)\zeta(s),\]
konnte Herr von Mangoldt\footnote{\textbf{4; 5.}} die Eulersche Behauptung beweisen, daß
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n} = 0\]
ist, d. h.,
\[\sum\limits_{n=1}^{x} \frac{\mu(n)}{n} = g(x)\]
gesetzt, daß
\FA{150-1}\[g(x) = o(1) \tag{1}\]
ist; gleichzeitig bewies er, wenn
\[\sum\limits_{n=1}^{x} \mu(n) = M(x)\]
gesetzt wird, daß
\FA{150-2}\[M(x) = o(x) \tag{2}\]
ist.

\Pg{569}1899 bewies ich\footnote{\Go{\Here-b-Landau-1}{\textbf{1.}}} die Eulersche Vermutung \FR{150-1}{(1)}, sowie die Relation \FR{150-2}{(2)} auf Grund des Primzahlsatzes durch daran anschließende elementare Schlüsse, ohne nochmals die Theorie der Zetafunktion zur Anwendung zu bringen.

Gleichzeitig erschien 1899 Herrn de la Vallée Poussins bahnbrechende Arbeit\footnote{\Go{\Here-b-DelaValleePoussin-9}{\textbf{9.}}}, die den Primzahlsatz zu
\FA{150-3}\[\pi(x) = \operatorname{Li}(x) + O\left(xe^{-\alpha\sqrt{\log x}}\right) \tag{3}\]
verschärfte; damit konnte Herr de la Vallée Poussin, wie er im Schlußkapitel\footnote{S. 63--67.} ausführte, statt \FR{150-1}{(1)} sogar
\[g(x) = O\left(\frac{1}{\log x}\right)\]
beweisen.

Aus \FR{150-3}{(3)} schloß ich\footnote{\Go{\Here-b-Landau-2}{\textbf{2.}}} noch 1899 durch eine Kette elementarer Überlegungen weiter, daß
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n) \log n}{n} = -1\]
ist, d. h. ich bewies die Möbiussche Behauptung. Ebenso schloß ich\footnote{\Go{\Here-b-Landau-6}{\textbf{6.}}} im Jahre 1901 aus \FR{150-3}{(3)} unter äußerster Ausnutzung meiner elementaren Schlußkette weiter, daß
\[g(x) = o\left(\frac{1}{\log x}\right)\]
und sogar für ein gewisses konstantes $c$
\[g(x) = O\left(\frac{1}{\log x\, e^{c\sqrt{\log\log x}}}\right)\]
ist; gleichzeitig bewies ich, daß
\[M(x) = O\left(\frac{x}{\log x\, e^{c\sqrt{\log\log x}}}\right)\]
ist, und, wenn
\[f(x) = \sum\limits_{n=1}^{x} \frac{\mu(n) \log n}{n}\]
\Pg{570}gesetzt wird, daß
\[f(x) = -1 + O\left(e^{-c\sqrt{\log\log x}}\right)\]
ist.

Ich\footnote{\Go{\Here-b-Landau-14}{\textbf{14.}}} mußte 1903 den üblichen Weg der Behandlung der Primzahlprobleme verlassen und ab ovo meine Methoden anwenden, um endlich --- mit gleicher Annäherung wie bei jenen Problemen --- beweisen zu können, daß für jedes $q$
\FA{150-4}\[g(x) = O\left(\frac{1}{\log^q x}\right), \tag{4}\]
\FA{150-5}\[f(x) = -1 + O\left(\frac{1}{\log^q x}\right), \tag{5}\]
\FA{150-6}\[M(x) = O\left(\frac{x}{\log^q x}\right) \tag{6}\]
ist. Ich bewies nämlich
\FA{150-7}\[M(x) = O\left(xe^{-\sqrt[12]{\log x}}\right), \tag{7}\]
woraus \FR{150-6}{(6)} unmittelbar, \FR{150-4}{(4)} und \FR{150-5}{(5)} leicht folgen. In \FR{150-7}{(7)} hätte ich damals $12$ durch jede Zahl $> 10$ ersetzen, aber nicht weiter verkleinern können.

Erst 1908 bewies ich\footnote{\Go{\Here-b-Landau-34}{\textbf{34,}} S. 250--252.}, daß bei passend gewähltem konstanten $\alpha$
\[M(x) = O\left(xe^{-\alpha\sqrt{\log x}}\right)\]
ist, was für $g(x)$ und $f(x)$ die entsprechende verbesserte Restabschätzung liefert, also insbesondere
\[g(x) = O\left(e^{-\sqrt[\gamma]{\log x}}\right)\]
und
\[f(x) = -1 + O\left(e^{-\sqrt[\gamma]{\log x}}\right)\]
für alle $\gamma > 2$.

Parallel zu diesen Eigenschaften von $\mu(n)$ konnten die --- mehr oder weniger von den betreffenden Autoren besonders hervorgehobenen --- Eigenschaften der Funktion $\lambda(n)$ bewiesen werden, welche folgendermaßen definiert ist:
\[\begin{array}{ll} \lambda(1) = 1, & \\ \lambda(n) = (-1)^{\varrho} & \text{für ein aus } \varrho \text{ Primfaktoren (mehrfache mehrfach gezählt) zusammengesetztes } n\text{:} \end{array}\]
\Pg{571}
\[\begin{aligned} \lambda(1) &= 1, \\ \lambda(2) &= -1, \\ \lambda(3) &= -1, \\ \lambda(4) &= 1, \\ \lambda(5) &= -1, \\ \lambda(6) &= 1, \\ \lambda(7) &= -1, \\ \lambda(8) &= -1, \\ \lambda(9) &= 1, \\ \lambda(10) &= 1 \end{aligned}\]
usw.

Insbesondere hatte schon Euler\footnote{\Go{\Here-b-Euler-1}{\textbf{1,}} S. 186.} heuristisch begründet, daß
\[\sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n} = 0\]
ist.

Im folgenden werde ich erst die Sätze über $\mu(n)$ beweisen und daraus durch eine gewisse Transformation die betreffenden Eigenschaften von $\lambda(n)$ rasch entwickeln.

Insbesondere ist die summatorische Funktion
\[\begin{aligned} L(x) &= \sum\limits_{n=1}^{x} \lambda(n) \\ &= O\left(x e^{-\alpha\sqrt{\log x}}\right). \end{aligned}\]
Bereits die erste, zuerst von Herrn von Mangoldt bewiesene, nicht triviale Abschätzung
\[L(x) = o(x)\]
besagt ein wichtiges zahlentheoretisches Gesetz:

{\itshape Es gibt bis $x$ asymptotisch ebensoviele Zahlen, welche aus einer geraden Anzahl von Primfaktoren zusammengesetzt sind, als solche, die aus einer ungeraden Anzahl von Primzahlen bestehen.\par}

Der entsprechende, zuerst von Herrn von Mangoldt bewiesene Satz über $M(x)$
\FA{150-2b}\[M(x) = o(x) \tag{2}\]
\Pg{572}bedeutet, wenn man hinzunimmt (was später\footnote{In \Go{\Here-s-152}{§~152}.} bewiesen werden wird), daß die Anzahl der quadratfreien Zahlen bis $x$
\[Q(x) = \frac{6}{\pi^2} x + o(x),\]
also
\[\lim_{x=\infty} \frac{Q(x)}{x}\]
vorhanden und $> 0$ ist:

{\itshape Unter den quadratfreien Zahlen bis $x$ gibt es asymptotisch ebensoviele, die aus einer geraden, als solche, die aus einer ungeraden Anzahl von Primfaktoren zusammengesetzt sind.\par}

Der Satz \FR{150-2b}{(2)} läßt auch eine geometrische Interpretation zu, durch die natürlich sein Beweis um nichts gefördert wird. Bekanntlich hat die Summe der primitiven $n$ten Einheitswurzeln genau den Wert, den wir oben mit $\mu(n)$ bezeichnet haben. Das beweist man, wenn jene Summe vorläufig mit $\mathfrak{m}(n)$ bezeichnet wird, so:

1. Es ist
\[\mathfrak{m}(1) = 1.\]

2. Für $n = p$ (Primzahl) ist die Gleichung, der die primitiven $n$ten Einheitswurzeln genügen,
\[\begin{aligned} \frac{x^p - 1}{x - 1} &= x^{p-1} + x^{p-2} + \cdots + 1 \\ &= 0, \end{aligned}\]
also die Wurzelsumme
\[\mathfrak{m}(p) = -1.\]

3. Für $n = p^{\nu} (\nu \geq 2)$ ist jene Gleichung
\[\begin{aligned} \frac{x^{p^{\nu}} - 1}{x^{p^{\nu-1}} - 1} &= x^{p^{\nu-1}(p-1)} + x^{p^{\nu-1}(p-2)} + \cdots + 1 \\ &= 0, \end{aligned}\]
also, da das Glied mit $x^{p^{\nu-1}(p-1)-1}$ fehlt,
\[\mathfrak{m}(p^{\nu}) = 0.\]

4. Für
\[(n_1, n_2) = 1\]
ist
\[\mathfrak{m}(n_1 n_2) = \mathfrak{m}(n_1)\mathfrak{m}(n_2);\]
\Pg{573}denn bekanntlich entstehen die $\varphi(n_1 n_2) = \varphi(n_1)\varphi(n_2)$ primitiven $n_1 n_2$ten Einheitswurzeln durch Multiplikation einer der $\varphi(n_1)$ primitiven $n_1$ten mit einer der $\varphi(n_2)$ primitiven $n_2$ten.

Daher ist allgemein, wenn die Zerlegung von $n$ in Primzahlpotenzen
\[n = p_1^{\nu_1} \cdots p_{\varrho}^{\nu_{\varrho}}\]
lautet,
\[\mathfrak{m}(n) = \mathfrak{m}\left(p_1^{\nu_1}\right) \cdots \mathfrak{m}\left(p_{\varrho}^{\nu_{\varrho}}\right),\]
also, falls auch nur ein $\nu \geq 2$ ist,
\[\mathfrak{m}(n) = 0\]
und, falls alle $\nu = 1$ sind,
\[\mathfrak{m}(n) = (-1)^{\varrho}.\]
Folglich ist immer
\[\mathfrak{m}(n) = \mu(n).\]

Daher ist für $x \geq 1$
\[M(x) = \sum\limits_{n=1}^{x} \mu(n)\]
die Summe aller primitiven Einheitswurzeln 1ten, 2ten, $\cdots$, $[x]$ten Grades, d. h. die Summe aller Zahlen, welche Einheitswurzel vom Grade $\leq x$ sind, jede solche (wenn sie Einheitswurzel verschiedener Grade ist) nur einmal gerechnet. $M(x)$ ist also die Summe der komplexen Zahlenwerte der Eckpunkte des in den Einheitskreis einbeschriebenen regulären 1-Ecks, 2-Ecks, 3-Ecks, $\cdots$, $[x]$-Ecks, wo jedes dieser Polygone vom Punkte 1 aus einbeschrieben ist, und wo jeder geometrische Punkt nur einmal zählt. Der Schwerpunkt dieses Punktsystems ist also, da es $\varphi(n)$ primitive $n$te Einheitswurzeln gibt, wenn
\[\sum\limits_{n=1}^{x} \varphi(n) = \Phi(x)\]
gesetzt wird,
\[\frac{M(x)}{\Phi(x)}.\]
Nun beweist man leicht
\[\Phi(x) \sim \frac{3}{\pi^2} x^2,\]
wie später\footnote{Vgl. \Go{\Here-s-152}{§~152}.} ausgeführt werden wird; daher ist der Satz \FR{150-2b}{(2)} wegen
\[x \frac{M(x)}{\Phi(x)} = \frac{\frac{M(x)}{x}}{\frac{\Phi(x)}{x^2}}\]
\Pg{574}völlig identisch mit
\[\lim_{x=\infty} x \frac{M(x)}{\Phi(x)} = 0,\]
d. h., $x$ ganzzahlig angenommen, mit der Tatsache:

{\itshape Konstruiert man in einem Kreise von einem festen Peripheriepunkt aus alle regulären Polygone bis zum $x$-Eck, so nähert sich der Schwerpunkt des entstehenden Punktsystems so stark dem Mittelpunkt des Kreises, daß er sogar bei $x$-facher Vergrößerung der Figur für $x = \infty$ in den Mittelpunkt rückt.\par}

\OpenPart{part-10}{\Pg{575}Zehnter Teil.}{Elementare Methoden (einschließlich der Anwendung reeller Dirichletscher Reihen).}{Zehnter Teil. Elementare Methoden (einschließlich der Anwendung reeller Dirichletscher Reihen)}

\setcounter{footnote}{0}\PaperStart{40}{39. Identitäten über μ(n).}
\PartTitle{Neununddreißigstes Kapitel.}{Identitäten über $\mu(n)$.}

\Sect{151}{§~151.\SourceMark{151}}{Fundamentaleigenschaften.}{§ 151. Fundamentaleigenschaften.}

\textbf{Satz:} {\itshape Es ist
\FA{151-1}\[\sum\limits_{d \mid n} \mu(d) \left\{ \begin{aligned}{}&= 1 \text{ für } n = 1, \\ &= 0 \text{ für } n > 1. \end{aligned} \right. \tag{1}\]
\par}

\textbf{Beweise:} 1. Für $n = 1$ ist die Summe
\[\mu(1) = 1.\]
Für $n > 1$ sei, in Primzahlpotenzen zerlegt,
\[n = p_1^{\nu_1} \cdots p_\varrho^{\nu_\varrho}.\]
Dann hat
\[\sum\limits_{d \mid n} \mu(d)\]
$2^\varrho$ nicht verschwindende Glieder, welche den Divisoren
\[d = p_1^{\beta_1} \cdots p_\varrho^{\beta_\varrho} \quad (\beta_1 = 0, 1; \cdots; \beta_\varrho = 0, 1)\]
entsprechen. Die Summe ist also, wenn zuerst $d = 1$, dann die $\binom{\varrho}{1}$ Zahlen $d = p_\varkappa$, dann die $\binom{\varrho}{2}$ Zahlen $d = p_\varkappa p_{\varkappa'}, \cdots$ berücksichtigt werden,
\[\begin{aligned} 1 - \varrho + \binom{\varrho}{2} - \cdots &= (1 - 1)^\varrho \\ &= 0. \end{aligned}\]

\Pg{576}2. Der Satz folgt aus der für $s > 1$ gültigen Identität\footnote{Deren Richtigkeit ersieht man in oftmals angewendeter Manier aus
\[\begin{aligned} \prod\limits_{p \leq x} \left(1 - \frac{1}{p^s}\right) &= \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} \\ &= \sum\limits_{n=1}^{x} \frac{\mu(n)}{n^s} + \sideset{}{'}\sum\limits_{n=x+1}^{\infty} \frac{\mu(n)}{n^s}. \end{aligned}\]
}
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} = \prod\limits_{p} \left(1 - \frac{1}{p^s}\right);\]
denn nach ihr ist für $s > 1$
\FA{151-2}\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} &= \frac{1}{\zeta(s)}, \\ 1 &= \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} \cdot \zeta(s) \\ &= \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} \sum\limits_{n=1}^{\infty} \frac{1}{n^s}; \end{aligned} \tag{2}\]
folglich ist nach dem Eindeutigkeitssatz des \Go{\Here-s-35}{§~35}
\[\sum\limits_{d \mid n} \mu(d) \cdot 1\]
gleich dem Koeffizienten von $\frac{1}{n^s}$ links, d. h. $1$ für $n = 1$, sonst $0$.

\textbf{Satz:} {\itshape Es ist für alle $x \geq 1$
\[\sum\limits_{n=1}^{x} \mu(n) \left[\frac{x}{n}\right] = 1.\]
\par}

\textbf{Beweise:} 1. Wird \FR{151-1}{(1)} über $n = 1, \cdots, [x]$ summiert, so erhält man
\FA{151-3}\[\begin{aligned} 1 &= \sum\limits_{n=1}^{x} \sum\limits_{d \mid n} \mu(d) \\ &= \sum\limits_{dm \leq x} \mu(d) \cdot 1 \\ &= \sum\limits_{d=1}^{x} \mu(d) \sum\limits_{m=1}^{\frac{x}{d}} 1 \end{aligned} \tag{3}\]
\Pg{577}
\[\begin{aligned}{}&= \sum\limits_{d=1}^{x} \mu(d) \left[\frac{x}{d}\right] \\ &= \sum\limits_{n=1}^{x} \mu(n) \left[\frac{x}{n}\right]. \end{aligned}\]

2. Aus \FR{151-2}{(2)} folgt die Behauptung durch Gleichsetzen der Summe der ersten $[x]$ Koeffizienten auf beiden Seiten, welche eben sofort zu \FR{151-3}{(3)} führt.

\Sect{152}{§~152.\SourceMark{152}}{Umkehrungsformeln.}{§ 152. Umkehrungsformeln.}

\textbf{Satz:} {\itshape Es sei $F(n)$ irgend eine zahlentheoretische Funktion und $G(n)$ aus ihr durch die Gleichung
\FA{152-1}\[G(n) = \sum\limits_{d \mid n} F(d) \tag{1}\]
definiert. Dann ist
\[F(n) = \sum\limits_{d \mid n} \mu(d) G\left(\frac{n}{d}\right).\]
\par}

Daß überhaupt durch $G(n)$ umgekehrt $F(n)$ eindeutig bestimmt ist, ist klar, da nach \FR{152-1}{(1)}
\[F(n) = G(n) - \sum\limits_{\substack{d \mid n \\ d < n}} F(d)\]
ist, was eine Rekursionsformel darstellt.

\textbf{Beweis:} Aus \FR{152-1}{(1)} folgt
\[\begin{aligned} G\left(\frac{n}{d}\right) &= \sum\limits_{l \mid \frac{n}{d}} F(l), \\ \mu(d) G\left(\frac{n}{d}\right) &= \mu(d) \sum\limits_{l \mid \frac{n}{d}} F(l), \\ \sum\limits_{d \mid n} \mu(d) G\left(\frac{n}{d}\right) &= \sum\limits_{d \mid n} \mu(d) \sum\limits_{l \mid \frac{n}{d}} F(l) \\ &= \sum\limits_{dl \mid n} \mu(d) F(l) \\ &= \sum\limits_{l \mid n} F(l) \sum\limits_{d \mid \frac{n}{l}} \mu(d) \\ &= F(n), \end{aligned}\]
\Pg{578}da nach dem ersten Satz des \Go{\Here-s-151}{§~151} die innere Summe
\[\sum\limits_{d \mid \frac{n}{l}} \mu(d)\]
nur für $\frac{n}{l} = 1$, d. h. für $l = n$ den Wert $1$, sonst den Wert $0$ hat.

\textbf{Beispiel:} Bekanntlich ist
\[n = \sum\limits_{d \mid n} \varphi(d)\]
und wirklich
\FA{152-2}\[\begin{aligned} \varphi(n) &= \sum\limits_{d \mid n} \mu(d) \frac{n}{d} \\ &= n \sum\limits_{d \mid n} \frac{\mu(d)}{d}, \end{aligned} \tag{2}\]
was ja nichts anderes ist als der bekannte Ausdruck
\[\varphi(n) = n \prod\limits_{p \mid n} \left(1 - \frac{1}{p}\right).\]
Aus \FR{152-2}{(2)} folgt weiter
\[\begin{aligned} \Phi(x) &= \sum\limits_{n=1}^{x} \varphi(n) \\ &= \sum\limits_{n=1}^{x} n \sum\limits_{d \mid n} \frac{\mu(d)}{d} \\ &= \sum\limits_{dm \leq x} m \mu(d) \\ &= \sum\limits_{d=1}^{x} \mu(d) \sum\limits_{m=1}^{\frac{x}{d}} m \\ &= \frac{1}{2} \sum\limits_{d=1}^{x} \mu(d) \left(\left[\frac{x}{d}\right]^2 + \left[\frac{x}{d}\right]\right), \end{aligned}\]
also für $x \geq 1$ nach dem zweiten Satz des \Go{\Here-s-151}{§~151}
\[\begin{aligned} \Phi(x) &= \frac{1}{2} \sum\limits_{d=1}^{x} \mu(d) \left[\frac{x}{d}\right]^2 + \frac{1}{2} \\ &= \frac{1}{2} \sum\limits_{d=1}^{x} \mu(d) \left(\frac{x}{d} - \Theta\right)^2 + \frac{1}{2}, \end{aligned}\]
\Pg{579}wo
\[0 \leq \Theta = \Theta(d, x) < 1\]
ist, folglich
\FA{152-3}\[\begin{aligned} \Phi(x) &= \frac{1}{2} \sum\limits_{d=1}^{x} \mu(d) \frac{x^2}{d^2} + O \sum\limits_{d=1}^{x} 1 \cdot \frac{x}{d} + O \sum\limits_{d=1}^{x} 1 + \frac{1}{2} \\ &= \frac{x^2}{2} \sum\limits_{d=1}^{x} \frac{\mu(d)}{d^2} + O(x \log x), \\ \lim_{x=\infty} \frac{\Phi(x)}{x^2} &= \frac{1}{2} \sum\limits_{d=1}^{\infty} \frac{\mu(d)}{d^2} \\ &= \frac{1}{2\zeta(2)} \\ &= \frac{3}{\pi^2}, \end{aligned} \tag{3}\]
wie in \Go{\Here-s-150}{§~150} angekündigt war. Übrigens ist nach \FR{152-3}{(3)} wegen
\[\begin{aligned} \sum\limits_{d=1}^{x} \frac{\mu(d)}{d^2} &= \sum\limits_{d=1}^{\infty} \frac{\mu(d)}{d^2} - \sum\limits_{d=x+1}^{\infty} \frac{\mu(d)}{d^2} \\ &= \sum\limits_{d=1}^{\infty} \frac{\mu(d)}{d^2} + O \sum\limits_{n=x+1}^{\infty} \frac{1}{n^2} \\ &= \frac{6}{\pi^2} + O\left(\frac{1}{x}\right) \end{aligned}\]
genauer
\FA{152-4}\[\Phi(x) = \frac{3}{\pi^2} x^2 + O(x \log x). \tag{4}\]

Trotzdem man in der Primzahltheorie alle elementar erhaltenen Abschätzungen weit verschärfen konnte, ist über $\Phi(x)$ auch unter Zuhilfenahme aller Werkzeuge nichts weiter zutage gefördert worden als diese so naheliegende Abschätzung \FR{152-4}{(4)}.

\textbf{Satz:} {\itshape Es sei $F(x)$ irgend eine für alle\footnote{Nicht nur für ganze $x \geq 1$.} $x \geq 1$ definierte Funktion und $G(x)$ alsdann durch die Gleichung
\[G(x) = \sum\limits_{n=1}^{x} F\left(\frac{x}{n}\right)\]
\Pg{580}definiert. Dann ist für $x \geq 1$
\[F(x) = \sum\limits_{n=1}^{x} \mu(n) G\left(\frac{x}{n}\right).\]
\par}

\textbf{Beweis:} Es ist für $1 \leq n \leq x$
\[\begin{aligned} G\left(\frac{x}{n}\right) &= \sum\limits_{m=1}^{\frac{x}{n}} F\left(\frac{x}{nm}\right), \\ \sum\limits_{n=1}^{x} \mu(n) G\left(\frac{x}{n}\right) &= \sum\limits_{n=1}^{x} \mu(n) \sum\limits_{m=1}^{\frac{x}{n}} F\left(\frac{x}{nm}\right) \\ &= \sum\limits_{k=1}^{x} F\left(\frac{x}{k}\right) \sum\limits_{n | k} \mu(n) \\ &= F(x). \end{aligned}\]

Wenn $F(x)$ für $0 < x < 1$ als $0$ definiert ist, bleibt die gefundene Identität für alle $x > 0$ richtig.

\textbf{Beispiele:} 1. Es mögen $\psi(x)$ und $T(x)$ die gewöhnliche Bedeutung haben. Aus
\[T(x) = \sum\limits_{n=1}^{x} \psi\left(\frac{x}{n}\right)\]
folgt für $x > 0$
\[\psi(x) = \sum\limits_{n=1}^{x} \mu(n) T\left(\frac{x}{n}\right).\]
Dies ist übrigens nichts anderes als eine Übersetzung der Gleichung
\[\begin{gathered} -\frac{\zeta'(s)}{\zeta(s)} = \frac{1}{\zeta(s)} \cdot (-\zeta'(s)), \\ \sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^s} = \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} \cdot \sum\limits_{n=1}^{\infty} \frac{\log n}{n^s}. \end{gathered}\]

2. Wenn alle Zahlen bis $x$ nach ihrem größten quadratischen Teiler $q^2$ klassifiziert werden, gibt es offenbar zu $q^2$ genau
\[Q\left(\frac{x}{q^2}\right)\]
\Pg{581}derartige Zahlen; denn der Quotient jeder Zahl $\leq x$ durch ihren größten quadratischen Teiler $q^2$ ist quadratfrei und $\leq \frac{x}{q^2}$. Daher ist für $x > 0$
\[\begin{aligned} [x] &= \sum\limits_{q=1}^{\sqrt{x}} Q\left(\frac{x}{q^2}\right), \\ [x^2] &= \sum\limits_{q=1}^{x} Q\left(\left(\frac{x}{q}\right)^2\right). \end{aligned}\]
Wenn also
\[\begin{aligned} F(x) &= Q(x^2), \\ G(x) &= [x^2] \end{aligned}\]
gesetzt wird, so liefert der Satz
\FA{152-5}\[\begin{aligned} Q(x^2) &= \sum\limits_{n=1}^{x} \mu(n) \left[\frac{x^2}{n^2}\right], \\ Q(x) &= \sum\limits_{n=1}^{\sqrt{x}} \mu(n) \left[\frac{x}{n^2}\right]. \end{aligned} \tag{5}\]
(Natürlich könnte auch direkt zu
\[\mathfrak{G}(x) = \sum\limits_{n=1}^{\sqrt{x}} \mathfrak{F}\left(\frac{x}{n^2}\right)\]
die Umkehrungsformel
\[\mathfrak{F}(x) = \sum\limits_{n=1}^{\sqrt{x}} \mu(n) \mathfrak{G}\left(\frac{x}{n^2}\right)\]
bewiesen werden.)

Aus \FR{152-5}{(5)} folgt weiter
\[\begin{aligned} Q(x) &= \sum\limits_{n=1}^{\sqrt{x}} \mu(n) \frac{x}{n^2} + O \sum\limits_{n=1}^{\sqrt{x}} 1 \cdot 1 \\ &= x \sum\limits_{n=1}^{\sqrt{x}} \frac{\mu(n)}{n^2} + O(\sqrt{x}), \end{aligned}\]
also
\[\begin{aligned} \lim_{x=\infty} \frac{Q(x)}{x} &= \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^2} \\ &= \frac{6}{\pi^2}, \end{aligned}\]
\Pg{582}wie in \Go{\Here-s-150}{§~150} angekündigt war, und genauer
\[\begin{aligned} Q(x) &= x\left(\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^2} + O\left(\frac{1}{\sqrt{x}}\right)\right) + O(\sqrt{x}) \\ &= \frac{6}{\pi^2} x + O(\sqrt{x}). \end{aligned}\]

\setcounter{footnote}{0}\PaperStart{41}{40. Über die Summen, welche μ(n) enthalten.}
\PartTitle{Vierzigstes Kapitel.}{Über die Summen, welche $\mu(n)$ enthalten.}

\Sect{153}{§~153.\SourceMark{153}}{Über $g(x)$.}{§ 153. Über g(x).}

\textbf{Satz:} {\itshape Es ist
\[\sum\limits_{n=1}^{x} \frac{\mu(n)}{n} = O(1).\]
\par}

D. h. die Reihe
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n}\]
ist entweder konvergent oder schwankt zwischen endlichen Schranken.

\textbf{Beweis:} Aus der für $x \geq 1$ gültigen Identität
\FA{153-1}\[\sum\limits_{n=1}^{x} \mu(n) \left[\frac{x}{n}\right] = 1 \tag{1}\]
folgt
\[\begin{aligned} 1 &= \sum\limits_{n=1}^{x} \mu(n) \frac{x}{n} + O \sum\limits_{n=1}^{x} 1 \\ &= x \sum\limits_{n=1}^{x} \frac{\mu(n)}{n} + O(x) \\ &= x g(x) + O(x), \\ x g(x) &= O(x), \\ g(x) &= O(1). \end{aligned}\]

Übrigens ergibt sich so ohne Mühe die Abschätzung
\[\left| \sum\limits_{n=1}^{x} \frac{\mu(n)}{n} \right| \leq 1.\]
\Pg{583}Denn für ganzzahliges $x \geq 1$ bewirkt die Weglassung der eckigen Klammern bei \FR{153-1}{(1)} im Gliede $n = 1$ keinen Fehler, in den übrigen $x - 1$ Gliedern je einen Fehler, der absolut $< 1$ ist, so daß für ganze $x \geq 1$
\[\begin{aligned} \left| \sum\limits_{n=1}^{x} \mu(n) \frac{x}{n} \right| &\leq 1 + x - 1 \\ &= x, \end{aligned}\]
also für alle $x$
\[|g(x)| \leq 1\]
herauskommt.

\textbf{Satz:} {\itshape Wenn
\[\lim\limits_{x=\infty} g(x)\]
existiert, so ist der Grenzwert 0. Genauer: Es ist
\[\begin{gathered} \liminf\limits_{x=\infty} g(x) \leq 0, \\ \limsup\limits_{x=\infty} g(x) \geq 0. \end{gathered}\]
\par}

\textbf{Beweis:} Es ist
\FA{153-2}\[\begin{aligned} 1 &= \sum\limits_{k=1}^{x} \frac{1}{k} \sum\limits_{n|k} \mu(n) \\ &= \sum\limits_{nm \leq x} \frac{\mu(n)}{nm} \\ &= \sum\limits_{m=1}^{x} \frac{1}{m} \sum\limits_{n=1}^{\frac{x}{m}} \frac{\mu(n)}{n} \\ &= \sum\limits_{m=1}^{x} \frac{1}{m} g\left(\frac{x}{m}\right). \end{aligned} \tag{2}\]

1. Wäre für alle $x \geq \xi$
\[g(x) > \delta,\]
wo $\delta > 0$ ist und $\xi \geq 1$ sei, so wäre bei allen $x \geq \xi$
\[1 = \sum\limits_{m=1}^{\frac{x}{\xi}} \frac{1}{m} g\left(\frac{x}{m}\right) + \sum\limits_{m=\frac{x}{\xi}+1}^{x} \frac{1}{m} g\left(\frac{x}{m}\right)\]
\Pg{584}
\[\begin{aligned}{}&> \delta \sum\limits_{m=1}^{\frac{x}{\xi}} \frac{1}{m} - \sum\limits_{m=\frac{x}{\xi}+1}^{x} \frac{1}{m} \\ &\sim \delta \log x \end{aligned}\]
(da
\[\sum\limits_{m=\frac{x}{\xi}+1}^{x} \frac{1}{m} = O(1)\]
ist), was ein Widerspruch ist.

2. Wäre für $x \geq \xi$
\[g(x) < -\delta,\]
wo $\delta > 0$ ist und $\xi \geq 1$ sei, so wäre bei allen $x \geq \xi$
\[\begin{aligned} -1 &= -\sum\limits_{m=1}^{\frac{x}{\xi}} \frac{1}{m} g\left(\frac{x}{m}\right) - \sum\limits_{m=\frac{x}{\xi}+1}^{x} \frac{1}{m} g\left(\frac{x}{m}\right) \\ &> \delta \sum\limits_{m=1}^{\frac{x}{\xi}} \frac{1}{m} - \sum\limits_{m=\frac{x}{\xi}+1}^{x} \frac{1}{m} \\ &\sim \delta \log x, \end{aligned}\]
was auch unmöglich ist.

Damit ist der Satz bewiesen.

Übrigens folgt auch aus
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} &= \frac{1}{\zeta(s)} \qquad (s > 1), \\ \lim\limits_{s=1} \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} &= 0 \end{aligned}\]
nach dem Stetigkeitssatz Dirichletscher Reihen, daß
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n}\]
entweder divergiert oder konvergiert und $= 0$ ist.

\Pg{585}Die Betrachtung der Identität \FR{153-2}{(2)} liefert sogar, daß
\FA{153-3}\[\liminf\limits_{x=\infty} g(x) \log x \leq 0 \tag{3}\]
und
\[\limsup\limits_{x=\infty} g(x) \log x \geq 0\]
ist. Denn, wäre z. B. \FR{153-3}{(3)} nicht erfüllt, so wäre bei passender Wahl von $\delta > 0$ für $x > \xi$ (wo $\xi \geq 3$ sei)
\[g(x) > \frac{\delta}{\log x},\]
also
\FA{153-4}\[\begin{aligned} 1 &> \delta \sum\limits_{m=1}^{\frac{x}{\xi}} \frac{1}{m} \frac{1}{\log \frac{x}{m}} - \sum\limits_{m=\frac{x}{\xi}+1}^{x} \frac{1}{m} \\ &= \delta \sum\limits_{m=1}^{\frac{x}{\xi}} \frac{1}{m} \frac{1}{\log \frac{x}{m}} + O(1); \end{aligned} \tag{4}\]
wegen
\[\begin{aligned} \frac{d}{du} \left( \frac{1}{u} \frac{1}{\log x - \log u} \right) &= -\frac{1}{u^2} \frac{1}{\log x - \log u} + \frac{1}{u^2} \frac{1}{(\log x - \log u)^2} \\ &= \frac{-\log \frac{x}{eu}}{u^2 (\log x - \log u)^2} \end{aligned}\]
nimmt
\[\frac{1}{u} \frac{1}{\log x - \log u}\]
für $1 \leq u < \frac{x}{e}$ mit wachsendem $u$ ab; daher ist
\[\begin{aligned} \sum\limits_{m=1}^{\frac{x}{\xi}} \frac{1}{m} \frac{1}{\log \frac{x}{m}} &= O\left(\frac{1}{\log x}\right) + \int\limits_{1}^{\frac{x}{\xi}} \frac{du}{u(\log x - \log u)} \\ &= O\left(\frac{1}{\log x}\right) + \int\limits_{0}^{\log x - \log \xi} \frac{dv}{\log x - v} \\ &= O\left(\frac{1}{\log x}\right) + \log \log x - \log \log \xi \\ &\sim \log \log x, \end{aligned}\]
was mit \FR{153-4}{(4)} in Widerspruch steht.

\Sect{154}{\Pg{586}§~154.\SourceMark{154}}{$M(x)$ und $f(x)$.}{§ 154. M(x) und f(x).}

Über $M(x)$ folgt aus
\FA{154-1}\[g(x) = O(1) \tag{1}\]
merkwürdigerweise nichts genaueres als die triviale Abschätzung
\[M(x) = O(x);\]
die partielle Summation ergibt nämlich für $x \geq 1$
\[\begin{aligned} M(x) &= \sum\limits_{n=1}^{x} \mu(n) \\ &= \sum\limits_{n=1}^{x} n(g(n) - g(n - 1)) \\ &= \sum\limits_{n=1}^{x} g(n)(n - (n + 1)) + g(x)([x] + 1) \\ &= O \sum\limits_{n=1}^{x} 1 + O(x) \\ &= O(x). \end{aligned}\]

Aber über $f(x)$ folgt aus \FR{154-1}{(1)} mehr als die triviale Abschätzung
\[\begin{aligned} f(x) &= O \sum\limits_{n=1}^{x} \frac{\log n}{n} \\ &= O(\log^2 x), \end{aligned}\]
nämlich
\[f(x) = O(\log x)\]
folgendermaßen: Es ist für $x \geq 1$
\[\begin{aligned} f(x) &= \sum\limits_{n=1}^{x} \frac{\mu(n) \log n}{n} \\ &= \sum\limits_{n=1}^{x} \log n (g(n) - g(n - 1)) \\ &= \sum\limits_{n=1}^{x} g(n)(\log n - \log(n + 1)) + g(x) \log([x] + 1) \\ &= O \sum\limits_{n=1}^{x} (\log(n + 1) - \log n) + O(\log x) \\ &= O(\log x). \end{aligned}\]

\Pg{587}\textbf{Satz:} {\itshape Die Reihe
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)\log n}{n}\]
ist entweder divergent oder konvergent und $= -1$.\par}

\textbf{Beweis:} Für $s > 1$ ist
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} = \frac{1}{\zeta(s)},\]
also
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)\log n}{n^s} = \frac{\zeta'(s)}{\zeta^2(s)}.\]
Da
\[\lim_{s=1} \frac{\zeta'(s)}{\zeta^2(s)} = -1\]
ist, ist die Behauptung nach dem Stetigkeitssatz Dirichletscher Reihen bewiesen.

\textbf{Satz:} {\itshape Es ist
\[\begin{gathered} \liminf_{x=\infty} \frac{M(x)}{x} \leq 0, \\ \limsup_{x=\infty} \frac{M(x)}{x} \geq 0. \end{gathered}\]
\par}

\textbf{Beweis:} Aus
\[\begin{gathered} \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} = \frac{1}{\zeta(s)}, \\ \begin{aligned} \lim_{s=1} (s-1) \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} &= \lim_{s=1} (s-1) \frac{1}{\zeta(s)} \\ &= 0 \cdot 0 \\ &= 0 \end{aligned} \end{gathered}\]
folgt die Behauptung nach dem zweiten Satz des \Go{\Here-s-31}{§~31}.

\OpenPart{part-11}{\Pg{588}Elfter Teil.}{Benutzung der klassischen funktionentheoretischen Hilfsmittel.}{Elfter Teil. Benutzung der klassischen funktionentheoretischen Hilfsmittel}

\setcounter{footnote}{0}\PaperStart{42}{41. Elementare Folgerungen aus dem Primzahlsatz.}
\PartTitle{Einundvierzigstes Kapitel.}{Elementare Folgerungen aus dem Primzahlsatz.}

\Sect{155}{§~155.\SourceMark{155}}{Beweis von $M(x) = o(x)$.}{§ 155. Beweis von M(x) = o(x).}

Der Primzahlsatz gehört zu denjenigen Sätzen, welche im dritten Teil ohne Benutzung der modernen Sätze über ganze Funktionen und der Existenz der Nullstellen der Zetafunktion bewiesen waren. Aus ihm soll jetzt der

\textbf{Satz:}
\[M(x) = o(x)\]
gefolgert werden.

\textbf{Beweis:} Es werde
\[\sum\limits_{n=1}^{x} \mu(n) \log n = H(x)\]
gesetzt. Dann ist für $\sigma > 1$ wegen
\FA{155-1}\[\begin{aligned} -\frac{\zeta'(s)}{\zeta^2(s)} &= \frac{1}{\zeta(s)} \cdot \left(-\frac{\zeta'(s)}{\zeta(s)}\right) \\ -\sum\limits_{n=1}^{\infty} \frac{\mu(n)\log n}{n^s} &= \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} \sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^s}, \end{aligned} \tag{1}\]
also
\[\begin{aligned} -H(x) &= \sum\limits_{n=1}^{x} \mu(n) \sum\limits_{m=1}^{\frac{x}{n}} \Lambda(m) \\ &= \sum\limits_{n=1}^{x} \mu(n)\,\psi\left(\frac{x}{n}\right). \end{aligned}\]

\Pg{589}Aus
\[\psi(x) = x + o(x)\]
folgt nun: Bei gegebenem $\delta > 0$ ist für alle $x \geq \xi = \xi(\delta)$, wo $\xi \geq 1$ gewählt sei,
\[|\psi(x) - x| < \delta x,\]
d. h. für $x \geq \xi$, $n \leq \frac{x}{\xi}$
\[\left|\psi\left(\frac{x}{n}\right) - \frac{x}{n}\right| < \delta \frac{x}{n}.\]
Daher ist für $x \geq \xi$
\[\begin{gathered} \begin{aligned} |H(x)| &\leq \left|\sum\limits_{n=1}^{\frac{x}{\xi}} \mu(n)\,\psi\left(\frac{x}{n}\right)\right| + \left|\sum\limits_{n=\frac{x}{\xi}+1}^{x} \mu(n)\,\psi\left(\frac{x}{n}\right)\right| \\ &\leq \left|\sum\limits_{n=1}^{\frac{x}{\xi}} \mu(n) \left(\psi\left(\frac{x}{n}\right) - \frac{x}{n}\right)\right| + \left|\sum\limits_{n=1}^{\frac{x}{\xi}} \mu(n) \frac{x}{n}\right| + \left|\sum\limits_{n=\frac{x}{\xi}+1}^{x} \mu(n)\,\psi\left(\frac{x}{n}\right)\right| \\ &< \delta \sum\limits_{n=1}^{\frac{x}{\xi}} \frac{x}{n} + x \left|g\left(\frac{x}{\xi}\right)\right| + \sum\limits_{n=\frac{x}{\xi}+1}^{x} \psi(\xi) \\ &\leq \delta x \sum\limits_{n=1}^{x} \frac{1}{n} + x + x\,\psi(\xi) \\ &\sim \delta x \log x, \end{aligned} \\ \limsup_{x=\infty} \frac{|H(x)|}{x \log x} \leq \delta. \end{gathered}\]
Da dies für alle $\delta > 0$ gilt, ist
\[\begin{gathered} \lim_{x=\infty} \frac{H(x)}{x \log x} = 0, \\ H(x) = o(x \log x), \end{gathered}\]
und hieraus folgt weiter für $x \geq 2$
\[\begin{aligned} M(x) &= 1 + \sum\limits_{n=2}^{x} \frac{H(n) - H(n-1)}{\log n} \\ &= 1 + \sum\limits_{n=2}^{x} H(n) \left(\frac{1}{\log n} - \frac{1}{\log(n+1)}\right) + \frac{H(x)}{\log([x]+1)} \end{aligned}\]
\Pg{590}
\FA{155-2}\[\begin{aligned}{}&= \sum\limits_{n=2}^{x} o\left(\frac{n \log n}{n \log^2 n}\right) + o(x) \\ &= \sum\limits_{n=2}^{x} O\left(\frac{1}{\log n}\right) + o(x) \\ &= O \sum\limits_{n=2}^{x} \frac{1}{\log n} + o(x) \\ &= o(x). \end{aligned} \tag{2}\]

Übrigens ist es nicht möglich, durch partielle Summation hieraus auf
\FA{155-3}\[g(x) = o(1) \tag{3}\]
weiter zu schließen; denn die partielle Summation liefert für $x \geq 1$
\[\begin{aligned} g(x) &= \sum\limits_{n=1}^{x} \frac{M(n) - M(n-1)}{n} \\ &= \sum\limits_{n=1}^{x} M(n) \left(\frac{1}{n} - \frac{1}{n+1}\right) + \frac{M(x)}{[x]+1} \\ &= o \sum\limits_{n=1}^{x} \frac{1}{n} + o(1) \\ &= o(\log x), \end{aligned}\]
also weniger, als durch die ganz elementare Methode bekannt war.

\FR{155-3}{(3)} liegt eben tiefer als \FR{155-2}{(2)}; umgekehrt kann man aus der Relation \FR{155-3}{(3)} (welche im nächsten Paragraphen bewiesen wird) durch partielle Summation zu \FR{155-2}{(2)} übergehen: Aus \FR{155-3}{(3)} folgt für $x \geq 1$
\[\begin{aligned} M(x) &= \sum\limits_{n=1}^{x} n(g(n) - g(n-1)) \\ &= \sum\limits_{n=1}^{x} g(n)(n - (n+1)) + g(x)([x]+1) \\ &= \sum\limits_{n=1}^{x} o(1) + o(x) \\ &= o(x). \end{aligned}\]

\Sect{156}{\Pg{591}§~156.\SourceMark{156}}{Beweis von $g(x) = o(1)$.}{§ 156. Beweis von g(x) = o(1).}

\textbf{Satz:} {\itshape Es ist
\[g(x) = o(1).\]
\par}

\textbf{Beweis:} Es ist
\[\begin{aligned} 1 &= \sum\limits_{nm \leq x} \frac{\mu(n)}{nm} \\ &= \sum\limits_{n=1}^{x} \frac{\mu(n)}{n} \sum\limits_{m=1}^{\frac{x}{n}} \frac{1}{m}, \end{aligned}\]
also wegen
\[\begin{aligned} \sum\limits_{m=1}^{y} \frac{1}{m} &= \log y + C + O\left(\frac{1}{y}\right) \\ 1 &= \sum\limits_{n=1}^{x} \frac{\mu(n)}{n} \left(\log \frac{x}{n} + C\right) + O \sum\limits_{n=1}^{x} \frac{1}{n} \frac{n}{x} \\ &= (\log x + C) g(x) - f(x) + O(1), \\ \log x\, g(x) - f(x) &= - C g(x) + O(1) \\ &= O(1); \end{aligned}\]
man sieht daraus, daß die Behauptung
\[g(x) = o(1)\]
mit der (bequemer angreifbaren)
\[f(x) = o(\log x)\]
identisch ist.

Nun ist nach \Go{\Here-s-155}{§~155}, \FR{155-1}{(1)}
\[\begin{aligned} - f(x) &= \sum\limits_{n=1}^{x} \frac{\Lambda(n)}{n} \sum\limits_{m=1}^{\frac{x}{n}} \frac{\mu(m)}{m} \\ &= \sum\limits_{n=1}^{x} \frac{\Lambda(n)}{n} g\left(\frac{x}{n}\right) \\ &= \sum\limits_{n=1}^{x} \frac{\psi(n) - \psi(n-1)}{n} g\left(\frac{x}{n}\right) \end{aligned}\]
Ich setze
\[\psi(x) = x + x\varepsilon(x),\]
\Pg{592}wo also
\[\varepsilon(x) = o(1)\]
ist und
\[\varepsilon(0) = 0\]
definiert sei; dann wird
\[\begin{aligned} - f(x) &= \sum\limits_{n=1}^{x} \frac{1}{n} g\left(\frac{x}{n}\right) + \sum\limits_{n=1}^{x} \frac{n\varepsilon(n) - (n-1)\varepsilon(n-1)}{n} g\left(\frac{x}{n}\right) \\ &= \sum\limits_{n=1}^{x} \frac{1}{n} g\left(\frac{x}{n}\right) + \sum\limits_{n=1}^{x} n\varepsilon(n) \left(\frac{g\left(\frac{x}{n}\right)}{n} - \frac{g\left(\frac{x}{n+1}\right)}{n+1}\right). \end{aligned}\]
Nun ist nach \Go{\Here-s-153}{§~153}, \FR{153-2}{(2)}
\[\sum\limits_{n=1}^{x} \frac{1}{n} g\left(\frac{x}{n}\right) = 1,\]
also
\[\begin{aligned} - f(x) &= 1 + \sum\limits_{n=1}^{x} \varepsilon(n) \left(g\left(\frac{x}{n}\right) - g\left(\frac{x}{n+1}\right)\right) + \sum\limits_{n=1}^{x} \frac{\varepsilon(n)}{n+1} g\left(\frac{x}{n+1}\right) \\ &= 1 + \sum\nolimits_1 + \sum\nolimits_2. \end{aligned}\]

Hierin ist
\[\left|\sum\nolimits_1\right| \leq \sum\limits_{n=1}^{x} |\varepsilon(n)| \sum\limits_{m=\frac{x}{n+1}+1}^{\frac{x}{n}} \frac{1}{m}.\]
Nach Annahme von $\delta > 0$ gibt es ein ganzes $\nu = \nu(\delta) \geq 1$, so daß für alle $n > \nu$
\[|\varepsilon(n)| < \delta\]
ist; für alle $n$ ist
\[|\varepsilon(n)| < c;\]
für $x > \nu$ ist also
\[\begin{aligned} \left|\sum\nolimits_1\right| &< c \sum\limits_{n=1}^{\nu} \sum\limits_{m=\frac{x}{n+1}+1}^{\frac{x}{n}} \frac{1}{m} + \delta \sum\limits_{n=\nu+1}^{x} \sum\limits_{m=\frac{x}{n+1}+1}^{\frac{x}{n}} \frac{1}{m} \\ &= c \sum\limits_{m=\frac{x}{\nu+1}+1}^{x} \frac{1}{m} + \delta \sum\limits_{m=1}^{\frac{x}{\nu+1}} \frac{1}{m} \\ &\sim \delta \log x; \end{aligned}\]
\Pg{593}daher ist
\[\sum\nolimits_1 = o(\log x).\]

Endlich ist
\[\begin{aligned} \sum\nolimits_2 &= \sum\limits_{n=1}^{x} \frac{o(1)}{n} \\ &= o \sum\limits_{n=1}^{x} \frac{1}{n} \\ &= o(\log x), \end{aligned}\]
also
\[\begin{aligned} f(x) &= o(\log x), \\ g(x) &= o(1). \end{aligned}\]

\setcounter{footnote}{0}\PaperStart{43}{42. Direkte Anwendung der Zetafunktion.}
\PartTitle{Zweiundvierzigstes Kapitel.}{Direkte Anwendung der Zetafunktion.}

\Sect{157}{§~157.\SourceMark{157}}{Die Funktion $M(x)$.}{§ 157. Die Funktion M(x).}

Die für $\sigma > 1$ durch die Dirichletsche Reihe
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s}\]
definierte Funktion
\[K(s) = \frac{1}{\zeta(s)}\]
hat nach \Go{\Here-s-65}{§~65} folgende Eigenschaften:

{\itshape $K(s)$ ist regulär in dem Teil der Ebene, welcher rechts von der stetigen Kurve
\[\begin{aligned} \sigma &= 1 - \frac{1}{c \log^7 t} & &\text{für } t \geq 3, \\ \sigma &= 1 - \frac{1}{c \log^7 3} & &\text{für } -3 \leq t \leq 3, \\ \sigma &= 1 - \frac{1}{c \log^7 (-t)} & &\text{für } t \leq -3 \end{aligned}\]
liegt, inkl. der Kurve selbst, und es ist für $|t| \geq 3$, $\sigma \geq 1 - \frac{1}{c \log^7 |t|}$
\[|K(s)| < b \log^5 |t|.\]
\par}

\Pg{594}Die Anwendung des Cauchyschen Satzes im Sinne des \Go{\Here-s-65}{§~65} gilt unverändert mit der Erleichterung, daß hier $s = 1$ regulär ist. Da die Abschätzungen des Randintegrals wörtlich unverändert bleiben, ergibt sich aus
\[\sum\limits_{n=1}^{x} \mu(n) \log \frac{x}{n} = \frac{1}{2\pi i} \int\limits_{2-\infty i}^{2+\infty i} \frac{x^s}{s^2} \frac{1}{\zeta(s)} ds\]
durch jene Anwendung des Cauchyschen Satzes für alle $\varepsilon > 0$
\[\sum\limits_{n=1}^{x} \mu(n) \log \frac{x}{n} = O\left(x e^{-\sqrt[8+\varepsilon]{\log x}}\right);\]
hieraus folgt,
\[\delta = e^{-\sqrt[8+2\varepsilon]{\log x}}\]
gesetzt, weiter
\[\begin{aligned} \sum\limits_{n=1}^{x+\delta x} \mu(n) \log \frac{(1+\delta)x}{n} &= O\left(x e^{-\sqrt[8+\varepsilon]{\log x}}\right), \\ \log(1+\delta) M(x) + \sum\limits_{n=x+1}^{x+\delta x} \mu(n) \log \frac{(1+\delta)x}{n} &= O\left(x e^{-\sqrt[8+\varepsilon]{\log x}}\right), \\ \log(1+\delta) M(x) &= O\left(x e^{-\sqrt[8+\varepsilon]{\log x}}\right) + O(\delta x \log(1+\delta)) \\ &= O(\delta^2 x), \\ M(x) &= O(\delta x), \end{aligned}\]
also für $\gamma > 8$ (übrigens ebenso für alle $\gamma > U + 2$, also auch für $\gamma = 8$)
\[M(x) = O\left(x e^{-\sqrt[\gamma]{\log x}}\right),\]
insbesondere für jedes $q$
\[M(x) = O\left(\frac{x}{\log^q x}\right).\]

\Sect{158}{§~158.\SourceMark{158}}{$g(x)$ und $f(x)$.}{§ 158. g(x) und f(x).}

Aus dem Ergebnis des \Go{\Here-s-157}{vorigen Paragraphen} folgt weiter, daß für jedes reelle $q$ und jedes reelle $t$ die Reihe
\[\sum\limits_{n=2}^{\infty} \frac{\mu(n) \log^q n}{n^{1+ti}}\]
\Pg{595}konvergiert; das ergibt sich nämlich wörtlich so, wie in \Go{\Here-s-121}{§~121} aus
\[\sum\limits_{p \leq x} \chi(p) = O\left(x e^{-\sqrt[\gamma]{\log x}}\right)\]
die Konvergenz von
\[\sum\limits_{p} \frac{\chi(p) \log^q p}{p^{1+ti}}.\]
Ich wiederhole hier den Schluß, zumal dies dritte Buch auch für einen Leser geschrieben ist, der das zweite Buch mit seinen zahlentheoretischen Entwicklungen über die Charaktere überschlagen hat und nur die Gesetze der Verteilung der Primzahlen überhaupt, nicht die in der arithmetischen Progression, kennen lernen will.

Aus
\[M(x) = O\left(\frac{x}{\log^{q+2} x}\right)\]
folgt für $x \geq 2$
\FA{158-1}\[\begin{aligned} M_q(x) &= \sum\limits_{n=2}^{x} \mu(n) \log^q n \\ &= \sum\limits_{n=2}^{x} (M(n) - M(n-1)) \log^q n \\ &= \sum\limits_{n=2}^{x} M(n) (\log^q n - \log^q (n+1)) - \log^q 2 + M(x) \log^q ([x]+1) \\ &= O \sum\limits_{n=2}^{x} \frac{n}{\log^{q+2} n} \frac{\log^{q-1} n}{n} + O\left(\frac{x}{\log^2 x}\right) \\ &= O \sum\limits_{n=2}^{x} \frac{1}{\log^3 n} + O\left(\frac{x}{\log^2 x}\right) \\ &= O\left(\frac{x}{\log^2 x}\right), \end{aligned} \tag{1}\]
also bei ganzen $v$, $w$, wo $w \geq v \geq 2$ ist,
\FA{158-2}\[\begin{aligned} \sum\limits_{n=v}^{w} \frac{\mu(n) \log^q n}{n^{1+ti}} &= \sum\limits_{n=v}^{w} \frac{M_q(n) - M_q(n-1)}{n^{1+ti}} \\ &= \sum\limits_{n=v}^{w} M_q(n) \left(\frac{1}{n^{1+ti}} - \frac{1}{(n+1)^{1+ti}}\right) - \frac{M_q(v-1)}{v^{1+ti}} + \frac{M_q(w)}{(w+1)^{1+ti}} \\ &= \sum\limits_{n=v}^{w} O\left(\frac{n}{\log^2 n} \cdot \frac{1}{n^2}\right) + O\left(\frac{1}{\log^2 v}\right) + O\left(\frac{1}{\log^2 w}\right), \end{aligned} \tag{2}\]
was für $v = \infty$, $w = \infty$ den Limes $0$ hat.

\Pg{596}Schärfer ergibt sich wegen
\[M(x) = O\left(x e^{-\sqrt[U+2+\varepsilon]{\log x}}\right),\]
wo $\varepsilon$ eine beliebige positive Konstante bezeichnet, nach \FR{158-1}{(1)}
\[\begin{aligned} M_q(x) &= O \sum\limits_{n=2}^{x} n e^{-\sqrt[U+2+\varepsilon]{\log n}} \frac{\log^{q-1} n}{n} + O\left(x \log^q x e^{-\sqrt[U+2+\varepsilon]{\log x}}\right) \\ &= O \sum\limits_{n=2}^{x} e^{-\sqrt[U+2+2\varepsilon]{\log n}} + O\left(x e^{-\sqrt[U+2+2\varepsilon]{\log x}}\right) \\ &= O \sum\limits_{n=2}^{\sqrt{x}} 1 + O \sum\limits_{n=\sqrt{x}+1}^{x} e^{-\sqrt[U+2+2\varepsilon]{\log (\sqrt{x})}} + O\left(x e^{-\sqrt[U+2+2\varepsilon]{\log x}}\right) \\ &= O(\sqrt{x}) + O\left(x e^{-\frac{1}{\sqrt[U+2+2\varepsilon]{2}} \sqrt[U+2+2\varepsilon]{\log x}}\right) + O\left(x e^{-\sqrt[U+2+2\varepsilon]{\log x}}\right) \\ &= O\left(x e^{-\sqrt[U+2+3\varepsilon]{\log x}}\right), \end{aligned}\]
also nach \FR{158-2}{(2)} die Restabschätzung
\[\begin{aligned} \sum\limits_{n=x+1}^{\infty} \frac{\mu(n) \log^q n}{n^{1+ti}} &= O \sum\limits_{n=x+1}^{\infty} n e^{-\sqrt[U+2+3\varepsilon]{\log n}} \frac{1}{n^2} + O\left(e^{-\sqrt[U+2+3\varepsilon]{\log x}}\right) \\ &= O \sum\limits_{n=x+1}^{\infty} e^{-\sqrt[U+2+4\varepsilon]{\log n}} \frac{1}{n \log^2 n} + O\left(e^{-\sqrt[U+2+3\varepsilon]{\log x}}\right) \\ &= O\left(e^{-\sqrt[U+2+4\varepsilon]{\log x}} \sum\limits_{n=x+1}^{\infty} \frac{1}{n \log^2 n}\right) + O\left(e^{-\sqrt[U+2+3\varepsilon]{\log x}}\right) \\ &= O\left(e^{-\sqrt[U+2+4\varepsilon]{\log x}}\right), \end{aligned}\]
folglich für alle $\gamma > U + 2$
\[\sum\limits_{n=2}^{x} \frac{\mu(n) \log^q n}{n^{1+ti}} = \sum\limits_{n=2}^{\infty} \frac{\mu(n) \log^q n}{n^{1+ti}} + O\left(e^{-\sqrt[\gamma]{\log x}}\right).\]

Speziell ist, $t = 0$, $q = 0$ gesetzt,
\[\sum\limits_{n=2}^{x} \frac{\mu(n)}{n} = \sum\limits_{n=2}^{\infty} \frac{\mu(n)}{n} + O\left(e^{-\sqrt[\gamma]{\log x}}\right),\]
\Pg{597}folglich
\[g(x) = O\left(e^{-\sqrt[\gamma]{\log x}}\right)\]
und für $t = 0$, $q = 1$
\[f(x) = -1 + O\left(e^{-\sqrt[\gamma]{\log x}}\right).\]

Ich hebe noch besonders hervor, daß aus der in diesem Paragraphen bewiesenen Konvergenz von
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s}\]
auf der ganzen Geraden $\sigma = 1$ ebenda nach dem Stetigkeitssatz Dirichletscher Reihen die Gleichung
\[\frac{1}{\zeta(s)} = \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s}\]
folgt.

\setcounter{footnote}{0}\PaperStart{44}{43. Der Primzahlsatz als Folge von Σ (μ(n) log n)/n = -1.}
\PartTitle{Dreiundvierzigstes Kapitel.}{Der Primzahlsatz als Folge von $\sum\limits_{n=1}^{\infty} \frac{\mu(n) \log n}{n} = -1$.}

\Sect{159}{§~159.\SourceMark{159}}{Die Tragweite dieser Tatsache.}{§ 159. Die Tragweite dieser Tatsache.}

Aus dem Primzahlsatz allein hat sich oben zwar ergeben, daß
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n}\]
konvergiert, aber nicht, daß
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n) \log n}{n}\]
konvergiert. Dieser Satz liegt tiefer als der Primzahlsatz; aus ihm läßt sich umgekehrt, wie im nächsten Paragraphen gezeigt werden wird, der Primzahlsatz elementar ableiten. Das macht recht deutlich, wieso Tschebyschef und seine Nachfolger auf Grund der Identitäten
\[T(x) = \sum\limits_{n=1}^{x} \psi\left(\frac{x}{n}\right)\]
\Pg{598}und
\[\psi(x) = \sum\limits_{n=1}^{x} \mu(n) T\left(\frac{x}{n}\right)\]
nicht zu dem Ziele gelangt sind, den Primzahlsatz elementar zu beweisen. Die Anfangsglieder der Ausdrücke $U(x)$ im Sinne der \Go{\Here-s-21}{§§~21} bis \Go{\Here-s-23}{23} kommen eben auf die von
\[\sum\limits_{n} \mu(n) T\left(\frac{x}{n}\right)\]
hinaus; die Konstante, die bei Anwendung immer schärferer Ausdrücke $1$ werden soll, ist gerade ein Aggregat, welches anfangs mit
\FA{159-1}\[\sum\limits_{n=1}^{\infty} \frac{-\mu(n) \log n}{n} \tag{1}\]
um so genauer übereinstimmt, je mehr Glieder der Ausdruck $U(x)$ enthält. Daß aber die Reihe \FR{159-1}{(1)} auch nur konvergiert, läßt sich zur Zeit nicht einmal aus dem Primzahlsatz (zu dessen Beweise es doch bei Anwendung der Tschebyschefschen Methode dienen soll) allein elementar erschließen.

\Sect{160}{§~160.\SourceMark{160}}{Beweis des Überganges durch einen allgemeinen Grenzwertsatz.}{§ 160. Beweis des Überganges durch einen allgemeinen Grenzwertsatz.}

Ich will den Übergang zum Primzahlsatz von
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n) \log n}{n} = -1\]
aus, um auch etwas Neues dabei herauszubekommen, gleich viel allgemeiner ausführen, indem ich einen Grenzwertsatz beweise, dessen Wortlaut fast von aller Zahlentheorie frei ist.

Ich erinnere an folgenden seit einiger Zeit in der Theorie der Funktionen reeller Variabeln mit Nutzen eingeführten Begriff (den der Leser übrigens noch nicht zu kennen braucht, da ich nur die Definition, keine Eigenschaften dieses Begriffes anwende): Eine reelle Funktion $f(x)$, die für $a \leq x \leq b$ $(b > a)$ definiert ist, heißt in diesem Intervall von beschränkter \Example{98}Schwankung, wenn es eine Zahl $g$ derart gibt, daß bei jeder Wahl von beliebig vielen Teilpunkten
\[a \leq x_1 < x_2 < \cdots < x_n \leq b\]
\Pg{599}die Ungleichung
\FA{160-1}\[|f(x_1) - f(x_2)| + |f(x_2) - f(x_3)| + \cdots + |f(x_{n-1}) - f(x_n)| < g \tag{1}\]
erfüllt ist.

D. h. die „Schwankungssumme“ auf der linken Seite von \FR{160-1}{(1)} hat eine endliche obere Grenze.

Zu den Funktionen, welche im Intervall $(a \cdots b)$ von beschränkter Schwankung sind, gehören gewiß folgende zwei Klassen:

1. Diejenigen, welche für jede Strecke $g \leq x < g + 1$, wo $g$ ganz ist, soweit dieselbe dem Intervall $(a \cdots b)$ angehört, konstant sind.

2. Diejenigen, welche mit wachsendem $x$ im Intervall $(a \cdots b)$ niemals abnehmen; in der Tat ist für letztere
\[\begin{aligned} |f(x_1) - f(x_2)| + \cdots + |f(x_{n-1}) - f(x_n)| &= f(x_n) - f(x_1) \\ &\leq f(b) - f(a). \end{aligned}\]

Es besteht nun folgender Satz, bei dem $\psi(x)$ und $T(x)$ durchaus nicht die spezielle Bedeutung zu haben brauchen, die ihnen beim Primzahlproblem zukommt:

\textbf{Satz:} {\itshape Es sei $\psi(x)$ eine für alle $x \geq 1$ definierte reelle (stetige oder unstetige) Funktion von $x$. $\psi(x)$ sei so beschaffen, daß die aus ihr durch die Gleichung
\[T(x) = \sum\limits_{n=1}^{x} \psi\left(\frac{x}{n}\right)\]
für $x \geq 1$ entstehende Funktion folgende zwei Bedingungen erfüllt.\par}

{\itshape Erstens soll
\FA{160-2}\[T(x) = x \log x + bx + O(\omega(x)) \tag{2}\]
sein, wo $b$ eine Konstante ist, $\omega(x)$ eine Funktion von $x$, welche von einer gewissen Stelle $\xi$ an positiv ist, niemals abnimmt und so beschaffen ist, daß das Integral
\[\int\limits_{\xi}^{\infty} \frac{\omega(x)}{x^2}\, dx\]
konvergiert.\par}

{\itshape Zweitens soll $T(x)$ für jedes endliche $y > 1$ im Intervall $1 \leq x \leq y$ von beschränkter Schwankung sein.\par}

{\itshape Dann ist
\[\lim_{x=\infty} \frac{\psi(x)}{x} = 1.\]
\par}

\Pg{600}Vor dem Beweise will ich auf mehrere wichtige Spezialfälle dieses Satzes aufmerksam machen, deren jeder den Fall des Primzahlproblems noch in sich enthält.

Die erste Voraussetzung über $T(x)$ ist gewiß in folgenden Fällen erfüllt:
\[\begin{aligned} \omega(x) &= \log x, \\ \omega(x) &= x^{\Theta} \qquad (0 < \Theta < 1), \\ \omega(x) &= \frac{x}{\log^2 x}, \\ \omega(x) &= \frac{x}{\log^{1+\delta} x} \qquad (\delta > 0), \\ \omega(x) &= \frac{x}{\log x\, (\log \log x)^{1+\delta}} \qquad (\delta > 0) \end{aligned}\]
usw.

Die zweite Voraussetzung ist insbesondere in folgenden zwei Fällen erfüllt:

1. Wenn für $g \leq x < g + 1$ ($g \geq 1$ ganz) die Funktion $\psi(x)$ jedesmal konstant ist. In der Tat ist dann offenbar $T(x)$ auch jedesmal für $g \leq x < g + 1$ konstant.

2. Wenn für $x \geq 1$ mit wachsendem $x$ die Funktion $T(x)$ niemals abnimmt, also insbesondere, wenn dies von $\psi(x)$ gilt und $\psi(x) \geq 0$ ist.

\textbf{Beweis:} Ohne Beschränkung der Allgemeinheit darf $\xi = 1$ angenommen werden; sonst kann man ja auf der Strecke $(1 \cdots \xi)$ die Funktion $\omega(x)$ passend definieren.

Aus der vorausgesetzten Konvergenz von
\[\int\limits_{1}^{\infty} \frac{\omega(x)}{x^2}\, dx\]
und der Annahme, daß $\omega(x)$ mit wachsendem $x$ von Anfang ($x = 1$) an niemals abnimmt, folgt wegen
\[\begin{aligned} \int\limits_{x}^{2x} \frac{\omega(u)}{u^2}\, du &\geq \frac{\omega(x)}{4x^2} \cdot x \\ &= \frac{\omega(x)}{4x} \end{aligned}\]
\[\lim_{x=\infty} \frac{\omega(x)}{x} = 0,\]
also nach der Voraussetzung \FR{160-2}{(2)}
\[\lim_{x=\infty} \frac{T(x)}{x \log x} = 1.\]

\Pg{601}Es bezeichne $V(y)$ für $y > 1$ die obere Grenze der Schwankungssumme von $T(x)$ im Intervall $(1 \cdots y)$, für $y = 1$ den Wert $0$. Dann nimmt offenbar $V(y)$ mit wachsendem $y$ niemals ab. Es ist also entweder
\[\lim_{y=\infty} V(y)\]
vorhanden (endlich) oder
\[\lim_{y=\infty} V(y) = \infty.\]
Offenbar liegt der letztere Fall vor; denn es ist
\[V(y) \geq |T(y) - T(1)|\]
und
\[\lim_{y=\infty} T(y) = \infty.\]

Ich definiere für alle $x \geq 1$ die Funktion $z = z(x)$ als die Hälfte der oberen Grenze der Werte $y$, für welche
\[V(y) \leq \log x\]
ist. Offenbar nimmt $z = z(x)$ mit wachsendem $x$ niemals ab und wächst mit $x$ ins Unendliche. Es ist ferner
\[\begin{aligned} V(\sqrt{x}) &\geq |T(\sqrt{x}) - T(1)| \\ &\sim \frac{1}{2} \sqrt{x} \log x, \end{aligned}\]
also von einer gewissen Stelle an
\[V(\sqrt{x}) > \log x,\]
folglich wegen
\[V(z) \leq \log x\]
für alle hinreichend großen $x$
\[z < \sqrt{x}.\]

$x$ sei gleich so groß ($x > \alpha$) gewählt, daß
\[1 < z < \sqrt{x},\]
also
\[x > \frac{x}{z} > \sqrt{x}\]
ist.

Aus
\[T(x) = \sum\limits_{n=1}^{x} \psi\left(\frac{x}{n}\right)\]
\Pg{602}ergibt sich nach dem zweiten Satz des \Go{\Here-s-152}{§~152}
\[\psi(x) = \sum\limits_{n=1}^{x} \mu(n)\, T\left(\frac{x}{n}\right),\]
also
\[\begin{aligned} \psi(x) &= \sum\limits_{n=1}^{\frac{x}{z}} \mu(n)\, T\left(\frac{x}{n}\right) + \sum\limits_{n=\frac{x}{z}+1}^{x} \mu(n)\, T\left(\frac{x}{n}\right) \\ &= \sum\nolimits_1 + \sum\nolimits_2. \end{aligned}\]

Hierin ist
\FA{160-3}\[\begin{aligned} \sum\nolimits_1 &= \sum\limits_{n=1}^{\frac{x}{z}} \mu(n) \left(\frac{x}{n} \log \frac{x}{n} + b \frac{x}{n}\right) + O \sum\limits_{n=1}^{\frac{x}{z}} \omega\left(\frac{x}{n}\right) \\ &= (x \log x + bx)\, g\left(\frac{x}{z}\right) - x f\left(\frac{x}{z}\right) + O \sum\limits_{n=1}^{\frac{x}{z}} \omega\left(\frac{x}{n}\right). \end{aligned} \tag{3}\]

Wegen
\[f(x) = -1 + o(1)\]
ist
\[g(x) = o\left(\frac{1}{\log x}\right);\]
denn wegen der Konvergenz von
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n) \log n}{n}\]
konvergiert
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n}\]
nach dem zweiten Satz des \Go{\Here-s-30}{§~30}; daher ist nach \Go{\Here-s-153}{§~153}
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n} = 0,\]
also für $x \geq 1$
\[\begin{aligned} g(x) &= -\sum\limits_{n=x+1}^{\infty} \frac{(1 + f(n)) - (1 + f(n-1))}{\log n} \\ &= -\sum\limits_{n=x+1}^{\infty} (1 + f(n)) \left(\frac{1}{\log n} - \frac{1}{\log(n+1)}\right) + \frac{1 + f(x)}{\log([x] + 1)} \end{aligned}\]
\Pg{603}
\[\begin{aligned}{}&= o\sum\limits_{n=x+1}^{\infty}\left(\frac{1}{\log n}-\frac{1}{\log(n+1)}\right)+o\left(\frac{1}{\log x}\right)\\ &= o\left(\frac{1}{\log x}\right). \end{aligned}\]

Da ferner $\omega\left(\frac{x}{u}\right)$ für $1\leq u\leq\frac{x}{z}$ positiv ist und mit wachsendem $u$ niemals zunimmt, liefert \FR{160-3}{(3)}
\[\sum\nolimits_1=(x\log x+bx)o\left(\frac{1}{\log\frac{x}{z}}\right)+x+xo(1)+O(\omega(x))+O\int\limits_{1}^{\frac{x}{z}}\omega\left(\frac{x}{u}\right)du,\]
also, da oben
\[\omega(x)=o(x)\]
festgestellt war,
\[\begin{aligned} \sum\nolimits_1 &= o\left(x\log x\frac{1}{\log(\sqrt{x})}\right)+x+o(x)+o(x)+O\left(x\int\limits_{z}^{x}\frac{\omega(v)}{v^2}\,dv\right)\\ &= x+o(x)+O\left(x\int\limits_{z}^{x}\frac{\omega(v)}{v^2}\,dv\right), \end{aligned}\]
folglich wegen
\[\begin{gathered} \lim\limits_{x=\infty}\int\limits_{z}^{x}\frac{\omega(v)}{v^2}\,dv=0\\ \sum\nolimits_1=x+o(x). \end{gathered}\]

Für $\sum_2$ konstatiere ich zunächst, daß aus
\[g(x)=o\left(\frac{1}{\log x}\right)\]
für $x\geq 1$ folgt:
\[\begin{aligned} M(x) &= \sum\limits_{n=1}^{x}n(g(n)-g(n-1))\\ &= \sum\limits_{n=1}^{x}g(n)(n-(n+1))+g(x)([x]+1)\\ &= \sum\limits_{n=2}^{x}o\left(\frac{1}{\log n}\right)+o\left(\frac{x}{\log x}\right)\\ &= o\sum\limits_{n=2}^{x}\frac{1}{\log n}+o\left(\frac{x}{\log x}\right)\\ &= o\left(\frac{x}{\log x}\right). \end{aligned}\]

\Pg{604}Daher ist
\[\begin{aligned} \sum\nolimits_2 &= \sum\limits_{n=\frac{x}{z}+1}^{x}(M(n)-M(n-1))\,T\left(\frac{x}{n}\right)\\ &= \sum\limits_{n=\frac{x}{z}+1}^{x-1}M(n)\left(T\left(\frac{x}{n}\right)-T\left(\frac{x}{n+1}\right)\right)-M\left(\frac{x}{z}\right)T\left(\frac{x}{\left[\frac{x}{z}\right]+1}\right)+M(x)\,T\left(\frac{x}{[x]}\right)\\ &= o\sum\limits_{n=\frac{x}{z}+1}^{x-1}\frac{n}{\log n}\left|T\left(\frac{x}{n}\right)-T\left(\frac{x}{n+1}\right)\right|+o\left(\frac{x}{\log x}\right)O\left(V\left(\frac{x}{\frac{x}{z}}\right)\right)+o\left(\frac{x}{\log x}\right)\\ &= o\left(\frac{x}{\log x}\sum\limits_{n=\frac{x}{z}+1}^{x-1}\left|T\left(\frac{x}{n}\right)-T\left(\frac{x}{n+1}\right)\right|\right)+o\left(\frac{x}{\log x}\,V(z)\right)+o\left(\frac{x}{\log x}\right)\\ &= o\left(\frac{x}{\log x}\,V(z)\right)+o\left(\frac{x}{\log x}\,V(z)\right)+o\left(\frac{x}{\log x}\right)\\ &= o\left(\frac{x}{\log x}\log x\right)+o\left(\frac{x}{\log x}\right)\\ &= o(x). \end{aligned}\]

Zusammengenommen ergibt sich
\[\begin{aligned} \psi(x) &= \sum\nolimits_1+\sum\nolimits_2\\ &= x+o(x), \end{aligned}\]
was zu beweisen war.

\setcounter{footnote}{0}\PaperStart{45}{44. Die Funktion Q(x).}
\PartTitle{Vierundvierzigstes Kapitel.}{Die Funktion $Q(x)$.}

\Sect{161}{§~161.\SourceMark{161}}{Identitäten und elementare Abschätzungen.}{§ 161. Identitäten und elementare Abschätzungen.}

Als Beispiel hatten wir schon in \Go{\Here-s-152}{§~152} bewiesen, daß für $x\geq 0$
\FA{161-1}\[Q(x)=\sum\limits_{n=1}^{\sqrt{x}}\mu(n)\left[\frac{x}{n^2}\right]\tag{1}\]
und infolgedessen
\FA{161-2}\[Q(x)=\frac{6}{\pi^2}x+O(\sqrt{x})\tag{2}\]
ist.

\Pg{605}Hinter der Relation \FR{161-1}{(1)} steckt eine Identität für Dirichletsche Reihen. Für $s>1$ ist, wenn $q$ die quadratfreien Zahlen durchläuft,
\[\begin{aligned} \sum\limits_{q}\frac{1}{q^s} &= \prod\limits_{p}\left(1+\frac{1}{p^s}\right)\\ &= \prod\limits_{p}\frac{1-\frac{1}{p^{2s}}}{1-\frac{1}{p^s}}\\ &= \frac{\zeta(s)}{\zeta(2s)}\\ &= \sum\limits_{n=1}^{\infty}\frac{1}{n^s}\sum\limits_{n=1}^{\infty}\frac{\mu(n)}{n^{2s}}. \end{aligned}\]

Hieraus liest man direkt für $x\geq 0$ ab:
\[\begin{aligned} Q(x) &= \sum\limits_{n^2m\leq x}\mu(n)\\ &= \sum\limits_{n=1}^{\sqrt{x}}\mu(n)\left[\frac{x}{n^2}\right] \end{aligned}\]
und übrigens auch:
\[\begin{aligned} Q(x) &= \sum\limits_{m=1}^{x}\sum\limits_{n=1}^{\sqrt{\frac{x}{m}}}\mu(n)\\ &= \sum\limits_{m=1}^{x}M\left(\sqrt{\frac{x}{m}}\right). \end{aligned}\]

Ebenso folgt aus
\[\begin{gathered} \zeta(s)=\zeta(2s)\sum\limits_{q}\frac{1}{q^s},\\ \sum\limits_{n=1}^{\infty}\frac{1}{n^s}=\sum\limits_{n=1}^{\infty}\frac{1}{n^{2s}}\sum\limits_{q}\frac{1}{q^s} \end{gathered}\]
für $x\geq 0$ die Identität
\[\begin{aligned} [x] &= \sum\limits_{n^2q\leq x}1\\ &= \sum\limits_{n=1}^{\sqrt{x}}\sum\limits_{q\leq\frac{x}{n^2}}1\\ &= \sum\limits_{n=1}^{\sqrt{x}}Q\left(\frac{x}{n^2}\right) \end{aligned}\]
\Pg{606}und übrigens auch
\[\begin{aligned} [x] &= \sum\limits_{q\leq x}\sum\limits_{n=1}^{\sqrt{\frac{x}{q}}}1\\ &= \sum\limits_{q\leq x}\left[\sqrt{\frac{x}{q}}\right]. \end{aligned}\]

Aus \FR{161-2}{(2)} folgt, wenn $Q_1(x)$ bzw. $Q_2(x)$ die Anzahl der quadratfreien Zahlen bis $x$ bezeichnet, für welche
\[\mu(n)=+1\]
bzw.
\[\mu(n)=-1\]
ist, d. h. für welche die Primfaktorenzahl gerade bzw. ungerade ist,
\[Q_1(x)+Q_2(x)\sim\frac{6}{\pi^2}x.\]
Da nun
\[\begin{aligned} Q_1(x)-Q_2(x) &= M(x)\\ &= o(x) \end{aligned}\]
ist, so ist
\[\begin{aligned} Q_1(x) &\sim \frac{3}{\pi^2}x,\\ Q_2(x) &\sim \frac{3}{\pi^2}x,\\ Q_1(x) &\sim Q_2(x), \end{aligned}\]
wie in \Go{\Here-s-150}{§~150} angekündigt war.

\Sect{162}{§~162.\SourceMark{162}}{Genauere Abschätzung von $Q(x)$ mit Hilfe von $M(x)=o(x)$.}{§ 162. Genauere Abschätzung von Q(x) mit Hilfe von M(x)=o(x).}

Ich will nun, und zwar, da es möglich ist, nur unter Benutzung von
\[M(x)=o(x),\]
beweisen:

\textbf{Satz:}
\[Q(x)=\frac{6}{\pi^2}x+o(\sqrt{x}).\]

\textbf{Beweis:} Es sei $x\geq 1$ und $\eta(x)$ der größte Wert von
\[\sqrt{\frac{|M(z)|}{z}}\]
für alle $z\geq\sqrt[4]{x}$. Ein solcher größter Wert existiert natürlich, da
\FA{162-1}\[\lim\limits_{z=\infty}\frac{|M(z)|}{z}=0\tag{1}\]
\Pg{607}ist und in jedem ganzzahligen Intervall $g \leq z < g + 1$ der Ausdruck
\[\frac{|M(z)|}{z}\]
in $g$ am größten ist. Wegen \FR{162-1}{(1)} ist
\[\lim_{x=\infty} \eta(x) = 0.\]
Es sei ferner
\[\delta(x) = \text{Max.}\left(\frac{1}{\sqrt[4]{x}},\ \eta(x)\right);\]
dann ist $\delta(x)$ positiv und
\[\lim_{x=\infty} \delta(x) = 0.\]

$x$ werde gleich so groß gewählt, daß $\delta < 1$ ist. Es ist
\FA{162-2}\[\begin{aligned} Q(x) &= \sum\limits_{n^2 m \leq x} \mu(n) \\ &= \sum\limits_{n=1}^{\delta\sqrt{x}} \mu(n) \sum\limits_{m=1}^{\frac{x}{n^2}} 1 + \sum\limits_{m=1}^{\frac{1}{\delta^2}} \sum\limits_{n=1}^{\sqrt{\frac{x}{m}}} \mu(n) - \sum\limits_{n=1}^{\delta\sqrt{x}} \mu(n) \sum\limits_{m=1}^{\frac{1}{\delta^2}} 1 \\ &= \sum\limits_{n=1}^{\delta\sqrt{x}} \mu(n)\left[\frac{x}{n^2}\right] + \sum\limits_{m=1}^{\frac{1}{\delta^2}} M\left(\sqrt{\frac{x}{m}}\right) - M(\delta\sqrt{x})\left[\frac{1}{\delta^2}\right]. \end{aligned} \tag{2}\]

Hierin ist
\[\begin{aligned} \sum\limits_{n=1}^{\delta\sqrt{x}} \mu(n)\left[\frac{x}{n^2}\right] &= \sum\limits_{n=1}^{\delta\sqrt{x}} \mu(n)\frac{x}{n^2} + O(\delta\sqrt{x}) \\ &= x\sum\limits_{n=1}^{\delta\sqrt{x}} \frac{\mu(n)}{n^2} + o(\sqrt{x}) \\ &= x\left(\frac{6}{\pi^2} - \sum\limits_{n=\delta\sqrt{x}+1}^{\infty} \frac{\mu(n)}{n^2}\right) + o(\sqrt{x}) \\ &= \frac{6}{\pi^2}x + o(\sqrt{x}) - x\sum\limits_{n=\delta\sqrt{x}+1}^{\infty} \frac{M(n) - M(n-1)}{n^2} \\ &= \frac{6}{\pi^2}x + o(\sqrt{x}) - x\sum\limits_{n=\delta\sqrt{x}+1}^{\infty} M(n)\left(\frac{1}{n^2} - \frac{1}{(n+1)^2}\right) + x\frac{M(\delta\sqrt{x})}{([\delta\sqrt{x}]+1)^2}. \end{aligned}\]
\Pg{608}Da in der Summe rechts wegen
\[\begin{aligned} n &> \delta\sqrt{x} \\ &\geq \sqrt[4]{x} \end{aligned}\]
der absolute Betrag des ersten Faktors
\[\begin{aligned} |M(n)| &= \left|\frac{M(n)}{n}\right| n \\ &\leq (\eta(x))^2 n \\ &\leq (\delta(x))^2 n \end{aligned}\]
ist und im letzten Einzelglied analog
\[\begin{aligned} |M(\delta\sqrt{x})| &\leq (\delta(x))^2 \delta\sqrt{x} \\ &= (\delta(x))^3 \sqrt{x} \end{aligned}\]
ist, so ergibt sich
\[\begin{aligned} \sum\limits_{n=1}^{\delta\sqrt{x}} \mu(n)\left[\frac{x}{n^2}\right] &= \frac{6}{\pi^2}x + o(\sqrt{x}) + O\left(\delta^2 x \sum\limits_{n=\delta\sqrt{x}+1}^{\infty} n \cdot \frac{1}{n^3}\right) + O\left(x\frac{\delta^3\sqrt{x}}{\delta^2 x}\right) \\ &= \frac{6}{\pi^2}x + o(\sqrt{x}) + O\left(\frac{\delta^2 x}{\delta\sqrt{x}}\right) + O(\delta\sqrt{x}) \\ &= \frac{6}{\pi^2}x + o(\sqrt{x}) + O(\delta\sqrt{x}) \\ &= \frac{6}{\pi^2}x + o(\sqrt{x}). \end{aligned}\]

Auch in
\[\sum\limits_{m=1}^{\frac{1}{\delta^2}} M\left(\sqrt{\frac{x}{m}}\right)\]
ist jedes auftretende Argument von $M$
\[\begin{aligned} \sqrt{\frac{x}{m}} &\geq \delta\sqrt{x} \\ &\geq \sqrt[4]{x}, \end{aligned}\]
also
\[\left|M\left(\sqrt{\frac{x}{m}}\right)\right| \leq (\delta(x))^2 \sqrt{\frac{x}{m}};\]
das gibt
\[\sum\limits_{m=1}^{\frac{1}{\delta^2}} M\left(\sqrt{\frac{x}{m}}\right) = O\left(\delta^2\sqrt{x} \sum\limits_{m=1}^{\frac{1}{\delta^2}} \frac{1}{\sqrt{m}}\right)\]
\Pg{609}
\[\begin{aligned}{}&= O\left(\delta^2\sqrt{x}\,\frac{1}{\delta}\right) \\ &= O(\delta\sqrt{x}) \\ &= o(\sqrt{x}). \end{aligned}\]

Endlich ist
\[\begin{aligned} M(\delta\sqrt{x})\left[\frac{1}{\delta^2}\right] &= O\left(\delta^3\sqrt{x}\,\frac{1}{\delta^2}\right) \\ &= O(\delta\sqrt{x}) \\ &= o(\sqrt{x}). \end{aligned}\]

Zusammengenommen ergibt sich also aus \FR{162-2}{(2)}
\[\begin{aligned} Q(x) &= \frac{6}{\pi^2}x + o(\sqrt{x}) + o(\sqrt{x}) + o(\sqrt{x}) \\ &= \frac{6}{\pi^2}x + o(\sqrt{x}). \end{aligned}\]

\OpenPart{part-12}{\Pg{610}Zwölfter Teil.}{Anwendung der Sätze über die Nullstellen der Zetafunktion.}{Zwölfter Teil. Anwendung der Sätze über die Nullstellen der Zetafunktion}

\setcounter{footnote}{0}\PaperStart{46}{45. Hilfssätze über 1/ζ(s).}
\PartTitle{Fünfundvierzigstes Kapitel.}{Hilfssätze über $\frac{1}{\zeta(s)}$.}

\Sect{163}{§~163.\SourceMark{163}}{Hilfssätze über $\frac{1}{\zeta(s)}$.}{§ 163. Hilfssätze über 1/ζ(s).}

\textbf{Satz:} {\itshape Es habe das positive $a$ die Bedeutung von \Go{\Here-s-79}{§§~79}--\Go{\Here-s-80}{80}: Für $t \geq t_0$ (wo $t_0 \geq 3$ ist), $\sigma \geq 1 - \frac{1}{a}\frac{1}{\log t}$ ist
\[\zeta(s) \neq 0.\]
Dann ist bei jedem positiven $b < \frac{1}{a}$ für $t \geq t_0$, $\sigma \geq 1 - \frac{b}{\log t}$
\[\left|\frac{1}{\zeta(s)}\right| < \log^{c_1} t.\]
\par}

Das folgt nicht etwa schon aus den früheren Resultaten; denn aus der in \Go{\Here-s-80}{§~80} nebenbei bewiesenen Relation
\[\log \zeta(s) = O(\log t \log\log t)\]
folgt nur
\[\begin{aligned} \frac{1}{\zeta(s)} &= O(t^{c \log\log t}) \\ &= O((\log t)^{c \log t}). \end{aligned}\]

\textbf{Beweis:} Es sei $b_1$ so gewählt, daß
\[b < b_1 < \frac{1}{a}\]
ist.

In die Formel des \Go{\Here-s-73}{§~73}
\[|\Re F(s)| \leq |\beta|\frac{r + \varrho}{r - \varrho} + 2A\frac{\varrho}{r - \varrho} \quad \text{für } |s - s_0| \leq \varrho < r\]
\Pg{611}setze ich
\[\begin{aligned} F(s) &= \log \zeta(s), \\ s_0 &= 1 + \frac{1}{\log t} + ti, \\ r &= \frac{1 + b_1}{\log t}, \\ \varrho &= \frac{1 + b}{\log t}. \end{aligned}\]
Für $t \geq t_1$, wo $t_1$ passend wählbar ist, gehören alle Punkte $u + vi$ des Kreises $|s - s_0| \leq r$ dem Gebiete
\[v \geq t_0,\ u \geq 1 - \frac{1}{a} \frac{1}{\log v}\]
an, und es ist ferner
\[\begin{aligned} |\beta| &= \left| \Re \log \zeta\left(1 + \frac{1}{\log t} + ti\right) \right| \\ &\leq \left| \log \zeta\left(1 + \frac{1}{\log t} + ti\right) \right| \\ &\leq \log \zeta\left(1 + \frac{1}{\log t}\right) \\ &< \log (c_2 \log t) \\ &< c_3 \log \log t \end{aligned}\]
und, da nach \Go{\Here-s-80}{§~80} für $\sigma \geq 1 - \frac{1}{a} \frac{1}{\log t}$
\[\zeta(s) = O(\log t),\]
d. h. für $t \geq 3$, $\sigma \geq 1 - \frac{1}{a} \frac{1}{\log t}$
\[\begin{aligned} \Re \log \zeta(s) &= \log |\zeta(s)| \\ &< c_4 \log \log t \end{aligned}\]
ist,
\[\begin{aligned} A &< c_4 \log \log \left(t + \frac{1 + b_1}{\log t}\right) \\ &< c_5 \log \log t. \end{aligned}\]
Daher ist für $|s - s_0| \leq \varrho$
\[\begin{aligned} |\Re \log \zeta(s)| &< c_3 \log \log t \frac{\frac{2 + b + b_1}{\log t}}{\frac{b_1 - b}{\log t}} + 2 c_5 \log \log t \frac{\frac{1 + b}{\log t}}{\frac{b_1 - b}{\log t}} \\ &= c_6 \log \log t, \end{aligned}\]
also speziell für $s = \sigma + ti$, $t \geq t_1$, $1 - \frac{b}{\log t} \leq \sigma \leq 1 + \frac{1}{\log t}$
\[|\Re \log \zeta(s)| < c_6 \log \log t.\]
\Pg{612}Für $t \geq t_1$, $\sigma \geq 1 + \frac{1}{\log t}$ ist
\[\begin{aligned} |\Re \log \zeta(s)| &\leq |\log \zeta(s)| \\ &\leq \log \zeta\left(1 + \frac{1}{\log t}\right) \\ &< c_3 \log \log t. \end{aligned}\]
Daher ist für $t \geq t_1$, $\sigma \geq 1 - \frac{b}{\log t}$
\[|\Re \log \zeta(s)| < c_7 \log \log t,\]
folglich für $t \geq t_0$, $\sigma \geq 1 - \frac{b}{\log t}$
\[\begin{aligned} |\Re \log \zeta(s)| &< c_1 \log \log t, \\ \left| \log |\zeta(s)| \right| &< c_1 \log \log t, \\ \log |\zeta(s)| &> - c_1 \log \log t, \\ |\zeta(s)| &> \frac{1}{\log^{c_1} t}, \\ \frac{1}{|\zeta(s)|} &< \log^{c_1} t. \end{aligned}\]

\setcounter{footnote}{0}\PaperStart{47}{46. Anwendungen auf M(x), g(x), f(x).}
\PartTitle{Sechsundvierzigstes Kapitel.}{Anwendungen auf $M(x)$, $g(x)$, $f(x)$.}

\Sect{164}{§~164.\SourceMark{164}}{Anwendungen auf $M(x)$, $g(x)$, $f(x)$.}{§ 164. Anwendungen auf M(x), g(x), f(x).}

Die Anwendung des Cauchyschen Satzes ergibt also wie in \Go{\Here-s-81}{§~81}, da in
\FA{164-1}\[\left| \frac{1}{\zeta(s)} \right| < \log^{c_1} t \tag{1}\]
der Wert des Exponenten ganz unerheblich ist und nur die Konstante $b$ des Gebietes $t \geq t_0$, $\sigma \geq 1 - \frac{b}{\log t}$, in dem \FR{164-1}{(1)} gilt, wesentlich ist, für alle
\[\alpha < \sqrt{b},\]
\Pg{613}d. h. für alle
\[\alpha < \frac{1}{\sqrt{a}}\]
die Relation
\FA{164-2}\[M(x) = O\left(x e^{-\alpha \sqrt{\log x}}\right); \tag{2}\]
da nämlich $s = 1$ eine reguläre Stelle ist, tritt das damalige Glied $x$ hier nicht auf.

Hierin kann z. B. $\alpha$ die Konstante $\frac{1}{5}$ bedeuten.

Aus \FR{164-2}{(2)} folgt für dieselben $\alpha < \frac{1}{\sqrt{a}}$
\[g(x) = O\left(e^{-\alpha \sqrt{\log x}}\right)\]
und
\[f(x) = - 1 + O\left(e^{-\alpha \sqrt{\log x}}\right).\]
In der Tat kann (analog zu \Go{\Here-s-158}{§~158}) aus \FR{164-2}{(2)} auf die Konvergenz von
\[\sum\limits_{n=2}^{\infty} \frac{\mu(n) \log^q n}{n^{1+ti}} \qquad (q \gtreqless 0,\ t \gtreqless 0)\]
nunmehr mit der Restabschätzung
\[\sum\limits_{n=x+1}^{\infty} \frac{\mu(n) \log^q n}{n^{1+ti}} = O\left(e^{-\alpha \sqrt{\log x}}\right)\]
geschlossen werden; denn für das damalige
\[M_q(x) = \sum\limits_{n=2}^{x} \mu(n) \log^q n\]
ergibt sich nunmehr, falls bei gegebenem positivem $\alpha < \frac{1}{\sqrt{a}}$ die Zahlen $\alpha_1$ und $\alpha_2 < \alpha_1$ zwischen $\alpha$ und $\frac{1}{\sqrt{a}}$ gewählt werden,
\[\begin{aligned} M_q(x) &= O \sum\limits_{n=2}^{x} n e^{-\alpha_1 \sqrt{\log n}} \frac{\log^{q-1} n}{n} + O\left(x \log^q x e^{-\alpha_1 \sqrt{\log x}}\right) \\ &= O\left(x e^{-\alpha_1 \sqrt{\log x}} \sum\limits_{n=2}^{x} \frac{\log^{q-1} n}{n}\right) + O\left(x e^{-\alpha_2 \sqrt{\log x}}\right) \\ &= O\left(x e^{-\alpha_2 \sqrt{\log x}}\right) \end{aligned}\]
und hieraus \Pg{614}
\[\begin{aligned} \sum\limits_{n=x+1}^{\infty} \frac{\mu(n) \log^q n}{n^{1+ti}} &= O \sum\limits_{n=x+1}^{\infty} \frac{1}{n} e^{-\alpha_2 \sqrt{\log n}} + O\left(e^{-\alpha_2 \sqrt{\log x}}\right) \\ &= O \sum\limits_{n=x+1}^{\infty} \frac{1}{n} e^{-\alpha \sqrt{\log n}} \frac{1}{\log^2 n} + O\left(e^{-\alpha_2 \sqrt{\log x}}\right) \\ &= O\left(e^{-\alpha \sqrt{\log x}} \sum\limits_{n=x+1}^{\infty} \frac{1}{n} \frac{1}{\log^2 n}\right) + O\left(e^{-\alpha_2 \sqrt{\log x}}\right) \\ &= O\left(e^{-\alpha \sqrt{\log x}}\right). \end{aligned}\]

\setcounter{footnote}{0}\PaperStart{48}{47. Weitere Sätze über 1/ζ(s).}
\PartTitle{Siebenundvierzigstes Kapitel.}{Weitere Sätze über $\frac{1}{\zeta(s)}$.}

\Sect{165}{§~165.\SourceMark{165}}{Weitere Sätze über $\frac{1}{\zeta(s)}$.}{§ 165. Weitere Sätze über 1/ζ(s).}

Der Satz des \Go{\Here-s-163}{§~163} ohne nähere Angabe von $c_1$ genügte für die vorliegenden Zwecke. Es erscheint aber doch von Interesse, insbesondere die obere Abschätzung von
\[\frac{1}{|\zeta(1 + ti)|}\]
so genau auszuführen, als es die vorliegenden Mittel gestatten. In \Go{\Here-s-65}{§~65} hatte sich
\[\frac{1}{\zeta(1 + ti)} = O(\log^5 t),\]
allerbestens
\[\frac{1}{\zeta(1 + ti)} = O(\log^{U-1} t)\]
ergeben, was ich jetzt erheblich verschärfen werde, durch den

\textbf{Satz:} {\itshape Es ist
\[\frac{1}{\zeta(1 + ti)} = O(\log t \, \log \log t).\]
\par}

\textbf{Beweis:} In
\[|\Re F(s)| \leq |\beta| \frac{r + \varrho}{r - \varrho} + 2 A \frac{\varrho}{r - \varrho}\]
setze ich \Pg{615}
\[\begin{aligned} F(s) &= \log \zeta(s), \\ s_0 &= 1 + \frac{1}{\log t \, \log\log t} + ti, \\ r &= \frac{1}{2a \log t} + \frac{1}{\log t \, \log\log t}, \\ \varrho &= \frac{1}{\log t \, \log\log t}. \end{aligned}\]
Für $t \geq t_1$ gehören alle Punkte $u + vi$ des Kreises $|s - s_0| \leq r$ dem Gebiet
\[v \geq t_0, \quad u \geq 1 - \frac{1}{a} \frac{1}{\log v},\]
wie erforderlich, an. Ferner ist
\[\begin{aligned} |\beta| &\leq \left| \log \zeta (1 + \frac{1}{\log t \, \log\log t} + ti) \right| \\ &\leq \log \zeta \left( 1 + \frac{1}{\log t \, \log\log t} \right) \\ &< \log (c_8 \log t \, \log\log t) \\ &= \log\log t + \log\log\log t + c_9 \end{aligned}\]
und, da für $\sigma \geq 1 - \frac{1}{a} \frac{1}{\log t}$
\[\zeta(s) = O(\log t),\]
also für $t \geq 3$, $\sigma \geq 1 - \frac{1}{a} \frac{1}{\log t}$
\[\Re \log \zeta(s) < \log\log t + c_{10}\]
ist,
\[\begin{aligned} A &< \log\log \left( t + \frac{1}{2a \log t} + \frac{1}{\log t \, \log\log t} \right) + c_{10} \\ &< \log\log t + c_{11}. \end{aligned}\]

Daher ist für $t \geq t_1$ im Kreise $|s - s_0| \leq \varrho$, also speziell im Punkte $s = 1 + ti$
\[\begin{aligned} |\Re \log \zeta(s)| &< (\log\log t + \log\log\log t + c_9) \frac{\frac{1}{2a} + \frac{2}{\log\log t}}{\frac{1}{2a}} \\ &\qquad + 2 (\log\log t + c_{11}) \frac{\frac{1}{\log\log t}}{\frac{1}{2a}} \\ &< \log\log t + \log\log\log t + c_{12}, \end{aligned}\]
\Pg{616}
\[\begin{aligned} \Re \log \zeta(1 + ti) &= \log |\zeta(1 + ti)| \\ &> - \log\log t - \log\log\log t - c_{12}, \\ |\zeta(1 + ti)| &> \frac{1}{c_{13} \log t \log\log t}, \\ \frac{1}{\zeta(1 + ti)} &= O(\log t \log\log t). \end{aligned}\]

Dies stellt im Verein mit
\[\zeta(1 + ti) = O(\log t)\]
die genaueste bekannte Abschätzung der Zetafunktion auf der Geraden $\sigma = 1$ nach oben und unten dar.

\OpenPart{part-13}{\Pg{617}Dreizehnter Teil.}{Die Funktion $\lambda(n)$.}{Dreizehnter Teil. Die Funktion λ(n)}

\setcounter{footnote}{0}\PaperStart{49}{48. Identitäten.}
\PartTitle{Achtundvierzigstes Kapitel.}{Identitäten.}

\Sect{166}{§~166.\SourceMark{166}}{Identitäten.}{§ 166. Identitäten.}

Ich will für $\lambda(n)$ nicht sukzessive die ganze Tragweite der einzelnen Methoden rekapitulieren, sondern nur die ersten arithmetischen Eigenschaften angeben und dann gleich mit Hilfe einer Identität zwischen $\lambda(n)$ und $\mu(n)$ den schärfsten Satz über
\[L(x) = \sum\limits_{n=1}^{x} \lambda(n)\]
beweisen, welcher
\[L(x) = O\left( x e^{-\alpha \sqrt{\log x}} \right)\]
lautet.

$\lambda(n)$ genügt nach seiner Definition (vgl. \Go{\Here-s-150}{§~150}) für jedes Wertepaar $a$, $b$ der Gleichung
\[\lambda(ab) = \lambda(a) \lambda(b),\]
was bei $\mu(n)$ nicht zutrifft.

Die \Example{37}erzeugende Funktion zu $\lambda(n)$ ist die für $s > 1$ konvergente\footnote{Damit soll hier, wie stets, nicht gesagt sein, daß 1 die genaue Konvergenzgrenze ist. Zu entscheiden, welches der genaue Konvergenzbereich dieser und der entsprechenden zu $\mu(n)$ gehörigen Reihe ist, ist eines der wichtigsten ungelösten Probleme der Primzahltheorie.} Dirichletsche Reihe
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n^s} &= \prod\limits_{p} \left( 1 - \frac{1}{p^s} + \frac{1}{p^{2s}} - \cdots \right) \\ &= \prod\limits_{p} \frac{1}{1 + \frac{1}{p^s}} \end{aligned}\]
\Pg{618}
\[\begin{aligned}{}&= \prod\limits_{p} \frac{1 - \frac{1}{p^s}}{1 - \frac{1}{p^{2s}}} \\ &= \frac{\zeta(2s)}{\zeta(s)}. \end{aligned}\]

Dies zeigt
\[\lim\limits_{s=1} \sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n^s} = 0;\]
die Reihe
\[\sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n}\]
ist also entweder divergent oder $0$.

Weiter ist für $s > 1$
\[\begin{aligned} -\sum\limits_{n=1}^{\infty} \frac{\lambda(n) \log n}{n^s} &= - \frac{\zeta(2s) \, \zeta'(s)}{\zeta^2(s)} + \frac{2 \zeta'(2s)}{\zeta(s)}, \\ \lim\limits_{s=1} \sum\limits_{n=1}^{\infty} \frac{\lambda(n) \log n}{n^s} &= - \zeta(2) \\ &= - \frac{\pi^2}{6}, \end{aligned}\]
also
\[\sum\limits_{n=1}^{\infty} \frac{\lambda(n) \log n}{n}\]
entweder divergent oder $= - \frac{\pi^2}{6}$.

Die Identität
\[\begin{gathered} \sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n^s} \, \zeta(s) = \zeta(2s), \\ \sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n^s} \sum\limits_{n=1}^{\infty} \frac{1}{n^s} = \sum\limits_{n=1}^{\infty} \frac{1}{n^{2s}} \end{gathered}\]
liefert
\[\sum\limits_{m|n} \lambda(m) \left\{ \begin{array}{ll} = 1 & \text{für Quadrate,} \\ = 0 & \text{für Nichtquadrate} \end{array} \right.\]
und für alle $x \geq 0$ \Pg{619}
\[\begin{aligned} \sum\limits_{n=1}^{x} \lambda(n)\left[\frac{x}{n}\right] &= \sum\limits_{n=1}^{\sqrt{x}} 1 \\ &= [\sqrt{x}]. \end{aligned}\]

Die Identität
\FA{166-1}\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n^s} &= \frac{1}{\zeta(s)}\,\zeta(2s) \\ &= \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} \sum\limits_{n=1}^{\infty} \frac{1}{n^{2s}} \end{aligned} \tag{1}\]
liefert
\FA{166-2}\[\lambda(n) = \sum\limits_{m^2 \mid n} \mu\left(\frac{n}{m^2}\right), \tag{2}\]
wo also $m$ alle Zahlen durchläuft, deren Quadrat in $n$ aufgeht.

\FR{166-2}{(2)} kann man direkt so einsehen: Die Summe rechts hat in Wahrheit nur ein von Null verschiedenes Glied, nämlich das, welches dem größten quadratischen Teiler $m^2$ von $n$ entspricht. Für diesen ist aber, da $\frac{n}{m^2}$ quadratfrei ist,
\[\begin{aligned} \lambda(n) &= \lambda(m^2)\,\lambda\left(\frac{n}{m^2}\right) \\ &= \lambda(m^2)\,\mu\left(\frac{n}{m^2}\right) \\ &= \mu\left(\frac{n}{m^2}\right). \end{aligned}\]

Ferner ist nach \FR{166-1}{(1)} oder \FR{166-2}{(2)}
\[\begin{aligned} L(x) &= \sum\limits_{n=1}^{x} \lambda(n) \\ &= \sum\limits_{n=1}^{x} \sum\limits_{m^2 \mid n} \mu\left(\frac{n}{m^2}\right) \\ &= \sum\limits_{lm^2 \leq x} \mu(l), \end{aligned}\]
wo also $l$, $m$ alle Zahlenpaare durchlaufen, für welche $lm^2 \leq x$ ist. Daraus folgt weiter für $x \geq 0$
\[L(x) = \sum\limits_{m=1}^{\sqrt{x}} \sum\limits_{l=1}^{\frac{x}{m^2}} \mu(l)\]
\Pg{620}
\[\begin{aligned}{}&= \sum\limits_{m=1}^{\sqrt{x}} M\left(\frac{x}{m^2}\right) \\ &= \sum\limits_{n=1}^{\sqrt{x}} M\left(\frac{x}{n^2}\right), \end{aligned}\]
wo die Summe natürlich auch bis $n = \infty$ erstreckt werden kann.

\setcounter{footnote}{0}\PaperStart{50}{49. Abschätzungen von L(x) und Folgerungen.}
\PartTitle{Neunundvierzigstes Kapitel.}{Abschätzungen von $L(x)$ und Folgerungen.}

\Sect{167}{§~167.\SourceMark{167}}{Abschätzungen von $L(x)$ und Folgerungen.}{§ 167. Abschätzungen von L(x) und Folgerungen.}

Aus der für gewisse positive $\alpha$ in \Go{\Here-s-164}{§~164} bewiesenen Relation
\[M(x) = O\left(xe^{-\alpha\sqrt{\log x}}\right)\]
folgt
\[\begin{aligned} L(x) &= \sum\limits_{n=1}^{\sqrt{x}} M\left(\frac{x}{n^2}\right) \\ &= O\sum\limits_{n=1}^{\sqrt{x}} \frac{x}{n^2}\,e^{-\alpha\sqrt{\log x - 2\log n}} \\ &= O\left(x\sum\limits_{n=1}^{e^{\alpha\sqrt{\log x}}} \frac{1}{n^2}\,e^{-\alpha\sqrt{\log x - 2\log n}}\right) + O\left(x\sum\limits_{n=e^{\alpha\sqrt{\log x}}+1}^{\sqrt{x}} \frac{1}{n^2}\,e^{-\alpha\sqrt{\log x - 2\log n}}\right) \\ &= O\left(xe^{-\alpha\sqrt{\log x - 2\alpha\sqrt{\log x}}} \sum\limits_{n=1}^{e^{\alpha\sqrt{\log x}}} \frac{1}{n^2}\right) + O\left(x\sum\limits_{n=e^{\alpha\sqrt{\log x}}+1}^{\sqrt{x}} \frac{1}{n^2}\right) \\ &= O\left(xe^{-\alpha\sqrt{\log x - 2\alpha\sqrt{\log x}}}\right) + O\left(x\sum\limits_{n=e^{\alpha\sqrt{\log x}}+1}^{\infty} \frac{1}{n^2}\right) \\ &= O\left(xe^{-\alpha\sqrt{\log x}}\right) + O\left(xe^{-\alpha\sqrt{\log x}}\right) \\ &= O\left(xe^{-\alpha\sqrt{\log x}}\right). \end{aligned}\]

\Pg{621}Wenn $L_1(x)$ bzw. $L_2(x)$ die Anzahl der Zahlen $\leq x$ bezeichnet, für welche
\[\lambda(n) = 1\]
bzw.
\[\lambda(n) = -1\]
ist, ist daher
\[\begin{aligned} L_1(x) - L_2(x) &= L(x) \\ &= o(x), \end{aligned}\]
andererseits für $x \geq 0$
\[\begin{aligned} L_1(x) + L_2(x) &= [x] \\ &\sim x, \end{aligned}\]
folglich
\[\begin{aligned} L_1(x) &\sim \frac{1}{2}\,x, \\ L_2(x) &\sim \frac{1}{2}\,x, \\ L_1(x) &\sim L_2(x). \end{aligned}\]

Ferner folgt aus
\[L(x) = O\left(xe^{-\alpha\sqrt{\log x}}\right)\]
genau wie in \Go{\Here-s-164}{§~164} bei $\mu(n)$, daß für $q \gtreqless 0$, $t \gtreqless 0$
\[\sum\limits_{n=2}^{\infty} \frac{\lambda(n)\log^q n}{n^{1+ti}}\]
konvergiert und daß für alle $\alpha < \frac{1}{\sqrt{a}}$ (z. B. $\alpha = 0{,}2$)
\[\sum\limits_{n=x+1}^{\infty} \frac{\lambda(n)\log^q n}{n^{1+ti}} = O\left(e^{-\alpha\sqrt{\log x}}\right)\]
ist.

\OpenBook{book-4}{\Pg{623}VIERTES BUCH.}{DIE FUNKTION $\mu(n)$ UND DIE VERTEILUNG DER QUADRATFREIEN ZAHLEN IN EINER ARITHMETISCHEN PROGRESSION.}{VIERTES BUCH. DIE FUNKTION μ(n) UND DIE VERTEILUNG DER QUADRATFREIEN ZAHLEN IN EINER ARITHMETISCHEN PROGRESSION}

\OpenPart{part-14}{\Pg{625}Vierzehnter Teil.}{Historische Einleitung zum vierten Buch.}{Vierzehnter Teil. Historische Einleitung zum vierten Buch}

\setcounter{footnote}{0}\PaperStart{51}{50. Historische Einleitung zum vierten Buch.}
\PartTitle{Fünfzigstes Kapitel.}{Historische Einleitung zum vierten Buch.}

\Sect{168}{§~168.\SourceMark{168}}{Historische Einleitung zum vierten Buch.}{§ 168. Historische Einleitung zum vierten Buch.}

Herr Kluyver\footnote{\textbf{6; 7.}} wurde 1904 durch heuristische Überlegungen zu der Vermutung geführt, daß für jede arithmetische Progression $ky + l$
\FA{168-1}\[\sum\limits_{n \equiv l} \frac{\mu(n)}{n} \tag{1}\]
konvergiert. Die Konvergenz von \FR{168-1}{(1)} konnte ich\footnote{\textbf{18; 19.}} 1905 beweisen, zugleich mit der viel weittragenderen Relation
\FA{168-2}\[\sum\limits_{\substack{n = 1 \\ n \equiv l}}^{x} \mu(n) = O\left(x e^{-\sqrt[\gamma]{\log x}}\right); \tag{2}\]
ich werde hier sogar
\FA{168-3}\[\sum\limits_{\substack{n = 1 \\ n \equiv l}}^{x} \mu(n) = O\left(x e^{-\alpha \sqrt{\log x}}\right) \tag{3}\]
beweisen, wo noch obendrein die Konstante $\alpha$ von $k$ und $l$ unabhängig ist und z. B. $= \frac{1}{5}$ gewählt werden kann. Aus \FR{168-3}{(3)} oder schon \FR{168-2}{(2)} folgt natürlich (vgl. den entsprechenden Schluß in \Go{\Here-s-158}{§~158}), daß
\[\sum\limits_{\substack{n = 2 \\ n \equiv l}}^{\infty} \frac{\mu(n) \log^q n}{n^{1 + ti}}\]
für jedes reelle Wertepaar $q$, $t$ konvergiert.

Zugleich gelten diese Gesetze für $\lambda(n)$. Zur Abwechselung und auch, weil es in einem bestimmten Punkte vorteilhafter ist, will ich \Pg{626}in diesem vierten Buch alle jene Gesetze durch meine Methoden zunächst für $\lambda(n)$ beweisen und dann durch eine Identität auf $\mu(n)$ übertragen.

Ich mache gleich darauf aufmerksam, daß ich hier (im Gegensatz zum zweiten Buch, dessen Ergebnisse vielfach benutzt werden) auch den Fall behandeln muß, daß $k$ und $l$ einen größten gemeinsamen Teiler $d > 1$ haben. Nur, wenn $d$ einen quadratischen Faktor $> 1$ hat, wären die in Betracht kommenden Sätze über $\mu(n)$ wegen
\[\mu(ky + l) = 0\]
trivial.

Da für quadratfreies $d$ leicht bewiesen werden kann\footnote{Vgl. \Go{\Here-s-174}{§~174}.}, daß die Anzahl der quadratfreien Zahlen bis $x$ in der Progression $\sim cx$ ist, wo $c > 0$ ist, so läßt sich auch hier das Hauptergebnis
\[\sum\limits_{\substack{n = 1 \\ n \equiv l}}^{x} \mu(n) = o(x)\]
so interpretieren:

{\itshape Es gibt bis $x$ in der arithmetischen Progression $ky + l$, wo $(k, l)$ quadratfrei ist, asymptotisch ebensoviele quadratfreie Zahlen, die aus einer geraden, als solche, die aus einer ungeraden Anzahl von Primfaktoren bestehen.\par}

Es darf bei den folgenden Untersuchungen ohne Beschränkung der Allgemeinheit $1 \leq l \leq k$ angenommen werden.

\OpenPart{part-15}{\Pg{627}Fünfzehnter Teil.}{Über die Verteilung der Zeichen $\lambda(n)$ in der arithmetischen Reihe.}{Fünfzehnter Teil. Über die Verteilung der Zeichen λ(n) in der arithmetischen Reihe}

\setcounter{footnote}{0}\PaperStart{52}{51. Reduktion auf ein anderes Problem.}
\PartTitle{Einundfünfzigstes Kapitel.}{Reduktion auf ein anderes Problem.}

\Sect{169}{§~169.\SourceMark{169}}{Zurückführung von $d > 1$ auf $d = 1$.}{§ 169. Zurückführung von d > 1 auf d = 1.}

Das Ziel lautet
\[\sum\limits_{\substack{n = 1 \\ n \equiv l}}^{x} \lambda(n) = O\left(x e^{-\alpha \sqrt{\log x}}\right).\]
Das sei schon in allen Fällen bewiesen, wo
\[(k, l) = 1\]
ist.

Es sei nun ein Fall vorgelegt, wo
\[(k, l) = d > 1\]
ist, und
\[\begin{aligned} k &= d\mathfrak{k}, \\ l &= d\mathfrak{l} \end{aligned}\]
gesetzt. Dann ist für $s > 1$
\[\begin{aligned} \sum\limits_{n \equiv l} \frac{\lambda(n)}{n^s} &= \sum\limits_{y = 0}^{\infty} \frac{\lambda(ky + l)}{(ky + l)^s} \\ &= \frac{\lambda(d)}{d^s} \sum\limits_{y = 0}^{\infty} \frac{\lambda(\mathfrak{k}y + \mathfrak{l})}{(\mathfrak{k}y + \mathfrak{l})^s} \\ &= \frac{\lambda(d)}{d^s} \sum\limits_{n \equiv \mathfrak{l} \pmod{\mathfrak{k}}} \frac{\lambda(n)}{n^s}, \end{aligned}\]
\Pg{628}d. h. (wie auch direkt ersichtlich ist)
\[\sum\limits_{\substack{n = 1 \\ n \equiv l \pmod{k}}}^{x} \lambda(n) = \lambda(d) \sum\limits_{\substack{n = 1 \\ n \equiv \mathfrak{l} \pmod{\mathfrak{k}}}}^{\frac{x}{d}} \lambda(n),\]
woraus die behauptete Reduktion folgt:
\[\sum\limits_{\substack{n = 1 \\ n \equiv l \pmod{k}}}^{x} \lambda(n) = O\left(x e^{-\alpha \sqrt{\log x}}\right).\]

\Sect{170}{§~170.\SourceMark{170}}{Zurückführung auf eine andere Klasse von Summen.}{§ 170. Zurückführung auf eine andere Klasse von Summen.}

Ich darf also ohne Beschränkung der Allgemeinheit
\[(k, l) = 1\]
annehmen; dann ist offenbar, wenn
\[\sum\limits_{n = 1}^{\infty} \frac{\chi_{\varkappa}(n) \lambda(n)}{n^s} = K_{\varkappa}(s)\]
gesetzt wird,
\[\begin{gathered} \sum\limits_{n \equiv l} \frac{\lambda(n)}{n^s} = \frac{1}{h} \sum\limits_{\varkappa = 1}^{h} \frac{1}{\chi_{\varkappa}(l)} K_{\varkappa}(s), \\ \sum\limits_{\substack{n = 1 \\ n \equiv l}}^{x} \lambda(n) = \frac{1}{h} \sum\limits_{\varkappa = 1}^{h} \frac{1}{\chi_{\varkappa}(l)} \sum\limits_{n = 1}^{x} \chi_{\varkappa}(n) \lambda(n). \end{gathered}\]

Die Untersuchung reduziert sich also auf den Beweis der Relation
\[\sum\limits_{n = 1}^{x} \chi_{\varkappa}(n) \lambda(n) = O\left(x e^{-\alpha \sqrt{\log x}}\right)\]
für einen beliebigen\footnote{Für den Hauptcharakter ließe sich dies übrigens unschwer aus den Ergebnissen von Teil 13 elementar ableiten.} Charakter modulo $k$.

\setcounter{footnote}{0}\PaperStart{53}{52. Hilfssätze über die erzeugende Funktion und Beweis des Hauptsatzes.}
\PartTitle{\Pg{629}Zweiundfünfzigstes Kapitel.}{Hilfssätze über die erzeugende Funktion und Beweis des Hauptsatzes.}

\Sect{171}{§~171.\SourceMark{171}}{Hilfssätze.}{§ 171. Hilfssätze.}

Zur summatorischen Funktion
\[\sum\limits_{n=1}^{x} \chi_{\varkappa}(n)\lambda(n) = \sum\limits_{n=1}^{x} \chi(n)\lambda(n)\]
gehört als erzeugende, für $\sigma > 1$ konvergente Dirichletsche Reihe
\FA{171-1}\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{\chi(n)\lambda(n)}{n^s} &= \prod\limits_{p} \left(1 - \frac{\chi(p)}{p^s} + \frac{\chi(p^2)}{p^{2s}} - \cdots\right) \\ &= \prod\limits_{p} \frac{1}{1 + \frac{\chi(p)}{p^s}} \\ &= \prod\limits_{p} \frac{1 - \frac{\chi(p)}{p^s}}{1 - \frac{\chi(p^2)}{p^{2s}}} \\ &= \prod\limits_{p} \frac{1}{1 - \frac{\chi(p^2)}{p^{2s}}} \frac{1}{L_{\varkappa}(s)}, \end{aligned} \tag{1}\]
wo $L_{\varkappa}(s)$ die Funktion des zweiten Buches ist.

Wörtlich wie in \Go{\Here-s-163}{§~163} ergibt sich hier aus dem Resultat des \Go{\Here-s-131}{§~131}, daß für jedes $b < \frac{1}{a}$ im Gebiet $\sigma \geq 1 - \frac{b}{\log t}$
\[\frac{1}{L_{\varkappa}(s)} = O(\log^c t)\]
ist. Da für $\sigma > \frac{1}{2} + \delta$, $\delta > 0$
\[\prod\limits_{p} \frac{1}{1 - \frac{\chi(p^2)}{p^{2s}}} = O(1)\]
ist, erfüllt also die durch die erzeugende Dirichletsche Reihe \FR{171-1}{(1)} definierte und für $s = 1$ reguläre Funktion die Bedingungen, welchen in \Go{\Here-s-81}{§~81} die Funktion $\frac{\zeta'(s)}{\zeta(s)}$, in \Go{\Here-s-164}{§~164} die Funktion $\frac{1}{\zeta(s)}$ genügte.

\Sect{172}{\Pg{630}§~172.\SourceMark{172}}{Beweis des Satzes.}{§ 172. Beweis des Satzes.}

Daher ergibt die Anwendung des Cauchyschen Satzes wörtlich wie in \Go{\Here-s-81}{§§~81} und \Go{\Here-s-164}{164}
\[\sum\limits_{n=1}^{x} \chi(n)\lambda(n) = O\left(x e^{-\alpha\sqrt{\log x}}\right)\]
und damit nach dem Obigen für alle, auch gemeinteilige Wertepaare $k$, $l$ die angekündigte Relation
\[\sum\limits_{\substack{n=1 \\ n \equiv l}}^{x} \lambda(n) = O\left(x e^{-\alpha\sqrt{\log x}}\right),\]
also die Konvergenz von
\[\sum\limits_{\substack{n=2 \\ n \equiv l}}^{\infty} \frac{\lambda(n)\log^q n}{n^{1+ti}}\]
für alle reellen $q$, $t$ mit der Restabschätzung
\[\sum\limits_{\substack{n=x+1 \\ n \equiv l}}^{\infty} \frac{\lambda(n)\log^q n}{n^{1+ti}} = O\left(e^{-\alpha\sqrt{\log x}}\right).\]

Hierbei ist $\alpha$ eine beliebige Zahl $< \frac{1}{\sqrt{a}}$, also z. B.
\[\alpha = 0{,}2.\]

Da die Anzahl der Zahlen $ky + l \leq x$ offenbar
\[\frac{x}{k} + O(1) \sim \frac{x}{k}\]
ist, so läßt sich die u. a. gefundene Relation
\[\sum\limits_{\substack{n=1 \\ n \equiv l}}^{x} \lambda(n) = o(x)\]
auch so interpretieren:

{\itshape Es gibt bis $x$ in der arithmetischen Progression $ky + l$ asymptotisch ebensoviele Zahlen, die aus einer geraden, als solche, die aus einer ungeraden Anzahl von Primfaktoren bestehen.\par}

Hierbei sind mehrfache Primfaktoren mehrfach gezählt.

\OpenPart{part-16}{\Pg{631}Sechzehnter Teil.}{Über die Verteilung der Werte von $\mu(n)$ in der arithmetischen Reihe.}{Sechzehnter Teil. Über die Verteilung der Werte von μ(n) in der arithmetischen Reihe}

\setcounter{footnote}{0}\PaperStart{54}{53. Die Summe Σ μ(n) in der Progression.}
\PartTitle{Dreiundfünfzigstes Kapitel.}{Die Summe $\sum\limits_{n \leq x} \mu(n)$ in der Progression.}

\Sect{173}{§~173.\SourceMark{173}}{Die Summe $\sum\limits_{n \leq x} \mu(n)$ in der Progression.}{§ 173. Die Summe Σ μ(n) in der Progression.}

Es sei jetzt
\[(k, l) = d\]
entweder $= 1$ oder $> 1$, aber jedenfalls quadratfrei\footnote{Sonst wäre $\mu(ky + l)$ stets 0.}. Für $s > 1$ ist
\[\frac{1}{\zeta(s)} = \frac{1}{\zeta(2s)} \frac{\zeta(2s)}{\zeta(s)},\]
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} = \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^{2s}} \sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n^s};\]
daher ist
\[\mu(n) = \sum\limits_{m^2 | n} \mu(m)\lambda\left(\frac{n}{m^2}\right),\]
also
\[\begin{aligned} \sum\limits_{\substack{n=1 \\ n \equiv l}}^{x} \mu(n) &= \sum\limits_{\substack{n=1 \\ n \equiv l}}^{x} \sum\limits_{m^2 | n} \mu(m)\lambda\left(\frac{n}{m^2}\right) \\ &= \sum\limits_{\substack{m^2 g \leq x \\ m^2 g \equiv l}} \mu(m)\lambda(g) \\ &= \sum\limits_{m=1}^{\sqrt{x}} \mu(m) \sum\limits_{\substack{g=1 \\ m^2 g \equiv l}}^{\frac{x}{m^2}} \lambda(g). \end{aligned}\]
\Pg{632}Für solche $m$, bei denen
\[m^2 g \equiv l \pmod{k}\]
in $g$ unlösbar ist, ist eben die innere Summe Null. Für jedes feste $m$ ist also die innere Summe entweder 0 oder ein $L_v\left(\frac{x}{m^2}\right)$ oder die Summe mehrerer, wobei
\[L_v(x) = \sum\limits_{\substack{n=1 \\ n \equiv v}}^{x} \lambda(n)\]
ist und $v$ die zwischen 1 und $k$ gelegenen Wurzeln der Kongruenz
\[m^2 v \equiv l \pmod{k}\]
durchläuft. Genauer: Die innere Summe ist $\sum\limits_{v} L_v\left(\frac{x}{m^2}\right)$ oder 0, je nachdem
\[(m^2, k) | l\]
ist oder nicht. Auf alle Fälle gibt es eine Konstante $b$ derart, daß für alle $x \geq 1$ und alle $m \leq \sqrt{x}$ die innere Summe absolut genommen
\[\leq b \frac{x}{m^2} e^{-\alpha\sqrt{\log\frac{x}{m^2}}}\]
ist. Daher ist
\[\sum\limits_{\substack{n=1 \\ n \equiv l}}^{x} \mu(n) = O \sum\limits_{m=1}^{\sqrt{x}} \frac{x}{m^2} e^{-\alpha\sqrt{\log x - 2\log m}},\]
also nach der in \Go{\Here-s-167}{§~167} ausgeführten Rechnung
\[= O\left(x e^{-\alpha\sqrt{\log x}}\right).\]

Hierin kann $\alpha$ z. B. die Zahl $0{,}2$ bedeuten.

Also ist für reelle $q$, $t$
\[\sum\limits_{\substack{n=2 \\ n \equiv l}}^{\infty} \frac{\mu(n)\log^q n}{n^{1+ti}}\]
konvergent und für alle $\alpha < \frac{1}{\sqrt{a}}$
\[\sum\limits_{\substack{n=x+1 \\ n \equiv l}}^{\infty} \frac{\mu(n)\log^q n}{n^{1+ti}} = O\left(e^{-\alpha\sqrt{\log x}}\right).\]

\setcounter{footnote}{0}\PaperStart{55}{54. Die quadratfreien Zahlen der Progression.}
\PartTitle{\Pg{633}Vierundfünfzigstes Kapitel.}{Die quadratfreien Zahlen der Progression.}

\Sect{174}{§~174.\SourceMark{174}}{Hilfssatz über $Q(x; k, l)$.}{§ 174. Hilfssatz über Q(x; k, l).}

\textbf{Definition:} {\itshape Es bezeichne $Q(x; k, l)$ die Anzahl der quadratfreien Zahlen $\leq x$, welche $\equiv l \pmod{k}$ sind.\par}

Wenn
\[(k, l) = d\]
nicht quadratfrei ist, ist offenbar
\[Q(x; k, l) = 0.\]

Sonst gilt der

\textbf{Satz:} {\itshape Wenn $d$ quadratfrei ist, existiert
\[\lim\limits_{x=\infty} \frac{Q(x; k, l)}{x}\]
und ist positiv.\par}

\textbf{Beweis:} Wie immer darf $1 \leq l \leq k$ angenommen werden.

1. Es sei
\[d = 1,\]
d. h.
\[(k, l) = 1.\]
Es bezeichne $A(x; k, l, n)$ bei ganzzahligem positivem $n$ die Anzahl der Zahlen $y \geq 0$, für welche
\[ky + l \equiv 0 \pmod{n}\]
nebst
\[ky + l \leq x\]
ist, d. h. die Anzahl der positiven Multipla von $n$ bis $x$ in der Progression. Falls
\[(n, k) > 1\]
ist, ist identisch
\[A(x; k, l, n) = 0.\]
Falls
\[(n, k) = 1\]
ist, hat die Kongruenz modulo $n$ genau eine Wurzel; für alle $x \geq l$ ist also die Anzahl der Wurzeln im Intervall
\[0 \leq y \leq \frac{x - l}{k}\]
\Pg{634}entweder
\[\left[\frac{x - l + k}{nk}\right]\]
oder
\[\left[\frac{x - l + k}{nk}\right] + 1;\]
daher ist für alle $x > 0$
\[A(x; k, l, n) = \frac{x}{nk} + \Theta,\]
wo
\[-1 < \Theta = \Theta(x; k, l, n) < 2\]
ist.

Nun ist
\[\sum\limits_{m^2 | n} \mu(m) \left\{\begin{aligned}{}&= 1 \quad \text{für quadratfreies } n, \\ &= 0 \quad \text{für nicht quadratfreies } n, \end{aligned}\right.\]
also
\[\begin{aligned} Q(x; k, l) &= \sum\limits_{\substack{z=1 \\ z \equiv l}}^{x} \sum\limits_{m^2 | z} \mu(m) \\ &= \sum\limits_{m=1}^{\sqrt{x}} \mu(m) A(x; k, l, m^2) \\ &= \sideset{}{'}\sum\limits_{m=1}^{\sqrt{x}} \mu(m) \frac{x}{m^2 k} + O(\sqrt{x}), \end{aligned}\]
wo $m$ die zu $k$ teilerfremden Zahlen durchläuft, folglich
\[\begin{aligned} Q(x; k, l) &= \frac{x}{k} \sideset{}{'}\sum\limits_{m=1}^{\sqrt{x}} \frac{\mu(m)}{m^2} + O(\sqrt{x}) \\ &= \frac{x}{k} \left( \sideset{}{'}\sum\limits_{m=1}^{\infty} \frac{\mu(m)}{m^2} + O\left(\frac{1}{\sqrt{x}}\right) \right) + O(\sqrt{x}) \\ &= \frac{x}{k} \sideset{}{'}\prod\limits_{p} \left(1 - \frac{1}{p^2}\right) + O(\sqrt{x}) \\ &\sim \frac{x}{k} \prod\limits_{p} \left(1 - \frac{1}{p^2}\right) \frac{1}{\prod\limits_{p | k} \left(1 - \frac{1}{p^2}\right)} \\ &= \frac{6}{\pi^2} \frac{1}{k \prod\limits_{p | k} \left(1 - \frac{1}{p^2}\right)} x. \end{aligned}\]

\Pg{635}Es verdient bemerkt zu werden, daß dieser positive Grenzwert
\[\lim\limits_{x=\infty} \frac{Q(x; k, l)}{x} = \frac{6}{\pi^2} \frac{1}{k \prod\limits_{p | k} \left(1 - \frac{1}{p^2}\right)}\]
von $l$ unabhängig ist.

2. Es sei
\[\begin{aligned} (k, l) &= d \\ &> 1 \end{aligned}\]
und $d$ quadratfrei; es werde
\[\begin{aligned} k &= d\mathfrak{k}, \\ l &= d\mathfrak{l} \end{aligned}\]
gesetzt. Die quadratfreien Zahlen
\[ky + l \leq x\]
sind identisch mit den Zahlen $d(\mathfrak{k}y + \mathfrak{l})$, für welche $\mathfrak{k}y + \mathfrak{l}$ quadratfrei, $\leq \frac{x}{d}$ und zu $d$ teilerfremd ist.

Die Zahlen $\mathfrak{k}y + \mathfrak{l}$, welche zu $d$ teilerfremd sind, sind gewisse volle Restklassen modulo
\[\mathfrak{k}d = k;\]
denn, wenn $\delta$ irgend eine zu $d$ teilerfremde Zahl ist, ist
\[z \equiv \mathfrak{l} \pmod{\mathfrak{k}}\]
mit
\[z \equiv \delta \pmod{d}\]
entweder inkompatibel oder durch eine volle Restklasse modulo des kleinsten gemeinsamen Vielfachen von $\mathfrak{k}$ und $d$, d. h. durch eine oder mehrere volle Restklassen modulo $\mathfrak{k}d = k$ erfüllt. Es sei $\varrho$ die Anzahl der Restklassen modulo $k$, welche $\equiv \mathfrak{l} \pmod{\mathfrak{k}}$ und zu $d$ teilerfremd sind. Auf den Wert von $\varrho$ kommt es hier nicht an, wohl aber auf die Konstatierung, daß
\[\varrho > 0\]
ist. Es seien $p', p'', \cdots$ die etwaigen Primfaktoren von $d$, die nicht in $\mathfrak{k}$ vorkommen. Eine Zahl $\equiv \mathfrak{l} \pmod{\mathfrak{k}}$ ist zu $d$ dann und nur dann teilerfremd, wenn sie zu $p'p'' \cdots$ teilerfremd ist; denn ein Primfaktor von $d$, der $\mathfrak{k}$ teilt, geht wegen
\[(\mathfrak{k}, \mathfrak{l}) = 1\]
in keiner Zahl $\mathfrak{k}y + \mathfrak{l}$ auf. Da $\mathfrak{k}$ zu $p'p'' \cdots$ teilerfremd ist, sind die beiden Kongruenzen
\[z \equiv \mathfrak{l} \pmod{\mathfrak{k}}\]
\Pg{636}und
\[z \equiv 1 \pmod{p'p'' \cdots}\]
kompatibel, also $\varrho > 0$ bewiesen\footnote{Hierbei braucht $d$ nicht quadratfrei zu sein.}.

Wenn $l_1, \cdots, l_\varrho$ die $\varrho$ Restklassen bezeichnen, deren Zahlen $\equiv \mathfrak{l} \pmod{\mathfrak{k}}$ und zu $d$ teilerfremd sind, ist nun nach dem Obigen
\[Q(x; k, l) = \sum\limits_{\nu=1}^{\varrho} Q\left(\frac{x}{d}; k, l_\nu\right),\]
also wegen
\[(k, l_\nu) = 1\]
nach dem Ergebnis des ersten Falles
\[\begin{aligned} \lim\limits_{x=\infty} \frac{Q(x; k, l)}{x} &= \frac{6}{\pi^2} \frac{\varrho}{dk \prod\limits_{p | k} \left(1 - \frac{1}{p^2}\right)} \\ &> 0. \end{aligned}\]

Obgleich es auf den Wert von $\varrho$ nicht ankommt, möge er doch berechnet werden\footnote{Vgl. die vorige Anmerkung.}. $\varrho$ ist die Anzahl der Zahlen
\FA{174-1}\[\mathfrak{l}, \mathfrak{l} + \mathfrak{k}, \mathfrak{l} + 2\mathfrak{k}, \cdots, \mathfrak{l} + (d - 1)\mathfrak{k}, \tag{1}\]
welche zu $d$ teilerfremd sind; wenn $p', p'', \cdots$ die nicht in $\mathfrak{k}$ aufgehenden Primfaktoren von $d$ bezeichnen, ist also $\varrho$ die Anzahl der Zahlen \FR{174-1}{(1)}, welche zu
\[p'p'' \cdots = P\]
teilerfremd sind\footnote{Falls jeder Primfaktor von $d$ in $\mathfrak{k}$ aufgeht, ist natürlich $P = 1$ und $\varrho = d$.}. Nun stellt
\[0, 1, \cdots, d - 1\]
$\frac{d}{P}$ vollständige Restsysteme modulo $P$ dar; wegen
\[(\mathfrak{k}, P) = 1\]
stellt
\[0 \cdot \mathfrak{k}, 1 \cdot \mathfrak{k}, \cdots, (d - 1)\mathfrak{k}\]
ebenfalls $\frac{d}{P}$ solche Restsysteme dar, also die Reihe \FR{174-1}{(1)} ebenfalls Daher ist
\[\begin{aligned} \varrho &= \frac{d}{P} \varphi(P) \\ &= d \prod\limits_{p | P} \left(1 - \frac{1}{p}\right). \end{aligned}\]

\Sect{175}{\Pg{637}§~175.\SourceMark{175}}{Anwendung auf die Verteilung der Werte von $\mu(n)$ in der Progression.}{§ 175. Anwendung auf die Verteilung der Werte von μ(n) in der Progression.}

Es sei $(k, l)$ quadratfrei. Es bezeichne $M_1(x; k, l)$ bzw. $M_2(x; k, l)$ die Anzahl der quadratfreien Zahlen $\leq x$, welche $\equiv l \pmod{k}$ sind und welche aus einer geraden bzw. ungeraden Anzahl von Primfaktoren bestehen. Dann ist nach den Ergebnissen der beiden letzten Paragraphen
\[\begin{aligned} M_1(x; k, l) - M_2(x; k, l) &= \sum\limits_{\substack{n = 1 \\ n \equiv l}}^{x} \mu(n) \\ &= o(x), \\ M_1(x; k, l) + M_2(x; k, l) &= Q(x; k, l) \\ &\sim cx, \end{aligned}\]
wo
\[c > 0\]
ist, also
\[\begin{aligned} M_1(x; k, l) &\sim \frac{c}{2} x, \\ M_2(x; k, l) &\sim \frac{c}{2} x, \\ M_1(x; k, l) &\sim M_2(x; k, l), \end{aligned}\]
womit der am Schlusse des \Go{\Here-s-168}{§~168} ausgesprochene Satz bewiesen ist.

\OpenBook{book-5}{\Pg{639}FÜNFTES BUCH.}{ANDERE PRIMZAHLPROBLEME.}{FÜNFTES BUCH. ANDERE PRIMZAHLPROBLEME}

\OpenPart{part-17}{\Pg{641}Siebzehnter Teil.}{Historische Einleitung zum fünften Buch.}{Siebzehnter Teil. Historische Einleitung zum fünften Buch}

\setcounter{footnote}{0}\PaperStart{56}{55. Historische Einleitung zum fünften Buch.}
\PartTitle{Fünfundfünfzigstes Kapitel.}{Historische Einleitung zum fünften Buch.}

\Sect{176}{§~176.\SourceMark{176}}{Historische Einleitung zum fünften Buch.}{§ 176. Historische Einleitung zum fünften Buch.}

Die weiteren Primzahlprobleme, um welche es sich in diesem Buch handelt, sind keineswegs so beschaffen, daß ihre Lösung sich durch unmittelbare Anwendung der Ergebnisse und Methoden der ersten vier Bücher ergibt\footnote{Derartige Probleme ließen sich in beliebiger Menge stellen, z. B.: Die Anzahl der Zahlen $ky + l \leq x$ abzuschätzen, welche aus genau $\nu$ Primfaktoren zusammengesetzt sind, usw. usw.}. Vielmehr muß dazu eine Reihe weiterer Überlegungen allgemeiner Art hinzutreten, insbesondere in Bezug auf die bisher nur gelegentlich\footnote{Im \Go{\Here-s-64}{§~64} und im Kapitel 33.} vorgekommene Benutzung Dirichletscher Reihen, welche bei freier Bahn \Example{86}mehrdeutige Funktionen definieren. Nachdem einige typische Probleme durch die modifizierten Methoden erledigt sind, lassen sich leicht weitere Gruppen von Fragestellungen neu konstruieren und mühelos beantworten. In dieser Hinsicht will ich keine unnötigen Beispiele anhäufen; vielmehr beschränke ich mich fast ausschließlich darauf, in der Literatur vor mir ohne Lösung vorhanden gewesene Probleme (die untereinander noch ziemlich heterogener Art sind und die verschiedenen Typen daher gut repräsentieren) zu erledigen.

Im achtzehnten Teil beweise ich im Anschluß an eine meiner Publikationen\footnote{\Go{\Here-b-Landau-43}{\textbf{43.}}} aus dem Jahre 1909 die Richtigkeit einer schon 1900 von Herrn Lehmer\footnote{\Go{\Here-b-Lehmer-1}{\textbf{1.}}} ausgesprochenen Vermutung, wobei ich dessen Wortlaut etwas berichtigen mußte und wesentlich verschärfen konnte:

\Pg{642}{\itshape Es seien $\lambda$ verschiedene zu $k$ teilerfremde Restklassen gegeben: $ky + l_1, \cdots, ky + l_\lambda$. Es sei
\[\Theta(n) = 1 \quad \text{oder} \quad = 0,\]
je nachdem alle Primfaktoren von $n$ einer jener $\lambda$ Klassen angehören oder nicht; es sei $\nu(n)$ die Anzahl der verschiedenen Primfaktoren von $n$. Es werde
\[\varphi(k) = h\]
gesetzt. Dann existiert
\[\lim_{x = \infty} \frac{\sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n)}{\frac{x}{(\log x)^{1 - \frac{2\lambda}{h}}}}\]
und ist $> 0$.\par}

Den Anlaß zu dieser Fragestellung hatte Herrn Lehmer ein ganz spezieller Fall gegeben, in welchem die Theorie der quadratischen Formen schon auf elementarem Wege den Beweis lieferte. Es sei
\[k = 4,\ \lambda = 1,\ l_1 = 1.\]
Dann konnte Herr Lehmer aus der Theorie der quadratischen Formen\footnote{Er benutzte nämlich hier für ungerades $n > 1$ die Interpretation von
\[2^{\nu(n)} \Theta(n)\]
als Anzahl der Darstellungen von $n$ als Summe zweier teilerfremden Quadrate positiver Zahlen.} schließen, daß
\[\lim_{x = \infty} \frac{\sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n)}{x} = \frac{1}{\pi}\]
ist. Ebenso erledigte er die Fälle
\[k = 3,\ \lambda = 1,\ l_1 = 1\]
und
\[k = 6,\ \lambda = 1,\ l_1 = 1.\]

Übrigens waren bereits für
\[k = 4,\ \lambda = 1,\ l_1 = 3\]
meine transzendenten Methoden nötig; diesen Fall, wo Herr Lehmer
\[\lim_{x = \infty} \frac{\sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n)}{x} = \frac{2}{\pi}\]
\Pg{643}vermutet hatte, nebst den Fällen
\[k = 3,\ \lambda = 1,\ l_1 = 2\]
und
\[k = 6,\ \lambda = 1,\ l_1 = 5,\]
d. h. alle übrig gebliebenen Fälle, in denen $h = 2$, $\lambda = 1$ ist, hatte ich\footnote{\Go{\Here-b-Landau-17}{\textbf{17.}}} schon 1904 erledigt. Bei ihnen waren gewisse später eingeführte Hilfsmittel (Anwendung der Beziehungen zwischen $\Re F(s)$ und $|F(s)|$ im Sinne des \Go{\Here-s-73}{§~73} und Einführung mehrdeutiger Integranden) noch nicht nötig.

Ferner beweise ich, was auch in jener Arbeit\footnote{\Go{\Here-b-Landau-43}{\textbf{43.}}} vom Jahre 1909 steht, als unmittelbares Korollar aus den Hilfssätzen des vorigen Problems, daß unter den obigen Voraussetzungen
\[\lim_{x = \infty} \frac{\sum\limits_{n=1}^{x} \Theta(n)}{\frac{x}{(\log x)^{1 - \frac{\lambda}{h}}}}\]
existiert und $> 0$ ist. Dasselbe gilt, wenn statt $\Theta(n)$ eine folgendermaßen definierte Funktion gesetzt wird: $1$, wenn jeder Primfaktor von $n$ entweder einer der Formen $ky + l_1, \cdots, ky + l_\lambda$ angehört oder in $k$ aufgeht oder, soweit er nicht zu diesen beiden Kategorien gehört, in gerader Vielfachheit auftritt; $0$ für die übrigen $n$.

Insbesondere, wie ich\footnote{\Go{\Here-b-Landau-38}{\textbf{38.}} Dieser Fall ging etwas einfacher zu erledigen, da für $h = 2$ keine komplexen Charaktere vorhanden sind.} schon 1908 entwickelt hatte: Bekanntlich\footnote{Vgl. \Go{\Here-s-143}{§~143}.} ist $n$ in zwei Quadrate dann und nur dann zerlegbar, wenn jeder etwa vorhandene Primfaktor $4y + 3$ in gerader Vielfachheit auftritt.
\[\sum\limits_{n=1}^{x} \Theta(n)\]
im Sinne der letzten Definition von $\Theta(n)$ für $k = 4$, $\lambda = 1$, $l_1 = 1$ ist also die Anzahl der in zwei Quadrate zerlegbaren Zahlen bis $x$, und diese Anzahl ist daher nach dem angekündigten Satz
\[\sim b \frac{x}{\sqrt{\log x}},\]
wo
\[b > 0\]
\Pg{644}ist. Damit war eine Ergänzung zu einer altbekannten Tatsache aus der elementaren Zahlentheorie gegeben. Bekanntlich\footnote{Vgl. \Go{\Here-s-144}{§~144}.} ist jede Zahl in vier Quadrate zerlegbar; sogar in drei dann und nur dann, wenn sie nicht die Form $4^a(8y + 7)$ ($a \geq 0$, $y \geq 0$) hat; sogar in zwei dann und nur dann, wenn sie keinen Primfaktor $4y + 3$ in ungerader Potenz enthält; sogar in eines dann und nur dann, wenn sie ein Quadrat ist. Es bezeichne $A(x)$, $B(x)$, $C(x)$, $D(x)$ bzw. die Anzahl der in 1, 2, 3, 4 Quadrate zerlegbaren Zahlen $\leq x$. Dann ist offenbar für $x \geq 1$
\[\begin{aligned} A(x) &= [\sqrt{x}] \\ &\sim \sqrt{x}, \end{aligned}\]
ferner
\[\begin{aligned} D(x) &= [x] \\ &\sim x. \end{aligned}\]
Über $C(x)$ ist für $x \geq 7$ leicht entwickelbar:
\[[x] - C(x) = \left[\frac{x + 1}{8}\right] + \left[\frac{\frac{x}{4} + 1}{8}\right] + \left[\frac{\frac{x}{4^2} + 1}{8}\right] + \cdots + \left[\frac{\frac{x}{4^z} + 1}{8}\right],\]
wo
\[z = \left[\frac{\log x - \log 7}{\log 4}\right]\]
ist, also
\[\begin{aligned} x - C(x) &= \frac{x + 1}{8} + \frac{\frac{x}{4} + 1}{8} + \frac{\frac{x}{4^2} + 1}{8} + \cdots + \frac{\frac{x}{4^z} + 1}{8} + O(z) \\ &= \frac{1}{8}\left(x + \frac{x}{4} + \frac{x}{4^2} + \cdots + \frac{x}{4^z}\right) + O(z) \\ &= \frac{x}{8}\left(1 + \frac{1}{4} + \frac{1}{4^2} + \cdots \text{ad inf.}\right) + O\left(\frac{x}{4^z}\right) + O(z) \\ &= \frac{x}{6} + O(1) + O(\log x), \\ C(x) &\sim \frac{5}{6}\, x. \end{aligned}\]
Aber über $B(x)$ war eben noch kein asymptotischer Vergleich mit einer elementaren Funktion positiven Argumentes bekannt, ehe ich
\[B(x) \sim b \frac{x}{\sqrt{\log x}}\]
bewiesen hatte.

\Pg{645}Setzt man noch
\[\begin{aligned} \mathfrak{A}(x) &= A(x),\\ \mathfrak{B}(x) &= B(x) - A(x),\\ \mathfrak{C}(x) &= C(x) - B(x),\\ \mathfrak{D}(x) &= D(x) - C(x), \end{aligned}\]
d. h. versteht unter $\mathfrak{A}(x)$, $\mathfrak{B}(x)$, $\mathfrak{C}(x)$, $\mathfrak{D}(x)$ die Anzahl der Zahlen $\leq x$, zu deren Darstellung genau 1, 2, 3, 4 Quadrate erforderlich sind, so bedeutet dies
\[\begin{aligned} \mathfrak{A}(x) &\sim \sqrt{x},\\ \mathfrak{B}(x) &\sim b\frac{x}{\sqrt{\log x}},\\ \mathfrak{C}(x) &\sim \frac{5}{6}x,\\ \mathfrak{D}(x) &\sim \frac{1}{6}x. \end{aligned}\]

Im neunzehnten Teil beweise ich --- dem historischen Problem entsprechend unter Verzicht auf alles über den bloßen Konvergenzbeweis nebst Wertbestimmung hinausgehende --- im Anschluß an eine Arbeit von mir\footnote{\Go{\Here-b-Landau-33}{\textbf{33.}}} (1907) die Konvergenz

1. sämtlicher in dem berühmten fünfzehnten Kapitel des ersten Bandes von Eulers\footnote{\Go{\Here-b-Euler-2}{\textbf{2.}}} „Introductio in analysin infinitorum“ auftretenden Reihen, welche von der Verteilung der Primzahlen abhängen; es waren bis 1907 einige übrig geblieben, für die ich zuerst den Konvergenzbeweis erbracht habe, nachdem die anderen nicht durch allgemeine Konvergenzsätze erledigten von den Herren Mertens\footnote{\Go{\Here-b-Mertens-2}{\textbf{2.}}} (1874) und von Mangoldt\footnote{\textbf{4; 5.}} (1897) bewältigt waren;

2. sämtlicher bei Möbius\footnote{\Go{\Here-b-Mobius-1}{\textbf{1.}}} (1832) vorkommenden Reihen;

3. sämtlicher in einer Arbeit Cesàros\footnote{\Go{\Here-b-Cesaro-5}{\textbf{5.}}} (1885) auftretenden Reihen, bei denen das, was er als Konvergenzbeweis von
\[\sum\limits_{n=1}^{\infty} a_n\]
ausführte, durchweg nur der Existenzbeweis des Limes
\[\lim_{s=0} \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
war;

\Pg{646}4. einiger Reihen, welche Herr Kluyver\footnote{Vgl. meine Arbeit \Go{\Here-b-Landau-33}{\textbf{33,}} S. 145--153.} mir brieflich mit heuristischer Wertbestimmung vorgelegt hatte.

Wie gesagt, will ich auf diese meist klassischen Probleme nicht neue häufen.

In diesem neunzehnten Teil, in welchem ich von der komplexen Integration keinen Gebrauch mehr mache, sondern alle Ergebnisse aus früheren elementar herleite, schicke ich, um eine möglichst einheitliche Darstellung zu gewinnen, ein allgemeines Kapitel über Multiplikation Dirichletscher Reihen\footnote{So lautet auch der Titel meiner Arbeit \Go{\Here-b-Landau-33}{\textbf{33,}} in der die obigen Konvergenzbeweise zuerst geführt sind.} voraus.

Im zwanzigsten Teil gehe ich zu einer ganz anderen Art von Primzahlproblemen über. Tschebyschef\footnote{\Go{\Here-b-Tschebyschef-5}{\textbf{5.}}} hatte 1853 ohne Beweis den folgenden Wortlaut veröffentlicht:

„Si de la totalité des nombres premiers de la forme $4n + 3$, on retranche celle des nombres premiers de la forme $4n + 1$, et que l'on divise ensuite cette différence par la quantité $\frac{\sqrt{x}}{\log x}$, on trouvera plusieurs valeurs de $x$ telles, que ce quotient s'approchera de l'unité aussi près qu'on le voudra.“

In Formeln: Wenn $f(x)$ die Anzahl der Primzahlen $4n + 1 \leq x$, $g(x)$ die Anzahl der Primzahlen $4n + 3 \leq x$ ist, so gibt es nach Annahme von $\delta$ und $\xi$ ein $x = x(\xi, \delta) > \xi$ derart, daß
\[\left| \frac{g(x) - f(x)}{\frac{\sqrt{x}}{\log x}} - 1 \right| < \delta,\]
d. h.
\[1 - \delta < \frac{g(x) - f(x)}{\frac{\sqrt{x}}{\log x}} < 1 + \delta\]
ist.

Diese Behauptung liegt in ganz anderer Richtung wie die bisherigen Sätze über die Primzahlen in arithmetischen Progressionen, welche für den vorliegenden Fall in
\[g(x) - f(x) = O\left(x e^{-\alpha\sqrt{\log x}}\right)\]
gipfeln.

Für jene Behauptung existiert noch kein \textbf{elementarer} Beweis; Tschebyschefs Ankündigung, er habe einen solchen, scheint mir \Pg{647}umsomehr auf Irrtum zu beruhen, als für zwei andere Behauptungen\footnote{Wenn $\chi(p) = 0, 1, -1$ für $p = 2$, $p \equiv 1 \pmod{4}$, $p \equiv 3 \pmod{4}$ (d. h. $\chi(n)$ der Nicht-Hauptcharakter modulo 4) ist, so sei
\[1.\qquad \lim_{\delta = +0} \sum\limits_{p} \chi(p) e^{-p\delta} = -\infty,\]
\par\noindent 2. im Falle der Konvergenz von
\[\sum\limits_{p} \chi(p) f(p),\]
wo $f(x)$ monoton abnimmt,
\[\lim_{x = \infty} \sqrt{x} f(x) = 0.\]
}, welche er gleichzeitig als aus derselben Identität\footnote{Die Identität, auf die er anspielt, ist natürlich
\[\sum\limits_{n=1}^{x} \chi(n) \log n = \sum\limits_{p^m n \leq x} \chi(p^m) \log p\, \chi(n).\]
} fließend ausspricht, bis heute unter Benutzung aller Hilfsmittel kein Beweis (übrigens auch keine Widerlegung) vorhanden ist. Aber funktionentheoretisch ist der obige Tschebyschefsche Wortlaut schon zweimal bewiesen worden: Zuerst 1891 von Herrn Phragmén\footnote{\Go{\Here-b-Phragmen-1}{\textbf{1.}}}, zuzweit 1905 einfacher von mir\footnote{\Go{\Here-b-Landau-21}{\textbf{21.}}}.

Ich setze im zwanzigsten Teil meinen Beweis auseinander, der sich auf einen allgemeinen Satz\footnote{Derselbe ist in meiner Arbeit \Go{\Here-b-Landau-21}{\textbf{21}} zuerst bewiesen.} über Dirichletsche Reihen mit Koeffizienten $\geq 0$ gründet:

{\itshape Wenn die endliche Zahl $\alpha$ die Konvergenzabszisse einer Dirichletschen Reihe
\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
ist, deren Koeffizienten $\geq 0$ sind, so ist $\alpha$ ein singulärer Punkt der für $\sigma > \alpha$ durch die Reihe definierten analytischen Funktion.\par}

Die Tragweite dieses Satzes liegt darin, daß eine Dirichletsche Reihe gar keinen singulären Punkt auf ihrer Konvergenzgeraden zu haben braucht, wie z. B. die ganze Funktion
\[1 - \frac{1}{2^s} + \frac{1}{3^s} - \frac{1}{4^s} + \cdots = (1 - 2^{1-s})\zeta(s)\]
zeigt.

\Pg{648}Nachdem ich wegen der historischen Wichtigkeit den Phragménschen (von Tschebyschef vermuteten) Satz bewiesen haben werde, der sich auf das spezielle
\[k = 4\]
bezieht, mache ich einige Bemerkungen über den Fall des beliebigen $k$. Alsdann beweise ich mit derselben Methode über $\pi(x)$ eine Reihe von Sätzen ähnlicher Art („gewisse Ungleichungen gelten unendlich oft“), welche in unwesentlich geringerem Umfange zuerst, aber nicht so einfach von Herrn Schmidt\footnote{\Go{\Here-b-Schmidt-1}{\textbf{1.}}} bewiesen worden sind.

\OpenPart{part-18}{\Pg{649}Achtzehnter Teil.}{Über die Funktion $\sum\limits_{n=1}^{x} 2^{\nu(n)}\Theta(n)$.}{Achtzehnter Teil. Über die Funktion Σ 2ν(n)Θ(n)}

\setcounter{footnote}{0}\PaperStart{57}{56. Die erzeugende Dirichletsche Reihe und ihre analytischen Eigenschaften.}
\PartTitle{Sechsundfünfzigstes Kapitel.}{Die erzeugende Dirichletsche Reihe und ihre analytischen Eigenschaften.}

\Sect{177}{§~177.\SourceMark{177}}{Einführung der Dirichletschen Reihe $\mathfrak{F}(s)$.}{§ 177. Einführung der Dirichletschen Reihe F(s).}

Es bezeichne $\Theta(n)$ die Zahl 1 oder die Zahl 0, je nachdem jeder der $\nu(n)$ Primfaktoren von $n$ einer der $\lambda$ arithmetischen Progressionen
\[ky + l_1, \cdots, ky + l_\lambda\]
angehört oder nicht, wo $l_1, \cdots, l_\lambda$ gewisse verschiedene, im Intervall $(1 \cdots k)$ befindliche, zu $k$ teilerfremde Zahlen sind und $\lambda$ einen der Werte $1, 2, \cdots, h = \varphi(k)$ hat. Dabei ist unter $\Theta(1)$ der Wert 1 zu verstehen.

Es ist offenbar für $\sigma > 1$
\[\begin{aligned} \mathfrak{F}(s) &= \sum\limits_{n=1}^{\infty} \frac{2^{\nu(n)}\,\Theta(n)}{n^s} \\ &= \prod\limits_{q} \left(1 + \frac{2}{q^s} + \frac{2}{q^{2s}} + \cdots + \frac{2}{q^{ms}} + \cdots\right), \end{aligned}\]
wo $q$ alle Primfaktoren durchläuft, welche einer der $\lambda$ Progressionen angehören; für $\sigma > 1$ ist daher
\[\begin{aligned} \mathfrak{F}(s) &= \prod\limits_{q} \frac{1 + \frac{1}{q^s}}{1 - \frac{1}{q^s}} \\ &= \prod\limits_{v=1}^{\lambda} \prod\limits_{p \equiv l_v} \frac{1 + \frac{1}{p^s}}{1 - \frac{1}{p^s}}. \end{aligned}\]

\Sect{178}{\Pg{650}§~178.\SourceMark{178}}{Beziehung zu $L_\varkappa(s)$.}{§ 178. Beziehung zu Lϰ(s).}

Für jeden einzelnen solchen Faktor
\[\prod\limits_{p \equiv l} \frac{1 + \frac{1}{p^s}}{1 - \frac{1}{p^s}},\]
der also die erzeugende Funktion im Falle eines einzigen $l$ (d. h. $\lambda = 1$) liefert, ist
\[\begin{aligned} f(s) &= \prod\limits_{p \equiv l} \frac{1 + \frac{1}{p^s}}{1 - \frac{1}{p^s}} \\ &= \prod\limits_{p \equiv l} \frac{1}{\left(1 - \frac{1}{p^s}\right)^2} \prod\limits_{p \equiv l} \left(1 - \frac{1}{p^{2s}}\right) \end{aligned}\]
eine für $\sigma > 1$ reguläre und nicht verschwindende Funktion. Es werde $\log f(s)$ für $s > 1$ reell definiert. Dann ist, wenn $g_1(s), g_2(s), \cdots$ lauter in der Halbebene $\sigma > \frac{1}{2}$ absolut konvergente Dirichletsche Reihen bezeichnen,
\[\begin{aligned} \log f(s) &= -2 \sum\limits_{p \equiv l} \log\left(1 - \frac{1}{p^s}\right) + \sum\limits_{p \equiv l} \log\left(1 - \frac{1}{p^{2s}}\right) \\ &= 2 \sum\limits_{p \equiv l} \frac{1}{p^s} + g_1(s). \end{aligned}\]

Nun ist aber
\[\sum\limits_{p \equiv l} \frac{1}{p^s} = \frac{1}{h} \sum\limits_{\varkappa=1}^{h} \frac{1}{\chi_\varkappa(l)} \log L_\varkappa(s) + g_2(s);\]
also ist
\[\log f(s) = \frac{2}{h} \sum\limits_{\varkappa=1}^{h} \frac{1}{\chi_\varkappa(l)} \log L_\varkappa(s) + g_3(s),\]
folglich, wenn dies für $l = l_1, \cdots, l_\lambda$ angesetzt und summiert wird,
\[\begin{aligned} \log \mathfrak{F}(s) &= \frac{2}{h} \sum\limits_{v=1}^{\lambda} \sum\limits_{\varkappa=1}^{h} \frac{1}{\chi_\varkappa(l_v)} \log L_\varkappa(s) + g_4(s) \\ &= e_1 \log L_1(s) + \cdots + e_h \log L_h(s) + g_4(s), \end{aligned}\]
\Pg{651}wo $e_1, \cdots, e_h$ Konstanten sind und insbesondere
\[\begin{aligned} e_1 &= \frac{2}{h} \sum\limits_{v=1}^{\lambda} \frac{1}{\chi_1(l_v)} \\ &= \frac{2\lambda}{h} \end{aligned}\]
ist.

\Sect{179}{§~179.\SourceMark{179}}{Analytische Eigenschaften von $\mathfrak{F}(s)$.}{§ 179. Analytische Eigenschaften von F(s).}

Nach \Go{\Here-s-131}{§~131} ist bei passender Wahl eines $t_0 \geq 3$ und eines $a > 0$ für $t \geq t_0$, $\sigma \geq 1 - \frac{1}{a \log t}$
\[L_\varkappa(s) \neq 0.\]
Hieraus folgt gerade so, wie bei $\log \zeta(s)$ in \Go{\Here-s-163}{§~163} geschlossen wurde: Wenn
\[0 < b < \frac{1}{a}\]
ist, so ist für $t \geq t_0$, $\sigma \geq 1 - \frac{b}{\log t}$
\[|\Re \log L_\varkappa(s)| < c_1 \log\log t.\]
Es ergibt sich sogar
\[|\log L_\varkappa(s)| < c_2 \log\log t;\]
denn, wenn statt der dort angewendeten Formel aus \Go{\Here-s-73}{§~73}
\[|\Re F(s)| \leq |\beta| \frac{r + \varrho}{r - \varrho} + 2A \frac{\varrho}{r - \varrho}\]
die hier erforderliche andere Formel aus \Go{\Here-s-73}{§~73}
\[|F(s)| \leq |\gamma| + |\beta| \frac{r + \varrho}{r - \varrho} + 2A \frac{\varrho}{r - \varrho}\]
verwendet wird, so kommt eben das eine Glied
\[\begin{aligned} |\gamma| &= \left|\Im \log L_\varkappa\left(1 + \frac{1}{\log t} + ti\right)\right| \\ &\leq \left|\log L_\varkappa\left(1 + \frac{1}{\log t} + ti\right)\right| \\ &\leq \log \zeta\left(1 + \frac{1}{\log t}\right) \\ &= O(\log\log t) \end{aligned}\]
\Pg{652}hinzu. $c_2$ kann gleichmäßig für alle $\varkappa = 1, \cdots, h$ gewählt werden. Dann ist für $|t| \geq t_0$, $\sigma \geq 1 - \frac{b}{\log |t|}$, $\varkappa = 1, \cdots, h$
\[|\log L_\varkappa(s)| < c_2 \log\log |t|,\]
d. h., da bei passender Wahl von $t_0$ jenes Gebiet der Halbebene $\sigma > \frac{1}{2}$ angehört,
\[\begin{gathered} |\log \mathfrak{F}(s)| < c_3 \log\log |t|, \\ \Re \log \mathfrak{F}(s) < c_3 \log\log |t|, \\ |\mathfrak{F}(s)| < \log^{c_3} |t|. \end{gathered}\]

Da ich in dem vorliegenden Primzahlproblem nur das höchste Glied berechnen will, verkleinere ich $b$, indem ich es durch eine solche kleinere positive Zahl $b_0 < \frac{1}{2}$ ersetze, daß für
\[|t| \geq 3, \; \sigma \geq 1 - \frac{b_0}{\log |t|}\]
und für
\[\begin{gathered} |t| \leq 3, \; \sigma \geq 1 - \frac{b_0}{\log 3} = \vartheta \\ L_\varkappa(s) \neq 0 \end{gathered}\]
ist. Dann ist also bewiesen:

{\itshape Es gibt zwei positive Konstanten $b_0 < \frac{1}{2}$ und $c_4$ derart, daß in dem durch den Schnitt von $\vartheta$ bis 1 aufgetrennten Gebiete
\[\begin{aligned}{}&\sigma \geq 1 - \frac{b_0}{\log t} && \text{für } t \geq 3, \\ &\sigma \geq \vartheta = 1 - \frac{b_0}{\log 3} && \text{für } 3 \geq t \geq -3, \\ &\sigma \geq 1 - \frac{b_0}{\log(-t)} && \text{für } t \leq -3 \end{aligned}\]
$\mathfrak{F}(s)$ regulär ist und für
\[|t| \geq 3, \; \sigma \geq 1 - \frac{b_0}{\log |t|}\]
die Relation
\[|\mathfrak{F}(s)| < \log^{c_4} |t|\]
erfüllt.\par}

Wegen
\[\log \mathfrak{F}(s) = \frac{2\lambda}{h} \log L_1(s) + e_2 \log L_2(s) + \cdots + e_h \log L_h(s) + g_4(s)\]
ist $\mathfrak{F}(s)$ auch auf dem Schnitt, exkl. $s = 1$, regulär und am unteren Ufer gleich dem Werte am oberen Ufer mal
\[e^{\frac{2\lambda}{h} 2\pi i}.\]
\Pg{653}Im Punkte $s = 1$, also in dem ganzen Gebiet ohne Schnitt, ist
\[\log \mathfrak{F}(s) - \frac{2\lambda}{h} \log \frac{1}{s-1}\]
regulär. In der Umgebung von $s = 1$ gilt für die Funktion $\mathfrak{F}(s)$ die Entwicklung
\[\begin{aligned} \mathfrak{F}(s) &= \frac{1}{(s-1)^{\frac{2\lambda}{h}}} (A_0 + A_1(s-1) + A_2(s-1)^2 + \cdots) \\ &= \frac{1}{(s-1)^{\frac{2\lambda}{h}}} \mathfrak{P}(s-1), \end{aligned}\]
wo
\[A_0 \neq 0\]
ist.

\setcounter{footnote}{0}\PaperStart{58}{57. Beweis des Hauptsatzes.}
\PartTitle{Siebenundfünfzigstes Kapitel.}{Beweis des Hauptsatzes.}

\Sect{180}{§~180.\SourceMark{180}}{Die komplexe Integration.}{§ 180. Die komplexe Integration.}

Da nun
\[\sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n) \log \frac{x}{n} = \frac{1}{2\pi i} \int\limits_{2-x^2 i}^{2+x^2 i} \frac{x^s}{s^2} \mathfrak{F}(s)\, ds + O(1)\]
ist, so ergibt die bekannte Anwendung des Cauchyschen Satzes (vgl. \Go{\Here-s-81}{§~81}), bei der hier nur 1. das obere Ufer des Schnittes von $\vartheta$ bis $1 - \delta$ (wo $\delta$ positiv und hinreichend klein ist), 2. alsdann von $1 - \delta$ an der Kreis um $1$ als Mittelpunkt und mit $\delta$ als Radius im negativen Sinn bis $1 - \delta$, 3. schließlich das untere Ufer des Schnittes von $1 - \delta$ bis $\vartheta$ einzuschalten ist, nach den im \Go{\Here-s-179}{vorigen Paragraphen} zusammengestellten Eigenschaften von $\mathfrak{F}(s)$
\[-2\pi i \sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n) \log \frac{x}{n} = \int\limits_{\vartheta}^{\vartheta} \frac{x^s}{s^2} \mathfrak{F}(s)\, ds + O\left(x e^{-\alpha \sqrt{\log x}}\right),\]
wo $(\vartheta \cdots \vartheta)$ den oben angegebenen dreiteiligen Weg bezeichnet\footnote{Die Vorsichtsmaßregel des Kreises um $1$ ist im Fall $\frac{2\lambda}{h} < 1$, d. h. $\lambda < \frac{h}{2}$ unnötig. Alsdann darf ruhig am oberen Ufer von $\vartheta$ nach $1$ hinein integriert werden und dann am unteren Ufer zurück nach $\vartheta$.} und $\alpha$ eine positive Konstante ist.

\Pg{654}Nun gilt in der Umgebung von $s = 1$ die am Schluß des \Go{\Here-s-179}{vorigen Paragraphen} angegebene Entwicklung. Wenn $(s-1)^{\frac{2\lambda}{h}}$ für $s > 1$ reell gemeint ist, sind $A_0, A_1, \cdots$ reelle Koeffizienten. An beiden Ufern des Schnittes bedeutet dann $(s-1)^{\frac{2\lambda}{h}}$ je einen bestimmten Wert; die Amplituden sind $e^{\pm \frac{2\lambda}{h} \pi i}$. Für $\frac{\mathfrak{F}(s)}{s^2}$ ergibt sich an beiden Ufern mit dem betreffenden Wert von $(s-1)^{\frac{2\lambda}{h}}$
\[\frac{\mathfrak{F}(s)}{s^2} = \frac{1}{(s-1)^{\frac{2\lambda}{h}}} (A_0 + B_1(s-1) + B_2(s-1)^2 + \cdots).\]
Auf der Strecke $\vartheta \leq s \leq 1$ ist nun
\[\begin{gathered} |B_2(s-1)^2 + B_3(s-1)^3 + \cdots| \leq B(s-1)^2, \\ \left| x^s \frac{B_2(s-1)^2 + \cdots}{(s-1)^{\frac{2\lambda}{h}}} \right| \leq B x^s (1-s)^{2-\frac{2\lambda}{h}}, \end{gathered}\]
was in $s = 1$ hinein integriert werden kann und auf dem Wege hin und zurück den Beitrag
\[O \int\limits_{0}^{1} x^s (1-s)^{2-\frac{2\lambda}{h}}\, ds\]
liefert. Daher ergibt sich
\[\int\limits_{\vartheta}^{\vartheta} \frac{x^s}{s^2} \mathfrak{F}(s)\, ds = A_0 \int\limits_{\vartheta}^{\vartheta} \frac{x^s}{(s-1)^{\frac{2\lambda}{h}}}\, ds + B_1 \int\limits_{\vartheta}^{\vartheta} \frac{x^s}{(s-1)^{\frac{2\lambda}{h}-1}}\, ds + O \int\limits_{0}^{1} x^s (1-s)^{2-\frac{2\lambda}{h}}\, ds,\]
wo die beiden ersten Integrale rechts über den dreiteiligen Weg zu erstrecken sind.

Wenn
\[\frac{2\lambda}{h} = \eta\]
gesetzt wird, ist also, da
\[x^{\vartheta} = O\left(x e^{-\alpha \sqrt{\log x}}\right)\]
ist,
\FA{180-1}\[\left\{ \begin{aligned} -2\pi i \sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n) \log \frac{x}{n} = A_0 \int\limits_{0}^{0} \frac{x^s}{(s-1)^{\eta}}\, ds &+ B_1 \int\limits_{0}^{0} \frac{x^s}{(s-1)^{\eta-1}}\, ds \\ &+ O \int\limits_{0}^{1} x^s (1-s)^{2-\eta}\, ds + O\left(x e^{-\alpha \sqrt{\log x}}\right), \end{aligned} \right. \tag{1}\]
\Pg{655}wo die beiden ersten Integrale am oberen Ufer von $0$ bis $1 - \delta$, über den Kreis um $1$ im negativen Sinn bis $1 - \delta$ und dann am unteren Ufer bis $0$ zu erstrecken sind.

In Bezug auf $\eta$ unterscheide ich nun vier Fälle:
\[\begin{array}{ll} 1. & 0 < \eta < 1, \\ 2. & \eta = 1, \\ 3. & 1 < \eta < 2, \\ 4. & \eta = 2. \end{array}\]

1. Es sei
\[0 < \lambda < \frac{h}{2},\]
d. h.
\[0 < \eta < 1.\]
Dann können beide Integrale auch nach $1$ hinein erstreckt werden, und man hat einfacher
\[\begin{aligned}{}&-2\pi i \sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n) \log \frac{x}{n} = A_0 \left(e^{-\pi i \eta} - e^{\pi i \eta}\right) \int\limits_{0}^{1} \frac{x^s}{(1-s)^{\eta}}\, ds \\ &+ O \int\limits_{0}^{1} x^s (1-s)^{1-\eta}\, ds + O \int\limits_{0}^{1} x^s (1-s)^{2-\eta}\, ds + O\left(x e^{-\alpha \sqrt{\log x}}\right) \\ &= \gamma \int\limits_{0}^{1} \frac{x^s}{(1-s)^{\eta}}\, ds + O \int\limits_{0}^{1} x^s (1-s)^{1-\eta}\, ds + O\left(x e^{-\alpha \sqrt{\log x}}\right), \end{aligned}\]
wo
\[\gamma \neq 0\]
ist und $(1-s)^{\eta}$ den reellen Wert bezeichnet. Nun ist
\[\begin{aligned} \int\limits_{0}^{1} \frac{x^s}{(1-s)^{\eta}}\, ds &= \int\limits_{0}^{1} \frac{x^{1-u}}{u^{\eta}}\, du \\ &= x \int\limits_{0}^{1} e^{-u \log x} u^{-\eta}\, du \\ &= \frac{x}{(\log x)^{1-\eta}} \int\limits_{0}^{\log x} e^{-v} v^{-\eta}\, dv \\ &\sim \frac{x}{(\log x)^{1-\eta}} \Gamma(1-\eta) \end{aligned}\]
\Pg{656}und
\[\begin{aligned} O \int\limits_{0}^{1} x^s (1-s)^{1-\eta}\, ds &= O\left(x \int\limits_{0}^{1} e^{-u \log x} u^{1-\eta}\, du\right) \\ &= O\left(\frac{x}{(\log x)^{2-\eta}}\right), \end{aligned}\]
also
\FA{180-2}\[\lim\limits_{x=\infty} \frac{\sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n) \log \frac{x}{n}}{\frac{x}{(\log x)^{1-\eta}}} = b, \tag{2}\]
wo
\[\begin{aligned} b &= -\frac{\gamma}{2\pi i} \Gamma(1-\eta) \\ &\neq 0, \end{aligned}\]
also eo ipso --- ohne genauere Realitäts- oder Vorzeichendiskussion\footnote{Diese Diskussion ist natürlich sehr einfach.} ---
\[b > 0\]
ist.

Dasselbe Ergebnis \FR{180-2}{(2)} mit
\[b > 0\]
werde ich nun, ehe ich weiter schließe, in den drei anderen Fällen finden.

2. Es sei
\[\lambda = \frac{h}{2},\]
d. h.
\[\eta = 1.\]
Dann hat $\mathfrak{F}(s)$ einfach einen Pol erster Ordnung im Punkte $s = 1$, und der Weg von $0$ um $1$ und zurück liefert jedenfalls
\[-2\pi i b x\]
mit
\[b \neq 0\]
und daher \FR{180-2}{(2)} mit
\[b > 0.\]

3. Es sei
\[\frac{h}{2} < \lambda < h;\]
dann ist
\[1 < \eta < 2,\]
und in \FR{180-1}{(1)} kann wenigstens das zweite Integral in den Punkt $s = 1$ hinein erstreckt werden: \Pg{657}
\FA{180-3}\[\left\{\begin{aligned} -2\pi i\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)\log\frac{x}{n}=A_0\int\limits_0^0\frac{x^s}{(s-1)^{\eta}}ds+O\int\limits_0^1x^s(1-s)^{1-\eta}ds\\ +O\left(xe^{-\alpha\sqrt{\log x}}\right). \end{aligned}\right.\tag{3}\]

Durch partielle Integration ergibt sich
\[\begin{aligned} \int\frac{x^s}{(s-1)^{\eta}}ds&=-\frac{1}{\eta-1}\frac{x^s}{(s-1)^{\eta-1}}+\frac{1}{\eta-1}\log x\int\frac{x^s}{(s-1)^{\eta-1}}ds,\\ \int\limits_0^0\frac{x^s}{(s-1)^{\eta}}ds&=O(1)+\frac{1}{\eta-1}\log x\int\limits_0^0\frac{x^s}{(s-1)^{\eta-1}}ds\\ &=O(1)+\gamma_0\log x\int\limits_0^1\frac{x^s}{(1-s)^{\eta-1}}ds, \end{aligned}\]
wo
\[\gamma_0\neq 0\]
ist; wegen $0<\eta-1<1$ ist nach dem Falle 1.
\[\int\limits_0^1\frac{x^s}{(1-s)^{\eta-1}}ds\sim\frac{x}{(\log x)^{2-\eta}}\Gamma(2-\eta);\]
ferner ist nach dem Falle 1.
\[O\int\limits_0^1x^s(1-s)^{1-\eta}ds=O\left(\frac{x}{(\log x)^{2-\eta}}\right).\]
Aus \FR{180-3}{(3)} folgt also auch hier die Richtigkeit von \FR{180-2}{(2)} mit
\[b>0.\]

4. Es sei
\[\begin{aligned} \lambda&=h,\\ \eta&=2; \end{aligned}\]
dann ist $s=1$ ein Pol zweiter Ordnung von $\frac{\mathfrak{F}(s)}{s^2}$; aus
\[\frac{\mathfrak{F}(s)}{s^2}=\frac{A_0}{(s-1)^2}+\frac{B_1}{s-1}+\cdots\]
mit
\[A_0\neq 0\]
folgt
\[\begin{aligned} \frac{x^s\mathfrak{F}(s)}{s^2}&=(x+(s-1)x\log x+\cdots)\frac{\mathfrak{F}(s)}{s^2}\\ &=\frac{A_0x}{(s-1)^2}+\frac{A_0x\log x+B_1x}{s-1}+\cdots, \end{aligned}\]
\Pg{658}wo das Residuum
\[A_0x\log x+B_1x\]
ist. Daher ist hier
\[\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)\log\frac{x}{n}=A_0x\log x+B_1x+O\left(xe^{-\alpha\sqrt{\log x}}\right),\]
also
\[\begin{aligned} \lim\limits_{x=\infty}\frac{\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)\log\frac{x}{n}}{\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}}&=A_0\\ &=b, \end{aligned}\]
wo
\[b\neq 0,\]
d. h.
\[b>0\]
ist, wie in \FR{180-2}{(2)} gerade verlangt wird.

In jedem Fall haben wir also gefunden:
\FA{180-4}\[\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)\log\frac{x}{n}=b\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}+o\left(\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}\right),\tag{4}\]
wo
\[b>0\]
ist; anders geschrieben:
\[\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)\log\frac{x}{n}\sim b\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}.\]

\Sect{181}{§~181.\SourceMark{181}}{Übergang zur Endformel.}{§ 181. Übergang zur Endformel.}

Daraus folgt bei gegebenem konstanten $\delta>0$ weiter
\[\begin{aligned} \sum\limits_{n=1}^{x+\delta x}2^{\nu(n)}\Theta(n)\log\frac{x+\delta x}{n}&\sim b\frac{x+\delta x}{(\log(x+\delta x))^{1-\frac{2\lambda}{h}}}\\ &\sim b\frac{x+\delta x}{(\log x)^{1-\frac{2\lambda}{h}}}, \end{aligned}\]
\Pg{659}d. h.
\[\sum\limits_{n=1}^{x+\delta x}2^{\nu(n)}\Theta(n)\log\frac{x+\delta x}{n}=b\frac{x+\delta x}{(\log x)^{1-\frac{2\lambda}{h}}}+o\left(\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}\right),\]
also durch Subtraktion von \Go{\Here-s-180}{§~180}, \FR{180-4}{(4)}
\[\begin{gathered} \log(1+\delta)\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)+\sum\limits_{n=x+1}^{x+\delta x}2^{\nu(n)}\Theta(n)\log\frac{x+\delta x}{n}\\ =b\delta\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}+o\left(\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}\right). \end{gathered}\]
Wegen
\[\begin{aligned} 0&\leq\sum\limits_{n=x+1}^{x+\delta x}2^{\nu(n)}\Theta(n)\log\frac{x+\delta x}{n}\\ &\leq\log(1+\delta)\sum\limits_{n=x+1}^{x+\delta x}2^{\nu(n)}\Theta(n) \end{aligned}\]
folgt hieraus einerseits
\[\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)\leq b\frac{\delta}{\log(1+\delta)}\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}+o\left(\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}\right),\]
andererseits
\[\sum\limits_{n=1}^{x+\delta x}2^{\nu(n)}\Theta(n)\geq b\frac{\delta}{\log(1+\delta)}\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}+o\left(\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}\right),\]
also, wenn $\frac{x}{1+\delta}$ statt $x$ geschrieben wird,
\[\begin{aligned} \sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)&\geq b\frac{\delta}{\log(1+\delta)}\frac{\frac{x}{1+\delta}}{\left(\log\frac{x}{1+\delta}\right)^{1-\frac{2\lambda}{h}}}+o\left(\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}\right)\\ &=b\frac{\delta}{(1+\delta)\log(1+\delta)}\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}+o\left(\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}\right); \end{aligned}\]
daher ist erstens
\[\limsup\limits_{x=\infty}\frac{\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)}{\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}}\leq b\frac{\delta}{\log(1+\delta)},\]
\Pg{660}
\[\limsup\limits_{x=\infty}\frac{\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)}{\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}}\leq b,\]
zweitens
\[\begin{aligned} \liminf\limits_{x=\infty}\frac{\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)}{\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}}&\geq b\frac{\delta}{(1+\delta)\log(1+\delta)},\\ \liminf\limits_{x=\infty}\frac{\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)}{\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}}&\geq b \end{aligned}\]
und somit
\[\lim\limits_{x=\infty}\frac{\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)}{\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}}=b.\]

Der Wert der positiven Konstanten $b$ ist folgendermaßen zu bestimmen. Es besteht der

\textbf{Satz:} {\itshape Die Dirichletsche Reihe
\[F(s)=\sum\limits_{n=1}^{\infty}\frac{a_n}{n^s}\]
sei für $s>1$ konvergent, und es gebe ein $\eta>0$, so daß
\[\lim\limits_{x=\infty}\frac{\sum\limits_{n=1}^{x}a_n}{\frac{x}{(\log x)^{1-\eta}}}=b\]
existiert\footnote{Natürlich folgt hieraus die erste Voraussetzung.}. Dann ist für zu 1 abnehmendes $s$
\[\lim\limits_{s=1}(s-1)^{\eta}F(s)=b\Gamma(\eta).\]
\par}

Den Spezialfall $\eta=1$ hatten wir in \Go{\Here-s-31}{§~31}.

\Pg{661}\textbf{Beweis:} Wenn
\[\sum\limits_{n=1}^{x} a_n = S(x)\]
gesetzt wird, ist für $s > 1$
\[\begin{aligned} F(s) &= \sum\limits_{n=1}^{\infty} \frac{S(n) - S(n-1)}{n^s} \\ &= \sum\limits_{n=1}^{\infty} S(n) \left(\frac{1}{n^s} - \frac{1}{(n+1)^s}\right). \end{aligned}\]
Nun ist (sogar für alle komplexen\footnote{Hierfür wird die zu entwickelnde Relation \FR{181-1}{(1)} in \Go{\Here-s-198}{§~198} zur Anwendung kommen.} $s$)
\[\begin{aligned} \frac{1}{n^s} - \frac{1}{(n+1)^s} &= s \int\limits_{n}^{n+1} \frac{du}{u^{s+1}}, \\ \frac{1}{n^s} - \frac{1}{(n+1)^s} - \frac{s}{n^{s+1}} &= s \int\limits_{n}^{n+1} \left(\frac{1}{u^{s+1}} - \frac{1}{n^{s+1}}\right) du \\ &= s(s+1) \int\limits_{n}^{n+1} du \int\limits_{u}^{n} \frac{dv}{v^{s+2}}, \end{aligned}\]
also
\FA{181-1}\[\left| \frac{1}{n^s} - \frac{1}{(n+1)^s} - \frac{s}{n^{s+1}} \right| \leq |s| |s+1| \frac{1}{n^{\sigma+2}}. \tag{1}\]
Für $s > 1$ ist infolgedessen
\[\left| \frac{1}{n^s} - \frac{1}{(n+1)^s} - \frac{s}{n^{s+1}} \right| \leq \frac{s(s+1)}{n^3};\]
wenn für $s > 1$
\[\begin{aligned} F(s) - s \sum\limits_{n=1}^{\infty} \frac{S(n)}{n^{s+1}} &= \sum\limits_{n=1}^{\infty} S(n) \left(\frac{1}{n^s} - \frac{1}{(n+1)^s} - \frac{s}{n^{s+1}}\right) \\ &= G(s) \end{aligned}\]
gesetzt wird, ist daher
\[\begin{gathered} |G(s)| \leq s(s+1) \sum\limits_{n=1}^{\infty} \frac{|S(n)|}{n^3}, \\ \lim\limits_{s=1} (s-1)^{\eta} G(s) = 0, \end{gathered}\]
\Pg{662}d. h.
\FA{181-2}\[\lim\limits_{s=1} \left( (s-1)^{\eta} F(s) - (s-1)^{\eta} s \sum\limits_{n=1}^{\infty} \frac{S(n)}{n^{s+1}} \right) = 0. \tag{2}\]

Nach Voraussetzung ist
\[S(n) = b \frac{n}{(\log n)^{1-\eta}} + o\left(\frac{n}{(\log n)^{1-\eta}}\right),\]
also, wie leicht ersichtlich,
\[\sum\limits_{n=1}^{\infty} \frac{S(n)}{n^{s+1}} = b \sum\limits_{n=2}^{\infty} \frac{1}{n^s (\log n)^{1-\eta}} + H(s),\]
wo
\[\lim\limits_{s=1} \frac{H(s)}{\sum\limits_{n=2}^{\infty} \frac{1}{n^s (\log n)^{1-\eta}}} = 0\]
ist, d. h.
\FA{181-3}\[\lim\limits_{s=1} \frac{\sum\limits_{n=1}^{\infty} \frac{S(n)}{n^{s+1}}}{\sum\limits_{n=2}^{\infty} \frac{1}{n^s (\log n)^{1-\eta}}} = b. \tag{3}\]

Nun gibt es bei gegebenem $\eta$ ein festes ganzes $v$, so daß für $u \geq v$ die Funktion von $u > 1$
\[u^s (\log u)^{1-\eta}\]
beständig mit $u$ wächst, welches auch der Wert $s > 1$ sei; denn ihre Ableitung nach $u$, nämlich
\[s u^{s-1} (\log u)^{1-\eta} + (1-\eta) u^{s-1} (\log u)^{-\eta},\]
ist ($u$ überdies $> 1$ angenommen) positiv für
\[s \log u + 1 - \eta > 0,\]
also sicher für
\[\log u + 1 - \eta > 0.\]
Daher ist
\[\frac{1}{v^s (\log v)^{1-\eta}} + \int\limits_{v}^{\infty} \frac{du}{u^s (\log u)^{1-\eta}} > \sum\limits_{n=v}^{\infty} \frac{1}{n^s (\log n)^{1-\eta}} > \int\limits_{v}^{\infty} \frac{du}{u^s (\log u)^{1-\eta}},\]
folglich, wenn das Zeichen $\sim$ asymptotische Gleichheit für zu 1 abnehmendes $s$ bezeichnet, \Pg{663}
\[\begin{aligned} \sum\limits_{n=2}^{\infty} \frac{1}{n^s (\log n)^{1-\eta}} &\sim \sum\limits_{n=v}^{\infty} \frac{1}{n^s (\log n)^{1-\eta}} \\ &\sim \int\limits_{v}^{\infty} \frac{du}{u^s (\log u)^{1-\eta}} \\ &\sim \int\limits_{e}^{\infty} \frac{du}{u^s (\log u)^{1-\eta}} \\ &= \int\limits_{1}^{\infty} \frac{e^z dz}{e^{zs} z^{1-\eta}} \\ &= \int\limits_{1}^{\infty} e^{-z(s-1)} z^{\eta-1} dz \\ &= \frac{1}{(s-1)^{\eta}} \int\limits_{s-1}^{\infty} e^{-w} w^{\eta-1} dw, \\ (s-1)^{\eta} \sum\limits_{n=2}^{\infty} \frac{1}{n^s (\log n)^{1-\eta}} &\sim \int\limits_{s-1}^{\infty} e^{-w} w^{\eta-1} dw \\ &\sim \int\limits_{0}^{\infty} e^{-w} w^{\eta-1} dw \\ &= \Gamma(\eta). \end{aligned}\]

Daher ist wegen \FR{181-3}{(3)}
\[\begin{gathered} \lim\limits_{s=1} (s-1)^{\eta} \sum\limits_{n=1}^{\infty} \frac{S(n)}{n^{s+1}} = b\, \Gamma(\eta), \\ \lim\limits_{s=1} (s-1)^{\eta} s \sum\limits_{n=1}^{\infty} \frac{S(n)}{n^{s+1}} = b\, \Gamma(\eta), \end{gathered}\]
folglich nach \FR{181-2}{(2)}
\[\lim\limits_{s=1} (s-1)^{\eta} F(s) = b\, \Gamma(\eta),\]
wie behauptet.

Bei unserem Problem ist
\[\begin{aligned} \log \mathfrak{F}(s) = \frac{2\lambda}{h} \log \frac{1}{s-1} &+ \frac{2\lambda}{h} \log ((s-1) L_1(s)) \\ &+ e_2 \log L_2(s) + \cdots + e_h \log L_h(s) + g_4(s), \end{aligned}\]
\Pg{664}also
\[\begin{aligned} \lim\limits_{s=1} \left( \log \mathfrak{F}(s) - \frac{2\lambda}{h} \log \frac{1}{s-1} \right) = {} & \frac{2\lambda}{h} \lim\limits_{s=1} \log ((s-1) L_1(s)) \\ & + e_2 \log L_2(1) + \cdots + e_h \log L_h(1) + g_4(1), \end{aligned}\]
folglich
\[\lim\limits_{s=1} (s-1)^{\frac{2\lambda}{h}} \mathfrak{F}(s)\]
gleich $e$ hoch dem vorigen Ausdruck, demnach $b$ gleich dem Quotienten hiervon durch $\Gamma\left(\frac{2\lambda}{h}\right)$.

Wegen
\[L_1(s) = \prod\limits_{p | k} \left(1 - \frac{1}{p^s}\right) \zeta(s)\]
ist hierin noch
\[\begin{aligned} \lim\limits_{s=1} \log ((s-1) L_1(s)) &= \log \frac{h}{k} + \lim\limits_{s=1} \log ((s-1) \zeta(s)) \\ &= \log \frac{h}{k}. \end{aligned}\]

Übrigens läßt sich im Falle $\eta = 2$ (nicht aber im Falle\footnote{Dieser Fall ist sogar der allerinteressanteste unter denjenigen, für welche die transzendente Methode erforderlich ist.} $\eta = 1$, wo der Integrand in $s = 1$ auch nur einen Pol hat) das Ergebnis
\[\sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n) \sim b x \log x\]
auf ganz elementarem Wege erzielen.

Es ist im Falle $\eta = 2$ ($\lambda = h$)
\[\sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n) = \sideset{}{'}\sum\limits_{n=1}^{x} 2^{\nu(n)},\]
über alle zu $k$ teilerfremden $n \leq x$ erstreckt. Hier ist für $s > 1$
\[\mathfrak{F}(s) = \sideset{}{'}\prod\limits_{p} \frac{1}{\left(1 - \frac{1}{p^s}\right)^2} \sideset{}{'}\prod\limits_{p} \left(1 - \frac{1}{p^{2s}}\right),\]
wo $p$ alle nicht in $k$ aufgehenden Primzahlen durchläuft.

Wird zunächst
\[\zeta^2(s) = \prod\limits_{p} \frac{1}{\left(1 - \frac{1}{p^s}\right)^2}\]
\Pg{665}
\[\begin{aligned}{}&= \sum\limits_{n=1}^{\infty} \frac{1}{n^s} \cdot \sum\limits_{m=1}^{\infty} \frac{1}{m^s} \\ &= \sum\limits_{n=1}^{\infty} \frac{\tau(n)}{n^s} \end{aligned}\]
betrachtet, so ergibt sich bei wachsendem $x$ für die zugehörige summatorische Funktion
\[\begin{aligned} P(x) &= \sum\limits_{n=1}^{x} \tau(n) \\ &= \sum\limits_{nm \leq x} 1 \\ &= \sum\limits_{n=1}^{\sqrt{x}} \sum\limits_{m=1}^{\frac{x}{n}} 1 + \sum\limits_{m=1}^{\sqrt{x}} \sum\limits_{n=1}^{\frac{x}{m}} 1 - \sum\limits_{n=1}^{\sqrt{x}} 1 \cdot \sum\limits_{m=1}^{\sqrt{x}} 1 \\ &= \sum\limits_{n=1}^{\sqrt{x}} \left[\frac{x}{n}\right] + \sum\limits_{m=1}^{\sqrt{x}} \left[\frac{x}{m}\right] - [\sqrt{x}] \cdot [\sqrt{x}] \\ &= 2 \sum\limits_{n=1}^{\sqrt{x}} \left[\frac{x}{n}\right] - [\sqrt{x}]^2 \\ &= 2 \sum\limits_{n=1}^{\sqrt{x}} \frac{x}{n} + O \sum\limits_{n=1}^{\sqrt{x}} 1 - (\sqrt{x} + O(1))^2 \\ &= 2x \left(\frac{1}{2} \log x + C + O\left(\frac{1}{\sqrt{x}}\right)\right) + O(\sqrt{x}) - x \\ &= x \log x + (2C - 1) x + O(\sqrt{x}). \end{aligned}\]

Nun ist
\[\begin{aligned} \mathfrak{F}(s) &= \zeta^2(s) \sideset{}{'}\prod\limits_{p} \left(1 - \frac{1}{p^{2s}}\right) \prod\limits_{p | k} \left(1 - \frac{1}{p^s}\right)^2 \\ &= \zeta^2(s) \prod\limits_{p} \left(1 - \frac{1}{p^{2s}}\right) \prod\limits_{p | k} \frac{1 - \frac{1}{p^s}}{1 + \frac{1}{p^s}} \\ &= \zeta^2(s) \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^{2s}} \prod\limits_{p | k} \frac{1 - \frac{1}{p^s}}{1 + \frac{1}{p^s}}. \end{aligned}\]

Es ist für $s > 1$
\[\zeta^2(s) \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^{2s}} = \sum\limits_{n=1}^{\infty} \frac{c_n}{n^s}\]
\Pg{666}und die zur rechten Seite gehörige summatorische Funktion\footnote{Es wird über $\mu(n)$ nur die triviale Abschätzung $|\mu(n)| \leq 1$ benutzt.}
\[\begin{aligned} R(x) &= \sum\limits_{n=1}^{x} c_n \\ &= \sum\limits_{n=1}^{\sqrt{x}} \mu(n) P\left(\frac{x}{n^2}\right) \\ &= \sum\limits_{n=1}^{\sqrt{x}} \mu(n) \left(\frac{x}{n^2} \log \frac{x}{n^2} + (2C - 1) \frac{x}{n^2}\right) + O \sum\limits_{n=1}^{\sqrt{x}} \sqrt{\frac{x}{n^2}} \\ &= x \log x \sum\limits_{n=1}^{\sqrt{x}} \frac{\mu(n)}{n^2} - 2x \sum\limits_{n=1}^{\sqrt{x}} \frac{\mu(n) \log n}{n^2} + (2C - 1) x \sum\limits_{n=1}^{\sqrt{x}} \frac{\mu(n)}{n^2} + O\left(\sqrt{x} \sum\limits_{n=1}^{\sqrt{x}} \frac{1}{n}\right) \\ &= x \log x \left(\frac{6}{\pi^2} + O\left(\frac{1}{\sqrt{x}}\right)\right) - 2x \left(\sum\limits_{n=1}^{\infty} \frac{\mu(n) \log n}{n^2} + O\left(\frac{\log x}{\sqrt{x}}\right)\right) \\ &\qquad + (2C - 1) x \left(\frac{6}{\pi^2} + O\left(\frac{1}{\sqrt{x}}\right)\right) + O(\sqrt{x} \log x) \\ &= \frac{6}{\pi^2} x \log x + Ex + O(\sqrt{x} \log x). \end{aligned}\]

Aus
\[\mathfrak{F}(s) = \sum\limits_{n=1}^{\infty} \frac{c_n}{n^s} \sum\limits_{n=1}^{\infty} \frac{d_n}{n^s},\]
wo
\[\sum\limits_{n=1}^{\infty} \frac{d_n}{n^s} = \prod\limits_{p | k} \left(1 - \frac{2}{p^s} + \frac{2}{p^{2s}} - \frac{2}{p^{3s}} + \cdots\right)\]
eine für $s > 0$ absolut konvergente und nicht verschwindende Dirichletsche Reihe darstellt, folgt nun
\[\begin{aligned} \sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n) &= \sum\limits_{n=1}^{x} d_n R\left(\frac{x}{n}\right) \\ &= \sum\limits_{n=1}^{x} d_n \left(\frac{6}{\pi^2} \frac{x}{n} \log \frac{x}{n} + E \frac{x}{n}\right) + O \sum\limits_{n=1}^{x} |d_n| \sqrt{\frac{x}{n}} \log \frac{x}{n} \\ &= \left(\frac{6}{\pi^2} x \log x + Ex\right) \sum\limits_{n=1}^{x} \frac{d_n}{n} - \frac{6}{\pi^2} x \sum\limits_{n=1}^{x} \frac{d_n \log n}{n} + O\left(\sqrt{x} \log x \sum\limits_{n=1}^{x} \frac{|d_n|}{\sqrt{n}}\right), \end{aligned}\]
\Pg{667}also a fortiori
\[\begin{aligned} \sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n) &\sim \frac{6}{\pi^2} \sum\limits_{n=1}^{\infty} \frac{d_n}{n} x \log x \\ &= \frac{6}{\pi^2} \prod\limits_{p | k} \frac{1 - \frac{1}{p}}{1 + \frac{1}{p}} x \log x. \end{aligned}\]

\setcounter{footnote}{0}\PaperStart{59}{58. Erweiterung der Voraussetzungen.}
\PartTitle{Achtundfünfzigstes Kapitel.}{Erweiterung der Voraussetzungen.}

\Sect{182}{§~182.\SourceMark{182}}{Andere Definition von $\Theta(n)$.}{§ 182. Andere Definition von Θ(n).}

$\Theta(n)$ möge jetzt auch stets $1$ oder $0$ sein, aber $0$ nur dann, wenn $n$ mindestens einen solchen Primfaktor in ungerader Potenz enthält, welcher einer der $h - \lambda$ von $ky + l_1, \cdots, ky + l_\lambda$ verschiedenen teilerfremden Restklassen angehört. Wenn $l_{\lambda+1}, \cdots, l_h$ diese Restklassen repräsentieren, so ist die erzeugende Funktion offenbar
\[\begin{aligned}{}&\sum\limits_{n=1}^{\infty} \frac{2^{\nu(n)} \Theta(n)}{n^s} \\ &= \prod\limits_{v=1}^{\lambda} \prod\limits_{p \equiv l_v} \left(1 + \frac{2}{p^s} + \frac{2}{p^{2s}} + \cdots\right) \cdot \prod\limits_{p | k} \left(1 + \frac{2}{p^s} + \frac{2}{p^{2s}} + \cdots\right) \cdot \prod\limits_{v=\lambda+1}^{h} \prod\limits_{p \equiv l_v} \left(1 + \frac{2}{p^{2s}} + \frac{2}{p^{4s}} + \cdots\right) \\ &= \prod\limits_{v=1}^{\lambda} \prod\limits_{p \equiv l_v} \frac{1 + \frac{1}{p^s}}{1 - \frac{1}{p^s}} \cdot \prod\limits_{p | k} \frac{1 + \frac{1}{p^s}}{1 - \frac{1}{p^s}} \cdot \prod\limits_{v=\lambda+1}^{h} \prod\limits_{p \equiv l_v} \frac{1 + \frac{1}{p^{2s}}}{1 - \frac{1}{p^{2s}}}. \end{aligned}\]
Zu dem alten $\mathfrak{F}(s)$ tritt also nur ein Faktor hinzu, dessen Logarithmus eine für $s > \frac{1}{2}$ absolut konvergente Dirichletsche Reihe ist. Daher bleiben die analytischen Eigenschaften von $\mathfrak{F}(s)$ unverändert, ebenso die Endformel
\[\lim\limits_{x=\infty} \frac{\sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n)}{\frac{x}{(\log x)^{1 - \frac{2\lambda}{h}}}} > 0.\]
\Pg{668}Der Limes ist gleich dem alten Limes mal
\[\prod\limits_{p | k} \frac{1 + \frac{1}{p}}{1 - \frac{1}{p}} \prod\limits_{v=\lambda+1}^{h} \prod\limits_{p \equiv l_v} \frac{1 + \frac{1}{p^2}}{1 - \frac{1}{p^2}}.\]

\Sect{183}{§~183.\SourceMark{183}}{Analoge Behandlung der Summe $\sum\limits_{n=1}^{x} \Theta(n)$.}{§ 183. Analoge Behandlung der Summe Σ Θ(n).}

Ich mache über $\Theta(n)$ die Annahme, daß es entweder der ersten oder der zweiten obigen Definition entspricht. Dann gehört zu $\Theta(n)$ (an Stelle des früheren $2^{\nu(n)} \Theta(n)$) im ersten Fall die erzeugende Funktion
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{\Theta(n)}{n^s} &= \prod\limits_{v=1}^{\lambda} \prod\limits_{p \equiv l_v} \left(1 + \frac{1}{p^s} + \frac{1}{p^{2s}} + \cdots\right) \\ &= \prod\limits_{v=1}^{\lambda} \prod\limits_{p \equiv l_v} \frac{1}{1 - \frac{1}{p^s}} \\ &= \prod\limits_{v=1}^{\lambda} e^{\sum\limits_{p \equiv l_v} \frac{1}{p^s} + g_1(s)} \\ &= \prod\limits_{v=1}^{\lambda} e^{\frac{1}{h} \sum\limits_{\varkappa=1}^{h} \frac{1}{\chi_\varkappa(l_v)} \log L_\varkappa(s) + g_2(s)} \\ &= e^{e_1 \log L_1(s) + \cdots + e_h \log L_h(s) + g_3(s)}, \end{aligned}\]
wo jetzt gegen früher nur die Änderung vorliegt, daß
\[e_1 = \frac{\lambda}{h}\]
$\left(\text{nicht } \frac{2\lambda}{h}\right)$ ist. Im zweiten Fall tritt nur der Faktor
\[\prod\limits_{p | k} \left(1 + \frac{1}{p^s} + \frac{1}{p^{2s}} + \cdots\right) \prod\limits_{v=\lambda+1}^{h} \prod\limits_{p \equiv \lambda_v\Sic{35}} \left(1 + \frac{1}{p^{2s}} + \frac{1}{p^{4s}} + \cdots\right) = e^{g_4(s)}\]
hinzu, der nichts ändert.

Daher liefern die Untersuchungen der Kapitel 56--57
\[\lim\limits_{x=\infty} \frac{\sum\limits_{n=1}^{x} \Theta(n)}{\frac{x}{(\log x)^{1 - \frac{\lambda}{h}}}} > 0.\]

\Pg{669}Insbesondere für
\[k = 4,\ \lambda = 1,\ l_1 = 1\]
bei der zweiten Definition von $\Theta(n)$ ergibt sich für die in \Go{\Here-s-176}{§~176} erklärte Funktion $B(x)$
\[B(x) \sim b\,\frac{x}{\sqrt{\log x}},\]
wo $b$ nach \Go{\Here-s-181}{§~181} den Wert
\[b = \frac{1}{\Gamma\left(\frac{1}{2}\right)} \lim_{s=1} \left(\sqrt{s-1} \prod\limits_{p\equiv 1} \frac{1}{1-\frac{1}{p^s}}\, \frac{1}{1-\frac{1}{2^s}} \prod\limits_{p\equiv 3} \frac{1}{1-\frac{1}{p^{2s}}}\right)\]
hat, der sich noch so transformiert: Es ist für $s > 1$
\[\begin{aligned} \zeta(s) &= \frac{1}{1-\frac{1}{2^s}} \prod\limits_{p\equiv 1} \frac{1}{1-\frac{1}{p^s}} \prod\limits_{p\equiv 3} \frac{1}{1-\frac{1}{p^s}}, \\ L(s) &= \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s} \\ &= 1 - \frac{1}{3^s} + \frac{1}{5^s} - \frac{1}{7^s} + \cdots \\ &= \prod\limits_{p\equiv 1} \frac{1}{1-\frac{1}{p^s}} \prod\limits_{p\equiv 3} \frac{1}{1+\frac{1}{p^s}}, \\ \zeta(s)\,L(s) &= \frac{1}{1-\frac{1}{2^s}} \left(\prod\limits_{p\equiv 1} \frac{1}{1-\frac{1}{p^s}}\right)^2 \prod\limits_{p\equiv 3} \frac{1}{1-\frac{1}{p^{2s}}}, \\ \lim_{s=1}\,(s-1)\,\zeta(s)\,L(s) &= L(1) \\ &= \frac{\pi}{4}, \\ \frac{\sqrt{\pi}}{2} &= \lim_{s=1} \left(\sqrt{s-1} \prod\limits_{p\equiv 1} \frac{1}{1-\frac{1}{p^s}}\right) \sqrt{\frac{1}{\frac{1}{2}}} \sqrt{\prod\limits_{p\equiv 3} \frac{1}{1-\frac{1}{p^2}}}, \\ b &= \frac{1}{\sqrt{\pi}}\, \frac{\sqrt{\pi}}{2}\, \frac{1}{\sqrt{2}} \sqrt{\prod\limits_{p\equiv 3} \left(1-\frac{1}{p^2}\right)}\, \frac{1}{\frac{1}{2}} \prod\limits_{p\equiv 3} \frac{1}{1-\frac{1}{p^2}} \\ &= \frac{1}{\sqrt{2}} \sqrt{\prod\limits_{p\equiv 3} \frac{1}{1-\frac{1}{p^2}}}. \end{aligned}\]

\OpenPart{part-19}{\Pg{670}Neunzehnter Teil.}{Konvergenzbeweis einiger klassischer Reihen aus der Primzahltheorie.}{Neunzehnter Teil. Konvergenzbeweis einiger klassischer Reihen aus der Primzahltheorie}

\setcounter{footnote}{0}\PaperStart{60}{59. Hilfssatz über die Dirichletsche Multiplikation unendlicher Reihen.}
\PartTitle{Neunundfünfzigstes Kapitel.}{Hilfssatz über die \Example{26}Dirichletsche Multiplikation unendlicher Reihen.}

\Sect{184}{§~184.\SourceMark{184}}{Begriff der Dirichletschen Multiplikation.}{§ 184. Begriff der Dirichletschen Multiplikation.}

Es seien
\FA{184-1}\[\sum\limits_{n=1}^{\infty} \alpha_n \tag{1}\]
und
\FA{184-2}\[\sum\limits_{n=1}^{\infty} \beta_n \tag{2}\]
zwei konvergente Reihen. Wenn beide absolut konvergieren, so konvergiert bekanntlich die Reihe
\[\sum\limits_{n,\,m=1}^{\infty} \alpha_n \beta_m\]
bei jeder Anordnung der Glieder und ist dem Produkte der beiden gegebenen Reihen gleich. Insbesondere konvergiert die Reihe
\[\alpha_1 \beta_1 + (\alpha_1 \beta_2 + \alpha_2 \beta_1) + (\alpha_1 \beta_3 + \alpha_2 \beta_2 + \alpha_3 \beta_1) + (\alpha_1 \beta_4 + \alpha_2 \beta_3 + \alpha_3 \beta_2 + \alpha_4 \beta_1) + \cdots,\]
wo die Glieder mit gleicher Indexsumme zusammengefaßt sind, und die Reihe
\[\alpha_1 \beta_1 + (\alpha_1 \beta_2 + \alpha_2 \beta_1) + (\alpha_1 \beta_3 + \alpha_3 \beta_1) + (\alpha_1 \beta_4 + \alpha_2 \beta_2 + \alpha_4 \beta_1) + \cdots,\]
wo die Glieder mit gleichem Indexprodukt zusammengefaßt sind. Die letztere Reihe ist so zu bezeichnen:
\FA{184-3}\[\sum\limits_{n=1}^{\infty} \gamma_n, \tag{3}\]
\Pg{671}wo
\[\gamma_n = \sum\limits_{l \mid n} \alpha_l \beta_{\frac{n}{l}}\]
ist.

Ich nenne \FR{184-3}{(3)} auch ohne die Voraussetzung der absoluten Konvergenz von \FR{184-1}{(1)} und \FR{184-2}{(2)} das formale \Example{28}Dirichletsche Produkt der Reihen \FR{184-1}{(1)} und \FR{184-2}{(2)} und suche hinreichende Bedingungen dafür, daß \FR{184-3}{(3)} konvergiert. Nach dem Obigen ist absolute Konvergenz von \FR{184-1}{(1)} und \FR{184-2}{(2)} eine solche hinreichende Bedingung.

Die Quelle der ersteren „Cauchyschen“ Multiplikationsregel (konstante Indexsumme) liegt darin, daß die zwei Potenzreihen
\[\sum\limits_{n=1}^{\infty} \alpha_n x^n\]
und
\[\sum\limits_{n=1}^{\infty} \beta_n x^n\]
bei ihrer Multiplikation und Zusammenfassung der Glieder mit gleichen Potenzen zu
\[\sum\limits_{n=2}^{\infty} \sum\limits_{l=1}^{n-1} \alpha_l \beta_{n-l} x^n\]
führen. Ebenso spreche ich bei der zweiten Regel von Dirichletscher Multiplikation, weil im Falle absoluter Konvergenz
\[\sum\limits_{n=1}^{\infty} \frac{\alpha_n}{n^s} \cdot \sum\limits_{n=1}^{\infty} \frac{\beta_n}{n^s} = \sum\limits_{n=1}^{\infty} \frac{\gamma_n}{n^s}\]
ist, wo $\gamma_n$ die obige Bedeutung hat.

\Sect{185}{§~185.\SourceMark{185}}{Über die Dirichletsche Multiplikation einer konvergenten mit einer absolut konvergenten Reihe.}{§ 185. Über die Dirichletsche Multiplikation einer konvergenten mit einer absolut konvergenten Reihe.}

Es gilt nun der

\textbf{Satz:} {\itshape Wenn
\[\sum\limits_{n=1}^{\infty} \alpha_n = A\]
absolut konvergiert und
\[\sum\limits_{n=1}^{\infty} \beta_n = B\]
\Pg{672}konvergiert, so ist
\[\sum\limits_{n=1}^{\infty} \gamma_n,\]
wo
\[\gamma_n = \sum\limits_{l \mid n} \alpha_l \beta_{\frac{n}{l}}\]
gesetzt ist, konvergent und
\[\sum\limits_{n=1}^{\infty} \gamma_n = AB.\]
\par}

\textbf{Beweis:} Es werde
\[\begin{aligned} \sum\limits_{n=1}^{u} \alpha_n &= A(u), \\ \sum\limits_{n=1}^{u} |\alpha_n| &= \mathfrak{A}(u), \\ \sum\limits_{n=1}^{u} \beta_n &= B(u) \end{aligned}\]
gesetzt. Nach Voraussetzung gibt es u. a. ein $g$, so daß für jedes $u$
\[\mathfrak{A}(u) < g\]
und
\[|B(u)| < g\]
ist. Es sei $\delta > 0$ gegeben. Dann gibt es nach Voraussetzung ein $\lambda = \lambda(\delta) \geq 1$, so daß für alle $q \geq \lambda$ und alle $r \geq 0$ erstens
\[\sum\limits_{n=q}^{q+r} |\alpha_n| < \frac{\delta}{6g},\]
zweitens
\[|B(q+r) - B(q)| < \frac{\delta}{3g},\]
drittens
\[|A(q)\,B(q) - AB| < \frac{\delta}{3}\]
ist.

Nun ist
\[\begin{aligned} \sum\limits_{n=1}^{x} \gamma_n &= \sum\limits_{lm \leq x} \alpha_l \beta_m \\ &= \sum\limits_{l=1}^{x} \alpha_l B\left(\frac{x}{l}\right), \end{aligned}\]
\Pg{673}
\[\begin{aligned} \sum\limits_{n=1}^{x} \gamma_n - A(x)\,B(x) &= \sum\limits_{l=1}^{x} \alpha_l \left( B\left(\frac{x}{l}\right) - B(x) \right) \\ &= \sum\limits_{l=1}^{\sqrt{x}} \alpha_l \left( B\left(\frac{x}{l}\right) - B(x) \right) + \sum\limits_{l=\sqrt{x}+1}^{x} \alpha_l \left( B\left(\frac{x}{l}\right) - B(x) \right), \end{aligned}\]
also für $x \geq \lambda^2$, da alsdann in der ersten Summe jedes Argument eines $B$ mindestens $\lambda$, in der zweiten Summe jeder Index eines $\alpha$ größer als $\lambda$ ist,
\[\begin{aligned} \left| \sum\limits_{n=1}^{x} \gamma_n - A(x)\,B(x) \right| &\leq \frac{\delta}{3g} \sum\limits_{l=1}^{\sqrt{x}} |\alpha_l| + 2g \sum\limits_{l=\sqrt{x}+1}^{x} |\alpha_l| \\ &< \frac{\delta}{3g}\, g + 2g\, \frac{\delta}{6g} \\ &= \frac{2}{3}\,\delta, \\ \left| \sum\limits_{n=1}^{x} \gamma_n - AB \right| &\leq \left| \sum\limits_{n=1}^{x} \gamma_n - A(x)\,B(x) \right| + |A(x)\,B(x) - AB| \\ &< \frac{2}{3}\,\delta + \frac{1}{3}\,\delta \\ &= \delta, \\ \lim_{x=\infty} \sum\limits_{n=1}^{x} \gamma_n &= AB, \end{aligned}\]
was zu beweisen war.

\setcounter{footnote}{0}\PaperStart{61}{60. Eulers Reihen.}
\PartTitle{Sechzigstes Kapitel.}{Eulers Reihen.}

\Sect{186}{§~186.\SourceMark{186}}{Eulers Reihen.}{§ 186. Eulers Reihen.}

Bei Euler\footnote{\Go{\Here-b-Euler-1}{\textbf{1}}, S. 182--183; \Go{\Here-b-Euler-2}{\textbf{2}}, S. 244.} steht gedruckt:
\FA{186-1}\[1 + \frac{1}{3} - \frac{1}{5} + \frac{1}{7} + \frac{1}{9} + \frac{1}{11} - \frac{1}{13} - \frac{1}{15} - \cdots = \frac{\pi}{2}, \tag{1}\]
wo nach seinen Erläuterungen und seinem vermeintlichen Beweise die linke Seite in moderner Schreibweise die Reihe
\[\sum\limits_{n=1}^{\infty} \frac{\chi(n)\,\lambda(n)}{n}\]
\Pg{674}ist und hierin $\chi(n)$ den Nicht-Hauptcharakter modulo 4 bezeichnet:
\[\chi(n) = 0,\ 1,\ 0,\ -1 \text{ für } n \equiv 0,\ 1,\ 2,\ 3 \pmod{4}.\]
Die Konvergenz dieser Reihe habe ich in \Go{\Here-s-172}{§~172} bewiesen; was die Wertbestimmung --- die nunmehr keine Mühe macht --- betrifft, so kommt sie folgendermaßen heraus: Für $s > 1$ ist
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{\chi(n)\,\lambda(n)}{n^s} &= \prod\limits_{p} \left( 1 - \frac{\chi(p)}{p^s} + \frac{\chi(p^2)}{p^{2s}} - \cdots \right) \\ &= \prod\limits_{p} \frac{1}{1 + \frac{\chi(p)}{p^s}} \\ &= \prod\limits_{p} \frac{1 - \frac{\chi(p)}{p^s}}{1 - \frac{\chi(p^2)}{p^{2s}}} \\ &= \frac{1}{\sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s}} \prod\limits_{p} \frac{1}{1 - \frac{\chi(p^2)}{p^{2s}}} \\ &= \frac{1}{\sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s}} \prod\limits_{p} \frac{1}{1 - \frac{1}{p^{2s}}} \cdot \left( 1 - \frac{1}{2^{2s}} \right) \\ &= \left( 1 - \frac{1}{2^{2s}} \right) \frac{\zeta(2s)}{\sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s}} \\ &= \left( 1 - \frac{1}{2^{2s}} \right) \frac{1 + \frac{1}{2^{2s}} + \frac{1}{3^{2s}} + \frac{1}{4^{2s}} + \cdots}{1 - \frac{1}{3^s} + \frac{1}{5^s} - \frac{1}{7^s} + \cdots}, \end{aligned}\]
folglich
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{\chi(n)\,\lambda(n)}{n} &= \lim_{s=1} \sum\limits_{n=1}^{\infty} \frac{\chi(n)\,\lambda(n)}{n^s} \\ &= \left( 1 - \frac{1}{2^2} \right) \frac{1 + \frac{1}{2^2} + \frac{1}{3^2} + \frac{1}{4^2} + \cdots}{1 - \frac{1}{3} + \frac{1}{5} - \frac{1}{7} + \cdots} \\ &= \frac{3}{4}\, \frac{\frac{\pi^2}{6}}{\frac{\pi}{4}} \\ &= \frac{\pi}{2}. \end{aligned}\]

\Pg{675}Durch Dirichletsche Multiplikation der in der Form
\FA{186-2}\[1 + 0 + \frac{1}{3} + 0 - \frac{1}{5} + 0 + \frac{1}{7} + \cdots = \frac{\pi}{2} \tag{2}\]
geschriebenen Gleichung \FR{186-1}{(1)} mit
\[1 + \frac{1}{2} + 0 + \frac{1}{4} + 0 + 0 + 0 + \frac{1}{8} + \cdots = 2,\]
wo die linke Seite absolut konvergiert, folgt nach dem Satz des \Go{\Here-s-185}{§~185} die weitere bei Euler\footnote{\Go{\Here-b-Euler-2}{\textbf{2}}, S. 245.} unbewiesen stehende Gleichung
\FA{186-3}\[1 + \frac{1}{2} + \frac{1}{3} + \frac{1}{4} - \frac{1}{5} + \frac{1}{6} + \frac{1}{7} + \frac{1}{8} + \frac{1}{9} - \frac{1}{10} + \cdots = \pi, \tag{3}\]
in der links $\frac{1}{n}$ das Vorzeichen $\chi(v)\,\lambda(v)$ hat, wo $v$ der größte ungerade Teiler von $n$ ist.

Ebenso ergibt sich aus \FR{186-2}{(2)} durch Dirichletsche Multiplikation mit der absolut konvergenten Reihe
\[1 - \frac{1}{2} + 0 + \frac{1}{4} + 0 + 0 + 0 - \frac{1}{8} + \cdots = \frac{2}{3}\]
die von Euler\footnote{\Go{\Here-b-Euler-2}{\textbf{2}}, S. 245.} heuristisch hergeleitete Gleichung
\[1 - \frac{1}{2} + \frac{1}{3} + \frac{1}{4} - \frac{1}{5} - \frac{1}{6} + \frac{1}{7} - \frac{1}{8} + \frac{1}{9} + \frac{1}{10} + \cdots = \frac{\pi}{3},\]
in der links $\frac{1}{n}$ das Vorzeichen $\chi(v)\,\lambda(n)$ hat, wo $v$ der größte ungerade Teiler von $n$ ist.

Endlich folgt aus \FR{186-3}{(3)} durch Dirichletsche Multiplikation mit
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{a_n}{n} &= \frac{1 + \frac{1}{5}}{1 - \frac{1}{5}} \\ &= \frac{3}{2}, \end{aligned}\]
wo
\[\begin{aligned} a_1 &= 1, \\ a_{5^\varrho} &= 2 \qquad (\varrho \geq 1), \end{aligned}\]
sonst
\[a_n = 0\]
ist, die bei Euler\footnote{\Go{\Here-b-Euler-2}{\textbf{2}}, S. 246.} unbewiesene Gleichung
\[1 + \frac{1}{2} + \frac{1}{3} + \frac{1}{4} + \frac{1}{5} + \frac{1}{6} + \frac{1}{7} + \frac{1}{8} + \frac{1}{9} + \cdots = \frac{3\pi}{2},\]
\Pg{676}deren linke Seite formal aus dem unendlichen Produkt
\[\frac{1}{(1 - \frac{1}{2})(1 - \frac{1}{3})(1 - \frac{1}{5})(1 - \frac{1}{7})(1 - \frac{1}{11})(1 + \frac{1}{13})(1 + \frac{1}{17}) \cdots}\]
entsteht, wo 2, 5 und die Primzahlen $4y + 3$ das Minuszeichen, die anderen Primzahlen das Pluszeichen haben\footnote{Daß dies Produkt konvergiert, ergibt sich aus der in \Go{\Here-s-109}{§~109} bewiesenen Konvergenz von
\[\sum\limits_{p} \frac{\chi(p)}{p}.\]
Daraus folgt natürlich gar nichts über die Eulersche Summe.}.

\setcounter{footnote}{0}\PaperStart{62}{61. Möbius’ Reihen.}
\PartTitle{Einundsechzigstes Kapitel.}{Möbius’ Reihen.}

\Sect{187}{§~187.\SourceMark{187}}{Möbius’ Reihen.}{§ 187. Möbius’ Reihen.}

Neben der Relation
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n) \log n}{n} = -1,\]
von der schon früher\footnote{In \Go{\Here-s-150}{§~150} und § \Go{\Here-s-158}{158}.} die Rede war, steht bei Möbius\footnote{\Go{\Here-b-Mobius-1}{\textbf{1a}}, S. 123; \Go{\Here-b-Mobius-1}{\textbf{1b}}, S. 612.} noch --- mit vermeintlichem, aber unrichtigem Beweis --- die Gleichung
\[1 + \frac{1}{3} - \frac{1}{5} + \frac{1}{7} + \frac{1}{11} - \frac{1}{13} - \frac{1}{15} - \frac{1}{17} + \cdots = \frac{4}{\pi},\]
in der die linke Seite
\[\sum\limits_{n=1}^{\infty} \frac{\chi(n)\,\mu(n)}{n}\]
für den Nicht-Hauptcharakter modulo 4 ist. Die Konvergenz ist im \Go{\Here-s-173}{§~173} bewiesen; der Wert $\frac{4}{\pi}$ ist richtig, wie aus der für $s > 1$ gültigen Rechnung \Pg{677}
\[\begin{aligned} \sum\limits_{n=1}^{\infty}\frac{\chi(n)\mu(n)}{n^s} &= \prod\limits_{p}\left(1-\frac{\chi(p)}{p^s}\right) \\ &= \frac{1}{L(s)} \\ &= \frac{1}{\sum\limits_{n=1}^{\infty}\frac{\chi(n)}{n^s}} \\ &= \frac{1}{1-\frac{1}{3^s}+\frac{1}{5^s}-\frac{1}{7^s}+\cdots} \end{aligned}\]
folgt.

\setcounter{footnote}{0}\PaperStart{63}{62. Cesàros Reihen.}
\PartTitle{Zweiundsechzigstes Kapitel.}{Cesàros Reihen.}

\Sect{188}{§~188.\SourceMark{188}}{Reihen mit $\lambda(n)2^{\nu(n)}$.}{§ 188. Reihen mit λ(n)2ν(n).}

Außer solchen Reihen, welche schon hier vorgekommen sind, treten noch vier Arten hinzu. Es sei $\nu(n)$ wiederum die Anzahl der verschiedenen Primfaktoren von $n$. In diesem Paragraphen soll es sich um die Reihe\footnote{\Go{\Here-b-Cesaro-5}{\textbf{5a,}} S. 319; \Go{\Here-b-Cesaro-5}{\textbf{5b,}} S. 85.}
\FA{188-1}\[\frac{\lambda(1)2^{\nu(1)}}{1}-\frac{\lambda(3)2^{\nu(3)}}{3}+\frac{\lambda(5)2^{\nu(5)}}{5}-\frac{\lambda(7)2^{\nu(7)}}{7}+\cdots \tag{1}\]
handeln, welche, $k=4$, $\chi(n)=$ Nicht-Hauptcharakter angenommen, formal aus der für $s>1$ konvergenten Reihe entsteht:
\[\begin{aligned} \frac{\lambda(1)2^{\nu(1)}}{1^s}-\frac{\lambda(3)2^{\nu(3)}}{3^s}+\frac{\lambda(5)2^{\nu(5)}}{5^s}-\frac{\lambda(7)2^{\nu(7)}}{7^s}+\cdots &= \sum\limits_{n=1}^{\infty}\frac{\chi(n)\lambda(n)2^{\nu(n)}}{n^s} \\ &= \prod\limits_{p}\left(1-\frac{2\chi(p)}{p^s}+\frac{2\chi(p^2)}{p^{2s}}-\cdots\right) \\ &= \prod\limits_{p}\frac{1-\frac{\chi(p)}{p^s}}{1+\frac{\chi(p)}{p^s}} \end{aligned}\]
\Pg{678}
\[\begin{aligned}{}&= \prod\limits_{p}\frac{\left(1-\frac{\chi(p)}{p^s}\right)^2}{1-\frac{\chi(p^2)}{p^{2s}}} \\ &= \frac{1}{(L(s))^2}\prod\limits_{p}\frac{1}{1-\frac{1}{p^{2s}}}\left(1-\frac{1}{2^{2s}}\right) \\ &= \left(1-\frac{1}{4^s}\right)\frac{\zeta(2s)}{(L(s))^2}\cdot \end{aligned}\]
Daraus folgt zunächst nur, daß im Falle ihrer Konvergenz die Reihe \FR{188-1}{(1)} den Wert
\[\begin{aligned} \left(1-\frac{1}{4}\right)\frac{\frac{\pi^2}{6}}{\left(\frac{\pi}{4}\right)^2} &= \frac{3}{4}\,\frac{\pi^2\cdot 16}{6\cdot\pi^2} \\ &= 2 \end{aligned}\]
hat.

Ich werde gleich allgemein für jedes $k$ und jeden Charakter die Konvergenz von
\FA{188-2}\[\sum\limits_{n=1}^{\infty}\frac{\chi(n)\lambda(n)2^{\nu(n)}}{n} \tag{2}\]
beweisen. Für $s>1$ ist wie oben
\[\begin{aligned} \sum\limits_{n=1}^{\infty}\frac{\chi(n)\lambda(n)2^{\nu(n)}}{n^s} &= \prod\limits_{p}\frac{\left(1-\frac{\chi(p)}{p^s}\right)^2}{1-\frac{\chi(p^2)}{p^{2s}}} \\ &= \left(\prod\limits_{p}\left(1-\frac{\chi(p)}{p^s}\right)\right)^2\prod\limits_{p}\frac{1}{1-\frac{\chi(p^2)}{p^{2s}}}\cdot \end{aligned}\]
Da die rechte Seite von
\[\prod\limits_{p}\frac{1}{1-\frac{\chi(p^2)}{p^2}}=\sum\limits_{n=1}^{\infty}\frac{\chi(n^2)}{n^2}\]
absolut konvergiert, brauche ich nach dem Satz des \Go{\Here-s-185}{§~185} nur zu beweisen, daß die Dirichletsche Reihe für
\[\left(\prod\limits_{p}\left(1-\frac{\chi(p)}{p^s}\right)\right)^2=\left(\sum\limits_{n=1}^{\infty}\frac{\chi(n)\mu(n)}{n^s}\right)^2\]
\Pg{679}im Punkte $s=1$ konvergiert. Ich habe also nur nötig zu beweisen, daß das Dirichletsche „Quadrat“ der konvergenten Reihe
\[\sum\limits_{n=1}^{\infty}\frac{\chi(n)\mu(n)}{n}\]
konvergiert. Hierzu ist natürlich der Satz des \Go{\Here-s-185}{§~185} nicht brauchbar.

Nach \Go{\Here-s-173}{§~173} ist
\[\sum\limits_{n=1}^{x}\frac{\chi(n)\mu(n)}{n}=A+o\left(\frac{1}{\log x}\right);\]
wenn nun
\[\sum\limits_{n=1}^{\infty}\alpha_n\]
irgend eine konvergente Reihe ist, für welche
\[\alpha_n=O\left(\frac{1}{n}\right)\]
und
\[\begin{aligned} A(x) &= \sum\limits_{n=1}^{x}\alpha_n \\ &= A+o\left(\frac{1}{\log x}\right) \end{aligned}\]
ist, so folgt,
\[\gamma_n=\sum\limits_{l|n}\alpha_l\alpha_{\frac{n}{l}}\]
gesetzt,
\[\begin{aligned} \sum\limits_{n=1}^{x}\gamma_n &= \sum\limits_{lm\leq x}\alpha_l\alpha_m \\ &= \sum\limits_{l=1}^{\sqrt{x}}\alpha_l\sum\limits_{m=1}^{\frac{x}{l}}\alpha_m+\sum\limits_{m=1}^{\sqrt{x}}\alpha_m\sum\limits_{l=1}^{\frac{x}{m}}\alpha_l-\sum\limits_{l=1}^{\sqrt{x}}\alpha_l\cdot\sum\limits_{m=1}^{\sqrt{x}}\alpha_m \\ &= \sum\limits_{l=1}^{\sqrt{x}}\alpha_l A\left(\frac{x}{l}\right)+\sum\limits_{m=1}^{\sqrt{x}}\alpha_m A\left(\frac{x}{m}\right)-A(\sqrt{x})A(\sqrt{x}) \\ &= 2\sum\limits_{l=1}^{\sqrt{x}}\alpha_l A\left(\frac{x}{l}\right)-\left(A(\sqrt{x})\right)^2, \end{aligned}\]
\Pg{680}
\[\begin{aligned} \sum\limits_{n=1}^{x}\gamma_n-\left(A(\sqrt{x})\right)^2 &= 2\sum\limits_{l=1}^{\sqrt{x}}\alpha_l\left(A\left(\frac{x}{l}\right)-A(\sqrt{x})\right) \\ &= o\left(\frac{1}{\log x}\sum\limits_{l=1}^{\sqrt{x}}\frac{1}{l}\right) \\ &= o(1), \\ \sum\limits_{n=1}^{\infty}\gamma_n &= A^2. \end{aligned}\]

Die Konvergenz von \FR{188-2}{(2)} ist daher bewiesen.

\Sect{189}{§~189.\SourceMark{189}}{Reihen mit $\varphi(n)$.}{§ 189. Reihen mit φ(n).}

Aus der für $s>2$ gültigen Gleichung
\[\begin{aligned} \frac{\varphi(1)}{1^s}-\frac{\varphi(3)}{3^s}+\frac{\varphi(5)}{5^s}-\frac{\varphi(7)}{7^s}+\cdots &= \sum\limits_{n=1}^{\infty}\frac{\chi(n)\varphi(n)}{n^s} \\ &= \prod\limits_{p}\left(1+\frac{\chi(p)\varphi(p)}{p^s}+\frac{\chi(p^2)\varphi(p^2)}{p^{2s}}+\cdots\right) \\ &= \prod\limits_{p}\left(1+\frac{(p-1)\chi(p)}{p^s}+\frac{p(p-1)\chi(p^2)}{p^{2s}}+\cdots\right) \\ &= \prod\limits_{p}\left(1+\frac{\frac{(p-1)\chi(p)}{p^s}}{1-\frac{\chi(p)}{p^{s-1}}}\right) \\ &= \prod\limits_{p}\left(1+\frac{(p-1)\chi(p)}{p(p^{s-1}-\chi(p))}\right) \\ &= \prod\limits_{p}\frac{p^s-p\chi(p)+p\chi(p)-\chi(p)}{p(p^{s-1}-\chi(p))} \\ &= \prod\limits_{p}\frac{p^s-\chi(p)}{p(p^{s-1}-\chi(p))} \\ &= \prod\limits_{p}\frac{1-\frac{\chi(p)}{p^s}}{1-\frac{\chi(p)}{p^{s-1}}} \\ &= \frac{L(s-1)}{L(s)} \end{aligned}\]
\Pg{681}folgt
\[\begin{aligned}\lim_{s=2}\left(\frac{\varphi(1)}{1^s}-\frac{\varphi(3)}{3^s}+\frac{\varphi(5)}{5^s}-\frac{\varphi(7)}{7^s}+\cdots\right)&=\frac{L(1)}{L(2)}\\&=\frac{\pi}{4L(2)}.\end{aligned}\]

Daß wirklich
\[\frac{\varphi(1)}{1^2}-\frac{\varphi(3)}{3^2}+\frac{\varphi(5)}{5^2}-\frac{\varphi(7)}{7^2}+\cdots=\frac{\pi}{4L(2)}\]
ist\footnote{Wie Cesàro (\Go{\Here-b-Cesaro-5}{\textbf{5a,}} S. 319; \Go{\Here-b-Cesaro-5}{\textbf{5b,}} S. 85) unerlaubter Weise schließt.}, d. h. daß die Reihe links konvergiert, folgt gleich allgemein für
\[\sum\limits_{n=1}^{\infty}\frac{\chi(n)\varphi(n)}{n^2}\]
bei jedem Nicht-Hauptcharakter modulo $k$ und sogar für
\[\sum\limits_{n=1}^{\infty}\frac{\chi(n)\varphi(n)}{n^s}\]
bei allen $s>1$ und jedem Nicht-Hauptcharakter modulo $k$ folgendermaßen. Für $s>2$ ist, wie oben berechnet, bei jedem solchen Charakter
\[\begin{aligned}\sum\limits_{n=1}^{\infty}\frac{\chi(n)\varphi(n)}{n^s}&=L(s-1)\frac{1}{L(s)}\\&=\sum\limits_{n=1}^{\infty}\frac{\chi(n)}{n^{s-1}}\sum\limits_{n=1}^{\infty}\frac{\chi(n)\mu(n)}{n^s}.\end{aligned}\]
Für $s>1$ konvergieren beide Faktoren rechts, davon der zweite absolut, womit nach dem Satz des \Go{\Here-s-185}{§~185} alles bewiesen ist.

\Sect{190}{§~190.\SourceMark{190}}{Reihen mit $2^{\nu(n)}$.}{§ 190. Reihen mit 2ν(n).}

Aus der für $s>1$ gültigen Gleichung
\[\begin{aligned}\frac{2^{\nu(1)}}{1^s}-\frac{2^{\nu(3)}}{3^s}+\frac{2^{\nu(5)}}{5^s}-\frac{2^{\nu(7)}}{7^s}+\cdots&=\sum\limits_{n=1}^{\infty}\frac{\chi(n)2^{\nu(n)}}{n^s}\\&=\prod\limits_{p}\left(1+\frac{2\chi(p)}{p^s}+\frac{2\chi(p^2)}{p^{2s}}+\cdots\right)\end{aligned}\]
\Pg{682}
\[\begin{aligned}{}&=\prod\limits_{p}\frac{1+\frac{\chi(p)}{p^s}}{1-\frac{\chi(p)}{p^s}}\\&=\prod\limits_{p}\frac{1-\frac{\chi(p^2)}{p^{2s}}}{\left(1-\frac{\chi(p)}{p^s}\right)^2}\\&=(L(s))^2\prod\limits_{p}\left(1-\frac{\chi(p^2)}{p^{2s}}\right)\\&=(L(s))^2\prod\limits_{p}\left(1-\frac{1}{p^{2s}}\right)\frac{1}{1-\frac{1}{2^{2s}}}\\&=\frac{4^s}{4^s-1}\,\frac{(L(s))^2}{\zeta(2s)}\end{aligned}\]
folgt
\[\begin{aligned}\lim_{s=1}\left(\frac{2^{\nu(1)}}{1^s}-\frac{2^{\nu(3)}}{3^s}+\frac{2^{\nu(5)}}{5^s}-\frac{2^{\nu(7)}}{7^s}+\cdots\right)&=\frac{4}{4-1}\,\frac{\frac{\pi^2}{16}}{\frac{\pi^2}{6}}\\&=\frac{1}{2}.\end{aligned}\]

Daß
\[\frac{2^{\nu(1)}}{1}-\frac{2^{\nu(3)}}{3}+\frac{2^{\nu(5)}}{5}-\frac{2^{\nu(7)}}{7}+\cdots=\frac{1}{2}\]
ist\footnote{Vgl (ohne Konvergenzbeweis) Cesàro \Go{\Here-b-Cesaro-5}{\textbf{5a,}} S. 319; \Go{\Here-b-Cesaro-5}{\textbf{5b,}} S. 85.}, beweise ich durch den allgemein für jeden Nicht-Hauptcharakter modulo $k$ zu erbringenden Nachweis der Konvergenz von
\FA{190-1}\[\sum\limits_{n=1}^{\infty}\frac{\chi(n)2^{\nu(n)}}{n}.\tag{1}\]
Da für $s>1$ auch in diesem allgemeinen Falle
\[\sum\limits_{n=1}^{\infty}\frac{\chi(n)2^{\nu(n)}}{n^s}=(L(s))^2\prod\limits_{p}\left(1-\frac{\chi(p^2)}{p^{2s}}\right)\]
ist, wo das Produkt eine für $s>\frac{1}{2}$ absolut konvergente Dirichletsche Reihe darstellt, ist nur erforderlich, die Konvergenz des formalen Quadrates
\[(L(1))^2=\sum\limits_{n=1}^{\infty}\frac{\chi(n)}{n}\cdot\sum\limits_{n=1}^{\infty}\frac{\chi(n)}{n}\]
\Pg{683}festzustellen. Dies geschieht durch die Hilfsbetrachtung am Schluß des \Go{\Here-s-188}{§~188}, deren Voraussetzungen
\[\begin{gathered}\alpha_n=O\left(\frac{1}{n}\right),\\\sum\limits_{n=x+1}^{\infty}\alpha_n=o\left(\frac{1}{\log x}\right)\end{gathered}\]
hier wegen
\[\begin{gathered}\alpha_n=\frac{\chi(n)}{n},\\\sum\limits_{n=x+1}^{\infty}\alpha_n=O\left(\frac{1}{x}\right)\end{gathered}\]
reichlich erfüllt sind.

Übrigens liefert ein allgemeiner Satz, den wir später im \Go{\Here-s-214}{§~214} beweisen werden, die Konvergenz von
\[(L(s))^2\]
und damit von
\[\sum\limits_{n=1}^{\infty}\frac{\chi(n)2^{\nu(n)}}{n^s}\]
für alle $s>\frac{1}{2}$.

Aus der hier bewiesenen Konvergenz von \FR{190-1}{(1)} folgt speziell für
\[\begin{gathered}k=5,\\\chi(n)=0,\ 1,\ i,\ -i,\ -1\text{ für }n\equiv 0,\ 1,\ 2,\ 3,\ 4\pmod{5}\end{gathered}\]
die Konvergenz von
\[\frac{2^{\nu(1)}}{1}+i\,\frac{2^{\nu(2)}}{2}-i\,\frac{2^{\nu(3)}}{3}-\frac{2^{\nu(4)}}{4}+\frac{2^{\nu(6)}}{6}+\cdots,\]
also der beiden Reihen\footnote{Vgl. (heuristisch) Cesàro \Go{\Here-b-Cesaro-5}{\textbf{5a,}} S. 321; \Go{\Here-b-Cesaro-5}{\textbf{5b,}} S. 87.}
\[\begin{gathered}\frac{2^{\nu(1)}}{1}-\frac{2^{\nu(4)}}{4}+\frac{2^{\nu(6)}}{6}-\frac{2^{\nu(9)}}{9}+\cdots,\\\frac{2^{\nu(2)}}{2}-\frac{2^{\nu(3)}}{3}+\frac{2^{\nu(7)}}{7}-\frac{2^{\nu(8)}}{8}+\cdots.\end{gathered}\]

\Sect{191}{\Pg{684}§~191.\SourceMark{191}}{Reihen mit $\lambda(n)f(n)$.}{§ 191. Reihen mit λ(n)f(n).}

Es sei $f(n)$ die Anzahl der Zerlegungen von $n$ in zwei positive Quadratzahlen. Bekanntlich\footnote{Bei dieser speziellen Anwendung allgemeiner Sätze benutze ich diese aus der Zahlentheorie geläufige Tatsache, die in die Theorie der quadratischen Formen gehört, sich aber auch durch direkte Methoden beweisen läßt.} ist $f(n)$ für nicht quadratische $n$ gleich dem Überschuß der Anzahl der Teiler $4y+1$ von $n$ über die Anzahl der Teiler $4y+3$ von $n$, für quadratische $n$ um 1 kleiner; daher ist für $s>1$
\FA{191-1}\[\begin{aligned}\sum\limits_{n=1}^{\infty}\frac{\lambda(n)f(n)}{n^s}&=\left(\frac{\lambda(1)}{1^s}+\frac{\lambda(2)}{2^s}+\frac{\lambda(3)}{3^s}+\cdots\right)\left(\frac{\lambda(1)}{1^s}-\frac{\lambda(3)}{3^s}+\frac{\lambda(5)}{5^s}-\cdots\right)-\sum\limits_{n=1}^{\infty}\frac{\lambda(n^2)}{n^{2s}}\\&=\sum\limits_{n=1}^{\infty}\frac{\lambda(n)}{n^s}\sum\limits_{n=1}^{\infty}\frac{\chi(n)\lambda(n)}{n^s}-\zeta(2s),\end{aligned}\tag{1}\]
also
\[\begin{aligned}\lim_{s=1}\sum\limits_{n=1}^{\infty}\frac{\lambda(n)f(n)}{n^s}&=\sum\limits_{n=1}^{\infty}\frac{\lambda(n)}{n}\cdot\sum\limits_{n=1}^{\infty}\frac{\chi(n)\lambda(n)}{n}-\zeta(2)\\&=0\cdot\sum\limits_{n=1}^{\infty}\frac{\chi(n)\lambda(n)}{n}-\frac{\pi^2}{6}\\&=-\frac{\pi^2}{6}.\end{aligned}\]

Der Konvergenzbeweis\footnote{Der bei Cesàro (\Go{\Here-b-Cesaro-5}{\textbf{5a,}} S. 317; \Go{\Here-b-Cesaro-5}{\textbf{5b,}} S. 83) fehlt.} von
\[\sum\limits_{n=1}^{\infty}\frac{\lambda(n)f(n)}{n}\]
erfordert den Konvergenzbeweis des Dirichletschen Produktes der beiden bedingt konvergenten Reihen
\[\sum\limits_{n=1}^{\infty}\frac{\lambda(n)}{n}\cdot\sum\limits_{n=1}^{\infty}\frac{\chi(n)\lambda(n)}{n},\]
den ich für jedes $k$ und jeden Charakter folgendermaßen erbringen werde.

Die Schlußweise am Ende des \Go{\Here-s-188}{§~188} liefert allgemeiner für das Produkt von zwei verschiedenen konvergenten Reihen den

\Pg{685}\textbf{Satz:} {\itshape Es sei
\[\begin{aligned} \alpha_n &= O\left(\frac{1}{n}\right), \\ A(x) &= \sum\limits_{n=1}^{x} \alpha_n \\ &= A + o\left(\frac{1}{\log x}\right), \\ \beta_n &= O\left(\frac{1}{n}\right), \\ B(x) &= \sum\limits_{n=1}^{x} \beta_n \\ &= B + o\left(\frac{1}{\log x}\right). \end{aligned}\]
Dann ist,
\[\gamma_n = \sum\limits_{l | n} \alpha_l \beta_{\frac{n}{l}}\]
gesetzt,
\[\sum\limits_{n=1}^{\infty} \gamma_n = AB.\]
\par}

\textbf{Beweis:}
\[\begin{aligned} C(x) &= \sum\limits_{n=1}^{x} \gamma_n \\ &= \sum\limits_{lm \leq x} \alpha_l \beta_m \\ &= \sum\limits_{l=1}^{\sqrt{x}} \alpha_l B\left(\frac{x}{l}\right) + \sum\limits_{m=1}^{\sqrt{x}} \beta_m A\left(\frac{x}{m}\right) - A(\sqrt{x}) B(\sqrt{x}), \\ C(x) - A(\sqrt{x}) B(\sqrt{x}) &= \sum\limits_{l=1}^{\sqrt{x}} \alpha_l \left(B\left(\frac{x}{l}\right) - B(\sqrt{x})\right) + \sum\limits_{m=1}^{\sqrt{x}} \beta_m \left(A\left(\frac{x}{m}\right) - A(\sqrt{x})\right) \\ &= o\left(\frac{1}{\log x} \sum\limits_{l=1}^{\sqrt{x}} \frac{1}{l}\right) + o\left(\frac{1}{\log x} \sum\limits_{m=1}^{\sqrt{x}} \frac{1}{m}\right) \\ &= o(1), \\ \lim_{x=\infty} C(x) &= \lim_{x=\infty} A(\sqrt{x}) B(\sqrt{x}) \\ &= AB. \end{aligned}\]

\Pg{686}Dieser Satz liefert den gewünschten Beweis, da die Relationen
\[\begin{aligned} \frac{\lambda(n)}{n} &= O\left(\frac{1}{n}\right), \\ \sum\limits_{n=x+1}^{\infty} \frac{\lambda(n)}{n} &= o\left(\frac{1}{\log x}\right), \\ \frac{\chi(n) \lambda(n)}{n} &= O\left(\frac{1}{n}\right), \\ \sum\limits_{n=x+1}^{\infty} \frac{\chi(n) \lambda(n)}{n} &= o\left(\frac{1}{\log x}\right) \end{aligned}\]
nach \Go{\Here-s-172}{§~172} erfüllt sind.

Aus \FR{191-1}{(1)} folgt für $s > 1$ durch Differentiation
\[\begin{aligned} -\sum\limits_{n=1}^{\infty} \frac{\lambda(n) f(n) \log n}{n^s} = &-\sum\limits_{n=1}^{\infty} \frac{\lambda(n) \log n}{n^s} \sum\limits_{n=1}^{\infty} \frac{\chi(n) \lambda(n)}{n^s} \\ &- \sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n^s} \sum\limits_{n=1}^{\infty} \frac{\chi(n) \lambda(n) \log n}{n^s} - 2\zeta'(2s), \end{aligned}\]
also
\[\begin{aligned} \lim_{s=1} \sum\limits_{n=1}^{\infty} \frac{\lambda(n) f(n) \log n}{n^s} &= \sum\limits_{n=1}^{\infty} \frac{\lambda(n) \log n}{n} \sum\limits_{n=1}^{\infty} \frac{\chi(n) \lambda(n)}{n} \\ &\quad + \sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n} \sum\limits_{n=1}^{\infty} \frac{\chi(n) \lambda(n) \log n}{n} + 2\zeta'(2) \\ &= -\frac{\pi^2}{6} \frac{\pi}{2} + 2\zeta'(2) \\ &= -\frac{\pi^3}{12} + 2\zeta'(2). \end{aligned}\]
Der folgende Konvergenzbeweis\footnote{Den Cesàro (\Go{\Here-b-Cesaro-5}{\textbf{5a}}, S. 317; \Go{\Here-b-Cesaro-5}{\textbf{5b}}, S. 83) nicht erbringen konnte.} von
\[\sum\limits_{n=1}^{\infty} \frac{\lambda(n) f(n) \log n}{n}\]
erfordert zweimal die Rechtfertigung der Dirichletschen Multiplikation bedingt konvergenter Reihen; diese ist jedesmal nach dem Satz gestattet, welcher aus dem oben bewiesenen durch folgende Abänderung der Voraussetzungen entsteht:
\[\begin{aligned} \alpha_n &= O\left(\frac{\log n}{n}\right), \\ A(x) &= A + o\left(\frac{1}{\log^2 x}\right), \end{aligned}\]
\Pg{687}
\[\begin{aligned} \beta_n &= O\left(\frac{\log n}{n}\right), \\ B(x) &= B + o\left(\frac{1}{\log^2 x}\right). \end{aligned}\]
Der neue Hilfssatz ist richtig, da die obige Beweismethode mit der Modifikation
\[o\left(\frac{1}{\log^2 x} \sum\limits_{l=1}^{\sqrt{x}} \frac{\log l}{l}\right) = o(1)\]
zum Ziele führt, und die Voraussetzungen des neuen Hilfssatzes sind bei den vorliegenden Reihen wegen der durch \Go{\Here-s-172}{§~172} festgestellten Relationen
\[\begin{aligned} \sum\limits_{n=x+1}^{\infty} \frac{\lambda(n) \log n}{n} &= o\left(\frac{1}{\log^2 x}\right), \\ \sum\limits_{n=x+1}^{\infty} \frac{\chi(n) \lambda(n)}{n} &= o\left(\frac{1}{\log^2 x}\right), \\ \sum\limits_{n=x+1}^{\infty} \frac{\lambda(n)}{n} &= o\left(\frac{1}{\log^2 x}\right), \\ \sum\limits_{n=x+1}^{\infty} \frac{\chi(n) \lambda(n) \log n}{n} &= o\left(\frac{1}{\log^2 x}\right) \end{aligned}\]
erfüllt.

\setcounter{footnote}{0}\PaperStart{64}{63. Herrn Kluyvers Reihen.}
\PartTitle{Dreiundsechzigstes Kapitel.}{Herrn Kluyvers Reihen.}

\Sect{192}{§~192.\SourceMark{192}}{Reduktion auf Charaktere.}{§ 192. Reduktion auf Charaktere.}

Im folgenden soll die Konvergenz der Reihe
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n) \nu(n)}{n}\]
und allgemeiner von
\FA{192-1}\[\sum\limits_{n \equiv l \pmod{k}} \frac{\mu(n) \nu(n)}{n} = \sum\limits_{y=0}^{\infty} \frac{\mu(ky+l) \nu(ky+l)}{ky+l} \tag{1}\]
für $1 \leq l \leq k$ bewiesen werden.

\Pg{688}Hierzu ist nur nötig, die Konvergenz von
\FA{192-2}\[\sum\limits_{n=1}^{\infty} \frac{\chi(n) \mu(n) \nu(n)}{n} \tag{2}\]
für jedes $k$ und jeden Charakter zu beweisen. Denn im Falle
\[(k, l) = 1\]
folgt es daraus unmittelbar durch Multiplikation mit $\frac{1}{\chi(l)}$ und Summation über alle Charaktere. Im Falle
\[(k, l) = d > 1\]
ist für $s > 1$, wenn $\mathfrak{k}$, $\mathfrak{l}$, $\varrho$, $l_1, \cdots, l_\varrho$ die Bedeutung von \Go{\Here-s-174}{§~174} haben,
\[\sum\limits_{y=0}^{\infty} \frac{\mu(ky+l) \nu(ky+l)}{(ky+l)^s} = \sideset{}{'}\sum\limits_{y=0}^{\infty} \frac{\mu(d) \mu(\mathfrak{k}y+\mathfrak{l}) (\nu(d) + \nu(\mathfrak{k}y+\mathfrak{l}))}{d^s (\mathfrak{k}y+\mathfrak{l})^s},\]
wo $\sideset{}{'}\sum$ andeutet, daß
\[(\mathfrak{k}y + \mathfrak{l}, d) = 1\]
ist, also
\[\sum\limits_{n \equiv l} \frac{\mu(n) \nu(n)}{n^s} = \frac{\mu(d) \nu(d)}{d^s} \sum\limits_{\alpha=1}^{\varrho} \sum\limits_{n \equiv l_\alpha} \frac{\mu(n)}{n^s} + \frac{\mu(d)}{d^s} \sum\limits_{\alpha=1}^{\varrho} \sum\limits_{n \equiv l_\alpha} \frac{\mu(n) \nu(n)}{n^s},\]
wo für $s = 1$ jeder der endlich vielen Bestandteile rechts konvergiert, also auch die Reihe \FR{192-1}{(1)}.

Es ist also allgemein der Konvergenzbeweis von \FR{192-2}{(2)} zu führen. Derselbe wird sich auf die für $s > 1$ gültige Identität stützen:
\FA{192-3}\[-\sum\limits_{n=1}^{\infty} \frac{\chi(n) \mu(n) \nu(n)}{n^s} = \sum\limits_{n=1}^{\infty} \frac{\chi(n) \gamma(n)}{n^s} \sum\limits_{n=1}^{\infty} \frac{\chi(n) \mu(n)}{n^s}, \tag{3}\]
wo
\[\begin{aligned} \gamma(1) &= 0, \\ \gamma(n) &= 1 \qquad \text{für Primzahlen und Primzahlpotenzen,} \end{aligned}\]
sonst
\[\gamma(n) = 0\]
ist. Die Richtigkeit von \FR{192-3}{(3)} ergibt sich daraus, daß
\[\sum\limits_{l | n} \chi(l) \gamma(l) \chi\left(\frac{n}{l}\right) \mu\left(\frac{n}{l}\right) = \chi(n) \sum\limits_{l | n} \gamma(l) \mu\left(\frac{n}{l}\right)\]
ist; denn hierin ist für quadratfreie $n = p_1 \cdots p_\nu$
\[\begin{aligned} \sum\limits_{l | n} \gamma(l) \mu\left(\frac{n}{l}\right) &= \nu(-1)^{\nu-1} \\ &= -\mu(n) \nu(n); \end{aligned}\]
\Pg{689}dagegen kann für nicht quadratfreie $n = p_1^{\alpha_1} \cdots p_\nu^{\alpha_\nu}$, wo etwa $\alpha_1 \geq 2$ ist, in
\[\sum\limits_{l | n} \gamma(l) \mu\left(\frac{n}{l}\right)\]
ein Glied nur dann von Null verschieden sein, wenn $l$ eine Potenz von $p_1$ ist, und zwar sind es höchstens die zwei Glieder
\[\gamma(p_1^{\alpha_1}) \mu\left(\frac{n}{p_1^{\alpha_1}}\right) = \mu\left(\frac{n}{p_1^{\alpha_1}}\right)\]
und
\[\gamma(p_1^{\alpha_1 - 1}) \mu\left(\frac{n}{p_1^{\alpha_1 - 1}}\right) = - \mu\left(\frac{n}{p_1^{\alpha_1}}\right);\]
deren Summe ist jedenfalls Null, so daß auch hier
\[\sum\limits_{l | n} \gamma(l) \mu\left(\frac{n}{l}\right) = - \mu(n) \nu(n)\]
ist.

\Sect{193}{§~193.\SourceMark{193}}{Behandlung des Hauptcharakters.}{§ 193. Behandlung des Hauptcharakters.}

Für den Hauptcharakter ist infolge \Go{\Here-s-192}{§~192}, \FR{192-3}{(3)} die Konvergenz des Dirichletschen Produktes der divergenten Reihe
\[\sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\gamma(n)}{n}\]
mit der konvergenten Reihe
\[\sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n},\]
wo $n$ die zu $k$ teilerfremden Zahlen durchläuft, zu beweisen. Wenn alsdann die Konvergenz von
\[\sum\limits_{n=1}^{\infty} \frac{\chi(n) \mu(n) \nu(n)}{n} = \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\mu(n) \nu(n)}{n}\]
bewiesen ist, so ist als Wert dieser Reihe jedenfalls $0$ zu erwarten, da \Pg{690}
\[\begin{aligned} \lim_{s=1} \frac{1}{\log \frac{1}{s-1}} \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\gamma(n)}{n^s} &= \lim_{s=1} \frac{1}{\log \frac{1}{s-1}} \sideset{}{'}\sum\limits_{p, m} \frac{1}{p^{ms}} \\ &= 1, \\ \lim_{s=1} \frac{1}{s-1} \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} &= \lim_{s=1} \frac{1}{(s-1) \zeta(s)} \frac{1}{\prod\limits_{p | k} \left(1 - \frac{1}{p^s}\right)} \\ &= 1 \cdot \frac{1}{\frac{h}{k}} \\ &= \frac{k}{h}, \end{aligned}\]
also
\[\lim_{s=1} \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\gamma(n)}{n^s} \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} = 0\]
ist.

Nun ist nach \Go{\Here-s-28}{§~28}
\[\begin{aligned} \sum\limits_{n=1}^{x} \frac{\gamma(n)}{n} &= \sum\limits_{p^m \leq x} \frac{1}{p^m} \\ &= \sum\limits_{p \leq x} \frac{1}{p} + a + o(1) \\ &= \log \log x + b + o(1) \end{aligned}\]
und andererseits
\[\begin{aligned} \sideset{}{'}\sum\limits_{n=1}^{x} \frac{\mu(n)}{n} &= \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n} + o\left(\frac{1}{\log x}\right) \\ &= \lim_{s=1} \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} + o\left(\frac{1}{\log x}\right) \\ &= o\left(\frac{1}{\log x}\right); \end{aligned}\]
wenn daher
\[\begin{aligned} \alpha_n &= \frac{\chi(n) \gamma(n)}{n}, \\ \beta_n &= \frac{\chi(n) \mu(n)}{n}, \\ c_n &= \frac{\chi(n) \mu(n) \nu(n)}{n} \end{aligned}\]
\Pg{691}gesetzt wird, ist
\[\begin{aligned} - \sum\limits_{n=1}^{x} c_n &= - \sideset{}{'}\sum\limits_{n=1}^{x} \frac{\mu(n) \nu(n)}{n} \\ &= \sum\limits_{n=1}^{x} \alpha_n \sum\limits_{m=1}^{\frac{x}{n}} \beta_m \\ &= \sum\limits_{n=1}^{\frac{x}{\log x}} \alpha_n \sum\limits_{m=1}^{\frac{x}{n}} \beta_m + \sum\limits_{n=\frac{x}{\log x}+1}^{x} \alpha_n \sum\limits_{m=1}^{\frac{x}{n}} \beta_m \\ &= o \sum\limits_{n=1}^{\frac{x}{\log x}} \frac{\gamma(n)}{n} \frac{1}{\log \frac{x}{n}} + O \sum\limits_{n=\frac{x}{\log x}+1}^{x} \frac{\gamma(n)}{n} \\ &= o\left(\frac{1}{\log \log x} \sum\limits_{n=1}^{\frac{x}{\log x}} \frac{\gamma(n)}{n}\right) + O \sum\limits_{n=\frac{x}{\log x}+1}^{x} \frac{\gamma(n)}{n} \\ &= o\left(\frac{1}{\log \log x} \log \log \left(\frac{x}{\log x}\right)\right) + O\left(\log \log x + b - \log \log \left(\frac{x}{\log x}\right) - b\right) + o(1) \\ &= o(1) + O\left(\log \frac{\log x}{\log x - \log \log x}\right) + o(1) \\ &= o(1), \end{aligned}\]
folglich
\[\sum\limits_{n=1}^{\infty} c_n = 0.\]

\Sect{194}{§~194.\SourceMark{194}}{Behandlung der Nicht-Hauptcharaktere.}{§ 194. Behandlung der Nicht-Hauptcharaktere.}

Für einen Nicht-Hauptcharakter ist die Konvergenz des Dirichletschen Produktes der beiden (nach \Go{\Here-s-109}{§~109} und § \Go{\Here-s-173}{173}) konvergenten Reihen
\[\sum\limits_{n=1}^{\infty} \frac{\chi(n) \gamma(n)}{n} = \sum\limits_{p} \frac{\chi(p)}{p} + \sum\limits_{\substack{p, m \\ m \geq 2}} \frac{\chi(p^m)}{p^m}\]
und
\[\sum\limits_{n=1}^{\infty} \frac{\chi(n) \mu(n)}{n}\]
\Pg{692}zu beweisen. Sie folgt aus dem Satz des \Go{\Here-s-191}{§~191}, dessen Voraussetzungen wegen der nach \Go{\Here-s-121}{§~121} und § \Go{\Here-s-173}{173} richtigen Relationen
\[\sum\limits_{n=x+1}^{\infty} \frac{\chi(n) \gamma(n)}{n} = o\left(\frac{1}{\log x}\right)\]
und
\[\sum\limits_{n=x+1}^{\infty} \frac{\chi(n) \mu(n)}{n} = o\left(\frac{1}{\log x}\right)\]
erfüllt sind.

\Sect{195}{§~195.\SourceMark{195}}{Folgerungen.}{§ 195. Folgerungen.}

Es werde für nicht ganze $y$
\[P(y) = y - [y] - \frac{1}{2}\]
gesetzt, für ganze $y$
\[P(y) = 0;\]
das ist eine Funktion von der Periode $1$; nach der allgemein bewiesenen Konvergenz von
\[\sum\limits_{n \equiv l} \frac{\mu(n) \nu(n)}{n}\]
ist also für jeden zu $\pi$ kommensurablen Wert
\[\psi = \frac{2a}{k} \pi,\]
wo $k$ positiv und zu $a$ teilerfremd angenommen werden kann, die Reihe
\FA{195-1}\[\sum\limits_{n=1}^{\infty} \frac{\mu(n) \nu(n)}{n} P\left(\frac{n\psi}{2\pi}\right) \tag{1}\]
konvergent, da
\[P\left(\frac{n\psi}{2\pi}\right)\]
als Funktion von $n$ die Periode $k$ hat.

Ferner hat
\[\left| \sin \frac{n\psi}{2} \right|\]
die Periode $k$, so daß, falls $k$ nicht quadratfrei ist, auch die Reihe
\FA{195-2}\[\sum\limits_{n=1}^{\infty} \frac{\mu(n) \nu(n)}{n} \log \left| \sin \frac{n\psi}{2} \right| \tag{2}\]
\Pg{693}konvergiert; diese Reihe ist so zu verstehen, daß die Glieder mit nicht quadratfreiem $n$ Null bedeuten. In den übrigen Gliedern hat der Logarithmus gewiss einen Sinn; denn
\[\sin \frac{n\psi}{2} = 0\]
erfordert
\[\begin{gathered} \sin \frac{na}{k} \pi = 0, \\ k \mid n, \end{gathered}\]
so daß dann stets
\[\mu(n) = 0\]
ist.

Das Ziel dieses Paragraphen ist nun, die Übereinstimmung des Wertes der Reihen \FR{195-1}{(1)} und \FR{195-2}{(2)} mit zwei anderen zu beweisen, nämlich die Gleichungen zu begründen:
\FA{195-3}\[\pi \sum\limits_{n=1}^{\infty} \frac{\mu(n)\nu(n)}{n} P\left(\frac{n\psi}{2\pi}\right) = \sum\limits_{n=1}^{\infty} \frac{\gamma(n)}{n} \sin n\psi, \tag{3}\]
\FA{195-4}\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)\nu(n)}{n} \log \left| \sin \frac{n\psi}{2} \right| = \sum\limits_{n=1}^{\infty} \frac{\gamma(n)}{n} \cos n\psi, \tag{4}\]
wo also
\[\psi = \frac{2a}{k} \pi, \quad k > 0, \quad (a, k) = 1\]
ist und bei \FR{195-4}{(4)} überdies $k$ einen quadratischen Teiler $> 1$ haben muß.

Ich beginne damit, die Konvergenz der Reihen rechts in \FR{195-3}{(3)} und \FR{195-4}{(4)} zu beweisen. Wird
\[\begin{aligned} e^{\frac{2\pi a i}{k}} &= e^{\psi i} \\ &= \varepsilon \end{aligned}\]
gesetzt, so ist wegen der für $(k, l) = 1$ gültigen Relation aus \Go{\Here-s-110}{§~110}
\[\sum\limits_{p \equiv l} \frac{1}{p} = \frac{1}{h} \log \log x + A + o(1),\]
wenn $l_1, \cdots, l_h$ ein Restsystem teilerfremder Zahlen modulo $k$ ist,
\[\begin{aligned} \sum\limits_{p \leq x} \frac{\varepsilon^p}{p} &= \varepsilon^{l_1} \sum\limits_{\substack{p \equiv l_1 \\ p \leq x}} \frac{1}{p} + \cdots + \varepsilon^{l_h} \sum\limits_{\substack{p \equiv l_h \\ p \leq x}} \frac{1}{p} + \sum\limits_{\substack{p \mid k \\ p \leq x}} \frac{\varepsilon^p}{p} \\ &= \left(\varepsilon^{l_1} + \cdots + \varepsilon^{l_h}\right) \frac{1}{h} \log \log x + B + o(1), \end{aligned}\]
\Pg{694}also, da die Summe der primitiven $k$ten Einheitswurzeln
\[\varepsilon^{l_1} + \cdots + \varepsilon^{l_h} = \mu(k)\]
ist,
\[\begin{aligned} \sum\limits_{p \leq x} \frac{\varepsilon^p}{p} &= \sum\limits_{p \leq x} \frac{e^{\frac{2\pi p a i}{k}}}{p} \\ &= \sum\limits_{p \leq x} \frac{e^{p\psi i}}{p} \\ &= \sum\limits_{p \leq x} \frac{\cos p\psi}{p} + i \sum\limits_{p \leq x} \frac{\sin p\psi}{p} \\ &= \frac{\mu(k)}{h} \log \log x + B + o(1), \\ \sum\limits_{p \leq x} \frac{\cos p\psi}{p} &= \frac{\mu(k)}{h} \log \log x + B_1 + o(1), \\ \sum\limits_{p \leq x} \frac{\sin p\psi}{p} &= B_2 + o(1); \end{aligned}\]
daher konvergiert stets
\[\sum\limits_{p} \frac{\sin p\psi}{p},\]
also auch
\[\sum\limits_{n=1}^{\infty} \frac{\gamma(n)}{n} \sin n\psi,\]
und es konvergiert für alle nicht quadratfreien $k$
\[\sum\limits_{p} \frac{\cos p\psi}{p},\]
also
\[\sum\limits_{n=1}^{\infty} \frac{\gamma(n)}{n} \cos n\psi.\]

In \FR{195-3}{(3)} und \FR{195-4}{(4)} konvergieren also beide Seiten.

Um nun die Richtigkeit dieser Relationen festzustellen, verstehe ich unter $l$ irgend eine ganze Zahl und gehe von der für $s > 1$ gültigen Gleichung aus:
\FA{195-5}\[\sum\limits_{m \equiv l \pmod{k}} \frac{\mu(m)\nu(m)}{m^s} \sum\limits_{n=1}^{\infty} \frac{\varepsilon^{ln}}{n^s} = \sum\limits_{n=1}^{\infty} \frac{c_n}{n^s}, \tag{5}\]
\Pg{695}wo
\[c_n = \sum\limits_{\substack{m \equiv l \\ m \mid n}} \mu(m)\nu(m) \varepsilon^{l \frac{n}{m}}\]
ist. Hierin ist für jedes $m \equiv l$
\[\varepsilon^{l \frac{n}{m}} = \varepsilon^n;\]
denn, wenn
\[m = Mk + l\]
gesetzt wird, ist
\[\begin{aligned} \varepsilon^{l \frac{n}{m}} &= \varepsilon^{(m - Mk) \frac{n}{m}} \\ &= \varepsilon^{n - Mk \frac{n}{m}} \\ &= \varepsilon^n. \end{aligned}\]
Es ist also
\[c_n = \varepsilon^n \sum\limits_{\substack{m \equiv l \\ m \mid n}} \mu(m)\nu(m).\]

Wird die Gleichung \FR{195-5}{(5)} über $l = 1, 2, \cdots, k$ summiert, so ergibt sich für $s > 1$
\[\begin{aligned} \sum\limits_{l=1}^{k} \sum\limits_{m \equiv l} \frac{\mu(m)\nu(m)}{m^s} \sum\limits_{n=1}^{\infty} \frac{\varepsilon^{ln}}{n^s} &= \sum\limits_{l=1}^{k} \sum\limits_{n=1}^{\infty} \frac{\varepsilon^n \sum\limits_{\substack{m \equiv l \\ m \mid n}} \mu(m)\nu(m)}{n^s} \\ &= \sum\limits_{n=1}^{\infty} \frac{\varepsilon^n}{n^s} \sum\limits_{m \mid n} \mu(m)\nu(m). \end{aligned}\]

Nun ist für $s > 1$
\[-\sum\limits_{n=1}^{\infty} \frac{\mu(n)\nu(n)}{n^s} = \sum\limits_{n=1}^{\infty} \frac{\gamma(n)}{n^s} \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s},\]
also
\[\begin{aligned} -\sum\limits_{n=1}^{\infty} \frac{\gamma(n)}{n^s} &= \sum\limits_{n=1}^{\infty} \frac{\mu(n)\nu(n)}{n^s} \sum\limits_{n=1}^{\infty} \frac{1}{n^s}, \\ -\gamma(n) &= \sum\limits_{m \mid n} \mu(m)\nu(m), \end{aligned}\]
folglich
\FA{195-6}\[-\sum\limits_{l=1}^{k} \sum\limits_{m \equiv l} \frac{\mu(m)\nu(m)}{m^s} \sum\limits_{n=1}^{\infty} \frac{\varepsilon^{ln}}{n^s} = \sum\limits_{n=1}^{\infty} \frac{\gamma(n)\varepsilon^n}{n^s}. \tag{6}\]

1. Es habe $k$ einen quadratischen Teiler. In \FR{195-6}{(6)} konvergiert für $s = 1$ die rechte Seite, wie oben festgestellt wurde; ferner konvergiert in jedem der endlich vielen Glieder $l = 1, \cdots, k$ links der erste Faktor
\[\sum\limits_{m \equiv l} \frac{\mu(m)\nu(m)}{m},\]
\Pg{696}wie gleichfalls oben bewiesen wurde, und, da zufolge des sonst verschwindenden ersten Faktors nur solche $l$ in Betracht kommen, für welche $(k, l)$ quadratfrei, also $\frac{la}{k}$ gewiß nicht ganz ist, der zweite Faktor
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{\varepsilon^{ln}}{n} &= \sum\limits_{n=1}^{\infty} \frac{e^{nl\psi i}}{n} \\ &= -\log(1 - e^{l\psi i}), \end{aligned}\]
wo der Zweig des Logarithmus gemeint ist, dessen imaginärer Teil zwischen $-\pi$ und $\pi$ (und alsdann eo ipso sogar zwischen $-\frac{\pi}{2}$ und $\left.\frac{\pi}{2}\right)$ liegt. In diesem Sinne ist für reelle, nicht durch $2\pi$ teilbare $\alpha$
\[-\log(1 - e^{\alpha i}) = -\log\left(2 \left| \sin \frac{\alpha}{2} \right|\right) - \pi i P\left(\frac{\alpha}{2\pi}\right),\]
also hier
\[\sum\limits_{n=1}^{\infty} \frac{\varepsilon^{ln}}{n} = -\log\left(2 \left| \sin \frac{l\psi}{2} \right|\right) - \pi i P\left(\frac{l\psi}{2\pi}\right).\]
\FR{195-6}{(6)} ergibt also beim Grenzübergang zu $s = 1$
\[\sum\limits_{n=1}^{\infty} \frac{\gamma(n)\varepsilon^n}{n} = \sum\limits_{l=1}^{k} \sum\limits_{m \equiv l} \frac{\mu(m)\nu(m)}{m} \log\left(2 \left| \sin \frac{l\psi}{2} \right|\right) + \pi i \sum\limits_{l=1}^{k} \sum\limits_{m \equiv l} \frac{\mu(m)\nu(m)}{m} P\left(\frac{l\psi}{2\pi}\right),\]
also, da in $l = 1, \cdots, k$ nebst $m \equiv l$ einfach $m$ alle positiven ganzen Zahlen durchläuft und $k$ konvergente Reihen gliedweise addiert werden dürfen, unter Benutzung von
\[\begin{aligned} \sum\limits_{l=1}^{k} \sum\limits_{m \equiv l} \frac{\mu(m)\nu(m)}{m} \log 2 &= \log 2 \sum\limits_{m=1}^{\infty} \frac{\mu(m)\nu(m)}{m} \\ &= 0 \end{aligned}\]
\[\sum\limits_{n=1}^{\infty} \frac{\gamma(n)\varepsilon^n}{n} = \sum\limits_{n=1}^{\infty} \frac{\mu(n)\nu(n)}{n} \log \left| \sin \frac{n\psi}{2} \right| + \pi i \sum\limits_{n=1}^{\infty} \frac{\mu(n)\nu(n)}{n} P\left(\frac{n\psi}{2\pi}\right),\]
woraus durch Trennung des Reellen und Imaginären die behaupteten Gleichungen \FR{195-3}{(3)} und \FR{195-4}{(4)} folgen.

2. Es sei $k$ quadratfrei. Dann werde in \FR{195-6}{(6)} zuvörderst der imaginäre Teil genommen:
\[-\sum\limits_{l=1}^{k} \sum\limits_{m \equiv l} \frac{\mu(m)\nu(m)}{m^s} \sum\limits_{n=1}^{\infty} \frac{\sin ln\psi}{n^s} = \sum\limits_{n=1}^{\infty} \frac{\gamma(n) \sin n\psi}{n^s}.\]
Alsdann kann wegen der Konvergenz aller auftretenden Reihen zur Grenze $s = 1$ übergegangen werden, und man erhält die behauptete Relation \FR{195-3}{(3)}.

\OpenPart{part-20}{\Pg{697}Zwanzigster Teil.}{Ein Satz über Dirichletsche Reihen mit Koeffizienten $\geq 0$ und seine Anwendungen auf die Primzahltheorie.}{Zwanzigster Teil. Ein Satz über Dirichletsche Reihen mit Koeffizienten ≥0 und seine Anwendungen auf die Primzahltheorie}

\setcounter{footnote}{0}\PaperStart{65}{64. Beweis des Satzes.}
\PartTitle{Vierundsechzigstes Kapitel.}{Beweis des Satzes.}

\Sect{196}{§~196.\SourceMark{196}}{Erste Formulierung.}{§ 196. Erste Formulierung.}

\textbf{Satz:} {\itshape Es sei für $n = 1, 2, \cdots$
\[a_n \geq 0;\]
die Dirichletsche Reihe
\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
konvergiere für\footnote{Wie immer soll hier nicht gesagt sein, daß $\sigma = \gamma$ die genaue Konvergenzgerade ist. Im Gegenteil: Hier wird gerade bewiesen werden, daß die Reihe darüber hinaus konvergiert.} $\sigma > \gamma$. Es sei die für $\sigma > \gamma$ durch die Reihe definierte Funktion $f(s)$ im Punkte $s = \gamma$ regulär; dann konvergiert die Reihe über den Punkt $s = \gamma$ hinaus, d. h. die Konvergenzabszisse ist $< \gamma$.\par}

Daß die Reihe im Punkte $s = \gamma$ konvergiert, wäre hier, wo alle Koeffizienten $\geq 0$ sind, wegen der Existenz des Grenzwertes von rechts
\[\lim\limits_{s=\gamma} \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
sehr leicht zu zeigen; das genügt aber nicht.

\textbf{Beweis:} In der Umgebung von $s = \gamma + 1$ und zwar für $|s - (\gamma + 1)| < r$, wo $r > 1$ ist, ist nach Voraussetzung $f(s)$ regulär, also
\[\begin{aligned} f(s) &= \sum\limits_{n=0}^{\infty} (s - \gamma - 1)^n \frac{f^{(n)}(\gamma + 1)}{n!} \\ &= \sum\limits_{n=0}^{\infty} \frac{(s - \gamma - 1)^n}{n!} \sum\limits_{\nu=1}^{\infty} \frac{(-1)^n a_\nu \log^n \nu}{\nu^{\gamma+1}} \\ &= \sum\limits_{n=0}^{\infty} \frac{(\gamma + 1 - s)^n}{n!} \sum\limits_{\nu=1}^{\infty} \frac{a_\nu \log^n \nu}{\nu^{\gamma+1}}. \end{aligned}\]
\Pg{698}Da diese Doppelreihe für $\gamma + 1 \geq s > \gamma + 1 - r$ lauter reelle, nicht negative Glieder hat, konvergiert dort auch die durch Vertauschung der Summationsfolge entstehende Reihe
\[\begin{aligned} \sum\limits_{\nu=1}^{\infty} \frac{a_\nu}{\nu^{\gamma+1}} \sum\limits_{n=0}^{\infty} \frac{(\gamma + 1 - s)^n \log^n \nu}{n!} &= \sum\limits_{\nu=1}^{\infty} \frac{a_\nu}{\nu^{\gamma+1}} e^{(\gamma+1-s)\log \nu} \\ &= \sum\limits_{\nu=1}^{\infty} \frac{a_\nu}{\nu^s}; \end{aligned}\]
die gegebene Dirichletsche Reihe konvergiert also wegen $r > 1$ über den Punkt $\gamma$ hinaus, was zu beweisen war.

\textbf{Folgerung:} Wenn nur von einem gewissen $n = n_0$ an
\[a_n \geq 0\]
ist, bleibt der Satz offenbar bestehen, da durch Weglassung der ersten $n_0 - 1$ Glieder, d. h. einer ganzen Funktion, der vorige Fall wieder eintritt. Kurz gesagt: Die Konvergenzgerade einer Dirichletschen Reihe, deren Koeffizienten von einer gewissen Stelle an $\geq 0$ sind, trifft, wenn sie im Endlichen liegt, die reelle Achse in einem singulären Punkte der Funktion.

\Sect{197}{§~197.\SourceMark{197}}{Zweite Formulierung.}{§ 197. Zweite Formulierung.}

\textbf{Satz:} {\itshape Es sei für alle $n \geq n_0$
\[a_n \geq 0,\]
und es sei die Reihe
\FA{197-1}\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s} \tag{1}\]
für $s > \alpha$ konvergent. Es sei
\[\beta < \alpha\]
und die durch die Reihe \FR{197-1}{(1)} für $\sigma > \alpha$ definierte Funktion bei Fortsetzung längs der reellen Achse für $\alpha \geq s > \beta$ regulär. Dann konvergiert die Reihe \FR{197-1}{(1)} für $\sigma > \beta$.\par}

Es ergibt sich also gleichzeitig, daß die Funktion für $\sigma > \beta$ regulär ist.

\textbf{Beweis:} $\gamma$ sei die Konvergenzabszisse von \FR{197-1}{(1)}; nach Voraussetzung ist
\[\gamma \leq \alpha;\]
behauptet wird
\[\gamma \leq \beta.\]

\Pg{699}Wäre
\[\beta < \gamma \leq \alpha,\]
so wäre $f(s)$ in $\gamma$ regulär, also nach dem Satz des \Go{\Here-s-196}{vorigen Paragraphen} die Konvergenzabszisse $< \gamma$, was ein Widerspruch ist.

\setcounter{footnote}{0}\PaperStart{66}{65. Der Überschuß der Primzahlmenge 4y + 3 über die Primzahlmenge 4y + 1.}
\PartTitle{Fünfundsechzigstes Kapitel.}{Der Überschuß der Primzahlmenge $4y + 3$ über die Primzahlmenge $4y + 1$.}

\Sect{198}{§~198.\SourceMark{198}}{Hilfssatz über eine Funktion $F(s)$.}{§ 198. Hilfssatz über eine Funktion F(s).}

Ich bezeichne im folgenden mit fortlaufender Numerierung durch $R_1(s)$, $R_2(s), \cdots$ solche Funktionen von $s$, welche für $\sigma > 1$ und bei Fortsetzung längs der reellen Achse für $1 \geq s \geq \frac{1}{2}$ regulär sind.

Dann ist zunächst die für $\sigma > 1$ durch
\[\begin{aligned} \log \left(1 - \frac{1}{3^s} + \frac{1}{5^s} - \frac{1}{7^s} + \cdots\right) &= \log L(s) \\ &= \sum\limits_{p,m} \frac{\chi(p^m)}{m p^{ms}} \end{aligned}\]
($k = 4$, $\chi(n)$ der Nicht-Hauptcharakter) definierte Funktion
\[= R_1(s);\]
denn für $1 \geq s \geq \frac{1}{2}$ ist
\[1 - \frac{1}{3^s} + \frac{1}{5^s} - \frac{1}{7^s} + \cdots > 0.\]

Ferner ist offenbar für $\sigma > 1$
\[\sum\limits_{p,m} \frac{\chi(p^m)}{m p^{ms}} = \sum\limits_{p} \frac{\chi(p)}{p^s} + \frac{1}{2} \sum\limits_{p} \frac{\chi(p^2)}{p^{2s}} + R_2(s),\]
also
\[\begin{aligned} \sum\limits_{p} \frac{\chi(p)}{p^s} &= -\frac{1}{2} \sum\limits_{p} \frac{\chi(p^2)}{p^{2s}} + R_3(s) \\ &= -\frac{1}{2} \sum\limits_{p} \frac{1}{p^{2s}} + R_4(s). \end{aligned}\]

Andererseits ist
\[\begin{aligned} \log ((s - \tfrac{1}{2}) \zeta(2s)) &= \log \zeta(2s) + \log \left(s - \frac{1}{2}\right) \\ &= R_5(s) \end{aligned}\]
\Pg{700}und
\[\log \zeta(2s) = \sum\limits_{p} \frac{1}{p^{2s}} + R_6(s),\]
also
\[\begin{aligned} \sum\limits_{p} \frac{1}{p^{2s}} &= -\log \left(s - \frac{1}{2}\right) + R_7(s), \\ \sum\limits_{p} \frac{\chi(p)}{p^s} &= \frac{1}{2} \log \left(s - \frac{1}{2}\right) + R_8(s). \end{aligned}\]
Das besagt natürlich nicht etwa, daß die Reihe links für $s > \frac{1}{2}$ konvergiert. Für $\sigma = 1$ ist es zufällig noch bekannt.

Es sei nun $f(x)$ die Anzahl der Primzahlen $4y + 1 \leq x$, $g(x)$ die Anzahl der Primzahlen $4y + 3 \leq x$,
\[g(x) - f(x) = P(x).\]
Dann ist für $\sigma > 1$
\[\begin{aligned} \sum\limits_{p} \frac{\chi(p)}{p^s} &= -\sum\limits_{n=2}^{\infty} \frac{P(n) - P(n - 1)}{n^s} \\ &= -\sum\limits_{n=2}^{\infty} P(n) \left(\frac{1}{n^s} - \frac{1}{(n + 1)^s}\right). \end{aligned}\]
Nun wurde in \Go{\Here-s-181}{§~181}, \FR{181-1}{(1)} ausgerechnet:
\FA{198-1}\[\left| \frac{1}{n^s} - \frac{1}{(n + 1)^s} - \frac{s}{n^{s+1}} \right| \leq |s| \, |s + 1| \frac{1}{n^{\sigma+2}}; \tag{1}\]
da
\[\sum\limits_{n=2}^{\infty} P(n) \left(\frac{1}{n^s} - \frac{1}{(n + 1)^s} - \frac{s}{n^{s+1}}\right)\]
somit für $\sigma > 0$ eine reguläre Funktion darstellt, ist für $\sigma > 1$
\[\begin{aligned} \sum\limits_{p} \frac{\chi(p)}{p^s} &= -s \sum\limits_{n=2}^{\infty} \frac{P(n)}{n^{s+1}} + R_9(s), \\ \sum\limits_{n=2}^{\infty} \frac{P(n)}{n^{s+1}} &= -\frac{1}{2s} \log \left(s - \frac{1}{2}\right) + R_{10}(s). \end{aligned}\]

Ferner ist für $\sigma > \frac{1}{2}$
\[\begin{aligned} \sum\limits_{n=2}^{\infty} \frac{\frac{\sqrt{n}}{\log n}}{n^{s+1}} &= \sum\limits_{n=2}^{\infty} \frac{1}{\log n \cdot n^{s+\frac{1}{2}}} \\ &= \sum\limits_{n=2}^{\infty} \frac{1}{\log n} \left(\frac{1}{n^{s+\frac{1}{2}}} - \frac{1}{n^{2+\frac{1}{2}}}\right) + c \end{aligned}\]
\Pg{701}
\[\begin{aligned}{}&= \int\limits_{s}^{2} (\zeta(u + \tfrac{1}{2}) - 1)\, du + c \\ &= \int\limits_{s}^{2} \frac{du}{u - \frac{1}{2}} + R_{11}(s) \\ &= - \log \left( s - \frac{1}{2} \right) + R_{12}(s). \end{aligned}\]

Für $\sigma > 1$ ist daher, wenn eine analytische Funktion $F(s)$ dort durch
\[F(s) = \sum\limits_{n=2}^{\infty} \frac{P(n) - \frac{\sqrt{n}}{\log n}}{n^{s+1}}\]
definiert wird,
\[\begin{aligned} F(s) &= \left( - \frac{1}{2s} + 1 \right) \log \left( s - \frac{1}{2} \right) + R_{10}(s) - R_{12}(s) \\ &= \frac{1}{s} \left( s - \frac{1}{2} \right) \log \left( s - \frac{1}{2} \right) + R_{13}(s). \end{aligned}\]

Die Funktion $F(s)$ ist also bei direkter Fortsetzung für $1 \geq s > \frac{1}{2}$ regulär, für $s = \frac{1}{2}$ singulär, aber so, daß bei zu $\frac{1}{2}$ abnehmendem $s$ ihr Limes existiert.

\Sect{199}{§~199.\SourceMark{199}}{Beweis des Satzes über $P(x)$.}{§ 199. Beweis des Satzes über P(x).}

Es soll nun der Satz bewiesen werden:

\textbf{Satz:} {\itshape Die Ungleichung
\[\left| \frac{P(x)}{\frac{\sqrt{x}}{\log x}} - 1 \right| < \delta\]
ist bei gegebenem $\delta > 0$ immer wieder erfüllt; d. h. es ist für ein $x = x(\xi, \delta) > \xi$
\[- \delta \frac{\sqrt{x}}{\log x} < P(x) - \frac{\sqrt{x}}{\log x} < \delta \frac{\sqrt{x}}{\log x} \cdot\]
\par}

\textbf{Beweis:} Wäre der Satz falsch, so wäre
\[Q(x) = \frac{P(x)}{\frac{\sqrt{x}}{\log x}} - 1\]
von einer gewissen Stelle an nie dem Intervall
\FA{199-1}\[- \delta < Q(x) < \delta \tag{1}\]
\Pg{702}angehörig. Nun ist $Q(x)$ als Funktion des stetigen $x > 1$ so beschaffen, daß es innerhalb zweier konsekutiver ganzer Zahlen stetig, für jede ganze Zahl nach rechts stetig ist und beim Durchgang durch eine ganze Zahl entweder auch stetig bleibt\footnote{Wenn nämlich $n$ keine Primzahl $> 2$ ist.} oder einen Sprung
\[\lim\limits_{\varepsilon = 0} (Q(x) - Q(x - \varepsilon))\]
macht, welcher genau
\[= \pm \frac{1}{\frac{\sqrt{x}}{\log x}}\]
ist, also für $x = \infty$ den Limes $0$ hat. Wenn daher \FR{199-1}{(1)} von einer gewissen Stelle an nie mehr gilt, so muß entweder für alle hinreichend großen $x$
\[Q(x) \geq \delta\]
oder für alle hinreichend großen $x$
\[Q(x) \leq - \delta\]
sein. Denn ohne Betreten des Innern von $(- \delta \cdots \delta)$ kann eben $Q(x)$ nicht mehr darüber hinweg, wenn nur $x$ groß genug ist.

1. Es sei für $x \geq n_0$ ($n_0 \geq 2$ und ganz)
\FA{199-2}\[Q(x) \geq \delta. \tag{2}\]
Dann erfüllt die für $\sigma > 1$ konvergente Dirichletsche Reihe
\FA{199-3}\[F(s) = \sum\limits_{n=2}^{\infty} \frac{P(n) - \frac{\sqrt{n}}{\log n}}{n^{s+1}} \tag{3}\]
die Voraussetzungen des Satzes aus \Go{\Here-s-197}{§~197} mit $\alpha = 1$, $\beta = \frac{1}{2}$. Daher konvergiert die Reihe \FR{199-3}{(3)} für $s > \frac{1}{2}$; dort wäre
\FA{199-4}\[\begin{aligned} F(s) &\geq - \sum\limits_{n=2}^{n_0 - 1} \frac{\left| P(n) - \frac{\sqrt{n}}{\log n} \right|}{n^{s+1}} + \sum\limits_{n=n_0}^{\infty} \frac{\delta \frac{\sqrt{n}}{\log n}}{n^{s+1}} \\ &\geq - \sum\limits_{n=2}^{n_0 - 1} \frac{\left| P(n) - \frac{\sqrt{n}}{\log n} \right|}{n^{\frac{3}{2}}} + \delta \sum\limits_{n=n_0}^{\infty} \frac{1}{n^{s + \frac{1}{2}} \log n} \cdot \end{aligned} \tag{4}\]
Nun existiert nach dem Ergebnis des \Go{\Here-s-198}{vorigen Paragraphen}
\[\lim\limits_{s = \frac{1}{2}} F(s).\]
\Pg{703}Aber die rechte Seite von \FR{199-4}{(4)} wächst mit zu $\frac{1}{2}$ abnehmendem $s$ über alle Grenzen; denn
\[\sum\limits_{n=2}^{\infty}\frac{1}{n\log n}\]
divergiert; nach Annahme von $\omega$ ist wegen dieser Divergenz bei passendem $y$
\[\begin{gathered}\sum\limits_{n=n_0}^{y}\frac{1}{n\log n}>\omega,\\ \lim\limits_{s=\frac{1}{2}}\sum\limits_{n=n_0}^{y}\frac{1}{n^{s+\frac{1}{2}}\log n}>\omega,\\ \begin{aligned}\liminf\limits_{s=\frac{1}{2}}\sum\limits_{n=n_0}^{\infty}\frac{1}{n^{s+\frac{1}{2}}\log n}&\geq\liminf\limits_{s=\frac{1}{2}}\sum\limits_{n=n_0}^{y}\frac{1}{n^{s+\frac{1}{2}}\log n}\\ &>\omega,\end{aligned}\end{gathered}\]
d. h.
\[\lim\limits_{s=\frac{1}{2}}\sum\limits_{n=2}^{\infty}\frac{1}{n^{s+\frac{1}{2}}\log n}=\infty.\]
\FR{199-4}{(4)} enthält also einen Widerspruch; daher ist die Annahme \FR{199-2}{(2)} unzulässig.

2. Es sei für $x\geq n_0$ ($n_0\geq 2$ und ganz)
\[Q(x)\leq-\delta.\]
Dann liefert die Betrachtung von
\[\begin{aligned}-F(s)&=\sum\limits_{n=2}^{\infty}\frac{-\left(P(n)-\frac{\sqrt{n}}{\log n}\right)}{n^{s+1}}\\ &=\sum\limits_{n=2}^{\infty}\frac{-Q(n)\frac{\sqrt{n}}{\log n}}{n^{s+1}}\\ &=\sum\limits_{n=2}^{\infty}\frac{-Q(n)}{n^{s+\frac{1}{2}}\log n}\end{aligned}\]
ganz denselben Widerspruch.

Natürlich beweist man genau ebenso, daß z. B. immer wieder sogar
\[-\frac{\delta}{\log\log x}<Q(x)<\frac{\delta}{\log\log x}\]
\Pg{704}ist. Denn es ist bei jedem $x>1$ für zu 0 abnehmendes $\varepsilon$ einerseits
\[\lim\limits_{\varepsilon=0}\log\log(x+\varepsilon)\,Q(x+\varepsilon)=\log\log x\,Q(x),\]
andererseits
\[\begin{aligned}\lim\limits_{\varepsilon=0}\log\log(x-\varepsilon)\,Q(x-\varepsilon)&=\log\log x\lim\limits_{\varepsilon=0}Q(x-\varepsilon)\\ &=\log\log x\left(Q(x)+O\left(\frac{\log x}{\sqrt{x}}\right)\right)\\ &=\log\log x\,Q(x)+o(1),\end{aligned}\]
und die Reihe
\[\sum\limits_{n=3}^{\infty}\frac{1}{n\log n\log\log n}\]
ist divergent, worauf es hier beim Beweise allein ankommt.

Selbstverständlich ist auch immer wieder für passend wählbare ganzzahlige $x=n$
\[-\delta<Q(n)<\delta\]
und sogar für unendlich viele ganzzahlige $n$
\[-\frac{\delta}{\log\log n}<Q(n)<\frac{\delta}{\log\log n},\]
da ja
\[\begin{aligned}{}&\log\log x\,Q(x)-\log\log[x]\,Q([x])\\ &=(\log\log x-\log\log[x])\,Q(x)+(Q(x)-Q([x]))\log\log[x]\\ &=O\left(\frac{1}{x\log x}\right)O(\sqrt{x})+P(x)\left(\frac{1}{\frac{\sqrt{x}}{\log x}}-\frac{1}{\frac{\sqrt{[x]}}{\log[x]}}\right)\log\log[x]\\ &=O\left(\frac{1}{\sqrt{x}\log x}\right)+O\left(\frac{x}{\log x}\cdot\frac{\log x}{x\sqrt{x}}\log\log x\right)\\ &=O\left(\frac{\log\log x}{\sqrt{x}}\right)\\ &=o(1)\end{aligned}\]
ist.

\Sect{200}{§~200.\SourceMark{200}}{Bemerkungen über beliebige $k$.}{§ 200. Bemerkungen über beliebige k.}

Es versteht sich von selbst, daß der Satz über $P(n)$ gültig bleibt, wenn $P(n)$\Sic{36} den Überschuß der Primzahlmenge $6y+5\leq x$ über die Primzahlmenge $6y+1\leq x$ bezeichnet. Denn auch hier ist $h=2$ und für $\frac{1}{2}\leq s\leq 1$ \Pg{705}
\[\begin{aligned}L(s)&=\sum\limits_{n=1}^{\infty}\frac{\chi(n)}{n^s}\\ &=1-\frac{1}{5^s}+\frac{1}{7^s}-\frac{1}{11^s}+\cdots\end{aligned}\]
wegen der alternierenden Vorzeichen von Null verschieden, also $\log L(s)$ dort regulär, und alles andere bleibt völlig ungeändert.

Im allgemeinen Fall zweier zu vergleichender arithmetischer Progressionen modulo $k$ kann man über die Funktionen $L_{\varkappa}(s)$ nicht aussagen, daß sie für $\frac{1}{2}\leq s\leq 1$ nicht verschwinden, sondern nur, daß sie für $s=1$ nicht verschwinden. D. h. zu $k$ gibt es immerhin ein $\Theta<1$ derart, daß für $\Theta<s\leq 1$ die $h$ Funktionen nicht verschwinden. Es sei gleich $\Theta$ genau die größte der reellen Nullstellen aller $h$ Funktionen zusammen. Dann ist jedenfalls
\[\Theta<1,\]
und es besteht der gleich in der etwas schärferen Form des ganzzahligen $n$ formulierte

\textbf{Satz:} {\itshape Es seien $l$ und $l'$ zwei modulo $k$ inkongruente zu $k$ teilerfremde Zahlen, $f(x)$ die Anzahl der Primzahlen $ky+l\leq x$ und $g(x)$ die Anzahl der Primzahlen $ky+l'\leq x$. Dann ist bei gegebenem $\delta>0$ für passend gewählte beliebig große ganzzahlige $n$\par}

{\itshape 1. im Falle $\Theta<\frac{1}{2}$, wenn $\lambda$ bzw. $\lambda'$ die Lösungszahl modulo $k$ von
\[x^2\equiv l\pmod{k}\]
bzw.
\[x^2\equiv l'\pmod{k}\]
bezeichnet,
\[\left|\frac{g(n)-f(n)}{\frac{\sqrt{n}}{\log n}}+\frac{\lambda'-\lambda}{h}\right|<\delta;\]
\par}

{\itshape 2. im Falle $\Theta=\frac{1}{2}$, wenn $L_{\varkappa}(s)$ in $\frac{1}{2}$ von der Ordnung $a_{\varkappa}$ verschwindet,
\[\left|\frac{g(n)-f(n)}{\frac{\sqrt{n}}{\log n}}+\frac{1}{h}\left(2\sum\limits_{\varkappa=1}^{h}a_{\varkappa}\left(\frac{1}{\chi_{\varkappa}(l')}-\frac{1}{\chi_{\varkappa}(l)}\right)+\lambda'-\lambda\right)\right|<\delta;\]
\par}

{\itshape 3. im Falle $\frac{1}{2}<\Theta<1$, wenn $L_{\varkappa}(s)$ in $\Theta$ von der Ordnung $a_{\varkappa}$ verschwindet,
\[\left|\frac{g(n)-f(n)}{\frac{n^{\Theta}}{\log n}}+\frac{1}{\Theta h}\sum\limits_{\varkappa=1}^{h}a_{\varkappa}\left(\frac{1}{\chi_{\varkappa}(l')}-\frac{1}{\chi_{\varkappa}(l)}\right)\right|<\delta.\]
\par}

\Pg{706}\textbf{Beweis:} Es ist für $\sigma>1$
\[\sum\limits_{\substack{p,m\\ p^m\equiv l}}\frac{1}{mp^{ms}}=\frac{1}{h}\sum\limits_{\varkappa=1}^{h}\frac{1}{\chi_{\varkappa}(l)}\log L_{\varkappa}(s)\]
und
\[\sum\limits_{\substack{p,m\\ p^m\equiv l'}}\frac{1}{mp^{ms}}=\frac{1}{h}\sum\limits_{\varkappa=1}^{h}\frac{1}{\chi_{\varkappa}(l')}\log L_{\varkappa}(s).\]

1. Im Falle $\Theta<\frac{1}{2}$ ist also für $\sigma>1$
\[\begin{aligned}\sum\limits_{\substack{p,m\\ p^m\equiv l}}\frac{1}{mp^{ms}}&=\frac{1}{h}\log\frac{1}{s-1}+R_1(s),\\ \sum\limits_{p\equiv l}\frac{1}{p^s}+\frac{1}{2}\sum\limits_{p^2\equiv l}\frac{1}{p^{2s}}&=\frac{1}{h}\log\frac{1}{s-1}+R_2(s),\\ \sum\limits_{p\equiv l'}\frac{1}{p^s}+\frac{1}{2}\sum\limits_{p^2\equiv l'}\frac{1}{p^{2s}}&=\frac{1}{h}\log\frac{1}{s-1}+R_3(s),\\ \sum\limits_{n=2}^{\infty}\frac{f(n)-f(n-1)-g(n)+g(n-1)}{n^s}&=\sum\limits_{p\equiv l}\frac{1}{p^s}-\sum\limits_{p\equiv l'}\frac{1}{p^s}\\ &=-\frac{1}{2}\sum\limits_{p^2\equiv l}\frac{1}{p^{2s}}+\frac{1}{2}\sum\limits_{p^2\equiv l'}\frac{1}{p^{2s}}+R_4(s)\\ &=-\frac{1}{2}\sum\limits_{\nu=1}^{\lambda}\sum\limits_{p\equiv l_{\nu}}\frac{1}{p^{2s}}+\frac{1}{2}\sum\limits_{\nu=1}^{\lambda'}\sum\limits_{p\equiv l'_{\nu}}\frac{1}{p^{2s}}+R_4(s),\end{aligned}\]
wenn $l_1,\cdots,l_{\lambda},l'_1,\cdots,l'_{\lambda'}$ die betreffenden Restklassen bezeichnen. Da nun für jede Restklasse $\varrho$
\[\begin{aligned}\sum\limits_{p\equiv\varrho}\frac{1}{p^{2s}}&=\frac{1}{h}\log\frac{1}{2s-1}+R_5(s)\\ &=-\frac{1}{h}\log\left(s-\frac{1}{2}\right)+R_6(s)\end{aligned}\]
ist, so ist
\[\sum\limits_{n=2}^{\infty}\frac{f(n)-f(n-1)-g(n)+g(n-1)}{n^s}=-\frac{1}{2h}(\lambda'-\lambda)\log\left(s-\frac{1}{2}\right)+R_7(s).\]
Es werde
\[g(n)-f(n)=P(n)\]
\Pg{707}gesetzt, so daß die linke Seite der vorangehenden Gleichung
\[-\sum\limits_{n=2}^{\infty}\frac{P(n)-P(n-1)}{n^s}\]
wird; dann ergibt sich wegen der in \Go{\Here-s-198}{§~198} festgestellten und natürlich auch für unser $P(n)$ gültigen Relation
\[s\sum\limits_{n=2}^{\infty}\frac{P(n)}{n^{s+1}}=\sum\limits_{n=2}^{\infty}\frac{P(n)-P(n-1)}{n^s}+R_8(s)\]
weiter
\[\begin{aligned}\sum\limits_{n=2}^{\infty}\frac{P(n)}{n^{s+1}}&=\frac{1}{s}\sum\limits_{n=2}^{\infty}\frac{P(n)-P(n-1)}{n^s}+R_9(s)\\&=\frac{\lambda'-\lambda}{2h}\frac{1}{s}\log\left(s-\frac{1}{2}\right)+R_{10}(s)\end{aligned}\]
und hieraus in Verbindung mit der in \Go{\Here-s-198}{§~198} schon benutzten Beziehung
\[\sum\limits_{n=2}^{\infty}\frac{\frac{\sqrt{n}}{\log n}}{n^{s+1}}=-\log\left(s-\frac{1}{2}\right)+R_{11}(s)\]
für die durch die Dirichletsche Reihe
\[\sum\limits_{n=2}^{\infty}\frac{P(n)+\frac{\lambda'-\lambda}{h}\frac{\sqrt{n}}{\log n}}{n^{s+1}}\]
in der Halbebene $\sigma>1$ definierte Funktion $F(s)$
\[\begin{aligned}F(s)&=\left(\frac{\lambda'-\lambda}{2h}\frac{1}{s}-\frac{\lambda'-\lambda}{h}\right)\log\left(s-\frac{1}{2}\right)+R_{12}(s)\\&=-\frac{\lambda'-\lambda}{h}\frac{1}{s}\left(s-\frac{1}{2}\right)\log\left(s-\frac{1}{2}\right)+R_{12}(s);\end{aligned}\]
daher ist $F(s)$ für $1\geq s>\frac{1}{2}$ regulär und für $s=\frac{1}{2}$ entweder regulär $(\lambda=\lambda')$ oder singulär $(\lambda\gtrless\lambda')$, jedenfalls aber so beschaffen, daß
\[\lim\limits_{s=\frac{1}{2}}F(s)\]
existiert.

Die Funktion
\[Q(n)=\frac{P(n)}{\frac{\sqrt{n}}{\log n}}+\frac{\lambda'-\lambda}{h}\]
\Pg{708}erleidet nun beim Übergang von $n$ zu $n+1$ die Änderung
\[\begin{aligned}Q(n+1)-Q(n)&=\frac{P(n+1)}{\frac{\sqrt{n+1}}{\log(n+1)}}-\frac{P(n)}{\frac{\sqrt{n}}{\log n}}\\&=\frac{P(n)+O(1)}{\frac{\sqrt{n+1}}{\log(n+1)}}-\frac{P(n)}{\frac{\sqrt{n}}{\log n}}\\&=P(n)\left(\frac{\log(n+1)}{\sqrt{n+1}}-\frac{\log n}{\sqrt{n}}\right)+O\left(\frac{\log n}{\sqrt{n}}\right)\\&=O\left(\frac{n}{\log n}\frac{\log n}{n\sqrt{n}}\right)+O\left(\frac{\log n}{\sqrt{n}}\right)\\&=O\left(\frac{\log n}{\sqrt{n}}\right)\\&=o(1).\end{aligned}\]
Wäre daher die Behauptung falsch, d. h. von einer gewissen Stelle an nie
\[-\delta<Q(n)<\delta,\]
so wäre entweder für alle hinreichend großen $n$
\[Q(n)\geq\delta\]
oder für alle hinreichend großen $n$
\[Q(n)\leq-\delta.\]

Von jetzt an geht der Beweis wie in \Go{\Here-s-199}{§~199} zu Ende, und der erste Teil des Satzes ist bewiesen.

Bei dem in \Go{\Here-s-198}{§§~198}--\Go{\Here-s-199}{199} behandelten Beispiel ist
\[k=4,\ h=2,\ l=1,\ l'=3,\ \lambda=2,\ \lambda'=0.\]

2. Im Falle $\Theta=\frac{1}{2}$ möge $L_{\varkappa}(s)\,(\varkappa=1,\cdots,h)$ in $s=\frac{1}{2}$ von der Ordnung $a_{\varkappa}$ verschwinden, wo also nicht alle $a_{\varkappa}$ Null sind; übrigens ist jedenfalls
\[a_1=0.\]
Dann ist
\[\sum\limits_{\substack{p,m\\p^m\equiv l}}\frac{1}{mp^{ms}}=\frac{1}{h}\log\frac{1}{s-1}+\frac{1}{h}\sum\limits_{\varkappa=1}^{h}\frac{a_{\varkappa}}{\chi_{\varkappa}(l)}\log\left(s-\frac{1}{2}\right)+R_{13}(s);\]
wegen
\[\sum\limits_{\substack{p,m\\m\geq 3\\p^m\equiv l}}\frac{1}{mp^{ms}}=R_{14}(s)\]
\Pg{709}nebst
\[\frac{1}{2}\sum\limits_{p^2\equiv l}\frac{1}{p^{2s}}=-\frac{\lambda}{2h}\log\left(s-\frac{1}{2}\right)+R_{15}(s)\]
ist daher
\[\sum\limits_{p\equiv l}\frac{1}{p^s}=\frac{1}{h}\log\frac{1}{s-1}+\frac{1}{h}\left(\sum\limits_{\varkappa=1}^{h}\frac{a_{\varkappa}}{\chi_{\varkappa}(l)}+\frac{\lambda}{2}\right)\log\left(s-\frac{1}{2}\right)+R_{16}(s),\]
ebenso
\[\sum\limits_{p\equiv l'}\frac{1}{p^s}=\frac{1}{h}\log\frac{1}{s-1}+\frac{1}{h}\left(\sum\limits_{\varkappa=1}^{h}\frac{a_{\varkappa}}{\chi_{\varkappa}(l')}+\frac{\lambda'}{2}\right)\log\left(s-\frac{1}{2}\right)+R_{17}(s),\]
folglich
\[\begin{aligned}\sum\limits_{n=2}^{\infty}\frac{f(n)-f(n-1)-g(n)+g(n-1)}{n^s}=&-\frac{1}{h}\left(\sum\limits_{\varkappa=1}^{h}a_{\varkappa}\left(\frac{1}{\chi_{\varkappa}(l')}-\frac{1}{\chi_{\varkappa}(l)}\right)+\frac{\lambda'-\lambda}{2}\right)\log\left(s-\frac{1}{2}\right)\\&+R_{18}(s),\end{aligned}\]
woraus jetzt, da nur der Zahlenfaktor von $\log\left(s-\frac{1}{2}\right)$ sich geändert hat, alles weitere wie oben folgt.

3. Im Falle $\frac{1}{2}<\Theta<1$ mögen jetzt abweichend vom Bisherigen $R_{19}(s),\cdots$ Funktionen bedeuten, welche für $\sigma>1$ und $\Theta\leq s\leq 1$ regulär sind. Dann ist, wenn $L_{\varkappa}(s)$ in $\Theta$ von der Ordnung $a_{\varkappa}$ verschwindet,
\[\begin{aligned}\sum\limits_{\substack{p,m\\p^m\equiv l}}\frac{1}{mp^{ms}}&=\frac{1}{h}\log\frac{1}{s-1}+\frac{1}{h}\sum\limits_{\varkappa=1}^{h}\frac{a_{\varkappa}}{\chi_{\varkappa}(l)}\log(s-\Theta)+R_{19}(s),\\\sum\limits_{p\equiv l}\frac{1}{p^s}&=\sum\limits_{\substack{p,m\\p^m\equiv l}}\frac{1}{mp^{ms}}+R_{20}(s)\\&=\frac{1}{h}\log\frac{1}{s-1}+\frac{1}{h}\sum\limits_{\varkappa=1}^{h}\frac{a_{\varkappa}}{\chi_{\varkappa}(l)}\log(s-\Theta)+R_{21}(s),\\\sum\limits_{p\equiv l'}\frac{1}{p^s}&=\frac{1}{h}\log\frac{1}{s-1}+\frac{1}{h}\sum\limits_{\varkappa=1}^{h}\frac{a_{\varkappa}}{\chi_{\varkappa}(l')}\log(s-\Theta)+R_{22}(s),\\\sum\limits_{n=2}^{\infty}\frac{f(n)-f(n-1)-g(n)+g(n-1)}{n^s}&=\frac{1}{h}\sum\limits_{\varkappa=1}^{h}a_{\varkappa}\left(\frac{1}{\chi_{\varkappa}(l)}-\frac{1}{\chi_{\varkappa}(l')}\right)\log(s-\Theta)+R_{23}(s),\\\sum\limits_{n=2}^{\infty}\frac{P(n)}{n^{s+1}}&=\frac{1}{h}\sum\limits_{\varkappa=1}^{h}a_{\varkappa}\left(\frac{1}{\chi_{\varkappa}(l')}-\frac{1}{\chi_{\varkappa}(l)}\right)\frac{1}{s}\log(s-\Theta)+R_{24}(s),\end{aligned}\]
\Pg{710}woraus wegen
\[\begin{aligned}\sum\limits_{n=2}^{\infty}\frac{\frac{n^{\Theta}}{\log n}}{n^{s+1}}&=\sum\limits_{n=2}^{\infty}\frac{1}{n^{s+1-\Theta}\log n}\\&=\int\limits_{s}^{2}(\zeta(u+1-\Theta)-1)du+c\\&=-\log(s-\Theta)+R_{25}(s)\end{aligned}\]
folgt:
\[\begin{aligned}F(s)&=\sum\limits_{n=2}^{\infty}\frac{P(n)+\frac{1}{\Theta h}\sum\limits_{\varkappa=1}^{h}a_{\varkappa}\left(\frac{1}{\chi_{\varkappa}(l')}-\frac{1}{\chi_{\varkappa}(l)}\right)\frac{n^{\Theta}}{\log n}}{n^{s+1}}\\&=-\frac{1}{h}\sum\limits_{\varkappa=1}^{h}a_{\varkappa}\left(\frac{1}{\chi_{\varkappa}(l')}-\frac{1}{\chi_{\varkappa}(l)}\right)\frac{1}{\Theta}\cdot\frac{1}{s}(s-\Theta)\log(s-\Theta)+R_{26}(s).\end{aligned}\]

Nun erleidet die Funktion
\[Q(n)=\frac{P(n)}{\frac{n^{\Theta}}{\log n}}+\frac{1}{\Theta h}\sum\limits_{\varkappa=1}^{h}a_{\varkappa}\left(\frac{1}{\chi_{\varkappa}(l')}-\frac{1}{\chi_{\varkappa}(l)}\right)\]
beim Übergang von $n$ zu $n+1$ die Änderung
\[\begin{aligned}\frac{P(n)+O(1)}{\frac{(n+1)^{\Theta}}{\log(n+1)}}-\frac{P(n)}{\frac{n^{\Theta}}{\log n}}&=P(n)\left(\frac{\log(n+1)}{(n+1)^{\Theta}}-\frac{\log n}{n^{\Theta}}\right)+O\left(\frac{\log n}{n^{\Theta}}\right)\\&=O\left(\frac{n}{\log n}\frac{\log n}{n^{\Theta+1}}\right)+O\left(\frac{\log n}{n^{\Theta}}\right)\\&=O\left(\frac{\log n}{n^{\Theta}}\right)\\&=o(1),\end{aligned}\]
woraus sich alles weitere wie oben ergibt.

Wenn man mit einer weniger komplizierten Vergleichsfunktion zufrieden ist, kann man natürlich die lange Konstante im Wortlaut des Satzes ersparen und z. B.,
\[\Theta_1=\operatorname{Max}\left(\tfrac{1}{2},\Theta\right)\]
gesetzt, in allen Fällen schließen: Es ist für unendlich viele ganzzahlige $n$
\[\frac{|g(n)-f(n)|}{n^{\Theta_1}}<\delta.\]
In der Tat folgt aus dem in allen drei Fällen des Satzes mit konstantem $B$ gültigen Wortlaut \Pg{711}
\[\left|\frac{g(n)-f(n)}{\frac{n^{\Theta_1}}{\log n}}-B\right|<\delta\]
weiter
\[\begin{aligned}\left|\frac{g(n)-f(n)}{n^{\Theta_1}}-\frac{B}{\log n}\right|&<\frac{\delta}{\log n},\\ \left|\frac{g(n)-f(n)}{n^{\Theta_1}}\right|&<\frac{|B|+\delta}{\log n},\end{aligned}\]
was für alle hinreichend großen $n$ kleiner als $\delta$ ist.

\setcounter{footnote}{0}\PaperStart{67}{66. Sätze über π(x).}
\PartTitle{Sechsundsechzigstes Kapitel.}{Sätze über $\pi(x)$.}

\Sect{201}{§~201.\SourceMark{201}}{Angabe der Behauptungen.}{§ 201. Angabe der Behauptungen.}

Es sei $\pi(x)$ die Anzahl der Primzahlen $\leq x$,
\[\begin{aligned}\varrho(x)&=\pi(x)+\frac{1}{2}\pi(\sqrt{x})+\frac{1}{3}\pi(\sqrt[3]{x})+\cdots\\ &=\sum\limits_{p^m\leq x}\frac{1}{m}.\end{aligned}\]

Das genaueste über $\pi(x)$ und $\varrho(x)$ bekannte\footnote{Vgl. \Go{\Here-s-81}{§~81}.} Resultat lautet:
\[\begin{aligned}\pi(x)&=\int\limits_2^x\frac{du}{\log u}+O\left(xe^{-\alpha\sqrt{\log x}}\right),\\ \varrho(x)&=\int\limits_2^x\frac{du}{\log u}+O\left(xe^{-\alpha\sqrt{\log x}}\right).\end{aligned}\]

Ferner ist bekannt\footnote{Vgl. \Go{\Here-s-94}{§~94}.}, wenn auch vielleicht (nämlich, falls in Wahrheit $\Theta=1$ ist) wertlos: Falls $\Theta$ die obere Grenze der reellen Teile der Nullstellen von $\zeta(s)$ bezeichnet, ist
\[\begin{aligned}\pi(x)&=\int\limits_2^x\frac{du}{\log u}+O(x^{\Theta}\log x),\\ \varrho(x)&=\int\limits_2^x\frac{du}{\log u}+O(x^{\Theta}\log x).\end{aligned}\]

\Pg{712}Schließlich ist leicht ersichtlich\footnote{Für $\pi(x)$ war dies schon in \Go{\Here-s-93}{§~93} bewiesen.}, daß für $\beta<\frac{1}{2}$ weder
\[\pi(x)=\int\limits_2^x\frac{du}{\log u}+O(x^{\beta})\]
noch
\[\varrho(x)=\int\limits_2^x\frac{du}{\log u}+O(x^{\beta})\]
sein kann; denn dann wäre
\[\pi(x)-\sum\limits_{n=2}^{x}\frac{1}{\log n}=O(x^{\beta})\]
bzw.
\[\varrho(x)-\sum\limits_{n=2}^{x}\frac{1}{\log n}=O(x^{\beta}),\]
und dies würde besagen, daß die durch die zugehörigen Dirichletschen Reihen definierten Funktionen
\FA{201-1}\[\log\zeta(s)-\sum\limits_{m=2}^{\infty}\frac{1}{m}\sum\limits_{p}\frac{1}{p^{ms}}+\int\limits_{\infty}^{s}(\zeta(u)-1)\,du\tag{1}\]
bzw.
\[\log\zeta(s)+\int\limits_{\infty}^{s}(\zeta(u)-1)\,du\]
für $\sigma\geq\frac{1}{2}$ regulär sind, was für die komplexen Wurzeln von $\zeta(s)$, deren es in jener Halbebene unendlich viele gibt (und bei \FR{201-1}{(1)} überdies für $s=\frac{1}{2}$) nicht zutrifft.

In ganz anderer Richtung befinden sich nun folgende vier tiefer liegenden

\textbf{Sätze:} {\itshape 1. Bei gegebenem $\delta>0$ ist immer wieder einmal
\[\varrho(x)-\int\limits_2^x\frac{du}{\log u}>x^{\Theta-\delta}\]
und immer wieder einmal
\[\varrho(x)-\int\limits_2^x\frac{du}{\log u}<-x^{\Theta-\delta}.\]
\par}

\Pg{713}{\itshape 2. Es ist immer wieder einmal
\[\pi(x)-\int\limits_2^x\frac{du}{\log u}+\frac{1}{2}\int\limits_2^{\sqrt{x}}\frac{du}{\log u}>x^{\Theta-\delta}\]
und immer wieder einmal
\[\pi(x)-\int\limits_2^x\frac{du}{\log u}+\frac{1}{2}\int\limits_2^{\sqrt{x}}\frac{du}{\log u}<-x^{\Theta-\delta}.\]
\par}

{\itshape 3. $c$ sei größer als der kleinste absolute Betrag einer nicht reellen Nullstelle von $\zeta(s)$. Dann ist immer wieder einmal
\[\varrho(x)-\int\limits_2^x\frac{du}{\log u}>\frac{1}{c}\,\frac{\sqrt{x}}{\log x}\]
und immer wieder einmal
\[\varrho(x)-\int\limits_2^x\frac{du}{\log u}<-\frac{1}{c}\,\frac{\sqrt{x}}{\log x}.\]
\par}

{\itshape 4. Es ist immer wieder einmal
\[\pi(x)-\int\limits_2^x\frac{du}{\log u}+\frac{1}{2}\int\limits_2^{\sqrt{x}}\frac{du}{\log u}>\frac{1}{c}\,\frac{\sqrt{x}}{\log x}\]
und immer wieder einmal
\[\pi(x)-\int\limits_2^x\frac{du}{\log u}+\frac{1}{2}\int\limits_2^{\sqrt{x}}\frac{du}{\log u}<-\frac{1}{c}\,\frac{\sqrt{x}}{\log x}.\]
\par}

Zur Orientierung bemerke ich gleich, daß die Sätze 3. bzw. 4. im Falle
\[\frac{1}{2}<\Theta\leq 1\]
in 1. bzw. 2. enthalten sind, also nur im Falle
\[\Theta=\frac{1}{2}\]
eines besonderen Beweises bedürfen. In diesem Falle sagen die Sätze 3. und 4. offenbar mehr aus als 1. und 2.

\Sect{202}{\Pg{714}§~202.\SourceMark{202}}{Beweis des ersten Satzes.}{§ 202. Beweis des ersten Satzes.}

Es ist natürlich nur nötig, für
\FA{202-1}\[P(x)=\varrho(x)-\sum\limits_{n=2}^{x}\frac{1}{\log n}\tag{1}\]
an Stelle von
\[\varrho(x)-\int\limits_2^x\frac{du}{\log u}\]
die Behauptungen zu beweisen. Zu \FR{202-1}{(1)} gehört, wie schon in \Go{\Here-s-201}{§~201} benutzt wurde, die erzeugende Dirichletsche Reihe
\[\sum\limits_{p,m}\frac{1}{mp^{ms}}-\sum\limits_{n=2}^{\infty}\frac{1}{n^s\log n}=\log\zeta(s)+\int\limits_{\infty}^{s}(\zeta(u)-1)\,du.\]

Wenn $R_1(s)$, $R_2(s)$, $\cdots$ Funktionen bezeichnen, welche für $\sigma>1$ und bei direkter Fortsetzung für $1\geq s\geq\Theta$ regulär\footnote{In dem --- keineswegs trivialen --- Fall, daß in Wahrheit $\Theta=1$ ist, heißt dies eben: „für $s=1$ regulär“.} sind, ist\footnote{Die folgende Funktion ist ja sogar für $s>-2$ regulär.}
\[\log\zeta(s)+\int\limits_{\infty}^{s}(\zeta(u)-1)\,du=R_1(s),\]
also für $\sigma>1$
\[\begin{gathered}\sum\limits_{n=1}^{\infty}\frac{P(n)-P(n-1)}{n^s}=R_1(s),\\ \sum\limits_{n=1}^{\infty}P(n)\left(\frac{1}{n^s}-\frac{1}{(n+1)^s}\right)=R_1(s),\end{gathered}\]
folglich bei Anwendung der Relation \FR{198-1}{(1)} aus \Go{\Here-s-198}{§~198}
\[\begin{gathered}s\sum\limits_{n=1}^{\infty}\frac{P(n)}{n^{s+1}}=R_2(s),\\ \sum\limits_{n=1}^{\infty}\frac{P(n)}{n^{s+1}}=R_3(s).\end{gathered}\]

I. Es sei nun von einem gewissen $n$ an
\[P(n)\leq n^{\Theta-\delta}.\]
\Pg{715}Da
\[\sum\limits_{n=1}^{\infty}\frac{n^{\Theta-\delta}}{n^{s+1}}=R_4(s)\]
ist\footnote{Es ist sogar eine für $\sigma>\Theta-\delta$ konvergente Dirichletsche Reihe.}, so wäre für $\sigma>1$
\[\sum\limits_{n=1}^{\infty}\frac{n^{\Theta-\delta}-P(n)}{n^{s+1}}=R_5(s),\]
also, da von einem gewissen $n$ an alle Koeffizienten dieser Dirichletschen Reihe $\geq 0$ sind, nach dem Satz des \Go{\Here-s-196}{§~196}
\[\sum\limits_{n=1}^{\infty}\frac{n^{\Theta-\delta}-P(n)}{n^{s+1}}\]
über $\Theta$ hinaus konvergent. Da nun
\[\sum\limits_{n=1}^{\infty}\frac{n^{\Theta-\delta}}{n^{s+1}}\]
dies gewiß tut, wäre
\[\sum\limits_{n=1}^{\infty}\frac{P(n)}{n^{s+1}}\]
über $\Theta$ hinaus konvergent. Weil endlich
\[\sum\limits_{n=1}^{\infty}P(n)\left(\frac{1}{n^s}-\frac{1}{(n+1)^s}\right)-s\sum\limits_{n=1}^{\infty}\frac{P(n)}{n^{s+1}}\]
wegen der Relation \FR{198-1}{(1)} des \Go{\Here-s-198}{§~198} eine für $\sigma>0$ reguläre Funktion definiert, wäre
\[\log\zeta(s)+\int\limits_{\infty}^{s}(\zeta(u)-1)\,du\]
für $\sigma>\Theta-\varepsilon$, wo $\varepsilon>0$ ist, regulär, was der Definition von $\Theta$ widerspricht.

II. Wenn von einem gewissen $n$ an
\[P(n)\geq-n^{\Theta-\delta}\]
ist, schließt man aus
\[\sum\limits_{n=1}^{\infty}\frac{n^{\Theta+\delta}+P(n)\Sic{37}}{n^{s+1}}=R_6(s)\]
ebenso zu Ende.

\Sect{203}{\Pg{716}§~203.\SourceMark{203}}{Beweis des zweiten Satzes.}{§ 203. Beweis des zweiten Satzes.}

Es genügt, für
\[P(x)=\pi(x)-\sum\limits_{n=2}^{x}\frac{1}{\log n}+\frac{1}{2}\sum\limits_{n=2}^{x}\frac{1}{\sqrt{n}\log n}\]
an Stelle von
\[\pi(x)-\int\limits_{2}^{x}\frac{du}{\log u}+\frac{1}{2}\int\limits_{2}^{\sqrt{x}}\frac{du}{\log u}\]
die betreffenden Relationen zu beweisen; denn es ist
\[\begin{aligned}\sum\limits_{n=2}^{x}\frac{1}{\log n}&=\int\limits_{2}^{x}\frac{du}{\log u}+O(1),\\ \sum\limits_{n=2}^{x}\frac{1}{\sqrt{n}\log n}&=\int\limits_{2}^{x}\frac{du}{\sqrt{u}\log u}+O(1)\\ &=\int\limits_{\sqrt{2}}^{\sqrt{x}}\frac{2v\,dv}{v\cdot 2\log v}+O(1)\\ &=\int\limits_{2}^{\sqrt{x}}\frac{dv}{\log v}+O(1).\end{aligned}\]

Für obiges $P(x)$ ist die zugehörige Dirichletsche Reihe
\[\begin{gathered}\begin{aligned}{}&\sum\limits_{n=1}^{\infty}\frac{P(n)-P(n-1)}{n^s}=\sum\limits_{p}\frac{1}{p^s}-\sum\limits_{n=2}^{\infty}\frac{1}{n^s\log n}+\frac{1}{2}\sum\limits_{n=2}^{\infty}\frac{1}{n^{s+\frac{1}{2}}\log n}\\ &=\log\zeta(s)-\frac{1}{2}\sum\limits_{p}\frac{1}{p^{2s}}+R_7(s)+\int\limits_{\infty}^{s}(\zeta(u)-1)\,du-\frac{1}{2}\int\limits_{\infty}^{s}\left(\zeta\left(u+\frac{1}{2}\right)-1\right)du\\ &=\log\frac{1}{s-1}+R_8(s)-\frac{1}{2}\log\frac{1}{s-\frac{1}{2}}-\log\frac{1}{s-1}+\frac{1}{2}\log\frac{1}{s-\frac{1}{2}}\\ &=R_8(s)\\ &=\sum\limits_{n=1}^{\infty}P(n)\left(\frac{1}{n^s}-\frac{1}{(n+1)^s}\right)\\ &=s\sum\limits_{n=1}^{\infty}\frac{P(n)}{n^{s+1}}+R_9(s),\end{aligned}\\ \sum\limits_{n=1}^{\infty}\frac{P(n)}{n^{s+1}}=R_{10}(s).\end{gathered}\]

\Pg{717}Daraus folgt wörtlich wie beim Beweise des ersten Satzes weiter, daß weder für $n\geq n_0$
\[P(n)\leq n^{\Theta-\delta},\]
noch für $n\geq n_0$
\[P(n)\geq-n^{\Theta-\delta}\]
sein kann.

\Sect{204}{§~204.\SourceMark{204}}{Beweis des dritten und vierten Satzes.}{§ 204. Beweis des dritten und vierten Satzes.}

Wie schon oben bemerkt, darf
\[\Theta=\frac{1}{2}\]
angenommen werden, da sonst nichts Neues zu beweisen ist. Wenn $f(x)$ die Bedeutung des \Go{\Here-s-202}{§~202} oder § \Go{\Here-s-203}{203} hat, ist nach den dortigen Ergebnissen die für $\sigma>1$ durch
\[\sum\limits_{n=1}^{\infty}\frac{P(n)}{n^{s+1}}\]
definierte Funktion $F(s)$ auch für $1\geq s\geq\frac{1}{2}$ regulär, und sie ist in der ganzen Halbebene $\sigma>\frac{1}{2}$ regulär, da dies dort exkl. $s=1$ nach Voraussetzung von $\log\zeta(s)$, also von der für $\sigma>1$ durch
\[\sum\limits_{p}\frac{1}{p^s}\]
definierten Funktion gilt. Nun ist die für $\sigma>1$ durch
\[\sum\limits_{p}\frac{1}{p^s}+\frac{1}{2}\sum\limits_{p}\frac{1}{p^{2s}}-\log\zeta(s)\]
definierte Funktion für $\sigma>\frac{1}{3}$ regulär, also die für $\sigma>1$ durch
\[\sum\limits_{p}\frac{1}{p^s}-\log\zeta(s)\]
definierte Funktion für $\sigma=\frac{1}{2}+ti$\Sic{38}, $t\gtrless 0$ regulär; daher hat $F(s)$ auf der Geraden $\sigma=\frac{1}{2}$ unendlich viele logarithmische Singularitäten, die komplexen Nullstellen von $\zeta(s)$; es ist, wenn $\frac{1}{2}+\gamma i$ eine solche $\varkappa$ter Ordnung ist,
\[F(s)-\frac{\varkappa}{s}\log(s-\frac{1}{2}-\gamma i)\]
im Punkte $s=\frac{1}{2}+\gamma i$ regulär, also insbesondere bei zu Null abnehmendem $\varepsilon$
\[\lim\limits_{\varepsilon=0}\frac{F(\frac{1}{2}+\varepsilon+\gamma i)}{\log\varepsilon}=\frac{\varkappa}{\frac{1}{2}+\gamma i}.\]
\Pg{718}Es sei speziell eine Nullstelle $\frac{1}{2}+\gamma i$ von kleinstem absoluten Betrage gewählt. Das $c$ der Behauptung ist dann $>\sqrt{\frac{1}{4}+\gamma^2}$.

Wäre nun von einem gewissen $n$ an beständig
\[P(n)\leq\frac{1}{c}\frac{\sqrt{n}}{\log n}\]
bzw. beständig
\[P(n)\geq-\frac{1}{c}\frac{\sqrt{n}}{\log n},\]
so wäre, da
\[\sum\limits_{n=2}^{\infty}\frac{\sqrt{n}}{cn^{s+1}\log n}=-\frac{1}{c}\int\limits_{\infty}^{s+\frac{1}{2}}(\zeta(u)-1)\,du\]
für $\sigma>\frac{1}{2}$ regulär, also die durch
\FA{204-1}\[\sum\limits_{n=2}^{\infty}\frac{\frac{\sqrt{n}}{c\log n}-P(n)}{n^{s+1}}\tag{1}\]
bzw.
\FA{204-2}\[\sum\limits_{n=2}^{\infty}\frac{\frac{\sqrt{n}}{c\log n}+P(n)}{n^{s+1}}\tag{2}\]
für $\sigma>1$ definierte Funktion für $\sigma>\frac{1}{2}$ regulär ist, die Dirichletsche Reihe \FR{204-1}{(1)} bzw. \FR{204-2}{(2)} nach dem Satze des \Go{\Here-s-197}{§~197} für $\sigma>\frac{1}{2}$ konvergent, also für $\sigma>\frac{1}{2}$
\[\begin{aligned}F(s)&=\sum\limits_{n=1}^{\infty}\frac{P(n)}{n^{s+1}}\\ &=\sum\limits_{n=2}^{\infty}\frac{P(n)}{n^{s+1}}.\end{aligned}\]

Es wäre also
\[\lim\limits_{\varepsilon=0}\frac{1}{\log\varepsilon}\sum\limits_{n=2}^{\infty}\frac{P(n)}{n^{\frac{3}{2}+\varepsilon+\gamma i}}=\frac{\varkappa}{\frac{1}{2}+\gamma i}.\]
Ferner ist, da $\zeta(s+\frac{1}{2})$, also auch $\int\limits_{\infty}^{s+\frac{1}{2}}(\zeta(u)-1)\,du$ für $s=\frac{1}{2}+\gamma i$ regulär ist,
\[\lim\limits_{\varepsilon=0}\frac{1}{\log\varepsilon}\sum\limits_{n=2}^{\infty}\frac{\sqrt{n}}{cn^{\frac{3}{2}+\varepsilon+\gamma i}\log n}=0,\]
\Pg{719}also
\[\lim_{\varepsilon=0}\frac{1}{\log\varepsilon}\sum\limits_{n=2}^{\infty}\frac{\frac{\sqrt{n}}{c\log n}\mp P(n)}{n^{\frac{3}{2}+\varepsilon+\gamma i}}=\mp\frac{\varkappa}{\frac{1}{2}+\gamma i}.\]

Andererseits ist $F(s)$ für $s=\frac{1}{2}$ regulär, und $\int\limits_{\infty}^{s+\frac{1}{2}}(\zeta(u)-1)\,du$ wird dort wie $\log\left(s-\frac{1}{2}\right)$ unendlich, so daß
\[\begin{gathered}\lim_{\varepsilon=0}\frac{1}{\log\varepsilon}\sum\limits_{n=2}^{\infty}\frac{P(n)}{n^{\frac{3}{2}+\varepsilon}}=0,\\ \lim_{\varepsilon=0}\frac{1}{\log\varepsilon}\sum\limits_{n=2}^{\infty}\frac{\sqrt{n}}{cn^{\frac{3}{2}+\varepsilon}\log n}=-\frac{1}{c},\end{gathered}\]
also
\[\lim_{\varepsilon=0}\frac{1}{\log\varepsilon}\sum\limits_{n=2}^{\infty}\frac{\frac{\sqrt{n}}{c\log n}\mp P(n)}{n^{\frac{3}{2}+\varepsilon}}=-\frac{1}{c}\]
ist.

Da nun für $n\geq n_0$
\[\frac{\sqrt{n}}{c\log n}\mp P(n)\geq 0\]
vorausgesetzt wird, so müßte wegen
\[\begin{gathered}\left|\frac{1}{n^{\frac{3}{2}+\varepsilon+\gamma i}}\right|=\frac{1}{n^{\frac{3}{2}+\varepsilon}}\\ \lim_{\varepsilon=0}\frac{1}{-\log\varepsilon}\left|\sum\limits_{n=2}^{\infty}\frac{\frac{\sqrt{n}}{c\log n}\mp P(n)}{n^{\frac{3}{2}+\varepsilon+\gamma i}}\right|\leq\lim_{\varepsilon=0}\frac{1}{-\log\varepsilon}\left|\sum\limits_{n=2}^{\infty}\frac{\frac{\sqrt{n}}{c\log n}\mp P(n)}{n^{\frac{3}{2}+\varepsilon}}\right|\end{gathered}\]
sein. Das gibt
\[\begin{aligned}\frac{\varkappa}{\left|\frac{1}{2}+\gamma i\right|}&\leq\frac{1}{c},\\ \frac{1}{c}&\geq\frac{1}{\left|\frac{1}{2}+\gamma i\right|},\\ \sqrt{\frac{1}{4}+\gamma^2}&\geq c,\end{aligned}\]
gegen die Annahme.

\OpenBook{book-6}{\Pg{721}SECHSTES BUCH.}{THEORIE DER DIRICHLETSCHEN REIHEN.}{SECHSTES BUCH. THEORIE DER DIRICHLETSCHEN REIHEN}

\OpenPart{part-21}{\Pg{723}Einundzwanzigster Teil.}{Historische Einleitung zum sechsten Buch.}{Einundzwanzigster Teil. Historische Einleitung zum sechsten Buch}

\setcounter{footnote}{0}\PaperStart{68}{67. Historische Einleitung zum sechsten Buch.}
\PartTitle{Siebenundsechzigstes Kapitel.}{Historische Einleitung zum sechsten Buch.}

\Sect{205}{§~205.\SourceMark{205}}{Historische Einleitung zum sechsten Buch.}{§ 205. Historische Einleitung zum sechsten Buch.}

Im Verlaufe dieses Werkes sind oftmals Sätze über Dirichletsche Reihen mit komplexen Variablen bewiesen worden, meist nur in dem Umfang, welcher an der betreffenden Stelle erforderlich war. Diese bisher vorgekommenen Sätze werde ich zunächst nochmals zusammenstellen; dies wird keine bloße Wiederholung sein, da ich hier an Stelle des speziellen Typus
\FA{205-1}\[\sum\limits_{n=1}^{\infty}\frac{a_n}{n^s} \tag{1}\]
gleich allgemein den Typus
\FA{205-2}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{2}\]
behandeln werde, wo die $\lambda_n$ reell sind und
\[\begin{gathered} \lambda_1 < \lambda_2 < \cdots < \lambda_n < \lambda_{n+1} < \cdots, \\ \lim_{n=\infty} \lambda_n = \infty \end{gathered}\]
ist. Das enthält die speziellen Dirichletschen Reihen \FR{205-1}{(1)} für
\[\lambda_n = \log n,\]
aber auch die gewöhnlichen Potenzreihen für
\[\lambda_n = n.\]

Außer den Sätzen, deren Spezialfälle bei
\[\lambda_n = \log n\]
ihm schon begegnet sind, wird der Leser eine große Anzahl anderer wichtiger Theoreme in diesem Buche kennen lernen und dabei auch \Pg{724}speziell manche Eigenschaft der Riemannschen Zetafunktion, von der bisher nicht die Rede war.

Historisch bemerke ich:

Herr Jensen\footnote{\Go{\Here-b-Jensen-1}{\textbf{1.}}} hat 1884 entdeckt, daß das Konvergenzgebiet der Reihe \FR{205-2}{(2)} eine Halbebene ist.

Herr Cahen\footnote{\Go{\Here-b-Cahen-3}{\textbf{3.}}} hat 1894 zuerst die Dirichletschen Reihen als Funktionen komplexen Argumentes studiert und viele grundlegende Tatsachen bewiesen. Alsdann enthält aber der auf die allgemeine Theorie der Dirichletschen Reihen bezügliche Teil seiner Arbeit eine Reihe von Fehlschlüssen verschiedenster Art und mit ihrer Hilfe eine so große Zahl tiefliegender und merkwürdiger Gesetze, daß vierzehn Jahre erforderlich waren, bis es möglich wurde, bei jedem einzelnen der Cahenschen Resultate festzustellen, ob es richtig oder falsch ist.

Im Jahre 1908 war noch manches davon übrig geblieben. Hiervon wurde endlich die Entscheidung geliefert:

1. durch Herrn Hadamard\footnote{\textbf{9; 10.}} bei einem Theorem (wenn auch nur unter einer einschränkenden Voraussetzung),

2. durch Herrn Perron\footnote{\Go{\Here-b-Perron-1}{\textbf{1.}}} bei allen Sätzen (bzw. Nichtsätzen) bis auf einen, den weder Herr Hadamard noch Herr Perron erledigen konnten, wie sie besonders erwähnen, und schließlich

3. durch mich\footnote{\Go{\Here-b-Landau-34}{\textbf{34,}} S. 264--266.} für dies übrigbleibende Problem: Die (negativ ausgefallene) Entscheidung der Frage, ob es wahr oder falsch ist, daß das formal gebildete Produkt zweier in derselben Halbebene konvergenter und ein absolutes Konvergenzgebiet besitzender Dirichletscher Reihen stets in jener Halbebene konvergiert.

Zu den Cahenschen Problemen sind inzwischen noch viele weitere hinzugetreten, insbesondere die bisher durch mich\footnote{\Go{\Here-b-Landau-34}{\textbf{34,}} S. 252--255; \Go{\Here-b-Landau-42}{\textbf{42,}} S. 53--58; \Go{\Here-b-Landau-46}{\textbf{46.}}} und Herrn Schnee\footnote{\Go{\Here-b-Schnee-2}{\textbf{2.}}} erst zum Teil geklärte Frage nach dem Zusammenhang zwischen der summatorischen Funktion
\[\sum\limits_{n=1}^{x} a_n\]
und der Art des etwaigen Unendlichwerdens der durch die Dirichletsche Reihe \FR{205-1}{(1)} oder \FR{205-2}{(2)} definierten Funktion auf vertikalen Geraden.

\Pg{725}All dies will ich hier im Zusammenhang darstellen und gleich den allgemeinen $\lambda_n$-Typus ansetzen. Es setzt sogar im Spezialfall
\[\lambda_n = \log n\]
manches in helleres Licht; da früher z. B. bei
\[\frac{1}{2\pi i}\int\limits_{2-\infty i}^{2+\infty i}\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}ds = -\sum\limits_{p^m \leq x}\log p \log\frac{x}{p^m} \qquad (x > 0)\]
das Funktionszeichen Logarithmus in zwei Rollen auftrat, so erhält diese Identität eine viel prägnantere Bedeutung, wenn sie unter Voraussetzung der Konvergenz von
\[\sum\limits_{n=1}^{\infty} |a_n| e^{-2\lambda_n}\]
in \Go{\Here-s-241}{§~241} zu
\[\frac{1}{2\pi i}\int\limits_{2-\infty i}^{2+\infty i}\frac{x^s}{s^2}\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} ds = \sum\limits_{\lambda_n \leq \log x} a_n (\log x - \lambda_n) \qquad (x > 0),\]
d. h. zu
\[\frac{1}{2\pi i}\int\limits_{2-\infty i}^{2+\infty i}\frac{e^{xs}}{s^2}\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} ds = \sum\limits_{\lambda_n \leq x} a_n (x - \lambda_n) \qquad (x \gtreqless 0)\]
verallgemeinert wird.

\OpenPart{part-22}{\Pg{726}Zweiundzwanzigster Teil.}{Grundlagen der Theorie.}{Zweiundzwanzigster Teil. Grundlagen der Theorie}

\setcounter{footnote}{0}\PaperStart{69}{68. Das Konvergenzgebiet einer Dirichletschen Reihe.}
\PartTitle{Achtundsechzigstes Kapitel.}{Das Konvergenzgebiet einer Dirichletschen Reihe.}

\Sect{206}{§~206.\SourceMark{206}}{Existenz der Halbebenen bedingter und unbedingter Konvergenz.}{§ 206. Existenz der Halbebenen bedingter und unbedingter Konvergenz.}

\AtKey{\Here-th-2091}\textbf{Satz 1}\footnote{Vgl. \Go{\Here-s-42}{§~42} für den Spezialfall $\lambda_n = \log n$.}\textbf{:} {\itshape Es sei
\FA{206-1}\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{1}\]
für $s = s_0$ konvergent, oder es sei auch nur für wachsendes $x$
\[\sum\limits_{n=1}^{x} a_n e^{-\lambda_n s_0} = O(1).\]
Es sei
\[\Re(s_1) > \Re(s_0).\]
Dann ist
\[f(s_1)\]
konvergent.\par}

\textbf{Beweis:} Wenn
\[\sum\limits_{n=1}^{x} a_n e^{-\lambda_n s_0} = S(x)\]
gesetzt wird, ist nach Voraussetzung
\[|S(x)| < A,\]
also für ganze $v, w$, wo $w \geq v \geq 1$ ist,
\[\begin{aligned}{}&\sum\limits_{n=v}^{w} a_n e^{-\lambda_n s} = \sum\limits_{n=v}^{w} (S(n) - S(n-1)) e^{-\lambda_n (s-s_0)} \\ &= \sum\limits_{n=v}^{w} S(n) \left(e^{-\lambda_n (s-s_0)} - e^{-\lambda_{n+1} (s-s_0)}\right) - S(v-1) e^{-\lambda_v (s-s_0)} + S(w) e^{-\lambda_{w+1} (s-s_0)}, \end{aligned}\]
\Pg{727}
\[\left|\sum\limits_{n=v}^{w} a_n e^{-\lambda_n s}\right| < A \sum\limits_{n=v}^{w} \left| e^{-\lambda_n (s-s_0)} - e^{-\lambda_{n+1}(s-s_0)} \right| + A e^{-\lambda_v \Re(s-s_0)} + A e^{-\lambda_{w+1} \Re(s-s_0)}.\]
Nun ist
\[\begin{gathered} e^{-\lambda_n (s-s_0)} - e^{-\lambda_{n+1}(s-s_0)} = (s-s_0) \int\limits_{\lambda_n}^{\lambda_{n+1}} e^{-u(s-s_0)}\,du, \\ \left| e^{-\lambda_n (s-s_0)} - e^{-\lambda_{n+1}(s-s_0)} \right| \leq |s-s_0| \int\limits_{\lambda_n}^{\lambda_{n+1}} e^{-u \Re(s-s_0)}\,du, \end{gathered}\]
folglich
\[\begin{aligned} \left|\sum\limits_{n=v}^{w} a_n e^{-\lambda_n s}\right| &< A\,|s-s_0| \sum\limits_{n=v}^{w} \int\limits_{\lambda_n}^{\lambda_{n+1}} e^{-u \Re(s-s_0)}\,du + A e^{-\lambda_v \Re(s-s_0)} + A e^{-\lambda_{w+1} \Re(s-s_0)} \\ &= A\,|s-s_0| \int\limits_{\lambda_v}^{\lambda_{w+1}} e^{-u \Re(s-s_0)}\,du + A e^{-\lambda_v \Re(s-s_0)} + A e^{-\lambda_{w+1} \Re(s-s_0)} \end{aligned}\]
Falls
\[s \neq s_0\]
ist, ist also
\FA{206-2}\[\left\{ \begin{aligned} \left|\sum\limits_{n=v}^{w} a_n e^{-\lambda_n s}\right| &< A \frac{|s-s_0|}{\Re(s-s_0)} e^{-\lambda_v \Re(s-s_0)} - A \frac{|s-s_0|}{\Re(s-s_0)} e^{-\lambda_{w+1} \Re(s-s_0)} \\ &\quad + A e^{-\lambda_v \Re(s-s_0)} + A e^{-\lambda_{w+1} \Re(s-s_0)}. \end{aligned} \right. \tag{2}\]

Nach Voraussetzung ist nun
\[\Re(s_1) > \Re(s_0),\]
also
\[\begin{gathered} \lim_{v=\infty} e^{-\lambda_v \Re(s_1-s_0)} = 0, \\ \lim_{w=\infty} e^{-\lambda_{w+1} \Re(s_1-s_0)} = 0; \end{gathered}\]
\FR{206-2}{(2)} lehrt daher, daß
\[f(s_1)\]
konvergiert, womit der Satz \Go{\Here-th-2091}{1} bewiesen ist.

Eine Dirichletsche Reihe, die in einem Punkte konvergiert, konvergiert also in jedem mit Bezug auf die Abszisse rechts gelegenen Punkte.

Eine Dirichletsche Reihe braucht nirgends zu konvergieren und kann überall konvergieren, wie schon in \Go{\Here-s-42}{§~42} durch die zwei Beispiele
\[\sum\limits_{n=1}^{\infty} \frac{n!}{n^s} = \sum\limits_{n=1}^{\infty} n!\, e^{-s \log n}\]
\Pg{728}und
\[\sum\limits_{n=1}^{\infty} \frac{\frac{1}{n!}}{n^s} = \sum\limits_{n=1}^{\infty} \frac{1}{n!} e^{-s \log n}\]
festgestellt war.

\AtKey{\Here-th-2096}\textbf{Satz 2}\footnote{Vgl. \Go{\Here-s-42}{§~42} für den Spezialfall $\lambda_n = \log n$.}\textbf{:} {\itshape Wenn eine Dirichletsche Reihe \FR{206-1}{(1)} weder überall noch nirgends konvergiert, so gibt es eine Zahl $\alpha$ derart, daß \FR{206-1}{(1)} für $\sigma < \alpha$ divergiert, für $\sigma > \alpha$ konvergiert.\par}

\textbf{Beweis:} Wörtlich wie in \Go{\Here-s-42}{§~42} ist auf Grund von Satz \Go{\Here-th-2091}{1} zu schließen: Die Einteilung der reellen Punkte in Divergenz- und Konvergenzpunkte bestimmt einen Schnitt $\alpha$, der die verlangten Eigenschaften hat.

$\alpha$ heißt die Konvergenzabszisse, $\sigma = \alpha$ die Konvergenzgerade. Für $\alpha = \infty$ wird der extreme Fall „nirgends Konvergenz“, für $\alpha = -\infty$ der extreme Fall „überall Konvergenz“ einbezogen.

\AtKey{\Here-th-2099}\textbf{Satz 3}\footnote{Vgl. \Go{\Here-s-42}{§~42} für den Spezialfall $\lambda_n = \log n$.}\textbf{:} {\itshape Wenn eine Dirichletsche Reihe \FR{206-1}{(1)} für $s_0$ absolut konvergiert und
\[\Re(s_1) > \Re(s_0)\]
ist, so ist \FR{206-1}{(1)} für $s_1$ absolut konvergent.\par}

\textbf{Beweis:} Aus der von einem gewissen $n$ an (nämlich für $\lambda_n \geq 0$) gültigen Abschätzung
\[\begin{aligned} \left| a_n e^{-\lambda_n s_1} \right| &= \left| a_n e^{-\lambda_n s_0} \right| \left| e^{-\lambda_n (s_1-s_0)} \right| \\ &\leq \left| a_n e^{-\lambda_n s_0} \right| \end{aligned}\]
folgt die Behauptung ohne weiteres.

Eine Dirichletsche Reihe braucht nirgends absolut zu konvergieren und kann überall absolut konvergieren, wie die zwei obigen Beispiele zeigen.

\AtKey{\Here-th-2102}\textbf{Satz 4}\footnote{Vgl. \Go{\Here-s-42}{§~42} für den Spezialfall $\lambda_n = \log n$.}\textbf{:} {\itshape Wenn eine Dirichletsche Reihe \FR{206-1}{(1)} weder überall noch nirgends absolut konvergiert, so gibt es eine Zahl $\beta$ derart, daß \FR{206-1}{(1)} für $\sigma < \beta$ nicht absolut konvergiert, für $\sigma > \beta$ absolut konvergiert.\par}

\textbf{Beweis:} Wie beim Satz \Go{\Here-th-2096}{2}.

Es sind die beiden extremen Fälle passend mit $\beta = -\infty$ und $\beta = \infty$ zu bezeichnen.

Nun haben die speziellen Dirichletschen Reihen, wo
\[\lambda_n = \log n\]
\Pg{729}ist, wie wir in \Go{\Here-s-42}{§~42} sahen, im Falle einer \Example{79}Konvergenzhalbebene stets auch eine absolute Konvergenzhalbebene; der Abstand der beiden Geraden $\sigma = \alpha$ und $\sigma = \beta$ war sogar stets höchstens 1. Diese Eigenschaft, welche viele Beweise erleichtert, fällt bei den allgemeinen Dirichletschen Reihen fort; z. B. ist offenbar bei\footnote{Überhaupt kann allgemein
\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} = \sum\limits_{n=1}^{\infty} \frac{a_n}{l_n^s}\]
gesetzt werden, wo die $l_n = e^{\lambda_n}$ positiv sind und monoton ins Unendliche wachsen.}
\[\begin{gathered} \sum\limits_{n=2}^{\infty} \frac{(-1)^n}{(\log n)^s} = \sum\limits_{n=2}^{\infty} (-1)^n e^{-s \log\log n} \\ \alpha = 0, \end{gathered}\]
da für $s > 0$ die absoluten Beträge der mit alternierenden Vorzeichen versehenen Glieder monoton gegen Null konvergieren und da die Glieder für $s \leq 0$ nicht den Limes 0 haben; ferner ist bei jener Reihe
\[\beta = \infty,\]
da
\[\sum\limits_{n=2}^{\infty} \frac{1}{(\log n)^s}\]
für alle reellen $s$ divergiert.

Die folgende Tabelle wird zeigen, daß in den Relationen
\[-\infty \leq \alpha \leq \beta \leq \infty\]
in Bezug auf Gleichheitszeichen alle logisch denkbaren Fälle möglich sind; falls
\[\alpha < \beta\]
ist, heißt
\[\alpha < \sigma < \beta\]
der Streifen bedingter Konvergenz; für
\[\alpha = \beta,\]
was für gewöhnliche Potenzreihen (von $e^{-s}$)
\[\lambda_n = n\]
stets eintritt, ist er in nichts zusammengeschrumpft.

\Pg{730}\textbf{Erstes Beispiel:} Es ist
\[-\infty = \alpha = \beta\]
für
\[\sum\limits_{n=1}^{\infty} \frac{\frac{1}{n!}}{n^s}.\]

\textbf{Zweites Beispiel:} Es ist
\[-\infty = \alpha < \beta < \infty\]
für
\[\sum\limits_{n=2}^{\infty} \frac{\frac{(-1)^n}{n}}{(\log n)^s}.\]
Denn offenbar ist bei reellem $s$ die Reihe konvergent, da die Glieder alternierende Vorzeichen haben und da ihre absoluten Beträge von einer gewissen Stelle an monoton zu Null abnehmen; die Reihe der absoluten Beträge ist für $s \leq 1$ divergent, für $s > 1$ konvergent, so daß
\[\begin{gathered} \alpha = -\infty, \\ \beta = 1 \end{gathered}\]
ist.

\textbf{Drittes Beispiel:} Es ist
\[-\infty = \alpha < \beta = \infty\]
für
\[\sum\limits_{n=2}^{\infty} \frac{\frac{(-1)^n}{\sqrt{n}}}{(\log n)^s};\]
denn offenbar ist bei festem reellen $s$ die Reihe aus dem beim vorigen Beispiel angegebenen Grunde konvergent, und die Reihe der absoluten Beträge ist für kein reelles $s$ konvergent.

\textbf{Viertes Beispiel:} Es ist
\[-\infty < \alpha = \beta < \infty\]
für
\[\sum\limits_{n=1}^{\infty} \frac{1}{n^s};\]
denn hier ist
\[\begin{gathered} \alpha = 1, \\ \beta = 1. \end{gathered}\]

\textbf{Fünftes Beispiel:} Es ist
\[-\infty < \alpha < \beta < \infty\]
\Pg{731}für
\[\sum\limits_{n=1}^{\infty} \frac{(-1)^{n+1}}{n^s};\]
denn es ist hierbei
\[\begin{aligned} \alpha &= 0, \\ \beta &= 1. \end{aligned}\]

\textbf{Sechstes Beispiel:} Es ist
\[-\infty < \alpha < \beta = \infty\]
für die schon oben angeführte Reihe
\[\sum\limits_{n=2}^{\infty} \frac{(-1)^n}{(\log n)^s};\]
denn hier ist
\[\begin{aligned} \alpha &= 0, \\ \beta &= \infty. \end{aligned}\]

\textbf{Siebentes Beispiel:} Es ist
\[-\infty < \alpha = \beta = \infty\]
für
\[\sum\limits_{n=1}^{\infty} \frac{n!}{n^s}.\]

\Sect{207}{§~207.\SourceMark{207}}{Über die Lage der Konvergenzabszissen $\alpha$ und $\beta$.}{§ 207. Über die Lage der Konvergenzabszissen α und β.}

Es sei $\alpha$ endlich; da durch die Substitution
\[s = s' + c\]
die Dirichletsche Reihe
\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\]
wieder in eine Dirichletsche Reihe
\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n c} e^{-\lambda_n s'}\]
mit der Variablen $s'$ übergeht, kann ohne Beschränkung der Allgemeinheit für die Aufgabe einer expliziten Darstellung von $\alpha$ angenommen werden, daß
\[\alpha > 0\]
ist. Dann gilt der

\AtKey{\Here-th-2116}\Pg{732}\textbf{Satz 5}\footnote{Vgl. \Go{\Here-s-32}{§~32} für den Spezialfall $\lambda_n = \log n$; damals waren die $a_n$ noch reell vorausgesetzt. Offenbar gilt der folgende Beweis auch im Falle $\alpha = 0$, wenn die Reihe für $s = 0$ divergiert oder gegen einen von Null verschiedenen Wert konvergiert.}\textbf{:} {\itshape Wenn die Konvergenzabszisse einer Dirichletschen Reihe $> 0$ ist, ist sie durch die Formel
\[\alpha = \limsup\limits_{x=\infty} \frac{\log \left| \sum\limits_{n=1}^{x} a_n \right|}{\lambda_x}\]
gegeben.\par}

$x$ hat dabei ganzzahlige Werte zu durchlaufen. Der Satz wird sich auch im Falle $\alpha = \infty$ als wahr herausstellen.

\textbf{Beweis:} 1. Es ist zu beweisen: Wenn der wegen der vorausgesetzten Divergenz der Reihe für $s = 0$ nicht negative Ausdruck
\[\limsup\limits_{x=\infty} \frac{\log \left| \sum\limits_{n=1}^{x} a_n \right|}{\lambda_x} = L\]
gesetzt wird, so ist, falls $L$ endlich und $\delta > 0$ ist, die Reihe
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\]
für $s = L + \delta$ konvergent; das bedeutet alsdann
\[\alpha \leq L.\]

In der Tat ist, wenn
\[\sum\limits_{n=1}^{x} a_n = A(x)\]
gesetzt wird, von einem gewissen ganzzahligen $x$ an, d. h. für $x \geq \xi = \xi(\delta)$ erstens
\[\lambda_x > 0,\]
zweitens
\[\begin{gathered} \frac{\log |A(x)|}{\lambda_x} < L + \frac{\delta}{2}, \\ |A(x)| < e^{\lambda_x \left(L + \frac{\delta}{2}\right)}; \end{gathered}\]
daher ist wegen
\[\begin{gathered} \sum\limits_{n=v}^{w} a_n e^{-\lambda_n s} = \sum\limits_{n=v}^{w} (A(n) - A(n-1)) e^{-\lambda_n s} \\ = \sum\limits_{n=v}^{w} A(n) \left(e^{-\lambda_n s} - e^{-\lambda_{n+1} s}\right) - A(v-1) e^{-\lambda_v s} + A(w) e^{-\lambda_{w+1} s} \end{gathered}\]
\Pg{733}für $w \geq v \geq \xi + 1$
\[\begin{aligned} \left| \sum\limits_{n=v}^{w} a_n e^{-\lambda_n (L+\delta)} \right| &< \sum\limits_{n=v}^{w} e^{\lambda_n \left(L + \frac{\delta}{2}\right)} \left(e^{-\lambda_n (L+\delta)} - e^{-\lambda_{n+1} (L+\delta)}\right) \\ &\quad + e^{\lambda_{v-1} \left(L + \frac{\delta}{2}\right) - \lambda_v (L+\delta)} + e^{\lambda_w \left(L + \frac{\delta}{2}\right) - \lambda_{w+1} (L+\delta)} \\ &< \frac{1}{L+\delta} \sum\limits_{n=v}^{w} e^{\lambda_n \left(L + \frac{\delta}{2}\right)} \int\limits_{\lambda_n}^{\lambda_{n+1}} e^{-u(L+\delta)} du + e^{\lambda_v \left(L + \frac{\delta}{2}\right) - \lambda_v (L+\delta)} + e^{\lambda_{w+1} \left(L + \frac{\delta}{2}\right) - \lambda_{w+1} (L+\delta)} \\ &< \frac{1}{L+\delta} \sum\limits_{n=v}^{w} \int\limits_{\lambda_n}^{\lambda_{n+1}} e^{u \left(L + \frac{\delta}{2}\right)} e^{-u(L+\delta)} du + e^{-\lambda_v \frac{\delta}{2}} + e^{-\lambda_{w+1} \frac{\delta}{2}} \\ &= \frac{1}{L+\delta} \int\limits_{\lambda_v}^{\lambda_{w+1}} e^{-u \frac{\delta}{2}} du + e^{-\lambda_v \frac{\delta}{2}} + e^{-\lambda_{w+1} \frac{\delta}{2}}, \end{aligned}\]
was für $v = \infty$, $w = \infty$ den Limes $0$ hat, womit die Konvergenz von $f(L + \delta)$ bewiesen ist.

2. Es ist zu beweisen: Wenn $f(s)$ für ein reelles $s_0 > 0$ konvergiert und $\delta > 0$ ist, so ist von einer gewissen Stelle an
\[\frac{\log \left| \sum\limits_{n=1}^{x} a_n \right|}{\lambda_x} < s_0 + \delta,\]
d. h. für alle hinreichend großen $x$
\[|A(x)| < e^{\lambda_x (s_0 + \delta)};\]
denn damit ist ja im Falle $\alpha > 0$ die Relation
\[L \leq \alpha\]
bewiesen.

In der Tat ist, falls
\[\sum\limits_{n=1}^{x} a_n e^{-\lambda_n s_0} = B(x)\]
gesetzt wird, für alle $x = 1, 2, 3, \cdots$
\[\begin{aligned} A(x) &= \sum\limits_{n=1}^{x} a_n e^{-\lambda_n s_0} e^{\lambda_n s_0} \\ &= \sum\limits_{n=1}^{x} (B(n) - B(n-1)) e^{\lambda_n s_0} \\ &= \sum\limits_{n=1}^{x-1} B(n) \left(e^{\lambda_n s_0} - e^{\lambda_{n+1} s_0}\right) + B(x) e^{\lambda_x s_0}, \end{aligned}\]
\Pg{734}also wegen
\[|B(x)| < B\]
\[\begin{aligned} |A(x)| &< B \sum\limits_{n=1}^{x-1} \left(e^{\lambda_{n+1} s_0} - e^{\lambda_n s_0}\right) + B e^{\lambda_x s_0} \\ &= B \left(e^{\lambda_x s_0} - e^{\lambda_1 s_0}\right) + B e^{\lambda_x s_0} \\ &< 2 B e^{\lambda_x s_0}, \end{aligned}\]
folglich für alle hinreichend großen $x$
\[|A(x)| < e^{\lambda_x (s_0 + \delta)}.\]

Damit ist der Satz vollständig bewiesen.

Er liefert ohne weiteres durch Anwendung auf
\[\sum\limits_{n=1}^{\infty} |a_n| e^{-\lambda_n s}\]
den

\AtKey{\Here-th-2124}\textbf{Satz 6}\footnote{Vgl. \Go{\Here-s-32}{§~32} für den Spezialfall $\lambda_n = \log n$.}\textbf{:} {\itshape Falls die Abszisse $\beta$ der absoluten Konvergenz $> 0$ ist, ist
\[\beta = \limsup\limits_{x=\infty} \frac{\log \sum\limits_{n=1}^{x} |a_n|}{\lambda_x}.\]
\par}

Ferner gilt der

\AtKey{\Here-th-2126}\textbf{Satz 7}\footnote{Vgl. \Go{\Here-s-42}{§~42} für den Spezialfall $\lambda_n = \log n$.}\textbf{:} {\itshape Bei jeder Dirichletschen Reihe ist
\[\beta - \alpha \leq \limsup\limits_{x=\infty} \frac{\log x}{\lambda_x}.\]
\par}

\textbf{Beweis:} Es werde
\[\limsup\limits_{x=\infty} \frac{\log x}{\lambda_x} = l\]
gesetzt; $l$ ist jedenfalls $\geq 0$. Im Falle
\[l = \infty\]
ist nichts zu beweisen. Es werde also $l$ endlich angenommen; dann besagt die Behauptung, daß aus der Konvergenz von $f(s_0)$ die absolute Konvergenz von $f(s_0 + l + \delta)$ für $\delta > 0$ folgt.

In der Tat ist nach Voraussetzung für wachsendes $n$
\[\begin{aligned} a_n e^{-\lambda_n s_0} &= O(1), \\ a_n e^{-\lambda_n (s_0 + l + \delta)} &= O\left(e^{\lambda_n (-l-\delta)}\right), \end{aligned}\]
\Pg{735}also, da für alle hinreichend großen $n$
\[\log n < \lambda_n \left(l + \frac{\delta}{2}\right)\]
ist,
\[\begin{aligned} a_n e^{-\lambda_n (s_0 + l + \delta)} &= O\left(e^{-\log n \frac{l + \delta}{l + \frac{\delta}{2}}}\right) \\ &= O\left(\frac{1}{n^{\frac{l + \delta}{l + \frac{\delta}{2}}}}\right), \end{aligned}\]
woraus die Behauptung folgt, da
\[\frac{l + \delta}{l + \frac{\delta}{2}} > 1\]
ist.

\textbf{Beispiel:} Für
\[\lambda_n = n\]
und überhaupt für
\[\lim_{n = \infty} \frac{\log n}{\lambda_n} = 0\]
ist
\[l = 0,\]
also kein Streifen bedingter Konvergenz vorhanden; dies ist ja eine bekannte Eigenschaft der Potenzreihen
\[\sum\limits_{n=1}^{\infty} a_n e^{-ns} = \sum\limits_{n=1}^{\infty} a_n y^n,\]
wo die Konvergenzgerade $\sigma = \alpha = \beta$ dem Kreis $|y| = e^{-\alpha} = e^{-\beta}$ entspricht.

\setcounter{footnote}{0}\PaperStart{70}{69. Die gleichmäßige Konvergenz und der analytische Charakter der Dirichletschen Reihen.}
\PartTitle{Neunundsechzigstes Kapitel.}{Die gleichmäßige Konvergenz und der analytische Charakter der Dirichletschen Reihen.}

\Sect{208}{§~208.\SourceMark{208}}{Verhalten im Innern der Konvergenzhalbebene.}{§ 208. Verhalten im Innern der Konvergenzhalbebene.}

\AtKey{\Here-th-2132}\textbf{Satz 8}\footnote{Vgl. \Go{\Here-s-42}{§~42} für den Spezialfall $\lambda_n = \log n$.}: {\itshape Eine Dirichletsche Reihe konvergiert gleichmäßig in jedem Rechteck
\[a \leq \sigma \leq b, \quad c \leq t \leq d,\]
\Pg{736}welches ganz ihrer Konvergenzhalbebene angehört, d. h. wo
\[a > \alpha\]
ist.\par}

Es kommen für diesen Satz die beiden Fälle $\alpha = -\infty$ und $-\infty < \alpha < \infty$ in Betracht, und er zeigt natürlich, daß die Reihe in jedem ganz in der Konvergenzhalbebene und im Endlichen gelegenen Gebiete\footnote{Gebiet mag hier eine beliebige „abgeschlossene“ Punktmenge bezeichnen, d. h. eine solche, die ihre Häufungspunkte enthält.} gleichmäßig konvergiert.

\textbf{Beweis:} Es sei $s_0$ so gewählt, daß
\[\alpha < \Re(s_0) < a\]
ist. Nach der Formel \FR{206-2}{(2)} des \Go{\Here-s-206}{§~206} ist in der Halbebene
\[\Re(s) > \Re(s_0)\]
für alle ganzzahligen $v \geq 1$
\[\left| \sum\limits_{n=v}^{\infty} a_n e^{-\lambda_n s} \right| \leq A \frac{|s - s_0|}{\Re(s - s_0)} e^{-\lambda_v \Re(s - s_0)} + A e^{-\lambda_v \Re(s - s_0)},\]
also im gegebenen Rechteck, wo
\[\begin{aligned} \Re(s - s_0) &\geq a - \Re(s_0) \\ &= \varepsilon \\ &> 0 \end{aligned}\]
und bei passender Wahl von $B$
\[|s - s_0| < B\]
ist, für alle hinreichend großen $v$ (bei denen nämlich $\lambda_v > 0$ ist)
\[\left| \sum\limits_{n=v}^{\infty} a_n e^{-\lambda_n s} \right| < \frac{AB}{\varepsilon} e^{-\lambda_v \varepsilon} + A e^{-\lambda_v \varepsilon},\]
wo die rechte Seite von $s$ unabhängig ist und für $v = \infty$ den Limes $0$ hat.

\AtKey{\Here-th-2135}\textbf{Satz 9}\footnote{Vgl. \Go{\Here-s-42}{§~42} für $\lambda_n = \log n$.}: {\itshape Eine Dirichletsche Reihe stellt in ihrer Konvergenzhalbebene eine reguläre analytische Funktion dar und darf dort beliebig oft gliedweise differentiiert werden.\par}

\textbf{Beweis:} Das folgt unmittelbar aus dem Satz \Go{\Here-th-2132}{8}. Im Falle $\alpha = -\infty$ und im Falle $-\infty < \alpha < \infty$ ist also für $\sigma > \alpha$
\[f^{(\nu)}(s) = (-1)^{\nu} \sum\limits_{n=1}^{\infty} a_n \lambda_n^{\nu} e^{-\lambda_n s}.\]

\Sect{209}{\Pg{737}§~209.\SourceMark{209}}{Verhalten am Rande des Konvergenzgebietes.}{§ 209. Verhalten am Rande des Konvergenzgebietes.}

\AtKey{\Here-th-2138}\textbf{Satz 10}\footnote{Vgl. den ersten Satz des \Go{\Here-s-30}{§~30} für $\lambda_n = \log n$ und reelle $a_n$ nebst reellen $s$.}: {\itshape Wenn $f(s)$ im Punkte $s_0$ konvergiert, ist $f(s)$ für alle $s = s_0 + \varepsilon$, wo $\varepsilon \geq 0$ ist, gleichmäßig konvergent, also insbesondere im Punkte $s_0$ nach rechts stetig.\par}

Das letztere --- Stetigkeit nach rechts --- ist schon durch Satz \Go{\Here-th-2132}{8} in dem Falle festgestellt, daß $s_0$ im Innern des Konvergenzgebietes liegt, aber neu in dem Falle, daß $s_0$ auf der Konvergenzgeraden liegt. Von ersterem --- gleichmäßiger Konvergenz --- ist bisher in Satz \Go{\Here-th-2132}{8} nur in Bezug auf ein endliches inneres Teilintervall $\varepsilon_2 \geq \varepsilon \geq \varepsilon_1$, wo $\varepsilon_1 > 0$ ist, die Rede gewesen.

\textbf{Beweis:} Wenn
\[f(s_0) = b,\]
\[\sum\limits_{n=1}^{x} a_n e^{-\lambda_n s_0} = A(x)\]
gesetzt wird, ist für $s = s_0 + \varepsilon$, $\varepsilon \geq 0$ und alle ganzen $v \geq 1$
\[\begin{aligned} \sum\limits_{n=v}^{\infty} a_n e^{-\lambda_n (s_0 + \varepsilon)} &= \sum\limits_{n=v}^{\infty} ((A(n) - b) - (A(n - 1) - b)) e^{-\lambda_n \varepsilon} \\ &= \sum\limits_{n=v}^{\infty} (A(n) - b)(e^{-\lambda_n \varepsilon} - e^{-\lambda_{n+1} \varepsilon}) - (A(v - 1) - b) e^{-\lambda_v \varepsilon}. \end{aligned}\]
Für jedes
\[n \geq \xi = \xi(\delta)\]
ist
\[|A(n) - b| < \delta\]
und
\[\lambda_n > 0;\]
jedes $v \geq \xi + 1$ liefert also
\[\begin{aligned} \left| \sum\limits_{n=v}^{\infty} a_n e^{-\lambda_n (s_0 + \varepsilon)} \right| &< \delta \sum\limits_{n=v}^{\infty} (e^{-\lambda_n \varepsilon} - e^{-\lambda_{n+1} \varepsilon}) + \delta e^{-\lambda_v \varepsilon} \\ &\leq 2 \delta e^{-\lambda_v \varepsilon} \\ &\leq 2 \delta, \end{aligned}\]
womit die gleichmäßige Konvergenz von $f(s)$ für $\varepsilon \geq 0$ bewiesen ist.

Etwas allgemeiner ist

\AtKey{\Here-th-2142}\textbf{Satz 11:} {\itshape Wenn $f(s)$ im Punkte $s_0 = \sigma_0 + t_0 i$ konvergiert, so konvergiert $f(s)$ gleichmäßig in jedem Winkelraum, dessen \Pg{738}Scheitel $s_0$ ist und dessen Schenkel unter Winkeln zwischen $-\frac{\pi}{2}$ (exkl.) und $\frac{\pi}{2}$ (exkl.) zu der durch den Punkt $s_0$ nach rechts gelegten Horizontalen $s = s_0 + \varepsilon$, $\varepsilon \geq 0$ gezogen sind.\par}

Insbesondere folgt hieraus: Für jede einem solchen Winkelraum angehörige abzählbare Punktmenge
\[s_1, s_2, \cdots, s_n, \cdots,\]
bei welcher
\[\lim_{n = \infty} s_n = s_0\]
ist, ist
\[\lim_{n = \infty} f(s_n) = f(s_0),\]
und auch: Auf jedem Strahl, der aus der rechten Halbebene kommt und in $s_0$ mündet, konvergiert $f(s)$ gegen $f(s_0)$, desgleichen auf jeder Kurve der Gestalt
\[s = \sigma + t(\sigma) i,\]
wo
\[\sigma > \sigma_0\]
ist und bei zu $\sigma_0$ abnehmendem $\sigma$
\[\lim_{\sigma = \sigma_0} t(\sigma) = t_0,\]
sowie
\[\limsup_{\sigma = \sigma_0} \frac{|t(\sigma) - t_0|}{\sigma - \sigma_0} < \infty\]
ist.

\textbf{Beweis:} Es ist allgemein
\[e^{-\lambda_n s} - e^{-\lambda_{n+1} s} = s \int\limits_{\lambda_n}^{\lambda_{n+1}} e^{-us} \, du,\]
also für $\sigma \neq 0$, insbesondere für $\sigma > 0$
\[\begin{aligned} \left| e^{-\lambda_n s} - e^{-\lambda_{n+1} s} \right| &\leq |s| \int\limits_{\lambda_n}^{\lambda_{n+1}} e^{-u\sigma} \, du \\ &= \frac{|s|}{\sigma} (e^{-\lambda_n \sigma} - e^{-\lambda_{n+1} \sigma}). \end{aligned}\]
Nun ist, wenn $b$ und $A(x)$ die Bedeutung des vorigen Beweises haben, für $s = s_0 + \varepsilon + \eta i$, wo
\[\varepsilon > 0,\]
\[\frac{|\eta|}{\varepsilon} \leq c\]
\Pg{739}ist (das ist der Winkelraum), und ganzes $v \geq 1$
\[\sum\limits_{n=v}^{\infty} a_n e^{-\lambda_n(s_0+\varepsilon+\eta i)} = \sum\limits_{n=v}^{\infty} (A(n)-b)\left(e^{-\lambda_n(\varepsilon+\eta i)} - e^{-\lambda_{n+1}(\varepsilon+\eta i)}\right) - (A(v-1)-b)e^{-\lambda_v(\varepsilon+\eta i)},\]
also für $v \geq \xi + 1$, wo $\xi = \xi(\delta)$ die damalige Bedeutung hat,
\[\begin{aligned} \left|\sum\limits_{n=v}^{\infty} a_n e^{-\lambda_n(s_0+\varepsilon+\eta i)}\right| &< \delta \sum\limits_{n=v}^{\infty} \left| e^{-\lambda_n(\varepsilon+\eta i)} - e^{-\lambda_{n+1}(\varepsilon+\eta i)} \right| + \delta e^{-\lambda_v \varepsilon} \\ &< \delta \frac{|\varepsilon+\eta i|}{\varepsilon} \sum\limits_{n=v}^{\infty} \left(e^{-\lambda_n \varepsilon} - e^{-\lambda_{n+1} \varepsilon}\right) + \delta \\ &= \delta \sqrt{1+\left(\frac{\eta}{\varepsilon}\right)^2} e^{-\lambda_v \varepsilon} + \delta \\ &< \delta \sqrt{1+c^2} + \delta \\ &\leq 2\delta \sqrt{1+c^2}, \end{aligned}\]
womit die Behauptung bewiesen ist.

Eine in einem Punkte der Grenzgeraden konvergente Dirichletsche Reihe ist also stetig nach rechts bei Annäherungen aus dem Winkelraum, den man auch so schreiben kann:
\[\begin{gathered} s = s_0 + re^{\varphi i}, \\ r > 0, \\ -\frac{\pi}{2} + \Delta \leq \varphi \leq \frac{\pi}{2} - \Delta', \end{gathered}\]
wo $\Delta$ und $\Delta'$ beliebig kleine, aber feste positive Größen sind, deren Summe $\leq \pi$ ist.

Also ist auch bewiesen: Wenn $f(s)$ für $s = s_0$ konvergiert und $M > 0$ gegeben ist, so ist $f(s)$ für
\[\sigma \geq \sigma_0, \quad -M(\sigma-\sigma_0) \leq t - t_0 \leq M(\sigma-\sigma_0)\]
gleichmäßig konvergent.

Noch allgemeiner ist der

\AtKey{\Here-th-2148}\textbf{Satz 12:} {\itshape Wenn $f(s)$ für $s_0$ konvergiert und $M > 0$ gegeben ist, so ist $f(s)$ für
\[\sigma \geq \sigma_0, \quad -(e^{M(\sigma-\sigma_0)} - 1) \leq t - t_0 \leq e^{M(\sigma-\sigma_0)} - 1\]
gleichmäßig konvergent.\par}

Dies Gebiet läßt sich offenbar für kein noch so kleines $M$ in einen Winkelraum obiger Art fassen, da die Begrenzungskurve zu steil ist.

\textbf{Beweis:} Es habe $A(x)$ die obige Bedeutung; dann ist, wenn $C_1, \cdots$ absolute (d. h. von $x$, $s$ und $N$ unabhängige und höchstens von den gegebenen Größen $a_n$, $s_0$ und $M$ abhängige) Konstanten bezeichnen,
\[|A(x)| < C_1\]
\Pg{740}und für alle ganzen $N \geq 1$ nebst $\sigma > \sigma_0$
\[\begin{aligned}{}& f(s) - \sum\limits_{n=1}^{N} a_n e^{-\lambda_n s} = \sum\limits_{n=N+1}^{\infty} (A(n) - A(n-1)) e^{-\lambda_n(s-s_0)} \\ &= \sum\limits_{n=N+1}^{\infty} A(n) \left(e^{-\lambda_n(s-s_0)} - e^{-\lambda_{n+1}(s-s_0)}\right) - A(N) e^{-\lambda_{N+1}(s-s_0)}, \\ & \left|f(s) - \sum\limits_{n=1}^{N} a_n e^{-\lambda_n s}\right| \leq C_1 \sum\limits_{n=N+1}^{\infty} \left|e^{-\lambda_n(s-s_0)} - e^{-\lambda_{n+1}(s-s_0)}\right| + C_1 e^{-\lambda_{N+1}(\sigma-\sigma_0)} \\ &\leq C_1 \frac{|s-s_0|}{\sigma-\sigma_0} \sum\limits_{n=N+1}^{\infty} \left(e^{-\lambda_n(\sigma-\sigma_0)} - e^{-\lambda_{n+1}(\sigma-\sigma_0)}\right) + C_1 e^{-\lambda_{N+1}(\sigma-\sigma_0)} \\ &= C_1 \frac{|s-s_0|}{\sigma-\sigma_0} e^{-\lambda_{N+1}(\sigma-\sigma_0)} + C_1 e^{-\lambda_{N+1}(\sigma-\sigma_0)} \\ &\leq 2C_1 \frac{|s-s_0|}{\sigma-\sigma_0} e^{-\lambda_{N+1}(\sigma-\sigma_0)}. \end{aligned}\]
Wenn überdies
\[-(e^{M(\sigma-\sigma_0)} - 1) \leq t - t_0 \leq e^{M(\sigma-\sigma_0)} - 1\]
ist, so ist
\[\begin{aligned} |s-s_0| &= |\sigma-\sigma_0+(t-t_0)i| \\ &\leq \sigma-\sigma_0+|t-t_0| \\ &\leq \sigma-\sigma_0+e^{M(\sigma-\sigma_0)}-1 \\ &< \frac{M(\sigma-\sigma_0)}{M} + e^{M(\sigma-\sigma_0)} \\ &< \frac{e^{M(\sigma-\sigma_0)}}{M} + e^{M(\sigma-\sigma_0)} \\ &< C_2 e^{M(\sigma-\sigma_0)}, \end{aligned}\]
also
\[\begin{aligned} \left|f(s) - \sum\limits_{n=1}^{N} a_n e^{-\lambda_n s}\right| &< 2C_1 \frac{C_2 e^{M(\sigma-\sigma_0)}}{\sigma-\sigma_0} e^{-\lambda_{N+1}(\sigma-\sigma_0)} \\ &= C_3 \frac{e^{(M-\lambda_{N+1})(\sigma-\sigma_0)}}{\sigma-\sigma_0}. \end{aligned}\]

Es sei
\[\delta > 0\]
gegeben, und es werde $N_0$ so bestimmt, daß
\[\lambda_{N_0+1} > M\]
ist. Alsdann werde oberhalb von $\sigma_0$ ein $\omega = \omega(\delta)$ so bestimmt, daß für $\sigma \geq \omega(\delta)$
\[C_3 \frac{e^{(M-\lambda_{N_0+1})(\sigma-\sigma_0)}}{\sigma-\sigma_0} < \delta\]
\Pg{741}ist; dann ist für
\[\begin{gathered} N \geq N_0, \sigma \geq \omega, \; -\left(e^{M(\sigma-\sigma_0)} - 1\right) \leq t - t_0 \leq e^{M(\sigma-\sigma_0)} - 1 \\ \begin{aligned} \left|f(s) - \sum\limits_{n=1}^{N} a_n e^{-\lambda_n s}\right| &< C_3 \frac{e^{(M-\lambda_{N_0+1})(\sigma-\sigma_0)}}{\sigma-\sigma_0} \\ &< \delta. \end{aligned} \end{gathered}\]
Dem endlichen Gebiet
\[\sigma_0 \leq \sigma \leq \omega, \; -\left(e^{M(\sigma-\sigma_0)} - 1\right) \leq t - t_0 \leq e^{M(\sigma-\sigma_0)} - 1\]
entspricht, da es einem Winkelraum im Sinne des Satzes \Go{\Here-th-2142}{11} angehört, ein $N_1 = N_1(\delta)$ derart, daß für $N \geq N_1$ gleichmäßig (in ihm)
\[\left|f(s) - \sum\limits_{n=1}^{N} a_n e^{-\lambda_n s}\right| < \delta\]
ist. Für $N \geq N_2 = N_2(\delta) = \operatorname{Max.}(N_0, N_1)$ ist also im ganzen vorgelegten Gebiet
\[\begin{gathered} \sigma \geq \sigma_0, \; -\left(e^{M(\sigma-\sigma_0)} - 1\right) \leq t - t_0 \leq e^{M(\sigma-\sigma_0)} - 1 \\ \left|f(s) - \sum\limits_{n=1}^{N} a_n e^{-\lambda_n s}\right| < \delta, \end{gathered}\]
womit der Satz bewiesen ist.

Aus diesem Satz folgt unmittelbar der

\textbf{Zusatz:} {\itshape Wenn $\varepsilon > 0$ und $M \gtreqless 0$ gegeben sind, so ist für
\[\sigma \geq \sigma_0 + \varepsilon, \; -e^{M\sigma} \leq t \leq e^{M\sigma}\]
die Reihe gleichmäßig konvergent.\par}

In der Tat ist im Falle $M > 0$ die Reihe nach dem ursprünglichen Wortlaut für
\[\sigma \geq \sigma_0, \; t_0 - (e^{2M(\sigma-\sigma_0)} - 1) \leq t \leq t_0 + e^{2M(\sigma-\sigma_0)} - 1\]
gleichmäßig konvergent, und für alle hinreichend großen $\sigma$ ist
\[\begin{aligned} e^{M\sigma} &< t_0 + e^{2M(\sigma-\sigma_0)} - 1, \\ t_0 - (e^{2M(\sigma-\sigma_0)} - 1) &< -e^{M\sigma}; \end{aligned}\]
der neue Wortlaut ist daher für $M > 0$, also für alle reellen $M$ bewiesen.

Im Falle der Existenz einer absoluten Konvergenzhalbebene besteht der fast triviale

\AtKey{\Here-th-2156}\textbf{Satz 13:} {\itshape Wenn $f(s)$ für $s_0$ absolut konvergiert, so ist $f(s)$ für $\sigma \geq \sigma_0$ gleichmäßig konvergent.\par}

\Pg{742}\textbf{Beweis:} Aus der für $\lambda_n \geq 0$, $\sigma \geq \sigma_0$ gültigen Abschätzung
\[\begin{aligned} |a_n e^{-\lambda_n s}| &= |a_n| e^{-\lambda_n \sigma} \\ &= |a_n| e^{-\lambda_n \sigma_0} e^{-\lambda_n(\sigma-\sigma_0)} \\ &\leq |a_n| e^{-\lambda_n \sigma_0} \end{aligned}\]
folgt dies unmittelbar.

Der Satz \Go{\Here-th-2156}{13} hat natürlich zur Folge, daß in dem speziellen Falle der Dirichletschen Reihen mit absolutem Konvergenzbereich der Satz \Go{\Here-th-2148}{12} gar nicht mehr aussagt, als durch den Satz \Go{\Here-th-2142}{11} schon bekannt war.

\setcounter{footnote}{0}\PaperStart{71}{70. Die Nullstellen in der Konvergenzhalbebene.}
\PartTitle{Siebzigstes Kapitel.}{Die Nullstellen in der Konvergenzhalbebene.}

\Sect{210}{§~210.\SourceMark{210}}{Der Eindeutigkeitssatz.}{§ 210. Der Eindeutigkeitssatz.}

\AtKey{\Here-th-2161}\textbf{Satz 14}\footnote{Vgl. \Go{\Here-s-35}{§~35} für $\lambda_n = \log n$.}\textbf{:} {\itshape Wenn für $s > \gamma$
\[\sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s} = \sum\limits_{n=1}^{\infty} c_n e^{-\lambda_n s}\]
ist, so ist
\[b_n = c_n \qquad (n \geq 1).\]
\par}

{\itshape Anders ausgedrückt: Wenn für $s > \gamma$
\FA{210-1}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} = 0 \tag{1}\]
ist, so ist
\[a_n = 0 \qquad (n \geq 1).\]
\par}

Beide Wortlaute besagen dasselbe; denn unter den Voraussetzungen des ersten Wortlauts erfüllt
\[b_n - c_n = a_n\]
die des zweiten. Der Satz besagt: Wenn nicht alle Koeffizienten einer Dirichletschen Reihe $0$ sind, so können nicht alle Punkte der reellen Achse rechts von einer Stelle an Wurzeln sein, also\footnote{Denn $s = s' + c$ führt auch bei komplexem $c$ die Reihe wieder in eine Dirichletsche Reihe über.} auch nicht alle Punkte irgend einer horizontalen Geraden rechts von einer Stelle.

\Pg{743}\textbf{Beweis:} Es ist nur zu beweisen, daß aus \FR{210-1}{(1)}
\[a_1 = 0\]
folgt; denn dann ergibt die Wiederholung dieses Schlusses
\[a_2 = 0\]
usw.

Nach Satz \Go{\Here-th-2138}{10} ist die (für $s > \gamma$ konvergente und den Wert $0$ besitzende) Dirichletsche Reihe
\[\sum\limits_{n=1}^{\infty} a_n e^{-(\lambda_n - \lambda_1)s} = a_1 + a_2 e^{-(\lambda_2 - \lambda_1)s} + \cdots\]
für $s \geq \gamma + 1$ gleichmäßig konvergent. Wäre
\[a_1 \neq 0,\]
so gäbe es also ein $N$ derart, daß für $s \geq \gamma + 1$
\[\left| \sum\limits_{n=N+1}^{\infty} a_n e^{-(\lambda_n - \lambda_1)s} \right| < \left| \frac{a_1}{2} \right|\]
ist. Dann ist infolge \FR{210-1}{(1)}
\[\left| \sum\limits_{n=1}^{N} a_n e^{-(\lambda_n - \lambda_1)s} \right| < \left| \frac{a_1}{2} \right|,\]
also
\[\begin{gathered} \left| a_1 + \sum\limits_{n=2}^{N} a_n e^{-(\lambda_n - \lambda_1)s} \right| < \left| \frac{a_1}{2} \right|, \\ \left| \sum\limits_{n=2}^{N} a_n e^{-(\lambda_n - \lambda_1)s} \right| > \left| \frac{a_1}{2} \right| \end{gathered}\]
für alle $s \geq \gamma + 1$. Dies steht damit in Widerspruch, daß für positives, ins Unendliche wachsendes $s$
\[\lim\limits_{s=\infty} \sum\limits_{n=2}^{N} a_n e^{-(\lambda_n - \lambda_1)s} = 0\]
ist.

Offenbar reicht es zu dem obigen Schluß von \FR{210-1}{(1)} auf
\[a_1 = 0,\]
d. h.
\[a_n = 0 \qquad (n \geq 1)\]
aus, daß für unendlich viele $s > \gamma$, worunter beliebig große vorkommen,
\[f(s) = 0\]
ist. Damit ist schärfer bewiesen:

\AtKey{\Here-th-2167}\Pg{744}\textbf{Satz 15:} {\itshape Wenn für passend gewählte beliebig große reelle $s$
\[f(s) = 0\]
ist, so sind alle
\[a_n = 0.\]
\par}

Dies lehrt natürlich, daß im Falle zweier eventuell nicht identischer $\lambda$-Reihen $\lambda'_n$ und $\lambda''_n$ aus der für die betreffenden unendlich vielen $s$ gültig vorausgesetzten Gleichung
\[\sum\limits_{n=1}^{\infty} b_n e^{-\lambda'_n s} = \sum\limits_{n=1}^{\infty} c_n e^{-\lambda''_n s},\]
wo nur von Null verschiedene $b$, $c$ aufgeschrieben sind, folgt:
\[b_n = c_n, \quad \lambda'_n = \lambda''_n.\]
Denn, wenn die $\lambda'_n$, $\lambda''_n$, durcheinander der Größe nach geordnet, mit $\lambda_1, \lambda_2, \cdots$ bezeichnet werden, so folgt durch Subtraktion
\[\sum\limits_{\nu=1}^{\infty} a_\nu e^{-\lambda_\nu s} = 0,\]
wo
\FA{210-2}\[a_\nu = b_m \quad \text{für } \lambda_\nu = \lambda'_m, \text{ aber } \lambda_\nu \neq \text{jedem } \lambda'', \tag{2}\]
\FA{210-3}\[a_\nu = - c_n \quad \text{für } \lambda_\nu = \lambda''_n, \text{ aber } \lambda_\nu \neq \text{jedem } \lambda', \tag{3}\]
\FA{210-4}\[a_\nu = b_m - c_n \quad \text{für } \lambda_\nu = \lambda'_m = \lambda''_n \tag{4}\]
ist. Nach Satz \Go{\Here-th-2167}{15} ist stets
\[a_\nu = 0;\]
da andererseits stets
\[b_m \neq 0\]
und
\[c_n \neq 0\]
sein soll, so kann \FR{210-2}{(2)} und \FR{210-3}{(3)} nicht eintreten; d. h. die beiden Folgen $\lambda'$ und $\lambda''$ sind identisch. Aus \FR{210-4}{(4)} folgt dann, daß die Koeffizienten $b_n$ und $c_n$ identisch sind.

Der Satz \Go{\Here-th-2167}{15} läßt sich auch so formulieren: Wenn $f(s)$ ein Konvergenzgebiet hat und nicht alle Koeffizienten verschwinden, so gibt es ein $s_0$ derart, daß für $s > s_0$
\[f(s) \neq 0\]
ist. Übrigens gibt es infolgedessen, falls $\alpha_0 > \alpha$ gewählt ist\footnote{$\alpha$ ist die Konvergenzabszisse.}, auf der unendlichen Strecke $s > \alpha_0$ nur höchstens endlich viele Nullstellen; denn gäbe es unendlich viele, so würden diese sich im Endlichen häufen müssen, und die analytische Funktion wäre dort singulär\footnote{Natürlich kann man hier auch mit der Differentialrechnung durchkommen.}.

\Sect{211}{\Pg{745}§~211.\SourceMark{211}}{Genauere Sätze über die Lage der Nullstellen.}{§ 211. Genauere Sätze über die Lage der Nullstellen.}

Noch schärfer ist der

\AtKey{\Here-th-2172}\textbf{Satz 16:} {\itshape Es sei $f(s)$ für $s = s_0 = \sigma_0 + t_0 i$ konvergent und $\varepsilon > 0$ sowie $M \gtreqless 0$ beliebig gegeben\footnote{$\varepsilon$ beliebig klein, $M$ beliebig groß.}; dann gehören dem Gebiet
\FA{211-1}\[\sigma \geq \sigma_0 + \varepsilon, \quad - e^{M\sigma} \leq t \leq e^{M\sigma} \tag{1}\]
nur höchstens endlich viele Nullstellen an, außer, wenn alle Koeffizienten der Reihe verschwinden.\par}

\textbf{Beweis:} Gesetzt, $f(s)$ habe nicht lauter verschwindende Koeffizienten, und es gebe in dem Gebiet \FR{211-1}{(1)} unendlich viele Nullstellen $s$. Dieselben können sich nicht im Endlichen häufen, da $f(s)$ für $\sigma \geq \sigma_0 + \varepsilon$ regulär ist. Sie würden sich also im Unendlichen häufen; d. h. es gäbe beliebig große $\sigma$, für welche
\[s = \sigma + ti\]
mit einem $t$ im Spielraum
\[- e^{M\sigma} \leq t \leq e^{M\sigma}\]
eine Nullstelle ist.

Es darf ohne Beschränkung der Allgemeinheit angenommen werden, daß
\[a_1 \neq 0\]
ist. Der Satz wird bewiesen sein, wenn man gezeigt hat: Für alle hinreichend großen $\sigma$ ist im Gebiete
\[\begin{gathered} s = \sigma + ti, \\ - e^{M\sigma} \leq t \leq e^{M\sigma} \end{gathered}\]
die Funktion $f(s)$ von Null verschieden.

Die Reihe
\[\sum\limits_{n=1}^{\infty} a_n e^{-(\lambda_n - \lambda_1)s} = a_1 + \sum\limits_{n=2}^{\infty} a_n e^{-(\lambda_n - \lambda_1)s}\]
ist nach dem Zusatz zu Satz \Go{\Here-th-2148}{12} für
\[\sigma \geq \sigma_0 + \varepsilon, \quad - e^{M\sigma} \leq t \leq e^{M\sigma}\]
gleichmäßig konvergent. Es gibt daher ein $N$ derart, daß für alle jene $s$
\[\left| \sum\limits_{n=N+1}^{\infty} a_n e^{-(\lambda_n - \lambda_1)s} \right| < \left| \frac{a_1}{2} \right|\]
\Pg{746}ist, folglich
\[\left| \sum\limits_{n=2}^{\infty} a_n e^{-(\lambda_n - \lambda_1)s} \right| < \left| \sum\limits_{n=2}^{N} a_n e^{-(\lambda_n - \lambda_1)s} \right| + \left| \frac{a_1}{2} \right|.\]
Wegen
\[\left| \sum\limits_{n=2}^{N} a_n e^{-(\lambda_n - \lambda_1)s} \right| \leq \sum\limits_{n=2}^{N} | a_n | e^{-(\lambda_n - \lambda_1)\sigma}\]
gibt es also ein $\sigma_1$ derart, daß für
\[\begin{aligned} \sigma &\geq \sigma_1, \quad - e^{M\sigma} \leq t \leq e^{M\sigma} \\ \left| \sum\limits_{n=2}^{\infty} a_n e^{-(\lambda_n - \lambda_1)s} \right| &< \left| \frac{a_1}{2} \right| + \left| \frac{a_1}{2} \right| \\ &= | a_1 | \end{aligned}\]
ist, also
\[\begin{aligned} \left| \sum\limits_{n=1}^{\infty} a_n e^{-(\lambda_n - \lambda_1)s} \right| &\geq | a_1 | - \left| \sum\limits_{n=2}^{\infty} a_n e^{-(\lambda_n - \lambda_1)s} \right| \\ &> | a_1 | - | a_1 | \\ &= 0, \\ \sum\limits_{n=1}^{\infty} a_n e^{-(\lambda_n - \lambda_1)s} &\neq 0, \\ \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} &\neq 0, \end{aligned}\]
womit der Satz \Go{\Here-th-2172}{16} bewiesen ist.

Er besagt, daß zu jeder nicht identisch verschwindenden Dirichletschen Reihe und zu jedem $M$ ein $\sigma_1$ gefunden werden kann, so daß im Gebiet
\[\sigma \geq \sigma_1, \quad | t | \leq e^{M\sigma}\]
keine Nullstelle liegt\footnote{Es braucht wohl kaum betont zu werden, daß durch Betrachtung von $f(s) - a$ statt $f(s)$ alle diese Sätze für $a$-Stellen statt Nullstellen formuliert werden können.}. Dies schließt nicht aus, daß es Nullstellen mit beliebig großer Abszisse gibt. Für Reihen mit absoluter Konvergenzhalbebene (wozu im Falle einer Konvergenzhalbebene die Endlichkeit von
\[\limsup\limits_{x=\infty} \frac{\log x}{\lambda_x}\]
nach Satz \Go{\Here-th-2126}{7} hinreichend, aber natürlich nicht notwendig ist, da man ja die Wahl der $a_n$ in der Hand hat) ist dies allerdings nach dem folgenden Satz ausgeschlossen:

\AtKey{\Here-th-2177}\Pg{747}\textbf{Satz 17:} {\itshape Wenn die nicht identisch verschwindende Dirichletsche Reihe
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\]
eine absolute Konvergenzhalbebene besitzt, so gibt es ein $\sigma_1$ derart, daß für
\[\begin{gathered} \sigma > \sigma_1 \\ f(s) \neq 0 \end{gathered}\]
ist.\par}

\textbf{Beweis:} Es sei ohne Beschränkung der Allgemeinheit
\[a_1 \neq 0.\]
Die Reihe sei für $s = \eta$ absolut konvergent. Dann ist für $\sigma > \eta$
\[\begin{aligned} |f(s) - a_1 e^{-\lambda_1 s}| &\leq \sum\limits_{n=2}^{\infty} |a_n| e^{-\lambda_n \eta} |e^{-\lambda_n (s-\eta)}| \\ &\leq e^{-\lambda_2 (\sigma-\eta)} \sum\limits_{n=2}^{\infty} |a_n| e^{-\lambda_n \eta} \\ &= c e^{-\lambda_2 \sigma}, \\ |f(s)| &\geq |a_1| e^{-\lambda_1 \sigma} - c e^{-\lambda_2 \sigma}, \end{aligned}\]
woraus wegen $\lambda_1 < \lambda_2$ für alle $s$ mit hinreichend großer Abszisse
\[f(s) \neq 0\]
folgt.

Ich knüpfe für das Nächstfolgende an eine aus der Theorie der Zetafunktion bekannte Tatsache an. Das Nichtverschwinden von
\[\zeta(s) = \sum\limits_{n=1}^{\infty} \frac{1}{n^s}\]
für $\sigma > 1$ war durch die Potenzdarstellung
\[\zeta(s) = e^{\sum\limits_{p,m} \frac{1}{m} \frac{1}{p^{ms}}}\]
in Evidenz gesetzt. Entsprechend gilt allgemein der

\AtKey{\Here-th-2180}\textbf{Satz 18:} {\itshape Wenn die Dirichletsche Reihe
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \qquad (a_1 \neq 0)\]
eine absolute Konvergenzhalbebene besitzt, so gibt es ein $G$ derart, daß bei einer passenden $\lambda'$-Folge
\[\lambda'_1, \lambda'_2, \lambda'_3, \cdots (\lambda'_n < \lambda'_{n+1}, \lim\limits_{n=\infty} \lambda'_n = \infty)\]
\Pg{748}und einer Folge von Koeffizienten
\[a'_1, a'_2, a'_3, \cdots\]
die Dirichletsche Reihe
\[g(s) = \sum\limits_{n=1}^{\infty} a'_n e^{-\lambda'_n s}\]
für $\sigma > G$ absolut konvergiert und daß dort
\[f(s) = e^{-\lambda_1 s} e^{g(s)}\]
ist.\par}

\textbf{Beweis:} Es ist
\[\begin{aligned} \frac{f(s)}{a_1 e^{-\lambda_1 s}} &= 1 + \frac{a_2}{a_1} e^{-(\lambda_2-\lambda_1)s} + \frac{a_3}{a_1} e^{-(\lambda_3-\lambda_1)s} + \cdots \\ &= 1 + b_1 e^{-\nu_1 s} + b_2 e^{-\nu_2 s} + \cdots, \end{aligned}\]
wo
\[\begin{gathered} 0 < \nu_1 < \nu_2 < \cdots, \\ \lim\limits_{n=\infty} \nu_n = \infty \end{gathered}\]
ist. Diese Reihe ist nach Voraussetzung in einer Halbebene absolut konvergent. Für $\sigma > G$ ist, wenn dies $G$ passend gewählt ist, sogar die Summe der absoluten Beträge der Glieder vom zweiten an
\FA{211-2}\[|b_1| e^{-\nu_1 \sigma} + |b_2| e^{-\nu_2 \sigma} + \cdots < 1; \tag{2}\]
für $\sigma > G$ ist also $\frac{f(s)}{a_1 e^{-\lambda_1 s}}$ von Null verschieden, d. h.
\[\log \frac{f(s)}{a_1 e^{-\lambda_1 s}} = \log f(s) - \log a_1 + \lambda_1 s\]
regulär und außerdem
\[\begin{aligned} \log f(s) - \log a_1 + \lambda_1 s = (b_1 e^{-\nu_1 s} + b_2 e^{-\nu_2 s} + \cdots) &- \frac{1}{2} (b_1 e^{-\nu_1 s} + b_2 e^{-\nu_2 s} + \cdots)^2 \\ &+ \frac{1}{3} (b_1 e^{-\nu_1 s} + b_2 e^{-\nu_2 s} + \cdots)^3 - \cdots. \end{aligned}\]
Für $\sigma > G$ darf wegen \FR{211-2}{(2)} jede Potenz ausgerechnet und das Ganze beliebig geordnet werden. Bei passender Gliederanordnung entsteht eine Dirichletsche Reihe
\[\sum\limits_{n=1}^{\infty} c_n e^{-\mu_n s},\]
in der die $\mu_n$ gleich den wachsend geordneten Summen
\[\nu_{m_1} + \nu_{m_2} + \cdots + \nu_{m_\varrho}\]
von beliebig vielen gleichen oder verschiedenen Summanden sind. \Pg{749}Denn nur solche Glieder treten auf; es ist auch evident, daß die verschiedenen der Zahlen
\[\nu_{m_1} + \nu_{m_2} + \cdots + \nu_{m_\varrho}\]
sich nur im Unendlichen häufen und daß jede auftretende nur endlich vielen Gliedern bei der Zerlegung der Reihe
\[\sum\limits_{m=1}^{\infty} \frac{(-1)^{m+1}}{m} (b_1 e^{-\nu_1 s} + b_2 e^{-\nu_2 s} + \cdots)^m\]
entspricht, wo die $m$te Potenz ausgerechnet, d. h. als Dirichletsche Reihe geschrieben gedacht wird.

Es ist also für $\sigma > G$
\[\begin{gathered} \log f(s) - \log a_1 + \lambda_1 s = \sum\limits_{n=1}^{\infty} c_n e^{-\mu_n s}, \\ f(s) = e^{\log a_1 - \lambda_1 s + \sum\limits_{n=1}^{\infty} c_n e^{-\mu_n s}}, \end{gathered}\]
wo noch $\log a_1$ in die Dirichletsche Reihe des Exponenten einbezogen werden kann.

Für spezielle Dirichletsche Reihen
\[\lambda_n = \log n\]
ist beim Beweise
\[\begin{aligned} \nu_n &= \lambda_{n+1} \\ &= \log (n+1) \end{aligned}\]
und auch
\[\mu_n = \log (n+1),\]
da die Zahlen $\log (n+1)$ sich durch Addition reproduzieren. Jede Dirichletsche Reihe vom speziellen Typus
\[f(s) = \frac{a_1}{1^s} + \frac{a_2}{2^s} + \frac{a_3}{3^s} + \cdots (a_1 \neq 0),\]
welche ein Konvergenzgebiet besitzt, ist also für $\sigma > G$ in der Form
\[\begin{aligned} f(s) &= e^{\log a_1 + \sum\limits_{n=1}^{\infty} \frac{c_n}{(n+1)^s}} \\ &= e^{\sum\limits_{n=1}^{\infty} \frac{d_n}{n^s}} \end{aligned}\]
darstellbar.

\OpenPart{part-23}{\Pg{750}Dreiundzwanzigster Teil.}{Das Multiplikationsproblem.}{Dreiundzwanzigster Teil. Das Multiplikationsproblem}

\setcounter{footnote}{0}\PaperStart{72}{71. Das Dirichletsche Produkt einer konvergenten und einer absolut konvergenten Reihe.}
\PartTitle{Einundsiebzigstes Kapitel.}{Das Dirichletsche Produkt einer konvergenten und einer absolut konvergenten Reihe.}

\Sect{212}{§~212.\SourceMark{212}}{Der Begriff der Dirichletschen Multiplikation nach einer $\lambda$-Regel.}{§ 212. Der Begriff der Dirichletschen Multiplikation nach einer λ-Regel.}

Es seien zwei für $\sigma > \sigma_0$ konvergente Dirichletsche Reihen gegeben. Ohne Beschränkung der Allgemeinheit dürfen sie in der Form
\[\begin{aligned} f(s) &= \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}, \\ g(s) &= \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s} \end{aligned}\]
mit derselben $\lambda$-Folge angenommen werden; denn, wenn ursprünglich
\[\begin{aligned} f(s) &= \sum\limits_{n=1}^{\infty} a'_n e^{-\lambda'_n s}, \\ g(s) &= \sum\limits_{n=1}^{\infty} b'_n e^{-\lambda''_n s} \end{aligned}\]
ist, so brauchen nur die $\lambda'$ und $\lambda''$ zusammengeworfen zu werden und die in $f(s)$ bzw. $g(s)$ eigentlich nicht vorkommenden Terme den Koeffizienten $0$ zu erhalten.

Formal --- ohne Rücksicht auf Konvergenz, die aber z. B. im Falle der absoluten Konvergenz von $f(s)$ und $g(s)$ für das betreffende $s$ gewiß gewährleistet ist --- ist das Produkt beider Reihen als Dirichletsche Reihe
\[f(s) g(s) = \sum\limits_{n=1}^{\infty} c_n e^{-\nu_n s}\]
\Pg{751}darstellbar, wo $\nu_n$, wachsend geordnet, alle verschiedenen Summen
\[\lambda_l + \lambda_m \quad \left(\begin{aligned} l &= 1, 2, \cdots \\ m &= 1, 2, \cdots \end{aligned}\right)\]
durchläuft und
\[c_n = \sum\limits_{\lambda_l + \lambda_m = \nu_n} a_l b_m\]
ist.

\textbf{Definition:} {\itshape Es seien
\FA{212-1}\[\sum\limits_{n=1}^{\infty} \alpha_n, \tag{1}\]
\FA{212-2}\[\sum\limits_{n=1}^{\infty} \beta_n \tag{2}\]
zwei beliebige Reihen; da die Betrachtung ganz formal ist, braucht nicht einmal ihre Konvergenz vorausgesetzt zu werden. Wenn eine feste Folge $\lambda_n$ $(n = 1, 2, \cdots)$ gegeben ist, wo
\[\begin{gathered} \lambda_1 < \lambda_2 < \lambda_3 < \cdots, \\ \lim\limits_{n=\infty} \lambda_n = \infty \end{gathered}\]
ist, versteht man unter dem Dirichletschen Produkt beider Reihen nach der $\lambda_n$-Regel die Reihe
\FA{212-3}\[\sum\limits_{n=1}^{\infty} \gamma_n, \tag{3}\]
wo
\[\gamma_n = \sum\limits_{\lambda_l + \lambda_m = \nu_n} \alpha_l \beta_m\]
ist.\par}

Falls \FR{212-1}{(1)} und \FR{212-2}{(2)} absolut konvergieren, ist gewiß \FR{212-3}{(3)} konvergent und gleich ihrem Produkt, da \FR{212-3}{(3)} alle Glieder
\[\alpha_l \beta_m \quad \left(\begin{aligned} l &= 1, 2, \cdots \\ m &= 1, 2, \cdots \end{aligned}\right)\]
und jedes genau einmal enthält.

Nach dieser Definition ist natürlich für jedes $s$ die obige Reihe
\FA{212-4}\[\sum\limits_{n=1}^{\infty} c_n e^{-\nu_n s} \tag{4}\]
das Dirichletsche Produkt von
\FA{212-5}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{5}\]
\Pg{752}und
\FA{212-6}\[\sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}; \tag{6}\]
denn es ist
\[\begin{aligned} \sum\limits_{\lambda_l + \lambda_m = \nu_n} a_l e^{-\lambda_l s} b_m e^{-\lambda_m s} &= e^{-\nu_n s} \sum\limits_{\lambda_l + \lambda_m = \nu_n} a_l b_m \\ &= c_n e^{-\nu_n s}. \end{aligned}\]

\Sect{213}{§~213.\SourceMark{213}}{Eine hinreichende Bedingung für die Konvergenz des Dirichletschen Produktes.}{§ 213. Eine hinreichende Bedingung für die Konvergenz des Dirichletschen Produktes.}

Es gilt nun (in den Bezeichnungen \FR{212-1}{(1)} usw. des \Go{\Here-s-212}{§~212}) der

\AtKey{\Here-th-2194}\textbf{Satz 19}\footnote{Vgl. \Go{\Here-s-185}{§~185} für den Spezialfall $\lambda_n = \log n$.}: {\itshape Wenn \FR{212-1}{(1)} absolut konvergiert und \FR{212-2}{(2)} konvergiert, so ist das Dirichletsche Produkt \FR{212-3}{(3)} konvergent und gleich dem Produkt beider Reihensummen.\par}

Er liefert speziell:

{\itshape Wenn in einer Halbebene \FR{212-5}{(5)} absolut konvergiert und \FR{212-6}{(6)} konvergiert, so ist dort \FR{212-4}{(4)} konvergent und gleich dem Produkt beider Reihensummen.\par}

Ich werde sogar noch etwas mehr beweisen, nämlich:

{\itshape Die Reihe
\[\sum\limits_{l, m} \alpha_l \beta_m\]
konvergiert, wenn die Glieder nach wachsendem $\lambda_l + \lambda_m$ geordnet sind, welches auch die Reihenfolge der Glieder mit gleichem $\lambda_l + \lambda_m$ sei, und ist
\[= \sum\limits_{l=1}^{\infty} \alpha_l \cdot \sum\limits_{m=1}^{\infty} \beta_m.\]
\par}

Im ursprünglichen Wortlaut war nur von der Summe der Summen der Glieder mit gleichem $\lambda_l + \lambda_m$ die Rede, diese also jedesmal in eine Klammer zusammengefaßt.

\textbf{Beweis:} Es werde
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \alpha_n &= A, \\ \sum\limits_{n=1}^{\infty} \beta_n &= B, \end{aligned}\]
\Pg{753}
\[\begin{aligned} \sum\limits_{n=1}^{x} |\alpha_n| &= \mathfrak{A}(x), \\ \sum\limits_{n=1}^{x} \alpha_n &= A(x), \\ \sum\limits_{n=1}^{x} \beta_n &= B(x) \end{aligned}\]
gesetzt. Gegeben ist eine bestimmte Reihenfolge aller
\[\alpha_l \beta_m,\]
von der wir nur wissen, daß niemals ein Glied mit größerem
\[\lambda_l + \lambda_m\]
einem mit kleinerem vorangeht. Dann hat jede Partialsumme
\[\sum \alpha_l \beta_m,\]
wenn $\alpha_x$ das höchste vorkommende $\alpha$ ist, die Gestalt
\[S = \sum\limits_{l=1}^{x} \alpha_l (\beta_1 + \beta_2 + \cdots + \beta_{\psi(x, l)});\]
der springende Punkt ist, daß mit
\[\alpha_l \beta_m\]
auch
\[\alpha_l \beta_{m'}\]
für alle
\[m' < m\]
auftritt. Ich werde beweisen: Wenn $\delta$ gegeben ist, gibt es ein ganzes $\xi = \xi(\delta)$ derart, daß jede Partialsumme der Gestalt $S$, wenn sie u. a. die $\xi^2$ Glieder
\[\alpha_l \beta_m \quad \left(\begin{aligned} l &= 1, \cdots, \xi \\ m &= 1, \cdots, \xi \end{aligned}\right)\]
enthält\footnote{D. h., wenn $x \geq \xi$ und für jedes $l = 1, 2, \cdots, \xi$
\[\psi(x, l) \geq \xi\]
ist.}, die Relation
\[|S - AB| < \delta\]
erfüllt. Damit ist dann die Konvergenz der vorgelegten Reihe gegen $AB$ bewiesen.

Nach Voraussetzung gibt es ein $g$, so daß für alle $x$
\[\mathfrak{A}(x) < g\]
\Pg{754}und
\[|B(x)| < g\]
ist. Zu $\delta$ bestimme ich $\xi = \xi(\delta) \geq 1$ so, daß einerseits für alle $v \geq \xi$ mit beliebigem $w \geq v$
\[\sum\limits_{n=v}^{w} |\alpha_n| < \frac{\delta}{6g}\]
und
\[\begin{aligned} \left| \sum\limits_{n=v+1}^{w} b_n\Sic{39} \right| &= |B_w - B_v|\Sic{40} \\ &< \frac{\delta}{3g} \end{aligned}\]
ist, andererseits für alle $x \geq \xi$
\[|A(x) B(x) - AB| < \frac{\delta}{3}.\]

Ich nehme nun $x \geq \xi$, sowie $\psi(x, l) \geq \xi$ für $l = 1, 2, \cdots, \xi$ an. Es ist
\[\begin{gathered} S = \sum\limits_{l=1}^{x} \alpha_l B(\psi(x, l)), \\ S - A(x) B(x) = \sum\limits_{l=1}^{x} \alpha_l \bigl(B(\psi(x, l)) - B(x)\bigr) \\ = \sum\limits_{l=1}^{\xi} \alpha_l \bigl(B(\psi(x, l)) - B(x)\bigr) + \sum\limits_{l=\xi+1}^{x} \alpha_l \bigl(B(\psi(x, l)) - B(x)\bigr); \end{gathered}\]
weil in der ersten dieser beiden Summen jedes Argument von $B$ mindestens $\xi$, in der zweiten Summe jeder Index eines $\alpha$ größer als $\xi$ ist, ist
\[\begin{aligned} |S - A(x) B(x)| &\leq \sum\limits_{l=1}^{\xi} |\alpha_l| \frac{\delta}{3g} + \sum\limits_{l=\xi+1}^{x} |\alpha_l| (g + g) \\ &= \frac{\delta}{3g} \sum\limits_{l=1}^{\xi} |\alpha_l| + 2g \sum\limits_{l=\xi+1}^{x} |\alpha_l| \\ &< \frac{\delta}{3g} g + 2g \frac{\delta}{6g} \\ &= \frac{2\delta}{3}, \end{aligned}\]
also
\[\begin{aligned} |S - AB| &\leq |S - A(x) B(x)| + |A(x) B(x) - AB| \\ &< \frac{2\delta}{3} + \frac{\delta}{3} \\ &= \delta, \end{aligned}\]
was zu beweisen war.

\setcounter{footnote}{0}\PaperStart{73}{72. Das Dirichletsche Produkt zweier konvergenter Reihen.}
\PartTitle{\Pg{755}Zweiundsiebzigstes Kapitel.}{Das Dirichletsche Produkt zweier konvergenter Reihen.}

\Sect{214}{§~214.\SourceMark{214}}{Ein allgemeiner Satz.}{§ 214. Ein allgemeiner Satz.}

Ich beweise zunächst einen Satz von großer Allgemeinheit und mit vielen Parametern und werde dann im folgenden Paragraphen wichtige einfachere Spezialfälle besonders hervorheben, deren direkter Beweis dadurch erspart wird.

\AtKey{\Here-th-2206}\textbf{Satz 20:} {\itshape Es seien $\varrho$, $\varrho'$, $\tau$, $\tau'$ vier Konstanten und
\[\begin{aligned} \tau &\geq 0,\\ \tau' &\geq 0,\\ \tau + \tau' &> 0,\\ \varrho + \tau &\geq \varrho',\\ \varrho' + \tau' &\geq \varrho; \end{aligned}\]
es sei
\FA{214-1}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{1}\]
für $s = \varrho$ konvergent, für $s = \varrho + \tau$ absolut konvergent; es sei
\FA{214-2}\[\sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s} \tag{2}\]
für $s = \varrho'$ konvergent, für $s = \varrho' + \tau'$ absolut konvergent. Dann ist das Dirichletsche Produkt
\FA{214-3}\[\sum\limits_{n=1}^{\infty} c_n e^{-\nu_n s} \tag{3}\]
für
\[s = \frac{\varrho\tau' + \varrho'\tau + \tau\tau'}{\tau + \tau'}\]
konvergent.\par}

\textbf{Beweis:} Für $\tau = 0$ sagt der Satz nichts Neues aus; denn \FR{214-3}{(3)} konvergiert alsdann wegen $\varrho \geq \varrho'$ bereits nach Satz \Go{\Here-th-2194}{19} für
\[\begin{aligned} s &= \varrho\\ &= \frac{\varrho\tau' + \varrho'\tau + \tau\tau'}{\tau + \tau'}. \end{aligned}\]
\Pg{756}Desgleichen für $\tau' = 0$. Es darf also
\[\begin{aligned} \tau &> 0,\\ \tau' &> 0 \end{aligned}\]
angenommen werden, was an Stelle der drei ersten unter den fünf vorausgesetzten Ungleichungen tritt.

Zur Abkürzung werde gesetzt:
\[\begin{aligned} \frac{\varrho\tau' + \varrho'\tau + \tau\tau'}{\tau + \tau'} &= \omega,\\ \frac{\tau}{\tau + \tau'} &= \eta,\\ \frac{\tau'}{\tau + \tau'} &= \eta'. \end{aligned}\]

Es ist
\[\begin{gathered} \eta + \eta' = 1,\\ 0 < \eta < 1,\\ 0 < \eta' < 1. \end{gathered}\]

Wegen der Voraussetzung
\[\tau + \varrho - \varrho' \geq 0\]
ist
\[\begin{aligned} \sum\limits_{\lambda_n \leq x} |a_n| e^{-\lambda_n \varrho'} &= \sum\limits_{\lambda_n \leq x} |a_n| e^{-\lambda_n(\varrho + \tau)} e^{\lambda_n(\tau + \varrho - \varrho')}\\ &\leq e^{x(\tau + \varrho - \varrho')} \sum\limits_{\lambda_n \leq x} |a_n| e^{-\lambda_n(\varrho + \tau)}, \end{aligned}\]
also, da
\[\sum\limits_{n=1}^{\infty} |a_n| e^{-\lambda_n(\varrho + \tau)}\]
konvergiert,
\[\sum\limits_{\lambda_n \leq x} |a_n| e^{-\lambda_n \varrho'} = O(e^{x(\tau + \varrho - \varrho')})\]
und ebenso
\[\sum\limits_{\lambda_n \leq x} |b_n| e^{-\lambda_n \varrho} = O(e^{x(\tau' + \varrho' - \varrho)}).\]

Ferner ist wegen
\[\begin{aligned} \omega - \varrho &= \frac{\varrho\tau' + \varrho'\tau + \tau\tau'}{\tau + \tau'} - \varrho\\ &= \frac{(\varrho' - \varrho)\tau + \tau\tau'}{\tau + \tau'}\\ &= \frac{\tau}{\tau + \tau'}(\tau' + \varrho' - \varrho)\\ &\geq 0 \end{aligned}\]
\Pg{757}die Reihe
\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n \omega}\]
(Reihe \FR{214-1}{(1)} für $s = \omega$) konvergent und genauer, wenn $\lambda_y$ das erste $\lambda_n$ hinter $x$ ist und
\[\sum\limits_{n=m}^{\infty} a_n e^{-\lambda_n \varrho} = R(m)\]
gesetzt wird, im Falle $\omega > \varrho$
\[\begin{aligned} \sum\limits_{\lambda_n > x} a_n e^{-\lambda_n \omega} &= \sum\limits_{n=y}^{\infty} a_n e^{-\lambda_n \omega}\\ &= \sum\limits_{n=y}^{\infty} a_n e^{-\lambda_n \varrho} e^{-\lambda_n(\omega - \varrho)}\\ &= \sum\limits_{n=y}^{\infty} (R(n) - R(n+1)) e^{-\lambda_n(\omega - \varrho)}\\ &= \sum\limits_{n=y+1}^{\infty} R(n) (e^{-\lambda_n(\omega - \varrho)} - e^{-\lambda_{n-1}(\omega - \varrho)}) + R(y) e^{-\lambda_y(\omega - \varrho)}\\ &= o \sum\limits_{n=y+1}^{\infty} \left(e^{-\lambda_{n-1}(\omega - \varrho)} - e^{-\lambda_n(\omega - \varrho)}\right) + o\left(e^{-\lambda_y(\omega - \varrho)}\right)\\ &= o\left(e^{-\lambda_y(\omega - \varrho)}\right)\\ &= o\left(e^{-x(\omega - \varrho)}\right), \end{aligned}\]
was natürlich auch im Falle $\omega = \varrho$ richtig ist; ebenso ist
\[\sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n \omega}\]
(Reihe \FR{214-2}{(2)} für $s = \omega$) konvergent und
\[\sum\limits_{\lambda_n > x} b_n e^{-\lambda_n \omega} = o(e^{-x(\omega - \varrho')}).\]

Der Satz bedarf natürlich nur in dem Falle eines Beweises, daß keine der beiden Reihen \FR{214-1}{(1)} und \FR{214-2}{(2)} für $s = \omega$ absolut konvergiert. Nun ist
\[\begin{aligned}{}&\sum\limits_{\nu_n \leq x} c_n e^{-\nu_n \omega} = \sum\limits_{\lambda_l + \lambda_m \leq x} a_l e^{-\lambda_l \omega} b_m e^{-\lambda_m \omega}\\ &= \sum\limits_{\lambda_l \leq \eta' x} a_l e^{-\lambda_l \omega} \sum\limits_{\lambda_m \leq x - \lambda_l} b_m e^{-\lambda_m \omega} + \sum\limits_{\lambda_m \leq \eta x} b_m e^{-\lambda_m \omega} \sum\limits_{\lambda_l \leq x - \lambda_m} a_l e^{-\lambda_l \omega} - \sum\limits_{\lambda_l \leq \eta' x} a_l e^{-\lambda_l \omega} \cdot \sum\limits_{\lambda_m \leq \eta x} b_m e^{-\lambda_m \omega}, \end{aligned}\]
\Pg{758}
\[\begin{aligned}{}&\sum\limits_{\nu_n \leq x} c_n e^{-\nu_n \omega} - \sum\limits_{\lambda_l \leq \eta' x} a_l e^{-\lambda_l \omega} \cdot \sum\limits_{m=1}^{\infty} b_m e^{-\lambda_m \omega} - \sum\limits_{l=1}^{\infty} a_l e^{-\lambda_l \omega} \cdot \sum\limits_{\lambda_m \leq \eta x} b_m e^{-\lambda_m \omega}\\ &\qquad\qquad + \sum\limits_{\lambda_l \leq \eta' x} a_l e^{-\lambda_l \omega} \cdot \sum\limits_{\lambda_m \leq \eta x} b_m e^{-\lambda_m \omega}\\ &\quad = - \sum\limits_{\lambda_l \leq \eta' x} a_l e^{-\lambda_l \omega} \sum\limits_{\lambda_m > x - \lambda_l} b_m e^{-\lambda_m \omega} - \sum\limits_{\lambda_m \leq \eta x} b_m e^{-\lambda_m \omega} \sum\limits_{\lambda_l > x - \lambda_m} a_l e^{-\lambda_l \omega}\\ &\quad = o \sum\limits_{\lambda_l \leq \eta' x} |a_l| e^{-\lambda_l \omega} e^{-(x - \lambda_l)(\omega - \varrho')} + o \sum\limits_{\lambda_m \leq \eta x} |b_m| e^{-\lambda_m \omega} e^{-(x - \lambda_m)(\omega - \varrho)}\\ &\quad = o\left(e^{-x(\omega - \varrho')} \sum\limits_{\lambda_l \leq \eta' x} |a_l| e^{-\lambda_l \varrho'}\right) + o\left(e^{-x(\omega - \varrho)} \sum\limits_{\lambda_m \leq \eta x} |b_m| e^{-\lambda_m \varrho}\right)\\ &\quad = o\left(e^{-x(\omega - \varrho') + \eta' x(\tau + \varrho - \varrho')}\right) + o\left(e^{-x(\omega - \varrho) + \eta x(\tau' + \varrho' - \varrho)}\right)\\ &\quad = o(1), \end{aligned}\]
letzteres mit Rücksicht auf
\[\begin{aligned} -(\omega - \varrho) + \eta(\tau' + \varrho' - \varrho) &= -\frac{\tau}{\tau + \tau'}(\tau' + \varrho' - \varrho) + \frac{\tau}{\tau + \tau'}(\tau' + \varrho' - \varrho)\\ &= 0 \end{aligned}\]
nebst
\[-(\omega - \varrho') + \eta'(\tau + \varrho - \varrho') = 0.\]
Daher ist
\[\begin{aligned}{}&\sum\limits_{n=1}^{\infty} c_n e^{-\nu_n \omega} - \sum\limits_{l=1}^{\infty} a_l e^{-\lambda_l \omega} \cdot \sum\limits_{m=1}^{\infty} b_m e^{-\lambda_m \omega} - \sum\limits_{l=1}^{\infty} a_l e^{-\lambda_l \omega} \cdot \sum\limits_{m=1}^{\infty} b_m e^{-\lambda_m \omega}\\ &\qquad\qquad + \sum\limits_{l=1}^{\infty} a_l e^{-\lambda_l \omega} \cdot \sum\limits_{m=1}^{\infty} b_m e^{-\lambda_m \omega} = 0,\\ &\qquad\qquad\qquad \sum\limits_{n=1}^{\infty} c_n e^{-\nu_n \omega} = \sum\limits_{l=1}^{\infty} a_l e^{-\lambda_l \omega} \cdot \sum\limits_{m=1}^{\infty} b_m e^{-\lambda_m \omega}, \end{aligned}\]
was zu beweisen war.

\Sect{215}{§~215.\SourceMark{215}}{Spezialfälle des allgemeinen Satzes.}{§ 215. Spezialfälle des allgemeinen Satzes.}

Für
\[\varrho' = \varrho\]
ergibt sich aus dem Satz \Go{\Here-th-2206}{20} der somit bewiesene

\AtKey{\Here-th-2215}\textbf{Satz 21:} {\itshape Es sei
\[\begin{aligned} \tau &\geq 0,\\ \tau' &\geq 0,\\ \tau + \tau' &> 0, \end{aligned}\]
\Pg{759}
\FA{215-1}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{1}\]
und
\FA{215-2}\[\sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s} \tag{2}\]
für $s = \varrho$ konvergent, \FR{215-1}{(1)} für $s = \varrho + \tau$, \FR{215-2}{(2)} für $s = \varrho + \tau'$ absolut konvergent. Dann ist
\FA{215-3}\[\sum\limits_{n=1}^{\infty} c_n e^{-\nu_n s} \tag{3}\]
für
\[s = \varrho + \frac{\tau\tau'}{\tau + \tau'}\]
konvergent.\par}

Noch spezieller, wenn überdies
\[\tau' = \tau\]
gesetzt wird:

\AtKey{\Here-th-2217}\textbf{Satz 22:} {\itshape Es sei
\[\tau > 0,\]
\FR{215-1}{(1)} für $s = \varrho$ konvergent, für $s = \varrho + \tau$ absolut konvergent, \FR{215-2}{(2)} desgleichen. Dann ist \FR{215-3}{(3)} für
\[s = \varrho + \frac{\tau}{2}\]
konvergent.\par}

\Sect{216}{§~216.\SourceMark{216}}{Weitere Sätze für spezielle $\lambda_n$-Folgen.}{§ 216. Weitere Sätze für spezielle λn-Folgen.}

Es sei die $\lambda_n$-Folge so beschaffen, daß
\[\limsup\limits_{x=\infty} \frac{\log x}{\lambda_x} = l\]
endlich ist. Dann folgt aus der Konvergenz einer zugehörigen Dirichletschen Reihe für $\varrho$ nach Satz \Go{\Here-th-2126}{7} ihre absolute Konvergenz für $\varrho + l + \delta$ bei allen $\delta > 0$, nicht aber mit Sicherheit\footnote{Beispiel: $\sum\limits_{n=2}^{\infty} \frac{(-1)^n}{n^s \log n}$ konvergiert für $s = 0$, konvergiert aber nicht absolut für $s = 1$.} für $\varrho + l$.

Falls also z. B.
\FA{216-1}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{1}\]
\Pg{760}und
\FA{216-2}\[\sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s} \tag{2}\]
für $s = \varrho$ konvergieren, so folgt ihre absolute Konvergenz für alle
\[s > \varrho + l,\]
also nach Satz \Go{\Here-th-2217}{22} die Konvergenz von
\FA{216-3}\[\sum\limits_{n=1}^{\infty} c_n e^{-\nu_n s} \tag{3}\]
für alle
\[s > \varrho + \frac{l}{2}.\]
Es besteht nun aber unter der weiteren Einschränkung\footnote{Die Ungleichung \FR{216-4}{(4)} folgt nicht aus
\[\limsup\limits_{x=\infty} \frac{\log x}{\lambda_x} = l,\]
da dies als obere Abschätzung nur bei gegebenem $\delta$ für alle hinreichend großen $x$
\[\log x < l\lambda_x + \delta\lambda_x\]
verlangt. Nach \FR{216-4}{(4)} ist jedenfalls $l > 0$.}
\FA{216-4}\[\log x < l\lambda_x + A, \tag{4}\]
wo $A$ konstant ist, der

\AtKey{\Here-th-2221}\textbf{Satz 23:} {\itshape Es sei \FR{216-4}{(4)} erfüllt, \FR{216-1}{(1)} für $s = \varrho$ konvergent, \FR{216-2}{(2)} desgleichen. Dann ist \FR{216-3}{(3)} für $s = \varrho + \frac{l}{2}$ konvergent.\par}

Ich beweise gleich einen allgemeineren Satz, der Satz \Go{\Here-th-2221}{23} enthält:

\AtKey{\Here-th-2223}\textbf{Satz 24:} {\itshape Es sei \FR{216-4}{(4)} erfüllt, \FR{216-1}{(1)} für $s = \varrho$ konvergent, \FR{216-2}{(2)} für $s = \varrho'$ konvergent,
\[\begin{gathered} \varrho + l > \varrho', \\ \varrho' + l > \varrho. \end{gathered}\]
Dann ist \FR{216-3}{(3)} für
\[s = \frac{\varrho + \varrho'}{2} + \frac{l}{2}\]
konvergent.\par}

Gleichzeitig beweise ich den

\AtKey{\Here-th-2225}\textbf{Satz 25:} {\itshape Es sei \FR{216-4}{(4)} erfüllt, \FR{216-1}{(1)} für $s = \varrho$ konvergent, für $s = \varrho + \tau$ absolut konvergent, \FR{216-2}{(2)} für $s = \varrho'$ konvergent. Es sei hierbei
\[\begin{gathered} \tau \geq 0, \\ \varrho + \tau \geq \varrho', \\ \varrho' + l > \varrho. \end{gathered}\]
\Pg{761}Dann ist \FR{216-3}{(3)} für
\[s = \frac{\varrho l + \varrho'\tau + \tau l}{\tau + l}\]
konvergent.\par}

\textbf{Beweise:} $\tau$ darf beim Satz \Go{\Here-th-2225}{25} positiv angenommen werden, da er sonst nichts Neues aussagt.

Weder ist Satz \Go{\Here-th-2223}{24} für $\tau = \tau' = l$ im Satz \Go{\Here-th-2206}{20} (oder für $\tau = l$ im Satz \Go{\Here-th-2225}{25}), noch ist Satz \Go{\Here-th-2225}{25} für $\tau' = l$ im Satz \Go{\Here-th-2206}{20} enthalten, da unter den Voraussetzungen dieser Sätze in den betreffenden Punkten keine absolute Konvergenz von \FR{216-1}{(1)} bzw. \FR{216-2}{(2)} zu bestehen braucht. Aber es wurde ja beim Beweise des Satzes \Go{\Here-th-2206}{20} die absolute Konvergenz von \FR{216-1}{(1)} in $\varrho + \tau$ bzw. von \FR{216-2}{(2)} in $\varrho' + \tau'$ nur verwendet, um schließen zu können, daß
\FA{216-5}\[\sum\limits_{\lambda_n \leq x} |a_n| e^{-\lambda_n \varrho'} = O(e^{x(\tau + \varrho - \varrho')}) \tag{5}\]
bzw.
\FA{216-6}\[\sum\limits_{\lambda_n \leq x} |b_n| e^{-\lambda_n \varrho} = O(e^{x(\tau' + \varrho' - \varrho)}) \tag{6}\]
ist. Wird im Falle des Satzes \Go{\Here-th-2223}{24} unter $\tau$ und $\tau'$ die Zahl $l$ verstanden, im Falle des Satzes \Go{\Here-th-2225}{25} unter $\tau'$ die Zahl $l$, so bleiben \FR{216-5}{(5)} und \FR{216-6}{(6)}, also damit alles Folgende richtig; nur muß man hier \FR{216-6}{(6)} so begründen (und \FR{216-5}{(5)} entsprechend): Da \FR{216-2}{(2)} in $s = \varrho'$ konvergiert, ist
\FA{216-7}\[\begin{gathered} b_n e^{-\lambda_n \varrho'} = O(1), \\ \begin{aligned} \sum\limits_{\lambda_n \leq x} |b_n| e^{-\lambda_n \varrho} &= \sum\limits_{\lambda_n \leq x} |b_n| e^{-\lambda_n \varrho'} e^{\lambda_n(\varrho' - \varrho)} \\ &= O \sum\limits_{\lambda_n \leq x} e^{\lambda_n(\varrho' - \varrho)}. \end{aligned} \end{gathered} \tag{7}\]
Nun ist nach \FR{216-4}{(4)} die Anzahl der $\lambda_n \leq x$
\FA{216-8}\[O(e^{lx}); \tag{8}\]
denn \FR{216-4}{(4)} liefert für alle ganzen $n \geq 1$
\FA{216-9}\[\lambda_n > \frac{1}{l} \log n - \frac{A}{l}, \tag{9}\]
also für ganzes positives
\[\begin{gathered} y > e^A e^{lx} \\ \begin{aligned} \lambda_y &> \frac{1}{l}(A + lx) - \frac{A}{l} \\ &= x. \end{aligned} \end{gathered}\]
\Pg{762}Aus \FR{216-7}{(7)} ergibt sich

1. für $\varrho' - \varrho \geq 0$ unter Benutzung von \FR{216-8}{(8)}
\[\begin{aligned} \sum\limits_{\lambda_n \leq x} |b_n| e^{-\lambda_n \varrho} &= O\left(e^{x(\varrho' - \varrho)} \sum\limits_{\lambda_n \leq x} 1\right) \\ &= O(e^{x(\varrho' - \varrho)} e^{lx}) \\ &= O(e^{x(l + \varrho' - \varrho)}), \end{aligned}\]

2. für $\varrho' - \varrho < 0$ unter Benutzung von \FR{216-9}{(9)}
\[\begin{aligned} \sum\limits_{\lambda_n \leq x} |b_n| e^{-\lambda_n \varrho} &= O \sum\limits_{\lambda_n \leq x} e^{\frac{1}{l} \log n (\varrho' - \varrho)} \\ &= O \sum\limits_{\lambda_n \leq x} n^{\frac{\varrho' - \varrho}{l}}, \end{aligned}\]
also nach \FR{216-8}{(8)} wegen
\[\frac{\varrho' - \varrho}{l} > -1\]
\[\begin{aligned} \sum\limits_{\lambda_n \leq x} |b_n| e^{-\lambda_n \varrho} &= O\left((e^{lx})^{1 + \frac{\varrho' - \varrho}{l}}\right) \\ &= O(e^{x(l + \varrho' - \varrho)}). \end{aligned}\]

Damit sind die Sätze \Go{\Here-th-2221}{23}, \Go{\Here-th-2223}{24} und \Go{\Here-th-2225}{25} bewiesen. Sie gelten z. B. für den Spezialtypus
\[\lambda_n = \log n,\]
wo
\[l = 1\]
ist und von welchem in den ersten fünf Büchern allein die Rede war.

Nun sei die $\lambda_n$-Folge wieder beliebig ($\lambda_n < \lambda_{n+1}$, $\lim\limits_{n=\infty} \lambda_n = \infty$).

\Sect{217}{§~217.\SourceMark{217}}{Weitere allgemeine Sätze.}{§ 217. Weitere allgemeine Sätze.}

\AtKey{\Here-th-2233}\textbf{Satz 26:} {\itshape Wenn zwei Reihen
\FA{217-1}\[\sum\limits_{n=1}^{\infty} \alpha_n = A \tag{1}\]
und
\FA{217-2}\[\sum\limits_{n=1}^{\infty} \beta_n = B \tag{2}\]
\Pg{763}konvergieren und nach der $\lambda$-Regel
\[\gamma_n = \sum\limits_{\lambda_l + \lambda_m = \nu_n} \alpha_l \beta_m,\]
\[\sum\limits_{\nu_n \leq x} \gamma_n = C(x)\]
gesetzt wird, so existiert
\[\lim_{x = \infty} \frac{1}{x} \int\limits_0^x C(y)\, dy\]
und ist
\[= AB.\]
\par}

\textbf{Beweis:} Es werde
\[\sum\limits_{\lambda_n \leq x} \alpha_n = A(x),\]
\[\sum\limits_{\lambda_n \leq x} \beta_n = B(x)\]
gesetzt; dann ist
\FA{217-3}\[\begin{aligned} C(x) &= \sum\limits_{\lambda_l + \lambda_m \leq x} \alpha_l \beta_m \\ &= \sum\limits_{\lambda_l \leq x - \lambda_1} \alpha_l \sum\limits_{\lambda_m \leq x - \lambda_l} \beta_m \\ &= \sum\limits_{\lambda_l \leq x - \lambda_1} \alpha_l B(x - \lambda_l); \end{aligned} \tag{3}\]
die Summe kann auch ruhig über alle $l$ bis $\infty$ erstreckt werden, da für $x - \lambda_l < \lambda_1$ der Faktor $B(x - \lambda_l)$ Null bedeutet. Im Falle $\lambda_1 \geq 0$ kann sie einfach bis $x$ erstreckt werden; $\lambda_1$ kann jedoch auch negativ sein, was nichts wesentlich Neues liefert, aber einmal angenommen wurde. Aus \FR{217-3}{(3)} folgt weiter\footnote{Die beschränkten und abteilungsweise stetigen Funktionen, die jetzt auftreten, sind wegen dieser Eigenschaften integrabel.} für $x \geq 2\lambda_1$
\[\begin{aligned} \int\limits_{2\lambda_1}^x C(y)\, dy &= \int\limits_{2\lambda_1}^x \sum\limits_{\lambda_l \leq y - \lambda_1} \alpha_l B(y - \lambda_l)\, dy \\ &= \sum\limits_{\lambda_l \leq x - \lambda_1} \alpha_l \int\limits_{\lambda_l + \lambda_1}^x B(y - \lambda_l)\, dy \\ &= \sum\limits_{\lambda_l \leq x - \lambda_1} \alpha_l \int\limits_{\lambda_1}^{x - \lambda_l} B(u)\, du. \end{aligned}\]
\Pg{764}Andererseits ist
\[\begin{aligned} \int\limits_{\lambda_1}^{x - \lambda_1} A(y)\, B(x - y)\, dy &= \int\limits_{\lambda_1}^{x - \lambda_1} \sum\limits_{\lambda_l \leq y} \alpha_l B(x - y)\, dy \\ &= \sum\limits_{\lambda_l \leq x - \lambda_1} \alpha_l \int\limits_{\lambda_l}^{x - \lambda_1} B(x - y)\, dy \\ &= \sum\limits_{\lambda_l \leq x - \lambda_1} \alpha_l \int\limits_{\lambda_1}^{x - \lambda_l} B(u)\, du. \end{aligned}\]
Daraus folgt
\FA{217-4}\[\int\limits_{2\lambda_1}^x C(y)\, dy = \int\limits_{\lambda_1}^{x - \lambda_1} A(y)\, B(x - y)\, dy. \tag{4}\]

Nach Voraussetzung existieren
\[\lim_{x = \infty} A(x) = A\]
und
\[\lim_{x = \infty} B(x) = B.\]
Aus
\[A(y) B(x - y) = AB + (A(y) - A) B + A \cdot (B(x - y) - B) + (A(y) - A)(B(x - y) - B),\]
\[\begin{aligned}{}&\int\limits_{\lambda_1}^{x - \lambda_1} A(y) B(x - y)\, dy = AB \cdot (x - 2\lambda_1) + B \int\limits_{\lambda_1}^{x - \lambda_1} (A(y) - A)\, dy \\ &+ A \int\limits_{\lambda_1}^{x - \lambda_1} (B(x - y) - B)\, dy + \int\limits_{\lambda_1}^{x - \lambda_1} (A(y) - A)(B(x - y) - B)\, dy \end{aligned}\]
folgt, da offenbar
\[\int\limits_{\lambda_1}^{x - \lambda_1} (A(y) - A)\, dy = o(x),\]
\[\int\limits_{\lambda_1}^{x - \lambda_1} (B(x - y) - B)\, dy = o(x),\]
\[\int\limits_{\lambda_1}^{x - \lambda_1} (A(y) - A)(B(x - y) - B)\, dy = o(x)\]
ist,
\[\lim_{x = \infty} \frac{1}{x} \int\limits_{\lambda_1}^{x - \lambda_1} A(y)\, B(x - y)\, dy = AB\]
\Pg{765}und deshalb nach \FR{217-4}{(4)}
\[\lim_{x = \infty} \frac{1}{x} \int\limits_{2\lambda_1}^x C(y)\, dy = AB,\]
\[\lim_{x = \infty} \frac{1}{x} \int\limits_0^x C(y)\, dy = AB.\]

\AtKey{\Here-th-2236}\textbf{Satz 27:} {\itshape Wenn \FR{217-1}{(1)}, \FR{217-2}{(2)} und
\FA{217-5}\[\sum\limits_{n = 1}^{\infty} \gamma_n = C \tag{5}\]
konvergieren, so ist
\[C = AB.\]
\par}

\textbf{Beweis:} Nach dem vorigen Satz ist wegen der Konvergenz von \FR{217-1}{(1)} und \FR{217-2}{(2)}
\[\lim_{x = \infty} \frac{1}{x} \int\limits_0^x (C(y) - C)\, dy = AB - C.\]
Da nun nach Voraussetzung
\[C(y) = C + o(1)\]
ist, so ist
\[\begin{aligned} \lim_{x = \infty} \frac{1}{x} \int\limits_0^x (C(y) - C)\, dy &= 0, \\ AB - C &= 0, \\ C &= AB. \end{aligned}\]

Wenn also insbesondere in einer Halbebene $\sigma > \eta$ zwei Dirichletsche Reihen
\FA{217-6}\[\sum\limits_{n = 1}^{\infty} a_n e^{-\lambda_n s} \tag{6}\]
und
\FA{217-7}\[\sum\limits_{n = 1}^{\infty} b_n e^{-\lambda_n s}, \tag{7}\]
sowie ihr Dirichletsches Produkt
\[\sum\limits_{n = 1}^{\infty} c_n e^{-\nu_n s}\]
konvergieren, so ist dort
\FA{217-8}\[\sum\limits_{n = 1}^{\infty} c_n e^{-\nu_n s} = \sum\limits_{n = 1}^{\infty} a_n e^{-\lambda_n s} \cdot \sum\limits_{n = 1}^{\infty} b_n e^{-\lambda_n s}. \tag{8}\]

\Pg{766}Wenn die beiden Reihen \FR{217-6}{(6)}, \FR{217-7}{(7)} eine absolute Konvergenzhalbebene haben, folgt dies schneller durch funktionentheoretische Schlüsse: Weil in der absoluten Konvergenzhalbebene \FR{217-8}{(8)} richtig ist, muß \FR{217-8}{(8)} für $\sigma > \eta$ richtig sein; denn beide Seiten stellen dort dieselbe analytische Funktion dar.

\AtKey{\Here-th-2240}\textbf{Satz 28:} {\itshape Wenn \FR{217-1}{(1)} und \FR{217-2}{(2)} konvergieren, ferner
\[\lim_{n = \infty} \frac{\nu_n}{\nu_n - \nu_{n-1}} \gamma_n = 0\]
ist, so konvergiert \FR{217-5}{(5)}, und (was jetzt nichts Neues besagt) es ist
\[C = AB.\]
\par}

\textbf{Beweis:} Es ist nach Satz \Go{\Here-th-2233}{26}
\[\begin{aligned} AB &= \lim_{x = \infty} \frac{1}{x} \int\limits_{\nu_1}^x \sum\limits_{\nu_n \leq y} \gamma_n\, dy \\ &= \lim_{x = \infty} \frac{1}{x} \sum\limits_{\nu_n \leq x} \gamma_n \int\limits_{\nu_n}^x dy \\ &= \lim_{x = \infty} \frac{1}{x} \sum\limits_{\nu_n \leq x} \gamma_n (x - \nu_n) \\ &= \lim_{x = \infty} \left( \sum\limits_{\nu_n \leq x} \gamma_n - \frac{1}{x} \sum\limits_{\nu_n \leq x} \gamma_n \nu_n \right) \\ &= \lim_{x = \infty} \left( C(x) - \frac{1}{x} \sum\limits_{\nu_n \leq x} \gamma_n \nu_n \right). \end{aligned}\]
Nun ist nach Voraussetzung
\[\gamma_n \nu_n = o(\nu_n - \nu_{n-1}),\]
also
\[\begin{aligned} \sum\limits_{\nu_n \leq x} \gamma_n \nu_n &= o \sum\limits_{\nu_n \leq x} (\nu_n - \nu_{n-1}) \\ &= o(x), \end{aligned}\]
folglich
\[AB = \lim_{x = \infty} C(x),\]
was zu beweisen war.

Durch alle diese Sätze wird nicht die Frage beantwortet, ob vielleicht das Dirichletsche Produkt zweier für $\sigma > \eta$ konvergenter und \Pg{767}ein absolutes Konvergenzgebiet besitzender Dirichletscher Reihen stets für $\sigma > \eta$ konvergiert. Um das zu beantworten (und zwar negativ, bereits beim Typus $\lambda_n = \log n$), muß ich im nächsten Kapitel weit ausholen.

\setcounter{footnote}{0}\PaperStart{74}{73. Eine spezielle Eigenschaft der Zetafunktion mit Anwendung auf das Multiplikationsproblem.}
\PartTitle{Dreiundsiebzigstes Kapitel.}{Eine spezielle Eigenschaft der Zetafunktion mit Anwendung auf das Multiplikationsproblem.}

\Sect{218}{§~218.\SourceMark{218}}{Hilfssatz über die Gammafunktion.}{§ 218. Hilfssatz über die Gammafunktion.}

\textbf{Hilfssatz:} {\itshape Es ist bei festem $\sigma$
\[\lim_{t=\infty} \frac{|\Gamma(\sigma+ti)|}{e^{-\frac{\pi}{2}t} t^{\sigma-\frac{1}{2}}} = \sqrt{2\pi}.\]
\par}

Übrigens wird hiervon nur
\[\Gamma(\sigma+ti) = O\left(e^{-\frac{\pi}{2}t} t^{\sigma-\frac{1}{2}}\right)\]
gebraucht werden.

\textbf{Beweis:} 1. Für $\sigma = 0$, $t > 0$ ergibt sich
\[\begin{aligned} \Gamma(ti)\,\Gamma(1-ti) &= \frac{\pi}{\sin(\pi ti)}, \\ -ti\,\Gamma(ti)\,\Gamma(-ti) &= \frac{2\pi i}{e^{-\pi t}-e^{\pi t}}, \\ -ti\,|\Gamma(ti)|^2 &= \frac{2\pi i}{e^{-\pi t}-e^{\pi t}}, \\ \frac{t\,|\Gamma(ti)|^2}{e^{-\pi t}} &= \frac{-2\pi}{e^{-\pi t}(e^{-\pi t}-e^{\pi t})} \\ &= \frac{2\pi}{1-e^{-2\pi t}}, \\ \lim_{t=\infty} \frac{|\Gamma(ti)|^2}{e^{-\pi t}t^{-1}} &= 2\pi, \\ \lim_{t=\infty} \frac{|\Gamma(ti)|}{e^{-\frac{\pi}{2}t} t^{-\frac{1}{2}}} &= \sqrt{2\pi}. \end{aligned}\]

\Pg{768}2. Um die Richtigkeit der Behauptung allgemein zu zeigen, ist es hinreichend, festzustellen, daß
\[\lim_{t=\infty} \frac{|\Gamma(\sigma+ti)|}{t^{\sigma}|\Gamma(ti)|} = 1\]
ist. Dann folgt durch Multiplikation dieser Gleichung mit der vorangehenden die behauptete Grenzbeziehung.

Es ist
\[\begin{aligned} \frac{1}{\Gamma(s)} &= e^{Cs} s \prod\limits_{n=1}^{\infty} \left(1+\frac{s}{n}\right) e^{-\frac{s}{n}} \\ &= e^{s\sum\limits_{n=1}^{\infty}\left(\frac{1}{n}-\log\left(\frac{n+1}{n}\right)\right)} s \prod\limits_{n=1}^{\infty} \left(1+\frac{s}{n}\right) e^{-\frac{s}{n}} \\ &= s \prod\limits_{n=1}^{\infty} \frac{1+\frac{s}{n}}{\left(1+\frac{1}{n}\right)^s}, \end{aligned}\]
also für $t > 0$
\[\begin{aligned} \frac{\Gamma(ti)}{\Gamma(\sigma+ti)} &= \frac{\sigma+ti}{ti} \prod\limits_{n=1}^{\infty} \frac{1+\frac{\sigma+ti}{n}}{1+\frac{ti}{n}} \left(1+\frac{1}{n}\right)^{-\sigma} \\ &= \left(1+\frac{\sigma}{ti}\right) \prod\limits_{n=1}^{\infty} \left(1+\frac{\sigma}{ti+n}\right) \left(1+\frac{1}{n}\right)^{-\sigma}, \end{aligned}\]
\FA{218-1}\[\log\left|\frac{\Gamma(ti)}{\Gamma(\sigma+ti)}\right| = \Re\log\left(1+\frac{\sigma}{ti}\right) + \sum\limits_{n=1}^{\infty} \left(\Re\log\left(1+\frac{\sigma}{ti+n}\right) - \sigma\log\left(1+\frac{1}{n}\right)\right). \tag{1}\]

Andererseits ist für $t > 0$
\[\begin{aligned} ti\left(1+\frac{1}{ti}\right) \prod\limits_{n=1}^{m} \frac{1+\frac{1}{ti+n}}{1+\frac{1}{n}} &= ti\left(1+\frac{1}{ti}\right) \frac{ti+m+1}{ti+1}\,\frac{1}{m+1} \\ &= \frac{ti+m+1}{m+1}, \end{aligned}\]
folglich
\[ti\left(1+\frac{1}{ti}\right) \prod\limits_{n=1}^{\infty} \frac{\left(1+\frac{1}{ti+n}\right)}{1+\frac{1}{n}} = 1,\]
\Pg{769}
\[\Re\log(ti) + \Re\log\left(1+\frac{1}{ti}\right) + \sum\limits_{n=1}^{\infty} \left(\Re\log\left(1+\frac{1}{ti+n}\right) - \log\left(1+\frac{1}{n}\right)\right) = 0,\]
\FA{218-2}\[\sigma\log t + \Re\left(\sigma\log\left(1+\frac{1}{ti}\right)\right) + \sum\limits_{n=1}^{\infty} \left(\Re\left(\sigma\log\left(1+\frac{1}{ti+n}\right)\right) - \sigma\log\left(1+\frac{1}{n}\right)\right) = 0, \tag{2}\]
also nach \FR{218-1}{(1)} und \FR{218-2}{(2)}
\FA{218-3}\[\begin{aligned} \log\left|\frac{t^{\sigma}\Gamma(ti)}{\Gamma(\sigma+ti)}\right| &= \Re\log\left(1+\frac{\sigma}{ti}\right) - \Re\left(\sigma\log\left(1+\frac{1}{ti}\right)\right) \\ &\quad + \Re\sum\limits_{n=1}^{\infty} \left(\log\left(1+\frac{\sigma}{ti+n}\right) - \sigma\log\left(1+\frac{1}{ti+n}\right)\right) \\ &= \Re\sum\limits_{n=0}^{\infty} \left(\log\left(1+\frac{\sigma}{ti+n}\right) - \sigma\log\left(1+\frac{1}{ti+n}\right)\right). \end{aligned} \tag{3}\]

Für $t > \operatorname{Max.}(|\sigma|, 1)$ kann hierin bei jedem $n \geq 0$ gesetzt werden:
\[\begin{aligned} \log\left(1+\frac{\sigma}{ti+n}\right) &= \frac{\sigma}{ti+n} - \frac{1}{2}\left(\frac{\sigma}{ti+n}\right)^2 + \cdots, \\ \log\left(1+\frac{1}{ti+n}\right) &= \frac{1}{ti+n} - \frac{1}{2}\left(\frac{1}{ti+n}\right)^2 + \cdots. \end{aligned}\]
Für $|y| \leq \frac{1}{2}$ ist nun
\[\begin{aligned} |\log(1+y)-y| &\leq \frac{|y|^2}{2} + \frac{|y|^3}{3} + \cdots \\ &\leq \frac{|y|^2}{2} + \frac{|y|^3}{2} + \cdots \\ &= \frac{|y|^2}{2(1-|y|)} \\ &\leq |y|^2. \end{aligned}\]
Für $t > 2\operatorname{Max.}(|\sigma|, 1)$ ist also bei jedem $n \geq 0$
\[\begin{aligned} \left|\log\left(1+\frac{\sigma}{ti+n}\right) - \sigma\log\left(1+\frac{1}{ti+n}\right)\right| &\leq \frac{|\sigma|^2}{|ti+n|^2} + \frac{|\sigma|}{|ti+n|^2} \\ &= \frac{|\sigma|^2+|\sigma|}{t^2+n^2}, \end{aligned}\]
also
\FA{218-4}\[\left|\sum\limits_{n=0}^{\infty} \Biggl(\log\left(1+\frac{\sigma}{ti+n}\right) - \sigma\log\left(1+\frac{1}{ti+n}\right)\right| \leq (|\sigma|^2+|\sigma|) \sum\limits_{n=0}^{\infty} \frac{1}{t^2+n^2}. \tag{4}\]
\Pg{770}Die rechte Seite hat hierin für $t = \infty$ den Grenzwert 0, da
\[\begin{aligned} \sum\limits_{n=0}^{\infty} \frac{1}{t^2+n^2} &< \sum\limits_{n=0}^{t} \frac{1}{t^2} + \sum\limits_{n=t+1}^{\infty} \frac{1}{n^2} \\ &= O\left(\frac{t}{t^2}\right) + O\left(\frac{1}{t}\right) \\ &= O\left(\frac{1}{t}\right) \end{aligned}\]
ist. Nach \FR{218-3}{(3)} ist also
\[\begin{aligned} \lim_{t=\infty} \log\left|\frac{t^{\sigma}\Gamma(ti)}{\Gamma(\sigma+ti)}\right| &= 0, \\ \lim_{t=\infty} \frac{|\Gamma(\sigma+ti)|}{t^{\sigma}|\Gamma(ti)|} &= 1, \end{aligned}\]
womit der Hilfssatz bewiesen ist.

\textbf{Zusatz:} Ein Blick auf den vorangehenden Beweis zeigt, daß in jedem Streifen endlicher Breite $\sigma_1 \leq \sigma \leq \sigma_2$ die Gleichung
\[\lim_{t=\infty} \frac{|\Gamma(\sigma+ti)|}{e^{-\frac{\pi}{2}t} t^{\sigma-\frac{1}{2}}} = \sqrt{2\pi}\]
gleichmäßig gilt. In der Tat ist es nach den obigen Entwicklungen ausreichend, festzustellen, daß für $\sigma_1 \leq \sigma \leq \sigma_2$ gleichmäßig
\[\lim_{t=\infty} \log\left|\frac{t^{\sigma}\Gamma(ti)}{\Gamma(\sigma+ti)}\right| = 0\]
ist, und dies folgt aus \FR{218-3}{(3)} und der für $t > 2\operatorname{Max.}(|\sigma_1|, |\sigma_2|, 1)$ gültigen Relation \FR{218-4}{(4)}.

Speziell ist also für $\sigma_1 \leq \sigma \leq \sigma_2$ gleichmäßig
\[\Gamma(\sigma+ti) = O\left(e^{-\frac{\pi}{2}t} t^{\sigma-\frac{1}{2}}\right).\]

\Sect{219}{§~219.\SourceMark{219}}{Hilfssätze über Dirichletsche Reihen vom speziellen Typus.}{§ 219. Hilfssätze über Dirichletsche Reihen vom speziellen Typus.}

\textbf{Erster Hilfssatz}\footnote{Dieser Hilfssatz wird später als Satz \Go{\Here-th-2404}{43} über allgemeine Dirichletsche Reihen wiederkehren.}\textbf{:} {\itshape Wenn
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
für $\sigma > \alpha$ konvergiert, so ist bei festem $\sigma > \alpha$
\[f(\sigma+ti) = o(t).\]
\par}

\Pg{771}\textbf{Beweis:} Es ist,
\[\begin{gathered} \sigma = \alpha + \delta \quad (\delta > 0), \\ \sum\limits_{n=1}^{x} \frac{a_n}{n^{\alpha + \frac{\delta}{2}}} = S(x) \end{gathered}\]
gesetzt,
\[S(x) = O(1),\]
also für $t > 0$
\[\begin{aligned} f(\sigma + ti) &= f(\alpha + \delta + ti) \\ &= \sum\limits_{n=1}^{t} \frac{a_n}{n^{\alpha + \delta + ti}} + \sum\limits_{n=t+1}^{\infty} \frac{S(n) - S(n-1)}{n^{\frac{\delta}{2} + ti}} \\ &= \sum\limits_{n=1}^{t} \frac{a_n}{n^{\alpha + \delta + ti}} + \left(\frac{\delta}{2} + ti\right) \sum\limits_{n=t+1}^{\infty} S(n) \int\limits_{n}^{n+1} \frac{du}{u^{1 + \frac{\delta}{2} + ti}} - \frac{S(t)}{([t] + 1)^{\frac{\delta}{2} + ti}} \\ &= O \sum\limits_{n=1}^{t} \frac{n^{\alpha + \frac{\delta}{2}}}{n^{\alpha + \delta}} + O\left(t \sum\limits_{n=t+1}^{\infty} \frac{1}{n^{1 + \frac{\delta}{2}}}\right) + O\left(t^{-\frac{\delta}{2}}\right) \\ &= O \sum\limits_{n=1}^{t} \frac{1}{n^{\frac{\delta}{2}}} + O\left(t^{1 - \frac{\delta}{2}}\right) + O\left(t^{-\frac{\delta}{2}}\right) \\ &= O \sum\limits_{n=1}^{t} \frac{1}{n^{\frac{\delta}{2}}} + O\left(t^{1 - \frac{\delta}{2}}\right). \end{aligned}\]
Hierin ist für $0 < \delta < 2$
\[\begin{aligned} \sum\limits_{n=1}^{t} \frac{1}{n^{\frac{\delta}{2}}} &= O\left(t^{1 - \frac{\delta}{2}}\right) \\ &= o(t), \end{aligned}\]
für $\delta \geq 2$ a fortiori
\[\sum\limits_{n=1}^{t} \frac{1}{n^{\frac{\delta}{2}}} = o(t);\]
also ist jedenfalls
\[f(\sigma + ti) = o(t).\]

\Pg{772}\textbf{Zweiter Hilfssatz:} {\itshape Wenn
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
für $\sigma > \alpha$ konvergiert, so existiert für jedes feste $\sigma > \alpha$ der Grenzwert
\[\lim\limits_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\sigma + ti)dt\]
und ist $= a_1$.\par}

\textbf{Beweis:} Da $f(s)$ auf der geradlinigen Strecke von $\sigma - \omega i$ bis $\sigma + \omega i$ $(\omega > 0)$ gleichmäßig konvergiert, ist
\[\begin{aligned} \int\limits_{-\omega}^{\omega} f(\sigma + ti)dt &= \sum\limits_{n=1}^{\infty} \int\limits_{-\omega}^{\omega} a_n \frac{dt}{n^{\sigma + ti}} \\ &= \sum\limits_{n=1}^{\infty} \frac{a_n}{n^{\sigma}} \int\limits_{-\omega}^{\omega} e^{-ti \log n} dt. \end{aligned}\]
Hierin ist für $n = 1$
\[\begin{aligned} \int\limits_{-\omega}^{\omega} e^{-ti \log n} dt &= \int\limits_{-\omega}^{\omega} dt \\ &= 2\omega, \end{aligned}\]
für $n > 1$
\[\begin{aligned} \int\limits_{-\omega}^{\omega} e^{-ti \log n} dt &= \frac{e^{-\omega i \log n} - e^{\omega i \log n}}{-i \log n} \\ &= \frac{i}{\log n} \left(\frac{1}{n^{\omega i}} - \frac{1}{n^{-\omega i}}\right), \end{aligned}\]
also
\[\int\limits_{-\omega}^{\omega} f(\sigma + ti)dt = 2a_1\omega + i \sum\limits_{n=2}^{\infty} \frac{a_n}{n^{\sigma + \omega i} \log n} - i \sum\limits_{n=2}^{\infty} \frac{a_n}{n^{\sigma - \omega i} \log n}.\]
Nun ist
\[\sum\limits_{n=2}^{\infty} \frac{a_n}{n^s \log n}\]
eine für $\sigma > \alpha$ konvergente Dirichletsche Reihe; also ist nach dem vorigen Hilfssatz für unser spezielles $\sigma$ bei wachsendem $\omega$
\[\sum\limits_{n=2}^{\infty} \frac{a_n}{n^{\sigma + \omega i} \log n} = o(\omega)\]
\Pg{773}und aus Symmetriegründen\footnote{$\sum\limits_{n=2}^{\infty} \frac{a_n}{n^{\sigma - \omega i} \log n}$ ist konjugiert zu $\sum\limits_{n=2}^{\infty} \frac{\bar{a}_n}{n^{\sigma + \omega i} \log n}$, und $\sum\limits_{n=2}^{\infty} \frac{\bar{a}_n}{n^s \log n}$ konvergiert ebenfalls für $\sigma > \alpha$. Natürlich ließe sich unter den Voraussetzungen des ersten Hilfssatzes gleich direkt beweisen:
\[f(\sigma - ti) = o(t).\]
}
\[\sum\limits_{n=2}^{\infty} \frac{a_n}{n^{\sigma - \omega i} \log n} = o(\omega),\]
folglich
\[\begin{aligned} \int\limits_{-\omega}^{\omega} f(\sigma + ti)dt &= 2a_1\omega + o(\omega), \\ \lim\limits_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\sigma + ti)dt &= a_1. \end{aligned}\]

\textbf{Folgerung:} {\itshape Wenn für ein $\sigma > \alpha$
\[\lim\limits_{t = \infty} f(\sigma \pm ti) = L\]
existiert, so ist
\[L = a_1.\]
\par}

In der Tat ist alsdann
\[\lim\limits_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\sigma + ti)dt = L.\]

\Sect{220}{§~220.\SourceMark{220}}{Beweis, daß das Produkt zweier in einer Halbebene konvergenter Dirichletscher Reihen vom Typus $\lambda_n = \log n$ nicht stets in derselben Halbebene konvergiert.}{§ 220. Beweis, daß das Produkt zweier in einer Halbebene konvergenter Dirichletscher Reihen vom Typus λn = log n nicht stets in derselben Halbebene konvergiert.}

Wir betrachten speziell die für $\sigma > 0$ konvergente Reihe
\[(1 - 2^{1-s})\zeta(s) = 1 - \frac{1}{2^s} + \frac{1}{3^s} - \frac{1}{4^s} + \cdots\]
und dürfen schließen: Falls es wahr ist, daß man zwei konvergente Dirichletsche Reihen vom Typus $\lambda_n = \log n$ im Konvergenzbereich multiplizieren darf, so darf man dort beliebig viele multiplizieren, also z. B. jede in die 8te Potenz erheben; es wäre also speziell, wenn
\[((1 - 2^{1-s})\zeta(s))^8 = f(s)\]
\Pg{774}gesetzt wird, diese Dirichletsche Reihe für $\sigma > 0$ konvergent, also nach dem ersten Hilfssatz des \Go{\Here-s-219}{§~219}
\[\begin{aligned} f\left(\frac{1}{4} + ti\right) &= o(t) \\ &= O(t), \\ \left(1 - 2^{\frac{3}{4} - ti}\right) \zeta\left(\frac{1}{4} + ti\right) &= O\left(t^{\frac{1}{8}}\right); \end{aligned}\]
wegen
\[\left| 1 - 2^{\frac{3}{4} - ti} \right| \geq 2^{\frac{3}{4}} - 1\]
wäre also
\FA{220-1}\[\zeta\left(\frac{1}{4} + ti\right) = O\left(t^{\frac{1}{8}}\right). \tag{1}\]

Nun ist
\[\zeta(1 - s) = \frac{2}{(2\pi)^s} \Gamma(s) \cos \frac{s\pi}{2} \zeta(s),\]
also,
\[s = \frac{1}{4} + ti\]
eingesetzt,
\[\zeta\left(\frac{3}{4} - ti\right) = \frac{2}{(2\pi)^{\frac{1}{4} + ti}} \Gamma\left(\frac{1}{4} + ti\right) \cos\left(\frac{\pi}{2}\left(\frac{1}{4} + ti\right)\right) \zeta\left(\frac{1}{4} + ti\right).\]
Hierin ist
\[\frac{2}{(2\pi)^{\frac{1}{4} + ti}} = O(1),\]
ferner nach dem Hilfssatz des \Go{\Here-s-218}{§~218}
\[\Gamma\left(\frac{1}{4} + ti\right) = O\left(e^{-\frac{\pi}{2}t} t^{-\frac{1}{4}}\right),\]
außerdem
\[\begin{aligned} \cos\left(\frac{\pi}{2}\left(\frac{1}{4} + ti\right)\right) &= \frac{1}{2}\left(e^{-\frac{\pi}{2}t + \frac{\pi}{8}i} + e^{\frac{\pi}{2}t - \frac{\pi}{8}i}\right) \\ &= O\left(e^{\frac{\pi}{2}t}\right) \end{aligned}\]
und --- per absurdum --- nach \FR{220-1}{(1)}
\[\zeta\left(\frac{1}{4} + ti\right) = O\left(t^{\frac{1}{8}}\right).\]
Es wäre also
\[\zeta\left(\frac{3}{4} - ti\right) = O\left(t^{-\frac{1}{8}}\right),\]
\Pg{775}folglich auch
\[\zeta\left(\frac{3}{4} + ti\right) = O\left(t^{-\frac{1}{8}}\right),\]
\[\lim_{t = \infty} \zeta\left(\frac{3}{4} \pm ti\right) = 0,\]
und,
\[(1 - 2^{1-s})\zeta(s) = g(s)\]
gesetzt,
\[\lim_{t = \infty} g\left(\frac{3}{4} \pm ti\right) = 0.\]

Nach der Folgerung am Ende des \Go{\Here-s-219}{vorigen Paragraphen} müßte also der erste Koeffizient in $g(s)$ den Wert $0$ haben, während er $= 1$ ist.

Damit ist die Unzulässigkeit unserer Annahme bewiesen.

\OpenPart{part-24}{\Pg{776}Vierundzwanzigster Teil.}{Ein Mittelwertsatz.}{Vierundzwanzigster Teil. Ein Mittelwertsatz}

\setcounter{footnote}{0}\PaperStart{75}{74. Der Satz im absoluten Konvergenzbereich.}
\PartTitle{Vierundsiebzigstes Kapitel.}{Der Satz im absoluten Konvergenzbereich.}

\Sect{221}{§~221.\SourceMark{221}}{Beweis des Satzes.}{§ 221. Beweis des Satzes.}

\AtKey{\Here-th-2269}\textbf{Satz 29:} {\itshape Es sei
\[f(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
für $\sigma = \beta$ und
\[g(s) = \sum\limits_{n=1}^{\infty} c_n e^{-\lambda_n s}\]
für $\sigma = \gamma$ absolut konvergent; dann existiert
\[\lim_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\beta + ti) g(\gamma - ti)\, dt\]
und ist
\[= \sum\limits_{n=1}^{\infty} b_n c_n e^{-\lambda_n(\beta + \gamma)}.\]
\par}

Das enthält nicht den zweiten Hilfssatz des \Go{\Here-s-219}{§~219}, wohl aber seinen Spezialfall mit einem $\sigma$, für welches $f(s)$ absolut konvergiert; denn man hat ja nur im Wortlaut des Satzes \Go{\Here-th-2269}{29}
\[\begin{aligned} f(s) &= \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}, \\ g(s) &= 1 \\ &= \frac{1}{1^s} \end{aligned}\]
\Pg{777}zu nehmen, d. h.
\[\begin{aligned} \lambda_n &= \log n, \\ b_n &= a_n, \\ c_1 &= 1, \\ c_n &= 0 \text{ für } n \geq 2. \end{aligned}\]

Übrigens bezieht sich der Satz \Go{\Here-th-2269}{29} auch auf den Fall, daß $\sigma = \beta$ oder $\sigma = \gamma$ Grenzgerade absoluter Konvergenz ist, wenn nur die betreffende Reihe dort absolut konvergiert.

\textbf{Beweis:} In der Doppelreihe
\[f(\beta + ti) g(\gamma - ti) = \sum\limits_{n=1}^{\infty} \sum\limits_{m=1}^{\infty} b_n c_m e^{-\lambda_n(\beta + ti)} e^{-\lambda_m(\gamma - ti)}\]
konvergiert die Summe der absoluten Beträge, und zwar gleichmäßig für alle $t$, da ja
\[|b_n c_m e^{-\lambda_n(\beta + ti)} e^{-\lambda_m(\gamma - ti)}| = |b_n| e^{-\lambda_n \beta} \cdot |c_m| e^{-\lambda_m \gamma}\]
ist. Daher darf
\[f(\beta + ti) g(\gamma - ti) = \sum\limits_{n=1}^{\infty} b_n c_n e^{-\lambda_n(\beta + \gamma)} + \underset{n \gtrless m}{\sum\limits_{n=1}^{\infty} \sum\limits_{m=1}^{\infty}} b_n c_m e^{-\lambda_n \beta} e^{-\lambda_m \gamma} e^{(\lambda_m - \lambda_n)ti}\]
geschrieben und für $\omega > 0$ von $t = -\omega$ bis $t = \omega$ gliedweise integriert werden:
\[\begin{aligned} \int\limits_{-\omega}^{\omega} f(\beta + ti) g(\gamma - ti)\, dt = 2\omega &\sum\limits_{n=1}^{\infty} b_n c_n e^{-\lambda_n(\beta + \gamma)} \\ + &\underset{n \gtrless m}{\sum\limits_{n=1}^{\infty} \sum\limits_{m=1}^{\infty}} b_n c_m e^{-\lambda_n \beta} e^{-\lambda_m \gamma} \int\limits_{-\omega}^{\omega} e^{(\lambda_m - \lambda_n)ti}\, dt; \end{aligned}\]
wegen der für $n \gtrless m$ gültigen Formel
\[\begin{aligned} \int\limits_{-\omega}^{\omega} e^{(\lambda_m - \lambda_n)ti}\, dt &= \frac{1}{i(\lambda_m - \lambda_n)} \left(e^{(\lambda_m - \lambda_n)\omega i} - e^{-(\lambda_m - \lambda_n)\omega i}\right) \\ &= \frac{2 \sin(\omega(\lambda_m - \lambda_n))}{\lambda_m - \lambda_n} \end{aligned}\]
ist daher
\[\begin{aligned} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\beta + ti) g(\gamma - ti)\, dt = &\sum\limits_{n=1}^{\infty} b_n c_n e^{-\lambda_n(\beta + \gamma)} \\ + &\underset{n \gtrless m}{\sum\limits_{n=1}^{\infty} \sum\limits_{m=1}^{\infty}} b_n c_m e^{-\lambda_n \beta} e^{-\lambda_m \gamma} \frac{\sin(\omega(\lambda_m - \lambda_n))}{\omega(\lambda_m - \lambda_n)}. \end{aligned}\]
\Pg{778}Die Doppelreihe auf der rechten Seite ist für alle $\omega > 0$ gleichmäßig konvergent, da stets
\[\left| \frac{\sin(\omega(\lambda_m - \lambda_n))}{\omega(\lambda_m - \lambda_n)} \right| < 1\]
ist und
\[\sum\limits_{n=1}^{\infty} \sum\limits_{m=1}^{\infty} |b_n| e^{-\lambda_n \beta} |c_m| e^{-\lambda_m \gamma}\]
konvergiert; ferner hat jedes Glied der Doppelreihe wegen des $\omega$ im Nenner für $\omega = \infty$ den Limes $0$; daher hat die Doppelreihe für $\omega = \infty$ den Limes $0$, und es ist, wie behauptet,
\[\lim_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\beta + ti) g(\gamma - ti)\, dt = \sum\limits_{n=1}^{\infty} b_n c_n e^{-\lambda_n(\beta + \gamma)}.\]

Die linke Seite ist gewissermaßen der Mittelwert der Funktion
\[f(\beta + ti) g(\gamma - ti)\]
für reelle $t$.

\Sect{222}{§~222.\SourceMark{222}}{Spezialfälle des Satzes.}{§ 222. Spezialfälle des Satzes.}

\AtKey{\Here-th-2275}\textbf{Satz 30:} {\itshape Es sei
\[f(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
für $\sigma = \beta$ und $\sigma = \gamma$ absolut konvergent; dann ist
\[\lim_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\beta + ti) f(\gamma - ti)\, dt = \sum\limits_{n=1}^{\infty} b_n^2 e^{-\lambda_n(\beta + \gamma)}.\]
\par}

\textbf{Beweis:} Man setze im Satz \Go{\Here-th-2269}{29}
\[\begin{aligned} c_n &= b_n, \\ g(s) &= f(s). \end{aligned}\]

\AtKey{\Here-th-2277}\textbf{Satz 31:} {\itshape Es seien
\[f(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
und
\[g(s) = \sum\limits_{n=1}^{\infty} c_n e^{-\lambda_n s}\]
\Pg{779}für $\sigma = \beta$ absolut konvergent; dann ist
\[\lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\beta + ti) g(\beta - ti)\, dt = \sum\limits_{n=1}^{\infty} b_n c_n e^{-2\lambda_n \beta}.\]
\par}

\textbf{Beweis:} Man setze im Satz \Go{\Here-th-2269}{29}
\[\gamma = \beta.\]

\AtKey{\Here-th-2279}\textbf{Satz 32:} {\itshape Es sei
\[f(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
für $\sigma = \beta$ absolut konvergent. Dann ist
\[\lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} |f(\beta + ti)|^2\, dt = \sum\limits_{n=1}^{\infty} |b_n|^2 e^{-2\lambda_n \beta}.\]
\par}

\textbf{Beweis:} Man setze im Satz \Go{\Here-th-2277}{31}
\[c_n = \bar{b}_n;\]
dann ergibt sich
\[\lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\beta + ti) g(\beta - ti)\, dt = \sum\limits_{n=1}^{\infty} b_n \bar{b}_n e^{-2\lambda_n \beta},\]
also wegen
\[\begin{aligned} f(\beta + ti) g(\beta - ti) &= \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n(\beta + ti)} \sum\limits_{n=1}^{\infty} \bar{b}_n e^{-\lambda_n(\beta - ti)} \\ &= |f(\beta + ti)|^2 \end{aligned}\]
\[\lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} |f(\beta + ti)|^2\, dt = \sum\limits_{n=1}^{\infty} |b_n|^2 e^{-2\lambda_n \beta}.\]

\textbf{Beispiele:} 1. Wenn bei Satz \Go{\Here-th-2275}{30}
\[\begin{aligned} f(s) &= \frac{1}{\zeta(s)} \\ &= \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} \end{aligned}\]
gesetzt wird, ergibt sich für $\beta > 1$, $\gamma > 1$
\[\begin{aligned} \lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \frac{1}{\zeta(\beta + ti)} \frac{1}{\zeta(\gamma - ti)}\, dt &= \sum\limits_{n=1}^{\infty} \frac{(\mu(n))^2}{n^{\beta+\gamma}} \\ &= \sum\limits_{q} \frac{1}{q^{\beta+\gamma}}, \end{aligned}\]
\Pg{780}wo $q$ alle quadratfreien Zahlen durchläuft, also
\[\begin{aligned}{}&= \prod\limits_{p} \left(1 + \frac{1}{p^{\beta+\gamma}}\right) \\ &= \prod\limits_{p} \frac{1 - \frac{1}{p^{2(\beta+\gamma)}}}{1 - \frac{1}{p^{\beta+\gamma}}} \\ &= \frac{\zeta(\beta + \gamma)}{\zeta(2\beta + 2\gamma)}, \end{aligned}\]
speziell $(\gamma = \beta)$ für $\beta > 1$
\[\lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \frac{1}{|\zeta(\beta + ti)|^2}\, dt = \frac{\zeta(2\beta)}{\zeta(4\beta)}.\]

2. Wenn bei Satz \Go{\Here-th-2275}{30}
\[\begin{aligned} f(s) &= \frac{\zeta(2s)}{\zeta(s)} \\ &= \sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n^s} \end{aligned}\]
gesetzt wird, ergibt sich für $\beta > 1$, $\gamma > 1$
\[\begin{aligned} \lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \frac{\zeta(2\beta + 2ti)}{\zeta(\beta + ti)} \frac{\zeta(2\gamma - 2ti)}{\zeta(\gamma - ti)}\, dt &= \sum\limits_{n=1}^{\infty} \frac{(\lambda(n))^2}{n^{\beta+\gamma}} \\ &= \sum\limits_{n=1}^{\infty} \frac{1}{n^{\beta+\gamma}} \\ &= \zeta(\beta + \gamma), \end{aligned}\]
speziell $(\gamma = \beta)$ für $\beta > 1$
\[\lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \left|\frac{\zeta(2\beta + 2ti)}{\zeta(\beta + ti)}\right|^2 dt = \zeta(2\beta).\]

3. Wenn bei Satz \Go{\Here-th-2275}{30}
\[\begin{aligned} f(s) &= \zeta(s) \\ &= \sum\limits_{n=1}^{\infty} \frac{1}{n^s} \end{aligned}\]
\Pg{781}gesetzt wird, ergibt sich für $\beta > 1$, $\gamma > 1$
\[\begin{aligned} \lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \zeta(\beta + ti) \zeta(\gamma - ti)\, dt &= \sum\limits_{n=1}^{\infty} \frac{1}{n^{\beta+\gamma}} \\ &= \zeta(\beta + \gamma), \end{aligned}\]
speziell $(\gamma = \beta)$ für $\beta > 1$
\[\lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} |\zeta(\beta + ti)|^2\, dt = \zeta(2\beta).\]

4. Wenn bei Satz \Go{\Here-th-2275}{30} allgemeiner
\[\begin{aligned} f(s) &= \zeta^{(\nu)}(s) \qquad (\nu = 0, 1, 2, \cdots) \\ &= \sum\limits_{n=1}^{\infty} \frac{(-1)^{\nu} \log^{\nu} n}{n^s} \end{aligned}\]
gesetzt wird, ergibt sich für $\beta > 1$, $\gamma > 1$ und zwei gleiche oder verschiedene Werte $\nu_1$, $\nu_2$ des $\nu$
\[\begin{aligned} \lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \zeta^{(\nu_1)}(\beta + ti) \zeta^{(\nu_2)}(\gamma - ti)\, dt &= \sum\limits_{n=1}^{\infty} \frac{(-1)^{\nu_1+\nu_2} \log^{\nu_1+\nu_2} n}{n^{\beta+\gamma}} \\ &= \zeta^{(\nu_1+\nu_2)}(\beta + \gamma), \end{aligned}\]
speziell $(\nu_2 = \nu_1 = \nu, \gamma = \beta)$ für $\beta > 1$
\[\lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} |\zeta^{(\nu)}(\beta + ti)|^2\, dt = \zeta^{(2\nu)}(2\beta).\]

\setcounter{footnote}{0}\PaperStart{76}{75. Hinreichende Bedingungen für die Gültigkeit des Mittelwertsatzes außerhalb des absoluten Konvergenzbereiches.}
\PartTitle{Fünfundsiebzigstes Kapitel.}{Hinreichende Bedingungen für die Gültigkeit des Mittelwertsatzes außerhalb des absoluten Konvergenzbereiches.}

\Sect{223}{§~223.\SourceMark{223}}{Hilfssätze.}{§ 223. Hilfssätze.}

Es fragt sich nun, unter welchen Voraussetzungen das durch den Satz \Go{\Here-th-2269}{29} festgestellte Gesetz
\[\text{Mittelwert von } f(\beta + ti) g(\gamma - ti) = \sum\limits_{n=1}^{\infty} b_n c_n e^{-\lambda_n(\beta+\gamma)}\]
\Pg{782}auf den bedingten Konvergenzbereich einer Reihe oder beider Reihen ausgedehnt werden kann.

Bei den Untersuchungen dieses Kapitels mache ich über die $\lambda_n$ folgende einschränkende Voraussetzung: Es ist bei jedem $\delta > 0$
\FA{223-1}\[\frac{1}{\lambda_{n+1} - \lambda_n} = O\left(e^{e^{\lambda_n \delta}}\right). \tag{1}\]
Die $\lambda_n$ sollen also nicht zu dicht aneinander liegen.

Für
\[\lambda_n = \log n,\]
d. h. für Dirichletsche Reihen im engeren Sinne, ist diese Einschränkung \FR{223-1}{(1)} gewiß erfüllt, da alsdann
\[\begin{aligned} \frac{1}{\lambda_{n+1} - \lambda_n} &= \frac{1}{\log\left(1 + \frac{1}{n}\right)} \\ &= O(n) \\ &= O(e^{\log n}) \\ &= o\left(e^{n^{\delta}}\right) \end{aligned}\]
ist.

Zur Orientierung möge zunächst eine Eigenschaft solcher Folgen $\lambda_n$ entwickelt werden.

\AtKey{\Here-th-2291}\textbf{Hilfssatz 1:} {\itshape Es ist für festes $\varepsilon > 0$ und ganzzahlig wachsendes $m$
\[\int\limits_{\lambda_1}^{\lambda_{m-1}} \frac{e^{-u\varepsilon}}{\lambda_m - u} du = O(1)\]
und
\[\int\limits_{\lambda_{m+1}}^{\infty} \frac{e^{-u\varepsilon}}{u - \lambda_m} du = O(1).\]
\par}

\textbf{Beweis:} Die Konvergenz des bis $u = \infty$ erstreckten Integrals ist evident.

1. Die Zahl $m$ sei gleich so groß gewählt, daß
\[\lambda_{m-1} - 1 \geq \lambda_1\]
ist. Dann ergibt sich
\[\begin{aligned} \int\limits_{\lambda_1}^{\lambda_{m-1}} \frac{e^{-u\varepsilon}}{\lambda_m - u} du &= \int\limits_{\lambda_1}^{\lambda_{m-1}-1} \frac{e^{-u\varepsilon}}{\lambda_m - u} du + \int\limits_{\lambda_{m-1}-1}^{\lambda_{m-1}} \frac{e^{-u\varepsilon}}{\lambda_m - u}\, du \\ &< \frac{1}{\lambda_m - \lambda_{m-1} + 1} \int\limits_{\lambda_1}^{\lambda_{m-1}-1} e^{-u\varepsilon}\, du + e^{-(\lambda_{m-1}-1)\varepsilon} \int\limits_{\lambda_{m-1}-1}^{\lambda_{m-1}} \frac{du}{\lambda_m - u} \end{aligned}\]
\Pg{783}
\[\begin{aligned}{}&<\int\limits_{\lambda_1}^{\infty}e^{-u\varepsilon}du+e^{\varepsilon}e^{-\lambda_{m-1}\varepsilon}\log\frac{\lambda_m-\lambda_{m-1}+1}{\lambda_m-\lambda_{m-1}}\\ &=\frac{1}{\varepsilon}e^{-\lambda_1\varepsilon}+e^{\varepsilon}e^{-\lambda_{m-1}\varepsilon}\log\left(1+\frac{1}{\lambda_m-\lambda_{m-1}}\right). \end{aligned}\]
Nun ist nach \FR{223-1}{(1)}
\[\frac{1}{\lambda_m-\lambda_{m-1}}=O\left(e^{e^{\lambda_{m-1}\varepsilon}}\right),\]
also
\[\begin{aligned} 1+\frac{1}{\lambda_m-\lambda_{m-1}}&=O\left(e^{e^{\lambda_{m-1}\varepsilon}}\right),\\ \log\left(1+\frac{1}{\lambda_m-\lambda_{m-1}}\right)&=O\left(e^{\lambda_{m-1}\varepsilon}\right). \end{aligned}\]
Daher ergibt sich
\[\begin{aligned} \int\limits_{\lambda_1}^{\lambda_{m-1}}\frac{e^{-u\varepsilon}}{\lambda_m-u}du&=O(1)+O\left(e^{-\lambda_{m-1}\varepsilon}\right)O\left(e^{\lambda_{m-1}\varepsilon}\right)\\ &=O(1). \end{aligned}\]

2. Es ist
\[\begin{aligned} \int\limits_{\lambda_{m+1}}^{\infty}\frac{e^{-u\varepsilon}}{u-\lambda_m}du&=\int\limits_{\lambda_{m+1}}^{\lambda_{m+1}+1}\frac{e^{-u\varepsilon}}{u-\lambda_m}du+\int\limits_{\lambda_{m+1}+1}^{\infty}\frac{e^{-u\varepsilon}}{u-\lambda_m}du\\ &<e^{-\lambda_{m+1}\varepsilon}\int\limits_{\lambda_{m+1}}^{\lambda_{m+1}+1}\frac{du}{u-\lambda_m}+\frac{1}{\lambda_{m+1}-\lambda_m+1}\int\limits_{\lambda_{m+1}+1}^{\infty}e^{-u\varepsilon}du\\ &<e^{-\lambda_{m+1}\varepsilon}\log\frac{\lambda_{m+1}-\lambda_m+1}{\lambda_{m+1}-\lambda_m}+\int\limits_{\lambda_1}^{\infty}e^{-u\varepsilon}du\\ &=e^{-\lambda_{m+1}\varepsilon}\log\left(1+\frac{1}{\lambda_{m+1}-\lambda_m}\right)+O(1)\\ &=O\left(e^{-\lambda_{m+1}\varepsilon}e^{\lambda_m\varepsilon}\right)+O(1)\\ &=O(1). \end{aligned}\]

Wir gebrauchen außerdem bald den

\AtKey{\Here-th-2296}\textbf{Hilfssatz 2:} {\itshape Es ist für $\omega>0$, $z\gtrless 0$
\[\left|\int\limits_{-\omega}^{\omega}tie^{zti}dt\right|<\frac{4\omega}{|z|}.\]
\par}

\Pg{784}\textbf{Beweis:}
\[\begin{aligned} \int tie^{zti}dt&=t\frac{e^{zti}}{z}-\frac{1}{z}\int e^{zti}dt,\\ \int\limits_{-\omega}^{\omega}tie^{zti}dt&=\omega\frac{e^{z\omega i}+e^{-z\omega i}}{z}-\frac{1}{z}\int\limits_{-\omega}^{\omega}e^{zti}dt,\\ \left|\int\limits_{-\omega}^{\omega}tie^{zti}dt\right|&<\omega\frac{2}{|z|}+\frac{1}{|z|}2\omega\\ &=\frac{4\omega}{|z|}. \end{aligned}\]

\Sect{224}{§~224.\SourceMark{224}}{Vorbereitende Sätze über Dirichletsche Reihen.}{§ 224. Vorbereitende Sätze über Dirichletsche Reihen.}

Es möge jetzt eine Anzahl von Sätzen über Dirichletsche Reihen vorausgeschickt werden, bei denen die $\lambda_n$ durchweg die obige Bedingung \FR{223-1}{(1)} des \Go{\Here-s-223}{§~223} erfüllen sollen.\footnote{Übrigens wird bei den Sätzen \Go{\Here-th-2300}{33} und \Go{\Here-th-2304}{34} von dieser Bedingung noch kein Gebrauch gemacht. Falls
\[\limsup\limits_{n=\infty}\frac{\log n}{\lambda_n}=l\]
endlich ist, kann $\tau$ im Satz \Go{\Here-th-2300}{33} jedenfalls jede Zahl $\geq l$ bedeuten.}

\AtKey{\Here-th-2300}\textbf{Satz 33:} {\itshape Es sei
\[f(s)=\sum\limits_{n=1}^{\infty}b_ne^{-\lambda_ns}\]
für $\sigma>\alpha$ konvergent und für $\sigma>\alpha+\tau$ absolut konvergent, wo $\tau>0$ ist. Es sei eine feste Zahl $\delta>0$ gegeben. Dann ist für
\[\alpha+\delta\leq\sigma\leq\alpha+\tau+\delta\]
gleichmäßig
\[\begin{aligned} f(s)&=f(\sigma+ti)\\ &=O\left(|t|^{1-\frac{\sigma-\alpha-\delta}{\tau}}\right), \end{aligned}\]
wo sich die Abschätzung auf positiv oder negativ unendlich werdendes $t$ bezieht.\par}

Anders geschrieben: Für $\alpha+\delta\leq\sigma\leq\alpha+\tau+\delta$, $|t|\geq 1$ liegt der Quotient
\[\frac{|f(s)|}{|t|^{1-\frac{\sigma-\alpha-\delta}{\tau}}}\]
\Pg{785}unterhalb einer absolut konstanten, d. h. von $\sigma$ und $t$ unabhängigen Schranke.

\textbf{Beweis:} Der Satz bedarf natürlich nur dann eines Beweises, wenn die Reihe nicht schon für $\sigma>\alpha$ absolut konvergiert. Es sei
\[y=y(t)\]
als ganze, mit stetig wachsendem $|t|\geq e^{\lambda_1\tau}$ unendlich werdende Zahl durch
\FA{224-1}\[\lambda_y\leq\frac{\log|t|}{\tau}<\lambda_{y+1}\tag{1}\]
definiert.

Wenn
\[\sum\limits_{\nu=1}^{n}b_{\nu}e^{-\lambda_{\nu}\left(\alpha+\frac{\delta}{2}\right)}=S(n)\]
gesetzt wird, wo also nach Voraussetzung
\[S(n)=O(1)\]
ist, so ergibt sich für $\sigma\geq\alpha+\delta$
\[\begin{aligned} f(s)&=\sum\limits_{n=1}^{y}b_ne^{-\lambda_n(\sigma+ti)}+\sum\limits_{n=y+1}^{\infty}(S(n)-S(n-1))e^{-\lambda_n\left(\sigma-\alpha-\frac{\delta}{2}+ti\right)}\\ &=\sum\limits_{n=1}^{y}b_ne^{-\lambda_n(\sigma+ti)}+\sum\limits_{n=y+1}^{\infty}S(n)\left(e^{-\lambda_n\left(\sigma-\alpha-\frac{\delta}{2}+ti\right)}-e^{-\lambda_{n+1}\left(\sigma-\alpha-\frac{\delta}{2}+ti\right)}\right)\\ &\qquad-S(y)e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}+ti\right)}\\ &=\sum\limits_{n=1}^{y}b_ne^{-\lambda_n(\sigma+ti)}+\left(\sigma-\alpha-\frac{\delta}{2}+ti\right)\sum\limits_{n=y+1}^{\infty}S(n)\int\limits_{\lambda_n}^{\lambda_{n+1}}e^{-u\left(\sigma-\alpha-\frac{\delta}{2}+ti\right)}du\\ &\qquad-S(y)e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}+ti\right)},\\ |f(s)|&\leq\sum\limits_{n=1}^{y}|b_n|e^{-\lambda_n\sigma}+\left|\sigma-\alpha-\frac{\delta}{2}+ti\right|\sum\limits_{n=y+1}^{\infty}|S(n)|\int\limits_{\lambda_n}^{\lambda_{n+1}}e^{-u\left(\sigma-\alpha-\frac{\delta}{2}\right)}du\\ &\qquad+|S(y)|e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}\right)}. \end{aligned}\]
Für
\[\alpha+\delta\leq\sigma\leq\alpha+\tau+\delta\]
ist also gleichmäßig \Pg{786}
\[\begin{aligned} f(s)&=O\sum\limits_{n=1}^{y}|b_n|e^{-\lambda_n\sigma}+O\left(|t|\int\limits_{\lambda_{y+1}}^{\infty}e^{-u\left(\sigma-\alpha-\frac{\delta}{2}\right)}du\right)+O\left(e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}\right)}\right)\\ &=O\sum\limits_{n=1}^{y}|b_n|e^{-\lambda_n(\alpha+\tau+\delta)}e^{\lambda_n(\alpha+\tau+\delta-\sigma)}+O\left(|t|\frac{e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}\right)}}{\sigma-\alpha-\frac{\delta}{2}}\right)\\ &\qquad+O\left(e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}\right)}\right)\\ &=O\left(e^{\lambda_y(\alpha+\tau+\delta-\sigma)}\sum\limits_{n=1}^{y}|b_n|e^{-\lambda_n(\alpha+\tau+\delta)}\right)+O\left(|t|\frac{e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}\right)}}{\frac{\delta}{2}}\right)\\ &\qquad+O\left(e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}\right)}\right)\\ &=O\left(e^{\lambda_y(\alpha+\tau+\delta-\sigma)}\sum\limits_{n=1}^{\infty}|b_n|e^{-\lambda_n(\alpha+\tau+\delta)}\right)+O\left(|t|e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}\right)}\right)\\ &\qquad+O\left(e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}\right)}\right)\\ &=O\left(e^{\lambda_y(\alpha+\tau+\delta-\sigma)}\right)+O\left(|t|e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}\right)}\right)\\ &=O\left(e^{\lambda_y(\alpha+\tau+\delta-\sigma)}\right)+O\left(|t|e^{-\lambda_{y+1}(\sigma-\alpha-\delta)}\right), \end{aligned}\]
folglich nach \FR{224-1}{(1)}
\[\begin{aligned} f(s)&=O\left(e^{\frac{\log|t|}{\tau}(\alpha+\tau+\delta-\sigma)}\right)+O\left(|t|e^{-\frac{\log|t|}{\tau}(\sigma-\alpha-\delta)}\right)\\ &=O\left(|t|^{\frac{\alpha+\tau+\delta-\sigma}{\tau}}\right)+O\left(|t|^{1-\frac{\sigma-\alpha-\delta}{\tau}}\right)\\ &=O\left(|t|^{1-\frac{\sigma-\alpha-\delta}{\tau}}\right), \end{aligned}\]
was zu beweisen war.

\AtKey{\Here-th-2304}\textbf{Satz 34:} {\itshape Die Reihe
\[f(s)=\sum\limits_{n=1}^{\infty}b_ne^{-\lambda_ns}\]
\Pg{787}sei für $\sigma > \alpha$ konvergent, und $\beta$ sei $> \alpha$ und fest. Dann gibt es zwei positive Größen $\delta$ und $A$ derart, daß für alle ganzzahligen $n \geq 1$
\[\left| \sum\limits_{\nu=n}^{\infty} b_\nu e^{-\lambda_\nu \beta} \right| < A e^{-\lambda_n \delta}\]
ist.\par}

\textbf{Beweis:} Es sei
\[\sum\limits_{n=1}^{\infty} v_n\]
irgend eine konvergente Reihe; wenn für $\nu = 1, 2, \cdots$
\[\sum\limits_{n=\nu}^{\infty} v_n = V_\nu\]
gesetzt wird, ist also
\[\lim\limits_{\nu=\infty} V_\nu = 0\]
und für alle $\nu = 1, 2, \cdots$
\[|V_\nu| < B,\]
wo $B$ von $\nu$ unabhängig ist. Es sei
\[\varepsilon_1 > \varepsilon_2 > \cdots > \varepsilon_\nu > \varepsilon_{\nu+1} > \cdots > 0;\]
dann ist
\[\begin{aligned} \sum\limits_{\nu=n}^{\infty} v_\nu \varepsilon_\nu &= \sum\limits_{\nu=n}^{\infty} (V_\nu - V_{\nu+1}) \varepsilon_\nu \\ &= \sum\limits_{\nu=n+1}^{\infty} V_\nu (\varepsilon_\nu - \varepsilon_{\nu-1}) + V_n \varepsilon_n, \\ \left| \sum\limits_{\nu=n}^{\infty} v_\nu \varepsilon_\nu \right| &< B \sum\limits_{\nu=n+1}^{\infty} (\varepsilon_{\nu-1} - \varepsilon_\nu) + B \varepsilon_n \\ &\leq 2 B \varepsilon_n. \end{aligned}\]

Wird dies auf
\[\begin{aligned} v_n &= b_n e^{-\lambda_n \frac{\beta+\alpha}{2}}, \\ \varepsilon_n &= e^{-\lambda_n \frac{\beta-\alpha}{2}} \end{aligned}\]
angewendet, so ergibt sich die Richtigkeit des behaupteten Satzes; denn,
\[\delta = \frac{\beta-\alpha}{2}\]
gesetzt, ist
\[\varepsilon_n = e^{-\lambda_n \delta}.\]

\AtKey{\Here-th-2307}\Pg{788}\textbf{Satz 35:} {\itshape Die Reihe
\[f(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
sei für $\sigma > \alpha$ konvergent; $\beta$ sei $> \alpha$ und fest. Dann ist für ganzzahliges $m \geq 1$
\[\lim\limits_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} e^{\lambda_m ti} f(\beta + ti)\, dt = b_m e^{-\lambda_m \beta},\]
und zwar konvergiert der Ausdruck hinter dem Limeszeichen gleichmäßig für alle ganzzahligen $m \geq 1$ gegen seinen Grenzwert.\par}

\textbf{Beweis:} Es werde
\[\sum\limits_{\nu=n}^{\infty} b_\nu e^{-\lambda_\nu \beta} = K(n)\]
gesetzt, und es seien zwei positive Größen $A$, $\delta$ nach Satz \Go{\Here-th-2304}{34} so bestimmt, daß beständig
\FA{224-2}\[|K(n)| < A e^{-\lambda_n \delta} \tag{2}\]
ist.

Für ganzzahlige $v$, $w$, wo $w \geq v \geq 1$ ist, ergibt sich
\[\begin{aligned} \sum\limits_{n=v}^{w} b_n e^{-\lambda_n(\beta+ti)} &= \sum\limits_{n=v}^{w} \bigl(K(n) - K(n+1)\bigr) e^{-\lambda_n ti} \\ &= \sum\limits_{n=v+1}^{w} K(n) \bigl(e^{-\lambda_n ti} - e^{-\lambda_{n-1} ti}\bigr) + K(v) e^{-\lambda_v ti} - K(w+1) e^{-\lambda_w ti} \\ &= -\sum\limits_{n=v+1}^{w} K(n)\, ti \int\limits_{\lambda_{n-1}}^{\lambda_n} e^{-uti}\, du + K(v) e^{-\lambda_v ti} - K(w+1) e^{-\lambda_w ti}. \end{aligned}\]
Daraus ergibt sich durch Multiplikation mit $e^{\lambda_m ti}$ und Integration nach $t$ von $-\omega$ bis $\omega$, wo $\omega > 0$ ist,
\FA{224-3}\[\left\{ \begin{aligned} \int\limits_{-\omega}^{\omega} e^{\lambda_m ti} \sum\limits_{n=v}^{w} b_n e^{-\lambda_n(\beta+ti)}\, dt = {} & -\sum\limits_{n=v+1}^{w} K(n) \int\limits_{\lambda_{n-1}}^{\lambda_n} du \int\limits_{-\omega}^{\omega} ti e^{(\lambda_m-u)ti}\, dt \\ & + K(v) \int\limits_{-\omega}^{\omega} e^{(\lambda_m-\lambda_v)ti}\, dt - K(w+1) \int\limits_{-\omega}^{\omega} e^{(\lambda_m-\lambda_w)ti}\, dt. \end{aligned} \right. \tag{3}\]

Es werde nunmehr vorausgesetzt, daß $m$ nicht dem Intervall $v$ (inkl.) bis $w$ (inkl.) angehört, d. h., daß entweder $m < v$ oder $m > w$ ist. Dann ist sicher bei jedem Integral in der Summe rechts
\[\lambda_m - u \neq 0;\]
\Pg{789}der absolute Betrag des allgemeinen Gliedes jener Summe (die im Falle $w = v$ Null bedeutet, d. h. nur für $w > v$ auftritt) ist daher nach dem Hilfssatz \Go{\Here-th-2480}{2} des \Go{\Here-s-223}{vorigen Paragraphen}
\[\begin{aligned}{}&\leq |K(n)| \int\limits_{\lambda_{n-1}}^{\lambda_n} du \left| \int\limits_{-\omega}^{\omega} ti e^{(\lambda_m-u)ti}\, dt \right| \\ &\leq |K(n)| \int\limits_{\lambda_{n-1}}^{\lambda_n} du\, \frac{4\omega}{|\lambda_m - u|} \\ &= 4 |K(n)|\, \omega \int\limits_{\lambda_{n-1}}^{\lambda_n} \frac{du}{|\lambda_m - u|}; \end{aligned}\]
jedes der beiden letzten Integrale in \FR{224-3}{(3)} ist absolut genommen
\[\begin{aligned}{}&\leq \int\limits_{-\omega}^{\omega} dt \\ &= 2\omega. \end{aligned}\]
Daher ergibt sich
\[\left| \int\limits_{-\omega}^{\omega} e^{\lambda_m ti} \sum\limits_{n=v}^{w} b_n e^{-\lambda_n(\beta+ti)}\, dt \right| \leq 4\omega \sum\limits_{n=v+1}^{w} |K(n)| \int\limits_{\lambda_{n-1}}^{\lambda_n} \frac{du}{|\lambda_m - u|} + 2 |K(v)|\, \omega + 2 |K(w+1)|\, \omega,\]
also nach \FR{224-2}{(2)}
\FA{224-4}\[\begin{aligned} \left| \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} e^{\lambda_m ti} \sum\limits_{n=v}^{w} b_n e^{-\lambda_n(\beta+ti)}\, dt \right| &< 2A \sum\limits_{n=v+1}^{w} e^{-\lambda_n \delta} \int\limits_{\lambda_{n-1}}^{\lambda_n} \frac{du}{|\lambda_m - u|} + A e^{-\lambda_v \delta} + A e^{-\lambda_{w+1} \delta} \\ &< 2A e^{-\lambda_{v+1} \frac{\delta}{2}} \sum\limits_{n=v+1}^{w} e^{-\lambda_n \frac{\delta}{2}} \int\limits_{\lambda_{n-1}}^{\lambda_n} \frac{du}{|\lambda_m - u|} + 2A e^{-\lambda_v \delta} \\ &\leq 2A e^{-\lambda_v \frac{\delta}{2}} \sum\limits_{n=v+1}^{w} \int\limits_{\lambda_{n-1}}^{\lambda_n} \frac{e^{-u \frac{\delta}{2}}\, du}{|\lambda_m - u|} + 2A e^{-\lambda_v \delta} \\ &= 2A e^{-\lambda_v \frac{\delta}{2}} \int\limits_{\lambda_v}^{\lambda_w} \frac{e^{-u \frac{\delta}{2}}\, du}{|\lambda_m - u|} + 2A e^{-\lambda_v \delta}. \end{aligned} \tag{4}\]
Hierin ist wegen der Annahme, daß nicht
\[v \leq m \leq w\]
ist, \Pg{790}
\[\int\limits_{\lambda_v}^{\lambda_w} \frac{e^{-u \frac{\delta}{2}}\, du}{|\lambda_m - u|} \leq \int\limits_{\lambda_1}^{\lambda_{m-1}} \frac{e^{-u \frac{\delta}{2}}}{\lambda_m - u}\, du + \int\limits_{\lambda_{m+1}}^{\infty} \frac{e^{-u \frac{\delta}{2}}}{u - \lambda_m}\, du,\]
wo im Falle $m = 1$ das erste Integral rechts $0$ bedeutet; nach dem Hilfssatz \Go{\Here-th-2478}{1} des \Go{\Here-s-223}{vorigen Paragraphen} ist also
\FA{224-5}\[\int\limits_{\lambda_v}^{\lambda_w} \frac{e^{-u \frac{\delta}{2}}\, du}{|\lambda_m - u|} < A_1, \tag{5}\]
wo $A_1$ von $m$, $v$, $w$ unabhängig ist. Aus \FR{224-4}{(4)} und \FR{224-5}{(5)} folgt daher
\FA{224-6}\[\begin{aligned} \left| \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} e^{\lambda_m ti} \sum\limits_{n=v}^{w} b_n e^{-\lambda_n(\beta+ti)}\, dt \right| &< 2 A A_1 e^{-\lambda_v \frac{\delta}{2}} + 2A e^{-\lambda_v \delta} \\ &\leq A_2 e^{-\lambda_v \frac{\delta}{2}}, \end{aligned} \tag{6}\]
wo $A_2$ von $\omega$, $m$, $v$, $w$ unabhängig ist, wofern eben nur nicht
\[v \leq m \leq w\]
ist.

Diese Relation \FR{224-6}{(6)} gilt auch für $w = \infty$, wofern eben nur nicht
\[v \leq m\]
ist, d. h. wofern
\[m < v\]
ist; denn wegen der gleichmäßigen Konvergenz von
\[\sum\limits_{n=v}^{\infty} b_n e^{-\lambda_n(\beta+ti)}\]
für $-\omega \leq t \leq \omega$ ist
\[\frac{1}{2\omega} \int\limits_{-\omega}^{\omega} e^{\lambda_m ti} \sum\limits_{n=v}^{\infty} b_n e^{-\lambda_n(\beta+ti)}\, dt = \lim\limits_{w=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} e^{\lambda_m ti} \sum\limits_{n=v}^{w} b_n e^{-\lambda_n(\beta+ti)}\, dt,\]
also
\FA{224-7}\[\left| \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} e^{\lambda_m ti} \sum\limits_{n=v}^{\infty} b_n e^{-\lambda_n(\beta+ti)}\, dt \right| \leq A_2 e^{-\lambda_v \frac{\delta}{2}}. \tag{7}\]

Es seien $r$ und $m$ positive ganze Zahlen; dann ist
\FA{224-8}\[f(\beta + ti) - b_m e^{-\lambda_m(\beta+ti)} = \sum\limits_{\substack{n=1 \\ n \gtrless m}}^{r-1} b_n e^{-\lambda_n(\beta+ti)} + \sum\limits_{\substack{n=r \\ n \gtrless m}}^{\infty} b_n e^{-\lambda_n(\beta+ti)}, \tag{8}\]
\Pg{791}wo das Glied $n=m$ in der ersten oder zweiten Summe weggelassen ist, je nachdem $m<r$ oder $m\geq r$ ist. Die Strecke von $r$ bis $\infty$ mit eventueller Ausnahme von $m$ ist entweder, für $m<r$, gleich dem vollen Intervall von $r$ bis $\infty$, oder, für $m=r$, gleich dem vollen Intervall von $r+1$ bis $\infty$, oder, für $m>r$, gleich der endlichen Strecke von $r$ bis $m-1$ plus dem vollen, hinter $r$ beginnenden Intervall von $m+1$ bis $\infty$; daher folgt in jedem Falle aus \FR{224-6}{(6)} und \FR{224-7}{(7)}
\FA{224-9}\[\left|\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}e^{\lambda_m ti}\sum\limits_{\substack{n=r\\ n\gtrless m}}^{\infty}b_n e^{-\lambda_n(\beta+ti)}\,dt\right|\leq 2A_2 e^{-\lambda_r\frac{\delta}{2}}. \tag{9}\]

Andererseits ist
\FA{224-10}\[\begin{aligned}\left|\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}e^{\lambda_m ti}\sum\limits_{\substack{n=1\\ n\gtrless m}}^{r-1}b_n e^{-\lambda_n(\beta+ti)}\,dt\right|&=\frac{1}{2\omega}\left|\sum\limits_{\substack{n=1\\ n\gtrless m}}^{r-1}b_n e^{-\lambda_n\beta}\int\limits_{-\omega}^{\omega}e^{(\lambda_m-\lambda_n)ti}\,dt\right|\\ &\leq\frac{1}{\omega}\sum\limits_{\substack{n=1\\ n\gtrless m}}^{r-1}|b_n|e^{-\lambda_n\beta}\frac{|\sin(\omega(\lambda_m-\lambda_n))|}{|\lambda_m-\lambda_n|}\\ &\leq\frac{1}{\omega}\sum\limits_{\substack{n=1\\ n\gtrless m}}^{r-1}|b_n|e^{-\lambda_n\beta}\frac{1}{|\lambda_m-\lambda_n|}.\end{aligned} \tag{10}\]
Es bezeichne $\eta_r$ die kleinste der Differenzen
\[\lambda_2-\lambda_1,\ \lambda_3-\lambda_2,\ \cdots,\ \lambda_r-\lambda_{r-1};\]
dann ist in jedem Glied der rechten Seite von \FR{224-10}{(10)}
\[\frac{1}{|\lambda_m-\lambda_n|}\leq\frac{1}{\eta_r},\]
also
\FA{224-11}\[\left|\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}e^{\lambda_m ti}\sum\limits_{\substack{n=1\\ n\gtrless m}}^{r-1}b_n e^{-\lambda_n(\beta+ti)}\,dt\right|\leq\frac{1}{\omega}\frac{1}{\eta_r}\sum\limits_{n=1}^{r-1}|b_n|e^{-\lambda_n\beta}. \tag{11}\]

Aus \FR{224-8}{(8)}, \FR{224-9}{(9)} und \FR{224-11}{(11)} folgt
\FA{224-12}\[\begin{aligned}\left|\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}e^{\lambda_m ti}f(\beta+ti)\,dt-b_m e^{-\lambda_m\beta}\right|&=\left|\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}e^{\lambda_m ti}\left(f(\beta+ti)-b_m e^{-\lambda_m(\beta+ti)}\right)dt\right|\\ &\leq\frac{1}{\omega}\frac{1}{\eta_r}\sum\limits_{n=1}^{r-1}|b_n|e^{-\lambda_n\beta}+2A_2 e^{-\lambda_r\frac{\delta}{2}}.\end{aligned} \tag{12}\]

\Pg{792}Nun sei $\varepsilon$ eine gegebene positive Größe. $r=r(\varepsilon)$ werde so gewählt, daß
\[2A_2 e^{-\lambda_r\frac{\delta}{2}}<\frac{\varepsilon}{2}\]
ist; alsdann werde $\omega_0=\omega_0(\varepsilon)$ so gewählt, daß
\[\frac{1}{\omega_0}\frac{1}{\eta_r}\sum\limits_{n=1}^{r-1}|b_n|e^{-\lambda_n\beta}<\frac{\varepsilon}{2}\]
ist. Dann liefert \FR{224-12}{(12)} für alle $\omega\geq\omega_0(\varepsilon)$
\[\begin{aligned}\left|\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}e^{\lambda_m ti}f(\beta+ti)\,dt-b_m e^{-\lambda_m\beta}\right|&<\frac{\varepsilon}{2}+\frac{\varepsilon}{2}\\ &=\varepsilon.\end{aligned}\]
Da dies gefundene $\omega_0$ von $m$ unabhängig ist, ist der Satz \Go{\Here-th-2307}{35} bewiesen: Es ist
\[\lim\limits_{\omega=\infty}\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}e^{\lambda_m ti}f(\beta+ti)\,dt=b_m e^{-\lambda_m\beta}\]
und zwar gleichmäßig für alle $m$.

\AtKey{\Here-th-2316}\textbf{Satz 36:} {\itshape Die Reihe
\[f(s)=\sum\limits_{n=1}^{\infty}b_n e^{-\lambda_n s}\]
sei für $s>\alpha$ konvergent, und $\beta$ sei $>\alpha$. Die Reihe
\[g(s)=\sum\limits_{n=1}^{\infty}c_n e^{-\lambda_n s}\]
sei für $\sigma=\gamma$ absolut konvergent. Dann ist
\[\lim\limits_{\omega=\infty}\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}f(\beta+ti)g(\gamma-ti)\,dt=\sum\limits_{n=1}^{\infty}b_n c_n e^{-\lambda_n(\beta+\gamma)}.\]
\par}

\textbf{Beweis:} Daß die Reihe
\[\sum\limits_{n=1}^{\infty}b_n c_n e^{-\lambda_n(\beta+\gamma)}\]
konvergiert, ergibt sich ohne weiteres aus
\[b_n e^{-\lambda_n\beta}=O(1)\]
und der vorausgesetzten Konvergenz von
\FA{224-13}\[\sum\limits_{n=1}^{\infty}|c_n|e^{-\lambda_n\gamma}. \tag{13}\]

\Pg{793}Es ist nun
\[f(\beta+ti)g(\gamma-ti)=\sum\limits_{m=1}^{\infty}c_m e^{-\lambda_m\gamma}e^{\lambda_m ti}f(\beta+ti),\]
also wegen der gleichmäßigen Konvergenz dieser Reihe für $-\omega\leq t\leq\omega$
\[\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}f(\beta+ti)g(\gamma-ti)\,dt=\sum\limits_{m=1}^{\infty}c_m e^{-\lambda_m\gamma}\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}e^{\lambda_m ti}f(\beta+ti)\,dt,\]
\FA{224-14}\[\left\{\begin{aligned}{}&\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}f(\beta+ti)g(\gamma-ti)\,dt-\sum\limits_{m=1}^{\infty}b_m c_m e^{-\lambda_m(\beta+\gamma)}\\ &=\sum\limits_{m=1}^{\infty}c_m e^{-\lambda_m\gamma}\left(\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}e^{\lambda_m ti}f(\beta+ti)\,dt-b_m e^{-\lambda_m\beta}\right).\end{aligned}\right. \tag{14}\]

Nach dem Satz \Go{\Here-th-2307}{35} ist gleichmäßig für alle $m$
\[\lim\limits_{\omega=\infty}\left(\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}e^{\lambda_m ti}f(\beta+ti)\,dt-b_m e^{-\lambda_m\beta}\right)=0.\]
Wegen der Konvergenz von \FR{224-13}{(13)} hat also die rechte Seite von \FR{224-14}{(14)} für $\omega=\infty$ den Limes $0$, und der Satz \Go{\Here-th-2316}{36} ist bewiesen.

\Sect{225}{§~225.\SourceMark{225}}{Beweis des Hauptsatzes.}{§ 225. Beweis des Hauptsatzes.}

Um bei den Beweisen Wiederholungen zu vermeiden, beweise ich nur zuerst den allerkompliziertesten Satz und leite dann daraus die übersichtlicheren Spezialfälle her.

\AtKey{\Here-th-2322}\textbf{Satz 37:} {\itshape Die Reihe
\[f(s)=\sum\limits_{n=1}^{\infty}b_n e^{-\lambda_n s}\]
sei für $s>\alpha_1$ konvergent, für $s>\alpha_1+\tau_1$, wo $\tau_1>0$ ist, absolut konvergent. Die Reihe
\[g(s)=\sum\limits_{n=1}^{\infty}c_n e^{-\lambda_n s}\]
sei für $s>\alpha_2$ konvergent, für $s>\alpha_2+\tau_2$, wo $\tau_2>0$ ist, absolut konvergent.\par}

\Pg{794}{\itshape Es sei
\[\begin{gathered}\beta>\alpha_1,\\ \gamma>\alpha_2,\\ \frac{\beta-\alpha_1}{\tau_1}+\frac{\gamma-\alpha_2}{\tau_2}>1.\end{gathered}\]
Dann ist
\[\lim\limits_{\omega=\infty}\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}f(\beta+ti)g(\gamma-ti)\,dt=\sum\limits_{n=1}^{\infty}b_n c_n e^{-\lambda_n(\beta+\gamma)}.\]
\par}

\textbf{Beweis:} Es darf
\[\beta\leq\alpha_1+\tau_1\]
und
\[\gamma\leq\alpha_2+\tau_2\]
angenommen werden, da sonst die Behauptung durch Satz \Go{\Here-th-2316}{36} schon bewiesen ist.

Wegen der Symmetrie der Voraussetzungen und der Behauptung in $f(s)$ und $g(s)$ darf ferner ohne Beschränkung der Allgemeinheit
\[\tau_1\leq\tau_2\]
angenommen werden.

Es werde nun ein positives $\varepsilon$ so klein gewählt, daß
\[\begin{aligned}\beta&>\alpha_1+\varepsilon,\\ \gamma&>\alpha_2+\varepsilon\end{aligned}\]
und
\FA{225-1}\[\frac{\beta-\alpha_1}{\tau_1}+\frac{\gamma-\alpha_2}{\tau_2}>1+\varepsilon\left(\frac{1}{\tau_1}+\frac{1}{\tau_2}\right) \tag{1}\]
ist. Hieraus folgt
\[\begin{aligned}(\beta-\alpha_1)+(\gamma-\alpha_2)-\tau_1&=(\beta-\alpha_1)+(\gamma-\alpha_2)\frac{\tau_1}{\tau_2}-\tau_1+(\gamma-\alpha_2)\left(1-\frac{\tau_1}{\tau_2}\right)\\ &=\left(\frac{\beta-\alpha_1}{\tau_1}+\frac{\gamma-\alpha_2}{\tau_2}-1\right)\tau_1+(\gamma-\alpha_2)\left(1-\frac{\tau_1}{\tau_2}\right)\\ &>\varepsilon\left(1+\frac{\tau_1}{\tau_2}\right)+\varepsilon\left(1-\frac{\tau_1}{\tau_2}\right)\\ &=2\varepsilon.\end{aligned}\]
Wenn
\[\begin{aligned}\alpha_1+\tau_1+\varepsilon&=\beta',\\ \beta-\alpha_1+\gamma-\tau_1-\varepsilon&=\gamma'\end{aligned}\]
gesetzt wird, erfüllen diese Zahlen die Bedingungen
\[\begin{aligned}\beta'+\gamma'&=\beta+\gamma,\\ \beta'&>\alpha_1+\tau_1\\ &\geq\beta,\end{aligned}\]
\Pg{795}und es ist $f(s)$ für $s = \beta'$ absolut konvergent, $g(s)$ wegen
\FA{225-2}\[\begin{aligned} \gamma' &= (\beta - \alpha_1) + (\gamma - \alpha_2) - \tau_1 + \alpha_2 - \varepsilon \\ &> 2\varepsilon + \alpha_2 - \varepsilon \\ &= \alpha_2 + \varepsilon \\ &> \alpha_2 \end{aligned} \tag{2}\]
für $s = \gamma'$ und darüber hinaus konvergent. Nach Satz \Go{\Here-th-2316}{36} ist also
\[\begin{aligned} \lim_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\beta' + ti) g(\gamma' - ti)\, dt &= \sum\limits_{n=1}^{\infty} b_n c_n e^{-\lambda_n(\beta' + \gamma')} \\ &= \sum\limits_{n=1}^{\infty} b_n c_n e^{-\lambda_n(\beta + \gamma)}. \end{aligned}\]

Der Satz \Go{\Here-th-2322}{37} ist also bewiesen, wenn es gelingt, die Relation
\FA{225-3}\[\lim_{\omega = \infty} \frac{1}{2\omega} \left( \int\limits_{-\omega}^{\omega} f(\beta + ti) g(\gamma - ti)\, dt - \int\limits_{-\omega}^{\omega} f(\beta' + ti) g(\gamma' - ti)\, dt \right) = 0 \tag{3}\]
zu begründen.

Es ist, wenn die komplexe Variable $s = \sigma + ti$ eingeführt wird,
\[\int\limits_{-\omega}^{\omega} f(\beta + ti) g(\gamma - ti)\, dt = \frac{1}{i} \int\limits_{\beta - \omega i}^{\beta + \omega i} f(s) g(\beta + \gamma - s)\, ds,\]
wo das Integral geradlinig zu erstrecken ist. Der Integrand stellt eine für
\FA{225-4}\[\alpha_1 < \sigma < \beta + \gamma - \alpha_2 \tag{4}\]
reguläre analytische Funktion dar, da für diese $s$
\[\alpha_1 < \sigma\]
und
\[\alpha_2 < \beta + \gamma - \sigma\]
ist. Die Gerade
\[\sigma = \beta'\]
gehört dem Streifen \FR{225-4}{(4)} an, da
\[\alpha_1 < \beta'\]
und
\[\begin{aligned} \beta' &= \beta + \gamma - \gamma' \\ &< \beta + \gamma - \alpha_2 \end{aligned}\]
ist. Nach dem Cauchyschen Satz ist also, wenn über das Rechteck mit den Ecken $\beta \pm \omega i$, $\beta' \pm \omega i$ integriert wird, \Pg{796}
\[\begin{aligned} \int\limits_{\beta - \omega i}^{\beta + \omega i} f(s) g(\beta + \gamma - s)\, ds &= \int\limits_{\beta' - \omega i}^{\beta' + \omega i} f(s) g(\beta + \gamma - s)\, ds + \int\limits_{\beta - \omega i}^{\beta' - \omega i} f(s) g(\beta + \gamma - s)\, ds \\ &+ \int\limits_{\beta' + \omega i}^{\beta + \omega i} f(s) g(\beta + \gamma - s)\, ds. \end{aligned}\]
Die beiden horizontalen Rechteckseiten haben die Länge $\beta' - \beta$. In den beiden letzten Integralen ist also die Länge des Integrationsweges von $\omega$ unabhängig. Ich werde zeigen, daß der Integrand in allen Punkten des Integrationsweges gleichmäßig $= O(\omega^{\vartheta})$ ist, wo $\vartheta < 1$ ist; damit ist die Relation \FR{225-3}{(3)}, also der Satz \Go{\Here-th-2322}{37} dann bewiesen, da
\[\frac{1}{i} \int\limits_{\beta' - \omega i}^{\beta' + \omega i} f(s) g(\beta + \gamma - s)\, ds = \int\limits_{-\omega}^{\omega} f(\beta' + ti) g(\gamma' - ti)\, dt\]
ist.

Der versprochene Nachweis der für $\beta \leq \sigma \leq \beta'$ gleichmäßig geltenden Relationen
\FA{225-5}\[f(\sigma + \omega i) g(\beta + \gamma - \sigma - \omega i) = O(\omega^{\vartheta}) \qquad (\vartheta < 1) \tag{5}\]
und
\FA{225-6}\[f(\sigma - \omega i) g(\beta + \gamma - \sigma + \omega i) = O(\omega^{\vartheta}) \qquad (\vartheta < 1) \tag{6}\]
wird folgendermaßen erbracht.

Es ist nach Satz \Go{\Here-th-2300}{33} gleichmäßig für $\alpha_1 + \varepsilon \leq \sigma \leq \alpha_1 + \tau_1 + \varepsilon$, also a fortiori für $\beta \leq \sigma \leq \beta'$
\[f(\sigma \pm \omega i) = O\left( \omega^{1 - \frac{\sigma - \alpha_1}{\tau_1} + \frac{\varepsilon}{\tau_1}} \right);\]
ebenso ist für $\alpha_2 + \varepsilon \leq \beta + \gamma - \sigma \leq \alpha_2 + \tau_2 + \varepsilon$, also a fortiori für $\gamma' \leq \beta + \gamma - \sigma \leq \gamma$, d. h. für $\beta \leq \sigma \leq \beta'$ nach Satz \Go{\Here-th-2300}{33} gleichmäßig
\[g(\beta + \gamma - \sigma \mp \omega i) = O\left( \omega^{1 - \frac{\beta + \gamma - \sigma - \alpha_2}{\tau_2} + \frac{\varepsilon}{\tau_2}} \right).\]

Im Intervall $\beta \leq \sigma \leq \beta'$ ist also gleichmäßig
\[f(\sigma \pm \omega i) g(\beta + \gamma - \sigma \mp \omega i) = O\left( \omega^{2 - \frac{\sigma - \alpha_1}{\tau_1} - \frac{\beta + \gamma - \sigma - \alpha_2}{\tau_2} + \varepsilon \left( \frac{1}{\tau_1} + \frac{1}{\tau_2} \right)} \right).\]
Nun erreicht die lineare Funktion von $\sigma$ im Exponenten rechts ihr Maximum des Intervalls $\beta \leq \sigma \leq \beta'$ in mindestens einem der beiden Punkte $\beta$ und $\beta'$; sie hat für $\sigma = \beta$ den Wert
\[2 - \frac{\beta - \alpha_1}{\tau_1} - \frac{\gamma - \alpha_2}{\tau_2} + \varepsilon \left( \frac{1}{\tau_1} + \frac{1}{\tau_2} \right),\]
\Pg{797}der nach \FR{225-1}{(1)} kleiner als 1 ist; sie hat für $\sigma = \beta'$ den Wert
\[2 - \frac{\beta' - \alpha_1}{\tau_1} - \frac{\beta + \gamma - \beta' - \alpha_2}{\tau_2} + \varepsilon \left( \frac{1}{\tau_1} + \frac{1}{\tau_2} \right) = 2 - \frac{\beta' - \alpha_1}{\tau_1} - \frac{\gamma' - \alpha_2}{\tau_2} + \varepsilon \left( \frac{1}{\tau_1} + \frac{1}{\tau_2} \right),\]
der nach \FR{225-2}{(2)}
\[\begin{aligned}{}&< 2 - \frac{\beta' - \alpha_1}{\tau_1} - \frac{\varepsilon}{\tau_2} + \varepsilon \left( \frac{1}{\tau_1} + \frac{1}{\tau_2} \right) \\ &= 2 - \frac{\beta' - \alpha_1 - \varepsilon}{\tau_1} \\ &= 1 \end{aligned}\]
ist.

Daher ist ein solches $\vartheta < 1$ vorhanden, daß die Relationen \FR{225-5}{(5)} und \FR{225-6}{(6)} gleichmäßig für $\beta \leq \sigma \leq \beta'$ gelten, womit nach dem Obigen der Hauptsatz \Go{\Here-th-2322}{37} bewiesen ist.

\Sect{226}{§~226.\SourceMark{226}}{Spezialfälle des Hauptsatzes.}{§ 226. Spezialfälle des Hauptsatzes.}

\AtKey{\Here-th-2334}\textbf{Satz 38:} {\itshape Die Reihen
\[f(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
und
\[g(s) = \sum\limits_{n=1}^{\infty} c_n e^{-\lambda_n s}\]
seien für $s > \alpha$ konvergent, für $s > \alpha + \tau$, wo $\tau > 0$ ist, absolut konvergent. Dann ist für
\[\begin{aligned} \beta &> \alpha, \\ \gamma &> \alpha, \\ (\beta - \alpha) + (\gamma - \alpha) &> \tau \end{aligned}\]
\[\lim_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\beta + ti) g(\gamma - ti)\, dt = \sum\limits_{n=1}^{\infty} b_n c_n e^{-\lambda_n(\beta + \gamma)}.\]
\par}

\textbf{Beweis:} Man setze in Satz \Go{\Here-th-2322}{37}
\[\begin{aligned} \alpha_1 = \alpha_2 &= \alpha, \\ \tau_1 = \tau_2 &= \tau. \end{aligned}\]

\AtKey{\Here-th-2336}\textbf{Satz 39:} {\itshape Es sei
\[\limsup_{n = \infty} \frac{\log n}{\lambda_n} = l\]
\Pg{798}positiv und endlich. Die Reihe
\[f(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
sei für $s > \alpha_1$ konvergent, die Reihe
\[g(s) = \sum\limits_{n=1}^{\infty} c_n e^{-\lambda_n s}\]
für $s > \alpha_2$. Dann ist für
\[\begin{aligned} \beta &> \alpha_1, \\ \gamma &> \alpha_2, \\ (\beta - \alpha_1) + (\gamma - \alpha_2) &> l \end{aligned}\]
\[\lim_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\beta + ti) g(\gamma - ti)\, dt = \sum\limits_{n=1}^{\infty} b_n c_n e^{-\lambda_n(\beta + \gamma)}.\]
\par}

\textbf{Beweis:} Man setze in Satz \Go{\Here-th-2322}{37}
\[\tau_1 = \tau_2 = l.\]

\AtKey{\Here-th-2338}\textbf{Satz 40:} {\itshape Es sei
\[\limsup_{n = \infty} \frac{\log n}{\lambda_n} = l\]
positiv und endlich. Die Reihen
\[f(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
und
\[g(s) = \sum\limits_{n=1}^{\infty} c_n e^{-\lambda_n s}\]
seien für $s > \alpha$ konvergent. Dann ist für
\[\beta > \alpha + \frac{l}{2}\]
\[\lim_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\beta + ti) g(\beta - ti)\, dt = \sum\limits_{n=1}^{\infty} b_n c_n e^{-2\lambda_n \beta}.\]
\par}

\textbf{Beweis:} Man setze in Satz \Go{\Here-th-2336}{39}
\[\begin{aligned} \alpha_1 = \alpha_2 &= \alpha, \\ \gamma &= \beta. \end{aligned}\]

\AtKey{\Here-th-2340}\textbf{Satz 41:} {\itshape Die Reihe
\[f(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
\Pg{799}sei für $s > \alpha$ konvergent, für $s > \alpha + \tau$, wo $\tau > 0$ ist, absolut konvergent. Dann ist für
\[\beta > \alpha + \frac{\tau}{2}\]
\[\lim\limits_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} |f(\beta + ti)|^2 dt = \sum\limits_{n=1}^{\infty} |b_n|^2 e^{-2\lambda_n \beta}.\]
\par}

\textbf{Beweis:} Man setze in Satz \Go{\Here-th-2334}{38}
\[\begin{aligned} c_n &= \bar{b}_n, \\ \gamma &= \beta. \end{aligned}\]

\AtKey{\Here-th-2342}\textbf{Satz 42:} {\itshape Es sei
\[\limsup\limits_{n = \infty} \frac{\log n}{\lambda_n} = l\]
positiv und endlich. Die Reihe
\[f(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
sei für $s > \alpha$ konvergent. Dann ist für
\[\beta > \alpha + \frac{l}{2}\]
\[\lim\limits_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} |f(\beta + ti)|^2 dt = \sum\limits_{n=1}^{\infty} |b_n|^2 e^{-2\lambda_n \beta}.\]
\par}

\textbf{Beweis:} Man setze in Satz \Go{\Here-th-2340}{41}
\[\tau = l\]
oder in Satz \Go{\Here-th-2338}{40}
\[c_n = \bar{b}_n.\]

\setcounter{footnote}{0}\PaperStart{77}{76. Mittelwerte bei ζ(s) auf dem Rande und außerhalb des Konvergenzgebietes.}
\PartTitle{Sechsundsiebzigstes Kapitel.}{Mittelwerte bei $\zeta(s)$ auf dem Rande und außerhalb des Konvergenzgebietes.}

\Sect{227}{§~227.\SourceMark{227}}{Die Dirichletschen Reihen $\frac{1}{\zeta(s)}$ und $\frac{\zeta(2s)}{\zeta(s)}$ für $\sigma = 1$.}{§ 227. Die Dirichletschen Reihen 1/ζ(s) und ζ(2s)/ζ(s) für σ= 1.}

Ich werde jetzt bei $\zeta(s)$ feststellen, daß alle vier Formeln am Ende des \Go{\Here-s-222}{§~222} für gewisse $\beta$, $\gamma$ gültig sind, die nicht beide $> 1$ sind; bei den beiden ersten Formeln werde ich es für $\beta \geq 1$, $\gamma \geq 1$ beweisen, \Pg{800}bei den beiden letzten für solche $\beta$, $\gamma$, welche die Bedingungen $\beta > -\frac{1}{2}$, $\gamma > -\frac{1}{2}$, $\beta + \gamma > 1$, $\beta \neq 1$, $\gamma \neq 1$ erfüllen. Bei den beiden ersten Beispielen handelt es sich noch um den Mittelwert einer Dirichletschen Reihe; aber die im vorangehenden bewiesenen Sätze sind nicht anwendbar, da man von der Geraden $\sigma = 1$ zwar weiß, daß die betreffende Reihe auf ihr konvergiert, aber nicht, ob jene Gerade die wahre Konvergenzgerade ist oder nicht. Bei den beiden letzten Beispielen wird es sich sogar teilweise um vertikale Geraden $\sigma = \beta$ und $\sigma = \gamma$ handeln, auf denen die betreffende Funktion gewiß nicht durch eine Dirichletsche Reihe dargestellt werden kann.

Es ist also zunächst die Gültigkeit der Formel
\FA{227-1}\[\lim\limits_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \frac{1}{\zeta(\beta + ti)} \frac{1}{\zeta(\gamma - ti)} dt = \frac{\zeta(\beta + \gamma)}{\zeta(2\beta + 2\gamma)} \tag{1}\]
für $\beta \geq 1$, $\gamma \geq 1$ zu beweisen.

Für $\beta > 1$, $\gamma > 1$ hatten wir das schon.

Falls nur eine der beiden Zahlen $= 1$, die andere noch $> 1$ ist, ist es leicht daraus herzuleiten. Denn es sei alsdann (ohne Beschränkung der Allgemeinheit) $\beta = 1$, $\gamma > 1$. Die Anwendung des Cauchyschen Satzes auf das Rechteck mit den Ecken $1 \pm \omega i$, $\frac{1+\gamma}{2} \pm \omega i$ ergibt
\[\begin{aligned} \int\limits_{1-\omega i}^{1+\omega i} \frac{1}{\zeta(s)} \frac{1}{\zeta(1 + \gamma - s)} ds = {} & \int\limits_{\frac{1+\gamma}{2} - \omega i}^{\frac{1+\gamma}{2} + \omega i} \frac{1}{\zeta(s)} \frac{1}{\zeta(1 + \gamma - s)} ds + \int\limits_{1-\omega i}^{\frac{1+\gamma}{2} - \omega i} \frac{1}{\zeta(s)} \frac{1}{\zeta(1 + \gamma - s)} ds \\ & + \int\limits_{\frac{1+\gamma}{2} + \omega i}^{1+\omega i} \frac{1}{\zeta(s)} \frac{1}{\zeta(1 + \gamma - s)} ds. \end{aligned}\]
Die beiden letzten Integrale haben die feste Weglänge $\frac{\gamma - 1}{2}$; auf beiden Wegen ist wegen $\sigma \geq 1$, $1 + \gamma - \sigma \geq \frac{1+\gamma}{2}$ nach \Go{\Here-s-47}{§~47} gleichmäßig
\[\begin{aligned} \frac{1}{\zeta(s)} &= O(\log^c \omega), \\ \frac{1}{\zeta(1 + \gamma - s)} &= O(1), \end{aligned}\]
also reichlich
\[\frac{1}{\zeta(s)} \frac{1}{\zeta(1 + \gamma - s)} = o(\omega);\]
\Pg{801}jene beiden Integrale sind also $o(\omega)$, und es ergibt sich
\[\int\limits_{-\omega}^{\omega} \frac{1}{\zeta(1 + ti)} \frac{1}{\zeta(\gamma - ti)} dt = \int\limits_{-\omega}^{\omega} \frac{1}{\zeta\left(\frac{1+\gamma}{2} + ti\right)} \frac{1}{\zeta\left(\frac{1+\gamma}{2} - ti\right)} dt + o(\omega);\]
da nun aber nach dem Früheren wegen der absoluten Reihenkonvergenz
\[\int\limits_{-\omega}^{\omega} \frac{1}{\zeta\left(\frac{1+\gamma}{2} + ti\right)} \frac{1}{\zeta\left(\frac{1+\gamma}{2} - ti\right)} dt = \frac{\zeta(1 + \gamma)}{\zeta(2 + 2\gamma)} 2\omega + o(\omega)\]
ist, so ist die Behauptung \FR{227-1}{(1)} bewiesen.

Es bleibt also als einzige Schwierigkeit der Fall $\beta = 1$, $\gamma = 1$ übrig, d. h. der Beweis für den

\textbf{Satz:} {\itshape Es ist
\[\begin{aligned} \lim\limits_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \frac{1}{|\zeta(1 + ti)|^2} dt &= \frac{\zeta(2)}{\zeta(4)} \\ &= \frac{\frac{\pi^2}{6}}{\frac{\pi^4}{90}} \\ &= \frac{15}{\pi^2}. \end{aligned}\]
\par}

\textbf{Beweis:} Es ist nach \Go{\Here-s-157}{§~157}
\[\begin{aligned} M(x) &= \sum\limits_{n=1}^{x} \mu(n) \\ &= O\left(\frac{x}{\log^5 x}\right) \end{aligned}\]
und nach \Go{\Here-s-158}{§~158} für alle $t$
\[\frac{1}{\zeta(1 + ti)} = \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^{1+ti}},\]
also, wenn die Abschätzung gleichmäßig für $-\omega \leq t \leq \omega$ gilt und sich auf wachsendes $\omega$ bezieht,
\[\begin{aligned} \frac{1}{\zeta(1 + ti)} &= \sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(n)}{n^{1+ti}} + \sum\limits_{n=e^{\sqrt[3]{\omega}}+1}^{\infty} \frac{M(n) - M(n-1)}{n^{1+ti}} \\ &= \sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(n)}{n^{1+ti}} + (1 + ti) \sum\limits_{n=e^{\sqrt[3]{\omega}}+1}^{\infty} M(n) \int\limits_{n}^{n+1} \frac{du}{u^{2+ti}} - \frac{M\left(e^{\sqrt[3]{\omega}}\right)}{\left(\left[e^{\sqrt[3]{\omega}}\right] + 1\right)^{1+ti}} \end{aligned}\]
\Pg{802}
\FA{227-2}\[\begin{aligned}{}&= \sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(n)}{n^{1+ti}} + O\left(\omega \sum\limits_{n=e^{\sqrt[3]{\omega}}+1}^{\infty} \frac{n}{\log^5 n} \frac{1}{n^2}\right) + O\left(\frac{e^{\sqrt[3]{\omega}}}{\left(\sqrt[3]{\omega}\right)^5 e^{\sqrt{\omega}}\Sic{41}}\right) \\ &= \sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(n)}{n^{1+ti}} + O\left(\omega \frac{1}{\log^4 \left(e^{\sqrt[3]{\omega}}\right)}\right) + O\left(\omega^{-\frac{5}{3}}\right) \\ &= \sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(n)}{n^{1+ti}} + O\left(\omega^{-\frac{1}{3}}\right). \end{aligned} \tag{2}\]
Ferner ist nach \Go{\Here-s-47}{§~47} reichlich für $-\omega \leq t \leq \omega$ gleichmäßig
\FA{227-3}\[\frac{1}{\zeta(1 + ti)} = O\left(\omega^{\frac{1}{6}}\right). \tag{3}\]

Nach der Identität
\[AB = (A - A')(B - B') + AB' + A'B - A'B'\]
ist nun
\[\begin{aligned} \frac{1}{|\zeta(1 + ti)|^2} &= \frac{1}{\zeta(1 + ti)} \frac{1}{\zeta(1 - ti)} \\ &= \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^{1+ti}} \sum\limits_{m=1}^{\infty} \frac{\mu(m)}{m^{1-ti}} \\ &= \sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(n)}{n^{1+ti}} \sum\limits_{m=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(m)}{m^{1-ti}} \\ &\quad + \frac{1}{\zeta(1 + ti)} \left(\frac{1}{\zeta(1 - ti)} - \sum\limits_{m=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(m)}{m^{1-ti}}\right) \\ &+ \left(\frac{1}{\zeta(1 + ti)} - \sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(n)}{n^{1+ti}}\right) \frac{1}{\zeta(1 - ti)} - \left(\frac{1}{\zeta(1 + ti)} - \sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(n)}{n^{1+ti}}\right) \left(\frac{1}{\zeta(1 - ti)} - \sum\limits_{m=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(m)}{m^{1-ti}}\right). \end{aligned}\]
Hieraus folgt in Verbindung mit \FR{227-2}{(2)} und \FR{227-3}{(3)} für $-\omega \leq t \leq \omega$ gleichmäßig
\[\begin{aligned} \frac{1}{|\zeta(1 + ti)|^2} &= \sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(n)}{n^{1+ti}} \sum\limits_{m=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(m)}{m^{1-ti}} + O\left(\omega^{\frac{1}{6}} \omega^{-\frac{1}{3}}\right) + O\left(\omega^{-\frac{1}{3}} \omega^{\frac{1}{6}}\right) + O\left(\omega^{-\frac{1}{3}} \omega^{-\frac{1}{3}}\right) \\ &= \sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(n)}{n^{1+ti}} \sum\limits_{m=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(m)}{m^{1-ti}} + O\left(\omega^{-\frac{1}{6}}\right) \end{aligned}\]
\Pg{803}
\[\begin{aligned}{}&=\sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}}\frac{(\mu(n))^2}{n^2}+\sum\limits_{\substack{n=1\\ {}}}^{e^{\sqrt[3]{\omega}}}\sum\limits_{\substack{m=1\\ n\gtrless m}}^{e^{\sqrt[3]{\omega}}}\frac{\mu(n)}{n^{1+ti}}\frac{\mu(m)}{m^{1-ti}}+O\left(\omega^{-\frac{1}{6}}\right)\\ &=\sum\limits_{q\leq e^{\sqrt[3]{\omega}}}\frac{1}{q^2}+\sum\limits_{\substack{n=1\\ {}}}^{e^{\sqrt[3]{\omega}}}\sum\limits_{\substack{m=1\\ n\gtrless m}}^{e^{\sqrt[3]{\omega}}}\frac{\mu(n)}{n}\frac{\mu(m)}{m}\left(\frac{m}{n}\right)^{ti}+O\left(\omega^{-\frac{1}{6}}\right),\\ \int\limits_{-\omega}^{\omega}\frac{1}{|\zeta(1+ti)|^2}\,dt&=2\omega\sum\limits_{q\leq e^{\sqrt[3]{\omega}}}\frac{1}{q^2}+\sum\limits_{\substack{n=1\\ {}}}^{e^{\sqrt[3]{\omega}}}\sum\limits_{\substack{m=1\\ n\gtrless m}}^{e^{\sqrt[3]{\omega}}}\frac{\mu(n)}{n}\frac{\mu(m)}{m}\frac{\left(\frac{m}{n}\right)^{\omega i}-\left(\frac{m}{n}\right)^{-\omega i}}{i\log\frac{m}{n}}+O\left(\omega^{\frac{5}{6}}\right),\\ \int\limits_{-\omega}^{\omega}\frac{1}{|\zeta(1+ti)|^2}\,dt-2\omega\sum\limits_{q\leq e^{\sqrt[3]{\omega}}}\frac{1}{q^2}&=O\sum\limits_{\substack{n=1\\ {}}}^{e^{\sqrt[3]{\omega}}}\sum\limits_{\substack{m=1\\ n\gtrless m}}^{e^{\sqrt[3]{\omega}}}\frac{1}{nm}\frac{1}{\left|\log\frac{m}{n}\right|}+O\left(\omega^{\frac{5}{6}}\right). \end{aligned}\]

In der Doppelsumme rechts treten wegen
\[\left|\log\frac{m}{n}\right|=\left|\log\frac{n}{m}\right|\]
$m$ und $n$ symmetrisch auf; sie ist also
\[\begin{aligned} O\sum\limits_{m=2}^{e^{\sqrt[3]{\omega}}}\frac{1}{m}\sum\limits_{n=1}^{m-1}\frac{1}{n}\frac{1}{\log\frac{m}{n}}&=O\sum\limits_{m=2}^{e^{\sqrt[3]{\omega}}}\frac{1}{m}\left(\sum\limits_{n=1}^{\frac{m}{2}}\frac{1}{n}\frac{1}{\log\frac{m}{n}}+\sum\limits_{n=\frac{m}{2}+1}^{m-1}\frac{1}{n}\frac{1}{\log\frac{m}{n}}\right)\\ &=O\sum\limits_{m=2}^{e^{\sqrt[3]{\omega}}}\frac{1}{m}\left(\frac{1}{\log 2}\sum\limits_{n=1}^{\frac{m}{2}}\frac{1}{n}+\frac{1}{\frac{m}{2}}\sum\limits_{n=\frac{m}{2}+1}^{m-1}\frac{1}{\log\frac{m}{n}}\right). \end{aligned}\]
Nun ist für wachsendes $m$
\[\sum\limits_{n=1}^{\frac{m}{2}}\frac{1}{n}=O(\log m)\]
und
\[\sum\limits_{n=\frac{m}{2}+1}^{m-1}\frac{1}{\log\frac{m}{n}}=\sum\limits_{k=1}^{m-\left[\frac{m}{2}\right]-1}\frac{1}{\log\frac{m}{m-k}}\]
\Pg{804}
\[\begin{aligned}{}&\leq\sum\limits_{k=1}^{\frac{m}{2}}\frac{1}{-\log\left(1-\frac{k}{m}\right)}\\ &\leq\sum\limits_{k=1}^{\frac{m}{2}}\frac{1}{\frac{k}{m}}\\ &=O(m\log m); \end{aligned}\]
daher ist jene Doppelsumme
\[\begin{aligned}{}&=O\sum\limits_{m=2}^{e^{\sqrt[3]{\omega}}}\frac{1}{m}\left(\log m+\frac{1}{m}\,m\log m\right)\\ &=O\sum\limits_{m=2}^{e^{\sqrt[3]{\omega}}}\frac{\log m}{m}\\ &=O\left(\log^2\left(e^{\sqrt[3]{\omega}}\right)\right)\\ &=O\left(\omega^{\frac{2}{3}}\right), \end{aligned}\]
also
\[\begin{aligned} \int\limits_{-\omega}^{\omega}\frac{1}{|\zeta(1+ti)|^2}\,dt-2\omega\sum\limits_{q\leq e^{\sqrt[3]{\omega}}}\frac{1}{q^2}&=O\left(\omega^{\frac{2}{3}}\right)+O\left(\omega^{\frac{5}{6}}\right)\\ &=o(\omega),\\ \lim\limits_{\omega=\infty}\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}\frac{1}{|\zeta(1+ti)|^2}\,dt&=\sum\limits_{q}\frac{1}{q^2}\\ &=\frac{\zeta(2)}{\zeta(4)}. \end{aligned}\]

\textbf{Satz:} {\itshape Es ist
\[\begin{aligned} \lim\limits_{\omega=\infty}\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}\left|\frac{\zeta(2+2ti)}{\zeta(1+ti)}\right|^2dt&=\zeta(2)\\ &=\frac{\pi^2}{6}. \end{aligned}\]
\par}

\textbf{Beweis:} Das folgt wörtlich ebenso, wenn $\mu(n)$ durch $\lambda(n)$ ersetzt und die Relation des \Go{\Here-s-167}{§~167}
\[\sum\limits_{n=1}^{x}\lambda(n)=O\left(\frac{x}{\log^5 x}\right)\]
benutzt wird.

\Pg{805}Natürlich ist damit analog zu dem Obigen auch für alle $\beta\geq 1$, $\gamma\geq 1$ die Gültigkeit der Relation
\[\lim\limits_{\omega=\infty}\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}\frac{\zeta(2\beta+2ti)}{\zeta(\beta+ti)}\frac{\zeta(2\gamma-2ti)}{\zeta(\gamma-ti)}\,dt=\zeta(\beta+\gamma)\]
festgestellt.

Aus jedem der beiden bewiesenen Sätze folgt, daß nicht
\[\lim\limits_{t=\infty}\frac{1}{\zeta(1+ti)}=0\]
sein kann, d. h., daß $\zeta(s)$ auf der Geraden $\sigma=1$ nicht „unendlich werden“ kann; dies schließt natürlich nicht aus, daß
\[\limsup\limits_{t=\infty}|\zeta(1+ti)|=\infty\]
ist, sondern nur, daß
\[\lim\limits_{t=\infty}|\zeta(1+ti)|=\infty\]
ist. Übrigens läßt sich dies auch direkter so einsehen: Es ist bei geraden Wegen für $\omega>0$
\[\int\limits_{1-\omega i}^{1+\omega i}\frac{1}{\zeta(s)}\,ds=\int\limits_{1-\omega i}^{2-\omega i}\frac{1}{\zeta(s)}\,ds+\int\limits_{2-\omega i}^{2+\omega i}\frac{1}{\zeta(s)}\,ds+\int\limits_{2+\omega i}^{1+\omega i}\frac{1}{\zeta(s)}\,ds.\]
Rechts ist
\[\begin{aligned} \int\limits_{2-\omega i}^{2+\omega i}\frac{1}{\zeta(s)}\,ds&=2\omega i+\int\limits_{2-\omega i}^{2+\omega i}\sum\limits_{n=2}^{\infty}\frac{\mu(n)}{n^s}\,ds\\ &=2\omega i-\sum\limits_{n=2}^{\infty}\left(\frac{\mu(n)}{n^{2+\omega i}\log n}-\frac{\mu(n)}{n^{2-\omega i}\log n}\right)\\ &=2\omega i+O(1)\\ &=2\omega i+o(\omega); \end{aligned}\]
nach \Go{\Here-s-47}{§~47} ist für $1\leq\sigma\leq 2$ gleichmäßig
\[\begin{aligned} \frac{1}{\zeta(s)}&=O(\log^c t),\\ &=o(t), \end{aligned}\]
also
\[\int\limits_{2+\omega i}^{1+\omega i}\frac{1}{\zeta(s)}\,ds=o(\omega)\]
\Pg{806}und
\[\int\limits_{1-\omega i}^{2-\omega i}\frac{1}{\zeta(s)}\,ds=o(\omega);\]
folglich ist
\[\int\limits_{1-\omega i}^{1+\omega i}\frac{1}{\zeta(s)}\,ds=2\omega i+o(\omega);\]
wäre aber
\[\lim\limits_{t=\infty}\frac{1}{\zeta(1+ti)}=0,\]
so würde im Gegensatz hierzu
\[\int\limits_{1-\omega i}^{1+\omega i}\frac{1}{\zeta(s)}\,ds=o(\omega)\]
sein.

\Sect{228}{§~228.\SourceMark{228}}{Die Mittelwerte von $\zeta(s)$ und $\zeta^{(\nu)}(s)$.}{§ 228. Die Mittelwerte von ζ(s) und ζ(ν)(s).}

\AtKey{\Here-th-2360}\textbf{Hilfssatz 1:} {\itshape Es ist für festes $\varepsilon>0$ und ganzzahlig wachsendes $m$
\[\sum\limits_{n=1}^{m-1}\frac{1}{n^{1+\varepsilon}\log\frac{m}{n}}=O(1)\]
und
\[\sum\limits_{n=m+1}^{\infty}\frac{1}{n^{1+\varepsilon}\log\frac{n}{m}}=O(1),\]
also
\[\sum\limits_{\substack{n=1\\ n\gtrless m}}^{\infty}\frac{1}{n^{1+\varepsilon}\left|\log\frac{m}{n}\right|}=O(1).\]
\par}

\textbf{Beweis:} Es ist erstens
\[\begin{aligned} \sum\limits_{n=1}^{\frac{m}{2}}\frac{1}{n^{1+\varepsilon}\log\frac{m}{n}}&\leq\frac{1}{\log 2}\sum\limits_{n=1}^{\frac{m}{2}}\frac{1}{n^{1+\varepsilon}}\\ &<\frac{1}{\log 2}\sum\limits_{n=1}^{\infty}\frac{1}{n^{1+\varepsilon}}\\ &=O(1), \end{aligned}\]
\Pg{807}zweitens
\[\begin{aligned}\sum\limits_{n=\frac{m}{2}+1}^{m-1}\frac{1}{n^{1+\varepsilon}\log\frac{m}{n}}&\leq\frac{1}{\left(\frac{m}{2}\right)^{1+\varepsilon}}\sum\limits_{n=\frac{m}{2}+1}^{m-1}\frac{1}{\log\frac{m}{n}}\\&=\frac{2^{1+\varepsilon}}{m^{1+\varepsilon}}\sum\limits_{k=1}^{m-\left[\frac{m}{2}\right]-1}\frac{1}{\log\frac{m}{m-k}}\\&\leq\frac{2^{1+\varepsilon}}{m^{1+\varepsilon}}\sum\limits_{k=1}^{\frac{m}{2}}\frac{1}{-\log\left(1-\frac{k}{m}\right)}\\&\leq\frac{2^{1+\varepsilon}}{m^{1+\varepsilon}}\sum\limits_{k=1}^{\frac{m}{2}}\frac{1}{\frac{k}{m}}\\&=O\left(\frac{1}{m^{1+\varepsilon}}\,m\log m\right)\\&=o(1)\\&=O(1),\end{aligned}\]
drittens
\[\begin{aligned}\sum\limits_{n=m+1}^{2m}\frac{1}{n^{1+\varepsilon}\log\frac{n}{m}}&\leq\frac{1}{m^{1+\varepsilon}}\sum\limits_{n=m+1}^{2m}\frac{1}{\log\frac{n}{m}}\\&=\frac{1}{m^{1+\varepsilon}}\sum\limits_{k=1}^{m}\frac{1}{\log\frac{m+k}{m}}\\&=\frac{1}{m^{1+\varepsilon}}\sum\limits_{k=1}^{m}\frac{1}{\log\left(1+\frac{k}{m}\right)},\end{aligned}\]
folglich, da für $0<u\leq 1$
\[\log(1+u)>\frac{u}{2}\]
ist,
\[\begin{aligned}\sum\limits_{n=m+1}^{2m}\frac{1}{n^{1+\varepsilon}\log\frac{n}{m}}&<\frac{2}{m^{1+\varepsilon}}\sum\limits_{k=1}^{m}\frac{1}{\frac{k}{m}}\\&=O\left(\frac{1}{m^{1+\varepsilon}}\,m\log m\right)\\&=O(1),\end{aligned}\]
\Pg{808}viertens
\[\begin{aligned}\sum\limits_{n=2m+1}^{\infty}\frac{1}{n^{1+\varepsilon}\log\frac{n}{m}}&<\frac{1}{\log 2}\sum\limits_{n=2m+1}^{\infty}\frac{1}{n^{1+\varepsilon}}\\&=O\left(\frac{1}{m^{\varepsilon}}\right)\\&=O(1).\end{aligned}\]

\AtKey{\Here-th-2362}\textbf{Hilfssatz 2:} {\itshape Es ist für $\omega\geq 1$, $z\gtrless 0$, $\beta\gtreqless 0$
\[\left|\int\limits_{-\omega}^{\omega}(\beta+ti)e^{zti}\,dt\right|<\frac{(2|\beta|+4)\omega}{|z|}.\]
\par}

\textbf{Beweis:} Es ist einerseits
\[\begin{aligned}\left|\int\limits_{-\omega}^{\omega}\beta e^{zti}\,dt\right|&=\left|\beta\,\frac{e^{z\omega i}-e^{-z\omega i}}{zi}\right|\\&\leq\frac{2|\beta|}{|z|}\\&\leq\frac{2|\beta|\omega}{|z|},\end{aligned}\]
andererseits nach dem Hilfssatz \Go{\Here-th-2296}{2} des \Go{\Here-s-223}{§~223}
\[\left|\int\limits_{-\omega}^{\omega}tie^{zti}\,dt\right|<\frac{4\omega}{|z|}.\]

Um Wiederholungen zu vermeiden, beweise ich jetzt gleich die Mittelwertformel für $\zeta^{(\nu_1)}(s)$ und $\zeta^{(\nu_2)}(s)$, welche die für $\zeta(s)$ als Spezialfall $\nu_1=\nu_2=0$ enthält. Die wesentliche Grundlage bildet der

\textbf{Satz:} {\itshape Es sei das ganze $\nu\geq 0$ fest, das positive $\beta<1$ und fest. Dann ist gleichmäßig für alle ganzzahligen $m\geq 1$
\[\lim\limits_{\omega=\infty}\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}m^{ti}\zeta^{(\nu)}(\beta+ti)\,dt=\frac{(-1)^{\nu}\log^{\nu}m}{m^{\beta}}.\]
\par}

\textbf{Beweis:} Nach \Go{\Here-s-46}{§~46} ist für $s=\beta+ti$, $\omega\geq 1$
\[\zeta(s)=\sum\limits_{n=1}^{\omega}\frac{1}{n^s}+\frac{1}{s-1}\frac{1}{[\omega]^{s-1}}-s\sum\limits_{n=\omega}^{\infty}\int\limits_{n}^{n+1}\frac{u-n}{u^{s+1}}\,du\]
\Pg{809}und allgemeiner
\[\begin{gathered}\zeta^{(\nu)}(s)=\sum\limits_{n=1}^{\omega}\frac{(-1)^{\nu}\log^{\nu}n}{n^s}+\frac{d^{\nu}}{ds^{\nu}}\left(\frac{1}{s-1}\frac{1}{[\omega]^{s-1}}\right)\\-\nu(-1)^{\nu-1}\sum\limits_{n=\omega}^{\infty}\int\limits_{n}^{n+1}\frac{(u-n)\log^{\nu-1}u}{u^{s+1}}\,du-s(-1)^{\nu}\sum\limits_{n=\omega}^{\infty}\int\limits_{n}^{n+1}\frac{(u-n)\log^{\nu}u}{u^{s+1}}\,du.\end{gathered}\]

Es ist offenbar bei wachsendem $\omega$ für $-\omega\leq t\leq\omega$ gleichmäßig
\[\begin{aligned}\frac{d^{\nu}}{ds^{\nu}}\left(\frac{1}{s-1}\frac{1}{[\omega]^{s-1}}\right)&=\frac{(-1)^{\nu}\nu!}{(s-1)^{\nu+1}}\frac{1}{[\omega]^{s-1}}+\cdots+\frac{1}{s-1}\frac{(-1)^{\nu}\log^{\nu}[\omega]}{[\omega]^{s-1}}\\&=O\left(\frac{1}{1+|t|}\frac{\log^{\nu}\omega}{\omega^{\beta-1}}\right),\end{aligned}\]
also auch obendrein gleichmäßig in Bezug auf $m$
\[m^{ti}\frac{d^{\nu}}{ds^{\nu}}\left(\frac{1}{s-1}\frac{1}{[\omega]^{s-1}}\right)=O\left(\frac{1}{1+|t|}\frac{\log^{\nu}\omega}{\omega^{\beta-1}}\right),\]
folglich gleichmäßig in Bezug auf $m$ für wachsendes $\omega$
\[\begin{aligned}\int\limits_{-\omega}^{\omega}m^{ti}\frac{d^{\nu}}{ds^{\nu}}\left(\frac{1}{s-1}\frac{1}{[\omega]^{s-1}}\right)dt&=O\left(\omega^{1-\beta}\log^{\nu}\omega\int\limits_{-\omega}^{\omega}\frac{dt}{1+|t|}\right)\\&=O(\omega^{1-\beta}\log^{\nu+1}\omega)\\&=o(\omega).\end{aligned}\]

Ferner ist bei wachsendem $\omega$ gleichmäßig für $-\omega\leq t\leq\omega$ (sogar für alle $t$)
\[\begin{aligned}(-\nu)(-1)^{\nu-1}\sum\limits_{\nu=\omega}^{\infty}\int\limits_{n}^{n+1}\frac{(u-n)\Sic{42}\log^{\nu-1}u}{u^{s+1}}\,du&=O\sum\limits_{\nu=\omega}^{\infty}\int\limits_{n}^{n+1}\frac{\log^{\nu-1}u}{u^{\beta+1}}\,du\\&=O\int\limits_{[\omega]}^{\infty}\frac{\log^{\nu-1}u}{u^{\beta+1}}\,du\\&=O(\omega^{-\beta}\log^{\nu-1}\omega),\end{aligned}\]
folglich gleichmäßig in Bezug auf $m$ für wachsendes $\omega$
\[\begin{aligned}\int\limits_{-\omega}^{\omega}m^{ti}(-\nu)(-1)^{\nu-1}\sum\limits_{n=\omega}^{\infty}\int\limits_{n}^{n+1}\frac{(u-n)\log^{\nu-1}u}{u^{s+1}}\,du\,dt&=O(\omega^{1-\beta}\log^{\nu-1}\omega)\\&=o(\omega).\end{aligned}\]

\Pg{810}Der Satz wird also bewiesen sein, wenn gleichmäßig in Bezug auf $m$
\FA{228-1}\[\left\{\begin{gathered}\int\limits_{-\omega}^{\omega}m^{ti}\left(\sum\limits_{n=1}^{\omega}\frac{(-1)^{\nu}\log^{\nu}n}{n^{\beta+ti}}-(\beta+ti)(-1)^{\nu}\sum\limits_{n=\omega}^{\infty}\int\limits_{n}^{n+1}\frac{(u-n)\log^{\nu}u}{u^{\beta+1+ti}}\,du\right)dt\\-\frac{(-1)^{\nu}\log^{\nu}m}{m^{\beta}}2\omega=o(\omega)\end{gathered}\right.\tag{1}\]
gezeigt ist.

Die linke Seite dieser Behauptung \FR{228-1}{(1)} läßt sich wegen der gleichmäßigen Konvergenz der Reihe auf dem (endlichen) Integrationswege auch so schreiben:
\FA{228-2}\[\left\{\begin{gathered}\sum\limits_{\substack{n=1\\n\gtrless m}}^{\omega}\frac{(-1)^{\nu}\log^{\nu}n}{n^{\beta}}\int\limits_{-\omega}^{\omega}\left(\frac{m}{n}\right)^{ti}dt\\-(-1)^{\nu}\sum\limits_{n=\omega}^{\infty}\int\limits_{n}^{n+1}\frac{(u-n)\log^{\nu}u}{u^{\beta+1}}\int\limits_{-\omega}^{\omega}(\beta+ti)\left(\frac{m}{u}\right)^{ti}dt\,du-E(m,\omega)\frac{(-1)^{\nu}\log^{\nu}m}{m^{\beta}}2\omega,\end{gathered}\right.\tag{2}\]
wo $E(m,\omega)$ für $m\leq\omega$ die Zahl 0, für $m>\omega$ die Zahl 1 bezeichnet.

Hierin ist der absolute Betrag der ersten Summe
\[\left|\sum\limits_{\substack{n=1\\n\gtrless m}}^{\omega}\frac{(-1)^{\nu}\log^{\nu}n}{n^{\beta}}\frac{e^{\frac{m}{n}\omega i}-e^{-\frac{m}{n}\omega i}}{i\log\frac{m}{n}}\Sic{43}\right|\leq\sum\limits_{\substack{n=1\\n\gtrless m}}^{\omega}\frac{\log^{\nu}n}{n^{\beta}}\frac{2}{\left|\log\frac{m}{n}\right|},\]
also für jedes konstante $\varepsilon>0$ gleichmäßig in Bezug auf $m$
\[\begin{aligned}{}&=O\left(\log^{\nu}\omega\sum\limits_{\substack{n=1\\n\gtrless m}}^{\omega}\frac{n^{1-\beta+\varepsilon}}{n^{1+\varepsilon}}\frac{1}{\left|\log\frac{m}{n}\right|}\right)\\&=O\left(\omega^{1-\beta+\varepsilon}\log^{\nu}\omega\sum\limits_{\substack{n=1\\n\gtrless m}}^{\omega}\frac{1}{n^{1+\varepsilon}\left|\log\frac{m}{n}\right|}\right)\\&=O\left(\omega^{1-\beta+\varepsilon}\log^{\nu}\omega\sum\limits_{\substack{n=1\\n\gtrless m}}^{\infty}\frac{1}{n^{1+\varepsilon}\left|\log\frac{m}{n}\right|}\right),\end{aligned}\]
folglich nach dem Hilfssatz \Go{\Here-th-2360}{1} gleichmäßig in Bezug auf $m$
\[\begin{aligned}{}&=O(\omega^{1-\beta+\varepsilon}\log^{\nu}\omega)\\&=O(\omega^{1-\beta+2\varepsilon}),\end{aligned}\]
\Pg{811}d. h., da $\varepsilon$ hierin irgend eine positive Konstante war,
\[= o(\omega).\]

Die besonders zu behandelnden etwaigen\footnote{D. h. für $m \geq [\omega] + 1$ treten beide auf, für $m = [\omega]$ das eine, für $m < [\omega]$ keins.} Glieder $n = m - 1$ und $n = m$ der zweiten Summe in \FR{228-2}{(2)} sind jedes absolut genommen
\[\begin{aligned}{}&\leq \int\limits_{n}^{n+1} \frac{\log^{\nu} u}{u^{\beta+1}} 2\omega(\beta + \omega)\,du \\ &= O\left(\frac{\log^{\nu} \omega}{\omega^{\beta+1}} \omega^2\right) \\ &= O(\omega^{1-\beta} \log^{\nu} \omega) \\ &= o(\omega). \end{aligned}\]

Für die übrig bleibende Summe ergibt sich, wenn $\omega \geq 1$ ist, unter Anwendung des Hilfssatzes \Go{\Here-th-2362}{2}
\[\left| \sum\limits_{\substack{n=\omega \\ n \gtrless m-1 \\ n \gtrless m}}^{\infty} \int\limits_{n}^{n+1} \frac{(u-n)\log^{\nu} u}{u^{\beta+1}} \int\limits_{-\omega}^{\omega} (\beta + ti)\left(\frac{m}{u}\right)^{ti} dt\,du \right| < \sum\limits_{\substack{n=\omega \\ n \gtrless m-1 \\ n \gtrless m}}^{\infty} \int\limits_{n}^{n+1} \frac{\log^{\nu} u}{u^{\beta+1}} \frac{(2\beta+4)\omega}{\left|\log\frac{m}{u}\right|}\,du;\]
dies ist nach Annahme irgend einer positiven Konstanten $\varepsilon$, die überdies $< \frac{\beta}{2}$ sei, gleichmäßig in Bezug auf $m$
\FA{228-3}\[\begin{aligned}{}&= O\left(\omega \sum\limits_{\substack{n=\omega \\ n \gtrless m-1 \\ n \gtrless m}}^{\infty} \int\limits_{n}^{n+1} \frac{1}{u^{\beta+1-\varepsilon}} \frac{du}{\left|\log\frac{m}{u}\right|}\right) \\ &= O\left(\omega \frac{1}{[\omega]^{\beta-2\varepsilon}} \sum\limits_{\substack{n=\omega \\ n \gtrless m-1 \\ n \gtrless m}}^{\infty} \int\limits_{n}^{n+1} \frac{1}{u^{1+\varepsilon}} \frac{du}{\left|\log\frac{m}{u}\right|}\right) \\ &= O\left(\omega^{1-\beta+2\varepsilon} \sum\limits_{\substack{n=1 \\ n \gtrless m-1 \\ n \gtrless m}}^{\infty} \int\limits_{n}^{n+1} \frac{du}{u^{1+\varepsilon}\left|\log\frac{m}{u}\right|}\right) \\ &= O\left(\omega^{1-\beta+2\varepsilon} \left(\int\limits_{1}^{m-1} \frac{du}{u^{1+\varepsilon}\log\frac{m}{u}} + \int\limits_{m+1}^{\infty} \frac{du}{u^{1+\varepsilon}\log\frac{u}{m}}\right)\right), \end{aligned} \tag{3}\]
\Pg{812}wo im Falle $m = 1$ das erste Integral durch $0$ zu ersetzen ist. Der Hilfssatz \Go{\Here-th-2291}{1} des \Go{\Here-s-223}{§~223} lautet für den vorliegenden Spezialtypus $\lambda_n = \log n$
\[\int\limits_{0}^{\log(m-1)} \frac{e^{-u\varepsilon}}{\log m - u}\,du + \int\limits_{\log(m+1)}^{\infty} \frac{e^{-u\varepsilon}}{u - \log m}\,du = O(1),\]
wo sich die Abschätzung auf wachsendes ganzzahliges $m$ bezieht, also
\[\begin{gathered} \int\limits_{1}^{m-1} \frac{u^{-\varepsilon}}{\log m - \log u} \frac{du}{u} + \int\limits_{m+1}^{\infty} \frac{u^{-\varepsilon}}{\log u - \log m} \frac{du}{u} = O(1), \\ \int\limits_{1}^{m-1} \frac{du}{u^{1+\varepsilon}\log\frac{m}{u}} + \int\limits_{m+1}^{\infty} \frac{du}{u^{1+\varepsilon}\log\frac{u}{m}} = O(1). \end{gathered}\]
Die rechte Seite von \FR{228-3}{(3)} ist daher gleichmäßig in Bezug auf $m$
\[\begin{aligned}{}&= O(\omega^{1-\beta+2\varepsilon}) \\ &= o(\omega). \end{aligned}\]

Der absolute Betrag des letzten Gliedes in \FR{228-2}{(2)} ist mit Rücksicht auf die Erklärung von $E(m, \omega)$ jedenfalls gleichmäßig in Bezug auf $m$
\[\begin{aligned}{}&= O\left(\frac{\log^{\nu} \omega}{\omega^{\beta}} \omega\right) \\ &= O(\omega^{1-\beta} \log^{\nu} \omega) \\ &= o(\omega). \end{aligned}\]

Der Ausdruck \FR{228-2}{(2)} ist also gleichmäßig $o(\omega)$, und der Satz ist bewiesen.

Aus diesem Satz ergibt sich (wörtlich so, wie in \Go{\Here-s-224}{§~224} der Satz \Go{\Here-th-2316}{36} aus dem Satz \Go{\Here-th-2307}{35} geschlossen wurde) die

\textbf{Folgerung:} {\itshape Wenn $0 < \beta < 1$ ist und die Reihe
\[g(s) = \sum\limits_{n=1}^{\infty} \frac{c_n}{n^s}\]
für $\sigma = \gamma$ absolut konvergiert, so ist
\[\lim\limits_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \zeta^{(\nu)}(\beta + ti) g(\gamma - ti)\,dt = \sum\limits_{n=1}^{\infty} \frac{(-1)^{\nu} c_n \log^{\nu} n}{n^{\beta+\gamma}}.\]
\par}

\Pg{813}Insbesondere ist also für ganzzahlige $\nu_1 \geq 0$, $\nu_2 \geq 0$ und $0 < \beta < 1$, $\gamma > 1$
\[\begin{aligned} \lim\limits_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \zeta^{(\nu_1)}(\beta + ti) \zeta^{(\nu_2)}(\gamma - ti)\,dt &= \sum\limits_{n=1}^{\infty} \frac{(-1)^{\nu_1+\nu_2} \log^{\nu_1+\nu_2} n}{n^{\beta+\gamma}} \\ &= \zeta^{(\nu_1+\nu_2)}(\beta + \gamma). \end{aligned}\]

Der folgenden Verallgemeinerung dieser Formel muß eine Abschätzung der Zetafunktion vorangeschickt werden, die an sich von hohem Interesse ist und übrigens später\footnote{Vgl. \Go{\Here-s-240}{§~240}.} noch verschärft werden wird. Einstweilen genügt reichlich der

\textbf{Satz:} {\itshape Es bezeichne $\tau(\sigma)$ folgende stetige, mit wachsendem $\sigma$ niemals zunehmende Funktion:
\[\tau(\sigma) \left\{ \begin{array}{lll} = \frac{1}{2} - \sigma & \text{für} & \sigma \leq 0, \\ = \frac{1}{2} & \text{für} & 0 \leq \sigma \leq \frac{1}{2}, \\ = 1 - \sigma & \text{für} & \frac{1}{2} \leq \sigma \leq 1, \\ = 0 & \text{für} & 1 \leq \sigma. \end{array} \right.\]
Es sei $\varepsilon > 0$ und fest, $\eta < 0$ und fest, $\nu$ ganzzahlig, $\geq 0$ und fest. Dann ist für $\sigma \geq \eta$ gleichmäßig
\[\zeta^{(\nu)}(s) = O(t^{\tau(\sigma)+\varepsilon}).\]
\par}

Der Satz sagt also aus, daß für $\sigma \geq \eta$, $t \geq 1$ der Quotient
\[\frac{|\zeta^{(\nu)}(s)|}{t^{\tau(\sigma)+\varepsilon}}\]
unterhalb einer festen Schranke gelegen ist. Natürlich folgt aus seiner Richtigkeit im Falle $\eta < 0$ dasselbe a fortiori im Falle $\eta \geq 0$.

\textbf{Beweis:} Für $\sigma \geq 1$ ist nach \Go{\Here-s-46}{§~46} gleichmäßig
\FA{228-4}\[\begin{aligned} \zeta(s) &= O(\log t) \\ &= O(t^{\varepsilon}) \\ &= O(t^{\tau(\sigma)+\varepsilon}). \end{aligned} \tag{4}\]

Für $\frac{1}{2} \leq \sigma \leq 1$, $t \geq 1$ ist nach \Go{\Here-s-46}{§~46}
\[\zeta(s) = \sum\limits_{n=1}^{t+1} \frac{1}{n^s} + \frac{1}{s-1} \frac{1}{([t]+1)^{s-1}} - s \sum\limits_{n=t+1}^{\infty} \int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}},\]
\Pg{814}
\[\begin{aligned} |\zeta(s)| &< \sum\limits_{n=1}^{t+1} \frac{1}{n^{\sigma}} + \frac{1}{t} \frac{1}{([t]+1)^{\sigma-1}} + (1+t) \sum\limits_{n=t+1}^{\infty} \int\limits_{n}^{n+1} \frac{du}{u^{\sigma+1}} \\ &< \sum\limits_{n=1}^{t+1} \frac{n^{1-\sigma}}{n} + \frac{1}{t}(t+1)^{1-\sigma} + 2t \int\limits_{t}^{\infty} \frac{du}{u^{\sigma+1}} \\ &\leq (t+1)^{1-\sigma} \sum\limits_{n=1}^{t+1} \frac{1}{n} + \frac{1}{t}(t+1)^{1-\sigma} + 2t \frac{1}{\sigma t^{\sigma}}; \end{aligned}\]
also ist für $\frac{1}{2} \leq \sigma \leq 1$ gleichmäßig
\FA{228-5}\[\begin{aligned} \zeta(s) &= O(t^{1-\sigma} \log t) + O(t^{-\sigma}) + O(t^{1-\sigma}) \\ &= O(t^{1-\sigma} \log t) \\ &= O(t^{1-\sigma+\varepsilon}) \\ &= O(t^{\tau(\sigma)+\varepsilon}). \end{aligned} \tag{5}\]

Andererseits war in \Go{\Here-s-218}{§~218} festgestellt, daß für $\frac{1}{2} \leq \sigma \leq 1 - \eta$ gleichmäßig
\FA{228-6}\[\Gamma(\sigma + ti) = O\left(e^{-\frac{\pi}{2}t} t^{\sigma-\frac{1}{2}}\right) \tag{6}\]
ist. Man konstatiert ferner für $\frac{1}{2} \leq \sigma \leq 1 - \eta$ gleichmäßig
\FA{228-7}\[\begin{aligned} \cos\left(\frac{\pi}{2}(\sigma + ti)\right) &= \frac{1}{2}\left(e^{-\frac{\pi}{2}t+\frac{\pi}{2}\sigma i} + e^{\frac{\pi}{2}t-\frac{\pi}{2}\sigma i}\right) \\ &= O\left(e^{\frac{\pi}{2}t}\right). \end{aligned} \tag{7}\]

Wegen der Funktionalgleichung
\[\zeta(1 - \sigma - ti) = \frac{2}{(2\pi)^{\sigma+ti}} \Gamma(\sigma + ti) \cos\left(\frac{\pi}{2}(\sigma + ti)\right) \zeta(\sigma + ti)\]
ist nach \FR{228-6}{(6)} und \FR{228-7}{(7)} für $\frac{1}{2} \leq \sigma \leq 1 - \eta$ gleichmäßig
\[\begin{aligned} |\zeta(1 - \sigma + ti)| &= |\zeta(1 - \sigma - ti)| \\ &= |\zeta(\sigma + ti)|\, O(1)\, O\left(e^{-\frac{\pi}{2}t} t^{\sigma-\frac{1}{2}}\right) O\left(e^{\frac{\pi}{2}t}\right) \\ &= |\zeta(\sigma + ti)|\, O\left(t^{\sigma-\frac{1}{2}}\right), \end{aligned}\]
d. h., $1 - \sigma$ statt $\sigma$ geschrieben, für $\eta \leq \sigma \leq \frac{1}{2}$ gleichmäßig
\FA{228-8}\[|\zeta(\sigma + ti)| = |\zeta(1 - \sigma + ti)|\, O\left(t^{\frac{1}{2}-\sigma}\right). \tag{8}\]

\Pg{815}\FR{228-8}{(8)} liefert für $0 \leq \sigma \leq \frac{1}{2}$ nach \FR{228-5}{(5)} gleichmäßig
\FA{228-9}\[\begin{aligned} \zeta(s) &= O\left(t^{\tau(1-\sigma)+\varepsilon+\frac{1}{2}-\sigma}\right) \\ &= O\left(t^{\sigma+\varepsilon+\frac{1}{2}-\sigma}\right) \\ &= O\left(t^{\frac{1}{2}+\varepsilon}\right) \\ &= O(t^{\tau(\sigma)+\varepsilon}) \end{aligned} \tag{9}\]
und für $\eta \leq \sigma \leq 0$ gleichmäßig
\FA{228-10}\[\begin{aligned} \zeta(s) &= O\left(t^{\tau(1-\sigma)+\varepsilon+\frac{1}{2}-\sigma}\right) \\ &= O\left(t^{\frac{1}{2}-\sigma+\varepsilon}\right) \\ &= O(t^{\tau(\sigma)+\varepsilon}). \end{aligned} \tag{10}\]

Mit \FR{228-4}{(4)}, \FR{228-5}{(5)}, \FR{228-9}{(9)} und \FR{228-10}{(10)} ist die Behauptung
\[\zeta^{(\nu)}(s) = O(t^{\tau(\sigma)+\varepsilon})\]
(gleichmäßig für $\sigma \geq \eta$) zunächst im Falle $\nu = 0$ bewiesen. Daraus folgt sie aber leicht allgemein. Denn, wenn ein $\nu \geq 1$ gegeben ist, ist für $\sigma \geq \eta - \varepsilon$ nach dem schon Bewiesenen gleichmäßig
\[\zeta(s) = O(t^{\tau(\sigma)+\varepsilon});\]
für $\sigma \geq \eta$, $t > \varepsilon$ haben alle Punkte des Kreises um $\sigma + ti$ mit dem Radius $\varepsilon$ ihre Abszisse $\sigma \geq \eta$\Sic{44}, und der Kreis enthält nicht den Pol 1; daher ist $\varepsilon^{\nu}|\zeta^{(\nu)}(\sigma + ti)|$ höchstens gleich dem Maximum von $|\zeta(s)|$ auf diesem Kreise; dieses ist, da jeder Kreispunkt seine Ordinate $\leq t + \varepsilon$ und seine Abszisse $\geq \sigma - \varepsilon$ hat, in der Halbebene $\sigma \geq \eta$ gleichmäßig
\[O((t + \varepsilon)^{\tau(\sigma-\varepsilon)+\varepsilon});\]
wegen der offenbar überall erfüllten Ungleichung
\[\tau(\sigma - \varepsilon) \leq \tau(\sigma) + \varepsilon\]
ist also gleichmäßig für $\sigma \geq \eta$
\[\begin{aligned} \zeta^{(\nu)}(\sigma + ti) &= O((t + \varepsilon)^{\tau(\sigma)+2\varepsilon}) \\ &= O((2t)^{\tau(\sigma)+2\varepsilon}) \\ &= O(2^{\tau(\sigma)+2\varepsilon} t^{\tau(\sigma)+2\varepsilon}) \\ &= O(t^{\tau(\sigma)+2\varepsilon}). \end{aligned}\]
Für $\sigma \geq \eta$ ist also gleichmäßig
\[\zeta^{(\nu)}(s) = O(t^{\tau(\sigma)+2\varepsilon}),\]
\Pg{816}d. h. gleichmäßig
\[\zeta^{(\nu)}(s) = O(t^{\tau(\sigma)+\varepsilon}),\]
wie behauptet.

Nun folgt endlich der

\textbf{Satz:} {\itshape Wenn
\[\begin{aligned} \beta &> -\frac{1}{2}, \\ \gamma &> -\frac{1}{2}, \\ \beta + \gamma &> 1, \\ \beta &\gtrless 1, \\ \gamma &\gtrless 1 \end{aligned}\]
ist, so ist
\[\lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \zeta^{(\nu_1)}(\beta + ti)\zeta^{(\nu_2)}(\gamma - ti)dt = \zeta^{(\nu_1+\nu_2)}(\beta + \gamma).\]
\par}

\textbf{Beweis:} Da dies für $\beta > 1$, $\gamma > 1$ nichts Neues ist, darf $\gamma < 1$ angenommen werden. Es werde $\gamma'$ so gewählt, daß
\[\beta + \gamma - 1 < \gamma' < \beta + \gamma\]
und zugleich
\[1 < \gamma'\]
ist; es werde
\[\beta' = \beta + \gamma - \gamma'\]
gesetzt; dann ist
\[\begin{gathered} \gamma < \gamma', \\ \beta' < \beta, \\ 0 < \beta' < 1, \end{gathered}\]
also nach dem vorangehenden
\[\begin{aligned} \lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \zeta^{(\nu_1)}(\beta' + ti)\zeta^{(\nu_2)}(\gamma' - ti)dt &= \zeta^{(\nu_1+\nu_2)}(\beta' + \gamma') \\ &= \zeta^{(\nu_1+\nu_2)}(\beta + \gamma). \end{aligned}\]
Der Satz ist also bewiesen, wenn es gelingt, den Nachweis von
\[\int\limits_{-\omega}^{\omega} \zeta^{(\nu_1)}(\beta + ti)\zeta^{(\nu_2)}(\gamma - ti)dt = \int\limits_{-\omega}^{\omega} \zeta^{(\nu_1)}(\beta' + ti)\zeta^{(\nu_2)}(\gamma' - ti)dt + o(\omega),\]
d. h. von
\FA{228-11}\[\int\limits_{\beta-\omega i}^{\beta+\omega i} \zeta^{(\nu_1)}(s)\zeta^{(\nu_2)}(\beta + \gamma - s)ds - \int\limits_{\beta'-\omega i}^{\beta'+\omega i} \zeta^{(\nu_1)}(s)\zeta^{(\nu_2)}(\beta + \gamma - s)ds = o(\omega) \tag{11}\]
\Pg{817}zu führen. Die Anwendung des Cauchyschen Satzes auf das Rechteck mit den Ecken $\beta \pm \omega i$, $\beta' \pm \omega i$ ergibt für die linke Seite von \FR{228-11}{(11)} die Summe der beiden über die horizontalen Strecken erstreckten Integrale plus einer Konstanten, nämlich der Summe der etwaigen Residuen in den Polen 1 oder\footnote{Der Pol $\beta + \gamma - 1$ gehört gewiß wegen
\[\beta' < \beta + \gamma - 1 < \beta\]
dem Gebiete an, der Pol 1 nur im Falle
\[\beta > 1.\]
Beide Pole können auch zusammenfallen.} $\beta + \gamma - 1$. Da jene horizontalen Wege die von $\omega$ unabhängige Länge $\beta - \beta'$ haben, so ist alles bewiesen, wenn auf ihnen gleichmäßig
\FA{228-12}\[\zeta^{(\nu_1)}(s)\zeta^{(\nu_2)}(\beta + \gamma - s) = o(\omega) \tag{12}\]
gezeigt werden kann.

Nun ist nach dem über die Zetafunktion Bewiesenen für $s = \sigma \pm \omega i$ bei gegebenem $\varepsilon > 0$ gleichmäßig im Intervall $\beta' \leq \sigma \leq \beta$
\[\zeta^{(\nu_1)}(s)\zeta^{(\nu_2)}(\beta + \gamma - s) = O(\omega^{\tau(\sigma)+\tau(\beta+\gamma-\sigma)+\varepsilon}).\]

Es ist erstens für $0 \leq \sigma \leq \frac{1}{2}$ (weil $\frac{1}{2} < \beta + \gamma - \sigma$ ist)
\FA{228-13}\[\begin{aligned} \tau(\sigma) + \tau(\beta + \gamma - \sigma) &\leq \frac{1}{2} + \text{Max. }(1 - \beta - \gamma + \sigma, 0) \\ &\leq \frac{1}{2} + \text{Max. }(\frac{3}{2} - \beta - \gamma, 0) \\ &= \text{Max. }(2 - \beta - \gamma, \frac{1}{2}), \end{aligned} \tag{13}\]
zweitens für $\frac{1}{2} \leq \sigma \leq 1$, soweit dabei $0 \leq \beta + \gamma - \sigma \leq \frac{1}{2}$ ist\footnote{Was nur für $\beta + \gamma \leq \frac{3}{2}$ vorkommt.},
\FA{228-14}\[\begin{aligned} \tau(\sigma) + \tau(\beta + \gamma - \sigma) &\leq 1 - \sigma + \frac{1}{2} \\ &= \frac{3}{2} - \sigma \\ &\leq \frac{3}{2} - (\beta + \gamma - \frac{1}{2}) \\ &= 2 - \beta - \gamma, \end{aligned} \tag{14}\]
soweit aber dabei $\frac{1}{2} \leq \beta + \gamma - \sigma$ ist,
\FA{228-15}\[\begin{aligned} \tau(\sigma) + \tau(\beta + \gamma - \sigma) &\leq 1 - \sigma + \text{Max. }(1 - \beta - \gamma + \sigma, 0) \\ &= \text{Max. }(2 - \beta - \gamma, 1 - \sigma) \\ &\leq \text{Max. }(2 - \beta - \gamma, \frac{1}{2}), \end{aligned} \tag{15}\]
drittens, was nur im Falle $\beta > 1$ in Betracht kommt, für $1 \leq \sigma \leq \beta$ (weil jedenfalls $\beta + \gamma - \sigma \geq \gamma$ ist)
\FA{228-16}\[\begin{aligned} \tau(\sigma) + \tau(\beta + \gamma - \sigma) &= \tau(\beta + \gamma - \sigma) \\ &\leq \tau(\gamma). \end{aligned} \tag{16}\]

\Pg{818}Nun ist jede der konstanten rechten Seiten von \FR{228-13}{(13)}, \FR{228-14}{(14)}, \FR{228-15}{(15)} und \FR{228-16}{(16)} kleiner als 1; dies ist bei \FR{228-13}{(13)}, \FR{228-14}{(14)} und \FR{228-15}{(15)} eine Folge der Annahme
\[\beta + \gamma > 1,\]
bei \FR{228-16}{(16)} eine Folge der Annahme
\[\gamma > -\frac{1}{2}.\]

Daher ist ein positives $\varepsilon$ so wählbar, daß gleichmäßig für $\beta' \leq \sigma \leq \beta$
\[\tau(\sigma) + \tau(\beta + \gamma - \sigma) + \varepsilon\]
unterhalb einer Zahl $< 1$ liegt. Damit ist \FR{228-12}{(12)}, also der Satz bewiesen.

Für $\beta = 1$ oder $\gamma = 1$ kann er gewiß nicht zutreffen, da das Integral
\[\int\limits_{-\omega}^{\omega} \zeta^{(\nu_1)}(\beta + ti)\zeta^{(\nu_2)}(\gamma - ti)dt\]
alsdann sinnlos ist. Immerhin läßt sich der Satz auch in einer Form aussprechen, bei der das Verbot $\beta = 1$ und $\gamma = 1$ aufgehoben ist und sonst die Voraussetzungen unverändert bleiben, nämlich, wenn
\[\zeta(s) - \frac{1}{s-1} = Z(s)\]
gesetzt wird, in der Form
\FA{228-17}\[\lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} Z^{(\nu_1)}(\beta + ti)Z^{(\nu_2)}(\gamma - ti)dt = \zeta^{(\nu_1+\nu_2)}(\beta + \gamma). \tag{17}\]
In der Tat unterscheidet sich $Z^{(\nu)}(s)$ von $\zeta^{(\nu)}(s)$ um das Zusatzglied
\[-\frac{(-1)^{\nu}\nu!}{(s-1)^{\nu+1}},\]
welches für festes $\sigma > 0$ und wachsendes $|t|$ jedenfalls
\[\begin{aligned}{}&= O\left(\frac{1}{|t|^{\nu+1}}\right) \\ &= O\left(\frac{1}{|t|}\right) \end{aligned}\]
ist, so daß für wachsendes $|t|$ wegen $\beta > -\frac{1}{2}$, $\gamma > -\frac{1}{2}$ bei passend wählbarem positivem $\vartheta < 1$ \Pg{819}
\[\begin{aligned} Z^{(\nu_1)}(\beta+ti)\,Z^{(\nu_2)}(\gamma-ti) &= \left(\zeta^{(\nu_1)}(\beta+ti)+O\left(\frac{1}{|t|}\right)\right)\left(\zeta^{(\nu_2)}(\gamma-ti)+O\left(\frac{1}{|t|}\right)\right) \\ &= \zeta^{(\nu_1)}(\beta+ti)\,\zeta^{(\nu_2)}(\gamma-ti)+O(|t|^{\vartheta})\,O\left(\frac{1}{|t|}\right)+O\left(\frac{1}{|t|^2}\right) \\ &= \zeta^{(\nu_1)}(\beta+ti)\,\zeta^{(\nu_2)}(\gamma-ti)+O(|t|^{\vartheta-1}) \end{aligned}\]
ist und dies Zusatzglied mit Rücksicht auf
\[\begin{aligned} \int\limits_{-\omega}^{\omega} O(|t|^{\vartheta-1})\,dt &= O(\omega^{\vartheta}) \\ &= o(\omega) \end{aligned}\]
nicht stört. Es ergibt sich eben \FR{228-17}{(17)} aus der alten Formel mit $\zeta(s)$ zuerst für $\beta>1$, $\gamma>1$ und $0<\beta<1$, $\gamma>1$ (und natürlich auch für alle anderen damaligen Wertepaare); hieraus ergibt sich weiter \FR{228-17}{(17)} durch die nunmehr erlaubte Anwendung des Cauchyschen Satzes im Sinne des letzten Beweises unter den Voraussetzungen des vorigen Satzes ohne das Verbot $\beta=1$, $\gamma=1$.

\OpenPart{part-25}{\Pg{820}Fünfundzwanzigster Teil.}{Darstellung der endlichen Koeffizientensumme einer Dirichletschen Reihe.}{Fünfundzwanzigster Teil. Darstellung der endlichen Koeffizientensumme einer Dirichletschen Reihe}

\setcounter{footnote}{0}\PaperStart{78}{77. Abschätzung der Dirichletschen Reihen.}
\PartTitle{Siebenundsiebzigstes Kapitel.}{Abschätzung der Dirichletschen Reihen.}

\Sect{229}{§~229.\SourceMark{229}}{Eine vertikale Gerade.}{§ 229. Eine vertikale Gerade.}

Es seien jetzt die $\lambda_n$ wieder ganz beliebig, also nur verschieden, monoton ins Unendliche wachsend und nicht etwa der Einschränkung des \Go{\Here-s-223}{§~223} unterworfen.

Das Ziel dieses fünfundzwanzigsten Teils ist, für jede Dirichletsche Reihe
\[f(s)=\sum\limits_{n=1}^{\infty}a_n e^{-\lambda_n s}\]
den Nachweis zu führen, daß bei Integration längs einer im Innern des Konvergenzbereiches gelegenen vertikalen Geraden $\sigma=\gamma$, wo $\gamma>0$ ist,
\[\lim_{\omega=\infty}\int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{xs}}{s}f(s)\,ds=2\pi i\sideset{}{'}\sum\limits_{\lambda_n\leq x}a_n\]
ist, wo $\sideset{}{'}\sum$ bezeichnet, daß im Falle
\[x=\lambda_{n_0}\]
(d. h., wenn $x$ ein $\lambda$ ist) das letzte Glied $a_{n_0}$ den Faktor $\frac{1}{2}$ erhält.

Dies wird, nachdem im Kapitel 77 Hilfsbetrachtungen vorangeschickt sind, im Kapitel 78 bei Reihen mit absolutem Konvergenzbereich in diesem absoluten Konvergenzbereich genau so gelingen wie der entsprechende Nachweis früher beim Typus
\[\lambda_n=\log n\]
im \Go{\Here-s-86}{§~86}. Für Reihen mit absolutem Konvergenzbereich wird alsdann, auch noch im Kapitel 78, der Übergang zum Streifen bedingter Konvergenz leicht möglich sein.

\Pg{821}Der Beweis der Behauptung für den allgemeinen Fall der Reihen ohne absoluten Konvergenzbereich\footnote{D. h. für Reihen, bei denen nicht bekannt ist, ob sie einen absoluten Konvergenzbereich besitzen.} im Kapitel 79 wird schwieriger sein. Zwar ist darin der leichtere Fall des Kapitels 78 enthalten; aber es ist doch von Interesse, die direktere Behandlung dieses Falles mitzuteilen.

In diesem \Go{\Here-s-229}{§~229} handelt es sich um den

\AtKey{\Here-th-2404}\textbf{Satz 43:} {\itshape Es sei
\[f(s)=\sum\limits_{n=1}^{\infty}a_n e^{-\lambda_n s}\]
für $\sigma>\beta$ konvergent. Dann ist für festes $\varepsilon>0$
\[f(\beta+\varepsilon+ti)=o(t).\]
\par}

Nur unter der Annahme der Existenz eines absoluten Konvergenzgebietes war dies schon durch Satz \Go{\Here-th-2300}{33} bewiesen.

\textbf{Beweis:} Es werde
\[\sum\limits_{n=1}^{m}a_n e^{-\lambda_n\left(\beta+\frac{\varepsilon}{2}\right)}=S(m)\]
gesetzt; dann ist für alle ganzen $m\geq 1$
\[|S(m)|<c.\]
Nun ist, wenn für $x\geq\lambda_1$ die Zahl $y$ durch
\[\lambda_y\leq x<\lambda_{y+1}\]
bestimmt ist,
\[\begin{aligned}{}&f(\beta+\varepsilon+ti)=\sum\limits_{n=1}^{y}a_n e^{-\lambda_n(\beta+\varepsilon+ti)}+\sum\limits_{n=y+1}^{\infty}(S(n)-S(n-1))\,e^{-\lambda_n\left(\frac{\varepsilon}{2}+ti\right)} \\ &=\sum\limits_{n=1}^{y}a_n e^{-\lambda_n(\beta+\varepsilon+ti)}+\left(\frac{\varepsilon}{2}+ti\right)\sum\limits_{n=y+1}^{\infty}S(n)\int\limits_{\lambda_n}^{\lambda_{n+1}}e^{-u\left(\frac{\varepsilon}{2}+ti\right)}\,du-S(y)e^{-\lambda_{y+1}\left(\frac{\varepsilon}{2}+ti\right)}, \\ &|f(\beta+\varepsilon+ti)|\leq\sum\limits_{n=1}^{y}|a_n|\,e^{-\lambda_n(\beta+\varepsilon)}+\sqrt{\frac{\varepsilon^2}{4}+t^2}\;c\sum\limits_{n=y+1}^{\infty}\int\limits_{\lambda_n}^{\lambda_{n+1}}e^{-\frac{\varepsilon}{2}u}\,du+c\,e^{-\lambda_{y+1}\frac{\varepsilon}{2}}, \end{aligned}\]
folglich wegen
\[a_n=O(e^{\lambda_n(\beta+\varepsilon)}),\]
wenn über $x$ als ins Unendliche wachsende Funktion von $t$ die Verfügung vorbehalten bleibt, \Pg{822}
\[\begin{aligned} f(\beta+\varepsilon+ti)&=O\sum\limits_{n=1}^{y}1+O\left(t\int\limits_{\lambda_{y+1}}^{\infty}e^{-\frac{\varepsilon}{2}u}\,du\right)+O\left(e^{-\frac{\varepsilon}{2}x}\right) \\ &=O(y)+O\left(t\int\limits_{x}^{\infty}e^{-\frac{\varepsilon}{2}u}\,du\right)+O\left(e^{-\frac{\varepsilon}{2}x}\right) \\ &=O(y)+O\left(te^{-\frac{\varepsilon}{2}x}\right). \end{aligned}\]
$x=x(t)$ sei so gewählt, daß erstens die Anzahl der $\lambda_n\leq x$
\[y=y(x)=o(t)\]
und zweitens
\[\lim_{t=\infty}x=\infty\]
ist, was natürlich möglich ist; dadurch ergibt sich die Behauptung
\[f(\beta+\varepsilon+ti)=o(t).\]

\Sect{230}{§~230.\SourceMark{230}}{Ein Streifen und eine Halbebene.}{§ 230. Ein Streifen und eine Halbebene.}

\AtKey{\Here-th-2408}\textbf{Satz 44:} {\itshape Es sei
\[f(s)=\sum\limits_{n=1}^{\infty}a_n e^{-\lambda_n s}\]
für $\sigma>\beta$ konvergent. Dann ist für festes $\varepsilon>0$ und festes $\eta>\beta+\varepsilon$ gleichmäßig im Streifen $\beta+\varepsilon\leq\sigma\leq\eta$
\[f(\sigma+ti)=o(t);\]
d. h. der Quotient
\[\frac{|f(\sigma+ti)|}{t}\]
ist für alle jene $\sigma$ kleiner als $\delta$, wenn nur
\[t\geq t_0=t_0(\delta)\]
ist.\par}

\textbf{Beweis:} $x=x(t)$ habe die Bedeutung des \Go{\Here-s-229}{vorigen Paragraphen}, desgleichen $S(m)$ und $y=y(x)$. Dann ist für $\sigma\geq\beta+\varepsilon$
\FA{230-1}\[\left\{\begin{aligned} f(\sigma+ti)=&\sum\limits_{n=1}^{y}a_n e^{-\lambda_n(\sigma+ti)}+\left(\sigma-\beta-\frac{\varepsilon}{2}+ti\right)\sum\limits_{n=y+1}^{\infty}S(n)\int\limits_{\lambda_n}^{\lambda_{n+1}}e^{-u\left(\sigma-\beta-\frac{\varepsilon}{2}+ti\right)}\,du \\ &-S(y)e^{-\lambda_{y+1}\left(\sigma-\beta-\frac{\varepsilon}{2}+ti\right)}. \end{aligned}\right. \tag{1}\]

\Pg{823}Hierin ist
\[\left|\sum\limits_{n=1}^{y} a_n e^{-\lambda_n(\sigma+ti)}\right| \leq \sum\limits_{n=1}^{y} |a_n| e^{-\lambda_n\sigma};\]
für die höchstens in endlicher Anzahl vorhandenen negativen $\lambda_n$ ist im Intervall $\beta+\varepsilon \leq \sigma \leq \eta$
\[|a_n| e^{-\lambda_n\sigma} \leq |a_n| e^{-\lambda_n\eta};\]
für die $\lambda_n \geq 0$ ist im Intervall $\beta+\varepsilon \leq \sigma \leq \eta$
\[|a_n| e^{-\lambda_n\sigma} \leq |a_n| e^{-\lambda_n(\beta+\varepsilon)};\]
daher ist für $\beta+\varepsilon \leq \sigma \leq \eta$
\[\begin{aligned} \sum\limits_{n=1}^{y} a_n e^{\lambda_n(\sigma+ti)}\Sic{45} &= O\sum\limits_{n=1}^{y} 1 \\ &= O(y) \\ &= o(t). \end{aligned}\]

Ferner ist, da für alle hinreichend großen $t$
\[x > 0\]
ist, das zweite Glied rechts in \FR{230-1}{(1)}
\[\begin{aligned} \left(\sigma-\beta+\frac{\varepsilon}{2}+ti\right)\Sic{46}\sum\limits_{n=y+1}^{\infty} S(n)\int\limits_{\lambda_n}^{\lambda_{n+1}} e^{-u\left(\sigma-\beta-\frac{\varepsilon}{2}+ti\right)}\,du &= O\left(t\sum\limits_{n=y+1}^{\infty}\int\limits_{\lambda_n}^{\lambda_{n+1}} e^{-\frac{\varepsilon}{2}u}\,du\right) \\ &= O\left(t\int\limits_{\lambda_{y+1}}^{\infty} e^{-\frac{\varepsilon}{2}u}\,du\right) \\ &= O\left(t\int\limits_{x}^{\infty} e^{-\frac{\varepsilon}{2}u}\,du\right) \\ &= O\left(te^{-\frac{\varepsilon}{2}x}\right) \end{aligned}\]
und das dritte Glied rechts in \FR{230-1}{(1)}
\[\begin{aligned} -S(y)e^{-\lambda_{y+1}\left(\sigma-\beta-\frac{\varepsilon}{2}+ti\right)} &= O\left(e^{-\lambda_{y+1}\frac{\varepsilon}{2}}\right) \\ &= O\left(e^{-\frac{\varepsilon}{2}x}\right). \end{aligned}\]

Es kommt also heraus:
\[\begin{aligned} f(\sigma+ti) &= o(t)+O\left(te^{-\frac{\varepsilon}{2}x}\right)+O\left(e^{-\frac{\varepsilon}{2}x}\right) \\ &= o(t)+o(t)+o(t) \\ &= o(t). \end{aligned}\]

\AtKey{\Here-th-2413}\Pg{824}\textbf{Satz 45:} {\itshape Falls $\lambda_1 \geq 0$ ist\footnote{Sonst natürlich nicht.}, ist sogar für alle $\sigma \geq \beta+\varepsilon$ gleichmäßig
\[f(\sigma+ti) = o(t).\]
\par}

Das $\eta$ ist also weggefallen.

\textbf{Beweis:} Bei der Behandlung des ersten Gliedes auf der rechten Seite von \FR{230-1}{(1)} ist hier durchweg
\[\left|a_n e^{-\lambda_n(\sigma+ti)}\right| < |a_n| e^{-\lambda_n(\beta+\varepsilon)},\]
also jenes Glied für $\sigma \geq \beta+\varepsilon$
\[O(y) = o(t).\]

Beim zweiten Glied schließe ich jetzt, wenn das positive $t$ gleich so groß angenommen wird, daß $x > 0$ ist, so:
\[\begin{aligned} \left|\left(\sigma-\beta-\frac{\varepsilon}{2}+ti\right)\sum\limits_{n=y+1}^{\infty} S(n)\int\limits_{\lambda_n}^{\lambda_{n+1}} e^{-u\left(\sigma-\beta-\frac{\varepsilon}{2}+ti\right)}\,du\right| &\leq \left|\sigma-\beta-\frac{\varepsilon}{2}+ti\right| c\sum\limits_{n=y+1}^{\infty}\int\limits_{\lambda_n}^{\lambda_{n+1}} e^{-u\left(\sigma-\beta-\frac{\varepsilon}{2}\right)}\,du \\ &< c\left|\sigma-\beta-\frac{\varepsilon}{2}+ti\right|\int\limits_{x}^{\infty} e^{-u\left(\sigma-\beta-\frac{\varepsilon}{2}\right)}\,du \\ &= c\left|\sigma-\beta-\frac{\varepsilon}{2}+ti\right|\frac{e^{-x\left(\sigma-\beta-\frac{\varepsilon}{2}\right)}}{\sigma-\beta-\frac{\varepsilon}{2}} \\ &\leq c\,\frac{\left|\sigma-\beta-\frac{\varepsilon}{2}+ti\right|}{\sigma-\beta-\frac{\varepsilon}{2}}\,e^{-\frac{\varepsilon}{2}x} \\ &\leq c\,\frac{\sigma-\beta-\frac{\varepsilon}{2}+t}{\sigma-\beta-\frac{\varepsilon}{2}}\,e^{-\frac{\varepsilon}{2}x} \\ &= c\left(1+\frac{t}{\sigma-\beta-\frac{\varepsilon}{2}}\right)e^{-\frac{\varepsilon}{2}x} \\ &\leq c\left(1+\frac{t}{\frac{\varepsilon}{2}}\right)e^{-\frac{\varepsilon}{2}x} \\ &= o(t). \end{aligned}\]

\Pg{825}Das dritte Glied ist wie oben
\[\begin{aligned} O\left(e^{-\lambda_{y+1}\frac{\varepsilon}{2}}\right) &= O\left(e^{-\frac{\varepsilon}{2}x}\right) \\ &= o(t). \end{aligned}\]

Damit ist bewiesen:
\[\begin{aligned} f(\sigma+ti) &= o(t)+o(t)+o(t) \\ &= o(t). \end{aligned}\]

Für Reihen mit absolutem Konvergenzbereich gilt genauer der Satz \Go{\Here-th-2300}{33}, bei dessen Beweis ja keine einschränkende Annahme über die $\lambda_n$ benutzt wurde. Zu den Reihen mit absolutem Konvergenzbereich gehören, wie schon mehrfach bemerkt wurde, alle Reihen mit Konvergenzbereich, falls bei der betreffenden $\lambda_n$-Folge
\[\limsup\limits_{n=\infty}\frac{\log n}{\lambda_n} < \infty\]
ist.

\setcounter{footnote}{0}\PaperStart{79}{78. Die Darstellung der Koeffizientensumme für Reihen mit absolutem Konvergenzbereich.}
\PartTitle{Achtundsiebzigstes Kapitel.}{Die Darstellung der Koeffizientensumme für Reihen mit absolutem Konvergenzbereich.}

\Sect{231}{§~231.\SourceMark{231}}{Die vertikale Gerade im absoluten Konvergenzbereich.}{§ 231. Die vertikale Gerade im absoluten Konvergenzbereich.}

\AtKey{\Here-th-2422}\textbf{Satz 46:} {\itshape Wenn
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\]
für $\sigma = \gamma$, wo $\gamma > 0$ ist, absolut konvergiert\footnote{$\sigma = \gamma$ darf auch die Grenzgerade absoluter Konvergenz sein, wenn nur dort absolute Konvergenz stattfindet.}, so ist für jedes reelle $x$
\[\lim\limits_{\omega=\infty}\int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{xs}}{s}f(s)\,ds = 2\pi i\sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n.\]
\par}

\textbf{Beweis:} Nach \Go{\Here-s-86}{§~86} ist, $\omega > 0$ angenommen, für $z > 0$
\[\left|\int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{zs}}{s}\,ds-2\pi i\right| \leq \frac{2}{\omega}\,\frac{e^{z\gamma}}{z},\]
\Pg{826}für $z = 0$
\[\left|\int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{zs}}{s}\,ds-\pi i\right| \leq \frac{2}{\omega}\gamma,\]
für $z < 0$
\[\left|\int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{zs}}{s}\,ds\right| \leq \frac{2}{\omega}\,\frac{e^{z\gamma}}{-z}.\]

Aus
\[\begin{aligned} \int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{xs}}{s}f(s)\,ds &= \int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{xs}}{s}\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\,ds \\ &= \sum\limits_{n=1}^{\infty} a_n\int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{(x-\lambda_n)s}}{s}\,ds \end{aligned}\]
folgt
\[\int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{xs}}{s}f(s)\,ds-2\pi i\sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n = \sum\limits_{n=1}^{\infty} a_n\left(\int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{(x-\lambda_n)s}}{s}\,ds-\varepsilon_n\pi i\right),\]
wo
\[\varepsilon_n = 2,\quad 1,\quad 0\]
für
\[\lambda_n < x, = x, > x\]
ist, folglich
\FA{231-1}\[\left|\int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{xs}}{s}f(s)\,ds-2\pi i\sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n\right| \leq \frac{2}{\omega}\sum\limits_{\lambda_n < x}|a_n|\frac{e^{(x-\lambda_n)\gamma}}{x-\lambda_n}+\frac{2}{\omega}\gamma\sum\limits_{\lambda_n = x}|a_n|+\frac{2}{\omega}\sum\limits_{\lambda_n > x}|a_n|\frac{e^{(x-\lambda_n)\gamma}}{\lambda_n-x}, \tag{1}\]
wo die mittlere Summe 0 bedeutet, falls kein $\lambda_n = x$ ist; die letzte Summe ist wirklich konvergent, da
\[\sum\limits_{n=1}^{\infty}|a_n| e^{-\lambda_n\gamma}\]
nach Voraussetzung konvergiert. Da die rechte Seite von \FR{231-1}{(1)} für $\omega = \infty$ den Limes 0 hat, ist der Satz bewiesen.

\Sect{232}{§~232.\SourceMark{232}}{Übergang zu einer anderen vertikalen Geraden im Konvergenzbereich.}{§ 232. Übergang zu einer anderen vertikalen Geraden im Konvergenzbereich.}

\AtKey{\Here-th-2426}\textbf{Satz 47:} {\itshape Es möge die Reihe
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\]
\Pg{827}einen absoluten Konvergenzbereich besitzen; es sei $\gamma > 0$ und die Gerade $\sigma = \gamma$ im Innern des Konvergenzbereiches gelegen, d. h. $\gamma$ größer als die Konvergenzabszisse; dann ist
\[\lim\limits_{\omega=\infty} \int\limits_{\gamma-\omega i}^{\gamma+\omega i} \frac{e^{xs}}{s} f(s)\, ds = 2\pi i \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n.\]
\par}

\textbf{Beweis:} Es sei $\gamma'$ so gewählt, daß für $\sigma = \gamma'$ die Reihe $f(s)$ absolut konvergiert. Dann ist nach Satz \Go{\Here-th-2422}{46}
\[2\pi i \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n = \lim\limits_{\omega=\infty} \int\limits_{\gamma'-\omega i}^{\gamma'+\omega i} \frac{e^{xs}}{s} f(s)\, ds.\]

Die Anwendung des Cauchyschen Satzes auf das Rechteck mit den Ecken $\gamma \pm \omega i$, $\gamma' \pm \omega i$ gibt
\[\int\limits_{\gamma-\omega i}^{\gamma+\omega i} \frac{e^{xs}}{s} f(s)\, ds = \int\limits_{\gamma-\omega i}^{\gamma'-\omega i} \frac{e^{xs}}{s} f(s)\, ds + \int\limits_{\gamma'-\omega i}^{\gamma'+\omega i} \frac{e^{xs}}{s} f(s)\, ds + \int\limits_{\gamma'+\omega i}^{\gamma+\omega i} \frac{e^{xs}}{s} f(s)\, ds.\]

Nach Satz \Go{\Here-th-2408}{44}, aber auch schon nach Satz \Go{\Here-th-2300}{33} ist im ersten und dritten Integral gleichmäßig
\[f(s) = o(\omega),\]
also gleichmäßig (bei festem $x$ natürlich)
\[\frac{e^{xs}}{s} f(s) = o(1);\]
diese Integrale mit fester Weglänge sind also $o(1)$; daher ist
\[\begin{aligned} \lim\limits_{\omega=\infty} \int\limits_{\gamma-\omega i}^{\gamma+\omega i} \frac{e^{xs}}{s} f(s)\, ds &= \lim\limits_{\omega=\infty} \int\limits_{\gamma'-\omega i}^{\gamma'+\omega i} \frac{e^{xs}}{s} f(s)\, ds \\ &= 2\pi i \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n. \end{aligned}\]

\setcounter{footnote}{0}\PaperStart{80}{79. Die Darstellung der Koeffizientensumme für allgemeine Dirichletsche Reihen.}
\PartTitle{\Pg{828}Neunundsiebzigstes Kapitel.}{Die Darstellung der Koeffizientensumme für allgemeine Dirichletsche Reihen.}

\Sect{233}{§~233.\SourceMark{233}}{Die Darstellung.}{§ 233. Die Darstellung.}

\AtKey{\Here-th-2432}\textbf{Satz 48:} {\itshape Wenn die Gerade $\sigma = \gamma$, wo $\gamma > 0$ ist, im Innern des Konvergenzbereiches von
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\]
liegt, ist
\[\lim\limits_{\omega=\infty} \int\limits_{\gamma-\omega i}^{\gamma+\omega i} \frac{e^{xs}}{s} f(s)\, ds = 2\pi i \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n.\]
\par}

\textbf{Beweis:} Ohne Beschränkung der Allgemeinheit kann
\[x < \lambda_1\]
angenommen werden, da es sonst nur nötig ist, vorn endlich viele Glieder der Reihe abzutrennen und aus
\[\int\limits_{\gamma-\omega i}^{\gamma+\omega i} \frac{e^{xs}}{s} f(s)\, ds = \int\limits_{\gamma-\omega i}^{\gamma+\omega i} \frac{e^{xs}}{s} \left( \sum\limits_{\lambda_n \leq x} a_n e^{-\lambda_n s} + \sum\limits_{\lambda_n > x} a_n e^{-\lambda_n s} \right) ds\]
die Behauptung zu erschließen.

Es sei also
\[x < \lambda_1;\]
dann lautet die Behauptung:
\[\lim\limits_{\omega=\infty} \int\limits_{\gamma-\omega i}^{\gamma+\omega i} \frac{1}{s} \sum\limits_{n=1}^{\infty} a_n e^{(x-\lambda_n)s}\, ds = 0.\]

Noch einfacher lautet die Behauptung, wenn
\[x - \lambda_n = \nu_n\Sic{47}\]
gesetzt wird: Falls die Dirichletsche Reihe
\[g(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\nu_n s},\]
\Pg{829}wo $\nu_1 > 0$ ist, für $\sigma = \gamma$, wo $\gamma > 0$ ist, und darüber links hinaus konvergiert, ist
\FA{233-1}\[\lim\limits_{\omega=\infty} \int\limits_{\gamma-\omega i}^{\gamma+\omega i} \frac{g(s)}{s}\, ds = 0. \tag{1}\]

Das Bisherige waren oberflächliche Transformationen; in dieser Behauptung \FR{233-1}{(1)} liegt der Kern des Satzes.

Nach dem Cauchyschen Satz ist, wenn $\omega > 0$ und $z > \gamma$ angenommen wird,
\[\int\limits_{\gamma-\omega i}^{\gamma+\omega i} \frac{g(s)}{s}\, ds = \int\limits_{\gamma-\omega i}^{z-\omega i} \frac{g(s)}{s}\, ds + \int\limits_{z-\omega i}^{z+\omega i} \frac{g(s)}{s}\, ds + \int\limits_{z+\omega i}^{\gamma+\omega i} \frac{g(s)}{s}\, ds.\]

Ich werde zunächst beweisen, daß für $z = \infty$ das zweite Integral rechts den Limes $0$ hat, während die beiden anderen gegen endliche Grenzwerte konvergieren.

Es ist,
\[\sum\limits_{n=1}^{m} a_n e^{-\nu_n \gamma} = S(m)\]
gesetzt, für $\sigma > \gamma$
\[\begin{aligned} g(s) &= \sum\limits_{n=1}^{\infty} (S(n) - S(n-1)) e^{-\nu_n(s-\gamma)} \\ &= \sum\limits_{n=1}^{\infty} S(n) \left( e^{-\nu_n(s-\gamma)} - e^{-\nu_{n+1}(s-\gamma)} \right) \\ &= (s-\gamma) \sum\limits_{n=1}^{\infty} S(n) \int\limits_{\nu_n}^{\nu_{n+1}} e^{-u(s-\gamma)}\, du, \end{aligned}\]
also wegen
\[|S(n)| < c\]
\FA{233-2}\[\begin{aligned} |g(s)| &< c\,|s-\gamma| \sum\limits_{n=1}^{\infty} \int\limits_{\nu_n}^{\nu_{n+1}} e^{-u(\sigma-\gamma)}\, du \\ &= c\,|s-\gamma| \int\limits_{\nu_1}^{\infty} e^{-u(\sigma-\gamma)}\, du \\ &= c\, \frac{|s-\gamma|}{\sigma-\gamma}\, e^{-\nu_1(\sigma-\gamma)}. \end{aligned} \tag{2}\]

\Pg{830}Auf der Strecke $(z - \omega i \cdots z + \omega i)$ ist daher
\[\left| \frac{g(s)}{s} \right| < \frac{1}{z}\, c\, \frac{z-\gamma+\omega}{z-\gamma}\, e^{-\nu_1(z-\gamma)},\]
was vom Punkte $s$ auf der Strecke unabhängig ist und wegen $\nu_1 > 0$ für $z = \infty$ gegen Null konvergiert. Daher ist
\[\lim\limits_{z=\infty} \int\limits_{z-\omega i}^{z+\omega i} \frac{g(s)}{s}\, ds = 0.\]

Auf den Geraden $t = \omega$ und $t = -\omega$ ist nach \FR{233-2}{(2)} für $\sigma > \gamma$
\[\left| \frac{g(s)}{s} \right| < c\, \frac{1}{\sigma}\, \frac{\sigma-\gamma+\omega}{\sigma-\gamma}\, e^{-\nu_1(\sigma-\gamma)},\]
was wegen $\nu_1 > 0$ bis $\sigma = \infty$ integriert werden kann.

Daher ist
\[\int\limits_{\gamma-\omega i}^{\gamma+\omega i} \frac{g(s)}{s}\, ds = \int\limits_{\gamma-\omega i}^{\infty-\omega i} \frac{g(s)}{s}\, ds - \int\limits_{\gamma+\omega i}^{\infty+\omega i} \frac{g(s)}{s}\, ds.\]

Nun behaupte ich, daß jedes der beiden Integrale rechts für $\omega = \infty$ den Grenzwert $0$ hat. Es ist auf beiden Integrationswegen für $\sigma > \gamma$ infolge \FR{233-2}{(2)}
\[\begin{aligned} \left| \frac{g(s)}{s} \right| &< c \left| \frac{s-\gamma}{s} \right| \frac{1}{\sigma-\gamma}\, e^{-\nu_1(\sigma-\gamma)} \\ &< c\, \frac{|s|+\gamma}{|s|}\, \frac{1}{\sigma-\gamma}\, e^{-\nu_1(\sigma-\gamma)} \\ &< c\, \frac{|s|+|s|}{|s|}\, \frac{1}{\sigma-\gamma}\, e^{-\nu_1(\sigma-\gamma)} \\ &= 2c\, \frac{1}{\sigma-\gamma}\, e^{-\nu_1(\sigma-\gamma)}; \end{aligned}\]
die Integrale sind daher für $\omega > 0$ gleichmäßig konvergent. Daher ist nur nötig, für festes $\eta > \gamma$ zu beweisen, daß
\[\lim\limits_{\omega=\infty} \int\limits_{\gamma \pm \omega i}^{\eta \pm \omega i} \frac{g(s)}{s}\, ds = 0\]
ist. Das ist aber eine unmittelbare Folge des Satzes \Go{\Here-th-2408}{44}, nach welchem gleichmäßig\Sic{48} $s = \sigma \pm \omega i$, $\gamma \leq \sigma \leq \eta$
\[g(s) = o(\omega),\]
\Pg{831}also
\[\begin{aligned} \left|\frac{g(s)}{s}\right| &\leq \frac{|g(s)|}{\omega} \\ &= o(1) \end{aligned}\]
ist. Damit ist der Satz \Go{\Here-th-2432}{48} bewiesen.

Es ist der Vollständigkeit wegen erwünscht, festzustellen, ob im Falle $\gamma < 0$, wenn $\sigma = \gamma$ gleichfalls dem Innern des Konvergenzgebietes $\sigma > \alpha$ von $f(s)$ angehört, der Grenzwert
\[\lim_{\omega = \infty} \int\limits_{\gamma - \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s} f(s)\, ds\]
auch existiert. Die Antwort gibt der

\AtKey{\Here-th-2445}\textbf{Satz 49:} Für $\alpha < \gamma < 0$ \emph{ist}
\[\lim_{\omega = \infty} \int\limits_{\gamma - \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s} f(s)\, ds = 2\pi i \left( \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n - f(0) \right).\]

\textbf{Beweis:} Wenn $\gamma' > 0$ gewählt wird, ist nach dem Cauchyschen Satz, falls das Verhalten des Integranden im Punkte $s = 0$ berücksichtigt wird,
\[\int\limits_{\gamma - \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s} f(s)\, ds = -2\pi i f(0) + \int\limits_{\gamma - \omega i}^{\gamma' - \omega i} \frac{e^{xs}}{s} f(s)\, ds + \int\limits_{\gamma' - \omega i}^{\gamma' + \omega i} \frac{e^{xs}}{s} f(s)\, ds + \int\limits_{\gamma' + \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s} f(s)\, ds.\]
Auf den beiden horizontalen Seiten dieses Rechtecks ist nach Satz \Go{\Here-th-2408}{44} gleichmäßig
\[\begin{aligned} f(s) &= o(\omega), \\ \frac{e^{xs} f(s)}{s} &= o(1); \end{aligned}\]
das erste und dritte Integral rechts haben also für $\omega = \infty$ den Limes $0$, das zweite nach Satz \Go{\Here-th-2432}{48} den Limes
\[2\pi i \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n,\]
womit der Satz \Go{\Here-th-2445}{49} bewiesen ist.

Natürlich läßt sich in den Sätzen \Go{\Here-th-2432}{48} und \Go{\Here-th-2445}{49} der bevorzugte Punkt $0$ überallhin verlegen; falls
\[s_0 = u + vi\]
irgend eine komplexe Zahl ist und
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\]
\Pg{832}für $\sigma = \gamma$ und darüber links hinaus konvergiert, wo
\[\gamma \gtrless u\]
ist, so ist offenbar, wenn
\[s = s' + s_0\]
gesetzt wird,
\[\begin{aligned} \int\limits_{\gamma - \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s - s_0} f(s)\, ds &= \int\limits_{\gamma - u - (\omega + v) i}^{\gamma - u + (\omega - v) i} \frac{e^{x(s' + s_0)}}{s'} f(s' + s_0)\, ds' \\ &= e^{x s_0} \int\limits_{\gamma - u - (\omega + v) i}^{\gamma - u + (\omega - v) i} \frac{e^{xs'}}{s'} f(s' + s_0)\, ds', \end{aligned}\]
wo
\[f(s' + s_0) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s_0} e^{-\lambda_n s'}\]
eine Dirichletsche Reihe mit der Variablen $s'$ ist, bei der $\gamma - u$ rechts von ihrer Konvergenzabszisse liegt. Daher ist nach den Sätzen \Go{\Here-th-2432}{48} und \Go{\Here-th-2445}{49}
\[\lim_{\omega = \infty} \int\limits_{\gamma - u - \omega i}^{\gamma - u + \omega i} \frac{e^{xs'}}{s'} f(s' + s_0)\, ds' \left\{ \begin{aligned}{}&= 2\pi i \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n e^{-\lambda_n s_0} & &\text{für } \gamma > u, \\ &= 2\pi i \left( \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n e^{-\lambda_n s_0} - f(s_0) \right) & &\text{für } \gamma < u, \end{aligned} \right.\]
also
\[\lim_{\omega = \infty} \int\limits_{\gamma - u - (\omega + v) i}^{\gamma - u + (\omega + v) i} \frac{e^{xs'}}{s'} f(s' + s_0)\, ds' \left\{ \begin{aligned}{}&= 2\pi i \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n e^{-\lambda_n s_0} & &\text{für } \gamma > u, \\ &= 2\pi i \left( \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n e^{-\lambda_n s_0} - f(s_0) \right) & &\text{für } \gamma < u. \end{aligned} \right.\]
Nun ist offenbar
\[\lim_{\omega = \infty} \int\limits_{\gamma - u + (\omega - v) i}^{\gamma - u + (\omega + v) i} \frac{e^{xs'}}{s'} f(s' + s_0)\, ds' = 0,\]
da der Weg die feste Länge $2|v|$ hat und auf ihm der Integrand für wachsendes $\omega$ gleichmäßig
\[o(1)\]
ist. Daher erhalten wir den

\AtKey{\Here-th-2448}\textbf{Satz 50:} {\itshape Es ist
\[\lim_{\omega = \infty} \int\limits_{\gamma - \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s - s_0} f(s)\, ds \left\{ \begin{aligned}{}&= 2\pi i \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n e^{(x - \lambda_n) s_0} & &\text{für } \gamma > \Re(s_0), \\ &= 2\pi i \left( \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n e^{(x - \lambda_n) s_0} - e^{x s_0} f(s_0) \right) & &\text{für } \gamma < \Re(s_0), \end{aligned} \right.\]
falls die Dirichletsche Reihe $f(s)$ über die Gerade $\sigma = \gamma$ hinaus konvergiert.\par}

\Sect{234}{\Pg{833}§~234.\SourceMark{234}}{Beweis der Nichtumkehrbarkeit.}{§ 234. Beweis der Nichtumkehrbarkeit.}

Satz \Go{\Here-th-2432}{48} gab eine notwendige Bedingung dafür an, daß eine analytische Funktion für $\sigma > \varepsilon$, wo $\varepsilon \geq 0$ ist, in eine Dirichletsche Reihe
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\]
entwickelt werden kann. Es mußte für jedes reelle $x$ und jedes $\gamma > \varepsilon$ das Integral
\[\int\limits_{\gamma - \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s} f(s)\, ds\]
für $\omega = \infty$ gegen einen Grenzwert $J(x, \gamma)$ konvergieren, welcher die folgenden Eigenschaften besitzt:

1) $J(x, \gamma)$ ist von $\gamma$ unabhängig.

2) $J(x, \gamma) = J(x)$ ist konstant für
\[\lambda_n < x < \lambda_{n+1} \qquad (n = 1, 2, \cdots).\]

3) $J(x, \gamma) = J(x)$ ist Null für
\[x < \lambda_1.\]

4) $J(x, \gamma) = J(x)$ hat an den Stellen $\lambda_n$ den Wert
\[\lim_{\delta = +0} \frac{J(\lambda_n - \delta) + J(\lambda_n + \delta)}{2} = \frac{1}{2} ( \lim_{\delta = +0} J(\lambda_n - \delta) + \lim_{\delta = +0} J(\lambda_n + \delta)).\]

\AtKey{\Here-th-2455}\textbf{Satz 51:} {\itshape Wenn eine Funktion $f(s)$ so beschaffen ist, daß der Grenzwert
\[\lim_{\omega = \infty} \int\limits_{\gamma - \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s} f(s)\, ds = J(x, \gamma)\]
für $\gamma > \varepsilon$, wo $\varepsilon \geq 0$ ist, existiert und die vier genannten Eigenschaften erfüllt, so ist $f(s)$ nicht notwendig für $\sigma > \varepsilon$ von der Gestalt
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}.\]
\par}

\textbf{Beweis:} Eine solche Behauptung braucht nur durch ein Beispiel bewiesen zu werden. Ich werde zwei verschiedene Beispiele angeben. Das erste ist aus der Theorie der Zetafunktion geschöpft und läßt sich durch Benutzung der zufällig dort vorhandenen Funktional\Pg{834}gleichung sehr kurz darstellen. Das zweite ist künstlich konstruiert, elementarer, aber länger. Bei beiden Beispielen wird $f(s)$ wirklich in einer Halbebene als Dirichletsche Reihe darstellbar sein; nur ist die Konvergenzabszisse größer als $\varepsilon$.

1. Es sei
\[\begin{aligned} f(s) &= (1 - 2^{2-s})\, \zeta(s - 1), \\ \varepsilon &= \frac{3}{4}. \end{aligned}\]
Für $\sigma > 1$, aber nicht für $\sigma > \frac{3}{4}$ ist
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{(-1)^{n+1} n}{n^s}\]
konvergent; nach dem Eindeutigkeitssatz ist also $f(s)$ durch überhaupt keine für $\sigma > \frac{3}{4}$ konvergente Dirichletsche Reihe
\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\]
darstellbar. Ich behaupte, daß $J(x, \gamma)$ trotzdem seine vier Eigenschaften hat. Für $\gamma > 1$ ist das nach dem allgemeinen Satz \Go{\Here-th-2432}{48} klar; es ist also hinreichend, zu beweisen, daß für
\[\begin{gathered} \frac{3}{4} < \gamma < 2 \\ J(x, \gamma) = J(x, 2) \end{gathered}\]
ist, d. h., daß bei festem $\gamma$ in jenem Intervall, festem $x$ und wachsendem $\omega$
\[\int\limits_{\gamma - \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s} f(s)\, ds = \int\limits_{2 - \omega i}^{2 + \omega i} \frac{e^{xs}}{s} f(s)\, ds + o(1)\]
ist. Da nach dem Cauchyschen Satz
\[\int\limits_{\gamma - \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s} f(s)\, ds = \int\limits_{2 - \omega i}^{2 + \omega i} \frac{e^{xs}}{s} f(s)\, ds + \int\limits_{\gamma - \omega i}^{2 - \omega i} \frac{e^{xs}}{s} f(s)\, ds + \int\limits_{2 + \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s} f(s)\, ds\]
ist, so reicht es hin, für die zwei letzten Integrale festzustellen, daß auf dem Wege gleichmäßig
\[\frac{e^{xs}}{s} f(s) = o(1)\]
ist; es reicht also hin, dort gleichmäßig
\[f(s) = o(\omega)\]
zu beweisen.

\Pg{835}Nun war in \Go{\Here-s-228}{§~228} festgestellt, daß für $-\frac{1}{4} \leq \sigma \leq 1$ gleichmäßig
\[\zeta(\sigma + \omega i) = o(\omega)\]
ist; daher ist dort gleichmäßig
\[\begin{aligned} (1 - 2^{1-\sigma-\omega i})\zeta(\sigma + \omega i) &= o(\omega), \\ f(\sigma + 1 + \omega i) &= o(\omega), \end{aligned}\]
d. h. für $\frac{3}{4} \leq \sigma \leq 2$ gleichmäßig
\[f(\sigma + \omega i) = o(\omega),\]
also bei obigem $\gamma$ für $\gamma \leq \sigma \leq 2$ gleichmäßig
\[f(\sigma \pm \omega i) = o(\omega),\]
so daß das Beispiel alles Gewünschte leistet.

2. Wir untersuchen die Dirichletsche Reihe
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s},\]
in der die $\lambda_n$ durch die Rekursionsformeln
\FA{234-1}\[\begin{aligned} \lambda_1 &= 1, \\ \lambda_{2n} &= \lambda_{2n-1} + \frac{e^{-\lambda_{2n-1}}}{n^2} \qquad (n \geq 1), \\ \lambda_{2n+1} &= 1 + \lambda_{2n} \qquad (n \geq 1) \end{aligned} \tag{1}\]
bestimmt sind, und deren Koeffizienten die Werte
\[\begin{aligned} a_{2n-1} &= e^{\lambda_{2n-1}} \qquad (n \geq 1), \\ a_{2n} &= -e^{\lambda_{2n-1}} \qquad (n \geq 1) \end{aligned}\]
haben.

Aus der Definition folgt für $n \geq 1$
\[\lambda_{n+1} > \lambda_n,\]
also wegen \FR{234-1}{(1)}
\[\lim\limits_{n=\infty} \lambda_n = \infty.\]

Es wird sich nun zeigen, daß die Reihe
\FA{234-2}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{2}\]
die Grenzgerade $\sigma = 1$ hat, daß aber die durch sie dargestellte Funktion für $\sigma > 0$ regulär ist, und daß
\[J(x, \gamma)\]
für alle $\gamma > 0$ die erforderlichen vier Eigenschaften besitzt.

\Pg{836}Es ist
\[a_{2n-1} e^{-\lambda_{2n-1}s} = e^{\lambda_{2n-1}(1-s)};\]
daher kann \FR{234-2}{(2)} gewiß für $\sigma \leq 1$ nicht konvergieren.

Nun ist für $n \geq 1$
\[\begin{aligned} \lambda_{2n+1} &= 1 + \lambda_{2n} \\ &> 1 + \lambda_{2n-1}, \end{aligned}\]
also die sukzessiven $\lambda$ mit ungeradem Index jedesmal um mehr als 1 wachsend. Wegen
\[\lambda_1 = 1\]
ist also für $n \geq 1$
\[\lambda_{2n-1} \geq n.\]
Für $\sigma > 1$ ist daher
\[\begin{aligned} |a_{2n-1} e^{-\lambda_{2n-1}s}| &= e^{\lambda_{2n-1}(1-\sigma)} \\ &= e^{-\lambda_{2n-1}(\sigma-1)} \\ &\leq e^{-n(\sigma-1)}, \end{aligned}\]
ferner
\[\begin{aligned} |a_{2n} e^{-\lambda_{2n}s}| &= e^{\lambda_{2n-1}-\lambda_{2n}\sigma} \\ &< e^{\lambda_{2n-1}-\lambda_{2n-1}\sigma} \\ &= e^{-\lambda_{2n-1}(\sigma-1)} \\ &\leq e^{-n(\sigma-1)}. \end{aligned}\]
Daher konvergiert \FR{234-2}{(2)} (absolut) für $\sigma > 1$; 1 ist also die Konvergenzabszisse.

Für $\sigma > 1$ ist
\[\begin{aligned} f(s) &= \sum\limits_{n=1}^{\infty} \left(a_{2n-1} e^{-\lambda_{2n-1}s} + a_{2n} e^{-\lambda_{2n}s}\right) \\ &= \sum\limits_{n=1}^{\infty} e^{\lambda_{2n-1}} \left(e^{-\lambda_{2n-1}s} - e^{-\lambda_{2n}s}\right). \end{aligned}\]

Von dieser neuen Reihe zeige ich jetzt, daß sie für $\sigma > 0$ konvergiert und zwar in jedem endlichen Gebiete innerhalb dieser Halbebene gleichmäßig, so daß $f(s)$ für $\sigma > 0$ regulär ist. In der Tat ist für $\sigma > 0$
\[\begin{aligned} \left|e^{\lambda_{2n-1}} \left(e^{-\lambda_{2n-1}s} - e^{-\lambda_{2n}s}\right)\right| &= e^{\lambda_{2n-1}} |s| \left|\int\limits_{\lambda_{2n-1}}^{\lambda_{2n}} e^{-us}\, du\right| \\ &\leq e^{\lambda_{2n-1}} (\lambda_{2n} - \lambda_{2n-1}) |s| \\ &= \frac{|s|}{n^2}, \end{aligned}\]
woraus die Behauptung folgt.

\Pg{837}Da für $\gamma > 1$
\[J(x, \gamma)\]
die verlangten Eigenschaften hat, ist es zum Schluß hinreichend festzustellen, daß bei festem positivem $\gamma < 2$ für $\gamma \leq \sigma \leq 2$ gleichmäßig
\[f(\sigma \pm \omega i) = o(\omega)\]
ist.

Nun ist, wenn über eine positive ganzzahlige Funktion $x = x(\omega)$ noch verfügt wird, für jene $s = \sigma \pm \omega i$ bei jedem $\omega > 0$
\[\begin{aligned} f(s) &= \sum\limits_{n=1}^{x} e^{\lambda_{2n-1}} \left(e^{-\lambda_{2n-1}s} - e^{-\lambda_{2n}s}\right) + \sum\limits_{n=x+1}^{\infty} e^{\lambda_{2n-1}} \left(e^{-\lambda_{2n-1}s} - e^{-\lambda_{2n}s}\right), \\ |f(s)| &\leq \sum\limits_{n=1}^{x} e^{\lambda_{2n-1}} \left(e^{-\lambda_{2n-1}\sigma} + e^{-\lambda_{2n}\sigma}\right) + |s| \sum\limits_{n=x+1}^{\infty} \frac{1}{n^2} \\ &< 2 \sum\limits_{n=1}^{x} e^{\lambda_{2n-1}} + \frac{|s|}{x} \\ &< 2 \sum\limits_{n=1}^{x} e^{\lambda_{2n-1}} + \frac{2 + \omega}{x}. \end{aligned}\]
Wird $x$ so gewählt, daß
\[\lim\limits_{\omega=\infty} x = \infty\]
und
\[\sum\limits_{n=1}^{x} e^{\lambda_{2n-1}} = o(\omega)\]
ist, so ersieht man:
\[f(\sigma \pm \omega i) = o(\omega),\]
womit alles bewiesen ist.

\OpenPart{part-26}{\Pg{838}Sechsundzwanzigster Teil.}{Hinreichende Bedingungen für die Entwickelbarkeit von Funktionen in Dirichletsche Reihen.}{Sechsundzwanzigster Teil. Hinreichende Bedingungen für die Entwickelbarkeit von Funktionen in Dirichletsche Reihen}

\setcounter{footnote}{0}\PaperStart{81}{80. Hauptgesetze.}
\PartTitle{Achtzigstes Kapitel.}{Hauptgesetze.}

\Sect{235}{§~235.\SourceMark{235}}{Problemstellung.}{§ 235. Problemstellung.}

Die Hauptanwendung der Dirichletschen Reihen
\FA{235-1}\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s} \tag{1}\]
und der durch sie, eventuell über den Konvergenzbereich hinaus, definierten Funktionen $f(s)$ bestand in der Abschätzung von
\[\sum\limits_{n=1}^{x} a_n\]
auf Grund der für $f(s)$ etwa bekannten Relationen. Es sei z. B. $\gamma \geq 0$, die Reihe \FR{235-1}{(1)} irgendwo konvergent, und es lasse sich für alle $\delta > 0$ die Beziehung
\[\sum\limits_{n=1}^{x} a_n = O(x^{\gamma+\delta})\]
beweisen; dann ist nach \Go{\Here-s-32}{§~32} und § \Go{\Here-s-42}{42} die Reihe \FR{235-1}{(1)} für $\sigma > \gamma$ konvergent, also $f(s)$ dort durch die Reihe darstellbar, und umgekehrt.

Ich werde nun untersuchen, welche Eigenschaften von $f(s)$ --- außer dem natürlich vorauszusetzenden Regulärsein in einer Halbebene --- die Konvergenz von \FR{235-1}{(1)} in dieser Halbebene sichern. Das sind Schritte in der Richtung des großen, aber beim heutigen Stande der Wissenschaft noch unerreichten Zieles, zu erkennen, durch welche analytischen Eigenschaften der Funktion $f(s)$ die Konvergenzgerade von \FR{235-1}{(1)} charakterisiert ist; einen singulären Punkt von $f(s)$ braucht diese \Pg{839}Gerade ja bekanntlich weder zu enthalten noch in beliebiger Nähe zu besitzen, wie das Beispiel der durch
\[\sum\limits_{n=1}^{\infty}\frac{(-1)^{n+1}}{n^s}\]
definierten ganzen Funktion zeigt.

Ich begnüge mich nicht mit dem Typus
\[\lambda_n=\log n,\]
bin aber andererseits nicht in der Lage, ohne Einschränkungen über die $\lambda_n$ auszukommen. Und zwar mache ich in diesem sechsundzwanzigsten Teil folgende beiden Einschränkungen:

1. Es ist
\[0<\limsup\limits_{n=\infty}\frac{\log n}{\lambda_n}=l<\infty.\]

2. Es ist bei jedem gegebenen $\delta>0$
\FA{235-2}\[\frac{1}{\lambda_{n+1}-\lambda_n}=O\left(e^{\lambda_n(l+\delta)}\right).\tag{2}\]

Offenbar sind diese Einschränkungen noch weitergehend als die Bedingung
\[\frac{1}{\lambda_{n+1}-\lambda_n}=O\left(e^{e^{\lambda_n\delta}}\right)\]
des \Go{\Here-s-223}{§~223}; aber sie sind für
\[\lambda_n=\log n,\]
d. h. für die Dirichletschen Reihen im engeren Sinne, erfüllt, da alsdann
\[l=1,\]
\[\begin{aligned}\frac{1}{\lambda_{n+1}-\lambda_n}&=\frac{1}{\log\left(1+\frac{1}{n}\right)}\\&=O(n)\\&=O(n^{1+\delta})\\&=O\left(e^{\log n(1+\delta)}\right)\end{aligned}\]
ist.

Zur Orientierung mögen zunächst drei Eigenschaften solcher Folgen $\lambda_n$ entwickelt werden; die Bedingung \FR{235-2}{(2)} wird übrigens erst beim dritten Hilfssatz zur Verwendung kommen.

\AtKey{\Here-th-2478}\Pg{840}\textbf{Hilfssatz 1:} {\itshape Es ist für $\varkappa<-l$ die Reihe
\[\sum\limits_{n=1}^{\infty}e^{\lambda_n\varkappa}\]
konvergent.\par}

\textbf{Beweis:} Es ist wegen
\[\limsup\limits_{n=\infty}\frac{\log n}{\lambda_n}=l\]
für jedes $\delta>0$
\[\begin{aligned}n&=O(e^{(l+\delta)\lambda_n}),\\n^{\frac{1}{l+\delta}}&=O(e^{\lambda_n});\end{aligned}\]
mit Rücksicht auf $\varkappa<0$ ist daher
\[e^{\lambda_n\varkappa}=O\left(n^{\frac{\varkappa}{l+\delta}}\right);\]
wegen
\[\frac{\varkappa}{l}<-1\]
ist $\delta>0$ so wählbar, daß
\[\frac{\varkappa}{l+\delta}<-1\]
ist, woraus die Behauptung folgt.

\AtKey{\Here-th-2480}\textbf{Hilfssatz 2:} {\itshape Für $\varkappa\geq-l$ und jedes $\delta>0$ ist
\[\sum\limits_{\lambda_n\leq x}e^{\lambda_n\varkappa}=O\left(e^{x(\varkappa+l+\delta)}\right).\]
\par}

Hierbei bezieht sich die Abschätzung auf stetig wachsendes $x$.

\textbf{Beweis:} Es ist
\[\sum\limits_{\lambda_n\leq x}e^{\lambda_n\varkappa}=\sum\limits_{\lambda_n\leq x}e^{\lambda_n(\varkappa+l+\delta)}e^{\lambda_n(-l-\delta)},\]
also wegen
\[\varkappa+\lambda+\delta\Sic{49}>0\]
und Hilfssatz \Go{\Here-th-2478}{1}
\[\begin{aligned}\sum\limits_{\lambda_n\leq x}e^{\lambda_n\varkappa}&\leq e^{x(\varkappa+l+\delta)}\sum\limits_{\lambda_n\leq x}e^{\lambda_n(-l-\delta)}\\&<e^{x(\varkappa+l+\delta)}\sum\limits_{n=1}^{\infty}e^{\lambda_n(-l-\delta)}\\&=O\left(e^{x(\varkappa+l+\delta)}\right).\end{aligned}\]

\Pg{841}Insbesondere für $\varkappa=0$ lehrt der Hilfssatz \Go{\Here-th-2480}{2}, daß die Anzahl der $\lambda_n\leq x$
\[\sum\limits_{\lambda_n\leq x}1=O\left(e^{x(l+\delta)}\right)\]
ist.

Es werde jetzt dauernd in diesem Kapitel für $m=1,2,3,\cdots$
\[\frac{\lambda_m+\lambda_{m+1}}{2}=w_m\]
gesetzt.

\AtKey{\Here-th-2485}\textbf{Hilfssatz 3:} {\itshape Es ist für festes $\varkappa<-l$
\[\sum\limits_{n=1}^{\infty}\frac{e^{\lambda_n\varkappa}}{|w_m-\lambda_n|}=O(1).\]
\par}

Hierbei bezieht sich die Abschätzung auf wachsendes ganzzahliges $m$, und die Konvergenz der Reihe steht nach Hilfssatz \Go{\Here-th-2478}{1} von vornherein fest, da der absolute Betrag des Nenners bei festem $m$ für $n=\infty$ obendrein über alle Grenzen wächst.

\textbf{Beweis:} Nach \FR{235-2}{(2)} ist bei gegebenem $\delta>0$
\[\frac{1}{\lambda_{n+1}-\lambda_n}=O\left(e^{\lambda_n\left(l+\frac{\delta}{2}\right)}\right),\]
also für $n\geq n_0=n_0(\delta)$
\[\begin{aligned}\frac{1}{\lambda_{n+1}-\lambda_n}&<e^{\lambda_n(l+\delta)},\\\lambda_{n+1}-\lambda_n&>e^{-\lambda_n(l+\delta)},\end{aligned}\]
folglich für $n\geq n_0$ nebst jedem $v>0$
\FA{235-3}\[\begin{aligned}\lambda_{n+v}-\lambda_n&=\sum\limits_{\nu=n}^{n+v-1}(\lambda_{\nu+1}-\lambda_\nu)\\&>\sum\limits_{\nu=n}^{n+v-1}e^{-\lambda_\nu(l+\delta)}\\&\geq ve^{-\lambda_{n+v-1}(l+\delta)}.\end{aligned}\tag{3}\]

Nun zerlege ich für jedes $m$
\[\sum\limits_{n=1}^{\infty}\frac{e^{\lambda_n\varkappa}}{|w_m-\lambda_n|}\]
in vier Teile
\[\sum\nolimits_1+\sum\nolimits_2+\sum\nolimits_3+\sum\nolimits_4,\]
wo
\[\begin{aligned}\lambda_n&\leq\lambda_m-1&&\text{in }\sum\nolimits_1,\\\lambda_m-1<\lambda_n&\leq\lambda_m&&\text{in }\sum\nolimits_2,\end{aligned}\]
\Pg{842}
\[\begin{aligned}\lambda_{m+1}\leq\lambda_n&<\lambda_{m+1}+1&&\text{in }\sum\nolimits_3,\\\lambda_{m+1}+1\leq\lambda_n&&&\text{in }\sum\nolimits_4\end{aligned}\]
ist. Für alle $m\geq 1$ enthalten $\sum\nolimits_2$ und $\sum\nolimits_3$ mindestens je ein Glied und nur endlich viele, $\sum\nolimits_4$ unendlich viele, $\sum\nolimits_1$ keines oder endlich viele.

Es ist in $\sum\nolimits_1$
\[\begin{aligned}|w_m-\lambda_n|&=w_m-\lambda_n\\&>\lambda_m-\lambda_n\\&\geq 1,\end{aligned}\]
in $\sum\nolimits_4$
\[\begin{aligned}|w_m-\lambda_n|&=\lambda_n-w_m\\&>\lambda_n-\lambda_{m+1}\\&\geq 1;\end{aligned}\]
daher ist
\[\begin{aligned}\sum\nolimits_1&\leq\sum\limits_{\lambda_n\leq\lambda_m-1}e^{\lambda_n\varkappa}\\&<\sum\limits_{n=1}^{\infty}e^{\lambda_n\varkappa}\\&=O(1),\\\sum\nolimits_4&<\sum\limits_{\lambda_n\geq\lambda_{m+1}+1}e^{\lambda_n\varkappa}\\&<\sum\limits_{n=1}^{\infty}e^{\lambda_n\varkappa}\\&=O(1).\end{aligned}\]

Bei gegebenem $\delta>0$ ist für alle $m\geq m_0=m_0(\delta)$ der Index des ersten Gliedes von $\sum\nolimits_2$ größer als $n_0=n_0(\delta)$, also in jedem Glied von $\sum\nolimits_2$ nach \FR{235-3}{(3)}
\[\begin{aligned}|w_m-\lambda_n|&=w_m-\lambda_n\\&=\frac{\lambda_{m+1}+\lambda_m}{2}-\lambda_n\\&\geq\frac{\lambda_{m+1}+\lambda_n}{2}-\lambda_n\\&=\frac{\lambda_{m+1}-\lambda_n}{2}\\&\geq\frac{1}{2}(m-n+1)e^{-\lambda_m(l+\delta)}\end{aligned}\]
\Pg{843}und in jedem Glied von $\sum_3$
\[\begin{aligned} |w_m - \lambda_n| &= \lambda_n - w_m \\ &= \lambda_n - \frac{\lambda_{m+1} + \lambda_m}{2} \\ &\geq \lambda_n - \frac{\lambda_n + \lambda_m}{2} \\ &= \frac{\lambda_n - \lambda_m}{2} \\ &\geq \frac{1}{2}(n - m)e^{-\lambda_{n-1}(l+\delta)}. \end{aligned}\]
Daher ist
\[\begin{aligned} \sum\nolimits_2 &= O\left(e^{\lambda_m(l+\delta)} \sum\limits_{\lambda_m - 1 < \lambda_n \leq \lambda_m} \frac{e^{\lambda_n \varkappa}}{m - n + 1}\right) \\ &= O\left(e^{\lambda_m(\varkappa+l+\delta)} \sum\limits_{n=1}^{m} \frac{1}{m - n + 1}\right) \\ &= O\left(e^{\lambda_m(\varkappa+l+\delta)} \sum\limits_{\varrho=1}^{m} \frac{1}{\varrho}\right) \\ &= O(e^{\lambda_m(\varkappa+l+\delta)} \log m) \\ &= O(e^{\lambda_m(\varkappa+l+\delta)} \lambda_m) \\ &= O(e^{\lambda_m(\varkappa+l+2\delta)}). \end{aligned}\]
Da bei passender Wahl eines $\delta > 0$
\[\varkappa + l + 2\delta < 0\]
ist, ist also bewiesen:
\[\sum\nolimits_2 = O(1).\]

Für $\sum_3$ ergibt sich
\[\begin{aligned} \sum\nolimits_3 &= O \sum\limits_{\lambda_{m+1} \leq \lambda_n < \lambda_{m+1}+1} \frac{e^{\lambda_n \varkappa}}{n - m} e^{\lambda_{n-1}(l+\delta)} \\ &= O\left(e^{\lambda_{m+1}(\varkappa+l+\delta)} \sum\limits_{\lambda_{m+1} \leq \lambda_n < \lambda_{m+1}+1} \frac{1}{n - m}\right) \\ &= O\left(e^{\lambda_{m+1}(\varkappa+l+\delta)} \sum\limits_{\varrho=1}^{h-m} \frac{1}{\varrho}\right), \end{aligned}\]
\Pg{844}wo $h$ der Index des letzten $\lambda$ in $\sum_3$ ist. Wegen
\[\lambda_h < \lambda_{m+1} + 1\]
ergibt sich
\[\begin{aligned} \sum\limits_{\varrho=1}^{h-m} \frac{1}{\varrho} &< \sum\limits_{\varrho=1}^{h} \frac{1}{\varrho} \\ &= O(\log h) \\ &= O(\lambda_h) \\ &= O(\lambda_{m+1}) \\ &= O(e^{\lambda_{m+1}\delta}), \\ \sum\nolimits_3 &= O(e^{\lambda_{m+1}(\varkappa+l+2\delta)}), \end{aligned}\]
also
\[\sum\nolimits_3 = O(1).\]

Zusammengenommen kommt heraus:
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{e^{\lambda_n \varkappa}}{|w_m - \lambda_n|} &= \sum\nolimits_1 + \sum\nolimits_2 + \sum\nolimits_3 + \sum\nolimits_4 \\ &= O(1) + O(1) + O(1) + O(1) \\ &= O(1), \end{aligned}\]
was zu beweisen war.

\Sect{236}{§~236.\SourceMark{236}}{Hinreichende Bedingungen für die Konvergenz in einer gegebenen Halbebene.}{§ 236. Hinreichende Bedingungen für die Konvergenz in einer gegebenen Halbebene.}

Obgleich in \Go{\Here-s-238}{§~238} ein allgemeinerer Satz (54) bewiesen werden wird als der folgende Satz \Go{\Here-th-2495}{52}, möge doch zur Illustration der etwas schwierigen Beweismethode dieser wichtige Spezialfall vorangeschickt werden.

\AtKey{\Here-th-2495}\textbf{Satz 52:} {\itshape Es sei für jedes $\delta > 0$
\[a_n = O(e^{\lambda_n \delta}),\]
also\footnote{Nach Hilfssatz \Go{\Here-th-2478}{1}.} die Reihe
\FA{236-1}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{1}\]
\Pg{845}für $\sigma > l$ absolut konvergent. Die hier durch die Reihe definierte Funktion $f(s)$ sei für $\sigma > \eta$ regulär, und bei jedem festen $\delta > 0$ sei für $\sigma > \eta$ gleichmäßig
\[f(s) = O(|t|^{\delta}).\]
Dann ist \FR{236-1}{(1)} für $\sigma > \eta$ konvergent.\par}

\textbf{Beweis:} Für
\[\eta \geq l\]
ist der Satz trivial; es darf also beim Beweise
\[\eta < l\]
angenommen werden.

Es ist für jedes $\gamma > \eta$ die Konvergenz von
\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n \gamma}\]
zu beweisen, oder, was ganz dasselbe ist, die Existenz von
\[\lim_{m=\infty} \sum\limits_{n=1}^{m} a_n e^{-\lambda_n \gamma} = \lim_{m=\infty} \sum\limits_{\lambda_n < w_m} a_n e^{-\lambda_n \gamma};\]
übrigens bedarf dies nur für $\eta < \gamma \leq l$ eines Beweises.

Da die Dirichletsche Reihe
\[f(s + \gamma) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n \gamma} e^{-\lambda_n s}\]
für $\sigma = l - \eta$ wegen
\[l + \gamma - \eta > l\]
absolut konvergiert, ist nach Satz \Go{\Here-th-2422}{46}
\[2\pi i \sum\limits_{n=1}^{m} a_n e^{-\lambda_n \gamma} = \lim_{\omega=\infty} \int\limits_{l-\eta-\omega i}^{l-\eta+\omega i} \frac{e^{w_m s}}{s} f(s + \gamma) ds.\]
Diese Identität genügt allerdings nicht für den vorliegenden Zweck; man hat jedoch genauer nach der (im Beweise des Satzes \Go{\Here-th-2422}{46} vorgekommenen) Formel \FR{231-1}{(1)} des \Go{\Here-s-231}{§~231} für $\omega > 0$ die Abschätzung
\[\begin{aligned}{}&\left| \int\limits_{l-\eta-\omega i}^{l-\eta+\omega i} \frac{e^{w_m s}}{s} f(s + \gamma) ds - 2\pi i \sum\limits_{n=1}^{m} a_n e^{-\lambda_n \gamma} \right| \\ &\leq \frac{2}{\omega} \sum\limits_{n=1}^{m} |a_n| e^{-\lambda_n \gamma} \frac{e^{(w_m - \lambda_n)(l-\eta)}}{w_m - \lambda_n} + \frac{2}{\omega} \sum\limits_{n=m+1}^{\infty} |a_n| e^{-\lambda_n \gamma} \frac{e^{(w_m - \lambda_n)(l-\eta)}}{\lambda_n - w_m} \\ &= \frac{2e^{w_m(l-\eta)}}{\omega} \sum\limits_{n=1}^{\infty} |a_n| \frac{e^{-\lambda_n(l+\gamma-\eta)}}{|w_m - \lambda_n|}. \end{aligned}\]
\Pg{846}Wegen
\[a_n = O\left(e^{\lambda_n \frac{\gamma-\eta}{2}}\right)\]
ist
\[|a_n| e^{-\lambda_n(l+\gamma-\eta)} = O\left(e^{-\lambda_n\left(l+\frac{\gamma-\eta}{2}\right)}\right);\]
also ist nach dem Hilfssatz \Go{\Here-th-2485}{3} des \Go{\Here-s-235}{§~235} die von $\omega$ unabhängige Summe
\[\sum\limits_{n=1}^{\infty} |a_n| \frac{e^{-\lambda_n(l+\gamma-\eta)}}{|w_m - \lambda_n|}\]
unterhalb einer auch von $m$ unabhängigen Schranke gelegen. Falls also $\omega$ irgend eine positive Funktion von $m$ bedeutet, ist
\FA{236-2}\[2\pi i \sum\limits_{n=1}^{m} a_n e^{-\lambda_n \gamma} = \int\limits_{l-\eta-\omega i}^{l-\eta+\omega i} \frac{e^{w_m s}}{s} f(s + \gamma) ds + O\left(\frac{e^{w_m(l-\eta)}}{\omega}\right), \tag{2}\]
wo die Abschätzung sich auf ganzzahlig wachsendes $m$ bezieht.

Ich setze nun für $\omega$ eine solche Funktion von $m$, daß $\omega$ und sogar (für einen späteren Zweck) $\omega^{\frac{1}{2}}$ stärker als $e^{w_m(l-\eta)}$ unendlich wird; ich setze nämlich
\[\omega = e^{3w_m(l-\eta)}.\]
Dann ist nach \FR{236-2}{(2)}
\FA{236-3}\[2\pi i \sum\limits_{n=1}^{m} a_n e^{-\lambda_n \gamma} = \int\limits_{l-\eta-\omega i}^{l-\eta+\omega i} \frac{e^{w_m s}}{s} f(s + \gamma) ds + o(1). \tag{3}\]

Es werde nun der Cauchysche Integralsatz auf den Integranden
\[\frac{e^{w_m s}}{s} f(s + \gamma)\]
und das Rechteck mit den Ecken $l - \eta \pm \omega i$, $-\frac{\gamma - \eta}{2} \pm \omega i$ angewendet, auf und in welchem der Integrand nach Voraussetzung bis auf den etwaigen\footnote{Für $f(\gamma) = 0$ ist $s = 0$ eine reguläre Stelle, also die folgende Formel \FR{236-4}{(4)} auch richtig.} Pol $s = 0$ mit dem Residuum $f(\gamma)$ regulär ist:
\FA{236-4}\[\left\{ \begin{aligned}{}&\int\limits_{l-\eta-\omega i}^{l-\eta+\omega i} \frac{e^{w_m s}}{s} f(s + \gamma) ds = 2\pi i f(\gamma) + \int\limits_{l-\eta-\omega i}^{-\frac{\gamma-\eta}{2}-\omega i} \frac{e^{w_m s}}{s} f(s + \gamma) ds + \int\limits_{-\frac{\gamma-\eta}{2}-\omega i}^{-\frac{\gamma-\eta}{2}+\omega i} \frac{e^{w_m s}}{s} f(s + \gamma) ds \\ &\qquad + \int\limits_{-\frac{\gamma-\eta}{2}+\omega i}^{l-\eta+\omega i} \frac{e^{w_m s}}{s} f(s + \gamma) ds. \end{aligned} \right. \tag{4}\]

\Pg{847}Nach Voraussetzung ist\footnote{Ich verwende vorläufig die Voraussetzung mit $O(|t|^{\delta})$ nicht in vollem Umfang.} für $\sigma > \eta$ gleichmäßig, also für $\sigma \geq \frac{\eta + \gamma}{2}$ gleichmäßig
\[f(s) = O\left(|t|^{\frac{1}{2}}\right),\]
d. h. für $\sigma \geq -\frac{\gamma - \eta}{2}$ gleichmäßig
\[f(s + \gamma) = O\left(|t|^{\frac{1}{2}}\right);\]
der Integrand ist also im ersten und dritten Integral auf der rechten Seite von \FR{236-4}{(4)}, deren Weglänge fest ist, gleichmäßig
\[\begin{aligned} O\left(\frac{e^{w_m(l - \eta)}}{\omega}\sqrt{\omega}\right) &= O\left(\frac{e^{w_m(l - \eta)}}{\sqrt{\omega}}\right) \\ &= O\left(e^{-\frac{1}{2}w_m(l - \eta)}\right) \\ &= o(1); \end{aligned}\]
diese beiden Integrale haben also für $m = \infty$ den Limes 0. Aus \FR{236-3}{(3)} und \FR{236-4}{(4)} folgt daher
\FA{236-5}\[2\pi i\left(\sum\limits_{n=1}^{m} a_n e^{-\lambda_n \gamma} - f(\gamma)\right) = \int\limits_{-\frac{\gamma - \eta}{2} - \omega i}^{-\frac{\gamma - \eta}{2} + \omega i} \frac{e^{w_m s}}{s} f(s + \gamma)\,ds + o(1). \tag{5}\]

Nach Voraussetzung ist nun für jedes $\delta > 0$ auf der Geraden $\sigma = -\frac{\gamma - \eta}{2}$
\[f(s + \gamma) = O(|t|^{\delta});\]
daher ist für jedes feste $\delta > 0$
\[\begin{aligned} \int\limits_{-\frac{\gamma - \eta}{2} - \omega i}^{-\frac{\gamma - \eta}{2} + \omega i} \frac{e^{w_m s}}{s} f(s + \gamma)\,ds &= O\left(e^{-w_m\frac{\gamma - \eta}{2}} \int\limits_{1}^{\omega} \frac{t^{\delta}}{t}\,dt\right) \\ &= O\left(e^{-w_m\frac{\gamma - \eta}{2}} \omega^{\delta}\right) \\ &= O\left(e^{w_m\left(-\frac{\gamma - \eta}{2} + 3\delta(l - \eta)\right)}\right). \end{aligned}\]
Wird hierin z. B.
\[\delta = \frac{\gamma - \eta}{7(l - \eta)}\]
\Pg{848}gesetzt, so ist bewiesen, daß
\[\int\limits_{-\frac{\gamma - \eta}{2} - \omega i}^{-\frac{\gamma - \eta}{2} + \omega i} \frac{e^{w_m s}}{s} f(s + \gamma)\,ds = o(1)\]
ist. Nach \FR{236-5}{(5)} ist daher
\[\sum\limits_{n=1}^{m} a_n e^{-\lambda_n \gamma} = f(\gamma) + o(1),\]
d. h. die Reihe
\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n \gamma}\]
konvergent (und natürlich $= f(\gamma)$).

Damit ist der Satz \Go{\Here-th-2495}{52} bewiesen.

Mit Rücksicht auf die Analogie zum späteren Satz \Go{\Here-th-2528}{54} habe ich den Satz \Go{\Here-th-2495}{52} in der obigen Gestalt formuliert. Nachträglich läßt sich leicht zeigen, daß die Annahme
\[a_n = O(e^{\lambda_n \delta}),\]
welche absolute Konvergenz von \FR{236-1}{(1)} für $\sigma > l$ bewirkte, fallen gelassen werden kann, wenn nur überhaupt die Reihe \FR{236-1}{(1)} ein Konvergenzgebiet besitzt. Ich behaupte also jetzt den

\AtKey{\Here-th-2505}\textbf{Satz 53:} {\itshape Es sei
\FA{236-1b}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{1}\]
in einer gewissen Halbebene konvergent. Die hier durch die Reihe definierte Funktion $f(s)$ sei für $\sigma > \eta$ regulär, und bei jedem festen $\delta > 0$ sei für $\sigma > \eta$ gleichmäßig
\[f(s) = O(|t|^{\delta}).\]
Dann ist \FR{236-1b}{(1)} für $\sigma > \eta$ konvergent.\par}

\textbf{Beweis:} Es sei $H$ irgend ein solcher reeller Wert, daß \FR{236-1b}{(1)} für $\sigma > H$ konvergiert; dann ist für alle $\delta > 0$
\[a_n = O\left(e^{\lambda_n(H + \delta)}\right).\]
Ich setze
\[a_n e^{-\lambda_n H} = a'_n,\]
so daß bei jedem $\delta > 0$
\[a'_n = O\left(e^{\lambda_n \delta}\right)\]
\Pg{849}ist, und führe statt $s$ die neue komplexe Variable
\[\begin{aligned} s' &= s - H \\ &= \sigma' + t'i \end{aligned}\]
ein; dann ist die für $\sigma' > l$ durch
\FA{236-6}\[\begin{aligned} f(s) &= \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \\ &= \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n H} e^{-\lambda_n(s - H)} \\ &= \sum\limits_{n=1}^{\infty} a'_n e^{-\lambda_n s'} \end{aligned} \tag{6}\]
definierte Funktion für $\sigma' > \eta - H$ regulär und bei gegebenem $\delta > 0$ gleichmäßig
\[\begin{aligned}{}&= O(|t|^{\delta}) \\ &= O(|t'|^{\delta}). \end{aligned}\]
Daher konvergiert nach Satz \Go{\Here-th-2495}{52} die Reihe \FR{236-6}{(6)} für
\[\sigma' > \eta - H,\]
d. h. die Reihe \FR{236-1b}{(1)} für
\[\sigma > \eta.\]

\Sect{237}{§~237.\SourceMark{237}}{Hilfssätze aus der Funktionentheorie.}{§ 237. Hilfssätze aus der Funktionentheorie.}

\textbf{Erster Hilfssatz:} {\itshape Es möge die analytische Funktion $F(s)$ folgende Eigenschaften haben:\par}

{\itshape 1. Sie ist regulär im Gebiet $\sigma_1 \leq \sigma \leq \sigma_2$, $t \geq t_0$, wo $\sigma_1, \sigma_2, t_0$ fest und $\sigma_2 > \sigma_1$, $t_0 > 0$ ist.\par}

{\itshape 2. Auf dem Rande dieses Gebietes, d. h. auf der endlichen Strecke $\sigma_1 \leq \sigma \leq \sigma_2$, $t = t_0$ und auf den unendlichen Strecken $\sigma = \sigma_1$, $t \geq t_0$ sowie $\sigma = \sigma_2$, $t \geq t_0$ ist
\FA{237-1}\[|F(s)| \leq C, \tag{1}\]
wo $C$ eine Konstante ist.\par}

{\itshape 3. Im Streifen $\sigma_1 \leq \sigma \leq \sigma_2$ ist gleichmäßig
\FA{237-2}\[F(s) = O(t^c), \tag{2}\]
wo $c$ eine Konstante ist\footnote{Natürlich genügt es, wie der folgende Beweis zeigt, vorauszusetzen, daß für jedes $\delta > 0$ gleichmäßig
\[F(s) = O\left(e^{\delta t}\right)\]
ist.}.\par}

\Pg{850}{\itshape Dann ist im ganzen Bereich $\sigma_1 \leq \sigma \leq \sigma_2$, $t \geq t_0$
\[|F(s)| \leq C.\]
\par}

\textbf{Beweis:} Es sei $\varepsilon$ irgend eine positive Konstante. Dann ist die Funktion
\[G(s) = e^{i\varepsilon s} F(s)\]
für $\sigma_1 \leq \sigma \leq \sigma_2$, $t \geq t_0$ regulär. Ebenda ist wegen $t_0 > 0$
\FA{237-3}\[\begin{aligned} |G(s)| &= e^{-\varepsilon t}|F(s)| \\ &< |F(s)|. \end{aligned} \tag{3}\]
Insbesondere auf dem Rande des Gebietes ist also nach \FR{237-1}{(1)}
\FA{237-4}\[|G(s)| < C. \tag{4}\]
Andererseits ist wegen \FR{237-2}{(2)} und \FR{237-3}{(3)} im Streifen $\sigma_1 \leq \sigma \leq \sigma_2$ gleichmäßig
\[G(s) = O(e^{-\varepsilon t} t^c),\]
also ebenda gleichmäßig
\FA{237-5}\[\lim\limits_{t = \infty} G(s) = 0. \tag{5}\]
Jeder Punkt im Innern des Gebietes $\sigma_1 \leq \sigma \leq \sigma_2$, $t \geq t_0$ läßt sich also nach \FR{237-4}{(4)} und \FR{237-5}{(5)} in ein Rechteck mit den Ecken $\sigma_1 + t_0 i$, $\sigma_2 + t_0 i$, $\sigma_1 + t_1 i$, $\sigma_2 + t_1 i$ einschließen, auf dessen Rande
\[|G(s)| < C\]
ist; $t_1$ braucht dazu nur hinreichend groß gewählt zu werden. Daher ist für jeden Punkt des Gebietes
\[|G(s)| < C,\]
also nach \FR{237-3}{(3)}
\[|F(s)| < C e^{\varepsilon t}.\]
Da dies für alle $\varepsilon > 0$ gilt, ist
\[|F(s)| \leq C,\]
was zu beweisen war.

\textbf{Zweiter Hilfssatz:} {\itshape Es sei
\[\sigma_1 < \sigma_2,\]
und eine analytische Funktion $f(s)$ habe die Eigenschaften:\par}

{\itshape 1. $f(s)$ ist regulär für $\sigma_1 \leq \sigma \leq \sigma_2$.\par}

{\itshape 2. Für $\sigma = \sigma_1$ sei
\FA{237-6}\[f(s) = O(|t|^k), \tag{6}\]
wo $k > 0$ konstant ist.\par}

\Pg{851}{\itshape 3. Für $\sigma = \sigma_2$ sei
\FA{237-7}\[f(s) = O(1). \tag{7}\]
\par}

{\itshape 4. Für $\sigma_1 \leq \sigma \leq \sigma_2$ sei gleichmäßig
\FA{237-8}\[f(s) = O(|t|^c), \tag{8}\]
wo $c$ konstant ist\footnote{Die Annahme
\[f(s) = O(e^{\delta|t|})\]
bei jedem $\delta > 0$ würde genügen.}.\par}

{\itshape Dann ist für $\sigma_1 \leq \sigma \leq \sigma_2$ gleichmäßig
\FA{237-9}\[f(s) = O\left(|t|^{k\frac{\sigma_2 - \sigma}{\sigma_2 - \sigma_1}}\right). \tag{9}\]
\par}

Der Exponent nimmt linear von $k$ zu $0$ ab.

\textbf{Beweis:} Wir nehmen die spezielle Funktion
\FA{237-10}\[\begin{aligned} g(s) &= \frac{s^{\frac{k}{\sigma_2 - \sigma_1}(\sigma_2 - s)}}{\sin\left(\frac{\pi k}{2(\sigma_2 - \sigma_1)}s\right)} \\ &= \frac{e^{\frac{k}{\sigma_2 - \sigma_1}(\sigma_2 - s)\log s}}{\sin\left(\frac{\pi k}{2(\sigma_2 - \sigma_1)}s\right)} \end{aligned} \tag{10}\]
zu Hilfe, welche für reelle $s > 0$ durch den reellen Logarithmus definiert, in der längs der reellen Achse von $0$ bis $-\infty$ aufgeschnittenen Ebene meromorph ist und insbesondere regulär für
\[\sigma_1 \leq \sigma \leq \sigma_2, \quad t > 0\]
und
\[\sigma_1 \leq \sigma \leq \sigma_2, \quad t < 0.\]
Für $\sigma_1 \leq \sigma \leq \sigma_2$ ist gleichmäßig bei wachsendem positivem $t$
\FA{237-11}\[\begin{aligned} \left|e^{\frac{k}{\sigma_2 - \sigma_1}(\sigma_2 - s)\log s}\right| &= e^{\frac{k}{\sigma_2 - \sigma_1}\Re((\sigma_2 - \sigma - ti)\log(\sigma + ti))} \\ &= e^{\frac{k}{\sigma_2 - \sigma_1}\Re\left((\sigma_2 - \sigma - ti)\left(\log t + \frac{\pi}{2}i + O\left(\frac{1}{t}\right)\right)\right)} \\ &= e^{\frac{k}{\sigma_2 - \sigma_1}\left((\sigma_2 - \sigma)\log t + \frac{\pi}{2}t + O(1)\right)} \\ &= e^{\frac{\pi k}{2(\sigma_2 - \sigma_1)}t}\, t^{k\frac{\sigma_2 - \sigma}{\sigma_2 - \sigma_1}} e^{O(1)}. \end{aligned} \tag{11}\]

\Pg{852}Andererseits ist
\[\left|\frac{1}{\sin\left(\frac{\pi k}{2(\sigma_2 - \sigma_1)}s\right)}\right| = \frac{2}{\left|e^{\frac{\pi k}{2(\sigma_2 - \sigma_1)}(-t + \sigma i)} - e^{\frac{\pi k}{2(\sigma_2 - \sigma_1)}(t - \sigma i)}\right|};\]
im Nenner der rechten Seite hat das erste Glied wegen
\[\left|e^{\frac{\pi k}{2(\sigma_2 - \sigma_1)}(-t + \sigma i)}\right| = e^{-\frac{\pi k}{2(\sigma_2 - \sigma_1)}t}\]
gleichmäßig für $t = \infty$ den Limes $0$; der Quotient des zweiten Gliedes durch
\[e^{\frac{\pi k}{2(\sigma_2 - \sigma_1)}t}\]
hat den absoluten Betrag $1$. Daher ist für $\sigma_1 \leq \sigma \leq \sigma_2$ gleichmäßig bei wachsendem positivem $t$
\FA{237-12}\[\frac{1}{\sin\left(\frac{\pi k}{2(\sigma_2 - \sigma_1)}s\right)} = e^{-\frac{\pi k}{2(\sigma_2 - \sigma_1)}t} e^{O(1)}. \tag{12}\]

Aus \FR{237-10}{(10)}, \FR{237-11}{(11)} und \FR{237-12}{(12)} folgt für $\sigma_1 \leq \sigma \leq \sigma_2$ gleichmäßig bei wachsendem positivem $t$
\[g(s) = t^{k\frac{\sigma_2 - \sigma}{\sigma_2 - \sigma_1}} e^{O(1)},\]
also bei wachsendem $|t|$
\[g(s) = |t|^{k\frac{\sigma_2 - \sigma}{\sigma_2 - \sigma_1}} e^{O(1)};\]
d. h. es gibt zwei positive Konstanten $A$ und $B$ derart, daß für $\sigma_1 \leq \sigma \leq \sigma_2$, $|t| \geq 1$
\FA{237-13}\[A|t|^{k\frac{\sigma_2 - \sigma}{\sigma_2 - \sigma_1}} < |g(s)| < B|t|^{k\frac{\sigma_2 - \sigma}{\sigma_2 - \sigma_1}} \tag{13}\]
ist.

Ich setze nun
\[\frac{f(s)}{g(s)} = F(s).\]
Diese Funktion erfüllt, $t_0 = 1$ gesetzt, alle Voraussetzungen des ersten Hilfssatzes; denn erstens ist $g(s)$ für $\sigma_1 \leq \sigma \leq \sigma_2$, $t \geq 1$ von Null verschieden, also $f(s)$\Sic{50} ebenda regulär. Zweitens ist für $\sigma = \sigma_1$ und wachsendes $t$ nach \FR{237-6}{(6)} und der ersten Hälfte von \FR{237-13}{(13)}
\[\begin{aligned} F(s) &= O\left(\frac{t^k}{t^{k\frac{\sigma_2 - \sigma_1}{\sigma_2 - \sigma_1}}}\right) \\ &= O(1), \end{aligned}\]
\Pg{853}ferner für $\sigma = \sigma_2$ und wachsendes $t$ nach \FR{237-7}{(7)} und der ersten Hälfte von \FR{237-13}{(13)}
\[\begin{aligned} F(s) &= O\left(\frac{1}{t^{k\frac{\sigma_2 - \sigma_2}{\sigma_2 - \sigma_1}}}\right) \\ &= O(1). \end{aligned}\]
Drittens ist nach \FR{237-8}{(8)} und der ersten Hälfte von \FR{237-13}{(13)} für $\sigma_1 \leq \sigma \leq \sigma_2$ gleichmäßig
\[\begin{aligned} F(s) &= O\left(\frac{t^c}{t^{k\frac{\sigma_2 - \sigma}{\sigma_2 - \sigma_1}}}\right) \\ &= O\left(\frac{t^c}{t^0}\right) \\ &= O(t^c). \end{aligned}\]

Nach dem ersten Hilfssatz ist also für $\sigma_1 \leq \sigma \leq \sigma_2$, $t \geq 1$
\[F(s) = O(1),\]
folglich in Verbindung mit der zweiten Hälfte von \FR{237-13}{(13)} für $\sigma_1 \leq \sigma \leq \sigma_2$
\[f(s) = O\left(t^{k\frac{\sigma_2 - \sigma}{\sigma_2 - \sigma_1}}\right).\]

Ganz ebenso ergibt sich für $\sigma_1 \leq \sigma \leq \sigma_2$ und negatives $t$
\[f(s) = O\left((-t)^{k\frac{\sigma_2 - \sigma}{\sigma_2 - \sigma_1}}\right),\]
also zusammenfassend die Behauptung \FR{237-9}{(9)}.

\Sect{238}{§~238.\SourceMark{238}}{Hinreichende Bedingungen für die Konvergenz in einem Teil einer gegebenen Halbebene.}{§ 238. Hinreichende Bedingungen für die Konvergenz in einem Teil einer gegebenen Halbebene.}

\AtKey{\Here-th-2528}\textbf{Satz 54:} {\itshape Es sei für jedes $\delta > 0$
\[a_n = O(e^{\lambda_n \delta}),\]
also die Reihe
\FA{238-1}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{1}\]
für $\sigma > l$ absolut konvergent. Die hier durch die Reihe definierte Funktion $f(s)$ sei für $\sigma > \eta$ regulär; ein festes $k > 0$ sei so beschaffen, daß für $\sigma > \eta$ gleichmäßig
\[f(s) = O(|t|^k)\]
\Pg{854}ist. Dann ist \FR{238-1}{(1)} für
\[\sigma > \frac{\eta + kl}{1 + k}\]
konvergent.\par}

Natürlich enthält dies den Satz \Go{\Here-th-2495}{52}; denn unter seinen Voraussetzungen ist nach Satz \Go{\Here-th-2528}{54} die Reihe \FR{238-1}{(1)} bei jedem $\delta > 0$ für
\[\sigma > \frac{\eta + \delta l}{1 + \delta},\]
d. h. eben für $\sigma > \eta$ konvergent.

\textbf{Beweis:} Da für $\eta \geq l$ der Satz wegen
\[\begin{aligned} \frac{\eta + kl}{1 + k} &\geq \frac{l + kl}{1 + k} \\ &= l \end{aligned}\]
trivial ist, darf $\eta < l$ angenommen werden. Alsdann ist der in der Behauptung auftretende Wert
\[\begin{aligned} \frac{\eta + kl}{1 + k} &< \frac{l + kl}{1 + k} \\ &= l, \end{aligned}\]
aber
\[\begin{aligned} \frac{\eta + kl}{1 + k} &> \frac{\eta + k\eta}{1 + k} \\ &= \eta. \end{aligned}\]

Es sei
\[l \geq \gamma > \frac{\eta + kl}{1 + k};\]
dann ist die Existenz von
\[\lim\limits_{m = \infty} \sum\limits_{n=1}^{m} a_n e^{-\lambda_n \gamma} = \lim\limits_{m = \infty} \sum\limits_{\lambda_n < w_m} a_n e^{-\lambda_n \gamma}\]
zu beweisen.

Ich verstehe unter $\varepsilon < \gamma - \eta$ und $g$ positive Konstanten, über die noch verfügt werden wird, und setze
\[\begin{aligned} \omega &= \omega(m) \\ &= e^{w_m g}. \end{aligned}\]

Wie beim Beweise des Satzes \Go{\Here-th-2495}{52} (damalige Formel \FR{238-2}{(2)}, wo jetzt $\gamma - \varepsilon$ statt $\eta$ geschrieben wird), ist hier\footnote{In der Tat ist hier $f(s + \gamma)$ eine für $\sigma = l - \gamma + \varepsilon$ absolut konvergente Dirichletsche Reihe.} \Pg{855}
\FA{238-2}\[\begin{aligned} 2\pi i\sum\limits_{n=1}^{m} a_n e^{-\lambda_n\gamma} &= \int\limits_{l-\gamma+\varepsilon-\omega i}^{l-\gamma+\varepsilon+\omega i} \frac{e^{w_m s}}{s} f(s+\gamma)\,ds + O\left(\frac{e^{w_m(l-\gamma+\varepsilon)}}{\omega}\right) \\ &= \int\limits_{l-\gamma+\varepsilon-\omega i}^{l-\gamma+\varepsilon+\omega i} \frac{e^{w_m s}}{s} f(s+\gamma)\,ds + O\left(e^{w_m(l-\gamma-g+\varepsilon)}\right). \end{aligned} \tag{2}\]

Es werde nun der Cauchysche Satz auf das Rechteck mit den Ecken $l-\gamma+\varepsilon\pm\omega i$, $\eta-\gamma+\varepsilon\pm\omega i$ angewendet, auf und in welchem wegen
\[\begin{aligned} (\eta-\gamma+\varepsilon)+\gamma &= \eta+\varepsilon \\ &> \eta \end{aligned}\]
und
\[\begin{aligned} \eta-\gamma+\varepsilon &< 0, \\ l-\gamma+\varepsilon &> 0 \end{aligned}\]
der Integrand mit eventueller Ausnahme des sicher darin gelegenen Punktes $s=0$ regulär ist. Unter allen Umständen liefert \FR{238-2}{(2)}
\FA{238-3}\[\begin{aligned} 2\pi i\left(\sum\limits_{n=1}^{m} a_n e^{-\lambda_n\gamma} - f(\gamma)\right) &= O\left(e^{w_m(l-\gamma-g+\varepsilon)}\right) + \int\limits_{l-\gamma+\varepsilon-\omega i}^{\eta-\gamma+\varepsilon-\omega i} \frac{e^{w_m s}}{s} f(s+\gamma)\,ds \\ &\quad + \int\limits_{\eta-\gamma+\varepsilon-\omega i}^{\eta-\gamma+\varepsilon+\omega i} \frac{e^{w_m s}}{s} f(s+\gamma)\,ds + \int\limits_{\eta-\gamma+\varepsilon+\omega i}^{l-\gamma+\varepsilon+\omega i} \frac{e^{w_m s}}{s} f(s+\gamma)\,ds \\ &= O\left(e^{w_m(l-\gamma-g+\varepsilon)}\right) + I_1 + I_2 + I_3. \end{aligned} \tag{3}\]

Hierin ist
\FA{238-4}\[\begin{aligned} I_2 &= O\left(e^{w_m(\eta-\gamma+\varepsilon)} \int\limits_{1}^{\omega} \frac{t^k}{t}\,dt\right) \\ &= O\left(e^{w_m(\eta-\gamma+\varepsilon)}\,\omega^k\right) \\ &= O\left(e^{w_m(\eta-\gamma+kg+\varepsilon)}\right). \end{aligned} \tag{4}\]

Zur Abschätzung von $I_3$ wende ich den zweiten Hilfssatz des \Go{\Here-s-237}{§~237} an: Auf unser $f(s)$,
\[\begin{aligned} \sigma_1 &= \eta+\varepsilon, \\ \sigma_2 &= l+\varepsilon. \end{aligned}\]
Seine Voraussetzungen sind offenbar erfüllt. Also ist im Intervall $\eta+\varepsilon \leq \sigma \leq l+\varepsilon$ gleichmäßig
\[f(s) = O\left(|t|^{k\frac{l+\varepsilon-\sigma}{l-\eta}}\right),\]
\Pg{856}d. h. für $\eta-\gamma+\varepsilon \leq \sigma \leq l-\gamma+\varepsilon$ gleichmäßig
\[f(s+\gamma) = O\left(|t|^{k\frac{l-\gamma+\varepsilon-\sigma}{l-\eta}}\right).\]
Daher ist
\[\begin{aligned} I_3 &= O\int\limits_{\eta-\gamma+\varepsilon}^{l-\gamma+\varepsilon} \frac{e^{w_m\sigma}}{\omega}\,\omega^{k\frac{l-\gamma+\varepsilon-\sigma}{l-\eta}}\,d\sigma \\ &= O\int\limits_{\eta-\gamma+\varepsilon}^{l-\gamma+\varepsilon} e^{w_m\left(\sigma\left(1-\frac{kg}{l-\eta}\right)+\left(-1+\frac{k}{l-\eta}(l-\gamma+\varepsilon)\right)g\right)}\,d\sigma, \end{aligned}\]
also, da die lineare Funktion von $\sigma$ im Exponenten ihren größten Wert am Anfang oder Ende des Intervalls erreicht\footnote{Wenn sie konstant ist, erreicht sie ihren größten Wert überall, also gewiß auch in den Endpunkten.},
\FA{238-5}\[\begin{aligned} I_3 &= O\left(\frac{e^{w_m(\eta-\gamma+\varepsilon)}}{\omega}\,\omega^{k\frac{l-\gamma+\varepsilon-(\eta-\gamma+\varepsilon)}{l-\eta}}\right) + O\left(\frac{e^{w_m(l-\gamma+\varepsilon)}}{\omega}\,\omega^{k\frac{l-\gamma+\varepsilon-(l-\gamma+\varepsilon)}{l-\eta}}\right) \\ &= O\left(e^{w_m(\eta-\gamma+\varepsilon)}\,\omega^{k-1}\right) + O\left(e^{w_m(l-\gamma+\varepsilon)}\,\omega^{-1}\right) \\ &= O\left(e^{w_m(\eta-\gamma+(k-1)g+\varepsilon)}\right) + O\left(e^{w_m(l-\gamma-g+\varepsilon)}\right). \end{aligned} \tag{5}\]
Das erste Glied rechts in \FR{238-5}{(5)} ist gegen die Abschätzung \FR{238-4}{(4)} von $I_2$ zu vernachlässigen; das zweite kam schon in \FR{238-3}{(3)} vor.

Da $I_1$ aus Symmetriegründen dieselbe Abschätzung \FR{238-5}{(5)} liefert, ergibt sich aus \FR{238-3}{(3)}, \FR{238-4}{(4)} und \FR{238-5}{(5)}
\FA{238-6}\[\sum\limits_{n=1}^{m} a_n e^{-\lambda_n\gamma} - f(\gamma) = O\left(e^{w_m(l-\gamma-g+\varepsilon)}\right) + O\left(e^{w_m(\eta-\gamma+kg+\varepsilon)}\right). \tag{6}\]

$g$ werde nun so gewählt, daß beide Exponenten gleich werden; d. h. es werde
\[g = \frac{l-\eta}{1+k}\]
gesetzt, was wirklich positiv ist. Dann ist jener gemeinsame Wert der Exponenten in \FR{238-6}{(6)}
\[l-\gamma-\frac{l-\eta}{1+k}+\varepsilon = \frac{\eta+kl}{1+k}-\gamma+\varepsilon,\]
also bei passender Wahl des positiven $\varepsilon$ negativ, womit der Satz \Go{\Here-th-2528}{54} bewiesen ist.

\Pg{857}Er läßt sich wegen
\[l-\frac{\eta+kl}{1+k} = \frac{l-\eta}{1+k}\]
für $\eta<l$ auch so interpretieren. Wenn
\[a_n = O\left(e^{\lambda_n\delta}\right)\]
ist und $f(s)$ über $l$ hinaus in einem Streifen der Dicke $D$ regulär und $O(|t|^k)$ ist ($k>0$), so ist die Reihe \FR{238-1}{(1)} über $l$ hinaus in einem Streifen der Dicke $\frac{D}{1+k}$ konvergent.

\AtKey{\Here-th-2540}\textbf{Satz 55:} {\itshape Es seien alle Voraussetzungen des Satzes \Go{\Here-th-2528}{54} erfüllt und außerdem
\[\eta+kl<0.\]
Dann konvergiert die Reihe \FR{238-1}{(1)} für
\[\sigma>\eta+kl.\]
\par}

Für
\[\eta+kl \geq 0\]
wäre dies auch richtig, aber nichts Neues, da alsdann
\[\frac{\eta+kl}{1+k} \leq \eta+kl\]
ist.

Der Satz \Go{\Here-th-2540}{55} besagt wegen
\[l-(\eta+kl) = D-kl\]
die Konvergenz über $l$ hinaus in einem Streifen der Dicke $D-kl$.

\textbf{Beweis:} Es sei $\beta$ die Konvergenzabszisse von \FR{238-1}{(1)}; wenn
\[\beta = -\infty\]
ist, ist die Behauptung trivial. Wenn $\beta$ endlich ist, ist für jedes $\delta>0$
\[a_n = O\left(e^{\lambda_n(\beta+\delta)}\right).\]
Ich setze
\[a_n e^{-\lambda_n\beta} = a'_n,\]
so daß
\[a'_n = O\left(e^{\lambda_n\delta}\right)\]
ist, und führe statt $s$ die neue komplexe Variable
\[\begin{aligned} s' &= s-\beta \\ &= \sigma'+t'i \end{aligned}\]
\Pg{858}ein. Dann ist die für $\sigma'>l$ durch
\FA{238-7}\[\begin{aligned} f(s) &= \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \\ &= \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n\beta} e^{-\lambda_n(s-\beta)} \\ &= \sum\limits_{n=1}^{\infty} a'_n e^{-\lambda_n s'} \\ &= g(s') \end{aligned} \tag{7}\]
definierte analytische Funktion von $s'$ für
\[\sigma'>\eta-\beta\]
regulär; für
\[\sigma'>\eta-\beta\]
ist außerdem
\[\begin{aligned} g(s') &= O(|t|^k) \\ &= O(|t'|^k). \end{aligned}\]
Daher konvergiert nach dem Satze \Go{\Here-th-2528}{54} die Reihe \FR{238-7}{(7)} für
\[\sigma'>\frac{\eta-\beta+kl}{1+k},\]
also die Reihe \FR{238-1}{(1)} für
\[\sigma>\frac{\eta-\beta+kl}{1+k}+\beta.\]
Daher ist
\[\begin{aligned} \beta &\leq \frac{\eta-\beta+kl}{1+k}+\beta, \\ 0 &\leq \frac{\eta-\beta+kl}{1+k}, \\ \beta &\leq \eta+kl, \end{aligned}\]
womit der Satz \Go{\Here-th-2540}{55} bewiesen ist.

Aus dem Satz \Go{\Here-th-2528}{54} ergibt sich noch eine interessante Folgerung:

\AtKey{\Here-th-2545}\textbf{Satz 56:} {\itshape Es sei für alle $\delta>0$
\[a_n = O(e^{\lambda_n\delta}),\]
aber für kein $\varepsilon>0$
\[a_n = O(e^{-\lambda_n\varepsilon});\]
mit anderen Worten, es sei
\[\limsup\limits_{n=\infty} \frac{\log|a_n|}{\lambda_n} = 0.\]
\Pg{859}Wenn $E > l$ ist und für $\sigma > l - E$
\[f(s) = O(|t|^k)\]
ist, so ist
\[k \geq \frac{E}{l} - 1.\]
\par}

\textbf{Beweis:} $k$ darf $> 0$ angenommen werden. Nach dem Satz \Go{\Here-th-2528}{54}, in welchem $\eta = l - E$ gesetzt werden kann, konvergiert die Reihe \FR{238-1}{(1)} für
\[\begin{aligned} \sigma &> \frac{l - E + kl}{1 + k} \\ &= l - \frac{E}{1 + k}; \end{aligned}\]
wäre nun
\[k < \frac{E}{l} - 1,\]
so wäre jene Schranke
\[\begin{aligned} l - \frac{E}{1 + k} &< l - \frac{E}{\frac{E}{l}} \\ &= 0; \end{aligned}\]
also wäre für ein gewisses $\varepsilon > 0$
\[a_n = O(e^{-\lambda_n \varepsilon}),\]
gegen die Annahme.

Die Sätze \Go{\Here-th-2528}{54} und \Go{\Here-th-2540}{55} besagen zusammenfassend die Konvergenz von \FR{238-1}{(1)} für
\[\sigma > \operatorname{Min.} \left(\frac{\eta + kl}{1 + k},\ \eta + kl\right).\]
Sie lassen sich leicht in eine Form setzen, in der auf die Annahme
\[a_n = O(e^{\lambda_n \delta})\]
verzichtet wird:

\AtKey{\Here-th-2548}\textbf{Satz 57:} {\itshape Es sei die Reihe
\FA{238-1b}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{1}\]
für $\sigma > H$ konvergent. Die hier durch die Reihe definierte Funktion sei für $\sigma > \eta$ regulär, und für $\sigma > \eta$ sei gleichmäßig
\[f(s) = O(|t|^k),\]
wo $k > 0$ ist. Dann ist \FR{238-1b}{(1)} für
\[\sigma > \eta + kl\]
konvergent.\par}

\Pg{860}\textbf{Beweis:} Wenn
\[\begin{aligned} a_n e^{-\lambda_n H} &= a'_n, \\ s' &= s - H \\ &= \sigma' + t'i \end{aligned}\]
gesetzt wird, ist mit Rücksicht auf
\[a'_n = O(e^{\lambda_n \delta})\]
die durch
\[\sum\limits_{n=1}^{\infty} a'_n e^{-\lambda_n s'}\]
definierte Funktion von $s'$ für $\sigma' > \eta - H$ regulär und gleichmäßig
\[\begin{aligned}{}&= O(|t|^k) \\ &= O(|t'|^k). \end{aligned}\]
Nach den Sätzen \Go{\Here-th-2528}{54} und \Go{\Here-th-2540}{55} konvergiert also die Reihe
\[\sum\limits_{n=1}^{\infty} a'_n e^{-\lambda_n s'}\]
für
\[\sigma' > \operatorname{Min.} \left(\frac{\eta - H + kl}{1 + k},\ \eta - H + kl\right),\]
d. h. die Reihe \FR{238-1b}{(1)} für
\[\begin{aligned} \sigma &> H + \operatorname{Min.} \left(\frac{\eta - H + kl}{1 + k},\ \eta - H + kl\right) \\ &= \operatorname{Min.} \left(\frac{\eta + k(H + l)}{1 + k},\ \eta + kl\right). \end{aligned}\]

Das Teilresultat
\[\sigma > \frac{\eta + k(H + l)}{1 + k}\]
ist hierbei wertlos. Denn

1. im Falle
\[\eta + kl \geq H\]
ist
\[\begin{aligned} \eta + kH + kl &\geq H + kH, \\ \frac{\eta + k(H + l)}{1 + k} &\geq H; \end{aligned}\]

2. im Falle
\[\eta + kl < H\]
\Pg{861}ist
\[\begin{aligned} \eta - H + kl &< \frac{\eta - H + kl}{1 + k}, \\ \eta + kl &< \frac{\eta + k(H + l)}{1 + k}. \end{aligned}\]

Das Ergebnis lautet also: \FR{238-1b}{(1)} konvergiert für
\[\sigma > \eta + kl.\]

\setcounter{footnote}{0}\PaperStart{82}{81. Anwendungen.}
\PartTitle{Einundachtzigstes Kapitel.}{Anwendungen.}

\Sect{239}{§~239.\SourceMark{239}}{Darstellung von Dirichletschen Reihen, welche in einer Halbebene nicht verschwinden.}{§ 239. Darstellung von Dirichletschen Reihen, welche in einer Halbebene nicht verschwinden.}

Dieser Paragraph stellt eine Anwendung des Satzes \Go{\Here-th-2505}{53} dar.

Nach dem Satz \Go{\Here-th-2180}{18} läßt sich jede für $\sigma > \alpha$ konvergente und ein absolutes Konvergenzgebiet besitzende Dirichletsche Reihe\footnote{Ich schreibe mit Absicht statt $\lambda$ hier einen anderen Buchstaben.}
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-l_n s},\]
wo (ohne Beschränkung der Allgemeinheit) $a_1 \neq 0$ ist, ohne daß die $l_n$ Einschränkungen unterworfen sind, in einer gewissen Halbebene $\sigma > G$ in die Form
\FA{239-1}\[f(s) = e^{-l_1 s + g(s)} \tag{1}\]
setzen, wo
\FA{239-2}\[g(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s} \tag{2}\]
eine dort absolut konvergente Dirichletsche Reihe ist.\footnote{Umgekehrt definiert natürlich im Falle des Vorhandenseins eines absoluten Konvergenzgebietes von \FR{239-2}{(2)} die rechte Seite von \FR{239-1}{(1)} eine ebenda absolut konvergente Dirichletsche Reihe.} Der Beweis zeigte die Gültigkeit von \FR{239-1}{(1)} nicht etwa für $\sigma > \alpha$ und konnte es auch nicht, da ja z. B. beim Vorhandensein einer Nullstelle von $f(s)$ in der Halbebene $\sigma > \alpha$ die durch $g(s)$ für $\sigma > G$ definierte Funktion nicht einmal für $\sigma > \alpha$ regulär ist. Es besteht nun aber, falls, wie \Pg{862}stets in diesem Teil, die $\lambda_n$ (nicht die $l_n$) bis auf weiteres (bis zum Satz \Go{\Here-th-2568}{60} einschließlich) die Einschränkungen des \Go{\Here-s-235}{§~235} erfüllen\footnote{Daraus folgt gewiß, daß, wenn die Reihe \FR{239-2}{(2)} ein Konvergenzgebiet besitzt, die formal nach \FR{239-1}{(1)} gebildete Reihe $f(s)$ ein absolutes Konvergenzgebiet hat.}, der merkwürdige

\AtKey{\Here-th-2558}\textbf{Satz 58:} {\itshape Wenn die Reihe
\[\sum\limits_{n=1}^{\infty} a_n e^{-l_n s}\]
für $\sigma > \beta$ konvergiert und von Null verschieden ist, so ist die Reihe
\[\sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
für $\sigma > \beta$ konvergent.\par}

Das Überraschende liegt darin, daß ja bekanntlich aus der Regularität einer Funktion für $\sigma > \beta$ und ihrer Entwickelbarkeit in eine Dirichletsche Reihe für $\sigma > G$ keineswegs die Konvergenz dieser Reihe für $\sigma > \beta$ folgt.

Der Satz \Go{\Here-th-2558}{58} umfaßt den Fall $\lambda_n = \log n$, also auch den Fall $l_n = \log n$, d. h. den Fall, daß die Reihe $f(s)$, von der man ausgeht, vom Typus
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
ist.

Ich beweise an Stelle des Satzes \Go{\Here-th-2558}{58} gleich den allgemeineren

\AtKey{\Here-th-2562}\textbf{Satz 59:} {\itshape Es sei die durch die Reihe
\FA{239-3}\[\sum\limits_{n=1}^{\infty} a_n e^{-l_n s} \tag{3}\]
in ihrem Konvergenzgebiet definierte analytische Funktion $f(s)$ für $\sigma > \beta$ regulär und von Null verschieden; es sei ferner bei festem $\delta > 0$ für $\sigma \geq \beta + \delta$ gleichmäßig
\[f(s) e^{l_1 s} = O(|t|^k)\]
mit einem konstanten $k$ oder auch nur gleichmäßig
\[f(s) e^{l_1 s} = O\left(e^{|t|^{\varepsilon}}\right)\]
mit jedem konstanten $\varepsilon$; dann ist die Reihe
\FA{239-4}\[\sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s} \tag{4}\]
für $\sigma > \beta$ konvergent.\par}

\Pg{863}Es wird also bei Satz \Go{\Here-th-2562}{59} nicht mehr Konvergenz von $f(s)$ für $\sigma > \beta$ vorausgesetzt. Der Satz \Go{\Here-th-2558}{58} ist offenbar hierin enthalten, da nach Satz \Go{\Here-th-2413}{45} aus der Konvergenz von $f(s)$ für $\sigma > \beta$ im Gebiete $\sigma \geq \beta + \delta$ die gleichmäßige Gültigkeit von
\[f(s)e^{l_1 s} = o(|t|)\]
folgt.

\textbf{Beweis:} Es seien $\delta > 0$ und $\varepsilon > 0$ fest. Für $\sigma \geq \beta + \delta$ ist
\[\left|f(s)e^{l_1 s}\right| < c_1 e^{|t|^{\varepsilon}};\]
wenn $g(s)$ die durch die Reihe \FR{239-4}{(4)} für $\sigma > G$ definierte, für $\sigma > \beta$ reguläre Funktion bezeichnet, ist also für $\sigma \geq \beta + \delta$
\[\begin{gathered} \left|e^{g(s)}\right| < c_1 e^{|t|^{\varepsilon}}, \\ e^{\Re g(s)} < c_1 e^{|t|^{\varepsilon}}, \\ \Re g(s) < c_2 + |t|^{\varepsilon}, \end{gathered}\]
also für $\sigma \geq \beta + \delta$, $|t| \geq 1$
\FA{239-5}\[\Re g(s) < c_3 |t|^{\varepsilon}. \tag{5}\]

In die Formel des \Go{\Here-s-73}{§~73}
\FA{239-6}\[|F(s)| \leq |\Im F(s_0)| + |\Re F(s_0)| \frac{r + \varrho}{r - \varrho} + 2A \frac{\varrho}{r - \varrho} \tag{6}\]
setze ich ein:
\[\begin{gathered} F(s) = g(s), \\ s_0 = \sigma_0 + ti, \end{gathered}\]
wo $\sigma_0$ eine fest oberhalb $\beta + 2\delta$ und oberhalb der Grenzgeraden absoluter Konvergenz von \FR{239-4}{(4)} gewählte Zahl ist,
\[r = \sigma_0 - \beta - \delta\]
und
\[\varrho = \sigma_0 - \beta - 2\delta.\]
Für $|t| \geq 1 + \sigma_0 - \beta - \delta = t_0$ gehören alle Punkte $u$, $v$ des Kreises $|s - s_0| \leq r$ dem Gebiet
\[u \geq \beta + \delta, \quad |v| \geq 1\]
an. Wegen
\[\begin{gathered} |\Re F(s_0)| < c_4, \\ |\Im F(s_0)| < c_5 \end{gathered}\]
und der aus \FR{239-5}{(5)} fließenden Abschätzung
\[\begin{aligned} A &< c_3 (|t| + \sigma_0 - \beta - \delta)^{\varepsilon} \\ &< c_6 |t|^{\varepsilon} \end{aligned}\]
\Pg{864}ist nach \FR{239-6}{(6)} im Kreise $|s - s_0| \leq \varrho$, also speziell für $s = \sigma + ti$, $\beta + 2\delta \leq \sigma \leq \sigma_0$, $|t| \geq t_0$
\[\begin{aligned} |g(s)| &< c_4 + c_5 \frac{r + \varrho}{r - \varrho}\Sic{51} + 2c_6 |t|^{\varepsilon} \frac{\varrho}{r - \varrho} \\ &< c_7 |t|^{\varepsilon}. \end{aligned}\]
Außerdem ist natürlich für $s = \sigma + ti$, $\sigma \geq \sigma_0$, $|t| \geq t_0$
\[|g(s)| < c_8 |t|^{\varepsilon}.\]
Daher ist, was auch das feste positive $\varepsilon$ sei, für $\sigma \geq \beta + 2\delta$ gleichmäßig
\[g(s) = O(|t|^{\varepsilon}).\]

Nach dem Satz \Go{\Here-th-2505}{53} ist also die Reihe \FR{239-4}{(4)} für $\sigma > \beta + 2\delta$ konvergent, d. h., da $\delta > 0$ beliebig klein war, für $\sigma > \beta$, und der Satz \Go{\Here-th-2562}{59} ist bewiesen.

Eine interessante Folgerung ist der

\AtKey{\Here-th-2568}\textbf{Satz 60:} {\itshape Es habe die Dirichletsche Reihe \FR{239-3}{(3)} die endliche Gerade $\sigma = \gamma$ als Grenze der absoluten Konvergenz; die durch \FR{239-3}{(3)} definierte Funktion $f(s)$ sei auf dieser Geraden und darüber hinaus in einem Streifen von größerer Dicke als $l$, d. h. von der Dicke $l + \delta$, wo $\delta > 0$ ist, regulär, und es sei für $\sigma > \gamma - l - \delta$ gleichmäßig
\[f(s)e^{l_1 s} = O\left(e^{|t|^{\varepsilon}}\right);\]
dann gehört der Halbebene $\sigma > \gamma - l - \delta$ mindestens eine Nullstelle der Funktion $f(s)$ an.\par}

\textbf{Beweis:} Wäre für $\sigma > \gamma - l - \delta$
\[f(s) \neq 0,\]
so wäre nach dem Satz \Go{\Here-th-2562}{59} die Reihe \FR{239-4}{(4)} für $\sigma > \gamma - l - \delta$ konvergent, also für $s = \gamma - \frac{\delta}{2}$ absolut konvergent; folglich wäre die Reihe \FR{239-3}{(3)} für $s = \gamma - \frac{\delta}{2}$ absolut konvergent. Damit ist der Satz \Go{\Here-th-2568}{60} bewiesen.

Er gilt insbesondere für Reihen des Spezialtypus
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}.\]
Es ist nicht ohne Interesse, für diesen Typus\footnote{Man vergesse nicht, daß $a_1$ von Null verschieden angenommen war.}, wenn obendrein die Voraussetzung
\[f(s) = O\left(e^{|t|^{\varepsilon}}\right)\]
\Pg{865}durch die mehr verlangende
\[f(s) = O(|t|^k)\]
bei einem $k > 0$ ersetzt wird, einen einfacheren Beweis anzuführen, welcher den Satz \Go{\Here-th-2562}{59} nicht benutzt und damit die Heranziehung des Satzes aus \Go{\Here-s-73}{§~73} vermeidet.

Es gibt ein $G \geq \gamma$, so daß $g(s)$ für $\sigma > G$ absolut konvergiert; dann ist für jedes ganzzahlige $m \geq 1$ die Funktion
\[(f(s))^{\frac{1}{m}} = e^{\frac{1}{m} g(s)}\]
für $\sigma > G$ regulär und in eine dort absolut konvergente Dirichletsche Reihe $f_m(s)$ vom Spezialtypus entwickelbar\footnote{Daß $(f(s))^{\frac{1}{m}}$ in eine solche Reihe entwickelbar ist, läßt sich natürlich auch ohne Einführung des $g(s)$ nach dem binomischen Satz genau so begründen, wie beim Beweise des Satzes \Go{\Here-th-2180}{18} die Darstellung von $f(s)$ als $e^{g(s)}$ begründet wurde. Für alle hinreichend großen $\sigma$ ist nämlich
\[\left|\frac{a_2}{2^s}\right| + \left|\frac{a_3}{3^s}\right| + \cdots < |a_1|,\]
also durch Anwendung der Binomialreihe
\[\left(a_1 + \frac{a_2}{2^s} + \frac{a_3}{3^s} + \cdots\right)^{\frac{1}{m}} = a_1^{\frac{1}{m}} \left(1 + \frac{1}{m a_1} \left(\frac{a_2}{2^s} + \frac{a_3}{3^s} + \cdots\right) + \cdots\right),\]
wo beliebig umgeordnet werden darf.}. Wäre nun der Satz falsch, d. h. wäre für $\sigma > \gamma - 1 - \delta$
\[f(s) \neq 0,\]
so wäre die durch die Reihe definierte Funktion $f_m(s)$ für $\sigma > \gamma - 1 - \delta$ regulär und
\[O\left(|t|^{\frac{k}{m}}\right).\]
Nach dem Satz \Go{\Here-th-2548}{57} konvergiert also die Dirichletsche Reihe $f_m(s)$ für
\[\sigma > \gamma - 1 - \delta + \frac{k}{m},\]
d. h., wenn nur das $m$ hinreichend groß gewählt ist, für $\sigma > \gamma - 1 - \frac{\delta}{2}$, also alsdann absolut für $s = \gamma - \frac{\delta}{4}$. Alsdann wäre aber auch die Reihe für
\[(f_m(s))^m = f(s)\]
für $s = \gamma - \frac{\delta}{4}$ absolut konvergent, entgegen der Definition von $\gamma$.

\Pg{866}\textbf{Beispiel:} Es sei $\chi(n)$ ein Nicht-Hauptcharakter nach irgend einem Modul und
\[L(s) = \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s}\]
unsere alte, für $\sigma > 0$ und nicht weiter konvergente, für $\sigma > 1$ und nicht weiter absolut konvergente Dirichletsche Reihe. $L(s)$ definiert, wie wir in \Go{\Here-s-124}{§~124} ohne Benutzung der viel tiefer liegenden Funktionalgleichung durch partielle Summation bewiesen haben, eine für $\sigma > -1$ reguläre Funktion, die zufolge der damaligen Formeln offenbar für $\sigma > -\delta$, wo $0 < \delta < 1$ und $\delta$ fest ist, der Abschätzung
\[L(s) = O(|t|^2)\]
gleichmäßig genügt. Der Satz \Go{\Here-th-2568}{60} (und zwar sogar sein zuletzt einfacher bewiesener Spezialfall) besagt also, daß nach Annahme eines $\delta > 0$ die Funktion nicht für $\sigma > -\delta$ von Null verschieden sein kann. Wir hatten seinerzeit in \Go{\Here-s-130}{§~130} die Existenz der nicht trivialen Wurzeln von $L(s)$ nur vermittelst der Funktionalgleichung erschlossen (auch die der trivialen, welche jedoch direkter festzustellen gewesen wäre). Im Falle
\[\chi(-1) = 1\]
ist nun die triviale Wurzel $0$ vorhanden; aber im Falle
\[\chi(-1) = -1\]
ist ja $0$ keine Wurzel, und doch haben wir hier als Anwendung unseres allgemeinen Satzes für jedes $\delta > 0$ die Existenz einer der Halbebene $\sigma > -\delta$ angehörigen Wurzel der Funktion $L(s)$ erschlossen. Wir wissen von früher, daß jede solche Wurzel, wenn nur $\delta < 1$ ist, in Wahrheit dem Streifen $0 < \sigma < 1$ angehört.

Nun wollen wir aber über unsere spezielle Funktion $L(s)$ aus dem Satz \Go{\Here-th-2558}{58} auch etwas Neues herausholen. Es bezeichne $\Theta$ die obere Grenze der reellen Teile der Nullstellen von $L(s)$. Zufolge der Funktionalgleichung ist
\[\frac{1}{2} \leq \Theta \leq 1;\]
denn sonst wäre $L(s)$ für $\frac{1}{2} \leq \sigma < 1$ von Null verschieden, also alle nicht trivialen Wurzeln dem Streifen $0 < \sigma < \frac{1}{2}$ angehörig. Wenn aber $\sigma_0 + t_0 i$ eine Wurzel von $L(s)$ in diesem Streifen ist, so ist $1 - \sigma_0 - t_0 i$ eine Wurzel von $\bar{L}(s)$, also $1 - \sigma_0 + t_0 i$ eine von $L(s)$, und die Annahme war falsch.

Es sei andererseits $\Theta'$ die Konvergenzabszisse der zu
\[f(s) = L(s)\]
\Pg{867}gehörigen Funktion
\[g(s) = \sum\limits_{p,m} \frac{\chi(p^m)}{m p^{ms}},\]
welche die Gleichung
\[f(s) = e^{g(s)}\]
jedenfalls für $\sigma > 1$ erfüllt. Dann ist gewiß
\[\Theta \leq \Theta' \leq 1,\]
da aus
\[\Theta' < \Theta\]
das Nichtverschwinden von $L(s)$ für $\sigma > \Theta'$ folgen würde. Nach dem Satz \Go{\Here-th-2558}{58} ist andererseits die Reihe $g(s)$ für $\sigma > \Theta$ konvergent, d. h.
\[\begin{gathered} \Theta' \leq \Theta, \\ \Theta = \Theta'. \end{gathered}\]

Die Reihe
\[\sum\limits_{p,m} \frac{\chi(p^m)}{m p^{ms}}\]
konvergiert also genau bis zur oberen Grenze der Abszissen ihrer singulären Punkte; d. h. sie konvergiert in der größtmöglichen Halbebene, welche innen keinen singulären Punkt enthält.

Dasselbe behaupte ich von der Reihe
\[\sum\limits_{p} \frac{\chi(p)}{p^s}.\]
Wegen
\[\Theta = \Theta' \geq \frac{1}{2}\]
ist zunächst klar, daß diese Reihe eine Konvergenzabszisse $\leq \Theta$ hat; ich habe also nur zu zeigen, daß in jeder Nähe der Geraden $\sigma = \Theta$ ein singulärer Punkt liegt. Nun ist für $\sigma > \Theta$
\[\sum\limits_{p} \frac{\chi(p)}{p^s} = \log L(s) - \frac{1}{2} \sum\limits_{p} \frac{\chi^2(p)}{p^{2s}} + R_1(s),\]
wo $R_1(s)$ für $\sigma > \frac{1}{3}$ regulär ist. Da $\chi^2(n)$ wieder ein Charakter ist, dem $L_0(s)$ entspreche, ist für $\sigma > \frac{1}{2}$
\[\sum\limits_{p} \frac{\chi^2(p)}{p^{2s}} = \log L_0(2s) + R_2(s),\]
wo $R_2(s)$ für $\sigma > \frac{1}{4}$ regulär ist. Daher ist für $\sigma > \Theta$
\[\sum\limits_{p} \frac{\chi(p)}{p^s} = \log L(s) - \frac{1}{2} \log L_0(2s) + R_3(s),\]
\Pg{868}wo $R_3(s)$ für $\sigma > \frac{1}{3}$ regulär ist. Im Falle $\Theta > \frac{1}{2}$ ist wegen $2\Theta > 1$ klar, daß nach passender Annahme eines $\delta > 0$ für $\sigma > \Theta - \delta$
\[-\frac{1}{2} \log L_0(2s) + R_3(s)\]
regulär ist, also im Streifen $\Theta - \delta < \sigma \leq \Theta$ die durch
\[\sum\limits_{p} \frac{\chi(p)}{p^s}\]
definierte Funktion mindestens einen singulären Punkt besitzt, nämlich eine passend wählbare Nullstelle von $L(s)$. Im Falle $\Theta = \frac{1}{2}$ ist auf der Geraden $\sigma = \Theta$ mit etwaiger Ausnahme\footnote{$\chi^2(n)$ kann ja der Hauptcharakter sein.} des Punktes $s = \frac{1}{2}$ die Funktion
\[-\frac{1}{2} \log L_0(2s) + R_3(s)\]
regulär und auf dieser Geraden $\log L(s)$ unendlich oft singulär. Damit ist die Behauptung in jedem Falle bewiesen.

Im Anschluß erinnere ich daran, daß im \Go{\Here-s-93}{§~93} analog festgestellt war, daß die Dirichletsche Reihe für
\[\frac{\zeta'(s)}{\zeta(s)} + \zeta(s)\]
genau bis zur oberen Grenze der Abszissen ihrer singulären Punkte konvergiert.

Ob dies auch für die Reihe auf der rechten Seite von
\[\frac{1}{\zeta(s)} = \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s}\]
der Fall ist, weiß ich nicht und werde im nächsten Paragraphen mit viel mehr Mühe viel weniger herausbekommen.

Es versteht sich von selbst, daß die Sätze dieses Paragraphen auch so formuliert werden können, daß von $a$-Stellen statt von Nullstellen gesprochen wird.

\Sect{240}{§~240.\SourceMark{240}}{Spezielle Untersuchungen über die Riemannsche Zetafunktion.}{§ 240. Spezielle Untersuchungen über die Riemannsche Zetafunktion.}

\textbf{Satz:} {\itshape Es ist für $0 \leq \sigma \leq 1$ gleichmäßig
\[\zeta(s) = O\left(t^{\frac{1-\sigma}{2}} \log t\right).\]
\par}

\Pg{869}\textbf{Vorbemerkung:} Für unsere Anwendungen auf Dirichletsche Reihen würde übrigens
\[\zeta(s) = O\left(t^{\frac{1-\sigma}{2}+\delta}\right)\]
(für alle $\delta > 0$) genügen; aber auch das hatten wir keineswegs in \Go{\Here-s-228}{§~228} schon gehabt; sondern unser damaliges Resultat lautete
\[\begin{aligned} \zeta(s) &= O\left(t^{\frac{1}{2}+\delta}\right) & &\text{für } 0 \leq \sigma \leq \frac{1}{2}, \\ \zeta(s) &= O(t^{1-\sigma+\delta}) & &\text{für } \frac{1}{2} \leq \sigma \leq 1. \end{aligned}\]

\textbf{Beweis:} Für $\sigma = 1$ ist nach \Go{\Here-s-46}{§~46}
\[\zeta(s) = O(\log t).\]
Daraus folgt für $\sigma = 0$ nach der Formel
\[|\zeta(\sigma + ti)| = |\zeta(1 - \sigma + ti)| \, O\left(t^{\frac{1}{2}-\sigma}\right)\]
des \Go{\Here-s-228}{§~228} weiter:
\[\zeta(ti) = O(\sqrt{t} \log t),\]
d. h. für $\sigma = 0$
\[\zeta(s) = O\left(t^{\frac{1}{2}} \log t\right).\]
Es bezeichne $\log s$ den für $s > 0$ reellen, in der Halbebene $\sigma \geq 0$ exkl. $s = 0$ regulären Zweig, und es werde
\[\frac{\zeta(s)}{\log s} = f(s)\]
gesetzt. Dann ist $f(s)$ bis auf den Pol (zweiter Ordnung) $s = 1$ für $\sigma \geq 0$ exkl. $s = 0$ regulär; weil für $0 \leq \sigma \leq 1$ gleichmäßig
\[\frac{1}{\log s} = O\left(\frac{1}{\log t}\right)\]
ist, ergibt sich
\[\begin{aligned} f(ti) &= O(\sqrt{t}), \\ f(1 + ti) &= O(1) \end{aligned}\]
und für $0 \leq \sigma \leq 1$ gleichmäßig\footnote{Übrigens kann hierin $c$ nach \Go{\Here-s-228}{§~228} jede Zahl $> \frac{1}{2}$ bedeuten.}
\[f(s) = O(t^c).\]

Nach dem zweiten Hilfssatz des \Go{\Here-s-237}{§~237} ist daher für $0 \leq \sigma \leq 1$ gleichmäßig
\[f(s) = O\left(t^{\frac{1-\sigma}{2}}\right),\]
\Pg{870}also wegen der dort gleichmäßig gültigen Relation
\[\log(\sigma + ti) = O(\log t)\]
gleichmäßig
\[\zeta(s) = O\left(t^{\frac{1-\sigma}{2}} \log t\right),\]
was zu beweisen war.

\textbf{Satz:} {\itshape Wenn die \Example{128}Riemannsche Vermutung
\[\zeta(s) \neq 0 \qquad \text{für } \sigma > \frac{1}{2}\]
wahr ist, so ist für festes $\eta$ des Intervalls
\[\frac{1}{2} < \eta < 1\]
und jedes feste $\delta > 0$ in der Halbebene $\sigma \geq \eta$ gleichmäßig
\[\frac{1}{\zeta(s)} = O\left(t^{\frac{1-\eta}{2\eta-1}+\delta}\right).\]
\par}

\textbf{Beweis:} Unter Annahme der Richtigkeit der Riemannschen Vermutung definiert
\[\begin{aligned} \Zeta(s) &= \log \zeta(s) \\ &= \sum\limits_{p,m} \frac{1}{m p^{ms}} \end{aligned}\]
eine in der Viertelebene $\sigma > \frac{1}{2}$, $t > 0$ reguläre Funktion. Ich verstehe unter $\varepsilon$ eine beliebige feste Zahl derart, daß
\[0 < \varepsilon < \eta - \frac{1}{2}\]
ist, und wende, $t \geq 2$ angenommen, die Ungleichung des \Go{\Here-s-73}{§~73}
\[\Re F(s) \geq -|\Re F(s_0)| \frac{r+\varrho}{r-\varrho} - 2A \frac{\varrho}{r-\varrho}\]
an auf:
\[\begin{aligned} F(s) &= \Zeta(s), \\ s_0 &= 1 + \varepsilon + ti, \\ r &= \frac{1}{2}, \\ \varrho &= 1 + \varepsilon - \eta. \end{aligned}\]
Es ist
\[|\Re \log \zeta(s_0)| < c_1\]
und, weil alle Punkte des Kreises $|s - s_0| \leq r$ der Halbebene $\sigma \geq \frac{1}{2} + \varepsilon$ angehören, in welcher für $t \geq 1$
\[|\zeta(s)| < c_2 t^{\frac{1}{4}}\]
\Pg{871}ist, für $t \geq 2$
\[\begin{aligned} A &< \log c_2 + \tfrac{1}{4} \log \left(t + \tfrac{1}{2}\right) \\ &< c_3 + \tfrac{1}{4} \log t. \end{aligned}\]
Also ist speziell für $\eta \leq \sigma \leq 1 + \varepsilon$, $t \geq 2$
\[\begin{aligned} \Re \log \zeta(\sigma + ti) &> - c_1 \frac{\frac{3}{2} + \varepsilon - \eta}{\eta - \frac{1}{2} - \varepsilon} - \left(2 c_3 + \tfrac{1}{2} \log t\right) \frac{1 + \varepsilon - \eta}{\eta - \frac{1}{2} - \varepsilon} \\ &= - \frac{1 - \eta + \varepsilon}{2\eta - 1 - 2\varepsilon} \log t - c_4, \\ |\zeta(\sigma + ti)| &= e^{\Re \log \zeta(\sigma + ti)} \\ &> \frac{1}{c_5} t^{-\frac{1 - \eta + \varepsilon}{2\eta - 1 - 2\varepsilon}}. \end{aligned}\]
Es ist daher für $\eta \leq \sigma \leq 1 + \varepsilon$ gleichmäßig
\[\frac{1}{\zeta(s)} = O\left(t^{\frac{1 - \eta + \varepsilon}{2\eta - 1 - 2\varepsilon}}\right),\]
also für $\sigma \geq \eta$ gleichmäßig
\[\frac{1}{\zeta(s)} = O\left(t^{\frac{1 - \eta + \varepsilon}{2\eta - 1 - 2\varepsilon}}\right).\]
Da dies für jedes positive $\varepsilon < \eta - \frac{1}{2}$ gilt, ist für jedes feste $\delta > 0$ in der Halbebene $\sigma \geq \eta$ gleichmäßig
\[\frac{1}{\zeta(s)} = O\left(t^{\frac{1 - \eta}{2\eta - 1} + \delta}\right),\]
wie behauptet.

\textbf{Satz:} {\itshape Wenn die Riemannsche Vermutung
\[\zeta(s) \neq 0 \quad \text{für } \sigma > \tfrac{1}{2}\]
richtig ist, ist die Reihe
\FA{240-1}\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} \tag{1}\]
über die Gerade $\sigma = 1$ hinaus und zwar mindestens für $\sigma > 2\sqrt{2} - 2 = 0{,}82 \cdots$ konvergent.\par}

\textbf{Beweis:} Der Satz \Go{\Here-th-2528}{54} wäre für jedes $\eta$ des Intervalls $\frac{1}{2} < \eta < 1$ anwendbar auf
\[\begin{aligned} f(s) &= \frac{1}{\zeta(s)}, \\ l &= 1, \\ k &= \frac{1 - \eta}{2\eta - 1} + \delta; \end{aligned}\]
\Pg{872}in der Tat wäre nach dem Obigen für $\sigma \geq \eta$ gleichmäßig
\[f(s) = O\left(|t|^{\frac{1 - \eta}{2\eta - 1} + \delta}\right).\]
Der Satz \Go{\Here-th-2528}{54} ergibt also die Konvergenz der Reihe \FR{240-1}{(1)} für
\[\sigma > \frac{\eta + \frac{1 - \eta}{2\eta - 1} + \delta}{1 + \frac{1 - \eta}{2\eta - 1} + \delta},\]
also, da $\delta > 0$ hierin beliebig ist, für
\[\begin{aligned} \sigma &> \frac{\eta + \frac{1 - \eta}{2\eta - 1}}{1 + \frac{1 - \eta}{2\eta - 1}} \\ &= \frac{2\eta^2 - 2\eta + 1}{\eta} \\ &= - 2 + \left(2\eta + \frac{1}{\eta}\right). \end{aligned}\]
Die günstigste Wahl von $\eta$ ist offenbar
\[\eta = \frac{1}{\sqrt{2}};\]
sie liefert die Konvergenz von \FR{240-1}{(1)} für
\[\sigma > 2\sqrt{2} - 2,\]
also die Relation
\[\sum\limits_{n=1}^{x} \mu(n) = O(x^{0{,}83}).\]

Falls die obere Grenze $\Theta$ der reellen Teile der Nullstellen der Zetafunktion größer als $\frac{1}{2}$ und kleiner als 1 ist, liefert offenbar das vorige Beweisverfahren an den betreffenden Stellen folgende Abänderungen unterwegs:
\[\begin{aligned} \Theta &< \eta < 1, \\ 0 &< \varepsilon < \eta - \Theta, \\ r &= 1 - \Theta, \\ |\zeta(s)| &< c_2 t^{\frac{1 - \Theta}{2}}, \\ A &< c_3 + \frac{1 - \Theta}{2} \log t, \\ \frac{1}{\zeta(s)} &= O\left(t^{(1 - \Theta)\frac{1 - \eta}{\eta - \Theta} + \delta}\right); \end{aligned}\]
\Pg{873}Konvergenz von \FR{240-1}{(1)} für
\[\begin{aligned} \sigma &> \frac{\eta + (1 - \Theta) \dfrac{1 - \eta}{\eta - \Theta}}{1 + (1 - \Theta) \dfrac{1 - \eta}{\eta - \Theta}} \\ &= \frac{\eta^2 - \eta + 1 - \Theta}{\Theta\eta + 1 - 2\Theta}; \end{aligned}\]
günstigster Wert: größere Wurzel von
\[\frac{d}{d\eta} \frac{\eta^2 - \eta + 1 - \Theta}{\Theta\eta + 1 - 2\Theta} = 0,\]
d. h. von
\[\Theta\eta^2 + (2 - 4\Theta)\eta + (\Theta^2 + \Theta - 1) = 0,\]
also
\[\eta = \frac{1}{\Theta} \left(2\Theta - 1 + (1 - \Theta)^{\frac{3}{2}}\right);\]
Konvergenz von \FR{240-1}{(1)} für
\[\sigma > \frac{3\Theta - 2 + 2(1 - \Theta)^{\frac{3}{2}}}{\Theta^2}.\]

\OpenPart{part-27}{\Pg{874}Siebenundzwanzigster Teil.}{Dirichletsche Reihen mit positiven Koeffizienten.}{Siebenundzwanzigster Teil. Dirichletsche Reihen mit positiven Koeffizienten}

\setcounter{footnote}{0}\PaperStart{83}{82. Abschätzung der Koeffizientensumme.}
\PartTitle{Zweiundachtzigstes Kapitel.}{Abschätzung der Koeffizientensumme.}

\Sect{241}{§~241.\SourceMark{241}}{Satz mit Voraussetzungen auf der Geraden $\sigma = \eta$.}{§ 241. Satz mit Voraussetzungen auf der Geraden σ= η.}

Die $\lambda_n$ seien jetzt wieder eine ganz beliebige Folge mit
\[\begin{gathered} \lambda_1 < \lambda_2 < \cdots < \lambda_n < \lambda_{n+1} < \cdots, \\ \lim\limits_{n = \infty} \lambda_n = \infty. \end{gathered}\]

Dem Satz des \Go{\Here-s-66}{§~66} entspricht der

\AtKey{\Here-th-2595}\textbf{Satz 61:} {\itshape Es habe die Reihe
\FA{241-1}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{1}\]
einen Konvergenzbereich. Es sei stets
\[a_n \geq 0,\]
so daß \FR{241-1}{(1)} einen absoluten Konvergenzbereich besitzt. Es sei $f(s)$ für $\sigma \geq \eta$, wo $\eta > 0$ ist, regulär bis auf den Pol erster Ordnung $s = \eta$ mit dem Residuum $r$, und es sei für $\sigma \geq \eta$ gleichmäßig bei absolut wachsendem $t$
\[f(s) = O(|t|^k),\]
wo $k$ konstant ist. Dann ist
\[\sum\limits_{\lambda_n \leq x} a_n = \frac{r}{\eta} e^{\eta x} + o(e^{\eta x}).\]
\par}

\textbf{Beweis:} $k$ darf $> 0$ angenommen werden; $c$ sei eine --- nach Voraussetzung vorhandene --- Zahl $> \eta$, für welche die Reihe kon\Pg{875}vergiert, d. h. absolut konvergiert. Dann ist, wenn $\nu$ ganz und $> k + 1$ gewählt wird,
\[\begin{aligned} \int\limits_{c-\infty i}^{c+\infty i} \frac{e^{xs}}{s^\nu} f(s)\,ds &= \int\limits_{c-\infty i}^{c+\infty i} \frac{e^{xs}}{s^\nu} \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\,ds \\ &= \sum\limits_{n=1}^{\infty} a_n \int\limits_{c-\infty i}^{c+\infty i} \frac{e^{(x-\lambda_n)s}}{s^\nu}\,ds, \end{aligned}\]
also nach dem Hilfssatz \Go{\Here-th-733}{5} des \Go{\Here-s-66}{§~66}, bei dem natürlich die Zahl 2 nicht wesentlich ist und durch jedes $c > 0$ ersetzt werden kann,
\[= \frac{2\pi i}{(\nu-1)!} \sum\limits_{\lambda_n \leq x} a_n (x-\lambda_n)^{\nu-1}.\]
In der nach dem Cauchyschen Satz richtigen Gleichung
\[\begin{aligned} \int\limits_{c-\omega i}^{c+\omega i} \frac{e^{xs}}{s^\nu} \left(f(s) - \frac{r}{s-\eta}\right) ds &= \int\limits_{c-\omega i}^{\eta-\omega i} \frac{e^{xs}}{s^\nu} \left(f(s) - \frac{r}{s-\eta}\right) ds \\ &+ \int\limits_{\eta-\omega i}^{\eta+\omega i} \frac{e^{xs}}{s^\nu} \left(f(s) - \frac{r}{s-\eta}\right) ds + \int\limits_{\eta+\omega i}^{c+\omega i} \frac{e^{xs}}{s^\nu} \left(f(s) - \frac{r}{s-\eta}\right) ds \end{aligned}\]
haben wegen
\[f(s) = O(|t|^k)\]
und der Festsetzung $\nu > k + 1$ für $\omega = \infty$ alle drei Integrale rechts einen Limes, davon das erste und dritte den Limes 0; daher ist
\[\begin{aligned} \frac{2\pi i}{(\nu-1)!} \sum\limits_{\lambda_n \leq x} a_n (x-\lambda_n)^{\nu-1} &= \int\limits_{c-\infty i}^{c+\infty i} \frac{e^{xs}}{s^\nu} \left(f(s) - \frac{r}{s-\eta}\right) ds + r \int\limits_{c-\infty i}^{c+\infty i} \frac{e^{xs}}{s^\nu} \frac{ds}{s-\eta} \\ &= \int\limits_{\eta-\infty i}^{\eta+\infty i} \frac{e^{xs}}{s^\nu} \left(f(s) - \frac{r}{s-\eta}\right) ds + r \int\limits_{c-\infty i}^{c+\infty i} \frac{e^{xs}}{s^\nu} \frac{ds}{s-\eta}. \end{aligned}\]

Hierin ist für wachsendes $x$
\FA{241-2}\[\int\limits_{c-\infty i}^{c+\infty i} \frac{e^{xs}}{s^\nu} \frac{ds}{s-\eta} = 2\pi i\, \frac{e^{\eta x}}{\eta^\nu} + o\,(e^{\eta x}); \tag{2}\]
\Pg{876}denn, wenn der Cauchysche Satz auf das Rechteck mit den Ecken $c \pm \omega i$, $b \pm \omega i$ angewendet wird, wo $\omega > 0$, $b < 0$ ist, so ist das Residuum im Punkte $\eta$
\[\frac{e^{\eta x}}{\eta^\nu},\]
dasjenige im Punkte 0
\[-\left(\frac{x^{\nu-1}}{(\nu-1)!\,\eta} + \frac{x^{\nu-2}}{(\nu-2)!\,\eta^2} + \cdots + \frac{x}{1!\,\eta^{\nu-1}} + \frac{1}{\eta^\nu}\right) = o\,(e^{\eta x}),\]
folglich
\[\begin{aligned} \int\limits_{c-\omega i}^{c+\omega i} \frac{e^{xs}}{s^\nu} \frac{ds}{s-\eta} &= \frac{2\pi i}{\eta^\nu} e^{\eta x} + o\,(e^{\eta x}) + \int\limits_{c-\omega i}^{b-\omega i} \frac{e^{xs}}{s^\nu} \frac{ds}{s-\eta} + \int\limits_{b-\omega i}^{b+\omega i} \frac{e^{xs}}{s^\nu} \frac{ds}{s-\eta} + \int\limits_{b+\omega i}^{c+\omega i} \frac{e^{xs}}{s^\nu} \frac{ds}{s-\eta} \\ &= \frac{2\pi i}{\eta^\nu} e^{\eta x} + o\,(e^{\eta x}) + \int\limits_{c-\omega i}^{-\infty-\omega i} \frac{e^{xs}}{s^\nu} \frac{ds}{s-\eta} + \int\limits_{-\infty+\omega i}^{c+\omega i} \frac{e^{xs}}{s^\nu} \frac{ds}{s-\eta}, \end{aligned}\]
woraus wegen der Abschätzung
\[\left| \int\limits_{-\infty\pm\omega i}^{c\pm\omega i} \frac{e^{xs}}{s^\nu} \frac{ds}{s-\eta} \right| \leq \frac{1}{\omega^{\nu+1}} \int\limits_{-\infty}^{c} e^{x\sigma}\,d\sigma\]
\FR{241-2}{(2)} folgt.

Ferner ist nach dem Hilfssatz \Go{\Here-th-731}{4} des \Go{\Here-s-66}{§~66}, bei dem natürlich die Zahl 1 nicht wesentlich ist und durch $\eta$ ersetzt werden kann,
\[\int\limits_{\eta-\infty i}^{\eta+\infty i} \frac{e^{xs}}{s^\nu} \left(f(s) - \frac{r}{s-\eta}\right) ds = o\,(e^{\eta x});\]
daher ist
\[\sum\limits_{\lambda_n \leq x} a_n (x-\lambda_n)^{\nu-1} = \frac{(\nu-1)!}{\eta^\nu} r e^{\eta x} + o(e^{\eta x}),\]
also, wenn
\[e^{\eta x} = y\]
gesetzt wird,
\[\frac{\eta^\nu}{(\nu-1)!} \frac{1}{r} \sum\limits_{\lambda_n \leq \frac{1}{\eta}\log y} a_n \left(\frac{1}{\eta} \log y - \lambda_n\right)^{\nu-1} = y + o(y),\]
wo sich die Abschätzung auf unendlich werdendes $y$ bezieht.

Ich kann jetzt den Hilfssatz \Go{\Here-th-722}{1} des \Go{\Here-s-66}{§~66} anwenden, in welchem natürlich an die Stelle der ganzzahligen Ausnahmepunkte $1, 2, \ldots$ \Pg{877}eine beliebige monoton ins Unendliche wachsende Folge $x_1, x_2, \ldots$ treten kann. Jener Hilfssatz ergibt hier
\[\begin{aligned} \frac{\eta^{\nu-1}}{(\nu-2)!} \frac{1}{r} \sum\limits_{\lambda_n \leq \frac{1}{\eta}\log y} a_n \left(\frac{1}{\eta} \log y - \lambda_n\right)^{\nu-2} &= y + o(y), \\ \dots & \dots \\ \eta \frac{1}{r} \sum\limits_{\lambda_n \leq \frac{1}{\eta}\log y} a_n &= y + o(y), \\ \sum\limits_{\lambda_n \leq x} a_n &= \frac{r}{\eta} e^{\eta x} + o(e^{\eta x}), \end{aligned}\]
was zu beweisen war.

\Sect{242}{§~242.\SourceMark{242}}{Satz mit Voraussetzungen über eine Gerade hinaus.}{§ 242. Satz mit Voraussetzungen über eine Gerade hinaus.}

Den Schlüssen des \Go{\Here-s-65}{§~65} entspricht der

\AtKey{\Here-th-2602}\textbf{Satz 62:} {\itshape Es habe
\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s},\]
wo stets
\[a_n \geq 0\]
ist, ein Konvergenzgebiet. Die dort durch die Reihe definierte Funktion sei für $\sigma \geq \eta$, wo $\eta > 0$ ist, bis auf den Pol erster Ordnung $s = \eta$ mit dem Residuum $r$ regulär; sie sei für
\[|t| \geq t_0, \quad \sigma \geq \eta - \frac{1}{\log^g |t|},\]
wo $g > 0$ ist, regulär; dortselbst sei gleichmäßig
\[f(s) = O\,(\log^A |t|).\]
Dann ist für alle $\delta > 0$
\[\sum\limits_{\lambda_n \leq x} a_n = \frac{r}{\eta} e^{\eta x} + O\left(e^{\eta x - \sqrt[g+1+\delta]{x}}\right).\]
\par}

\textbf{Beweis:} Wie oben ergibt sich, $\nu = 2$ gesetzt,
\[2\pi i \sum\limits_{\lambda_n \leq x} a_n (x-\lambda_n) = \int\limits_{c-\infty i}^{c+\infty i} \frac{e^{xs}}{s^2} f(s)\,ds,\]
\Pg{878}
\[\begin{aligned} 2\pi i \sum\limits_{\lambda_n \leq \log x} a_n (\log x - \lambda_n) &= \int\limits_{c-\infty i}^{c+\infty i} \frac{x^s}{s^2} f(s)\,ds \\ &= \int\limits_{c-x^c i}^{c+x^c i} \frac{x^s}{s^2} f(s)\,ds + O \int\limits_{x^c}^{\infty} \frac{x^c}{t^2}\,dt \\ &= \int\limits_{c-x^c i}^{c+x^c i} \frac{x^s}{s^2} f(s)\,ds + O(1). \end{aligned}\]
Bei der Anwendung des Cauchyschen Satzes auf den Weg des \Go{\Here-s-65}{§~65}, wo nur $c$ statt 2, $\eta$ statt 1 getreten ist, kommen außer dem Pol $s = \eta$ für das höchste Glied nur die Integralabschätzungen
\[\begin{aligned} \int\limits_{\eta-\frac{1}{(c\log x)^g}}^{c} \frac{x^{\sigma+x^c i}}{(\sigma+x^c i)^2} f(\sigma+x^c i)\,d\sigma &= O\left(\frac{x^c}{x^{2c}} \log^A x\right) \\ &= o(1) \end{aligned}\]
und
\[\int\limits_{t_0}^{x^c} \frac{x^{\eta-\frac{1}{\log^g t}}}{t^2} \log^A t\,dt = O\left(x^\eta e^{-\sqrt[g+1+\delta]{\log x}}\right)\]
in Betracht. Für alle $k > g + 1$ kommt also heraus:
\[\sum\limits_{\lambda_n \leq \log x} a_n (\log x - \lambda_n) = \frac{r}{\eta^2} x^\eta + O\left(x^\eta e^{-\sqrt[k]{\log x}}\right),\]
\FA{242-1}\[\sum\limits_{\lambda_n \leq x} a_n (x-\lambda_n) = \frac{r}{\eta^2} e^{\eta x} + O(e^{\eta x - \sqrt[k]{x}}). \tag{1}\]

Aus \FR{242-1}{(1)} folgt einerseits, wenn $\delta$ eine positive Konstante ist und
\[\varepsilon = \varepsilon(x) = e^{-\sqrt[k+\delta]{x}}\]
gesetzt wird,
\[\begin{aligned} \sum\limits_{\lambda_n \leq x+\varepsilon} a_n (x+\varepsilon-\lambda_n) &= \frac{r}{\eta^2} e^{\eta(x+\varepsilon)} + O(e^{\eta(x+\varepsilon)-\sqrt[k]{x+\varepsilon}}) \\ &= \frac{r}{\eta^2} e^{\eta(x+\varepsilon)} + O(e^{\eta x-\sqrt[k]{x}}), \end{aligned}\]
also durch Subtraktion der Relation \FR{242-1}{(1)} hiervon
\[\varepsilon \sum\limits_{\lambda_n \leq x} a_n + \sum\limits_{x < \lambda_n \leq x+\varepsilon} a_n (x+\varepsilon-\lambda_n) = \frac{r}{\eta^2} e^{\eta x} (e^{\eta\varepsilon} - 1) + O(e^{\eta x-\sqrt[k]{x}}).\]

\Pg{879}Hierin ist
\[\varepsilon \sum\limits_{\lambda_n \leq x} a_n + \sum\limits_{x < \lambda_n \leq x + \varepsilon} a_n (x + \varepsilon - \lambda_n) \geq \varepsilon \sum\limits_{\lambda_n \leq x} a_n\]
und daher
\[\begin{aligned} \sum\limits_{\lambda_n \leq x} a_n &\leq \frac{r}{\eta^2} e^{\eta x} \frac{e^{\eta \varepsilon} - 1}{\varepsilon} + O\left(\frac{1}{\varepsilon} e^{\eta x - \sqrt[k]{x}}\right) \\ &= \frac{r}{\eta^2} e^{\eta x} (\eta + o(\varepsilon)\Sic{52}) + O(e^{\eta x - \sqrt[k]{x} + \sqrt[k+\delta]{x}}) \\ &= \frac{r}{\eta} e^{\eta x} + O(e^{\eta x - \sqrt[k+\delta]{x}}) + O(e^{\eta x - \sqrt[k]{x} + \sqrt[k+\delta]{x}}) \\ &= \frac{r}{\eta} e^{\eta x} + O(e^{\eta x - \sqrt[k+\delta]{x}}). \end{aligned}\]

Andererseits folgt aus \FR{242-1}{(1)}, wenn $x - \varepsilon(x)$ statt $x$ geschrieben wird,
\[\begin{aligned} \sum\limits_{\lambda_n \leq x - \varepsilon} a_n (x - \varepsilon - \lambda_n) &= \frac{r}{\eta^2} e^{\eta (x - \varepsilon)} + O(e^{\eta (x - \varepsilon) - \sqrt[k]{x - \varepsilon}}) \\ &= \frac{r}{\eta^2} e^{\eta (x - \varepsilon)} + O(e^{\eta x - \sqrt[k]{x}}), \end{aligned}\]
also durch Subtraktion dieser Relation von \FR{242-1}{(1)}
\[\varepsilon \sum\limits_{\lambda_n \leq x} a_n + \sum\limits_{x - \varepsilon < \lambda_n \leq x} a_n (x - \varepsilon - \lambda_n) = \frac{r}{\eta^2} e^{\eta x} (1 - e^{-\eta \varepsilon}) + O(e^{\eta x - \sqrt[k]{x}}),\]
folglich wegen
\[\varepsilon \sum\limits_{\lambda_n \leq x} a_n + \sum\limits_{x - \varepsilon < \lambda_n \leq x} a_n (x - \varepsilon - \lambda_n) \leq \varepsilon \sum\limits_{\lambda_n \leq x} a_n\]
weiter
\[\begin{aligned} \sum\limits_{\lambda_n \leq x} a_n &\geq \frac{r}{\eta^2} e^{\eta x} \frac{1 - e^{-\eta \varepsilon}}{\varepsilon} + O\left(\frac{1}{\varepsilon} e^{\eta x - \sqrt[k]{x}}\right) \\ &= \frac{r}{\eta} e^{\eta x} + O(e^{\eta x - \sqrt[k+\delta]{x}}). \end{aligned}\]

Zusammengefaßt erhält man also für jedes $\delta > 0$
\[\sum\limits_{\lambda_n \leq x} a_n = \frac{r}{\eta} e^{\eta x} + O(e^{\eta x - \sqrt[k+\delta]{x}});\]
hierbei war $k$ eine beliebige Zahl $> g + 1$; für jedes $\delta > 0$ ist daher
\[\sum\limits_{\lambda_n \leq x} a_n = \frac{r}{\eta} e^{\eta x} + O(e^{\eta x - \sqrt[g+1+\delta]{x}}).\]

\setcounter{footnote}{0}\PaperStart{84}{83. Das Verhalten der Funktion auf der Konvergenzgeraden.}
\PartTitle{\Pg{880}Dreiundachtzigstes Kapitel.}{Das Verhalten der Funktion auf der Konvergenzgeraden.}

\Sect{243}{§~243.\SourceMark{243}}{Existenz eines singulären Punktes auf der Konvergenzgeraden.}{§ 243. Existenz eines singulären Punktes auf der Konvergenzgeraden.}

\AtKey{\Here-th-2610}\textbf{Satz 63:} {\itshape Es habe die Reihe
\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s},\]
wo stets
\[a_n \geq 0\]
ist, die im Endlichen gelegene Grenzgerade $\sigma = \alpha$. Dann ist $s = \alpha$ ein singulärer Punkt der für $\sigma > \alpha$ durch die Reihe definierten analytischen Funktion $f(s)$.\par}

\textbf{Beweis:} Ohne Beschränkung der Allgemeinheit darf
\[\lambda_1 \geq 0\]
angenommen werden.

In der Umgebung von $s = \alpha + 1$ mit einem Radius $r \geq 1$ gilt die Potenzreihe
\[\begin{aligned} f(s) &= \sum\limits_{\nu=0}^{\infty} \frac{(s - \alpha - 1)^{\nu}}{\nu!} f^{(\nu)}(\alpha + 1) \\ &= \sum\limits_{\nu=0}^{\infty} \frac{(s - \alpha - 1)^{\nu}}{\nu!} \sum\limits_{n=1}^{\infty} a_n (-1)^{\nu} \lambda_n^{\nu} e^{-\lambda_n (\alpha + 1)} \\ &= \sum\limits_{\nu=0}^{\infty} \frac{(\alpha + 1 - s)^{\nu}}{\nu!} \sum\limits_{n=1}^{\infty} a_n \lambda_n^{\nu} e^{-\lambda_n (\alpha + 1)}. \end{aligned}\]
Wäre $s = \alpha$ eine reguläre Stelle, so wäre
\[r > 1,\]
also, wenn $\eta$ zwischen $\alpha + 1 - r$ und $\alpha$ gewählt wird,
\[f(\eta) = \sum\limits_{\nu=0}^{\infty} \frac{(\alpha + 1 - \eta)^{\nu}}{\nu!} \sum\limits_{n=1}^{\infty} a_n \lambda_n^{\nu} e^{-\lambda_n (\alpha + 1)},\]
\Pg{881}folglich, da in der Doppelreihe rechts alle Glieder $\geq 0$ sind,
\[\begin{aligned} f(\eta) &= \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n (\alpha + 1)} \sum\limits_{\nu=0}^{\infty} \frac{(\alpha + 1 - \eta)^{\nu} \lambda_n^{\nu}}{\nu!} \\ &= \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n (\alpha + 1)} e^{\lambda_n (\alpha + 1 - \eta)} \\ &= \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n \eta}; \end{aligned}\]
also wäre gegen die Voraussetzung $\alpha$ nicht die Konvergenzabszisse.

Der hiermit bewiesene Satz \Go{\Here-th-2610}{63} lehrt u. a., daß unter den Voraussetzungen der Sätze \Go{\Here-th-2595}{61} und \Go{\Here-th-2602}{62} die (absolute) Konvergenz der betreffenden Reihe für $\sigma > \eta$ von vornherein hätte festgestellt werden können.

\Sect{244}{§~244.\SourceMark{244}}{Über die Nullstellen auf der Konvergenzgeraden.}{§ 244. Über die Nullstellen auf der Konvergenzgeraden.}

\AtKey{\Here-th-2615}\textbf{Satz 64:} {\itshape Es habe
\FA{244-1}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}, \tag{1}\]
wo
\[a_1 > 0\]
und stets
\FA{244-2}\[a_n \geq 0 \tag{2}\]
ist, die Konvergenzabszisse $\alpha$, und es sei\footnote{Nach dem Satz \Go{\Here-th-2180}{18} gilt eine Darstellung \FR{244-3}{(3)} in einer gewissen, eventuell kleineren, Halbebene jedenfalls; allerdings ist dabei nicht notwendig \FR{244-4}{(4)} erfüllt. Aus \FR{244-4}{(4)} folgt jedoch \FR{244-2}{(2)}.} für $\sigma > \alpha$
\FA{244-3}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} = e^{-\lambda_1 s + \sum\limits_{n=1}^{\infty} b_n e^{-\nu_n s}}, \tag{3}\]
wo stets
\FA{244-4}\[b_n \geq 0 \tag{4}\]
ist. Die durch \FR{244-1}{(1)} für $\sigma > \alpha$ definierte Funktion $f(s)$ habe im Punkte $s = \alpha$ (der nach Satz \Go{\Here-th-2610}{63} jedenfalls singulär ist) einen Pol erster Ordnung und sei sonst für $\sigma = \alpha$ regulär. Dann ist für $s = \alpha + ti$, $t \gtrless 0$
\[f(s) \neq 0.\]
\par}

\Pg{882}\textbf{Beweis:} Es ist für $\sigma > \alpha$, $t \gtreqless 0$
\[\begin{aligned} |f(\sigma + ti)| &= e^{-\lambda_1 \sigma + \sum\limits_{n=1}^{\infty} b_n e^{-\nu_n \sigma} \cos(\nu_n t)}, \\ |f(\sigma + 2ti)| &= e^{-\lambda_1 \sigma + \sum\limits_{n=1}^{\infty} b_n e^{-\nu_n \sigma} \cos(2 \nu_n t)}, \\ f(\sigma) &= e^{-\lambda_1 \sigma + \sum\limits_{n=1}^{\infty} b_n e^{-\nu_n \sigma}}, \end{aligned}\]
also
\[\begin{aligned} |f(\sigma + ti)|^4 |f(\sigma + 2ti)| (f(\sigma))^3 &= e^{-8 \lambda_1 \sigma + \sum\limits_{n=1}^{\infty} b_n e^{-\nu_n \sigma} (3 + 4 \cos(\nu_n t) + \cos(2 \nu_n t))} \\ &\geq e^{-8 \lambda_1 \sigma}, \\ |f(\sigma + ti)| &\geq \frac{e^{-2 \lambda_1 \sigma}}{(f(\sigma))^{\frac{3}{4}} |f(\sigma + 2ti)|^{\frac{1}{4}}}, \end{aligned}\]
also für $\alpha < \sigma < \alpha + 1$, $t \gtreqless 0$
\FA{244-5}\[\begin{aligned} |f(\sigma + ti)| &> \frac{(\sigma - \alpha)^{\frac{3}{4}}}{c |f(\sigma + 2ti)|^{\frac{1}{4}}}, \\ \frac{|f(\sigma + ti)|}{\sigma - \alpha} &> \frac{1}{c (\sigma - \alpha)^{\frac{1}{4}} |f(\sigma + 2ti)|^{\frac{1}{4}}}. \end{aligned} \tag{5}\]

Wenn $\sigma$ zu $\alpha$ abnimmt, konvergiert für $t \gtrless 0$ der Nenner der rechten Seite gegen 0; also ist
\[\begin{gathered} \lim\limits_{\sigma = \alpha} \frac{|f(\sigma + ti)|}{\sigma - \alpha} = \infty, \\ f(\alpha + ti) \neq 0. \end{gathered}\]

Offenbar bleibt der Satz gültig, falls auf die Annahme
\[a_n \geq 0\]
verzichtet wird und erst von einer gewissen Stelle an
\[b_n \geq 0\]
ist, und sogar, falls die Voraussetzung
\[b_n \geq 0\]
für eine solche unendliche Teilmenge fallen gelassen wird, daß für diese Teilmenge
\[\sideset{}{'}\sum |b_n| e^{-\nu_n \alpha}\]
konvergiert. Denn \FR{244-5}{(5)} und damit alles Folgende bleibt bestehen.

\setcounter{footnote}{0}\PaperStart{85}{Quellenangaben}
\PartTitle{\Pg{883}}{Quellenangaben.}

\QHead{\AtKey{\Here-q-1}\AtKey{\Here-q-2}\AtKey{\Here-q-3}\AtKey{\Here-q-4}\AtKey{\Here-q-5}\AtKey{\Here-q-6}\AtKey{\Here-q-7}\AtKey{\Here-q-8}\AtKey{\Here-q-9}\AtKey{\Here-q-10}\AtKey{\Here-q-11}}{\Go{\Here-s-1}{§§~1--11.}}

In dieser Einleitung des Werkes sind alle erforderlichen Zitate angegeben.

\QHead{\AtKey{\Here-q-12}}{\Go{\Here-s-12}{§~12.}}

Das Zeichen $O(g(x))$ habe ich zuerst bei Herrn Bachmann (\Go{\Here-b-Bachmann-1}{\textbf{1}}, S. 401) vorgefunden. Das hier hinzugefügte Zeichen $o(g(x))$ entspricht dem, was ich in meinen Abhandlungen früher mit $\{g(x)\}$ zu bezeichnen pflegte.

\QHead{\AtKey{\Here-q-13}}{\Go{\Here-s-13}{§~13.}}

Diese Folgerungen aus der Divergenz der harmonischen Reihe waren schon Euler bekannt; vgl. z. B. \Go{\Here-b-Euler-1}{\textbf{1}}, S. 172--174 und 187 bis 188; \Go{\Here-b-Euler-2}{\textbf{2}}, S. 229 und 235.

\QHead{\AtKey{\Here-q-14}}{\Go{\Here-s-14}{§~14.}}

Legendre \Go{\Here-b-Legendre-2}{\textbf{2}a}, S. 12--15; \Go{\Here-b-Legendre-2}{\textbf{2}b}, S. 412--414; \Go{\Here-b-Legendre-4}{\textbf{4}}, Bd. 2, S. 86--89; \Go{\Here-b-Legendre-5}{\textbf{5}}, Bd. 2, S. 84--87.

\QHead{\AtKey{\Here-q-15}}{\Go{\Here-s-15}{§~15.}}

Die Entwicklung des Primzahlproblems hat bei diesem wenig tiefliegenden Satz nicht erst haltgemacht. Mit heuristischer Begründung steht er schon bei Euler (\Go{\Here-b-Euler-1}{\textbf{1}}, S. 174) und Legendre (\Go{\Here-b-Legendre-2}{\textbf{2}a}, S. 464).

\QHead{\AtKey{\Here-q-16}}{\Go{\Here-s-16}{§~16.}}

Ich habe für meine Zwecke nicht nötig, die schärfere sogenannte Stirlingsche Formel für $T(x)$ abzuleiten. Für ganze $x$ lautet dieselbe übrigens
\[T(x) = x \log x - x + \frac{1}{2} \log x + \log \sqrt{2\pi} + \frac{\Theta}{12x},\]
wo
\[0 < \Theta < 1\]
ist. Für nicht ganze $x$ ist diese Formel auf $T([x])$ anzuwenden, was ja mit $T(x)$ übereinstimmt.

\QHead{\Pg{884}\AtKey{\Here-q-17}}{\Go{\Here-s-17}{§~17.}}

Die grundlegende Identität ist unabhängig von Tschebyschef (\Go{\Here-b-Tschebyschef-4}{\textbf{4}a}, S. 371; \Go{\Here-b-Tschebyschef-4}{\textbf{4}b}, S. 20; \Go{\Here-b-Tschebyschef-4}{\textbf{4}c}, S. 55) und de Polignac (\Go{\Here-b-DePolignac-3}{\textbf{3}}, S. 15) entdeckt worden. Der beim Beweise benutzte Satz über die Zerlegung von $[x]!$ in Primzahlpotenzen steht schon bei Legendre (\Go{\Here-b-Legendre-2}{\textbf{2}b}, S. 8--9; \Go{\Here-b-Legendre-3}{\textbf{3}}, S. 9--11; \Go{\Here-b-Legendre-4}{\textbf{4}}, Bd. 1, S. 10--11; \Go{\Here-b-Legendre-5}{\textbf{5}}, Bd. 1, S. 11).

\QHead{\AtKey{\Here-q-18}}{\Go{\Here-s-18}{§~18.}}

Das Ergebnis wurde zuerst von Tschebyschef (\Go{\Here-b-Tschebyschef-4}{\textbf{4}a}, S. 371--379; \Go{\Here-b-Tschebyschef-4}{\textbf{4}b}, S. 20--26; \Go{\Here-b-Tschebyschef-4}{\textbf{4}c}, S. 55--61) bewiesen; die vorliegende Beweisführung schließt sich mehr an Herrn Mertens (\Go{\Here-b-Mertens-2}{\textbf{2}}, S. 47--48) an.

\QHead{\AtKey{\Here-q-19}}{\Go{\Here-s-19}{§~19.}}

Den Satz mit Beweis entnehme ich aus meinen Arbeiten \Go{\Here-b-Landau-9}{\textbf{9}}, S. 142 bis 143, und \Go{\Here-b-Landau-34}{\textbf{34}}, S. 174--175; es hatte sich vielleicht mancher Leser von Tschebyschef dies ähnlich zurechtgelegt. Allgemein bekannt war es nicht; es war auch früher übersehen worden, daß bei Tschebyschef (vgl. \Go{\Here-s-4}{§~4}) implizit und bei Sylvester (\Go{\Here-b-Sylvester-8}{\textbf{8}}, S. 9) explizit bewiesen steht: Aus der damals noch unbewiesenen Relation
\[\vartheta(x) \sim x\]
folgt der Primzahlsatz
\[\pi(x) \sim \frac{x}{\log x}\]
unmittelbar. Der Satz des Textes sagt noch mehr aus.

\QHead{\AtKey{\Here-q-20}}{\Go{\Here-s-20}{§~20.}}

Tschebyschef \Go{\Here-b-Tschebyschef-4}{\textbf{4}a}, S. 379--381; \Go{\Here-b-Tschebyschef-4}{\textbf{4}b}, S. 26--27; \Go{\Here-b-Tschebyschef-4}{\textbf{4}c}, S. 61--63.

\QHead{\AtKey{\Here-q-21}\AtKey{\Here-q-22}}{\Go{\Here-s-21}{§§~21--22.}}

Ich stelle den Tschebyschefschen (\Go{\Here-b-Tschebyschef-4}{\textbf{4}a}, S. 371--382; \Go{\Here-b-Tschebyschef-4}{\textbf{4}b}, S. 20 bis 28; \Go{\Here-b-Tschebyschef-4}{\textbf{4}c}, S. 55--64) Beweis dar, vermeide jedoch die Anwendung der Stirlingschen Formel, wodurch er noch etwas elementarer und nicht länger wird.

\QHead{\AtKey{\Here-q-23}}{\Go{\Here-s-23}{§~23.}}

Mit diesen sukzessiven Verengerungen der Schranken beschäftigen sich die Abhandlungen: Sylvester \Go{\Here-b-Sylvester-3}{\textbf{3}} und \Go{\Here-b-Sylvester-8}{\textbf{8}}; Petersen \Go{\Here-b-Petersen-1}{\textbf{1}}; Gram \Go{\Here-b-Gram-5}{\textbf{5}}; von Sterneck \Go{\Here-b-VonSterneck-4}{\textbf{4}}; Fanta \Go{\Here-b-Fanta-2}{\textbf{2}}. Ich bin im Texte nicht über einige Ausführungen von Sylvester \Go{\Here-b-Sylvester-3}{\textbf{3}} hinausgegangen. Daß ich jene elementare Methode für aussichtslos halte, wird im \Go{\Here-s-159}{§~159} näher begründet.

\QHead{\Pg{885}\AtKey{\Here-q-24}\AtKey{\Here-q-25}}{\Go{\Here-s-24}{§§~24--25.}}

Die vorliegenden Beweise sind meiner Arbeit \Go{\Here-b-Landau-9}{\textbf{9}}, S. 140--142, entnommen. Die Sätze selbst sind aber, wie der Leser aus \Go{\Here-s-4}{§~4} weiß, schon in den Resultaten von Tschebyschefs Arbeit \Go{\Here-b-Tschebyschef-2}{\textbf{2}} enthalten.

\QHead{\AtKey{\Here-q-26}}{\Go{\Here-s-26}{§~26.}}

Mertens \Go{\Here-b-Mertens-2}{\textbf{2}}, S. 48--49.

\QHead{\AtKey{\Here-q-27}}{\Go{\Here-s-27}{§~27.}}

Klassische Betrachtung aus der Integralrechnung.

\QHead{\AtKey{\Here-q-28}}{\Go{\Here-s-28}{§~28.}}

Mertens \Go{\Here-b-Mertens-2}{\textbf{2}}, S. 49--52. Der Beweis des Textes ist elementarer als der entsprechende Passus dort. Übrigens bestimme ich hier nicht die Konstante $B$; dies wird in \Go{\Here-s-36}{§~36} geschehen.

\QHead{\AtKey{\Here-q-29}}{\Go{\Here-s-29}{§~29.}}

Dirichlet bewies in \Go{\Here-b-Dirichlet-17}{\textbf{17}} (a, S. 273--275; b, S. 252--253; c, S. 254--256; d, S. 255--257) und \Go{\Here-b-Dirichlet-18}{\textbf{18}} (S. 249--250), daß eine in einem Punkte konvergente oder auch nur zwischen endlichen Schranken schwankende Dirichletsche Reihe rechts davon konvergiert. Das ist der Kern des Satzes dieses Paragraphen. Vorläufig ist nur von Reihen mit reellen Koeffizienten und Variabeln die Rede.

\QHead{\AtKey{\Here-q-30}}{\Go{\Here-s-30}{§~30.}}

Die gleichmäßige Konvergenz für $s \geq s_0 + \varepsilon$ ($\varepsilon > 0$) und damit die Stetigkeit für $s > s_0$ bewies Dirichlet in \Go{\Here-b-Dirichlet-17}{\textbf{17}} (a, S. 275--276; b, S. 253--254; c, S. 256--257; d, S. 257--258) und \Go{\Here-b-Dirichlet-18}{\textbf{18}} (S. 250 bis 251). Die gliedweise Differentiierbarkeit für $s > s_0$ sowie die gleichmäßige Konvergenz für $s \geq s_0$ und damit die Stetigkeit in $s_0$ nach rechts bewies Herr Dedekind in dem von ihm herausgegebenen Buche Dirichlet \Go{\Here-b-Dirichlet-17}{\textbf{17}}: a, S. 410--414; b, S. 374--375; c, S. 379 bis 381 (vgl. \Go{\Here-b-Dirichlet-18}{\textbf{18}}, S. 371--372); d, S. 379--381. Der allgemeine Reihensatz im \Go{\Here-s-30}{§~30} steht zuerst bei P. du Bois-Reymond bewiesen: \emph{Neue Lehrsätze über die Summen unendlicher Reihen}, Antrittsprogramm, Freiburg i. B. (26 S.), S. 10; 1870.

\QHead{\AtKey{\Here-q-31}}{\Go{\Here-s-31}{§~31.}}

Erster Satz: Dirichlet \Go{\Here-b-Dirichlet-14}{\textbf{14}}. Zweiter Satz: Hölder \Go{\Here-b-Holder-1}{\textbf{1}}, S. 547. Dritter Satz: Berger \Go{\Here-b-Berger-4}{\textbf{4}}, S. 20--21 (unter der Annahme der Existenz \Pg{886}von $\left.\lim\limits_{x=\infty} \frac{S(x)}{\frac{x}{\log x}}\right)$; Landau \Go{\Here-b-Landau-9}{\textbf{9}}, S. 146. Viele Sätze ähnlicher Art stehen bei Berger \Go{\Here-b-Berger-4}{\textbf{4}}, Pringsheim \Go{\Here-b-Pringsheim-1}{\textbf{1}} und Franel \Go{\Here-b-Franel-6}{\textbf{6}}.

\QHead{\AtKey{\Here-q-32}}{\Go{\Here-s-32}{§~32.}}

Cahen \Go{\Here-b-Cahen-3}{\textbf{3}}, S. 89--91. Ein Teil des Satzes war schon von Stieltjes (\Go{\Here-b-Stieltjes-2}{\textbf{2}}, S. 369) bewiesen worden.

\QHead{\AtKey{\Here-q-33}}{\Go{\Here-s-33}{§~33.}}

Die Produktdarstellung der Zetafunktion steht bei Euler (\Go{\Here-b-Euler-1}{\textbf{1}}, S. 174--175; \Go{\Here-b-Euler-2}{\textbf{2}}, S. 225); die daraus folgende Reihe für $\log \zeta(s)$ ist in den Entwicklungen bei Dirichlet (\Go{\Here-b-Dirichlet-2}{\textbf{2}}; \Go{\Here-b-Dirichlet-4}{\textbf{4}}) oft benutzt; die Reihe für $\frac{\zeta'(s)}{\zeta(s)}$ folgt unmittelbar daraus.

\QHead{\AtKey{\Here-q-34}}{\Go{\Here-s-34}{§~34.}}

So ungefähr hätte Tschebyschef in \Go{\Here-b-Tschebyschef-2}{\textbf{2}} schließen können, wenn er nur den vorliegenden Satz hätte beweisen wollen. Die Anwendung des Satzes auf $\psi(x)$ ist für jeden Kenner des zweiten Satzes aus \Go{\Here-s-31}{§~31} unmittelbar.

\QHead{\AtKey{\Here-q-35}}{\Go{\Here-s-35}{§~35.}}

Dirichlet \Go{\Here-b-Dirichlet-17}{\textbf{17}a}, S. 243--244; \Go{\Here-b-Dirichlet-17}{\textbf{17}b}, S. 225--226; \Go{\Here-b-Dirichlet-17}{\textbf{17}c}, S. 227 bis 228; \Go{\Here-b-Dirichlet-17}{\textbf{17}d}, S. 228--229; \Go{\Here-b-Dirichlet-18}{\textbf{18}}, S. 220--221.

\QHead{\AtKey{\Here-q-36}}{\Go{\Here-s-36}{§~36.}}

Beweis des (Tschebyschefschen) Satzes über die Unbestimmtheitsgrenzen von $\frac{\pi(x) \log x}{x}$: Landau \Go{\Here-b-Landau-9}{\textbf{9}}, S. 148. Die Konstante $B$ ist zuerst von Herrn Mertens (\Go{\Here-b-Mertens-2}{\textbf{2}}, S. 49--52) bestimmt worden. Hier ist es etwas einfacher.

\QHead{\AtKey{\Here-q-37}\AtKey{\Here-q-38}\AtKey{\Here-q-39}}{\Go{\Here-s-37}{§§~37--39.}}

Ich beweise hier die Sätze von Tschebyschef \Go{\Here-b-Tschebyschef-2}{\textbf{2}}. Zur Vermeidung seiner komplizierteren Betrachtungen über Stetigkeit von Integralen nach einem Parameter habe ich für $\zeta(s)$ die Gleichung
\[(1 - 2^{1-s})\zeta(s) = \sum\limits_{n=1}^{\infty} \frac{(-1)^{n+1}}{n^s}\]
\Pg{887}an Stelle von Tschebyschefs Integraldarstellung
\[\zeta(s) = \frac{1}{\Gamma(s)} \int\limits_0^\infty \frac{u^{s-1}}{e^u - 1}\, du\]
zugrunde gelegt. Bei späterer Gelegenheit (\Go{\Here-s-72}{§~72}) wird jene Integraldarstellung auch vorkommen und von Nutzen sein.

\QHead{\AtKey{\Here-q-40}}{\Go{\Here-s-40}{§~40.}}

Riemann (\Go{\Here-b-Riemann-1}{\textbf{1}}; \Go{\Here-b-Riemann-2}{\textbf{2}}) sagt ohne nähere Begründung (die er sich zweifellos richtig zurechtgelegt hat), daß die für $\sigma > 1$ konvergente Reihe
\[\sum\limits_{n=1}^{\infty} \frac{1}{n^s}\]
dort eine Funktion der komplexen Veränderlichen $s$ definiert; heute begründet man das eben auf Grund des allgemeinen Weierstraßschen Satzes.

\QHead{\AtKey{\Here-q-41}}{\Go{\Here-s-41}{§~41.}}

Riemann \Go{\Here-b-Riemann-1}{\textbf{1}}; \Go{\Here-b-Riemann-2}{\textbf{2}}.

\QHead{\AtKey{\Here-q-42}}{\Go{\Here-s-42}{§~42.}}

Die Existenz der absoluten Konvergenzhalbebene einer Dirichletschen Reihe ist bei Scheibner (\Go{\Here-b-Scheibner-2}{\textbf{2}}, S. 24--25) bewiesen, ebenso die Tatsache, daß aus der Konvergenz für $s_0$ die absolute Konvergenz für $\Re(s) > \Re(s_0) + 1$ folgt. Die Existenz der Konvergenzhalbebene einer Dirichletschen Reihe ist von Herrn Jensen (\Go{\Here-b-Jensen-1}{\textbf{1}}, S. 70) entdeckt worden. Die gleichmäßige Konvergenz und der analytische Charakter der Dirichletschen Reihen im Sinne des Textsatzes ist zuerst von Herrn Cahen (\Go{\Here-b-Cahen-3}{\textbf{3}}, S. 83 und 93) hervorgehoben worden.

\QHead{\AtKey{\Here-q-43}}{\Go{\Here-s-43}{§~43.}}

Daß $\zeta(s) - \frac{1}{s-1}$ für $\sigma > 0$ regulär ist, ist zuerst von Riemann (\Go{\Here-b-Riemann-1}{\textbf{1}}; \Go{\Here-b-Riemann-2}{\textbf{2}}) bewiesen worden, durch das vorliegende elegante Verfahren zuerst von Herrn de la Vallée Poussin (\Go{\Here-b-DelaValleePoussin-1}{\textbf{1}}, S. 6--8). Daß
\[\lim\limits_{s=1} \left(\zeta(s) - \frac{1}{s-1}\right) = C\]
ist, ist schon aus einer Formel Tschebyschefs (\Go{\Here-b-Tschebyschef-1}{\textbf{1}a}, S. 210; \Go{\Here-b-Tschebyschef-1}{\textbf{1}b}, S. 204; \Go{\Here-b-Tschebyschef-2}{\textbf{2}a}, S. 142; \Go{\Here-b-Tschebyschef-2}{\textbf{2}b}, S. 342; \Go{\Here-b-Tschebyschef-2}{\textbf{2}c}, S. 30; \Go{\Here-b-Tschebyschef-8}{\textbf{8}}, S. 216) ersichtlich.

\QHead{\Pg{888}\AtKey{\Here-q-44}}{\Go{\Here-s-44}{§~44.}}

Das ist nur eine unmittelbare Folgerung aus \Go{\Here-s-43}{§~43}.

\QHead{\AtKey{\Here-q-45}}{\Go{\Here-s-45}{§~45.}}

Der Satz
\[\zeta(1 + ti) \neq 0\]
ist unabhängig von den Herren Hadamard (\Go{\Here-b-Hadamard-4}{\textbf{4}}, S. 200--202) und de la Vallée Poussin (\Go{\Here-b-DelaValleePoussin-2}{\textbf{2}}, S. 224--242) entdeckt worden. Die vorliegende Beweisanordnung schließt sich an Herrn Mertens (\Go{\Here-b-Mertens-9}{\textbf{9}}) an.

\QHead{\AtKey{\Here-q-46}}{\Go{\Here-s-46}{§~46.}}

Daß
\[\zeta(1 + ti) = O(\log t)\]
ist, ist von Herrn Mellin (\Go{\Here-b-Mellin-2}{\textbf{2}}, S. 49) entdeckt worden; das ist der Kern des ersten Satzes dieses Paragraphen. Der Beweis dieses Satzes in der vorliegenden Fassung und der von mir herrührenden beiden anderen Sätze mit Folgerungen stammt aus meinen Abhandlungen \Go{\Here-b-Landau-10}{\textbf{10}}, S. 649--654; \Go{\Here-b-Landau-36}{\textbf{36}}, S. 750--751.

\QHead{\AtKey{\Here-q-47}}{\Go{\Here-s-47}{§~47.}}

Landau \Go{\Here-b-Landau-10}{\textbf{10}}, S. 654--655; \Go{\Here-b-Landau-36}{\textbf{36}}, S. 752. Daß
\[\frac{1}{\zeta(1 + ti)} = O(\log^c t)\]
ist, wo $c$ eine absolute Konstante ist, ist einer meiner wichtigsten Hilfssätze.

\QHead{\AtKey{\Here-q-48}}{\Go{\Here-s-48}{§~48.}}

Landau \Go{\Here-b-Landau-10}{\textbf{10}}, S. 654--656.

\QHead{\AtKey{\Here-q-49}}{\Go{\Here-s-49}{§~49.}}

Ein altbekanntes spezielles Integral.

\QHead{\AtKey{\Here-q-50}}{\Go{\Here-s-50}{§~50.}}

Hadamard \Go{\Here-b-Hadamard-4}{\textbf{4}}, S. 213; Landau \Go{\Here-b-Landau-10}{\textbf{10}}, S. 657--659.

\QHead{\AtKey{\Here-q-51}}{\Go{\Here-s-51}{§~51.}}

Landau \Go{\Here-b-Landau-10}{\textbf{10}}, S. 659--661.

\QHead{\Pg{889}\AtKey{\Here-q-52}}{\Go{\Here-s-52}{§~52.}}

Der Übergang von
\[\sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n} \sim x\]
zu
\[\sum\limits_{n=1}^{x} \Lambda(n) \sim x\]
ist zuerst von Herrn Hadamard (\Go{\Here-b-Hadamard-4}{\textbf{4}}, S. 217--218) ausgeführt worden.

\QHead{\AtKey{\Here-q-53}\AtKey{\Here-q-54}}{\Go{\Here-s-53}{§§~53--54.}}

Die zuerst von Herrn de la Vallée Poussin (\Go{\Here-b-DelaValleePoussin-9}{\textbf{9}}) bewiesenen Ergebnisse
\[\begin{aligned} \psi(x) &= x + O\left(x e^{-\sqrt[\gamma]{\log x}}\right), \\ \vartheta(x) &= x + O\left(x e^{-\sqrt[\gamma]{\log x}}\right), \\ \pi(x) &= \operatorname{Li}(x) + O\left(x e^{-\sqrt[\gamma]{\log x}}\right) \end{aligned}\]
habe ich auf diesem Wege zuerst im Jahre 1903 bewiesen: \Go{\Here-b-Landau-10}{\textbf{10}}, S. 662--663; \Go{\Here-b-Landau-13}{\textbf{13}}, S. 529--532.

\QHead{\AtKey{\Here-q-55}}{\Go{\Here-s-55}{§~55.}}

Die Formel für $\sum\limits_{p \leq x} \frac{\log p}{p}$ steht zuerst bei Herrn de la Vallée Poussin (\Go{\Here-b-DelaValleePoussin-9}{\textbf{9}}, S. 57) bewiesen. So nahe auch die Behandlung von $\sum\limits_{p \leq x} F(p)$ im Sinne des Textes liegt, hat man in jener Zeit doch unnötigerweise solche Summen meist durch erneute Anwendung der Theorie der Zetafunktion behandelt, statt durch partielle Summation von einem Resultate zum andern hinüberzusteigen.

\QHead{\AtKey{\Here-q-56}}{\Go{\Here-s-56}{§~56.}}

Landau \Go{\Here-b-Landau-3}{\textbf{3}}.

\QHead{\AtKey{\Here-q-57}}{\Go{\Here-s-57}{§~57.}}

Cipolla \Go{\Here-b-Cipolla-1}{\textbf{1}}, wo die im Text angedeutete weitere Kette von Sätzen ausgeführt ist.

\QHead{\AtKey{\Here-q-58}}{\Go{\Here-s-58}{§~58.}}

Landau \Go{\Here-b-Landau-8}{\textbf{8}}. Die Fragestellung rührt von Lionnet (\Go{\Here-b-Lionnet-1}{\textbf{1}}) her.

\QHead{\Pg{890}\AtKey{\Here-q-59}}{\Go{\Here-s-59}{§~59.}}

Landau \Go{\Here-b-Landau-11}{\textbf{11}}.

\QHead{\AtKey{\Here-q-60}}{\Go{\Here-s-60}{§~60.}}

Wigert \Go{\Here-b-Wigert-2}{\textbf{2}}.

\QHead{\AtKey{\Here-q-61}}{\Go{\Here-s-61}{§~61.}}

Landau \Go{\Here-b-Landau-12}{\textbf{12}}.

\QHead{\AtKey{\Here-q-62}}{\Go{\Here-s-62}{§~62.}}

Der Satz über die Zahl 30 ist mit Benutzung der Tschebyschefschen Primzahltheorie zuerst von Herrn Schatunowsky (\Go{\Here-b-Schatunowsky-2}{\textbf{2}}) bewiesen worden, ohne dieselbe zuerst von mir (\Go{\Here-b-Landau-5}{\textbf{5}}), auf dem Wege des Textes von Herrn Bonse (\Go{\Here-b-Bonse-1}{\textbf{1}}). Der allgemeinere Satz wurde aus der Tschebyschefschen Primzahltheorie zuerst von Herrn Maillet (\Go{\Here-b-Maillet-1}{\textbf{1}}) gefolgert, ohne dieselbe zuerst von Herrn Remak (\Go{\Here-b-Remak-1}{\textbf{1}}) bewiesen. Ich beweise ihn im Text durch die sehr naheliegende Fortführung der Bonseschen Methode, was für $r = 2$ und $r = 3$ schon bei diesem steht. Überhaupt ist beim ganzen Problem in Wahrheit für festes $r$
\[\begin{aligned} p_1 \cdots p_\nu &= e^{\nu \log \nu + o(\nu \log \nu)}, \\ p_{\nu+1}^{r+1} &= e^{(r+1) \log \nu + o(\log \nu)}, \end{aligned}\]
also von einer gewissen Stelle an der erste Ausdruck reichlich von höherer Ordnung, so daß es nicht zu verwundern ist, daß man dies verschiedentlich elementar konstatieren kann.

\QHead{\AtKey{\Here-q-63}}{\Go{\Here-s-63}{§~63.}}

Erster Satz: Piltz \Go{\Here-b-Piltz-1}{\textbf{1}}, S. 9--11. Zweiter, dritter und vierter Satz: Mertens \Go{\Here-b-Mertens-3}{\textbf{3}}. Den dritten und vierten Satz hat natürlich, da
\[\zeta(1 + ti) \neq 0\]
damals noch nicht bekannt war, Herr Mertens so formuliert, daß er nur von solchen $t$ sprach, für welche diese Ungleichung erfüllt ist; er hob dabei besonders hervor, daß er damit die Konvergenz von
\[\sum\limits_{p} \frac{1}{p^{1+ti}}\]
für unendlich viele $t$ (genauer gesagt: für alle reellen $t$ mit etwaiger Ausnahme einer Menge ohne Häufungsstelle im Endlichen) bewiesen hatte.

\QHead{\Pg{891}\AtKey{\Here-q-64}}{\Go{\Here-s-64}{§~64.}}

Landau \Go{\Here-b-Landau-36}{\textbf{36}}, S. 753--758. Der im Text gegebene Beweis des Primzahlsatzes mit der schärferen Fassung der Abschätzung steht dort noch nicht.

\QHead{\AtKey{\Here-q-65}}{\Go{\Here-s-65}{§~65.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, S. 185--191; \Go{\Here-b-Landau-40}{\textbf{40}}, S. 1102--1107. Nachdem ich a. a. O. das arithmetische Problem auf das Problem der Diskussion von $U$ zurückgeführt und wie im Text $5,224 < U \leq 6$ bewiesen hatte, untersuchte mein Freund I. Schur die obere Abschätzung der Konstante $U$ genauer und stellte durch einige Beispiele, z. B. durch das im Text erwähnte, fest, daß
\[U < 6\]
ist. Das beste seiner Beispiele ist
\[\begin{aligned}{}& 56 + 40\sqrt{2} + (93 + 64\sqrt{2}) \cos \varphi + (50 + 32\sqrt{2}) \cos 2\varphi \\ & \qquad + (14 + 8\sqrt{2}) \cos 3\varphi + 2 \cos 6\varphi + \cos 7\varphi \\ & = 2(1 + \cos \varphi)(1 + 2 \cos \varphi)^2 (1 + \sqrt{2} \cos \varphi)^2 (-1 + 2\sqrt{2} + (-1 - \sqrt{2} + 2 \cos \varphi)^2), \end{aligned}\]
wo
\[\begin{aligned} \frac{a_0 + a_1 + a_2 + a_3 + a_4 + a_5 + a_6 + a_7}{a_1 - a_0} & = \frac{216 + 144\sqrt{2}}{37 + 24\sqrt{2}} \\ & = 5,915 \cdots \end{aligned}\]
ist, was
\[U < 5,916\]
lehrt.

Ganz kürzlich beschäftigte sich Herr O. Toeplitz erfolgreich mit der Verbesserung der Abschätzung von $U$ nach unten und fand dabei:

Die in \Go{\Here-s-65}{§~65} angegebene untere Schranke $5,224$ für den Ausdruck $\frac{a_0 + a_1 + \cdots + a_n}{a_1 - a_0}$, d. h. für $U$, und zugleich die dort ermittelte untere Schranke $5$ für $\frac{a_0 + a_1 + a_2 + a_3}{a_1 - a_0}$ lassen sich folgendermaßen durch $5,49$ ersetzen.

Ein auf S. 252 benutzter Kunstgriff beruht darauf, daß nach Annahme irgend einer speziellen Funktion
\[G(\varphi) = e_0 + e_1 \cos \varphi + \cdots + e_n \cos n\varphi\]
mit reellen Koeffizienten, welche beständig $\geq 0$ ist, die Koeffizienten jedes $g(\varphi)$ im Sinne von \Go{\Here-s-65}{§~65} die Ungleichung
\[2e_0 a_0 + e_1 a_1 + \cdots + e_n a_n \geq 0\]
\Pg{892}erfüllen; in der Tat ist ja
\[2e_0 a_0 + e_1 a_1 + \cdots + e_n a_n = \frac{1}{\pi} \int\limits_{-\pi}^{\pi} G(\varphi) g(\varphi) \, d\varphi.\]

Es seien nun $\varkappa$ und $\lambda$ zwei positive Konstanten, über die noch verfügt werden wird. Setzt man
\[\begin{aligned} G(\varphi) & = (1 - \cos \varphi)(-1 + \varkappa - 2 \cos \varphi)^2 \\ & = 1 + \varkappa^2 + (-2\varkappa - \varkappa^2) \cos \varphi + 2\varkappa \cos 2\varphi - \cos 3\varphi, \end{aligned}\]
so ergibt sich
\[2(1 + \varkappa^2)a_0 - (2\varkappa + \varkappa^2)a_1 + 2\varkappa a_2 - a_3 \geq 0,\]
also a fortiori
\[\begin{gathered} 2(1 + \varkappa^2)a_0 - (2\varkappa + \varkappa^2)a_1 + 2\varkappa a_2 \geq 0, \\ a_2 \geq -\frac{1 + \varkappa^2}{\varkappa} a_0 + \frac{2 + \varkappa}{2} a_1. \end{gathered}\]

Setzt man
\[\begin{aligned} G(\varphi) & = 2(1 - \cos \varphi)(1 + \cos \varphi)(\lambda - 2 \cos \varphi)^2 \\ & = 1 + \lambda^2 - 2\lambda \cos \varphi - \lambda^2 \cos 2\varphi + 2\lambda \cos 3\varphi - \cos 4\varphi, \end{aligned}\]
so ergibt sich
\[2(1 + \lambda^2)a_0 - 2\lambda a_1 - \lambda^2 a_2 + 2\lambda a_3 - a_4 \geq 0,\]
also a fortiori
\[\begin{gathered} 2(1 + \lambda^2)a_0 - 2\lambda a_1 - \lambda^2 a_2 + 2\lambda a_3 \geq 0, \\ a_3 \geq -\frac{1 + \lambda^2}{\lambda} a_0 + a_1 + \frac{\lambda}{2} a_2. \end{gathered}\]

Daher ist
\[a_0 + a_1 + a_2 + a_3 \geq -\frac{1 - \lambda + \lambda^2}{\lambda} a_0 + 2a_1 + \frac{2 + \lambda}{2} a_2,\]
also unter Benutzung der vorher für $a_2$ gefundenen Ungleichung
\[a_0 + a_1 + a_2 + a_3 \geq -\left(\frac{1 - \lambda + \lambda^2}{\lambda} + \frac{2 + \lambda}{2} \frac{1 + \varkappa^2}{\varkappa}\right) a_0 + \left(2 + \frac{2 + \lambda}{2} \frac{2 + \varkappa}{2}\right) a_1.\]

Es werde nun
\[\varkappa = 2,27\]
und
\[\lambda = 1,27\]
genommen. Dann ist
\[\begin{aligned} \frac{1 - \lambda + \lambda^2}{\lambda} + \frac{2 + \lambda}{2} \frac{1 + \varkappa^2}{\varkappa} & = 5,48 \cdots \\ & < 5,49 \end{aligned}\]
\Pg{893}und
\[\begin{aligned} 2 + \frac{2 + \lambda}{2} \frac{2 + \varkappa}{2} & = 5,49 \cdots \\ & > 5,49; \end{aligned}\]
also kommt heraus:
\[\begin{aligned} a_0 + a_1 + a_2 + a_3 & > -5,49 a_0 + 5,49 a_1, \\ \frac{a_0 + a_1 + a_2 + a_3}{a_1 - a_0} & > 5,49. \end{aligned}\]
Folglich ist im Falle $n \geq 3$
\[\frac{a_0 + a_1 + \cdots + a_n}{a_1 - a_0} > 5,49;\]
für $n = 2$ war im \Go{\Here-s-65}{§~65} sogar
\[\frac{a_0 + a_1 + \cdots + a_n}{a_1 - a_0} \geq 7\]
festgestellt. Stets ist also
\[\frac{a_0 + a_1 + \cdots + a_n}{a_1 - a_0} > 5,49;\]
daher ist
\[U \geq 5,49\]
und natürlich, da $5,49$ durch eine etwas größere Zahl hätte ersetzt werden können,
\[U > 5,49.\]

\QHead{\AtKey{\Here-q-66}}{\Go{\Here-s-66}{§~66.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, S. 218--232; \Go{\Here-b-Landau-36}{\textbf{36}}, S. 758--764.

\QHead{\AtKey{\Here-q-67}}{\Go{\Here-s-67}{§~67.}}

Im Sinne von Herrn de la Vallée Poussin (\Go{\Here-b-DelaValleePoussin-1}{\textbf{1}}, S. 6--8), der für seinen Zweck nur den ersten Schritt zu machen brauchte, durchgeführt. Die Tatsache selbst, daß
\[\zeta(s) - \frac{1}{s - 1}\]
eine ganze Funktion ist, ist schon von Riemann (\Go{\Here-b-Riemann-1}{\textbf{1}}; \Go{\Here-b-Riemann-2}{\textbf{2}}) bewiesen worden.

\QHead{\AtKey{\Here-q-68}}{\Go{\Here-s-68}{§~68.}}

Jensen \Go{\Here-b-Jensen-2}{\textbf{2}}. Die Werte von $\zeta(-q)$ für $q = 0, 1, 2, \cdots$ waren schon durch Riemann (\Go{\Here-b-Riemann-1}{\textbf{1}}; \Go{\Here-b-Riemann-2}{\textbf{2}}) bekannt.

\QHead{\Pg{894}\AtKey{\Here-q-69}}{\Go{\Here-s-69}{§~69.}}

Dieser Beweis der Hilfsformel aus der Theorie der Thetafunktionen rührt von Herrn G. Landsberg her: \emph{Zur Theorie der Gaussschen Summen und der linearen Transformation der Thetafunctionen}, Journal für die reine und angewandte Mathematik, Bd. 111 (S. 234--253), S. 235--238; 1893.

\QHead{\AtKey{\Here-q-70}\AtKey{\Here-q-71}}{\Go{\Here-s-70}{§§~70--71.}}

Riemann \Go{\Here-b-Riemann-1}{\textbf{1}}; \Go{\Here-b-Riemann-2}{\textbf{2}}. Das ist der zweite der dort gegebenen Riemannschen Beweise. Den ersten führe ich nicht an, um dem Leser nicht unnötige Schwierigkeiten in Bezug auf krummlinige Integrale als analytische Funktionen eines Parameters zu machen. Ich mache ausdrücklich darauf aufmerksam, daß meine Abkürzung $\xi(s)$ nicht dieselbe Bedeutung hat wie bei Riemann. Riemanns $\xi(s)$ ist das $\Xi(s) = \xi(\frac{1}{2} + si)$ des \Go{\Here-s-71}{§~71}.

\QHead{\AtKey{\Here-q-72}}{\Go{\Here-s-72}{§~72.}}

Beweis der Fortsetzbarkeit: Hermite \Go{\Here-b-Hermite-1}{\textbf{1}}. Beweis der Funktionalgleichung: Lerch \Go{\Here-b-Lerch-3}{\textbf{3}}, S. 5--9. An die Formel \FR{72-1}{(1)} knüpfte übrigens auch Riemanns erster Beweis an.

\QHead{\AtKey{\Here-q-73}}{\Go{\Here-s-73}{§~73.}}

Der erste Satz ist von Herrn C. Carathéodory; ich habe ihn im Anschluß an eine briefliche Mitteilung von ihm publiziert: \Go{\Here-b-Landau-34}{\textbf{34}}, S. 191 bis 193. Der zweite Satz ist (auf Grund einer weniger scharfen Abschätzung an Stelle des ersten Satzes) zuerst von Herrn Hadamard bewiesen worden: \Go{\Here-b-Hadamard-1}{\textbf{1}}, S. 186--187.

\QHead{\AtKey{\Here-q-74}}{\Go{\Here-s-74}{§~74.}}

Diese Sätze verdankt man Herrn Hadamard (\Go{\Here-b-Hadamard-1}{\textbf{1}}); die vorliegenden Beweise sind unter Benutzung von mannigfachen Vereinfachungen anderer Autoren dem gegenwärtigen Stande der Funktionentheorie entsprechend durchgeführt.

\QHead{\AtKey{\Here-q-75}}{\Go{\Here-s-75}{§~75.}}

Das Ergebnis ist zuerst von Herrn Hadamard (\Go{\Here-b-Hadamard-1}{\textbf{1}}, S. 210--215) erzielt worden, unter Anwendung eines anderen seiner funktionentheoretischen Theoreme.

\QHead{\Pg{895}\AtKey{\Here-q-76}}{\Go{\Here-s-76}{§~76.}}

Das ist die unmittelbare Interpretation des Hadamardschen Ergebnisses aus dem \Go{\Here-s-75}{§~75}.

\QHead{\AtKey{\Here-q-77}}{\Go{\Here-s-77}{§~77.}}

Das sind ganz spezielle Fälle von Abschätzungen, welche Stieltjes in seiner Arbeit entwickelt hat: \emph{Sur le développement de} $\log \Gamma(a)$, Journal de Mathématiques pures et appliquées, Ser. 4, Bd. 5, S. 425 bis 444; 1889.

\QHead{\AtKey{\Here-q-78}}{\Go{\Here-s-78}{§~78.}}

De la Vallée Poussin \Go{\Here-b-DelaValleePoussin-9}{\textbf{9}}, S. 7--29.

\QHead{\AtKey{\Here-q-79}}{\Go{\Here-s-79}{§~79.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, S. 245--250.

\QHead{\AtKey{\Here-q-80}}{\Go{\Here-s-80}{§~80.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, S. 213--214 und S. 240--241.

\QHead{\AtKey{\Here-q-81}}{\Go{\Here-s-81}{§~81.}}

Landau \Go{\Here-b-Landau-42}{\textbf{42}}, S. 48--53.

\QHead{\AtKey{\Here-q-82}\AtKey{\Here-q-83}\AtKey{\Here-q-84}\AtKey{\Here-q-85}\AtKey{\Here-q-86}\AtKey{\Here-q-87}\AtKey{\Here-q-88}}{\Go{\Here-s-82}{§§~82--88.}}

Die Endergebnisse dieser Untersuchungen, d. h. die genauen Formeln für $F(x, r)$ und $f(x, r)$ sind zuerst von Herrn von Mangoldt (\Go{\Here-b-VonMangoldt-2}{\textbf{2}}) bewiesen worden. Die vorliegenden, weit kürzeren Beweise sind von mir (\Go{\Here-b-Landau-35}{\textbf{35}} und \Go{\Here-b-Landau-41}{\textbf{41}}). Übrigens behandle ich zur Abwechselung in diesem Werke den vorliegenden Fall der Primzahlen überhaupt auf dem in \Go{\Here-b-Landau-41}{\textbf{41}} für die Primzahlen der arithmetischen Progression benutzten Wege (Vereinfachung des von Mangoldtschen Beweisganges) und umgekehrt später (in \Go{\Here-s-133}{§§~133}--\Go{\Here-s-138}{138}) den Fall der Primzahlen der arithmetischen Progression im Anschluß an die in \Go{\Here-b-Landau-35}{\textbf{35}} und \Go{\Here-b-Landau-41}{\textbf{41}} für den Fall der Primzahlen überhaupt gegebene Beweisanordnung (erfolgreiche Durchführung des Riemannschen Ansatzes).

\QHead{\AtKey{\Here-q-89}}{\Go{\Here-s-89}{§~89.}}

Der Beweis der gleichmäßigen Konvergenz in dem von Primzahlen freien Intervall ist neu.

\QHead{\Pg{896}\AtKey{\Here-q-90}}{\Go{\Here-s-90}{§~90.}}

Vgl. das zu \Go{\Here-s-77}{§~77} Gesagte.

\QHead{\AtKey{\Here-q-91}}{\Go{\Here-s-91}{§~91.}}

Diese Riemannsche Vermutung ist zuerst von Herrn von Mangoldt (\Go{\Here-b-VonMangoldt-7}{\textbf{7}}) bewiesen worden, alsdann auf dem vorliegenden vereinfachten Wege von mir (\Go{\Here-b-Landau-44}{\textbf{44}}, S. 425--431).

\QHead{\AtKey{\Here-q-92}}{\Go{\Here-s-92}{§~92.}}

Landau \Go{\Here-b-Landau-44}{\textbf{44}}, S. 431--435. Der benutzte algebraische Hilfssatz ist zuerst von Tschebyschef bewiesen worden; vgl. S. 225 bzw. 302 seiner Abhandlung: \emph{Sur les questions de minima qui se rattachent à la représentation approximative des fonctions.} a) Mémoires de l'Académie Impériale des Sciences des St.-Pétersbourg\Sic{53}, Sciences mathématiques et physiques, Ser. 6, Bd. 7, S. 199 bis 291; 1859. b) Œuvres, Bd. 1, S. 271--378; 1899. Der hier angegebene Beweis ist von Herrn Markoff gefunden und auf S. 76--77 von Herrn D. Seliwanoffs \emph{Lehrbuch der Differenzenrechnung} (Leipzig (Teubner); 1904) publiziert.

\QHead{\AtKey{\Here-q-93}}{\Go{\Here-s-93}{§~93.}}

Landau \Go{\Here-b-Landau-42}{\textbf{42}}, S. 53--58.

\QHead{\AtKey{\Here-q-94}}{\Go{\Here-s-94}{§~94.}}

Die Tatsache ist für $\eta = \frac{1}{2}$ zuerst von Herrn von Koch (\Go{\Here-b-VonKoch-6}{\textbf{6}}) bewiesen. Der Beweis des Textes ist neu.

\QHead{\AtKey{\Here-q-95}\AtKey{\Here-q-96}\AtKey{\Here-q-97}\AtKey{\Here-q-98}\AtKey{\Here-q-99}\AtKey{\Here-q-100}\AtKey{\Here-q-101}}{\Go{\Here-s-95}{§§~95--101.}}

Das ist die klassische Dirichletsche Theorie der Charaktere; vgl. z. B. Dirichlet \Go{\Here-b-Dirichlet-17}{\textbf{17}d}, S. 331--347.

\QHead{\AtKey{\Here-q-102}\AtKey{\Here-q-103}\AtKey{\Here-q-104}\AtKey{\Here-q-105}}{\Go{\Here-s-102}{§§~102--105.}}

Dieser Teil des Beweises des Satzes von der arithmetischen Progression ist nicht wesentlich von Dirichlets (\Go{\Here-b-Dirichlet-2}{\textbf{2}a}, S. 64--70; \Go{\Here-b-Dirichlet-2}{\textbf{2}b}, S. 336--341; \Go{\Here-b-Dirichlet-4}{\textbf{4}}, S. 414--421) Gange verschieden. Es ist wohl für den Anfänger bequemer, mit $\frac{L'_{\varkappa}(s)}{L_{\varkappa}(s)}$ statt mit $\log L_{\varkappa}(s)$ zu operieren.

\QHead{\Pg{897}\AtKey{\Here-q-106}}{\Go{\Here-s-106}{§~106.}}

Hier weiche ich wesentlich von Dirichlet ab und folge bei der ersten Beweisanordnung meiner Arbeit \Go{\Here-b-Landau-23}{\textbf{23}}, S. 315--319, bei der zweiten der Mertensschen Arbeit \Go{\Here-b-Mertens-6}{\textbf{6}}, S. 181--184, und meiner Arbeit \Go{\Here-b-Landau-34}{\textbf{34}}, S. 300--302.

\QHead{\AtKey{\Here-q-107}}{\Go{\Here-s-107}{§~107.}}

Dirichlet \Go{\Here-b-Dirichlet-2}{\textbf{2}a}, S. 66--67; \Go{\Here-b-Dirichlet-2}{\textbf{2}b}, S. 338--339; \Go{\Here-b-Dirichlet-4}{\textbf{4}}, S. 417.

\QHead{\AtKey{\Here-q-108}}{\Go{\Here-s-108}{§~108.}}

Diese Beweisanordnung ist für $l = 1$ von Herrn Wendt (\Go{\Here-b-Wendt-1}{\textbf{1}}), für $l = k - 1$ von Herrn Bauer (\Go{\Here-b-Bauer-4}{\textbf{4}}; \Go{\Here-b-Bauer-5}{\textbf{5}}). Daß man den Fall $l = 1$ elementar erledigen kann, war schon vordem vielen bekannt; vgl. Serret (\Go{\Here-b-Serret-1}{\textbf{1}}, S. 188--189; ein nicht trivialer Schluß wird hier dem Leser überlassen), Genocchi (\Go{\Here-b-Genocchi-2}{\textbf{2}}, S. 263; \Go{\Here-b-Genocchi-3}{\textbf{3}}, S. 925--926; \Go{\Here-b-Genocchi-4}{\textbf{4}}, S. 413), Lefébure (\Go{\Here-b-Lefebure-1}{\textbf{1}}, S. 294; \Go{\Here-b-Lefebure-3}{\textbf{3}}, S. 122), Bang (\Go{\Here-b-Bang-1}{\textbf{1}}, S. 133) und Zsigmondy (\Go{\Here-b-Zsigmondy-1}{\textbf{1}}, S. 283). Daß $l = 1$ elementar erledigt werden kann, ist übrigens vom Standpunkte des Kreisteilungskörpers der $k$ten Einheitswurzeln aus ganz evident. Auch für $l = k - 1$ war ein elementarer Beweis schon von Genocchi (\Go{\Here-b-Genocchi-2}{\textbf{2}}, S. 264--267; \Go{\Here-b-Genocchi-3}{\textbf{3}}, S. 926; \Go{\Here-b-Genocchi-4}{\textbf{4}}, S. 413) geführt.

\QHead{\AtKey{\Here-q-109}\AtKey{\Here-q-110}}{\Go{\Here-s-109}{§§~109--110.}}

Mertens \Go{\Here-b-Mertens-2}{\textbf{2}}, S. 58--62.

\QHead{\AtKey{\Here-q-111}\AtKey{\Here-q-112}}{\Go{\Here-s-111}{§§~111--112.}}

Das sind unmittelbare Folgerungen aus den allgemeinen Sätzen über reelle Dirichletsche Reihen in ihrer Anwendung auf die Dirichletsche Identität. Sie bezeichnen ungefähr die äußersten Grenzen, welche mit Dirichletschen Mitteln hätten erreicht werden können.

\QHead{\AtKey{\Here-q-113}}{\Go{\Here-s-113}{§~113.}}

de Polignac \Go{\Here-b-DePolignac-11}{\textbf{11}} (wo die gefundenen Schranken weniger scharf sind, aber $\liminf > 0$ zuerst bewiesen ist); Herr Stanewitsch (\Go{\Here-b-Stanewitsch-3}{\textbf{3}}) hat die de Polignacsche Methode wiedergefunden und mit dem vorliegenden Ergebnis $\frac{19}{50}a$ dargestellt. Für beliebiges $k$ war der Nachweis von $\liminf > 0$ nicht früher geführt worden als implizite durch den Beweis von $\lim = \frac{1}{h}$ in neuerer Zeit.

\QHead{\Pg{898}\AtKey{\Here-q-114}}{\Go{\Here-s-114}{§~114.}}

Die $L_{\varkappa}(s)$ sind zuerst von den Herren Hadamard (\Go{\Here-b-Hadamard-4}{\textbf{4}}) und de la Vallée Poussin (\Go{\Here-b-DelaValleePoussin-1}{\textbf{1}}; \Go{\Here-b-DelaValleePoussin-2}{\textbf{2}}) als analytische Funktionen von $s$ für die Theorie der arithmetischen Progression verwertet worden.

\QHead{\AtKey{\Here-q-115}}{\Go{\Here-s-115}{§~115.}}

Der Satz wurde zuerst von den Herren Hadamard (\Go{\Here-b-Hadamard-4}{\textbf{4}}, S. 209) und de la Vallée Poussin (\Go{\Here-b-DelaValleePoussin-2}{\textbf{2}}, S. 351--353) bewiesen; den einfacheren Beweis des Textes habe ich erst kürzlich gefunden: \Go{\Here-b-Landau-40}{\textbf{40}}, S. 1096--1098.

\QHead{\AtKey{\Here-q-116}}{\Go{\Here-s-116}{§~116.}}

Landau \Go{\Here-b-Landau-13}{\textbf{13}}, S. 512--517.

\QHead{\AtKey{\Here-q-117}\AtKey{\Here-q-118}\AtKey{\Here-q-119}}{\Go{\Here-s-117}{§§~117--119.}}

Landau \Go{\Here-b-Landau-40}{\textbf{40}}, S. 1098--1101.

\QHead{\AtKey{\Here-q-120}}{\Go{\Here-s-120}{§~120.}}

Landau \Go{\Here-b-Landau-13}{\textbf{13}}, S. 532.

\QHead{\AtKey{\Here-q-121}}{\Go{\Here-s-121}{§~121.}}

Landau \Go{\Here-b-Landau-13}{\textbf{13}}, S. 533--535.

\QHead{\AtKey{\Here-q-122}\AtKey{\Here-q-123}}{\Go{\Here-s-122}{§§~122--123.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, S. 297--299.

\QHead{\AtKey{\Here-q-124}}{\Go{\Here-s-124}{§~124.}}

Analog wie für $\zeta(s)$ in \Go{\Here-s-67}{§~67} nach Herrn de la Vallée Poussin. Daß $\mathfrak{z}(s) - \frac{1}{s - 1}$ eine ganze Funktion ist, war bereits Herrn Kinkelin (\Go{\Here-b-Kinkelin-1}{\textbf{1}}) bekannt.

\QHead{\AtKey{\Here-q-125}}{\Go{\Here-s-125}{§~125.}}

Lipschitz \Go{\Here-b-Lipschitz-7}{\textbf{7}}, S. 142--144.

\QHead{\AtKey{\Here-q-126}}{\Go{\Here-s-126}{§~126.}}

Der Satz ist für den wesentlichsten Fall $k = p^{\lambda}$ von Herrn Kinkelin (\Go{\Here-b-Kinkelin-1}{\textbf{1}}, S. 29) bewiesen, von Lipschitz (\Go{\Here-b-Lipschitz-7}{\textbf{7}}, S. 143) unter Weglassung des Beweises ausgesprochen. Allgemein ist er von Herrn de la Vallée Poussin (\Go{\Here-b-DelaValleePoussin-2}{\textbf{2}}, S. 320--321, 323--325, 327--328, 330--332) bewiesen. \Pg{899}Der vorliegende Beweis rührt von meinem Freund I. Schur her und ist zuerst auf S. 430--431 meiner Arbeit \Go{\Here-b-Landau-41}{\textbf{41}} publiziert.

\QHead{\AtKey{\Here-q-127}\AtKey{\Here-q-128}\AtKey{\Here-q-129}\AtKey{\Here-q-130}}{\Go{\Here-s-127}{§§~127--130.}}

De la Vallée Poussin \Go{\Here-b-DelaValleePoussin-2}{\textbf{2}}, S. 281--342. Die Funktionalgleichung zwischen $L(s, \chi)$ und $L(1 - s, \bar{\chi})$ ist von Herrn Kinkelin (\Go{\Here-b-Kinkelin-1}{\textbf{1}}, S. 19 bis 32) entdeckt worden; derselbe behandelt übrigens ausführlich nur die Fälle $k = p^{\lambda}$ und $k = p_1 p_2 \cdots p_{\nu}$. Lipschitz (\Go{\Here-b-Lipschitz-7}{\textbf{7}}) hat die Kinkelinschen Resultate wiedergefunden und für beliebige $k$ formuliert. Die Sätze des \Go{\Here-s-129}{§~129} sind von Herrn Hadamard (\Go{\Here-b-Hadamard-1}{\textbf{1}}); vgl. über sie das zu \Go{\Here-s-74}{§~74} Gesagte. Herr de la Vallée Poussin verwendet, was etwas umständlicher ist, andere Hadamardsche Sätze für den vorliegenden Zweck. Im übrigen schließe ich mich möglichst genau der eleganten Darstellung Herrn de la Vallée Poussins an.

\QHead{\AtKey{\Here-q-131}\AtKey{\Here-q-132}}{\Go{\Here-s-131}{§§~131--132.}}

Daß diese Relationen mit absolut konstanten, d. h. \emph{von} $k$ \emph{unabhängigen} $a$ und $\alpha$ bestehen, ist hier zum ersten Male bewiesen. An einer Stelle meiner Arbeit \Go{\Here-b-Landau-44}{\textbf{44}} (S. 440--444) hatte ich nur im Anschluß an Herrn de la Vallée Poussins Vorbild des allgemeinen Primzahlproblems bewiesen, daß $a$ \emph{bei festem} $k$ konstant gewählt werden kann, und alsdann daraus durch meine übliche komplexe Integration, daß \emph{bei festem} $k$ die Zahl $\alpha$ konstant gewählt werden kann. Dies Resultat über $\alpha$ würde sich aus dem über $a$ auch durch Herrn de la Vallée Poussins kompliziertere Methode ergeben. Jenes Resultat über $a$ hat er übrigens auch nie ausgeführt. Doch entnehme ich einer brieflichen Mitteilung von Herrn de la Vallée Poussin, daß er genau die Formel
\[\Pi(x) = \frac{1}{h} \operatorname{Li}(x) + O(x e^{-\alpha\sqrt{\log x}}),\]
allerdings mit von $k$ abhängigem $\alpha$, in dem Schlußabsatz (S. 6) der Einleitung seiner Arbeit \Go{\Here-b-DelaValleePoussin-9}{\textbf{9}} gemeint hat, den er niemals in einer späteren Publikation erläutert hat: „La méthode que nous allons suivre s'étend d'elle-même aux nombres premiers de la progression arithmétique. Nous y reviendrons plus tard.“

\QHead{\AtKey{\Here-q-133}\AtKey{\Here-q-134}\AtKey{\Here-q-135}\AtKey{\Here-q-136}\AtKey{\Here-q-137}\AtKey{\Here-q-138}}{\Go{\Here-s-133}{§§~133--138.}}

Landau \Go{\Here-b-Landau-41}{\textbf{41}}. Vgl. das zu \Go{\Here-s-82}{§§~82}--\Go{\Here-s-88}{88} Gesagte.

\QHead{\Pg{900}\AtKey{\Here-q-139}\AtKey{\Here-q-140}}{\Go{\Here-s-139}{§§~139--140.}}

Landau \Go{\Here-b-Landau-44}{\textbf{44}}, S. 435--440.

\QHead{\AtKey{\Here-q-141}}{\Go{\Here-s-141}{§~141.}}

Klassische Sätze aus der elementaren Zahlentheorie; vgl. ein beliebiges Lehrbuch derselben.

\QHead{\AtKey{\Here-q-142}}{\Go{\Here-s-142}{§~142.}}

Historische Bemerkungen über diese Fragen der elementaren Zahlentheorie siehe bei Herrn Bachmann (\Go{\Here-b-Bachmann-2}{\textbf{2}}, S. 2--3).

\QHead{\AtKey{\Here-q-143}}{\Go{\Here-s-143}{§~143.}}

Vgl. das zu \Go{\Here-s-141}{§~141} Gesagte.

\QHead{\AtKey{\Here-q-144}}{\Go{\Here-s-144}{§~144.}}

Zwar war die Zerlegbarkeit der Zahlen $\neq 4^a(8m + 7)$ in drei Quadrate schon durch elementare Methoden vor Dirichlet von Gauß bewiesen (Literaturangaben und Einzelheiten siehe bei Herrn Bachmann \Go{\Here-b-Bachmann-2}{\textbf{2}}, S. 133--146); aber die vorliegende, von Dirichlet (\Go{\Here-b-Dirichlet-13}{\textbf{13}}; \Go{\Here-b-Dirichlet-16}{\textbf{16}}) stammende Einführung des Satzes von der arithmetischen Progression führt wesentlich schneller zum Ziele. Übrigens brauche ich jenen Satz über Zerlegbarkeit in drei Quadrate für das sechsunddreißigste Kapitel, hätte ihn also im Interesse der meisten Leser ohnedies entwickeln müssen, selbst wenn er nicht allein schon eine Anwendung der Primzahltheorie dargestellt hätte.

\QHead{\AtKey{\Here-q-145}\AtKey{\Here-q-146}}{\Go{\Here-s-145}{§§~145--146.}}

Literaturangaben über die \Example{156}Waringsche Vermutung „Jede positive ganze Zahl läßt sich als Summe einer festen, nur von $n$ abhängigen Anzahl von nicht negativen $n$ten Potenzen darstellen“ vgl. in meiner Arbeit \Go{\Here-b-Landau-37}{\textbf{37}}, in der ich zuerst das Ergebnis dieses Kapitels bewiesen habe, und in einer dort zitierten Abhandlung von Herrn Maillet. Seitdem ist es Herrn Hilbert gelungen, durch Beweis der Waringschen Vermutung ein seit mehr als einem Jahrhundert erstrebtes Ziel zu erreichen: \emph{Beweis für die Darstellbarkeit der ganzen Zahlen durch eine feste Anzahl} $n$\textsuperscript{\emph{ter}} \emph{Potenzen (Waringsches Problem)}. a) Nachrichten der Königlichen Gesellschaft der Wissenschaften zu Göttingen, mathematisch-physikalische Klasse, Jahrgang 1909, S. 17--36. b) Mathematische Annalen, Bd. 67, S. 281 \Pg{901}bis 300; 1909. Ferner erschien inzwischen von Herrn A. Wieferich (dem in Bezug auf das Waringsche Problem viel zu verdanken ist) noch die Arbeit: \emph{Zur Darstellung der Zahlen als Summen von 5\textsuperscript{ten} und 7\textsuperscript{ten} Potenzen positiver ganzer Zahlen}, Mathematische Annalen, Bd. 67, S. 61--75; 1909.

\QHead{\AtKey{\Here-q-147}}{\Go{\Here-s-147}{§~147.}}

Markoff \Go{\Here-b-Markoff-1}{\textbf{1}} und \Go{\Here-b-Markoff-2}{\textbf{2}} nach hinterlassenen Papieren von Tschebyschef.

\QHead{\AtKey{\Here-q-148}}{\Go{\Here-s-148}{§~148.}}

Størmer \Go{\Here-b-Stormer-1}{\textbf{1}}.

\QHead{\AtKey{\Here-q-149}}{\Go{\Here-s-149}{§~149.}}

Iwanoff \Go{\Here-b-Iwanoff-1}{\textbf{1}}; \Go{\Here-b-Iwanoff-3}{\textbf{3}}, S. 109--120.

\QHead{\AtKey{\Here-q-150}}{\Go{\Here-s-150}{§~150.}}

In dieser Einleitung zum dritten Buch sind alle erforderlichen Zitate angegeben.

\QHead{\AtKey{\Here-q-151}}{\Go{\Here-s-151}{§~151.}}

Der erste Satz ist das Fundament bei Möbius (\Go{\Here-b-Mobius-1}{\textbf{1}}). Der zweite Satz steht mit unstrenger Begründung bei Meissel (\Go{\Here-b-Meissel-1}{\textbf{1}a}, S. 3--6; \Go{\Here-b-Meissel-1}{\textbf{1}b}, S. 301--303); er steht bewiesen bei Bugaïeff (\Go{\Here-b-Bugaieff-2}{\textbf{2}}, S. 179).

\QHead{\AtKey{\Here-q-152}}{\Go{\Here-s-152}{§~152.}}

Der erste Satz steht gleichzeitig zuerst 1857 bei Herrn Dedekind (\Go{\Here-b-Dedekind-1}{\textbf{1}}, S. 21) und Liouville (\Go{\Here-b-Liouville-1}{\textbf{1}}, S. 111), die asymptotische Folgerung über $\Phi(x)$ bei Herrn Mertens (\Go{\Here-b-Mertens-1}{\textbf{1}}, S. 290--291). Der zweite Satz steht in veränderter Bezeichnung bei Möbius (\Go{\Here-b-Mobius-1}{\textbf{1}a}, S. 107; \Go{\Here-b-Mobius-1}{\textbf{1}b}, S. 593--594), die asymptotische Folgerung über $Q(x)$ bei Gegenbauer (\Go{\Here-b-Gegenbauer-6}{\textbf{6}}, S. 47).

\QHead{\AtKey{\Here-q-153}}{\Go{\Here-s-153}{§~153.}}

Erster Satz: Gram \Go{\Here-b-Gram-1}{\textbf{1}}, S. 197--198; weiteres: Landau \Go{\Here-b-Landau-6}{\textbf{6}}, S. 573 bis 574.

\QHead{\AtKey{\Here-q-154}}{\Go{\Here-s-154}{§~154.}}

Unmittelbare Folgerungen aus früher erwähnten Sätzen.

\QHead{\AtKey{\Here-q-155}}{\Go{\Here-s-155}{§~155.}}

Landau \Go{\Here-b-Landau-25}{\textbf{25}}, S. 608--611.

\QHead{\Pg{902}\AtKey{\Here-q-156}}{\Go{\Here-s-156}{§~156.}}

Landau \Go{\Here-b-Landau-1}{\textbf{1}}, S. 6--15.

\QHead{\AtKey{\Here-q-157}}{\Go{\Here-s-157}{§~157.}}

Landau \Go{\Here-b-Landau-14}{\textbf{14}}, S. 541--548, mit den auf Grund von \Go{\Here-s-65}{§~65} möglichen Verschärfungen.

\QHead{\AtKey{\Here-q-158}}{\Go{\Here-s-158}{§~158.}}

Landau \Go{\Here-b-Landau-14}{\textbf{14}}, S. 549--551, mit den Verschärfungen.

\QHead{\AtKey{\Here-q-159}}{\Go{\Here-s-159}{§~159.}}

Landau \Go{\Here-b-Landau-25}{\textbf{25}}, S. 602--605.

\QHead{\AtKey{\Here-q-160}}{\Go{\Here-s-160}{§~160.}}

Landau \Go{\Here-b-Landau-25}{\textbf{25}}, S. 597--602 (direkt ohne den allgemeinen Grenzwertsatz); \Go{\Here-b-Landau-39}{\textbf{39}}.

\QHead{\AtKey{\Here-q-161}}{\Go{\Here-s-161}{§~161.}}

Unmittelbare Interpretation des Ergebnisses über $M(x)$.

\QHead{\AtKey{\Here-q-162}}{\Go{\Here-s-162}{§~162.}}

Landau \Go{\Here-b-Landau-25}{\textbf{25}}, S. 611--613.

\QHead{\AtKey{\Here-q-163}}{\Go{\Here-s-163}{§~163.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, S. 214--216 und 251.

\QHead{\AtKey{\Here-q-164}}{\Go{\Here-s-164}{§~164.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, S. 251--252.

\QHead{\AtKey{\Here-q-165}}{\Go{\Here-s-165}{§~165.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, S. 217.

\QHead{\AtKey{\Here-q-166}\AtKey{\Here-q-167}}{\Go{\Here-s-166}{§§~166--167.}}

Wie schon in \Go{\Here-s-150}{§~150} gesagt, ist --- wenn es auch nicht immer von den Autoren erwähnt zu werden brauchte --- jeder Satz über $\lambda(n)$ gleichzeitig mit dem entsprechenden über $\mu(n)$ als bewiesen anzusehen gewesen; die vermittelnden Identitäten sind ja unmittelbar aus den entsprechenden Dirichletschen Reihen ablesbar.

\QHead{\Pg{903}\AtKey{\Here-q-168}}{\Go{\Here-s-168}{§~168.}}

In dieser Einleitung zum vierten Buch sind alle erforderlichen Zitate angegeben.

\QHead{\AtKey{\Here-q-169}\AtKey{\Here-q-170}\AtKey{\Here-q-171}\AtKey{\Here-q-172}\AtKey{\Here-q-173}\AtKey{\Here-q-174}\AtKey{\Here-q-175}}{\Go{\Here-s-169}{§§~169--175.}}

Landau \Go{\Here-b-Landau-18}{\textbf{18}}; \Go{\Here-b-Landau-19}{\textbf{19}}. In den vorliegenden Paragraphen ist die Restabschätzung genauer, nämlich $\alpha\sqrt{\log x}$ (mit absolut konstantem $\alpha$) statt des damaligen $\sqrt[\gamma]{\log x}$ (wo $\gamma$ von $k$ abhing) im Exponenten.

\QHead{\AtKey{\Here-q-176}}{\Go{\Here-s-176}{§~176.}}

In dieser Einleitung zum fünften Buch sind alle erforderlichen Zitate angegeben.

\QHead{\AtKey{\Here-q-177}\AtKey{\Here-q-178}\AtKey{\Here-q-179}\AtKey{\Here-q-180}\AtKey{\Here-q-181}\AtKey{\Here-q-182}\AtKey{\Here-q-183}}{\Go{\Here-s-177}{§§~177--183.}}

Landau \Go{\Here-b-Landau-43}{\textbf{43}}. Der bei der Konstantenbestimmung in \Go{\Here-s-181}{§~181} benutzte Hilfssatz ist von Berger (\Go{\Here-b-Berger-4}{\textbf{4}}, S. 20--21). Bei der direkten Erledigung des besonders einfachen Falles $\eta = 2$ am Ende des \Go{\Here-s-181}{§~181} benutzte ich Betrachtungen von Herrn Mertens (\Go{\Here-b-Mertens-1}{\textbf{1}}, S. 291--294).

\QHead{\AtKey{\Here-q-184}\AtKey{\Here-q-185}\AtKey{\Here-q-186}\AtKey{\Here-q-187}\AtKey{\Here-q-188}\AtKey{\Here-q-189}\AtKey{\Here-q-190}\AtKey{\Here-q-191}}{\Go{\Here-s-184}{§§~184--191.}}

Landau \Go{\Here-b-Landau-33}{\textbf{33}}, S. 81--107. Der Satz des \Go{\Here-s-185}{§~185} ist von Stieltjes (\Go{\Here-b-Stieltjes-3}{\textbf{3}}, S. 214).

\QHead{\AtKey{\Here-q-192}\AtKey{\Here-q-193}\AtKey{\Here-q-194}\AtKey{\Here-q-195}}{\Go{\Here-s-192}{§§~192--195.}}

Landau \Go{\Here-b-Landau-33}{\textbf{33}}, S. 145--153.

\QHead{\AtKey{\Here-q-196}\AtKey{\Here-q-197}\AtKey{\Here-q-198}\AtKey{\Here-q-199}}{\Go{\Here-s-196}{§§~196--199.}}

Landau \Go{\Here-b-Landau-21}{\textbf{21}}, S. 536--544.

\QHead{\AtKey{\Here-q-200}}{\Go{\Here-s-200}{§~200.}}

Neu.

\QHead{\AtKey{\Here-q-201}\AtKey{\Here-q-202}\AtKey{\Here-q-203}\AtKey{\Here-q-204}}{\Go{\Here-s-201}{§§~201--204.}}

Die Sätze sind, abgesehen von der bei mir schärferen --- halb so großen --- Konstanten $c$ beim dritten und vierten, zuerst von Herrn Schmidt (\Go{\Here-b-Schmidt-1}{\textbf{1}}) bewiesen; die vorliegenden, wesentlich einfacheren Beweise sind von mir. Ich führe hier ausführlicher aus, was ich in \Go{\Here-b-Landau-21}{\textbf{21}}, S. 544--546, für den Kenner der Schmidtschen Arbeit viel kürzer skizzieren konnte.

\QHead{\AtKey{\Here-q-205}}{\Go{\Here-s-205}{§~205.}}

In dieser Einleitung zum sechsten Buch sind alle erforderlichen Zitate angegeben.

\QHead{\Pg{904}\AtKey{\Here-q-206}}{\Go{\Here-s-206}{§~206.}}

Jensen \Go{\Here-b-Jensen-1}{\textbf{1}}, 70--71.

\QHead{\AtKey{\Here-q-207}}{\Go{\Here-s-207}{§~207.}}

Cahen \Go{\Here-b-Cahen-3}{\textbf{3}}, S. 89--91. Die eine Hälfte des Satzes \Go{\Here-th-2116}{5} war schon von Herrn Jensen (\Go{\Here-b-Jensen-3}{\textbf{3}}, S. 835) bewiesen worden.

\QHead{\AtKey{\Here-q-208}}{\Go{\Here-s-208}{§~208.}}

Cahen \Go{\Here-b-Cahen-3}{\textbf{3}}, S. 82--84 und 93.

\QHead{\AtKey{\Here-q-209}}{\Go{\Here-s-209}{§~209.}}

Satz \Go{\Here-th-2138}{10}: Dedekind bei Dirichlet \Go{\Here-b-Dirichlet-17}{\textbf{17}a}, S. 410--414. Satz \Go{\Here-th-2142}{11}: Cahen \Go{\Here-b-Cahen-3}{\textbf{3}}, S. 86--87. Satz \Go{\Here-th-2148}{12}: Perron \Go{\Here-b-Perron-1}{\textbf{1}}, S. 106--109. Satz \Go{\Here-th-2156}{13}: Fast trivial.

\QHead{\AtKey{\Here-q-210}}{\Go{\Here-s-210}{§~210.}}

Dirichlet \Go{\Here-b-Dirichlet-17}{\textbf{17}a}, S. 243--244 und 414.

\QHead{\AtKey{\Here-q-211}}{\Go{\Here-s-211}{§~211.}}

Sätze \Go{\Here-th-2172}{16} und \Go{\Here-th-2177}{17}: Perron \Go{\Here-b-Perron-1}{\textbf{1}}, S. 106--113. Satz \Go{\Here-th-2180}{18}: Neu.

\QHead{\AtKey{\Here-q-212}\AtKey{\Here-q-213}}{\Go{\Here-s-212}{§§~212--213.}}

Landau \Go{\Here-b-Landau-33}{\textbf{33}}, S. 81--88 und 133--134. Der statt Satz \Go{\Here-th-2194}{19} bewiesene allgemeinere Reihensatz über die Summen $S$ ist von Stieltjes (\Go{\Here-b-Stieltjes-3}{\textbf{3}}, S. 210--213).

\QHead{\AtKey{\Here-q-214}\AtKey{\Here-q-215}\AtKey{\Here-q-216}}{\Go{\Here-s-214}{§§~214--216.}}

Spezialfall $\lambda_n = \log n$: Landau \Go{\Here-b-Landau-33}{\textbf{33}}, S. 111--117; drei dieser sechs Sätze \Go{\Here-th-2206}{20}--\Go{\Here-th-2225}{25} (nämlich die Sätze \Go{\Here-th-2215}{21}--\Go{\Here-th-2221}{23}) waren für $\lambda_n = \log n$ schon von Stieltjes (\Go{\Here-b-Stieltjes-2}{\textbf{2}}, S. 369; \Go{\Here-b-Stieltjes-3}{\textbf{3}}, S. 215) ohne Mitteilung seines Beweises ausgesprochen worden. Allgemeiner Fall: Neu.

\QHead{\AtKey{\Here-q-217}}{\Go{\Here-s-217}{§~217.}}

Sätze \Go{\Here-th-2233}{26} und \Go{\Here-th-2236}{27}: Ausführung einer brieflichen Mitteilung des Herrn Phragmén vom August 1907, welche mein Desideratum auf S. 133, Z. 9 v. u.---S. 134, Z. 1 v. o. der Arbeit \Go{\Here-b-Landau-33}{\textbf{33}} erfüllte; ich hatte dort auf S. 132--133 nur funktionentheoretisch den Satz \Go{\Here-th-2236}{27} im Spezialfall $\lambda_n = \log n$ bewiesen. Inzwischen haben die Herren Riesz (\Go{\Here-b-Riesz-2}{\textbf{2}}, S. 20) und Bohr (\Go{\Here-b-Bohr-2}{\textbf{2}}, S. 255) unabhängig beide Sätze gefunden und publiziert. Satz \Go{\Here-th-2240}{28}: Neu; im Spezialfall $\lambda_n = \log n$: Landau \Go{\Here-b-Landau-33}{\textbf{33}}, S. 136.

\QHead{\Pg{905}\AtKey{\Here-q-218}}{\Go{\Here-s-218}{§~218.}}

Stieltjes bewies in der zu \Go{\Here-s-77}{§~77} genannten Arbeit noch viel genauere Abschätzungen über die Gammafunktion.

\QHead{\AtKey{\Here-q-219}}{\Go{\Here-s-219}{§~219.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, S. 264--265.

\QHead{\AtKey{\Here-q-220}}{\Go{\Here-s-220}{§~220.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, S. 265--266.

\QHead{\AtKey{\Here-q-221}\AtKey{\Here-q-222}}{\Go{\Here-s-221}{§§~221--222.}}

Hadamard \Go{\Here-b-Hadamard-6}{\textbf{6}}, S. 60--63.

\QHead{\AtKey{\Here-q-223}\AtKey{\Here-q-224}\AtKey{\Here-q-225}\AtKey{\Here-q-226}}{\Go{\Here-s-223}{§§~223--226.}}

Ich habe (\Go{\Here-b-Landau-34}{\textbf{34}}, S. 269--291) zuerst die Gültigkeit der Hadamardschen Mittelwertsformel über das absolute Konvergenzgebiet hinaus bewiesen; die vorliegenden Sätze, von Satz \Go{\Here-th-2307}{35} an, rühren jedoch von Herrn Schnee her und erweitern den durch mich festgestellten Bereich. Um die sukzessiven Schritte an einem typischen Beispiel deutlich zu machen, so ist im Falle $b_n = O(1)$ die Gültigkeit der Formel
\[\lim_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \left| \sum\limits_{n=1}^{\infty} \frac{b_n}{n^{\beta + ti}} \right|^2 dt = \sum\limits_{n=1}^{\infty} \frac{|b_n|^2}{n^{2\beta}}\]
durch Herrn Hadamard für $\beta > 1$ bewiesen, alsdann durch mich für $\beta > \frac{7 - \sqrt{17}}{4}$ und jetzt durch Herrn Schnee für $\beta > \frac{1}{2}$, also in dem größtmöglichen Gebiet, in welchem die Konvergenz der Reihe rechts gesichert ist. Die Sätze und Beweismethoden von Herrn Schnee entnehme ich dem mir freundlichst von ihm zur Verfügung gestellten Manuskript seiner demnächst erscheinenden Abhandlung: \emph{Über Mittelwertsformeln in der Theorie der Dirichlet'schen Reihen.} Übrigens wird dort, desgl. von mir a. a. O., die Untersuchung nur für den Spezialtypus $\lambda_n = \log n$ durchgeführt.

\QHead{\AtKey{\Here-q-227}}{\Go{\Here-s-227}{§~227.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, S. 294--297.

\QHead{\AtKey{\Here-q-228}}{\Go{\Here-s-228}{§~228.}}

Die Mittelwertsformeln für $\zeta(s)$ und $\zeta^{(\nu)}(s)$ sind zuerst von mir (\Go{\Here-b-Landau-34}{\textbf{34}}, S. 292--294) in Teilen des Divergenzbereiches bewiesen worden; \Pg{906}dies Gebiet wurde von Herrn Schnee in seinem zu \Go{\Here-s-223}{§§~223}--\Go{\Here-s-226}{226} genannten Manuskript im Sinne des Textes erweitert. Die benutzte Abschätzung der Zetafunktion verdankt man Herrn Mellin (\Go{\Here-b-Mellin-2}{\textbf{2}}, S. 47 bis 49).

\QHead{\AtKey{\Here-q-229}\AtKey{\Here-q-230}}{\Go{\Here-s-229}{§§~229--230.}}

Diese Sätze \Go{\Here-th-2404}{43}--\Go{\Here-th-2413}{45} stehen implizite bei Herrn Perron (\Go{\Here-b-Perron-1}{\textbf{1}}, S. 96 bis 98).

\QHead{\AtKey{\Here-q-231}}{\Go{\Here-s-231}{§~231.}}

In einem bestimmten Fall $(f(s) = \log \zeta(s))$, der aber der Allgemeinheit nichts nachgibt, hatte Riemann (\Go{\Here-b-Riemann-1}{\textbf{1}a}, S. 675--676; \Go{\Here-b-Riemann-1}{\textbf{1}b}, S. 140; \Go{\Here-b-Riemann-1}{\textbf{1}c}, S. 149; \Go{\Here-b-Riemann-2}{\textbf{2}a}, S. 12--13; \Go{\Here-b-Riemann-2}{\textbf{2}b}, S. 170--171) den Satz \Go{\Here-th-2422}{46} aus der sogenannten Fourierschen Integralformel
\[\frac{\pi}{2} \lim_{h = +0} (g(x + h) + g(x - h)) = \int\limits_{0}^{\infty} d\mu \int\limits_{-\infty}^{\infty} g(\beta) \cos \mu(\beta - x) d\beta\]
geschlossen. Das war kein Beweis; denn für die Gültigkeit der Fourierschen Formel waren noch keine hinreichenden Bedingungen festgestellt worden. Riemanns Begründung wurde erst 1883 dadurch streng, daß Herr C. Jordan (\emph{Cours d'Analyse}, 1. Aufl., Bd. 2, S. 224--226) solche hinreichenden Bedingungen aufstellte, welche den Riemannschen Fall umfassen. Ein direkter Beweis des Satzes \Go{\Here-th-2422}{46} ist dann von Herrn Phragmén (\Go{\Here-b-Phragmen-2}{\textbf{2}}, S. 741--744) angegeben worden.

\QHead{\AtKey{\Here-q-232}}{\Go{\Here-s-232}{§~232.}}

Hadamard \Go{\Here-b-Hadamard-9}{\textbf{9}}, S. 328--329.

\QHead{\AtKey{\Here-q-233}}{\Go{\Here-s-233}{§~233.}}

Perron \Go{\Here-b-Perron-1}{\textbf{1}}, 114--125. Für meine, durch das Vorangehende vorgebildeten Leser konnte ich den Perronschen Beweis des Hauptresultates (Satz \Go{\Here-th-2432}{48}) sehr zusammenziehen.

\QHead{\AtKey{\Here-q-234}}{\Go{\Here-s-234}{§~234.}}

Das erstgenannte Beispiel zum Beweise des Satzes ist von mir (nach einer brieflichen Mitteilung publiziert bei Herrn Perron \Go{\Here-b-Perron-1}{\textbf{1}}, S. 129), das zweitgenannte von Herrn Perron (\Go{\Here-b-Perron-1}{\textbf{1}}, S. 125--129).

\QHead{\AtKey{\Here-q-235}}{\Go{\Here-s-235}{§~235.}}

Die Fragestellung ist zuerst von mir mit Erfolg bearbeitet, und es hat zuerst ein Satz von mir in \Go{\Here-b-Landau-34}{\textbf{34}}, S. 252--253, in dieser Richtung einiges beantwortet.

\QHead{\Pg{907}\AtKey{\Here-q-236}}{\Go{\Here-s-236}{§~236.}}

Schnee \Go{\Here-b-Schnee-2}{\textbf{2}}.

\QHead{\AtKey{\Here-q-237}}{\Go{\Here-s-237}{§~237.}}

Erster Hilfssatz: Phragmén und Lindelöf, \emph{Sur une extension d'un principe classique de l'Analyse et sur quelques propriétés des fonctions monogènes dans le voisinage d'un point singulier}, Acta Mathematica, Bd. 31 (S. 381--406), S. 382; 1908. Zweiter Hilfssatz: Lindelöf \Go{\Here-b-Lindelof-5}{\textbf{5}}, S. 346--348.

\QHead{\AtKey{\Here-q-238}}{\Go{\Here-s-238}{§~238.}}

Satz \Go{\Here-th-2528}{54} im Falle $0 < k < 1$: Schnee \Go{\Here-b-Schnee-2}{\textbf{2}}; im Falle $k \geq 1$: Landau \Go{\Here-b-Landau-46}{\textbf{46}}, S. 124--130 und 149--150. Satz \Go{\Here-th-2540}{55}: Landau \Go{\Here-b-Landau-46}{\textbf{46}}, S. 130 bis 132 und 150. Satz \Go{\Here-th-2545}{56}: Mündliche Mitteilung von Herrn Bohr. Satz \Go{\Here-th-2548}{57}: Unmittelbare Folgerung aus den Sätzen \Go{\Here-th-2528}{54} und \Go{\Here-th-2540}{55}.

\QHead{\AtKey{\Here-q-239}}{\Go{\Here-s-239}{§~239.}}

Neu; die nach dem Beweise des Satzes \Go{\Here-th-2568}{60} angegebene direktere Begründung eines Spezialfalls verdanke ich einer mündlichen Mitteilung von Herrn Bohr.

\QHead{\AtKey{\Here-q-240}}{\Go{\Here-s-240}{§~240.}}

Einleitender Satz über $\zeta(s)$: Lindelöf \Go{\Here-b-Lindelof-5}{\textbf{5}}, S. 346--348. Weiteres: Reproduktion einer früheren Untersuchung von mir (\Go{\Here-b-Landau-34}{\textbf{34}}, S. 262--264) unter Benutzung des inzwischen entdeckten Satzes \Go{\Here-th-2528}{54} und jener Lindelöfschen Abschätzung.

\QHead{\AtKey{\Here-q-241}\AtKey{\Here-q-242}}{\Go{\Here-s-241}{§§~241--242.}}

Neu.

\QHead{\AtKey{\Here-q-243}}{\Go{\Here-s-243}{§~243.}}

Landau \Go{\Here-b-Landau-21}{\textbf{21}}, S. 536--537.

\QHead{\AtKey{\Here-q-244}}{\Go{\Here-s-244}{§~244.}}

Hadamard \Go{\Here-b-Hadamard-4}{\textbf{4}}, S. 202; die vorliegende Beweisanordnung schließt sich an Herrn Mertens (\Go{\Here-b-Mertens-9}{\textbf{9}}) an.

\setcounter{footnote}{0}\PaperStart{86}{Literaturverzeichnis}
\PartTitle{\Pg{908}}{Literaturverzeichnis.}

\AHead{Ajello, C.}

\BEntry{Ajello-1}{1.}{\emph{Sul numero dei numeri primi inferiori ad un dato limite.} Giornale di Matematiche, Bd. 34, S. 14--20; 1896.}

\AHead{Anonym.}

\BEntry{Anonym-1}{1.}{\emph{La distribution des nombres premiers.} Revue générale des Sciences pures et appliquées, Bd. 19, S. 85; 1908.}

\BEntry{Anonym-2}{2.}{\emph{La théorie des nombres premiers.} Revue générale des Sciences pures et appliquées, Bd. 19, S. 762; 1908.}

\AHead{Ascoli, G.}

\BEntry{Ascoli-1}{1.}{\emph{Sui numeri primi.} Periodico di Matematica per l'insegnamento secondario, Ser. 3, Bd. 2, S. 126--128; 1905.}

\AHead{Axer, A.}

\BEntry{Axer-1}{1.}{\emph{Zahlentheoretische Funktionen und deren asymptotische Werte im Gebiete der aus den dritten Einheitswurzeln gebildeten ganzen komplexen Zahlen.} Monatshefte für Mathematik und Physik, Bd. 15, S. 239--291; 1904.}

\AHead{Bachmann, P.}

\BEntry{Bachmann-1}{1.}{\emph{Zahlentheorie. Zweiter Theil. Die analytische Zahlentheorie.} Leipzig (Teubner); 1894.}

\BEntry{Bachmann-2}{2.}{\emph{Zahlentheorie. Vierter Theil. Die Arithmetik der quadratischen Formen. Erste Abtheilung.} Leipzig (Teubner); 1898.}

\BEntry{Bachmann-3}{3.}{Analytische Zahlentheorie. Encyklopädie der mathematischen Wissenschaften mit Einschluss ihrer Anwendungen, Bd. 1, S. 636--674; 1900 bis 1904.}

\BEntry{Bachmann-4}{4.}{\emph{Zahlentheorie. Fünfter Teil. Allgemeine Arithmetik der Zahlenkörper.} Leipzig (Teubner); 1905.}

\AHead{Bang, A. S.}

\BEntry{Bang-1}{1.}{Taltheoretiske Undersøgelser. Tidsskrift for Mathematik, Ser. 5, Bd. 4, S. 70--80 und 130--137; 1886.}

\BEntry{Bang-2}{2.}{\emph{Om Primtal af bestemte Former.} Nyt Tidsskrift for Mathematik, Bd. 2 B, S. 73--82; 1891.}

\AHead{\Pg{909}Baranowski, A.}

\BEntry{Baranowski-1}{1.}{\emph{Ueber die Formeln zur Berechnung der Anzahl der eine gegebene Grenze nicht übersteigenden Primzahlen.} Anzeiger der Akademie der Wissenschaften in Krakau, Jahrgang 1894, S. 280--281.}

\BEntry{Baranowski-2}{2.}{\emph{O wzorach służących do obliczenia liczby liczb pierwszych nie przekraczających danej granicy.} Rozprawy Akademii Umiejętności w Krakowie, wydział matematyczno-przyrodniczy, Ser. 2, Bd. 8, S. 192 bis 219; 1895.}

\AHead{Barnes, E. W.}

\BEntry{Barnes-1}{1.}{\emph{The theory of the Gamma function.} The Messenger of Mathematics, Ser. 2, Bd. 29, S. 64--128; 1899.}

\BEntry{Barnes-2}{2.}{\emph{The theory of the $G$-function.} The quarterly Journal of pure and applied Mathematics, Bd. 31, S. 264--314; 1900.}

\BEntry{Barnes-3}{3.}{\emph{The Genesis of the Double Gamma Functions.} Proceedings of The London Mathematical Society, Ser. 1, Bd. 31, S. 358--381; 1900.}

\BEntry{Barnes-4}{4.}{\emph{The Theory of the Double Gamma Function.} Philosophical Transactions of the Royal Society of London, Series A, Bd. 196, S. 265--387; 1901.}

\BEntry{Barnes-5}{5.}{\emph{A Memoir on Integral Functions.} Philosophical Transactions of the Royal Society of London, Series A, Bd. 199, S. 411--500; 1902.}

\BEntry{Barnes-6}{6.}{\emph{On the Classification of Integral Functions.} Transactions of the Cambridge Philosophical Society, Bd. 19, S. 322--355; 1904.}

\BEntry{Barnes-7}{7.}{\emph{On the Theory of the Multiple Gamma Function.} Transactions of the Cambridge Philosophical Society, Bd. 19, S. 374--425; 1904.}

\AHead{Bartl, E.}

\BEntry{Bartl-1}{1.}{\emph{Zur Theorie der Primzahlen.} Erster Jahres-Bericht des K. K. Real-Obergymnasiums zu Mies, S. 35--48; 1871.}

\AHead{Baudrimont, A.}

\BEntry{Baudrimont-1}{1.}{\emph{Démonstrations élémentaires relatives à la théorie des nombres premiers.} Mémoires de la Société des Sciences physiques et naturelles de Bordeaux, Ser. 1, Bd. 3, S. 419--444; 1864.}

\AHead{Bauer, M.}

\BEntry{Bauer-1}{1.}{\emph{Megjegyzés Dirichlet egyik tételére.} Mathematikai és Physikai Lapok, Bd. 4, S. 331--336; 1895.}

\BEntry{Bauer-2}{2.}{\emph{A számtani haladvány elméletéhez.} Mathematikai és Physikai Lapok, Bd. 11, S. 313--317; 1902.}

\BEntry{Bauer-3}{3.}{\emph{Zur Theorie der arithmetischen Progression.} [Übersetzung von \textbf{2.}] Archiv der Mathematik und Physik, Ser. 3, Bd. 5, S. 274--277; 1903.}

\BEntry{Bauer-4}{4.}{\emph{A számtani haladványról.} Mathematikai és Physikai Lapok, Bd. 14, S. 313--315; 1905.}

\BEntry{Bauer-5}{5.}{\emph{Über die arithmetische Reihe.} [Übersetzung von \textbf{4.}] Journal für die reine und angewandte Mathematik, Bd. 131, S. 265--267; 1906.}

\AHead{\Pg{910}Beaupain, J.}

\BEntry{Beaupain-1}{1.}{\emph{Sur une généralisation de la fonction $\zeta(s)$ de Riemann.} Académie Royale de Belgique. Classe des Sciences. Mémoires. Collection in 4\textsuperscript{0}, Ser. 2, Bd. 1, No. 5, 26 S.; 1907.}

\AHead{Berger, A.}

\BEntry{Berger-1}{1.}{\emph{Om primtalens förekomst i talserien.} Upsala (Edquist), 29 S.; 1875.}

\BEntry{Berger-2}{2.}{\emph{Sur quelques applications de la fonction gamma à la théorie des nombres.} Nova Acta Regiae Societatis Scientiarum Upsaliensis, Ser. 3, Bd. 11, No. 1, 87 S.; 1883.}

\BEntry{Berger-3}{3.}{\emph{Om rötternas antal till kongruenser af andra graden.} Öfversigt af Kongl. Vetenskaps-Akademiens Förhandlingar, Stockholm, Bd. 44, S. 127--151; 1887--1888.}

\BEntry{Berger-4}{4.}{\emph{Recherches sur les valeurs moyennes dans la théorie des nombres.} Nova Acta Regiae Societatis Scientiarum Upsaliensis, Ser. 3, Bd. 14, No. 2, 130 S.; 1891.}

\AHead{Bernstein, F.}

\BEntry{Bernstein-1}{1.}{\emph{Über unverzweigte Abelsche Körper (Klassenkörper) in einem imaginären Grundbereich.} Jahresbericht der Deutschen Mathematiker-Vereinigung, Bd. 13, S. 116--119; 1904.}

\AHead{Berton, V.-I.}

\BEntry{Berton-1}{1.}{\emph{Sur la détermination de limites entre lesquelles se trouve un nombre premier d'une forme donnée. Solution élémentaire dans un cas particulier.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 74, S. 1390--1393; 1872.}

\AHead{Berwi, N. W.}

\BEntry{Berwi-1}{1.}{\emph{Die Auflösung einiger allgemeinen Fragen der Theorie der zahlentheoretischen Integrale.} Mathematische Sammlung, herausgegeben von der Mathematischen Gesellschaft in Moskau, Bd. 18, S. 519 bis 585; 1896. [Russisch.]}

\BEntry{Berwi-2}{2.}{\emph{Kurzer Abriss des gegenwärtigen Standes der Theorie der zahlentheoretischen Funktionen.} Mathematische Sammlung, herausgegeben von der Mathematischen Gesellschaft in Moskau, Bd. 19, S. 182 bis 196; 1896. [Russisch.]}

\BEntry{Berwi-3}{3.}{\emph{Einige zahlentheoretische Anwendungen der Analysis des Unendlichkleinen und analytische Anwendungen der Zahlentheorie. Funktionen mit singulären Linien.} Arbeiten der physikalischen Sektion der Kaiserlichen Gesellschaft der Freunde der Naturkunde, Anthropologie und Ethnographie an der Kaiserlichen Universität zu Moskau, Bd. 8, Heft 1, S. 1--28; 1896. [Russisch.]}

\AHead{\Pg{911}Bessel, F. W.}

\BEntry{Bessel-1}{1.}{Siehe unter Olbers.}

\BEntry{Bessel-2}{2.}{Siehe unter Gauss.}

\AHead{Birkhoff, G. D. und Vandiver, H. S.}

\BEntry{Birkhoff-1}{1.}{\emph{On the Integral Divisors of $a^n-b^n$}. Annals of Mathematics, Ser. 2, Bd. 5, S. 173--180; 1903--1904.}

\AHead{Bohr, H.}

\BEntry{Bohr-1}{1.}{\emph{Sur la série de Dirichlet}. Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. 148, S. 75--80; 1909.}

\BEntry{Bohr-2}{2.}{\emph{Ueber die Summabilität Dirichletscher Reihen}. Nachrichten der Königlichen Gesellschaft der Wissenschaften zu Göttingen, mathematisch-physikalische Klasse, Jahrgang 1909, S. 247--262.}

\AHead{Boije af Gennäs, C. O.}

\BEntry{BoijeafGennas-1}{1.}{\emph{Trouver un nombre premier plus grand qu’un nombre premier donné}. Öfversigt af Kongl. Svenska Vetenskaps-Akademiens Förhandlingar, Stockholm, Bd. 50, S. 469--471; 1893--1894.}

\AHead{Bonnet, O.}

\BEntry{Bonnet-1}{1.}{\emph{Note sur la convergence et la divergence des séries}. Journal de Mathématiques pures et appliquées, Ser. 1, Bd. 8, S. 73--109; 1843.}

\AHead{Bonse, H.}

\BEntry{Bonse-1}{1.}{\emph{Über eine bekannte Eigenschaft der Zahl 30 und ihre Verallgemeinerung}. Archiv der Mathematik und Physik, Ser. 3, Bd. 12, S. 292--295; 1907.}

\AHead{Borel, É.}

\BEntry{Borel-1}{1.}{\emph{Sur les zéros des fonctions entières}. Acta Mathematica, Bd. 20, S. 357--396; 1897.}

\BEntry{Borel-2}{2.}{\emph{Leçons sur les fonctions entières}. Paris (Gauthier-Villars); 1900.}

\AHead{Bourguet, L.}

\BEntry{Bourguet-1}{1.}{\emph{Sur la fonction $\zeta(s)$ de Riemann}. Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. 101, S. 304--307; 1885.}

\AHead{Braun, J.}

\BEntry{Braun-1}{1.}{\emph{Das Fortschreitungsgesetz der Primzahlen durch eine transcendente Gleichung exakt dargestellt}. Wissenschaftliche Beilage zu dem Jahresbericht des Königlichen Friedrich-Wilhelms-Gymnasiums zu Trier, 90 S.; 1899.}

\AHead{\Pg{912}Bresslau, H.}

\BEntry{Bresslau-1}{1.}{\emph{Dirichlets Satz von der arithmetischen Reihe für den Körper der dritten Einheitswurzeln}. Inauguraldissertation, 52 S. Strassburg; 1907.}

\AHead{Brocard, H.}

\BEntry{Brocard-1}{1.}{\emph{Sur la fréquence et la totalité des nombres premiers}. Nouvelle Correspondance mathématique, Bd. 5, S. 1--7, 33--39, 65--71, 113 bis 117, 263--269, 370--373, 437--438 und Bd. 6, S. 255--263, 481--488, 529--542; 1879 und 1880.}

\AHead{Bugaïeff, N. W.}

\BEntry{Bugaieff-1}{1.}{\emph{Résolution d’une question numérique}. Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. 74, S. 449 bis 450; 1872.}

\BEntry{Bugaieff-2}{2.}{\emph{Die Lehre von den zahlentheoretischen Derivierten}. Mathematische Sammlung, herausgegeben von der Mathematischen Gesellschaft in Moskau, Bd. 5, Teil 1, S. 1--63 und Bd. 6, Teil 1, S. 133--180, 199 bis 254, 309--360; 1870 und 1872--1873. [Russisch.]}

\BEntry{Bugaieff-3}{3.}{\emph{Problèmes sur quelques fonctions numériques}. Nouvelles Annales de Mathématiques, Ser. 2, Bd. 13, S. 381--383; 1874.}

\BEntry{Bugaieff-4}{4.}{\emph{Théorie des dérivées numériques. (Analyse faite par l’auteur.)} Bulletin des Sciences mathématiques et astronomiques, Ser. 1, Bd. 10, S. 13--32; 1876.}

\BEntry{Bugaieff-5}{5.}{\emph{Die Eigenschaften eines Zahlenintegrals nach den Divisoren und seine verschiedenen Anwendungen. Die logarithmischen Zahlenfunktionen}. Mathematische Sammlung, herausgegeben von der Mathematischen Gesellschaft in Moskau, Bd. 13, S. 757--777; 1888. [Russisch.]}

\BEntry{Bugaieff-6}{6.}{\emph{Sur une intégrale numérique suivant les diviseurs}. Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. 106, S. 652--653; 1888.}

\AHead{Burhenne, G. H.}

\BEntry{Burhenne-1}{1.}{\emph{Ueber das Gesetz der Primzahlen}. Archiv der Mathematik und Physik, Ser. 1, Bd. 19, S. 442--449; 1852.}

\AHead{Cahen, E.}

\BEntry{Cahen-1}{1.}{\emph{Sur la somme des logarithmes des nombres premiers qui ne dépassent pas $x$}. Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. 116, S. 85--88; 1893.}

\BEntry{Cahen-2}{2.}{\emph{Sur un théorème de M. Stieljes} (sic!). Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. 116, S. 490; 1893.}

\BEntry{Cahen-3}{3.}{\emph{Sur la fonction $\zeta(s)$ de Riemann et sur des fonctions analogues}. a) Annales scientifiques de l’École \Example{93}Normale supérieure, Ser. 3, Bd. 11, S. 75--164; 1894. b) Thèse, 93 S. Paris; 1894.}

\BEntry{Cahen-4}{\Pg{913}4.}{\emph{Sur une généralisation de la formule qui donne la constante d’Euler}. Bulletin de la Société mathématique de France, Bd. 22, S. 227 bis 229; 1894.}

\BEntry{Cahen-5}{5.}{\emph{Région de convergence d’une fonction}. [Antwort auf Frage 830 von Franel.] L’Intermédiaire des Mathématiciens, Bd. 4, S. 82--83; 1897.}

\BEntry{Cahen-6}{6.}{\emph{Éléments de la théorie des nombres}. Paris (Gauthier-Villars); 1900.}

\AHead{Cantor, G.}

\BEntry{Cantor-1}{1.}{\emph{Zur Theorie der zahlentheoretischen Functionen}. a) Nachrichten von der Königlichen Gesellschaft der Wissenschaften und der Georg-Augusts-Universität zu Göttingen, Jahrgang 1880, S. 161--169. b) Mathematische Annalen, Bd. 16, S. 583--588; 1880.}

\AHead{Catalan, E.}

\BEntry{Catalan-1}{1.}{\emph{Sur la théorie des nombres}. Mémoires de la Société royale des Sciences de Liège. a) Ser. 2, Bd. 2 (\emph{Mélanges mathématiques}), S. 133 bis 149; 1867. b) Ser. 2, Bd. 12, No. 2 (\emph{Mélanges mathématiques}, 407 S.), S. 119--134; 1885.}

\BEntry{Catalan-2}{2.}{\emph{Notes du Rédacteur}. Nouvelle Correspondance mathématique, Bd. 4, S. 308--313; 1878.}

\BEntry{Catalan-3}{3.}{\emph{Problèmes et théorèmes d’Arithmétique}. a) Journal de Mathématiques élémentaires, Ser. 2, Bd. 6, S. 175--182; 1882. b) Mémoires de la Société royale des Sciences de Liège. $\alpha$) Ser. 2, Bd. 10, No. 1, 12 S.; 1883. $\beta$) Ser. 2, Bd. 12, No. 2 (\emph{Mélanges mathématiques}, 407 S.), S. 343--352; 1885.}

\BEntry{Catalan-4}{4.}{\emph{Relations entre deux théorèmes empiriques}. Mémoires de la Société royale des Sciences de Liège, Bd. 15, No. 1 (\emph{Mélanges mathématiques}, 275 S.), S. 30--31; 1888.}

\BEntry{Catalan-5}{5.}{\emph{Sur le postulatum de Bertrand}. Mémoires de la Société royale des Sciences de Liège, Ser. 2, Bd. 15, No. 1 (\emph{Mélanges mathématiques}, 275 S.), S. 108--111; 1888.}

\AHead{Cesàro, E.}

\BEntry{Cesaro-1}{1.}{\emph{Sur diverses questions d’arithmétique. Premier mémoire}. Mémoires de la Société royale des Sciences de Liège, Ser. 2, Bd. 10, No. 6, 355 S.; 1883.}

\BEntry{Cesaro-2}{2.}{\emph{Généralisation de l’identité de MM. Tchébychew et de Polignac}. Nouvelles Annales de Mathématiques, Ser. 3, Bd. 4, S. 418--422; 1885.}

\BEntry{Cesaro-3}{3.}{\emph{Étude moyenne du plus grand commun diviseur de deux nombres}. a) Annali di Matematica pura ed applicata, Ser. 2, Bd. 13, S. 235--250; 1885. b) Excursions arithmétiques à l’infini [Sammlung von 9 in jenem Bande der Annali erschienenen Abhandlungen, Paris, Hermann], S. 1--16; 1885.}

\BEntry{Cesaro-4}{\Pg{914}4.}{\emph{Le plus grand diviseur carré}. a) Annali di Matematica pura ed applicata, Ser. 2, Bd. 13, S. 251--268; 1885. b) Excursions arithmétiques à l’infini, S. 17--34; 1885.}

\BEntry{Cesaro-5}{5.}{\emph{Sur le rôle arithmétique de $\sin\frac{\pi x}{2}$}. a) Annali di Matematica pura ed applicata, Ser. 2, Bd. 13, S. 315--322; 1885. b) Excursions arithmétiques à l’infini, S. 81--88; 1885.}

\BEntry{Cesaro-6}{6.}{\emph{Sur l’inversion de certaines séries}. a) Annali di Matematica pura ed applicata, Ser. 2, Bd. 13, S. 339--351; 1885. b) Excursions arithmétiques à l’infini, S. 105--117; 1885.}

\BEntry{Cesaro-7}{7.}{\emph{Sull’ uso dell’ integrazione in alcune questioni d’aritmetica}. Rendiconti del Circolo Matematico di Palermo, Bd. 1, S. 293--298; 1887.}

\BEntry{Cesaro-8}{8.}{\emph{Medie ed assintotiche expressioni, in aritmetica\Sic{54}}. Giornale di Matematiche, Bd. 25, S. 1--13; 1887.}

\BEntry{Cesaro-9}{9.}{\emph{Sur une fonction arithmétique}. Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. 106, S. 1340--1343; 1888.}

\BEntry{Cesaro-10}{10.}{\emph{Nuova contribuzione ai principii fondamentali dell’ aritmetica assintotica}. Atti della Reale Accademia delle Scienze Fisiche e Matematiche, Napoli, Ser. 2, Bd. 6, No. 11, 23 S.; 1894.}

\BEntry{Cesaro-11}{11.}{\emph{Sur une formule empirique de M. Pervouchine}. Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. 119, S. 848--849; 1894.}

\BEntry{Cesaro-12}{12.}{\emph{Sulla distribuzione dei numeri primi}. Rendiconto dell’ Accademia delle Scienze Fisiche e Matematiche, Napoli, Ser. 3, Bd. 2, S. 297--304; 1896.}

\BEntry{Cesaro-13}{13.}{\emph{Remarques utiles dans les calculs de limites}. Mathesis, Ser. 2, Bd. 7, S. 177--183; 1897.}

\BEntry{Cesaro-14}{14.}{\emph{Fréquence des nombres premiers}. [Antwort auf Frage 1814 von Majol.] L’Intermédiaire des Mathématiciens, Bd. 7, S. 386--387; 1900.}

\AHead{Christie, R. W. D.}

\BEntry{Christie-1}{1.}{\emph{Sieve for Primes}. Nature, Bd. 56, S. 10--11; 1897.}

\AHead{Cipolla, M.}

\BEntry{Cipolla-1}{1.}{\emph{La determinazione assintotica dell’ $\mathrm{n}$\textsuperscript{imo} numero primo}. Rendiconto dell’ Accademia delle Scienze Fisiche e Matematiche, Napoli, Ser. 3, Bd. 8, S. 132--166; 1902.}

\BEntry{Cipolla-2}{2.}{\emph{Su di una classe di polinomi}. Periodico di Matematica per insegnamento secondario, Ser. 3, Bd. 1, S. 24--33; 1904.}

\BEntry{Cipolla-3}{3.}{\emph{Estensione delle formole di Meissel-Rogel e di Torelli sulla totalità dei numeri primi che non superano un numero assegnato}. Annali di Matematica pura ed applicata, Ser. 3, Bd. 11, S. 253--267; 1905.}

\BEntry{Cipolla-4}{4.}{\emph{Specimen de calculo arithmetico-integrale. Parte I. Operationes fundamentale}. Revista de mathematica, Bd. 9, 29 S.; 1909.}

\AHead{\Pg{915}Comessatti, A.}

\BEntry{Comessatti-1}{1.}{\emph{Una dimostrazione della formola di Meissel}. Periodico di Matematica per l’insegnamento secondario, Ser. 3, Bd. 3, S. 183--186; 1906.}

\AHead{Couturier, C.}

\BEntry{Couturier-1}{1.}{\emph{Question 641}. L’Intermédiaire des Mathématiciens, Bd. 2, S. 314--315; 1895.}

\AHead{Curtze, M.}

\BEntry{Curtze-1}{1.}{\emph{Notes diverses sur la série de Lambert et la loi des nombres premiers}. Annali di Matematica pura ed applicata, Ser. 2, Bd. 1, S. 285 bis 292; 1867--1868.}

\AHead{Czajkowski, K.}

\BEntry{Czajkowski-1}{1.}{\emph{O mnogości liczb prostych}. Sprawozdanie Dyrekcyi c. k. Gimnazyum w Buczaczu za rok szkolny 1901, S. 1--35.}

\BEntry{Czajkowski-2}{2.}{\emph{O mnogości liczb prostych}. Sprawozdanie Dyrekcyi c. k. Gimnazyum w Przemyślu za rok szkolny 1904, S. 1--21.}

\AHead{Dedekind, R.}

\BEntry{Dedekind-1}{1.}{\emph{Abriss einer Theorie der höhern Congruenzen in Bezug auf einen reellen Primzahl-Modulus}. Journal für die reine und angewandte Mathematik, Bd. 54, S. 1--26; 1857.}

\AHead{Desboves, A.}

\BEntry{Desboves-1}{1.}{\emph{Sur un théorème de Legendre et son application à la recherche de limites qui comprennent entre elles des nombres premiers}. Nouvelles Annales de Mathématiques, Ser. 1, Bd. 14, S. 281--295; 1855.}

\AHead{Dickson, L. E.}

\BEntry{Dickson-1}{1.}{\emph{A new extension of Dirichlet’s theorem on prime numbers}. The Messenger of Mathematics, Ser. 2, Bd. 33, S. 155--161; 1904.}

\AHead{Dirichlet, G. Lejeune.}

\BEntry{Dirichlet-1}{1.}{a) \emph{Über den Satz: dass jede arithmetische Progression, deren erstes Glied und Differenz keinen gemeinschaftlichen Factor haben, unendlich viel Primzahlen enthält}. Bericht über die zur Bekanntmachung geeigneten Verhandlungen der Königlich Preussischen Akademie der Wissenschaften zu Berlin, Jahrgang 1837, S. 108--110. b) \emph{Beweis eines Satzes über die arithmetische Progression}. Werke, Bd. 1, S. 307--312; 1889.}

\BEntry{Dirichlet-2}{2.}{\emph{Beweis des Satzes, dass jede unbegrenzte arithmetische Progression, deren erstes Glied und Differenz ganze Zahlen ohne gemeinschaftlichen Factor sind, unendlich viele Primzahlen} \Pg{916}\emph{enthält}. a) Abhandlungen der Königlichen Akademie der Wissenschaften zu Berlin, Jahrgang 1837, mathematische Abhandlungen, S. 45--71; 1839. b) Werke, Bd. 1, S. 313--342; 1889.}

\BEntry{Dirichlet-3}{3.}{\emph{Sur l’usage des séries infinies dans la théorie des nombres}. a) Journal für die reine und angewandte Mathematik, Bd. 18, S. 259 bis 274; 1838. b) Werke, Bd. 1, S. 357--374; 1889.}

\BEntry{Dirichlet-4}{4.}{\emph{Démonstration de cette proposition: Toute progression arithmétique dont le premier terme et la raison sont des entiers sans diviseur commun, contient une infinité de nombres premiers}. [Übersetzung von \textbf{2}, verfasst von O. Terquem.] Journal de Mathématiques pures et appliquées, Ser. 1, Bd. 4, S. 393--422; 1839.}

\BEntry{Dirichlet-5}{5.}{\emph{Recherches sur diverses applications de l’Analyse infinitésimale à la Théorie des Nombres}. a) Journal für die reine und angewandte Mathematik, Bd. 19, S. 324--369 und Bd. 21, S. 1--12, 134 bis 155; 1839 und 1840. b) Werke, Bd. 1, S. 411--496; 1889.}

\BEntry{Dirichlet-6}{6.}{a) \emph{Über eine Eigenschaft der quadratischen Formen}. Bericht über die zur Bekanntmachung geeigneten Verhandlungen der Königlich Preussischen Akademie der Wissenschaften zu Berlin, Jahrgang 1840, S. 49--52. b) \emph{Auszug aus einer der Akademie der Wissenschaften zu Berlin am 5\textsuperscript{ten} März 1840 vorgelesenen Abhandlung}. Journal für die reine und angewandte Mathematik, Bd. 21, S. 98--100; 1840. c) \emph{Über eine Eigenschaft der quadratischen Formen}. Werke, Bd. 1, S. 497--502; 1889.}

\BEntry{Dirichlet-7}{7.}{a) \emph{Extrait d’une lettre de M. Lejeune-Dirichlet à M. Liouville}. Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. 10, S. 285--288; 1840. b) \emph{Extrait d’une lettre de M. Lejeune-Dirichlet à M. Liouville}. Journal de Mathématiques pures et appliquées, Ser. 1, Bd. 5, S. 72--74; 1840. c) \emph{Sur la théorie des nombres}. Werke, Bd. 1, S. 619--623; 1889.}

\BEntry{Dirichlet-8}{8.}{\emph{Untersuchungen über die Theorie der complexen Zahlen}. a) Bericht über die zur Bekanntmachung geeigneten Verhandlungen der Königlich Preussischen Akademie der Wissenschaften zu Berlin, Jahrgang 1841, S. 190--194. b) Journal für die reine und angewandte Mathematik, Bd. 22, S. 375--378; 1841. c) Werke, Bd. 1, S. 503--508; 1889.}

\BEntry{Dirichlet-9}{9.}{\emph{Untersuchungen über die Theorie der complexen Zahlen}. a) Abhandlungen der Königlichen Akademie der Wissenschaften zu Berlin, Jahrgang 1841, mathematische Abhandlungen, S. 141--161; 1843. b) Werke, Bd. 1, S. 509--532; 1889.}

\BEntry{Dirichlet-10}{10.}{\emph{Recherches sur les formes quadratiques à coëfficients et à indéterminées complexes}. a) Journal für die reine und angewandte Mathematik, Bd. 24, S. 291--371; 1842. b) Werke, Bd. 1, S. 533--618; 1889.}

\BEntry{Dirichlet-11}{11.}{\emph{Recherches sur la théorie des nombres complexes}. [Übersetzung von \textbf{9}, verfasst von H. Faye.] Journal de Mathématiques pures et appliquées, Ser. 1, Bd. 9, S. 245--269; 1844.}

\BEntry{Dirichlet-12}{\Pg{917}12.}{\emph{Über die Bestimmung der mittleren Werthe in der Zahlentheorie}. a) Abhandlungen der Königlichen Akademie der Wissenschaften zu Berlin, Jahrgang 1849, mathematische Abhandlungen, S. 69 bis 83; 1851. b) Werke, Bd. 2, S. 49--66; 1897.}

\BEntry{Dirichlet-13}{13.}{\emph{Über die Zerlegbarkeit der Zahlen in drei Quadrate}. a) Journal für die reine und angewandte Mathematik, Bd. 40, S. 228--232; 1850. b) Werke, Bd. 2, S. 89--96; 1897.}

\BEntry{Dirichlet-14}{14.}{\emph{Sur un théorème relatif aux séries}. a) Journal de Mathématiques pures et appliquées, Ser. 2, Bd. 1, S. 80--81; 1856. b) Journal für die reine und angewandte Mathematik, Bd. 53, S. 130--132; 1857. c) Werke, Bd. 2, S. 195--200; 1897.}

\BEntry{Dirichlet-15}{15.}{\emph{Sur la détermination des valeurs moyennes dans la théorie des nombres}. [Übersetzung von \textbf{12}, verfasst von J. Houël.] Journal de Mathématiques pures et appliquées, Ser. 2, Bd. 1, S. 353--370; 1856.}

\BEntry{Dirichlet-16}{16.}{\emph{Sur la possibilité de la décomposition des nombres en trois carrés}. [Übersetzung von \textbf{13}, verfasst von J. Houël.] Journal de Mathématiques pures et appliquées, Ser. 2, Bd. 4, S. 233--240; 1859.}

\BEntry{Dirichlet-17}{17.}{\emph{Vorlesungen über Zahlentheorie}. Herausgegeben und mit Zusätzen versehen von R. Dedekind. Braunschweig (Vieweg). a) 1. Aufl.; 1863. b) 2. Aufl.; 1871. c) 3. Aufl.; 1879. d) 4. Aufl.; 1894.}

\BEntry{Dirichlet-18}{18.}{\emph{Lezioni sulla Teoria dei Numeri}. [Übersetzung von \textbf{17} c), verfasst von A. Faifofer.] Venedig (Tipografia Emiliana); 1881.}

\BEntry{Dirichlet-19}{19.}{\emph{Untersuchungen über verschiedene Anwendungen der Infinitesimalanalysis auf die Zahlentheorie}. [Übersetzung von \textbf{5}, verfasst von R. Haussner.] Leipzig (Engelmann), Ostwald’s Klassiker der exakten Wissenschaften, Nr. 91; 1897.}

\AHead{Dormoy, E.}

\BEntry{Dormoy-1}{1.}{\emph{Formule générale des nombres premiers et théorie des objectifs}. Paris (Dunod), 28 S.; 1865.}

\BEntry{Dormoy-2}{2.}{\emph{Formule générale des nombres premiers}. Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. 63, S. 178 bis 181; 1866.}

\AHead{Drach, S. M.}

\BEntry{Drach-1}{1.}{\emph{On the Empirical Law in the Enumeration of Prime Numbers}. The London, Edinburgh, and Dublin Philosophical Magazine and Journal of Science, Ser. 3, Bd. 24, S. 192--193; 1844.}

\AHead{Dupré, A.}

\BEntry{Dupre-1}{1.}{\emph{Examen d’une proposition de Legendre relative à la théorie des nombres, ouvrage placé en première ligne par l’académie des sciences dans le concours pour le grand prix de mathématiques en 1858, suivi d’un mémoire sur la résolution des équations numériques}. Paris (Mallet-Bachelier), 132 S.; 1859.}

\AHead{\Pg{918}Epstein, P.}

\BEntry{Epstein-1}{1.}{\emph{Zur Theorie allgemeiner Zetafunctionen}. Mathematische Annalen, Bd. 56, S. 615--644; 1903.}

\BEntry{Epstein-2}{2.}{\emph{Zur Theorie allgemeiner Zetafunktionen}. II. Mathematische Annalen, Bd. 63, S. 205--216; 1907.}

\AHead{Estienne, J.-E.}

\BEntry{Estienne-1}{1.}{\emph{Note relative au nombre des nombres premiers inférieurs à une limite donnée}. Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. 114, S. 987; 1892.}

\AHead{Euklid.}

\BEntry{Euklid-1}{1.}{Elementa, Bd. 2. Opera omnia [übersetzt und herausgegeben von J. L. Heiberg und H. Menge], Bd. 2. Leipzig (Teubner); 1884.}

\AHead{Euler, L.}

\BEntry{Euler-1}{1.}{\emph{Variae observationes circa series infinitas}. Commentationes Academiae Scientiarum Imperialis Petropolitanae, Bd. 9 (Jahrgang 1737), S. 160--188; 1744.}

\BEntry{Euler-2}{2.}{\emph{Introductio in analysin infinitorum}, Bd. 1. Lausanne (Bousquet); 1748.}

\BEntry{Euler-3}{3.}{\emph{Remarques sur un beau rapport entre les séries des puissances tant directes que réciproques} (lu en 1749). Histoire de l’Académie Royale des Sciences et Belles-Lettres, Bd. 17 (Jahrgang 1761), S. 83--106. Berlin; 1768.}

\BEntry{Euler-4}{4.}{\emph{De summa seriei ex numeris primis formatae} $\frac{1}{3}-\frac{1}{5}+\frac{1}{7}+\frac{1}{11}-\frac{1}{13}-\frac{1}{17}+\frac{1}{19}+\frac{1}{23}-\frac{1}{29}+\frac{1}{31}-$ \emph{etc. ubi numeri primi formae} $4n-1$ \emph{habent signum positivum, formae autem} $4n+1$ \emph{signum negativum}. a) Opuscula analytica, Bd. 2, S. 240--256. St. Petersburg; 1785. b) Commentationes arithmeticae collectae, Bd. 2, S. 116 bis 126. St. Petersburg; 1849.}

\BEntry{Euler-5}{5.}{\emph{Continuatio Fragmentorum ex Adversariis mathematicis depromtorum}. Opera postuma mathematica et physica, Bd. 1, S. 487 bis 518. St. Petersburg; 1862.}

\AHead{Fanta, E.}

\BEntry{Fanta-1}{1.}{\emph{Beweis, dass jede lineare Function, deren Coefficienten dem cubischen Kreistheilungskörper entnommene ganze theilerfremde Zahlen sind, unendlich viele Primzahlen dieses Körpers darstellt}. Monatshefte für Mathematik und Physik, Bd. 12, S. 1 bis 44; 1901.}

\BEntry{Fanta-2}{2.}{\emph{Über die Vertheilung der Primzahlen}. Monatshefte für Mathematik und Physik, Bd. 12, S. 299--313; 1901.}

\AHead{\Pg{919}Fatou, P.}

\BEntry{Fatou-1}{1.}{\emph{Sur les séries entières à coefficients entiers}. Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 138, S. 342--344; 1904.}

\AHead{Foussereau, G.}

\BEntry{Foussereau-1}{1.}{\emph{Sur la fréquence des nombres premiers}. Annales scientifiques de l'École Normale supérieure, Ser. 3, Bd. 9, S. 31--34; 1892.}

\AHead{Franel, J.}

\BEntry{Franel-1}{1.}{\emph{Réponse à la question 245}. L'Intermédiaire des Mathématiciens, Bd. 2, S. 153--154; 1895.}

\BEntry{Franel-2}{2.}{\emph{Question 830}. L'Intermédiaire des Mathématiciens, Bd. 3, S. 103; 1896.}

\BEntry{Franel-3}{3.}{\emph{Question 858}. L'Intermédiaire des Mathématiciens. a) Bd. 3, S. 152; 1896. b) Bd. 13, S. 81--82; 1906.}

\BEntry{Franel-4}{4.}{\emph{Sur la fonction} $\xi(t)$ \emph{de Riemann et son application à l'arithmétique}. Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich, Bd. 41, Teil 2, S. 7--19; 1896.}

\BEntry{Franel-5}{5.}{\emph{Sur une formule utile dans la détermination de certaines valeurs asymptotiques}. Mathematische Annalen, Bd. 51, S. 369 bis 387; 1899.}

\BEntry{Franel-6}{6.}{\emph{Sur la théorie des séries}. Mathematische Annalen, Bd. 52, S. 529 bis 549; 1899.}

\AHead{Frobenius, G.}

\BEntry{Frobenius-1}{1.}{\emph{Über Beziehungen zwischen den Primidealen eines algebraischen Körpers und den Substitutionen seiner Gruppe}. a) Sitzungsberichte der Königlich Preussischen Akademie der Wissenschaften zu Berlin, Jahrgang 1896, S. 689--703. b) Mathematische und naturwissenschaftliche Mittheilungen aus den Sitzungsberichten der Königlich Preussischen Akademie der Wissenschaften zu Berlin, Jahrgang 1896, S. 275--289.}

\AHead{Furlan, V.}

\BEntry{Furlan-1}{1.}{\emph{Über das Mertens'sche Postulat} $|\sigma(n)| \leq \sqrt{n}$. Monatshefte für Mathematik und Physik, Bd. 18, S. 235--240; 1907.}

\AHead{Furtwängler, Ph.}

\BEntry{Furtwangler-1}{1.}{\emph{Allgemeiner Existenzbeweis für den Klassenkörper eines beliebigen algebraischen Zahlkörpers}. Mathematische Annalen, Bd. 63, S. 1--37; 1907.}

\AHead{Gauss, C. F.}

\BEntry{Gauss-1}{1.}{a) \emph{Gauss an Encke}. Werke, Bd. 2, 1. Aufl., S. 444--447. Göttingen; 1863. b) \emph{Gauss an Enke} (sic!). Werke, Bd. 2, 2. Aufl., S. 444--447. Göttingen; 1876.}

\BEntry{Gauss-2}{2.}{\emph{Briefwechsel zwischen Gauss und Bessel}. Leipzig (Engelmann); 1880.}

\AHead{\Pg{920}Gazzaniga, P.}

\BEntry{Gazzaniga-1}{1.}{\emph{Gli elementi della teoria dei numeri}. Verona-Padova (Drucker); 1903.}

\AHead{Gegenbauer, L.}

\BEntry{Gegenbauer-1}{1.}{\emph{Über einige zahlentheoretische Functionen}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 89, Abth. 2, S. 37--79; 1884.}

\BEntry{Gegenbauer-2}{2.}{Zahlentheoretische Relationen. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 89, Abth. 2, S. 841--850; 1884.}

\BEntry{Gegenbauer-3}{3.}{\emph{Über die Divisoren der ganzen Zahlen}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 91, Abth. 2, S. 600--621; 1885.}

\BEntry{Gegenbauer-4}{4.}{\emph{Über die ganzen complexen Zahlen von der Form} $a+bi$. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 91, Abth. 2, S. 1047--1058; 1885.}

\BEntry{Gegenbauer-5}{5.}{Arithmetische Theoreme. Denkschriften der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 49, Abth. 1, S. 1--36 und Abth. 2, S. 105--120; 1885.}

\BEntry{Gegenbauer-6}{6.}{\emph{Asymptotische Gesetze der Zahlentheorie}. Denkschriften der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 49, Abth. 1, S. 37--80; 1885.}

\BEntry{Gegenbauer-7}{7.}{\emph{Zur Theorie der aus den vierten Einheitswurzeln gebildeten complexen Zahlen}. Denkschriften der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 50, Abth. 1, S. 153--184; 1885.}

\BEntry{Gegenbauer-8}{8.}{Über Primzahlen. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 94, Abth. 2, S. 903--910; 1887.}

\BEntry{Gegenbauer-9}{9.}{\emph{Über die Anzahl der Primzahlen}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 95, Abth. 2, S. 94--96; 1887.}

\BEntry{Gegenbauer-10}{10.}{\emph{Note über die Anzahl der Primzahlen}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 97, Abth. 2 a, S. 374--377; 1889.}

\BEntry{Gegenbauer-11}{11.}{Zahlentheoretische Notiz. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 97, Abth. 2 a, S. 420--426; 1889.}

\BEntry{Gegenbauer-12}{12.}{\emph{Wahrscheinlichkeiten im Gebiete der aus den vierten Einheitswurzeln gebildeten complexen Zahlen}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 98, Abth. 2 a, S. 635--646; 1890.}

\BEntry{Gegenbauer-13}{\Pg{921}13.}{\emph{Über complexe Primzahlen}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 98, Abth. 2 a, S. 1036--1091; 1890.}

\BEntry{Gegenbauer-14}{14.}{Zahlentheoretische Sätze. Denkschriften der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 57, S. 497--530; 1890.}

\BEntry{Gegenbauer-15}{15.}{\emph{Einige arithmetische Sätze}. Monatshefte für Mathematik und Physik, Bd. 1, S. 39--46; 1890.}

\BEntry{Gegenbauer-16}{16.}{\emph{Über arithmetische Progressionen, in denen Anfangsglied und Differenz theilerfremd sind}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 100, Abth. 2 a, S. 1018--1053; 1891.}

\BEntry{Gegenbauer-17}{17.}{Arithmetische Relationen. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 100, Abth. 2 a, S. 1054--1071; 1891.}

\BEntry{Gegenbauer-18}{18.}{\emph{Über die aus den vierten Einheitswurzeln gebildeten primären ganzen complexen Zahlen}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 101, Abth. 2 a, S. 984--1012; 1892.}

\BEntry{Gegenbauer-19}{19.}{\emph{Über den grössten gemeinsamen Theiler}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 101, Abth. 2 a, S. 1143--1221; 1892.}

\BEntry{Gegenbauer-20}{20.}{\emph{Über eine Relation des Herrn Nasimof}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 102, Abth. 2 a, S. 1265--1294; 1892.}

\BEntry{Gegenbauer-21}{21.}{\emph{Über die Tchebychef-de Polygnac'sche} (sic!) Identität. Monatshefte für Mathematik und Physik, Bd. 3, S. 319--335; 1892.}

\BEntry{Gegenbauer-22}{22.}{Arithmetische Untersuchungen. Denkschriften der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 60, S. 25--62; 1893.}

\BEntry{Gegenbauer-23}{23.}{\emph{Über reelle Primzahlen}. Monatshefte für Mathematik und Physik, Bd. 4, S. 89--93; 1893.}

\BEntry{Gegenbauer-24}{24.}{\emph{Note über Primzahlen}. Monatshefte für Mathematik und Physik, Bd. 4, S. 98; 1893.}

\BEntry{Gegenbauer-25}{25.}{\emph{Über die Anzahl der Darstellungen einer ganzen Zahl durch gewisse Formen}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 103, Abth. 2 a, S. 115--125; 1894.}

\BEntry{Gegenbauer-26}{26.}{\emph{Bemerkung über reelle Primzahlen}. Monatshefte für Mathematik und Physik, Bd. 7, S. 73--76; 1896.}

\BEntry{Gegenbauer-27}{27.}{\emph{Bemerkung über einen die Anzahl der Primzahlen eines bestimmten Intervalles betreffenden Satz des Herrn J. J. Sylvester}. Monatshefte für Mathematik und Physik, Bd. 10, S. 370--373; 1899.}

\BEntry{Gegenbauer-28}{\Pg{922}28.}{\emph{Zur Theorie der biquadratischen Reste}. Koninglijke Akademie van Wetenschappen te Amsterdam, Verslag van de gewone Vergaderingen der wis- en natuurkundige Afdeeling, Bd. 10, S. 195--207; 1902.}

\BEntry{Gegenbauer-29}{29.}{\emph{On the Theory of the Biquadratic Rest}. [Übersetzung von \textbf{28.}] Koninglijke Akademie van Wetenschappen te Amsterdam, Proceedings of the Section of Sciences, Bd. 4, S. 169--181; 1902.}

\AHead{Genocchi, A.}

\BEntry{Genocchi-1}{1.}{\emph{Formole per determinare quanti siano i numeri primi fino ad un dato limite. (Riemann, Bericht der Akademie der Wissenschaften zu Berlin, November 1859)}. Annali di Matematica pura ed applicata, Ser. 1, Bd. 3, S. 52--59; 1860.}

\BEntry{Genocchi-2}{2.}{\emph{Intorno ad alcune forme di numeri primi}. Annali di Matematica pura ed applicata, Ser. 2, Bd. 2, S. 256--267; 1868--1869.}

\BEntry{Genocchi-3}{3.}{\emph{Cenni di ricerche intorno ai numeri primi}. Atti della Reale Accademia delle Scienze di Torino, Bd. 11, S. 924--927; 1875--1876.}

\BEntry{Genocchi-4}{4.}{\emph{Sur les diviseurs de certains polynômes et l'existence de certains nombres premiers}. Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 98, S. 411--413; 1884.}

\AHead{Gibson, G. A.}

\BEntry{Gibson-1}{1.}{\emph{An Extension of Abel's Theorem on the Continuity of a Power Series}. Proceedings of the Edinburgh Mathematical Society, Bd. 19, S. 67--70; 1901.}

\AHead{Glaisher, J. W. L.}

\BEntry{Glaisher-1}{1.}{\emph{On the Law of Distribution of Prime Numbers}. Report on the forty-second Meeting of the British Association for the Advancement of Science; held at Brighton in August 1872. Teil 2, S. 19--21; 1873.}

\BEntry{Glaisher-2}{2.}{\emph{On the value of the constant in Legendre's formula for the number of primes inferior to a given number}. Proceedings of the Cambridge Philosophical Society, Bd. 3, S. 296--309; 1880.}

\BEntry{Glaisher-3}{3.}{\emph{Note on the law of frequency of prime numbers}. The Messenger of Mathematics, Ser. 2, Bd. 23, S. 97--107; 1894.}

\AHead{Graefe, Fr.}

\BEntry{Graefe-1}{1.}{\emph{Bestimmung der Anzahl aller unter einer gegebenen Zahl} $m$ \emph{liegenden Primzahlen, wenn die unter} $\sqrt{m}$ \emph{liegenden Primzahlen bekannt sind}. Zeitschrift für Mathematik und Physik, Bd. 39, S. 38--50; 1894.}

\AHead{Gram, J. P.}

\BEntry{Gram-1}{1.}{\emph{Undersøgelser angaaende Mængden af Primtal under en given Grænse}. Det Kongelige Danske Videnskabernes Selskabs Skrifter, naturvidenskabelig og mathematisk Afdeling, Ser. 6, Bd. 2, S. 183--308; 1881--1886.}

\BEntry{Gram-2}{\Pg{923}2.}{\emph{Rapport sur quelques calculs entrepris par M. Bertelsen et concernant les nombres premiers.} Acta Mathematica, Bd. 17, S. 301--314; 1893.}

\BEntry{Gram-3}{3.}{\emph{Studier over nogle numeriske Funktioner.} Det Kongelige Danske Videnskabernes Selskabs Skrifter, naturvidenskabelig og mathematisk Afdeling, Ser. 6, Bd. 7, S. 1--34; 1890--1894.}

\BEntry{Gram-4}{4.}{\emph{Note sur le calcul de la fonction $\zeta(s)$ de Riemann.} Oversigt over det Kongelige Danske Videnskabernes Selskabs Forhandlinger og dets Medlemmers Arbejder, Jahrgang 1895, S. 303--308.}

\BEntry{Gram-5}{5.}{\emph{Note sur le problème des nombres premiers.} Oversigt over det Kongelige Danske Videnskabernes Selskabs Forhandlinger, Jahrgang 1897, S. 235--251; 1897--1898.}

\BEntry{Gram-6}{6.}{\emph{Note sur les zéros de la fonction $\zeta(s)$ de Riemann.} a) Oversigt over det Kongelige Danske Videnskabernes Selskabs Forhandlinger, Jahrgang 1902, S. 3--15. b) Acta Mathematica, Bd. 27, S. 289 bis 304; 1903.}

\AHead{Guibert, Ad.}

\BEntry{Guibert-1}{1.}{\emph{Propriétés relatives à des nombres premiers.} Journal de Mathématiques pures et appliquées, Ser. 2, Bd. 7, S. 414--416; 1862.}

\AHead{Günther, S.}

\BEntry{Gunther-1}{1.}{\emph{Ziele und Resultate der neueren mathematisch-historischen Forschung.} Erlangen (Besold); 1876.}

\AHead{Hacks, J.}

\BEntry{Hacks-1}{1.}{\emph{Einige Anwendungen der Function $[x]$.} Acta Mathematica, Bd. 14, S. 329--336; 1890--1891.}

\AHead{Hadamard, J.}

\BEntry{Hadamard-1}{1.}{\emph{Étude sur les propriétés des fonctions entières et en particulier d’une fonction considérée par Riemann.} Journal de Mathématiques pures et appliquées, Ser. 4, Bd. 9, S. 171--215; 1893.}

\BEntry{Hadamard-2}{2.}{\emph{Sur les zéros de la fonction $\zeta(s)$ de Riemann.} Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. 122, S. 1470--1473; 1896.}

\BEntry{Hadamard-3}{3.}{\emph{Sur la fonction $\zeta(s)$.} Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. 123, S. 93; 1896.}

\BEntry{Hadamard-4}{4.}{\emph{Sur la distribution des zéros de la fonction $\zeta(s)$ et ses conséquences arithmétiques.} Bulletin de la Société mathématique de France, Bd. 24, S. 199--220; 1896.}

\BEntry{Hadamard-5}{5.}{\emph{Sur les séries de Dirichlet.} Procès-verbaux des Séances de la Société des Sciences physiques et naturelles de Bordeaux, Année 1896--1897, S. 41--45; 1897.}

\BEntry{Hadamard-6}{\Pg{924}6.}{\emph{Théorème sur les séries entières.} Acta Mathematica, Bd. 22, S. 55--63; 1899.}

\BEntry{Hadamard-7}{7.}{\emph{Notice sur les travaux scientifiques de M. Jacques Hadamard.} Paris (Gauthier-Villars), 59 S.; 1901.}

\BEntry{Hadamard-8}{8.}{\emph{Sur les séries de la forme $\sum a_n e^{-\lambda_n z}$.} Nouvelles Annales de Mathématiques, Ser. 4, Bd. 4, S. 529--533; 1904.}

\BEntry{Hadamard-9}{9.}{\emph{Sur les séries de Dirichlet.} Rendiconti del Circolo Matematico di Palermo, Bd. 25, S. 326--330; 1908.}

\BEntry{Hadamard-10}{10.}{\emph{Rectification à la Note “Sur les séries de Dirichlet„.} Rendiconti del Circolo Matematico di Palermo, Bd. 25, S. 395--396; 1908.}

\BEntry{Hadamard-11}{11.}{\emph{Sur une propriété fonctionnelle de la fonction $\zeta(s)$ de Riemann.} Bulletin de la Société mathématique de France, Bd. 37, S. 59 bis 60; 1909.}

\AHead{Halphen, G. H.}

\BEntry{Halphen-1}{1.}{\emph{Sur l’approximation des sommes de fonctions numériques.} Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. 96, S. 634--637; 1883.}

\AHead{Hansen, C.}

\BEntry{Hansen-1}{1.}{\emph{Om en Gruppe hele transcendente Funktioner.} Kopenhagener Dissertation. Leipzig (Druck von Teubner), 66 S.; 1904.}

\AHead{Hardy, G. H.}

\BEntry{Hardy-1}{1.}{\emph{A Method for determining the Behaviour of certain Classes of Power Series near a singular Point on the Circle of Convergence.} Proceedings of the London Mathematical Society, Ser. 2, Bd. 3, S. 381--389; 1905.}

\BEntry{Hardy-2}{2.}{\emph{On Kummer’s series for $\log \Gamma(a)$.} The quarterly Journal of pure and applied Mathematics, Bd. 37, S. 49--53; 1906.}

\BEntry{Hardy-3}{3.}{\emph{On double Fourier series, and especially those which represent the double Zeta-function with real and incommensurable parameters.} The quarterly Journal of pure and applied Mathematics, Bd. 37, S. 53--79; 1906.}

\BEntry{Hardy-4}{4.}{\emph{On the expression of the Double Zeta-Function and Double Gamma-Function in terms of Elliptic Functions.} Transactions of the Cambridge Philosophical Society, Bd. 20, S. 1--35; 1908.}

\BEntry{Hardy-5}{5.}{\emph{Some multiple integrals.} The quarterly Journal of pure and applied Mathematics, Bd. 39, S. 357--375; 1908.}

\AHead{Hargreave, C. J.}

\BEntry{Hargreave-1}{1.}{\emph{Analytical Researches concerning Numbers.} The London, Edinburgh, and Dublin Philosophical Magazine and Journal of Science, Ser. 3, Bd. 35, S. 36--53; 1849.}

\BEntry{Hargreave-2}{\Pg{925}2.}{\emph{On the Law of Prime Numbers.} The London, Edinburgh, and Dublin Philosophical Magazine and Journal of Science, Ser. 4, Bd. 8, S. 114--122; 1854.}

\AHead{Hayashi, T.}

\BEntry{Hayashi-1}{1.}{\emph{An Expression of the Number of Primes lying between two given Integers.} Archiv der Mathematik und Physik, Ser. 3, Bd. 1, S. 246--247; 1901.}

\BEntry{Hayashi-2}{2.}{\emph{On some Theorems concerning with Prime Numbers.} Archiv der Mathematik und Physik, Ser. 3, Bd. 1, S. 248--251; 1901.}

\AHead{Herglotz, G.}

\BEntry{Herglotz-1}{1.}{\emph{Über die analytische Fortsetzung gewisser Dirichletscher Reihen.} Mathematische Annalen, Bd. 61, S. 551--560; 1905.}

\AHead{Hermite, Ch.}

\BEntry{Hermite-1}{1.}{\emph{Note au sujet de la Communication de M. Stieltjes «sur une fonction uniforme».} Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. 101, S. 112--115; 1885.}

\BEntry{Hermite-2}{2.}{\emph{Extrait de quelques lettres de M. Ch. Hermite à M. S. Píncherle} (sic!). Annali di Matematica pura ed applicata, Ser. 3, Bd. 5, S. 57--72; 1901.}

\BEntry{Hermite-3}{3.}{\emph{Correspondance d’Hermite et de Stieltjes.} Herausgegeben von B. Baillaud und H. Bourget. 2 Bde. Paris (Gauthier-Villars); 1905.}

\AHead{Hilbert, D.}

\BEntry{Hilbert-1}{1.}{\emph{Die Theorie der algebraischen Zahlkörper.} Jahresbericht der Deutschen Mathematiker-Vereinigung, Bd. 4, S. 175--546; 1897.}

\BEntry{Hilbert-2}{2.}{Mathematische Probleme. a) Nachrichten der Königlichen Gesellschaft der Wissenschaften zu Göttingen, mathematisch-physikalische Klasse, Jahrgang 1900, S. 253--297. b) Archiv der Mathematik und Physik, Ser. 3, Bd. 1, S. 44--63 und 213--237; 1901.}

\BEntry{Hilbert-3}{3.}{\emph{Sur les problèmes futurs des Mathématiques.} [Übersetzung von \textbf{2}, verfaßt von L. Laugel.] Compte rendu du deuxième congrès international des mathématiciens tenu à Paris du 6 au 12 août 1900, S. 58 bis 114. Paris (Gauthier-Villars); 1902.}

\BEntry{Hilbert-4}{4.}{\emph{Theorie der algebraischen Zahlkörper.} Encyklopädie der mathematischen Wissenschaften mit Einschluss ihrer Anwendungen, Bd. 1, S. 675--698; 1900--1904.}

\BEntry{Hilbert-5}{5.}{\emph{Theorie des Kreiskörpers.} Encyklopädie der mathematischen Wissenschaften mit Einschluss ihrer Anwendungen, Bd. 1, S. 699 bis 714; 1900--1904.}

\AHead{Hoffmann, K. E.}

\BEntry{Hoffmann-1}{1.}{\emph{Ueber die Anzahl der unter einer gegebenen Grenze liegenden Primzahlen.} Archiv der Mathematik und Physik, Ser. 1, Bd. 64, S. 333--336; 1879.}

\AHead{\Pg{926}Hölder, O.}

\BEntry{Holder-1}{1.}{\emph{Grenzwerthe von Reihen an der Convergenzgrenze.} Mathematische Annalen, Bd. 20, S. 535--549; 1882.}

\AHead{Holmgren. E.}

\BEntry{HolmgrenE-1}{1.}{\emph{Om primtalens fördelning.} Öfversigt af Kongl. Svenska Vetenskaps-Akademiens Förhandlingar, Stockholm, Bd. 59, S. 221--225; 1902--1903.}

\AHead{Hossfeld, C.}

\BEntry{Hossfeld-1}{1.}{\emph{Bemerkung über eine zahlentheoretische Formel.} Zeitschrift für Mathematik und Physik, Bd. 35, S. 382--384; 1890.}

\AHead{Hurwitz, A.}

\BEntry{Hurwitz-1}{1.}{\emph{Einige Eigenschaften der Dirichlet’schen Functionen $F(s) = \sum \left(\frac{D}{n}\right) \cdot \frac{1}{n^s}$, die bei der Bestimmung der Classenanzahlen binärer quadratischer Formen auftreten.} Zeitschrift für Mathematik und Physik, Bd. 27, S. 86--101; 1882.}

\AHead{Isenkrahe, C.}

\BEntry{Isenkrahe-1}{1.}{\emph{Ueber eine Lösung der Aufgabe, jede Primzahl als Function der vorhergehenden Primzahlen durch einen geschlossenen Ausdruck darzustellen.} Mathematische Annalen, Bd. 53, S. 42--44; 1900.}

\AHead{Iwanoff, I. I.}

\BEntry{Iwanoff-1}{1.}{\emph{Über die Primteiler der Zahlen von der Form $A + x^2$.} Nachrichten der Kaiserlichen Akademie der Wissenschaften zu St. Petersburg, Ser. 5, Bd. 3, S. 361--366; 1895. [Russisch.]}

\BEntry{Iwanoff-2}{2.}{\emph{Einige Sätze über Primzahlen.} Sitzungsberichte der Mathematischen Gesellschaft zu St. Petersburg, Jahre 1890--1899, S. 53--54 und 55--56; 1899. [Russisch.]}

\BEntry{Iwanoff-3}{3.}{\emph{Über einige Fragen, welche in Zusammenhang mit der Primzahlrechnung stehen.} St. Petersburg (Typographie der Kaiserlichen Akademie der Wissenschaften), 120 S.; 1901. [Russisch.]}

\AHead{Jensen, J. L. W. V.}

\BEntry{Jensen-1}{1.}{Om Rækkers Konvergens. Tidsskrift for Mathematik, Ser. 5, Bd. 2, S. 63--72; 1884.}

\BEntry{Jensen-2}{2.}{\emph{Sur la fonction $\zeta(s)$ de Riemann.} Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. 104, S. 1156--1159; 1887.}

\BEntry{Jensen-3}{3.}{\emph{Sur une généralisation d’un théorème de Cauchy.} Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. 106, S. 833--836; 1888.}

\BEntry{Jensen-4}{\Pg{927}4.}{\emph{Opgaver til Løsning. 34.} Nyt Tidsskrift for Mathematik, Bd. 4 B, S. 54; 1893.}

\BEntry{Jensen-5}{5.}{\emph{Réponse à la question 245.} L'Intermédiaire des Mathématiciens, Bd. 2, S. 346--347; 1895.}

\BEntry{Jensen-6}{6.}{\emph{Sur un nouvel et important théorème de la théorie des fonctions.} Acta Mathematica, Bd. 22, S. 359--364; 1899.}

\AHead{Johnsen, A.}

\BEntry{Johnsen-1}{1.}{Legendres Formel. Nyt Tidsskrift for Matematik, Bd. 15 A, S. 41 bis 44; 1904.}

\AHead{Johnson, W. W.}

\BEntry{Johnson-1}{1.}{\emph{On the distribution of primes.} The Analyst, Bd. 2, S. 9--11; 1875.}

\AHead{Jonquière, A.}

\BEntry{Jonquiere-1}{1.}{\emph{Note sur la série} $\sum\limits_{n=1}^{\infty}\frac{x^n}{n^s}$. Bulletin de la Société mathématique de France, Bd. 17, S. 142--152; 1889.}

\BEntry{Jonquiere-2}{2.}{\emph{Note sur la série} $\sum\limits_{n=1}^{\infty}\frac{x^n}{n^s}$. Öfversigt af Kongl. Svenska Vetenskaps-Akademiens Förhandlingar, Stockholm, Bd. 46, S. 257--268; 1889 bis 1890.}

\BEntry{Jonquiere-3}{3.}{\emph{Ueber eine Verallgemeinerung der Bernoulli'schen Funktionen und ihren Zusammenhang mit der verallgemeinerten Riemann'schen Reihe.} Bihang till Kongl. Svenska Vetenskaps-Akademiens Handlingar, Stockholm, Bd. 16, Teil 1, No. 6, 28 S.; 1890 bis 1891.}

\AHead{De Jonquières, E.}

\BEntry{DeJonquieres-1}{1.}{\emph{Formule pour déterminer combien il y a de nombres premiers n'excédant pas un nombre donné.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 95, S. 1144--1146; 1882.}

\BEntry{DeJonquieres-2}{2.}{\emph{Sur la formule récemment communiquée à l'Académie au sujet des nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 95, S. 1343--1344; 1882.}

\BEntry{DeJonquieres-3}{3.}{\emph{Addition à une Note sur les nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 96, S. 231--232; 1883.}

\AHead{Jordan, C.}

\BEntry{Jordan-1}{1.}{\emph{Rapport sur le mémoire de M. Ch.-J. de la Vallée Poussin intitulé: Recherches analytiques sur la théorie des nombres premiers. Première partie: La fonction} $\zeta(s)$ \emph{de Riemann et les nombres premiers en général.} Annales de la Société scientifique de Bruxelles, Bd. 20, Teil 1, S. 91--96; 1896.}

\AHead{\Pg{928}Jørgensen, N. R.}

\BEntry{Jorgensen-1}{1.}{\emph{Om nogle Integraludtryk for} $\log \Gamma(x)$ \emph{og} $\psi(x)$. Nyt Tidsskrift for Matematik, Bd. 19 B, S. 15--22; 1908.}

\AHead{Kinkelin, H.}

\BEntry{Kinkelin-1}{1.}{\emph{Allgemeine Theorie der harmonischen Reihen, mit Anwendung auf die Zahlen-Theorie.} Programm der Gewerbeschule Basel 1861/1862, S. 1--32; 1862.}

\AHead{Kluyver, J. C.}

\BEntry{Kluyver-1}{1.}{\emph{Réponse à la question 245.} L'Intermédiaire des Mathématiciens, Bd. 2, S. 155--158; 1895.}

\BEntry{Kluyver-2}{2.}{\emph{Sur les valeurs que prend la fonction} $\zeta(s)$ \emph{de Riemann, pour} $s$ \emph{entier positif et impair.} Bulletin des Sciences mathématiques, Ser. 2, Bd. 20, Teil 1, S. 116--119; 1896.}

\BEntry{Kluyver-3}{3.}{\emph{Benaderingsformules betreffende de priemgetallen beneden eene gegeven grens.} Koninglijke Akademie van Wetenschappen te Amsterdam, Verslag von de\Sic{55} gewone Vergaderingen der wis- en natuurkundige Afdeeling, Bd. 8, S. 672--682; 1900.}

\BEntry{Kluyver-4}{4.}{\emph{Approximation formulae concerning the prime numbers not exceeding a given limit.} [Übersetzung von \textbf{3.}] Koninglijke Akademie van Wetenschappen te Amsterdam, Proceedings of the Section of Sciences, Bd. 2, S. 599--610; 1900.}

\BEntry{Kluyver-5}{5.}{\emph{Verallgemeinerung einer bekannten Formel.} Nieuw Archief voor Wiskunde, Ser. 2, Bd. 4, S. 284--291; 1900.}

\BEntry{Kluyver-6}{6.}{\emph{Reeksen, afgeleid uit de reeks} $\sum\frac{\mu(m)}{m}$. Koninglijke Akademie van Wetenschappen te Amsterdam, Verslag van de gewone Vergaderingen der wis- en natuurkundige Afdeeling, Bd. 12, S. 432--439; 1904.}

\BEntry{Kluyver-7}{7.}{\emph{Series derived from the series} $\sum\frac{\mu(m)}{m}$. [Übersetzung von \textbf{6.}] Koninglijke Akademie van Wetenschappen te Amsterdam, Proceedings of the Section of Sciences, Bd. 6, S. 305--312; 1904.}

\AHead{Knopp, K.}

\BEntry{Knopp-1}{1.}{\emph{Grenzwerte von Reihen bei der Annäherung an die Konvergenzgrenze.} Inauguraldissertation, 50 S. Berlin; 1907.}

\AHead{Von Koch, H.}

\BEntry{VonKoch-1}{1.}{\emph{Sur la détermination du nombre des nombres premiers inférieurs à une quantité donnée.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 118, S. 850--853; 1894.}

\BEntry{VonKoch-2}{2.}{\emph{Sur la distribution des nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 130, S. 1243--1246; 1900.}

\BEntry{VonKoch-3}{\Pg{929}3.}{\emph{Remarques sur les facteurs de Möbius.} Öfversigt af Kongl. Svenska Vetenskaps-Akademiens Förhandlingar, Stockholm, Bd. 57, S. 659--668; 1900--1901.}

\BEntry{VonKoch-4}{4.}{\emph{Sur la distribution des nombres premiers.} Öfversigt af Kongl. Svenska Vetenskaps-Akademiens Förhandlingar, Stockholm, Bd. 57, S. 669--674; 1900--1901.}

\BEntry{VonKoch-5}{5.}{\emph{Sur une méthode de décider si un nombre entier donné est premier ou composé.} Öfversigt af Kongl. Svenska Vetenskaps-Akademiens Förhandlingar, Stockholm, Bd. 57, S. 789--794; 1900--1901.}

\BEntry{VonKoch-6}{6.}{\emph{Sur la distribution des nombres premiers.} Acta Mathematica, Bd. 24, S. 159--182; 1901.}

\BEntry{VonKoch-7}{7.}{\emph{Ueber die Riemann'sche Primzahlfunction.} Mathematische Annalen, Bd. 55, S. 441--464; 1902.}

\BEntry{VonKoch-8}{8.}{\emph{Sur la distribution des nombres premiers.} Compte rendu du deuxième congrès international des mathématiciens tenu à Paris du 6 au 12 août 1900, S. 195--198. Paris (Gauthier-Villars); 1902.}

\BEntry{VonKoch-9}{9.}{\emph{Sur un théorème concernant les nombres premiers.} Arkiv för matematik, astronomi och fysik, Bd. 1, S. 481--488; 1903--1904}

\AHead{Kraus, L.}

\BEntry{Kraus-1}{1.}{\emph{Důkaz věty, že existuje nekonečně mnoho kmenných čísel} $kp+1$, \emph{je-li} $p$ \emph{kmenné.} Časopis pro pěstování mathematiky a fysiky, Bd. 15, S. 61--62; 1886.}

\AHead{Kronecker, L.}

\BEntry{Kronecker-1}{1.}{\emph{Notiz über Potenzreihen.} Monatsberichte der Königlichen Akademie der Wissenschaften zu Berlin aus dem Jahre 1878, S. 53--58; 1879.}

\BEntry{Kronecker-2}{2.}{\emph{Über die Irreductibilität von Gleichungen.} a) Monatsberichte der Königlichen Akademie der Wissenschaften zu Berlin aus dem Jahre 1880, S. 155--162; 1881. b) Werke, Bd. 2, S. 83--93; 1897.}

\BEntry{Kronecker-3}{3.}{\emph{Vorlesungen über die Theorie der einfachen und der vielfachen Integrale.} Herausgegeben von E. Netto. Leipzig (Teubner); 1894.}

\BEntry{Kronecker-4}{4.}{\emph{Vorlesungen über Zahlentheorie.} Bd. 1, herausgegeben von K. Hensel. Leipzig (Teubner); 1901.}

\AHead{Kulik, J. P.}

\BEntry{Kulik-1}{1.}{\emph{Über die Bestimmung der Anzahl der Primzahlen unterhalb einer gegebenen Zahl.} Abhandlungen der königlichen böhmischen Gesellschaft der Wissenschaften, Ser. 5, Bd. 2, Teil 1, S. 17--18; 1843.}

\AHead{Kummer, E.}

\BEntry{Kummer-1}{1.}{\emph{Neuer elementarer Beweis des Satzes, dass die Anzahl aller Primzahlen eine unendliche ist.} Monatsberichte der Königlichen Akademie der Wissenschaften zu Berlin aus dem Jahre 1878, S. 777 bis 778; 1879.}

\AHead{\Pg{930}Van Laar, J. J.}

\BEntry{VanLaar-1}{1.}{\emph{Over het aantal ondeelbare getallen beneden een willekeurig getal. Bepaling eener benedenste grens.} Nieuw Archief voor Wiskunde, Ser. 1, Bd. 16, S. 209--214; 1889.}

\AHead{Lachtin, L. K.}

\BEntry{Lachtin-1}{1.}{\emph{Über einen empirischen von I. M. Perwuschin gefundenen zahlentheoretischen Satz.} Mathematische Sammlung, herausgegeben von der Mathematischen Gesellschaft in Moskau, Bd. 16, S. 460--468; 1892. [Russisch.]}

\AHead{Laeng, F.}

\BEntry{Laeng-1}{1.}{\emph{Nombres entiers} $N$ \emph{jouissant de cette propriété que les} $\varphi(N)$ \emph{nombres premiers à} $N$ \emph{et non supérieurs à} $N$ \emph{soient tous des nombres premiers.} [Antwort auf Frage 1656 von de Rocquigny.] L'Intermédiaire des Mathématiciens, Bd. 7, S. 253--254; 1900.}

\AHead{Lafay, A.}

\BEntry{Lafay-1}{1.}{\emph{Note sur la série} $\sum\limits_{1}^{\infty}\frac{1}{n^s}$. Annales de la Faculté des Sciences de Toulouse, Ser. 1, Bd. 6, Teil I, 6 S.; 1892.}

\AHead{Landau, E.}

\BEntry{Landau-1}{1.}{\emph{Neuer Beweis der Gleichung} $\sum\limits_{k=1}^{\infty}\frac{\mu(k)}{k}=0$. Inauguraldissertation, 16 S. Berlin; 1899.}

\BEntry{Landau-2}{2.}{\emph{Contribution à la théorie de la fonction} $\zeta(s)$ de Riemann. Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 129, S. 812--815; 1899.}

\BEntry{Landau-3}{3.}{\emph{Sur quelques problèmes relatifs à la distribution des nombres premiers.} Bulletin de la Société mathématique de France, Bd. 28, S. 25--38; 1900.}

\BEntry{Landau-4}{4.}{\emph{Ueber die zahlentheoretische Function} $\varphi(n)$ \emph{und ihre Beziehung zum Goldbachschen Satz.} Nachrichten der Königlichen Gesellschaft der Wissenschaften zu Göttingen, mathematisch-physikalische Klasse, Jahrgang 1900, S. 177--186.}

\BEntry{Landau-5}{5.}{\emph{Über einen zahlentheoretischen Satz.} Archiv der Mathematik und Physik, Ser. 3, Bd. 1, S. 138--142; 1901.}

\BEntry{Landau-6}{6.}{\emph{Ueber die asymptotischen Werthe einiger zahlentheoretischer Functionen.} Mathematische Annalen, Bd. 54, S. 570 bis 591; 1901.}

\BEntry{Landau-7}{7.}{\emph{Ueber die mittlere Anzahl der Zerlegungen aller Zahlen von 1 bis} $x$ \emph{in drei Factoren.} Mathematische Annalen, Bd. 54, S. 592 bis 601; 1901.}

\BEntry{Landau-8}{8.}{\emph{Solutions de questions proposées.} 1075. Nouvelles Annales de Mathématiques, Ser. 4, Bd. 1, S. 281--282; 1901.}

\BEntry{Landau-9}{\Pg{931}9.}{\emph{Ueber die zu einem algebraischen Zahlkörper gehörige Zetafunction und die Ausdehnung der Tschebyschefschen Primzahlentheorie auf das Problem der Vertheilung der Primideale.} Journal für die reine und angewandte Mathematik, Bd. 125, S. 64--188; 1903.}

\BEntry{Landau-10}{10.}{\emph{Neuer Beweis des Primzahlsatzes und Beweis des Primidealsatzes.} Mathematische Annalen, Bd. 56, S. 645--670; 1903.}

\BEntry{Landau-11}{11.}{\emph{Über den Verlauf der zahlentheoretischen Funktion} $\varphi(x)$. Archiv der Mathematik und Physik, Ser. 3, Bd. 5, S. 86--91; 1903.}

\BEntry{Landau-12}{12.}{\emph{Über die Maximalordnung der Permutationen gegebenen Grades.} Archiv der Mathematik und Physik, Ser. 3, Bd. 5, S. 92 bis 103; 1903.}

\BEntry{Landau-13}{13.}{\emph{Über die Primzahlen einer arithmetischen Progression.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Klasse, Bd. 112, Abt. 2a, S. 493--535; 1903.}

\BEntry{Landau-14}{14.}{\emph{Über die zahlentheoretische Funktion} $\mu(k)$. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Klasse, Bd. 112, Abt. 2a, S. 537 bis 570; 1903.}

\BEntry{Landau-15}{15.}{\emph{Eine Anwendung des Eisensteinschen Satzes auf die Theorie der Gaussschen Differentialgleichung.} Journal für die reine und angewandte Mathematik, Bd. 127, S. 92--102; 1904.}

\BEntry{Landau-16}{16.}{\emph{Über eine Darstellung der Anzahl der \Example{62}Idealklassen eines algebraischen Körpers durch eine unendliche Reihe.} Journal für die reine und angewandte Mathematik, Bd. 127, S. 167--174; 1904.}

\BEntry{Landau-17}{17.}{\emph{Bemerkungen zu Herrn D. N. Lehmer’s Abhandlung in Bd. 22 dieses Journals, S. 293--335.} American Journal of Mathematics, Bd. 26, S. 209--222; 1904.}

\BEntry{Landau-18}{18.}{\emph{Bemerkungen zu der Abhandlung von Herrn Kluyver auf S. 432--439 des Bandes XII, „Reeksen, afgeleid uit de reeks} $\sum\frac{\mu(m)}{m}$“. Koninglijke Akademie van Wetenschappen te Amsterdam, Verslag van de gewone Vergaderingen der wis- en natuurkundige Afdeeling, Bd. 13, S. 71--83; 1905.}

\BEntry{Landau-19}{19.}{\emph{Remarks on the paper of Mr. Kluyver on page 305 of Vol. VI: “Series derived from the series} $\sum\frac{\mu(m)}{m}$”. [Übersetzung von \textbf{18.}] Koninglijke Akademie van Wetenschappen te Amsterdam, Proceedings of the Section of Sciences, Bd. 7, S. 66--77; 1905.}

\BEntry{Landau-20}{20.}{\emph{Sur quelques inégalités dans la théorie de la fonction} $\zeta(s)$ de Riemann. Bulletin de la Société mathématique de France, Bd. 33, S. 229--241; 1905.}

\BEntry{Landau-21}{21.}{\emph{Über einen Satz von Tschebyschef.} Mathematische Annalen, Bd. 61, 527--550; 1905.}

\BEntry{Landau-22}{\Pg{932}22.}{\emph{Über einen Satz von Herrn Phragmén.} Acta Mathematica, Bd. 30, S. 195--201; 1906.}

\BEntry{Landau-23}{23.}{\emph{Über das Nichtverschwinden einer Dirichletschen Reihe.} Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften, Berlin, Jahrgang 1906, S. 314--320.}

\BEntry{Landau-24}{24.}{\emph{Sur une inégalité de M. Hadamard.} Nouvelles Annales de Mathématiques, Ser. 4, Bd. 6, S. 135--140; 1906.}

\BEntry{Landau-25}{25.}{\emph{Über den Zusammenhang einiger neuerer Sätze der analytischen Zahlentheorie.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Klasse, Bd. 115, Abt. 2a, S. 589--632; 1906.}

\BEntry{Landau-26}{26.}{\emph{Euler und die Funktionalgleichung der Riemannschen Zetafunktion.} Bibliotheca Mathematica, Ser. 3, Bd. 7, S. 69 bis 79; 1906--1907.}

\BEntry{Landau-27}{27.}{\emph{Über die Grundlagen der Theorie der Fakultätenreihen.} Sitzungsberichte der mathematisch-physikalischen Klasse der Königlich Bayerischen Akademie der Wissenschaften, Bd. 36, S. 151--218; 1907.}

\BEntry{Landau-28}{28.}{\emph{Über die Verteilung der Primideale in den Idealklassen eines algebraischen Zahlkörpers.} Mathematische Annalen, Bd. 63, S. 145--204; 1907.}

\BEntry{Landau-29}{29.}{\emph{Über die Konvergenz einiger Klassen von unendlichen Reihen am Rande des Konvergenzgebietes.} Monatshefte für Mathematik und Physik, Bd. 18, S. 8--28; 1907.}

\BEntry{Landau-30}{30.}{\emph{Der Integrallogarithmus und die Zahlentheorie. Bemerkungen zu dem gleichnamigen § 39 in Herrn Nielsen’s «Theorie des Integrallogarithmus und verwandter Transzendenten».} Rendiconti del Circolo Matematico di Palermo, Bd. 23, S. 126--129; 1907.}

\BEntry{Landau-31}{31.}{\emph{Über einen Konvergenzsatz des Herrn Phragmén.} Arkiv för matematik, astronomi och fysik, Bd. 3, No. 17, 10 S.; 1907.}

\BEntry{Landau-32}{32.}{\emph{Bemerkungen zu einer Arbeit des Herrn V. Furlan.} Rendiconti del Circolo Matematico di Palermo, Bd. 23, S. 367--373; 1907.}

\BEntry{Landau-33}{33.}{\emph{Über die Multiplikation Dirichlet’scher Reihen.} Rendiconti del Circolo Matematico di Palermo, Bd. 24, S. 81--160; 1907.}

\BEntry{Landau-34}{34.}{\emph{Beiträge zur analytischen Zahlentheorie.} Rendiconti del Circolo Matematico di Palermo, Bd. 26, S. 169--302; 1908.}

\BEntry{Landau-35}{35.}{\emph{Neuer Beweis der Riemannschen Primzahlformel.} Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften, Berlin, Jahrgang 1908, S. 737--745.}

\BEntry{Landau-36}{36.}{\emph{Zwei neue Herleitungen für die asymptotische Anzahl der Primzahlen unter einer gegebenen Grenze.} Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften, Berlin, Jahrgang 1908, S. 746--764.}

\BEntry{Landau-37}{37.}{\emph{Über eine Anwendung der Primzahltheorie auf das Waringsche Problem in der elementaren Zahlentheorie.} Mathematische Annalen, Bd. 66, S. 102--105; 1909.}

\BEntry{Landau-38}{\Pg{933}38.}{\emph{Über die Einteilung der positiven ganzen Zahlen in vier Klassen nach der Mindestzahl der zu ihrer additiven Zusammensetzung erforderlichen Quadrate.} Archiv der Mathematik und Physik, Ser. 3, Bd. 13, S. 305--312; 1908.}

\BEntry{Landau-39}{39.}{\emph{Über einen Grenzwertsatz.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Klasse, Bd. 117, Abt. 2a, S. 1089--1094; 1908.}

\BEntry{Landau-40}{40.}{\emph{Über die Primzahlen in einer arithmetischen Progression und die Primideale in einer Idealklasse.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Klasse, Bd. 117, Abt. 2a, S. 1095--1107; 1908.}

\BEntry{Landau-41}{41.}{\emph{Nouvelle démonstration pour la formule de Riemann sur le nombre des nombres premiers inférieurs à une limite donnée, et démonstration d’une formule plus générale pour le cas des nombres premiers d’une progression arithmétique.} Annales scientifiques de l’École Normale supérieure, Ser. 3, Bd. 25, S. 399 bis 442; 1908.}

\BEntry{Landau-42}{42.}{\emph{Neue Beiträge zur analytischen Zahlentheorie.} Rendiconti del Circolo Matematico di Palermo, Bd. 27, S. 46--58; 1909.}

\BEntry{Landau-43}{43.}{\emph{Lösung des Lehmer’schen Problems.} American Journal of the Mathematics\Sic{56}, Bd. 31, S. 86--102; 1909.}

\BEntry{Landau-44}{44.}{\emph{Über die Verteilung der Nullstellen der Riemannschen Zetafunktion und einer Klasse verwandter Funktionen.} Mathematische Annalen, Bd. 66, S. 419--445; 1909.}

\BEntry{Landau-45}{45.}{\emph{Bemerkung zu meinem Aufsatze: Über die Grundlagen der Theorie der Fakultätenreihen.} Sitzungsberichte der mathematisch-physikalischen Klasse der Königlich Bayerischen Akademie der Wissenschaften, Jahrgang 1909, 4 S.}

\BEntry{Landau-46}{46.}{\emph{Über das Konvergenzproblem der Dirichlet’schen Reihen.} Rendiconti del Circolo Matematico di Palermo, Bd. 28, S. 113 bis 151; 1909.}

\AHead{Laurent, H.}

\BEntry{Laurent-1}{1.}{\emph{Sur la théorie des nombres premiers.} Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. 126, S. 809--810; 1898.}

\BEntry{Laurent-2}{2.}{\emph{Sur les nombres premiers.} Nouvelles Annales de Mathématiques, Ser. 3, Bd. 18, S. 234--241; 1899.}

\BEntry{Laurent-3}{3.}{\emph{Théorie des nombres ordinaires et algébriques.} Paris (Naud); 1904.}

\AHead{Le Besgue, V.-A.}

\BEntry{LeBesgue-1}{1.}{\emph{Théorèmes nouveaux sur l’équation indéterminée} $x^5+y^5=az^5$. Journal de Mathématiques pures et appliquées, Ser. 1, Bd. 8, S. 49 bis 70; 1843.}

\BEntry{LeBesgue-2}{\Pg{934}2.}{\emph{Remarques diverses sur les nombres premiers.} Nouvelles Annales de Mathématiques, Ser. 1, Bd. 15, S. 130--134 und S. 236 bis 239; 1856.}

\BEntry{LeBesgue-3}{3.}{\emph{Exercices d’analyse numérique.} Paris (Leiber et Faraguet); 1859.}

\BEntry{LeBesgue-4}{4.}{\emph{Arithmologie élémentaire --- Application à l’algèbre.} Nouvelles Annales de Mathématiques, Ser. 2, Bd. 1, S. 219--227, 254--266 und 405--413; 1862.}

\AHead{Lebon, E.}

\BEntry{Lebon-1}{1.}{\emph{Sur le nombre des nombres premiers de 1 à} $\mathrm{N}$. Rendiconti del Circolo Matematico di Palermo, Bd. 18, S. 260--268; 1904.}

\BEntry{Lebon-2}{2.}{\emph{Sur la somme des nombres premiers de 1 à} $\mathrm{N}$. Rendiconti del Circolo Matematico di Palermo, Bd. 18, S. 269--272; 1904.}

\BEntry{Lebon-3}{3.}{1\textsuperscript{0} \emph{Sur le nombre des nombres premiers 1 à\Sic{57}} $\mathrm{N}$; 2\textsuperscript{0} \emph{Sur la somme des nombres premiers de 1 à} $\mathrm{N}$. Comptes rendus du congrès des sociétés savantes de Paris et des départements tenu à Paris en 1904. Section des Sciences, S. 2--4; 1904.}

\BEntry{Lebon-4}{4.}{\emph{Sur le nombre des nombres premiers de 1 à} $\mathrm{N}$. Association Française pour l’avancement des sciences. Compte rendu de la 33\textsuperscript{e} session (Grenoble; 1904), S. 171--181; 1905.}

\BEntry{Lebon-5}{5.}{\emph{Sobre el número de números primos, desde 1 hasta} $\mathrm{N}$. Gaceta de Matemáticas, Bd. 3, S. 160--164; 1905.}

\BEntry{Lebon-6}{6.}{\emph{Sur le nombre des nombres premiers de 1 à} $\mathrm{N}$. Comptes rendus du congrès des sociétés savantes de Paris et des départements tenu à Alger en 1905. Section des Sciences, S. 29--31; 1905.}

\BEntry{Lebon-7}{7.}{\emph{Sur le nombre des nombres premiers de 1 à} $\mathrm{N}$. Association Française pour l’avancement des sciences. Compte rendu de la 34\textsuperscript{e} session (Cherbourg; 1905), S. 8--20; 1906.}

\AHead{Lefébure, A.}

\BEntry{Lefebure-1}{1.}{\emph{Sur la composition de polynômes algébriques qui n’admettent que des diviseurs premiers d’une forme déterminée.} Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. 98, S. 293--294; 1884.}

\BEntry{Lefebure-2}{2.}{\emph{Sur la composition de polynômes qui n’admettent que des diviseurs premiers d’une forme déterminée.} Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, Bd. 98, S. 413--416; 1884.}

\BEntry{Lefebure-3}{3.}{\emph{Mémoire sur la composition de polynômes entiers qui n’admettent que des diviseurs premiers d’une forme déterminée.} Annales scientifiques de l’École normale supérieure, Ser. 3, Bd. 1, S. 389--404 und Ser. 3, Bd. 2, S. 113--122; 1884 und 1885.}

\AHead{Legendre, A.-M.}

\BEntry{Legendre-1}{1.}{\emph{Recherches d’Analyse indéterminée.} Histoire de l’Académie Royale des Sciences, Paris, Jahrgang 1785, S. 465--559; 1788.}

\BEntry{Legendre-2}{\Pg{935}2.}{\emph{Essai sur la théorie des nombres.} a) 1. Aufl. Paris (Duprat); 1798. b) 2. Aufl. Paris (Courcier); 1808.}

\BEntry{Legendre-3}{3.}{\emph{Versuch über die Theorie der Zahlen.} [Übersetzung des ersten Teiles von \textbf{2}b), verfasst von M. Creizenach.] Frankfurt a. M. (Sauerländer); 1829.}

\BEntry{Legendre-4}{4.}{\emph{Théorie des nombres.} 2 Bde. a) [3. Aufl. von \textbf{2.}] Paris (Didot); 1830. b) Facsimileneudruck [4. Aufl. von \textbf{2}]. Paris (Hermann); 1900.}

\BEntry{Legendre-5}{5.}{Zahlentheorie. [Übersetzung von \textbf{4}, verfasst von H. Maser.] Leipzig (Teubner), 2. Bde. a) 1. Ausg.; 1886. b) 2. Ausg.; 1893.}

\AHead{Lehmer, D. N.}

\BEntry{Lehmer-1}{1.}{\emph{Asymptotic Evaluation of certain Totient Sums.} a) American Journal of Mathematics, Bd. 22, S. 293--335; 1900. b) Dissertation, 45 S. Chicago; 1900.}

\AHead{Lerch, M.}

\BEntry{Lerch-1}{1.}{\emph{Note sur la fonction} $\mathfrak{K}(w, x, s) = \sum\limits_{k=0}^{\infty} \frac{e^{2k\pi ix}}{(w+k)^s}$. Acta Mathematica, Bd. 11, S. 19--24; 1887--1888.}

\BEntry{Lerch-2}{2.}{\emph{Sur certains développements en séries trigonométriques.} Annales de la Faculté des Sciences de Toulouse, Ser. 1, Bd. 3, Teil C, 11 S.; 1889.}

\BEntry{Lerch-3}{3.}{\emph{Základové theorie Malmsténovských řad.} Rozpravy české akademie císaře Františka Josefa pro vědy, slovesnost a umění, 2. Kl., Bd. 1, No. 27, 70 S.; 1892.}

\BEntry{Lerch-4}{4.}{\emph{Sur un théorème de Kronecker.} Věstník královské české společnosti náuk, třída mathematicko-přírodovědecká, Jahrgang 1893, No. 9, 17 S.}

\BEntry{Lerch-5}{5.}{\emph{Sur une fonction transcendante.} Věstník královské české společnosti náuk, třída mathematicko-přírodovědecká, Jahrgang 1893, No. 24, 7 S.}

\BEntry{Lerch-6}{6.}{\emph{Sur deux transcendantes considérées par Legendre.} Věstník královské české společnosti náuk, třída mathematicko-přírodovědecká, Jahrgang 1893, No. 25, 5 S.}

\BEntry{Lerch-7}{7.}{\emph{Studie v oboru Malmsténovských řad a invariantů forem kvadratických.} Rozpravy české akademie císaře Františka Josefa pro vědy, slovesnost a umění, 2 Kl., Bd. 2, No. 4, 12 S.; 1893.}

\BEntry{Lerch-8}{8.}{\emph{Další studie v oboru Malmsténovských řad.} Rozpravy české akademie císaře Františka Josefa pro vědy, slovesnost a umění, 2. Kl., Bd. 3, No. 28, 63 S.; 1894.}

\BEntry{Lerch-9}{9.}{\emph{Příspěvky k theorii funkcí elliptických, nekonečných řad a integrálů omezených (Pokračování).} Rozpravy české akademie císaře Františka Josefa pro vědy, slovesnost a umění, 2. Kl., Bd. 4, No. 1, 55 S.; 1895.}

\BEntry{Lerch-10}{10.}{\emph{Sur une intégrale définie qui représente la fonction} $\zeta(s)$ de Riemann. Mathematical Papers read at the International Mathematical Congress held in Connection with the World's Columbian Exposition Chicago 1893, S. 165--166. New York (Macmillan and Co.); 1896.}

\BEntry{Lerch-11}{\Pg{936}11.}{\emph{Různé výsledky v theorii funkce gamma.} Rozpravy české akademie císaře Františka Josefa pro vědy, slovesnost a umění, 2. Kl., Bd. 5, No. 14, 37 S.; 1896.}

\BEntry{Lerch-12}{12.}{\emph{O Abelovské transformaci trigonometrických řad.} Rozpravy české akademie císaře Františka Josefa pro vědy, slovesnost a umění, 2. Kl., Bd. 5, No. 24, 5 S.; 1896.}

\BEntry{Lerch-13}{13.}{\emph{Sur quelques formules concernant les fonctions elliptiques et les intégrales Eulériennes.} Věstník královské české společnosti náuk, třída mathematicko-přírodovědecká, Jahrgang 1897, No. 28, 11 S.}

\BEntry{Lerch-14}{14.}{\emph{Sur quelques propriétés d'une transcendante uniforme.} Compte rendu du quatrième Congrès scientifique international des catholiques tenu à Fribourg (Suisse) du 16 au 20 août 1897. Septième section. Sciences mathématiques, physiques et naturelles. Fribourg (Œuvre de Saint-Paul), S. 58--69; 1898.}

\BEntry{Lerch-15}{15.}{\emph{Formule pour le calcul rapide d'un certain potentiel.} Journal de Mathématiques pures et appliquées, Ser. 5, Bd. 5, S. 427--433; 1899.}

\BEntry{Lerch-16}{16.}{\emph{Theorie funkce gamma.} Věstník české akademie císaře Františka Josefa pro vědy, slovesnost a umění, Bd. 8, S. 308--324; 1899.}

\BEntry{Lerch-17}{17.}{\emph{O některých konstantách z theorie harmonických řad.} Rozpravy české akademie císaře Františka Josefa pro vědy, slovesnost a umění, 2. Kl., Bd. 8, No. 35, 9 S.; 1899.}

\BEntry{Lerch-18}{18.}{\emph{Rychle konvergentní vyjádření některých limit.} Rozpravy české akademie císaře Františka Josefa pro vědy, slovesnost u umění\Sic{58}, 2. Kl., Bd. 8, No. 36, 9 S.; 1899.}

\BEntry{Lerch-19}{19.}{\emph{Uwagi o równaniu Gaussa w teoryi funkcyi gamma.} Prace matematyczno-fizyczne, Bd. 10, S. 1--7 und 269--270; 1899.}

\BEntry{Lerch-20}{20.}{\emph{Sur les séries de Dirichlet.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 128, S. 1310--1311; 1899.}

\BEntry{Lerch-21}{21.}{\emph{Sur la fonction} $\zeta(s)$ \emph{pour les valeurs impaires de l'argument.} Jornal de Sciencias Mathematicas e Astronomicas, Bd. 14, S. 65--69; 1901.}

\BEntry{Lerch-22}{22.}{\emph{Sur la formule fondamentale de Dirichlet qui sert à déterminer le nombre des classes de formes quadratiques binaires définies.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 135, S. 1314--1315; 1902.}

\BEntry{Lerch-23}{23.}{\emph{Sur le nombre des classes de formes quadratiques binaires d'un discriminant positif fondamental.} Journal de Mathématiques pures et appliquées, Ser. 5, Bd. 9, S. 377--401; 1903.}

\BEntry{Lerch-24}{24.}{\emph{De la fonction} $\zeta(s)$. [Antwort auf Fragen 2712 und 2713 von Williot.] L'Intermédiaire des Mathématiciens, Bd. 11, S. 108--109; 1904.}

\BEntry{Lerch-25}{25.}{Identité. [Antwort auf Frage 1069 von Rosace.] L'Intermédiaire des Mathématiciens, Bd. 14, S. 177--178; 1907.}

\BEntry{Lerch-26}{26.}{\emph{Bemerkungen über eine Formel aus der Theorie der unvollständigen Gammafunktion und des Integrallogarithmus.} Archiv der Mathematik und Physik, Ser. 3, Bd. 11, S. 42--51; 1907.}

\BEntry{Lerch-27}{\Pg{937}27.}{\emph{Sur une application de la théorie de la fonction} $R(w, s) = \sum\limits_{\nu=0}^{\infty} \frac{1}{(w+\nu)^s}$. Annaes Scientificos da Academia Polytechnica do Porto, Bd. 2, S. 193--197; 1907.}

\AHead{Levi-Civita, T.}

\BEntry{LeviCivita-1}{1.}{\emph{Di una expressione\Sic{59} analitica atta a rappresentare il numero dei numeri primi compresi in un determinato intervallo.} Atti della Reale Accademia dei Lincei. Rendiconti. Classe di scienze fisiche, matematiche e naturali, Ser. 5, Bd. 4, Sem. 1, S. 303--309; 1895.}

\AHead{Lévy, P.}

\BEntry{Levy-1}{1.}{\emph{Sur la densité des nombres premiers inférieurs à une grandeur donnée.} Nouvelles Annales de Mathématiques, Ser. 4, Bd. 6, S. 385 bis 392; 1906.}

\AHead{Lewicki, W.}

\BEntry{Lewicki-1}{1.}{\emph{O miejscach zerowych funkcyi} $\zeta(s)$. Wiadomości matematyczne, Bd. 8, S. 59--62; 1904.}

\BEntry{Lewicki-2}{2.}{\emph{Über die Nullpunkte der} $\zeta$-Funktion. Sammelschrift der mathematisch-naturwissenschaftlich-ärztlichen Section der Ševčenko-Gesellschaft der Wissenschaften in Lemberg, Bd. 10, No. 3, 3 S.; 1905. [Ruthenisch.]}

\AHead{Libri, G.}

\BEntry{Libri-1}{1.}{\emph{Mémoire sur la théorie des nombres.} a) Journal für die reine und angewandte Mathematik, Bd. 9, S. 54--80, 169--188 und 261--276; 1832. b) Mémoires présentés par divers Savants à l'Académie Royale des Sciences de l'Institut de France, Bd. 5, S. 1--75; 1838.}

\AHead{Lietzmann, W.}

\BEntry{Lietzmann-1}{1.}{\emph{Der Zusammenhang der Tschebyscheffschen Primzahltheorie mit der modernen analytischen Zahlentheorie.} Mathematisch-naturwissenschaftliche Blätter, Bd. 4, S. 153--156, 188--190 und 201 bis 205; 1907.}

\AHead{Lindelöf, E.}

\BEntry{Lindelof-1}{1.}{\emph{Mémoire sur la théorie des fonctions entières de genre fini.} Acta societatis scientiarum fennicae, Bd. 31, No. 1, 79 S.; 1903.}

\BEntry{Lindelof-2}{2.}{\emph{Quelques applications d'une formule sommatoire générale.} Acta societatis scientiarum fennicae, Bd. 31, No. 3, 46 S.; 1903.}

\BEntry{Lindelof-3}{3.}{\emph{Sur une formule sommatoire générale.} Acta Mathematica, Bd. 27, S. 305--311; 1903.}

\BEntry{Lindelof-4}{4.}{\emph{Le calcul des résidus et ses applications à la théorie des fonctions.} Paris (Gauthier-Villars); 1905.}

\BEntry{Lindelof-5}{\Pg{938}5.}{\emph{Quelques remarques sur la croissance de la fonction} $\zeta(s)$. Bulletin des Sciences mathématiques, Ser. 2, Bd. 32, Teil 1, S. 341--356; 1908.}

\BEntry{Lindelof-6}{6.}{\emph{Mémoire sur certaines inégalités dans la théorie des fonctions monogènes et sur quelques propriétés nouvelles de ces fonctions dans le voisinage d'un point singulier essentiel.} Acta societatis scientiarum fennicae, Bd. 35, No. 7, 35 S.; 1909.}

\AHead{Lionnet, F.-J.}

\BEntry{Lionnet-1}{1.}{\emph{Question 1075.} Nouvelles Annales de Mathématiques, Ser. 2, Bd. 11, S. 190; 1872.}

\AHead{Liouville, J.}

\BEntry{Liouville-1}{1.}{\emph{Sur l'expression} $\varphi(n)$, \emph{qui marque combien la suite} $1, 2, 3, \ldots, n$ \emph{contient de nombres premiers à} $n$. Journal de Mathématiques pures et appliquées, Ser. 2, Bd. 2, S. 110--112; 1857.}

\BEntry{Liouville-2}{2.}{\emph{Sur quelques fonctions numériques.} Journal de Mathématiques pures et appliquées, Ser. 2, Bd. 2, S. 141--144, 244--248, 377--384 und 425--432; 1857.}

\BEntry{Liouville-3}{3.}{\emph{Sur quelques séries et produits infinis.} Journal de Mathématiques pures et appliquées, Ser. 2, Bd. 2, S. 433--440; 1857.}

\AHead{Lipschitz, R.}

\BEntry{Lipschitz-1}{1.}{\emph{Untersuchung einer aus vier Elementen gebildeten Reihe.} Journal für die reine und angewandte Mathematik, Bd. 54, S. 313--328; 1857.}

\BEntry{Lipschitz-2}{2.}{\emph{Sur des séries relatives à la théorie des nombres.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 89, S. 948--950 und 985--987; 1879.}

\BEntry{Lipschitz-3}{3.}{\emph{Sur une Communication de M. de Jonquières relative aux nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 95, S. 1344--1346 und Bd. 96, S. 58--61; 1882 und 1883.}

\BEntry{Lipschitz-4}{4.}{\emph{Addition à une Note sur les nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 96, S. 114--115; 1883.}

\BEntry{Lipschitz-5}{5.}{\emph{Application d'une méthode donnée par Legendre.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 96, S. 327--329; 1883.}

\BEntry{Lipschitz-6}{6.}{\emph{Beiträge zur Kenntniss der Bernouillischen} (sic!) Zahlen. Journal für die reine und angewandte Mathematik, Bd. 96, S. 1--16; 1884.}

\BEntry{Lipschitz-7}{7.}{\emph{Untersuchungen der Eigenschaften einer Gattung von unendlichen Reihen.} Journal für die reine und angewandte Mathematik, Bd. 105, S. 127--156; 1889.}

\BEntry{Lipschitz-8}{8.}{\emph{Bemerkung zu dem Aufsatze: Untersuchung der Eigenschaften einer Gattung von unendlichen Reihen.} Journal für die reine und angewandte Mathematik, Bd. 106, S. 27--29; 1890.}

\AHead{\Pg{939}Littlewood, J. E.}

\BEntry{Littlewood-1}{1.}{\emph{On the Dirichlet Series and Asymptotic Expansions of Integral Functions of the Zero Order.} Proceedings of the London Mathematical Society, Ser. 2, Bd. 7, S. 209--262; 1909.}

\AHead{Lorenz, L.}

\BEntry{Lorenz-1}{1.}{Om Primtalrækken. Tidsskrift for Mathematik, Ser. 4, Bd. 2, S. 1 bis 3; 1878.}

\BEntry{Lorenz-2}{2.}{\emph{Analytiske Undersøgelser over Primtalmængderne.} Det Kongelige Danske Videnskabernes Selskabs Skrifter, naturvidenskabelig og mathematisk Afdeling, Ser. 6, Bd. 5, S. 427--450; 1889--1891.}

\AHead{Lucas, E.}

\BEntry{Lucas-1}{1.}{\emph{Note sur l'application des séries récurrentes à la recherche de la loi de distribution des nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 82, S. 165--167; 1876.}

\AHead{Lugli, A.}

\BEntry{Lugli-1}{1.}{\emph{Sul numero dei numeri primi da 1 ad $n$.} Giornale di Matematiche, Bd. 26, S. 86--95; 1888.}

\AHead{Maillet, E.}

\BEntry{Maillet-1}{1.}{\emph{Nombres entiers $N$ jouissant de cette propriété que les $\varphi(N)$ nombres premiers à $N$ et non supérieurs à $N$ soient tous des nombres premiers.} [Antwort auf Frage 1656 von de Rocquigny.] L'Intermédiaire des Mathématiciens, Bd. 7, S. 254; 1900.}

\AHead{Majol, E.-A.}

\BEntry{Majol-1}{1.}{\emph{Question 1814.} L'Intermédiaire des Mathématiciens, Bd. 7, S. 122 bis 123; 1900.}

\AHead{Malmstén, C. J.}

\BEntry{Malmsten-1}{1.}{\emph{Specimen analyticum, theoremata quaedam nova de integralibus definitis, summatione serierum earumque in alias series transformatione exhibens.} Dissertation, 84 S. Upsala; 1842.}

\BEntry{Malmsten-2}{2.}{\emph{De integralibus quibusdam definitis, seriebusque infinitis.} Journal für die reine und angewandte Mathematik, Bd. 38, S. 1--39; 1849.}

\AHead{Von Mangoldt, H.}

\BEntry{VonMangoldt-1}{1.}{\emph{Auszug aus einer Arbeit unter dem Titel: Zu Riemann's Abhandlung „Über die Anzahl der Primzahlen unter einer gegebenen Grösse“.} a) Sitzungsberichte der Königlich Preussischen Akademie der Wissenschaften zu Berlin, Jahrgang 1894, S. 883--896. b) Mathematische und naturwissenschaftliche Mittheilungen aus den Sitzungsberichten der Königlich Preussischen Akademie der Wissenschaften zu Berlin, Jahrgang 1894, S. 337--350.}

\BEntry{VonMangoldt-2}{\Pg{940}2.}{\emph{Zu Riemanns Abhandlung „Ueber die Anzahl der Primzahlen unter einer gegebenen Grösse“.} Journal für die reine und angewandte Mathematik, Bd. 114, S. 255--305; 1895.}

\BEntry{VonMangoldt-3}{3.}{\emph{Extrait d'un travail intitulé Sur le Mémoire de Riemann relatif au nombre des nombres premiers inférieurs à une grandeur donnée.} [Übersetzung von \textbf{1}, verfasst von L. Laugel.] Annales scientifiques de l'École Normale supérieure, Ser. 3, Bd. 13, S. 61--78; 1896.}

\BEntry{VonMangoldt-4}{4.}{Beweis der Gleichung $\sum\limits_{k=1}^{\infty}\frac{\mu(k)}{k}=0$. a) Sitzungsberichte der Königlich Preussischen Akademie der Wissenschaften zu Berlin, Jahrgang 1897, S. 835--852. b) Mathematische und naturwissenschaftliche Mittheilungen aus den Sitzungsberichten der Königlich Preussischen Akademie der Wissenschaften zu Berlin, Jahrgang 1897, S. 493--510.}

\BEntry{VonMangoldt-5}{5.}{\emph{Démonstration de l'équation} $\sum\limits_{k=1}^{\infty}\frac{\mu(k)}{k}=0$. [Übersetzung von \textbf{4}, verfasst von L. Laugel.] Annales scientifiques de l'École Normale supérieure, Ser. 3, Bd. 15, S. 431--454; 1898.}

\BEntry{VonMangoldt-6}{6.}{\emph{Ueber eine Anwendung der Riemannschen Formel für die Anzahl der Primzahlen unter einer gegebenen Grenze.} Journal für die reine und angewandte Mathematik, Bd. 119, S. 65--71; 1898.}

\BEntry{VonMangoldt-7}{7.}{\emph{Zur Verteilung der Nullstellen der Riemannschen Funktion} $\xi(t)$. Mathematische Annalen, Bd. 60, S. 1--19; 1905.}

\AHead{Mansion, P.}

\BEntry{Mansion-1}{1.}{\emph{Démonstration simplifiée du théorème de Dirichlet sur la progression arithmétique; par Ch.-J. de la Vallée Poussin, professeur d'analyse à l'Université de Louvain. Rapport.} Bulletin de l'Académie royale des Sciences, des Lettres et des Beaux-Arts de Belgique, Ser. 3, Bd. 31, S. 19--24; 1896.}

\BEntry{Mansion-2}{2.}{\emph{Rapport sur la quatrième partie des Recherches analytiques sur la théorie des nombres premiers de M. Ch.-J. de Vallée Poussin\Sic{60}.} Annales de la Société scientifique de Bruxelles, Bd. 22, Teil 1, S. 1--3; 1898.}

\BEntry{Mansion-3}{3.}{\emph{Sur la fonction $\zeta(s)$ de Riemann et le nombre des nombres premiers inférieurs à une limite donnée; par Ch.-J. de la Vallée Poussin. Rapport.} Bulletin de l'Académie royale des Sciences, des Lettres et des Beaux-Arts de Belgique, Ser. 3, Bd. 36, S. 10--21; 1898.}

\AHead{Märcker, E. F.}

\BEntry{Marcker-1}{1.}{Ueber Primzahlen. Journal für die reine und angewandte Mathematik, Bd. 20, S. 350--359; 1840.}

\AHead{\Pg{941}Markoff, A. A.}

\BEntry{Markoff-1}{1.}{\emph{Démonstration d'un théorème de Tchébychef. (Extrait des papiers laissés par l'auteur.)} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 120, S. 1032--1034; 1895.}

\BEntry{Markoff-2}{2.}{\emph{Über die Primteiler der Zahlen von der Form} $1+4x^2$. Nachrichten der Kaiserlichen Akademie der Wissenschaften zu St. Petersburg, Ser. 5, Bd. 3, S. 55--58; 1895. [Russisch.]}

\AHead{Mathews, G. B.}

\BEntry{Mathews-1}{1.}{\emph{Theory of numbers}, Bd. 1. Cambridge (Deighton, Bell and Co.); 1892.}

\AHead{Meissel, E.}

\BEntry{Meissel-1}{1.}{\emph{Observationes quaedam in theoria numerorum.} a) Berlin (typis A. G. Haynii), 16 S.; 1850. b) Journal für die reine und angewandte Mathematik, Bd. 48, S. 301--316; 1854.}

\BEntry{Meissel-2}{2.}{\emph{Beiträge zur Analysis der Zahlen.} Programm der Realschule zu Iserlohn, S. 1--26; 1866.}

\BEntry{Meissel-3}{3.}{\emph{Ueber die exacte Bestimmung der Primzahlenmenge innerhalb gegebener Grenzen.} Bericht über die Provinzial-Gewerbeschule zu Iserlohn von Michaelis 1868 bis Michaelis 1869, S. 3--14; 1869.}

\BEntry{Meissel-4}{4.}{\emph{Ueber die Bestimmung der Primzahlmenge innerhalb gegebener Grenzen.} Mathematische Annalen, Bd. 2, S. 636--642; 1870.}

\BEntry{Meissel-5}{5.}{\emph{Berechnung der Menge von Primzahlen, welche innerhalb der ersten Hundert Millionen natürlicher Zahlen vorkommen.} Mathematische Annalen, Bd. 3, S. 523--525; 1871.}

\BEntry{Meissel-6}{6.}{Ueber Primzahlmengen. Mathematische Annalen, Bd. 21, S. 304; 1883.}

\BEntry{Meissel-7}{7.}{\emph{Über die relative Menge gewisser Formprimzahlen innerhalb beträchtlicher Zahlenräume.} Jahres-Bericht über die Ober-Realschule in Kiel während des Schuljahres $18^{83}|_{84}$, S. 1--8; 1884.}

\BEntry{Meissel-8}{8.}{\emph{Berechnung der Menge von Primzahlen, welche innerhalb der ersten Milliarde natürlicher Zahlen vorkommen.} Mathematische Annalen, Bd. 25, S. 251--257; 1885.}

\AHead{Mellin, Hj.}

\BEntry{Mellin-1}{1.}{\emph{Über eine Verallgemeinerung der Riemannschen Function} $\zeta(s)$. Acta societatis scientiarum fennicae, Bd. 24, No. 10, 50 S.; 1899.}

\BEntry{Mellin-2}{2.}{\emph{Eine Formel für den Logarithmus transcendenter Funktionen von endlichem Geschlecht.} Acta societatis scientiarum fennicae, Bd. 29, No. 4, 50 S.; 1900.}

\BEntry{Mellin-3}{3.}{\emph{Eine Formel für den Logarithmus transcendenter Functionen von endlichem Geschlecht.} Acta Mathematica, Bd. 25, S. 165--183; 1902.}

\BEntry{Mellin-4}{4.}{\emph{Die Dirichletschen Reihen, die zahlentheoretischen Funktionen und die unendlichen Produkte von endlichem Geschlecht.} Acta societatis scientiarum fennicae, Bd. 31, No. 2, 48 S.; 1903.}

\BEntry{Mellin-5}{\Pg{942}5.}{\emph{Die Dirichlet'schen Reihen, die zahlentheoretischen Funktionen und die unendlichen Produkte von endlichem Geschlecht.} Acta Mathematica, Bd. 28, S. 37--64; 1904.}

\BEntry{Mellin-6}{6.}{\emph{Grundzüge einer einheitlichen Theorie der Gamma- und der hypergeometrischen Funktionen.} Annales academiae scientiarum fennicae, Ser. A, Bd. 1, No. 3, 54 S.; 1909.}

\AHead{Merrifield, C. W.}

\BEntry{Merrifield-1}{1.}{\emph{Question 2536.} The Educational Times and Journal of the College of Preceptors, Bd. 20, S. 208; 1868.}

\BEntry{Merrifield-2}{2.}{\emph{Solution of the question 2536.} a) Mathematical questions with their solutions, reprinted from the “Educational Times“, Ser. 1, Bd. 9, S. 85--86; 1868. b) The Educational Times and Journal of the College of Preceptors, Bd. 21, S. 43; 1869.}

\BEntry{Merrifield-3}{3.}{\emph{The Sums of the Series of Reciprocals of the Prime Numbers and of their Powers.} Proceedings of the Royal Society of London, Bd. 33, S. 4--10; 1882.}

\AHead{Mertens, F.}

\BEntry{Mertens-1}{1.}{\emph{Ueber einige asymptotische Gesetze der Zahlentheorie.} Journal für die reine und angewandte Mathematik, Bd. 77, S. 289--338; 1874.}

\BEntry{Mertens-2}{2.}{\emph{Ein Beitrag zur analytischen Zahlentheorie.} Journal für die reine und angewandte Mathematik, Bd. 78, S. 46--62; 1874.}

\BEntry{Mertens-3}{3.}{\emph{Ueber die Convergenz einer aus Primzahlpotenzen gebildeten unendlichen Reihe.} Nachrichten von der Königlichen Gesellschaft der Wissenschaften und der Georg-Augusts-Universität zu Göttingen, Jahrgang 1887, S. 265--269.}

\BEntry{Mertens-4}{4.}{Über Dirichlet'sche Reihen. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 104, Abth. 2 a, S. 1093--1153; 1895.}

\BEntry{Mertens-5}{5.}{\emph{Über das Nichtverschwinden Dirichlet'scher Reihen mit reellen Gliedern.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 104, Abth. 2 a, S. 1158--1166; 1895.}

\BEntry{Mertens-6}{6.}{\emph{Ueber Multiplication und Nichtverschwinden Dirichletscher Reihen.} Journal für die reine und angewandte Mathematik, Bd. 117, S. 169--184; 1897.}

\BEntry{Mertens-7}{7.}{\emph{Über Dirichlet's Beweis des Satzes, dass jede unbegrenzte ganzzahlige arithmetische Progression, deren Differenz zu ihren Gliedern theilerfremd ist, unendlich viele Primzahlen enthält.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 106, Abth. 2 a, S. 254--286; 1897.}

\BEntry{Mertens-8}{\Pg{943}8.}{\emph{Über eine zahlentheoretische Function.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 106, Abth. 2a, S. 761--830; 1897.}

\BEntry{Mertens-9}{9.}{\emph{Über eine Eigenschaft der Riemann'schen $\zeta$-Function.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 107, Abth. 2a, S. 1429--1434; 1898.}

\BEntry{Mertens-10}{10.}{\emph{Eine asymptotische Aufgabe.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 108, Abth. 2a, S. 32--37; 1899.}

\BEntry{Mertens-11}{11.}{\emph{Beweis, dass jede lineare Function mit ganzen complexen theilerfremden Coëfficienten unendlich viele complexe Primzahlen darstellt.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 108, Abth. 2a, S. 517--556; 1899.}

\BEntry{Mertens-12}{12.}{\emph{Über einen Satz von Dirichlet.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 109, Abth. 2a, S. 415--480; 1900.}

\BEntry{Mertens-13}{13.}{\emph{Dowód, że każda funkcya liniowa o spółczynnikach całkowitych zespolonych i niespółdzielnych przedstawia nieskończenie wiele liczb pierwszych.} [Übersetzung von \textbf{11}.] Prace matematyczno-fizyczne, Bd. 11, S. 194--222; 1900.}

\AHead{Meyer, A.}

\BEntry{Meyer-1}{1.}{\emph{Ueber einen Satz von Dirichlet.} Journal für die reine und angewandte Mathematik, Bd. 103, S. 98--117; 1888.}

\AHead{Minin, A. P.}

\BEntry{Minin-1}{1.}{\emph{Reihe von Funktionen $(n+1-x)$ für die Entwickelung der Funktion $\Theta(n)$, welche die Anzahl der Primzahlen darstellt, welche nicht grösser als $n$ sind.} Arbeiten der physikalischen Sektion der Kaiserlichen Gesellschaft der Freunde der Naturkunde, Anthropologie und Ethnographie an der Kaiserlichen Universität zu Moskau, Bd. 9, Heft 2 S. 21; 1898. [Russisch.]}

\AHead{Möbius, A. F.}

\BEntry{Mobius-1}{1.}{\emph{Über eine besondere Art von Umkehrung der Reihen.} a) Journal für die reine und angewandte Mathematik, Bd. 9, S. 105--123; 1832. b) Gesammelte Werke, Bd. 4, S. 589--612; 1887.}

\AHead{Moreau, C.}

\BEntry{Moreau-1}{1.}{\emph{Extrait d'une Lettre.} Nouvelles Annales de Mathématiques, Ser. 2, Bd. 12, S. 322--324; 1873.}

\AHead{\Pg{944}Moret, F.}

\BEntry{Moret-1}{1.}{\emph{Mémoire sur la théorie des nombres premiers considérés dans les progressions arithmétiques.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 56, S. 349 bis 350; 1863.}

\AHead{Moschcowitsch, A.}

\BEntry{Moschcowitsch-1}{1.}{\emph{Über eine arithmetische Aufgabe.} Bote der Experimentalphysik und elementaren Mathematik, Bd. 25, S. 270--279; 1901. [Russisch.]}

\AHead{Nielsen, N.}

\BEntry{Nielsen-1}{1.}{\emph{Theorie des Integrallogarithmus und verwandter Transzendenten.} Leipzig (Teubner); 1906.}

\BEntry{Nielsen-2}{2.}{\emph{Sur la convergence uniforme d'une classe de séries infinies.} Annali di Matematica pura ed applicata, Ser. 3, Bd. 15, S. 275--282; 1908.}

\BEntry{Nielsen-3}{3.}{\emph{Lehrbuch der unendlichen Reihen.} Leipzig und Berlin (Teubner); 1909.}

\BEntry{Nielsen-4}{4.}{\emph{Note sur les intégrales d'Euler et de Weierstrass concernant la fonction gamma.} Nieuw Archief voor Wiskunde, Ser. 2, Bd. 8, S. 315--325; 1909.}

\AHead{Olbers, W. und Bessel, F. W.}

\BEntry{Olbers-1}{1.}{\emph{Briefwechsel zwischen W. Olbers und F. W. Bessel.} Herausgegeben von A. Erman. Bd. 1. Leipzig (Avenarius und Mendelssohn); 1852.}

\AHead{Oppermann, L.}

\BEntry{Oppermann-1}{1.}{\emph{Om vor Kundskab om Primtallenes Mængde mellem givne Grændser.} Oversigt over det Kongelige Danske Videnskabernes Selskabs Forhandlinger og dets Medlemmers Arbejder, Jahrgang 1882, S. 169 bis 179; 1882--1883.}

\BEntry{Oppermann-2}{2.}{\emph{Remarques sur notre connaissance des nombres premiers et de la loi de leur fréquence.} Oversigt over det Kongelige Danske Videnskabernes Selskabs Forhandlinger og dets Medlemmers Arbejder, Jahrgang 1882, Résumé du Bulletin de l'Académie Royale Danoise des Sciences et des Lettres pour l'année 1882, S. 9--12; 1882--1883.}

\AHead{Paci, P.}

\BEntry{Paci-1}{1.}{\emph{Sul numero dei numeri primi inferiori ad un dato numero.} Parma (Tipografia della Società fra gli Operai-tipografi), 10 S.; 1879.}

\AHead{Pascal, E.}

\BEntry{Pascal-1}{1.}{\emph{Repertorio di matematiche superiori (definizioni, formole, teoremi, cenni bibliografici)}, Bd. 1. Mailand (Hoepli); 1898.}

\BEntry{Pascal-2}{\Pg{945}2.}{\emph{Repertorium der höheren Mathematik (Definitionen, Formeln, Theoreme, Literatur)} [Übersetzung von \textbf{1}, verfasst von A. Schepp], Bd. 1. Leipzig (Teubner); 1900.}

\BEntry{Pascal-3}{3.}{\emph{Repertoryum matematyki wyższej} [Übersetzung von \textbf{1}, verfasst von S. Dickstein], Bd. 1. Warschau (Verlag der Redaktion der „Wiadomości matematyczne“); 1900.}

\AHead{Pellet, A.}

\BEntry{Pellet-1}{1.}{\emph{Sur la fonction $\Gamma$ et ses analogues.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 136, S. 1052--1053; 1903.}

\BEntry{Pellet-2}{2.}{\emph{Sur un théorème de Lejeune-Dirichlet.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 136, S. 1235 bis 1236; 1903.}

\BEntry{Pellet-3}{3.}{\emph{Question 3018.} L'Intermédiaire des Mathématiciens, Bd. 13, S. 36; 1906.}

\BEntry{Pellet-4}{4.}{\emph{Produit infini.} [Antwort auf Frage 3018 von Pellet.] L'Intermédiaire des Mathématiciens, Bd. 13, S. 254--255; 1906.}

\BEntry{Pellet-5}{5.}{\emph{Sur les fonctions $\zeta$.} Association Française pour l'avancement des sciences. Compte rendu de la 35\textsuperscript{e} session (Lyon; 1906), Teil 2, S. 20 bis 25; 1907.}

\BEntry{Pellet-6}{6.}{Identité. [Antwort auf Frage 1069 von Rosace.] L'Intermédiaire des Mathématiciens, Bd. 14, S. 175--177; 1907.}

\BEntry{Pellet-7}{7.}{\emph{Sur les fonctions $\zeta(a, s)$.} Association Française pour l'avancement des sciences. Compte rendu de la 37\textsuperscript{e} session (Clermont-Ferrand; 1908), S. 31--32; 1909.}

\AHead{Perott, J.}

\BEntry{Perott-1}{1.}{\emph{Sur l'infinité de la suite des nombres premiers.} Bulletin des Sciences mathématiques et astronomiques, Ser. 2, Bd. 5, Teil 1, S. 183 bis 184; 1881.}

\BEntry{Perott-2}{2.}{\emph{Remarque du sujet\Sic{61} du théorème d'Euclide sur l'infinité du nombre des nombres premiers.} American Journal of Mathematics, Bd. 11, S. 99--138 und Bd. 13, S. 235--308; 1889 und 1891.}

\AHead{Perron, O.}

\BEntry{Perron-1}{1.}{\emph{Zur Theorie der Dirichletschen Reihen.} Journal für die reine und angewandte Mathematik, Bd. 134, S. 95--143; 1908.}

\AHead{Perwuschin, I. M.}

\BEntry{Perwuschin-1}{1.}{\emph{Zahlentheoretische Aufgabe. Eine Formel für Primzahlen.} Nachrichten der physiko-mathematischen Gesellschaft der Kaiserlichen Universität zu Kasan, Ser. 2, Bd. 1, Teil 2, S. 70--71; 1891. [Russisch.]}

\BEntry{Perwuschin-2}{2.}{\emph{Les formules pour la détermination approximative des nombres premiers, de leur somme et de leur différence d'après le numéro de ces nombres.} Nachrichten der physiko-mathematischen Gesellschaft der Kaiserlichen Universität zu Kasan, Ser. 2, Bd. 4, Teil 2, S. 94--96; 1894.}

\BEntry{Perwuschin-3}{\Pg{946}3.}{\emph{Formule pour la détermination approximative des nombres premiers, de leur somme et de leur différence d'après le numéro de ces nombres.} Verhandlungen des ersten internationalen Mathematiker-Kongresses in Zürich vom 9. bis 11. August 1897, S. 166--167. Leipzig (Teubner); 1898.}

\AHead{Petersen, J.}

\BEntry{Petersen-1}{1.}{Om Primtal. Tidsskrift for Mathematik, Ser. 4, Bd. 6, S. 138--143; 1882.}

\BEntry{Petersen-2}{2.}{Mindre Meddelelser. Forhandlingerne ved de Skandinaviske Naturforskeres 14. Møde i Kjøbenhavn den 4--9. Juli 1892, S. 354--355. Kopenhagen; 1892.}

\BEntry{Petersen-3}{3.}{\emph{Forelæsninger over Funktionsteori.} Kopenhagen (Schønberg); 1895.}

\BEntry{Petersen-4}{4.}{\emph{Vorlesungen über Funktionstheorie.} [Übersetzung von \textbf{3}.] Kopenhagen (Høst); 1898.}

\AHead{Pexider, J. V.}

\BEntry{Pexider-1}{1.}{\emph{Anzahl der Primzahlen unter einer gegebenen Grenze.} Mitteilungen der Naturforschenden Gesellschaft in Bern, Jahrgang 1906, S. 82--91; 1907.}

\AHead{Pfeiffer, E.}

\BEntry{Pfeiffer-1}{1.}{\emph{Über die Periodicität in der Teilbarkeit der Zahlen und über die Verteilung der Klassen positiver quadratischer Formen auf ihre Determinanten.} Jahresbericht der Pfeiffer'schen Lehr- und Erziehungs-Anstalt zu Jena über das Schuljahr von Ostern 1885 bis Ostern 1886, S. 1--21; 1886.}

\AHead{Phragmén, E.}

\BEntry{Phragmen-1}{1.}{\emph{Sur le logarithme intégral et la fonction $f(x)$ de Riemann.} Öfversigt af Kongl. Vetenskaps-Akademiens Förhandlingar, Stockholm, Bd. 48, S. 599--616; 1891--1892.}

\BEntry{Phragmen-2}{2.}{\emph{Über die Berechnung der einzelnen Glieder der Riemann'schen Primzahlformel.} Öfversigt af Kongl. Vetenskaps-Akademiens Förhandlingar, Stockholm, Bd. 48, S. 721--744; 1891--1892.}

\BEntry{Phragmen-3}{3.}{\emph{Sur la distribution des nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 114, S. 337 bis 340; 1892.}

\BEntry{Phragmen-4}{4.}{\emph{Sur un théorème de Dirichlet.} Öfversigt af Kongl. Vetenskaps-Akademiens Förhandlingar, Stockholm, Bd. 49, S. 199--206; 1892--1893.}

\BEntry{Phragmen-5}{5.}{\emph{Sur une loi de symétrie relative à certaines formules asymptotiques.} Öfversigt af Kongl. Vetenskaps-Akademiens Förhandlingar, Stockholm, Bd. 58, S. 189--202; 1901--1902.}

\AHead{Piarron de Mondésir, É. S.}

\BEntry{PiarrondeMondesir-1}{1.}{\emph{Sur les nombres premiers. Formules pour le calcul exact de la totalité des nombres premiers compris entre $0$ et un nombre pair quelconque $2N$.} Association Française pour l'avancement des sciences. Compte rendu de la 6\textsuperscript{e} session (Le Havre; 1877), S. 79--92; 1878.}

\AHead{\Pg{947}Piltz, A.}

\BEntry{Piltz-1}{1.}{\emph{Ueber das Gesetz, nach welchem die mittlere Darstellbarkeit der natürlichen Zahlen als Produkte einer gegebenen Anzahl Faktoren mit der Grösse der Zahlen wächst.} Inauguraldissertation, 31 S. Berlin; 1881.}

\BEntry{Piltz-2}{2.}{\emph{Über die Häufigkeit der Primzahlen in arithmetischen Progressionen und über verwandte Gesetze.} Habilitationsschrift, 48 S. Jena; 1884.}

\BEntry{Piltz-3}{3.}{\emph{Ueber zahlentheoretische Interferenzerscheinungen.} Sitzungsberichte der Jenaischen Gesellschaft für Medicin und Naturwissenschaft für das Jahr 1885 (Jenaische Zeitschrift für Naturwissenschaft, Bd. 19, Supplement), S. 42--43; 1885.}

\BEntry{Piltz-4}{4.}{\emph{Eine Mittheilung aus der Zahlentheorie.} Verhandlungen der Gesellschaft Deutscher Naturforscher und Ärzte, 64. Versammlung, Teil 2, S. 15--16; 1892.}

\AHead{Pincherle, S.}

\BEntry{Pincherle-1}{1.}{\emph{Sulle funzioni analitiche semplici (sunto).} Rendiconto delle sessioni della R. Accademia delle Scienze dell'Istituto di Bologna, Ser. 2, Bd. 12, S. 47--48; 1908.}

\BEntry{Pincherle-2}{2.}{\emph{Alcune spigolature nel campo delle funzioni determinanti.} Atti del IV Congresso Internazionale dei Matematici (Roma, 6--11 Aprile 1908), Bd. 2, S. 44--48. Rom (Tipografia della R. Accademia dei Lincei); 1909.}

\AHead{Poincaré, H.}

\BEntry{Poincare-1}{1.}{\emph{Sur la distribution des nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 113, S. 819; 1891.}

\BEntry{Poincare-2}{2.}{\emph{Extension aux nombres premiers complexes des théorèmes de M. Tchebicheff.} Journal de Mathématiques pures et appliquées, Ser. 4, Bd. 8, S. 25--68; 1892.}

\AHead{De Polignac, A.}

\BEntry{DePolignac-1}{1.}{\emph{Recherches nouvelles sur les nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 29, S. 397--401; 1849.}

\BEntry{DePolignac-2}{2.}{\emph{Rectification à une précédente communication relative à la théorie des nombres.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 29, S. 738--739; 1849.}

\BEntry{DePolignac-3}{3.}{\emph{Recherches nouvelles sur les nombres premiers.} Paris (Bachelier), 28 S.; 1851.}

\BEntry{DePolignac-4}{4.}{\emph{Nouvelles recherches sur les nombres premiers.} Journal de Mathématiques pures et appliquées, Ser. 1, Bd. 19, S. 305--333; 1854.}

\BEntry{DePolignac-5}{5.}{\emph{Nouvelles recherches sur les nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 45, S. 406--410 und 431--434; 1857.}

\BEntry{DePolignac-6}{\Pg{948}6.}{\emph{Recherches sur les nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 45, S. 575 bis 580; 1857.}

\BEntry{DePolignac-7}{7.}{\emph{Recherches nouvelles sur les nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 45, S. 882--886; 1857.}

\BEntry{DePolignac-8}{8.}{\emph{Sur quelques formules très-générales qui se présentent dans la théorie des nombres premiers.} Mémoires de l'Académie Impériale des Sciences, Inscriptions et Belles-Lettres de Toulouse, Ser. 5, Bd. 1, S. 308--334; 1857.}

\BEntry{DePolignac-9}{9.}{\emph{Recherches nouvelles sur les nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 49, S. 350--352; 1859.}

\BEntry{DePolignac-10}{10.}{\emph{Nouvelles recherches sur les nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 49, S. 386--390; 1859.}

\BEntry{DePolignac-11}{11.}{\emph{Recherches sur les nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 49, S. 624--628 und 724--729; 1859.}

\BEntry{DePolignac-12}{12.}{\emph{Sur le nombre de nombres premiers d'une classe déterminée compris entre deux limites finies données.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 50, S. 575 bis 579; 1860.}

\BEntry{DePolignac-13}{13.}{\emph{Note sur les nombres premiers des différentes classes par rapport à la raison d'une progression arithmétique donnée.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 54, S. 158--159; 1862.}

\AHead{Poretzky, P. S.}

\BEntry{Poretzky-1}{1.}{\emph{Zur Lehre von den Primzahlen.} Sitzungsberichte der Sektion der physikalisch-mathematischen Wissenschaften der Naturforschenden Gesellschaft an der Kaiserlichen Universität zu Kasan, Ser. 1, Bd. 6, S. 52 bis 142; 1888. [Russisch.]}

\AHead{Poukka, K. A.}

\BEntry{Poukka-1}{1.}{\emph{Über die Cauchy'schen reziproken Funktionen und deren Anwendung auf die analytische Fortsetzung der Taylor'schen Reihe.} Dissertation, 49 S. Helsingfors; 1907.}

\AHead{Preobrajensky, P. W.}

\BEntry{Preobrajensky-1}{1.}{\emph{Über die Anzahl der Primzahlen und zusammengesetzten Zahlen zwischen gegebenen Grenzen.} Mathematische Sammlung, herausgegeben von der Mathematischen Gesellschaft in Moskau, Bd. 13, S. 707--738; 1888. [Russisch.]}

\BEntry{Preobrajensky-2}{\Pg{949}2.}{\emph{Das Prinzip der Knotenpunkte.} Sitzungsberichte der Sektion der physikalisch-mathematischen Wissenschaften der Naturforschenden Gesellschaft an der Kaiserlichen Universität zu Kasan, Ser. 1, Bd. 7, S. 5--41; 1889. [Russisch.]}

\BEntry{Preobrajensky-3}{3.}{\emph{Über ein merkwürdiges Maximum der Riemann'schen Funktion, welche die Anzahl der Primzahlen darstellt, welche nicht grösser als eine gegebene Grösse sind.} Arbeiten der physikalischen Sektion der Kaiserlichen Gesellschaft der Freunde der Naturkunde, Anthropologie und Ethnographie an der Kaiserlichen Universität zu Moskau, Bd. 5, Heft 1, S. 27--28; 1892. [Russisch.]}

\AHead{Preyer, W.}

\BEntry{Preyer-1}{1.}{\emph{Über den Ursprung des Zahlbegriffs aus dem Tonsinn und über das Wesen der Primzahlen.} Hamburg und Leipzig (Voss), 36 S.; 1891.}

\AHead{Pringsheim, A.}

\BEntry{Pringsheim-1}{1.}{\emph{Zur Theorie der Dirichlet'schen Reihen.} Mathematische Annalen, Bd. 37, S. 38--60; 1890.}

\AHead{Remak, R.}

\BEntry{Remak-1}{1.}{\emph{Elementare Verallgemeinerung einer bekannten Eigenschaft der Zahl 30.} Archiv der Mathematik und Physik, Ser. 3, Bd. 15, S. 186 bis 193; 1909.}

\AHead{Riemann, B.}

\BEntry{Riemann-1}{1.}{\emph{Ueber die Anzahl der Primzahlen unter einer gegebenen Grösse.} a) Monatsberichte der Königlichen Preussischen Akademie der Wissenschaften zu Berlin aus dem Jahre 1859, S. 671--680; 1860. b) Gesammelte mathematische Werke und wissenschaftlicher Nachlass, 1. Aufl., S. 136--144; 1876. c) Gesammelte mathematische Werke und wissenschaftlicher Nachlass, 2. Aufl., S. 145--155; 1892.}

\BEntry{Riemann-2}{2.}{\emph{Sur le nombre des nombres premiers inférieurs à une grandeur donnée.} [Übersetzung von 1, verfasst von L. Laugel.] a) Paris (Gauthier-Villars), 23 S.; 1895. b) Œuvres mathématiques, S. 165 bis 176; 1898.}

\AHead{Riesz, M.}

\BEntry{Riesz-1}{1.}{\emph{Sur les séries de Dirichlet.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 148, S. 1658--1660; 1909.}

\BEntry{Riesz-2}{2.}{\emph{Sur la sommation des séries de Dirichlet.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 149, S. 18 bis 21; 1909.}

\AHead{De Rocquigny, G.}

\BEntry{DeRocquigny-1}{1.}{\emph{Question 1656.} L'Intermédiaire des Mathématiciens, Bd. 6, S. 243; 1899.}

\AHead{\Pg{950}Rogel, F.}

\BEntry{Rogel-1}{1.}{\emph{Die Bestimmung der Anzahl Primzahlen, welche nicht grösser als eine gegebene Zahl sind.} Archiv der Mathematik und Physik, Ser. 2, Bd. 7, S. 381--388; 1889.}

\BEntry{Rogel-2}{2.}{\emph{Zur Bestimmung der Anzahl Primzahlen unter gegebenen Grenzen.} Mathematische Annalen, Bd. 36, S. 304--315; 1890.}

\BEntry{Rogel-3}{3.}{Über Primzalmengen (sic!). Sitzungsberichte der königlich böhmischen Gesellschaft der Wissenschaften, mathematisch-naturwissenschaftliche Classe, Jahrgang 1895, No. 22, 11 S.}

\BEntry{Rogel-4}{4.}{\emph{Entwicklungen einiger zahlentheoretischen Functionen in unendliche Reihen.} Sitzungsberichte der königlich böhmischen Gesellschaft der Wissenschaften, mathematisch-naturwissenschaftliche Classe, Jahrgang 1897, No. 46, 26 S.}

\BEntry{Rogel-5}{5.}{\emph{Transformationen arithmetischer Reihen.} Sitzungsberichte der königlich böhmischen Gesellschaft der Wissenschaften, mathematisch-naturwissenschaftliche Classe, Jahrgang 1897, No. 51, 31 S.}

\BEntry{Rogel-6}{6.}{\emph{Recursive Bestimmung der Anzahl Primzahlen unter gegebenen Grenzen.} Sitzungsberichte der königlich böhmischen Gesellschaft der Wissenschaften, mathematisch-naturwissenschaftliche Classe, Jahrgang 1899, No. 22, 20 S.}

\BEntry{Rogel-7}{7.}{\emph{Die Bestimmung der Anzal} (sic!) \emph{der unter einer gegebenen Grenze liegenden Primzalen} (sic!). Archiv der Mathematik und Physik, Ser. 2, Bd. 17, S. 225--237; 1900.}

\AHead{Rosace\footnote{Pseudonym von E. Cesàro.}.}

\BEntry{Rosace-1}{1.}{\emph{Question 1069.} L'Intermédiaire des Mathématiciens, Bd. 4, S. 122 und Bd. 14, S. 74--75; 1897 und 1907.}

\AHead{Von Schaper, H.}

\BEntry{VonSchaper-1}{1.}{\emph{Ueber die Theorie der Hadamard'schen Funktionen und ihre Anwendung auf das Problem der Primzahlen.} Inauguraldissertation, 68 S. Göttingen; 1898.}

\AHead{Schapira, H.}

\BEntry{Schapira-1}{1.}{\emph{Cribrum algebraicum oder die cofunctionale Entstehung der Primzahlen.} Jahresbericht der Deutschen Mathematiker-Vereinigung, Bd. 5, Heft 1, S. 69--72; 1901.}

\AHead{Schatunowsky, S.}

\BEntry{Schatunowsky-1}{1.}{\emph{Aufgabe No. 446.} Bote der Experimentalphysik und elementaren Mathematik, Bd. 14, S. 65; 1893. [Russisch.]}

\BEntry{Schatunowsky-2}{2.}{\emph{Lösung der Aufgabe No. 446.} Bote der Experimentalphysik und elementaren Mathematik, Bd. 15, S. 276--278; 1893. [Russisch.]}

\AHead{\Pg{951}Scheffler, H.}

\BEntry{Scheffler-1}{1.}{\emph{Beleuchtung und Beweis eines Satzes aus Legendre's Zahlentheorie.} Leipzig (Förster), 40 S.; 1893.}

\AHead{Scheibner, W.}

\BEntry{Scheibner-1}{1.}{\emph{Ueber die Anzahl der Primzahlen unter einer beliebigen Grenze.} Zeitschrift für Mathematik und Physik, Bd. 5, S. 233 bis 252; 1860.}

\BEntry{Scheibner-2}{2.}{\emph{Über unendliche Reihen und deren Convergenz.} Leipzig (Hirzel), 48 S.; 1860.}

\AHead{Schering, E.}

\BEntry{Schering-1}{1.}{\emph{Beweis des Dirichletschen Satzes, dass durch jede eigentlich primitive quadratische Form unendlich viele Primzahlen dargestellt werden.} Gesammelte mathematische Werke, Bd. 2, S. 357--365; 1909.}

\AHead{Scherk, H. F.}

\BEntry{Scherk-1}{1.}{\emph{Bemerkungen über die Bildung der Primzahlen aus einander} Journal für die reine und angewandte Mathematik, Bd. 10, S. 201 bis 208; 1833.}

\AHead{Schlömilch, O.}

\BEntry{Schlomilch-1}{1.}{Lehrsatz. Archiv der Mathematik und Physik, Ser. 1, Bd. 12, S. 415; 1849.}

\BEntry{Schlomilch-2}{2.}{\emph{Ueber eine Eigenschaft gewisser Reihen.} Zeitschrift für Mathematik und Physik, Bd. 3, S. 130--132; 1858.}

\BEntry{Schlomilch-3}{3.}{\emph{Ueber die Summen von Potenzen der reciproken natürlichen Zahlen.} a) Berichte über die Verhandlungen der Königlich Sächsischen Gesellschaft der Wissenschaften zu Leipzig, mathematisch-physische Classe, Bd. 29, S. 106--109; 1877. b) Zeitschrift für Mathematik und Physik, Bd. 23, S. 135--137; 1878.}

\BEntry{Schlomilch-4}{4.}{\emph{Ueber einen zahlentheoretischen Satz von Legendre.} Zeitschrift für Mathematik und Physik, Bd. 40, S. 125; 1895.}

\AHead{Schmidt, E.}

\BEntry{Schmidt-1}{1.}{\emph{Über die Anzahl der Primzahlen unter gegebener Grenze.} Mathematische Annalen, Bd. 57, S. 195--204; 1903.}

\AHead{Schnee, W.}

\BEntry{Schnee-1}{1.}{\emph{Über irreguläre Potenzreihen und Dirichletsche Reihen. I. Teil.} Inauguraldissertation, 80 S. Berlin; 1908.}

\BEntry{Schnee-2}{2.}{\emph{Zum Konvergenzproblem der Dirichletschen Reihen.} Mathematische Annalen, Bd. 66, S. 337--349; 1909.}

\BEntry{Schnee-3}{3.}{Über Dirichlet'sche Reihen. Rendiconti del Circolo Matematico di Palermo, Bd. 27, S. 87--116; 1909.}

\AHead{\Pg{952}Schönbaum, E.}

\BEntry{Schonbaum-1}{1.}{\emph{Několik kapitol z nauky o číslech.} Časopis pro pěstování mathematiky a fysiky, Bd. 34, S. 265--300; 1905.}

\AHead{Schröder, E.}

\BEntry{Schroder-1}{1.}{\emph{Eine Verallgemeinerung der Mac-Laurin'schen Summenformel nebst Beiträgen zur Kenntniss der Bernoulli'schen Function.} Programm der Kantonsschule in Zürich, 28 S.; 1867.}

\AHead{Serret, J.-A.}

\BEntry{Serret-1}{1.}{\emph{Note sur un théorème de la théorie des nombres.} Journal de Mathématiques pures et appliquées, Ser. 1, Bd. 17, S. 186--189; 1852.}

\BEntry{Serret-2}{2.}{\emph{Cours d'algèbre supérieure.} a) 2. Aufl. Paris (Mallet-Bachelier); 1854. b) 3. Aufl., Bd. 2. Paris (Gauthier-Villars); 1866. c) 4. Aufl., Bd. 2. Paris (Gauthier-Villars); 1879. d) 5. Aufl., Bd. 2. Paris (Gauthier-Villars); 1885.}

\BEntry{Serret-3}{3.}{\emph{Handbuch der höheren Algebra,} Bd. 2. [Übersetzung von \textbf{2} b) und \textbf{2} c), verfasst von G. Wertheim.] Leipzig (Teubner). a) 1. Aufl.; 1868. b) 2. Aufl.; 1879.}

\AHead{Sierpiński, W.}

\BEntry{Sierpinski-1}{1.}{\emph{O pewnem zagadnieniu z rachunku funkcyj asymptotycznych.} Prace matematyczno-fizyczne, Bd. 17, S. 77--118; 1906.}

\BEntry{Sierpinski-2}{2.}{\emph{O sumowaniu szeregu $\sum\limits_{n>a}^{n\leq b}\tau(n)f(n)$, gdzie $\tau(n)$ oznacza liczbę rozkładów liczby $n$ na sumę kwadratów dwóch liczb całkowitych.} Prace matematyczno-fizyczne, Bd. 18, S. 1--59; 1907.}

\BEntry{Sierpinski-3}{3.}{\emph{O rozkładach liczb całkowitych na różnicę dwóch kwadratów.} Wiadomości matematyczne, Bd. 11, Supplement, S. 89--110; 1907.}

\AHead{Sludsky, T. A.}

\BEntry{Sludsky-1}{1.}{\emph{Note über die Anzahl und die Form der Primzahlen.} Mathematische Sammlung, herausgegeben von der Mathematischen Gesellschaft in Moskau, Bd. 3, Teil 1, S. 214--216; 1868. [Russisch.]}

\AHead{Smith, H. J. S.}

\BEntry{Smith-1}{1.}{\emph{On the History of the Researches of Mathematicians on the subject of the series of Prime numbers.} a) Proceedings of the Ashmolean Society, Bd. 3, S. 128--131; 1857. b) Collected Mathematical Papers, Bd. 1, S. 35--37; 1894.}

\BEntry{Smith-2}{2.}{\emph{On the Present State and Prospects of some Branches of Pure Mathematics.} Proceedings of the London Mathematical Society, Ser. 1, Bd. 8, S. 6--29; 1876--1877.}

\AHead{\Pg{953}Speckmann, G.}

\BEntry{Speckmann-1}{1.}{\emph{Beiträge zur Zahlenlehre.} Oldenburg (Eschen und Fasting), 64 S.; 1893.}

\BEntry{Speckmann-2}{2.}{\emph{Beweis des Satzes, dass jede unbegrenzte arithmetische Reihe, in welcher das Anfangsglied zur Differenz relativ prim ist, unendlich viele Primzahlen enthält.} Archiv der Mathematik und Physik, Ser. 2, Bd. 12, S. 439--441; 1894.}

\BEntry{Speckmann-3}{3.}{\emph{Zum Beweise des Satzes, dass jede unbegrenzte arithmetische Reihe, in welcher das Anfangsglied zur Differenz relativ prim ist, unendlich viele Primzahlen enthält.} Archiv der Mathematik und Physik, Ser. 2, Bd. 15, S. 326--328; 1897.}

\BEntry{Speckmann-4}{4.}{Ueber Primzahlen. Archiv der Mathematik und Physik, Ser. 2, Bd. 16, S. 335--336; 1898.}

\BEntry{Speckmann-5}{5.}{\emph{Ueber die Anzahl der Primzahlen innerhalb einer bestimmten Grenze.} Archiv der Mathematik und Physik, Ser. 2, Bd. 16, S. 447; 1898.}

\BEntry{Speckmann-6}{6.}{Ueber Primzahlmengen. Archiv der Mathematik und Physik, Ser. 2, Bd. 16, S. 447--448; 1898.}

\BEntry{Speckmann-7}{7.}{\emph{Formeln für Primzahlen.} Archiv der Mathematik und Physik, Ser. 2, Bd. 16, S. 448; 1898.}

\BEntry{Speckmann-8}{8.}{Ueber Primzahlen. Archiv der Mathematik und Physik, Ser. 2, Bd. 17, S. 119--120; 1900.}

\BEntry{Speckmann-9}{9.}{\emph{Ueber arithmetische Reihen, worin Anfangsglied und Differenz teilerfemd\Sic{62} sind.} Archiv der Mathematik und Physik, Ser. 2, Bd. 17, S. 121--122; 1900.}

\AHead{Stäckel, P.}

\BEntry{Stackel-1}{1.}{\emph{Ueber Goldbachs empirisches Theorem: Jede grade Zahl kann als Summe von zwei Primzahlen dargestellt werden.} Nachrichten der Königlichen Gesellschaft der Wissenschaften zu Göttingen, mathematisch-physikalische Klasse, Jahrgang 1896, S. 292--299.}

\AHead{Stadigh, V. E. E.}

\BEntry{Stadigh-1}{1.}{\emph{Ein Satz über Funktionen, die algebraische Differentialgleichungen befriedigen, und über die Eigenschaft der Funktion $\zeta(s)$ keiner solchen Gleichung zu genügen.} Dissertation, 46 S. Helsingfors; 1902.}

\AHead{Stanewitsch, W. I.}

\BEntry{Stanewitsch-1}{1.}{\emph{Sur un théorème arithmétique de M. Poincaré.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 114, S. 109--112; 1892.}

\BEntry{Stanewitsch-2}{2.}{\emph{Über die Note von Poincaré, welche in den Comptes rendus, 14. XII, 1891, t. 113 gedruckt ist und die Verteilung der Primzahlen behandelt.} Sitzungsberichte der Mathematischen Gesellschaft zu St. Petersburg, Jahre 1890--1899, S. 20; 1899. [Russisch.]}

\BEntry{Stanewitsch-3}{\Pg{954}3.}{\emph{Über Primzahlen von der Form $4m+1$ und $4m-1$.} Sammlung des Instituts Kaiser Alexander I der Ingenieure für Verkehrswege, Bd. 50, S. 433--439; 1899. [Russisch.]}

\AHead{Von Sterneck, R. Daublebsky.}

\BEntry{VonSterneck-1}{1.}{\emph{Über einige specielle zahlentheoretische Functionen.} Monatshefte für Mathematik und Physik, Bd. 7, S. 37--48; 1896.}

\BEntry{VonSterneck-2}{2.}{\emph{Empirische Untersuchung über den Verlauf der zahlentheoretischen Function $\sigma(n)=\sum\limits_{x=1}^{x=n}\mu(x)$ im Intervalle von 0 bis 150000.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 106, Abth. 2 a, S. 835--1024; 1897.}

\BEntry{VonSterneck-3}{3.}{\emph{Bemerkung über die Summierung einiger zahlentheoretischen Functionen.} Monatshefte für Mathematik und Physik, Bd. 9, S. 43 bis 45; 1898.}

\BEntry{VonSterneck-4}{4.}{Zur Tschebyschef'schen Primzahlentheorie. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 109, Abth. 2 a, S. 1137--1158; 1900.}

\BEntry{VonSterneck-5}{5.}{\emph{Empirische Untersuchung über den Verlauf der zahlentheoretischen Function $\sigma(n)=\sum\limits_{x=1}^{x=n}\mu(x)$ im Intervalle von 150000 bis 500000.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, Bd. 110, Abth. 2 a, S. 1053--1102; 1901.}

\AHead{Stieltjes, T. J.}

\BEntry{Stieltjes-1}{1.}{\emph{Sur une fonction uniforme.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 101, S. 153--154; 1885.}

\BEntry{Stieltjes-2}{2.}{\emph{Sur une loi asymptotique dans la théorie des nombres.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 101, S. 368--370; 1885.}

\BEntry{Stieltjes-3}{3.}{\emph{Note sur la multiplication de deux séries.} Nouvelles Annales de Mathématiques, Ser. 3, Bd. 6, S. 210--215; 1887.}

\BEntry{Stieltjes-4}{4.}{Siehe unter Hermite.}

\AHead{Størmer, C.}

\BEntry{Stormer-1}{1.}{\emph{Une application d'un théorème de Tchebycheff.} Archiv for Mathematik og Naturvidenskab, Bd. 24, No. 5, 26 S.; 1902.}

\AHead{Studnička, F. J.}

\BEntry{Studnicka-1}{1.}{\emph{Poznámka o číslech sudých.} Časopis pro pěstování mathematiky a fysiky, Bd. 26, S. 207--208; 1897.}

\AHead{\Pg{955}Sylvester, J. J.}

\BEntry{Sylvester-1}{1.}{\emph{On the partition of an even number into two primes.} a) The Messenger of Mathematics, Ser. 2, Bd. 1, S. 127--128; 1872. b) Proceedings of the London Mathematical Society, Ser. 1, Bd. 4, S. 4--6; 1871--1873. c) The collected mathematical papers, Bd. 2, S. 709 bis 711; 1908.}

\BEntry{Sylvester-2}{2.}{\emph{On the theorem that an arithmetical progression which contains more than one, contains an infinite number of prime numbers.} a) The Messenger of Mathematics, Ser. 2, Bd. 1, S. 143--144; 1872. b) Proceedings of the London Mathematical Society, Ser. 1, Bd. 4, S. 6--8; 1871--1873. c) The collected mathematical papers, Bd. 2, S. 712--713; 1908.}

\BEntry{Sylvester-3}{3.}{\emph{On Tchebycheff's Theorem of the Totality of Prime Numbers comprised within given Limits.} American Journal of Mathematics, Bd. 4, S. 230--247; 1881.}

\BEntry{Sylvester-4}{4.}{\emph{Note sur le théorème de Legendre cité dans une Note insérée dans les Comptes rendus.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 96, S. 463--465; 1883.}

\BEntry{Sylvester-5}{5.}{\emph{On certain Inequalities relating to Prime Numbers.} Nature, Bd. 38, S. 259--262; 1888.}

\BEntry{Sylvester-6}{6.}{\emph{Preuve élémentaire du théorème de Dirichlet sur les progressions arithmétiques dans le cas où la raison est 8 ou 12.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, Bd. 106, S. 1278--1281 und 1385--1386; 1888.}

\BEntry{Sylvester-7}{7.}{\emph{Sur certains cas du théorème de Dirichlet regardant les séries arithmétiques.} Association Française pour l'avancement des sciences. Compte rendu de la 17\textsuperscript{e} session (Oran; 1888), Teil 2, S. 118--120; 1888.}

\BEntry{Sylvester-8}{8.}{\emph{On arithmetical series.} The Messenger of Mathematics, Ser. 2, Bd. 21, S. 1--19 und 87--120; 1892.}

\BEntry{Sylvester-9}{9.}{\emph{On the Goldbach-Euler Theorem regarding Prime Numbers.} Nature, Bd. 55, S. 196--197; 1896--1897.}

\BEntry{Sylvester-10}{10.}{\emph{On the Goldbach-Euler Theorem concerning Primes.} Nature, Bd. 55, S. 269; 1896--1897.}

\AHead{Teege, H.}

\BEntry{Teege-1}{1.}{\emph{Beweis, dass die unendliche Reihe} $\sum\limits_{n=1}^{n=\infty}\left(\frac{P}{n}\right)\frac{1}{n}$ \emph{einen positiven von Null verschiedenen Wert hat.} Mittheilungen der Mathematischen Gesellschaft in Hamburg, Bd. 4, Heft 1, S. 1--11; 1901.}

\AHead{Thomas, K.}

\BEntry{Thomas-1}{1.}{\emph{Das System der absoluten Primzahlen. Nebst nothgedrungener Abwehr.} Rudolstadt (Hofbuchdruckerei), 24 S.; 1860.}

\AHead{\Pg{956}Thue, A.}

\BEntry{Thue-1}{1.}{\emph{Mindre meddelelser. I.} Archiv for Mathematik og Naturvidenskab, Bd. 16, S. 255--265; 1893.}

\BEntry{Thue-2}{2.}{\emph{Mindre meddelelser. II.} Archiv for Mathematik og Naturvidenskab, Bd. 19, No. 4, 27 S.; 1897.}

\AHead{Tonelli, L.}

\BEntry{Tonelli-1}{1.}{\emph{Sulle serie di Dirichlet.} Atti della Reale Accademia dei Lincei. Rendiconti. Classe di scienze fisiche, matematiche e naturali, Ser. 5, Bd. 18, Sem. 1, S. 233--338; 1909.}

\AHead{Torelli, G.}

\BEntry{Torelli-1}{1.}{\emph{Sulla totalità dei numeri primi fino a un limite assegnato.} Atti della Reale Accademia delle Scienze Fisiche e Matematiche, Napoli, Ser. 2, Bd. 11, No. 1, 222 S.; 1902.}

\BEntry{Torelli-2}{2.}{\emph{Sur quelques théorèmes de M. Poincaré sur les idéaux premiers.} Rendiconti del Circolo Matematico di Palermo, Bd. 16, S. 100--103; 1902.}

\BEntry{Torelli-3}{3.}{\emph{Nuove formole per calcolare la totalità dei numeri primi non superiori a un limite assegnato, contenuti nella serie naturale, o in una progressione aritmetica.} Rendiconto dell'Accademia delle Scienze Fisiche et Matematiche\Sic{63}, Napoli, Ser. 3, Bd. 10, S. 350--362; 1904.}

\BEntry{Torelli-4}{4.}{\emph{Nuove formole per calcolare la totalità dei numeri primi non superiori a un limite assegnato, contenuti nella serie naturale, o in una progressione aritmetica. Nota II.} Rendiconto dell'Accademia delle Scienze Fisiche e Matematiche, Napoli, Ser. 3, Bd. 11, S. 101 bis 109; 1905.}

\AHead{Tschebyschef, P.}

\BEntry{Tschebyschef-1}{1.}{\emph{Theorie der Kongruenzen.} St. Petersburg. a) 1. Aufl. (Druck der Kaiserlichen Akademie der Wissenschaften); 1849. b) 2. Aufl. (Verlag der Gesellschaft zur Unterstützung von Studenten der St. Petersburger Universität); 1879. c) 3. Aufl. (Verlag der Gesellschaft zur Unterstützung von Studenten der St. Petersburger Universität); 1901. [Russisch.]}

\BEntry{Tschebyschef-2}{2.}{a) \emph{Sur la fonction qui détermine la totalité des nombres premiers inférieurs à une limite donnée.} Mémoires présentés à l'Académie Impériale des Sciences de St.-Pétersbourg par divers Savants et lus dans ses Assemblées, Bd. 6, S. 141--157; 1851. b) \emph{Sur la totalité des nombres premiers inférieurs à une limite donnée.} Journal de Mathématiques pures et appliquées, Ser. 1, Bd. 17, S. 341--365; 1852. c) \emph{Sur la fonction qui détermine la totalité des nombres premiers inférieurs à une limite donnée.} Œuvres\footnote{Die gleichzeitig mit der französischen erschienene russische Ausgabe der Werke enthält in russischer Übersetzung die Abhandlungen \textbf{2}, \textbf{3}, \textbf{4}, \textbf{5}, \textbf{6} und \textbf{7}, sowie alle daraus zitierten Stellen mit denselben Seitenzahlen wie die französische Ausgabe.}, Bd. 1, S. 27 bis 48; 1899.}

\BEntry{Tschebyschef-3}{\Pg{957}3.}{\emph{Note sur différentes séries.} a) Journal de Mathématiques pures et appliquées, Ser. 1, Bd. 16, S. 337--346; 1851. b) Œuvres, Bd. 1, S. 97 bis 108; 1899.}

\BEntry{Tschebyschef-4}{4.}{\emph{Mémoire sur les nombres premiers.} a) Journal de Mathématiques pures et appliquées, Ser. 1, Bd. 17, S. 366--390; 1852. b) Mémoires présentés à l'Académie Impériale des Sciences de St.-Pétersbourg par divers Savants et lus dans ses Assemblées, Bd. 7, S. 15--33; 1854. c) Œuvres, Bd. 1, S. 49--70; 1899.}

\BEntry{Tschebyschef-5}{5.}{\emph{Lettre de M. le professeur Tchébychev à M. Fuss, sur un nouveau théorème relatif aux nombres premiers contenus dans les formes} $4n+1$ \emph{et} $4n+3$. a) Bulletin de la Classe physico-mathématique de l'Académie Impériale des Sciences, St. Petersburg Bd. 11, S. 208; 1853. b) Œuvres, Bd. 1, S. 697--698; 1899.}

\BEntry{Tschebyschef-6}{6.}{\emph{Sur une transformation de séries numériques.} a) Nouvelle Correspondance mathématique, Bd. 4, S. 305--308; 1878. b) Œuvres, Bd. 2, S. 705--707; 1907.}

\BEntry{Tschebyschef-7}{7.}{\emph{Sur les sommes composées des coefficients des séries à termes positifs.} a) Acta Mathematica, Bd. 9, S. 182--184; 1887. b) Œuvres, Bd. 2, S. 733--735; 1907.}

\BEntry{Tschebyschef-8}{8.}{\emph{Teoria delle congruenze.} [Übersetzung von \textbf{1}, verfasst von I. Massarini.] Rom (Loescher); 1895.}

\AHead{Tuxen, C.}

\BEntry{Tuxen-1}{1.}{\emph{Bidrag til Læren om Primtallene.} Tidsskrift for Mathematik, Ser. 4, Bd. 5, S. 16--25; 1881.}

\AHead{Vahlen, K. Th.}

\BEntry{Vahlen-1}{1.}{\emph{Untersuchungen über Linearformen, welche unendlich viele Primzahlen enthalten.} Schriften der physikalisch-ökonomischen Gesellschaft zu Königsberg in Pr., Bd. 38, Sitzungsberichte, S. 47; 1897.}

\AHead{Valle, G.}

\BEntry{Valle-1}{1.}{\emph{Sulla totalità dei numeri primi compresi fra due limiti dati.} Memorie della Pontificia Accademia dei Nuovi Lincei, Bd. 14, S. 143 bis 161; 1898.}

\AHead{De la Vallée Poussin, Ch.}

\BEntry{DelaValleePoussin-1}{1.}{\emph{Démonstration simplifiée du théorème de Dirichlet sur la progression arithmétique.} Mémoires couronnés et autres mémoires publiés par l'Académie royale des Sciences, des Lettres et des Beaux-Arts de Belgique, Bd. 53, No. 6, 32 S.; 1895--1896.}

\BEntry{DelaValleePoussin-2}{2.}{\emph{Recherches analytiques sur la théorie des nombres premiers. Première partie: La fonction} $\zeta(s)$ \emph{de Riemann et les nombres premiers en général. Deuxième partie: Les fonctions de Dirichlet et les nombres premiers de la forme linéaire} $Mx+N$. \Pg{958}\emph{Troisième partie: Les formes quadratiques de déterminant négatif.} Annales de la Société scientifique de Bruxelles, Bd. 20, Teil 2, S. 183--256 und 281--397; 1896.}

\BEntry{DelaValleePoussin-3}{3.}{\emph{Résumé de la deuxième et de la troisième partie du Mémoire intitulé: Recherches analytiques sur la théorie des nombres premiers.} Annales de la Société scientifique de Bruxelles, Bd. 21, Teil 1, S. 1--13; 1897.}

\BEntry{DelaValleePoussin-4}{4.}{\emph{Résumé de la quatrième partie de ses Recherches analytiques sur la théorie des nombres premiers.} Annales de la Société scientifique de Bruxelles, Bd. 21, Teil 1, S. 60--72; 1897.}

\BEntry{DelaValleePoussin-5}{5.}{\emph{Recherches analytiques sur la théorie des nombres premiers. Quatrième partie: Les nombres premiers représentables par une forme quadratique de déterminant positif. Cinquième partie: Nombres premiers représentables simultanément par une forme linéaire et une forme quadratique.} Annales de la Société scientifique de Bruxelles, Bd. 21, Teil 2, S. 251--368; 1897.}

\BEntry{DelaValleePoussin-6}{6.}{\emph{Recherches analytiques sur la théorie des nombres premiers.} Compte rendu du quatrième Congrès scientifique international des catholiques tenu à Fribourg (Suisse) du 16 au 20 août 1897. Septième section. Sciences mathématiques et naturelles. Fribourg (Œuvre de Saint-Paul), S. 101--102; 1898.}

\BEntry{DelaValleePoussin-7}{7.}{\emph{Sur les valeurs moyennes de certaines fonctions arithmétiques.} Annales de la Société scientifique de Bruxelles, Bd. 22, Teil 1, S. 84 bis 90; 1898.}

\BEntry{DelaValleePoussin-8}{8.}{\emph{Sur la théorie des nombres premiers.} Verhandlungen des ersten internationalen Mathematiker-Kongresses in Zürich vom 9. bis 11. August 1897, S. 194--195. Leipzig (Teubner); 1898.}

\BEntry{DelaValleePoussin-9}{9.}{\emph{Sur la fonction} $\zeta(s)$ \emph{de Riemann et le nombre des nombres premiers inférieurs à une limite donnée.} Memoires\Sic{64} couronnés et autres mémoires publiés par l'Académie royale des Sciences, des Lettres et des Beaux-Arts de Belgique, Bd. 59, No. 1, 74 S.; 1899--1900.}

\AHead{Vandiver, H. S.}

\BEntry{Vandiver-1}{1.}{Siehe unter Birkhoff.}

\AHead{Varisco, D.}

\BEntry{Varisco-1}{1.}{\emph{Sui numeri primi.} Jesi (Rocchetti), 16 S.; 1886.}

\AHead{Vecchi, M.}

\BEntry{Vecchi-1}{1.}{\emph{Sulla funzione} $\zeta(s)$ \emph{di Riemann.} Paris (Hermann). I. \emph{Carattere analitico della funzione} $\zeta(s)$, 23 S.; 1899. II. \emph{Gli zeri della funzione} $\zeta(s)$, 12 S.; 1899. III. \emph{Il problema della distribuzione dei numeri primi}, 14 S.; 1900.}

\AHead{\Pg{959}Von Vieth, C. J.}

\BEntry{VonVieth-1}{1.}{\emph{Anwendungen einer vielfach komplexen Grösse auf die Zahlentheorie.} Inauguraldissertation, 50 S. Leipzig; 1893.}

\AHead{Vollprecht, H.}

\BEntry{Vollprecht-1}{1.}{\emph{Ueber die Bestimmung der Anzahl der Primzahlen bis zu einer gegebenen Zahl $N$ mit Hilfe der Primzahlen, welche kleiner als $\sqrt{N}$ sind.} Zeitschrift für Mathematik und Physik, Bd. 40, S. 118--123; 1895.}

\AHead{Voronoï, G.}

\BEntry{Voronoi-1}{1.}{\emph{Sur un problème du calcul des fonctions asymptotiques.} Journal für die reine und angewandte Mathematik, Bd. 126, S. 241 bis 282; 1903.}

\AHead{Wallner, C. R.}

\BEntry{Wallner-1}{1.}{\emph{Die Verteilung der Primzahlen nach neuen Gesichtspunkten behandelt.} Inauguraldissertation, 53 S. München; 1905.}

\AHead{Weber, H.}

\BEntry{Weber-1}{1.}{\emph{Beweis des Satzes, dass jede eigentlich primitive quadratische Form unendlich viele Primzahlen darzustellen fähig ist.} Mathematische Annalen, Bd. 20, S. 301--329; 1882.}

\BEntry{Weber-2}{2.}{\emph{Ueber einen in der Zahlentheorie angewandten Satz der Integralrechnung.} Nachrichten der Königlichen Gesellschaft der Wissenschaften zu Göttingen, mathematisch-physikalische Klasse, Jahrgang 1896, S. 275--281.}

\BEntry{Weber-3}{3.}{\emph{Ueber Zahlengruppen in algebraischen Körpern.} Mathematische Annalen, Bd. 48, S. 433--473; 1897.}

\BEntry{Weber-4}{4.}{\emph{Ueber Zahlengruppen in algebraischen Körpern. (Zweite Abhandlung.)} Mathematische Annalen, Bd. 49, S. 83--100; 1897.}

\BEntry{Weber-5}{5.}{\emph{Ueber Zahlengruppen in algebraischen Körpern. Dritte Abhandlung. Anwendung auf die complexen Multiplicationen und Theilung der elliptischen Functionen.} Mathematische Annalen, Bd. 50, S. 1--26; 1898.}

\BEntry{Weber-6}{6.}{\emph{Lehrbuch der Algebra}, Bd. 2. Braunschweig (Vieweg). a) 1. Aufl.; 1896. b) 2. Aufl.; 1899.}

\BEntry{Weber-7}{7.}{\emph{Über komplexe Primzahlen in Linearformen.} Journal für die reine und angewandte Mathematik, Bd. 129, S. 35--62; 1905.}

\AHead{Wendt, E.}

\BEntry{Wendt-1}{1.}{\emph{Elementarer Beweis des Satzes, dass in jeder unbegrenzten arithmetischen Progression $my+1$ unendlich viele Primzahlen vorkommen.} Journal für die reine und angewandte Mathematik, Bd. 115, S. 85--88; 1895.}

\AHead{\Pg{960}Wertheim, G.}

\BEntry{Wertheim-1}{1.}{\emph{Elemente der Zahlentheorie.} Leipzig (Teubner); 1887.}

\BEntry{Wertheim-2}{2.}{\emph{Anfangsgründe der Zahlenlehre.} Braunschweig (Vieweg); 1902.}

\AHead{Weyr, Ed.}

\BEntry{Weyr-1}{1.}{\emph{Důkaz, že počet čísel kmenných je nekonečně velký.} Časopis pro pěstování mathematiky a fysiky, Bd. 11, S. 53--54; 1882.}

\AHead{Wigert, S.}

\BEntry{Wigert-1}{1.}{\emph{Remarque sur le nombre des nombres premiers inférieurs à une quantité donnée.} Öfversigt af Kongl. Vetenskaps-Akademiens Förhandlingar, Stockholm, Bd. 52, S. 341--347; 1895--1896.}

\BEntry{Wigert-2}{2.}{\emph{Sur l'ordre de grandeur du nombre des diviseurs d'un entier.} Arkiv för matematik, astronomi och fysik, Bd. 3, No. 18, 9 S.; 1906--1907.}

\BEntry{Wigert-3}{3.}{\emph{Sur un théorème de la théorie des fonctions analytiques.} Arkiv för matematik, astronomi och fysik, Bd. 5, No. 8, 10 S.; 1909.}

\AHead{Williot, V.}

\BEntry{Williot-1}{1.}{\emph{Études sur les nombres premiers. Première Partie. La voie de Riemann.} Paris (Hermann), 39 S.; 1903.}

\BEntry{Williot-2}{2.}{Question 2712. L'Intermédiaire des Mathématiciens, Bd. 11, S. 5--6; 1904.}

\BEntry{Williot-3}{3.}{Question 2713. L'Intermédiaire des Mathématiciens, Bd. 11, S. 6--7; 1904.}

\BEntry{Williot-4}{4.}{\emph{Convergence de la série} $\sum\limits_{n=1}^{\infty}\frac{\mu(n)}{n^s}$ \emph{pour} $s>\frac{1}{2}$. [Antwort auf Frage 641 von Couturier.] L'Intermédiaire des Mathématiciens, Bd. 11, S. 12 bis 14; 1904.}

\BEntry{Williot-5}{5.}{Question 3116. L'Intermédiaire des Mathématiciens, Bd. 13, S. 258; 1906.}

\AHead{Wirtinger, W.}

\BEntry{Wirtinger-1}{1.}{\emph{Einige Anwendungen der Euler-Maclaurin'schen Summenformel, insbesondere auf eine Aufgabe von Abel.} Acta Mathematica, Bd. 26, S. 255--271; 1902.}

\BEntry{Wirtinger-2}{2.}{\emph{Über eine besondere Dirichletsche Reihe.} Journal für die reine und angewandte Mathematik, Bd. 129, S. 214--219; 1905.}

\AHead{Wolfskehl, P.}

\BEntry{Wolfskehl-1}{1.}{\emph{Nombres entiers $N$ jouissant de cette propriété que les $\varphi(N)$ nombres premiers à $N$ et non supérieurs à $N$ soient tous des nombres premiers.} [Antwort auf Frage 1656 von de Rocquigny.] L'Intermédiaire des Mathématiciens, Bd. 7, S. 254; 1900.}

\BEntry{Wolfskehl-2}{\Pg{961}2.}{\emph{Ueber eine Aufgabe der elementaren Arithmetik.} Mathematische Annalen, Bd. 54, S. 503--504; 1901.}

\AHead{Zignago, J.}

\BEntry{Zignago-1}{1.}{\emph{Intorno ad un teorema di aritmetica.} Annali di Matematica pura ed applicata, Ser. 2, Bd. 21, S. 47--55; 1893.}

\AHead{Zsigmondy, K.}

\BEntry{Zsigmondy-1}{1.}{\emph{Zur Theorie der Potenzreste.} Monatshefte für Mathematik und Physik, Bd. 3, S. 265--284; 1892.}

\BEntry{Zsigmondy-2}{2.}{\emph{Über einige allgemein giltige, additiv gebildete Kriterien für Primzahlen.} Monatshefte für Mathematik und Physik, Bd. 5, S. 123--128; 1894.}

\clearpage\endgroup
\begingroup\EnterEnglish
\bookmark[dest=\DestPrefix en-1,level=0]{English: AI translation}
\setcounter{footnote}{0}\setcounter{footnote}{0}\PaperStart{1}{Preface}
\PartTitle{\Pg{V}}{Preface.}

The \Example{82}theory of the distribution of the \Example{109}prime numbers must be counted among the most important chapters in the whole of mathematics; after all, the primes are the building blocks of which the \Example{49}integers are put together, and the integers are the foundation on which, once the numbers that are not integers and the functions had been added, the edifice of analysis has risen. That is why a lay reader, too, can understand the problems this work deals with; but the greatest mathematicians of the nineteenth century did not succeed in solving them, and that was reserved for a younger generation, and for the time from the last decade of the past century on. Many an important problem is still waiting to be settled.

Until a short time ago the theory of the distribution of the primes had no secure foundation at all, whereas now it has become possible to prove a number of theorems that formerly could only be made plausible by heuristic arguments. The impulse came from Mr. Hadamard; with his deep investigations in the theory of functions, which began to appear in 1888, he created the means to apply with success the so-called \Example{161}zeta function, which Riemann had already introduced for this very purpose. The discipline that arose in this way is still young, and until now it has not been given a connected account with the proofs carried out. The excellent textbook of analytic number theory by Mr. Bachmann (Leipzig, Teubner), which appeared in 1894 and to which I owed, at the time, the impulse to take up this subject, could not yet contain an account of these newer methods and proofs, since most of them had not been published then. Further, a detailed monograph on the \Example{113}prime number problem by Mr. Torelli appeared in 1901, under the title \emph{Sulla totalità dei numeri primi fino a un limite assegnato} (Atti della Reale Accademia delle Scienze Fisiche e Matematiche, Napoli, Ser. 2, vol. 11, No. 1). Mr. Torelli first discusses the older papers; he then gives a fairly complete survey of the results obtained more recently (up to the year 1901), and for the most part he also works out in more detail those parts of the proofs that belong to number theory alone. The newer \Example{60}tools from the theory of functions, however, he mostly mentions without proof, and when he comes to the \Pg{VI}applications \Example{45}of the theory of functions to \Example{115}prime number theory he mostly contents himself with a short sketch of how the proof runs. In this way he makes it easier for the reader to study the original papers; but he does not intend to give them access to the proofs of the theorems of prime number theory without the original papers at hand.

So the need for a textbook of prime number theory has not been met until now. A textbook that had appeared around the turn of the century would by now be out of date as well, since a number of longer papers have appeared in the meantime which derived all the essential results reached before by uniform methods and on considerably shorter roads, and added to them a number of further results that had remained out of reach on the old ones. In particular it became possible to prove --- or to refute (mostly the former) --- quite definite conjectures that had been standing in the literature for decades, some of them since Euler. Since these newer papers have, almost without exception, one and the same author, the reader will not hold it against this author if he now carries out a plan he has long cherished: to set out the established truths of prime number theory in one connected account, with complete proofs.

Before I undertook this, I lectured on the main chapters of the present work in order to work through the material thoroughly: in a course of one hour a week at the University of Berlin, “Theory of the Riemann Zeta Function, with Applications to Number Theory,” in the summer semester of 1903, and above all in two courses of four hours a week, “On the Distribution of the Prime Numbers,” in the summer semesters of 1908 (Berlin) and 1909 (Göttingen); one of my students, Dr. Walter Schnee, who also attended the second of the Berlin courses and has already been productive in this field himself, and with success, was kind enough to help me read the proofs. I am also glad to take this opportunity to thank my friend and fellow student Dr. Rudolf Ziegel, lecturer at the Berlin School of Commerce and mathematician of the insurance company “Victoria,” for the kindness with which he has taken on the labor of reading the proofs not only of this work, but of every one of my mathematical papers from the dissertation (1899) to this day. My best thanks go to the firm of B. G. Teubner in Leipzig as well, for the handsome form they have given this work and for complying with my numerous wishes.

\Pg{VII}I state expressly that from number theory I assume only the very first rudiments: the fact that every integer can be decomposed into \Example{103}prime factors in only one way, and --- from the second book on --- the simplest theorems on \Example{72}\Example{73}congruences. From the theory of functions of a complex variable, too, I do assume a thorough command of the elements (that is, of \Example{20}Cauchy's integral theorem with its \Example{69}classical consequences), but not the newer theorems (such as Hadamard's theory of \Example{48}entire transcendental functions); all of these I develop in the course of my account, as far as I need them.

In a long introduction I give a detailed historical survey of the most important stages in the development of the prime number problem, and the precise statement of the main theorems that are to be proved in what follows. This introduction, by the way, concerns only the first two books; each of the four later books gets its own historical introduction.

The first book is concerned above all with one theorem, with proving it and throwing light on it down to its deepest grounds; it is called, for short, the “\Example{114}prime number theorem,” and it must be regarded as the most important theorem in all of prime number theory. It consists in the equation
\[\lim_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} = 1\]
where $\pi(x)$ denotes the \Example{7}number of primes $\leq x$ and $\log x$ the natural logarithm of $x$. Gauss already conjectured this theorem in his youth; but it was not proved until the year 1896, and then by Mr. de la Vallée Poussin and Mr. Hadamard at the same time (by the latter in a somewhat different form, which can easily be carried over into the one above).

In the first part (the beginning of the first book) I show how far one can get in this direction with entirely elementary methods; by these I understand methods that operate with finite sums, and of course I do not hesitate to use the tools of the integral calculus for \Example{1}\Example{2}estimating finite sums. In the second part I show how much is gained by introducing a certain class of \Example{146}infinite series with a real variable; these are the so-called \Example{27}Dirichlet series, of the type
\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
\Pg{VIII}By the way, introducing them does not yield much more than the elementary methods do; it only makes many a connection easier to see. Not until the third part, which adds the classical tools from the theory of functions of a complex variable, do I prove the prime number theorem and still sharper relations about $\pi(x)$, with many consequences. For the proof of the prime number theorem I take a different road from its two discoverers, and follow a paper that I published in the year 1903. The method differs from the two older ones in one essential point: I do not use Hadamard's theory of entire transcendental functions, but reach the goal all the faster with the classical tools of the theory of functions alone. In the fourth part I develop, as far as I need them, Hadamard's theorems on entire transcendental functions and their applications to the distribution of the \Example{94}zeros of the Riemann zeta function and to the prime number problem. On this occasion I also prove an identity for the number of primes less than a given magnitude that Riemann had derived heuristically and that was proved only by Mr. von Mangoldt.

The second book treats the primes of an \Example{9}arithmetic progression whose first term and common difference are \Example{137}relatively prime. The first two parts of the second book (parts 5--6 of the work) are, by the way, independent of the long and difficult part 4 (in the first book) and can be read directly after part 3. In their plan parts 5--7 correspond to parts 2--4 in the first book; here I have dispensed with avoiding Dirichlet series (as in part 1), since it does not pay. So part 5 contains the application of Dirichlet series with real variables, in particular Dirichlet's famous proof that there are infinitely many primes in the progression; part 6, the application of the classical tools of the theory of functions to the Dirichlet series in question as functions of a complex argument; part 7, the study of the distribution of the zeros of these functions, with the use of every tool at our disposal. In particular I prove in part 6, among other things, for the \Example{111}number $\Pi(x)$ of primes $\leq x$ in the progression $ky + l$ the relation
\[\lim_{x = \infty} \frac{\Pi(x)}{\frac{x}{\log x}} = \frac{1}{\varphi(k)}\]
which corresponds to the prime number theorem (and where $\varphi(k)$, as usual, denotes the number of relatively prime \Example{126}residue classes \Example{87}modulo $k$), and in part \Pg{IX}7, among other things, an exact formula for the number of primes in the progression, which generalizes Riemann's. Part 8 contains some applications of the results found to other mathematical problems.

In the third book, which can be read without taking notice of the second, I treat in the same way two \Example{158}arithmetical functions denoted by $\mu(n)$ and $\lambda(n)$ (the so-called Möbius function and Liouville function), and in the fourth book the same functions for the numbers of an arithmetic progression.

In the fifth book I solve some other problems of prime number theory, which can also offer the reader who has worked their way into the methods rewarding material for work of their own.

In the sixth book I investigate, in one connected account, the properties of the so-called Dirichlet series of the special type
\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
about which a good many things will already have been proved along the way in what precedes, and of the more general type
\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\]
where the $\lambda_n$ are an arbitrary \Example{39}sequence of quantities that increase \Example{88}monotonically to infinity.

The account is given at length so that the reader may find it easier to make their way into this difficult matter; in the original papers the corresponding proofs, as is natural, often take up much less space.

The titles of the papers used in the course of the book, and of many other works on the distribution of the primes and on the theory so intimately bound up with it, that of Dirichlet series and of the zeta function in particular, are brought together in a separate bibliography and numbered chronologically for each author. I have also named some textbooks there, of which, of course, usually only a few chapters matter; on the other hand, I have left tables of primes, for example, unmentioned. This list allows me, in the text of the introductory chapters, to cite only the number of the paper in question and the page; for a reader who is only just getting to know prime number theory, by the way, these citations have no significance, since there is no need to look up the places mentioned in order to understand the text. In the rest of the text --- after the introductory chapters \Pg{X}--- I have made it a principle to do without remarks and footnotes that give the sources of the individual methods, theorems, \Example{81}devices and proofs; all this is brought together in a separate, detailed appendix, “Sources.” Of course, a reader who cares only about learning the truths does not need to go through this appendix. Works from other fields that are used, or mentioned for their historical interest, do not appear in the bibliography but are cited in extenso where they occur.

I would be sincerely glad if my account reaches its goal, which is to give a great many mathematicians a knowledge of the proofs of the laws by which the primes are distributed. The difficulty of the problems, unsolved as they were, had frightened almost everyone away from prime number theory. I hope I have succeeded in smoothing the paths to the goals that have now been reached, far enough that many will now set out on these paths and carry them on.

Göttingen, September 13, 1909.

{\raggedleft {Edmund Landau.}\par}

\OpenBook{book-0}{\Pg{1}INTRODUCTION.}{HISTORICAL SURVEY OF THE DEVELOPMENT OF THE PRIME NUMBER PROBLEM.}{INTRODUCTION. HISTORICAL SURVEY OF THE DEVELOPMENT OF THE PRIME NUMBER PROBLEM}

\setcounter{footnote}{0}\PaperStart{2}{1. Development before Hadamard.}
\PartTitle{\Pg{3}Chapter One.}{Development before Hadamard.}

\Sect{1}{§~1.\SourceMark{1}}{Euclid.}{§ 1. Euclid.}

A prime number is a positive integer that is not 1 and is \Example{136}divisible only by 1 and by itself.

The sequence of primes begins with
\[\begin{gathered} 2, 3, 5, 7, 11, 13, 17, 19, 23, 29, 31, 37, 41, 43, 47, 53, 59, 61, 67, \\ 71, 73, 79, 83, 89, 97, \cdots.\end{gathered}\]

The \Example{43}fundamental theorem of number theory says that every integer can be factored into primes in one and only one way. Thus if we set
\[p_1 = 2, \quad p_2 = 3, \quad p_3 = 5, \cdots,\]
taking $p_n$ in general to be the $n$th prime, and take an arbitrary positive integer $a > 1$, then $a$ can be written in one and only one way in the form
\[a = p_{\alpha_1}^{b_1} \cdots p_{\alpha_\nu}^{b_\nu},\]
where $\nu \geq 1$, $1 \leq \alpha_1 < \alpha_2 < \cdots < \alpha_\nu$, and the exponents $b_1, \cdots, b_\nu$ are all $\geq 1$.

Euclid\footnote{\Go{\Here-b-Euklid-1}{\textbf{1,}} pp. 388--391.} already proved that there are infinitely many primes; this does not yet follow from the fundamental theorem above, since even finitely many primes, with their exponents left free, already generate infinitely many numbers. Euclid's proof is simply this: If there were only finitely many primes $p_1, p_2, \cdots, p_\varrho$, every number $> 1$ would have to be divisible by at least one of these $\varrho$ primes; but their product increased by 1,
\[p_1 p_2 \cdots p_\varrho + 1,\]
is divisible neither by $p_1$, nor by $p_2$, $\cdots$, nor by $p_\varrho$, since division \Pg{4}by any of these numbers leaves a remainder of 1. So there are infinitely many primes.

For every $x$, integral or not, let $\pi(x)$ denote the number of primes $\leq x$, that is, the value 0 for $x < 2$ and, for $x \geq 2$, the number of primes in the sequence
\[1, 2, \cdots, [x],\]
where $[x]$ denotes the greatest integer $\leq x$; thus
\[\begin{array}{lcr} \pi(x) = 0 & \text{for} & x < 2, \\ \pi(x) = 1 & \text{for} & 2 \leq x < 3, \\ \pi(x) = 2 & \text{for} & 3 \leq x < 5, \\ \dots & \dots & \dots,\end{array}\]
and in general
\[\pi(x) = n \quad \text{for} \quad p_n \leq x < p_{n+1}.\]

$\pi(x)$ is thus a function that never decreases as $x$ increases; that is, for $x_1 < x_2$ we have
\[\pi(x_1) \leq \pi(x_2).\]
Moreover, by Euclid's theorem, $\pi(x)$ grows to infinity with $x$. In other words, if $g$ is an arbitrary positive number, there is a $\xi = \xi(g)$ such that for all $x \geq \xi$ we have
\[\pi(x) > g.\]
I write this briefly as
\[\lim\limits_{x = \infty} \pi(x) = \infty,\]
using modern notation consistently from the outset, even in this historical survey.

\Sect{2}{§~2.\SourceMark{2}}{Legendre.}{§ 2. Legendre.}

The function $\pi(x)$ grows very irregularly, and of course we cannot ask that $\pi(x)$ be represented exactly by a simple analytic expression, say for integral $x$ by nothing more than a combination of finitely many rational and trigonometric functions. The main aim had always been to relate $\pi(x)$ to one of the simpler functions $f(x)$ of the positive variable $x$, so that $\pi(x)$ is represented approximately by $f(x)$. This word “approximately” seems \Pg{5}at first sight to have no precise meaning; the question becomes quite precise if we require the error $\pi(x) - f(x)$, relative to the true value $\pi(x)$, to become \Example{16}arbitrarily small \Example{46}for all sufficiently large $x$. We therefore require that the quotient
\[\frac{\pi(x) - f(x)}{\pi(x)} = 1 - \frac{f(x)}{\pi(x)}\]
have a \Example{83}limit at $x = \infty$ and that this limit be zero. So we are to have
\[\lim\limits_{x = \infty} \frac{f(x)}{\pi(x)} = 1,\]
or, what amounts to the same thing,
\FA{2-1}\[\lim\limits_{x = \infty} \frac{\pi(x)}{f(x)} = 1. \tag{1}\]
In other words, we seek a function $f(x)$ of the positive argument $x$, independent of the primes themselves, with the following property: for every positive number $\delta$ there is a $\xi = \xi(\delta)$ such that for all $x \geq \xi$ we have
\[1 - \delta < \frac{\pi(x)}{f(x)} < 1 + \delta,\]
that is,
\[\left| \frac{\pi(x)}{f(x)} - 1 \right| < \delta.\]

This is how we are to interpret a conjecture that Legendre put forward in 1798 and stated more precisely in 1808.

In 1798 he said\footnote{\Go{\Here-b-Legendre-2}{\textbf{2a,}} p. 19.}, taking $a$ to be a positive integer and $b$ to be the number of primes $\leq a$:

“Au reste, il est vraisemblable que la formule rigoureuse qui donne la valeur de $b$ lorsque $a$ est très-grand, est de la forme $b = \frac{a}{A \log. a + B}$, $A$ et $B$ étant des coefficiens constans, et $\log. a$ désignant un logarithme hyperbolique. La détermination exacte de ces coefficiens seroit un problême curieux et digne d'exercer la sagacité des Analystes.”

In 1808 he puts it this way\footnote{\Go{\Here-b-Legendre-2}{\textbf{2b,}} p. 394; \Go{\Here-b-Legendre-4}{\textbf{4,}} vol. 2, p. 65; \Go{\Here-b-Legendre-5}{\textbf{5,}} vol. 2, p. 65.}:

“Quoique la suite des nombres premiers soit extrêmement irrégulière, on peut cependant trouver avec une précision très-satisfaisante, \Pg{6}combien il y a de ces nombres depuis 1 jusqu'à une limite donnée $x$. La formule qui résout la question est
\[y = \frac{x}{\log. x - 1.08366},\]
$\log. x$ étant un logarithme hyperbolique.”\footnote{Abel copied this formula into a letter to Holmboe on August 4, 1823 (after studying Legendre's book), prefacing it with this remark: “Følgende Theorem som findes der og som vistnok er det mærkværdigste i hele Mathematiken kan jeg [ikke] afholde mig fra at afskrive.” Cf. p. 5 of the texts of the letters (or p. 5 of the French translations) in: \emph{Niels Henrik Abel. Mémorial publié à l'occasion du centenaire de sa naissance.} Kristiania (Dybwad), Paris (Gauthier-Villars), London (Williams \& Norgate), Leipzig (Teubner); 1902. The passage also appears at the end of the work in facsimile 1.}

So Legendre conjectures that the function $A(x)$, which can be defined by the equation
\[\pi(x) = \frac{x}{\log x - A(x)},\]
converges at $x = \infty$ to a limit
\FA{2-2}\[\lim\limits_{x = \infty} A(x) \tag{2}\]
whose first decimal digits agree with those of 1.08366. This means in particular, since
\[\begin{aligned} \frac{\pi(x)}{\frac{x}{\log x}} &= \frac{\pi(x) \log x}{x} \\ &= \frac{1}{1 - \frac{A(x)}{\log x}},\end{aligned}\]
that
\FA{2-3}\[\lim\limits_{x = \infty} \frac{\pi(x)}{\frac{x}{\log x}} = 1, \tag{3}\]
that is, that the elementary function
\[f(x) = \frac{x}{\log x}\]
satisfies equation \FR{2-1}{(1)}\footnote{Incidentally, Legendre (\Go{\Here-b-Legendre-2}{\textbf{2b,}} p. 395; \Go{\Here-b-Legendre-4}{\textbf{4,}} vol. 2, p. 66; \Go{\Here-b-Legendre-5}{\textbf{5,}} vol. 2, p. 66) also considers it possible that, in the comparison function
\[\frac{x}{1,00 \cdots \log x - 1,08366 \cdots},\]
the coefficient of $\log x$ is not exactly 1 but is only very close to 1.}. Of course, \FR{2-3}{(3)} does not require the limit \FR{2-2}{(2)} to exist; rather, the equations \Pg{7}\FR{2-3}{(3)} and
\[\lim_{x=\infty} \frac{A(x)}{\log x} = 0\]
are obviously either both true or both false.

Legendre knew very well that he could not prove his conjecture.

In 1808 Legendre also put forward --- this time with a supposed proof, but an incorrect one --- a very far-reaching conjecture on another prime number problem. Let $k$ and $l$ be two positive integers. In the linear form
\[ky + l,\]
where $y$ runs through all integers $\geq 0$, that is, among the numbers
\[l, \quad k + l, \quad 2k + l, \quad 3k + l, \cdots,\]
there can obviously be at most one prime if $k$ and $l$ have a common divisor $d > 1$; for every number $ky + l$ is divisible by $d$. Legendre\footnote{\Go{\Here-b-Legendre-2}{\textbf{2b,}} p. 404; \Go{\Here-b-Legendre-4}{\textbf{4,}} vol. 2, p. 77; \Go{\Here-b-Legendre-5}{\textbf{5,}} vol. 2, p. 77. Legendre had already put this forward in 1788 as a mere conjecture (without a supposed proof): \Go{\Here-b-Legendre-1}{\textbf{1,}} p. 552.} now conjectured:

{\itshape Every arithmetic progression
\[ky + l\]
in which
\[(k, l) = 1\footnotemark{}\postdisplaypenalty10000 \]\footnotetext{By $(a, b)$ I mean the greatest common divisor of $a$ and $b$.} yields infinitely many primes.\par}

In 1830 Legendre made the following still more precise conjecture: Distribute all the primes --- except for the finitely many that divide $k$ --- among the $h = \varphi(k)$ progressions $ky + l_\nu (\nu = 1, 2, \cdots, h)$, where $l_1, \cdots, l_h$ denote the positive integers $\leq k$ that are relatively prime to $k$; let $\pi_\nu(x)$, for $\nu = 1, \cdots, h$, be the number of primes $ky + l_\nu \leq x$. Then for any two indices $\nu$ and $\nu'$ from the list $1, \cdots, h$ we have
\FA{2-4}\[\lim_{x=\infty} \frac{\pi_\nu(x)}{\pi_{\nu'}(x)} = 1. \tag{4}\]
This is evidently what he means by the words\footnote{\Go{\Here-b-Legendre-4}{\textbf{4,}} vol. 2, p. 99; \Go{\Here-b-Legendre-5}{\textbf{5,}} vol. 2, p. 97.}:

“Cela posé si on s'arrête à une valeur déterminée du nombre $n$ que nous supposerons très-grand par rapport à $A$, tous les nombres premiers moindres que $nA$, excepté ceux qui divisent $A$, seront compris dans ces diverses progressions, et notre objet est de prouver \Pg{8}qu'ils sont répartis également entre elles, c'est-à-dire que s'il y a $P$ nombres premiers compris dans la progression dont le terme général est $nA - C_p$, et $Q$ nombres premiers compris dans la progression dont le terme général est $nA - C_q$, $n$ étant le même de part et d'autre, le rapport $\frac{P}{Q}$ deviendra aussi peu différent de l'unité qu'on voudra en donnant à $n$ une valeur suffisamment grande.”

This time too, Legendre's achievement is marred by the fact that he gives a supposed proof of this, one that does not hold up, not even if we assume that his preceding conjectures are correct.

Putting this together with \FR{2-3}{(3)} and taking into account that for $x > k$ we have
\[\pi(x) = \pi_1(x) + \cdots + \pi_h(x) + a,\]
where $a$ denotes the number of primes dividing $k$, we see that Legendre conjectures\footnote{\Go{\Here-b-Legendre-4}{\textbf{4,}} vol. 2, p. 101; \Go{\Here-b-Legendre-5}{\textbf{5,}} vol. 2, p. 100.} that
\FA{2-5}\[\lim_{x=\infty} \frac{\pi_1(x)}{\frac{x}{\log x}} = \cdots = \lim_{x=\infty} \frac{\pi_h(x)}{\frac{x}{\log x}} = \frac{1}{h}. \tag{5}\]
Indeed, for each $\nu = 1, \cdots, h$, \FR{2-4}{(4)} would imply
\[\begin{gathered} \begin{aligned} \lim_{x=\infty} \frac{\pi_1(x) + \cdots + \pi_h(x)}{\pi_\nu(x)} &= 1 + 1 + \cdots + 1 \\ &= h, \end{aligned} \\ \lim_{x=\infty} \frac{\pi(x)}{\pi_\nu(x)} = h, \\ \begin{aligned} \lim_{x=\infty} \frac{\pi_\nu(x)}{\frac{x}{\log x}} &= \lim_{x=\infty} \frac{\pi_\nu(x)}{\pi(x)} \cdot \lim_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} \\ &= \frac{1}{h}, \end{aligned},\end{gathered}\]
as stated in \FR{2-5}{(5)}.

\Sect{3}{§~3.\SourceMark{3}}{Dirichlet.}{§ 3. Dirichlet.}

In the introduction to a paper\footnote{\textbf{2; 4.}} that stands today as his greatest work, Dirichlet begins with these words:

“Careful study of the natural sequence of primes reveals many properties whose general validity can be \Pg{9}made as probable as we please by continued induction, while finding a proof that meets all the demands of rigor presents the greatest difficulties. One of the most remarkable results of this kind emerges when we divide every term of the sequence by the same number, which is otherwise quite arbitrary. If we leave out the primes that divide the divisor and therefore occur among the first terms of the sequence, each of the others will leave a remainder relatively prime to the divisor, and what we find as we go on dividing is that every remainder of this kind recurs without end, and in such a way that, for any two such remainders, the numbers of times they have appeared up to a given term stand in a ratio that has unity as its limit as we carry the division further and further. If we set aside the increasing uniformity with which the individual remainders occur and restrict the result of our observations to the unending recurrence of each of them, we can state it in the theorem: ‘that every infinite arithmetic progression whose first term and common difference have no common factor contains infinitely many primes.’”

Dirichlet thus endorses both of Legendre's conjectures,
\[\lim_{x=\infty} \pi_\nu(x) = \infty\]
and
\[\lim_{x=\infty} \frac{\pi_\nu(x)}{\pi_{\nu'}(x)} = 1,\]
about primes in arithmetic progressions. Now the aim of his paper, and the great goal he achieved in it, was to prove the first of them (that is, what the final sentence of the quotation states). Dirichlet's proof soon became a classic, and in this work too I will prove the theorem exactly as Dirichlet did, except at a single point. At that point --- and overcoming it, by the way, was the hardest and most significant part of Dirichlet's achievement --- we need to show this: the sums of certain infinite series, which are easily shown to converge, are not zero. Dirichlet proved\footnote{\Go{\Here-b-Dirichlet-5}{\textbf{5a,}} pp. 368--369; \Go{\Here-b-Dirichlet-5}{\textbf{5b,}} pp. 460--461.} this nonvanishing by establishing the following: each of those sums is the product of a positive quantity and a certain count \Pg{10}(the class number of \Example{18}binary quadratic forms of a certain \Example{29}discriminant), and is therefore not zero.

To be precise, then: Dirichlet \textbf{proved} that for the number $\pi_\nu(x)$ of primes $ky + l_\nu \leq x$ we have
\[\lim_{x=\infty} \pi_\nu(x) = \infty,\]
and he only \textbf{conjectured} that for two such progressions $ky + l_\nu$, $ky + l_{\nu'}$ with common difference $k$ we have
\[\lim_{x=\infty} \frac{\pi_\nu(x)}{\pi_{\nu'}(x)} = 1.\]

So Dirichlet had now done for the deeper problem of primes in arithmetic progressions what Euclid had already done for the general prime number problem.

To the general prime number problem Dirichlet did contribute, indirectly, by bringing the methods of analysis into number theory; but of the applications in question he carried out none himself. Incidentally, his remark\footnote{\Go{\Here-b-Dirichlet-3}{\textbf{3a,}} p. 272; \Go{\Here-b-Dirichlet-3}{\textbf{3b,}} p. 372.} of 1838 --- “j'ai fait l'application de ces principes à la démonstration de la formule remarquable que Legendre a donnée pour exprimer d'une manière très-approchée combien il y a de nombres premiers au dessous d'une limite quelconque, mais très-grande” --- is by no means to be read as saying that Dirichlet had a proof of the theorem
\[\lim_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} = 1.\]
His handwritten addition of 1838 (which became known in 1889 through his collected works) in the copy of that paper sent to Gauss (after “remarquable”) --- “qui n'est exacte que dans son premier terme, la véritable expression-limite étant $\sum \frac{1}{\log(n)}$” --- can likewise be taken to mean at most that Dirichlet had already recognized, correctly (cf. the account of Chebyshev in the next section), that Legendre's formula does not hold. But it is not as if he had been able to prove that the function
\[f(x) = \sum\limits_{n=2}^{[x]} \frac{1}{\log n}\]
\Pg{11}satisfies the equation
\[\lim_{x=\infty} \frac{\pi(x)}{f(x)} = 1.\]

\Sect{4}{§~4.\SourceMark{4}}{Chebyshev.}{§ 4. Chebyshev.}

In the general prime number problem, Chebyshev was the first since Euclid to take further steps on firm ground and to prove important theorems. We owe him two fundamental papers\footnote{\Go{\Here-b-Tschebyschef-2}{\textbf{2}} and \Go{\Here-b-Tschebyschef-4}{\textbf{4.}} The contents of \Go{\Here-b-Tschebyschef-2}{\textbf{2}} also appeared in 1849 as the third appendix (pp. 209--229) to the textbook \Go{\Here-b-Tschebyschef-1}{\textbf{1}}, and were also translated into Italian in \Go{\Here-b-Tschebyschef-8}{\textbf{8}} (pp. 214--244). The German translation of the work \Go{\Here-b-Tschebyschef-1}{\textbf{1}} (by H. Schapira, Berlin (Mayer und Müller); 1889, 2nd ed. 1902) does not concern us here, since that appendix was left out at the author's request.} on the subject, from the years\footnote{Here as always I give the years printed at the front of the journal volumes, which of course do not always tell us the year in which the volume in question, let alone the issue, actually appeared. Chebyshev's first paper bears the note: Lu le 24 Mai 1848.} 1851 and 1852. In his publications Chebyshev set himself more modest goals than proving
\[\lim_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} = 1;\]
but those goals were a long way off at the time, and he reached them with the greatest ingenuity, partly by elementary estimates of sums and partly by using what we now call Dirichlet series with real variables.

Before I list his main results, I will work through a few auxiliary calculations to explain them. These are meant to put the reader on familiar terms with the function of $x > 1$ that occurs in those results,
\[\int\limits_2^x \frac{du}{\log u},\]
and also to give them reason to welcome the later use\footnote{Cf. \Go{\Here-s-5}{§~5} and § \Go{\Here-s-12}{12}. Here I do not yet use those symbols.} of the symbols $O$ and $o$ to shorten such calculations.

\Pg{12}I assert first that the equation
\FA{4-1}\[\lim_{x=\infty} \frac{\int\limits_2^x \frac{du}{\log u}}{\frac{x}{\log x}} = 1 \tag{1}\]
holds; that is, I assert that the limit of the quotient on the left-hand side exists and has the value 1.

For the proof, the first tool we use is \Example{99}integration by parts. We have
\[\int \frac{du}{\log u} = \frac{u}{\log u} + \int \frac{du}{\log^2 u},\]
and therefore for $x > 1$ we have
\FA{4-2}\[\int\limits_2^x \frac{du}{\log u} = \frac{x}{\log x} - \frac{2}{\log 2} + \int\limits_2^x \frac{du}{\log^2 u}. \tag{2}\]
Now for $x \geq 4$ we have
\[\begin{aligned} 0 &< \int\limits_2^x \frac{du}{\log^2 u} \\ &= \int\limits_2^{\sqrt{x}} \frac{du}{\log^2 u} + \int\limits_{\sqrt{x}}^x \frac{du}{\log^2 u} \\ &< \int\limits_2^{\sqrt{x}} \frac{du}{\log^2 2} + \int\limits_{\sqrt{x}}^x \frac{du}{\log^2 (\sqrt{x})} \\ &= \frac{\sqrt{x} - 2}{\log^2 2} + \frac{x - \sqrt{x}}{\frac{1}{4} \log^2 x} \\ &< \frac{\sqrt{x}}{\log^2 2} + \frac{4x}{\log^2 x},\end{aligned}\]
hence
\[0 < \frac{\log x}{x} \int\limits_2^x \frac{du}{\log^2 u} < \frac{\log x}{\log^2 2 \cdot \sqrt{x}} + \frac{4}{\log x}.\]
Since for $\alpha \gtreqless 0$, $\beta > 0$ (here $\alpha = 1$, $\beta = \frac{1}{2}$) \Pg{13}we have
\[\lim_{x=\infty} \frac{\log^\alpha x}{x^\beta} = 0,\]
it follows that
\[\lim_{x=\infty} \frac{\log x}{x} \int\limits_2^x \frac{du}{\log^2 u} = 0,\]
so that \FR{4-2}{(2)} gives
\[\lim_{x=\infty} \frac{\log x}{x} \int\limits_2^x \frac{du}{\log u} = 1\]
and thus proves assertion \FR{4-1}{(1)}.

The identity
\[\frac{\pi(x)}{\frac{x}{\log x}} = \frac{\pi(x)}{\int\limits_2^x \frac{du}{\log u}} \cdot \frac{\int\limits_2^x \frac{du}{\log u}}{\frac{x}{\log x}}\]
thus shows that if either of the two equations
\FA{4-3}\[\lim_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} = 1 \tag{3}\]
and
\FA{4-4}\[\lim_{x=\infty} \frac{\pi(x)}{\int\limits_2^x \frac{du}{\log u}} = 1 \tag{4}\]
held, the other would follow.

I assert further that for every integral $q \geq 1$ the relation
\FA{4-5}\[\lim_{x=\infty} \frac{\int\limits_2^x \frac{du}{\log u} - \left( \frac{x}{\log x} + \frac{1!\,x}{\log^2 x} + \frac{2!\,x}{\log^3 x} + \cdots + \frac{(q-1)!\,x}{\log^q x} \right)}{\frac{q!\,x}{\log^{q+1} x}} = 1 \tag{5}\]
holds\footnote{This is still true for $q = 0$, and is then equivalent to \FR{4-1}{(1)}, if the expression in parentheses in the numerator on the left-hand side of \FR{4-5}{(5)} denotes zero.}. Indeed, integration by parts \Pg{14}gives
\[\begin{aligned} \int \frac{du}{\log u} &= \frac{u}{\log u} + \int \frac{du}{\log^2 u} \\ &= \frac{u}{\log u} + \frac{1!\,u}{\log^2 u} + 2! \int \frac{du}{\log^3 u} \\ &= \frac{u}{\log u} + \frac{1!\,u}{\log^2 u} + \frac{2!\,u}{\log^3 u} + 3! \int \frac{du}{\log^4 u} \\ &= \ldots \\ &= \frac{u}{\log u} + \frac{1!\,u}{\log^2 u} + \frac{2!\,u}{\log^3 u} + \cdots + \frac{q!\,u}{\log^{q+1} u} + (q+1)! \int \frac{du}{\log^{q+2} u},\end{aligned}\]
and hence for $x > 1$ we have
\FA{4-6}\[\begin{aligned} \int\limits_2^x \frac{du}{\log u} &- \left( \frac{x}{\log x} + \frac{1!\,x}{\log^2 x} + \cdots + \frac{(q-1)!\,x}{\log^q x} \right) \\ &= \frac{q!\,x}{\log^{q+1} x} + c + (q+1)! \int\limits_2^x \frac{du}{\log^{q+2} u},\end{aligned} \tag{6}\]
where $c$ denotes a constant. The integral at the end of \FR{4-6}{(6)} is positive for $x \geq 4$ and can be estimated as follows:
\[\begin{aligned}{}&= \int\limits_2^{\sqrt{x}} \frac{du}{\log^{q+2} u} + \int\limits_{\sqrt{x}}^x \frac{du}{\log^{q+2} u} \\ &< \frac{\sqrt{x} - 2}{\log^{q+2} 2} + \frac{x - \sqrt{x}}{\log^{q+2} (\sqrt{x})} \\ &< \frac{\sqrt{x}}{\log^{q+2} 2} + \frac{2^{q+2} x}{\log^{q+2} x}.\end{aligned}\]
Its quotient by
\[\frac{q!\,x}{\log^{q+1} x}\]
therefore has limit 0 at $x = \infty$, so that assertion \FR{4-5}{(5)} follows from \FR{4-6}{(6)}.

Here, then, is the main result of Chebyshev's first paper\footnote{“II-ème Théorème\Sic{1}”: \Go{\Here-b-Tschebyschef-1}{\textbf{1a,}} p. 215; \Go{\Here-b-Tschebyschef-1}{\textbf{1b,}} p. 209; \Go{\Here-b-Tschebyschef-2}{\textbf{2a,}} p. 146; \Go{\Here-b-Tschebyschef-2}{\textbf{2b,}} p. 348; \Go{\Here-b-Tschebyschef-2}{\textbf{2c,}} p. 34; \Go{\Here-b-Tschebyschef-8}{\textbf{8,}} p. 224. I do not give the page numbers in \Go{\Here-b-Tschebyschef-1}{\textbf{1c}} separately here or in what follows, since they agree throughout with those in \Go{\Here-b-Tschebyschef-1}{\textbf{1a}}.}:

{\itshape If $q$ is an arbitrarily large positive integer and $\delta$ an arbitrarily small positive quantity, there is always another $x$ for \Pg{15}which
\FA{4-7}\[\pi(x) > \int\limits_2^x \frac{du}{\log u} - \frac{\delta x}{\log^q x} \tag{7}\]
holds, and always another $x$ for which
\FA{4-8}\[\pi(x) < \int\limits_2^x \frac{du}{\log u} + \frac{\delta x}{\log^q x} \tag{8}\]
holds.\par}

That is, beyond any \Example{130}bound $\xi$ there is an $x_1 = x_1(q, \delta, \xi)$ for which \FR{4-7}{(7)} holds and an $x_2 = x_2(q, \delta, \xi)$ that satisfies \FR{4-8}{(8)}.

We can also write \FR{4-7}{(7)} as
\FA{4-9}\[\frac{\log^q x}{x} \left( \pi(x) - \int\limits_2^x \frac{du}{\log u} \right) > -\delta \tag{9}\]
and \FR{4-8}{(8)} as
\FA{4-10}\[\frac{\log^q x}{x} \left( \pi(x) - \int\limits_2^x \frac{du}{\log u} \right) < \delta. \tag{10}\]
Chebyshev's theorem \FR{4-9}{(9)}, \FR{4-10}{(10)} can thus be stated in modern terms\footnote{As is well known, by the upper limit of indetermination (or upper limit) of a real function $f(x)$ defined for all real $x$ beyond a certain point, written
\[\limsup\limits_{x = \infty} f(x)\]
or
\[\mathop{\overline{\lim}}\limits_{x = \infty} f(x)\]
(read: limit superior of $f(x)$ at $x = \infty$), we mean the number $z$ determined by the following cut. We divide all real numbers $\alpha$ into two classes: $\alpha$ goes into the first class if we have
\[f(x) > \alpha\]
again and again, that is, for $x_1 = x_1(\alpha, \xi) > \xi$; $\alpha$ goes into the second class if we have
\[f(x) \leq \alpha\]
from a certain point on, that is, for all $x \geq \eta = \eta(\alpha)$. The extreme cases
\[z = \limsup\limits_{x = \infty} f(x) = -\infty\]
and
\[z = \limsup\limits_{x = \infty} f(x) = +\infty\]
are possible: in the former there is no number in the first class, and in the latter there is no number in the second. Apart from these two cases, $z$ is finite, and for $\varepsilon > 0$ every $z - \varepsilon$ belongs to the first class and is therefore exceeded again and again, while every $z + \varepsilon$ belongs to the second and is therefore not exceeded from a certain point on. We can define $\liminf\limits_{x = \infty} f(x)$ (or $\mathop{\underline{\lim}}\limits_{x = \infty} f(x)$) in the same way, or reduce it to the limit superior by setting
\[\liminf\limits_{x = \infty} f(x) = -\limsup\limits_{x = \infty} (-f(x)).\]
Thus both numbers $\limsup$ and $\liminf$ exist --- in favorable contrast to $\lim$ --- for every real function defined for $x > x_0$ if we allow the extreme values $-\infty$ and $\infty$. The meanings of $\limsup$ and $\liminf$ at $x = a$ (instead of $x = \infty$) are explained in the same way, both when the approach is from one side and when it is from both.} \Pg{16}as follows: For every integral $q > 0$, and hence of course\footnote{Since whenever \FR{4-11}{(11)} and \FR{4-12}{(12)} hold for one $q$, they hold for every smaller one.} for every real $q$ as well, we have
\FA{4-11}\[\limsup\limits_{x = \infty} \frac{\log^q x}{x} \left( \pi(x) - \int\limits_2^x \frac{du}{\log u} \right) \geq 0 \tag{11}\]
and
\FA{4-12}\[\liminf\limits_{x = \infty} \frac{\log^q x}{x} \left( \pi(x) - \int\limits_2^x \frac{du}{\log u} \right) \leq 0; \tag{12}\]
the \Example{84}upper limit of indetermination thus lies between $0$ (incl.) and $\infty$ (incl.), and the lower between $-\infty$ (incl.) and $0$ (incl.).

The first thing that follows from \FR{4-11}{(11)} and \FR{4-12}{(12)}\footnote{“IV-me Théorème”: \Go{\Here-b-Tschebyschef-1}{\textbf{1a,}} p. 220; \Go{\Here-b-Tschebyschef-1}{\textbf{1b,}} p. 214; \Go{\Here-b-Tschebyschef-2}{\textbf{2a,}} p. 150; \Go{\Here-b-Tschebyschef-2}{\textbf{2b,}} pp. 354--355; \Go{\Here-b-Tschebyschef-2}{\textbf{2c,}} p. 40; \Go{\Here-b-Tschebyschef-8}{\textbf{8,}} pp. 231--232.} is this, for each individual $q$: If
\FA{4-13}\[\lim\limits_{x = \infty} \frac{\log^q x}{x} \left( \pi(x) - \int\limits_2^x \frac{du}{\log u} \right) \tag{13}\]
exists, then this limit is $= 0$.

So in particular, for $q = 1$, if we take \FR{4-1}{(1)} into account: Either
\[\lim\limits_{x = \infty} \frac{\pi(x)}{\frac{x}{\log x}}\]
does not exist or this limit is $= 1$.

More precisely still, for $q = 1$ Chebyshev proved from relations \FR{4-11}{(11)} and \FR{4-12}{(12)} that
\FA{4-14}\[\limsup\limits_{x = \infty} \frac{\pi(x)}{\frac{x}{\log x}} \geq 1 \tag{14}\]
\Pg{17}and
\FA{4-15}\[\liminf\limits_{x = \infty} \frac{\pi(x)}{\frac{x}{\log x}} \leq 1. \tag{15}\]
Indeed, if
\[\lim\limits_{x = \infty} F(x) = \alpha\]
and
\[\limsup\limits_{x = \infty} G(x) = \beta,\]
then
\[\limsup\limits_{x = \infty} (F(x) + G(x)) = \alpha + \beta,\]
and the corresponding statement holds for the $\liminf$ in place of the $\limsup$.

Chebyshev drew one more important consequence\footnote{“III-ème Théorème”: \Go{\Here-b-Tschebyschef-1}{\textbf{1a,}} p. 218; \Go{\Here-b-Tschebyschef-1}{\textbf{1b,}} p. 212; \Go{\Here-b-Tschebyschef-2}{\textbf{2a,}} p. 148; \Go{\Here-b-Tschebyschef-2}{\textbf{2b,}} p. 352; \Go{\Here-b-Tschebyschef-2}{\textbf{2c,}} p. 38; \Go{\Here-b-Tschebyschef-8}{\textbf{8,}} p. 229.} from his theorems \FR{4-11}{(11)} and \FR{4-12}{(12)}, one that refuted Legendre's conjecture about the limit
\[\lim\limits_{x = \infty} A(x)\]
of \Go{\Here-s-2}{§~2}. Chebyshev proved: If
\[\lim\limits_{x = \infty} A(x)\]
exists\footnote{By the existence of a limit I always mean that the limit exists and is finite, even though I occasionally use the notation
\[\lim\limits_{x = \infty} f(x) = \infty.\]
}, then this limit is $= 1$. To see this, from the definition
\[\pi(x) = \frac{x}{\log x - A(x)}\]
we have first
\[\begin{aligned} A(x) &= \log x - \frac{x}{\pi(x)} \\ &= \frac{x}{\pi(x) \log x} \frac{\log^2 x}{x} \left( \pi(x) - \frac{x}{\log x} \right);\end{aligned}\]
from the existence of
\[\lim\limits_{x = \infty} A(x) = A_0\]
it follows a fortiori that
\[\begin{gathered} \lim\limits_{x = \infty} \frac{A(x)}{\log x} = 0, \\ \lim\limits_{x = \infty} \frac{x}{\pi(x) \log x} = 1,\end{gathered}\]
\Pg{18}and hence
\FA{4-16}\[\lim\limits_{x = \infty} \frac{\log^2 x}{x} \left( \pi(x) - \frac{x}{\log x} \right) = A_0. \tag{16}\]
Now by \FR{4-5}{(5)} with $q = 1$ we have
\[\lim\limits_{x = \infty} \frac{\int\limits_2^x \frac{du}{\log u} - \frac{x}{\log x}}{\frac{x}{\log^2 x}} = 1,\]
or
\FA{4-17}\[\lim\limits_{x = \infty} \frac{\log^2 x}{x} \left( \int\limits_2^x \frac{du}{\log u} - \frac{x}{\log x} \right) = 1, \tag{17}\]
so that subtracting \FR{4-17}{(17)} from \FR{4-16}{(16)} gives
\[\lim\limits_{x = \infty} \frac{\log^2 x}{x} \left( \pi(x) - \int\limits_2^x \frac{du}{\log u} \right) = A_0 - 1.\]
Thus by Chebyshev's theorem on the limit \FR{4-13}{(13)} the following would have to hold:
\[\begin{gathered} A_0 - 1 = 0, \\ A_0 = 1.\end{gathered}\]

Taking into account the relation
\[\lim\limits_{x = \infty} \frac{\log^q x}{x} \left( \int\limits_2^x \frac{du}{\log u} - \left( \frac{x}{\log x} + \frac{1!\,x}{\log^2 x} + \cdots + \frac{(q - 1)!\,x}{\log^q x} \right) \right) = 0\]
contained in \FR{4-5}{(5)} for integral $q \geq 1$, Chebyshev drew a further consequence\footnote{The main content of the “V-ème Théorème”: \Go{\Here-b-Tschebyschef-1}{\textbf{1a,}} p. 223; \Go{\Here-b-Tschebyschef-1}{\textbf{1b,}} p. 217; \Go{\Here-b-Tschebyschef-2}{\textbf{2a,}} p. 152; \Go{\Here-b-Tschebyschef-2}{\textbf{2b,}} p. 358; \Go{\Here-b-Tschebyschef-2}{\textbf{2c,}} p. 43; \Go{\Here-b-Tschebyschef-8}{\textbf{8,}} p. 235.} from his theorem: For integral $q \geq 1$, given $\delta > 0$, the product
\FA{4-18}\[\frac{\log^q x}{x} \left\{ \pi(x) - \left( \frac{x}{\log x} + \cdots + \frac{(q - 1)!\,x}{\log^q x} \right) \right\} \tag{18}\]
is again and again $> -\delta$ and again and again $< \delta$; that is, the $\limsup$ of the expression \FR{4-18}{(18)} is $\geq 0$, its $\liminf$ is $\leq 0$, and its $\lim$ therefore either does not exist or is $0$.

The main result of Chebyshev's second paper\footnote{\Go{\Here-b-Tschebyschef-4}{\textbf{4.}} In listing the main results of this paper I give no more precise page references, since some of the results are to be found only between the lines, and Chebyshev does not bring them out as sharply as he does in his first paper.} is as follows:

\Pg{19}{\itshape We have
\[\liminf\limits_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} > 0\]
and even
\FA{4-19}\[\liminf\limits_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} \geq a, \tag{19}\]
where $a$ denotes the numerical constant
\[\log \frac{2^{\frac{1}{2}} 3^{\frac{1}{3}} 5^{\frac{1}{5}}}{30^{\frac{1}{30}}} = 0.92129 \cdots;\]
on the other hand, we have
\[\limsup\limits_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} < \infty\]
(that is, the $\limsup$ is finite), and even
\FA{4-20}\[\begin{aligned} \limsup\limits_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} &\leq \frac{6}{5} a \\ &= 1.10555 \cdots.\end{aligned} \tag{20}\]
\par}

Taken together with \FR{4-14}{(14)} and \FR{4-15}{(15)}, the results \FR{4-19}{(19)} and \FR{4-20}{(20)} had established that
\FA{4-21}\[0.92129 \cdots \leq \liminf\limits_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} \leq 1 \tag{21}\]
and
\FA{4-22}\[1 \leq \limsup\limits_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} \leq 1.10555 \cdots. \tag{22}\]

Chebyshev proved these results \FR{4-19}{(19)} and \FR{4-20}{(20)} about the quotient
\[\frac{\pi(x)}{\frac{x}{\log x}}\]
by turning first to the more manageable quotient
\[\frac{\vartheta(x)}{x},\]
where
\[\vartheta(x) = \sum\limits_{p \leq x} \log p\]
\Pg{20}(the sum of the natural logarithms of all primes $\leq x$). For its limits of \Example{65}indetermination he established the relations analogous to \FR{4-19}{(19)} and \FR{4-20}{(20)}:
\FA{4-23}\[\liminf\limits_{x=\infty} \frac{\vartheta(x)}{x} \geq a \tag{23}\]
and
\FA{4-24}\[\limsup\limits_{x=\infty} \frac{\vartheta(x)}{x} \leq \frac{6}{5} a. \tag{24}\]

He went from \FR{4-23}{(23)} and \FR{4-24}{(24)} to \FR{4-19}{(19)} and \FR{4-20}{(20)} by relying on the obvious\footnote{Indeed, $\frac{\vartheta(n) - \vartheta(n-1)}{\log n} = 1$ or $= 0$ according as $n$ is prime or composite.} identity
\FA{4-25}\[\pi(x) - \pi(l-1) = \sum\limits_{n=l}^{x} \frac{\vartheta(n) - \vartheta(n-1)}{\log n} \qquad (x \geq l \geq 2;\ x \text{ and } l \text{ integral}) \tag{25}\]
and reasoning roughly as follows: Suppose that from a certain point $l-1$ on, where $l$ is integral and $\geq 2$\footnote{Here I follow Chebyshev even in his notation, to make it quite clear that Chebyshev had already proved the following implicitly, without saying so: If
\[\lim\limits_{x=\infty} \frac{\vartheta(x)}{x} = 1,\]
then
\[\lim\limits_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} = 1.\]
}, we have
\[\vartheta_{\mathrm{I}}(x) \geq \vartheta(x) \geq \vartheta_{\mathrm{II}}(x),\]
so that $\vartheta_{\mathrm{I}}(x)$ is an upper bounding function and $\vartheta_{\mathrm{II}}(x)$ a lower bounding function for $\vartheta(x)$. The identity
\[\pi(x) - \pi(l-1) = \sum\limits_{n=l}^{x} \vartheta(n) \left( \frac{1}{\log n} - \frac{1}{\log(n+1)} \right) - \frac{\vartheta(l-1)}{\log l} + \frac{\vartheta(x)}{\log(x+1)},\]
which follows from \FR{4-25}{(25)}, gives, for integral $x \geq l$,
\FA{4-26}\[\begin{aligned} \pi(x) - \pi(l-1) &\geq \sum\limits_{n=l}^{x} \vartheta_{\mathrm{II}}(n) \left( \frac{1}{\log n} - \frac{1}{\log(n+1)} \right) - \frac{\vartheta_{\mathrm{I}}(l-1)}{\log l} + \frac{\vartheta_{\mathrm{II}}(x)}{\log(x+1)} \\ &= \frac{\vartheta_{\mathrm{II}}(l-1) - \vartheta_{\mathrm{I}}(l-1)}{\log l} + \sum\limits_{n=l}^{x} \frac{\vartheta_{\mathrm{II}}(n) - \vartheta_{\mathrm{II}}(n-1)}{\log n}\end{aligned} \tag{26}\]
\Pg{21}and
\FA{4-27}\[\begin{aligned} \pi(x) - \pi(l-1) &\leq \sum\limits_{n=l}^{x} \vartheta_{\mathrm{I}}(n) \left(\frac{1}{\log n} - \frac{1}{\log(n+1)}\right) - \frac{\vartheta_{\mathrm{II}}(l-1)}{\log l} + \frac{\vartheta_{\mathrm{I}}(x)}{\log(x+1)} \\ &= \frac{\vartheta_{\mathrm{I}}(l-1) - \vartheta_{\mathrm{II}}(l-1)}{\log l} + \sum\limits_{n=l}^{x} \frac{\vartheta_{\mathrm{I}}(n) - \vartheta_{\mathrm{I}}(n-1)}{\log n}.\end{aligned} \tag{27}\]

Thus if for all $x \geq l-1$ we have
\[\frac{\vartheta(x)}{x} \leq b,\]
we can set
\[\begin{aligned} \vartheta_{\mathrm{I}}(x) &= bx, \\ \vartheta_{\mathrm{II}}(x) &= 0,\end{aligned}\]
and \FR{4-27}{(27)} gives, for integral $x \geq l$,
\[\begin{aligned} \pi(x) &< c + b \sum\limits_{n=l}^{x} \frac{1}{\log n} \\ &\leq c + b \sum\limits_{n=2}^{x} \frac{1}{\log n} \\ &\leq c + \frac{b}{\log 2} + b \int\limits_{2}^{x} \frac{du}{\log u},\end{aligned}\]
where $c$ is a constant. That is, for $x \geq l$, integral or not, we have
\[\begin{aligned} \pi(x) &= \pi([x]) \\ &\leq c + \frac{b}{\log 2} + b \int\limits_{2}^{[x]} \frac{du}{\log u} \\ &\leq c + \frac{b}{\log 2} + b \int\limits_{2}^{x} \frac{du}{\log u},\end{aligned}\]
and hence
\[\limsup_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} \leq b.\]
This says that
\[\limsup_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} \leq \limsup_{x=\infty} \frac{\vartheta(x)}{x}.\]

We could likewise infer
\[\liminf_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} \geq \liminf_{x=\infty} \frac{\vartheta(x)}{x}\]
\Pg{22}from \FR{4-26}{(26)}, but this is immediately clear from
\[\begin{aligned} \vartheta(x) &= \sum\limits_{p \leq x} \log p \\ &\leq \sum\limits_{p \leq x} \log x \\ &= \pi(x) \log x, \\ \frac{\vartheta(x)}{x} &\leq \frac{\pi(x)}{\frac{x}{\log x}}.\end{aligned}\]

Thus \FR{4-23}{(23)} and \FR{4-24}{(24)} really do give \FR{4-19}{(19)} and \FR{4-20}{(20)}, and these, combined with the results of Chebyshev's first paper, give \FR{4-21}{(21)} and \FR{4-22}{(22)}.

This is what prompted Chebyshev's second paper: Bertrand\footnote{On p. 129 of the \emph{Mémoire sur le nombre de valeurs que peut prendre une fonction quand on y permute les lettres qu'elle renferme.} Journal de l'École Royale Polytechnique, issue 30 (in vol. 18), pp. 123--140; 1845.} had used a theorem in the course of a group-theoretic investigation, though he could not prove it and had verified it only as far as the tables went\footnote{So he declared the group-theoretic result in question proved for all permutation groups on up to 6 million elements, but only for those.}: “For every integral $x \geq 7$ there is at least one prime $p$ in the interval
\[\frac{x}{2} < p \leq x - 2.\]
” Here is how the theorem is proved, following Chebyshev. By \FR{4-23}{(23)} and \FR{4-24}{(24)}, given $\delta > 0$, we have from a certain $l = l(\delta)$ on, that is, for all $x \geq l$,
\FA{4-28}\[a - \delta < \frac{\vartheta(x)}{x} < \frac{6}{5} a + \delta; \tag{28}\]
in particular, then, from some $l$ on we have
\[0.9 < \frac{\vartheta(x)}{x} < 1.2.\]
Thus for $x \geq l$, if we use the lower estimate for $\vartheta(2x)$ and the upper estimate for $\vartheta(x)$, we have
\[\begin{aligned} \vartheta(2x) - \vartheta(x) &> 0.9 \cdot 2x - 1.2 \cdot x \\ &= 0.6 \cdot x;\end{aligned}\]
\Pg{23}and since
\[\begin{aligned} \pi(2x) - \pi(x) &= \sum\limits_{x < p \leq 2x} 1 \\ &\geq \sum\limits_{x < p \leq 2x} \frac{\log p}{\log (2x)} \\ &= \frac{1}{\log (2x)} \sum\limits_{x < p \leq 2x} \log p \\ &= \frac{\vartheta(2x) - \vartheta(x)}{\log (2x)},\end{aligned}\]
for $x \geq l$ we have
\[\pi(2x) - \pi(x) > 0.6 \frac{x}{\log (2x)} \cdot.\]
Hence
\[\lim\limits_{x = \infty} (\pi(2x) - \pi(x)) = \infty;\]
that is, the number of primes between $x$ (excl.) and $2x$ (incl.) tends to infinity. It follows that \Example{155}from a certain point on there is at least one prime between $\frac{x}{2}$ (excl.) and $x - 2$ (incl.), and up to that point the theorem only had to be verified from the tables. So Chebyshev proved Bertrand's postulate, and more besides.

Chebyshev could draw a sharper conclusion still from \FR{4-28}{(28)}: If $\delta > 0$, then for $x \geq l = l(\delta)$, whatever $\varepsilon > 0$ may be, we have
\FA{4-29}\[\begin{aligned} \vartheta((1 + \varepsilon)x) - \vartheta(x) &> (1 + \varepsilon)(a - \delta)x - (\tfrac{6}{5}a + \delta)x \\ &= \{(1 + \varepsilon - \tfrac{6}{5})a - (2 + \varepsilon)\delta\}x.\end{aligned} \tag{29}\]
For each $\varepsilon > \frac{1}{5}$ we can choose $\delta > 0$ small enough that the expression in braces in \FR{4-29}{(29)} is positive; thus for all $\varepsilon > \frac{1}{5}$ we have
\[\liminf\limits_{x = \infty} \frac{\vartheta((1 + \varepsilon)x) - \vartheta(x)}{x} > 0,\]
and the following inequality then gives the limit:
\[\begin{gathered} \pi((1 + \varepsilon)x) - \pi(x) \geq \frac{\vartheta((1 + \varepsilon)x) - \vartheta(x)}{\log ((1 + \varepsilon)x)} \\ \lim\limits_{x = \infty} \{\pi((1 + \varepsilon)x) - \pi(x)\} = \infty.\end{gathered}\]
In words: If $\varepsilon > \frac{1}{5}$, then between $x$ (excl.) and $(1 + \varepsilon)x$ (incl.) there is at least one prime from a certain point on, at least two primes from a certain point on, $\cdots$, and, given $q$, at least $q$ primes from a certain point on.

This also proves the following: If $p_n$ denotes the $n$th prime, \Pg{24}then
\[\limsup\limits_{n = \infty} \frac{p_{n+1}}{p_n} \leq \tfrac{6}{5}.\]
For otherwise there would be an $\varepsilon > \frac{1}{5}$ such that infinitely often we have
\[\frac{p_{n+1}}{p_n} > 1 + \varepsilon,\]
that is, no prime lies between $p_n$ (excl.) and $(1 + \varepsilon)p_n$ (incl.), contrary to what we have just proved.

At the end of his second paper Chebyshev also notes that the arithmetic mean of $a\frac{x}{\log x}$ and $\frac{6}{5}a\frac{x}{\log x}$, namely $\frac{11}{10}a\frac{x}{\log x}$, represents the prime number function $\pi(x)$ with an error which, when divided by the approximating function $\frac{11}{10}a\frac{x}{\log x}$, is from a certain point on less than $\frac{1}{10}$. Indeed, given $\delta > 0$, by relations \FR{4-19}{(19)} and \FR{4-20}{(20)} we have from a certain point on
\FA{4-30}\[\begin{gathered} a - \delta < \frac{\pi(x) \log x}{x} < \tfrac{6}{5}a + \delta, \\ -\tfrac{1}{10}a - \delta < \frac{\pi(x) \log x}{x} - \tfrac{11}{10}a < \tfrac{1}{10}a + \delta, \\ \left| \frac{\pi(x) \log x}{x} - \tfrac{11}{10}a \right| < \tfrac{1}{10}a + \delta, \\ \left| \frac{\pi(x) - \frac{11}{10} \frac{ax}{\log x}}{\frac{11}{10} \frac{ax}{\log x}} \right| < \tfrac{1}{11} + \frac{10}{11a}\delta,\end{gathered} \tag{30}\]
and the bound is less than $\frac{1}{10}$ if only $\delta$ is chosen small enough.

We can make the point more sharply by going on from \FR{4-30}{(30)} as follows for $0 < \delta < a$:
\[\begin{gathered} \begin{aligned} \left| \frac{\pi(x) - \frac{11}{10} \frac{ax}{\log x}}{\pi(x)} \right| &< (\tfrac{1}{10}a + \delta) \frac{\frac{x}{\log x}}{\pi(x)} \\ &< (\tfrac{1}{10}a + \delta) \frac{1}{a - \delta}, \end{aligned} \\ \limsup\limits_{x = \infty} \frac{\left| \pi(x) - \frac{11}{10} \frac{ax}{\log x} \right|}{\pi(x)} \leq \tfrac{1}{10}.\end{gathered}\]
That is, given $\delta > 0$, the error in absolute value, relative to the true value, is from a certain point on $< \frac{1}{10} + \delta$, and hence, for example, is from a certain point on $< \frac{1}{9}$.

\Pg{25}In the course of his second paper Chebyshev drew the following interesting consequence from his theorems \FR{4-23}{(23)} and \FR{4-24}{(24)}, which of course can also be written, with constants $A$, $B$, as
\[Ax < \vartheta(x) < Bx \qquad (x \geq 2):\]

If $F(n)$ is defined and positive for all integral $n \geq 2$, and if, moreover,
\[\frac{F(n)}{\log n}\]
never increases as $n$ increases, then the series
\FA{4-31}\[\sum\limits_{p} F(p) = F(2) + F(3) + F(5) + \cdots \tag{31}\]
and
\FA{4-32}\[\sum\limits_{n=2}^{\infty} \frac{F(n)}{\log n} = \frac{F(2)}{\log 2} + \frac{F(3)}{\log 3} + \frac{F(4)}{\log 4} + \cdots \tag{32}\]
are either both convergent or both divergent.

Indeed, for integral $x \geq 2$ we have
\[\begin{aligned} \sum\limits_{p \leq x} F(p) &= \sum\limits_{n=2}^{x} \frac{(\vartheta(n) - \vartheta(n - 1)) F(n)}{\log n} \\ &= \sum\limits_{n=2}^{x} \vartheta(n) \left( \frac{F(n)}{\log n} - \frac{F(n + 1)}{\log (n + 1)} \right) + \frac{\vartheta(x) F(x + 1)}{\log (x + 1)}.\end{aligned}\]
Thus on the one hand, since by hypothesis we always have
\[\frac{F(n)}{\log n} - \frac{F(n + 1)}{\log (n + 1)} \geq 0,\]
we have
\FA{4-33}\[\begin{aligned} \sum\limits_{p \leq x} F(p) &< \sum\limits_{n=2}^{x} Bn \left( \frac{F(n)}{\log n} - \frac{F(n + 1)}{\log (n + 1)} \right) + \frac{BxF(x + 1)}{\log (x + 1)} \\ &= B \sum\limits_{n=2}^{x} \frac{F(n)}{\log n} (n - (n - 1)) + \frac{BF(2)}{\log 2} \\ &= B \sum\limits_{n=2}^{x} \frac{F(n)}{\log n} + \frac{BF(2)}{\log 2};\end{aligned} \tag{33}\]
on the other hand,
\FA{4-34}\[\begin{aligned} \sum\limits_{p \leq x} F(p) &> \sum\limits_{n=2}^{x} An \left( \frac{F(n)}{\log n} - \frac{F(n + 1)}{\log (n + 1)} \right) + \frac{AxF(x + 1)}{\log (x + 1)} \\ &= A \sum\limits_{n=2}^{x} \frac{F(n)}{\log n} + \frac{AF(2)}{\log 2} \cdot.\end{aligned} \tag{34}\]
\Pg{26}By \FR{4-33}{(33)} the series \FR{4-31}{(31)} converges if \FR{4-32}{(32)} does, and by \FR{4-34}{(34)} the converse holds.

Of course, what we have proved shows that the assertion is also true if $F(n)$ satisfies the conditions
\[\frac{F(n)}{\log n} \geq \frac{F(n + 1)}{\log (n + 1)} > 0\]
only from a certain point on; for changing finitely many terms of a series has no effect on its convergence or divergence.

I have lingered so long over Chebyshev because he was the first whose publications gave general prime number theory established results. The reader will learn later, in the systematic account of prime number theory, how Chebyshev proved the inequalities \FR{4-23}{(23)} and \FR{4-24}{(24)}, from which I was able to develop the further results of his second paper in a few strokes.

As the preceding discussion shows, the questions Chebyshev was unable to settle were above all the following, which are closely connected with one another.

1. Is it true that
\[\lim\limits_{x = \infty} \frac{\pi(x) \log x}{x}\]
and
\[\lim\limits_{x = \infty} \frac{\vartheta(x)}{x}\]
exist? (In that case the two limits must be $= 1$ by Chebyshev's results, and \FR{4-3}{(3)} and \FR{4-4}{(4)} would be proved.)

2. Is it true that for all $\varepsilon > 0$ we have
\[\lim\limits_{x = \infty} \{\pi((1 + \varepsilon)x) - \pi(x)\} = \infty,\]
or, what obviously amounts to exactly the same thing, that
\[\lim\limits_{n = \infty} \frac{p_{n+1}}{p_n} = 1?\]

Obviously, conjecture 1 goes deeper still than conjecture 2, which would be confirmed along with it.

As we saw above, conjecture 1 is equivalent to
\[\lim\limits_{x = \infty} \frac{\pi(x)}{\int\limits_{2}^{x} \frac{du}{\log u}} = 1.\]
\Pg{27}For later use I will also put it at once in the following form:
\[\lim_{x=\infty} \frac{\pi(x)}{\operatorname{Li}(x)} = 1,\]
where $\operatorname{Li}(x)$ (read: \Example{67}logarithmic integral of $x$) differs from
\[\int\limits_2^x \frac{du}{\log u}\]
only by a constant. For $x > 1$ we define it, with positive $\delta$ decreasing to zero, by
\FA{4-35}\[\operatorname{Li}(x) = \lim_{\delta=0} \left( \int\limits_0^{1-\delta} \frac{du}{\log u} + \int\limits_{1+\delta}^x \frac{du}{\log u} \right), \tag{35}\]
so that the constant is $= \operatorname{Li}(2)$:
\[\operatorname{Li}(x) = \operatorname{Li}(2) + \int\limits_2^x \frac{du}{\log u}.\]
Here is why the limit \FR{4-35}{(35)} exists (whereas
\[\int\limits_0^x \frac{du}{\log u}\]
is meaningless). First we may integrate right down to $u = 0$, since for $u$ decreasing to 0 we have
\[\lim_{u=0} \frac{1}{\log u} = 0;\]
next, if we put
\[u = e^v,\]
then for $0 < \delta < 1$ we have
\[\begin{aligned} \int\limits_0^{1-\delta} \frac{du}{\log u} &= \int\limits_{-\infty}^{\log(1-\delta)} \frac{e^v}{v}\, dv \\ &= \int\limits_{-\infty}^{-1} \frac{e^v}{v}\, dv + \int\limits_{-1}^{\log(1-\delta)} \frac{e^v}{v}\, dv\end{aligned}\]
as well as
\[\int\limits_{1+\delta}^x \frac{du}{\log u} = \int\limits_{\log(1+\delta)}^{\log x} \frac{e^v}{v}\, dv.\]
\Pg{28}Now
\[\frac{e^v}{v} = \frac{1}{v} + 1 + \frac{v}{2!} + \cdots;\]
the sum from the second term onward,
\[\frac{e^v - 1}{v} = 1 + \frac{v}{2!} + \cdots,\]
can certainly be integrated across $v = 0$, so that we simply have
\[\lim_{\delta=0} \left( \int\limits_{-1}^{\log(1-\delta)} \frac{e^v - 1}{v}\, dv + \int\limits_{\log(1+\delta)}^{\log x} \frac{e^v - 1}{v}\, dv \right) = \int\limits_{-1}^{\log x} \frac{e^v - 1}{v}\, dv.\]
The expression
\[\begin{aligned} \int\limits_{-1}^{\log(1-\delta)} \frac{1}{v}\, dv + \int\limits_{\log(1+\delta)}^{\log x} \frac{1}{v}\, dv &= \log(-\log(1-\delta)) + \log \frac{\log x}{\log(1+\delta)} \\ &= \log\log x + \log \frac{-\log(1-\delta)}{\log(1+\delta)}\end{aligned}\]
certainly has a limit, since
\[\begin{aligned} \lim_{\delta=0} \frac{-\log(1-\delta)}{\log(1+\delta)} &= \lim_{\delta=0} \frac{\delta + \frac{\delta^2}{2} + \cdots}{\delta - \frac{\delta^2}{2} + \cdots} \\ &= 1;\end{aligned}\]
that limit is $\log\log x$.

Conjecture 1 is also equivalent to
\[\lim_{x=\infty} \frac{\pi(x)}{\sum\limits_{n=2}^{[x]} \frac{1}{\log n}} = 1,\]
as I emphasize in view of a passage in Dirichlet mentioned above; for of course, when $x \geq 2$, we have
\[\begin{aligned} \sum\limits_{n=2}^{[x]} \frac{1}{\log n} &> \int\limits_2^{[x]+1} \frac{du}{\log u} \\ &> \int\limits_2^x \frac{du}{\log u}\end{aligned}\]
\Pg{29}and
\[\begin{aligned} \sum\limits_{n=2}^{[x]} \frac{1}{\log n} &< \frac{1}{\log 2} + \int\limits_2^{[x]} \frac{du}{\log u} \\ &\leq \frac{1}{\log 2} + \int\limits_2^x \frac{du}{\log u},\end{aligned}\]
and hence
\[\begin{gathered} \left| \sum\limits_{n=2}^{[x]} \frac{1}{\log n} - \int\limits_2^x \frac{du}{\log u} \right| < \frac{1}{\log 2}, \\ \lim_{x=\infty} \frac{\sum\limits_{n=2}^{[x]} \frac{1}{\log n}}{\int\limits_2^x \frac{du}{\log u}} = 1.\end{gathered}\]

\Sect{5}{§~5.\SourceMark{5}}{Riemann.}{§ 5. Riemann.}

Riemann, to whom prime number theory owes its most brilliant and fruitful paper\footnote{\Go{\Here-b-Riemann-1}{\textbf{1}}; \Go{\Here-b-Riemann-2}{\textbf{2.}}} (from the year\footnote{It is printed in the report on the November 3, 1859, meeting of the Berlin Academy.} 1860), set himself a goal related to Chebyshev's but still distinct from it, and tackled it with much stronger tools. His goal was to give, for a function closely related to $\pi(x)$ and dependent on the distribution of the primes, a definite, exact expression containing a term $\operatorname{Li}(x)$ and infinitely many other terms. That exact but rather complicated\footnote{I ask the reader not to be put off by the complicated discussion of this formula. Riemann's formula is far from the most important thing in prime number theory and will not appear again until Chapter 19 of this work, where it will be proved. The other properties of the zeta function mentioned in this section will not come up again before Chapter 15 either.} expression, by the way, does not at all make it evident that
\[\lim_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} = 1;\]
\Pg{30}so one must not think that Riemann's formula, even if he had proved it, would have solved Chebyshev's problems. But Riemann by no means succeeded in proving the “Riemann \Example{110}prime number formula” that he had conjectured; he only made the tool, and once it had been refined, this conjecture and much else could be proved with it. That tool is the application of the theory of functions of a complex argument $s$ to one quite specific function $\zeta(s)$, the “Riemann zeta function,” which in the \Example{57}half-plane\footnote{I use $\sigma = \mathfrak{R}(s)$ for the real part of the complex number $s = \sigma + ti$, and $t = \mathfrak{J}(s)$ for the coefficient of $i$ in the purely imaginary part.} $\mathfrak{R}(s) > 1$ is defined by the series
\[\zeta(s) = \sum\limits_{n=1}^{\infty} \frac{1}{n^s},\]
where $n^s$ means $e^{s \log n}$ with $\log n$ real.

Riemann proved:

{\itshape 1. The function $\zeta(s)$ is \Example{122}regular throughout the plane except at the point $s = 1$, which is a \Example{101}pole of the first \Example{97}order with \Example{123}residue 1; in other words,
\[(s - 1)\zeta(s)\]
and
\[\zeta(s) - \frac{1}{s-1}\]
are entire transcendental functions.\par}

{\itshape 2. The function\footnote{I assume that the properties of Euler's gamma function are known.}
\[\Gamma\left(\frac{s}{2}\right) \pi^{-\frac{s}{2}} \zeta(s)\]
(which, by the way, has poles of the first order at $s = 0$ and $s = 1$ and is regular elsewhere) is unchanged when $s$ is replaced by $1 - s$.\par}

By using the known \Example{44}functional equations of the \Example{47}gamma function, one could put this in the form
\[\zeta(1 - s) = \frac{2}{(2\pi)^s} \cos \frac{s\pi}{2}\, \Gamma(s)\zeta(s);\]
in this form or the original one it says that the quotient
\[\frac{\zeta(1-s)}{\zeta(s)}\]
can be expressed in terms of known functions, that is, that we have \Pg{31}the behavior of the function $\zeta(s)$ under control throughout the plane if we can follow it in the half-plane
\[\sigma \geq \frac{1}{2}.\]

From these results Riemann could easily conclude that $\zeta(s)$ vanishes to first order at $s = -2$, $s = -4$, $s = -6, \cdots$, and in general at $s = -2q$ (where $q$ is a positive integer), but is otherwise nonzero for all real $s$, as well as for $\sigma < 0$ and for $\sigma > 1$, so that any zeros other than $-2q$ that may exist lie in the \Example{134}strip $0 \leq \sigma \leq 1$ and are not real.

Riemann further conjectured, though he could offer only heuristic grounds in support, that the zeta function has the following six properties:

{\itshape I. There are infinitely many zeros of $\zeta(s)$ in the strip $0 \leq \sigma \leq 1$; they are of course distributed symmetrically about the real axis and, by the functional equation, also symmetrically about the line $\sigma = \frac{1}{2}$.\par}

II. \emph{If, for $T > 0$, $N(T)$ denotes the number\footnote{This number is finite for every $T$, since with the restriction $0 \leq \sigma \leq 1$ we are dealing only with a bounded region of the complex plane.} of zeros (multiple zeros counted with their multiplicities) whose ordinate lies between $0$ (excl.) and $T$ (incl.), then}
\FA{5-1}\[N(T) = \frac{1}{2\pi} T \log T - \frac{1 + \log(2\pi)}{2\pi} T + O(\log T). \tag{1}\]

Here I use the notation $O(\log T)$ for a function of $T$ whose quotient by $\log T$ is, in absolute value, below a fixed bound for all $T$ from a certain point on. In general, if $g(x)$ is a function of $x$ defined and positive for all real $x$ from some value on, and $f(x)$ is a real or complex function of $x$ defined from some real $x$ on, I mean by the notation
\[f(x) = O(g(x))\]
(read: $O$ of $g(x)$) that
\[\limsup_{x = \infty} \frac{|f(x)|}{g(x)}\]
is finite, that is, that there are two numbers $\xi$ and $A$ such that for all $x \geq \xi$ we have
\[|f(x)| < A g(x).\]

\Pg{32}In the case above there is of course, if \FR{5-1}{(1)} is true at all, an $A$ that works for all $T \geq 2$, since on the finite interval $2 \leq T \leq \xi$ the expression
\[\frac{\left| N(T) - \frac{1}{2\pi} T \log T + \frac{1 + \log(2\pi)}{2\pi} T\Sic{3} \right|}{\log T}\]
is certainly below a fixed bound. In other words, \FR{5-1}{(1)} says: There is an absolute constant $A$ such that for all $T \geq 2$ we have
\[\left| N(T) - \left( \frac{1}{2\pi} T \log T - \frac{1 + \log(2\pi)}{2\pi} T \right) \right| < A \log T.\]

II implies I; in particular, it follows easily from II that if $\beta_n + \gamma_n i$ $(n = 1, 2, \cdots)$ are the zeros in the upper half-plane, arranged in order of increasing ordinates $\gamma_n$, then
\[\sum\limits_{n=1}^{\infty} \frac{1}{\gamma_n^2}\]
converges, whereas
\[\sum\limits_{n=1}^{\infty} \frac{1}{\gamma_n}\]
diverges; that is:

{\itshape III. If $\varrho = \beta + \gamma i$ runs through all the nonreal \Example{157}roots of $\zeta(s)$, then
\[\sum\limits_{\varrho} \frac{1}{|\varrho|^2}\]
converges, whereas
\[\sum\limits_{\varrho} \frac{1}{|\varrho|}\]
diverges.\par}

It follows from III that what we now call the Weierstrass product representation of the entire transcendental function
\[(s - 1) \frac{s}{2} \Gamma\left(\frac{s}{2}\right) \zeta(s) = (s - 1) \Gamma\left(\frac{s}{2} + 1\right) \zeta(s)\]
has the form
\FA{5-2}\[(s - 1) \Gamma\left(\frac{s}{2} + 1\right) \zeta(s) = e^{k(s)} \prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}}, \tag{2}\]
where $k(s)$ is an entire transcendental function. So if $C$ denotes \Example{38}Euler's constant, we \Pg{33}have
\[\begin{aligned} (s - 1) \zeta(s) &= \frac{1}{\Gamma\left(\frac{s}{2} + 1\right)} e^{k(s)} \prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}} \\ &= e^{C \frac{s}{2}} \prod\limits_{q=1}^{\infty} \left(1 + \frac{s}{2q}\right) e^{-\frac{s}{2q}} \cdot e^{k(s)} \prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}},\end{aligned}\]
or, in short,
\FA{5-3}\[(s - 1) \zeta(s) = e^{K(s)} \prod\limits_{\mathfrak{r}} \left(1 - \frac{s}{\mathfrak{r}}\right) e^{\frac{s}{\mathfrak{r}}}, \tag{3}\]
where $\mathfrak{r}$ runs through all the roots of $\zeta(s)$ and $K(s)$ is an entire function\footnote{The expression “entire function” or “entire transcendental function” is not meant to exclude the special case of an integral rational function, including the still more special case of a constant.}.

Riemann now went on to conjecture, on heuristic grounds:

{\itshape IV. The entire transcendental functions $k(s)$ and $K(s) = k(s) + \frac{C}{2} s$ appearing in \FR{5-2}{(2)} and \FR{5-3}{(3)} are integral rational functions of the first degree, so that, however the roots $\varrho$ and $\mathfrak{r}$ are ordered,
\[(s - 1) \zeta(s) = a e^{bs} \frac{1}{\Gamma\left(\frac{s}{2} + 1\right)} \prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}}\]
and
\[(s - 1) \zeta(s) = A e^{Bs} \prod\limits_{\mathfrak{r}} \left(1 - \frac{s}{\mathfrak{r}}\right) e^{\frac{s}{\mathfrak{r}}}\]
hold, where $a, b, A, B$ are constants.\par}

{\itshape V. The roots $\varrho$ of $\zeta(s)$ that belong to the strip $0 \leq \sigma \leq 1$ all have \Example{121}real part $\frac{1}{2}$.\par}

{\itshape VI. The identity labeled \FR{5-5}{(5)} below holds for a function closely related to $\pi(x)$.\par}

To explain VI, we must first say here what several symbols mean.

Let
\[\operatorname{Li}(e^w)\]
(read: the logarithmic integral of $e^w$) be defined for all nonreal $w = u + vi$ \Pg{34}$(v \gtrless 0)$ by the integrals taken along horizontal lines:
\[\begin{aligned} \operatorname{Li}(e^w) &= \int\limits_{-\infty + vi}^{w} \frac{e^s}{s} ds + \pi i \qquad \text{for } v > 0, \\ \operatorname{Li}(e^w) &= \int\limits_{-\infty + vi}^{w} \frac{e^s}{s} ds - \pi i \qquad \text{for } v < 0;\end{aligned}\]
these integrals certainly converge, since
\[\left| \frac{e^s}{s} \right| \leq \frac{e^{\sigma}}{|v|}.\]
For positive real $w$ we have
\[e^w > 1,\]
so the symbol
\[\operatorname{Li}(e^w)\]
has already been defined at the end of \Go{\Here-s-4}{§~4}. For real $w \leq 0$ we assign no meaning to the symbol for the present purpose.

Let $x^s$ denote, for $x > 1$ and complex $s$, the value $e^{s \log x}$, where $\log x$ is real. For the roots $\varrho$ the product $\varrho \log x$ is not real, so
\[\operatorname{Li}(x^{\varrho}) = \operatorname{Li}(e^{\varrho \log x})\]
is defined.

Let $f(x)$ denote, for nonintegral $x > 1$, the function
\FA{5-4}\[f(x) = \pi(x) + \frac{1}{2} \pi\left(x^{\frac{1}{2}}\right) + \frac{1}{3} \pi\left(x^{\frac{1}{3}}\right) + \cdots, \tag{4}\]
where the series on the right terminates on its own, since for $y < 2$ we have
\[\pi(y) = 0.\]
Thus $f(x)$ is, for nonintegral $x > 1$, the number of primes up to $x$ plus half the number of squares of primes up to $x$ (that is, of primes up to $\sqrt{x}$) plus a third of the number of cubes of primes up to $x$ (that is, of primes up to $\sqrt[3]{x}$) plus etc. We can also write this as
\[f(x) = \sum\limits_{p^m \leq x} \frac{1}{m},\]
a notation often used in what follows for sums in which $p$ runs through all primes and $m$ independently through all positive integers, subject to $p^m \leq x$. For integral $x$ that are neither primes nor squares of primes nor cubes of primes, etc., let $f(x)$ be defined in the same \Pg{35}way; but if $x = p_0^{m_0}$, let $f(x)$ equal expression \FR{5-4}{(4)} above minus $\frac{1}{2}\frac{1}{m_0}$, that is,
\[\begin{aligned} f(x) &= \sum\limits_{p^m \leq x} \frac{1}{m} - \frac{1}{2}\frac{1}{m_0} \\ &= \sum\limits_{p^m < x} \frac{1}{m} + \frac{1}{2}\frac{1}{m_0}.\end{aligned}\]
That particular $x$ is thus counted, as it were, only half a time. We can also define it this way: For these $x$, as positive $\delta$ decreases to 0, we have
\[f(x) = \lim_{\delta = 0} \frac{f(x + \delta) + f(x - \delta)}{2}\]
(the mean at the jump point); indeed, for integral $x = p_0^{m_0}$ and $0 < \delta < 1$ we have
\[\begin{aligned} f(x + \delta) &= \sum\limits_{p^m \leq x} \frac{1}{m} \\ &= \sum\limits_{p^m < x} \frac{1}{m} + \frac{1}{m_0}, \\ f(x - \delta) &= \sum\limits_{p^m < x} \frac{1}{m}, \\ \frac{f(x + \delta) + f(x - \delta)}{2} &= \sum\limits_{p^m < x} \frac{1}{m} + \frac{1}{2}\frac{1}{m_0}.\end{aligned}\]
Obviously the number of nonzero terms on the right in \FR{5-4}{(4)} is
\[O(\log x),\]
since
\[\pi\left(x^{\frac{1}{m}}\right) > 0\]
requires
\[\begin{aligned} x^{\frac{1}{m}} &\geq 2, \\ \frac{1}{m} \log x &\geq \log 2\Sic{4}, \\ m &\leq \frac{\log x}{\log 2}.\end{aligned}\]
Each term on the right in \FR{5-4}{(4)} is at most as large as the one before \Pg{36}it. So if we use Chebyshev's theorem\footnote{Cf. \Go{\Here-s-4}{§~4}, relation \FR{4-20}{(20)}.}
\[\pi(x) = O\left(\frac{x}{\log x}\right),\]
we have
\[\begin{aligned} f(x) - \pi(x) &= \frac{1}{2} \pi\left(x^{\frac{1}{2}}\right) + O\left(\log x \, \pi\left(x^{\frac{1}{3}}\right)\right) \\ &= O\left(\frac{\sqrt{x}}{\log x}\right) + O\left(\log x \frac{\sqrt[3]{x}}{\log x}\right) \\ &= O\left(\frac{\sqrt{x}}{\log x}\right) + O(\sqrt[3]{x}) \\ &= O\left(\frac{\sqrt{x}}{\log x}\right);\end{aligned}\]
thus $f(x)$ equals $\pi(x)$ apart from an error of far smaller order than $\pi(x)$.

Riemann now put forward, without a rigorous proof, the following identity\footnote{An error in the calculation of the last --- constant --- term has been corrected.} for $f(x)$:
\FA{5-5}\[f(x) = \operatorname{Li}(x) - \sum\limits_{\varrho', \varrho''} (\operatorname{Li}(x^{\varrho'}) + \operatorname{Li}(x^{\varrho''})) + \int\limits_x^\infty \frac{1}{(y^2 - 1) y \log y} dy - \log 2, \tag{5}\]
where $\varrho', \varrho''$ run through all the pairs of nonreal roots
\[\varrho' = \beta + \gamma i, \quad \varrho'' = 1 - \varrho' = 1 - \beta - \gamma i\]
of $\zeta(s)$ in order of increasing positive $\gamma$. This is the “Riemann prime number formula” referred to above as conjecture VI.

I emphasize once again that, even assuming this formula to be correct, it by no means follows that
\FA{5-6}\[\lim_{x = \infty} \frac{\pi(x)}{\operatorname{Li}(x)} = 1, \tag{6}\]
that is, that
\[\lim_{x = \infty} \frac{f(x)}{\operatorname{Li}(x)} = 1.\]
But the routes to the “prime number theorem” \FR{5-6}{(6)}, which I take to be the most important law governing the distribution of the primes, were, as the later history shows, much simpler than those to Riemann's formula \FR{5-5}{(5)}. Anyone who wants to learn the proof of \FR{5-6}{(6)} need not become familiar with the proof or even the meaning of formula \FR{5-5}{(5)}.

\Sect{6}{\Pg{37}§~6.\SourceMark{6}}{Gauss.}{§ 6. Gauss.}

I mention Gauss only now because he himself published nothing on prime number theory; the fuller details of his work on the subject did not become known until 1863 --- after Riemann's paper had appeared --- when a highly interesting letter\footnote{\Go{\Here-b-Gauss-1}{\textbf{1.}}} to Encke dated December 24, 1849, was printed in vol. 2 of his collected works.\footnote{Before 1863, in the correspondence between Olbers and Bessel published in 1852 (\Go{\Here-b-Olbers-1}{\textbf{1,}} pp. 234--235), all one could read was this vague hint, with no further explanation (in a letter from Bessel to Olbers dated September 1, 1810): “I am sending you something from an investigation of the notorious integral $\int \frac{dx}{lx}$, since I think it will interest you. Some time ago Soldner brought out a small work on this subject, ‘Théorie et tables d'une nouvelle Transcendante’; Gauss and Schumacher once spoke to us about it, and it prompted Gauss to share with us the observation that the integral, from what he knew of it, seemed to be connected with the number of primes.”} In it Gauss tells us that he had thought about the problem while still a boy\footnote{Gauss was born in 1777 and speaks in the letter of the years 1792--1793.} and had arrived, before Legendre, at the conjecture that $\pi(x)$ could be put in a definite relation to elementary functions of $x$.

The text of the letter begins:

“The remarks on the frequency of primes that you were kind enough to send me have been of interest to me in more than one respect. They have recalled to me my own work on the same subject, whose first beginnings lie very far back, in the year 1792 or 1793, when I had acquired Lambert's supplements to the tables of logarithms. Even before I had occupied myself with finer investigations in higher arithmetic, it was one of my first undertakings to turn my attention to the decreasing frequency of the primes, for which purpose I counted them in each chiliad and recorded the results on one of the blank leaves attached to the tables. I soon saw that, amid all the fluctuations, this frequency is on average nearly inversely proportional to the logarithm, so that the number of all primes below a \Pg{38}given bound $n$ is given approximately by the integral
\[\int \frac{dn}{\log n},\]
if the hyperbolic logarithm is meant.”

By this Gauss means that $\pi(x)$ is approximately equal to
\[\int\limits_{2}^{x} \frac{du}{\log u}.\]
That Gauss means this approximate equality in the quite precise sense of the equation
\FA{6-1}\[\lim_{x=\infty} \frac{\pi(x)}{\int\limits_{2}^{x} \frac{du}{\log u}} = 1 \tag{1}\]
is clear from a later passage in his letter.

For Gauss takes up Legendre's conjecture that $\pi(x)$ is approximately
\[\frac{x}{\log x - 1.08366},\]
that is, that the $A(x)$ of \Go{\Here-s-2}{§~2} has, at $x = \infty$, the limit $1.08\cdots$. Gauss now uses the tables of primes to calculate the value of $A(x)$ for several large values of $x$, finds a positive value for $A$ each time, and adds\footnote{His $n$ is our $x$.}:

“It seems that as $n$ increases the (average) value of $A$ decreases; but whether the limit as $n$ increases to infinity will be 1 or a quantity different from 1, I dare not conjecture.”

Thus Gauss believes, to begin with, that
\[\lim_{x=\infty} \frac{A(x)}{\log x} = 0\]
holds, and so takes the equations \FR{6-1}{(1)} and
\[\lim_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} = 1\]
\Pg{39}to be correct; he further conjectures that
\[\lim_{x=\infty} A(x)\]
exists; he stops short only of venturing a conjecture about whether this limit is equal to $1$ or to some other quantity. Yet in the second half of the next sentence he goes into the first possibility in more detail:

“I cannot say that there is any warrant for expecting a very simple limit; on the other hand, the excess of $A$ over $1$ might quite well be a quantity of order $\frac{1}{\log n}$.”

In other words, he thinks it not unlikely that $A(x)$, besides having the property
\[\lim_{x=\infty} A(x) = 1,\]
has the stronger property that
\[\frac{A(x) - 1}{\frac{1}{\log x}} = \log x(A(x) - 1)\]
has a limit at $x = \infty$ and that this limit is nonzero.

Gauss probably arrived at these conjectures by reasoning along the following lines.

Let us assume the following to be true: The number of primes $\pi(x)$ is represented by the function
\[\int\limits_{2}^{x} \frac{du}{\log u}\]
so accurately that we have not only
\[\lim_{x=\infty} \frac{\pi(x) - \int\limits_{2}^{x} \frac{du}{\log u}}{\frac{x}{\log x}} = 0,\]
but even
\[\lim_{x=\infty} \frac{\pi(x) - \int\limits_{2}^{x} \frac{du}{\log u}}{\frac{x}{\log^3 x}} = 0,\]
\Pg{40}that is,
\FA{6-2}\[\lim_{x=\infty} \frac{\log^3 x}{x} \left( \pi(x) - \int\limits_{2}^{x} \frac{du}{\log u} \right) = 0. \tag{2}\]
Then we would have
\[\pi(x) = \int\limits_{2}^{x} \frac{du}{\log u} + \frac{x}{\log^3 x} \varepsilon_1(x),\]
where
\[\lim_{x=\infty} \varepsilon_1(x) = 0\]
holds\footnote{I will later greatly simplify such relations by introducing the notation $o(g(x))$.}. Combining this with the relation proved in \Go{\Here-s-4}{§~4} by \FR{6-5}{(5)} for $q = 2$,
\[\int\limits_{2}^{x} \frac{du}{\log u} = \frac{x}{\log x} + \frac{x}{\log^2 x} + \frac{2x}{\log^3 x} + \frac{x}{\log^3 x} \varepsilon_2(x),\]
where
\[\lim_{x=\infty} \varepsilon_2(x) = 0,\]
we therefore find, on setting
\[\varepsilon_1(x) + \varepsilon_2(x) = \varepsilon_3(x),\]
that
\FA{6-3}\[\begin{aligned} \frac{x}{\log x - A(x)} &= \pi(x) \\ &= \frac{x}{\log x} + \frac{x}{\log^2 x} + \frac{2x}{\log^3 x} + \frac{x}{\log^3 x} \varepsilon_3(x),\end{aligned} \tag{3}\]
where
\FA{6-4}\[\lim_{x=\infty} \varepsilon_3(x) = 0. \tag{4}\]
If we solve equation \FR{6-3}{(3)} for $A(x)$, we get
\FA{6-5}\[\begin{aligned} A(x) &= \log x - \frac{1}{\frac{1}{\log x} + \frac{1}{\log^2 x} + \frac{2}{\log^3 x} + \frac{\varepsilon_3(x)}{\log^3 x}} \\ &= \frac{1 + \frac{1}{\log x} + \frac{2}{\log^2 x} + \frac{\varepsilon_3(x)}{\log^2 x} - 1}{\frac{1}{\log x} + \frac{1}{\log^2 x} + \frac{2}{\log^3 x} + \frac{\varepsilon_3(x)}{\log^3 x}} \\ &= \frac{1 + \frac{2}{\log x} + \frac{\varepsilon_3(x)}{\log x}}{1 + \frac{1}{\log x} + \frac{2}{\log^2 x} + \frac{\varepsilon_3(x)}{\log^2 x}}.\end{aligned} \tag{5}\]
\Pg{41}From this we would first conclude that
\[\lim_{x=\infty} A(x) = 1\]
(using only that
\[\lim_{x=\infty} \frac{\varepsilon_3(x)}{\log x} = 0\]
holds, which already follows if we assume the equation
\[\lim_{x=\infty} \frac{\log^2 x}{x} \left( \pi(x) - \int\limits_{2}^{x} \frac{du}{\log u} \right) = 0\]
to be correct, without assuming that \FR{6-2}{(2)} is true). Further, \FR{6-5}{(5)} gives
\[\begin{aligned} \log x(A(x) - 1) &= \log x \left( \frac{1 + \frac{2}{\log x} + \frac{\varepsilon_3(x)}{\log x}}{1 + \frac{1}{\log x} + \frac{2}{\log^2 x} + \frac{\varepsilon_3(x)}{\log^2 x}} - 1 \right) \\ &= \log x \frac{\frac{1}{\log x} - \frac{2}{\log^2 x} + \frac{\varepsilon_3(x)}{\log x} - \frac{\varepsilon_3(x)}{\log^2 x}}{1 + \frac{1}{\log x} + \frac{2}{\log^2 x} + \frac{\varepsilon_3(x)}{\log^2 x}} \\ &= \frac{1 - \frac{2}{\log x} + \varepsilon_3(x) - \frac{\varepsilon_3(x)}{\log x}}{1 + \frac{1}{\log x} + \frac{2}{\log^2 x} + \frac{\varepsilon_3(x)}{\log^2 x}};\end{aligned}\]
by \FR{6-4}{(4)} it follows from this that we would have
\[\lim_{x=\infty} \log x(A(x) - 1) = 1\]
--- on the assumption that \FR{6-2}{(2)} is true.

This was probably, more or less, what gave rise to Gauss's conjectures.

But Gauss proved nothing; he wrote that letter at the age of 72, and so toward the end of his life; the letter contains only an explanation and extension of the conjectures that Gauss had already formed as a boy.

\Sect{7}{§~7.\SourceMark{7}}{Mertens.}{§ 7. Mertens.}

In 1874\footnote{\Go{\Here-b-Mertens-2}{\textbf{2.}}} Mr. Mertens first refined Chebyshev's devices and was the first to prove a relation that \Pg{42}Legendre\footnote{\Go{\Here-b-Legendre-2}{\textbf{2b,}} pp. 396--397; \Go{\Here-b-Legendre-4}{\textbf{4,}} vol. 2, pp. 67--68; \Go{\Here-b-Legendre-5}{\textbf{5,}} vol. 2, pp. 67--69.} and Chebyshev\footnote{\Go{\Here-b-Tschebyschef-1}{\textbf{1a,}} pp. 225--229; \Go{\Here-b-Tschebyschef-1}{\textbf{1b,}} pp. 219--223; \Go{\Here-b-Tschebyschef-2}{\textbf{2a,}} pp. 154--157; \Go{\Here-b-Tschebyschef-2}{\textbf{2b,}} pp. 361--365; \Go{\Here-b-Tschebyschef-2}{\textbf{2c,}} pp. 45--48; \Go{\Here-b-Tschebyschef-8}{\textbf{8,}} pp. 239--244.} had tried in vain to prove, namely the existence of
\[\lim_{x=\infty} \left( \sum\limits_{p \leq x} \frac{1}{p} - \log \log x \right) = g;\]
he even proved the still sharper relation
\FA{7-1}\[\sum\limits_{p \leq x} \frac{1}{p} = \log \log x + g + O\left( \frac{1}{\log x} \right). \tag{1}\]

A \Example{61}lemma Mr. Mertens established along the way is of particular interest:
\[\sum\limits_{p \leq x} \frac{\log p}{p} = \log x + O(1).\]

In the same paper Mr. Mertens proves for the first time the convergence of a particular series of which Euler\footnote{\Go{\Here-b-Euler-2}{\textbf{2,}} p. 241; \Go{\Here-b-Euler-4}{\textbf{4;}} \Go{\Here-b-Euler-5}{\textbf{5,}} pp. 511--513.} had already made illicit use, namely
\[-\frac{1}{3} + \frac{1}{5} - \frac{1}{7} - \frac{1}{11} + \frac{1}{13} + \frac{1}{17} - \frac{1}{19} - \frac{1}{23} + \frac{1}{29} - \cdots,\]
where the denominators run through all primes $p \geq 3$ and the signs are $+1$ or $-1$ according as $p$, when divided by $4$, leaves remainder $1$ or $3$. I write down this particular series here; but Mr. Mertens also proved the convergence of a class of analogous series in which $4$ is replaced by an arbitrary integer $k$. He then --- all of this still in the same paper --- used the theorems just mentioned and Dirichlet's classical method to prove, for the primes in the arithmetic progression $ky + l$, where
\[(k, l) = 1,\]
the generalization\footnote{To keep the formulas from getting too long, I always leave out the qualification mod. $k$ below the summation signs.} of \FR{7-1}{(1)}:
\[\sum\limits_{\substack{p \equiv l \\ p \leq x}} \frac{1}{p} = \frac{1}{\varphi(k)} \log \log x + G + O\left( \frac{1}{\log x} \right).\]
But this alone did not imply that the ratio of the numbers of \Pg{43}terms on the left for two such progressions $ky+l_\nu$, $ky+l_{\nu'}$, that is, Legendre's quotient
\[\frac{\pi_\nu(x)}{\pi_{\nu'}(x)},\]
has limit 1 at $x=\infty$. From Mr. Mertens's result (but already from Dirichlet's formulas as well), together with known theorems on limits, one could conclude only that
\[\lim\limits_{x=\infty}\frac{\pi_\nu(x)}{\pi_{\nu'}(x)}\]
either does not exist or is $=1$, or at the very most that
\[\liminf\limits_{x=\infty}\frac{\pi_\nu(x)}{\pi_{\nu'}(x)}\leq 1\]
and
\[\limsup\limits_{x=\infty}\frac{\pi_\nu(x)}{\pi_{\nu'}(x)}\geq 1.\]

Among Mr. Mertens's other important achievements in prime number theory, one in particular remains to be mentioned here: he\footnote{\textbf{4; 5; 6; 7; 10.}} was the first to give direct proofs that the infinite series used in Dirichlet's proof of the theorem on arithmetic progressions do not vanish. Mertens's proofs are independent of the theory of the \Example{70}class number of quadratic forms and are entirely elementary.

\setcounter{footnote}{0}\PaperStart{3}{2. Hadamard and his successors.}
\PartTitle{Chapter Two.}{Hadamard and his successors.}

\Sect{8}{§~8.\SourceMark{8}}{Hadamard.}{§ 8. Hadamard.}

After Chebyshev had proved that the lower limit of indetermination of the quotient
\[\frac{\pi(x)\log x}{x}\]
is $>0$ (even $\geq 0.92129\cdots$) and that \Pg{44}the upper limit of indetermination is finite (and $\leq 1.10555\cdots$), various people narrowed the gap between these bounds by using more complicated expressions in Chebyshev's method, bringing each bound a little closer to 1. This was no advance in principle; for with Chebyshev's tools no one succeeded in reaching the goal of proving that
\[\liminf\limits_{x=\infty} \frac{\pi(x)\log x}{x} \geq 1\]
and
\[\limsup\limits_{x=\infty} \frac{\pi(x)\log x}{x} \leq 1,\]
that is, that
\[\lim\limits_{x=\infty} \frac{\pi(x)\log x}{x} = 1.\]
In 1881 Sylvester\footnote{\Go{\Here-b-Sylvester-3}{\textbf{3,}} p. 247.} closes one of his papers, which aims at this goal and attains nothing more than a narrowing of Chebyshev's bounds, with these words:

“But to pronounce with certainty upon the existence of such possibility, we shall probably have to wait until some one is born into the world as far surpassing Tchebycheff in insight and penetration as Tchebycheff has proved himself superior in these qualities to the ordinary run of mankind.”

When Sylvester wrote these lines, Jacques Hadamard had already been born. It was he who succeeded in reaching the goal, and he did so by the path that had been taken long before, for related but different purposes, by Riemann.

For a long time Riemann's ideas could not be put to use; until 1892 not one of the difficulties that had held him up had been overcome. Then in 1892\footnote{\emph{Essai sur l'étude des fonctions données par leur développement de Taylor.} a) Journal de Mathématiques pures et appliquées, Ser. 4\Sic{6}, vol. 8, pp. 101--186; 1892. b) Thèse (86 pp.). Paris; 1892.} and 1893\footnote{\Go{\Here-b-Hadamard-1}{\textbf{1.}}} Mr. Hadamard published two papers of great importance in the theory of functions. At the end\footnote{pp. 210--215.} of the second he proved Riemann's conjectures labeled I, III, and IV in \Go{\Here-s-5}{§~5}, that is, the existence of the $\varrho$, the divergence of
\[\sum\limits_{\varrho} \frac{1}{|\varrho|},\]
\Pg{45}the convergence of
\[\sum\limits_{\varrho} \frac{1}{|\varrho|^2},\]
and the equations
\FA{8-1}\[(s-1)\zeta(s) = ae^{bs} \frac{1}{\Gamma\left(\frac{s}{2}+1\right)} \prod\limits_{\varrho} \left(1-\frac{s}{\varrho}\right) e^{\frac{s}{\varrho}} \tag{1}\]
and
\[(s-1)\zeta(s) = Ae^{Bs} \prod\limits_{\mathfrak{r}} \left(1-\frac{s}{\mathfrak{r}}\right) e^{\frac{s}{\mathfrak{r}}}.\]
With a discoverer's justifiable pride, Mr. Hadamard could write in his later account\footnote{\Go{\Here-b-Hadamard-7}{\textbf{7,}} p. 10.} of his work:

“Une fois ces propositions établies, la théorie analytique des nombres premiers put, après un arrêt de trente ans, prendre un nouvel essor; elle n'a cessé, depuis ce moment, de faire de rapides progrès.”

Mr. Hadamard, by the way, expressly pointed out that he could not prove Riemann's conjecture II, or even the existence of
\[\lim\limits_{T=\infty} \frac{N(T)}{T\log T};\]
he got only less precise estimates for $N(T)$.

Building on his first papers, Mr. Hadamard then proved\footnote{\Go{\Here-b-Hadamard-4}{\textbf{4.}}} in 1896, by a further long chain of deductions, the equation
\FA{8-2}\[\lim\limits_{x=\infty} \frac{\vartheta(x)}{x} = 1, \tag{2}\]
and with it, as I have already shown in \Go{\Here-s-4}{§~4}, the prime number theorem
\FA{8-3}\[\lim\limits_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} = 1. \tag{3}\]
At the same time, in 1896, Mr. de la Vallée Poussin also proved \FR{8-2}{(2)} and \FR{8-3}{(3)} (cf. \Go{\Here-s-10}{§~10}). An important tool for both authors was the fact, which they proved along the way, that no zero of $\zeta(s)$ has real part 1.

\Sect{9}{§~9.\SourceMark{9}}{Von Mangoldt.}{§ 9. Von Mangoldt.}

Between 1893 and 1896 (the years in which Hadamard's two papers on $\zeta(s)$ appeared) comes another \Pg{46}pioneering paper\footnote{\Go{\Here-b-VonMangoldt-2}{\textbf{2.}}} by Mr. von Mangoldt, from 1895. Starting from Hadamard's result \FR{8-1}{(1)} of \Go{\Here-s-8}{§~8} and adding a long chain of further deductions, Mr. von Mangoldt proved Riemann's conjecture VI, that is, Riemann's prime number formula; as one might expect, the main difficulty was to prove that the sum that appears in it,
\[\sum\limits_{\varrho',\,\varrho''} (\operatorname{Li}(x^{\varrho'}) + \operatorname{Li}(x^{\varrho''})),\]
converges. One of von Mangoldt's tools was that, at the beginning of his paper, he had succeeded in proving Riemann's conjecture II almost in full, that is, in full with the slightly less precise remainder estimate $O(\log^2 T)$ instead of $O(\log T)$, in other words, the formula
\[N(T) = \frac{1}{2\pi} T\log T - \frac{1+\log(2\pi)}{2\pi} T + O(\log^2 T).\]

I will add at once that in 1905 Mr. von Mangoldt\footnote{\Go{\Here-b-VonMangoldt-7}{\textbf{7.}}} proved Riemann's conjecture II in full.

Only Riemann's conjecture V remains: that all zeros of $\zeta(s)$ other than the $-2q$ have real part $\frac{1}{2}$. To this day that has been neither proved nor refuted. And more than that: we do not even know whether the \Example{96}least upper bound of the real parts of the zeros is $= 1$ or $< 1$. It certainly cannot be less than $\frac{1}{2}$; for $\zeta(s)$ has infinitely many zeros in the strip $0 \leq \sigma \leq 1$, and in that strip, by Riemann's functional equation,
\[\zeta(s) = 0\]
implies
\[\zeta(1-s) = 0,\]
so that $\zeta(s)$ has infinitely many roots in the strip
\[\frac{1}{2} \leq \sigma \leq 1,\]
and hence, incidentally (by the closing remark of \Go{\Here-s-8}{§~8}), even in the strip
\[\frac{1}{2} \leq \sigma < 1.\]

\Sect{10}{§~10.\SourceMark{10}}{De la Vallée Poussin.}{§ 10. De la Vallée Poussin.}

Drawing on Hadamard's first paper, from 1893, and on formula \FR{8-1}{(1)} of \Go{\Here-s-8}{§~8} in particular, \Pg{47}Mr. de la Vallée Poussin\footnote{\Go{\Here-b-DelaValleePoussin-2}{\textbf{2,}} Première partie (pp. 183--256).} published a proof of the theorem
\[\lim_{x=\infty}\frac{\vartheta(x)}{x}=1\]
in 1896, at about the same time as Mr. Hadamard and independently of him, and also explicitly drew attention to the consequence\footnote{\Go{\Here-b-DelaValleePoussin-2}{\textbf{2,}} pp. 360--361.}
\[\lim_{x=\infty}\frac{\pi(x)\log x}{x}=1.\]

The next important advance in prime number theory, however, was made by Mr. de la Vallée Poussin --- drawing on the results already in hand --- alone and before anyone else, in a paper\footnote{\Go{\Here-b-DelaValleePoussin-9}{\textbf{9.}}} of great importance from 1899. Once it had been proved in 1896 that the quotient of $\pi(x)$ by each of the two functions $\frac{x}{\log x}$ and $\int\limits_2^x\frac{du}{\log u}$ has limit $1$ at $x=\infty$, the further question arose whether one of the two functions represents $\pi(x)$ better than the other. On this point, all that was known from Chebyshev was that
\[\lim_{x=\infty}\frac{\log^2 x}{x}\left(\pi(x)-\frac{x}{\log x}\right),\]
if it exists, is $=1$, whereas
\[\lim_{x=\infty}\frac{\log^2 x}{x}\left(\pi(x)-\int\limits_2^x\frac{du}{\log u}\right),\]
if it exists, is $=0$, and that a corresponding statement holds for every further “approximation to the logarithmic integral in finite form”
\[f_q(x)=\frac{x}{\log x}+\frac{1!\,x}{\log^2 x}+\cdots+\frac{(q-2)!\,x}{\log^{q-1}x}.\]
Indeed, since, as was established in \Go{\Here-s-4}{§~4},
\[\lim_{x=\infty}\frac{\log^q x}{x}\left(\int\limits_2^x\frac{du}{\log u}-f_q(x)\right)=(q-1)!,\]
and since according to \Pg{48}Chebyshev
\FA{10-1}\[\lim_{x=\infty}\frac{\log^q x}{x}\left(\pi(x)-\int\limits_2^x\frac{du}{\log u}\right),\tag{1}\]
if it exists, is $=0$, it follows that
\FA{10-2}\[\lim_{x=\infty}\frac{\log^q x}{x}(\pi(x)-f_q(x)),\tag{2}\]
if it exists\footnote{In fact, \FR{10-1}{(1)} and \FR{10-2}{(2)} either both exist or neither does. Cf. the discussion in \Go{\Here-s-4}{§~4} of the expression labeled \FR{4-18}{(18)} there.}, is $=(q-1)!$; so if these limits exist, $\pi(x)$ is better represented by $\int\limits_2^x\frac{du}{\log u}$ than by $f_q(x)$.

Now in 1899 Mr. de la Vallée Poussin proved, for every $q$, the relation
\FA{10-3}\[\lim_{x=\infty}\frac{\log^q x}{x}\left(\pi(x)-\int\limits_2^x\frac{du}{\log u}\right)=0.\tag{3}\]
He had thus proved for $q=2$ that
\[\lim_{x=\infty}\frac{\log^2 x}{x}\left(\pi(x)-\int\limits_2^x\frac{du}{\log u}\right)=0,\]
and hence, by \Go{\Here-s-6}{§~6}, Gauss's conjecture
\[\lim_{x=\infty}A(x)=1;\]
further, on putting $q=3$, that
\[\lim_{x=\infty}\frac{\log^3 x}{x}\left(\pi(x)-\int\limits_2^x\frac{du}{\log u}\right)=0,\]
and hence, by \Go{\Here-s-6}{§~6}, Gauss's conjecture on the existence of
\[\lim_{x=\infty}\log x(A(x)-1),\]
which of course then had to come out $=1$; and for arbitrary $q$, precisely relation \FR{10-3}{(3)}, which says that $\int\limits_2^x\frac{du}{\log u}$, and therefore also $\operatorname{Li}(x)$, represents the function $\pi(x)$ better than any $f_q(x)$ does, “better” in the \Pg{49}quite precise sense of the relations Mr. de la Vallée Poussin proved for every $q$: \FR{10-3}{(3)} and
\FA{10-4}\[\lim_{x=\infty}\frac{\log^q x}{x}(\pi(x)-f_q(x))=(q-1)!.\tag{4}\]
To bring out still more sharply the superiority of $\operatorname{Li}(x)$ over every $f_q(x)$: by \FR{10-3}{(3)} we have
\[\lim_{x=\infty}\frac{\log^{q+1}x}{x}(\pi(x)-\operatorname{Li}(x))=0,\]
whereas by \FR{10-4}{(4)} we have
\[\lim_{x=\infty}\frac{\log^{q+1}x}{x}(\pi(x)-f_q(x))=+\infty.\]

The handiest way to write Mr. de la Vallée Poussin's result is this: for every $q$, \FR{10-3}{(3)} gives
\[\pi(x)=\operatorname{Li}(x)+O\left(\frac{x}{\log^q x}\right),\]
and so, by \Go{\Here-s-4}{§~4}, \FR{4-5}{(5)},
\[\pi(x)=\frac{x}{\log x}+\frac{1!\,x}{\log^2 x}+\cdots+\frac{(q-2)!\,x}{\log^{q-1}x}+O\left(\frac{x}{\log^q x}\right).\]

This gives, for $q=2$, the first of the new steps Mr. de la Vallée Poussin climbed:
\[\pi(x)=\frac{x}{\log x}+O\left(\frac{x}{\log^2 x}\right).\]

I also note that Mr. de la Vallée Poussin's result \FR{10-3}{(3)}, which led to the important consequences just mentioned, follows from the still sharper formula he had already proved in this paper:
\FA{10-5}\[\pi(x)=\int\limits_2^x\frac{du}{\log u}+O\left(xe^{-\alpha\sqrt{\log x}}\right),\tag{5}\]
where $\alpha$ is a positive constant. Indeed, for every $q$ we have
\[\begin{aligned}\lim_{x=\infty}\left(\frac{\log^q x}{x}\cdot xe^{-\alpha\sqrt{\log x}}\right)&=\lim_{x=\infty}\frac{\log^q x}{e^{\alpha\sqrt{\log x}}}\\&=\lim_{y=\infty}\frac{y^{2q}}{e^{\alpha y}}\\&=0.\end{aligned}\]

\Pg{50}To say more about $\alpha$, I will add that Mr. de la Vallée Poussin had first succeeded in proving the following theorem:

There is a positive constant $a$ for which the region
\[\sigma\geq 1-\frac{1}{a\log t},\quad t\geq 2\]
does not contain infinitely many zeros of $\zeta(s)$, that is, for which there is a $t_0$ such that
\FA{10-6}\[\zeta(s)\neq 0\quad\text{for}\quad\sigma\geq 1-\frac{1}{a\log t},\quad t\geq t_0.\tag{6}\]

To put it yet another way (without mentioning the number $a$): the zeros $\beta_n+\gamma_n i$ of $\zeta(s)$ in the upper half-plane satisfy
\[\liminf_{n=\infty}(1-\beta_n)\log\gamma_n>0.\]

For every such $a$ (he proved that $\frac{1}{a}=0.034666\cdots$, that is, $a=28.8\cdots$, has this property), he then deduced \FR{10-5}{(5)} in the sense that $\alpha$ can be any number $<\frac{1}{\sqrt{a}}$\footnote{As a guide: \FR{10-6}{(6)} is better the smaller $a$ is; \FR{10-5}{(5)} is better the larger $\alpha$ is.}, so for example \FR{10-5}{(5)} holds for
\[\alpha=0.186.\]
To pass from \FR{10-6}{(6)} to \FR{10-5}{(5)}, he again used Hadamard's theorems on the existence and distribution of the zeros of $\zeta(s)$.

So much for Mr. de la Vallée Poussin's contributions to the general prime number problem.

For the problem of the primes in an arithmetic progression, he\footnote{\Go{\Here-b-DelaValleePoussin-2}{\textbf{2,}} Deuxième partie (pp. 281--362).} applied entirely analogous methods to generalizations of Riemann's zeta function and proved that the number of primes $ky+l_\nu\leq x$, where
\[(k,l_\nu)=1,\]
satisfies
\[\lim_{x=\infty}\frac{\pi_\nu(x)}{\frac{x}{\log x}}=\frac{1}{\varphi(k)},\]
and likewise that the sum of their logarithms,
\[\vartheta_\nu(x)=\sum\limits_{\substack{p\equiv l_\nu\\p\leq x}}\log p,\]
\Pg{51}satisfies
\[\lim_{x=\infty}\frac{\vartheta_\nu(x)}{x}=\frac{1}{\varphi(k)};\]
thus he proved in particular, for two such progressions $ky+l_\nu$ and $ky+l_{\nu'}$ with the same common difference, that
\[\lim_{x=\infty}\frac{\pi_\nu(x)}{\pi_{\nu'}(x)}=1,\]
confirming the Legendre–Dirichlet conjecture.

At the same time, Mr. Hadamard also developed these theorems, at least for $\vartheta_\nu(x)$, in his 1896 paper\footnote{\Go{\Here-b-Hadamard-4}{\textbf{4.}}}, though he did not work out the proofs there in every detail. Mr. Hadamard rightly remarks that, mutatis mutandis, everything works here too, but he leaves a great deal to the reader, whereas Mr. de la Vallée Poussin goes into every one of those details.

\Sect{11}{§~11.\SourceMark{11}}{The author.}{§ 11. The author.}

The first of my papers that I must discuss here is from 1903\footnote{\Go{\Here-b-Landau-10}{\textbf{10.}}}. It has two parts, both worked out by the same new method: one on the prime number problem and one that treats the corresponding, more general problem for the \Example{104}prime ideals of an algebraic \Example{159}number field, a subject I will not discuss in this work.

The first part contains no new result about $\pi(x)$, but gives, by a much shorter route, the prime number theorem and indeed all the results of Hadamard and de la Vallée Poussin about $\pi(x)$ except formula \FR{10-5}{(5)} of \Go{\Here-s-10}{§~10}; in place of that formula \FR{10-5}{(5)}, however, it gives the almost equally sharp formula\footnote{Here I could at that time have brought the 13 down to 10 (excl.) without any trouble, but no further, and so certainly not down to 2.}
\[\pi(x)=\int\limits_2^x\frac{du}{\log u}+O\left(xe^{-\sqrt[13]{\log x}}\right),\]
which also gives, for every $q$,
\[\lim_{x=\infty}\frac{\log^q x}{x}\left(\pi(x)-\int\limits_2^x\frac{du}{\log u}\right)=0\]
\Pg{52}(formula \FR{10-3}{(3)} of \Go{\Here-s-10}{§~10}), and hence all its consequences. This new method, which the reader will get to know in detail in what follows and will find successfully applied to the most varied problems, first of all gets to the goal much faster on the problem at hand: ab ovo in a few printed pages, as against the two much longer earlier proofs. It is also simpler in principle, since it makes no use of Hadamard's more recent theorems on entire functions in general and on $(s-1)\zeta(s)$ in particular, and so does not take for granted the existence of the complex roots of $\zeta(s)$, or even the fact, already established by Riemann, that $\zeta(s)$ exists in the whole plane. Throughout my proof of the prime number theorem
\[\lim_{x=\infty}\frac{\pi(x)}{\frac{x}{\log x}}=1\]
and of the more general relation
\[\lim_{x=\infty}\frac{\log^q x}{x}\left(\pi(x)-\int\limits_2^x\frac{du}{\log u}\right)=0,\]
whenever I go outside the half-plane $\sigma>1$, I stay very close to the line $\sigma=1$, in a neighborhood, that is, where I show by the most elementary means that $\zeta(s)$ has no zero and satisfies certain inequalities.

In the second part of my paper, which, as I said, I do not reproduce in this work so as not to go beyond elementary number theory, I was able to use my method to prove the corresponding “\Example{105}prime ideal theorem” for the very first time; none of the earlier methods could reach the goal, because for the \Example{150}generalized zeta function in question no one knew --- and no one knows even now --- whether its product with $s-1$ is an entire transcendental function or even exists anywhere to the left of a certain line. With that I had solved one of the so-called Hilbert\footnote{\Go{\Here-b-Hilbert-2}{\textbf{2a,}} pp. 275--276; \Go{\Here-b-Hilbert-2}{\textbf{2b,}} p. 215; \Go{\Here-b-Hilbert-3}{\textbf{3,}} p. 86.} problems. I mention this so that the reader will understand why I set such store by a method which, on the problem where they are to meet it first, gives no new final result beyond the older methods. By the way, the reader will also meet problems in prime \Pg{53}number theory that could be overcome only with the tools just mentioned, which are due to me.

In another paper\footnote{\Go{\Here-b-Landau-13}{\textbf{13.}}} from 1903 I was able, in just the same way and with those simple tools (which shortened the route all the more here because the lemmas on the existence and distribution of the zeros of the functions in question, now no longer needed, had taken up a good deal of space in Mr. de la Vallée Poussin's work), to prove that for the primes $\leq x$ in the arithmetic progression $ky+l_\nu$ we have
\[\lim_{x=\infty}\frac{\pi_\nu(x)}{\frac{x}{\log x}}=\frac{1}{\varphi(k)},\]
and also (something Mr. de la Vallée Poussin had not yet worked out) that for every $q$ we have
\FA{11-1}\[\lim_{x=\infty}\frac{\log^q x}{x}\left(\pi_\nu(x)-\frac{1}{\varphi(k)}\int\limits_2^x\frac{du}{\log u}\right)=0.\tag{1}\]
To do this I first used Cauchy's integral theorem\footnote{I could not do without this classical tool in any of my papers unless I wanted to drag them out quite needlessly by disguising it.} to prove that
\FA{11-2}\[\pi_\nu(x)=\frac{1}{\varphi(k)}\int\limits_2^x\frac{du}{\log u}+O\left(xe^{-\sqrt[\gamma]{\log x}}\right),\tag{2}\]
where $\gamma$ is a constant --- one that, by the way, depends on $k$. Since
\[\lim_{x=\infty}\left(\log^q x\,e^{-\sqrt[\gamma]{\log x}}\right)=0,\]
\FR{11-2}{(2)} gave the proof of \FR{11-1}{(1)}.

In my papers since 1903 I have simplified those proofs only slightly and have been able, at most, to state them somewhat more generally, so that it has grown clearer and clearer how little the proofs use the fact that the $p$ are specifically the prime numbers. In 1908\footnote{\Go{\Here-b-Landau-40}{\textbf{40.}}}, by the way, I proved for the first time (with a new auxiliary argument using my elementary methods) that in \FR{11-2}{(2)} the number $\gamma$ can be chosen independently of $k$ and $l_\nu$ (for example $=9$).

I will pass over a large number of my papers, \Pg{54}whose results have been worked into this book, and mention only two more things.

I. Recently I showed\footnote{\Go{\Here-b-Landau-42}{\textbf{42,}} pp. 46--53. At one point in \Go{\Here-b-Landau-34}{\textbf{34}} (pp. 239--244) I could give the proof in question only for all $\alpha<\frac{1}{2\sqrt{a}}$; then in \Go{\Here-b-Landau-42}{\textbf{42}} for all $\alpha<\frac{1}{\sqrt{a}}$.} the following: starting from Mr. de la Vallée Poussin's theorem \FR{10-6}{(6)} of \Go{\Here-s-10}{§~10},
\[\zeta(s)\neq 0\text{ for }\sigma\geq 1-\frac{1}{a\log t},\ t\geq t_0,\]
one can prove theorem \FR{10-5}{(5)} of \Go{\Here-s-10}{§~10},
\[\pi(x)=\int\limits_2^x\frac{du}{\log u}+O(xe^{-\alpha\sqrt{\log x}}),\]
directly by my method, and likewise for all
\[\alpha<\frac{1}{\sqrt{a}},\]
without again using the existence of the roots of $\zeta(s)$ (though at present one does have to use their existence to prove their nonexistence in the region of theorem \FR{10-6}{(6)} just mentioned). This has far-reaching implications, since the analogous result holds also for classes of numbers for which it is doubtful whether the corresponding functions exist in the whole plane. By the way, on that occasion I had also reduced Mr. de la Vallée Poussin's $a$, and thus increased $\alpha$ and estimated the number of primes more precisely than had been done before.

II. Of my papers in prime number theory, the one that has given me the most pleasure, after the paper from 1903 mentioned at the beginning of this section, is one of my most recent\footnote{\Go{\Here-b-Landau-35}{\textbf{35.}}}, in which I succeeded in replacing von Mangoldt's proof of Riemann's prime number formula with a considerably shorter one; later I did the same\footnote{\Go{\Here-b-Landau-41}{\textbf{41.}}} for an analogous formula for the primes in an arithmetic progression. No one had ever carried out the corresponding extension of von Mangoldt's method, because the arguments were complicated and would be more complicated still in the general case of a progression.

With that I have shown the reader the most important milestones \Pg{55}in the development of the prime number problem, as far as they concern the \Example{10}asymptotic laws of $\pi(x)$ and Riemann's exact formula, along with their analogues for arithmetic progressions. I must of course refrain from listing anything further in the introduction, which is not, after all, meant to give a list of all the theorems to be proved in what follows. On the contrary: everything I have discussed so far belongs to the first two of the six books that follow, and even in those two there is many an important theorem that I have not so much as hinted at above; and I have yet to name many a researcher of merit of whom the reader has heard nothing so far in these lines. But the reader who has faithfully followed me this far will by now have grown impatient to see at last the proofs of the theorems listed for them here. They will feel like a hiker who wants to go up into the mountains and instead only gets to hear who climbed them first, and how one day, once they are standing on one of the peaks themselves, they can climb straight from there to another summit, up on the heights, without going back down to the valley in between. So I ask the reader to climb up with me now, and not to long too soon to be back in the valley. What they have learned so far will still be of use to them on the way, because it shows them the goals in advance; and the development of the science, after all, has been much the same, in prime number theory above all: usually the goals had long been in sight, seemingly near enough to touch, and could then be reached only slowly.

\OpenBook{book-1}{\Pg{57}BOOK ONE.}{ON THE NUMBER OF PRIMES BELOW A GIVEN QUANTITY.}{BOOK ONE. ON THE NUMBER OF PRIMES BELOW A GIVEN QUANTITY}

\OpenPart{part-1}{\Pg{59}Part One.}{Use of elementary methods.}{Part One. Use of elementary methods}

\setcounter{footnote}{0}\PaperStart{4}{3. On the probability that a number is prime.}
\PartTitle{Chapter Three.}{On the probability that a number is prime.}

\Sect{12}{§~12.\SourceMark{12}}{Notation.}{§ 12. Notation.}

In \Go{\Here-s-5}{§~5} I already explained the meaning of the abbreviation
\[f(x) = O(g(x)),\]
in which $f(x)$ and $g(x)$ are defined for all positive $x$ (not just integral ones) from a certain point on, and $g(x)$ is to be positive from a certain $x$ on. It means that
\[\limsup_{x=\infty} \frac{|f(x)|}{g(x)} < \infty,\]
that is, there are a $\xi$ and an $A$ such that for all $x \geq \xi$ we have
\[|f(x)| < Ag(x).\]
Eo ipso, $A$ is positive here.

\textbf{Examples:}
\[\begin{aligned} \sqrt{x} &= O(x), \\ x + 1 &= O(x), \\ e^{\sqrt{\log x}} &= O(x), \\ \frac{1}{x^2} &= O\left(\frac{1}{x^{\frac{3}{2}}}\right), \\ x \sin x &= O(x), \\ e^{ix} &= O(1)\end{aligned}\]
etc.

In complicated formulas meant only for asymptotic purposes, that is, for proofs about limits for $x = \infty$, \Pg{60}the symbol $O$ often lets us gather from the outset into a single abbreviated symbol several terms that we need not estimate more closely.

The symbol of course satisfies the following conditions:

1. From
\[\begin{aligned} f_1(x) &= O(g_1(x)), \\ f_2(x) &= O(g_2(x))\end{aligned}\]
it follows that
\[f_1(x) + f_2(x) = O(g_1(x) + g_2(x)).\]
For if we have
\[|f_1(x)| < A_1 g_1(x)\]
for $x \geq \xi_1$ and
\[|f_2(x)| < A_2 g_2(x)\]
for $x \geq \xi_2$, then for $x \geq \xi_3$, where $\xi_3$ denotes the larger of the two numbers $\xi_1$, $\xi_2$ (that is, their common value if they happen to be equal), or, in symbols, where
\[\xi_3 = \text{Max.}\,(\xi_1, \xi_2),\]
we have
\[\begin{aligned} |f_1(x) + f_2(x)| &\leq |f_1(x)| + |f_2(x)| \\ &< A_1 g_1(x) + A_2 g_2(x) \\ &< \text{Max.}\,(A_1, A_2) \cdot (g_1(x) + g_2(x)).\end{aligned}\]

If in this case
\[g_1(x) = g_2(x),\]
then of course
\[\begin{aligned} f_1(x) + f_2(x) &= O(2g_1(x)) \\ &= O(g_1(x)).\end{aligned}\]

2. More generally, it is clear that
\[f(x) = O(ag(x)),\]
where $a$ is a positive constant, implies
\[f(x) = O(g(x)).\]
For if for $x \geq \xi$ we have
\[|f(x)| < A \cdot ag(x),\]
then for those $x$ we simply have
\[|f(x)| < Aa \cdot g(x).\]

3. From
\[\begin{aligned} f_1(x) &= O(g_1(x)), \\ f_2(x) &= O(g_2(x))\end{aligned}\]
\Pg{61}it plainly follows that
\[f_1(x) f_2(x) = O(g_1(x) g_2(x));\]
for if we have
\[|f_1(x)| < A_1 g_1(x)\]
for $x \geq \xi_1$ and
\[|f_2(x)| < A_2 g_2(x)\]
for $x \geq \xi_2$, then for $x \geq \text{Max.}\,(\xi_1, \xi_2)$ we have
\[|f_1(x) f_2(x)| < A_1 A_2 \cdot g_1(x) g_2(x).\]

By $O(1)$, then, I denote any function of $x$ that is defined for all sufficiently large $x$ and either has a finite limit for $x = \infty$ or at least stays below a fixed bound in absolute value for all sufficiently large $x$. Thus a real function is denoted by $O(1)$ if it has finite upper and lower limits of indetermination for $x = \infty$, and a complex function if this holds for its real and \Example{63}imaginary parts separately.

\textbf{Examples:}
\[\begin{aligned} \sin x &= O(1), \\ \frac{1 + i}{x} &= O(1), \\ \frac{\sin x}{x} &= O(1), \\ \frac{\log x}{x} &= O(1), \\ \frac{x}{x - 10} &= O(1)\end{aligned}\]
etc.

Less often, but now and then, I also use the following symbol:

\textbf{Definition:} {\itshape If $f(x)$ and $g(x)$ are defined from a certain $x$ on and $g(x)$ is positive for all sufficiently large $x$, I write
\[f(x) = o(g(x))\]
(read, say, little o of $g(x)$) if
\[\lim_{x=\infty} \frac{f(x)}{g(x)} = 0.\]
\par}

$O$ is meant to suggest order, $o$ “of smaller order.”

\Pg{62}Of course, from
\[f(x) = o(g(x))\]
it follows a fortiori that
\[f(x) = O(g(x));\]
likewise, from
\[f_1(x) = O(g_1(x))\]
together with
\[f_2(x) = o(g_2(x))\]
it follows directly from the definition that
\[f_1(x) f_2(x) = o(g_1(x) g_2(x));\]
for
\[\begin{gathered} \limsup_{x=\infty} \frac{|f_1(x)|}{g_1(x)} < \infty, \\ \lim_{x=\infty} \frac{f_2(x)}{g_2(x)} = 0\end{gathered}\]
gives
\[\lim_{x=\infty} \frac{f_1(x)}{g_1(x)} \cdot \frac{f_2(x)}{g_2(x)} = 0.\]

I hardly need to mention the evident fact that there is no ladder of orders for the behavior of functions at $x = \infty$; for example, given two real functions defined for $x > 0$ that become infinite for $x = \infty$, we cannot by any means always say that one becomes infinite faster than the other.

\textbf{Definition:} {\itshape I call two functions $f_1(x)$ and $f_2(x)$ that are positive from a certain $x$ on \Example{11}asymptotically equal if
\[\lim_{x=\infty} \frac{f_1(x)}{f_2(x)} = 1,\]
and I write this as
\[f_1(x) \sim f_2(x).\]
\par}

This definition of course satisfies the three conditions required of any such notion:

1. It is symmetric in $f_1(x)$ and $f_2(x)$.

2. We have
\[f_1(x) \sim f_1(x).\]

3. From
\[\begin{aligned} f_1(x) &\sim f_2(x), \\ f_2(x) &\sim f_3(x)\end{aligned}\]
it follows that
\[f_1(x) \sim f_3(x).\]

\Pg{63}(Indeed, from
\[\lim_{x=\infty}\frac{f_1(x)}{f_2(x)}=1\]
and
\[\lim_{x=\infty}\frac{f_2(x)}{f_3(x)}=1\]
it follows that
\[\lim_{x=\infty}\frac{f_1(x)}{f_3(x)}=1.\text{)}\]

Here I am always speaking --- which is enough for my purposes --- only of functions that are positive from a certain $x$ on.

\textbf{Examples:}
\[\begin{aligned} x&\sim x+\sin x,\\ x+1000\sqrt{x}&\sim x,\\ 1+\frac{1}{\log x}&\sim 1,\\ \sqrt{x}&\sim\sqrt{x+1},\\ \frac{1}{x+\log x}&\sim\frac{1}{x},\\ \int\limits_2^x\frac{du}{\log u}&\sim\frac{x}{\log x}\end{aligned}\]
etc.

\textbf{Definition:} {\itshape Two functions $f_1(x)$ and $f_2(x)$ that are positive from a certain $x$ on have the same \Example{55}order of magnitude if their quotient
\[\frac{f_1(x)}{f_2(x)}\]
stays below a finite bound and above a positive bound from a certain $x$ on.\par}

This definition is plainly symmetric in $f_1(x)$ and $f_2(x)$; it is simply necessary and sufficient that
\[f_1(x)=O(f_2(x))\]
and
\[f_2(x)=O(f_1(x)).\]
Further, of course, $f_1(x)$ has the same order of magnitude as $f_1(x)$, and if $f_1(x)$ and $f_2(x)$ have the same order of magnitude, and so do $f_2(x)$ and $f_3(x)$, then evidently $f_1(x)$ and $f_3(x)$ have the same order of magnitude.

\Pg{64}\textbf{Example:} $x$ and $2x+1+x\sin x$ have the same order of magnitude.

\textbf{Definition:} {\itshape By
\[\sum\limits_{n=v}^{w}f(n)\]
I mean, when $w\geq v$, whether the two numbers are integral or not, the sum
\[\sum\limits_{n=[v]}^{[w]}f(n),\]
so that $n$ runs through all the integers in the interval from $[v]$ incl. to $[w]$ incl., of which there are $[w]-[v]+1$. If $w<v$, let
\[\sum\limits_{n=v}^{w}f(n)=0.\]
\par}

{\itshape Similarly, let
\[\prod\limits_{n=v}^{w}f(n)=\prod\limits_{n=[v]}^{[w]}f(n)\]
for $w\geq v$, and let
\[\prod\limits_{n=v}^{w}f(n)=1\]
for $w<v$.\par}

\textbf{Example:}
\[\sum\limits_{n=e}^{\pi}\log n=\log 2+\log 3.\]

\textbf{Definition}\footnote{This notation, already used several times in the introduction, will be used throughout this work.}\textbf{:} {\itshape By
\[\sum\limits_{p\leq x}f(p)\]
or
\[\prod\limits_{p\leq x}f(p)\]
I mean a sum or a product in which $p$ runs through all and only the primes $\leq x$. In
\[\sum\limits_{p}f(p)\]
and
\[\prod\limits_{p}f(p),\]
\Pg{65}$p$ is to run through all the primes in increasing order. The conditions $v\leq p\leq w$, $p\geq x$, and the like are to be understood accordingly.\par}

\Sect{13}{§~13.\SourceMark{13}}{Proof of the divergence of the series $\sum\limits_{p}\frac{1}{p}$ and the product $\prod\limits_{p}\frac{1}{1-\frac{1}{p}}$.}{§ 13. Proof of the divergence of the series Σ 1/p and the product ∏ 1/(1-1/p).}

\textbf{Theorem:} {\itshape The infinite series
\[\frac{1}{2}+\frac{1}{3}+\frac{1}{5}+\cdots=\sum\limits_{p}\frac{1}{p}\]
diverges, that is,\footnote{For a monotonically increasing sequence of positive quantities can only converge or diverge to $+\infty$.}
\[\lim_{x=\infty}\sum\limits_{p\leq x}\frac{1}{p}=\infty;\]
the \Example{147}infinite product
\[\prod\limits_{p}\frac{p}{p-1}=\prod\limits_{p}\frac{1}{1-\frac{1}{p}}\]
also diverges, that is,\footnote{Cf. the preceding note.}
\[\begin{gathered} \lim_{x=\infty}\prod\limits_{p\leq x}\frac{1}{1-\frac{1}{p}}=\infty,\\ \lim_{x=\infty}\prod\limits_{p\leq x}\left(1-\frac{1}{p}\right)=0.\end{gathered}\]
\par}

\textbf{Proof:} As is well known, the harmonic series
\[1+\frac{1}{2}+\frac{1}{3}+\frac{1}{4}+\cdots=\sum\limits_{n=1}^{\infty}\frac{1}{n}\]
diverges, that is,
\[\lim_{x=\infty}\sum\limits_{n=1}^{x}\frac{1}{n}=\infty.\]
Given an arbitrary positive quantity $g$, there is therefore a $\xi=\xi(g)$ such that
\FA{13-1}\[\sum\limits_{n=1}^{\xi}\frac{1}{n}>g. \tag{1}\]

\Pg{66}If $p$ is any prime, then
\[\frac{1}{1-\frac{1}{p}}=1+\frac{1}{p}+\frac{1}{p^2}+\cdots,\]
so if we write down this equation for all primes $\leq\xi$ and then form the product, we have
\FA{13-2}\[\prod\limits_{p\leq\xi}\frac{1}{1-\frac{1}{p}}=\prod\limits_{p\leq\xi}\left(1+\frac{1}{p}+\frac{1}{p^2}+\cdots\right). \tag{2}\]
The right-hand side of \FR{13-2}{(2)}, however, plainly takes the following form, since the product formed formally from finitely many \Example{3}absolutely convergent series converges absolutely and may be arranged in any order:
\[=\sideset{}{'}\sum\limits_{n=1}^{\infty}\frac{1}{n},\]
where $n$ runs through all the integers whose prime factors are all $\leq\xi$. Now, since the numbers $\leq\xi$ certainly all occur among these $n$ in $\sideset{}{'}\sum$, we have
\[\sideset{}{'}\sum\limits_{n=1}^{\infty}\frac{1}{n}\geq\sum\limits_{n=1}^{\xi}\frac{1}{n},\]
and hence by \FR{13-1}{(1)},
\[\begin{aligned} \prod\limits_{p\leq\xi}\frac{1}{1-\frac{1}{p}}&=\sideset{}{'}\sum\limits_{n=1}^{\infty}\frac{1}{n}\\ &\geq\sum\limits_{n=1}^{\xi}\frac{1}{n}\\ &>g.\end{aligned}\]
This proves the second assertion of the theorem, namely
\[\lim_{x=\infty}\prod\limits_{p\leq x}\frac{1}{1-\frac{1}{p}}=\infty,\]
that is,
\[\lim_{x=\infty}\prod\limits_{p\leq x}\left(1-\frac{1}{p}\right)=0.\]

It follows at once that the series
\[\sum\limits_{p}\frac{1}{p}\]
\Pg{67}diverges; for as is well known, an infinite series
\[\sum\limits_{n=1}^{\infty} u_n\]
with positive terms, all different from $1$, converges (if and) only if
\[\lim_{n=\infty} (1-u_1)(1-u_2)\cdots(1-u_n)\]
exists and is different from $0$.

\Sect{14}{§~14.\SourceMark{14}}{A lemma from number theory.}{§ 14. A lemma from number theory.}

\textbf{Theorem:} {\itshape Let $p', p'', \cdots, p^{(\varrho)}$ be any given $\varrho$ distinct primes (not necessarily the first $\varrho$), and let $x > 0$. Then the number
\[B(x) = B(x; p', p'', \cdots, p^{(\varrho)})\]
of integers $\leq x$ that are divisible by none of these $\varrho$ primes is
\[\begin{array}{rll} B(x) = & [x] & \text{(one term)} \\ - & \left[\frac{x}{p'}\right] - \cdots - \left[\frac{x}{p^{(\varrho)}}\right] & (\varrho \text{ terms}) \\ + & \left[\frac{x}{p'p''}\right] + \left[\frac{x}{p'p'''}\right] + \cdots + \left[\frac{x}{p^{(\varrho-1)}p^{(\varrho)}}\right] & \left(\binom{\varrho}{2} \text{terms}\right) \\ - & \ldots & \\ + & (-1)^k \left[\frac{x}{p'p''\cdots p^{(k)}}\right] + \cdots & \left(\binom{\varrho}{k} \text{terms}\right) \\ + & \ldots & \\ + & (-1)^{\varrho} \left[\frac{x}{p'p''\cdots p^{(\varrho)}}\right] & \text{(one term).}.\end{array}\]
\par}

Thus the $(k+1)$st line $(k = 1, \cdots, \varrho)$ contains the $\binom{\varrho}{k}$ terms corresponding to all combinations of the $\varrho$ primes taken $k$ at a time, each with the factor $(-1)^k$. So the total number of terms is
\[\begin{aligned} 1 + \binom{\varrho}{1} + \binom{\varrho}{2} + \cdots + \binom{\varrho}{k} + \cdots + \binom{\varrho}{\varrho} &= (1+1)^{\varrho} \\ &= 2^{\varrho}.\end{aligned}\]

\textbf{Proof:} 1. For $\varrho = 0$ the theorem would be trivial; if \Pg{68}no prime is given, the number of all integers up to $x$ (incl.) is
\[B(x) = [x].\]

2. For $\varrho = 1$ the number in question (that is, the number of all integers $\leq x$ that are not divisible by $p'$) is the same as the number $[x]$ of all integers $\leq x$, less the number of all multiples\footnote{By a multiple I mean a product with a positive integer.} of $p'$ that are $\leq x$.

Now for any $m$ (whether prime or not), the number of its multiples $\leq x$ is in general
\[\left[\frac{x}{m}\right];\]
for if we are to have
\[ym \leq x,\]
we must have
\[y \leq \frac{x}{m},\]
and there are always $\left[\frac{x}{m}\right]$ such positive integers (even if $m > x$, when there are simply none).

Therefore the number in question is
\[B(x) = [x] - \left[\frac{x}{p'}\right],\]
which is just the assertion.

3. For $\varrho = 2$ the number in question is as follows: the number $[x]$ of all integers $\leq x$, less the number $\left[\frac{x}{p'}\right]$ of all multiples $\leq x$ of $p'$, less the number $\left[\frac{x}{p''}\right]$ of all multiples $\leq x$ of $p''$, but finally (since this subtracts one twice for each number divisible by both $p'$ and $p''$, so that for the moment it has in a sense been counted not $0$ times but $-1$ times) plus the number $\left[\frac{x}{p'p''}\right]$ of multiples $\leq x$ of $p'p''$:
\[B(x) = [x] - \left[\frac{x}{p'}\right] - \left[\frac{x}{p''}\right] + \left[\frac{x}{p'p''}\right].\]

4. Let $\varrho \geq 1$ be arbitrary. Then the general term
\[(-1)^k \left[\frac{x}{p^{(\nu_1)} \cdots p^{(\nu_k)}}\right]\]
in the stated expression for $B(x)$ means that for every multiple of $p^{(\nu_1)} \cdots p^{(\nu_k)}$ that is $\leq x$, one is added or subtracted according \Pg{69}as $k$ is even or odd. How many times, then, is any given number $\leq x$ counted? If it is divisible by none of the primes $p', \cdots, p^{(\varrho)}$, once, namely in the first term $[x]$. If it is divisible by at least one, and in fact by exactly $\gamma$ $(1 \leq \gamma \leq \varrho)$, of those $\varrho$ primes, it is counted
\[\begin{aligned} 1 - \gamma + \binom{\gamma}{2} - \cdots &+ (-1)^k \binom{\gamma}{k} + \cdots + (-1)^{\varrho} \binom{\gamma}{\varrho} \\ &= 1 - \gamma + \binom{\gamma}{2} - \cdots + (-1)^{\gamma} \binom{\gamma}{\gamma} \\ &= (1-1)^{\gamma} \\ &= 0\end{aligned}\]
times; for the $(k+1)$st line contributes exactly $\binom{\gamma}{k}$ terms with the sign $(-1)^k$ (even for $k > \gamma$, when there are simply $0$ terms).

And this proves the theorem in general.

\Sect{15}{§~15.\SourceMark{15}}{Proof of the theorem $\pi(x) = o(x)$.}{§ 15. Proof of the theorem π(x) = o(x).}

What is the probability that a positive integer is prime?

This question has not yet been stated precisely; for it is only for finitely many possible cases that probability is defined as the quotient of the number of favorable cases by the number of possible cases. So if we ask for the probability that a positive integer $\leq x$, where $x \geq 1$, is prime, the answer at once is
\[\frac{\pi(x)}{[x]};\]
thus what we mean, of course, by the question at the start of this section, without adding the $x$, is what the limit
\[\lim_{x=\infty} \frac{\pi(x)}{[x]}\]
is, or, to put it more correctly, whether this limit exists and, if so, what its value is. Since
\[\lim_{x=\infty} \frac{[x]}{x} = 1,\]
the task is the same as asking whether the \Pg{70}limit
\[\lim_{x=\infty} \frac{\pi(x)}{x}\]
exists and finding its value if it does.

The answer is given by the

\textbf{Theorem:} {\itshape We have
\[\pi(x) = o(x),\]
that is,
\[\lim_{x=\infty} \frac{\pi(x)}{x} = 0.\]
\par}

\textbf{Proof:} Let $\delta > 0$ be given; by the theorem of \Go{\Here-s-13}{§~13} there is a $\varrho$ such that, if $p_1, \cdots, p_{\varrho}$ are the first $\varrho$ primes, then
\FA{15-1}\[\prod\limits_{\nu=1}^{\varrho} \left(1 - \frac{1}{p_{\nu}}\right) < \frac{\delta}{2}. \tag{1}\]
I assume $x > p_{\varrho}$; then plainly
\[\pi(x) \leq \varrho + B(x; p_1, p_2, \cdots, p_{\varrho});\]
for the $\pi(x) - \varrho$ primes $\leq x$ distinct from $p_1, \cdots, p_{\varrho}$ are all among the $B(x; p_1, p_2, \cdots, p_{\varrho})$ numbers $\leq x$ that are divisible neither by $p_1, \cdots,$ nor by $p_{\varrho}$. By the theorem of \Go{\Here-s-14}{§~14} we thus have
\[\pi(x) \leq \varrho + [x] - \sum\limits_{\nu=1}^{\varrho} \left[\frac{x}{p_{\nu}}\right] + \sum\limits_{\substack{\nu, \nu'=1 \\ \nu < \nu'}}^{\varrho} \left[\frac{x}{p_{\nu}p_{\nu'}}\right] - \cdots + (-1)^{\varrho} \left[\frac{x}{p_1 \cdots p_{\varrho}}\right].\]
Consequently, if I drop all $2^{\varrho}$ square brackets, which introduces an error of absolute value less than $2^{\varrho}$, we have
\[\begin{aligned} \pi(x) &< \varrho + 2^{\varrho} + x - \sum\limits_{\nu=1}^{\varrho} \frac{x}{p_{\nu}} + \sum\limits_{\substack{\nu, \nu'=1 \\ \nu < \nu'}}^{\varrho} \frac{x}{p_{\nu}p_{\nu'}} - \cdots + (-1)^{\varrho} \frac{x}{p_1 \cdots p_{\varrho}} \\ &= \varrho + 2^{\varrho} + x \left(1 - \frac{1}{p_1}\right)\left(1 - \frac{1}{p_2}\right) \cdots \left(1 - \frac{1}{p_{\varrho}}\right) \\ &= \varrho + 2^{\varrho} + x \prod\limits_{\nu=1}^{\varrho} \left(1 - \frac{1}{p_{\nu}}\right),\end{aligned}\]
and hence by \FR{15-1}{(1)},
\[\pi(x) < \varrho + 2^{\varrho} + \frac{\delta}{2} x.\]

If $\xi = \xi(\delta)$ is now chosen so that
\[\xi > p_{\varrho}\]
\Pg{71}and
\[\varrho + 2^{\varrho} < \frac{\delta}{2}\xi,\]
then for all $x \geq \xi$ we have
\[\begin{aligned} \pi(x) &< \frac{\delta}{2}\xi + \frac{\delta}{2}x \\ &\leq \frac{\delta}{2}x + \frac{\delta}{2}x \\ &= \delta x, \\ \frac{\pi(x)}{x} &< \delta,\end{aligned}\]
which proves the assertion
\[\lim_{x=\infty} \frac{\pi(x)}{x} = 0.\]

On the way to our distant goal
\[\pi(x) \sim \frac{x}{\log x},\]
then, we have already come far enough to know this: $\pi(x)$ does become infinite with $x$, but more slowly than $x$.

\setcounter{footnote}{0}\PaperStart{5}{4. Proof that π(x) has order of magnitude x/(log x).}
\PartTitle{Chapter Four.}{Proof that $\pi(x)$ has order of magnitude $\frac{x}{\log x}$.}

\Sect{16}{§~16.\SourceMark{16}}{A lemma on $T(x)$.}{§ 16. A lemma on T(x).}

\textbf{Definition:} {\itshape For all $x > 0$ let $T(x)$ be defined by any one of the equations
\[\begin{aligned} T(x) &= \sum\limits_{n=1}^{x} \log n, \\ T(x) &= \log \prod\limits_{n=1}^{x} n, \\ T(x) &= \log([x]!).\end{aligned}\]
\par}

So in particular for integral $x > 0$ we have
\[T(x) = \log(x!).\]

\Pg{72}\textbf{Theorem:} {\itshape We have
\[T(x) = x \log x - x + O(\log x).\]
\par}

\textbf{Proof:} For $x \geq 1$ we have on the one hand\footnote{The following calculations are also correct for $1 \leq x < 2$, since by convention $\sum\limits_{n=1}^{x-1}$ and $\sum\limits_{n=2}^{x}$ then have the value $0$.}
\FA{16-1}\[\begin{aligned} \sum\limits_{n=1}^{x} \log n &= \sum\limits_{n=1}^{x-1} \log n + \log[x] \\ &\leq \sum\limits_{n=1}^{x-1} \int\limits_{n}^{n+1} \log u\,du + \log[x] \\ &= \int\limits_{1}^{[x]} \log u\,du + \log[x] \\ &\leq \int\limits_{1}^{x} \log u\,du + \log x \\ &= x \log x - x + 1 + \log x \\ &= x \log x - x + O(\log x),\end{aligned} \tag{1}\]
and on the other hand
\FA{16-2}\[\begin{aligned} \sum\limits_{n=1}^{x} \log n &= \sum\limits_{n=2}^{x} \log n \\ &\geq \sum\limits_{n=2}^{x} \int\limits_{n-1}^{n} \log u\,du \\ &= \int\limits_{1}^{[x]} \log u\,du \\ &= \int\limits_{1}^{x} \log u\,du - \int\limits_{[x]}^{x} \log u\,du \\ &\geq \int\limits_{1}^{x} \log u\,du - \log x \\ &= x \log x - x + 1 - \log x \\ &= x \log x - x + O(\log x).\end{aligned} \tag{2}\]
Taken together, \FR{16-1}{(1)} and \FR{16-2}{(2)} give the assertion
\[T(x) = x \log x - x + O(\log x).\]

\Pg{73}For now, only the less sharp form
\[T(x) = x \log x + O(x)\]
of this theorem will be used.

\Sect{17}{§~17.\SourceMark{17}}{Introduction of the functions $\vartheta(x)$, $\psi(x)$ and a fundamental identity.}{§ 17. Introduction of the functions ϑ(x), ψ(x) and a fundamental identity.}

\textbf{Definition:} {\itshape For $x > 0$ let\footnote{$\vartheta(x)$ was already defined in this way in \Go{\Here-s-4}{§~4}.}
\[\vartheta(x) = \sum\limits_{p \leq x} \log p,\]
and let $\psi(x)$ be defined by the following series, which terminates of its own accord:
\[\begin{aligned} \psi(x) &= \vartheta(x) + \vartheta(\sqrt{x}) + \vartheta(\sqrt[3]{x}) + \cdots \\ &= \sum\limits_{m=1}^{\infty} \vartheta(\sqrt[m]{x}).\end{aligned}\]
\par}

Plainly
\[\psi(x) = \sum\limits_{m=1}^{\left[\frac{\log x}{\log 2}\right]} \vartheta(\sqrt[m]{x});\]
for
\[\sqrt[m]{x} \geq 2\]
requires that
\[\frac{1}{m} \log x \geq \log 2.\]

By \Example{151}interchanging the summations we can also write, for $x \geq 1$:
\[\begin{aligned} \psi(x) &= \sum\limits_{m=1}^{\infty} \sum\limits_{p \leq \sqrt[m]{x}} \log p \\ &= \sum\limits_{p^m \leq x} \log p \\ &= \sum\limits_{p \leq x} \log p \sum\limits_{m \leq \frac{\log x}{\log p}} 1 \\ &= \sum\limits_{p \leq x} \log p \left[\frac{\log x}{\log p}\right].\end{aligned}\]
\Pg{74}Thus for $x \geq 1$, $\psi(x)$ is plainly the logarithm of the \Example{71}least common \Example{152}multiple of all positive integers up to $x$. For $p$ occurs in at least one of these numbers with \Example{153}multiplicity $\left[\frac{\log x}{\log p}\right]$, namely in the number
\[p^{\left[\frac{\log x}{\log p}\right]},\]
which does not exceed $x$; but it occurs in no number $\leq x$ with greater multiplicity, since
\[\begin{aligned} p^{\left[\frac{\log x}{\log p}\right]+1} &> p^{\frac{\log x}{\log p}} \\ &= x.\end{aligned}\]

A trivial upper estimate for $\vartheta(x)$ is
\[\vartheta(x) = O(x \log x),\]
since we certainly have
\FA{17-1}\[\begin{aligned} \vartheta(x) &\leq \sum\limits_{p \leq x} \log x \\ &= \pi(x) \log x \\ &\leq x \log x.\end{aligned} \tag{1}\]
From \FR{17-1}{(1)} and the result of the preceding chapter we can at once draw the still sharper conclusion
\[\vartheta(x) = o(x \log x).\]

Here is how the same estimate $o(x \log x)$ for $\psi(x)$ follows from this: since
\[\psi(x) = \vartheta(x) + \vartheta(\sqrt{x}) + \vartheta(\sqrt[3]{x}) + \cdots\]
contains only $O(\log x)$ terms, each at most equal to the preceding one, we have
\FA{17-2}\[\begin{aligned} \psi(x) &= \vartheta(x) + O(\log x\, \vartheta(\sqrt{x})) \\ &= o(x \log x) + o(\log x \cdot \sqrt{x} \log x) \\ &= o(x \log x).\end{aligned} \tag{2}\]

For more precise estimates I first give a few lemmas:

\textbf{Theorem:} {\itshape If $x$ and $k$ are positive, with $k$ integral, then
\[\left[\frac{[x]}{k}\right] = \left[\frac{x}{k}\right].\]
\par}

\Pg{75}\textbf{Proof:} In any case $x$ has the form
\[x = g + \Theta,\]
where $g$ is integral and
\[0 \leq \Theta < 1;\]
$g$ is just $[x]$, and the assertion is that
\[\left[\frac{g}{k}\right] = \left[\frac{g + \Theta}{k}\right].\]
We need only show that no integer $y$ can satisfy the inequalities
\[\frac{g}{k} < y \leq \frac{g + \Theta}{k}.\]
Indeed, if there were such a $y$, we would have
\[\begin{gathered} \frac{g}{k} < y < \frac{g + 1}{k}, \\ g < ky < g + 1,\end{gathered}\]
which is certainly impossible.

\textbf{Theorem:} {\itshape For all $x > 0$ we have
\FA{17-3}\[[x]! = \prod\limits_{p \leq x} p^{\left[\frac{x}{p}\right] + \left[\frac{x}{p^2}\right] + \left[\frac{x}{p^3}\right] + \cdots}. \tag{3}\]
\par}

The series in the exponent terminates of its own accord, and for $x \geq 1$ it has exactly
\[\left[\frac{\log x}{\log p}\right]\]
terms, since
\[\frac{x}{p^m} \geq 1\]
holds only for
\[m \leq \frac{\log x}{\log p}.\]

The assertion can also be written
\[\begin{aligned} [x]! &= \prod\limits_{p} p^{\left[\frac{x}{p}\right] + \left[\frac{x}{p^2}\right] + \cdots} \\ &= \prod\limits_{p} p^{\sum\limits_{m=1}^{\infty} \left[\frac{x}{p^m}\right]},\end{aligned}\]
where not only is the exponent an (apparently) infinite series, but in the product $p$ runs through all the primes; for $p > x$ the exponent is simply $= 0$ of its own accord.

\Pg{76}\textbf{Proof:} 1. Let $x$ be integral. First, it is clear that when we decompose
\[[x]! = x!\]
into prime factors, only primes $p \leq x$ occur. The question is how often $p$ occurs. The number of multiples $\leq x$ of $p$ is $\left[\frac{x}{p}\right]$. But that is not yet the number we want; for $p$ does not divide every multiple exactly once. The prime $p$ divides the $\left[\frac{x}{p^2}\right]$ multiples $\leq x$ of $p^2$ at least twice, and so on. Now the exponent of $p$ in \FR{17-3}{(3)},
\[\left[\frac{x}{p}\right] + \left[\frac{x}{p^2}\right] + \left[\frac{x}{p^3}\right] + \cdots,\]
is equal to the number of multiples of $p$ up to $x$ (incl.), plus the number of multiples $\leq x$ of $p^2$, plus $\cdots$. So if a number up to $x$ is divisible by $p^{\lambda}$ but not by $p^{\lambda+1}$ (“divisible by $p$ exactly $\lambda$ times”), then $p$ as a factor of $x!$\Sic{7} is counted exactly
\[1 + 1 + \cdots + 1\]
times, where $\lambda$ is the number of ones. This proves \FR{17-3}{(3)} for integral $x$.

2. For nonintegral $x$, step 1 gives
\[[x]! = \prod\limits_{p \leq [x]} p^{\left[\frac{[x]}{p}\right] + \left[\frac{[x]}{p^2}\right] + \cdots};\]
by the preceding theorem we can drop the square brackets around $x$ in the exponents, since
\[\left[\frac{[x]}{p^m}\right] = \left[\frac{x}{p^m}\right].\]
Further, the range of the product $p \leq [x]$ is certainly the same as the range $p \leq x$. This proves the theorem in general.

An identity that will be fundamental in what follows is given by the

\textbf{Theorem:} {\itshape For all $x > 0$ we have
\[T(x) = \sum\limits_{n=1}^{[x]} \psi\left(\frac{x}{n}\right).\]
\par}

The sum can of course also be taken up to $n = \left[\frac{x}{2}\right]$, or even up to $n = \infty$, since for
\[n > \frac{x}{2}\]
\Pg{77}we have
\[\psi\left(\frac{x}{n}\right) = 0.\]

\textbf{Proof:} From \FR{17-3}{(3)} we have
\FA{17-4}\[\begin{aligned} T(x) &= \log\,([x]!) \\ &= \log \prod\limits_{p \leq x} p^{\left[\frac{x}{p}\right] + \left[\frac{x}{p^2}\right] + \cdots} \\ &= \sum\limits_{p \leq x} \log p \left(\left[\frac{x}{p}\right] + \left[\frac{x}{p^2}\right] + \cdots\right)\end{aligned} \tag{4}\]
\FA{17-5}\[\begin{aligned}{}&= \sum\limits_{p \leq x} \log p \sum\limits_{m=1}^{\infty} \left[\frac{x}{p^m}\right] \\ &= \sum\limits_{m=1}^{\infty} \sum\limits_{p \leq x} \log p \left[\frac{x}{p^m}\right] \\ &= \sum\limits_{m=1}^{\infty} \sum\limits_{p \leq \sqrt[m]{x}} \log p \left[\frac{x}{p^m}\right].\end{aligned} \tag{5}\]

Now
\[\sum\limits_{p \leq \sqrt[m]{x}} \log p \left[\frac{x}{p^m}\right] = \sum\limits_{p \leq \sqrt[m]{x}} \log p (1 + 1 + \cdots + 1),\]
where the parentheses contain as many ones as there are positive integers $\leq \frac{x}{p^m}$; so we can write
\[\sum\limits_{p \leq \sqrt[m]{x}} \log p \left[\frac{x}{p^m}\right] = \sum\limits_{p \leq \sqrt[m]{x}} \log p \sum\limits_{n=1}^{\frac{x}{p^m}} 1,\]
and by interchanging the summations we get
\[\begin{aligned} \sum\limits_{p \leq \sqrt[m]{x}} \log p \left[\frac{x}{p^m}\right] &= \sum\limits_{n=1}^{x} \sum\limits_{p \leq \sqrt[m]{\frac{x}{n}}} \log p \\ &= \sum\limits_{n=1}^{x} \vartheta\left(\sqrt[m]{\frac{x}{n}}\right).\end{aligned}\]
Substituting this into \FR{17-5}{(5)} \Pg{78}gives
\[\begin{aligned} T(x) &= \sum\limits_{m=1}^{\infty} \sum\limits_{n=1}^{x} \vartheta\left(\sqrt[m]{\frac{x}{n}}\right) \\ &= \sum\limits_{n=1}^{x} \sum\limits_{m=1}^{\infty} \vartheta\left(\sqrt[m]{\frac{x}{n}}\right) \\ &= \sum\limits_{n=1}^{x} \psi\left(\frac{x}{n}\right),\end{aligned}\]
which was to be proved.

\textbf{Example:}
\[\begin{aligned} T(10) &= \log 2 + \log 3 + \log 4 + \log 5 + \log 6 + \log 7 + \log 8 + \log 9 + \log 10 \\ &= 8 \log 2 + 4 \log 3 + 2 \log 5 + \log 7, \\ \psi\left(\frac{10}{1}\right) &= \psi(10) \\ &= \vartheta(10) + \vartheta(\sqrt{10}) + \vartheta(\sqrt[3]{10}) \\ &= \vartheta(10) + \vartheta(3) + \vartheta(2) \\ &= \log 2 + \log 3 + \log 5 + \log 7 + \log 2 + \log 3 + \log 2 \\ &= 3 \log 2 + 2 \log 3 + \log 5 + \log 7, \\ \psi\left(\frac{10}{2}\right) &= \psi(5) \\ &= \vartheta(5) + \vartheta(\sqrt{5}) \\ &= \vartheta(5) + \vartheta(2) \\ &= \log 2 + \log 3 + \log 5 + \log 2 \\ &= 2 \log 2 + \log 3 + \log 5, \\ \psi\left(\frac{10}{3}\right) &= \psi(3) \\ &= \vartheta(3) \\ &= \log 2 + \log 3, \\ \psi\left(\frac{10}{4}\right) &= \psi(2) \\ &= \vartheta(2) \\ &= \log 2, \\ \psi\left(\frac{10}{5}\right) &= \psi(2) \\ &= \vartheta(2) \\ &= \log 2, \\ \sum\limits_{n=1}^{10} \psi\left(\frac{10}{n}\right) &= \sum\limits_{n=1}^{5} \psi\left(\frac{10}{n}\right) \\ &= 8 \log 2 + 4 \log 3 + 2 \log 5 + \log 7.\end{aligned}\]

\Sect{18}{\Pg{79}§~18.\SourceMark{18}}{Proof that $\psi(x)$ and $\vartheta(x)$ have order of magnitude $x$.}{§ 18. Proof that ψ(x) and ϑ(x) have order of magnitude x.}

In this section I will show that, in the sense of the definition in \Go{\Here-s-12}{§~12}, $\psi(x)$ has the same order of magnitude as $x$, and likewise $\vartheta(x)$; in other words, that
\[\begin{gathered} \psi(x) = O(x), \\ \vartheta(x) = O(x), \\ \frac{1}{\psi(x)} = O\left(\frac{1}{x}\right)\end{gathered}\]
and
\[\frac{1}{\vartheta(x)} = O\left(\frac{1}{x}\right);\]
to put it yet another way, that the quotients
\[\frac{\psi(x)}{x}\]
and
\[\frac{\vartheta(x)}{x}\]
lie, from a certain point on, above a positive bound and below a finite bound. We can of course then take that point to be $= 2$, since for every $\xi > 2$ the quotients certainly lie between two such bounds on the finite \Example{133}segment from $2$ to $\xi$. Incidentally, since
\[\vartheta(x) \leq \psi(x),\]
we need prove the upper estimate only for $\psi(x)$ and the lower only for $\vartheta(x)$. But it is more convenient to prove both directly for $\psi(x)$; the assertions for $\vartheta(x)$ are then proved as well, by the relation in \Go{\Here-s-17}{§~17}, \FR{17-2}{(2)},
\[\begin{aligned} \psi(x) &= \vartheta(x) + O\left(\log x\, \vartheta(\sqrt{x})\right) \\ &= \vartheta(x) + O(\log x \cdot \sqrt{x} \log x) \\ &= \vartheta(x) + o(x), \\ \frac{\psi(x)}{x} &= \frac{\vartheta(x)}{x} + o(1).\end{aligned}\]

Now from the identity
\[T(x) = \sum\limits_{n=1}^{\infty} \psi\left(\frac{x}{n}\right)\]
\Pg{80}we have for all $x > 0$
\[T\left(\frac{x}{2}\right) = \sum\limits_{n=1}^{\infty} \psi\left(\frac{x}{2n}\right),\]
so
\[\begin{aligned}{}&T(x) - 2T\left(\frac{x}{2}\right) = \sum\limits_{n=1}^{\infty} \psi\left(\frac{x}{n}\right) - 2\sum\limits_{n=1}^{\infty} \psi\left(\frac{x}{2n}\right) \\ &= \left(\psi(x) + \psi\left(\frac{x}{2}\right) + \psi\left(\frac{x}{3}\right) + \cdots\right) - 2\left(\psi\left(\frac{x}{2}\right) + \psi\left(\frac{x}{4}\right) + \psi\left(\frac{x}{6}\right) + \cdots\right) \\ &= \psi(x) - \psi\left(\frac{x}{2}\right) + \psi\left(\frac{x}{3}\right) - \psi\left(\frac{x}{4}\right) + \cdots \\ &= \sum\limits_{n=1}^{\infty} (-1)^{n+1} \psi\left(\frac{x}{n}\right).\end{aligned}\]
In this expression the terms alternate in sign as long as they are not $0$, and in absolute value each is no greater than the preceding one. In particular,
\[\begin{gathered} \psi\left(\frac{x}{3}\right) - \psi\left(\frac{x}{4}\right) \geq 0, \\ \psi\left(\frac{x}{5}\right) - \psi\left(\frac{x}{6}\right) \geq 0, \\ \dots;\end{gathered}\]
hence
\FA{18-1}\[0 \leq \psi(x) - \psi\left(\frac{x}{2}\right) \leq T(x) - 2T\left(\frac{x}{2}\right). \tag{1}\]
If, on the other hand, we take into account that
\[\begin{gathered} -\psi\left(\frac{x}{2}\right) + \psi\left(\frac{x}{3}\right) \leq 0, \\ -\psi\left(\frac{x}{4}\right) + \psi\left(\frac{x}{5}\right) \leq 0, \\ \dots,\end{gathered}\]
we get
\FA{18-2}\[\psi(x) \geq T(x) - 2T\left(\frac{x}{2}\right). \tag{2}\]

Now by the relation
\[T(x) = x \log x + O(x)\]
proved in \Go{\Here-s-16}{§~16}, we have
\[\begin{aligned} T\left(\frac{x}{2}\right) &= \frac{x}{2} \log \frac{x}{2} + O\left(\frac{x}{2}\right) \\ &= \frac{x}{2} \log x - \frac{x}{2} \log 2 + O(x) \\ &= \frac{x}{2} \log x + O(x),\end{aligned}\]
\Pg{81}and so
\[\begin{aligned} T(x) - 2T\left(\frac{x}{2}\right) &= x \log x + O(x) - 2\left(\frac{x}{2} \log x + O(x)\right) \\ &= O(x).\end{aligned}\]

\FR{18-1}{(1)} therefore gives
\[\psi(x) - \psi\left(\frac{x}{2}\right) = O(x).\]
The nonnegative quotient
\[\frac{\psi(x) - \psi\left(\frac{x}{2}\right)}{x}\]
thus lies below a finite bound for all $x > \xi$, where we take $\xi > 2$; since it certainly stays below a fixed bound for $2 \leq x \leq \xi$ and is zero for $0 < x < 2$, there is an $A$ such that for all $x > 0$ we have
\[\frac{\psi(x) - \psi\left(\frac{x}{2}\right)}{x} < A,\]
\FA{18-3}\[\psi(x) - \psi\left(\frac{x}{2}\right) < Ax. \tag{3}\]
If we write $\frac{x}{2}$ in place of $x$, \FR{18-3}{(3)} gives for all $x > 0$
\[\psi\left(\frac{x}{2}\right) - \psi\left(\frac{x}{4}\right) < A\frac{x}{2},\]
and this in turn gives
\FA{18-4}\[\begin{gathered} \psi\left(\frac{x}{4}\right) - \psi\left(\frac{x}{8}\right) < A\frac{x}{4}, \\ \dots \\ \psi\left(\frac{x}{2^n}\right) - \psi\left(\frac{x}{2^{n+1}}\right) < A\frac{x}{2^n}\end{gathered} \tag{4}\]
for every integral $n \geq 0$, all for $x > 0$. Summing \FR{18-4}{(4)} over $n = 0, 1, 2, \cdots$ gives
\[\begin{aligned} \psi(x) &= \sum\limits_{n=0}^{\infty} \left(\psi\left(\frac{x}{2^n}\right) - \psi\left(\frac{x}{2^{n+1}}\right)\right) \\ &< Ax \sum\limits_{n=0}^{\infty} \frac{1}{2^n} \\ &= 2Ax,\end{aligned}\]
and this proves
\FA{18-5}\[\psi(x) = O(x). \tag{5}\]

\Pg{82}To get the lower estimate for $\psi(x)$, we will use \FR{18-2}{(2)}; but here the estimate
\[T(x) = x \log x + O(x)\]
for $T(x)$ is not enough, so I write, a little more precisely,
\[T(x) = x \log x - x + o(x),\]
which was indeed proved with room to spare in \Go{\Here-s-16}{§~16}, since
\[\log x = o(x).\]
This gives
\FA{18-6}\[\begin{aligned} T(x) - 2T\left(\frac{x}{2}\right) &= x \log x - x + o(x) - 2\left(\frac{x}{2} \log \frac{x}{2} - \frac{x}{2} + o(x)\right) \\ &= x \log 2 + o(x),\end{aligned} \tag{6}\]
and hence by \FR{18-2}{(2)},
\[\begin{aligned} \psi(x) &\geq x \log 2 + o(x), \\ \liminf\limits_{x=\infty} \frac{\psi(x)}{x} &\geq \log 2 \\ &> 0.\end{aligned}\]

By the way, \FR{18-6}{(6)} also readily gives a numerical upper bound for
\[\limsup\limits_{x=\infty} \frac{\psi(x)}{x},\]
as a more precise form of \FR{18-5}{(5)}. For by \FR{18-1}{(1)} and \FR{18-6}{(6)}, given $\delta > 0$, we have from a certain $\xi = \xi(\delta)$ on, that is, for all $x \geq \xi$,
\[\psi(x) - \psi\left(\frac{x}{2}\right) < (\log 2 + \delta)x.\]
So for all $x \geq \xi$ and all integral $n \geq 0$ for which
\[\frac{x}{2^n} \geq \xi,\]
we have
\[\psi\left(\frac{x}{2^n}\right) - \psi\left(\frac{x}{2^{n+1}}\right) < (\log 2 + \delta)\frac{x}{2^n};\]
that is, if for a given $x \geq \xi$ the integer $m$ is determined by
\[\frac{x}{2^m} \geq \xi > \frac{x}{2^{m+1}},\]
then
\Pg{83}\[\begin{aligned} \psi(x) - \psi\left(\frac{x}{2^{m+1}}\right) &= \sum\limits_{n=0}^{m}\left(\psi\left(\frac{x}{2^n}\right) - \psi\left(\frac{x}{2^{n+1}}\right)\right) \\ &< (\log 2 + \delta)x\sum\limits_{n=0}^{m}\frac{1}{2^n} \\ &< 2(\log 2 + \delta)x, \\ \psi(x) &< 2(\log 2 + \delta)x + \psi\left(\frac{x}{2^{m+1}}\right) \\ &\leq 2(\log 2 + \delta)x + \psi(\xi).\end{aligned}\]
Hence
\[\limsup_{x=\infty}\frac{\psi(x)}{x} \leq 2(\log 2 + \delta)\]
for every $\delta > 0$, and consequently
\[\limsup_{x=\infty}\frac{\psi(x)}{x} \leq 2\log 2.\]

Since
\[\lim_{x=\infty}\frac{\psi(x) - \vartheta(x)}{x} = 0,\]
we have
\[\begin{gathered} \liminf_{x=\infty}\frac{\psi(x)}{x} = \liminf_{x=\infty}\frac{\vartheta(x)}{x}, \\ \limsup_{x=\infty}\frac{\psi(x)}{x} = \limsup_{x=\infty}\frac{\vartheta(x)}{x},\end{gathered}\]
and so we have also found that
\[\liminf_{x=\infty}\frac{\vartheta(x)}{x} \geq \log 2\]
and
\[\limsup_{x=\infty}\frac{\vartheta(x)}{x} \leq 2\log 2.\]

\Sect{19}{§~19.\SourceMark{19}}{Proof that the quotients $\frac{\pi(x)\log x}{x}$ and $\frac{\vartheta(x)}{x}$ have the same limits of indetermination.}{§ 19. Proof that the quotients π(x)log x/x and ϑ(x)/x have the same limits of indetermination.}

\textbf{Theorem:}
\[\frac{\pi(x)\log x}{x} - \frac{\vartheta(x)}{x} = O\left(\frac{1}{\log x}\right).\]

\textbf{Preliminary remark:} In particular, this theorem says that
\[\frac{\pi(x)\log x}{x} - \frac{\vartheta(x)}{x} = o(1),\]
\Pg{84}that is,
\[\lim_{x=\infty}\left(\frac{\pi(x)\log x}{x} - \frac{\vartheta(x)}{x}\right) = 0,\]
so
\[\begin{gathered} \liminf_{x=\infty}\frac{\pi(x)\log x}{x} = \liminf_{x=\infty}\frac{\vartheta(x)}{x}, \\ \limsup_{x=\infty}\frac{\pi(x)\log x}{x} = \limsup_{x=\infty}\frac{\vartheta(x)}{x},\end{gathered}\]
which justifies the heading of this section. By the result of the \Go{\Here-s-18}{preceding section} we therefore have
\[\begin{aligned} \limsup_{x=\infty}\frac{\pi(x)\log x}{x} &\leq 2\log 2 \\ &< \infty, \\ \liminf_{x=\infty}\frac{\pi(x)\log x}{x} &\geq \log 2 \\ &> 0,\end{aligned}\]
as announced in the title of this chapter.

\textbf{Proof:} I use the important tool of \Example{100}partial summation, which Abel was the first to use successfully in making estimates and which consists in the identity
\[\sum\limits_{n=v}^{w}(a_n - a_{n-1})b_n = \sum\limits_{n=v}^{w}a_n(b_n - b_{n+1}) - a_{v-1}b_v + a_w b_{w+1}\]
($v$, $w$ integral, $w \geq v$). This gives for $x > 1$
\[\begin{aligned} \pi(x) &= \sum\limits_{p \leq x} 1 \\ &= \sum\limits_{n=2}^{x}\frac{\vartheta(n) - \vartheta(n-1)}{\log n} \\ &= \sum\limits_{n=2}^{x}\vartheta(n)\left(\frac{1}{\log n} - \frac{1}{\log(n+1)}\right) + \frac{\vartheta(x)}{\log([x]+1)} \\ &= \sum\limits_{n=2}^{x}\vartheta(n)\frac{\log\left(1 + \frac{1}{n}\right)}{\log n\log(n+1)} + \frac{\vartheta(x)}{\log x} + \vartheta(x)\left(\frac{1}{\log([x]+1)} - \frac{1}{\log x}\right), \\ \left|\pi(x) - \frac{\vartheta(x)}{\log x}\right| &\leq \sum\limits_{n=2}^{x}\vartheta(n)\frac{\frac{1}{n}}{\log^2 n} + \vartheta(x)\left(\frac{1}{\log x} - \frac{1}{\log(x+1)}\right),\end{aligned}\]
and thus, since
\[\vartheta(x) = O(x),\]
\Pg{85}we have
\[\begin{aligned} \pi(x) - \frac{\vartheta(x)}{\log x} &= O\sum\limits_{n=2}^{x}\frac{1}{\log^2 n} + O\left(x \cdot \frac{\log\left(1 + \frac{1}{x}\right)}{\log^2 x}\right) \\ &= O\left(\frac{1}{\log^2 2} + \int\limits_{2}^{[x]}\frac{du}{\log^2 u}\right) + O\left(x \cdot \frac{\frac{1}{x}}{\log^2 x}\right) \\ &= O(1) + O\int\limits_{2}^{x}\frac{du}{\log^2 u} \\ &= O(1) + O\int\limits_{2}^{\sqrt{x}}\frac{du}{\log^2 u} + O\int\limits_{\sqrt{x}}^{x}\frac{du}{\log^2 u} \\ &= O(1) + O\left(\frac{\sqrt{x}}{\log^2 2}\right) + O\left(\frac{x}{\log^2(\sqrt{x})}\right) \\ &= O\left(\frac{x}{\log^2 x}\right).\end{aligned}\]
Multiplying this by $\frac{\log x}{x}$ gives
\[\frac{\pi(x)\log x}{x} - \frac{\vartheta(x)}{x} = O\left(\frac{1}{\log x}\right).\]

\Sect{20}{§~20.\SourceMark{20}}{Consequences for the number of primes between $x$ and $(1 + \varepsilon)x$.}{§ 20. Consequences for the number of primes between x and (1 + ε)x.}

Let $x > 0$, $\varepsilon > 0$. Then the number of primes between $x$ (excl.) and $(1 + \varepsilon)x$ (incl.) is
\[\pi((1 + \varepsilon)x) - \pi(x).\]
By the result reached in \Go{\Here-s-19}{§~19},
\[\log 2 \leq \liminf_{x=\infty}\frac{\pi(x)\log x}{x} \leq \limsup_{x=\infty}\frac{\pi(x)\log x}{x} \leq 2\log 2,\]
given $\delta > 0$ we have for all $x \geq \xi = \xi(\delta)$
\[(\log 2 - \delta)\frac{x}{\log x} < \pi(x) < (2\log 2 + \delta)\frac{x}{\log x},\]
and consequently for $x \geq \xi$,
\[\pi((1 + \varepsilon)x) - \pi(x) > (\log 2 - \delta)\frac{(1 + \varepsilon)x}{\log(1 + \varepsilon) + \log x} - (2\log 2 + \delta)\frac{x}{\log x}.\]
\Pg{86}The quotient of the right-hand side by $\frac{x}{\log x}$ has for $x = \infty$ the limit
\[(\log 2 - \delta)(1 + \varepsilon) - (2\log 2 + \delta);\]
therefore for every $\delta > 0$ we have
\[\liminf_{x=\infty}\frac{\pi((1 + \varepsilon)x) - \pi(x)}{\frac{x}{\log x}} \geq (\log 2 - \delta)(1 + \varepsilon) - (2\log 2 + \delta),\]
and hence
\[\begin{aligned} \liminf_{x=\infty}\frac{\pi((1 + \varepsilon)x) - \pi(x)}{\frac{x}{\log x}} &\geq \log 2(1 + \varepsilon) - 2\log 2 \\ &= \log 2(\varepsilon - 1).\end{aligned}\]

So if $\varepsilon > 1$, the number of primes between $x$ and $(1 + \varepsilon)x$ grows to infinity with $x$.

$\log 2$ has dropped out of this result altogether. The essential point is evidently this: because we had found two bounds, with quotient 2, for the limits of indetermination of
\FA{20-1}\[\frac{\pi(x)}{\frac{x}{\log x}}, \tag{1}\]
the fact above,
\[\lim_{x=\infty}\left(\pi((1 + \varepsilon)x) - \pi(x)\right) = \infty,\]
is proved for $\varepsilon + 1 > 2$, that is, for all $\varepsilon > 1$. To a quotient $\varkappa$ of the bounds there correspond all $\varepsilon > \varkappa - 1$; indeed, from
\[A \leq \liminf_{x=\infty}\frac{\pi(x)\log x}{x} \leq \limsup_{x=\infty}\frac{\pi(x)\log x}{x}\Sic{8} \leq \varkappa A,\]
given $\delta > 0$, we have from a certain $x$ on
\[\begin{gathered} (A - \delta)\frac{x}{\log x} < \pi(x) < (\varkappa A + \delta)\frac{x}{\log x}, \\ \pi((1 + \varepsilon)x) - \pi(x) > (A - \delta)\frac{(1 + \varepsilon)x}{\log(1 + \varepsilon) + \log x} - (\varkappa A + \delta)\frac{x}{\log x}, \\ \liminf_{x=\infty}\frac{\pi((1 + \varepsilon)x) - \pi(x)}{\frac{x}{\log x}} \geq (A - \delta)(1 + \varepsilon) - (\varkappa A + \delta),\end{gathered}\]
and hence
\[\begin{aligned} \liminf_{x=\infty}\frac{\pi((1 + \varepsilon)x) - \pi(x)}{\frac{x}{\log x}} &\geq A(1 + \varepsilon) - \varkappa A \\ &= A(1 + \varepsilon - \varkappa),\end{aligned}\]
so that for $\varepsilon > \varkappa - 1$ this lower limit of indetermination is positive.

\Pg{87}The proof of Bertrand's postulate, mentioned in \Go{\Here-s-4}{§~4}, does, however, require the theorem just proved for all $\varepsilon > 1$ to hold at precisely $\varepsilon = 1$; that is, it requires, for the limits of indetermination of the quotient \FR{20-1}{(1)}, two bounds whose own quotient is $< 2$. In the next chapter I will derive bounds with quotient $\frac{6}{5}$ and so prove the theorem
\[\lim_{x = \infty} \bigl(\pi((1 + \varepsilon) x) - \pi(x)\bigr) = \infty\]
for all $\varepsilon > \frac{1}{5}$; I will do the calculations so that we also get a value of $x$, not too large, from which the estimates hold, and so Bertrand's postulate will be proved for all the required $x$.

\setcounter{footnote}{0}\PaperStart{6}{5. Tightening the bounds for the quotient π(x) : x/(log x).}
\PartTitle{Chapter Five.}{Tightening the bounds for the quotient $\pi(x) : \frac{x}{\log x}$.}

\Sect{21}{§~21.\SourceMark{21}}{Estimates for $U(x)$.}{§ 21. Estimates for U(x).}

In \Go{\Here-s-16}{§~16} it was established that for all (integral or nonintegral) $x \geq 1$ we have
\[T(x) \leq x \log x - x + 1 + \log x\]
and
\[T(x) \geq x \log x - x + 1 - \log x.\]
A fortiori, then, for all $x \geq 1$ we have
\FA{21-1}\[T(x) = x \log x - x + \Theta(\log x + 1), \tag{1}\]
where
\[\Theta = \Theta(x)\]
denotes a quantity that satisfies the relation
\[|\Theta| \leq 1.\]

Let us apply this estimate to the function
\[U(x) = T(x) - T\left(\frac{x}{2}\right) - T\left(\frac{x}{3}\right) - T\left(\frac{x}{5}\right) + T\left(\frac{x}{30}\right),\]
whose purpose will become clear later. By \FR{21-1}{(1)}, for all $x \geq 30$, since the five arguments $x, \frac{x}{2}, \frac{x}{3}, \frac{x}{5}, \frac{x}{30}$ are all $\geq 1$, we \Pg{88}have
\[\begin{aligned} U(x) = {} & x \log x - \frac{x}{2} \log \frac{x}{2} - \frac{x}{3} \log \frac{x}{3} - \frac{x}{5} \log \frac{x}{5} + \frac{x}{30} \log \frac{x}{30} \\ & - x + \frac{x}{2} + \frac{x}{3} + \frac{x}{5} - \frac{x}{30} \\ & + \Theta_1 \left(\log x + 1 + \log \frac{x}{2} + 1 + \log \frac{x}{3} + 1 + \log \frac{x}{5} + 1 + \log \frac{x}{30} + 1\right),\end{aligned}\]
where
\[|\Theta_1| \leq 1.\]
So, since
\[\begin{aligned} 1 - \tfrac{1}{2} - \tfrac{1}{3} - \tfrac{1}{5} + \tfrac{1}{30} &= \frac{30 - 15 - 10 - 6 + 1}{30} \\ &= 0,\end{aligned}\]
we have
\FA{21-2}\[\begin{aligned} U(x) &= x(\tfrac{1}{2} \log 2 + \tfrac{1}{3} \log 3 + \tfrac{1}{5} \log 5 - \tfrac{1}{30} \log 30) + 5\, \Theta_2 (\log x + 1) \\ &= ax + 5\, \Theta_2 (\log x + 1),\end{aligned} \tag{2}\]
where $a$ denotes the constant
\[\log \frac{2^{\frac{1}{2}}\, 3^{\frac{1}{3}}\, 5^{\frac{1}{5}}}{30^{\frac{1}{30}}} = 0.92129 \cdots\]
and
\[|\Theta_2| \leq 1.\]

By the way, for the asymptotic consequence
\[\lim_{x = \infty} \bigl(\pi((1 + \varepsilon)x) - \pi(x)\bigr) = \infty \qquad (\varepsilon > \tfrac{1}{5})\]
the value of $a$ will not matter at all, as we will see, and if this were my only aim here, the estimate
\[U(x) = ax + o(x)\]
would also suffice instead of \FR{21-2}{(2)}.

\FR{21-2}{(2)} was proved for all $x \geq 30$; I claim that it already holds for $x \geq 1$. On the way to \FR{21-2}{(2)} we used, for
\[y = x, \frac{x}{2}, \frac{x}{3}, \frac{x}{5}, \frac{x}{30},\]
the relation
\FA{21-3}\[|T(y) - (y \log y - y)| \leq \log y + 1, \tag{3}\]
but only to draw from it the consequence
\FA{21-4}\[|T(y) - (y \log y - y)| \leq \log x + 1. \tag{4}\]
But this estimate \FR{21-4}{(4)} remains valid (for the five values of $y$ just named) for $1 \leq x < 30$. For when $y \geq 1$ even \FR{21-3}{(3)} holds, and when $y < 1$ we have, \Pg{89}since
\[\begin{aligned} \frac{d}{dy}(y - y \log y) &= - \log y \\ &> 0,\end{aligned}\]
\[\begin{aligned} |T(y) - (y \log y - y)| &= y - y \log y \\ &< 1 - 1 \log 1 \\ &= 1 \\ &\leq \log x + 1.\end{aligned}\]

So the result of this section is: for all $x \geq 1$ we have
\[ax - 5(\log x + 1) \leq U(x) \leq ax + 5(\log x + 1).\]

\Sect{22}{§~22.\SourceMark{22}}{Proof of Bertrand's postulate.}{§ 22. Proof of Bertrand's postulate.}

By the fundamental identity of \Go{\Here-s-17}{§~17},
\[T(x) = \sum\limits_{n=1}^{\infty} \psi\left(\frac{x}{n}\right),\]
we have
\FA{22-1}\[\begin{aligned} U(x) &= T(x) - T\left(\frac{x}{2}\right) - T\left(\frac{x}{3}\right) - T\left(\frac{x}{5}\right) + T\left(\frac{x}{30}\right) \\ &= \sum\limits_{n=1}^{\infty} \psi\left(\frac{x}{n}\right) - \sum\limits_{n=1}^{\infty} \psi\left(\frac{x}{2n}\right) - \sum\limits_{n=1}^{\infty} \psi\left(\frac{x}{3n}\right) - \sum\limits_{n=1}^{\infty} \psi\left(\frac{x}{5n}\right) + \sum\limits_{n=1}^{\infty} \psi\left(\frac{x}{30n}\right) \\ &\left\{ \begin{aligned}{}&= \psi(x) - \psi\left(\frac{x}{6}\right) + \psi\left(\frac{x}{7}\right) - \psi\left(\frac{x}{10}\right) + \psi\left(\frac{x}{11}\right) - \psi\left(\frac{x}{12}\right) + \psi\left(\frac{x}{13}\right) - \psi\left(\frac{x}{15}\right) \\ &+ \psi\left(\frac{x}{17}\right) - \psi\left(\frac{x}{18}\right) + \psi\left(\frac{x}{19}\right) - \psi\left(\frac{x}{20}\right) + \psi\left(\frac{x}{23}\right) - \psi\left(\frac{x}{24}\right) + \psi\left(\frac{x}{29}\right) - \psi\left(\frac{x}{30}\right) + \cdots \end{aligned} \right. \\ &= \sum\limits_{n=1}^{\infty} c_n \psi\left(\frac{x}{n}\right),\end{aligned} \tag{1}\]
where $c_n$ repeats with period 30, that is, the term $\psi\left(\frac{x}{n}\right)$ has the following coefficient:
\par\medskip{\centering \begin{tabular}{l|l} & when $n$, divided by 30, leaves the remainder: \\ $c_n = 1$ & 1, 7, 11, 13, 17, 19, 23, 29; \\ $c_n = 0$ & 2, 3, 4, 5, 8, 9, 14, 16, 21, 22, 25, 26, 27, 28; \\ $c_n = -1$ & 6, 10, 12, 15, 18, 20, 24, 30. \end{tabular}\par}\medskip\noindent Indeed, the numbers $n$ relatively prime to 30 occur once (only in $T(x)$), those divisible by exactly one of the primes \Pg{90}2, 3, 5 occur $1 - 1 = 0$ times, those divisible by exactly two of them $1 - 2 = -1$ times $\Bigl($that is, once with the minus sign before $\psi\left(\frac{x}{n}\right)\Bigr)$, and those divisible by $2 \cdot 3 \cdot 5 = 30$ occur $2 - 3 = -1$ times.

Since in the series \FR{22-1}{(1)} the signs of the terms $\psi\left(\frac{x}{n}\right)$ alternate and the absolute value of each term is at most equal to that of the preceding one, we have
\FA{22-2}\[\psi(x) \geq U(x) \tag{2}\]
and
\FA{22-3}\[\psi(x) - \psi\left(\frac{x}{6}\right) \leq U(x). \tag{3}\]

By the final formula of the \Go{\Here-s-21}{preceding section}, \FR{22-2}{(2)} gives for all $x \geq 1$
\FA{22-4}\[\psi(x) \geq ax - 5(\log x + 1), \tag{4}\]
and \FR{22-3}{(3)} gives for all $x \geq 1$
\FA{22-5}\[\psi(x) - \psi\left(\frac{x}{6}\right) \leq ax + 5(\log x + 1). \tag{5}\]

From \FR{22-5}{(5)} we have, for $x \geq 1$ and integral $n \geq 0$ as long as $\frac{x}{6^n} \geq 1$,
\[\begin{aligned} \psi\left(\frac{x}{6^n}\right) - \psi\left(\frac{x}{6^{n+1}}\right) &\leq a \frac{x}{6^n} + 5\left(\log \frac{x}{6^n} + 1\right) \\ &\leq a \frac{x}{6^n} + 5(\log x + 1);\end{aligned}\]
so by summing over all these $n = 0, 1, \cdots, \left[\frac{\log x}{\log 6}\right]$ corresponding to a given $x \geq 1$, we get
\FA{22-6}\[\begin{aligned} \psi(x) &= \sum\limits_{n=0}^{\frac{\log x}{\log 6}} \left(\psi\left(\frac{x}{6^n}\right) - \psi\left(\frac{x}{6^{n+1}}\right)\right) \\ &\leq ax \sum\limits_{n=0}^{\frac{\log x}{\log 6}} \frac{1}{6^n} + 5\left(\left[\frac{\log x}{\log 6}\right] + 1\right)(\log x + 1) \\ &< ax \sum\limits_{n=0}^{\infty} \frac{1}{6^n} + 5\left(\frac{\log x}{\log 6} + 1\right)(\log x + 1) \\ &= \tfrac{6}{5} ax + \left(\frac{5}{\log 6} \log x + 5\right)(\log x + 1) \\ &< \tfrac{6}{5} ax + (3 \log x + 5)(\log x + 1).\end{aligned} \tag{6}\]

\Pg{91}With \FR{22-4}{(4)} and \FR{22-6}{(6)} we have shown, to begin with:
\[\begin{aligned} \limsup_{x=\infty} \frac{\pi(x)\log x}{x} &= \limsup_{x=\infty} \frac{\psi(x)}{x} \\ &\leq \frac{6}{5}a, \\ \liminf_{x=\infty} \frac{\pi(x)\log x}{x} &= \liminf_{x=\infty} \frac{\psi(x)}{x} \\ &\geq a;\end{aligned}\]
hence for all
\[\begin{aligned} \varepsilon &> \frac{6}{5} - 1 \\ &= \frac{1}{5}\end{aligned}\]
we have
\[\lim_{x=\infty} \left(\pi((1+\varepsilon)x) - \pi(x)\right) = \infty.\]

For the function $\vartheta(x)$ we have on the one hand
\[\begin{gathered} \psi(x) - 2\psi(\sqrt{x}) = \vartheta(x) - \vartheta(\sqrt{x}) + \vartheta(\sqrt[3]{x}) - \vartheta(\sqrt[4]{x}) + \cdots \\ \vartheta(x) \geq \psi(x) - 2\psi(\sqrt{x}),\end{gathered}\]
and on the other hand
\[\vartheta(x) \leq \psi(x).\]
Thus for all $x \geq 1$, \FR{22-4}{(4)} and \FR{22-6}{(6)} give
\[\begin{aligned} \vartheta(x) &> ax - 5(\log x + 1) - 2\left(\frac{6}{5}a\sqrt{x} + \left(\frac{3}{2}\log x + 5\right)\left(\frac{1}{2}\log x + 1\right)\right) \\ &= ax - \frac{12}{5}a\sqrt{x} - \frac{3}{2}\log^2 x - 13\log x - 15, \\ \vartheta(x) &< \frac{6}{5}ax + 3\log^2 x + 8\log x + 5.\end{aligned}\]

So for all $x \geq \frac{3}{2}$, since
\[\begin{aligned} 2x - 2 &\geq 1, \\ \log(2x-2) &< \log(2x) \\ &< \log x + 0.7,\end{aligned}\]
we have the estimate
\[\begin{aligned} \vartheta(2x-2) - \vartheta(x) &> a(2x-2) - \frac{12}{5}a\sqrt{2x-2} - \frac{3}{2}(\log x + 0.7)^2 \\ &\quad - 13(\log x + 0.7) - 15 - \frac{6}{5}ax - 3\log^2 x - 8\log x - 5 \\ &= \frac{4}{5}ax - \frac{12}{5}a\sqrt{2}\sqrt{x-1} - \frac{9}{2}\log^2 x - 23.1\log x - 29.835 - 2a \\ &> 0.8 \cdot 0.92x - \frac{12}{5} \cdot 0.93 \cdot \frac{3}{2}\sqrt{x} - \frac{9}{2}\log^2 x - 24\log x - 30 - 2 \\ &> 0.7x - 3.4\sqrt{x} - 4.5\log^2 x - 24\log x - 32.\end{aligned}\]
The right-hand side here is positive for $x \geq 800$; for in view of
\[\log 800 < 7\]
\Pg{92}the expression at $x = 800$ is
\[\begin{aligned}{}&> 0.7 \cdot 800 - 3.4 \cdot 29 - 4.5 \cdot 49 - 24 \cdot 7 - 32 \\ &= 560 - 98.6 - 220.5 - 168 - 32 \\ &> 0,\end{aligned}\]
and for $x \geq 800$ its derivative is
\[\begin{aligned} 0.7 - \frac{1.7}{\sqrt{x}} - \frac{9\log x}{x} - \frac{24}{x} &\geq 0.7 - \frac{1.7}{\sqrt{800}} - \frac{9\log 800}{800} - \frac{24}{800} \\ &> 0.7 - \frac{1.7}{28} - \frac{9 \cdot 7}{800} - \frac{24}{800} \\ &> 0.\end{aligned}\]
Thus for all $x \geq 800$ we have
\[\vartheta(2x-2) - \vartheta(x) > 0,\]
that is, there is at least one prime between $x$ (excl.) and $2x-2$ (incl.). One can check very quickly that this is also true for $3\frac{1}{2} \leq x < 800$. For when $3\frac{1}{2} \leq x < 5$ the prime 5 does the job, and the primes
\[5,\ 7,\ 11,\ 19,\ 31,\ 59,\ 113,\ 223,\ 443,\ 883\]
are such that each is less than twice its predecessor minus 2. So every interval $x < y \leq 2x-2$ with $x \geq 3\frac{1}{2}$ contains at least one prime, and this proves Bertrand's postulate.

Now $2x-2$ came in, after all, because of an incidental requirement of Bertrand's group-theoretic problem; if we put $2x$ in its place, the result already holds from $x = 1$ on:

{\itshape For all $x \geq 1$ there is at least one prime between $x$ (excl.) and $2x$ (incl.).\par}

For the sake of this elegant wording I have for once done a little numerical calculation in the last two sections, without the symbols $O$ and $o$.

\Sect{23}{§~23.\SourceMark{23}}{Tightening the bounds further.}{§ 23. Tightening the bounds further.}

It is not surprising that using longer expressions $U(x)$ of the same kind in place of
\[U(x) = T(x) - 2T\left(\frac{x}{2}\right)\]
from \Go{\Here-s-18}{§~18} or in place of
\[U(x) = T(x) - T\left(\frac{x}{2}\right) - T\left(\frac{x}{3}\right) - T\left(\frac{x}{5}\right) + T\left(\frac{x}{30}\right)\]
\Pg{93}from \Go{\Here-s-21}{§~21} can give still sharper estimates for the limits of indetermination of
\[\frac{\psi(x)}{x}.\]

An expression of this kind
\[\begin{aligned} U(x) &= a_1 T(x) + a_2 T\left(\frac{x}{2}\right) + a_3 T\left(\frac{x}{3}\right) + \cdots + a_m T\left(\frac{x}{m}\right) \\ &= \sum\limits_{d=1}^{m} a_d T\left(\frac{x}{d}\right)\end{aligned}\]
must in any case satisfy the condition
\[\frac{a_1}{1} + \frac{a_2}{2} + \frac{a_3}{3} + \cdots + \frac{a_m}{m} = 0\]
if it is to be $= O(x)$, as required. Now
\[\begin{aligned} U(x) &= \sum\limits_{d=1}^{m} a_d \sum\limits_{k=1}^{\infty} \psi\left(\frac{x}{kd}\right) \\ &= \sum\limits_{n=1}^{\infty} c_n \psi\left(\frac{x}{n}\right),\end{aligned}\]
where
\[c_n = \sum a_d\]
and $d$ in this sum runs through all the numbers $\leq m$ that divide $n$. It is not even necessary that, as in the two cases so far, the nonzero $c_n$ alternate between $+1$ and $-1$; the $c_n$ are periodic in any case, since for two terms
\[\psi\left(\frac{x}{n}\right), \quad \psi\left(\frac{x}{n'}\right)\]
for which $n' - n$ is divisible by $m!$ (or even just by the least common multiple of $1, 2, \cdots, m$), the set of divisors $d$ is the same for $n$ and for $n'$, so that
\[c_n = c_{n'}.\]

The simple example
\[\begin{aligned} U(x) &= T(x) - 3T\left(\frac{x}{3}\right) \\ &= \psi(x) + \psi\left(\frac{x}{2}\right) - 2\psi\left(\frac{x}{3}\right) + \psi\left(\frac{x}{4}\right) + \psi\left(\frac{x}{5}\right) - 2\psi\left(\frac{x}{6}\right) + \cdots\end{aligned}\]
already shows that the signs need not alternate to give bounds for
\[\frac{\psi(x)}{x}.\]
\Pg{94}Here we have
\[\begin{aligned} U(x) &= x\log x - x + o(x) - 3\left(\frac{x}{3}\log\frac{x}{3} - \frac{x}{3} + o(x)\right) \\ &= x\log 3 + o(x),\end{aligned}\]
so on the one hand we obviously have
\[\begin{aligned} \psi(x) - \psi\left(\frac{x}{3}\right) &\leq U(x) \\ &\sim x\log 3,\end{aligned}\]
hence
\[\begin{aligned} \psi(x) &\leq x\log 3 \sum\limits_{n=0}^{\infty} \frac{1}{3^n} + o(x) \\ &= \frac{3}{2}x\log 3 + o(x), \\ \limsup_{x=\infty} \frac{\psi(x)}{x} &\leq \frac{3}{2}\log 3,\end{aligned}\]
and on the other hand
\[\begin{aligned} \psi(x) + \psi\left(\frac{x}{2}\right) &\geq U(x) \\ &\sim x\log 3, \\ 2\psi(x) &\geq x\log 3 + o(x), \\ \liminf_{x=\infty} \frac{\psi(x)}{x} &\geq \frac{1}{2}\log 3.\end{aligned}\]

Of course this $U(x)$ --- used rather crudely for the lower bound at that --- tells us nothing we did not know before; it was only meant to make the essence of the method clear.

Besides, we do not need a new $U(x)$ at all to sharpen the bounds we got in \Go{\Here-s-22}{§~22} from
\[U(x) = T(x) - T\left(\frac{x}{2}\right) - T\left(\frac{x}{3}\right) - T\left(\frac{x}{5}\right) + T\left(\frac{x}{30}\right).\]
For I now go on from the relation we had then,
\[\begin{aligned}{}&\psi(x) - \psi\left(\frac{x}{6}\right) + \psi\left(\frac{x}{7}\right) - \psi\left(\frac{x}{10}\right) + \psi\left(\frac{x}{11}\right) - \psi\left(\frac{x}{12}\right) + \psi\left(\frac{x}{13}\right) - \psi\left(\frac{x}{15}\right) \\ &\quad + \psi\left(\frac{x}{17}\right) - \psi\left(\frac{x}{18}\right) + \psi\left(\frac{x}{19}\right) - \psi\left(\frac{x}{20}\right) + \psi\left(\frac{x}{23}\right) - \psi\left(\frac{x}{24}\right) + \psi\left(\frac{x}{29}\right) \\ &\quad - \psi\left(\frac{x}{30}\right) + \cdots = ax + o(x),\end{aligned}\]
as follows, for example:
\[\psi(x) - \psi\left(\frac{x}{6}\right) + \psi\left(\frac{x}{7}\right) - \psi\left(\frac{x}{10}\right) \leq ax + o(x);\]
\Pg{95}using
\[\begin{aligned} \psi(x) &\leq \tfrac{6}{5}ax + o(x), \\ \psi(x) &\geq ax + o(x),\end{aligned}\]
I get
\[\begin{aligned} \psi(x) - \psi\left(\frac{x}{6}\right) &\leq ax + o(x) - \psi\left(\frac{x}{7}\right) + \psi\left(\frac{x}{10}\right) \\ &\leq ax + o(x) - a\frac{x}{7} + \tfrac{6}{5}a\frac{x}{10} \\ &= \tfrac{171}{175}ax + o(x),\end{aligned}\]
hence
\[\begin{aligned} \psi(x) &\leq \tfrac{171}{175} \cdot \tfrac{6}{5}ax + o(x), \\ \limsup\limits_{x=\infty} \frac{\psi(x)}{x} &\leq \tfrac{171}{175} \cdot \tfrac{6}{5}a,\end{aligned}\]
which is better than $\frac{6}{5}a$.

I will not go any further here into the use of those sharper devices and those longer $U(x)$, since we cannot, after all, reach our goal of bringing the estimates for the two limits of indetermination arbitrarily close together by this elementary route.

\setcounter{footnote}{0}\PaperStart{7}{6. Proof that the limits of indetermination of π(x) : x/(log x) enclose the value 1.}
\PartTitle{Chapter Six.}{Proof that the limits of indetermination of $\pi(x) : \frac{x}{\log x}$ enclose the value 1.}

\Sect{24}{§~24.\SourceMark{24}}{Proof that the upper limit of indetermination is $\geq 1$.}{§ 24. Proof that the upper limit of indetermination is ≥1.}

In this chapter I will prove that the quotient
\[\frac{\pi(x)\log x}{x}\]
cannot in any event approach a limit other than 1; more precisely, that it cannot stay $\leq 1 - \delta$ from some point on, where $\delta$ is fixed and $> 0$, and similarly that for no $\delta > 0$ can it stay $\geq 1 + \delta$ from a certain point on.

In this section I will prove the former, in other words the following

\textbf{Theorem:}
\[\limsup\limits_{x=\infty} \frac{\pi(x)\log x}{x} \geq 1.\]

\Pg{96}\textbf{Proof:} By \Go{\Here-s-18}{§§~18} and \Go{\Here-s-19}{19}, I need only prove instead that
\[\limsup\limits_{x=\infty} \frac{\psi(x)}{x} \geq 1.\]
That is, we are to derive a contradiction from the assumptions
\[\begin{gathered} \delta > 0, \\ \psi(x) \leq (1 - \delta)x\end{gathered}\]
for all $x \geq \xi$; we may assume $\xi$ to be $\geq 1$.

We start from
\[T(x) = \sum\limits_{n=1}^{x} \psi\left(\frac{x}{n}\right).\]
For all $x \geq \xi$, in the decomposition
\[T(x) = \sum\limits_{n=1}^{\frac{x}{\xi}} \psi\left(\frac{x}{n}\right) + \sum\limits_{n=\frac{x}{\xi}+1}^{x} \psi\left(\frac{x}{n}\right)\]
we have
\[\begin{aligned} \frac{x}{n} &\geq \frac{x}{\left[\frac{x}{\xi}\right]} \\ &\geq \frac{x}{\frac{x}{\xi}} \\ &= \xi\end{aligned}\]
in the first sum and
\[\begin{aligned} \frac{x}{n} &\leq \frac{x}{\left[\frac{x}{\xi}\right] + 1} \\ &< \frac{x}{\frac{x}{\xi}} \\ &= \xi\end{aligned}\]
in the second, and so
\[\begin{aligned} T(x) &\leq \sum\limits_{n=1}^{\frac{x}{\xi}} (1 - \delta)\frac{x}{n} + \sum\limits_{n=\frac{x}{\xi}+1}^{x} \psi(\xi) \\ &\leq (1 - \delta)x \sum\limits_{n=1}^{\frac{x}{\xi}} \frac{1}{n} + \psi(\xi) \sum\limits_{n=1}^{x} 1\end{aligned}\]
\Pg{97}\[\begin{aligned}{}&\leq (1 - \delta)x \sum\limits_{n=1}^{x} \frac{1}{n} + x\psi(\xi) \\ &\leq (1 - \delta)x \left(1 + \int\limits_{1}^{x} \frac{du}{u}\right) + O(x) \\ &= (1 - \delta)x(1 + \log x) + O(x) \\ &\sim (1 - \delta)x \log x, \\ \limsup\limits_{x=\infty} \frac{T(x)}{x \log x} &\leq 1 - \delta \\ &< 1,\end{aligned}\]
which contradicts the relation
\[T(x) \sim x \log x\]
proved in \Go{\Here-s-16}{§~16}.

\Sect{25}{§~25.\SourceMark{25}}{Proof that the lower limit of indetermination is $\leq 1$.}{§ 25. Proof that the lower limit of indetermination is ≤1.}

\textbf{Theorem:} {\itshape We have
\[\liminf\limits_{x=\infty} \frac{\pi(x)\log x}{x} \leq 1.\]
\par}

\textbf{Proof:} Let
\[\delta > 0,\]
and suppose that for all $x \geq \xi$, where $\xi \geq 1$, we have
\[\psi(x) \geq (1 + \delta)x;\]
if we derive a contradiction from this, the theorem is proved.

Here we get, for all $x \geq \xi$,
\[\begin{aligned} T(x) &= \sum\limits_{n=1}^{\frac{x}{\xi}} \psi\left(\frac{x}{n}\right) + \sum\limits_{n=\frac{x}{\xi}+1}^{x} \psi\left(\frac{x}{n}\right) \\ &\geq \sum\limits_{n=1}^{\frac{x}{\xi}} \psi\left(\frac{x}{n}\right) \\ &\geq (1 + \delta)x \sum\limits_{n=1}^{\frac{x}{\xi}} \frac{1}{n}\end{aligned}\]
\Pg{98}\[\begin{aligned}{}&\geq (1 + \delta)x \int\limits_{1}^{\left[\frac{x}{\xi}\right]+1} \frac{du}{u} \\ &> (1 + \delta)x \int\limits_{1}^{\frac{x}{\xi}} \frac{du}{u} \\ &= (1 + \delta)x \log \frac{x}{\xi} \\ &\sim (1 + \delta)x \log x, \\ \liminf\limits_{x=\infty} \frac{T(x)}{x \log x} &\geq 1 + \delta \\ &> 1,\end{aligned}\]
contrary to
\[T(x) \sim x \log x.\]

\setcounter{footnote}{0}\PaperStart{8}{7. On some sums that depend on the primes.}
\PartTitle{Chapter Seven.}{On some sums that depend on the primes.}

\Sect{26}{§~26.\SourceMark{26}}{On the sum $\sum\limits_{p \leq x} \frac{\log p}{p}$.}{§ 26. On the sum Σ log p/p.}

From the identity (cf. \Go{\Here-s-17}{§~17}, \FR{17-4}{(4)})
\[T(x) = \sum\limits_{p \leq x} \log p \left(\left[\frac{x}{p}\right] + \left[\frac{x}{p^2}\right] + \cdots\right),\]
since
\[\begin{aligned} \sum\limits_{p \leq x} \log p \left(\left[\frac{x}{p^2}\right] + \left[\frac{x}{p^3}\right] + \cdots\right) &\leq \sum\limits_{p \leq x} \log p \left(\frac{x}{p^2} + \frac{x}{p^3} + \cdots \text{ ad inf.}\right) \\ &= x \sum\limits_{p \leq x} \frac{\log p}{p(p - 1)}\end{aligned}\]
and the infinite series
\[\sum\limits_{p} \frac{\log p}{p(p - 1)}\]
\Pg{99}converges as a subseries of the series
\[\sum\limits_{n=2}^{\infty}\frac{\log n}{n(n-1)}=\sum\limits_{n=2}^{\infty}O\left(\frac{\log n}{n^2}\right),\]
we get
\[T(x)=\sum\limits_{p\leq x}\log p\left[\frac{x}{p}\right]+O(x).\]
Combined with the first of the following two relations, this gives the second:
\[\begin{aligned}T(x)&=x\log x+O(x)\\ \sum\limits_{p\leq x}\log p\left[\frac{x}{p}\right]&=x\log x+O(x).\end{aligned}\]

Dropping the square brackets on the left gives an error
\[\begin{aligned}\leq\sum\limits_{p\leq x}\log p\cdot 1&=\vartheta(x)\\&=O(x);\end{aligned}\]
therefore
\[\begin{aligned}\sum\limits_{p\leq x}\log p\,\frac{x}{p}+O(x)&=x\log x+O(x),\\ x\sum\limits_{p\leq x}\frac{\log p}{p}&=x\log x+O(x),\\ \sum\limits_{p\leq x}\frac{\log p}{p}&=\log x+O(1).\end{aligned}\]

\Sect{27}{§~27.\SourceMark{27}}{Lemma.}{§ 27. Lemma.}

\textbf{Theorem}\footnote{Of course another number could stand in it in place of 2.}: {\itshape Let $f(u)$ be a function that is positive and never increasing for $u\geq 2$ and has limit $0$ for $u=\infty$; then
\[\lim\limits_{x=\infty}\left(\sum\limits_{n=2}^{x}f(n)-\int\limits_{2}^{x}f(u)\,du\right)=A\]
exists, and more precisely we have
\[\sum\limits_{n=2}^{x}f(n)-\int\limits_{2}^{x}f(u)\,du=A+O(f(x)).\]
\par}

\Pg{100}\textbf{Proof:} For $x\geq 2$ we have
\[\begin{aligned}\sum\limits_{n=2}^{x}f(n)-\int\limits_{2}^{x}f(u)\,du&=\sum\limits_{n=2}^{x}\left(f(n)-\int\limits_{n}^{n+1}f(u)\,du\right)+\int\limits_{x}^{[x]+1}f(u)\,du\\&=\sum\limits_{n=2}^{x}\int\limits_{n}^{n+1}(f(n)-f(u))\,du+O(f(x));\end{aligned}\]
since
\[0\leq\int\limits_{n}^{n+1}(f(n)-f(u))\,du\leq f(n)-f(n+1),\]
the series
\[\sum\limits_{n=2}^{\infty}\int\limits_{n}^{n+1}(f(n)-f(u))\,du=A\]
converges with the \Example{124}estimate of the remainder
\[\begin{aligned}\sum\limits_{n=2}^{x}\int\limits_{n}^{n+1}(f(n)-f(u))\,du&=A+O\sum\limits_{n=x+1}^{\infty}(f(n)-f(n+1))\\&=A+O(f([x]+1))\\&=A+O(f(x)),\end{aligned}\]
and this proves the theorem.

Thus, in particular, for
\[f(u)=\frac{1}{u\log u}\]
we have
\[\begin{aligned}\sum\limits_{n=2}^{x}\frac{1}{n\log n}&=\int\limits_{2}^{x}\frac{du}{u\log u}+A+O\left(\frac{1}{x\log x}\right)\\&=\log\log x+A_0+O\left(\frac{1}{x\log x}\right).\end{aligned}\]

\Sect{28}{§~28.\SourceMark{28}}{On the sum $\sum\limits_{p\leq x}\frac{1}{p}$.}{§ 28. On the sum Σ 1/p.}

If we set
\[\begin{aligned}\sum\limits_{p\leq x}\frac{\log p}{p}&=R(x)\\&=\log x+r(x),\end{aligned}\]
where by \Go{\Here-s-26}{§~26} we have
\[r(x)=O(1)\]
\Pg{101}and in particular
\[r(1)=0,\]
then for $x\geq 2$ we get
\FA{28-1}\[\begin{aligned}\sum\limits_{p\leq x}\frac{1}{p}&=\sum\limits_{p\leq x}\frac{\log p}{p}\,\frac{1}{\log p}\\&=\sum\limits_{n=2}^{x}\frac{R(n)-R(n-1)}{\log n}\\&=\sum\limits_{n=2}^{x}\frac{\log n-\log(n-1)}{\log n}+\sum\limits_{n=2}^{x}\frac{r(n)-r(n-1)}{\log n}\\&=-\sum\limits_{n=2}^{x}\frac{\log\left(1-\frac{1}{n}\right)}{\log n}+\sum\limits_{n=2}^{x}r(n)\left(\frac{1}{\log n}-\frac{1}{\log(n+1)}\right)+\frac{r([x])}{\log([x]+1)}\\&=\sum\limits_{n=2}^{x}\frac{\frac{1}{n}}{\log n}+\sum\limits_{n=2}^{x}\frac{-\log\left(1-\frac{1}{n}\right)-\frac{1}{n}}{\log n}+\sum\limits_{n=2}^{x}\frac{r(n)\log\left(1+\frac{1}{n}\right)}{\log n\log(n+1)}+O\left(\frac{1}{\log x}\right).\end{aligned}\tag{1}\]

By the expansion
\[\begin{aligned}-\log\left(1-\frac{1}{n}\right)-\frac{1}{n}&=\frac{1}{2n^2}+\frac{1}{3n^3}+\cdots\\&\leq\frac{1}{n^2}+\frac{1}{n^3}+\cdots\\&=\frac{1}{n(n-1)}\\&=O\left(\frac{1}{n^2}\right),\end{aligned}\]
valid for $n\geq 2$, the series
\[\sum\limits_{n=2}^{\infty}\frac{-\log\left(1-\frac{1}{n}\right)-\frac{1}{n}}{\log n}=A_1\]
converges with the estimate of the remainder
\[\begin{aligned}\sum\limits_{n=2}^{x}\frac{-\log\left(1-\frac{1}{n}\right)-\frac{1}{n}}{\log n}&=A_1+O\sum\limits_{n=x+1}^{\infty}\frac{1}{n^2\log n}\\&=A_1+O\left(\frac{1}{x^2\log x}\right)+O\int\limits_{x}^{\infty}\frac{du}{u^2\log u}\end{aligned}\]
\Pg{102}\[\begin{aligned}{}&=A_1+O\left(\frac{1}{x^2\log x}\right)+O\left(\frac{1}{\log x}\int\limits_{x}^{\infty}\frac{du}{u^2}\right)\\&=A_1+O\left(\frac{1}{x\log x}\right);\end{aligned}\]
similarly, the estimate in the first line of
\[\begin{aligned}\frac{r(n)\log\left(1+\frac{1}{n}\right)}{\log n\log(n+1)}&=O\left(\frac{1}{n\log^2 n}\right)\\ \sum\limits_{n=2}^{\infty}\frac{r(n)\log\left(1+\frac{1}{n}\right)}{\log n\log(n+1)}&=A_2\end{aligned}\]
shows that the series in the second line converges, and we have
\[\begin{aligned}\sum\limits_{n=2}^{x}\frac{r(n)\log\left(1+\frac{1}{n}\right)}{\log n\log(n+1)}&=A_2+O\sum\limits_{n=x+1}^{\infty}\frac{1}{n\log^2 n}\\&=A_2+O\left(\frac{1}{x\log^2 x}\right)+O\int\limits_{x}^{\infty}\frac{du}{u\log^2 u}\\&=A_2+O\left(\frac{1}{\log x}\right).\end{aligned}\]

Thus \FR{28-1}{(1)} gives
\[\sum\limits_{p\leq x}\frac{1}{p}=\sum\limits_{n=2}^{x}\frac{1}{n\log n}+A_1+A_2+O\left(\frac{1}{\log x}\right);\]
by the final formula of the \Go{\Here-s-27}{preceding section} we therefore have
\[\begin{aligned}\sum\limits_{p\leq x}\frac{1}{p}&=\log\log x+A_0+A_1+A_2+O\left(\frac{1}{\log x}\right)\\&=\log\log x+B+O\left(\frac{1}{\log x}\right).\end{aligned}\]

\OpenPart{part-2}{\Pg{103}Part Two.}{Application of Dirichlet series with real variables.}{Part Two. Application of Dirichlet series with real variables}

\setcounter{footnote}{0}\PaperStart{9}{8. Fundamental properties of Dirichlet series.}
\PartTitle{Chapter Eight.}{Fundamental properties of Dirichlet series.}

\Sect{29}{§~29.\SourceMark{29}}{Definition and \Example{77}domain of convergence.}{§ 29. Definition and domain of convergence.}

\textbf{Definition:} {\itshape A Dirichlet series is an infinite series of the form
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s},\]
where the $a_n$ are constant real coefficients and $s$ is a real variable.\par}

Such a series may converge everywhere, as for example
\[\sum\limits_{n=1}^{\infty} \frac{\frac{1}{n!}}{n^s};\]
indeed, for every $s$ we have
\[\begin{aligned} \lim_{n=\infty} \frac{\frac{1}{(n+1)!}}{(n+1)^s} : \frac{\frac{1}{n!}}{n^s} &= \lim_{n=\infty} \frac{1}{n+1} \frac{n^s}{(n+1)^s} \\ &= 0.\end{aligned}\]
It may also converge nowhere, as for example
\[\sum\limits_{n=1}^{\infty} \frac{n!}{n^s},\]
\Pg{104}since
\[\begin{aligned} \lim_{n=\infty} \frac{n!}{n^s} : \frac{(n+1)!}{(n+1)^s} &= \lim_{n=\infty} \frac{1}{n+1} \frac{(n+1)^s}{n^s} \\ &= 0.\end{aligned}\]

Apart from these two extreme cases, the \Example{76}region of convergence has the form described by the following theorem:

\textbf{Theorem:} {\itshape If $f(s)$ converges neither everywhere nor nowhere, there is a number $\alpha$ such that the series diverges for $s < \alpha$ and converges for $s > \alpha$.\par}

\textbf{Proof:} If $f(s)$ converges for some $s = s_0$, or even just oscillates between finite bounds, we can first show that it converges for every greater $s$, that is, for $s = s_0 + \varepsilon$, $\varepsilon > 0$. Indeed, if we set
\[\sum\limits_{n=1}^{x} \frac{a_n}{n^{s_0}} = S(x),\]
then
\[S(x) = O(1),\]
that is, for all $x$,
\[|S(x)| < A,\]
and consequently for integers $v, w$ $(w \geq v \geq 1)$ we have
\[\begin{aligned} \sum\limits_{n=v}^{w} \frac{a_n}{n^{s_0+\varepsilon}} &= \sum\limits_{n=v}^{w} \frac{S(n) - S(n-1)}{n^{\varepsilon}} \\ &= \sum\limits_{n=v}^{w} S(n) \left( \frac{1}{n^{\varepsilon}} - \frac{1}{(n+1)^{\varepsilon}} \right) - \frac{S(v-1)}{v^{\varepsilon}} + \frac{S(w)}{(w+1)^{\varepsilon}}, \\ \left| \sum\limits_{n=v}^{w} \frac{a_n}{n^{s_0+\varepsilon}} \right| &< A \sum\limits_{n=v}^{w} \left( \frac{1}{n^{\varepsilon}} - \frac{1}{(n+1)^{\varepsilon}} \right) + \frac{A}{v^{\varepsilon}} + \frac{A}{(w+1)^{\varepsilon}} \\ &= \frac{2A}{v^{\varepsilon}};\end{aligned}\]
hence, given $\delta > 0$, for $w \geq v \geq \xi = \xi(\delta)$ we have
\[\left| \sum\limits_{n=v}^{w} \frac{a_n}{n^{s_0+\varepsilon}} \right| < \delta,\]
which proves that $f(s_0 + \varepsilon)$ converges.

\Pg{105}I now divide all real numbers into two classes:

I. those for which $f(s)$ diverges,

II. those for which $f(s)$ converges.

By what we have just proved, every number in the first class is less than every number in the second; by hypothesis there are numbers in both classes. The \Example{129}cut therefore determines a number $\alpha$ such that $f(s)$ diverges for $s < \alpha$ and converges for $s > \alpha$, and this proves the theorem.

At $s = \alpha$ itself there may be either divergence or convergence, as the following two examples show:

1. As is well known, the series
\FA{29-1}\[\sum\limits_{n=1}^{\infty} \frac{1}{n^s} \tag{1}\]
diverges for $s \leq 1$ and converges for $s > 1$. The former (the case $s \leq 1$) follows most quickly from the estimate for integers $w \geq 1$,
\[\begin{aligned} \sum\limits_{n=1}^{w} \frac{1}{n^s} &\geq \sum\limits_{n=1}^{w} \frac{1}{n} \\ &> \int\limits_{1}^{w} \frac{du}{u} \\ &= \log w;\end{aligned}\]
the latter (the case $s > 1$) follows from the calculation for integers $w \geq 1$,
\[\begin{aligned} \sum\limits_{n=1}^{w} \frac{1}{n^s} &\leq 1 + \int\limits_{1}^{w} \frac{du}{u^s} \\ &= 1 + \frac{1}{s-1} \left( 1 - \frac{1}{w^{s-1}} \right) \\ &< 1 + \frac{1}{s-1}.\end{aligned}\]

The sum \FR{29-1}{(1)} is denoted by $\zeta(s)$ and is therefore --- for now --- a function (the zeta function) of the real argument $s > 1$.

2. The series
\[\sum\limits_{n=2}^{\infty} \frac{\frac{1}{\log^2 n}}{n^s} = \sum\limits_{n=2}^{\infty} \frac{1}{n^s \log^2 n}\]
\Pg{106}diverges for $s < 1$, since in that case (with $w$ an integer and $\geq 2$) we have
\[\begin{aligned} \sum\limits_{n=2}^{w} \frac{1}{n^s \log^2 n} &> \int\limits_{2}^{w} \frac{du}{u^s \log^2 u} \\ &\geq \frac{1}{\log^2 w} \int\limits_{2}^{w} \frac{du}{u^s} \\ &= \frac{1}{\log^2 w} \frac{1}{1-s} (w^{1-s} - 2^{1-s});\end{aligned}\]
it converges for $s \geq 1$, since in that case (with $w$ an integer and $\geq 2$) we have
\[\begin{aligned} \sum\limits_{n=2}^{w} \frac{1}{n^s \log^2 n} &\leq \sum\limits_{n=2}^{w} \frac{1}{n \log^2 n} \\ &\leq \frac{1}{2 \log^2 2} + \int\limits_{2}^{w} \frac{du}{u \log^2 u} \\ &= \frac{1}{2 \log^2 2} + \left( \frac{1}{\log 2} - \frac{1}{\log w} \right) \\ &< \frac{1}{2 \log^2 2} + \frac{1}{\log 2}.\end{aligned}\]

In general, let $\alpha$ be called the point of convergence of the Dirichlet series; we include the two extreme cases $\alpha = -\infty$ (convergence for all $s$) and $\alpha = +\infty$ (convergence for no $s$).

\Sect{30}{§~30.\SourceMark{30}}{\Example{52}Uniform convergence, continuity, and \Example{25}differentiability of Dirichlet series.}{§ 30. Uniform convergence, continuity, and differentiability of Dirichlet series.}

\textbf{Theorem:} {\itshape If a Dirichlet series
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
converges for $s = s_0$, then it is uniformly convergent for all $s > s_0$, that is, for all $s \geq s_0$.\par}

\textbf{Proof:} If we set
\[R(x) = \sum\limits_{n=x}^{\infty} \frac{a_n}{n^{s_0}},\]
\Pg{107}then for $\varepsilon > 0$ and integers $v \geq 2$ we have
\[\begin{aligned} \sum\limits_{n=v}^{\infty} \frac{a_n}{n^{s_0+\varepsilon}} &= \sum\limits_{n=v}^{\infty} \frac{R(n) - R(n+1)}{n^{\varepsilon}} \\ &= \sum\limits_{n=v}^{\infty} R(n) \left( \frac{1}{n^{\varepsilon}} - \frac{1}{(n-1)^{\varepsilon}} \right) + \frac{R(v)}{(v-1)^{\varepsilon}}.\end{aligned}\]
Given $\delta > 0$, for all $n \geq \xi = \xi(\delta)$, where we choose $\xi \geq 2$, we have
\[|R(n)| < \delta,\]
so for all integers $v \geq \xi$ we have
\[\begin{aligned} \left| \sum\limits_{n=v}^{\infty} \frac{a_n}{n^{s_0+\varepsilon}} \right| &< \delta \sum\limits_{n=v}^{\infty} \left( \frac{1}{(n-1)^{\varepsilon}} - \frac{1}{n^{\varepsilon}} \right) + \frac{\delta}{(v-1)^{\varepsilon}} \\ &= \frac{2\delta}{(v-1)^{\varepsilon}} \\ &\leq 2\delta,\end{aligned}\]
and this proves the theorem.

It follows that a Dirichlet series convergent for $s_0$ is \Example{132}continuous for all $s > s_0$ and continuous from the right at $s = s_0$. That is, a Dirichlet series is continuous \Example{64}in the interior of the region of convergence and, if it converges at the point of convergence, continuous from the right there too.

Behind the main step in the proof of the fundamental theorem in \Go{\Here-s-29}{§~29} lies the following general theorem on series, which it makes sense to prove separately now so that we need not repeat the same argument every time:

\textbf{Theorem:} {\itshape If the series with real terms
\[\sum\limits_{n=1}^{\infty} b_n\]
converges or even just oscillates between finite bounds, and if the sequence $c_n$ is positive and never increasing from a certain point $N$ on and tends to zero, so that
\[\begin{gathered} c_N \geq c_{N+1} \geq \cdots > 0, \\ \lim\limits_{n=\infty} c_n = 0,\end{gathered}\]
then the series
\[\sum\limits_{n=1}^{\infty} b_n c_n\]
converges.\par}

\Pg{108}\textbf{Proof:} If we set
\[\sum\limits_{n=1}^{x} b_n = B_x,\]
so that for all $x$ we have
\[|B_x| < B,\]
then for $w \geq v \geq N$ ($v$, $w$ integers) we have
\[\begin{aligned} \sum\limits_{n=v}^{w} b_n c_n &= \sum\limits_{n=v}^{w} (B_n - B_{n-1}) c_n \\ &= \sum\limits_{n=v}^{w} B_n (c_n - c_{n+1}) - B_{v-1} c_v + B_w c_{w+1}, \\ \left| \sum\limits_{n=v}^{w} b_n c_n \right| &< B \sum\limits_{n=v}^{w} (c_n - c_{n+1}) + B c_v + B c_{w+1} \\ &= 2 B c_v.\end{aligned}\]
Since
\[\lim\limits_{v=\infty} c_v = 0,\]
this proves the theorem.

This leads readily to the following

\textbf{Theorem:} {\itshape If
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
converges for $s_0$, then
\[\sum\limits_{n=1}^{\infty} \frac{a_n \log n}{n^s}\]
converges for $s > s_0$.\par}

\textbf{Proof:} We have
\[\frac{a_n \log n}{n^s} = \frac{a_n}{n^{s_0}} \frac{\log n}{n^{s-s_0}}.\]
If we put
\[\begin{aligned} b_n &= \frac{a_n}{n^{s_0}}, \\ c_n &= \frac{\log n}{n^{s-s_0}}\end{aligned}\]
here, the hypotheses of the preceding theorem hold for $s > s_0$; for on the one hand
\[\lim\limits_{n=\infty} c_n = 0,\]
\Pg{109}and on the other hand $c_n$ keeps decreasing from a certain point on, since
\[\frac{d}{du} \frac{\log u}{u^{s-s_0}} = \frac{1}{u^{s-s_0+1}} - \frac{\log u \cdot (s-s_0)}{u^{s-s_0+1}}\]
is negative for
\[u > e^{\frac{1}{s-s_0}}.\]

\textbf{Theorem:} {\itshape If
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
has point of convergence $\alpha$, where $\alpha$ is finite or $\alpha = -\infty$, then $f(s)$ is differentiable for $s > \alpha$, and there we have
\[f'(s) = - \sum\limits_{n=1}^{\infty} \frac{a_n \log n}{n^s}.\]
\par}

\textbf{Proof:} The series
\[\sum\limits_{n=1}^{\infty} \frac{a_n \log n}{n^s},\]
whose general term is the derivative of the general term of $-f(s)$, is convergent by the preceding theorem for $s > s_0$, where $s_0$ is any number $> \alpha$, that is, for all $s > \alpha$. As a Dirichlet series it is uniformly convergent for all $s \geq \gamma$ when $\gamma > \alpha$ is fixed. Hence $f(s)$ is differentiable for all $s > \alpha$, and there we have
\[f'(s) = - \sum\limits_{n=1}^{\infty} \frac{a_n \log n}{n^s}.\]

By applying this theorem repeatedly, we find that for $s > \alpha$ the function $f(s)$ is differentiable arbitrarily often and that
\[f^{(\nu)}(s) = (-1)^{\nu} \sum\limits_{n=1}^{\infty} \frac{a_n \log^{\nu} n}{n^s} \qquad (\nu = 1, 2, \ldots).\]

\textbf{Example:} The series
\[\begin{aligned} f(s) &= 1 - \frac{1}{2^s} + \frac{1}{3^s} - \frac{1}{4^s} + \cdots \\ &= \sum\limits_{n=1}^{\infty} \frac{(-1)^{n+1}}{n^s}\end{aligned}\]
\Pg{110}converges for $s > 0$, since the terms alternate in sign and decrease monotonically to zero in absolute value; so $f^{(\nu)}(s)(\nu = 1, 2, \cdots)$ exists for $s > 0$, is continuous, and can be represented by the series
\[f^{(\nu)}(s) = (-1)^{\nu} \sum\limits_{n=1}^{\infty} \frac{(-1)^{n+1} \log^{\nu} n}{n^s}.\]

In particular, then, as $s$ decreases to 1,
\[\lim\limits_{s=1} f^{(\nu)}(s)\]
exists. Now for $s > 1$ absolute convergence gives
\[\begin{aligned} \left(1 - \frac{2}{2^s}\right) \zeta(s) &= \left(1 - \frac{2}{2^s}\right) \left(1 + \frac{1}{2^s} + \frac{1}{3^s} + \frac{1}{4^s} + \cdots \right) \\ &\begin{array}{llllllll} = & 1 & + \frac{1}{2^s} & + \frac{1}{3^s} & + \frac{1}{4^s} & + \frac{1}{5^s} & + \frac{1}{6^s} & + \cdots \\ & & - \frac{2}{2^s} & & - \frac{2}{4^s} & & - \frac{2}{6^s} & - \cdots \\ = & 1 & - \frac{1}{2^s} & + \frac{1}{3^s} & - \frac{1}{4^s} & + \frac{1}{5^s} & - \frac{1}{6^s} & + \cdots \end{array} \\ &= f(s).\end{aligned}\]
So for every $\nu = 1, 2, \cdots$, as $s$ decreases to 1,
\[\lim\limits_{s=1} \frac{d^{\nu} \left\{ \left(1 - \frac{2}{2^s}\right) \zeta(s) \right\}}{ds^{\nu}}\]
exists, which I will use shortly.

I will put this in another form now. The function
\[\begin{aligned} g(s) &= \frac{1 - \frac{2}{2^s}}{s-1} \\ &= \frac{1 - 2^{1-s}}{s-1}\end{aligned}\]
is defined for all $s \gtrless 1$, is $\neq 0$, continuous, and differentiable arbitrarily often. For all these $s \gtrless 1$ we have
\[\begin{aligned} g(s) &= \frac{1 - e^{-(s-1)\log 2}}{s-1} \\ &= \log 2 - \frac{\log^2 2}{2!} (s-1) + \cdots.\end{aligned}\]
If we define
\[g(1) = \log 2,\]
\Pg{111}then $g(s)$ is defined for all real $s$, is $\neq 0$, continuous, and differentiable arbitrarily often. Thus the function
\[h(s) = \frac{f(s)}{g(s)},\]
which for $s > 1$ has the value
\[(s - 1)\zeta(s),\]
is also defined, continuous, and differentiable arbitrarily often for $s > 0$.

\Sect{31}{§~31.\SourceMark{31}}{On the relations between the values of a Dirichlet series and the \Example{135}summatory function of its coefficients.}{§ 31. On the relations between the values of a Dirichlet series and the summatory function of its coefficients.}

Along with a Dirichlet series
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s},\]
we always consider the sum
\[S(x) = \sum\limits_{n=1}^{x} a_n,\]
which for all $x \geq 1$ is the sum of the first $[x]$ coefficients of the series.

Here we have, first of all, the following

\textbf{Theorem:} {\itshape If
\FA{31-1}\[\lim\limits_{x=\infty} \frac{S(x)}{x} = A, \tag{1}\]
then
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
converges for $s > 1$, and as $s$ decreases to $1$ we have
\FA{31-2}\[\lim\limits_{s=1} (s - 1) f(s) = A. \tag{2}\]
\par}

Thus we are to deduce the existence of the limit \FR{31-2}{(2)} from that of the limit \FR{31-1}{(1)}, and to establish, in addition, that the two are equal. Of course it makes no difference whether we state \FR{31-1}{(1)} for integral $x$ or for $x$ increasing continuously to infinity.

\Pg{112}\textbf{Proof:} 1. We first consider the special case
\[\begin{gathered} a_n = 1, \\ f(s) = \zeta(s),\end{gathered}\]
in which the hypothesis \FR{31-1}{(1)} is obviously satisfied with
\[A = 1\]
and $f(s)$ converges for $s > 1$. For $s > 1$ we get
\[\begin{gathered} \begin{aligned} \frac{1}{s-1} &= \int\limits_{1}^{\infty} \frac{du}{u^s} \\ &< \sum\limits_{n=1}^{\infty} \frac{1}{n^s} \\ &= \zeta(s) \\ &< 1 + \int\limits_{1}^{\infty} \frac{du}{u^s} \\ &= 1 + \frac{1}{s-1} \\ &= \frac{s}{s-1}, \end{aligned} \\ 1 < (s - 1)\zeta(s) < s,\end{gathered}\]
which establishes the assertion
\[\lim\limits_{s=1} (s - 1)\zeta(s) = 1.\]

2. In the general case we start from
\[\begin{aligned} \sum\limits_{n=v}^{w} \frac{a_n}{n^s} &= \sum\limits_{n=v}^{w} \frac{S(n) - S(n-1)}{n^s} \\ &= \sum\limits_{n=v}^{w} S(n) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) - \frac{S(v-1)}{v^s} + \frac{S(w)}{(w+1)^s}\end{aligned}\]
for integers $v$, $w$ $(1 \leq v \leq w)$. By \FR{31-1}{(1)} we have
\[|S(n)| < Bn\]
for all \Pg{113}$n$, so we get
\[\begin{aligned} \left| \sum\limits_{n=v}^{w} \frac{a_n}{n^s} \right| &< B \sum\limits_{n=v}^{w} n \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) + \frac{B \cdot (v-1)}{v^s} + \frac{Bw}{(w+1)^s} \\ &= B \sum\limits_{n=v}^{w} \frac{1}{n^s} (n - (n-1)) + \frac{2B \cdot (v-1)}{v^s} \\ &< B \sum\limits_{n=v}^{w} \frac{1}{n^s} + \frac{2B}{v^{s-1}};\end{aligned}\]
since
\[\zeta(s) = \sum\limits_{n=1}^{\infty} \frac{1}{n^s}\]
converges for $s > 1$, $f(s)$ therefore converges for $s > 1$.

Next, given $\delta > 0$, for all $n \geq N = N(\delta)$ we have
\[|S(n) - An| < \delta n,\]
so for $s > 1$ we get
\[\begin{gathered} \begin{aligned} \sum\limits_{n=N+1}^{\infty} \frac{a_n - A}{n^s} &= \sum\limits_{n=N+1}^{\infty} \frac{(S(n) - An) - (S(n-1) - A \cdot (n-1))}{n^s} \\ &= \sum\limits_{n=N+1}^{\infty} (S(n) - An) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) - \frac{S(N) - AN}{(N+1)^s}, \end{aligned} \\ \begin{aligned} \left| \sum\limits_{n=N+1}^{\infty} \frac{a_n}{n^s} - A \sum\limits_{n=N+1}^{\infty} \frac{1}{n^s} \right| &< \delta \sum\limits_{n=N+1}^{\infty} n \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) + \frac{\delta N}{(N+1)^s} \\ &= \delta \sum\limits_{n=N+1}^{\infty} \frac{1}{n^s} (n - (n-1)) + \frac{2\delta N}{(N+1)^s} \\ &< \delta \sum\limits_{n=N+1}^{\infty} \frac{1}{n^s} + \frac{2\delta}{(N+1)^{s-1}} \\ &< \delta \zeta(s) + 2\delta, \end{aligned} \\ \left| (s-1) \left( \sum\limits_{n=N+1}^{\infty} \frac{a_n}{n^s} - A \sum\limits_{n=N+1}^{\infty} \frac{1}{n^s} \right) \right| < \delta (s-1) \zeta(s) + 2\delta (s-1)\end{gathered}\]
\Pg{114}\[\begin{aligned} \left| (s-1) \left( \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s} - A \sum\limits_{n=1}^{\infty} \frac{1}{n^s} \right) \right| &< \delta (s-1) \zeta(s) + 2\delta (s-1) + (s-1) \sum\limits_{n=1}^{N} \frac{|a_n|}{n} \\ &\quad + |A| (s-1) \sum\limits_{n=1}^{N} \frac{1}{n}.\end{aligned}\]
Since, by
\[\lim\limits_{s=1} (s - 1)\zeta(s) = 1,\]
the right-hand side has limit $\delta$ at $s = 1$, we can choose $\varepsilon = \varepsilon(\delta)$ so that for $1 < s < 1 + \varepsilon$ we have
\[|(s - 1)(f(s) - A\zeta(s))| < 2\delta.\]
This means
\[\lim\limits_{s=1} (s - 1)(f(s) - A\zeta(s)) = 0,\]
hence
\[\lim\limits_{s=1} (s - 1) f(s) = A,\]
which was to be proved.

If the converse of the theorem just proved were true, the whole edifice of prime number theory could be built very quickly. But the converse is not true, that is, \FR{31-1}{(1)} does not follow from \FR{31-2}{(2)}, as the following example shows:
\[\begin{aligned} f(s) &= \sum\limits_{n=1}^{\infty} \frac{(-1)^{n+1} n}{n^s} \\ &= \frac{1}{1^s} - \frac{2}{2^s} + \frac{3}{3^s} - \cdots \\ &= \frac{1}{1^{s-1}} - \frac{1}{2^{s-1}} + \frac{1}{3^{s-1}} - \cdots.\end{aligned}\]
This series (which we have already met in \Go{\Here-s-30}{§~30} and which, by the way, agrees for $s > 2$ with
\[(1 - 2^{2-s})\zeta(s - 1)\text{)}\] converges for $s > 1$. Further, for $s > 1$, since the absolute values of the terms decrease monotonically, we have
\[0 < f(s) < 1,\]
so
\[\lim\limits_{s=1} (s - 1) f(s) = 0.\]
And yet not only is
\[\lim\limits_{x=\infty} \frac{S(x)}{x} = 0\]
\Pg{115}false, but the limit does not exist at all. Indeed, for integers $w \geq 1$ we have
\[\begin{aligned} S(w) &= a_1 + a_2 + \cdots + a_w \\ &= 1 - 2 + 3 - 4 + \cdots + (-1)^{w+1} w,\end{aligned}\]
that is,
\[\begin{aligned} S(1) &= 1, \\ S(2) &= 1 - 2 \\ &= -1, \\ S(3) &= -1 + 3 \\ &= 2, \\ S(4) &= 2 - 4 \\ &= -2, \\ \dots & \dots \\ S(2m-1) &= m, \\ S(2m) &= -m,\end{aligned}\]
so
\[\begin{aligned} \lim\limits_{m=\infty} \frac{S(2m-1)}{2m-1} &= \frac{1}{2}, \\ \lim\limits_{m=\infty} \frac{S(2m)}{2m} &= -\frac{1}{2}.\end{aligned}\]
In this example we obviously have
\[\begin{aligned} \limsup\limits_{x=\infty} \frac{S(x)}{x} &= \frac{1}{2}, \\ \liminf\limits_{x=\infty} \frac{S(x)}{x} &= -\frac{1}{2}.\end{aligned}\]

Now this interval $(-\frac{1}{2} \cdots \frac{1}{2})$ includes the value
\[\lim\limits_{s=1} (s-1) f(s) = 0.\]

Behind this lies the following general

\textbf{Theorem:} {\itshape 1. If
\FA{31-3}\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s} \tag{3}\]
converges for $s > 1$, then
\[\limsup\limits_{s=1} (s-1) f(s) \leq \limsup\limits_{x=\infty} \frac{S(x)}{x}.\]
\par}

\Pg{116}{\itshape 2. If \FR{31-3}{(3)} converges for $s > 1$, then
\[\liminf\limits_{s=1} (s-1) f(s) \geq \liminf\limits_{x=\infty} \frac{S(x)}{x}.\]
\par}

In this sharper form of the preceding theorem, the convergence of $f(s)$ for $s > 1$ must of course be included in the hypothesis; if $\frac{S(x)}{x}$ does have finite limits of indetermination, though, the beginning of the preceding proof shows that $f(s)$ converges for $s > 1$.

\textbf{Proof:} It is enough to prove the first part of the theorem, since the second can be reduced to it by multiplying by $-1$.

From the convergence of $f(s)$ for $s > 1$ I first infer that for $s > 1$ we have
\FA{31-4}\[\lim\limits_{x=\infty} \frac{S(x)}{x^s} = 0; \tag{4}\]
indeed, if $s > 1$ is given and $s_0$ is chosen between $1$ and $s$ (for example, by setting $s_0 = \frac{s+1}{2}$), then
\[R(x) = \sum\limits_{n=1}^{x} \frac{a_n}{n^{s_0}} = O(1),\]
and consequently for $x \geq 1$ we have
\[\begin{aligned} S(x) &= \sum\limits_{n=1}^{x} \frac{a_n}{n^{s_0}} n^{s_0} \\ &= \sum\limits_{n=1}^{x} (R(n) - R(n-1)) n^{s_0} \\ &= \sum\limits_{n=1}^{x} R(n) (n^{s_0} - (n+1)^{s_0}) + R(x) ([x] + 1)^{s_0} \\ &= O \sum\limits_{n=1}^{x} ((n+1)^{s_0} - n^{s_0}) + O(x^{s_0}) \\ &= O(x^{s_0}),\end{aligned}\]
so \FR{31-4}{(4)} holds. From \FR{31-4}{(4)} and the identity
\[\begin{aligned} \sum\limits_{n=1}^{x} \frac{a_n}{n^s} &= \sum\limits_{n=1}^{x} \frac{S(n) - S(n-1)}{n^s} \\ &= \sum\limits_{n=1}^{x} S(n) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) + \frac{S(x)}{([x]+1)^s},\end{aligned}\]
\Pg{117}valid for all $x \geq 1$, we get for $s > 1$ the further result\footnote{In \FR{31-5}{(5)}, by the way, $f(s)$ is represented by an absolutely convergent series, since
\[\begin{aligned} S(n) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) &= O \left( n^{\frac{s+1}{2}} \right) O \left( \frac{1}{n^{1+s}} \right) \\ &= O \left( \frac{1}{n^{\frac{1+s}{2}}} \right).\end{aligned}\]
}
\FA{31-5}\[f(s) = \sum\limits_{n=1}^{\infty} S(n) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right). \tag{5}\]

Set
\[\limsup\limits_{x=\infty} \frac{S(x)}{x} = A;\]
for $A = \infty$ the assertion of the theorem is trivial. So we may assume that $A = -\infty$ or that $A$ is finite.

I. Let $A = -\infty$. Then, given any $\omega > 0$, for all $n \geq N = N(\omega)$ we have
\[S(n) < -\omega n,\]
and so for $s > 1$ we have
\[\begin{aligned} f(s) &< \sum\limits_{n=1}^{N-1} S(n) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) - \omega \sum\limits_{n=N}^{\infty} n \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) \\ &= \sum\limits_{n=1}^{N-1} S(n) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) - \omega \sum\limits_{n=N}^{\infty} \frac{1}{n^s} (n - (n-1)) - \frac{\omega (N-1)}{N^s}, \\ (s-1) f(s) &< (s-1) \left| \sum\limits_{n=1}^{N-1} S(n) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) \right| - \omega (s-1) \sum\limits_{n=N}^{\infty} \frac{1}{n^s}.\end{aligned}\]
Since the right-hand side has limit $-\omega$ at $s = 1$, for $1 < s < 1 + \varepsilon(\omega)$ we have
\[(s-1) f(s) < -\frac{\omega}{2},\]
that is, as asserted,
\[\limsup\limits_{s=1} (s-1) f(s) = -\infty.\]

II. Let $A$ be finite. Given $\delta > 0$, for $n \geq N = N(\delta)$ we have
\[S(n) < (A + \delta) n,\]
so for $s > 1$ we \Pg{118}have
\[\begin{aligned} f(s) &< \sum\limits_{n=1}^{N-1} S(n) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) + (A + \delta) \sum\limits_{n=N}^{\infty} n \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) \\ &= \sum\limits_{n=1}^{N-1} S(n) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) + (A + \delta) \sum\limits_{n=N}^{\infty} \frac{1}{n^s} + \frac{(A + \delta)(N-1)}{N^s}.\end{aligned}\]
Since the product of the right-hand side with $s - 1$ has limit $A + \delta$ at $s = 1$, we have
\[\begin{aligned} \limsup\limits_{s=1} (s-1) f(s) &\leq A + \delta, \\ \limsup\limits_{s=1} (s-1) f(s) &\leq A,\end{aligned}\]
which was to be proved.

Among the many possible generalizations of the last theorem to cases in which $S(x)$ is related to a function other than $x$ and $f(s)$ to a function other than $s - 1$, I will single out one more as important for my purposes:

\textbf{Theorem:} {\itshape If
\FA{31-3b}\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s} \tag{3}\]
converges for $s > 1$, then
\[\limsup\limits_{s=1} \frac{1}{\log \frac{1}{s-1}} f(s) \leq \limsup\limits_{x=\infty} \frac{S(x)}{\frac{x}{\log x}} = A\]
and
\[\liminf\limits_{s=1} \frac{1}{\log \frac{1}{s-1}} f(s) \geq \liminf\limits_{x=\infty} \frac{S(x)}{\frac{x}{\log x}}.\]
\par}

\textbf{Proof:} Once again it is enough to prove the first part, and then only for $A < \infty$. Since the reader has had enough practice by now, I take $A = -\infty$ and $-\infty < A < \infty$ together and, using \FR{31-5}{(5)}, continue as follows: Let $B$ be any number $> A$. For $n \geq N = N(B)$ we have
\[S(n) < B \frac{n}{\log n},\]
so for $s > 1$ we have
\FA{31-6}\[\begin{aligned} f(s) &< \sum\limits_{n=1}^{N-1} S(n) \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) + B \sum\limits_{n=N}^{\infty} \frac{n}{\log n} \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) \\ &= B \sum\limits_{n=2}^{\infty} \frac{n}{\log n} \left( \frac{1}{n^s} - \frac{1}{(n+1)^s} \right) + g_1(s),\end{aligned} \tag{6}\]
\Pg{119}where
\[\lim_{s=1} g_1(s)\]
exists, so certainly
\[\lim_{s=1}\left(\frac{1}{\log\frac{1}{s-1}}\,g_1(s)\right)=0.\]
Now for $s>1$ we have
\[\begin{aligned}\left|\frac{1}{n^s}-\frac{1}{(n+1)^s}-\frac{s}{n^{s+1}}\right|&=\left|s\int\limits_{n}^{n+1}\frac{du}{u^{s+1}}-\frac{s}{n^{s+1}}\right|\\&<-\frac{s}{(n+1)^{s+1}}+\frac{s}{n^{s+1}}\\&=s(s+1)\int\limits_{n}^{n+1}\frac{du}{u^{s+2}}\\&<\frac{s(s+1)}{n^{s+2}}\\&\leq\frac{s(s+1)}{n^3};\end{aligned}\]
if $g_2(s)$ (and likewise $g_3(s),\cdots$) denotes a function whose quotient by $\log\frac{1}{s-1}$ has limit $0$ as $s$ decreases to $1$, then the relation
\[\left|\sum\limits_{n=2}^{\infty}\frac{n}{\log n}\left(\frac{1}{n^s}-\frac{1}{(n+1)^s}-\frac{s}{n^{s+1}}\right)\right|<s(s+1)\sum\limits_{n=2}^{\infty}\frac{1}{n^2\log n}\]
gives
\FA{31-7}\[\begin{aligned}\sum\limits_{n=2}^{\infty}\frac{n}{\log n}\left(\frac{1}{n^s}-\frac{1}{(n+1)^s}\right)-s\sum\limits_{n=2}^{\infty}\frac{1}{n^s\log n}&=g_2(s),\\\sum\limits_{n=2}^{\infty}\frac{n}{\log n}\left(\frac{1}{n^s}-\frac{1}{(n+1)^s}\right)&=s\sum\limits_{n=2}^{\infty}\frac{1}{n^s\log n}+g_2(s).\end{aligned}\tag{7}\]
Now for $s>1$ we have
\[\begin{aligned}\sum\limits_{n=2}^{\infty}\frac{1}{n^s\log n}&>\int\limits_{2}^{\infty}\frac{du}{u^s\log u},\\\sum\limits_{n=2}^{\infty}\frac{1}{n^s\log n}&<\frac{1}{2^s\log 2}+\int\limits_{2}^{\infty}\frac{du}{u^s\log u},\end{aligned}\]
\Pg{120}hence
\[\begin{aligned}\sum\limits_{n=2}^{\infty}\frac{1}{n^s\log n}&=\int\limits_{2}^{\infty}\frac{du}{u^s\log u}+g_3(s)\\&=\int\limits_{\log 2}^{\infty}\frac{e^v\,dv}{e^{vs}v}+g_3(s)\\&=\int\limits_{\log 2}^{\infty}e^{-v(s-1)}\frac{dv}{v}+g_3(s)\\&=\int\limits_{(s-1)\log 2}^{\infty}e^{-w}\frac{dw}{w}+g_3(s)\\&=c+\int\limits_{(s-1)\log 2}^{1}\frac{e^{-w}}{w}\,dw+g_3(s),\end{aligned}\]
so, since
\[\int\limits_{0}^{1}\frac{e^{-w}-1}{w}\,dw\]
exists,
\FA{31-8}\[\begin{aligned}\sum\limits_{n=2}^{\infty}\frac{1}{n^s\log n}&=\int\limits_{(s-1)\log 2}^{1}\frac{dw}{w}+g_4(s)\\&=-\log\left((s-1)\log 2\right)+g_4(s)\\&=\log\frac{1}{s-1}+g_5(s).\end{aligned}\tag{8}\]

Thus by \FR{31-6}{(6)}, \FR{31-7}{(7)}, and \FR{31-8}{(8)} we have
\[\frac{f(s)}{\log\frac{1}{s-1}}<Bs+\frac{g_6(s)}{\log\frac{1}{s-1}},\]
that is,
\[\limsup_{s=1}\frac{f(s)}{\log\frac{1}{s-1}}\leq B;\]
and since this holds for all $B>A$,
\[\limsup_{s=1}\frac{f(s)}{\log\frac{1}{s-1}}\leq A.\]

\Sect{32}{\Pg{121}§~32.\SourceMark{32}}{A formula for the \Example{75}abscissa of convergence of a Dirichlet series.}{§ 32. A formula for the abscissa of convergence of a Dirichlet series.}

To every arithmetical function $S(n)$, or, what amounts to the same thing, to every function of a continuous argument $x$ that is zero for $x<1$ and constant for $g\leq x<g+1$ ($g\geq 1$ an integer), there corresponds a definite Dirichlet series
\[f(s)=\sum\limits_{n=1}^{\infty}\frac{a_n}{n^s}\]
for which
\[S(x)=\sum\limits_{n=1}^{x}a_n.\]
We need only set
\[a_n=S(n)-S(n-1).\]
Of course the Dirichlet series need not converge anywhere. But if
\[S(x)=O(x^c)\]
for some $c$, then the boundary point $\alpha$ of the series is certainly $<\infty$, since in that case
\[\begin{aligned}a_n&=S(n)-S(n-1)\\&=O(n^c),\\\frac{a_n}{n^{c+2}}&=O\left(\frac{1}{n^2}\right).\end{aligned}\]
In fact, we then have $\alpha\leq c$, that is, $f(s)$ converges for $s>c$, as follows from
\[\begin{aligned}\sum\limits_{n=v}^{w}\frac{a_n}{n^s}&=\sum\limits_{n=v}^{w}\frac{S(n)-S(n-1)}{n^s}\\&=\sum\limits_{n=v}^{w}S(n)\left(\frac{1}{n^s}-\frac{1}{(n+1)^s}\right)-\frac{S(v-1)}{v^s}+\frac{S(w)}{(w+1)^s},\end{aligned}\]
since
\[S(n)\left(\frac{1}{n^s}-\frac{1}{(n+1)^s}\right)=O\left(n^c\cdot\frac{1}{n^{s+1}}\right).\]

Conversely, if for some $s_0$ the series
\FA{32-1}\[f(s_0)=\sum\limits_{n=1}^{\infty}\frac{a_n}{n^{s_0}}\tag{1}\]
\Pg{122}converges, then in the case $s_0\leq 0$ we have
\[S(x)=O(1),\]
and in the case $s_0>0$ we have
\[\begin{aligned}\lim_{n=\infty}\frac{a_n}{n^{s_0}}&=0,\\a_n&=O(n^{s_0}),\\S(x)&=O\sum\limits_{n=1}^{x}n^{s_0}\\&=O(x^{s_0+1}).\end{aligned}\]
So in any case
\[S(x)=O(x^c).\]
In fact, from the convergence of \FR{32-1}{(1)}, where $s_0\geq 0$, we can derive the sharper estimate
\[S(x)=O(x^{s_0}):\]
if we set
\[R(x)=\sum\limits_{n=1}^{x}\frac{a_n}{n^{s_0}},\]
then for $x\geq 1$ we have
\[\begin{aligned}S(x)&=\sum\limits_{n=1}^{x}a_n\\&=\sum\limits_{n=1}^{x}(R(n)-R(n-1))n^{s_0}\\&=\sum\limits_{n=1}^{x}R(n)(n^{s_0}-(n+1)^{s_0})+R(x)([x]+1)^{s_0}\\&=O\sum\limits_{n=1}^{x}((n+1)^{s_0}-n^{s_0})+O(x^{s_0})\\&=O(x^{s_0}).\end{aligned}\]

If $\gamma$ is the \Example{149}greatest lower bound of the $c$ for which
\[S(x)=O(x^c),\]
in other words, if
\[\gamma=\limsup_{x=\infty}\frac{\log|S(x)|}{\log x},\footnotemark{}\postdisplaypenalty10000 \]\footnotetext{The fact that $\log 0$ is meaningless or $-\infty$ does not get in the way of this definition of $\gamma$. If $S(x)=0$ always holds (and of course not only in that case), we would simply have $\gamma=-\infty$.} then we have established, first, that
\[\alpha\leq\gamma\]
\Pg{123}and, second, that
\[\gamma \leq \text{max.}\,(\alpha, 0);\]
thus in particular in the case $\alpha \geq 0$ we have the following

\textbf{Theorem:} {\itshape If the point of convergence $\alpha$ of
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
is $\geq 0$, then
\[\alpha = \limsup\limits_{x=\infty} \frac{\log |S(x)|}{\log x}.\]
\par}

Here it is enough to let $x$ increase through integer values, since
\[\log [x] \sim \log x.\]

Thus, for example, this formula holds whenever
\[\lim\limits_{x=\infty} S(x)\]
does not exist, that is, whenever
\[f(0) = \sum\limits_{n=1}^{\infty} a_n\]
diverges.

\textbf{Examples:} 1. For
\[a_n = 1\]
we have, for every $x \geq 0$,
\[S(x) = [x],\]
so
\[\begin{aligned} \lim\limits_{x=\infty} \frac{\log |S(x)|}{\log x} &= \lim\limits_{x=\infty} \frac{\log [x]}{\log x} \\ &= 1, \\ \alpha &= 1.\end{aligned}\]

2. For
\[a_n = (-1)^{n+1} n,\]
as we worked out in the \Go{\Here-s-31}{preceding section},
\[\begin{aligned} S(2m-1) &= m, \\ S(2m) &= -m,\end{aligned}\]
so for every $x \geq 0$ we have
\[\begin{aligned} S(x) &= (-1)^{[x]+1} \left[\frac{x+1}{2}\right], \\ |S(x)| &\sim \frac{x}{2}, \\ \lim\limits_{x=\infty} \frac{\log |S(x)|}{\log x} &= 1, \\ \alpha &= 1.\end{aligned}\]

\Pg{124}3. For
\[a_n = (-1)^{n+1}\]
we have
\[\begin{aligned} S(2m-1) &= 1, \\ S(2m) &= 0,\end{aligned}\]
so
\[\frac{\log |S(x)|}{\log x} \left\{ \begin{aligned}{}&= 0 \text{ for odd } x \geq 3, \\ &= -\infty \text{ for even } x \geq 2, \end{aligned} \right.,\]
that is,
\[\begin{aligned} \limsup\limits_{x=\infty} \frac{\log |S(x)|}{\log x} &= 0, \\ \alpha &= 0.\end{aligned}\]

A Dirichlet series need not converge absolutely in its region of convergence; on the other hand, it is clear that a Dirichlet series that converges absolutely for $s_0$ also converges absolutely for $s > s_0$, since
\[\left|\frac{a_n}{n^s}\right| \leq \left|\frac{a_n}{n^{s_0}}\right|.\]
Thus for every Dirichlet series there is a $\beta$ such that the sum of the absolute values diverges for $s < \beta$ and converges for $s > \beta$; we must include here the two extreme cases $\beta = -\infty$ and $\beta = +\infty$. Obviously we always have
\[\alpha \leq \beta \leq \alpha + 1,\]
for a series that converges for $s_0$ is absolutely convergent for $s > s_0 + 1$, since
\[\begin{aligned} \frac{a_n}{n^{s_0}} &= O(1), \\ \frac{a_n}{n^s} &= O\left(\frac{1}{n^{s-s_0}}\right).\end{aligned}\]

The theorem just proved gives at once, in the case $\beta \geq 0$,
\[\beta = \limsup\limits_{x=\infty} \frac{\log \sum\limits_{n=1}^{x} |a_n|}{\log x};\]
we need only apply it to the Dirichlet series
\[\sum\limits_{n=1}^{\infty} \frac{|a_n|}{n^s}.\]

\Pg{125}For a Dirichlet series, then, a segment of divergence, a segment of \Example{15}conditional convergence, and a segment of absolute convergence follow one another from left to right. The middle one, unless it has collapsed altogether, has positive finite length $\leq 1$; either of the two outer (infinite) segments may be absent as well.

\textbf{Examples:} 1. $\alpha = \beta = -\infty$ for
\[\sum\limits_{n=1}^{\infty} \frac{\frac{1}{n!}}{n^s}.\]

2. $-\infty < \alpha = \beta$ for
\[\sum\limits_{n=1}^{\infty} \frac{1}{n^s},\]
where $\alpha = 1$, $\beta = 1$.

3. $-\infty < \alpha < \beta$ for
\[\sum\limits_{n=1}^{\infty} \frac{(-1)^{n+1}}{n^s},\]
where $\alpha = 0$, $\beta = 1$.

4. $\alpha = \beta = \infty$ for
\[\sum\limits_{n=1}^{\infty} \frac{n!}{n^s}.\]

\setcounter{footnote}{0}\PaperStart{10}{9. Investigation of some special Dirichlet series.}
\PartTitle{Chapter Nine.}{Investigation of some special Dirichlet series.}

\Sect{33}{§~33.\SourceMark{33}}{The series associated with the function $\psi(x)$.}{§ 33. The series associated with the function ψ(x).}

By $\psi(x)$ I mean our earlier function
\[\sum\limits_{p^m \leq x} \log p,\]
and from now on I will always set, for integers $n \geq 1$,
\[\psi(n) - \psi(n-1) = \Lambda(n),\]
that is,
\[\begin{aligned}{}&\Lambda(n) = 0 \text{ for } n = 1 \text{ and all } n > 1, \text{ that are not prime powers,} \\ &\Lambda(n) = \log p \text{ for } n = p^m,\ m \geq 1.\end{aligned}\]
\Pg{126}The Dirichlet series associated with the summatory function $\psi(x)$ is
\FA{33-1}\[\sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^s}, \tag{1}\]
which, since\footnote{I am deliberately making no use here of the theorem $\psi(x) = O(x)$ from Part One.}
\[\Lambda(n) \leq \log n,\]
converges for $s > 1$.

We will now find that the series \FR{33-1}{(1)} is closely connected with the zeta function, and for this purpose we first prove the following

\textbf{Theorem:} {\itshape For $s > 1$ we have
\[\zeta(s) = \prod\limits_{p} \frac{1}{1 - \frac{1}{p^s}}.\]
\par}

\textbf{Proof:} The infinite product certainly converges, since
\[\sum\limits_{p} \frac{1}{p^s}\]
converges as a subseries of $\zeta(s)$. Now for $s > 1$ we have
\[\begin{aligned} \prod\limits_{p \leq x} \frac{1}{1 - \frac{1}{p^s}} &= \prod\limits_{p \leq x} \left(1 + \frac{1}{p^s} + \frac{1}{p^{2s}} + \cdots\right) \\ &= \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{1}{n^s},\end{aligned}\]
where $n$ in $\sideset{}{'}\sum$ runs through all numbers whose prime factors are all $\leq x$. Since these include all numbers $\leq x$, we have
\[\begin{aligned} \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{1}{n^s} &= \sum\limits_{n=1}^{x} \frac{1}{n^s} + \sideset{}{'}\sum\limits_{n=x+1}^{\infty} \frac{1}{n^s}, \\ 0 &\leq \prod\limits_{p \leq x} \frac{1}{1 - \frac{1}{p^s}} - \sum\limits_{n=1}^{x} \frac{1}{n^s} \\ &= \sideset{}{'}\sum\limits_{n=x+1}^{\infty} \frac{1}{n^s} \\ &< \sum\limits_{n=x+1}^{\infty} \frac{1}{n^s},\end{aligned}\]
\Pg{127}hence
\[\begin{aligned} \lim_{x=\infty}\left(\prod\limits_{p\leq x}\frac{1}{1-\frac{1}{p^s}}-\sum\limits_{n=1}^{x}\frac{1}{n^s}\right)&=0,\\ \lim_{x=\infty}\prod\limits_{p\leq x}\frac{1}{1-\frac{1}{p^s}}&=\lim_{x=\infty}\sum\limits_{n=1}^{x}\frac{1}{n^s}\\ &=\sum\limits_{n=1}^{\infty}\frac{1}{n^s}\\ &=\zeta(s).\end{aligned}\]

\textbf{Theorem:} For $s>1$ we \emph{have}
\[-\frac{\zeta'(s)}{\zeta(s)}=\sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^s}\cdot.\]

\textbf{Proof:} For $-1<u<1$ we have
\[1-u=e^{-u-\frac{u^2}{2}-\frac{u^3}{3}-\cdots},\]
so, since for $s>1$ and every prime $p$ we have
\[0<\frac{1}{p^s}<\frac{1}{2},\]
we get
\[\begin{aligned} 1-\frac{1}{p^s}&=e^{-\frac{1}{p^s}-\frac{1}{2}\frac{1}{p^{2s}}-\frac{1}{3}\frac{1}{p^{3s}}-\cdots}\\ &=e^{-\sum\limits_{m=1}^{\infty}\frac{1}{mp^{ms}}},\\ \zeta(s)&=\prod\limits_{p}e^{\sum\limits_{m=1}^{\infty}\frac{1}{mp^{ms}}}\\ &=e^{\sum\limits_{p}\sum\limits_{m=1}^{\infty}\frac{1}{mp^{ms}}}.\end{aligned}\]
The \Example{30}double series in the exponent has positive terms, so it can be arranged in any order, for example as the Dirichlet series
\[\sum\limits_{p,m}\frac{1}{mp^{ms}}=\sum\limits_{n=1}^{\infty}\frac{a_n}{n^s},\]
where
\[\begin{aligned} a_n&=\frac{1}{m}\text{ for }n=p^m,\\ a_n&=0\text{ otherwise}.\end{aligned}\]
\Pg{128}Thus
\[\log\zeta(s)=\sum\limits_{n=1}^{\infty}\frac{a_n}{n^s},\]
and so, since by \Go{\Here-s-30}{§~30} a Dirichlet series may be differentiated \Example{53}term by term in its region of convergence (here, then, certainly for $s>1$), we get
\[\frac{\zeta'(s)}{\zeta(s)}=-\sum\limits_{n=1}^{\infty}\frac{a_n\log n}{n^s}\cdot.\]
Now
\[\begin{aligned} a_n\log n&=\frac{1}{m}\log(p^m)=\log p\text{ for }n=p^m,\\ a_n\log n&=0\text{ otherwise,}\end{aligned}\]
and so we always have
\[a_n\log n=\Lambda(n);\]
this gives
\[\begin{aligned} -\frac{\zeta'(s)}{\zeta(s)}&=\sum\limits_{p,m}\frac{\log p}{p^{ms}},\\ &=\sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^s}\cdot.\end{aligned}\]

\Sect{34}{§~34.\SourceMark{34}}{Lemmas on $\zeta'(s)$ and $\frac{\zeta'(s)}{\zeta(s)}$, with applications to $\psi(x)$ and $\vartheta(x)$.}{§ 34. Lemmas on ζ'(s) and ζ'(s)/ζ(s), with applications to ψ(x) and ϑ(x).}

For $\zeta(s)$ we already know from \Go{\Here-s-31}{§~31} that, as $s$ decreases to 1,
\FA{34-1}\[\lim_{s=1}(s-1)\zeta(s)=1;\tag{1}\]
I assert --- here, as usual\footnote{Unless otherwise stated.}, as $s$ decreases to 1 (“limit from the right”) --- the following

\textbf{Theorem:}
\[\lim_{s=1}(s-1)^2\zeta'(s)=-1.\]

\textbf{Proof:} For $s>1$ we have
\[\begin{aligned} \zeta'(s)&=-\sum\limits_{n=1}^{\infty}\frac{\log n}{n^s},\\ -\zeta'(s)&=\sum\limits_{n=2}^{\infty}\frac{\log n}{n^s}\cdot.\end{aligned}\]
\Pg{129}The function
\[\frac{\log u}{u^s},\]
with $s>1$ fixed, decreases monotonically for $u\geq e$ as $u$ increases, since
\[\frac{d}{du}\frac{\log u}{u^s}=\frac{1}{u^{s+1}}-\frac{s\log u}{u^{s+1}}\]
is negative for
\[u>e^{\frac{1}{s}}.\]
Consequently
\[\sum\limits_{n=2}^{\infty}\frac{\log n}{n^s}\left\{\begin{aligned}{}&<\frac{\log 2}{2^s}+\frac{\log 3}{3^s}+\int\limits_{3}^{\infty}\frac{\log u}{u^s}du,\\ &>\frac{\log 2}{2^s}+\int\limits_{3}^{\infty}\frac{\log u}{u^s}du; \end{aligned}\right.;\]
so, since
\[\begin{aligned} \int\frac{\log u}{u^s}du&=-\frac{1}{s-1}\frac{\log u}{u^{s-1}}+\frac{1}{s-1}\int\frac{du}{u^s}\\ &=-\frac{1}{s-1}\frac{\log u}{u^{s-1}}-\frac{1}{(s-1)^2}\frac{1}{u^{s-1}},\\ \int\limits_{3}^{\infty}\frac{\log u}{u^s}du&=\frac{1}{s-1}\frac{\log 3}{3^{s-1}}+\frac{1}{(s-1)^2}\frac{1}{3^{s-1}},\end{aligned}\]
we have
\[\begin{aligned} \left|\sum\limits_{n=2}^{\infty}\frac{\log n}{n^s}-\frac{1}{(s-1)^2}\frac{1}{3^{s-1}}\right|&<\frac{\log 2}{2^s}+\frac{\log 3}{3^s}+\frac{1}{s-1}\frac{\log 3}{3^{s-1}},\\ \left|(s-1)^2\sum\limits_{n=2}^{\infty}\frac{\log n}{n^s}-\frac{1}{3^{s-1}}\right|&<(s-1)^2\left(\frac{\log 2}{2^s}+\frac{\log 3}{3^s}\right)+(s-1)\frac{\log 3}{3^{s-1}},\\ \lim_{s=1}\left((s-1)^2\sum\limits_{n=2}^{\infty}\frac{\log n}{n^s}-\frac{1}{3^{s-1}}\right)&=0,\\ \lim_{s=1}(s-1)^2\sum\limits_{n=2}^{\infty}\frac{\log n}{n^s}&=1,\\ \lim_{s=1}(s-1)^2\zeta'(s)&=-1.\end{aligned}\]

\Pg{130}From this and \FR{34-1}{(1)} we get
\[\begin{aligned} \lim_{s=1}(s-1)\frac{\zeta'(s)}{\zeta(s)}&=\lim_{s=1}\frac{(s-1)^2\zeta'(s)}{(s-1)\zeta(s)}\\ &=-1,\\ \lim_{s=1}(s-1)\sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^s}&=1,\end{aligned}\]
hence, by the second theorem of \Go{\Here-s-31}{§~31},
\[\begin{aligned} \limsup_{x=\infty}\frac{\psi(x)}{x}&\geq 1,\\ \liminf_{x=\infty}\frac{\psi(x)}{x}&\leq 1,\end{aligned}\]
as was proved by a different route in \Go{\Here-s-24}{§§~24}--\Go{\Here-s-25}{25}. Here it comes out less artificially.

The corresponding relations for $\vartheta(x)$ follow directly from its Dirichlet series
\[\sum\limits_{p}\frac{\log p}{p^s}\cdot.\]
We have
\[\sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^s}=\sum\limits_{p}\frac{\log p}{p^s}+\sum\limits_{m=2}^{\infty}\sum\limits_{p}\frac{\log p}{p^{ms}},\]
so, since by
\[\begin{aligned} \sum\limits_{m=2}^{\infty}\sum\limits_{p}\frac{\log p}{p^{ms}}&\leq\sum\limits_{k=1}^{\infty}\frac{\log k}{k^{2s}}+\sum\limits_{k=1}^{\infty}\frac{\log k}{k^{3s}}+\cdots\\ &=\sum\limits_{k=2}^{\infty}\frac{\log k}{k^s(k^s-1)}\Sic{9}\end{aligned}\]
the double sum represents a Dirichlet series
\[\sum\limits_{n=1}^{\infty}\frac{b_n}{n^s}\]
convergent for $s>\frac{1}{2}$ and therefore has a limit at $s=1$, we get
\[\lim_{s=1}(s-1)\sum\limits_{p}\frac{\log p}{p^s}=1,\]
\Pg{131}and consequently, by \Go{\Here-s-31}{§~31},
\[\limsup\limits_{x=\infty} \frac{\vartheta(x)}{x} \geq 1\]
and
\[\liminf\limits_{x=\infty} \frac{\vartheta(x)}{x} \leq 1.\]

\Sect{35}{§~35.\SourceMark{35}}{The \Example{35}uniqueness theorem for Dirichlet series.}{§ 35. The uniqueness theorem for Dirichlet series.}

Here we also see where the fundamental identity of \Go{\Here-s-17}{§~17} comes from:
\[T(x) = \sum\limits_{n=1}^{x} \psi\left(\frac{x}{n}\right).\]

The Dirichlet series associated with $T(x)$ is
\[\sum\limits_{n=1}^{\infty} \frac{\log n}{n^s} = -\zeta'(s).\]

Now for $s > 1$ we have the identity
\FA{35-1}\[\begin{aligned} -\zeta'(s) &= -\frac{\zeta'(s)}{\zeta(s)} \cdot \zeta(s), \\ \sum\limits_{n=1}^{\infty} \frac{\log n}{n^s} &= \sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^s} \cdot \sum\limits_{n=1}^{\infty} \frac{1}{n^s} \\ &= \sum\limits_{k=1}^{\infty} \frac{\Lambda(k)}{k^s} \cdot \sum\limits_{l=1}^{\infty} \frac{1}{l^s}.\end{aligned} \tag{1}\]

When we multiply out two absolutely convergent Dirichlet series
\[\sum\limits_{n=1}^{\infty} \frac{\alpha_n}{n^s} \cdot \sum\limits_{n=1}^{\infty} \frac{\beta_n}{n^s} = \sum\limits_{k=1}^{\infty} \frac{\alpha_k}{k^s} \cdot \sum\limits_{l=1}^{\infty} \frac{\beta_l}{l^s}\]
and arrange the terms as follows, we again get a Dirichlet series:
\[\sum\limits_{n=1}^{\infty} \frac{\gamma_n}{n^s},\]
\Pg{132}where all pairs of numbers $k, l$ whose product is $n$ have been grouped together\footnote{The notation $k \mid n$ means that $k$ runs through all divisors of $n$.}:
\[\begin{aligned} \gamma_n &= \sum\limits_{kl=n} \alpha_k \beta_l \\ &= \sum\limits_{k \mid n} \alpha_k \beta_{\frac{n}{k}} \\ &= \sum\limits_{l \mid n} \alpha_{\frac{n}{l}} \beta_l.\end{aligned}\]

In the present case set
\[\begin{aligned} \alpha_k &= \Lambda(k), \\ \beta_l &= 1;\end{aligned}\]
then
\FA{35-2}\[\begin{aligned} \log n &= \sum\limits_{kl=n} \Lambda(k) \cdot 1 \\ &= \gamma_n.\end{aligned} \tag{2}\]
This can be checked directly\footnote{For $n = p_1^{\lambda_1} \cdots p_\varrho^{\lambda_\varrho}$ we have, in fact,
\[\begin{aligned} \sum\limits_{k \mid n} \Lambda(k) &= (\log p_1 + \cdots + \log p_1) \{\lambda_1 \text{terms}\} + \cdots + (\log p_\varrho + \cdots + \log p_\varrho) \{\lambda_\varrho \text{terms}\} \\ &= \lambda_1 \log p_1 + \cdots + \lambda_\varrho \log p_\varrho \\ &= \log n.\end{aligned}\]
}, but it follows from the next theorem without a direct check. Thus
\[\begin{aligned} T(x) &= \sum\limits_{n=1}^{x} \log n \\ &= \sum\limits_{kl \leq x} \Lambda(k) \cdot 1,\end{aligned}\]
where we are to sum over all pairs of positive integers $k, l$ whose product is $\leq x$. This means that, if we sum first over $k$ and then over $l$, we have
\[\begin{aligned} T(x) &= \sum\limits_{l=1}^{x} 1 \cdot \sum\limits_{k=1}^{\frac{x}{l}} \Lambda(k) \\ &= \sum\limits_{l=1}^{x} 1 \cdot \psi\left(\frac{x}{l}\right) \\ &= \sum\limits_{n=1}^{x} \psi\left(\frac{x}{n}\right).\end{aligned}\]

\Pg{133}If, by the way, we sum in the opposite order, we get another theorem that we already know from \Go{\Here-s-17}{§~17} as well:
\[\begin{aligned} T(x) &= \sum\limits_{k=1}^{x} \Lambda(k) \sum\limits_{l=1}^{\frac{x}{k}} 1 \\ &= \sum\limits_{k=1}^{x} \Lambda(k) \left[\frac{x}{k}\right] \\ &= \sum\limits_{p \leq x} \log p \left[\frac{x}{p}\right] + \sum\limits_{p \leq \sqrt{x}} \log p \left[\frac{x}{p^2}\right] + \cdots \\ &= \sum\limits_{p \leq x} \log p \left(\left[\frac{x}{p}\right] + \left[\frac{x}{p^2}\right] + \cdots\right).\end{aligned}\]

Now, to deduce \FR{35-2}{(2)} from \FR{35-1}{(1)} without that direct check, I will prove the following general

\textbf{Theorem:} {\itshape If for $s > s_0$ we have
\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s} = \sum\limits_{n=1}^{\infty} \frac{b_n}{n^s},\]
then
\[\begin{gathered} a_1 = b_1, \\ a_2 = b_2, \\ \dots,\end{gathered}\]
and in general
\[a_n = b_n.\]
\par}

This theorem obviously gives the result above, since by \FR{35-1}{(1)} we have, for $s > 1$,
\[\sum\limits_{n=1}^{\infty} \frac{\log n}{n^s} = \sum\limits_{n=1}^{\infty} \frac{\sum\limits_{k \mid n} \Lambda(k)}{n^s}.\]

\textbf{Proof:} If we set
\[a_n - b_n = c_n,\]
we are to prove that
\[\sum\limits_{n=1}^{\infty} \frac{c_n}{n^s} = 0\]
\Pg{134}for $s > s_0$ implies
\[\begin{gathered} c_1 = 0, \\ c_2 = 0, \\ \dots.\end{gathered}\]
Suppose this is not true, and let $c_N$ be the first coefficient that does not vanish:
\[c_N \neq 0,\]
and so, if $N > 1$, also
\[c_1 = \cdots = c_{N-1} = 0.\]
Then for all $s > s_0$ we have
\[-\frac{c_N}{N^s} = \sum\limits_{n=N+1}^{\infty} \frac{c_n}{n^s}.\]
Since
\[\sum\limits_{n=1}^{\infty} \frac{c_n}{n^{s_0+1}}\]
converges, we have
\[|c_n| < A n^{s_0+1},\]
where $A$ is independent of $n$, so for $s > s_0 + 2$ we have
\[\begin{aligned} \left|\sum\limits_{n=N+1}^{\infty} \frac{c_n}{n^s}\right| &< A \sum\limits_{n=N+1}^{\infty} \frac{n^{s_0+1}}{n^s} \\ &= A \sum\limits_{n=N+1}^{\infty} \frac{1}{n^{s-s_0-1}} \\ &< A \int\limits_{N}^{\infty} \frac{du}{u^{s-s_0-1}} \\ &= \frac{A}{s-s_0-2} \frac{1}{N^{s-s_0-2}};\end{aligned}\]
hence for $s > s_0 + 2$ we would have
\[\begin{aligned} |c_N| &< \frac{A}{s-s_0-2} \frac{N^s}{N^{s-s_0-2}} \\ &= \frac{A N^{s_0+2}}{s-s_0-2},\end{aligned}\]
and so, since $s$ may be taken arbitrarily large,
\[c_N = 0,\]
contrary to the assumption.

\Sect{36}{\Pg{135}§~36.\SourceMark{36}}{The series for $\log \zeta(s)$ with an application to $\pi(x)$ and $\sum\limits_{p \leq x} \frac{1}{p}$.}{§ 36. The series for log ζ(s) with an application to π(x) and Σ 1/p.}

The Dirichlet series associated with the function $\pi(x)$ is
\[\sum\limits_{n=1}^{\infty} \frac{\pi(n) - \pi(n-1)}{n^s} = \sum\limits_{p} \frac{1}{p^s}\cdot.\]
It too is closely connected with the zeta function. For $s > 1$ we have by \Go{\Here-s-33}{§~33}
\[\begin{aligned} \log \zeta(s) &= \sum\limits_{p,m} \frac{1}{m p^{ms}} \\ &= \sum\limits_{p} \frac{1}{p^s} + \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{1}{m p^{ms}},\end{aligned}\]
so
\FA{36-1}\[\sum\limits_{p} \frac{1}{p^s} = \log \zeta(s) - \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{1}{m p^{ms}}, \tag{1}\]
where the double sum on the right is a Dirichlet series convergent for $s > \frac{1}{2}$ and in particular continuous from the right at $s = 1$. Since
\[\lim\limits_{s=1} (s-1)\zeta(s) = 1,\]
we have
\[\lim\limits_{s=1} (\log(s-1) + \log \zeta(s)) = 0,\]
and so a fortiori
\[\begin{gathered} \lim\limits_{s=1} \left(1 + \frac{\log \zeta(s)}{\log(s-1)}\right) = 0, \\ \lim\limits_{s=1} \frac{\log \zeta(s)}{\log(s-1)} = -1, \\ \lim\limits_{s=1} \frac{\log \zeta(s)}{\log \frac{1}{s-1}} = 1, \\ \lim\limits_{s=1} \frac{\sum\limits_{p} \frac{1}{p^s}}{\log \frac{1}{s-1}} = 1.\end{gathered}\]
\Pg{136}By the third theorem of \Go{\Here-s-31}{§~31}, therefore,
\[\begin{gathered} \limsup\limits_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} \geq 1, \\ \liminf\limits_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} \leq 1.\end{gathered}\]

I use the formula \FR{36-1}{(1)} above to determine, in the earlier relation (cf. \Go{\Here-s-28}{§~28})
\[\sum\limits_{p \leq x} \frac{1}{p} = \log \log x + B + O\left(\frac{1}{\log x}\right),\]
the constant
\[B = \lim\limits_{x=\infty} \left(\sum\limits_{p \leq x} \frac{1}{p} - \log \log x\right),\]
that is, to express it in terms of a certain infinite series. If $\varepsilon_1(s)$, $\varepsilon_2(s)$, $\cdots$ denote functions with limit 0 as $s$ decreases to 1, then
\FA{36-2}\[\begin{aligned} \sum\limits_{p} \frac{1}{p^s} &= \log \zeta(s) - \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{1}{m p^m} + \varepsilon_1(s) \\ &= \log \frac{1}{s-1} - \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{1}{m p^m} + \varepsilon_2(s).\end{aligned} \tag{2}\]

On the other hand, for $s \geq 1$, $n \geq 2$ we have
\[\begin{gathered} \begin{aligned} \frac{1}{n^s \log n} - \int\limits_{n}^{n+1} \frac{du}{u^s \log u} &= \int\limits_{n}^{n+1} \left(\frac{1}{n^s \log n} - \frac{1}{u^s \log u}\right) du \\ &= \int\limits_{n}^{n+1} du \int\limits_{u}^{n} \frac{d}{dv} \left(\frac{1}{v^s \log v}\right) dv \\ &= \int\limits_{n}^{n+1} du \int\limits_{u}^{n} \left(- \frac{s}{v^{s+1} \log v} - \frac{1}{v^{s+1} \log^2 v}\right) dv, \end{aligned} \\ \left| \frac{1}{n^s \log n} - \int\limits_{n}^{n+1} \frac{du}{u^s \log u} \right| \leq \frac{s}{n^2 \log n} + \frac{1}{n^2 \log^2 n},\end{gathered}\]
so for $1 \leq s \leq 2$ the series
\[\sum\limits_{n=2}^{\infty} \left(\frac{1}{n^s \log n} - \int\limits_{n}^{n+1} \frac{du}{u^s \log u}\right)\]
\Pg{137}is uniformly convergent, that is, as $s$ decreases to 1,
\[\begin{aligned} \lim\limits_{s=1} \left(\sum\limits_{n=2}^{\infty} \frac{1}{n^s \log n} - \int\limits_{2}^{\infty} \frac{du}{u^s \log u}\right) &= \lim\limits_{s=1} \sum\limits_{n=2}^{\infty} \left(\frac{1}{n^s \log n} - \int\limits_{n}^{n+1} \frac{du}{u^s \log u}\right) \\ &= \sum\limits_{n=2}^{\infty} \left(\frac{1}{n \log n} - \int\limits_{n}^{n+1} \frac{du}{u \log u}\right) \\ &= \lim\limits_{x=\infty} \sum\limits_{n=2}^{x} \left(\frac{1}{n \log n} - \int\limits_{n}^{n+1} \frac{du}{u \log u}\right) \\ &= \lim\limits_{x=\infty} \left(\sum\limits_{n=2}^{x} \frac{1}{n \log n} - \int\limits_{2}^{[x]+1} \frac{du}{u \log u}\right) \\ &= \lim\limits_{x=\infty} \left(\sum\limits_{n=2}^{x} \frac{1}{n \log n} - \int\limits_{2}^{x} \frac{du}{u \log u}\right).\end{aligned}\]
Consequently, if we add
\[\lim\limits_{s=1} \int\limits_{2}^{e} \frac{du}{u^s \log u} = \int\limits_{2}^{e} \frac{du}{u \log u},\]
we get
\FA{36-3}\[\begin{aligned} \lim\limits_{s=1} \left(\sum\limits_{n=2}^{\infty} \frac{1}{n^s \log n} - \int\limits_{e}^{\infty} \frac{du}{u^s \log u}\right) &= \lim\limits_{x=\infty} \left(\sum\limits_{n=2}^{x} \frac{1}{n \log n} - \int\limits_{e}^{x} \frac{du}{u \log u}\right) \\ &= \lim\limits_{x=\infty} \left(\sum\limits_{n=2}^{x} \frac{1}{n \log n} - \log \log x\right) \\ &= D;\end{aligned} \tag{3}\]
the constant $D$ will drop out at the end.

Further, for $s > 1$ we have
\[\begin{aligned} \int\limits_{e}^{\infty} \frac{du}{u^s \log u} &= \int\limits_{1}^{\infty} \frac{e^v dv}{e^{sv} v} \\ &= \int\limits_{1}^{\infty} \frac{e^{-v(s-1)} dv}{v} \\ &= \int\limits_{s-1}^{\infty} \frac{e^{-w} dw}{w};\end{aligned}\]
\Pg{138}now\footnote{For if $C$ is defined as
\[\lim\limits_{x=\infty} \left(\sum\limits_{n=1}^{x} \frac{1}{n} - \log x\right),\]
I assume from the theory of the gamma function that
\[\begin{aligned} -C &= \Gamma'(1) \\ &= \int\limits_{0}^{\infty} e^{-w} \log w \, dw.\end{aligned}\]
Now for $h > 0$ we have
\[\begin{aligned} \int\limits_{h}^{\infty} e^{-w} \log w \, dw &= e^{-h} \log h + \int\limits_{h}^{\infty} \frac{e^{-w}}{w} dw \\ &= (e^{-h} - 1) \log h + \left(\int\limits_{h}^{\infty} \frac{e^{-w}}{w} dw - \log \frac{1}{h}\right),\end{aligned}\]
and the first term on the right has limit 0 as $h$ decreases to zero.} Euler's constant is given by
\[\begin{aligned} C &= \lim\limits_{h=+0} \left(- \int\limits_{h}^{\infty} \frac{e^{-w} dw}{w} + \log \frac{1}{h}\right) \\ &= \lim\limits_{s=1} \left(- \int\limits_{s-1}^{\infty} \frac{e^{-w} dw}{w} + \log \frac{1}{s-1}\right),\end{aligned}\]
and hence
\FA{36-4}\[\int\limits_{e}^{\infty} \frac{du}{u^s \log u} = \log \frac{1}{s-1} - C + \varepsilon_3(s). \tag{4}\]

By \FR{36-3}{(3)} and \FR{36-4}{(4)} we get
\[\sum\limits_{n=2}^{\infty} \frac{1}{n^s \log n} = \log \frac{1}{s-1} + D - C + \varepsilon_4(s),\]
and thus, together with \FR{36-2}{(2)},
\FA{36-5}\[\sum\limits_{p} \frac{1}{p^s} - \sum\limits_{n=2}^{\infty} \frac{1}{n^s \log n} = - \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{1}{m p^m} - D + C + \varepsilon_5(s). \tag{5}\]
If we regard the left-hand side as a single Dirichlet series, then by the relation from \Go{\Here-s-28}{§~28}
\[\sum\limits_{p \leq x} \frac{1}{p} = \log \log x + B + o(1)\]
\Pg{139}and the relation
\[\sum\limits_{n=2}^{x}\frac{1}{n\log n}=\log\log x+D+o(1)\]
it converges for $s=1$ and is $=B-D$; so from \FR{36-5}{(5)} it follows that
\[B-D=-\sum\limits_{m=2}^{\infty}\sum\limits_{p}\frac{1}{mp^m}-D+C.\]
We find, then, that in
\FA{36-6}\[\sum\limits_{p\leq x}\frac{1}{p}=\log\log x+B+O\left(\frac{1}{\log x}\right)\tag{6}\]
we have
\FA{36-7}\[B=C-\sum\limits_{m=2}^{\infty}\sum\limits_{p}\frac{1}{mp^m}.\tag{7}\]

Since
\[\begin{aligned}\sum\limits_{m=2}^{\infty}\sum\limits_{p>x}\frac{1}{mp^m}&=O\sum\limits_{p>x}\sum\limits_{m=2}^{\infty}\frac{1}{p^m}\\&=O\sum\limits_{p>x}\frac{1}{p(p-1)}\\&=O\sum\limits_{n=x}^{\infty}\frac{1}{n(n-1)}\\&=O\left(\frac{1}{x}\right)\\&=O\left(\frac{1}{\log x}\right),\end{aligned}\]
\FR{36-6}{(6)} and \FR{36-7}{(7)} obviously prove the relation
\[\sum\limits_{p\leq x}\sum\limits_{m=1}^{\infty}\frac{1}{m}\frac{1}{p^m}=\log\log x+C+O\left(\frac{1}{\log x}\right);\]
this in turn gives
\[\begin{aligned}-\sum\limits_{p\leq x}\log\left(1-\frac{1}{p}\right)&=\log\log x+C+O\left(\frac{1}{\log x}\right),\\\prod\limits_{p\leq x}\left(1-\frac{1}{p}\right)&=e^{-(\log\log x+C)}e^{O\left(\frac{1}{\log x}\right)}\\&=\frac{e^{-C}}{\log x}\left\{1+O\left(\frac{1}{\log x}\right)\right\}\Sic{10}\\&=\frac{e^{-C}}{\log x}+O\left(\frac{1}{\log^2 x}\right),\end{aligned}\]
\Pg{140}and so, to a first approximation,
\[\prod\limits_{p\leq x}\left(1-\frac{1}{p}\right)\sim\frac{e^{-C}}{\log x}.\]

\setcounter{footnote}{0}\PaperStart{11}{10. On the limits of indetermination of the product log q x/x(π(x)-∫ du/(log u)).}
\PartTitle{Chapter Ten.}{On the limits of indetermination of the product $\frac{\log^q x}{x}\left(\pi(x)-\int\limits_{2}^{x}\frac{du}{\log u}\right)$.}

\Sect{37}{§~37.\SourceMark{37}}{The problem explained and the case $q=2$ settled.}{§ 37. The problem explained and the case q=2 settled.}

Since
\[\lim\limits_{x=\infty}\frac{\log x}{x}\int\limits_{2}^{x}\frac{du}{\log u}=1\]
(cf. \Go{\Here-s-4}{§~4}, \FR{4-1}{(1)}), the result reached in \Go{\Here-s-24}{§§~24}--\Go{\Here-s-25}{25} and again in \Go{\Here-s-36}{§~36},
\[\begin{aligned}\liminf\limits_{x=\infty}\frac{\pi(x)\log x}{x}&\leq 1,\\\limsup\limits_{x=\infty}\frac{\pi(x)\log x}{x}&\geq 1,\end{aligned}\]
can also be put this way:
\[\begin{aligned}\liminf\limits_{x=\infty}\frac{\log x}{x}\left(\pi(x)-\int\limits_{2}^{x}\frac{du}{\log u}\right)&\leq 0,\\\limsup\limits_{x=\infty}\frac{\log x}{x}\left(\pi(x)-\int\limits_{2}^{x}\frac{du}{\log u}\right)&\geq 0.\end{aligned}\]
I now want to show that this same fact—that $0$ belongs to the interval of the limits of indetermination (and hence, in particular, that the limit, if it exists, is $=0$)—holds for every constant $q$ for the product
\[\frac{\log^q x}{x}\left(\pi(x)-\int\limits_{2}^{x}\frac{du}{\log u}\right);\]
that is, I want to prove the following

\Pg{141}\textbf{Theorem:}
\[\begin{aligned}\liminf\limits_{x=\infty}\frac{\log^q x}{x}\left(\pi(x)-\int\limits_{2}^{x}\frac{du}{\log u}\right)&\leq 0,\\\limsup\limits_{x=\infty}\frac{\log^q x}{x}\left(\pi(x)-\int\limits_{2}^{x}\frac{du}{\log u}\right)&\geq 0.\end{aligned}\]

\textbf{Preliminary remarks:} For $q<1$ this would be nothing new: since
\[\pi(x)=O\left(\frac{x}{\log x}\right),\]
the limit of the product is then $0$.

What is to be proved, then, is that for every $q>1$ and every $\delta>0$, beyond any bound $\xi$ we can find an $x=x_1(q,\delta,\xi)$ for which
\FA{37-1}\[\pi(x)>\int\limits_{2}^{x}\frac{du}{\log u}-\frac{\delta x}{\log^q x},\tag{1}\]
and also an $x=x_2(q,\delta,\xi)>\xi$ for which
\FA{37-2}\[\pi(x)<\int\limits_{2}^{x}\frac{du}{\log u}+\frac{\delta x}{\log^q x}.\tag{2}\]

By the way, \FR{37-1}{(1)} and \FR{37-2}{(2)} can then of course also be satisfied simultaneously beyond any point $\xi$; for since the function $\pi(x)$ has only jumps of size
\[1=o\left(\frac{x}{\log^q x}\right),\]
it can be greater than the right-hand side of \FR{37-1}{(1)} time and again and less than the right-hand side of \FR{37-2}{(2)} time and again only if it lies between the two right-hand sides time and again.

Because of the difficulty of the proof, I want to take the case $q=2$ first in this section; then of course we need only prove the theorem for every integer $q>2$, since its validity for one $q$ implies its validity for every smaller $q$.

1. We are to prove that time and again
\[\pi(x)<\int\limits_{2}^{x}\frac{du}{\log u}+\frac{\delta x}{\log^2 x}.\]
\Pg{142}Suppose this is not true. Then from a certain point on we would always have
\[\pi(x)\geq\int\limits_{2}^{x}\frac{du}{\log u}+\frac{\delta x}{\log^2 x},\]
and so from a certain point on
\[\pi(x)>\sum\limits_{n=2}^{x}\frac{1}{\log n}+\frac{\delta x}{2\log^2 x}.\]

For $s>1$ we have, by \Go{\Here-s-33}{§~33},
\[-\frac{\zeta'(s)}{\zeta(s)}=\sum\limits_{p}\frac{\log p}{p^s}+\sum\limits_{n=1}^{\infty}\frac{c_n}{n^s},\]
where
\[\sum\limits_{n=1}^{\infty}\frac{c_n}{n^s}\]
converges for $s>\frac{1}{2}$.

If we put
\[\pi(n)-\pi(n-1)=a_n,\]
then for $s>1$ we have
\[\begin{aligned}\sum\limits_{n=2}^{\infty}\frac{a_n\log n}{n^s}&=\sum\limits_{p}\frac{\log p}{p^s}\\&=-\frac{\zeta'(s)}{\zeta(s)}-\sum\limits_{n=1}^{\infty}\frac{c_n}{n^s}\end{aligned}\]
and
\FA{37-3}\[\sum\limits_{n=2}^{\infty}\left(a_n-\frac{1}{\log n}\right)\frac{\log n}{n^s}=-\frac{\zeta'(s)}{\zeta(s)}-\zeta(s)-\sum\limits_{n=1}^{\infty}\frac{c_n}{n^s}+1.\tag{3}\]

I claim that the right-hand side of \FR{37-3}{(3)} has a limit for $s=1$, that is, that
\[\lim\limits_{s=1}\left(\frac{\zeta'(s)}{\zeta(s)}+\zeta(s)\right)\]
exists. In view of
\[\frac{\zeta'(s)}{\zeta(s)}+\zeta(s)=\frac{(s-1)\zeta'(s)+(s-1)\zeta^2(s)}{(s-1)\zeta(s)},\]
and recalling that
\[\lim\limits_{s=1}(s-1)\zeta(s)=1,\]
\Pg{143}I need only prove that
\FA{37-4}\[\lim\limits_{s=1}((s-1)\zeta'(s)+(s-1)\zeta^2(s)) \tag{4}\]
exists.

By what was proved at the end of \Go{\Here-s-30}{§~30},
\FA{37-5}\[\lim\limits_{s=1}\frac{d}{ds}\{(s-1)\zeta(s)\}=\lim\limits_{s=1}\{(s-1)\zeta'(s)+\zeta(s)\} \tag{5}\]
exists, as does\footnote{Indeed, for the $h(s)$ at the end of \Go{\Here-s-30}{§~30}, which, among other things, has the value 1 at the point $s=1$ and equals $(s-1)\zeta(s)$ for $s>1$,
\[\lim\limits_{s=1}\frac{h(s)-h(1)}{s-1}=h'(1)\]
exists.} the limit of the quotient that takes the form $\frac{0}{0}$:
\[\lim\limits_{s=1}\frac{(s-1)\zeta(s)-1}{s-1}=\lim\limits_{s=1}\left(\zeta(s)-\frac{1}{s-1}\right);\]
hence, since
\[(s-1)\zeta^2(s)-\zeta(s)=\frac{(s-1)\zeta(s)-1}{s-1}\cdot(s-1)\zeta(s),\]
the limit
\FA{37-6}\[\lim\limits_{s=1}((s-1)\zeta^2(s)-\zeta(s)) \tag{6}\]
exists, and so, on adding the expressions \FR{37-5}{(5)} and \FR{37-6}{(6)}, we see that the limit \FR{37-4}{(4)} exists.

We have thus proved that the right-hand side of \FR{37-3}{(3)} has a limit for $s=1$. The same therefore holds for the left-hand side. If we put
\[\sum\limits_{n=2}^{x}\left(a_n-\frac{1}{\log n}\right)=R(x),\]
we can also write it as follows:
\[\sum\limits_{n=2}^{\infty}(R(n)-R(n-1))\frac{\log n}{n^s}=\sum\limits_{n=2}^{\infty}R(n)\left(\frac{\log n}{n^s}-\frac{\log(n+1)}{(n+1)^s}\right).\]
Hence
\FA{37-7}\[\lim\limits_{s=1}\sum\limits_{n=2}^{\infty}R(n)\left(\frac{\log n}{n^s}-\frac{\log(n+1)}{(n+1)^s}\right) \tag{7}\]
exists.

Now suppose --- this was the assumption to be reduced ad absurdum --- that for all $x\geq N$ (where $N$ is an integer)
\[R(x)>\frac{\delta x}{2\log^2 x}.\]
\Pg{144}Choose $N$ to be $\geq 3$ so that for $n\geq N$ the expression in parentheses in \FR{37-7}{(7)} is always positive.\footnote{Indeed,
\[\begin{aligned}\frac{d}{du}\frac{\log u}{u^s}&=\frac{1}{u^{s+1}}-\frac{s\log u}{u^{s+1}}\\&<0\end{aligned}\]
for $u>e^{\frac{1}{s}}$, and so certainly for $u>e$, whatever $s>1$ may be.} Then
\[\begin{aligned}{}&\sum\limits_{n=N}^{\infty}R(n)\left(\frac{\log n}{n^s}-\frac{\log(n+1)}{(n+1)^s}\right)>\frac{\delta}{2}\sum\limits_{n=N}^{\infty}\frac{n}{\log^2 n}\left(\frac{\log n}{n^s}-\frac{\log(n+1)}{(n+1)^s}\right)\\&\quad=\frac{\delta}{2}\sum\limits_{n=N}^{\infty}\frac{\log n}{n^s}\left(\frac{n}{\log^2 n}-\frac{n-1}{\log^2(n-1)}\right)+\frac{\delta}{2}\frac{(N-1)\log N}{N^s\log^2(N-1)}.\end{aligned}\]
Now
\[\begin{aligned}\frac{n}{\log^2 n}-\frac{(n-1)}{\log^2(n-1)}&=\int\limits_{n-1}^{n}\frac{d}{du}\left(\frac{u}{\log^2 u}\right)du\\&=\int\limits_{n-1}^{n}\left(\frac{1}{\log^2 u}-\frac{2}{\log^3 u}\right)du\\&=\int\limits_{n-1}^{n}\frac{1-\frac{2}{\log u}}{\log^2 u}\,du,\end{aligned}\]
so for every $n\geq N$, if $N>e^4+1$ (as we may assume), we get
\[\begin{aligned}{}&>\frac{1}{2}\int\limits_{n-1}^{n}\frac{du}{\log^2 u}\\&>\frac{1}{2}\frac{1}{\log^2 n},\end{aligned}\]
and hence
\FA{37-8}\[\sum\limits_{n=N}^{\infty}R(n)\left(\frac{\log n}{n^s}-\frac{\log(n+1)}{(n+1)^s}\right)>\frac{\delta}{4}\sum\limits_{n=N}^{\infty}\frac{1}{n^s\log n}. \tag{8}\]
But as $s$ decreases to 1, the right-hand side of \FR{37-8}{(8)} grows beyond all bounds --- contrary to the existence of \FR{37-7}{(7)}; for given $G$ we have, for suitable $x$,
\[\sum\limits_{n=N}^{x}\frac{1}{n\log n}>G,\]
\Pg{145}and hence by comparison
\[\begin{aligned}\sum\limits_{n=N}^{\infty}\frac{1}{n^s\log n}&>\sum\limits_{n=N}^{x}\frac{1}{n^s\log n}\\\liminf\limits_{s=1}\sum\limits_{n=N}^{\infty}\frac{1}{n^s\log n}&\geq\lim\limits_{s=1}\sum\limits_{n=N}^{x}\frac{1}{n^s\log n}\\&>G.\end{aligned}\]

2. From
\[\pi(x)\leq\int\limits_{2}^{x}\frac{du}{\log u}-\frac{\delta x}{\log^2 x}\qquad(x\geq\xi)\]
we get the contradiction in just the same way, since from a certain point on we would have
\[R(n)<-\frac{\delta n}{2\log^2 n}.\]

This proves the theorem in the special case $q=2$.

\Sect{38}{§~38.\SourceMark{38}}{A lemma from differential calculus.}{§ 38. A lemma from differential calculus.}

For the general proof I need the following

\textbf{Theorem:} {\itshape Let $h(s)$ be defined for $s>0$ and be differentiable arbitrarily often; if for $s>1$ we put
\[g(s)=\frac{h(s)-h(1)}{s-1},\]
then for every $\nu\geq 0$ the limit
\[\lim\limits_{s=1}g^{(\nu)}(s)\]
exists as $s$ decreases to 1.\par}

\textbf{Proof:} For $s>1$, Taylor's theorem with a \Example{125}remainder term of order $(\nu+2)$ gives
\FA{38-1}\[h(s)=h(1)+\frac{s-1}{1!}h'(1)+\cdots+\frac{(s-1)^{\nu+1}}{(\nu+1)!}h^{(\nu+1)}(1)+\psi(s), \tag{1}\]
where
\[\psi(s)=\frac{(s-1)^{\nu+2}}{(\nu+2)!}h^{(\nu+2)}(1+\Theta_0(s-1))\qquad(0<\Theta_0<1);\]
the function $\psi(s)$ defined by \FR{38-1}{(1)} is \Pg{146}differentiable arbitrarily often for $s>0$. Applying Taylor's theorem with a remainder term of order $(\nu+1)$ to $h'(s)$ gives
\[h'(s)=h'(1)+\frac{s-1}{1!}h''(1)+\cdots+\frac{(s-1)^{\nu}}{\nu!}h^{(\nu+1)}(1)+\psi'(s),\]
where the remainder term $\psi'(s)$ must be the derivative of the old remainder term $\psi(s)$, and in fact
\[\psi'(s)=\frac{(s-1)^{\nu+1}}{(\nu+1)!}h^{(\nu+2)}(1+\Theta_1(s-1))\qquad(0<\Theta_1<1).\]
Applying it to $h''(s)$ with a remainder term of order $\nu$ gives
\[h''(s)=h''(1)+\frac{s-1}{1!}h'''(1)+\cdots+\frac{(s-1)^{\nu-1}}{(\nu-1)!}h^{(\nu+1)}(1)+\psi''(s),\]
where
\[\psi''(s)=\frac{(s-1)^{\nu}}{\nu!}h^{(\nu+2)}(1+\Theta_2(s-1))\qquad(0<\Theta_2<1),\]
and so on up to
\[h^{(\nu)}(s)=h^{(\nu)}(1)+\frac{s-1}{1!}h^{(\nu+1)}(1)+\psi^{(\nu)}(s),\]
where
\[\psi^{(\nu)}(s)=\frac{(s-1)^2}{2!}h^{(\nu+2)}(1+\Theta_{\nu}(s-1))\qquad(0<\Theta_{\nu}<1).\]

Now for $s>1$ we have
\[\begin{aligned}g^{(\nu)}(s)&=\frac{d^{\nu}}{ds^{\nu}}\left(\frac{h(s)-h(1)}{s-1}\right)\\&=\frac{d^{\nu}}{ds^{\nu}}\left(h'(1)+\frac{s-1}{2!}h''(1)+\cdots+\frac{(s-1)^{\nu}}{(\nu+1)!}h^{(\nu+1)}(1)+\frac{\psi(s)}{s-1}\right).\end{aligned}\]
Here
\[\lim\limits_{s=1}\frac{d^{\nu}}{ds^{\nu}}\left(h'(1)+\frac{s-1}{2!}h''(1)+\cdots+\frac{(s-1)^{\nu}}{(\nu+1)!}h^{(\nu+1)}(1)\right)=\frac{h^{(\nu+1)}(1)}{\nu+1};\]
in the general term on the right-hand side of
\[\frac{d^{\nu}}{ds^{\nu}}\left(\frac{\psi(s)}{s-1}\right)=\psi^{(\nu)}(s)\frac{1}{s-1}-\binom{\nu}{1}\psi^{(\nu-1)}(s)\frac{1}{(s-1)^2}+\cdots+(-1)^{\nu}\psi(s)\frac{\nu!}{(s-1)^{\nu+1}}\]
we have
\[\begin{aligned}{}&\frac{\psi^{(\varrho)}(s)}{(s-1)^{\nu-\varrho+1}}=\frac{s-1}{(\nu-\varrho+2)!}h^{(\nu+2)}(1+\Theta_{\varrho}(s-1))\qquad\left(\begin{gathered}\varrho=0,\cdots,\nu\\0<\Theta_{\varrho}<1\end{gathered}\right)\\&\lim\limits_{s=1}\frac{\psi^{(\varrho)}(s)}{(s-1)^{\nu-\varrho+1}}=0.\end{aligned}\]
Therefore
\[\lim\limits_{s=1}\frac{d^{\nu}}{ds^{\nu}}\left(\frac{\psi(s)}{s-1}\right)=0,\]
\Pg{147}so
\[\lim_{s=1} g^{(\nu)}(s)\]
exists $\left(\text{and } = \frac{h^{(\nu+1)}(1)}{\nu+1}\right)$.

\Sect{39}{§~39.\SourceMark{39}}{The general case settled.}{§ 39. The general case settled.}

From equation \FR{37-3}{(3)} of \Go{\Here-s-37}{§~37}, valid for $s > 1$,
\[\sum\limits_{n=2}^{\infty}\left(a_n - \frac{1}{\log n}\right)\frac{\log n}{n^s} = -\frac{\zeta'(s)}{\zeta(s)} - \zeta(s) - \sum\limits_{n=1}^{\infty}\frac{c_n}{n^s} + 1,\]
we get for $s > 1$ and every integer $q > 2$, by differentiating $(q-2)$ times,
\FA{39-1}\[\sum\limits_{n=2}^{\infty}\left(a_n - \frac{1}{\log n}\right)\frac{\log^{q-1} n}{n^s} = (-1)^{q-1}\frac{d^{q-2}}{ds^{q-2}}\left(\frac{\zeta'(s)}{\zeta(s)} + \zeta(s)\right) + \sum\limits_{n=1}^{\infty}\frac{C_n}{n^s}, \tag{1}\]
where the last series on the right converges for $s > \frac{1}{2}$ and so has a limit as $s$ decreases to 1. I claim that
\FA{39-2}\[\lim_{s=1}\frac{d^{q-2}}{ds^{q-2}}\left(\frac{\zeta'(s)}{\zeta(s)} + \zeta(s)\right) \tag{2}\]
exists as well; since
\[\frac{\zeta'(s)}{\zeta(s)} + \zeta(s) = \frac{(s-1)\zeta'(s) + (s-1)\zeta^2(s)}{(s-1)\zeta(s)},\]
and since the existence of
\[\lim_{s=1}\frac{d^{\nu}}{ds^{\nu}}((s-1)\zeta(s))\]
for every $\nu$ was established in \Go{\Here-s-30}{§~30}, I now need only prove that for every $\nu$ the limit
\[\lim_{s=1}\frac{d^{\nu}}{ds^{\nu}}((s-1)\zeta'(s) + (s-1)\zeta^2(s))\]
exists.

We have
\[\begin{aligned}(s-1)\zeta'(s) + (s-1)\zeta^2(s) &= (s-1)\zeta'(s) + \zeta(s) + \{(s-1)\zeta(s) - 1\}\zeta(s)\\ &= \frac{d}{ds}\{(s-1)\zeta(s)\} + \{(s-1)\zeta(s) - 1\}\zeta(s).\end{aligned}\]
So I need only prove, for every $\nu$, that
\[\lim_{s=1}\frac{d^{\nu}}{ds^{\nu}}(\{(s-1)\zeta(s) - 1\}\zeta(s))\]
exists.

\Pg{148}Since
\[\{(s-1)\zeta(s) - 1\}\zeta(s) = \left(\zeta(s) - \frac{1}{s-1}\right)(s-1)\zeta(s),\]
it remains only to prove that
\FA{39-3}\[\lim_{s=1}\frac{d^{\nu}}{ds^{\nu}}\left(\zeta(s) - \frac{1}{s-1}\right) \tag{3}\]
exists.

This follows from the theorem in \Go{\Here-s-38}{§~38} if we apply it to the function $h(s)$ from the end of \Go{\Here-s-30}{§~30}, which, among other things, was
\[= (s-1)\zeta(s)\]
for $s > 1$ and has the value 1 for $s = 1$, and which does indeed satisfy the hypotheses of that theorem. Since
\[\begin{aligned}g(s) &= \frac{(s-1)\zeta(s) - 1}{s-1}\\ &= \zeta(s) - \frac{1}{s-1},\end{aligned}\]
the limit \FR{39-3}{(3)} exists, and hence so does the limit \FR{39-2}{(2)}.

By \FR{39-1}{(1)}, therefore, for every $q \geq 2$ the limit
\FA{39-4}\[\lim_{s=1}\sum\limits_{n=2}^{\infty}\left(a_n - \frac{1}{\log n}\right)\frac{\log^{q-1} n}{n^s} = \lim_{s=1}\sum\limits_{n=2}^{\infty} R(n)\left(\frac{\log^{q-1} n}{n^s} - \frac{\log^{q-1}(n+1)}{(n+1)^s}\right) \tag{4}\]
exists. Now if for all sufficiently large $x$ we had
\[\pi(x) \geq \int\limits_{2}^{x}\frac{du}{\log u} + \frac{\delta x}{\log^q x}\]
or
\[\pi(x) \leq \int\limits_{2}^{x}\frac{du}{\log u} - \frac{\delta x}{\log^q x},\]
then for all integers $n \geq N$ we would have
\FA{39-5}\[R(n) > \frac{\delta}{2}\frac{n}{\log^q n} \tag{5}\]
or
\FA{39-6}\[R(n) < -\frac{\delta}{2}\frac{n}{\log^q n}, \tag{6}\]
respectively. Choose $N$ to be $> e^{q-1}$ so that for $s > 1$, $n \geq N$ we always have
\[\frac{\log^{q-1} n}{n^s} - \frac{\log^{q-1}(n+1)}{(n+1)^s} > 0\]
\Pg{149}\footnote{Indeed,
\[\begin{aligned}\frac{d}{du}\frac{\log^{q-1} u}{u^s} &= \frac{(q-1)\log^{q-2} u}{u^{s+1}} - \frac{s\log^{q-1} u}{u^{s+1}}\\ &< 0\end{aligned}\]
for
\[u > e^{\frac{q-1}{s}},\]
and so certainly for all $s > 1$ when
\[u > e^{q-1}.\]
}. Then in either case, \FR{39-5}{(5)} or \FR{39-6}{(6)}, we would have
\[\begin{aligned}{}&\left|\sum\limits_{n=N}^{\infty} R(n)\left(\frac{\log^{q-1} n}{n^s} - \frac{\log^{q-1}(n+1)}{(n+1)^s}\right)\right| > \frac{\delta}{2}\sum\limits_{n=N}^{\infty}\frac{n}{\log^q n}\left(\frac{\log^{q-1} n}{n^s} - \frac{\log^{q-1}(n+1)}{(n+1)^s}\right)\\ &\qquad = \frac{\delta}{2}\sum\limits_{n=N}^{\infty}\frac{\log^{q-1} n}{n^s}\left(\frac{n}{\log^q n} - \frac{n-1}{\log^q(n-1)}\right) + \frac{\delta}{2}\frac{(N-1)\log^{q-1} N}{N^s\log^q(N-1)}.\end{aligned}\]
Now if we also assume that $N$ is $> e^{2q} + 1$, then for $u \geq N - 1$ we have
\[\frac{q}{\log u} < \frac{1}{2},\]
so that
\[\begin{aligned}\frac{n}{\log^q n} - \frac{(n-1)}{\log^q(n-1)} &= \int\limits_{n-1}^{n}\frac{d}{du}\frac{u}{\log^q u}\,du\\ &= \int\limits_{n-1}^{n}\left(\frac{1}{\log^q u} - \frac{q}{\log^{q+1} u}\right)du\\ &> \frac{1}{2}\int\limits_{n-1}^{n}\frac{1}{\log^q u}\,du\\ &> \frac{1}{2\log^q n}\end{aligned}\]
and hence
\[\begin{aligned}\left|\sum\limits_{n=N}^{\infty} R(n)\left(\frac{\log^{q-1} n}{n^s} - \frac{\log^{q-1}(n+1)}{(n+1)^s}\right)\right| &> \frac{\delta}{2}\sum\limits_{n=N}^{\infty}\frac{\log^{q-1} n}{n^s}\frac{1}{2\log^q n}\\ &= \frac{\delta}{4}\sum\limits_{n=N}^{\infty}\frac{1}{n^s\log n}.\end{aligned}\]
Since
\[\sum\limits_{n=2}^{\infty}\frac{1}{n\log n}\]
\Pg{150}diverges, this contradicts the existence of the limit on the right-hand side of \FR{39-4}{(4)}.

This proves the theorem of \Go{\Here-s-37}{§~37} in general and at the same time establishes the important consequences that were drawn from it in \Go{\Here-s-4}{§~4}:

1. If in
\[\pi(x) = \frac{x}{\log x - A(x)}\]
the limit
\[\lim_{x=\infty} A(x)\]
exists, then
\[\lim_{x=\infty} A(x) = 1.\]

2. For every integer $q \geq 1$ we have
\[\limsup_{x=\infty}\frac{\log^q x}{x}\left(\pi(x) - \left(\frac{x}{\log x} + \cdots + \frac{(q-1)!\,x}{\log^q x}\right)\right) \geq 0\]
and
\[\liminf_{x=\infty}\frac{\log^q x}{x}\left(\pi(x) - \left(\frac{x}{\log x} + \cdots + \frac{(q-1)!\,x}{\log^q x}\right)\right) \leq 0.\]

\OpenPart{part-3}{\Pg{151}Part Three.}{Application of the elements of the theory of functions of a complex variable.}{Part Three. Application of the elements of the theory of functions of a complex variable}

\setcounter{footnote}{0}\PaperStart{12}{11. Properties of the zeta function.}
\PartTitle{Chapter Eleven.}{Properties of the zeta function.}

\Sect{40}{§~40.\SourceMark{40}}{Introduction of the zeta function.}{§ 40. Introduction of the zeta function.}

I begin by recalling a fundamental theorem due to Weierstrass, which can be proved very quickly, for example, with the help of Cauchy's integral theorem\footnote{Such a proof is given, for example, in H. Burkhardt, \emph{Einführung in die Theorie der analytischen Funktionen einer komplexen Veränderlichen}, 3rd ed., Leipzig (Veit; 1908), pp. 161--163.}:

\textbf{Theorem:} {\itshape If
\[f_1(s), f_2(s), \cdots, f_n(s), \cdots\]
are infinitely many \Example{6}analytic functions of the complex variable $s$, regular in the circle $|s - s_0| < r$, and
\[\sum\limits_{n=1}^{\infty} f_n(s) = f(s)\]
converges uniformly for $|s - s_0| < r$, then $f(s)$ is a regular analytic function there, so it is certainly differentiable arbitrarily often; moreover, for every $\nu = 1, 2, \cdots$, the series
\[\sum\limits_{n=1}^{\infty} \frac{d^{\nu} f_n(s)}{ds^{\nu}} = \sum\limits_{n=1}^{\infty} f_n^{(\nu)}(s)\]
converges there and
\[= f^{(\nu)}(s).\]
\par}

In particular, this theorem gives the following: If the hypothesis of uniform convergence is satisfied in some circular \Pg{152}\Example{144}neighborhood of every point of a connected \Example{17}region in which the $f_n(s)$ are assumed to be regular (a half-plane, for example), then $f(s)$ is regular in that region and there
\[f^{(\nu)}(s) = \sum\limits_{n=1}^{\infty} f_n^{(\nu)}(s).\]

I always write the complex variable $s$ $= \sigma + ti$, that is, by $\sigma$ I mean its real part.

As a first application of the theorem I consider the sequence of functions
\[f_n(s) = \frac{1}{n^s} \qquad (n = 1, 2, \cdots),\]
where by $n^s$ I mean the entire transcendental function $e^{s \log n}$, in which $\log n$ denotes the real value of the logarithm. Then $f_n(s)$ too is an entire transcendental function, and hence certainly regular for every $n$ in every region. We have
\[\begin{aligned} |n^s| &= |n^{\sigma + ti}| \\ &= |e^{\log n (\sigma + ti)}| \\ &= e^{\log n \cdot \sigma} \\ &= n^{\sigma},\end{aligned}\]
so
\FA{40-1}\[\sum\limits_{n=1}^{\infty} \frac{1}{n^s} \tag{1}\]
converges (absolutely) for\footnote{This notation $\sigma > 1$ thus means: In the half-plane $\Re(s) > 1$.} $\sigma > 1$; for $\sigma > 1 + \delta$, where $\delta > 0$ is fixed, we have for all $n = 1, 2, \cdots$
\[\left| \frac{1}{n^s} \right| \leq \frac{1}{n^{1+\delta}},\]
so \FR{40-1}{(1)} converges uniformly. Thus \FR{40-1}{(1)} defines a function of $s$ regular for $\sigma > 1 + \delta$, that is, since $\delta > 0$ was arbitrary, regular for $\sigma > 1$. Let us denote it by $\zeta(s)$. The zeta function is thus defined in the half-plane $\sigma > 1$ by the series
\[\zeta(s) = \sum\limits_{n=1}^{\infty} \frac{1}{n^s},\]
and in that same half-plane we have
\[\zeta^{(\nu)}(s) = (-1)^{\nu} \sum\limits_{n=1}^{\infty} \frac{\log^{\nu} n}{n^s},\]
\Pg{153}since of course
\[\begin{aligned} \frac{d}{ds} \frac{1}{n^s} &= \frac{d}{ds} e^{-s \log n} \\ &= e^{-s \log n} (-\log n) \\ &= -\frac{\log n}{n^s}.\end{aligned}\]

\Sect{41}{§~41.\SourceMark{41}}{Representation of the zeta function as a product, with consequences.}{§ 41. Representation of the zeta function as a product, with consequences.}

In \Go{\Here-s-33}{§~33} we already had, for $s > 1$, the identity
\FA{41-1}\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{1}{n^s} &= \zeta(s) \\ &= \prod\limits_{p} \frac{1}{1 - \frac{1}{p^s}}.\end{aligned} \tag{1}\]

\textbf{Theorem:} {\itshape The identity \FR{41-1}{(1)} holds for $\sigma > 1$.\par}

\textbf{Proof:} First, it is clear that for $\sigma > 1$ the infinite product converges to a nonzero value, since by
\[\left| \frac{1}{p^s} \right| = \frac{1}{p^{\sigma}}\]
the series
\[\sum\limits_{p} \frac{1}{p^s}\]
converges absolutely, and no term $\frac{1}{p^s}$ has the value 1.

Since
\[\begin{aligned} \left| \frac{1}{p^s} \right| &\leq \frac{1}{2^{\sigma}} \\ &< \frac{1}{2},\end{aligned}\]
we have
\[\frac{1}{1 - \frac{1}{p^s}} = 1 + \frac{1}{p^s} + \frac{1}{p^{2s}} + \cdots.\]
Therefore, by the absolute convergence of this series and the relation
\[n_1^s \, n_2^s = (n_1 n_2)^s,\]
which \Pg{154}obviously holds for $n_1 > 0$, $n_2 > 0$, we have
\[\begin{aligned} \prod\limits_{p \leq x} \frac{1}{1 - \frac{1}{p^s}} &= \prod\limits_{p \leq x} \left( 1 + \frac{1}{p^s} + \frac{1}{p^{2s}} + \cdots \right) \\ &= \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{1}{n^s},\end{aligned}\]
where $n$ runs through all numbers whose prime factors are all $\leq x$. Hence
\[\begin{aligned} \prod\limits_{p \leq x} \frac{1}{1 - \frac{1}{p^s}} - \sum\limits_{n=1}^{x} \frac{1}{n^s} &= \sideset{}{'}\sum\limits_{n=x+1}^{\infty} \frac{1}{n^s}, \\ \left| \prod\limits_{p \leq x} \frac{1}{1 - \frac{1}{p^s}} - \sum\limits_{n=1}^{x} \frac{1}{n^s} \right| &< \sum\limits_{n=x+1}^{\infty} \frac{1}{n^{\sigma}}, \\ \lim\limits_{x = \infty} \left( \prod\limits_{p \leq x} \frac{1}{1 - \frac{1}{p^s}} - \sum\limits_{n=1}^{x} \frac{1}{n^s} \right) &= 0, \\ \prod\limits_{p} \frac{1}{1 - \frac{1}{p^s}} &= \sum\limits_{n=1}^{\infty} \frac{1}{n^s} \\ &= \zeta(s).\end{aligned}\]

In particular, this theorem shows that $\zeta(s)$ has no zero in the half-plane $\sigma > 1$.

As in \Go{\Here-s-33}{§~33} for $s > 1$, I now prove, more generally, the following

\textbf{Theorem:} {\itshape For $\sigma > 1$ we have
\[\begin{aligned} -\frac{\zeta'(s)}{\zeta(s)} &= \sum\limits_{p, m} \frac{\log p}{p^{ms}} \\ &= \sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^s}.\end{aligned}\]
\par}

Because of absolute convergence, the order of the terms in $\sum\limits_{p, m}$ does not matter.

\textbf{Proof:} For $|u| < 1$ we have
\[\frac{1}{1 - u} = e^{u + \frac{u^2}{2} + \cdots + \frac{u^m}{m} + \cdots},\]
so for all primes $p$ and $\sigma > 1$ we have
\[\frac{1}{1 - \frac{1}{p^s}} = e^{\sum\limits_{m=1}^{\infty} \frac{1}{m} \frac{1}{p^{ms}}},\]
\Pg{155}and hence, by the preceding theorem, for $\sigma > 1$
\[\begin{aligned} \zeta(s) &= \prod\limits_{p} \frac{1}{1 - \frac{1}{p^s}} \\ &= e^{\sum\limits_{p} \sum\limits_{m=1}^{\infty} \frac{1}{m} \frac{1}{p^{ms}}} \\ &= e^{\sum\limits_{p,m} \frac{1}{m} \frac{1}{p^{ms}}},\end{aligned}\]
where the double series in the exponent converges absolutely (since the series of absolute values is the same series for the real variable $\sigma$), so its terms may be arranged in any order. The series in the exponent can be arranged, for example, in order of increasing $p^m$; then it is a singly infinite series, namely
\[\sum\limits_{n=2}^{\infty} \frac{\Lambda(n)}{\log n \cdot n^s},\]
which converges uniformly for $\sigma > 1 + \delta$ $(\delta > 0)$ (because its terms in absolute value are $\leq$ the terms for $1 + \delta$), and we get\footnote{Note that now --- although it would be very easy --- I do not need to establish the convergence of the series of derivatives separately, and that --- for the time being --- I am avoiding the symbol $\log \zeta(s)$ in this “logarithmic differentiation” in the complex case.} for $\sigma > 1$
\[\begin{aligned} \zeta'(s) &= e^{\sum\limits_{p,m} \frac{1}{m} \frac{1}{p^{ms}}} \frac{d}{ds} \sum\limits_{p,m} \frac{1}{m} \frac{1}{p^{ms}} \\ &= \zeta(s) \cdot \left( - \sum\limits_{p,m} \frac{\log p}{p^{ms}} \right), \\ - \frac{\zeta'(s)}{\zeta(s)} &= \sum\limits_{p,m} \frac{\log p}{p^{ms}} \\ &= \sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^s} \\ &= \sum\limits_{p} \frac{\log p}{p^s} + \sum\limits_{p} \frac{\log p}{p^{2s}} + \cdots \\ &= \sum\limits_{p} \frac{\log p}{p^s - 1}.\end{aligned}\]

\Sect{42}{\Pg{156}§~42.\SourceMark{42}}{First method of continuing $\zeta(s)$ beyond the line $\sigma = 1$ as far as the imaginary axis $\sigma = 0$.}{§ 42. First method of continuing ζ(s) beyond the line σ= 1 as far as the imaginary axis σ= 0.}

The question now is whether $\zeta(s)$ can be \Example{40}continued beyond the line $\sigma = 1$ or not. Although we know from \Go{\Here-s-31}{§~31} that as $s$ decreases to 1,
\[\lim\limits_{s=1} (s - 1) \zeta(s) = 1,\]
we must not conclude from this that $s = 1$ is a pole of the first order with residue 1. All we are entitled to say is this: $s = 1$ is certainly not a regular point; if $s = 1$ is a pole (which in turn requires that \Example{42}continuation across the line $\sigma = 1$ be possible near the point $s = 1$), it is a pole of the first order with residue 1.

I will first prove that the latter is indeed the case, using the Dirichlet series
\FA{42-1}\[1 - \frac{1}{2^s} + \frac{1}{3^s} - \frac{1}{4^s} + \cdots, \tag{1}\]
which we have already considered and which converges for real $s > 0$. This series is obviously absolutely convergent for $\sigma > 1$, uniformly convergent for $\sigma > 1 + \delta$ $(\delta > 0)$, and for $\sigma > 1$ its sum
\[\begin{aligned}{}&= \left( 1 - \frac{2}{2^s} \right) \zeta(s) \\ &= (1 - 2^{1-s}) \zeta(s);\end{aligned}\]
indeed, for $\sigma > 1$ we have
\[\begin{array}{rllll} \left( 1 - \frac{2}{2^s} \right) \zeta(s) = 1 & + \frac{1}{2^s} & + \frac{1}{3^s} & + \frac{1}{4^s} & + \cdots \\ & - \frac{2}{2^s} & & - \frac{2}{4^s} & - \cdots \\ = 1 & - \frac{1}{2^s} & + \frac{1}{3^s} & - \frac{1}{4^s} & + \cdots.\end{array}\]

I now claim that \FR{42-1}{(1)} converges for $\sigma > 0$, and that it converges uniformly in some neighborhood of every point in this half-plane; this ensures that \FR{42-1}{(1)} represents a regular function for $\sigma > 0$. But to prove this, rather than play hide-and-seek, I will prove at once the general theorems on Dirichlet series that lie behind it.

\Pg{157}By a Dirichlet series I now mean a series
\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s},\]
where the coefficients $a_n$ and the variable $s$ are complex.

\textbf{Theorem:} {\itshape Suppose that
\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
converges for $s = s_0$, or even just that
\[\sum\limits_{n=1}^{x} \frac{a_n}{n^{s_0}} = O(1).\]
Then the series converges for all $s$ whose real part $\sigma$ is greater than the real part $\sigma_0$ of $s_0 = \sigma_0 + t_0 i$, and it converges uniformly in the rectangle
\[\sigma_0 + \delta \leq \sigma \leq \omega, \; -T \leq t \leq T,\]
where $\delta > 0$, $\omega > \sigma_0 + \delta$, $T > 0$, and otherwise $\delta, \omega, T$ are arbitrary but fixed. Consequently, since every point of the half-plane $\sigma > \sigma_0$ can be enclosed in such a rectangle, the series defines a regular analytic function for $\sigma > \sigma_0$.\par}

\textbf{Proof:} If we put
\[\sum\limits_{n=1}^{x} \frac{a_n}{n^{s_0}} = S(x),\]
then for integers $v, w$ $(w \geq v \geq 1)$ we have
\[\begin{aligned} \sum\limits_{n=v}^{w} \frac{a_n}{n^s} &= \sum\limits_{n=v}^{w} \frac{S(n) - S(n-1)}{n^{s-s_0}} \\ &= \sum\limits_{n=v}^{w} S(n) \left( \frac{1}{n^{s-s_0}} - \frac{1}{(n+1)^{s-s_0}} \right) - \frac{S(v-1)}{v^{s-s_0}} + \frac{S(w)}{(w+1)^{s-s_0}}.\end{aligned}\]
By hypothesis, for all $n$ we have
\[|S(n)| < A,\]
and hence for $\sigma > \sigma_0$
\[\left| \sum\limits_{n=v}^{w} \frac{a_n}{n^s} \right| < A \sum\limits_{n=v}^{w} \left| \frac{1}{n^{s-s_0}} - \frac{1}{(n+1)^{s-s_0}} \right| + \frac{A}{v^{\sigma-\sigma_0}} + \frac{A}{w^{\sigma-\sigma_0}}.\]
\Pg{158}Now
\[\frac{1}{n^{s-s_0}} - \frac{1}{(n+1)^{s-s_0}} = (s - s_0) \int\limits_{n}^{n+1} \frac{du}{u^{s-s_0+1}},\]
since of course
\[\begin{aligned} \frac{d}{du} u^{-(s-s_0)} &= \frac{d}{du} e^{-(s-s_0) \log u} \\ &= e^{-(s-s_0) \log u} \cdot \left( - \frac{s - s_0}{u} \right) \\ &= - (s - s_0) u^{-(s-s_0+1)}.\end{aligned}\]
This integral is the integral of a complex-valued function of the real\footnote{Of course, it can also be interpreted as the integral of an analytic function of $u$ (with $s$, $s_0$ constant), which is regular in the half-plane $\Re(u) > 0$, but also in the whole plane cut open by a cut from $u = 0$ to $u = -\infty$ (along the negative real axis). So we could also go from $n$ to $n + 1$ along any other path in this cut-open $u$-plane.} argument $u$. The estimate that applies is this: The absolute value of the integral of a continuous function is at most the length of the \Example{68}path of integration times the maximum of the absolute value of the integrand. The absolute value of the integrand is given by
\[\begin{aligned} \frac{1}{|u^{s-s_0+1}|} &= \frac{1}{u^{\Re(s-s_0)+1}} \\ &\leq \frac{1}{n^{\sigma-\sigma_0+1}};\end{aligned}\]
the path has length 1. Hence
\[\left| \sum\limits_{n=v}^{w} \frac{a_n}{n^s} \right| < A |s - s_0| \sum\limits_{n=v}^{w} \frac{1}{n^{\sigma-\sigma_0+1}} + \frac{A}{v^{\sigma-\sigma_0}} + \frac{A}{w^{\sigma-\sigma_0}}.\]
For fixed $s$ with $\sigma > \sigma_0$, this and the convergence of
\[\sum\limits_{n=1}^{\infty} \frac{1}{n^{\sigma-\sigma_0+1}}\]
show first that, given $\varepsilon > 0$, we have for $w \geq v \geq v_0 = v_0(\varepsilon)$
\[\left| \sum\limits_{n=v}^{w} \frac{a_n}{n^s} \right| < \varepsilon,\]
that is,
\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
\Pg{159}converges. More sharply, for all $s$ in the \Example{50}domain $\sigma_0 + \delta \leq \sigma \leq \omega$, $-T \leq t \leq T$, we get
\[\left|\sum\limits_{n=v}^{w} \frac{a_n}{n^s}\right| < A\,(\omega - \sigma_0 + T + |t_0|) \sum\limits_{n=v}^{w} \frac{1}{n^{1+\delta}} + \frac{A}{v^{\delta}} + \frac{A}{w^{\delta}},\]
where the right-hand side is independent of $s$ and is less than $\varepsilon$ for $w \geq v \geq v_0 = v_0(\varepsilon)$, which proves the stated theorem in full.

A Dirichlet series that converges at one point thus converges at every point lying to its right in terms of the \Example{4}abscissa (that is, the projection onto the real axis). If, then, it converges for every real $s$, it converges for every complex $s$; \textbf{Example:}
\[\sum\limits_{n=1}^{\infty} \frac{\frac{1}{n!}}{n^s}.\]
If it converges for no real $s$, it converges for no complex $s$; \textbf{Example:}
\[\sum\limits_{n=1}^{\infty} \frac{n!}{n^s}.\]
Apart from these two extreme cases, the division (cut) of all real points into points of divergence and points of convergence gives an $\alpha$ such that the series diverges for $s < \alpha$ and converges for $s > \alpha$; it is then divergent in the half-plane $\sigma < \alpha$ and convergent in the half-plane $\sigma > \alpha$. Since (as far as the abscissa is concerned) an $s_0$ can be inserted between $\alpha$ and an $s$ in the half-plane $\sigma > \alpha$, the second part of the preceding theorem shows that the series defines a regular function for $\sigma > \alpha$ and can be differentiated term by term there arbitrarily often.

In the one extreme case $\alpha = -\infty$, the series represents an entire transcendental function and may be differentiated arbitrarily often in the whole plane.

When $\alpha$ is finite, the line $\sigma = \alpha$ is called the \Example{78}line of convergence of the Dirichlet series, and the number $\alpha$ its abscissa of convergence.

Since absolute convergence of a Dirichlet series for $s_0$ immediately implies, by
\[\left|\frac{a_n}{n^s}\right| \leq \left|\frac{a_n}{n^{s_0}}\right|,\]
its absolute convergence for $\Re(s) > \Re(s_0)$, there is likewise a line $\sigma = \beta$ such that (apart from the extreme \Pg{160}cases $\beta = -\infty$ and $\beta = \infty$) the series does not converge absolutely for $\sigma < \beta$ and converges absolutely for $\sigma > \beta$, and as in \Go{\Here-s-32}{§~32} we see that either
\[\alpha = \beta = -\infty,\]
or
\[\alpha = \beta = +\infty,\]
or $\alpha$ is finite and
\[\alpha \leq \beta \leq \alpha + 1.\]
So, in general, from left to right in the complex plane we have a half-plane of divergence, a strip of conditional convergence whose width is at most $1$, and a half-plane of absolute convergence.

In particular, for
\[1 - \frac{1}{2^s} + \frac{1}{3^s} - \frac{1}{4^s} + \cdots\]
we have
\[\alpha = 0,\]
since the series converges for real $s > 0$ and diverges for $s = 0$. Thus the series converges for $\sigma > 0$ and represents a regular function there. Since for $\sigma > 1$ this function
\[= (1 - 2^{1-s})\,\zeta(s),\]
$\zeta(s)$ can be continued beyond the line $\sigma = 1$ at least as far as the line $\sigma = 0$ (excl.) and is meromorphic in the half-plane $\sigma > 0$, that is, regular except for any poles it may have. Certainly $\zeta(s)$ is regular for every $s$ in this half-plane that is not a zero of the entire transcendental function
\[1 - 2^{1-s} = 1 - e^{(1-s)\log 2}.\]
This function has as its zeros the roots of
\[(1 - s)\log 2 = -2\lambda\pi i \quad (\lambda \text{ integral}),\]
that is, the values
\[s = 1 + \frac{2\lambda\pi}{\log 2}\,i,\]
which all have real part $1$ and are \Example{95}zeros of the first order. Each of these points may be a pole of $\zeta(s)$ (but then only of the first order); it need not be. More precisely, $\zeta(s)$ is regular at such a point if
\[1 - \frac{1}{2^s} + \frac{1}{3^s} - \frac{1}{4^s} + \cdots = 0\]
\Pg{161}there, but has a pole of the first order if
\[1 - \frac{1}{2^s} + \frac{1}{3^s} - \frac{1}{4^s} + \cdots \neq 0\]
there. The latter is certainly the case for $s = 1$ $(\lambda = 0)$, since
\[1 - \frac{1}{2} + \frac{1}{3} - \frac{1}{4} + \cdots > 0.\]
Thus $\zeta(s)$ has a pole of the first order at the point $s = 1$; this also follows, of course, from the fact that as $s$ decreases to $1$ we have
\[\lim_{s=1}\,(s - 1)\,\zeta(s) = 1\]
and that, by the foregoing, $s = 1$ was either a regular point or a pole of the first order.

Whether the series
\[1 - \frac{1}{2^s} + \frac{1}{3^s} - \frac{1}{4^s} + \cdots\]
is nonzero at the other points
\[s = 1 + \frac{2\lambda\pi}{\log 2}\,i \quad (\lambda \gtrless 0)\]
or not, that is, whether these are poles of $\zeta(s)$ or not, is not immediately apparent here. But the second method of continuation in the next section will show that for $\sigma > 0$ the only pole of $\zeta(s)$ is $s = 1$, that is, that
\[(s - 1)\,\zeta(s)\]
and
\[\zeta(s) - \frac{1}{s-1}\]
are regular for $\sigma > 0$.

\Sect{43}{§~43.\SourceMark{43}}{Second method of continuing $\zeta(s)$ as far as the imaginary axis, and proof that $(s-1)\zeta(s)$ is regular for $\sigma > 0$.}{§ 43. Second method of continuing ζ(s) as far as the imaginary axis, and proof that (s-1)ζ(s) is regular for σ> 0.}

For $s \neq 1$ and all integers $v \geq 1$ we have
\FA{43-1}\[\begin{aligned} \sum\limits_{n=1}^{v} \int\limits_{n}^{n+1} \frac{du}{u^s} &= \int\limits_{1}^{v+1} \frac{du}{u^s} \\ &= \frac{1}{s-1}\left(1 - \frac{1}{(v+1)^{s-1}}\right).\end{aligned} \tag{1}\]
If $\sigma > 1$, then
\[\begin{aligned} \lim_{v=\infty} \left|\frac{1}{(v+1)^{s-1}}\right| &= \lim_{v=\infty} \frac{1}{(v+1)^{\sigma-1}} \\ &= 0\end{aligned}\]
\Pg{162}and so
\[\lim_{v=\infty} \frac{1}{(v+1)^{s-1}} = 0.\]
Thus the right-hand side of \FR{43-1}{(1)} has the limit $\frac{1}{s-1}$ for $v = \infty$; hence for $\sigma > 1$ we have
\[\sum\limits_{n=1}^{\infty} \int\limits_{n}^{n+1} \frac{du}{u^s} = \frac{1}{s-1}.\]
Subtract this equation term by term from
\[\sum\limits_{n=1}^{\infty} \frac{1}{(n+1)^s} = \zeta(s) - 1.\]
This gives for $\sigma > 1$
\FA{43-2}\[\zeta(s) - \frac{1}{s-1} - 1 = \sum\limits_{n=1}^{\infty} \left(\frac{1}{(n+1)^s} - \int\limits_{n}^{n+1} \frac{du}{u^s}\right). \tag{2}\]
Now integration by parts gives
\[s\int \frac{(u-n)\,du}{u^{s+1}} = -\frac{u-n}{u^s} + \int \frac{du}{u^s},\]
and hence
\[\begin{gathered} s\int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}} = -\frac{1}{(n+1)^s} + \int\limits_{n}^{n+1} \frac{du}{u^s}, \\ \frac{1}{(n+1)^s} - \int\limits_{n}^{n+1} \frac{du}{u^s} = -s\int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}}.\end{gathered}\]
So \FR{43-2}{(2)} gives for $\sigma > 1$
\FA{43-3}\[\zeta(s) - \frac{1}{s-1} - 1 = -s\sum\limits_{n=1}^{\infty} \int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}}. \tag{3}\]

I now claim that the infinite series on the right-hand side of \FR{43-3}{(3)}, whose terms are certainly regular functions for $\sigma > 0$\footnote{Indeed, for $s \neq 1$ the general term multiplied by $-s$
\[= \frac{1}{(n+1)^s} - \frac{1}{s-1}\left(\frac{1}{n^{s-1}} - \frac{1}{(n+1)^{s-1}}\right),\]
while for $s = 1$ it is the limit of this expression,
\[\frac{1}{n+1} - \int\limits_{n}^{n+1} \frac{du}{u} = \frac{1}{n+1} - \log \frac{n+1}{n};\]
so the general term multiplied by $-s$ is an entire transcendental function of $s$. Since this function vanishes for $s = 0$, the general term itself is of course also an entire transcendental function.}, converges \Pg{163}for every $s$ with real part $\sigma > 0$, and converges uniformly in some neighborhood of each such $s$. This will prove that
\[\zeta(s) - \frac{1}{s-1}\]
is regular for $\sigma > 0$; for since the sum on the right in \FR{43-3}{(3)} is regular there, so is its product with $-s$. We will then have proved that $\zeta(s)$ is regular at least for $\sigma > 0$, except at the pole of the first order $s = 1$, where the residue is 1.

The assertion about the sum in \FR{43-3}{(3)} follows immediately from the fact that for $\sigma \geq \delta$ $(\delta > 0)$ we have
\[\begin{aligned} \left| \int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}} \right| &\leq \int\limits_{n}^{n+1} \frac{|u-n|}{|u^{s+1}|}\,du \\ &\leq \int\limits_{n}^{n+1} \frac{1}{n^{\sigma+1}}\,du \\ &= \frac{1}{n^{\sigma+1}} \\ &\leq \frac{1}{n^{1+\delta}},\end{aligned}\]
where the right-hand side is the general positive term of a convergent series and is independent of $s$.

\FR{43-3}{(3)} can also be written as
\FA{43-4}\[\zeta(s) - \frac{1}{s-1} = 1 - s \sum\limits_{n=1}^{\infty} \int\limits_{0}^{1} \frac{u\,du}{(n+u)^{s+1}}, \tag{4}\]
or, of course, without the integral shorthand for the elementary functions, as
\FA{43-5}\[\zeta(s) = 1 + \frac{1}{s-1} + \sum\limits_{n=1}^{\infty} \left\{ \frac{1}{(n+1)^s} + \frac{1}{s-1} \left( \frac{1}{(n+1)^{s-1}} - \frac{1}{n^{s-1}} \right) \right\}. \tag{5}\]

Thus \FR{43-3}{(3)}, \FR{43-4}{(4)}, \FR{43-5}{(5)} represent $\zeta(s)$ for $\sigma > 0$ (excl. $s = 1$).

\Pg{164}So far the chief advantage of introducing the integrals has been that they made it particularly easy to prove convergence of the sum.

It makes no difference for this third part of the work whether $\zeta(s)$ can be continued beyond the imaginary axis or whether it is a \Example{34}one-valued function when the path is unrestricted. For in what follows $\zeta(s)$ is to mean, for $\sigma > 0$, $s \neq 1$, the uniquely determined value that the analytic function defined for $\sigma > 1$ by the series
\[\sum\limits_{n=1}^{\infty} \frac{1}{n^s}\]
takes at the point $s$ when continued along any path lying wholly in the half-plane $\sigma > 0$ (and of course avoiding the pole 1). This value is given, for example, by formulas \FR{43-3}{(3)}, \FR{43-4}{(4)}, \FR{43-5}{(5)}.

I claim that in the expansion
\[\zeta(s) = \frac{1}{s-1} + C_0 + C_1(s-1) + \cdots,\]
which holds in a neighborhood of $s = 1$ (with radius at least 1), $C_0$ is Euler's constant, that is, that
\[\lim_{s=1} \left( \zeta(s) - \frac{1}{s-1} \right) = C.\]
Indeed, by \FR{43-3}{(3)} we have
\[\begin{aligned} \lim_{s=1} \left( \zeta(s) - \frac{1}{s-1} \right) &= 1 + \sum\limits_{n=1}^{\infty} \left( \frac{1}{n+1} - \int\limits_{n}^{n+1} \frac{du}{u} \right) \\ &= 1 + \lim_{x=\infty} \left( \sum\limits_{n=1}^{x-1} \frac{1}{n+1} - \sum\limits_{n=1}^{x-1} \int\limits_{n}^{n+1} \frac{du}{u} \right) \\ &= \lim_{x=\infty} \left( \sum\limits_{n=1}^{x} \frac{1}{n} - \int\limits_{1}^{[x]} \frac{du}{u} \right) \\ &= \lim_{x=\infty} \left( \sum\limits_{n=1}^{x} \frac{1}{n} - \log([x]) \right) \\ &= C.\end{aligned}\]

From
\[\zeta(s) = \frac{1}{s-1} + C + C_1(s-1) + \cdots\]
\Pg{165}it follows further, at least for $0 < |s-1| < 1$, that
\[\zeta'(s) = -\frac{1}{(s-1)^2} + C_1 + \cdots;\]
hence for sufficiently small $|s-1|$ (excl. $s = 1$) we have
\[\begin{aligned} \frac{\zeta'(s)}{\zeta(s)} &= \frac{-\dfrac{1}{(s-1)^2} + C_1 + \cdots}{\dfrac{1}{s-1} + C + \cdots} \\ &= -\frac{1}{s-1} + C + D_1(s-1) + D_2(s-1)^2 + \cdots,\end{aligned}\]
that is,
\[\lim_{s=1} \left( \frac{\zeta'(s)}{\zeta(s)} + \frac{1}{s-1} \right) = C.\]

\Sect{44}{§~44.\SourceMark{44}}{Representation of $\zeta'(s)$ for $\sigma > 0$.}{§ 44. Representation of ζ'(s) for σ> 0.}

Since the infinite series in formulas \FR{43-3}{(3)}, \FR{43-4}{(4)}, \FR{43-5}{(5)} of the \Go{\Here-s-43}{preceding section} converges uniformly in a neighborhood of every point of the connected domain $\sigma > 0$, $s \neq 1$, we may differentiate term by term, and from \FR{43-5}{(5)} we get, for $\sigma > 0$, $s \neq 1$,
\FA{44-1}\[\left\{ \begin{aligned}{}&\zeta'(s) = -\frac{1}{(s-1)^2} \\ &+ \sum\limits_{n=1}^{\infty} \left\{ -\frac{\log(n+1)}{(n+1)^s} - \frac{1}{(s-1)^2} \left( \frac{1}{(n+1)^{s-1}} - \frac{1}{n^{s-1}} \right) - \frac{1}{s-1} \left( \frac{\log(n+1)}{(n+1)^{s-1}} - \frac{\log n}{n^{s-1}} \right) \right\}. \end{aligned} \right.. \tag{1}\]

It is convenient to write the general term of this series in integral form as well. We have
\[\begin{aligned} -\int \frac{u\,du}{(n+u)^{s+1}} + s \int \frac{u \log(n+u)\,du}{(n+u)^{s+1}} &= -\int \frac{u\,du}{(n+u)^{s+1}} - \frac{u \log(n+u)}{(n+u)^s} \\ &\quad + \int \frac{du}{(n+u)^s} \left( \log(n+u) + \frac{u}{n+u} \right) \\ &= -\frac{u \log(n+u)}{(n+u)^s} + \int \frac{\log(n+u)}{(n+u)^s}\,du \\ &= -\frac{u \log(n+u)}{(n+u)^s} - \frac{1}{s-1} \frac{\log(n+u)}{(n+u)^{s-1}} + \frac{1}{s-1} \int \frac{du}{(n+u)^s} \\ &= -\frac{u \log(n+u)}{(n+u)^s} - \frac{1}{s-1} \frac{\log(n+u)}{(n+u)^{s-1}} - \frac{1}{(s-1)^2} \frac{1}{(n+u)^{s-1}},\end{aligned}\]
\Pg{166}and so
\[\begin{aligned}{}&-\int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}} + s \int\limits_{n}^{n+1} \frac{(u-n) \log u\,du}{u^{s+1}} = -\int\limits_{0}^{1} \frac{u\,du}{(n+u)^{s+1}} + s \int\limits_{0}^{1} \frac{u \log(n+u)\,du}{(n+u)^{s+1}} \\ &= -\frac{\log(n+1)}{(n+1)^s} - \frac{1}{s-1} \left( \frac{\log(n+1)}{(n+1)^{s-1}} - \frac{\log n}{n^{s-1}} \right) - \frac{1}{(s-1)^2} \left( \frac{1}{(n+1)^{s-1}} - \frac{1}{n^{s-1}} \right),\end{aligned}\]
which agrees with the general term of the sum in \FR{44-1}{(1)}. Therefore, for $\sigma > 0$, $s \neq 1$ we have
\FA{44-2}\[\zeta'(s) = -\frac{1}{(s-1)^2} + \sum\limits_{n=1}^{\infty} \left( -\int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}} + s \int\limits_{n}^{n+1} \frac{(u-n) \log u\,du}{u^{s+1}} \right). \tag{2}\]

The general term of this sum is the derivative, formed by differentiating formally with respect to $s$, of the expression
\[-s \int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}}\]
that occurs in formula \FR{43-3}{(3)} of the \Go{\Here-s-43}{preceding section}. To spare the reader the considerations involved in differentiating a complex integral with respect to a parameter, I have taken the longer but more elementary route in the text.

Since the sum
\[\sum\limits_{n=1}^{\infty} \left( -\int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}} \right)\]
occurring in \FR{44-2}{(2)} converges on its own, we may also write
\[\zeta'(s) = -\frac{1}{(s-1)^2} - \sum\limits_{n=1}^{\infty} \int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}} + s \sum\limits_{n=1}^{\infty} \int\limits_{n}^{n+1} \frac{(u-n) \log u}{u^{s+1}}\,du.\]

Of course we may go on differentiating here arbitrarily often for $\sigma > 0$, $s \neq 1$; but I do not need these formulas.

\Sect{45}{§~45.\SourceMark{45}}{Proof of the \Example{92}non-vanishing of the zeta function on the line $\sigma = 1$.}{§ 45. Proof of the non-vanishing of the zeta function on the line σ= 1.}

In \Go{\Here-s-41}{§~41} it was proved that $\zeta(s)$ is nonzero for $\sigma > 1$. To this we now add the following

\textbf{Theorem:} {\itshape For $t \gtrless 0$ we have
\[\zeta(1+ti) \neq 0,\]
\Pg{167}that is, the function $\zeta(s)$ has no zero on the line $\sigma = 1$.\par}

\textbf{Proof:} I start from the representation
\[\zeta(s) = e^{\sum\limits_{p,m}\frac{1}{mp^{ms}}},\]
valid for $\sigma > 1$. For $\varepsilon > 0$, $t \gtreqless 0$ we have
\FA{45-1}\[\zeta(1 + \varepsilon + ti) = e^{\sum\limits_{p,m}\frac{1}{mp^{m(1+\varepsilon+ti)}}}, \tag{1}\]
and in particular for $\varepsilon > 0$
\FA{45-2}\[\zeta(1 + \varepsilon) = e^{\sum\limits_{p,m}\frac{1}{mp^{m(1+\varepsilon)}}}. \tag{2}\]
Taking absolute values on both sides of \FR{45-1}{(1)} gives, by
\[\begin{aligned} \left| e^{\sum\limits_{n=1}^{\infty} u_n} \right| &= e^{\Re \sum\limits_{n=1}^{\infty} u_n} \\ &= e^{\sum\limits_{n=1}^{\infty} \Re(u_n)}\end{aligned}\]
and
\[\begin{aligned} \Re \frac{1}{mp^{m(1+\varepsilon+ti)}} &= \Re \frac{\cos(mt\log p) - i\sin(mt\log p)}{mp^{m(1+\varepsilon)}} \\ &= \frac{\cos(mt\log p)}{mp^{m(1+\varepsilon)}},\end{aligned}\]
the equation
\FA{45-3}\[|\zeta(1 + \varepsilon + ti)| = e^{\sum\limits_{p,m}\frac{\cos(mt\log p)}{mp^{m(1+\varepsilon)}}}, \tag{3}\]
and so also, if we write $2t$ in place of $t$, for $\varepsilon > 0$, $t \gtreqless 0$,
\FA{45-4}\[|\zeta(1 + \varepsilon + 2ti)| = e^{\sum\limits_{p,m}\frac{\cos(2mt\log p)}{mp^{m(1+\varepsilon)}}}. \tag{4}\]
By \FR{45-2}{(2)}, \FR{45-3}{(3)}, and \FR{45-4}{(4)}, for $\varepsilon > 0$, $t \gtreqless 0$ we have
\[(\zeta(1 + \varepsilon))^3 |\zeta(1 + \varepsilon + ti)|^4 |\zeta(1 + \varepsilon + 2ti)| = e^{\sum\limits_{p,m}\frac{3 + 4\cos(mt\log p) + \cos(2mt\log p)}{mp^{m(1+\varepsilon)}}}.\]
Since for every real $\varphi$
\[\begin{aligned} 3 + 4\cos\varphi + \cos 2\varphi &= 3 + 4\cos\varphi + 2\cos^2\varphi - 1 \\ &= 2 + 4\cos\varphi + 2\cos^2\varphi \\ &= 2(1 + \cos\varphi)^2 \\ &\geq 0,\end{aligned}\]
\Pg{168}every term in the exponent is $\geq 0$, so
\[(\zeta(1 + \varepsilon))^3 |\zeta(1 + \varepsilon + ti)|^4 |\zeta(1 + \varepsilon + 2ti)| \geq 1\]
and
\FA{45-5}\[|\zeta(1 + \varepsilon + ti)| \geq \frac{1}{(\zeta(1 + \varepsilon))^{\frac{3}{4}} |\zeta(1 + \varepsilon + 2ti)|^{\frac{1}{4}}}. \tag{5}\]

Now for $\varepsilon > 0$ we have
\[\begin{aligned} \zeta(1 + \varepsilon) &= \sum\limits_{n=1}^{\infty} \frac{1}{n^{1+\varepsilon}} \\ &< 1 + \int\limits_{1}^{\infty} \frac{du}{u^{1+\varepsilon}} \\ &= 1 + \frac{1}{\varepsilon},\end{aligned}\]
and so for $0 < \varepsilon \leq 1$
\[\zeta(1 + \varepsilon) < \frac{2}{\varepsilon}.\]
Substituting this in \FR{45-5}{(5)} gives, for $0 < \varepsilon \leq 1$, $t \gtreqless 0$,
\[|\zeta(1 + \varepsilon + ti)| > \frac{\varepsilon^{\frac{3}{4}}}{2^{\frac{3}{4}} |\zeta(1 + \varepsilon + 2ti)|^{\frac{1}{4}}}\]
\FA{45-6}\[> \frac{\varepsilon^{\frac{3}{4}}}{2 |\zeta(1 + \varepsilon + 2ti)|^{\frac{1}{4}}}. \tag{6}\]

From \FR{45-6}{(6)} it follows that
\FA{45-7}\[\left| \frac{\zeta(1 + \varepsilon + ti)}{\varepsilon} \right| > \frac{1}{2\varepsilon^{\frac{1}{4}} |\zeta(1 + \varepsilon + 2ti)|^{\frac{1}{4}}}. \tag{7}\]
Now suppose $t \gtrless 0$ and let $\varepsilon$ decrease to zero. Then the factor
\[|\zeta(1 + \varepsilon + 2ti)|^{\frac{1}{4}}\]
in the denominator on the right-hand side of \FR{45-7}{(7)} tends to the finite value $|\zeta(1 + 2ti)|^{\frac{1}{4}}$, whether that value is zero\footnote{Since the theorem $\zeta(1 + ti) \neq 0$ has not yet been proved at this point, it is not ruled out that $\zeta(1 + 2ti) = 0$.} or positive. Thus because of the factor $\varepsilon^{\frac{1}{4}}$ in the denominator, as $\varepsilon$ decreases to zero the right-hand side of \FR{45-7}{(7)} grows beyond all bounds, and so does the left-hand side. It follows that
\[\zeta(1 + ti) \neq 0;\]
\Pg{169}for if
\[\zeta(1 + ti) = 0,\]
we would have, however we approach the point,
\[\lim\limits_{s=1+ti} \frac{\zeta(s)}{s - (1 + ti)} = \zeta'(1 + ti),\]
and hence in particular for positive, decreasing $\varepsilon$,
\[\begin{gathered} \lim\limits_{\varepsilon=0} \frac{\zeta(1 + \varepsilon + ti)}{\varepsilon} = \zeta'(1 + ti), \\ \lim\limits_{\varepsilon=0} \left| \frac{\zeta(1 + \varepsilon + ti)}{\varepsilon} \right| = |\zeta'(1 + ti)|,\end{gathered}\]
whereas what was proved above shows that the limit does not exist. This proves the theorem.

\Sect{46}{§~46.\SourceMark{46}}{Upper estimates for $|\zeta(s)|$ and $|\zeta'(s)|$.}{§ 46. Upper estimates for |ζ(s)| and |ζ'(s)|.}

Inequality \FR{45-6}{(6)} of the \Go{\Here-s-45}{preceding section} serves not only to prove the last theorem; it also forms one of the foundations of the proof of the prime number theorem. To make further use of it, we will first enlarge the denominator in \FR{46-6}{(6)} so that the function symbol $\zeta$ no longer occurs in it. This is done by the following

\textbf{Theorem:} {\itshape There is an absolute constant\footnote{In what follows, $c_1$, $c_2$, $\cdots$ denote positive constants that can be chosen independently of the variables in the relations in question. Any of these constants can, incidentally, be replaced by any larger value. All that matters is to prove that such a constant exists, that is, to establish that a certain function of the variables, in the present case the quotient
\[\frac{|\zeta(\sigma + ti)|}{\log t},\]
remains bounded in the domain in question, here for $1 \leq \sigma \leq 2$, $t \geq 2$. The number 2 in the theorem, both in $\sigma \leq 2$ and in $t \geq 2$, could, incidentally, be replaced by any other number $> 1$. The theorem as stated is just enough for my purposes. From it and
\[|\zeta(\sigma + ti)| = |\zeta(\sigma - ti)|\]
it also follows immediately that, for $1 \leq \sigma \leq 2$, $t \leq -2$,
\[|\zeta(\sigma + ti)| < c_1 \log(-t).\]
} $c_1$ such that for $1 \leq \sigma \leq 2$, $t \geq 2$,
\[|\zeta(s)| < c_1 \log t.\]
\par}

\Pg{170}\textbf{Proof:} By \Go{\Here-s-43}{§~43}, \FR{43-3}{(3)} and \FR{43-5}{(5)}, we have for $\sigma > 0$, $s \neq 1$,
\[\zeta(s) = 1 + \frac{1}{s-1} + \sum\limits_{n=1}^{\infty} f_n(s),\]
where
\FA{46-1}\[f_n(s) = -s \int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}} \tag{1}\]
\FA{46-2}\[= \frac{1}{(n+1)^s} + \frac{1}{s-1} \left( \frac{1}{(n+1)^{s-1}} - \frac{1}{n^{s-1}} \right). \tag{2}\]

I assume $t \geq 2$ and use expression \FR{46-2}{(2)} for $f_n(s)$ when $n = 1, 2, \cdots, [t]$, and expression \FR{46-1}{(1)} for all subsequent $n$. This gives
\[\begin{aligned} \zeta(s) &= 1 + \frac{1}{s-1} + \sum\limits_{n=1}^{t} \frac{1}{(n+1)^s} + \sum\limits_{n=1}^{t} \frac{1}{s-1} \left( \frac{1}{(n+1)^{s-1}} - \frac{1}{n^{s-1}} \right) \\ &\qquad - s \sum\limits_{n=t+1}^{\infty} \int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}} \\ &= 1 + \frac{1}{s-1} + \sum\limits_{n=1}^{t} \frac{1}{(n+1)^s} + \frac{1}{s-1} \left( \frac{1}{([t]+1)^{s-1}} - 1 \right) - s \sum\limits_{n=t+1}^{\infty} \int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}}\end{aligned}\]
\FA{46-3}\[= \sum\limits_{n=1}^{t+1} \frac{1}{n^s} + \frac{1}{s-1} \frac{1}{([t]+1)^{s-1}} - s \sum\limits_{n=t+1}^{\infty} \int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}}. \tag{3}\]
From \FR{46-3}{(3)}\footnote{For a later application it is important to note that in \FR{46-3}{(3)}, of course, any number $\geq 0$ independent of $s$ could stand in place of $t$.} it follows that for $1 \leq \sigma \leq 2$, $t \geq 2$,
\[\begin{aligned} |\zeta(s)| &\leq \sum\limits_{n=1}^{t+1} \frac{1}{n^{\sigma}} + \frac{1}{|\sigma - 1 + ti|} \frac{1}{([t]+1)^{\sigma-1}} + |\sigma + ti| \sum\limits_{n=t+1}^{\infty} \int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{\sigma+1}} \\ &< \sum\limits_{n=1}^{t+1} \frac{1}{n} + \frac{1}{t} + (2+t) \sum\limits_{n=t+1}^{\infty} \int\limits_{n}^{n+1} \frac{du}{u^2} \\ &= 1 + \frac{1}{[t]+1} + \sum\limits_{n=2}^{t} \frac{1}{n} + \frac{1}{t} + (2+t) \int\limits_{[t]+1}^{\infty} \frac{du}{u^2}\end{aligned}\]
\Pg{171}\[\begin{aligned}{}&< 1 + \frac{1}{3} + \int\limits_1^{[t]} \frac{du}{u} + \frac{1}{2} + 2t \int\limits_t^\infty \frac{du}{u^2} \\ &= 1 + \frac{1}{3} + \log [t] + \frac{1}{2} + 2 \\ &< 4 + \log t \\ &\leq \frac{4}{\log 2} \log t + \log t,\end{aligned}\]
so
\[|\zeta(s)| < c_1 \log t,\]
provided only that
\[c_1 \geq \frac{4}{\log 2} + 1.\]

This proves the theorem.

It lets us infer further from the relation \Go{\Here-s-45}{§~45}, \FR{45-6}{(6)},
\[|\zeta(1 + \varepsilon + ti)| > \frac{\varepsilon^{\frac{3}{4}}}{2 |\zeta(1 + \varepsilon + 2ti)|^{\frac{1}{4}}} \qquad (0 < \varepsilon \leq 1,\ t \gtreqless 0),\]
that for $0 < \varepsilon \leq 1$, $t \geq 2$,
\FA{46-4}\[\begin{aligned} |\zeta(1 + \varepsilon + ti)| &> \frac{\varepsilon^{\frac{3}{4}}}{2 c_1 \log^{\frac{1}{4}} (2t)} \\ &> \frac{\varepsilon^{\frac{3}{4}}}{c_2 \log^{\frac{1}{4}} t}.\end{aligned} \tag{4}\]

For use later, we will derive an upper bound for $|\zeta'(s)|$ in much the same way. This bound must hold even in a domain that extends across the line $\sigma = 1$.

\textbf{Theorem:} {\itshape For $t \geq 3$, $1 - \frac{1}{\log t} \leq \sigma \leq 2$, we have
\[|\zeta'(s)| < c_3 \log^2 t.\]
\par}

The domain is bounded below by a segment of the horizontal line $t = 3$, namely the segment $1 - \frac{1}{\log 3} \leq \sigma \leq 2$, on the right by the portion $t \geq 3$ of the vertical line $\sigma = 2$, and on the left by the curve
\[\sigma = 1 - \frac{1}{\log t}, \quad t \geq 3,\]
which has the line $\sigma = 1$ as an asymptote.

\Pg{172}\textbf{Proof:} For $\sigma > 0$, $s \neq 1$, we have by \Go{\Here-s-44}{§~44}, \FR{44-1}{(1)} and \FR{44-2}{(2)},
\[\zeta'(s) = - \frac{1}{(s - 1)^2} + \sum\limits_{n=1}^{\infty} g_n(s),\]
where
\FA{46-5}\[g_n(s) = - \frac{\log (n + 1)}{(n + 1)^s} - \frac{1}{(s - 1)^2} \left( \frac{1}{(n + 1)^{s-1}} - \frac{1}{n^{s-1}} \right) - \frac{1}{s - 1} \left( \frac{\log (n + 1)}{(n + 1)^{s-1}} - \frac{\log n}{n^{s-1}} \right) \tag{5}\]
\FA{46-6}\[= - \int\limits_n^{n+1} \frac{(u - n)\, du}{u^{s+1}} + s \int\limits_n^{n+1} \frac{(u - n) \log u\, du}{u^{s+1}}. \tag{6}\]
Assume $t$ is $\geq 3$. I start by using expression \FR{46-5}{(5)} for $g_n(s)$ through $n = [t]$; from $n = [t] + 1$ on I use expression \FR{46-6}{(6)}. This gives
\[\begin{aligned} \zeta'(s) = &- \frac{1}{(s - 1)^2} - \sum\limits_{n=1}^{t} \frac{\log (n + 1)}{(n + 1)^s} - \frac{1}{(s - 1)^2} \sum\limits_{n=1}^{t} \left( \frac{1}{(n + 1)^{s-1}} - \frac{1}{n^{s-1}} \right) \\ &- \frac{1}{s - 1} \sum\limits_{n=1}^{t} \left( \frac{\log (n + 1)}{(n + 1)^{s-1}} - \frac{\log n}{n^{s-1}} \right) - \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{(u - n)\, du}{u^{s+1}} + s \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{(u - n) \log u\, du}{u^{s+1}} \\ = &- \frac{1}{(s - 1)^2} - \sum\limits_{n=1}^{t} \frac{\log (n + 1)}{(n + 1)^s} - \frac{1}{(s - 1)^2} \left( \frac{1}{([t] + 1)^{s-1}} - 1 \right) - \frac{1}{s - 1} \frac{\log ([t] + 1)}{([t] + 1)^{s-1}} \\ &- \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{(u - n)\, du}{u^{s+1}} + s \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{(u - n) \log u\, du}{u^{s+1}} \\ = &- \sum\limits_{n=1}^{t+1} \frac{\log n}{n^s} - \frac{1}{(s - 1)^2} \frac{1}{([t] + 1)^{s-1}} - \frac{1}{s - 1} \frac{\log ([t] + 1)}{([t] + 1)^{s-1}} - \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{(u - n)\, du}{u^{s+1}} \\ &+ s \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{(u - n) \log u\, du}{u^{s+1}},\end{aligned}\]
and hence\footnote{In the preceding relation any number $\geq 0$ independent of $s$ could stand in place of $t$.}
\FA{46-7}\[\left\{ \begin{aligned} |\zeta'(s)| \leq &\sum\limits_{n=1}^{t+1} \frac{\log n}{n^\sigma} + \frac{1}{(\sigma - 1)^2 + t^2} \frac{1}{([t] + 1)^{\sigma-1}} + \frac{1}{\sqrt{(\sigma - 1)^2 + t^2}} \frac{\log ([t] + 1)}{([t] + 1)^{\sigma-1}} \\ &+ \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{du}{u^{\sigma+1}} + \sqrt{\sigma^2 + t^2} \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{\log u\, du}{u^{\sigma+1}}. \end{aligned} \right.. \tag{7}\]

\Pg{173}Now if
\[t \geq 3, \quad 1 - \frac{1}{\log t} \leq \sigma \leq 2,\]
we have, for the five terms on the right-hand side of \FR{46-7}{(7)} taken one at a time:
\[\begin{aligned} \sum\limits_{n=1}^{t+1} \frac{\log n}{n^\sigma} &\leq \sum\limits_{n=1}^{t+1} \frac{\log n}{n^{1 - \frac{1}{\log t}}} \\ &\leq \log ([t] + 1) \sum\limits_{n=1}^{t+1} \frac{1}{n^{1 - \frac{1}{\log t}}} \\ &\leq \log (t + 1) \sum\limits_{n=1}^{t+1} \frac{n^{\frac{1}{\log t}}}{n} \\ &\leq \log (t + 1) ([t] + 1)^{\frac{1}{\log t}} \sum\limits_{n=1}^{t+1} \frac{1}{n} \\ &< \log (t + 1) (t + 1)^{\frac{1}{\log t}} \left( 1 + \int\limits_1^{t+1} \frac{du}{u} \right) \\ &< \log (t + 1) e^{\frac{\log (t + 1)}{\log t}} (1 + \log (t + 1)) \\ &\sim \log t \cdot e \cdot \log t,\end{aligned} \tag*{1)}\]
so
\[\sum\limits_{n=1}^{t+1} \frac{\log n}{n^\sigma} < c_4 \log^2 t.\]
\[\begin{aligned} \frac{1}{(\sigma - 1)^2 + t^2} \frac{1}{([t] + 1)^{\sigma-1}} &< \frac{1}{t^2} \frac{1}{([t] + 1)^{- \frac{1}{\log t}}} \\ &\leq \frac{1}{t^2} (t + 1)^{\frac{1}{\log t}} \\ &< \frac{c_5}{t^2} \\ &< c_5 \log^2 t.\end{aligned} \tag*{2)}\]
\Pg{174}\[\begin{aligned} \frac{1}{\sqrt{(\sigma - 1)^2 + t^2}} \frac{\log ([t] + 1)}{([t] + 1)^{\sigma-1}} &< \frac{1}{t} \frac{\log (t + 1)}{([t] + 1)^{- \frac{1}{\log t}}} \\ &\leq \frac{1}{t} \log (t + 1) (t + 1)^{\frac{1}{\log t}} \\ &< \frac{c_6 \log t}{t} \\ &< c_6 \log^2 t.\end{aligned} \tag*{3)}\]
\[\begin{aligned} \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{du}{u^{\sigma+1}} &\leq \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{du}{u^{2 - \frac{1}{\log t}}} \\ &= \int\limits_{[t]+1}^{\infty} \frac{du}{u^{2 - \frac{1}{\log t}}} \\ &< \int\limits_t^{\infty} \frac{du}{u^{2 - \frac{1}{\log t}}} \\ &= \frac{1}{1 - \frac{1}{\log t}} \frac{1}{t^{1 - \frac{1}{\log t}}} \\ &\leq \frac{1}{1 - \frac{1}{\log 3}} \frac{e}{t} \\ &= \frac{c_7}{t} \\ &< c_7 \log^2 t.\end{aligned} \tag*{4)}\]
\[\begin{aligned} \sqrt{\sigma^2 + t^2} \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{\log u\, du}{u^{\sigma+1}} &< (2 + t) \sum\limits_{n=t+1}^{\infty} \int\limits_n^{n+1} \frac{\log u\, du}{u^{2 - \frac{1}{\log t}}} \\ &< 2t \int\limits_t^{\infty} \frac{\log u\, du}{u^{2 - \frac{1}{\log t}}} \\ &= 2t \left( \frac{\log t}{\left( 1 - \frac{1}{\log t} \right) t^{1 - \frac{1}{\log t}}} + \frac{1}{\left( 1 - \frac{1}{\log t} \right)^2 t^{1 - \frac{1}{\log t}}} \right) \\ &< 2t \left( \frac{c_8 \log t}{t} + \frac{c_9}{t} \right) \\ &< c_{10} \log t \\ &< c_{10} \log^2 t.\end{aligned} \tag*{5)}\]

\Pg{175}Putting these together, we get from \FR{46-7}{(7)}
\[|\zeta'(s)| < c_4 \log^2 t + c_5 \log^2 t + c_6 \log^2 t + c_7 \log^2 t + c_{10} \log^2 t,\]
so
\FA{46-8}\[|\zeta'(s)| < c_3 \log^2 t \tag{8}\]
for $t \geq 3$, $1 - \frac{1}{\log t} \leq \sigma \leq 2$, and this proves the theorem.

\textbf{Theorem:} For $t \geq 3$, $-\frac{1}{\log t} \leq \varepsilon \leq 1$, we \emph{have}
\FA{46-9}\[|\zeta(1 + \varepsilon + ti) - \zeta(1 + ti)| \leq c_3 |\varepsilon| \log^2 t. \tag{9}\]

\textbf{Proof:} For these $t$, $\varepsilon$, with a \Example{51}straight path of integration, we have
\[\begin{aligned} \zeta(1 + \varepsilon + ti) - \zeta(1 + ti) &= \int\limits_{1+ti}^{1+\varepsilon+ti} \zeta'(s)\,ds \\ &= \int\limits_{1}^{1+\varepsilon} \zeta'(\sigma + ti)\,d\sigma;\end{aligned}\]
since $\sigma$ then lies between $1 - \frac{1}{\log t}$ and 2, \FR{46-8}{(8)} gives at every point of the path of integration
\[|\zeta'(\sigma + ti)| < c_3 \log^2 t;\]
so, since the length of the path is $|\varepsilon|$, we get
\[|\zeta(1 + \varepsilon + ti) - \zeta(1 + ti)| \leq c_3 |\varepsilon| \log^2 t.\]

That is, if we state the result \FR{46-9}{(9)} separately for positive and negative $\varepsilon$ and set
\[\varepsilon = -\eta\]
in the latter case, we have
\FA{46-10}\[|\zeta(1 + \varepsilon + ti) - \zeta(1 + ti)| \leq c_3 \varepsilon \log^2 t \qquad \text{for } t \geq 3, 0 \leq \varepsilon \leq 1, \tag{10}\]
\FA{46-11}\[|\zeta(1 - \eta + ti) - \zeta(1 + ti)| \leq c_3 \eta \log^2 t \qquad \text{for } t \geq 3, 0 \leq \eta \leq \frac{1}{\log t}. \tag{11}\]

By the first theorem of this section, for $1 \leq \sigma \leq 2$, $t \geq 2$, we have
\FA{46-12}\[|\zeta(s)| < c_1 \log t, \tag{12}\]
and hence in particular for $t \geq 3$,
\[|\zeta(1 + ti)| < c_1 \log t.\]
Thus \FR{46-11}{(11)} also gives, for $t \geq 3$, $0 \leq \eta \leq \frac{1}{\log t}$,
\Pg{176}\[\begin{aligned} |\zeta(1 - \eta + ti)| &= |(\zeta(1 - \eta + ti) - \zeta(1 + ti)) + \zeta(1 + ti)| \\ &\leq |\zeta(1 - \eta + ti) - \zeta(1 + ti)| + |\zeta(1 + ti)| \\ &< c_3 \eta \log^2 t + c_1 \log t \\ &\leq c_3 \log t + c_1 \log t,\end{aligned}\]
and so, together with \FR{46-12}{(12)}, for $t \geq 3$, $1 - \frac{1}{\log t} \leq \sigma \leq 2$,
\[|\zeta(s)| < c_{11} \log t.\]
Of course, we could also get this directly by the method of proof used for both theorems of this section.

Since for $\sigma \geq 2$, $t \gtreqless 0$, we have
\[\begin{aligned} |\zeta(s)| &\leq \sum\limits_{n=1}^{\infty} \frac{1}{n^2} \\ &= c_{12}\end{aligned}\]
and
\[\begin{aligned} |\zeta'(s)| &\leq \sum\limits_{n=1}^{\infty} \frac{\log n}{n^2} \\ &= c_{13},\end{aligned}\]
the main result of this section can also be written as follows: For $t \geq 3$, $\sigma \geq 1 - \frac{1}{\log t}$, we have
\FA{46-13}\[\begin{aligned} |\zeta(s)| &< c_{14} \log t, \\ |\zeta'(s)| &< c_{15} \log^2 t,\end{aligned} \tag{13}\]
and hence also for $s_1 = \sigma_1 + ti$, $s_2 = \sigma_2 + ti$, $t \geq 3$, $\sigma_1 \geq 1 - \frac{1}{\log t}$, $\sigma_2 \geq 1 - \frac{1}{\log t}$,
\[\begin{aligned} |\zeta(s_1) - \zeta(s_2)| &= \left| \int\limits_{s_2}^{s_1} \zeta'(s)\,ds \right| \\ &\leq |\sigma_2 - \sigma_1| c_{15} \log^2 t.\end{aligned}\]

\Sect{47}{§~47.\SourceMark{47}}{Lower estimates for $|\zeta(s)|$.}{§ 47. Lower estimates for |ζ(s)|.}

The relation \FR{46-4}{(4)} of the \Go{\Here-s-46}{preceding section},
\FA{47-1}\[|\zeta(1 + \varepsilon + ti)| > \frac{\varepsilon^{\frac{3}{4}}}{c_2 \log^{\frac{1}{4}} t} \qquad (0 < \varepsilon \leq 1,\ t \geq 2), \tag{1}\]
\Pg{177}together with relation \FR{46-10}{(10)},
\[|\zeta(1 + \varepsilon + ti) - \zeta(1 + ti)| \leq c_3 \varepsilon \log^2 t \qquad (0 \leq \varepsilon \leq 1,\ t \geq 3),\]
gives, for $0 < \varepsilon \leq 1$, $t \geq 3$,
\FA{47-2}\[\begin{aligned} |\zeta(1 + ti)| &= |\zeta(1 + \varepsilon + ti) - (\zeta(1 + \varepsilon + ti) - \zeta(1 + ti))| \\ &\geq |\zeta(1 + \varepsilon + ti)| - |\zeta(1 + \varepsilon + ti) - \zeta(1 + ti)| \\ &> \frac{\varepsilon^{\frac{3}{4}}}{c_2 \log^{\frac{1}{4}} t} - c_3 \varepsilon \log^2 t \\ &= \frac{\varepsilon^{\frac{3}{4}}}{c_2 \log^{\frac{1}{4}} t} (1 - c_2 c_3 \varepsilon^{\frac{1}{4}} \log^{\frac{9}{4}} t).\end{aligned} \tag{2}\]
The constants $c_2$ and $c_3$, which are bounded only from below, as well as all subsequent $c$, may be assumed $> 1$ without loss of generality.\footnote{Of course they turn out much larger still if you follow the preceding calculations through numerically.} I now choose for each $t \geq 3$ the particular value
\[\begin{aligned} \varepsilon &= \left( \frac{1}{2 c_2 c_3 \log^{\frac{9}{4}} t} \right)^4 \\ &= \frac{1}{2^4 c_2^4 c_3^4 \log^9 t},\end{aligned}\]
which really does lie between 0 and 1. Then, since the expression in parentheses in \FR{47-2}{(2)} works out as
\[\begin{aligned}{}&= 1 - c_2 c_3 \frac{1}{2 c_2 c_3 \log^{\frac{9}{4}} t} \log^{\frac{9}{4}} t \\ &= \frac{1}{2},\end{aligned}\]
we get
\FA{47-3}\[\begin{aligned} |\zeta(1 + ti)| &> \frac{1}{\left( 2 c_2 c_3 \log^{\frac{9}{4}} t \right)^3} \cdot \frac{1}{c_2 \log^{\frac{1}{4}} t} \cdot \frac{1}{2} \\ &= \frac{1}{c_{16} \log^7 t} \qquad (t \geq 3),\end{aligned} \tag{3}\]
which\footnote{If one wanted a formula valid for all $t \gtreqless 0$, one would only have to replace $\log t$ by $\log(2 + |t|)$.} is much more precise than the fact established earlier of the non-vanishing of the function $\zeta(s)$ on the line $\sigma = 1$.

\Pg{178}From \FR{47-3}{(3)}, together with relations \FR{46-10}{(10)} and \FR{46-11}{(11)} of \Go{\Here-s-46}{§~46}, it now follows that for $t \geq 3$, $1 - \frac{1}{2 c_3 c_{16} \log^9 t} \leq \sigma \leq 1 + \frac{1}{2 c_3 c_{16} \log^9 t}$,
\FA{47-4}\[\begin{aligned} |\zeta(\sigma + ti)| &= |\zeta(1 + ti) + (\zeta(\sigma + ti) - \zeta(1 + ti))| \\ &\geq |\zeta(1 + ti)| - |\zeta(\sigma + ti) - \zeta(1 + ti)| \\ &> \frac{1}{c_{16} \log^7 t} - c_3 |\sigma - 1| \log^2 t \\ &\geq \frac{1}{c_{16} \log^7 t} - c_3 \frac{1}{2 c_3 c_{16} \log^9 \mathrm{t}} \log^2 t \\ &= \frac{1}{2 c_{16} \log^7 t}.\end{aligned} \tag{4}\]
For $t \geq 3$, $1 + \frac{1}{2 c_3 c_{16} \log^9 t} \leq \sigma \leq 2$, we have by \FR{47-1}{(1)}
\FA{47-5}\[\begin{aligned} |\zeta(\sigma + ti)| &> \frac{(\sigma - 1)^{\frac{3}{4}}}{c_2 \log^{\frac{1}{4}} t} \\ &\geq \frac{1}{(2 c_3 c_{16})^{\frac{3}{4}} c_2 \log^7 t} \\ &= \frac{1}{c_{17} \log^7 t};\end{aligned} \tag{5}\]
for $t \geq 3$, $\sigma \geq 2$, we have
\FA{47-6}\[\begin{aligned} |\zeta(\sigma + ti)| &= e^{\Re \sum\limits_{p,m} \frac{1}{m p^{m(\sigma + ti)}}} \\ &\geq e^{-\sum\limits_{p,m} \frac{1}{m p^{2m}}} \\ &= \frac{1}{c_{18}} \\ &> \frac{1}{c_{18} \log^7 t}.\end{aligned} \tag{6}\]

Taken together, \FR{47-4}{(4)}, \FR{47-5}{(5)}, and \FR{47-6}{(6)} say the following, if we set $2 c_3 c_{16} = c_{19}$ and $\operatorname{Max.}(2 c_{16}, c_{17}, c_{18}) = c_{20}$: For $t \geq 3$, $\sigma \geq 1 - \frac{1}{c_{19} \log^9 t}$, we have
\[|\zeta(s)| > \frac{1}{c_{20} \log^7 t},\]
so in particular $\zeta(s)$ is different from zero in this domain.

\Sect{48}{\Pg{179}§~48.\SourceMark{48}}{Consequences concerning $\frac{\zeta'(s)}{\zeta(s)}$.}{§ 48. Consequences concerning ζ'(s)/ζ(s).}

For $t \geq 3$, $\sigma \geq 1 - \frac{1}{c_{19} \log^9 t}$, the last formula of the \Go{\Here-s-47}{preceding section}, together with \Go{\Here-s-46}{§~46}, \FR{46-13}{(13)}, gives
\[\begin{aligned} \left|\frac{\zeta'(s)}{\zeta(s)}\right| &= |\zeta'(s)| \left|\frac{1}{\zeta(s)}\right| \\ &< c_{15} \log^2 t \cdot c_{20} \log^7 t \\ &= c_{21} \log^9 t.\end{aligned}\]

Since $\zeta(s)$ is regular in the rectangle $\frac{1}{2} \leq \sigma \leq 1$, $0 \leq t \leq 3$, except at the pole $s = 1$, and has no zero on the line that bounds the rectangle on the right, there is a number $c_{22} > 1$ such that the rectangle $1 - \frac{1}{c_{22}} \leq \sigma \leq 1$, $0 \leq t \leq 3$ (incl. its \Example{119}boundary) contains no zero. A fortiori, then, in the rectangle $1 - \frac{1}{c_{22} \log^9 3} \leq \sigma \leq 1$, $0 \leq t \leq 3$, there is no zero of $\zeta(s)$, that is, apart from $s = 1$, no singular point of $\frac{\zeta'(s)}{\zeta(s)}$. The point $s = 1$ is a pole of the first order of $\zeta(s)$ and so a pole of the first order of $\frac{\zeta'(s)}{\zeta(s)}$ with residue $-1$.

Denote the larger of the two numbers $c_{19}$ and $c_{22}$ by $c$, and write $c_{21}$ now simply as $b$. Then everything so far gives, as the main result, the following

\textbf{Theorem:} {\itshape The function $\zeta(s)$ does not vanish in the part of the plane that lies to the right of the continuous curve
\FA{48-1}\[\left\{\begin{aligned} \sigma &= 1 - \frac{1}{c \log^9 t} & &\text{for } t \geq 3, \\ \sigma &= 1 - \frac{1}{c \log^9 3} & &\text{for } -3 \leq t \leq 3, \\ \sigma &= 1 - \frac{1}{c \log^9 (-t)} & &\text{for } t \leq -3 \end{aligned}\right., \tag{1}\]
incl. the curve itself, and for $t \geq 3$, $\sigma \geq 1 - \frac{1}{c \log^9 t}$, we have
\FA{48-2}\[\left|\frac{\zeta'(s)}{\zeta(s)}\right| < b \log^9 t. \tag{2}\]
\par}

{\itshape In other words: The function represented for $\sigma > 1$ by the series
\[-\sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^s},\]
\Pg{180}namely
\[\frac{\zeta'(s)}{\zeta(s)},\]
is regular on the curve \FR{48-1}{(1)} and to its right, except for the pole of the first order $s = 1$ with residue $-1$, and satisfies relation \FR{48-2}{(2)} for $t \geq 3$, $\sigma \geq 1 - \frac{1}{c \log^9 t}$.\par}

\setcounter{footnote}{0}\PaperStart{13}{12. Proof of the prime number theorem and of the sharper estimates for the number of primes.}
\PartTitle{Chapter Twelve.}{Proof of the prime number theorem and of the sharper estimates for the number of primes.}

\Sect{49}{§~49.\SourceMark{49}}{Evaluation of a special integral.}{§ 49. Evaluation of a special integral.}

We will now use Cauchy's theorem to prove an important special integral formula that we will use shortly.

Let $w$ be a real constant, and take the integral
\[\int \frac{e^{ws}}{s^2}\, ds\]
over an arbitrary segment of the line $s = 2 + ti$ from $2 + ai$ to $2 + bi$. The integrand has a pole of the second order at $s = 0$ with residue $w$ and is regular everywhere else. The integral
\[\int\limits_{2+ai}^{2+bi} \frac{e^{ws}}{s^2}\, ds\]
therefore certainly makes sense. I claim that it has a limit for $a = -\infty$, $b = \infty$, that is, that
\[J(w) = \int\limits_{2-\infty i}^{2+\infty i} \frac{e^{ws}}{s^2}\, ds\]
converges. This follows immediately from
\[\left|\frac{e^{ws}}{s^2}\right| = \frac{e^{2w}}{4 + t^2},\]
\Pg{181}since
\[\int\limits_{-\infty}^{\infty} \frac{dt}{4 + t^2}\]
converges.

The value of the integral $J(w)$ is given by the following

\textbf{Theorem:} {\itshape 1. For $w \leq 0$, we have
\[J(w) = 0.\]
\par}

{\itshape 2. For $w \geq 0$, we have
\[J(w) = 2\pi i w.\]
\par}

\textbf{Proof:} For positive $T$ I set
\[J(w, T) = \int\limits_{2-Ti}^{2+Ti} \frac{e^{ws}}{s^2}\, ds;\]
then
\[J(w) = \lim\limits_{T=\infty} J(w, T).\]

1. Let $w \leq 0$. I apply Cauchy's theorem to the domain bounded by the segment from $2 - Ti$ to $2 + Ti$ and the semicircle drawn to its right with that segment as diameter. Since $\frac{e^{ws}}{s^2}$ is regular in this domain, we get
\[J(w, T) = \int\limits_{2-Ti}^{2+Ti} \frac{e^{ws}}{s^2}\, ds,\]
where on the right the integral is over the semicircle
\[s = 2 + Te^{\varphi i}, \; -\frac{\pi}{2} \leq \varphi \leq \frac{\pi}{2}.\]
The length of this path is $\pi T$, and, since $\sigma \geq 2$, $|s| \geq T$, the absolute value of the integrand at every point on the path is
\[\leq \frac{e^{2w}}{T^2};\]
hence
\[|J(w, T)| \leq \frac{\pi e^{2w}}{T},\]
and so
\[\begin{aligned} J(w) &= \lim\limits_{T=\infty} J(w, T) \\ &= 0.\end{aligned}\]

2. Let $w \geq 0$. I assume $T > 2$ and apply Cauchy's theorem to the domain bounded by the segment from $2 - Ti$ \Pg{182}to $2 + Ti$ and the semicircle drawn to the left with this segment as diameter. The domain contains the pole $s = 0$ with residue $w$; hence
\[J(w, T) - 2\pi i w = \int\limits_{2-Ti}^{2+Ti} \frac{e^{ws}}{s^2}\, ds,\]
where the integration is over the semicircle
\[s = 2 + Te^{\varphi i}, \; \frac{3\pi}{2} \geq \varphi \geq \frac{\pi}{2}.\]
The length of this semicircle is $\pi T$, and since $\sigma \leq 2$, $|s| \geq T - 2$, the absolute value of the integrand is uniformly
\[\leq \frac{e^{2w}}{(T - 2)^2};\]
this gives
\[\begin{aligned} |J(w, T) - 2\pi i w| &\leq \frac{\pi e^{2w} T}{(T - 2)^2}, \\ J(w) &= \lim\limits_{T=\infty} J(w, T) \\ &= 2\pi i w.\end{aligned}\]

Now that the theorem is proved, it gives us a still sharper estimate for $J(w, T)$ than the one we found along the way, and one valid for all $T > 0$. In fact, for all $w \gtreqless 0$ we have
\[\begin{aligned} \left|\int\limits_{2+Ti}^{2+\infty i} \frac{e^{ws}}{s^2}\, ds\right| &\leq \int\limits_{T}^{\infty} \frac{e^{2w}}{t^2}\, dt \\ &= \frac{e^{2w}}{T},\end{aligned}\]
and likewise
\[\begin{aligned} \left|\int\limits_{2-\infty i}^{2-Ti} \frac{e^{ws}}{s^2}\, ds\right| &\leq \int\limits_{-\infty}^{-T} \frac{e^{2w}}{t^2}\, dt \\ &= \frac{e^{2w}}{T},\end{aligned}\]
so
\[|J(w) - J(w, T)| \leq \frac{2e^{2w}}{T},\]
that is,
\FA{49-1}\[|J(w, T)| \leq \frac{2e^{2w}}{T} \quad \text{for } w \leq 0, \tag{1}\]
\FA{49-2}\[|J(w, T) - 2\pi i w| \leq \frac{2e^{2w}}{T} \quad \text{for } w \geq 0. \tag{2}\]

\Pg{183}The theorem we have proved can also be written in the following form. If for $y > 0$ we set
\[y^s = e^{ws},\]
where $w$ denotes the real value of $\log y$, we get
\[\frac{1}{2\pi i}\int\limits_{2-\infty i}^{2+\infty i}\frac{y^s}{s^2}\,ds \left\{\begin{array}{ll} = 0 & \text{for } 0 < y \leq 1, \\ = \log y & \text{for } 1 \leq y, \end{array}\right.,\]
and \FR{49-1}{(1)} and \FR{49-2}{(2)} give (since $\pi > 1$), if $T > 0$,
\FA{49-3}\[\left|\frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s^2}\,ds\right| < \frac{y^2}{T} \quad \text{for } 0 < y \leq 1, \tag{3}\]
\FA{49-4}\[\left|\frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s^2}\,ds - \log y\right| < \frac{y^2}{T} \quad \text{for } 1 \leq y. \tag{4}\]
A complex number depending on $T$ and $y$ whose absolute value is $< \frac{y^2}{T}$ can be written as
\[\Theta\,\frac{y^2}{T} = \Theta(T, y)\,\frac{y^2}{T},\]
where
\[|\Theta| = |\Theta(T, y)| < 1.\]
So by \FR{49-3}{(3)} and \FR{49-4}{(4)}, assuming $T > 0$, we have
\[\frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s^2}\,ds \left\{\begin{array}{ll} = \Theta(T, y)\,\frac{y^2}{T} & \text{for } 0 < y \leq 1, \\ = \log y + \Theta(T, y)\,\frac{y^2}{T} & \text{for } y \geq 1, \end{array}\right.,\]
where
\[|\Theta| < 1.\]

\Sect{50}{§~50.\SourceMark{50}}{Representation of $\sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n}$ by a definite integral.}{§ 50. Representation of Σ Λ(n) log x/n by a definite integral.}

Let $x$ denote an arbitrary positive number, which need not be an integer. Take the equation valid for $\sigma > 1$,
\[-\frac{\zeta'(s)}{\zeta(s)} = \sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^s},\]
\Pg{184}and multiply it by $\frac{x^s}{s^2}$:
\FA{50-1}\[-\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)} = \sum\limits_{n=1}^{\infty}\frac{x^s}{s^2}\frac{\Lambda(n)}{n^s}. \tag{1}\]
On the straight segment $\sigma = 2$, $-T \leq t \leq T$, where $T > 0$, the series on the right-hand side of \FR{50-1}{(1)} is uniformly convergent, since there
\[\left|\frac{x^s}{s^2}\frac{\Lambda(n)}{n^s}\right| = \frac{x^2}{4+t^2}\frac{\Lambda(n)}{n^2}.\]
So the series can be integrated term by term along the straight path from $2 - Ti$ to $2 + Ti$; dividing by $2\pi i$ at the same time gives
\[\begin{aligned} -\frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}\,ds &= \frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\sum\limits_{n=1}^{\infty}\frac{x^s}{s^2}\frac{\Lambda(n)}{n^s}\,ds \\ &= \frac{1}{2\pi i}\sum\limits_{n=1}^{\infty}\int\limits_{2-Ti}^{2+Ti}\frac{x^s}{s^2}\frac{\Lambda(n)}{n^s}\,ds \\ &= \sum\limits_{n=1}^{\infty}\Lambda(n)\frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\frac{\left(\frac{x}{n}\right)^s}{s^2}\,ds.\end{aligned}\]
Now for $n \leq x$ we have
\[y = \frac{x}{n} \geq 1,\]
and for $n \geq x$ we have
\[0 < y = \frac{x}{n} \leq 1;\]
so by relations \FR{49-3}{(3)} and \FR{49-4}{(4)} of the \Go{\Here-s-49}{preceding section}, for the terms $n = 1, 2, \cdots, [x]$ we have
\[\left|\frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\frac{\left(\frac{x}{n}\right)^s}{s^2}\,ds - \log\frac{x}{n}\right| < \frac{x^2}{Tn^2},\]
and for the terms $n = [x] + 1, [x] + 2, \cdots$,
\[\left|\frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\frac{\left(\frac{x}{n}\right)^s}{s^2}\,ds\right| < \frac{x^2}{Tn^2};\]
\Pg{185}hence
\FA{50-2}\[\begin{aligned}{}&\left|-\frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}\,ds - \sum\limits_{n=1}^{x}\Lambda(n)\log\frac{x}{n}\right| \\ &= \left|\sum\limits_{n=1}^{x}\Lambda(n)\left(\frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\frac{\left(\frac{x}{n}\right)^s}{s^2}\,ds - \log\frac{x}{n}\right) + \sum\limits_{n=x+1}^{\infty}\Lambda(n)\frac{1}{2\pi i}\int\limits_{2-Ti}^{2+Ti}\frac{\left(\frac{x}{n}\right)^s}{s^2}\,ds\right| \\ &< \sum\limits_{n=1}^{\infty}\Lambda(n)\frac{x^2}{Tn^2} \\ &= \frac{x^2}{T}\sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^2}.\end{aligned} \tag{2}\]

Since the right-hand side of \FR{50-2}{(2)} has limit $0$ for $T = \infty$, we have
\[-\frac{1}{2\pi i}\lim\limits_{T=\infty}\int\limits_{2-Ti}^{2+Ti}\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}\,ds = \sum\limits_{n=1}^{x}\Lambda(n)\log\frac{x}{n}.\]
We can write this simply as
\[\sum\limits_{n=1}^{x}\Lambda(n)\log\frac{x}{n} = -\frac{1}{2\pi i}\int\limits_{2-\infty i}^{2+\infty i}\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}\,ds,\]
since the integral on the right converges by
\[\left|\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}\right| \leq \frac{x^2}{4+t^2}\sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^2}.\]

We have thus represented
\[\sum\limits_{n=1}^{x}\Lambda(n)\log\frac{x}{n}\]
exactly by an integral along an infinite path. For what follows, an approximation formula using an integral along a finite path is more convenient. Setting $T = x^2$ in \FR{50-2}{(2)} gives
\[\left|-\frac{1}{2\pi i}\int\limits_{2-x^2i}^{2+x^2i}\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}\,ds - \sum\limits_{n=1}^{x}\Lambda(n)\log\frac{x}{n}\right| < \sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^2},\]
and hence
\[\sum\limits_{n=1}^{x}\Lambda(n)\log\frac{x}{n} = -\frac{1}{2\pi i}\int\limits_{2-x^2i}^{2+x^2i}\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}\,ds + O(1).\]

\Sect{51}{\Pg{186}§~51.\SourceMark{51}}{Application of Cauchy's integral theorem.}{§ 51. Application of Cauchy's integral theorem.}

Now, assuming $x > \sqrt{3}$, I apply Cauchy's theorem to the integrand
\[\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}\]
and the closed path of integration $ABCDEFA$, where
\[\begin{aligned} A &= 2 - x^2i, \\ B &= 2 + x^2i, \\ C &= 1 - \frac{1}{c\log^9(x^2)} + x^2i, \\ D &= 1 - \frac{1}{c\log^9 3} + 3i, \\ E &= 1 - \frac{1}{c\log^9 3} - 3i, \\ F &= 1 - \frac{1}{c\log^9(x^2)} - x^2i,\end{aligned}\]
$c$ denotes the constant of \Go{\Here-s-48}{§~48}, the segments $AB$, $BC$, $DE$, $FA$ are straight, $CD$ denotes the arc of the curve
\[\sigma = 1 - \frac{1}{c\log^9 t}, \quad x^2 \geq t \geq 3,\]
and $EF$ the arc of the curve
\[\sigma = 1 - \frac{1}{c\log^9(-t)}, \quad -3 \geq t \geq -x^2.\]

$\frac{x^s}{s^2}$ is regular in this domain and on its boundary and has, for $s = 1$, the nonzero value $x$. By the theorem of \Go{\Here-s-48}{§~48}, the function $\frac{\zeta'(s)}{\zeta(s)}$ is regular in this domain and on its boundary except at the interior point $s = 1$, which is a pole of the first order with residue $-1$. So the integrand
\[\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}\]
is regular on the boundary and in the interior except at the point $s = 1$, which is a pole of the first order with residue $-x$. Applying Cauchy's theorem therefore \Pg{187}gives
\[\begin{aligned}{}&\int\limits_{A}^{B} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds + \int\limits_{B}^{C} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds + \int\limits_{C}^{D} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds + \int\limits_{D}^{E} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds \\ &\qquad\qquad + \int\limits_{E}^{F} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds + \int\limits_{F}^{A} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds = - 2\pi i x,\end{aligned}\]
so for the integral in the final formula of the \Go{\Here-s-50}{preceding section} we have
\FA{51-1}\[\begin{aligned}{}&\qquad\qquad \int\limits_{2-x^2 i}^{2+x^2 i} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds = \int\limits_{A}^{B} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds \\ &\left\{ \begin{aligned}{}&= - 2\pi i x + \int\limits_{A}^{F} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds + \int\limits_{F}^{E} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds + \int\limits_{E}^{D} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds \\ &\qquad\qquad + \int\limits_{D}^{C} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds + \int\limits_{C}^{B} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds. \end{aligned} \right..\end{aligned} \tag{1}\]

1. First, on the path $ED$, whose length is 6,
\[\left| \frac{1}{s^2} \frac{\zeta'(s)}{\zeta(s)} \right|\]
is less than a constant independent of $x$, and on that path
\[| x^s | = x^{1-\frac{1}{c \log^9 3}}.\]
Hence
\FA{51-2}\[\int\limits_{E}^{D} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds = O\left( x^{1-\frac{1}{c \log^9 3}} \right). \tag{2}\]

2. Next, using inequality \FR{48-2}{(2)} of \Go{\Here-s-48}{§~48} and the symmetry of the upper and lower half-planes, we have
\[\begin{aligned} \left| \int\limits_{C}^{B} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds \right| &= \left| \int\limits_{A}^{F} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds \right| \\ &= \left| \int\limits_{1-\frac{1}{c \log^9 (x^2)}}^{2} \frac{x^{\sigma + x^2 i}}{(\sigma + x^2 i)^2} \frac{\zeta'(\sigma + x^2 i)}{\zeta(\sigma + x^2 i)} d\sigma \right|\end{aligned}\]
\Pg{188}\FA{51-3}\[\begin{aligned}{}&< b \log^9 (x^2) \int\limits_{1-\frac{1}{c \log^9 (x^2)}}^{2} \frac{x^\sigma}{\sigma^2 + x^4} d\sigma \\ &< b \log^9 (x^2) \int\limits_{0}^{2} \frac{x^2}{x^4} d\sigma \\ &= 2b \frac{\log^9 (x^2)}{x^2} \\ &= O\left( \frac{\log^9 x}{x^2} \right).\end{aligned} \tag{3}\]

3. The same inequality also gives
\FA{51-4}\[\begin{aligned}{}&\qquad\qquad \left| \int\limits_{D}^{C} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds \right| = \left| \int\limits_{F}^{E} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds \right| \\ &= \left| \int\limits_{3}^{x^2} \frac{x^{1-\frac{1}{c \log^9 t}+ti}}{\left( 1 - \frac{1}{c \log^9 t} + ti \right)^2} \frac{\zeta'\left( 1 - \frac{1}{c \log^9 t} + ti \right)}{\zeta\left( 1 - \frac{1}{c \log^9 t} + ti \right)} \left( \frac{9}{ct \log^{10} t} + i \right) dt \right| \\ &< \int\limits_{3}^{x^2} \frac{x^{1-\frac{1}{c \log^9 t}}}{t^2} b \log^9 t \left( \frac{9}{c \cdot 3 \log^{10} 3} + 1 \right) dt \\ &= O \int\limits_{3}^{x^2} \frac{x^{1-\frac{1}{c \log^9 t}}}{t^2} \log^9 t \, dt \\ &= O\left( x \log^9 x \int\limits_{3}^{x^2} \frac{x^{-\frac{1}{c \log^9 t}}}{t^2} dt \right).\end{aligned} \tag{4}\]
From a certain point on,
\[3 < e^{\sqrt[10]{\log x}} < x^2;\]
take $x$ beyond that point. We may do so, since all that matters is how these integrals behave as $x$ increases to infinity. Split the integral in \FR{51-4}{(4)} into two parts at $e^{\sqrt[10]{\log x}}$; this gives
\Pg{189}\[\begin{aligned} \int\limits_{3}^{x^2} \frac{x^{-\frac{1}{c \log^9 t}}}{t^2} dt &= \int\limits_{3}^{e^{\sqrt[10]{\log x}}} \frac{x^{-\frac{1}{c \log^9 t}}}{t^2} dt + \int\limits_{e^{\sqrt[10]{\log x}}}^{x^2} \frac{x^{-\frac{1}{c \log^9 t}}}{t^2} dt \\ &< x^{-\frac{1}{c \log^9 \left( e^{\sqrt[10]{\log x}} \right)}} \int\limits_{3}^{e^{\sqrt[10]{\log x}}} \frac{dt}{t^2} + \int\limits_{e^{\sqrt[10]{\log x}}}^{x^2} \frac{dt}{t^2} \\ &< x^{-\frac{1}{c \log^{\frac{9}{10}} x}} \int\limits_{3}^{\infty} \frac{dt}{t^2} + \int\limits_{e^{\sqrt[10]{\log x}}}^{\infty} \frac{dt}{t^2} \\ &= O\left( e^{-\frac{\log x}{c \log^{\frac{9}{10}} x}} \right) + O\left( e^{-\sqrt[10]{\log x}} \right) \\ &= O\left( e^{-\frac{1}{c} \sqrt[10]{\log x}} \right) + O\left( e^{-\sqrt[10]{\log x}} \right) \\ &= O\left( e^{-\frac{1}{c} \sqrt[10]{\log x}} \right),\end{aligned}\]
so substituting this in \FR{51-4}{(4)} gives
\FA{51-5}\[\begin{aligned} \left| \int\limits_{D}^{C} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds \right| &= \left| \int\limits_{F}^{E} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds \right| \\ &= O\left( x \log^9 x \, e^{-\frac{1}{c} \sqrt[10]{\log x}} \right) \\ &= O\left( x e^{-\sqrt[11]{\log x}} \right);\end{aligned} \tag{5}\]
indeed, we even have
\[\begin{aligned} \lim\limits_{x=\infty} \frac{\log^9 x \, e^{-\frac{1}{c} \sqrt[10]{\log x}}}{e^{-\sqrt[11]{\log x}}} &= \lim\limits_{y=\infty} \frac{y^9 e^{-\frac{1}{c} \sqrt[10]{y}}}{e^{-\sqrt[11]{y}}} \\ &= \lim\limits_{z=\infty} \frac{z^{990} e^{-\frac{1}{c} z^{11}}}{e^{-z^{10}}} \\ &= \lim\limits_{z=\infty} \frac{z^{990} e^{(z^{10})}}{e^{\frac{1}{c} z^{11}}} \\ &= 0.\end{aligned}\]

\Pg{190}Substituting \FR{51-2}{(2)}, \FR{51-3}{(3)}, and \FR{51-5}{(5)} in \FR{51-1}{(1)} gives
\[\begin{aligned} \int\limits_{2-x^2 i}^{2+x^2 i} \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds &= - 2\pi i x + O\left( x^{1-\frac{1}{c \log^9 3}} \right) + O\left( \frac{\log^9 x}{x^2} \right) + O\left( x e^{-\sqrt[11]{\log x}} \right) \\ &= - 2\pi i x + O\left( x e^{-\sqrt[11]{\log x}} \right),\end{aligned}\]
and so, together with the final formula of the \Go{\Here-s-50}{preceding section},
\FA{51-6}\[\sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n} = x + O\left( x e^{-\sqrt[11]{\log x}} \right). \tag{6}\]

\Sect{52}{§~52.\SourceMark{52}}{A preliminary shortcut to the prime number theorem without a more precise estimate of the remainder.}{§ 52. A preliminary shortcut to the prime number theorem without a more precise estimate of the remainder.}

In particular, the final formula \FR{51-6}{(6)} of the \Go{\Here-s-51}{preceding section} contains the \Example{91}non-trivial result
\[\sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n} = O(x).\]
This also follows easily, to be sure, from the formula in \Go{\Here-s-18}{§~18} that can be proved by elementary means,
\[\begin{aligned} \sum\limits_{n=1}^{x} \Lambda(n) &= \psi(x) \\ &= O(x),\end{aligned}\]
by the following transformation, valid for $x \geq 1$:
\FA{52-1}\[\begin{aligned} \sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n} &= \sum\limits_{n=1}^{x} (\psi(n) - \psi(n-1)) \log \frac{x}{n} \\ &= \sum\limits_{n=1}^{x} \psi(n) \left( \log \frac{x}{n} - \log \frac{x}{n+1} \right) + \psi(x) \log \frac{x}{[x]+1} \\ &= \sum\limits_{n=1}^{x} \psi(n) \log \left( 1 + \frac{1}{n} \right) + \psi(x) \log \frac{x}{[x]+1} \\ &= O \sum\limits_{n=1}^{x} n \cdot \frac{1}{n} + O\left( x \cdot \log \frac{x+1}{x} \right) \\ &= O(x) + O(1) \\ &= O(x).\end{aligned} \tag{1}\]

\Pg{191}But it is quite interesting to point out what follows in the other direction. If we use the result of the \Go{\Here-s-51}{preceding section} to the accuracy expressed by
\[\sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n} \sim x,\]
then, since
\[\log\left(1 + \frac{1}{n}\right) = \frac{1}{n} + O\left(\frac{1}{n^2}\right),\]
identity \FR{52-1}{(1)} gives\footnote{The trivial estimate
\[\psi(n) = O(n \log n)\]
(instead of $O(n)$) suffices for the second and third terms on the right-hand side of the next formula.}
\[\begin{aligned} x + o(x) &= \sum\limits_{n=1}^{x} \psi(n) \frac{1}{n} + O \sum\limits_{n=1}^{x} \psi(n) \frac{1}{n^2} + O\left(\psi(x) \cdot \log \frac{x+1}{x}\right) \\ &= \sum\limits_{n=1}^{x} \frac{\psi(n)}{n} + O \sum\limits_{n=1}^{x} n \log n \cdot \frac{1}{n^2} + O\left(x \log x \cdot \frac{1}{x}\right) \\ &= \sum\limits_{n=1}^{x} \frac{\psi(n)}{n} + O(\log^2 x) + O(\log x),\end{aligned}\]
\FA{52-2}\[\sum\limits_{n=1}^{x} \frac{\psi(n)}{n} = x + o(x). \tag{2}\]

This is a new result for us here, and by itself it lets us go on to the prime number theorem by elementary means: Let $\delta > 0$ be given. Then by \FR{52-2}{(2)}
\[\begin{aligned} \sum\limits_{n=1}^{x+\delta x} \frac{\psi(n)}{n} &= x + \delta x + o(x + \delta x) \\ &= x + \delta x + o(x),\end{aligned}\]
so, subtracting \FR{52-2}{(2)} from this, we have
\[\sum\limits_{n=x+1}^{x+\delta x} \frac{\psi(n)}{n} = \delta x + o(x).\]
Now
\[\sum\limits_{n=x+1}^{x+\delta x} \frac{\psi(n)}{n} \left\{ \begin{aligned}{}&\leq \psi(x + \delta x) \sum\limits_{n=x+1}^{x+\delta x} \frac{1}{n}, \\ &\geq \psi(x) \sum\limits_{n=x+1}^{x+\delta x} \frac{1}{n}; \end{aligned} \right.,\]
\Pg{192}so, since\footnote{This follows from the relations ($v, w$ integral, $w \geq v - 1 \geq 1$)
\[\sum\limits_{n=v}^{w} \frac{1}{n} \left\{ \begin{aligned}{}&\leq \int\limits_{v-1}^{w} \frac{du}{u} = \log \frac{w}{v-1}, \\ &\geq \int\limits_{v}^{w+1} \frac{du}{u} = \log \frac{w+1}{v} \end{aligned} \right.\]
for $v = [x] + 1$, $w = [x + \delta x]$, in view of
\[\begin{aligned} [x + \delta x] &\sim (1 + \delta)[x], \\ [x + \delta x] + 1 &\sim (1 + \delta)([x] + 1).\end{aligned}\]
}
\[\sum\limits_{n=x+1}^{x+\delta x} \frac{1}{n} = \log(1 + \delta) + o(1),\]
we have
\[\begin{aligned} \psi(x)(\log(1 + \delta) + o(1)) &\leq \delta x + o(x), \\ \psi(x + \delta x)(\log(1 + \delta) + o(1)) &\geq \delta x + o(x),\end{aligned}\]
hence
\FA{52-3}\[\begin{aligned} \psi(x) &\leq x \cdot \frac{\delta + o(1)}{\log(1 + \delta) + o(1)} \\ &= \frac{\delta}{\log(1 + \delta)} x + o(x),\end{aligned} \tag{3}\]
\FA{52-4}\[\psi(x + \delta x) \geq \frac{\delta}{\log(1 + \delta)} x + o(x), \tag{4}\]
or, replacing $x$ in \FR{52-4}{(4)} by $\frac{x}{1 + \delta}$,
\FA{52-5}\[\psi(x) \geq \frac{\delta}{\log(1 + \delta)} \frac{x}{1 + \delta} + o(x). \tag{5}\]

\FR{52-3}{(3)} says
\[\limsup_{x=\infty} \frac{\psi(x)}{x} \leq \frac{\delta}{\log(1 + \delta)}\]
for all $\delta > 0$, and therefore, since
\[\lim_{\delta=0} \frac{\delta}{\log(1 + \delta)} = 1,\]
\FA{52-6}\[\limsup_{x=\infty} \frac{\psi(x)}{x} \leq 1. \tag{6}\]

\FR{52-5}{(5)} says
\[\liminf_{x=\infty} \frac{\psi(x)}{x} \geq \frac{\delta}{\log(1 + \delta)} \frac{1}{1 + \delta},\]
and so
\FA{52-7}\[\liminf_{x=\infty} \frac{\psi(x)}{x} \geq 1. \tag{7}\]

\Pg{193}Consequently, by \FR{52-6}{(6)} and \FR{52-7}{(7)},
\[\lim_{x=\infty} \frac{\psi(x)}{x} = 1,\]
and hence (cf. \Go{\Here-s-18}{§§~18} and \Go{\Here-s-19}{19})
\[\lim_{x=\infty} \frac{\vartheta(x)}{x} = 1,\]
\[\lim_{x=\infty} \frac{\pi(x)}{\frac{x}{\log x}} = 1,\]
and this proves the prime number theorem.

\Sect{53}{§~53.\SourceMark{53}}{A more precise estimate of the remainder in passing to $\psi(x)$ and $\vartheta(x)$.}{§ 53. A more precise estimate of the remainder in passing to ψ(x) and ϑ(x).}

I return to the final formula \FR{51-6}{(6)} of \Go{\Here-s-51}{§~51},
\FA{53-1}\[\sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n} = x + O\left(x e^{-\sqrt[11]{\log x}}\right), \tag{1}\]
and set
\[\delta = \delta(x) = e^{-\sqrt[12]{\log x}};\]
this is a function that, for $x > 1$, lies between $0$ and $1$ and decreases monotonically to zero.

From \FR{53-1}{(1)}, writing $(1 + \delta)x$ instead of $x$, we get
\[\sum\limits_{n=1}^{x+\delta x} \Lambda(n) \log \frac{x + \delta x}{n} = x + \delta x + O\left((x + \delta x) e^{-\sqrt[11]{\log(x + \delta x)}}\right),\]
and so, since
\[(x + \delta x) e^{-\sqrt[11]{\log(x + \delta x)}} < 2x e^{-\sqrt[11]{\log x}},\]
we have
\[\sum\limits_{n=1}^{x+\delta x} \Lambda(n) \log \frac{x + \delta x}{n} = x + \delta x + O\left(x e^{-\sqrt[11]{\log x}}\right),\]
or
\[\sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x + \delta x}{n} + \sum\limits_{n=x+1}^{x+\delta x} \Lambda(n) \log \frac{x + \delta x}{n} = x + \delta x + O\left(x e^{-\sqrt[11]{\log x}}\right).\]
Consequently, subtracting \FR{53-1}{(1)} from this and using
\[\log \frac{x + \delta x}{n} - \log \frac{x}{n} = \log(1 + \delta),\]
we have
\[\log(1 + \delta) \sum\limits_{n=1}^{x} \Lambda(n) + \sum\limits_{n=x+1}^{x+\delta x} \Lambda(n) \log \frac{x + \delta x}{n} = \delta x + O\left(x e^{-\sqrt[11]{\log x}}\right).\]
\Pg{194}Here
\[\begin{aligned} 0 &\leq \sum\limits_{n=x+1}^{x+\delta x} \Lambda(n) \log \frac{x + \delta x}{n} \\ &\leq \sum\limits_{n=x+1}^{x+\delta x} \Lambda(n) \log \frac{x + \delta x}{x} \\ &= \log(1 + \delta) \sum\limits_{n=x+1}^{x+\delta x} \Lambda(n) \\ &\leq \log(1 + \delta) \sum\limits_{n=x+1}^{x+\delta x} \log n \\ &\leq \log(1 + \delta) \sum\limits_{n=x+1}^{x+\delta x} \log(2x) \\ &= \log(1 + \delta) \log(2x)([x + \delta x] - [x]) \\ &< \log(1 + \delta) \log(2x)(\delta x + 1) \\ &= O(\log(1 + \delta) \log(2x) \delta x) \\ &= O(\delta^2 x \log x);\end{aligned}\]
hence
\[\begin{aligned} \log(1 + \delta) \sum\limits_{n=1}^{x} \Lambda(n) &= \delta x + O\left(x e^{-\sqrt[11]{\log x}}\right) + O(\delta^2 x \log x) \\ &= \delta x + O(\delta^2 x \log x),\end{aligned}\]
since
\[\begin{aligned} e^{-\sqrt[11]{\log x}} &= o\left(e^{-2\sqrt[12]{\log x}} \log x\right) \\ &= o(\delta^2 \log x).\end{aligned}\]
From this I go on to infer
\[\begin{aligned} \psi(x) &= \sum\limits_{n=1}^{x} \Lambda(n) \\ &= \frac{\delta}{\log(1 + \delta)} x + O\left(\frac{\delta^2}{\log(1 + \delta)} x \log x\right) \\ &= \frac{\delta}{\log(1 + \delta)} x + O(\delta x \log x).\end{aligned}\]
\Pg{195}Now
\[\begin{aligned} \lim_{\varepsilon=0}\left(\frac{\varepsilon}{\log(1+\varepsilon)}-1\right)\frac{1}{\varepsilon} &= \lim_{\varepsilon=0}\frac{\varepsilon-\log(1+\varepsilon)}{\log(1+\varepsilon)}\,\frac{1}{\varepsilon} \\ &= \lim_{\varepsilon=0}\frac{\varepsilon-\varepsilon+\dfrac{\varepsilon^2}{2}-\cdots}{\varepsilon-\dfrac{\varepsilon^2}{2}+\cdots}\cdot\frac{1}{\varepsilon} \\ &= \lim_{\varepsilon=0}\frac{\frac{1}{2}-\cdots}{1-\cdots} \\ &= \tfrac{1}{2},\end{aligned}\]
so
\[\begin{aligned} \frac{\delta}{\log(1+\delta)} &= 1+O(\delta) \\ \{ &= 1+O(\delta(x))\};\end{aligned}\]
this gives
\[\begin{aligned} \psi(x) &= x+O(\delta x)+O(\delta x\log x) \\ &= x+O(\delta x\log x) \\ &= x+O(xe^{-\sqrt[12]{\log x}}\log x) \\ &= x+O\left(xe^{-\sqrt[13]{\log x}}\right),\end{aligned}\]
which says much more than the result
\[\psi(x)=x+o(x)\]
of the \Go{\Here-s-52}{preceding section}.

In particular, for every constant $q$ this says that
\[\lim_{x=\infty}\frac{\log^q x}{x}(\psi(x)-x)=0.\]

I pass from $\psi(x)$ to $\vartheta(x)$ by using
\[\begin{aligned} \psi(x) &= \vartheta(x)+\vartheta(\sqrt{x})+\vartheta(\sqrt[3]{x})+\cdots \\ &= \vartheta(x)+O(\sqrt{x}\log x);\end{aligned}\]
this gives
\[\vartheta(x)=x+O\left(xe^{-\sqrt[13]{\log x}}\right).\]

\Sect{54}{§~54.\SourceMark{54}}{Passage from $\vartheta(x)$ to $\pi(x)$.}{§ 54. Passage from ϑ(x) to π(x).}

From
\[\vartheta(x)-x=O\left(xe^{-\sqrt[13]{\log x}}\right)\]
\Pg{196}it follows for $x\geq 2$ that
\[\begin{aligned} \pi(x) &= \sum\limits_{n=2}^{x}\frac{\vartheta(n)-\vartheta(n-1)}{\log n} \\ &= \sum\limits_{n=2}^{x}\frac{1}{\log n}+\sum\limits_{n=2}^{x}\frac{\vartheta(n)-n-(\vartheta(n-1)-(n-1))}{\log n} \\ &= \sum\limits_{n=2}^{x}\frac{1}{\log n}+\sum\limits_{n=2}^{x}(\vartheta(n)-n)\left(\frac{1}{\log n}-\frac{1}{\log(n+1)}\right)+\frac{1}{\log 2}+\frac{\vartheta(x)-[x]}{\log([x]+1)} \\ &= \int\limits_{2}^{x}\frac{du}{\log u}+O(1)+O\sum\limits_{n=2}^{x}ne^{-\sqrt[13]{\log n}}\frac{1}{n\log^2 n}+O\left(\frac{xe^{-\sqrt[13]{\log x}}}{\log x}\right) \\ &= \int\limits_{2}^{x}\frac{du}{\log u}+O\sum\limits_{n=2}^{x}e^{-\sqrt[13]{\log n}}+O\left(xe^{-\sqrt[13]{\log x}}\right) \\ &= \int\limits_{2}^{x}\frac{du}{\log u}+O\int\limits_{1}^{\sqrt{x}}e^{-\sqrt[13]{\log u}}\,du+O\int\limits_{\sqrt{x}}^{x}e^{-\sqrt[13]{\log u}}\,du+O\left(xe^{-\sqrt[13]{\log x}}\right) \\ &= \int\limits_{2}^{x}\frac{du}{\log u}+O(\sqrt{x}\cdot 1)+O\left(xe^{-\sqrt[13]{\log(\sqrt{x})}}\right)+O\left(xe^{-\sqrt[13]{\log x}}\right) \\ &= \int\limits_{2}^{x}\frac{du}{\log u}+O\left(xe^{-\frac{1}{\sqrt[13]{2}}\sqrt[13]{\log x}}\right) \\ &= \int\limits_{2}^{x}\frac{du}{\log u}+O\left(xe^{-\sqrt[14]{\log x}}\right).\end{aligned}\]

This proves, for every $q$, that
\[\lim_{x=\infty}\frac{\log^q x}{x}\left(\pi(x)-\int\limits_{2}^{x}\frac{du}{\log u}\right)=0,\]
and the reader now has in hand all the consequences drawn from it in \Go{\Here-s-10}{§~10} of the introduction, in particular the chain of relations
\[\begin{aligned} \pi(x) &= \frac{x}{\log x}+O\left(\frac{x}{\log^2 x}\right), \\ \pi(x) &= \frac{x}{\log x}+\frac{x}{\log^2 x}+o\left(\frac{x}{\log^2 x}\right),\end{aligned}\]
\Pg{197}\[\begin{aligned} \pi(x) &= \frac{x}{\log x}+\frac{x}{\log^2 x}+O\left(\frac{x}{\log^3 x}\right), \\ \pi(x) &= \frac{x}{\log x}+\frac{x}{\log^2 x}+\frac{2x}{\log^3 x}+o\left(\frac{x}{\log^3 x}\right),\end{aligned}\]
etc.

\setcounter{footnote}{0}\PaperStart{14}{13. Consequences of the prime number theorem and of the sharper relations for π(x).}
\PartTitle{Chapter Thirteen.}{Consequences of the prime number theorem and of the sharper relations for $\pi(x)$.}

\Sect{55}{§~55.\SourceMark{55}}{On $\sum\limits_{p\leq x}\frac{\log p}{p}$, $\sum\limits_{p\leq x}\frac{1}{p}$, and $\sum\limits_{p\leq x}F(p)$ in general.}{§ 55. On Σ log p/p, Σ 1/p, and Σ F(p) in general.}

I now want to draw from the prime number theorem and its more precise form a number of further consequences not yet mentioned in the introduction, and I begin by sharpening the relations derived by elementary means in \Go{\Here-s-26}{§~26} and § \Go{\Here-s-28}{28} for
\[\sum\limits_{p\leq x}\frac{\log p}{p}\]
and
\[\sum\limits_{p\leq x}\frac{1}{p}.\]
They then read:
\[\sum\limits_{p\leq x}\frac{\log p}{p}=\log x+O(1)\]
and
\[\sum\limits_{p\leq x}\frac{1}{p}=\log\log x+B+O\left(\frac{1}{\log x}\right);\]
here, by \Go{\Here-s-36}{§~36},
\[B=C-\sum\limits_{m=2}^{\infty}\sum\limits_{p}\frac{1}{mp^m}.\]

Now
\Pg{198}\[\begin{aligned} \sum\limits_{p\leq x}\frac{\log p}{p} &= \sum\limits_{n=2}^{x}\frac{\vartheta(n)-\vartheta(n-1)}{n} \\ &= \sum\limits_{n=2}^{x}\frac{1}{n}+\sum\limits_{n=2}^{x}\frac{(\vartheta(n)-n)-(\vartheta(n-1)-(n-1))}{n} \\ &= \log x+C-1+O\left(\frac{1}{x}\right)+\sum\limits_{n=2}^{x}O\left(ne^{-\sqrt[13]{\log n}}\right)\left(\frac{1}{n}-\frac{1}{n+1}\right)+\frac{1}{2}+O\left(\frac{xe^{-\sqrt[13]{\log x}}}{x}\right) \\ &= \log x+C-\frac{1}{2}+O\left(\frac{1}{x}\right)+\sum\limits_{n=2}^{x}O\left(\frac{e^{-\sqrt[13]{\log n}}}{n}\right)+O\left(e^{-\sqrt[13]{\log x}}\right).\end{aligned}\]
In this expression, since
\[\frac{e^{-\sqrt[13]{\log n}}}{n}=O\left(\frac{1}{n\log^2 n}\right),\]
the series
\[\sum\limits_{n=2}^{\infty}O\left(\frac{e^{-\sqrt[13]{\log n}}}{n}\right)\]
is convergent; more precisely, if $D$ denotes its sum,
\[\begin{aligned} \sum\limits_{n=2}^{x}O\left(\frac{e^{-\sqrt[13]{\log n}}}{n}\right) &= D+O\int\limits_{x}^{\infty}\frac{e^{-\sqrt[13]{\log u}}}{u}\,du \\ &= D+O\int\limits_{\log x}^{\infty}e^{-\sqrt[13]{v}}\,dv \\ &= D+O\int\limits_{\log x}^{\infty}e^{-\sqrt[14]{v}}e^{-\sqrt[14]{v}}\,dv \\ &= D+O\left(e^{-\sqrt[14]{\log x}}\int\limits_{\log x}^{\infty}e^{-\sqrt[14]{v}}\,dv\right) \\ &= D+O\left(e^{-\sqrt[14]{\log x}}\right);\end{aligned}\]
from this we get
\[\sum\limits_{p\leq x}\frac{\log p}{p}=\log x+E+O\left(e^{-\sqrt[14]{\log x}}\right),\]
and so for every $q$,
\FA{55-1}\[\sum\limits_{p\leq x}\frac{\log p}{p}=\log x+E+O\left(\frac{1}{\log^q x}\right). \tag{1}\]

\Pg{199}The value of the constant $E$ is easy to express. As $s$ decreases to $1$, we have by \Go{\Here-s-43}{§~43}
\[\begin{aligned} \sum\limits_{p,m} \frac{\log p}{p^{ms}} &= \sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^s} \\ &= -\frac{\zeta'(s)}{\zeta(s)} \\ &= \frac{1}{s-1} - C + \varepsilon_1(s)\end{aligned}\]
and
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{1}{n^s} &= \zeta(s) \\ &= \frac{1}{s-1} + C + \varepsilon_2(s),\end{aligned}\]
where
\[\lim_{s=1} \varepsilon_1(s) = 0\]
and
\[\lim_{s=1} \varepsilon_2(s) = 0;\]
hence
\[\lim_{s=1} \sum\limits_{n=1}^{\infty} \frac{\Lambda(n)-1}{n^s} = -2C.\]

By \FR{55-1}{(1)}, and using
\[\sum\limits_{\substack{p,m \\ p^m \leq x \\ m \geq 2}} \frac{\log p}{p^m} = \sum\limits_{p} \frac{\log p}{p(p-1)} + o(1)\]
along with
\[\sum\limits_{n=1}^{x} \frac{1}{n} = \log x + C + o(1),\]
we have
\[\begin{aligned} \sum\limits_{n=1}^{x} \frac{\Lambda(n)-1}{n} &= \sum\limits_{p \leq x} \frac{\log p}{p} + \sum\limits_{\substack{p,m \\ p^m \leq x \\ m \geq 2}} \frac{\log p}{p^m} - \sum\limits_{n=1}^{x} \frac{1}{n} \\ &= \log x + E + o(1) + \sum\limits_{p} \frac{\log p}{p(p-1)} - \log x - C \\ &= E - C + \sum\limits_{p} \frac{\log p}{p(p-1)} + o(1),\end{aligned}\]
\Pg{200}that is, the series
\[\sum\limits_{n=1}^{\infty} \frac{\Lambda(n)-1}{n} = E - C + \sum\limits_{p} \frac{\log p}{p(p-1)}\]
is convergent. So by the continuity theorem for Dirichlet series,
\[\begin{aligned} -2C &= E - C + \sum\limits_{p} \frac{\log p}{p(p-1)}, \\ E &= -C - \sum\limits_{p} \frac{\log p}{p(p-1)},\end{aligned}\]
and hence by \FR{55-1}{(1)}, for every $q$,
\[\sum\limits_{p \leq x} \frac{\log p}{p} = \log x - C - \sum\limits_{p} \frac{\log p}{p(p-1)} + O\left(\frac{1}{\log^q x}\right),\]
which by
\[\sum\limits_{p \leq x} \frac{\log p}{p(p-1)} = \sum\limits_{p} \frac{\log p}{p(p-1)} + O \sum\limits_{n=x}^{\infty} \frac{\log n}{n^2}\]
can also be written as
\[\sum\limits_{p \leq x} \frac{\log p}{p-1} = \log x - C + O\left(\frac{1}{\log^q x}\right).\]

It is very interesting that the two limits
\[\lim_{x=\infty} \left(\sum\limits_{n=1}^{x} \frac{1}{n} - \log x\right)\]
and
\[\lim_{x=\infty} \left(\log x - \sum\limits_{p \leq x} \frac{\log p}{p-1}\right)\]
have the same value.

For
\[\sum\limits_{p \leq x} \frac{1}{p}\]
we get
\[\begin{aligned} \sum\limits_{p \leq x} \frac{1}{p} &= \sum\limits_{n=2}^{x} \frac{\vartheta(n)-\vartheta(n-1)}{n \log n} \\ &= \sum\limits_{n=2}^{x} \frac{1}{n \log n} + \sum\limits_{n=2}^{x} O\left(n e^{-\sqrt[13]{\log n}}\right) \left(\frac{1}{n \log n} - \frac{1}{(n+1)\log(n+1)}\right) + \frac{1}{2 \log 2} + O\left(\frac{x e^{-\sqrt[13]{\log x}}}{x \log x}\right) \\ &= \log \log x + A_0 + O\left(\frac{1}{x \log x}\right) + \sum\limits_{n=2}^{x} O\left(\frac{e^{-\sqrt[13]{\log n}}}{n}\right) + \frac{1}{2 \log 2} + O\left(e^{-\sqrt[13]{\log x}}\right),\end{aligned}\]
\Pg{201}and so, by the calculation above,
\[\begin{aligned}{}&= \log \log x + B + O\left(e^{-\sqrt[14]{\log x}}\right) \\ &= \log \log x + B + O\left(\frac{1}{\log^q x}\right)\end{aligned}\]
for every $q$.

The same method applies in general to a sum of the form
\[\sum\limits_{p \leq x} F(p),\]
where the function $F(u)$ is defined, or can be defined, for all $u \geq 2$ so that it satisfies, for example, the following conditions:

1. Starting at a certain point $\gamma$, assumed integral and $\geq 2$, $\frac{F(u)}{\log u}$ is positive and never increasing, and it has limit $0$ for $u = \infty$.

2.
\[\int\limits_{\gamma}^{\infty} \frac{F(u)}{\log u} du\]
diverges.

3.
\FA{55-2}\[\int\limits_{\gamma}^{\infty} \frac{F(u)}{\log u} e^{-\sqrt[14]{\log u}} du \tag{2}\]
converges.

In that case, assuming $x$ to be $> \gamma$ from the start, we get
\[\begin{aligned} \sum\limits_{p \leq x} F(p) &= \sum\limits_{p < \gamma} F(p) + \sum\limits_{\gamma \leq p \leq x} F(p) \\ &= \sum\limits_{p < \gamma} F(p) + \sum\limits_{n=\gamma}^{x} (\vartheta(n) - \vartheta(n-1)) \frac{F(n)}{\log n} \\ &= A + \sum\limits_{n=\gamma}^{x} \frac{F(n)}{\log n} + \sum\limits_{n=\gamma}^{x} O\left(n e^{-\sqrt[13]{\log n}}\right) \left(\frac{F(n)}{\log n} - \frac{F(n+1)}{\log(n+1)}\right) + O\left(\frac{x e^{-\sqrt[13]{\log x}} F(x)}{\log x}\right).\end{aligned}\]
Here we have
\[\sum\limits_{n=\gamma}^{x} \frac{F(n)}{\log n} = A_1 + \int\limits_{\gamma}^{x} \frac{F(u)}{\log u} du + O\left(\frac{F(x)}{\log x}\right).\]
Further, since the integral \FR{55-2}{(2)} is assumed convergent and its integrand is positive and never \Pg{202}increasing,
\FA{55-3}\[\lim_{u=\infty} u e^{-\sqrt[14]{\log u}} \frac{F(u)}{\log u} = 0.\footnotemark{} \tag{3}\postdisplaypenalty10000 \]\footnotetext{Indeed, under those assumptions, if $G(u)$ denotes the integrand, we have for $u \geq 2\gamma$
\[\int\limits_{\frac{u}{2}}^{u} G(v)\,dv \geq \frac{u}{2} G(u),\]
and hence
\[\lim_{u=\infty} u\,G(u) = 0.\]
} By the identity ($w \geq v \geq 2$; $w, v$ integral)
\[\begin{aligned} \sum\limits_{n=v}^{w} n e^{-\sqrt[13]{\log n}} \left(\frac{F(n)}{\log n} - \frac{F(n+1)}{\log(n+1)}\right) &= \sum\limits_{n=v}^{w} \frac{F(n)}{\log n} \left(n e^{-\sqrt[13]{\log n}} - (n-1) e^{-\sqrt[13]{\log(n-1)}}\right) \\ &\quad + \frac{F(v)}{\log v} (v-1) e^{-\sqrt[13]{\log(v-1)}} - \frac{F(w+1)}{\log(w+1)} w e^{-\sqrt[13]{\log w}},\end{aligned}\]
and in view of
\[\begin{aligned} n e^{-\sqrt[13]{\log n}} - (n-1) e^{-\sqrt[13]{\log(n-1)}} &= \int\limits_{n-1}^{n} \frac{d}{du} \left(u e^{-\sqrt[13]{\log u}}\right) du \\ &= \int\limits_{n-1}^{n} \left(e^{-\sqrt[13]{\log u}} - \frac{1}{13} e^{-\sqrt[13]{\log u}} \frac{1}{\log^{\frac{12}{13}} u}\right) du \\ &= O\left(e^{-\sqrt[13]{\log n}}\right)\end{aligned}\]
and \FR{55-3}{(3)}, the series
\[\sum\limits_{n=\gamma}^{\infty} O\left(n e^{-\sqrt[13]{\log n}}\right) \left(\frac{F(n)}{\log n} - \frac{F(n+1)}{\log(n+1)}\right) = A_2\]
is convergent and
\[\begin{aligned}{}&\sum\limits_{n=\gamma}^{x} O\left(n e^{-\sqrt[13]{\log n}}\right) \left(\frac{F(n)}{\log n} - \frac{F(n+1)}{\log(n+1)}\right) + O\left(\frac{x e^{-\sqrt[13]{\log x}} F(x)}{\log x}\right) \\ &= A_2 + O \sum\limits_{n=x+1}^{\infty} n e^{-\sqrt[13]{\log n}} \left(\frac{F(n)}{\log n} - \frac{F(n+1)}{\log(n+1)}\right) + O\left(\frac{x e^{-\sqrt[13]{\log x}} F(x)}{\log x}\right) \\ &= A_2 + O \sum\limits_{n=x+1}^{\infty} \frac{F(n)}{\log n} e^{-\sqrt[13]{\log n}} + O\left(\frac{F(x)}{\log x} x e^{-\sqrt[13]{\log x}}\right)\end{aligned}\]
\Pg{203}\[\begin{aligned}{}&= A_2 + O\int\limits_x^\infty \frac{F(u)}{\log u} e^{-\sqrt[13]{\log u}}\, du + O\left(\frac{F(x)}{\log x} x e^{-\sqrt[14]{\log x}} e^{-\sqrt[14]{\log x}}\right) \\ &= A_2 + O\int\limits_x^\infty \frac{F(u)}{\log u} e^{-\sqrt[14]{\log u}} e^{-\sqrt[14]{\log u}}\, du + O\left(e^{-\sqrt[14]{\log x}}\right) \\ &= A_2 + O\left(e^{-\sqrt[14]{\log x}} \int\limits_x^\infty \frac{F(u)}{\log u} e^{-\sqrt[14]{\log u}}\, du\right) + O\left(e^{-\sqrt[14]{\log x}}\right) \\ &= A_2 + O\left(e^{-\sqrt[14]{\log x}}\right).\end{aligned}\]
This gives
\[\sum\limits_{p \leq x} F(p) = \int\limits_\gamma^x \frac{F(u)}{\log u}\, du + A_3 + O\left(e^{-\sqrt[14]{\log x}}\right).\]

In our two cases above we had
\[F(u) = \frac{\log u}{u}\]
and
\[F(u) = \frac{1}{u}.\]

\Sect{56}{§~56.\SourceMark{56}}{On sums of the form $\sum\limits_{p \leq x} F(p, x)$.}{§ 56. On sums of the form Σ F(p, x).}

Using the prime number theorem alone, that is,
\[\vartheta(x) \sim x\]
(without the more precise estimate of the remainder), I will now prove the following theorem for some applications (in which I am concerned only with finding the leading terms):

\textbf{Theorem:} {\itshape Let $F(u, x)$ be a function of the two real arguments $u$ and $x$, where $2 \leq u \leq x$, with the following properties:\par}

1. $F(u, x) \geq 0$,

{\itshape 2. For fixed $x > 2$,
\[\frac{F(u, x)}{\log u}\]
never increases as $u$ increases from $u = 2$ to $u = x$.\par}

\Pg{204}{\itshape 3. We have
\[F(2, x) = o\int\limits_2^x \frac{F(u, x)}{\log u}\, du.\]
\par}

{\itshape Then
\[\sum\limits_{p \leq x} F(p, x) \sim \int\limits_2^x \frac{F(u, x)}{\log u}\, du.\]
\par}

\textbf{Proof:} Set
\[\vartheta(x) = x + x\varepsilon(x),\]
so that
\[\varepsilon(x) = o(1).\]
Then for $x \geq 2$ we have
\[\begin{aligned}{}&\sum\limits_{p \leq x} F(p, x) = \sum\limits_{n=2}^{x} \frac{\vartheta(n) - \vartheta(n-1)}{\log n} F(n, x) \\ &= \sum\limits_{n=2}^{x} \frac{1}{\log n} F(n, x) + \sum\limits_{n=2}^{x} \frac{n\varepsilon(n) - (n-1)\varepsilon(n-1)}{\log n} F(n, x) \\ &= \sum\limits_{n=2}^{x} \frac{F(n, x)}{\log n} + \sum\limits_{n=2}^{x-1} n\varepsilon(n)\left(\frac{F(n, x)}{\log n} - \frac{F(n+1, x)}{\log(n+1)}\right) + \frac{F(2, x)}{\log 2} + [x]\varepsilon([x])\frac{F([x], x)}{\log[x]}.\end{aligned}\]
By the hypotheses,
\[\sum\limits_{n=2}^{x} \frac{F(n, x)}{\log n} + \frac{F(2, x)}{\log 2} = \int\limits_2^x \frac{F(u, x)}{\log u}\, du + o\int\limits_2^x \frac{F(u, x)}{\log u}\, du.\]
Given $\delta > 0$, we have for all $u \geq \omega = \omega(\delta)$,
\[|\varepsilon(u)| < \delta,\]
so for $x \geq 2$, $x \geq \omega + 1$,
\[\begin{aligned}{}&\left|\sum\limits_{n=2}^{x-1} n\varepsilon(n)\left(\frac{F(n, x)}{\log n} - \frac{F(n+1, x)}{\log(n+1)}\right) + [x]\varepsilon([x])\frac{F([x], x)}{\log[x]}\right| \\ &< O(F(2, x)) + \delta\sum\limits_{n=\omega}^{x-1} n\left(\frac{F(n, x)}{\log n} - \frac{F(n+1, x)}{\log(n+1)}\right) + \delta[x]\frac{F([x], x)}{\log[x]} \\ &= \delta\sum\limits_{n=\omega}^{x} \frac{F(n, x)}{\log n} + O(F(2, x)) \\ &= \delta\int\limits_2^x \frac{F(u, x)}{\log u}\, du + o\int\limits_2^x \frac{F(u, x)}{\log u}\, du;\end{aligned}\]
\Pg{205}since this holds for every $\delta > 0$,
\[\sum\limits_{n=2}^{x-1} n\varepsilon(n)\left(\frac{F(n, x)}{\log n} - \frac{F(n+1, x)}{\log(n+1)}\right) + [x]\varepsilon([x])\frac{F([x], x)}{\log[x]} = o\int\limits_2^x \frac{F(u, x)}{\log u}\, du.\]
This gives
\[\begin{aligned} \sum\limits_{p \leq x} F(p, x) &= \int\limits_2^x \frac{F(u, x)}{\log u}\, du + o\int\limits_2^x \frac{F(u, x)}{\log u}\, du \\ &\sim \int\limits_2^x \frac{F(u, x)}{\log u}\, du,\end{aligned}\]
as asserted.

I make the following applications of this:

I. The number $\pi_2(x)$ of numbers up to $x$ made up of two distinct prime factors is half the number of solutions of
\FA{56-1}\[pq \leq x, \tag{1}\]
where $p, q$ are distinct primes. So obviously
\[2\pi_2(x) = \sum\limits_{p \leq x} \pi\left(\frac{x}{p}\right) - \pi(\sqrt{x});\]
for
\[\sum\limits_{p \leq x} \pi\left(\frac{x}{p}\right)\]
counts the pairs of primes that solve \FR{56-1}{(1)} without requiring $p \neq q$, and $\pi(\sqrt{x})$ counts the solution pairs with $p = q$. This gives
\FA{56-2}\[2\pi_2(x) = \sum\limits_{p \leq x} \pi\left(\frac{x}{p}\right) + O\left(\frac{\sqrt{x}}{\log x}\right). \tag{2}\]
The hypotheses of the preceding theorem are obviously satisfied by
\[F(p, x) = \pi\left(\frac{x}{p}\right).\]
For

1. For $2 \leq u \leq x$ we always have
\[\pi\left(\frac{x}{u}\right) \geq 0.\]

\Pg{206}2. For fixed $x$, $\pi\left(\frac{x}{u}\right)$, and hence a fortiori
\[\frac{\pi\left(\frac{x}{u}\right)}{\log u},\]
never increases as $u \geq 2$ increases.

3. We have
\[\pi\left(\frac{x}{2}\right) = o\int\limits_2^x \frac{F(u, x)}{\log u}\, du,\]
that is,
\[\frac{x}{\log x} = o\int\limits_2^x \frac{\pi\left(\frac{x}{u}\right)}{\log u}\, du,\]
as will be seen when we derive the asymptotic estimate of
\[\int\limits_2^x \frac{F(u, x)}{\log u}\, du = \int\limits_2^x \frac{\pi\left(\frac{x}{u}\right)}{\log u}\, du\]
that we need below.

We have
\[\begin{aligned} \int\limits_2^x \frac{\pi\left(\frac{x}{u}\right)}{\log u}\, du &= \int\limits_2^{\frac{x}{2}} \frac{\pi\left(\frac{x}{u}\right)}{\log u}\, du \\ &= x\int\limits_2^{\frac{x}{2}} \frac{\pi(v)}{\log x - \log v}\, \frac{dv}{v^2}.\end{aligned}\]
Given $\delta > 0$, for $v \geq \omega = \omega(\delta)$ we have
\[\left|\pi(v) - \frac{v}{\log v}\right| < \delta\, \frac{v}{\log v},\]
so for $x > 2\omega$,
\[\left|\int\limits_\omega^{\frac{x}{2}} \frac{\pi(v)}{\log x - \log v}\, \frac{dv}{v^2} - \int\limits_\omega^{\frac{x}{2}} \frac{\frac{v}{\log v}}{\log x - \log v}\, \frac{dv}{v^2}\right| < \delta\int\limits_\omega^{\frac{x}{2}} \frac{\frac{v}{\log v}}{\log x - \log v}\, \frac{dv}{v^2},\]
\Pg{207}\[\left|\int\limits_{2}^{\frac{x}{2}} \frac{\pi(v)}{\log x - \log v}\,\frac{dv}{v^2} - \int\limits_{2}^{\frac{x}{2}} \frac{\frac{v}{\log v}}{\log x - \log v}\,\frac{dv}{v^2}\right| < \delta \int\limits_{2}^{\frac{x}{2}} \frac{\frac{v}{\log v}}{\log x - \log v}\,\frac{dv}{v^2} + O\left(\frac{1}{\log x}\right);\]
since
\[\begin{aligned}{}&\int\limits_{2}^{\frac{x}{2}} \frac{\frac{v}{\log v}}{\log x - \log v}\,\frac{dv}{v^2} = \int\limits_{\log 2}^{\log x - \log 2} \frac{dw}{w(\log x - w)} \\ &= \frac{1}{\log x} \int\limits_{\log 2}^{\log x - \log 2} \left(\frac{1}{w} + \frac{1}{\log x - w}\right) dw \\ &= \frac{1}{\log x} \{\log(\log x - \log 2) - \log\log 2 - \log\log 2 + \log(\log x - \log 2)\} \\ &\sim \frac{2\log\log x}{\log x},\end{aligned}\]
it follows that for all sufficiently large $x$,
\[\begin{aligned} \left|\frac{\int\limits_{2}^{\frac{x}{2}} \frac{\pi(v)}{\log x - \log v}\,\frac{dv}{v^2}}{\int\limits_{2}^{\frac{x}{2}} \frac{\frac{v}{\log v}}{\log x - \log v}\,\frac{dv}{v^2}} - 1\right| &< \delta + \delta \\ &= 2\delta,\end{aligned}\]
that is,
\[\begin{aligned} \int\limits_{2}^{\frac{x}{2}} \frac{\pi(v)}{\log x - \log v}\,\frac{dv}{v^2} &\sim \int\limits_{2}^{\frac{x}{2}} \frac{\frac{v}{\log v}}{\log x - \log v}\,\frac{dv}{v^2} \\ &\sim \frac{2\log\log x}{\log x}, \\ \int\limits_{2}^{x} \frac{\pi\left(\frac{x}{u}\right)}{\log u}\,du &\sim \frac{2x\log\log x}{\log x}.\end{aligned}\]

\Pg{208}So by the theorem just proved and identity \FR{56-2}{(2)},
\[\pi_2(x) \sim \frac{x\log\log x}{\log x}.\]

II. In the same way, let $\pi_\nu(x)$ be defined as the number of \Example{117}square-free numbers $\leq x$ made up of $\nu$ prime factors. I claim that
\[\pi_\nu(x) \sim \frac{1}{(\nu - 1)!}\,\frac{x(\log\log x)^{\nu-1}}{\log x}\]
and will prove it by mathematical induction; for $\nu = 1$ this is just the prime number theorem, and for $\nu = 2$ it has just been established. Assume it is true for $1, 2, \cdots, \nu$ $(\nu \geq 2)$; it is to be proved for $\nu + 1$.

Obviously, when we count the solutions of
\[pQ \leq x,\]
where $Q$ denotes an arbitrary square-free number made up of $\nu$ prime factors, their number is, on the one hand,
\[\sum\limits_{p \leq x} \pi_\nu\left(\frac{x}{p}\right),\]
and on the other,
\[= (\nu + 1)\pi_{\nu+1}(x) + g(x),\]
where $g(x)$ is the number of numbers $\leq x$ that contain $\nu - 1$ primes once each and one exactly twice. For $g(x)$ we get
\[\begin{aligned} g(x) &= O\sum\limits_{p \leq \sqrt{\frac{x}{2}}} \pi_{\nu-1}\left(\frac{x}{p^2}\right) \\ &= O\sum\limits_{n=1}^{\sqrt{\frac{x}{2}}} \pi_{\nu-1}\left(\frac{x}{n^2}\right) \\ &= O\sum\limits_{n=1}^{\sqrt{\frac{x}{2}}} \frac{x}{n^2}\,\frac{(\log\log x)^{\nu-2}}{\log\frac{x}{n^2}} \\ &= O\left(x(\log\log x)^{\nu-2} \sum\limits_{n=1}^{\sqrt{\frac{x}{2}}} \frac{1}{n^2\log\frac{x}{n^2}}\right),\end{aligned}\]
and \Pg{209}here
\[\begin{aligned} \sum\limits_{n=1}^{\sqrt{\frac{x}{2}}} \frac{1}{n^2\log\frac{x}{n^2}} &= O\sum\limits_{n=1}^{\sqrt[4]{x}} \frac{1}{n^2}\,\frac{1}{\log\frac{x}{\sqrt{x}}} + O\sum\limits_{n=\sqrt[4]{x}+1}^{\sqrt{\frac{x}{2}}} \frac{1}{n^2}\,\frac{1}{\log 2} \\ &= O\left(\frac{1}{\log x}\right) + O\left(\frac{1}{\sqrt[4]{x}}\right) \\ &= O\left(\frac{1}{\log x}\right) \\ g(x) &= O\left(\frac{x(\log\log x)^{\nu-2}}{\log x}\right) \\ &= o(\pi_\nu(x));\end{aligned}\]
hence
\[(\nu + 1)\pi_{\nu+1}(x) \sim \sum\limits_{p \leq x} \pi_\nu\left(\frac{x}{p}\right).\]

By the general theorem at the beginning of this section, whose third hypothesis is also justified by the result
\[\frac{x(\log\log x)^{\nu-1}}{\log x} = o\int\limits_{2}^{x} \frac{\pi_\nu\left(\frac{x}{u}\right)}{\log u}\,du\]
that will emerge in what follows, we therefore have
\FA{56-3}\[\begin{aligned} (\nu + 1)\pi_{\nu+1}(x) &\sim \int\limits_{2}^{\frac{x}{2}} \frac{\pi_\nu\left(\frac{x}{u}\right)}{\log u}\,du \\ &= x\int\limits_{2}^{\frac{x}{2}} \frac{\pi_\nu(v)}{\log x - \log v}\,\frac{dv}{v^2} \\ &\sim x\int\limits_{2}^{\frac{x}{2}} \frac{v(\log\log v)^{\nu-1}}{(\nu - 1)!\log v}\,\frac{dv}{(\log x - \log v)v^2}.\footnotemark{}\end{aligned} \tag{3}\postdisplaypenalty10000 \]\footnotetext{This asymptotic equation is to be justified as in problem I above: Given $\delta > 0$, for $v \geq \omega = \omega(\delta)$ we have
\[\left|\pi_\nu(v) - \frac{v(\log\log v)^{\nu-1}}{(\nu - 1)!\log v}\right| < \delta\,\frac{v(\log\log v)^{\nu-1}}{(\nu - 1)!\log v},\]
so the absolute value of the error made in replacing $\pi_\nu(v)$ by $\frac{v(\log\log v)^{\nu-1}}{(\nu - 1)!\log v}$ in the integral in \FR{56-3}{(3)} is
\[< O\left(\frac{1}{\log x}\right) + \delta\int\limits_{2}^{\frac{x}{2}} \frac{v(\log\log v)^{\nu-1}\,dv}{(\nu - 1)!\log v\,(\log x - \log v)v^2}.\]
} \Pg{210}This gives
\[\begin{aligned} \frac{(\nu - 1)!\,(\nu + 1)\,\pi_{\nu+1}(x)}{x} &\sim \int\limits_{2}^{\frac{x}{2}} \frac{(\log\log v)^{\nu-1}\,dv}{v\log v\,(\log x - \log v)} \\ &= \int\limits_{\log 2}^{\log x - \log 2} \frac{\log^{\nu-1} w\,dw}{w(\log x - w)} \\ &= \int\limits_{1}^{\log x - 1} \frac{\log^{\nu-1} w\,dw}{w(\log x - w)} + O\left(\frac{(\log\log x)^{\nu-1}}{\log x}\right) \\ = \frac{1}{\log x}\int\limits_{1}^{\log x - 1} \frac{\log^{\nu-1} w}{w}\,dw &+ \frac{1}{\log x}\int\limits_{1}^{\log x - 1} \frac{\log^{\nu-1} w}{\log x - w}\,dw + O\left(\frac{(\log\log x)^{\nu-1}}{\log x}\right).\end{aligned}\]
Here the first integral is
\[\begin{aligned} \int\limits_{1}^{\log x - 1} \frac{\log^{\nu-1} w}{w}\,dw &= \frac{1}{\nu}\,(\log(\log x - 1))^\nu \\ &\sim \frac{1}{\nu}\,(\log\log x)^\nu,\end{aligned}\]
and the second is
\[\begin{aligned}{}&\int\limits_{1}^{\log x - 1} \frac{\log^{\nu-1} w}{\log x - w}\,dw = \int\limits_{1}^{\frac{\log x}{2}} \frac{\log^{\nu-1} w}{\log x - w}\,dw + \int\limits_{\frac{\log x}{2}}^{\log x - 1} \frac{\log^{\nu-1} w}{\log x - w}\,dw \\ &= O\left(\log x\,\frac{(\log\log x)^{\nu-1}}{\log x}\right) + \log^{\nu-1}(\log x - \frac{\Theta}{2}\log x)\int\limits_{\frac{\log x}{2}}^{\log x - 1} \frac{dw}{\log x - w},\end{aligned}\]
where
\[0 < \Theta \leq 1.\]
Hence, using
\[\log^{\nu-1}(\log x - \frac{\Theta}{2}\log x) \sim (\log\log x)^{\nu-1},\]
we have
\[\begin{aligned} \int\limits_{\frac{\log x}{2}}^{\log x - 1} \frac{dw}{\log x - w} &= \log\frac{\log x - \frac{\log x}{2}}{\log x - (\log x - 1)} \\ &= \log\frac{\log x}{2} \\ &\sim \log\log x \\ \int\limits_{1}^{\log x - 1} \frac{\log^{\nu-1} w}{\log x - w}\,dw &\sim (\log\log x)^\nu.\end{aligned}\]

\Pg{211}Putting these together, I get
\[\begin{gathered} \frac{(\nu-1)!(\nu+1)\pi_{\nu+1}(x)}{x} \sim \left(\frac{1}{\nu}+1\right)\frac{(\log\log x)^{\nu}}{\log x}, \\ \pi_{\nu+1}(x) \sim \frac{1}{\nu!}\,\frac{x(\log\log x)^{\nu}}{\log x},\end{gathered}\]
which was to be proved.

III. Let $\varrho_{\nu}(x)$ be the number of numbers $\leq x$ divisible by exactly $\nu$ distinct primes, each of which may occur with arbitrary multiplicity. I claim that
\FA{56-4}\[\varrho_{\nu}(x) \sim \frac{1}{(\nu-1)!}\,\frac{x(\log\log x)^{\nu-1}}{\log x}, \tag{4}\]
so it has the same asymptotic value as $\pi_{\nu}(x)$.

Let $\sigma_{\nu}(x)$ be the number of numbers $\leq x$ made up of $\nu$ prime factors, with repeated prime factors counted with their multiplicity. I claim that we also have
\FA{56-5}\[\sigma_{\nu}(x) \sim \frac{1}{(\nu-1)!}\,\frac{x(\log\log x)^{\nu-1}}{\log x}. \tag{5}\]

I prove \FR{56-4}{(4)} and \FR{56-5}{(5)} together by mathematical induction. For $\nu = 1$ the assertions are true, since
\[\begin{aligned} \sigma_1(x) &= \pi(x) \\ &= \pi_1(x)\end{aligned}\]
and
\[\begin{aligned} \varrho_1(x) &= \pi(x) + \pi(\sqrt{x}) + \pi(\sqrt[3]{x}) + \cdots \\ &\sim \pi(x) \\ &= \pi_1(x).\end{aligned}\]
Suppose \FR{56-4}{(4)} and \FR{56-5}{(5)} have been proved through $\nu$. Then we get both relations for $\nu + 1$ as follows.

1. Any number made up of $\nu + 1$ prime factors, if they are not all distinct, contains 1 or $2 \cdots$ or $\nu$ distinct prime factors; hence
\[\begin{aligned} 0 &\leq \sigma_{\nu+1}(x) - \pi_{\nu+1}(x) \\ &\leq \varrho_1(x) + \varrho_2(x) + \cdots + \varrho_{\nu}(x) \\ &= O\left(\frac{x}{\log x}\right) + O\left(\frac{x\log\log x}{\log x}\right) + \cdots + O\left(\frac{x(\log\log x)^{\nu-1}}{\log x}\right) \\ &= o\left(\frac{x(\log\log x)^{\nu}}{\log x}\right) \\ &= o(\pi_{\nu+1}(x)),\end{aligned}\]
\Pg{212}and thus
\[\begin{aligned} \sigma_{\nu+1}(x) &\sim \pi_{\nu+1}(x) \\ &\sim \frac{1}{\nu!}\,\frac{x(\log\log x)^{\nu}}{\log x}.\end{aligned}\]

2. Each of the $\varrho_{\nu+1}(x)$ numbers divisible by exactly $\nu + 1$ distinct primes either contains each to the first power (so is counted in $\pi_{\nu+1}(x)$) or has the form $p^{\alpha}r$, where $\alpha \geq 2$ and $r$ is divisible by exactly $\nu$ distinct primes. The number of solutions of
\[p^{\alpha} \cdot r \leq x\]
for fixed $r$, if we allow the prime factors of $r$ as values of $p$ as well, is
\[\begin{aligned}{}&= \pi\left(\sqrt{\frac{x}{r}}\right) + \pi\left(\sqrt[3]{\frac{x}{r}}\right) + \cdots \\ &= O\left(\sqrt{\frac{x}{r}}\right),\end{aligned}\]
and of course there is an absolute constant $A$ such that for every $x \geq 1$ and every $r \leq x$,
\[\pi\left(\sqrt{\frac{x}{r}}\right) + \pi\left(\sqrt[3]{\frac{x}{r}}\right) + \cdots < A\sqrt{\frac{x}{r}}.\]
Hence
\[\begin{aligned} 0 &\leq \varrho_{\nu+1}(x) - \pi_{\nu+1}(x) \\ &\leq O\left(\sqrt{x}\sum\limits_{r \leq x}\frac{1}{\sqrt{r}}\right),\end{aligned}\]
where $r$ ranges over all its values, of which there are
\[\varrho_{\nu}(x) = O\left(\frac{x(\log\log x)^{\nu-1}}{\log x}\right).\]
So for $x \geq 1$ we have
\[\begin{aligned} \sum\limits_{r \leq x}\frac{1}{\sqrt{r}} &= \sum\limits_{n=1}^{x}\frac{\varrho_{\nu}(n) - \varrho_{\nu}(n-1)}{\sqrt{n}} \\ &= \sum\limits_{n=1}^{x}\varrho_{\nu}(n)\left(\frac{1}{\sqrt{n}} - \frac{1}{\sqrt{n+1}}\right) + \frac{\varrho_{\nu}(x)}{\sqrt{[x]+1}} \\ &= O\sum\limits_{n=3}^{x}\frac{n(\log\log n)^{\nu-1}}{\log n}\,\frac{1}{n^{\frac{3}{2}}} + O\left(\frac{\sqrt{x}(\log\log x)^{\nu-1}}{\log x}\right)\end{aligned}\]
\Pg{213}\[\begin{aligned}{}&= O\int\limits_{3}^{x}\frac{(\log\log u)^{\nu-1}}{\sqrt{u}\log u}\,du + O\left(\frac{\sqrt{x}(\log\log x)^{\nu-1}}{\log x}\right) \\ &= O\left((\log\log x)^{\nu-1}\int\limits_{3}^{x}\frac{du}{\sqrt{u}\log u}\right) + O\left(\frac{\sqrt{x}(\log\log x)^{\nu-1}}{\log x}\right).\end{aligned}\]
Here
\[\begin{aligned} \int\limits_{3}^{x}\frac{du}{\sqrt{u}\log u} &= \int\limits_{\sqrt{3}}^{\sqrt{x}}\frac{v\,dv}{v\log v} \\ &= \int\limits_{\sqrt{3}}^{\sqrt{x}}\frac{dv}{\log v} \\ &= O\left(\frac{\sqrt{x}}{\log x}\right);\end{aligned}\]
this gives
\[\sum\limits_{r \leq x}\frac{1}{\sqrt{r}} = O\left(\frac{\sqrt{x}(\log\log x)^{\nu-1}}{\log x}\right),\]
and hence
\[\begin{aligned} \varrho_{\nu+1}(x) - \pi_{\nu+1}(x) &= O\left(\frac{x(\log\log x)^{\nu-1}}{\log x}\right) \\ &= o(\pi_{\nu+1}(x)), \\ \varrho_{\nu+1}(x) &\sim \pi_{\nu+1}(x) \\ &\sim \frac{1}{\nu!}\,\frac{x(\log\log x)^{\nu}}{\log x}.\end{aligned}\]

\Sect{57}{§~57.\SourceMark{57}}{The $n$th prime $p_n$.}{§ 57. The nth prime pn.}

It was already pointed out in \Go{\Here-s-4}{§~4} that the prime number theorem proves, for all $\varepsilon > 0$, the equation
\[\lim\limits_{x=\infty}(\pi((1+\varepsilon)x) - \pi(x)) = \infty,\]
and hence
\[\lim\limits_{n=\infty}\frac{p_{n+1}}{p_n} = 1.\]

More precisely, I claim the following

\Pg{214}\textbf{Theorem:}
\[\lim\limits_{n=\infty}\frac{p_n}{n\log n} = 1.\]

Thus the $n$th prime is asymptotically equal to $n\log n$.

\textbf{Proof:} If in
\[\lim\limits_{x=\infty}\frac{\pi(x)\log x}{x} = 1\]
we substitute $p_n$ for $x$, then, by
\[\pi(p_n) = n,\]
as $n$ increases to infinity through integer values we get
\FA{57-1}\[\lim\limits_{n=\infty}\frac{n\log p_n}{p_n} = 1, \tag{1}\]
and hence
\[\lim\limits_{n=\infty}(\log n + \log\log p_n - \log p_n) = 0.\]
A fortiori, if the quantity under the limit sign is divided by $\log p_n$, we get
\[\lim\limits_{n=\infty}\left(\frac{\log n}{\log p_n} + \frac{\log\log p_n}{\log p_n} - 1\right) = 0,\]
and since
\[\lim\limits_{n=\infty}\frac{\log\log p_n}{\log p_n} = 0,\]
\FA{57-2}\[\lim\limits_{n=\infty}\frac{\log n}{\log p_n} = 1; \tag{2}\]
consequently, multiplying \FR{57-1}{(1)} by \FR{57-2}{(2)} gives
\[\begin{gathered} \lim\limits_{n=\infty}\frac{n\log n}{p_n} = 1, \\ \lim\limits_{n=\infty}\frac{p_n}{n\log n} = 1,\end{gathered}\]
as asserted.

Similarly, from
\[\pi(x) = \frac{x}{\log x} + O\left(\frac{x}{\log^2 x}\right)\]
we get
\[\begin{aligned} n &= \frac{p_n}{\log p_n} + O\left(\frac{p_n}{\log^2 p_n}\right) \\ &= \frac{p_n}{\log p_n} + O\left(\frac{n\log n}{\log^2 n}\right),\end{aligned}\]
\Pg{215}\[\frac{p_n}{\log p_n} = n\left(1 + O\left(\frac{1}{\log n}\right)\right),\]
\FA{57-3}\[p_n = n\left(1 + O\left(\frac{1}{\log n}\right)\right)\log p_n; \tag{3}\]
by
\[\lim\limits_{n=\infty} \frac{p_n}{n \log n} = 1,\]
we have
\[\begin{aligned} \log p_n &= \log n + \log\log n + o(1) \\ &= \log n\left(1 + \frac{\log\log n}{\log n} + o\left(\frac{1}{\log n}\right)\right),\end{aligned}\]
so, substituting this in \FR{57-3}{(3)}, we get
\[\begin{aligned} p_n &= n\left(1 + O\left(\frac{1}{\log n}\right)\right)\log n\left(1 + \frac{\log\log n}{\log n} + o\left(\frac{1}{\log n}\right)\right) \\ &= n\log n\left(1 + \frac{\log\log n}{\log n} + O\left(\frac{1}{\log n}\right)\right) \\ &= n(\log n + \log\log n + O(1)).\end{aligned}\]

We can carry this calculation further by using subsequent values of $q$ in
\[\pi(x) = \frac{x}{\log x} + \frac{1!\,x}{\log^2 x} + \cdots + \frac{(q-1)!\,x}{\log^q x} + O\left(\frac{x}{\log^{q+1} x}\right).\]
This presents no difficulties; it leads only to complicated sequences of numerical coefficients for which we can write down recurrence formulas.

\Sect{58}{§~58.\SourceMark{58}}{Distribution of the primes up to $2x$ between the two halves of the interval.}{§ 58. Distribution of the primes up to 2x between the two halves of the interval.}

An old question was whether there are more primes between $1$ and $x$ (incl.) or between $x$ (excl.) and $2x$ (incl.), with the conjecture that the former number is the larger for all sufficiently large $x$. The very way the question is posed shows a thorough knowledge of how the primes are distributed. For the two counts in question, $\pi(x)$ and $\pi(2x) - \pi(x)$, are asymptotically equal by the prime number theorem, since
\[\pi(x) = \frac{x}{\log x} + o\left(\frac{x}{\log x}\right),\]
\Pg{216}\[\begin{aligned} \pi(2x) - \pi(x) &= \frac{2x}{\log(2x)} + o\left(\frac{x}{\log x}\right) - \frac{x}{\log x} + o\left(\frac{x}{\log x}\right) \\ &= \frac{2x}{\log x} + o\left(\frac{x}{\log x}\right) - \frac{x}{\log x} \\ &= \frac{x}{\log x} + o\left(\frac{x}{\log x}\right).\end{aligned}\]
Only theorems sharper than the prime number theorem could settle the problem.

From
\[\pi(x) = \frac{x}{\log x} + \frac{x}{\log^2 x} + o\left(\frac{x}{\log^2 x}\right)\]
it does indeed follow that
\[\begin{aligned}{}&(\pi(2x) - \pi(x)) - \pi(x) = \pi(2x) - 2\pi(x) \\ &= \frac{2x}{\log x + \log 2} + \frac{2x}{(\log x + \log 2)^2} + o\left(\frac{x}{\log^2 x}\right) - \frac{2x}{\log x} - \frac{2x}{\log^2 x} \\ &= \frac{2x}{\log x} - \frac{2\log 2 \cdot x}{\log^2 x} + \frac{2x}{\log^2 x} - \frac{2x}{\log x} - \frac{2x}{\log^2 x} + o\left(\frac{x}{\log^2 x}\right) \\ &= -\frac{2\log 2 \cdot x}{\log^2 x} + o\left(\frac{x}{\log^2 x}\right),\end{aligned}\]
\[\lim\limits_{x=\infty} (\pi(2x) - 2\pi(x)) = -\infty,\]
which settles the question: from a certain point $x$ on, the interval $(1 \cdots x)$ contains more primes than the interval $(x \cdots 2x)$.

\Sect{59}{§~59.\SourceMark{59}}{Application of prime number theory to the behavior of the function $\varphi(x)$.}{§ 59. Application of prime number theory to the behavior of the function φ(x).}

For Euler's function $\varphi(x)$ of a positive integral argument, which counts the positive integers up to $x$ that are relatively prime to $x$, there is obviously nothing more precise to say by way of an upper estimate of its order of magnitude than
\[\varphi(x) = O(x)\]
and
\[\limsup\limits_{x=\infty} \frac{\varphi(x)}{x} = 1;\]
for every so often --- namely, at the primes --- we have
\[\varphi(x) = x - 1.\]

\Pg{217}Using prime number theory, even just the part established by elementary means, we can also give a lower estimate for $\varphi(x)$ in terms of an elementary function of a positive argument, by means of the following

\textbf{Theorem:} {\itshape We have
\[\liminf\limits_{x=\infty} \frac{\varphi(x)}{\frac{x}{\log\log x}} = e^{-C},\]
where $C$ denotes Euler's constant.\par}

\textbf{Proof:} 1. I claim that for every $\delta > 0$ and every $\xi$ there is an $x = x(\delta, \xi) > \xi$ such that
\[\varphi(x) < (1 + \delta)e^{-C}\frac{x}{\log\log x}.\]

For I take $x$, with $n$ still to be determined, to be the product of the first $n$ primes
\[\begin{aligned} x &= p_1 p_2 \cdots p_n \\ &= \prod\limits_{\varrho=1}^{n} p_\varrho;\end{aligned}\]
then we have
\[\varphi(x) = x\prod\limits_{\varrho=1}^{n}\left(1 - \frac{1}{p_\varrho}\right),\]
so by the final formula of \Go{\Here-s-36}{§~36}, for large $n$, that is, as $x$ increases without bound along our sequence, we have
\[\varphi(x) \sim x\frac{e^{-C}}{\log p_n}.\]
Now how does
\[y = y(x) = p_n = p_{n(x)}\]
depend on $x$? We have
\[\begin{aligned} \log x &= \sum\limits_{\varrho=1}^{n} \log p_\varrho \\ &= \vartheta(p_n) \\ &= \vartheta(y),\end{aligned}\]
so by \Go{\Here-s-18}{§~18}, with a suitable choice of two positive constants $\alpha$ and $\beta$, for all $x (= 2, 6, 30, 210, \cdots)$ under consideration we have
\[\begin{gathered} \alpha\log x < y < \beta\log x, \\ \log\alpha + \log\log x < \log y < \log\beta + \log\log x,\end{gathered}\]
\Pg{218}and hence
\[\log\log x \sim \log y.\]
Thus for those particular values of $x$ we have
\[\varphi(x) \sim \frac{e^{-C}x}{\log\log x},\]
that is, given $\delta > 0$ and $\xi$, there is an $x = x(\delta, \xi) > \xi$ for which
\[\varphi(x) < (1 + \delta)e^{-C}\frac{x}{\log\log x}.\]

2. I claim that for every $\delta > 0$ there is a $\xi = \xi(\delta)$ such that for all $x \geq \xi$ we have
\[\varphi(x) > (1 - \delta)e^{-C}\frac{x}{\log\log x};\]
we may assume that $\delta$ is $< 1$.

Write the decomposition into prime factors as
\[x = \prod\limits_{p \mid x} p^{\nu_p}.\]
Then
\[\frac{\varphi(x)}{x} = \prod\limits_{p \mid x}\left(1 - \frac{1}{p}\right).\]
I split this product into two parts:
\[\begin{aligned} \frac{\varphi(x)}{x} &= \prod\limits_{\substack{p \leq \log x \\ p \mid x}}\left(1 - \frac{1}{p}\right)\prod\limits_{\substack{p > \log x \\ p \mid x}}\left(1 - \frac{1}{p}\right) \\ &= \prod\nolimits_1 \prod\nolimits_2.\end{aligned}\]
Of course $\Pi_1$ or $\Pi_2$ is taken to be $1$ if $x$ has no prime factor $\leq \log x$ or $> \log x$, respectively.

For $\Pi_1$ we have
\[\begin{aligned} \prod\nolimits_1 &\geq \prod\limits_{p \leq \log x}\left(1 - \frac{1}{p}\right)\Sic{11} \\ &\sim \frac{e^{-C}}{\log\log x},\end{aligned}\]
so from a certain point on
\[\prod\nolimits_1 > \frac{1 - \delta}{1 - \frac{\delta}{2}}\,\frac{e^{-C}}{\log\log x}.\]

\Pg{219}For $\Pi_2$, if $\gamma = \gamma(x)$ denotes its number of factors, we have
\[\prod\nolimits_2 \geq \left(1 - \frac{1}{\log x}\right)^{\gamma}.\]
Now for $x \geq 3$ we have
\[\gamma = \gamma(x) \leq \frac{\log x}{\log \log x},\]
since the product of more than $\frac{\log x}{\log \log x}$ numbers above $\log x$ is
\[> (\log x)^{\frac{\log x}{\log \log x}} = x.\]
So for $x \geq 3$ we have
\[\begin{aligned} \prod\nolimits_2 &\geq \left(1 - \frac{1}{\log x}\right)^{\frac{\log x}{\log \log x}} \\ &= e^{\frac{\log x}{\log \log x} \log \left(1 - \frac{1}{\log x}\right)} \\ &= e^{O\left(\frac{1}{\log \log x}\right)},\end{aligned}\]
and hence from a certain $x$ on
\[\prod\nolimits_2 > 1 - \frac{\delta}{2}.\]

So for all $x \geq \xi = \xi(\delta)$ we have
\[\begin{aligned} \frac{\varphi(x)}{x} &= \prod\nolimits_1 \prod\nolimits_2 \\ &> \frac{1 - \delta}{1 - \frac{\delta}{2}} \frac{e^{-C}}{\log \log x} \left(1 - \frac{\delta}{2}\right) \\ &= (1 - \delta) \frac{e^{-C}}{\log \log x}, \\ \varphi(x) &> (1 - \delta) e^{-C} \frac{x}{\log \log x},\end{aligned}\]
and this completes the proof of the theorem.

\Sect{60}{§~60.\SourceMark{60}}{Application to the behavior of the \Example{139}number of divisors $\tau(x)$.}{§ 60. Application to the behavior of the number of divisors τ(x).}

If $\tau(x)$ is the number of positive integral divisors of the positive integer $x$, then --- the reverse of the situation for $\varphi(x)$ --- the lower estimate is trivial, since every so often --- for primes --- we have
\[\tau(x) = 2.\]
For the upper estimate we now have the following

\Pg{220}\textbf{Theorem:} {\itshape We have
\[\limsup_{x = \infty} \frac{\log \tau(x)}{\frac{\log x}{\log \log x}} = \log 2,\]
that is, 1. given $\delta > 0$ and $\xi > 0$, we can choose an $x = x(\delta, \xi) > \xi$ for which
\[\tau(x) > 2^{(1 - \delta) \frac{\log x}{\log \log x}};\]
2. given $\delta > 0$, we can choose a $\xi = \xi(\delta)$ such that for all integers $x \geq \xi$ we have
\[\tau(x) < 2^{(1 + \delta) \frac{\log x}{\log \log x}}.\]
\par}

\textbf{Proof:} As is well known, for
\[x = \prod\limits_{p | x} p^{\nu_p}\]
we have
\[\tau(x) = \prod\limits_{p | x} (\nu_p + 1).\]

1. Now take $x$ in particular to be the product of the first $n$ primes:
\[x = p_1 \cdots p_n.\]
Thus we have
\[\begin{aligned} y &= p_n \\ \log x &= \vartheta(y) \\ &\sim y, \\ n &= \pi(p_n) \\ &= \pi(y).\end{aligned}\]
Then
\[\begin{aligned} \tau(x) &= 2^n, \\ \log \tau(x) &= n \log 2 \\ &\sim \log 2 \frac{y}{\log y} \\ &\sim \log 2 \frac{\log x}{\log \log x},\end{aligned}\]
so, given $\delta > 0$, for infinitely many of our particular values of $x$ we have
\[\tau(x) > 2^{(1 - \delta) \frac{\log x}{\log \log x}}.\]

2. Let $\delta > 0$ be given; we choose $\varepsilon$ and $\eta$ so that
\[0 < \varepsilon < \delta\]
and
\[0 < \eta < \frac{\varepsilon}{1 + \varepsilon}.\]
\Pg{221}Let $x$ be any integer $\geq 3$. For brevity, put
\[\omega = \omega(x) = (1 + \varepsilon) \frac{\log 2}{\log \log x}\]
and
\[\Omega = \Omega(x) = (\log x)^{1 - \eta}.\]
Since
\[\begin{aligned} (1 - \eta)(1 + \varepsilon) &= 1 + \varepsilon - \eta(1 + \varepsilon) \\ &> 1,\end{aligned}\]
we have
\[\begin{aligned} \Omega^{\omega} &= e^{(1 - \eta)(1 + \varepsilon) \log 2} \\ &> 2.\end{aligned}\]
Now
\[\begin{aligned} \tau(x) &= \prod\limits_{p | x} (\nu_p + 1), \\ \frac{\tau(x)}{x^{\omega}} &= \prod\limits_{p | x} \frac{\nu_p + 1}{p^{\nu_p \omega}} \\ &= \prod\limits_{\substack{p \leq \Omega \\ p | x}} \frac{\nu_p + 1}{p^{\nu_p \omega}} \prod\limits_{\substack{p > \Omega \\ p | x}} \frac{\nu_p + 1}{p^{\nu_p \omega}} \\ &= \Pi_1 \Pi_2.\end{aligned}\]

In $\Pi_2$, since for all $\nu \geq 1$ we have
\[\frac{\nu + 1}{2^{\nu}} \leq 1,\]
every factor satisfies
\[\begin{aligned} \frac{\nu_p + 1}{p^{\nu_p \omega}} &< \frac{\nu_p + 1}{\Omega^{\nu_p \omega}} \\ &< \frac{\nu_p + 1}{2^{\nu_p}} \\ &\leq 1;\end{aligned}\]
so
\[\Pi_2 \leq 1.\]

$\Pi_1$ has at most
\[\pi(\Omega) \sim \frac{(\log x)^{1 - \eta}}{(1 - \eta) \log \log x}\]
factors; each factor is
\[\begin{aligned}{}&\leq \frac{\nu_p + 1}{2^{\nu_p \omega}} \\ &< \frac{\nu_p}{2^{\nu_p \omega}} + 1;\end{aligned}\]
\Pg{222}so, since
\[\frac{u}{2^{u \omega}}\]
has, for fixed $\omega$, the maximum
\[\frac{1}{e \omega \log 2}\]
$\Big($at
\[u = \frac{1}{\omega \log 2},\]
the root of
\[\begin{aligned} 0 &= \frac{d}{du} \frac{u}{2^{u \omega}} \\ &= \frac{1}{2^{u \omega}} - \frac{u \omega \log 2}{2^{u \omega}} \Big),\end{aligned}\]
every factor is
\[< \frac{1}{e \omega \log 2} + 1;\]
hence
\[\begin{aligned} \log \Pi_1 &\leq \log \left(\frac{1}{e \omega \log 2} + 1\right) \pi(\Omega) \\ &\sim \log \log \log x \frac{(\log x)^{1 - \eta}}{(1 - \eta) \log \log x} \\ &= o\left(\frac{\log x}{\log \log x}\right),\end{aligned}\]
so from a certain $x$ on
\[\begin{aligned} \log \tau(x) &= \omega \log x + \log \Pi_1 + \log \Pi_2 \\ &< (1 + \varepsilon) \log 2 \frac{\log x}{\log \log x} + (\delta - \varepsilon) \log 2 \frac{\log x}{\log \log x} \\ &= (1 + \delta) \log 2 \frac{\log x}{\log \log x}, \\ \tau(x) &< 2^{(1 + \delta) \frac{\log x}{\log \log x}},\end{aligned}\]
which was to be proved.

\Sect{61}{§~61.\SourceMark{61}}{Application to the maximum order of permutations of a given degree.}{§ 61. Application to the maximum order of permutations of a given degree.}

This section is intended only for readers who have the relevant background in algebra.

The order of a permutation of degree $n$, that is, the exponent of the lowest power of a permutation of $n$ elements that \Pg{223}is equal to the identity permutation, is found, as is well known, from its decomposition into disjoint cycles as follows. Since the order of a cyclic permutation is equal to the number of elements in the cycle, the order of an arbitrary permutation is equal to the least common multiple of the lengths of its cycles. So if we ask for the permutation (or permutations) of $n$ elements whose order is as large as possible, in other words for the maximum order of the cyclic subgroups of the symmetric group on $n$ elements, we have to find the greatest value of the least common multiple of the summands among all decompositions of the number $n$ into positive summands
\[n = a_1 + \cdots + a_\varrho.\]

Let $f(n)$ denote the maximum of the least common multiple of $a_1, a_2, \cdots, a_\varrho$ over all possible decompositions of $n$ into $\varrho = 1, 2, \cdots, n$ positive summands. For the first values of $n$ we find
\[\begin{aligned} f(1) &= 1, \\ f(2) &= 2, \\ f(3) &= 3, \\ f(4) &= 4, \\ f(5) &= 6, \\ f(6) &= 6, \\ f(7) &= 12, \\ \dots &\dots.\end{aligned}\]
The corresponding decompositions are
\[\begin{aligned} 1 &= 1, \\ 2 &= 2, \\ 3 &= 3, \\ 4 &= 4, \\ 5 &= 2 + 3, \\ 6 &= 1 + 2 + 3 \text{ or } 6 = 6, \\ 7 &= 3 + 4, \\ \dots &\dots.\end{aligned}\]
Here we can already see that the maximum $f(n)$ does not necessarily correspond to just one decomposition. If there \Pg{224}are several representations of $n$ as a sum of numbers whose least common multiple is $f(n)$, we can nevertheless single out a canonical representation as follows. If the maximum $f(n)$ is attained for
\[n = a_1 + \cdots + a_\varrho\]
and one of the summands $a$ can be decomposed into two relatively prime factors $b > 1$, $c > 1$, so that
\[a = bc,\]
then the least common multiple of all the summands stays the same if in place of $a$ we write
\[b + c + 1 + 1 + \cdots + 1,\]
where the number $bc - (b + c)$ of ones is always positive, since
\[\begin{aligned} bc - (b + c) &= (b - 1)(c - 1) - 1 \\ &> 1 \cdot 1 - 1 \\ &= 0.\end{aligned}\]
Thus $f(n)$ can also be attained with a suitably chosen representation of $n$ as a sum of ones and \Example{112}prime powers, with primes counted as prime powers; of the powers of each prime, only one, the largest that occurs, need be kept, while the others can be replaced entirely by ones without reducing the least common multiple of the summands.

So $f(n)$ can also be attained with a representation
\[n = \sum p^\nu + 1 + 1 + \cdots + 1\]
in which each prime occurs as the base of at most one power and the number of ones is $\geq 0$; in that case
\[f(n) = \prod p^\nu.\]
Now this decomposition of $n$ is unique (apart from the order of the summands\Sic{13}), since the system of prime powers $p^\nu$ is, after all, uniquely determined by $f(n)$.

So the problem has been put in the following form. We are to find the maximum $f(x)$ of the function $\prod p^\nu$, where the $p^\nu$ form a system of prime powers that are pairwise relatively prime and whose sum is no greater than the integer $x$:
\[\left\{ \begin{aligned}{}&\sum p^\nu \leq x \\ &\prod p^\nu = \text{maximum}. \end{aligned} \right..\]

\Pg{225}With the primes distributed as irregularly as they are, of course we cannot be expected to express $f(x)$ explicitly in terms of $x$; we are concerned only with comparing it with elementary functions for $x = \infty$. If we also put
\[\log f(x) = g(x),\]
we have the following

\textbf{Theorem:}
\[\lim_{x = \infty} \frac{g(x)}{\sqrt{x \log x}} = 1.\]

\textbf{Proof:} It is obviously enough to prove two things:

1. If we take as many primes as possible starting with the first, without letting their sum exceed $x$, that is, if $y = y(x)$ is the largest integer such that
\[\sum\limits_{p \leq y} p \leq x,\]
then, given $\delta > 0$, for all sufficiently large $x$ $(x \geq \xi = \xi(\delta))$ we have
\[\sum\limits_{p \leq y} \log p > (1 - \delta) \sqrt{x \log x}.\]

2. Given $\delta > 0$, there is a $\xi = \xi(\delta)$ such that for all $x \geq \xi$ we have the following for every decomposition:
\[\begin{gathered} x = \sum p^\nu + 1 + \cdots + 1 \\ \sum \log (p^\nu) < (1 + \delta) \sqrt{x \log x}.\end{gathered}\]

Indeed, 1. means that
\[\liminf_{x = \infty} \frac{g(x)}{\sqrt{x \log x}} \geq 1,\]
and 2. that
\[\limsup_{x = \infty} \frac{g(x)}{\sqrt{x \log x}} \leq 1,\]
so the two together mean that
\[\lim_{x = \infty} \frac{g(x)}{\sqrt{x \log x}} = 1.\]

1. The integer $y$ uniquely determined by
\[\sum\limits_{p \leq y} p \leq x\]
and
\FA{61-1}\[\sum\limits_{p \leq y + 1} p > x \tag{1}\]
satisfies, from a certain $x$ on, the relation
\[y > \left(1 - \frac{\delta}{2}\right) \sqrt{x \log x}.\]
\Pg{226}For we have\footnote{$F(u) = u$ is not one of the functions treated in \Go{\Here-s-55}{§~55}; of course it is only one representative of another class of summands that can be tackled by the same means.}
\[\begin{aligned} \sum\limits_{p \leq z} p &= \sum\limits_{n = 1}^{z} (\pi(n) - \pi(n - 1)) n \\ &= \sum\limits_{n = 1}^{z} \pi(n) (n - (n + 1)) + \pi(z) ([z] + 1) \\ &= - \sum\limits_{n = 1}^{z} \pi(n) + \pi(z) ([z] + 1),\end{aligned}\]
so, since
\[\begin{aligned} \sum\limits_{n = 1}^{z} \pi(n) &\sim \int\limits_{2}^{z} \frac{u}{\log u} \, du \\ &= \frac{z^2}{2 \log z} - \frac{2^2}{2 \log 2} + \frac{1}{2} \int\limits_{2}^{z} \frac{u}{\log^2 u} \, du \\ &= \frac{z^2}{2 \log z} + O\left(z \cdot \frac{z}{\log^2 z}\right) \\ &= \frac{z^2}{2 \log z} + O\left(\frac{z^2}{\log^2 z}\right) \\ &\sim \frac{z^2}{2 \log z},\end{aligned}\]
we have
\[\begin{aligned} \sum\limits_{p \leq z} p &\sim - \frac{z^2}{2 \log z} + \frac{z^2}{\log z} \\ &= \frac{z^2}{2 \log z};\end{aligned}\]
thus for
\[z = \left(1 - \frac{\delta}{2}\right) \sqrt{x \log x} + 1,\]
assuming $0 < \delta < 2$,\footnote{As we may.} we have
\[\begin{aligned} \sum\limits_{p \leq z} p &\sim \frac{\left(1 - \frac{\delta}{2}\right)^2 x \log x}{\log x} \\ &= \left(1 - \frac{\delta}{2}\right)^2 x \\ &< x,\end{aligned}\]
\Pg{227}so that by \FR{61-1}{(1)} we must have, for all sufficiently large $x$,
\[\begin{aligned} y+1&>\left(1-\frac{\delta}{2}\right)\sqrt{x\log x}+1,\\ y&>\left(1-\frac{\delta}{2}\right)\sqrt{x\log x}.\end{aligned}\]

Hence
\[\begin{aligned}\sum\limits_{p\leq y}\log p&\geq\vartheta\left(\left(1-\frac{\delta}{2}\right)\sqrt{x\log x}\right)\\ &\sim\left(1-\frac{\delta}{2}\right)\sqrt{x\log x},\end{aligned}\]
and so, as claimed, for all sufficiently large $x$ we have
\[\sum\limits_{p\leq y}\log p>(1-\delta)\sqrt{x\log x}.\]

2. Let $x>1$ and suppose that
\FA{61-2}\[\sum p^{\nu}\leq x,\tag{2}\]
where the $p^{\nu}$ are prime powers that are pairwise relatively prime. Split
\[\prod p^{\nu}\]
into two parts at $[\sqrt{x}\log x]$:
\[\prod p^{\nu}=\prod\nolimits_1\prod\nolimits_2,\]
where in $\Pi_1$ we have
\[p^{\nu}\leq\sqrt{x}\log x\]
and in $\Pi_2$ we have
\[\sqrt{x}\log x<p^{\nu}\leq x,\]
and of course $p^{\nu}$ runs only over the prime powers occurring in \FR{61-2}{(2)}.

We must examine the value of
\[\begin{aligned}\log\Pi_1+\log\Pi_2&=\sum\limits_{\varrho=1}^{\beta}\log k_{\varrho}+\sum\limits_{\varrho=1}^{\gamma}\log l_{\varrho}\\ &=\sum\nolimits_1+\sum\nolimits_2,\end{aligned}\]
where $k_{\varrho}$ runs through the $p^{\nu}$ in $\Pi_1$, $l_{\varrho}$ through the $p^{\nu}$ in $\Pi_2$, and $\beta$, $\gamma$ denote the corresponding counts.

We have
\[\begin{aligned}x&\geq\sum\limits_{\varrho=1}^{\beta}k_{\varrho}+\sum\limits_{\varrho=1}^{\gamma}l_{\varrho}\\ &\geq\sum\limits_{\varrho=1}^{\gamma}l_{\varrho}\\ &\geq\gamma\sqrt{x}\log x\end{aligned}\]
\Pg{228}and
\[\gamma\leq\frac{\sqrt{x}}{\log x},\]
so
\[\begin{aligned}\sum\nolimits_2&\leq\sum\limits_{\varrho=1}^{\gamma}\log x\\ &=\gamma\log x\\ &\leq\sqrt{x}.\end{aligned}\]

On the other hand,
\[\begin{aligned}\sum\nolimits_1&\leq\sum\limits_{\varrho=1}^{\beta}\log\left(\sqrt{x}\log x\right)\\ &=\beta\log\left(\sqrt{x}\log x\right)\\ &\leq(\beta+\gamma)\log\left(\sqrt{x}\log x\right).\end{aligned}\]
$\beta+\gamma$ is the total number of summands $p^{\nu}$ in the given inequality \FR{61-2}{(2)}. Now the number of prime powers up to $z$ (incl.) is
\[\sim\frac{z}{\log z}.\]
So the sum of the prime powers up to $z$ (incl.) is
\FA{61-3}\[\sim\frac{z^2}{2\log z}\tag{3}\]
and the $n$th prime power is
\FA{61-4}\[\sim n\log n;\tag{4}\]
both follow word for word as in the proofs above and in \Go{\Here-s-57}{§~57} that the sum of the primes $\leq z$ is asymptotically equal to $\frac{z^2}{2\log z}$ and that the $n$th prime is $\sim n\log n$. So for all sufficiently large $x$, in every solution of \FR{61-2}{(2)} in which the $p^{\nu}$ are prime powers that are pairwise relatively prime, the number of terms satisfies
\[\beta+\gamma\leq(2+\delta)\sqrt{\frac{x}{\log x}};\]
for the sum of more than
\[(2+\delta)\sqrt{\frac{x}{\log x}}\]
distinct prime powers is $\geq$ the sum of the first
\[\left[(2+\delta)\sqrt{\frac{x}{\log x}}\right]\]
\Pg{229}prime powers, and the largest of these prime powers is, by \FR{61-4}{(4)},
\[\begin{aligned}{}&\sim(2+\delta)\sqrt{\frac{x}{\log x}}\cdot\frac{1}{2}\log x\\ &=\left(1+\frac{\delta}{2}\right)\sqrt{x\log x},\end{aligned}\]
so their sum is, by \FR{61-3}{(3)},
\[\begin{aligned}{}&\sim\frac{\left(1+\frac{\delta}{2}\right)^2x\log x}{2\cdot\frac{1}{2}\log x}\\ &=\left(1+\frac{\delta}{2}\right)^2x,\end{aligned}\]
and hence from a certain $x$ on it is greater than $x$.

It follows further from
\[\beta+\gamma\leq(2+\delta)\sqrt{\frac{x}{\log x}}\]
that for all sufficiently large $x$ we have
\[\begin{aligned}\log\Pi_1+\log\Pi_2&\leq(2+\delta)\sqrt{\frac{x}{\log x}}\log\left(\sqrt{x}\log x\right)+\sqrt{x}\\ &\sim\left(1+\frac{\delta}{2}\right)\sqrt{x\log x},\end{aligned}\]
so from a certain point on
\[\log\Pi_1+\log\Pi_2<(1+\delta)\sqrt{x\log x}.\]

\Sect{62}{§~62.\SourceMark{62}}{A property of the number 30 and its generalization.}{§ 62. A property of the number 30 and its generalization.}

The number 30 has the property that among the $\varphi(30)$ numbers below it and relatively prime to it,
\[1,\ 7,\ 11,\ 13,\ 17,\ 19,\ 23,\ 29,\]
there is no \Example{162}composite number, but, apart from unity, only primes. Of the numbers $x<30$, nine, as we can easily check, have the same property that no composite number below $x$ is relatively prime to $x$, namely --- with the $\varphi(x)$ relatively prime numbers $\leq x$ written in parentheses after \Pg{230}each ---
\[\begin{array}{rrl}x=&1&(1),\\ x=&2&(1),\\ x=&3&(1,\ 2),\\ x=&4&(1,\ 3),\\ x=&6&(1,\ 5),\\ x=&8&(1,\ 3,\ 5,\ 7),\\ x=&12&(1,\ 5,\ 7,\ 11),\\ x=&18&(1,\ 5,\ 7,\ 11,\ 13,\ 17),\\ x=&24&(1,\ 5,\ 7,\ 11,\ 13,\ 17,\ 19,\ 23).\end{array}\]
The other $x<30$ are ruled out, namely $x=5$, $x=7$ and all subsequent odd $x<30$ because of 4, and finally $x=10$, $x=14$, $x=16$, $x=20$, $x=22$, $x=26$, $x=28$ because of 9.

We now have the following

\textbf{Theorem:} {\itshape There is no number $>30$ for which the $\varphi(x)-1$ relative primes\footnote{To $x$.} $<x$ other than 1 are absolute primes.\par}

\textbf{Proofs:} Obviously we need only prove that for $x>30$ there is a prime not dividing $x$ for which
\[p^2<x,\]
that is,
\[p<\sqrt{x}.\]

1. Using the theorem proved in \Go{\Here-s-22}{§~22},
\[p_{n+1}<2p_n,\]
we can see this very quickly as follows: If $x$ were divisible by all primes $<\sqrt{x}$, then, with $p_{\nu}$ the largest of them, we would have
\[p_1\cdots p_{\nu}\leq x\]
and
\[p_{\nu+1}\geq\sqrt{x},\]
so
\[\begin{aligned}x&\leq p_{\nu+1}\cdot p_{\nu+1}\\ &<2p_{\nu}\cdot2p_{\nu}\\ &<2p_{\nu}\cdot4p_{\nu-1},\\ p_1\cdots p_{\nu-2}p_{\nu-1}p_{\nu}&<8p_{\nu-1}p_{\nu},\\ p_1\cdots p_{\nu-2}&<8.\end{aligned}\]
\Pg{231}Thus, since we already have
\[2 \cdot 3 \cdot 5 > 8,\]
we must have
\[\nu \leq 4,\]
and hence
\[\begin{aligned} x &\leq p_5^2 \\ &= 121.\end{aligned}\]
But of the numbers between 30 (excl.) and 121 (incl.) none has the property; for such an $x$ would have to be divisible by 2, 3, and 5, and 60, 90, and 120 certainly do not have the property, because the number 49 is relatively prime to them.

2. The proof can also be given without using the theorem from prime number theory just cited. It is enough to establish that for $\nu \geq 4$ we have
\FA{62-1}\[p_{\nu+1}^2 < p_1 \cdots p_\nu; \tag{1}\]
for then
\[p_1 \cdots p_\nu \leq x \leq p_{\nu+1}^2\]
can hold only for certain
\[\begin{aligned} x &\leq p_4^2 \\ &= 49.\footnotemark{}\end{aligned}\postdisplaypenalty10000 \]\footnotetext{By the prime number theorem, \FR{62-1}{(1)} holds with room to spare from a certain point on, since, after all, the logarithm of the right-hand side is
\[\begin{aligned} \vartheta(p_\nu) &\sim p_\nu \\ &\sim \nu \log \nu\end{aligned}\]
and the logarithm of the left-hand side is
\[2 \log p_{\nu+1} \sim 2 \log \nu.\]
}

We have
\[p_1 \cdots p_\nu = \left(p_1 \cdots p_{\left[\frac{\nu}{2}\right]}\right) \cdot \left(p_{\left[\frac{\nu}{2}\right]+1} \cdots p_\nu\right),\]
so, since the first set of parentheses on the right contains at most as many factors as the second,
\[p_1 \cdots p_\nu \geq \left(p_1 \cdots p_{\left[\frac{\nu}{2}\right]}\right)^2.\]
\FR{62-1}{(1)} holds for $\nu = 4$ and $\nu = 5$ by
\[\begin{aligned} 11^2 &< 2 \cdot 3 \cdot 5 \cdot 7, \\ 13^2 &< 2 \cdot 3 \cdot 5 \cdot 7 \cdot 11.\end{aligned}\]
\Pg{232}So everything is proved if we show that for $\nu \geq 6$
\[p_1 \cdots p_{\left[\frac{\nu}{2}\right]} > p_{\nu+1},\]
that is, that for $\lambda \geq 3$
\[p_1 \cdots p_\lambda > p_{2\lambda+2},\]
or in other words if we establish the following: For $\lambda \geq 3$ there are more than $\lambda + 1$ primes between $p_\lambda$ (excl.) and $p_1 \cdots p_\lambda$.

Consider the numbers
\[l \cdot p_1 \cdots p_{\lambda-1} - 1,\]
where $l$ runs through the values $1, 2, \cdots, p_\lambda$. There are $p_\lambda$ of them, and they are all relatively prime to $p_1 \cdots p_{\lambda-1}$. At most one of these numbers can be divisible by $p_\lambda$, and likewise at most one by each of $p_{\lambda+1}, p_{\lambda+2}, \cdots$, since, after all,
\[(l p_1 \cdots p_{\lambda-1} - 1) - (l' p_1 \cdots p_{\lambda-1} - 1) = (l - l') p_1 \cdots p_{\lambda-1}.\]
So if
\FA{62-2}\[p_1 \cdots p_\lambda \leq p_{2\lambda+2}, \tag{2}\]
that is, if
\[p_1 \cdots p_\lambda < p_{2\lambda+2},\]
then each of those $p_\lambda$ numbers is below $p_{2\lambda+2}$ and is therefore divisible by at least one of the primes $p_\lambda, p_{\lambda+1}, \cdots, p_{2\lambda+1}$; in that case we therefore have
\[p_\lambda \leq \lambda + 2.\]
On the other hand,
\[\begin{aligned} p_4 &= 7 \\ &> 6 \\ &= 4 + 2,\end{aligned}\]
so a fortiori for $\lambda \geq 4$ we have
\[p_\lambda > \lambda + 2,\]
since from 3 on the gap between two consecutive primes is at least 2. So \FR{62-2}{(2)} implies
\[\lambda \leq 3,\]
and hence, by the comparison
\[\begin{aligned} p_1 p_2 p_3 &= 30 \\ &> 19 \\ &= p_8 \\ \lambda &< 3,\end{aligned}\]
which was to be proved.

\Pg{233}More generally, we have the following

\textbf{Theorem:} {\itshape For fixed $r$ there are only finitely many numbers $x$ for which all $\varphi(x)$ numbers $\leq x$ that are relatively prime to $x$ have at most $r$ prime factors (with repeated prime factors counted as many times as they occur).\par}

\textbf{Proofs:} We need only show that for fixed $r$ and all sufficiently large $\nu$ we have
\FA{62-3}\[p_{\nu+1}^{r+1} < p_1 \cdots p_\nu. \tag{3}\]
For every $x$ with the above property is divisible by all primes $p \leq \sqrt[r+1]{x}$, since otherwise $p^{r+1}$ would be relatively prime to $x$ and less than $x$, and would also be made up of $r + 1$ prime factors. But for sufficiently large $x$, if $p_\nu$ is the largest prime $\leq \sqrt[r+1]{x}$, this is incompatible with \FR{62-3}{(3)}, and this proves the theorem.

1. Now the negation of \FR{62-3}{(3)},
\[\begin{aligned} p_1 \cdots p_\nu &\leq p_{\nu+1}^{r+1} \\ &= p_{\nu+1} \cdot p_{\nu+1} \cdots p_{\nu+1},\end{aligned}\]
implies for $\nu > r$ that
\[\begin{aligned} p_1 \cdots p_\nu &< 2 p_\nu \cdot 2^2 p_{\nu-1} \cdots 2^{r+1} p_{\nu-r}, \\ p_1 \cdots p_{\nu-r-1} &< 2^{1+2+\cdots+(r+1)},\end{aligned}\]
which, for all sufficiently large $\nu$, is no longer possible. So \FR{62-3}{(3)} holds for all $\nu \geq N = N(r)$.

2. We can also reason as follows without using that theorem from prime number theory. From
\[p_1 \cdots p_\nu \leq p_{\nu+1}^{r+1}\]
it follows that
\[\begin{aligned} \left(p_1 \cdots p_{\left[\frac{\nu}{r+1}\right]}\right)^{r+1} &\leq p_1 \cdots p_\nu \\ &\leq p_{\nu+1}^{r+1}, \\ p_1 \cdots p_{\left[\frac{\nu}{r+1}\right]} &\leq p_{\nu+1};\end{aligned}\]
so we need only prove that for a given $r$ and all sufficiently large $\lambda$ we have
\[p_1 \cdots p_\lambda > p_{(r+1)(\lambda+1)},\]
that is, that
\FA{62-4}\[p_1 \cdots p_\lambda < p_{(r+1)(\lambda+1)} \tag{4}\]
leads to a contradiction for all sufficiently large $\lambda$.

\Pg{234}Considering the $p_\lambda$ numbers
\[l p_1 \cdots p_{\lambda-1} - 1 \qquad (l = 1, 2, \cdots, p_\lambda)\]
shows, as above, that each of $p_\lambda, p_{\lambda+1}, \cdots$ divides at most one of these numbers. So by \FR{62-4}{(4)} we have
\[\begin{aligned} p_\lambda &\leq (r + 1)(\lambda + 1) - \lambda \\ &= r\lambda + (r + 1).\end{aligned}\]
But for all sufficiently large $\lambda$ this contradicts the fact that
\[\lim_{x=\infty} \frac{\pi(x)}{x} = 0,\]
and hence that
\[\begin{aligned} \lim_{\lambda=\infty} \frac{\lambda}{p_\lambda} &= 0, \\ \lim_{\lambda=\infty} \frac{p_\lambda}{\lambda} &= \infty.\end{aligned}\]

\Sect{63}{§~63.\SourceMark{63}}{On the series $\sum\limits_{p} \frac{1}{p^{1+ti}}$.}{§ 63. On the series Σ 1/(p¹+ti).}

In this last section of the applications we will discuss a series with complex terms. Using the earlier theorems (cf. \Go{\Here-s-18}{§§~18}, \Go{\Here-s-26}{26}, \Go{\Here-s-45}{45})
\[\begin{gathered} \psi(x) = O(x), \\ \sum\limits_{n=1}^{x} \frac{\Lambda(n)}{n} = \log x + O(1), \\ \zeta(1 + ti) \neq 0 \text{ for } t \gtrless 0\end{gathered}\]
(and so without the prime number theorem), we will find that the series
\[\sum\limits_{p} \frac{1}{p^s}\]
converges for $\sigma = 1$ (excl. $s = 1$), that is, for $s = 1 + ti$, $t \gtrless 0$. We must first give a few other theorems, which are very interesting in their own right:

\textbf{Theorem:} {\itshape If we take $x$ as the variable in the estimate, then for fixed $s = 1 + ti$ ($t \gtrless 0$) we have
\[\sum\limits_{n=1}^{x} \frac{1}{n^s} = \zeta(s) - \frac{1}{s-1} \frac{1}{x^{s-1}} + O\left(\frac{1}{x}\right).\]
\par}

\Pg{235}This also says, by the way, that the series
\[\sum\limits_{n=1}^{\infty}\frac{1}{n^s}\]
diverges but oscillates within a bounded domain:
\[\sum\limits_{n=1}^{x}\frac{1}{n^s}=O(1).\]

\textbf{Proof:} Let $x$ be $\geq 1$. By \Go{\Here-s-46}{§~46}, for $\sigma>0$, excl. $s=1$, we have
\[\zeta(s)=\sum\limits_{n=1}^{x}\frac{1}{n^s}+\frac{1}{s-1}\frac{1}{[x]^{s-1}}-s\sum\limits_{n=x}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}};\]
so for $s=1+ti$ with $t\gtrless 0$ fixed, using
\[\begin{aligned}\frac{1}{[x]^{s-1}}-\frac{1}{x^{s-1}}&=\frac{1}{(x-\Theta)^{s-1}}-\frac{1}{x^{s-1}}\qquad(0\leq\Theta<1)\\&=(s-1)\int\limits_{x-\Theta}^{x}\frac{du}{u^s}\\&=O\left(\frac{1}{x}\right),\end{aligned}\]
we have
\[\begin{aligned}\zeta(s)&=\sum\limits_{n=1}^{x}\frac{1}{n^s}+\frac{1}{s-1}\frac{1}{x^{s-1}}+O\left(\frac{1}{x}\right)+O\sum\limits_{n=x}^{\infty}\frac{1}{n^2}\\&=\sum\limits_{n=1}^{x}\frac{1}{n^s}+\frac{1}{s-1}\frac{1}{x^{s-1}}+O\left(\frac{1}{x}\right),\end{aligned}\]
and this proves the theorem.

\textbf{Theorem:} {\itshape For fixed $s=1+ti$, $t\gtrless 0$, we have
\[\sum\limits_{n=1}^{x}\frac{\log n}{n^s}=-\zeta'(s)-\frac{1}{(s-1)^2}\frac{1}{x^{s-1}}-\frac{1}{s-1}\frac{\log x}{x^{s-1}}+O\left(\frac{\log x}{x}\right).\]
\par}

\textbf{Proof:} Let $x\geq 1$. For $\sigma>0$ (excl. $s=1$) we have by \Go{\Here-s-46}{§~46}
\[\begin{aligned}\zeta'(s)=&-\sum\limits_{n=1}^{x}\frac{\log n}{n^s}-\frac{1}{(s-1)^2}\frac{1}{[x]^{s-1}}-\frac{1}{s-1}\frac{\log[x]}{[x]^{s-1}}-\sum\limits_{n=x}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}}\\&+s\sum\limits_{n=x}^{\infty}\int\limits_{0}^{1}\frac{u\log(n+u)\,du}{(n+u)^{s+1}};\end{aligned}\]
\Pg{236}here, for $s=1+ti$, $t\gtrless 0$, we have
\[\begin{aligned}\frac{1}{[x]^{s-1}}&=\frac{1}{x^{s-1}}+O\left(\frac{1}{x}\right),\\\frac{\log[x]}{[x]^{s-1}}&=\left(\log x+O\left(\frac{1}{x}\right)\right)\left(\frac{1}{x^{s-1}}+O\left(\frac{1}{x}\right)\right)\\&=\frac{\log x}{x^{s-1}}+O\left(\frac{\log x}{x}\right)\end{aligned}\]
and
\[\begin{aligned}\sum\limits_{n=x}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}}&=O\sum\limits_{n=x}^{\infty}\frac{1}{n^2}\\&=O\left(\frac{1}{x}\right),\\\sum\limits_{n=x}^{\infty}\int\limits_{0}^{1}\frac{u\log(n+u)\,du}{(n+u)^{s+1}}&=O\sum\limits_{n=x}^{\infty}\frac{\log n}{n^2}\\&=O\left(\frac{\log x}{x}\right),\end{aligned}\]
and this proves the assertion.

\textbf{Theorem:} {\itshape For fixed $t\gtrless 0$ we have
\[\sum\limits_{p\leq x}\frac{\log p}{p^{1+ti}}=O(1).\]
\par}

\textbf{Proof:} From the identity valid for $\sigma>1$,
\[-\zeta'(s)=-\frac{\zeta'(s)}{\zeta(s)}\zeta(s),\]
in the form
\[\sum\limits_{n=1}^{\infty}\frac{\log n}{n^s}=\sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^s}\sum\limits_{n=1}^{\infty}\frac{1}{n^s},\]
we have for all complex $s$ and all $x\geq 1$
\[\sum\limits_{n=1}^{x}\frac{\log n}{n^s}=\sum\limits_{n=1}^{x}\frac{\Lambda(n)}{n^s}\sum\limits_{k=1}^{\frac{x}{n}}\frac{1}{k^s};\]
so by the first theorem of this section, for $s=1+ti$, $t\gtrless 0$, we have
\[\sum\limits_{n=1}^{x}\frac{\log n}{n^s}=\sum\limits_{n=1}^{x}\frac{\Lambda(n)}{n^s}\left(\zeta(s)-\frac{1}{s-1}\frac{1}{\left(\frac{x}{n}\right)^{s-1}}\right)+O\sum\limits_{n=1}^{x}\frac{\Lambda(n)}{n}\frac{n}{x}\]
\Pg{237}\[\begin{aligned}{}&=\zeta(s)\sum\limits_{n=1}^{x}\frac{\Lambda(n)}{n^s}-\frac{1}{s-1}\frac{1}{x^{s-1}}\sum\limits_{n=1}^{x}\frac{\Lambda(n)}{n}+O\left(\frac{1}{x}\psi(x)\right)\\&=\zeta(s)\sum\limits_{n=1}^{x}\frac{\Lambda(n)}{n^s}-\frac{1}{s-1}\frac{1}{x^{s-1}}\log x+O(1)+O(1).\end{aligned}\]
Hence by the preceding theorem\footnote{Which we do not even use in full.} we have
\[\begin{aligned}-\zeta'(s)-\frac{1}{(s-1)^2}\frac{1}{x^{s-1}}-\frac{1}{s-1}\frac{\log x}{x^{s-1}}+O\left(\frac{\log x}{x}\right)=\zeta(s)&\sum\limits_{n=1}^{x}\frac{\Lambda(n)}{n^s}\\&-\frac{1}{s-1}\frac{\log x}{x^{s-1}}+O(1)\end{aligned}\]
and then
\[\begin{aligned}\zeta(s)\sum\limits_{n=1}^{x}\frac{\Lambda(n)}{n^s}&=-\zeta'(s)-\frac{1}{(s-1)^2}\frac{1}{x^{s-1}}+O(1)\\&=O(1).\end{aligned}\]
Thus, since
\[\zeta(s)\neq 0,\]
we have
\[\sum\limits_{n=1}^{x}\frac{\Lambda(n)}{n^s}=O(1),\]
and hence, since
\[\sum\limits_{\substack{p^m\leq x\\m\geq 2}}\frac{\log p}{p^{ms}}=O(1),\]
\FA{63-1}\[\sum\limits_{p\leq x}\frac{\log p}{p^s}=O(1).\tag{1}\]

\textbf{Theorem:} {\itshape The infinite series
\[\sum\limits_{p}\frac{1}{p^{1+ti}}\]
converges for $t\gtrless 0$, and we have
\[\sum\limits_{p\leq x}\frac{1}{p^{1+ti}}=\sum\limits_{p}\frac{1}{p^{1+ti}}+O\left(\frac{1}{\log x}\right).\]
\par}

\textbf{Proof:} The convergence of the series in question follows from \FR{63-1}{(1)} by the second theorem of \Go{\Here-s-30}{§~30}; since, for the purpose there, the theorem was stated only for real series, here we must apply it separately to the real and imaginary parts. More precisely, on setting
\[\sum\limits_{p\leq x}\frac{\log p}{p^{1+ti}}=g(x),\]
\Pg{238}we get the estimate of the remainder
\[\begin{aligned}\sum\limits_{p>x}\frac{1}{p^{1+ti}}&=\sum\limits_{n=x+1}^{\infty}\frac{g(n)-g(n-1)}{\log n}\\&=\sum\limits_{n=x+1}^{\infty}g(n)\left(\frac{1}{\log n}-\frac{1}{\log(n+1)}\right)-\frac{g(x)}{\log([x]+1)}\\&=O\sum\limits_{n=x+1}^{\infty}\left(\frac{1}{\log n}-\frac{1}{\log(n+1)}\right)+O\left(\frac{1}{\log x}\right)\\&=O\left(\frac{1}{\log x}\right).\end{aligned}\]

Of course the continuity theorem for Dirichlet series gives, for fixed $s=1+ti$, $t\gtrless 0$, and positive $\varepsilon$ decreasing to 0,
\[\begin{aligned}\sum\limits_{p}\frac{1}{p^s}&=\lim_{\varepsilon=0}\sum\limits_{p}\frac{1}{p^{s+\varepsilon}}\\&=\lim_{\varepsilon=0}\left(\log\zeta(s+\varepsilon)-\sum\limits_{m=2}^{\infty}\frac{1}{m}\sum\limits_{p}\frac{1}{p^{m(s+\varepsilon)}}\right)\\&=\log\zeta(s)-\sum\limits_{m=2}^{\infty}\frac{1}{m}\sum\limits_{p}\frac{1}{p^{ms}};\end{aligned}\]
that is, the equation
\[\zeta(s)=\prod\limits_{p}\frac{1}{1-\frac{1}{p^s}}\]
also holds for $s=1+ti$, $t\gtrless 0$.

\setcounter{footnote}{0}\PaperStart{15}{14. Studies on the proof of the prime number theorem given above.}
\PartTitle{Chapter Fourteen.}{Studies on the proof of the prime number theorem given above.}

\Sect{64}{§~64.\SourceMark{64}}{A direct proof of the prime number theorem without the detour through $\vartheta(x)$.}{§ 64. A direct proof of the prime number theorem without the detour through ϑ(x).}

As an alternative to the proof of the prime number theorem given in Chapter Twelve, we can start from the same lemmas on $\zeta(s)$ in Chapter Eleven and use the integrand
\[\frac{x^s}{s^2}\log\zeta(s)\]
\Pg{239}in place of
\[\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}\]
to prove the prime number theorem (in its sharpened form) a little more directly, as follows; this does, however, make the function-theoretic arguments a little harder.

Let $\Zeta(s)$ denote the analytic function defined for $\sigma > 1$ by the Dirichlet series
\[\sum\limits_{p,m}\frac{1}{mp^{ms}} = \log\zeta(s).\]
Then $\Zeta(s)$ is regular in the domain of the theorem in \Go{\Here-s-48}{§~48} once that domain has been \Example{13}cut open in a straight line from $1 - \frac{1}{c\log^9 3}$ to $1$. On both \Example{143}edges of this cut (excl. $s = 1$), $\Zeta(s)$ is also regular, and its values there differ by $2\pi i$, the value below being equal to this quantity plus the value above. Further, for $|t| \geq 3$, $1 - \frac{1}{c\log^9|t|} \leq \sigma \leq 2$ we have by that theorem
\[\begin{aligned} |\Zeta(s)| &= |\Zeta(2 + ti) + \int\limits_{2+ti}^{s}\frac{\zeta'(u)}{\zeta(u)}\,du| \\ &\leq \Zeta(2) + 2b\log^9|t|;\end{aligned}\]
since for $\sigma \geq 2$ we have
\[|\Zeta(s)| \leq \Zeta(2),\]
it follows that for $|t| \geq 3$, $\sigma \geq 1 - \frac{1}{c\log^9|t|}$ we have
\[|\Zeta(s)| < A\log^9|t|.\]

Since the integral
\[\int\limits_{-\infty}^{\infty}\frac{|x^{2+ti}|}{|2+ti|^2}\sum\limits_{p,m}\frac{1}{m|p^{m(2+ti)}|}\,dt = \int\limits_{-\infty}^{\infty}\frac{x^2}{4+t^2}\sum\limits_{p,m}\frac{1}{mp^{2m}}\,dt\]
converges, we have, on a straight path of integration,
\[\begin{aligned} \frac{1}{2\pi i}\int\limits_{2-\infty i}^{2+\infty i}\frac{x^s}{s^2}\Zeta(s)\,ds &= \frac{1}{2\pi i}\int\limits_{2-\infty i}^{2+\infty i}\frac{x^s}{s^2}\sum\limits_{p,m}\frac{1}{mp^{ms}}\,ds \\ &= \frac{1}{2\pi i}\sum\limits_{p,m}\frac{1}{m}\int\limits_{2-\infty i}^{2+\infty i}\frac{\left(\frac{x}{p^m}\right)^s}{s^2}\,ds \\ &= \sum\limits_{p^m \leq x}\frac{1}{m}\log\frac{x}{p^m},\end{aligned}\]
\Pg{240}and hence
\FA{64-1}\[\begin{aligned} \sum\limits_{p^m \leq x}\frac{1}{m}\log\frac{x}{p^m} &= \frac{1}{2\pi i}\int\limits_{2-x^2 i}^{2+x^2 i}\frac{x^s}{s^2}\Zeta(s)\,ds + O\int\limits_{x^2}^{\infty}\frac{x^2\,dt}{t^2} \\ &= \frac{1}{2\pi i}\int\limits_{2-x^2 i}^{2+x^2 i}\frac{x^s}{s^2}\Zeta(s)\,ds + O(1), \\ \sum\limits_{p \leq x}\log\frac{x}{p} &= \sum\limits_{p^m \leq x}\frac{1}{m}\log\frac{x}{p^m} - \sum\limits_{\substack{p^m \leq x \\ m \geq 2}}\frac{1}{m}\log\frac{x}{p^m} \\ &= \sum\limits_{p^m \leq x}\frac{1}{m}\log\frac{x}{p^m} + O(\log x\sum\limits_{\substack{p^m \leq x \\ m \geq 2}}1) \\ &= \sum\limits_{p^m \leq x}\frac{1}{m}\log\frac{x}{p^m} + O\left(\log x \cdot \pi(\sqrt{x})\right) \\ &= \sum\limits_{p^m \leq x}\frac{1}{m}\log\frac{x}{p^m} + O(\log x \cdot \sqrt{x}) \\ &= \frac{1}{2\pi i}\int\limits_{2-x^2 i}^{2+x^2 i}\frac{x^s}{s^2}\Zeta(s)\,ds + O(\sqrt{x}\log x).\end{aligned}\tag{1}\]

I now apply Cauchy's integral theorem to the path $ABCDGHGEFA$, formed from the path of \Go{\Here-s-51}{§~51} by going from the point
\[G = 1 - \frac{1}{c\log^9 3}\]
first along one edge of the cut as far as
\[H = 1\]
and then back along the other edge to $G$, before continuing along the vertical path. Here we can safely integrate right up to the \Example{131}singular point $H$, since it is only a \Example{85}logarithmic \Example{148}infinity, so that for the integral around the circle about $1$ with radius $\delta$, from $1 - \delta$ above to $1 - \delta$ below, we have
\[\lim_{\delta = 0}\int\frac{x^s}{s^2}\Zeta(s)\,ds = 0.\]
I thus get, for the integral occurring in \FR{64-1}{(1)},
\[\int\limits_{2-x^2 i}^{2+x^2 i} = \int\limits_{A}^{F} + \int\limits_{F}^{E} + \int\limits_{E}^{G} + \int\limits_{G}^{H} + \int\limits_{H}^{G} + \int\limits_{G}^{D} + \int\limits_{D}^{C} + \int\limits_{C}^{B}.\]

\Pg{241}Here, just as in \Go{\Here-s-51}{§~51}, since $\Zeta(s)$ satisfies the same kind of inequality as $\frac{\zeta'(s)}{\zeta(s)}$ did there, we have
\[\int\limits_{A}^{F} + \int\limits_{F}^{E} + \int\limits_{E}^{G} + \int\limits_{G}^{D} + \int\limits_{D}^{C} + \int\limits_{C}^{B} = O\left(xe^{-\sqrt[11]{\log x}}\right).\]
This gives for now
\[\sum\limits_{p \leq x}\log\frac{x}{p} = O\left(xe^{-\sqrt[11]{\log x}}\right) + \frac{1}{2\pi i}\int\limits_{G}^{H} + \frac{1}{2\pi i}\int\limits_{H}^{G},\]
or, since the integrand differs by $2\pi i\,\frac{x^s}{s^2}$ between the two edges,
\[\begin{aligned} \sum\limits_{p \leq x}\log\frac{x}{p} &= O\left(xe^{-\sqrt[11]{\log x}}\right) + \int\limits_{1-\frac{1}{c\log^9 3}}^{1}\frac{x^s}{s^2}\,ds \\ &= \int\limits_{\frac{1}{2}}^{1}\frac{x^s}{s^2}\,ds + O\left(xe^{-\sqrt[11]{\log x}}\right).\end{aligned}\]

It follows further that if we set
\[\delta = \delta(x) = e^{-\sqrt[12]{\log x}},\]
then
\[\sum\limits_{p \leq (1+\delta)x}\log\frac{(1+\delta)x}{p} = \int\limits_{\frac{1}{2}}^{1}\frac{(x+\delta x)^s}{s^2}\,ds + O\left(xe^{-\sqrt[11]{\log x}}\right),\]
and hence, by subtraction,
\[\begin{aligned} \log(1+\delta)\sum\limits_{p \leq x}1 + \sum\limits_{x < p \leq (1+\delta)x}\log\frac{(1+\delta)x}{p} &= \int\limits_{\frac{1}{2}}^{1}\frac{(x+\delta x)^s - x^s}{s^2}\,ds + O\left(xe^{-\sqrt[11]{\log x}}\right), \\ \log(1+\delta)\pi(x) &= \int\limits_{\frac{1}{2}}^{1}\frac{(1+\delta)^s - 1}{s^2}x^s\,ds + O\left(xe^{-\sqrt[11]{\log x}}\right) \\ &\quad + O\sum\limits_{x < p \leq (1+\delta)x}\log(1+\delta) \\ &= \int\limits_{\frac{1}{2}}^{1}\frac{(1+\delta)^s - 1}{s^2}x^s\,ds + O\left(xe^{-\sqrt[11]{\log x}}\right) + O(\delta \cdot \delta x) \\ &= \int\limits_{\frac{1}{2}}^{1}\frac{(1+\delta)^s - 1}{s^2}x^s\,ds + O(\delta^2 x).\end{aligned}\]
\Pg{242}Now by Taylor's theorem we have
\[(1+\delta)^s = 1 + \delta s + \frac{\delta^2}{2}s(s-1)(1+\Theta\delta)^{s-2},\]
where
\[0 < \Theta = \Theta(\delta, s) < 1,\]
so for $\frac{1}{2} \leq s \leq 1$ we have
\[\begin{aligned} |(1+\delta)^s - 1 - \delta s| &\leq \frac{\delta^2}{2}s|s-1| \\ &< \delta^2,\end{aligned}\]
and hence
\[\begin{aligned} \int\limits_{\frac{1}{2}}^{1}\frac{(1+\delta)^s - 1}{s^2}x^s\,ds &= \delta\int\limits_{\frac{1}{2}}^{1}\frac{x^s}{s}\,ds + O\left(\delta^2\int\limits_{\frac{1}{2}}^{1}x^s\,ds\right) \\ &= \delta\int\limits_{\sqrt{x}}^{x}\frac{du}{\log u} + O(\delta^2 x) \\ &= \delta\int\limits_{2}^{x}\frac{du}{\log u} + O(\delta^2 x), \\ \log(1+\delta)\pi(x) &= \delta\int\limits_{2}^{x}\frac{du}{\log u} + O(\delta^2 x), \\ \pi(x) &= \frac{\delta}{\log(1+\delta)}\int\limits_{2}^{x}\frac{du}{\log u} + O\left(\frac{\delta^2 x}{\log(1+\delta)}\right) \\ &= (1 + O(\delta))\int\limits_{2}^{x}\frac{du}{\log u} + O(\delta x) \\ &= \int\limits_{2}^{x}\frac{du}{\log u} + O(\delta x) \\ &= \int\limits_{2}^{x}\frac{du}{\log u} + O\left(xe^{-\sqrt[12]{\log x}}\right).\end{aligned}\]

\Sect{65}{§~65.\SourceMark{65}}{On the index of the root in the final formula for $\pi(x)$.}{§ 65. On the index of the root in the final formula for π(x).}

It is quite immaterial that in the last formula the index of the root of $\log x$ is better (smaller), namely 12, \Pg{243}than in the first proof, where \Go{\Here-s-54}{§~54} gave 14. For if what matters is to make $\gamma$ as small as possible in
\FA{65-1}\[\pi(x) = \int\limits_2^x \frac{du}{\log u} + O\left(x e^{-\sqrt[\gamma]{\log x}}\right) \tag{1}\]
(where, of course, for nonintegral $\gamma$ the expression $\sqrt[\gamma]{u}$ $(u > 0)$ is understood to mean $u^{\frac{1}{\gamma}}$), then either method obviously gives \FR{65-1}{(1)} for every $\gamma > 10$. For the number 14 arose there by taking, after 10, the successively larger numbers 11, 12, 13, 14; the same can be done with $10 + \varepsilon$, $10 + 2\varepsilon$, $10 + 3\varepsilon$, $10 + 4\varepsilon$ for any positive $\varepsilon$, however small. In the same way, in the method of the \Go{\Here-s-64}{preceding section}, 12 can be replaced by any $\gamma > 10$.

Neither of the two proofs, in its present form, can take us below 10; for if, in the main step of \Go{\Here-s-51}{§~51}, namely in studying the path $DC$, we split the segment $3 \cdots x^2$ at $e^{\sqrt[\nu]{\log x}}$, leaving $\nu$ undetermined for the moment, we get
\[\begin{aligned} \int\limits_3^{x^2} \frac{x^{-\frac{1}{c \log^9 t}}}{t^2} dt &< x^{-\frac{1}{c \log^9 \left(e^{\sqrt[\nu]{\log x}}\right)}} \int\limits_3^{e^{\sqrt[\nu]{\log x}}} \frac{dt}{t^2} + \int\limits_{e^{\sqrt[\nu]{\log x}}}^{x^2} \frac{dt}{t^2} \\ &= O\left(e^{-\frac{1}{c} \log^{1 - \frac{9}{\nu}} x}\right) + O\left(e^{-\log^{\frac{1}{\nu}} x}\right),\end{aligned}\]
so that $\nu = 10$ is obviously the best choice, since for $\nu > 10$ we have
\[\frac{1}{\nu} < \frac{1}{10},\]
whereas for $\nu < 10$ we have
\[1 - \frac{9}{\nu} < \frac{1}{10}.\]
A glance at the proof given there shows that this 10 came in as $9 + 1$, where 9 is the exponent in
\[\sigma = 1 - \frac{1}{c \log^9 t};\]
that 9 also occurred in
\[\left| \frac{\zeta'(s)}{\zeta(s)} \right| < b \log^9 t\]
\Pg{244}was quite immaterial, since there we used
\[\log^9 x e^{-\frac{1}{c} \sqrt[10]{\log x}} = O\left(e^{-\sqrt[11]{\log x}}\right),\]
and in general, for $\varrho > 0$ and every $\delta > 0$, we have
\[\log^A x e^{-\frac{1}{c} \sqrt[\varrho]{\log x}} = O\left(e^{-\sqrt[\varrho + \delta]{\log x}}\right),\]
however large $A$ may be.

Thus if, in the statement of the theorem in \Go{\Here-s-48}{§~48}, the number 9 in the curve \FR{65-1}{(1)} can be replaced by the smaller positive quantity $\beta$, and the number 9 in \FR{65-2}{(2)} by $A$, then for all $\gamma > \beta + 1$ we get
\[\pi(x) = \int\limits_2^x \frac{du}{\log u} + O\left(x e^{-\sqrt[\gamma]{\log x}}\right);\]
for the \Example{21}characteristic step, which leads to the least favorable (largest) term, is just this:
\[\begin{aligned} \left| \int\limits_D^C \frac{x^s}{s^2} \frac{\zeta'(s)}{\zeta(s)} ds \right| &= O \int\limits_3^{x^2} x^{1 - \frac{1}{c \log^\beta t}} \frac{\log^A t}{t^2} dt \\ &= O\left(x \log^A x \int\limits_3^{x^2} \frac{x^{-\frac{1}{c \log^\beta t}}}{t^2} dt\right) \\ &= O\left(x \log^A x \int\limits_3^{e^{\sqrt[\beta + 1]{\log x}}} x^{-\frac{1}{c (\log x)^{\frac{\beta}{\beta + 1}}}} \frac{dt}{t^2}\right) + O\left(x \log^A x \int\limits_{e^{\sqrt[\beta + 1]{\log x}}}^{\infty} \frac{dt}{t^2}\right) \\ &= O\left(x \log^A x e^{-\frac{1}{c} \sqrt[\beta + 1]{\log x}}\right) + O\left(x \log^A x e^{-\sqrt[\beta + 1]{\log x}}\right) \\ &= O\left(x e^{-\sqrt[\beta + 1 + \varepsilon]{\log x}}\right)\end{aligned}\]
for every $\varepsilon > 0$.

So in prime number theory it is important to reduce the $\beta$ in
\[\left| \frac{\zeta'(s)}{\zeta(s)} \right| < b \log^A t \quad \text{for} \quad t \geq 3, \; \sigma \geq 1 - \frac{1}{c \log^\beta t},\]
and it makes no difference at all how large the constants $b$, $A$, $c$ become, as long as they remain constants.

\Pg{245}The following method now makes it possible to bring $\beta$ below 9.

In \Go{\Here-s-45}{§~45} we used the following trigonometric inequality:
\[3 + 4 \cos \varphi + \cos 2\varphi \geq 0.\]

Now let
\[g(\varphi) = a_0 + a_1 \cos \varphi + a_2 \cos 2\varphi\]
be any function such that
\[0 < a_0 < a_1, \; a_2 \geq 0\]
and such that for all real $\varphi$ we have
\[g(\varphi) \geq 0.\]
Then for $\varepsilon > 0$, $t \gtreqless 0$, we have
\[\begin{aligned} (\zeta(1 + \varepsilon))^{a_0} |\zeta(1 + \varepsilon + ti)|^{a_1} |\zeta(1 + \varepsilon + 2ti)|^{a_2} &= e^{\sum\limits_{p, m} \frac{a_0 + a_1 \cos (mt \log p) + a_2 \cos (2mt \log p)}{m p^{m(1 + \varepsilon)}}} \\ &\geq 1,\end{aligned}\]
hence
\[|\zeta(1 + \varepsilon + ti)| \geq \frac{1}{(\zeta(1 + \varepsilon))^{\frac{a_0}{a_1}} |\zeta(1 + \varepsilon + 2ti)|^{\frac{a_2}{a_1}}}.\]
Consequently, if $b_1, b_2, \cdots$ denote absolute constants, all of which can be chosen $> 1$, then for $0 < \varepsilon \leq 1$, $t \gtreqless 0$, we have
\[|\zeta(1 + \varepsilon + ti)| > \frac{\varepsilon^{\frac{a_0}{a_1}}}{b_1 |\zeta(1 + \varepsilon + 2ti)|^{\frac{a_2}{a_1}}}.\]
Thus by the first theorem of \Go{\Here-s-46}{§~46} we have, in particular for $0 < \varepsilon \leq 1$, $t \geq 3$,
\FA{65-2}\[|\zeta(1 + \varepsilon + ti)| > \frac{\varepsilon^{\frac{a_0}{a_1}}}{b_2 \log^{\frac{a_2}{a_1}} t}, \tag{2}\]
and hence by \Go{\Here-s-46}{§~46}, \FR{46-9}{(9)}, for $0 < \varepsilon \leq 1$, $t \geq 3$,
\[\begin{aligned} |\zeta(1 + ti)| &\geq |\zeta(1 + \varepsilon + ti)| - |\zeta(1 + ti) - \zeta(1 + \varepsilon + ti)| \\ &> \frac{\varepsilon^{\frac{a_0}{a_1}}}{b_2 \log^{\frac{a_2}{a_1}} t} - b_3 \varepsilon \log^2 t \\ &= \frac{\varepsilon^{\frac{a_0}{a_1}}}{b_2 \log^{\frac{a_2}{a_1}} t} (1 - b_2 b_3 \varepsilon^{\frac{a_1 - a_0}{a_1}} \log^{\frac{2a_1 + a_2}{a_1}} t).\end{aligned}\]
\Pg{246}If we determine $\varepsilon$ here by
\[b_2 b_3 \varepsilon^{\frac{a_1 - a_0}{a_1}} \log^{\frac{2a_1 + a_2}{a_1}} t = \frac{1}{2},\]
that is, if for a constant $g < 1$ we put
\[\varepsilon = \frac{g}{\log^{\frac{2a_1 + a_2}{a_1 - a_0}} t},\]
then for $t \geq 3$ we get
\[\begin{aligned} |\zeta(1 + ti)| &> \frac{1}{b_4} \frac{1}{\log^{\frac{a_0}{a_1} \frac{2a_1 + a_2}{a_1 - a_0} + \frac{a_2}{a_1}} t} \\ &= \frac{1}{b_4} \frac{1}{\log^{\frac{2a_0 + a_2}{a_1 - a_0}} t},\end{aligned}\]
and from this, by relation \FR{46-9}{(9)} of \Go{\Here-s-46}{§~46}, we get further, for $t \geq 3$, $1 - \frac{1}{2 b_3 b_4 \log^{2 + \frac{2a_0 + a_2}{a_1 - a_0}} t} \leq \sigma \leq 1 + \frac{1}{2 b_3 b_4 \log^{2 + \frac{2a_0 + a_2}{a_1 - a_0}} t}$,
\[\begin{aligned} |\zeta(s)| &> |\zeta(1 + ti)| - b_3 |\sigma - 1| \log^2 t \\ &> \frac{1}{b_4} \frac{1}{\log^{\frac{2a_0 + a_2}{a_1 - a_0}} t} - \frac{1}{2} \frac{1}{b_4} \frac{1}{\log^{\frac{2a_0 + a_2}{a_1 - a_0}} t} \\ &= \frac{1}{b_5} \frac{1}{\log^{\frac{2a_0 + a_2}{a_1 - a_0}} t};\end{aligned}\]
for $t \geq 3$, $1 + \frac{1}{2 b_3 b_4 \log^{2 + \frac{2a_0 + a_2}{a_1 - a_0}} t} \leq \sigma \leq 2$, \FR{65-2}{(2)} gives
\[\begin{aligned} |\zeta(s)| &> \frac{1}{b_6} \frac{1}{\log^{\frac{a_0}{a_1} \left(2 + \frac{2a_0 + a_2}{a_1 - a_0}\right) + \frac{a_2}{a_1}} t} \\ &= \frac{1}{b_6} \frac{1}{\log^{\frac{2a_0 + a_2}{a_1 - a_0}} t};\end{aligned}\]
finally, for $t \geq 3$, $\sigma \geq 2$, we have
\[\begin{aligned} |\zeta(s)| &> \frac{1}{b_7} \\ &> \frac{1}{b_7} \frac{1}{\log^{\frac{2a_0 + a_2}{a_1 - a_0}} t}.\end{aligned}\]
\Pg{247}Putting these together, we get, for
\[t \geq 3,\ \sigma \geq 1 - \frac{1}{2b_3b_4\log^{2+\frac{2a_0+a_2}{a_1-a_0}} t} = 1 - \frac{1}{2b_3b_4\log^{\frac{2a_1+a_2}{a_1-a_0}} t},\]
the estimates
\[\begin{aligned} |\zeta(s)| &> \frac{1}{b_8}\,\frac{1}{\log^{\frac{2a_0+a_2}{a_1-a_0}} t}, \\ \left|\frac{\zeta'(s)}{\zeta(s)}\right| &< b_9 \log^{2+\frac{2a_0+a_2}{a_1-a_0}} t \\ &= b_9 \log^{\frac{2a_1+a_2}{a_1-a_0}} t;\end{aligned}\]
that is, our $\beta$ can be taken
\[= \frac{2a_1+a_2}{a_1-a_0},\]
and
\FA{65-1b}\[\pi(x) = \int\limits_2^x \frac{du}{\log u} + O\left(xe^{-\sqrt[\gamma]{\log x}}\right) \tag{1}\]
holds for all
\[\gamma > \frac{2a_1+a_2}{a_1-a_0} + 1,\]
provided only that $a_0$, $a_1$, $a_2$ are three real numbers satisfying the conditions
\FA{65-3}\[\left\{\begin{aligned} 0 < {} & a_0 < a_1, \\ & a_2 \geq 0, \\ & a_0 + a_1 \cos\varphi + a_2 \cos 2\varphi \geq 0 \end{aligned}\right.. \tag{3}\]
Thus \FR{65-1b}{(1)} is proved for every $\gamma$ above the greatest lower bound of
\[\frac{2a_1+a_2}{a_1-a_0} + 1\]
over all systems $a_0$, $a_1$, $a_2$ satisfying \FR{65-3}{(3)}. What, then, is this greatest lower bound? It is in any case $\leq 10$; this was the value corresponding to the inequality in \Go{\Here-s-45}{§~45}, where
\[a_0 = 3,\ a_1 = 4,\ a_2 = 1.\]

The quadratic function of $x = \cos\varphi$
\[\begin{aligned} g(\varphi) &= a_0 + a_1 \cos\varphi + a_2 \cos 2\varphi \\ &= a_0 + a_1x + a_2(2x^2 - 1) \\ &= (a_0 - a_2) + a_1x + 2a_2x^2 \\ &= f(x),\end{aligned}\]
\Pg{248}where
\[\begin{aligned} 0 &< a_0 < a_1, \\ a_2 &\geq 0,\end{aligned}\]
is assumed to be $\geq 0$ for $-1 \leq x \leq 1$. The case $a_2 = 0$ does not arise, since then we would have
\[\begin{aligned} f(-1) &= a_0 - a_1 \\ &\geq 0,\end{aligned}\]
hence
\[a_0 \geq a_1;\]
so
\[a_2 > 0.\]

1. Suppose the discriminant $D$ of the quadratic function $f(x)$ is $\leq 0$:
\[a_1^2 - 8a_2(a_0 - a_2) \leq 0.\]
Then
\[\begin{aligned} 8a_0a_2 &\geq a_1^2 + 8a_2^2, \\ a_2(8a_0 - 6a_1 + a_2) &\geq a_1^2 - 6a_1a_2 + 9a_2^2 \\ &= (a_1 - 3a_2)^2 \\ &\geq 0,\end{aligned}\]
so
\[\begin{aligned} 8a_0 - 6a_1 + a_2 &\geq 0, \\ 2a_1 + a_2 &\geq 8(a_1 - a_0), \\ \frac{2a_1+a_2}{a_1-a_0} + 1 &\geq 9.\end{aligned}\]
This value 9 is the greatest lower bound in the case
\[D \leq 0\]
and is actually attained when
\[\begin{aligned} a_1 &= 3a_2, \\ a_0 &= \frac{17}{8}a_2,\end{aligned}\]
hence, for example ($a_2 = 8$), for
\[\begin{aligned} g(\varphi) &= 17 + 24\cos\varphi + 8\cos 2\varphi \\ &= 9 + 24x + 16x^2 \\ &= (3 + 4x)^2 \\ &\geq 0.\end{aligned}\]

2) Suppose
\[D > 0;\]
\Pg{249}then each of the two distinct real roots $x_1$, $x_2$ (with $x_2 > x_1$) of
\[f(x) = 0\]
must be $\leq -1$. For $f(x)$ is negative between them; so the only possibilities are that both are $\leq -1$ or both are $\geq 1$, and the latter is ruled out since their sum $-\frac{a_1}{2a_2}$ is negative. Hence
\[x_1 < x_2 \leq -1,\]
so if we put
\[\begin{aligned} x_1 &= -1 - \xi_1, \\ x_2 &= -1 - \xi_2,\end{aligned}\]
we have
\[0 \leq \xi_2 < \xi_1.\]
Now
\[\begin{aligned} a_0 - a_2 &= 2a_2x_1x_2, \\ a_1 &= -2a_2(x_1 + x_2),\end{aligned}\]
so
\[\begin{aligned} 9a_0 - 7a_1 + a_2 &= a_2(9 + 18x_1x_2 + 14x_1 + 14x_2 + 1) \\ &= 2a_2(5 + 7x_1 + 7x_2 + 9x_1x_2) \\ &= 2a_2(5 - 7 - 7\xi_1 - 7 - 7\xi_2 + 9 + 9\xi_1 + 9\xi_2 + 9\xi_1\xi_2) \\ &= 2a_2(2\xi_1 + 2\xi_2 + 9\xi_1\xi_2) \\ &> 0, \\ 2a_1 + a_2 &> 9(a_1 - a_0), \\ \frac{2a_1+a_2}{a_1-a_0} + 1 &> 10 \\ &> 9.\end{aligned}\]

So the greatest lower bound of
\[\frac{2a_1+a_2}{a_1-a_0} + 1\]
subject to the constraints is 9; by the way, one can see from the outset, on grounds of continuity, that it is attained. I have thus proved that for all $\gamma > 9$ we have
\[\pi(x) = \int\limits_2^x \frac{du}{\log u} + O\left(xe^{-\sqrt[\gamma]{\log x}}\right).\]

\Pg{250}Instead of a quadratic function one can start more generally with an integral rational function of degree $n$
\[f(x) = e_0 + e_1x + \cdots + e_nx^n\]
with the following properties: It is $\geq 0$ for $-1 \leq x \leq 1$, and the substitution
\[x = \cos\varphi\]
gives the function
\[\begin{aligned} g(\varphi) &= f(\cos\varphi) \\ &= a_0 + a_1\cos\varphi + a_2\cos 2\varphi + \cdots + a_n\cos n\varphi,\end{aligned}\]
whose coefficients are $\geq 0$, with
\[0 < a_0 < a_1\]
in particular.

Then for $\varepsilon > 0$, $t \gtreqless 0$, we get
\[\begin{aligned} (\zeta(1+\varepsilon))^{a_0}\,|\zeta(1+\varepsilon+ti)|^{a_1} &\cdots |\zeta(1+\varepsilon+nti)|^{a_n} \\ &= e^{\sum\limits_{p,\,m}\frac{a_0+a_1\cos(mt\log p)+\cdots+a_n\cos(nmt\log p)}{mp^{m(1+\varepsilon)}}} \\ &\geq 1, \\ |\zeta(1+\varepsilon+ti)| &\geq \frac{1}{(\zeta(1+\varepsilon))^{\frac{a_0}{a_1}}\,|\zeta(1+\varepsilon+2ti)|^{\frac{a_2}{a_1}} \cdots |\zeta(1+\varepsilon+nti)|^{\frac{a_n}{a_1}}},\end{aligned}\]
and so for $0 < \varepsilon \leq 1$, $t \geq 3$,
\[|\zeta(1+\varepsilon+ti)| > \frac{\varepsilon^{\frac{a_0}{a_1}}}{b_{10}\log^{\frac{a_2+\cdots+a_n}{a_1}} t};\]
from here everything goes through word for word as above in the case of the quadratic function, except that $a_2 + \cdots + a_n$ now takes the place of $a_2$. Thus we may put
\[\beta = \frac{2a_1+a_2+\cdots+a_n}{a_1-a_0},\]
so that for all
\[\begin{aligned} \gamma &> \frac{2a_1+a_2+\cdots+a_n}{a_1-a_0} + 1 \\ &= \frac{a_0+a_1+a_2+\cdots+a_n}{a_1-a_0} + 2 \\ &= \frac{g(0)}{a_1-a_0} + 2 \\ &= \frac{f(1)}{a_1-a_0} + 2\end{aligned}\]
\Pg{251}we have
\[\pi(x) = \int\limits_2^x \frac{du}{\log u} + O\left(x e^{-\sqrt[\gamma]{\log x}}\right).\]

The question now is what the most favorable $\beta$ is over all $n$, that is, what the greatest lower bound $U$ of
\[\frac{a_0 + a_1 + a_2 + \cdots + a_n}{a_1 - a_0}\]
is subject to the constraints
\[\begin{gathered} a_0 + a_1 \cos \varphi + \cdots + a_n \cos n\varphi \geq 0, \\ 0 < a_0 < a_1,\ a_2 \geq 0,\ \cdots,\ a_n \geq 0,\end{gathered}\]
where $n$ is not given but may take any positive integral value. I do not know the answer, but I can sharpen the result $U \leq 7$ above to $U \leq 6$ just by giving a cubic function: for
\[n = 3,\ a_0 = 5,\ a_1 = 8,\ a_2 = 4,\ a_3 = 1\]
we have
\[\begin{aligned} g(\varphi) &= 5 + 8 \cos \varphi + 4 \cos 2\varphi + \cos 3\varphi \\ &= 5 + 8 \cos \varphi + 4(2 \cos^2 \varphi - 1) + (4 \cos^3 \varphi - 3 \cos \varphi) \\ &= 1 + 5 \cos \varphi + 8 \cos^2 \varphi + 4 \cos^3 \varphi \\ &= 1 + 5x + 8x^2 + 4x^3 \\ &= (1 + x)(1 + 4x + 4x^2) \\ &= (1 + x)(1 + 2x)^2 \\ &\geq 0\end{aligned}\]
for $-1 \leq x \leq 1$, that is, for all real $\varphi$. Furthermore,
\[\begin{aligned} \frac{a_0 + a_1 + a_2 + a_3}{a_1 - a_0} &= \frac{18}{3} \\ &= 6,\end{aligned}\]
and so for all $\delta > 0$ we have
\[\pi(x) = \int\limits_2^x \frac{du}{\log u} + O\left(x e^{-\sqrt[8+\delta]{\log x}}\right).\]

By the way, we even have
\[\pi(x) = \int\limits_2^x \frac{du}{\log u} + O\left(x e^{-\sqrt[8]{\log x}}\right).\]
For this we need only prove
\[U < 6,\]
\Pg{252}that is, give an example in which
\[\frac{a_0 + a_1 + a_2 + \cdots + a_n}{a_1 - a_0} < 6.\]
The function
\[\begin{aligned}{}&\qquad (1 + \cos \varphi)^2 (1 + 2 \cos \varphi)^2 (8 + (3 - 2 \cos \varphi)^2) \\ &= (1 + \cos \varphi)^2 (1 + 2 \cos \varphi)^2 (17 - 12 \cos \varphi + 4 \cos^2 \varphi) \\ &= (1 + 3 \cos \varphi + 2 \cos^2 \varphi)^2 (17 - 12 \cos \varphi + 4 \cos^2 \varphi) \\ &= (2 + 3 \cos \varphi + \cos 2\varphi)^2 (19 - 12 \cos \varphi + 2 \cos 2\varphi) \\ &= (4 + 9 \cos^2 \varphi + \cos^2 2\varphi + 12 \cos \varphi + 4 \cos 2\varphi + 6 \cos \varphi \cos 2\varphi) \\ &\qquad\qquad \cdot (19 - 12 \cos \varphi + 2 \cos 2\varphi) \\ &= (4 + \frac{9}{2} + \frac{9}{2} \cos 2\varphi + \frac{1}{2} + \frac{1}{2} \cos 4\varphi + 12 \cos \varphi + 4 \cos 2\varphi + 3 \cos \varphi + 3 \cos 3\varphi) \\ &\qquad\qquad \cdot (19 - 12 \cos \varphi + 2 \cos 2\varphi) \\ &= (9 + 15 \cos \varphi + \frac{17}{2} \cos 2\varphi + 3 \cos 3\varphi + \frac{1}{2} \cos 4\varphi)(19 - 12 \cos \varphi + 2 \cos 2\varphi) \\ &= 171 + 285 \cos \varphi + \frac{323}{2} \cos 2\varphi + 57 \cos 3\varphi + \frac{19}{2} \cos 4\varphi - 108 \cos \varphi \\ &- 90 - 90 \cos 2\varphi - 51 \cos \varphi - 51 \cos 3\varphi - 18 \cos 2\varphi - 18 \cos 4\varphi \\ &- 3 \cos 3\varphi - 3 \cos 5\varphi + 18 \cos 2\varphi + 15 \cos \varphi + 15 \cos 3\varphi + \frac{17}{2} \\ &\qquad + \frac{17}{2} \cos 4\varphi + 3 \cos \varphi + 3 \cos 5\varphi + \frac{1}{2} \cos 2\varphi + \frac{1}{2} \cos 6\varphi \\ &= \frac{179}{2} + 144 \cos \varphi + 72 \cos 2\varphi + 18 \cos 3\varphi + \frac{1}{2} \cos 6\varphi\end{aligned}\]
does this:
\[\begin{aligned} \frac{a_0 + a_1 + a_2 + a_3 + a_4 + a_5 + a_6}{a_1 - a_0} &= \frac{324}{\frac{109}{2}} \\ &= \frac{648}{109} \\ &= 5.94 \cdots.\end{aligned}\]

It is important to establish that
\[U \geq 5.\]
This is done as follows. We always have
\[\begin{aligned} 3 - 4 \cos \varphi + \cos 2\varphi &= 2 - 4 \cos \varphi + 2 \cos^2 \varphi \\ &= 2(1 - \cos \varphi)^2 \\ &\geq 0,\end{aligned}\]
so for any $g(\varphi)$ satisfying the conditions above,
\[\begin{aligned} 0 &\leq \int\limits_{-\pi}^{\pi} g(\varphi)(3 - 4 \cos \varphi + \cos 2\varphi) d\varphi \\ &= \int\limits_{-\pi}^{\pi} (a_0 + a_1 \cos \varphi + \cdots + a_n \cos n\varphi)(3 - 4 \cos \varphi + \cos 2\varphi) d\varphi \\ &= a_0 \cdot 6\pi - a_1 \cdot 4\pi + a_2 \cdot \pi,\end{aligned}\]
\Pg{253}\[\begin{aligned} a_2 &\geq 4a_1 - 6a_0, \\ a_0 + a_1 + a_2 &\geq 5a_1 - 5a_0 \\ &= 5(a_1 - a_0), \\ \frac{a_0 + a_1 + a_2}{a_1 - a_0} &\geq 5,\end{aligned}\]
and hence a fortiori
\[\frac{a_0 + a_1 + a_2 + \cdots + a_n}{a_1 - a_0} \geq 5,\]
that is,
\[U \geq 5.\]

So the method used cannot, for example, prove
\[\pi(x) = \int\limits_2^x \frac{du}{\log u} + O\left(x e^{-\sqrt[7]{\log x}}\right),\]
which will be proved in Part Four by another route.

It is not uninteresting to observe that 5 is the exact greatest lower bound, over all functions of arbitrary degree, of
\[\frac{a_0 + a_1 + a_2}{a_1 - a_0}\]
(but not of
\[\left. \frac{a_0 + a_1 + a_2 + \cdots + a_n}{a_1 - a_0} \right);\]
for this we need only construct, given $\delta > 0$, a $g(\varphi)$ for which
\[\frac{a_0 + a_1 + a_2}{a_1 - a_0} < 5 + \delta.\]
From what we have seen, we certainly cannot find such a $g(\varphi)$ among the quadratic functions for $\delta \leq 2$; but we can reach the goal as follows. For
\[0 < r < 1\]
we have
\[\begin{aligned} \Re\left(\frac{1 + re^{\varphi i}}{1 - re^{\varphi i}}\right) &= \Re\left(\frac{(1 + r \cos \varphi + ri \sin \varphi)(1 - r \cos \varphi + ri \sin \varphi)}{(1 - r \cos \varphi - ri \sin \varphi)(1 - r \cos \varphi + ri \sin \varphi)}\right) \\ &= \frac{1 - r^2}{1 - 2r \cos \varphi + r^2} \\ &> 0,\end{aligned}\]
\Pg{254}so, since for $|z| < 1$ we have
\FA{65-4}\[\frac{1 + z}{1 - z} = 1 + 2z + 2z^2 + \cdots, \tag{4}\]
it follows that
\[1 + 2r \cos \varphi + 2r^2 \cos 2\varphi + \cdots > 0.\]
Thus, because the \Example{102}power series \FR{65-4}{(4)} converges uniformly on the circle $|z| = r$\Sic{14}, a suitable choice of the number $n$, which depends only on $r$, gives, identically in $\varphi$,
\[1 + 2r \cos \varphi + 2r^2 \cos 2\varphi + \cdots + 2r^n \cos n\varphi > 0.\]
Here
\[\frac{a_0 + a_1 + a_2}{a_1 - a_0} = \frac{1 + 2r + 2r^2}{2r - 1}.\]
This has limit 5 for $r = 1$; so $r$ can be chosen so close to 1, and $n$ then fixed, that
\[\frac{a_0 + a_1 + a_2}{a_1 - a_0} < 5 + \delta.\]

To close, I will show by somewhat more complicated estimates that
\[U > 5.224.\]
We have
\FA{65-5}\[\begin{aligned} a_0 &= \frac{1}{2\pi} \int\limits_{-\pi}^{\pi} g(\varphi) d\varphi, \\ a_1 &= \frac{1}{\pi} \int\limits_{-\pi}^{\pi} g(\varphi) \cos \varphi \, d\varphi, \\ a_1 - a_0 &= \frac{1}{2\pi} \int\limits_{-\pi}^{\pi} g(\varphi)(2 \cos \varphi - 1) d\varphi \\ &= \frac{1}{\pi} \int\limits_0^{\pi} g(\varphi)(2 \cos \varphi - 1) d\varphi.\end{aligned} \tag{5}\]
Since
\[g(\varphi) \geq 0,\]
the integrand in \FR{65-5}{(5)} is $\geq 0$ in the interval $0 \leq \varphi \leq \frac{\pi}{3}$ and $\leq 0$ elsewhere. \Pg{255}Hence
\[\begin{aligned} \pi(a_1-a_0) &\leq \int\limits_0^{\frac{\pi}{3}} g(\varphi)(2\cos\varphi-1)d\varphi \\ &= \int\limits_0^{\frac{\pi}{3}} \sum\limits_{\nu=0}^{n} a_\nu \cos\nu\varphi(2\cos\varphi-1)d\varphi \\ &= \sum\limits_{\nu=0}^{n} a_\nu \int\limits_0^{\frac{\pi}{3}} \cos\nu\varphi(2\cos\varphi-1)d\varphi \\ &= \sum\limits_{\nu=0}^{n} a_\nu d_\nu,\end{aligned}\]
where we have put
\[d_\nu = \int\limits_0^{\frac{\pi}{3}} \cos\nu\varphi(2\cos\varphi-1)d\varphi.\]
Here
\[\begin{aligned} d_0 &= \int\limits_0^{\frac{\pi}{3}} (2\cos\varphi-1)d\varphi \\ &= 2\sin\frac{\pi}{3}-\frac{\pi}{3} \\ &= \sqrt{3}-\frac{\pi}{3} \\ &= 1,7320\cdots-1,0471\cdots \\ &= 0,684\cdots, \\ d_1 &= \int\limits_0^{\frac{\pi}{3}} \cos\varphi(2\cos\varphi-1)d\varphi \\ &= \int\limits_0^{\frac{\pi}{3}} (\cos 2\varphi-\cos\varphi+1)d\varphi \\ &= \frac{\sin\frac{2\pi}{3}}{2}-\frac{\sin\frac{\pi}{3}}{1}+\frac{\pi}{3} \\ &= \frac{1}{4}\sqrt{3}-\frac{1}{2}\sqrt{3}+\frac{\pi}{3}\end{aligned}\]
\Pg{256}\[\begin{aligned}{}&= \frac{\pi}{3}-\frac{1}{4}\sqrt{3} \\ &= 1,0471\cdots-0,4330\cdots \\ &= 0,614\cdots, \\ d_2 &= \int\limits_0^{\frac{\pi}{3}} \cos 2\varphi(2\cos\varphi-1)d\varphi \\ &= \int\limits_0^{\frac{\pi}{3}} (\cos 3\varphi-\cos 2\varphi+\cos\varphi)d\varphi \\ &= \frac{\sin\frac{3\pi}{3}}{3}-\frac{\sin\frac{2\pi}{3}}{2}+\frac{\sin\frac{\pi}{3}}{1} \\ &= 0-\frac{1}{4}\sqrt{3}+\frac{1}{2}\sqrt{3} \\ &= \frac{1}{4}\sqrt{3} \\ &= 0,433\cdots.\end{aligned}\]
For all the remaining $d_\nu(\nu\geq 3)$ I claim that
\[d_\nu \leq d_2.\]
(By the way, we will even get
\[d_\nu \leq \frac{1}{2}d_2;\]
but that is of no further use.) For $\nu\geq 3$ we have
\[\begin{aligned} d_\nu &= \int\limits_0^{\frac{\pi}{3}} \cos\nu\varphi(2\cos\varphi-1)d\varphi \\ &= \int\limits_0^{\frac{\pi}{3}} (\cos(\nu+1)\varphi-\cos\nu\varphi+\cos(\nu-1)\varphi)d\varphi \\ &= \frac{\sin\frac{(\nu+1)\pi}{3}}{\nu+1}-\frac{\sin\frac{\nu\pi}{3}}{\nu}+\frac{\sin\frac{(\nu-1)\pi}{3}}{\nu-1},\end{aligned}\]
so for $\nu\equiv 0 \pmod{3}$, $\nu\geq 3$, we have
\[\begin{aligned} d_\nu &= \pm\left(\frac{\frac{1}{2}\sqrt{3}}{\nu+1}+\frac{-\frac{1}{2}\sqrt{3}}{\nu-1}\right), \\ |d_\nu| &= \frac{1}{2}\sqrt{3}\left(\frac{1}{\nu-1}-\frac{1}{\nu+1}\right) \\ &= \sqrt{3}\frac{1}{\nu^2-1} \\ &\leq \frac{\sqrt{3}}{8},\end{aligned}\]
\Pg{257}for $\nu\equiv 1 \pmod{3}$, $\nu\geq 4$,
\[\begin{aligned} d_\nu &= \pm\left(\frac{\frac{1}{2}\sqrt{3}}{\nu+1}-\frac{\frac{1}{2}\sqrt{3}}{\nu}\right), \\ |d_\nu| &= \frac{1}{2}\sqrt{3}\left(\frac{1}{\nu}-\frac{1}{\nu+1}\right) \\ &= \frac{1}{2}\sqrt{3}\frac{1}{\nu(\nu+1)} \\ &\leq \frac{\sqrt{3}}{40},\end{aligned}\]
and for $\nu\equiv 2 \pmod{3}$, $\nu\geq 5$,
\[\begin{aligned} d_\nu &= \pm\left(-\frac{\frac{1}{2}\sqrt{3}}{\nu}+\frac{\frac{1}{2}\sqrt{3}}{\nu-1}\right), \\ |d_\nu| &= \frac{1}{2}\sqrt{3}\left(\frac{1}{\nu-1}-\frac{1}{\nu}\right) \\ &= \frac{1}{2}\sqrt{3}\frac{1}{(\nu-1)\nu} \\ &\leq \frac{\sqrt{3}}{40}.\end{aligned}\]
Taking account of
\[d_2 \geq d_\nu \qquad (\nu\geq 3),\]
it follows further from
\[\pi(a_1-a_0) \leq d_0a_0+d_1a_1+d_2a_2+\cdots+d_na_n\]
that
\[\begin{aligned}{}&\pi(a_1-a_0) \leq d_0a_0+d_1a_1+d_2(a_2+\cdots+a_n) \\ &= \frac{d_0+d_1}{2}(a_0+a_1+a_2+\cdots+a_n)+\frac{d_0-d_1}{2}(a_0-a_1) \\ &\qquad -\left(\frac{d_0+d_1}{2}-d_2\right)(a_2+\cdots+a_n), \\ &\left(\pi+\frac{d_0-d_1}{2}\right)(a_1-a_0) \leq \frac{d_0+d_1}{2}(a_0+a_1+a_2+\cdots+a_n) \\ &\qquad -\left(\frac{d_0+d_1}{2}-d_2\right)(a_2+\cdots+a_n).\end{aligned}\]
Now on the one hand we have
\[\frac{d_0+d_1}{2}-d_2 > 0;\]
on the other hand we have
\[\begin{aligned} 0 &\leq g(\pi) \\ &= a_0-a_1+a_2-a_3+\cdots \\ a_1-a_0 &\leq a_2-a_3+\cdots \\ &\leq a_2+a_3+\cdots+a_n.\end{aligned}\]
\Pg{258}Hence we get further
\[\begin{aligned}{}&\left(\pi+\frac{d_0-d_1}{2}\right)(a_1-a_0) \leq \frac{d_0+d_1}{2}(a_0+\cdots+a_n)-\left(\frac{d_0+d_1}{2}-d_2\right)(a_1-a_0), \\ &\left(\pi+\frac{d_0-d_1}{2}+\frac{d_0+d_1}{2}-d_2\right)(a_1-a_0) \leq \frac{d_0+d_1}{2}(a_0+\cdots+a_n), \\ &\begin{aligned} \frac{a_0+\cdots+a_n}{a_1-a_0} &\geq \frac{\pi+d_0-d_2}{\frac{d_0+d_1}{2}} \\ &= \frac{\pi+\sqrt{3}-\frac{\pi}{3}-\frac{1}{4}\sqrt{3}}{\frac{3}{8}\sqrt{3}} \\ &= \frac{\frac{2\pi}{3}+\frac{3}{4}\sqrt{3}}{\frac{3}{8}\sqrt{3}} \\ &= 2+\frac{16}{9}\frac{\pi}{\sqrt{3}} \\ &= 5,2245\cdots. \end{aligned}.\end{aligned}\]
Therefore
\[U > 5,224.\]

\Sect{66}{§~66.\SourceMark{66}}{Proof of the prime number theorem without crossing the line $\sigma=1$.}{§ 66. Proof of the prime number theorem without crossing the line σ=1.}

For the proof of the prime number theorem, as I will now show, all that really matters is that
\[\frac{\zeta'(s)}{\zeta(s)}\]
be regular on the line $\sigma=1$ and, for large $t$, be
\[O(t^{\varkappa})\]
there and to the right of it (that is, uniformly for $\sigma\geq 1$), where $\varkappa$ is a constant. How far to the left of $\sigma=1$ such an estimate holds is immaterial, and so is the fact that it is even
\[O(\log^{A}t).\]
All this is expressed in the following general

\textbf{Theorem:} {\itshape Let the Dirichlet series with real coefficients
\FA{66-1}\[\sum\limits_{n=1}^{\infty}\frac{b_n}{n^s} \tag{1}\]
\Pg{259}converge for $\sigma > 1$. Let
\[\liminf\limits_{n=\infty} b_n\]
be finite, that is, let
\[b_n \geq -g\]
hold for all $n$. Let the function $f(s)$ defined by \FR{66-1}{(1)} for $\sigma > 1$ be regular for $\sigma = 1$ and satisfy, for $\sigma \geq 1$, the relation
\[f(s) = O(t^{\varkappa}).\]
Then
\[\lim\limits_{x=\infty} \frac{\sum\limits_{n=1}^{x} b_n}{x} = 0.\]
\par}

This is an important supplement to the second theorem in \Go{\Here-s-31}{§~31}, which gives only that
\[\liminf\limits_{x=\infty} \frac{\sum\limits_{n=1}^{x} b_n}{x} \leq 0\]
and
\[\limsup\limits_{x=\infty} \frac{\sum\limits_{n=1}^{x} b_n}{x} \geq 0.\]

The theorem just stated contains the prime number theorem as a very special case; for with
\[b_n = \Lambda(n) - 1\]
we always have
\[b_n \geq -1,\]
and for $\sigma \geq 1$ the function
\[f(s) = -\frac{\zeta'(s)}{\zeta(s)} - \zeta(s)\]
is regular and, by the \Go{\Here-s-65}{preceding section}, satisfies
\[f(s) = O(\log^7 t)\]
(far more precision than is needed). Thus the theorem gives
\[\lim\limits_{x=\infty} \frac{\psi(x) - x}{x} = 0,\]
and with it the prime number theorem.

To make the heart of the proof of the theorem quite clear, let me first give five lemmas of a more general kind.

\AtKey{\Here-th-722}\Pg{260}\textbf{Lemma 1:} {\itshape Let the real function $F(x)$ be defined for all $x > 0$, continuous, and $\geq 0$. Let $F(x)$ be differentiable for all nonintegral $x > 0$; for all $x > 0$ (including integral values), let the right-hand derivative $F'_+(x)$ exist and be $\geq 0$. Suppose that $xF'_+(x)$ never decreases as $x$ increases. Finally, suppose
\[\lim\limits_{x=\infty} \frac{F(x)}{x} = 1.\]
Then
\[\lim\limits_{x=\infty} F'_+(x)\]
exists, and
\[\lim\limits_{x=\infty} F'_+(x) = 1.\]
\par}

\textbf{Proof:} Let $\delta > 0$ be given. Then
\[\lim\limits_{x=\infty} \frac{F(x + \delta x)}{x + \delta x} = 1,\]
hence
\[\begin{aligned} \lim\limits_{x=\infty} \frac{F(x + \delta x)}{x} &= 1 + \delta, \\ \lim\limits_{x=\infty} \frac{F(x + \delta x) - F(x)}{x} &= 1 + \delta - 1 \\ &= \delta, \\ \lim\limits_{x=\infty} \frac{F(x + \delta x) - F(x)}{\delta x} &= 1,\end{aligned}\]
so for $x \geq \xi = \xi(\delta)$ we have
\FA{66-2}\[\frac{1}{1 + \delta} < \frac{F(x + \delta x) - F(x)}{\delta x} < 1 + \delta. \tag{2}\]
Let $y_1, \cdots, y_n$ be the integers on the segment $x < y < x + \delta x$, listed in increasing order. Then by the mean value theorem
\[\begin{aligned} F(x + \delta x) - F(y_n) &= (x + \delta x - y_n) F'(\eta_n), \\ F(y_n) - F(y_{n-1}) &= (y_n - y_{n-1}) F'(\eta_{n-1}), \\ \dots &\dots \\ F(y_2) - F(y_1) &= (y_2 - y_1) F'(\eta_1), \\ F(y_1) - F(x) &= (y_1 - x) F'(\eta_0),\end{aligned}\]
where each of $\eta_0, \eta_1, \cdots, \eta_n$ denotes a point inside the corresponding subsegment. Since we assume that $xF'_+(x)$ never decreases, for each of the $\eta_\nu (\nu = 0, \cdots, n)$ \Pg{261}that occur we have
\[\begin{gathered} xF'_+(x) \leq \eta_\nu F'_+(\eta_\nu) \leq (x + \delta x) F'_+(x + \delta x), \\ xF'_+(x) \leq \eta_\nu F'(\eta_\nu) \leq (x + \delta x) F'_+(x + \delta x), \\ \frac{x}{\eta_\nu} F'_+(x) \leq F'(\eta_\nu) \leq \frac{x + \delta x}{\eta_\nu} F'_+(x + \delta x), \\ \frac{1}{1 + \delta} F'_+(x) \leq F'(\eta_\nu) \leq (1 + \delta) F'_+(x + \delta x).\end{gathered}\]
Thus, putting
\[y_0 = x, \quad y_{n+1} = x + \delta x,\]
we have for $\nu = 0, 1, \cdots, n$
\[(y_{\nu+1} - y_\nu) \frac{1}{1 + \delta} F'_+(x) \leq F(y_{\nu+1}) - F(y_\nu) \leq (y_{\nu+1} - y_\nu)(1 + \delta) F'_+(x + \delta x);\]
hence, summing over all these $\nu$, we get
\[\begin{gathered} \delta x \frac{1}{1 + \delta} F'_+(x) \leq F(x + \delta x) - F(x) \leq \delta x (1 + \delta) F'_+(x + \delta x), \\ \frac{1}{1 + \delta} F'_+(x) \leq \frac{F(x + \delta x) - F(x)}{\delta x} \leq (1 + \delta) F'_+(x + \delta x).\end{gathered}\]
So by \FR{66-2}{(2)}, for $x \geq \xi = \xi(\delta)$, we have
\[\frac{1}{1 + \delta} F'_+(x) < 1 + \delta\]
and
\[\frac{1}{1 + \delta} < (1 + \delta) F'_+(x + \delta x),\]
that is,
\FA{66-3}\[F'_+(x) < (1 + \delta)^2 \tag{3}\]
and
\FA{66-4}\[\frac{1}{(1 + \delta)^2} < F'_+(x + \delta x). \tag{4}\]

\FR{66-3}{(3)} means
\[\begin{gathered} \limsup\limits_{x=\infty} F'_+(x) \leq (1 + \delta)^2, \\ \limsup\limits_{x=\infty} F'_+(x) \leq 1;\end{gathered}\]
\FR{66-4}{(4)} says
\[\begin{aligned} \liminf\limits_{x=\infty} F'_+(x + \delta x) &\geq \frac{1}{(1 + \delta)^2}, \\ \liminf\limits_{x=\infty} F'_+(x) &\geq \frac{1}{(1 + \delta)^2}, \\ \liminf\limits_{x=\infty} F'_+(x) &\geq 1.\end{aligned}\]
Hence
\[\lim\limits_{x=\infty} F'_+(x) = 1.\]

\AtKey{\Here-th-725}\Pg{262}\textbf{Lemma 2:} {\itshape Let
\[e_n \geq 0 \qquad (n = 1, 2, 3, \cdots)\]
and let $\lambda$ be an integer $\geq 0$. Suppose that
\FA{66-5}\[\lim\limits_{x=\infty} \frac{1}{x} \frac{1}{(\lambda + 1)!} \sum\limits_{n=1}^{x} e_n \log^{\lambda+1}\left(\frac{x}{n}\right) = 1. \tag{5}\]
Then
\[\lim\limits_{x=\infty} \frac{1}{x} \frac{1}{\lambda!} \sum\limits_{n=1}^{x} e_n \log^{\lambda}\left(\frac{x}{n}\right)\]
exists, and
\[\lim\limits_{x=\infty} \frac{1}{x} \frac{1}{\lambda!} \sum\limits_{n=1}^{x} e_n \log^{\lambda}\left(\frac{x}{n}\right) = 1.\]
\par}

Here, when $\lambda = 0$, the value of $\log^{\lambda}\left(\frac{x}{n}\right)$ is understood to be 1, even for $n = x$.

By applying this theorem repeatedly we get the following: If \FR{66-5}{(5)} holds for some integer $\lambda \geq 0$, then
\[\lim\limits_{x=\infty} \frac{1}{x} \sum\limits_{n=1}^{x} e_n = 1,\]
that is,
\[\sum\limits_{n=1}^{x} e_n \sim x.\]

\textbf{Proof:} For brevity let us put, for all $x > 0$,
\[\frac{1}{(\lambda + 1)!} \sum\limits_{n=1}^{x} e_n \log^{\lambda+1}\left(\frac{x}{n}\right) = F(x).\]
For nonintegral $x$, $F(x)$ is obviously differentiable, and
\[\begin{aligned} F'(x) &= \frac{1}{(\lambda + 1)!} \sum\limits_{n=1}^{x} e_n \frac{d}{dx} \log^{\lambda+1}\left(\frac{x}{n}\right) \\ &= \frac{1}{x} \frac{1}{\lambda!} \sum\limits_{n=1}^{x} e_n \log^{\lambda}\left(\frac{x}{n}\right).\end{aligned}\]
If $x$ is integral, then for $0 < h < 1$ we have
\[F(x + h) - F(x) = \frac{1}{(\lambda + 1)!} \sum\limits_{n=1}^{x} e_n \left(\log^{\lambda+1}\left(\frac{x + h}{n}\right) - \log^{\lambda+1}\left(\frac{x}{n}\right)\right);\]
\Pg{263}hence for integral $x$ too we have
\[\begin{aligned} F'_{+}(x) &= \frac{1}{(\lambda+1)!} \sum\limits_{n=1}^{x} e_n \frac{d}{dx} \log^{\lambda+1}\left(\frac{x}{n}\right) \\ &= \frac{1}{x} \frac{1}{\lambda!} \sum\limits_{n=1}^{x} e_n \log^{\lambda}\left(\frac{x}{n}\right).\end{aligned}\]
By the way, if $x$ is integral, then for $0 > h > -1$ we have
\[F(x+h) - F(x) = \frac{1}{(\lambda+1)!} \sum\limits_{n=1}^{x-1} e_n \left(\log^{\lambda+1}\left(\frac{x+h}{n}\right) - \log^{\lambda+1}\left(\frac{x}{n}\right)\right),\]
so the left-hand derivative
\[\begin{aligned} F'_{-}(x) &= \frac{1}{(\lambda+1)!} \sum\limits_{n=1}^{x-1} e_n \frac{d}{dx} \log^{\lambda+1}\left(\frac{x}{n}\right) \\ &= \frac{1}{x} \frac{1}{\lambda!} \sum\limits_{n=1}^{x-1} e_n \log^{\lambda}\left(\frac{x}{n}\right)\end{aligned}\]
also exists. In any case, I note that $F(x)$ is continuous everywhere. Obviously $F(x)$ also satisfies all the other hypotheses of Lemma \Go{\Here-th-722}{1}. Indeed, for all $x > 0$ we have
\[F(x) \geq 0\]
and
\[F'_{+}(x) \geq 0;\]
moreover,
\[x F'_{+}(x) = \frac{1}{\lambda!} \sum\limits_{n=1}^{x} e_n \log^{\lambda}\left(\frac{x}{n}\right)\]
never decreases as $x$ increases, since, as $x$ increases, the term corresponding to each fixed $n$ does not decrease and no $n$ drops out, though more may be added; finally, by hypothesis
\[\lim_{x=\infty} \frac{F(x)}{x} = 1.\]
Thus Lemma \Go{\Here-th-722}{1} gives
\[\lim_{x=\infty} F'_{+}(x) = 1,\]
which is just our assertion.

\AtKey{\Here-th-729}\Pg{264}\textbf{Lemma 3:} {\itshape Let $b_1, b_2, \cdots$ be a sequence of real numbers with a finite greatest lower bound, that is,
\[b_n \geq -g \qquad (n = 1, 2, 3, \cdots),\]
where $g$ is a constant; let $\lambda$ be an integer $\geq 0$. Suppose further that
\FA{66-6}\[\lim_{x=\infty} \frac{1}{x} \sum\limits_{n=1}^{x} b_n \log^{\lambda+1}\left(\frac{x}{n}\right) = 0. \tag{6}\]
Then
\[\lim_{x=\infty} \frac{1}{x} \sum\limits_{n=1}^{x} b_n\]
exists, and
\[\lim_{x=\infty} \frac{1}{x} \sum\limits_{n=1}^{x} b_n = 0.\]
\par}

\textbf{Proof:} In the proof we may take $g$ to be positive. We have
\FA{66-7}\[\begin{aligned} \sum\limits_{n=1}^{x} \log^{\lambda+1}\left(\frac{x}{n}\right) &= O(\log^{\lambda+1} x) + \int\limits_{1}^{x} \log^{\lambda+1}\left(\frac{x}{u}\right) du \\ &= O(\log^{\lambda+1} x) - x \int\limits_{x}^{1} \log^{\lambda+1} v \frac{dv}{v^2} \\ &= O(\log^{\lambda+1} x) + x \int\limits_{1}^{x} \log^{\lambda+1} v \frac{dv}{v^2} \\ &\sim x \int\limits_{1}^{\infty} \log^{\lambda+1} v \frac{dv}{v^2} \\ &= x \int\limits_{0}^{\infty} e^{-w} w^{\lambda+1} dw \\ &= x \Gamma(\lambda+2) \\ &= x(\lambda+1)!.\end{aligned} \tag{7}\]
From \FR{66-6}{(6)} and \FR{66-7}{(7)}, if we put
\[\frac{b_n}{g} + 1 = e_n,\]
where we always have
\[e_n \geq 0,\]
it \Pg{265}follows that
\[\begin{aligned} \lim_{x=\infty} \frac{1}{x} \sum\limits_{n=1}^{x} e_n \log^{\lambda+1}\left(\frac{x}{n}\right) &= \frac{0}{g} + 1 \cdot (\lambda+1)! \\ &= (\lambda+1)!, \\ \lim_{x=\infty} \frac{1}{x} \frac{1}{(\lambda+1)!} \sum\limits_{n=1}^{x} e_n \log^{\lambda+1}\left(\frac{x}{n}\right) &= 1.\end{aligned}\]
So by Lemma \Go{\Here-th-725}{2},
\[\begin{aligned} \lim_{x=\infty} \frac{1}{x} \sum\limits_{n=1}^{x} e_n &= 1, \\ \lim_{x=\infty} \frac{1}{x} \left(\frac{1}{g} \sum\limits_{n=1}^{x} b_n + [x]\right) &= 1, \\ \lim_{x=\infty} \frac{1}{x} \sum\limits_{n=1}^{x} b_n &= 0.\end{aligned}\]

\AtKey{\Here-th-731}\textbf{Lemma 4:} {\itshape Let $f(s)$ be an analytic function that is regular for all finite $s$ with real part 1 and is such that the straight-line integral
\[\int\limits_{1-\infty i}^{1+\infty i} f(s) ds\]
converges absolutely. Then for positive $x$,
\[\lim_{x=\infty} \frac{1}{x} \int\limits_{1-\infty i}^{1+\infty i} x^s f(s) ds = 0.\]
\par}

\textbf{Proof:} Since the integral
\[\int\limits_{1-\infty i}^{1+\infty i} x^{s-1} f(s) ds = \int\limits_{-\infty}^{\infty} x^{ti} f(1+ti) i dt\]
converges, by
\[|x^{ti} f(1+ti) i| = |f(1+ti)|,\]
uniformly for all $x > 0$, it suffices to show, for fixed $T > 0$, that
\[\lim_{x=\infty} \int\limits_{1-Ti}^{1+Ti} x^{s-1} f(s) ds = 0.\]
Let $\delta > 0$ be given. Apply Cauchy's integral theorem to the rectangle with \Example{32}vertices $\Theta \pm Ti$, $1 \pm Ti$, where \Pg{266}$\Theta = \Theta(\delta) < 1$ is chosen so close to 1 that for $\Theta \leq \sigma \leq 1$, $-T \leq t \leq T$, the function $f(s)$ is regular and
\[\begin{gathered} \int\limits_{\Theta}^{1} |f(\sigma+Ti)| d\sigma < \delta, \\ \int\limits_{\Theta}^{1} |f(\sigma-Ti)| d\sigma < \delta.\end{gathered}\]
Then for all $x \geq 1$ we get
\[\begin{aligned} \int\limits_{1-Ti}^{1+Ti} x^{s-1} f(s) ds &= \int\limits_{1-Ti}^{\Theta-Ti} x^{s-1} f(s) ds + \int\limits_{\Theta-Ti}^{\Theta+Ti} x^{s-1} f(s) ds + \int\limits_{\Theta+Ti}^{1+Ti} x^{s-1} f(s) ds, \\ \left| \int\limits_{1-Ti}^{1+Ti} x^{s-1} f(s) ds \right| &\leq \int\limits_{\Theta}^{1} x^{1-1} |f(\sigma-Ti)| d\sigma + \int\limits_{-T}^{T} x^{\Theta-1} |f(\Theta+ti)| dt + \int\limits_{\Theta}^{1} x^{1-1} |f(\sigma+Ti)| d\sigma \\ &< 2\delta + x^{\Theta-1} \int\limits_{-T}^{T} |f(\Theta+ti)| dt,\end{aligned}\]
so for all $x \geq \xi = \xi(\delta)$ we have
\[\left| \int\limits_{1-Ti}^{1+Ti} x^{s-1} f(s) ds \right| < 3\delta,\]
and this proves the theorem.

\AtKey{\Here-th-733}\textbf{Lemma 5:} {\itshape Let $\nu$ be an integer $\geq 2$, and let $y > 0$. Then, with integration along the vertical line $s = 2 + ti$, we have
\[\int\limits_{2-\infty i}^{2+\infty i} \frac{y^s}{s^{\nu}} ds \left\{ \begin{array}{lll} = 0 & \text{for} & 0 < y \leq 1, \\ = \frac{2\pi i}{(\nu-1)!} \log^{\nu-1} y & \text{for} & y \geq 1. \end{array} \right..\]
\par}

For $\nu = 2$ we already had this in \Go{\Here-s-49}{§~49}.

\textbf{Proof:} The convergence of the integral is clear from the outset, since
\[\left| \frac{y^s}{s^{\nu}} \right| = \frac{y^2}{(4+t^2)^{\frac{\nu}{2}}}.\]

1. If $0 < y \leq 1$, apply Cauchy's theorem to the rectangle with vertices $2 \pm Ti$, $2 + T \pm Ti$, with $T > 0$. Since
\[\frac{y^s}{s^{\nu}}\]
\Pg{267}is regular in it, we get, along straight paths,
\[\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s^\nu}ds=\int\limits_{2-Ti}^{2+T-Ti}\frac{y^s}{s^\nu}ds+\int\limits_{2+T-Ti}^{2+T+Ti}\frac{y^s}{s^\nu}ds+\int\limits_{2+T+Ti}^{2+Ti}\frac{y^s}{s^\nu}ds,\]
so
\[\begin{aligned}\left|\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s^\nu}ds\right|&\leq T\cdot\frac{1}{T^\nu}+2T\cdot\frac{1}{T^\nu}+T\cdot\frac{1}{T^\nu}\\&=\frac{4}{T^{\nu-1}},\\\int\limits_{2-\infty i}^{2+\infty i}\frac{y^s}{s^\nu}ds&=\lim_{T=\infty}\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s^\nu}ds\\&=0.\end{aligned}\]

2. If $y\geq 1$, apply Cauchy's theorem to the rectangle with vertices $2\pm Ti$, $-T\pm Ti$, with $T>2$. Since in this rectangle the integrand has a pole of order $\nu$ at $s=0$ with residue $\frac{1}{(\nu-1)!}\log^{\nu-1}y$, we get
\[\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s^\nu}ds-\frac{2\pi i}{(\nu-1)!}\log^{\nu-1}y=\int\limits_{2-Ti}^{-T-Ti}\frac{y^s}{s^\nu}ds+\int\limits_{-T-Ti}^{-T+Ti}\frac{y^s}{s^\nu}ds+\int\limits_{-T+Ti}^{2+Ti}\frac{y^s}{s^\nu}ds,\]
and so
\[\begin{aligned}\left|\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s^\nu}ds-\frac{2\pi i}{(\nu-1)!}\log^{\nu-1}y\right|&\leq(2+T)\frac{y^2}{T^\nu}+2T\frac{y^2}{T^\nu}+(2+T)\frac{y^2}{T^\nu}\\&<6T\frac{y^2}{T^\nu}\\&=\frac{6y^2}{T^{\nu-1}},\\\int\limits_{2-\infty i}^{2+\infty i}\frac{y^s}{s^\nu}ds&=\lim_{T=\infty}\int\limits_{2-Ti}^{2+Ti}\frac{y^s}{s^\nu}ds\\&=\frac{2\pi i}{(\nu-1)!}\log^{\nu-1}y.\end{aligned}\]

\textbf{Proof of the theorem at the beginning of this section:} By hypothesis
\FA{66-1b}\[\sum\limits_{n=1}^{\infty}\frac{b_n}{n^s}\tag{1}\]
\Pg{268}converges for $\sigma>1$, and
\[b_n\geq-g.\]
So
\FA{66-8}\[\sum\limits_{n=1}^{\infty}\frac{b_n+g}{n^s}\tag{8}\]
converges for $\sigma>1$; since all its coefficients are $\geq 0$, \FR{66-8}{(8)}, and hence \FR{66-1b}{(1)} as well, converges absolutely for $\sigma>1$, in particular for $\sigma=2$. Choose $\nu$ to be integral, $\geq 2$, and $>\varkappa+1$. The integral
\[\int\limits_{-\infty}^{\infty}\left|\frac{x^{2+ti}}{(2+ti)^\nu}\right|\sum\limits_{n=1}^{\infty}\left|\frac{b_n}{n^{2+ti}}\right|dt\]
converges because
\[\left|\frac{x^{2+ti}}{(2+ti)^\nu}\right|\sum\limits_{n=1}^{\infty}\left|\frac{b_n}{n^{2+ti}}\right|=\frac{x^2}{(4+t^2)^{\frac{\nu}{2}}}\sum\limits_{n=1}^{\infty}\frac{|b_n|}{n^2};\]
therefore the integral
\[\int\limits_{2-\infty i}^{2+\infty i}\frac{x^s}{s^\nu}f(s)ds=\int\limits_{2-\infty i}^{2+\infty i}\frac{x^s}{s^\nu}\sum\limits_{n=1}^{\infty}\frac{b_n}{n^s}ds\]
converges, and we can continue with
\[=\sum\limits_{n=1}^{\infty}b_n\int\limits_{2-\infty i}^{2+\infty i}\frac{\left(\frac{x}{n}\right)^s}{s^\nu}ds\]
and then, by Lemma \Go{\Here-th-733}{5},
\FA{66-9}\[\begin{aligned}{}&=\sum\limits_{n=1}^{x}b_n\frac{2\pi i}{(\nu-1)!}\log^{\nu-1}\left(\frac{x}{n}\right)\\&=\frac{2\pi i}{(\nu-1)!}\sum\limits_{n=1}^{x}b_n\log^{\nu-1}\left(\frac{x}{n}\right).\end{aligned}\tag{9}\]

On the other hand, the integral
\[\int\limits_{1-\infty i}^{1+\infty i}\frac{x^s}{s^\nu}f(s)ds\]
is absolutely convergent because
\[|x^s|=x\]
\Pg{269}and
\[\begin{aligned}\frac{f(s)}{s^\nu}&=O\left(\frac{t^\varkappa}{t^\nu}\right)\\&=O\left(\frac{1}{t^{\nu-\varkappa}}\right),\end{aligned}\]
given that $\nu>\varkappa+1$. We also have
\FA{66-10}\[\int\limits_{1-\infty i}^{1+\infty i}\frac{x^s}{s^\nu}f(s)ds=\int\limits_{2-\infty i}^{2+\infty i}\frac{x^s}{s^\nu}f(s)ds;\tag{10}\]
for if we first apply Cauchy's theorem to the rectangle with vertices $1\pm Ti$, $2\pm Ti$, then on the horizontal segments (of length $=1$) the integrand has limit $0$ uniformly for $T=\infty$. Thus by \FR{66-9}{(9)} and \FR{66-10}{(10)}
\[\frac{2\pi i}{(\nu-1)!}\sum\limits_{n=1}^{x}b_n\log^{\nu-1}\left(\frac{x}{n}\right)=\int\limits_{1-\infty i}^{1+\infty i}x^s\frac{f(s)}{s^\nu}ds.\]
So Lemma \Go{\Here-th-731}{4} applies if we write
\[\frac{f(s)}{s^\nu}\]
in place of $f(s)$, and gives
\[\lim_{x=\infty}\frac{1}{x}\int\limits_{1-\infty i}^{1+\infty i}x^s\frac{f(s)}{s^\nu}ds=0,\]
hence
\[\lim_{x=\infty}\frac{1}{x}\sum\limits_{n=1}^{x}b_n\log^{\nu-1}\left(\frac{x}{n}\right)=0.\]

From this it follows by Lemma \Go{\Here-th-729}{3} that
\[\lim_{x=\infty}\frac{1}{x}\sum\limits_{n=1}^{x}b_n=0,\]
which was to be proved.

\OpenPart{part-4}{\Pg{270}Part Four.}{Theory of the zeta function with applications to the prime number problem.}{Part Four. Theory of the zeta function with applications to the prime number problem}

\setcounter{footnote}{0}\PaperStart{16}{15. The possibility of continuation of the zeta function throughout the plane and the functional equation.}
\PartTitle{Chapter Fifteen.}{The \Example{41}possibility of continuation of the zeta function throughout the plane and the functional equation.}

\Sect{67}{§~67.\SourceMark{67}}{Proof of the possibility of continuation by successive integration by parts.}{§ 67. Proof of the possibility of continuation by successive integration by parts.}

In \Go{\Here-s-43}{§~43} we used the identity, valid at first for $\sigma>1$ but then, by studying the right-hand side, also for $\sigma>0$,
\[\zeta(s)-1-\frac{1}{s-1}=-s\sum\limits_{n=1}^{\infty}\int\limits_0^1\frac{u\,du}{(n+u)^{s+1}},\]
that is,
\FA{67-1}\[(s-1)(\zeta(s)-1)-1=-(s-1)s\sum\limits_{n=1}^{\infty}\int\limits_0^1\frac{u\,du}{(n+u)^{s+1}},\tag{1}\]
to prove that $(s-1)\zeta(s)$ is regular for $\sigma>0$. Now we have further
\[\begin{aligned}\int\frac{u\,du}{(n+u)^{s+1}}&=\frac{u^2}{2(n+u)^{s+1}}+\frac{s+1}{2}\int\frac{u^2du}{(n+u)^{s+2}},\\\int\limits_0^1\frac{u\,du}{(n+u)^{s+1}}&=\frac{1}{2(n+1)^{s+1}}+\frac{s+1}{2}\int\limits_0^1\frac{u^2du}{(n+u)^{s+2}},\end{aligned}\]
so for $\sigma>0$, since the sum on the left and the sum of the first term on the right over $n=1,2,\cdots$ converge, we have
\FA{67-2}\[\sum\limits_{n=1}^{\infty}\int\limits_0^1\frac{u\,du}{(n+u)^{s+1}}=\frac{1}{2}\sum\limits_{n=1}^{\infty}\frac{1}{(n+1)^{s+1}}+\frac{s+1}{2}\sum\limits_{n=1}^{\infty}\int\limits_0^1\frac{u^2du}{(n+u)^{s+2}}.\tag{2}\]
\Pg{271}Now the second sum on the right-hand side of \FR{67-2}{(2)} converges for $\sigma > -1$, and does so uniformly for $\sigma > -1 + \delta\,(\delta > 0)$, since
\[\left|\int\limits_0^1 \frac{u^2\,du}{(n+u)^{s+2}}\right| \leq \frac{1}{n^{\sigma+2}};\]
so the second term represents a function regular for $\sigma > -1$, and its product with $-(s-1)s$ does too. The first term on the right in \FR{67-2}{(2)} is
\[\frac{1}{2}(\zeta(s+1)-1),\]
and so by what we already know it is regular for $\sigma > -1$ except for the pole of the first order at $s = 0$. Its product with $-(s-1)s$ is therefore regular for $\sigma > -1$. Thus from \FR{67-1}{(1)} and \FR{67-2}{(2)} we get
\FA{67-3}\[(s-1)(\zeta(s)-1)-1 = -\frac{(s-1)s}{2}(\zeta(s+1)-1) - \frac{(s-1)s(s+1)}{2}\sum\limits_{n=1}^{\infty}\int\limits_0^1 \frac{u^2\,du}{(n+u)^{s+2}}, \tag{3}\]
where the right-hand side is regular for $\sigma > -1$. This continues $\zeta(s)$ as far as $\sigma = -1$ and proves that
\[(s-1)\zeta(s),\]
and hence also
\[\zeta(s) - \frac{1}{s-1},\]
is regular for $\sigma > -1$.

Further,
\[\begin{aligned} \int \frac{u^2\,du}{(n+u)^{s+2}} &= \frac{u^3}{3(n+u)^{s+2}} + \frac{s+2}{3}\int \frac{u^3\,du}{(n+u)^{s+3}}, \\ \int\limits_0^1 \frac{u^2\,du}{(n+u)^{s+2}} &= \frac{1}{3(n+1)^{s+2}} + \frac{s+2}{3}\int\limits_0^1 \frac{u^3\,du}{(n+u)^{s+3}},\end{aligned}\]
so for the sum that occurs in \FR{67-3}{(3)} we have, at first for $\sigma > -1$,
\[\sum\limits_{n=1}^{\infty}\int\limits_0^1 \frac{u^2\,du}{(n+u)^{s+2}} = \frac{1}{3}(\zeta(s+2)-1) + \frac{s+2}{3}\sum\limits_{n=1}^{\infty}\int\limits_0^1 \frac{u^3\,du}{(n+u)^{s+3}}.\]
By
\[\left|\int\limits_0^1 \frac{u^3\,du}{(n+u)^{s+3}}\right| \leq \frac{1}{n^{\sigma+3}},\]
the sum on the right represents a function regular for $\sigma > -2$, and so does the product
\[-\frac{(s-1)s(s+1)}{2}\,\frac{1}{3}(\zeta(s+2)-1)\]
\Pg{272}(since the critical point $-1$ does no harm), as does the first term on the right-hand side of \FR{67-3}{(3)},
\[-\frac{(s-1)s}{2}(\zeta(s+1)-1),\]
by what we have already proved. Thus for $\sigma > -2$, $(s-1)\zeta(s)$ exists, and we have the formula
\[\begin{aligned} (s-1)(\zeta(s)-1)-1 = &-\frac{(s-1)s}{2!}(\zeta(s+1)-1) - \frac{(s-1)s(s+1)}{3!}(\zeta(s+2)-1) \\ &-\frac{(s-1)s(s+1)(s+2)}{3!}\sum\limits_{n=1}^{\infty}\int\limits_0^1 \frac{u^3\,du}{(n+u)^{s+3}}.\end{aligned}\]

By repeating this procedure we get, at first in the half-plane $\sigma > 1$, for every $q = 1, 2, \cdots$, the identity
\FA{67-4}\[\left\{\begin{aligned}{}&(s-1)(\zeta(s)-1)-1 = -\frac{(s-1)s}{2!}(\zeta(s+1)-1) - \frac{(s-1)s(s+1)}{3!}(\zeta(s+2)-1) \\ &-\frac{(s-1)s(s+1)(s+2)}{4!}(\zeta(s+3)-1) - \cdots - \frac{(s-1)s\cdots(s+q)}{(q+2)!}(\zeta(s+q+1)-1) \\ &-\frac{(s-1)s\cdots(s+q+1)}{(q+2)!}\sum\limits_{n=1}^{\infty}\int\limits_0^1 \frac{u^{q+2}\,du}{(n+u)^{s+q+2}}. \end{aligned}\right.. \tag{4}\]
Now if we have already proved that $(s-1)\zeta(s)$ is regular for $\sigma > -q$, then in \FR{67-4}{(4)}, for $\sigma > -q-1$, all the terms on the right-hand side represent regular functions. For on the right $\zeta$ occurs only with arguments whose abscissa for $\sigma > -q-1$ is greater than $-q$; each $\zeta$ has its argument minus 1 as a factor, and in addition the last term in \FR{67-4}{(4)}, by
\[\left|\int\limits_0^1 \frac{u^{q+2}\,du}{(n+u)^{s+q+2}}\right| \leq \frac{1}{n^{\sigma+q+2}},\]
represents a function regular for $\sigma > -q-1$. Thus $(s-1)\zeta(s)$ is regular for $\sigma > -q-1$.

This proves by mathematical induction that $(s-1)\zeta(s)$ is an entire transcendental function.

Thus
\[\zeta(s) - \frac{1}{s-1}\]
is an entire transcendental function as well.

\Sect{68}{\Pg{273}§~68.\SourceMark{68}}{Another presentation of the above proof of the possibility of continuation.}{§ 68. Another presentation of the above proof of the possibility of continuation.}

The route taken in the \Go{\Here-s-67}{preceding section} is the most natural one that leads to the continuation of $\zeta(s)$ throughout the plane; I followed it step by step. The proof can also be presented by developing just a single formula and drawing successive conclusions from it.

By the binomial theorem, for $n \geq 2$ and all complex $s$, we have
\[\begin{aligned} \frac{1}{(n-1)^{s-1}} - \frac{1}{n^{s-1}} &= \frac{1}{n^{s-1}}\left\{\left(1-\frac{1}{n}\right)^{-(s-1)} - 1\right\} \\ &= \frac{1}{n^{s-1}}\left(\frac{s-1}{n} + \frac{(s-1)s}{2!}\,\frac{1}{n^2} + \frac{(s-1)s(s+1)}{3!}\,\frac{1}{n^3} + \cdots\right) \\ &= \frac{s-1}{1!}\,\frac{1}{n^s} + \frac{(s-1)s}{2!}\,\frac{1}{n^{s+1}} + \frac{(s-1)s(s+1)}{3!}\,\frac{1}{n^{s+2}} + \cdots.\end{aligned}\]
For $\sigma > 1$ the sum of the left-hand side
\[\frac{1}{(n-1)^{s-1}} - \frac{1}{n^{s-1}}\]
over $n = 2, 3, \cdots$ is convergent and $= 1$, so
\FA{68-1}\[\begin{aligned} 1 &= \sum\limits_{n=2}^{\infty}\left(\frac{s-1}{1!}\,\frac{1}{n^s} + \frac{(s-1)s}{2!}\,\frac{1}{n^{s+1}} + \frac{(s-1)s(s+1)}{3!}\,\frac{1}{n^{s+2}} + \cdots\right) \\ &= \sum\limits_{n=2}^{\infty}\sum\limits_{q=0}^{\infty}\frac{(s-1)s\cdots(s+q-1)}{(q+1)!}\,\frac{1}{n^{s+q}}.\end{aligned} \tag{1}\]

I claim that if we take the right-hand side of \FR{68-1}{(1)} as a double series
\[\sum\limits_{n,q},\]
it converges absolutely for $\sigma > 1$, so that in particular it follows from \FR{68-1}{(1)} that
\FA{68-2}\[\begin{aligned} 1 &= \sum\limits_{q=0}^{\infty}\frac{(s-1)s\cdots(s+q-1)}{(q+1)!}\sum\limits_{n=2}^{\infty}\frac{1}{n^{s+q}} \\ &= \sum\limits_{q=0}^{\infty}\frac{(s-1)s\cdots(s+q-1)}{(q+1)!}(\zeta(s+q)-1).\end{aligned} \tag{2}\]
\Pg{274}For this it is enough to prove the convergence of
\[\sum\limits_{q=0}^{\infty}\frac{|(s-1)s\cdots(s+q-1)|}{(q+1)!}\sum\limits_{n=2}^{\infty}\frac{1}{n^{\sigma+q}},\]
and this follows from
\[\begin{aligned} \frac{|(s-1)s\cdots(s+q-1)|}{(q+1)!} &\leq |s-1|\,\frac{|s|(|s|+1)\cdots(|s|+q-1)}{q!} \\ &= |s-1|\binom{-|s|}{q}(-1)^q\end{aligned}\]
together with
\[\begin{aligned} \sum\limits_{n=2}^{\infty}\frac{1}{n^{\sigma+q}} &< \frac{1}{2^{\sigma+q}} + \int\limits_2^{\infty}\frac{du}{u^{\sigma+q}} \\ &= \frac{1}{2^{\sigma+q}} + \frac{1}{\sigma+q-1}\,\frac{1}{2^{\sigma+q-1}} \\ &< \frac{1}{2^{1+q}} + \frac{1}{\sigma-1}\,\frac{1}{2^q} \\ &< \frac{1}{2^q} + \frac{1}{\sigma-1}\,\frac{1}{2^q} \\ &= \frac{\sigma}{\sigma-1}\,\frac{1}{2^q},\end{aligned}\]
since these give
\[\frac{|(s-1)s\cdots(s+q-1)|}{(q+1)!}\sum\limits_{n=2}^{\infty}\frac{1}{n^{\sigma+q}} < \frac{\sigma}{\sigma-1}|s-1|\binom{-|s|}{q}(-\frac{1}{2})^q,\]
where the sum of the right-hand side over all $q$ converges because
\[\sum\limits_{q=0}^{\infty}\binom{-|s|}{q}(-\frac{1}{2})^q = (1-\frac{1}{2})^{-|s|}\]
is a convergent \Example{19}binomial series.

Now \FR{68-2}{(2)} gives, for $\sigma > 1$,
\FA{68-3}\[\begin{gathered} 1 = (s-1)(\zeta(s)-1) + \sum\limits_{q=1}^{\infty}\frac{(s-1)s\cdots(s+q-1)}{(q+1)!}(\zeta(s+q)-1), \\ (s-1)(\zeta(s)-1)-1 = -\sum\limits_{q=1}^{\infty}\frac{(s-1)s\cdots(s+q-1)}{(q+1)!}(\zeta(s+q)-1).\end{gathered} \tag{3}\]

In general, suppose we have already proved that $(s-1)\zeta(s)$ is regular for $\sigma > -a$, where $a = -1$ or $= 0$ or is a positive integer. Then \FR{68-3}{(3)} will show that $(s-1)\zeta(s)$ is regular for $\sigma > -a-1$.

\Pg{275}Indeed, it is clear to begin with that every term on the right-hand side is regular for $\sigma > -a-1$, since all the arguments of $\zeta$ that occur lie to the right of $-a$ and $\zeta(s+q)$ always has the factor $s+q-1$. Further, it is easy to see that the series on the right-hand side of \FR{68-3}{(3)} converges uniformly in the bounded domain
\[\sigma > -a-1, \quad |s| < r,\]
where $r > 0$ is fixed. In fact, for $q > a+2$ we have
\[\begin{aligned} |\zeta(s+q)-1| &= \left|\sum\limits_{n=2}^{\infty} \frac{1}{n^{s+q}}\right| \\ &\leq \sum\limits_{n=2}^{\infty} \frac{1}{n^{\sigma+q}} \\ &< \sum\limits_{n=2}^{\infty} \frac{1}{n^{q-a-1}} \\ &< \frac{1}{2^{q-a-1}} + \int\limits_{2}^{\infty} \frac{du}{u^{q-a-1}} \\ &= \frac{1}{2^{q-a-1}} + \frac{1}{q-a-2} \frac{1}{2^{q-a-2}} \\ &< \frac{1}{2^{q-a-2}} + \frac{1}{2^{q-a-2}} \\ &= \frac{2^{a+3}}{2^{q}},\end{aligned}\]
hence
\[\begin{aligned} \left|\frac{(s-1)s\cdots(s+q-1)}{(q+1)!}(\zeta(s+q)-1)\right| &\leq (r+1)\frac{r(r+1)\cdots(r+q-1)}{q!}\frac{2^{a+3}}{2^{q}} \\ &= 2^{a+3}(r+1)\binom{-r}{q}\left(-\frac{1}{2}\right)^{q},\end{aligned}\]
where the right-hand side represents the general term, independent of $s$, of a convergent binomial series.

Thus \FR{68-3}{(3)} shows by mathematical induction that $(s-1)\zeta(s)$ is an entire transcendental function.

From \FR{68-3}{(3)}, and indeed already from formula \FR{67-4}{(4)} of the \Go{\Here-s-67}{preceding section}, we see by mathematical induction that
\[\zeta(0), \; \zeta(-1), \; \zeta(-2), \; \cdots\]
are rational numbers. In fact, \FR{68-3}{(3)} gives for $s = 0$
\Pg{276}\[\begin{aligned} -(\zeta(0)-1)-1 &= \frac{1}{2}, \\ \zeta(0) &= -\frac{1}{2},\end{aligned}\]
then for $s = -1$
\[\begin{aligned} -2(\zeta(-1)-1)-1 &= -\frac{(-2)(-1)}{2}\left(-\frac{1}{2}-1\right) - \frac{(-2)(-1)}{6}, \\ -2\zeta(-1)+1 &= \frac{3}{2}-\frac{1}{3}, \\ \zeta(-1) &= -\frac{1}{2}\left(-1+\frac{3}{2}-\frac{1}{3}\right) \\ &= -\frac{1}{12},\end{aligned}\]
then for $s = -2$
\[\begin{gathered} -3(\zeta(-2)-1)-1 \\ = -\frac{(-3)(-2)}{2}\left(-\frac{1}{12}-1\right) - \frac{(-3)(-2)(-1)}{6}\left(-\frac{1}{2}-1\right) - \frac{(-3)(-2)(-1)}{24}, \\ \begin{aligned} -3\zeta(-2)+2 &= \frac{13}{4}-\frac{3}{2}+\frac{1}{4} \\ &= 2, \\ \zeta(-2) &= 0 \end{aligned},\end{gathered}\]
and so on. Here I will content myself with pointing out that this gives $\zeta(-a)$ successively as a rational number for integral $a \geq 0$. We will derive the explicit expression later\footnote{In \Go{\Here-s-70}{§~70}.} by a more convenient route.

\Sect{69}{§~69.\SourceMark{69}}{An auxiliary formula from the theory of \Example{141}theta functions.}{§ 69. An auxiliary formula from the theory of theta functions.}

Another method proves the possibility of continuation by a much more artificial route, but one that carries us further: it gives at the same time an important functional equation between $\zeta(s)$ and $\zeta(1-s)$. In this functional equation the quotient
\[\frac{\zeta(1-s)}{\zeta(s)}\]
will turn out to be expressible in terms of the classical analytic functions.

In this section I first prove an identity that really belongs to the theory of linear transformations of theta functions; I assume nothing from that theory (or, for that matter, from the theory of elliptic functions at all).

\Pg{277}Since it takes exactly the same work, I will prove the identity here at once in a somewhat more general form, which will not be used to its full extent until later.

Here I need, for all $x > 0$, the identity
\[1 + 2\sum\limits_{n=1}^{\infty} e^{-n^2\pi x} = \frac{1}{\sqrt{x}}\left(1 + 2\sum\limits_{n=1}^{\infty} e^{-\frac{n^2\pi}{x}}\right),\]
that is,
\FA{69-1}\[\sum\limits_{n=-\infty}^{\infty} e^{-n^2\pi x} = \frac{1}{\sqrt{x}} \sum\limits_{n=-\infty}^{\infty} e^{-\frac{n^2\pi}{x}}, \tag{1}\]
and I will prove at once the more general

\textbf{Theorem:} {\itshape For all $x > 0$ and all real $\alpha$ we have
\FA{69-2}\[\sum\limits_{n=-\infty}^{\infty} e^{-(n+\alpha)^2\pi x} = \frac{1}{\sqrt{x}} \sum\limits_{n=-\infty}^{\infty} e^{-\frac{n^2\pi}{x}} \cos(2n\pi\alpha). \tag{2}\]
\par}

Of course $\sqrt{x}$ here denotes the positive value, and \FR{69-1}{(1)} is contained in \FR{69-2}{(2)} for $\alpha = 0$. The (absolute) convergence of both sides of \FR{69-2}{(2)} is clear from the outset.

\textbf{Proof:} The assertion \FR{69-2}{(2)} can also be written as
\FA{69-3}\[\sum\limits_{n=-\infty}^{\infty} e^{-n^2\pi x-2n\pi\alpha x} = \frac{1}{\sqrt{x}} e^{\pi\alpha^2 x} \sum\limits_{n=-\infty}^{\infty} e^{-n^2\frac{\pi}{x}-2n\pi i\alpha}; \tag{3}\]
for the sum added on the right,
\[\sum\limits_{n=-\infty}^{\infty} e^{-n^2\frac{\pi}{x}} i\sin(2n\pi\alpha),\]
of course vanishes, since the summand is an odd function of $n$.

If $s = \sigma + ti$ is a complex variable, then
\[e^{-\pi x s^2-2\pi\alpha x s}\]
is an entire transcendental function of $s$, so
\[\frac{e^{-\pi x s^2-2\pi\alpha x s}}{e^{2\pi i s}-1}\]
is a meromorphic function of $s$ that has all the integers $s = n$ (and no others) as poles; more precisely, $s = n$ is a pole of the first order with residue
\[\frac{1}{2\pi i} e^{-n^2\pi x-2n\pi\alpha x}.\]
\Pg{278}Apart from the factor $\frac{1}{2\pi i}$, this is the general term of the series to be studied on the left-hand side of \FR{69-3}{(3)}; I call the value of that left-hand side $\Omega(x)$.

So applying Cauchy's integral theorem to the rectangle with vertices $N+\frac{1}{2} \pm i$, $-\left(N+\frac{1}{2}\right) \pm i$, where $N$ is a positive integer, gives, on integrating in the positive direction,
\[\int \frac{e^{-\pi x s^2-2\pi\alpha x s}}{e^{2\pi i s}-1}\, ds = \sum\limits_{n=-N}^{N} e^{-n^2\pi x-2n\pi\alpha x}.\]
For $N = \infty$ the right-hand side converges to $\Omega(x)$. I claim that the integrals over the vertical sides of the rectangle each have limit $0$, and that along each horizontal side separately we can integrate from infinity to infinity. Indeed, first, each of the vertical segments has length $2$, and since
\[\begin{aligned} e^{2\pi i s} &= e^{\pm 2\pi i\left(N+\frac{1}{2}\right)} e^{-2\pi t} \\ &= -e^{-2\pi t},\end{aligned}\]
on each vertical segment $\left(s = \pm\left(N+\frac{1}{2}\right)+ti, \; -1 \leq t \leq 1\right)$ we have
\[\begin{aligned} \left|\frac{e^{-\pi x s^2-2\pi\alpha x s}}{e^{2\pi i s}-1}\right| &= \frac{e^{-\pi x \Re\left\{\left(\pm\left(N+\frac{1}{2}\right)+ti\right)^2\right\} \mp 2\pi\alpha x\left(N+\frac{1}{2}\right)}}{1+e^{-2\pi t}} \\ &< e^{-\pi x\left(N+\frac{1}{2}\right)^2+\pi x t^2+2\pi|\alpha|x\left(N+\frac{1}{2}\right)} \\ &< e^{-\pi x N^2+\pi x+2\pi|\alpha|x\left(N+\frac{1}{2}\right)},\end{aligned}\]
a bound independent of $t$ that tends to $0$ for $N = \infty$, so the integrand converges uniformly to zero, and hence the vertical integrals converge to zero. Second, the integral along the lines $t = \pm 1$ from $\sigma = -\infty$ to $\sigma = \infty$ converges (even absolutely), since there we have
\[\left|\frac{e^{-\pi x s^2-2\pi\alpha x s}}{e^{2\pi i s}-1}\right| \left\{ \begin{aligned}{}&\leq \frac{e^{-\pi x\sigma^2+\pi x+2\pi|\alpha|x|\sigma|}}{1-e^{-2\pi}} \text{ for } t = 1, \\ &\leq \frac{e^{-\pi x\sigma^2+\pi x+2\pi|\alpha|x|\sigma|}}{e^{2\pi}-1} \text{ for } t = -1 \end{aligned} \right..\]
So along straight paths we get
\FA{69-4}\[\Omega(x) = \int\limits_{-\infty-i}^{\infty-i} \frac{e^{-\pi x s^2-2\pi\alpha x s}}{e^{2\pi i s}-1}\, ds - \int\limits_{-\infty+i}^{\infty+i} \frac{e^{-\pi x s^2-2\pi\alpha x s}}{e^{2\pi i s}-1}\, ds. \tag{4}\]

\Pg{279}In the first integral we have
\[\begin{aligned} \left|e^{2\pi is}\right| &= e^{2\pi} \\ &> 1,\end{aligned}\]
and therefore
\[\begin{aligned} \frac{1}{e^{2\pi is}-1} &= \sum\limits_{n=-1}^{-\infty} e^{2n\pi is}, \\ \frac{e^{-\pi xs^2-2\pi\alpha xs}}{e^{2\pi is}-1} &= \sum\limits_{n=-1}^{-\infty} e^{-\pi xs^2-2\pi\alpha xs+2n\pi is}.\end{aligned}\]
We may integrate this geometric series term by term along the infinite line, since the sum of the absolute values satisfies
\[\begin{aligned} \sum\limits_{n=-1}^{-\infty} \left|e^{-\pi xs^2-2\pi\alpha xs}\right| e^{2n\pi} &= \frac{\left|e^{-\pi xs^2-2\pi\alpha xs}\right|}{e^{2\pi}-1} \\ &\leq \frac{e^{-\pi x\sigma^2+\pi x+2\pi|\alpha|x|\sigma|}}{e^{2\pi}-1}\end{aligned}\]
and so can be integrated from $\sigma = -\infty$ to $\sigma = \infty$. Thus
\[\int\limits_{-\infty-i}^{\infty-i} \frac{e^{-\pi xs^2-2\pi\alpha xs}}{e^{2\pi is}-1}\,ds = \sum\limits_{n=-1}^{-\infty} \int\limits_{-\infty-i}^{\infty-i} e^{-\pi xs^2-2\pi(\alpha x-ni)s}\,ds.\]

Likewise, for the second integral in \FR{69-4}{(4)}, since there we have
\[\begin{aligned} \left|e^{2\pi is}\right| &= e^{-2\pi} \\ &< 1\end{aligned}\]
and hence
\[\frac{1}{e^{2\pi is}-1} = -\sum\limits_{n=0}^{\infty} e^{2n\pi is},\]
we get
\[\int\limits_{-\infty+i}^{\infty+i} \frac{e^{-\pi xs^2-2\pi\alpha xs}}{e^{2\pi is}-1}\,ds = -\sum\limits_{n=0}^{\infty} \int\limits_{-\infty+i}^{\infty+i} e^{-\pi xs^2-2\pi(\alpha x-ni)s}\,ds.\]

Putting these together, we have
\[\Omega(x) = \sum\limits_{n=-\infty}^{\infty} \int\limits_{-\infty\pm i}^{\infty\pm i} e^{-\pi xs^2-2\pi(\alpha x-ni)s}\,ds,\]
where for $n < 0$ the lower sign applies and for $n \geq 0$ the upper, so
\FA{69-5}\[\Omega(x) = \sum\limits_{n=-\infty}^{\infty} e^{\pi x\left(\alpha-\frac{ni}{x}\right)^2} \int\limits_{-\infty\pm i}^{\infty\pm i} e^{-\pi x\left(s+\alpha-\frac{ni}{x}\right)^2}\,ds. \tag{5}\]

\Pg{280}I claim that all the integrals in \FR{69-5}{(5)} have the same value. Indeed, each, on putting
\[s+\alpha-\frac{ni}{x} = u,\]
has the form
\FA{69-6}\[\int e^{-\pi xu^2}\,du, \tag{6}\]
where $u$ runs from left to right along an infinite horizontal line in the $u$-plane. The integral \FR{69-6}{(6)} is independent of the ordinate of this line; for if we apply Cauchy's theorem to the rectangle with vertices $\pm w+t_1i$, $\pm w+t_2i$, where $w > 0$, then for fixed $t_1$, $t_2$, as $w$ becomes infinite, the integrand on each of the two vertical sides of the rectangle, with abscissas $\pm w$ and finite length $(|t_1-t_2|)$, has limit $0$ uniformly for $w = \infty$, since
\[\begin{aligned} \left|e^{-\pi x(\pm w+ti)^2}\right| &= e^{-\pi xw^2+\pi xt^2} \\ &\leq e^{-\pi xw^2+\pi x(\text{max.}(|t_1|,\,|t_2|))^2}.\end{aligned}\]
So each of the infinitely many integrals in \FR{69-5}{(5)} is equal to the real integral
\[\begin{aligned} \int\limits_{-\infty}^{\infty} e^{-\pi xu^2}\,du &= \frac{1}{\sqrt{\pi x}} \int\limits_{-\infty}^{\infty} e^{-v^2}\,dv \\ &= \frac{2}{\sqrt{\pi x}} \int\limits_{0}^{\infty} e^{-v^2}\,dv \\ &= \frac{1}{\sqrt{\pi x}} \int\limits_{0}^{\infty} e^{-z} z^{-\frac{1}{2}}\,dz \\ &= \frac{1}{\sqrt{\pi x}}\,\Gamma(\tfrac{1}{2}) \\ &= \frac{1}{\sqrt{x}}.\end{aligned}\]
Thus \FR{69-5}{(5)} gives
\[\begin{aligned} \Omega(x) &= \frac{1}{\sqrt{x}} \sum\limits_{n=-\infty}^{\infty} e^{\pi x\left(\alpha-\frac{ni}{x}\right)^2} \\ &= \frac{1}{\sqrt{x}}\,e^{\pi\alpha^2x} \sum\limits_{n=-\infty}^{\infty} e^{-n^2\frac{\pi}{x}-2n\pi i\alpha},\end{aligned}\]
which proves \FR{69-3}{(3)}, and hence \FR{69-2}{(2)} and \FR{69-1}{(1)}.

\Sect{70}{\Pg{281}§~70.\SourceMark{70}}{Proof of the functional equation of the zeta function.}{§ 70. Proof of the functional equation of the zeta function.}

\textbf{Theorem:} {\itshape \[\frac{s(s-1)}{2}\,\Gamma\left(\frac{s}{2}\right)\pi^{-\frac{s}{2}}\zeta(s) = \xi(s)\]
is an entire transcendental function and satisfies the functional equation
\[\xi(1-s) = \xi(s).\]
\par}

\textbf{Proof:} For real $s > 0$ we have
\[\Gamma(s) = \int\limits_{0}^{\infty} e^{-y}y^{s-1}\,dy,\]
so if $n$ is positive,
\FA{70-1}\[\begin{aligned} \Gamma\left(\frac{s}{2}\right) &= \int\limits_{0}^{\infty} e^{-y}y^{\frac{s}{2}-1}\,dy \\ &= \int\limits_{0}^{\infty} e^{-n^2\pi x}(n^2\pi x)^{\frac{s}{2}-1}n^2\pi\,dx, \\ \frac{1}{n^s}\,\Gamma\left(\frac{s}{2}\right)\pi^{-\frac{s}{2}} &= \int\limits_{0}^{\infty} e^{-n^2\pi x}x^{\frac{s}{2}-1}\,dx.\end{aligned} \tag{1}\]
If $s > 1$, the sum of the left-hand side of \FR{70-1}{(1)} over $n = 1, 2, \cdots$ converges, and so does the sum of the right-hand side. Since all the terms are positive, we may interchange summation and integration on the right, and for $s > 1$ we get
\[\Gamma\left(\frac{s}{2}\right)\pi^{-\frac{s}{2}}\zeta(s) = \int\limits_{0}^{\infty} x^{\frac{s}{2}-1} \sum\limits_{n=1}^{\infty} e^{-n^2\pi x}\,dx.\]
Thus, if we set
\[\sum\limits_{n=1}^{\infty} e^{-n^2\pi x} = \omega(x),\]
we have
\[\begin{aligned} \Gamma\left(\frac{s}{2}\right)\pi^{-\frac{s}{2}}\zeta(s) &= \int\limits_{0}^{\infty} x^{\frac{s}{2}-1}\omega(x)\,dx \\ &= \int\limits_{0}^{1} x^{\frac{s}{2}-1}\omega(x)\,dx + \int\limits_{1}^{\infty} x^{\frac{s}{2}-1}\omega(x)\,dx.\end{aligned}\]
\Pg{282}Now by formula \FR{69-1}{(1)} of the \Go{\Here-s-69}{preceding section}, for $x > 0$ we have
\[\begin{aligned} 1+2\omega(x) &= \frac{1}{\sqrt{x}}\left(1+2\omega\left(\frac{1}{x}\right)\right), \\ \omega(x) &= \frac{1}{\sqrt{x}}\,\omega\left(\frac{1}{x}\right)-\frac{1}{2}+\frac{1}{2\sqrt{x}};\end{aligned}\]
so, if we substitute this in $\int\limits_{0}^{1}$, we get
\[\Gamma\left(\frac{s}{2}\right)\pi^{-\frac{s}{2}}\zeta(s) = \int\limits_{0}^{1} x^{\frac{s}{2}-1}\left(\frac{1}{\sqrt{x}}\,\omega\left(\frac{1}{x}\right)-\frac{1}{2}+\frac{1}{2\sqrt{x}}\right)dx + \int\limits_{1}^{\infty} x^{\frac{s}{2}-1}\omega(x)\,dx.\]
Consequently, since the integrals
\[\begin{aligned} \int\limits_{0}^{1} x^{\frac{s}{2}-1}\,dx &= \frac{1}{\frac{s}{2}} \\ &= \frac{2}{s}\end{aligned}\]
and
\[\begin{aligned} \int\limits_{0}^{1} x^{\frac{s}{2}-1}\frac{1}{\sqrt{x}}\,dx &= \frac{1}{\frac{s}{2}-\frac{1}{2}} \\ &= \frac{2}{s-1}\end{aligned}\]
exist, we have
\FA{70-2}\[\begin{aligned} \Gamma\left(\frac{s}{2}\right)\pi^{-\frac{s}{2}}\zeta(s) &= -\frac{1}{s}+\frac{1}{s-1}+\int\limits_{0}^{1} x^{\frac{s}{2}-\frac{3}{2}}\omega\left(\frac{1}{x}\right)dx + \int\limits_{1}^{\infty} x^{\frac{s}{2}-1}\omega(x)\,dx \\ &= \frac{1}{s(s-1)}+\int\limits_{\infty}^{1} \left(\frac{1}{x}\right)^{\frac{s}{2}-\frac{3}{2}}\omega(x)\left(-\frac{dx}{x^2}\right) + \int\limits_{1}^{\infty} x^{\frac{s}{2}-1}\omega(x)\,dx, \\ \Gamma\left(\frac{s}{2}\right)\pi^{-\frac{s}{2}}\zeta(s)-\frac{1}{s(s-1)} &= \int\limits_{1}^{\infty} \left(x^{\frac{1-s}{2}-1}+x^{\frac{s}{2}-1}\right)\omega(x)\,dx.\end{aligned} \tag{2}\]

This holds for real $s > 1$. I now claim that the right-hand side of \FR{70-2}{(2)} converges for all complex $s$ and represents an entire transcendental function; this then proves once again, to begin with and among other things, that $\zeta(s)$ can be continued throughout the plane.

First, it is clear that for each fixed finite $\eta > 1$ the integral
\FA{70-3}\[\int\limits_{1}^{\eta} \left(x^{\frac{1-s}{2}-1}+x^{\frac{s}{2}-1}\right)\omega(x)\,dx \tag{3}\]
\Pg{283}is an entire transcendental function of $s$; for the integrand is the entire function
\[\begin{aligned} \left(x^{\frac{1-s}{2}-1} + x^{\frac{s}{2}-1}\right)\omega(x) &= e^{-\frac{s}{2}\log x}\, x^{-\frac{1}{2}}\omega(x) + e^{\frac{s}{2}\log x}\, x^{-1}\omega(x) \\ &= \sum\limits_{n=0}^{\infty} \frac{s^n}{n!}\left\{(-\tfrac{1}{2}\log x)^n x^{-\frac{1}{2}}\omega(x) + (\tfrac{1}{2}\log x)^n x^{-1}\omega(x)\right\},\end{aligned}\]
and integrating with respect to $x$, which we may do term by term (because of uniform convergence for $1 \leq x \leq \eta$), gives as the coefficient of $s^n$
\[\frac{1}{n!}\int\limits_{1}^{\eta}\left\{(-\tfrac{1}{2}\log x)^n x^{-\frac{1}{2}}\omega(x) + (\tfrac{1}{2}\log x)^n x^{-1}\omega(x)\right\}dx.\]
If $A$ denotes an upper bound for $\omega(x)$ in the interval $(1 \cdots \eta)$, this is in absolute value
\[< \frac{2\eta A(\log \eta)^n}{n!},\]
and hence is smaller in absolute value than the corresponding coefficient of a power series that converges everywhere.

On the other hand, in every bounded domain of the $s$-plane the integral in \FR{70-2}{(2)} is the uniform limit of the integral \FR{70-3}{(3)} for $\eta = \infty$; for in that bounded domain we have, for all $x \geq 1$,
\[\begin{aligned} \left| x^{\frac{1-s}{2}-1} + x^{\frac{s}{2}-1} \right| &\leq x^{-\frac{\sigma}{2}} + x^{\frac{\sigma}{2}} \\ &< 2x^a\end{aligned}\]
($a$ constant), and
\[\int\limits_{1}^{\infty} 2x^a \omega(x)\,dx\]
converges by
\[\begin{aligned} \omega(x) &< \sum\limits_{n=1}^{\infty} e^{-n\pi x} \\ &= \frac{1}{e^{\pi x} - 1}.\end{aligned}\]

Therefore the right-hand side of \FR{70-2}{(2)} is an entire function of $s$, and so is the left-hand side
\FA{70-4}\[\Gamma\left(\frac{s}{2}\right)\pi^{-\frac{s}{2}}\zeta(s) - \frac{1}{s(s-1)}; \tag{4}\]
\Pg{284}now the right-hand side of \FR{70-2}{(2)} evidently remains unchanged when $s$ is replaced by $1 - s$, so the same is true of the function \FR{70-4}{(4)}, and hence, since
\[s(s-1) = -s(1-s)\]
has the same property, of the entire function
\[\frac{s(s-1)}{2}\Gamma\left(\frac{s}{2}\right)\pi^{-\frac{s}{2}}\zeta(s) = \xi(s),\]
and this proves the theorem.

What does the theorem mean for $\zeta(s)$? First, that $\zeta(s)$ is meromorphic throughout the plane and satisfies the functional equation
\FA{70-5}\[\Gamma\left(\frac{s}{2}\right)\pi^{-\frac{s}{2}}\zeta(s) = \Gamma\left(\frac{1-s}{2}\right)\pi^{-\frac{1-s}{2}}\zeta(1-s). \tag{5}\]
Further, since
\[\begin{aligned} (s-1)\zeta(s) &= \frac{1}{\frac{s}{2}\Gamma\left(\frac{s}{2}\right)}\pi^{\frac{s}{2}}\xi(s) \\ &= \frac{1}{\Gamma\left(\frac{s}{2}+1\right)}\pi^{\frac{s}{2}}\xi(s)\end{aligned}\]
and
\[\frac{1}{\Gamma\left(\frac{s}{2}+1\right)}\pi^{\frac{s}{2}}\]
is an entire function, that
\[(s-1)\zeta(s)\]
is entire.

Further: as we know, $\zeta(s)$ does not vanish for $\sigma > 1$, so the right-hand side of \FR{70-5}{(5)} does not vanish for $\sigma < 0$, since the gamma function vanishes nowhere; hence the left-hand side does not vanish for $\sigma < 0$ either. There $\Gamma\left(\frac{s}{2}\right)$ has poles of the first order at $s = -2,\ -4,\ \cdots$, or, in general, at $-2q$ ($q$ a positive integer). These, then, are zeros of the first order of $\zeta(s)$, and since the left-hand side of \FR{70-5}{(5)} does not vanish, $\zeta(s)$ has no other zero in the half-plane $\sigma < 0$. Apart from the zeros $-2q$, any zeros that $\zeta(s)$ may have therefore lie in the strip
\[0 \leq \sigma \leq 1.\]
The point $s = 0$ is not a zero, since otherwise the left-hand side of \FR{70-5}{(5)} would be regular there, which the right-hand side is not.

\Pg{285}By the way, we know from \Go{\Here-s-45}{§~45} that for every zero
\[\sigma < 1;\]
so the functional equation \FR{70-5}{(5)} tells us that for every zero other than the zeros $-2q$,
\[0 < \sigma < 1.\]
But knowing this is of no use in the considerations immediately following.

I add that for $0 < s < 1$, by
\[\begin{aligned} \zeta(s) &= 1 + \frac{1}{s-1} - s\sum\limits_{n=1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}} \\ &= -\frac{s}{1-s} - s\sum\limits_{n=1}^{\infty}\int\limits_{0}^{1}\frac{u\,du}{(n+u)^{s+1}}\end{aligned}\]
or, alternatively, by
\[\begin{aligned} (1 - 2^{1-s})\zeta(s) &= 1 - \frac{1}{2^s} + \frac{1}{3^s} - \cdots \\ &> 0,\end{aligned}\]
the function $\zeta(s)$ is negative, and so
\[\zeta(s) \neq 0.\]
Thus any zeros in the strip lie in the interior of the upper or lower half-plane.

The functional equation \FR{70-5}{(5)} can be put into a certain other form using known properties of the gamma function:

\textbf{Theorem:} {\itshape We have
\[\zeta(1-s) = \frac{2}{(2\pi)^s}\cos\frac{s\pi}{2}\Gamma(s)\zeta(s).\]
\par}

\textbf{Proof:} As is well known,
\[\Gamma(s)\Gamma(1-s) = \frac{\pi}{\sin \pi s}\]
and
\[\Gamma(s)\Gamma(s+\tfrac{1}{2}) = 2\sqrt{\pi} \cdot 2^{-2s}\Gamma(2s);\]
hence \FR{70-5}{(5)} gives
\[\begin{aligned} \zeta(1-s) &= \frac{\Gamma\left(\frac{s}{2}\right)}{\Gamma\left(\frac{1-s}{2}\right)}\pi^{\frac{1}{2}-s}\zeta(s) \\ &= \Gamma\left(\frac{s}{2}\right)\Gamma\left(\frac{1+s}{2}\right)\frac{\sin\left(\pi\frac{1-s}{2}\right)}{\pi}\pi^{\frac{1}{2}-s}\zeta(s)\end{aligned}\]
\Pg{286}\[\begin{aligned}{}&= 2\sqrt{\pi} \cdot 2^{-s}\Gamma(s)\frac{\cos\frac{s\pi}{2}}{\pi}\pi^{\frac{1}{2}-s}\zeta(s) \\ &= \frac{2}{(2\pi)^s}\cos\frac{s\pi}{2}\Gamma(s)\zeta(s).\end{aligned}\]

I will use this functional equation to determine the value of $\zeta(s)$ for negative integers $s$; we already know from \Go{\Here-s-68}{§~68}, by the way, that the value is rational. For negative even $s$ we already found zero above; for $s = -(2q-1)$, where $q$ is an integer and $q \geq 1$, we get
\[\begin{aligned} \zeta(-(2q-1)) &= \zeta(1-2q) \\ &= \frac{2}{(2\pi)^{2q}}\cos q\pi\,\Gamma(2q)\zeta(2q) \\ &= \frac{2}{(2\pi)^{2q}}(-1)^q(2q-1)!\sum\limits_{n=1}^{\infty}\frac{1}{n^{2q}}.\end{aligned}\]

Now it is well known, as follows for example by comparing coefficients in
\[\begin{aligned} \sin s &= s\prod\limits_{n=1}^{\infty}\left(1 - \frac{s^2}{\pi^2 n^2}\right), \\ \operatorname{ctg} s &= \frac{\frac{d}{ds}\sin s}{\sin s} \\ &= \frac{1}{s} + \sum\limits_{n=1}^{\infty}\frac{\frac{-2s}{\pi^2 n^2}}{1 - \frac{s^2}{\pi^2 n^2}} \\ &= \frac{1}{s} - 2s\sum\limits_{n=1}^{\infty}\frac{1}{\pi^2 n^2 - s^2} \\ &= \frac{1}{s} - 2s\sum\limits_{n=1}^{\infty}\frac{1}{\pi^2 n^2}\,\frac{1}{1 - \frac{s^2}{\pi^2 n^2}} \\ &= \frac{1}{s} - 2s\sum\limits_{n=1}^{\infty}\sum\limits_{q=1}^{\infty}\frac{s^{2(q-1)}}{(\pi^2 n^2)^q} \qquad (0 < |s| < \pi) \\ &= \frac{1}{s} - 2s\sum\limits_{q=1}^{\infty}\frac{s^{2(q-1)}}{\pi^{2q}}\sum\limits_{n=1}^{\infty}\frac{1}{n^{2q}}\end{aligned}\]
and
\Pg{287}\[\begin{aligned} \operatorname{ctg} s &= \frac{1 - \frac{s^2}{2!} + \cdots}{s - \frac{s^3}{3!} + \cdots} \\ &= \frac{1}{s} + A_1 s + A_3 s^3 + \cdots \qquad (0 < |s| < \pi),\end{aligned}\]
that
\[\frac{1}{\pi^{2q}} \sum\limits_{n=1}^{\infty} \frac{1}{n^{2q}}\]
is a rational number, usually denoted by
\[\frac{2^{2q-1} B_q}{(2q)!},\]
where $B_q$ is called the $q$th Bernoulli number; hence
\[\begin{aligned} \zeta(-(2q-1)) &= \frac{2}{2^{2q}} (-1)^q (2q-1)! \frac{2^{2q-1} B_q}{(2q)!} \\ &= \frac{(-1)^q B_q}{2q},\end{aligned}\]
that is,
\[\begin{aligned} \zeta(-1) &= \frac{-\frac{1}{6}}{2} \\ &= -\frac{1}{12}, \\ \zeta(-3) &= \frac{\frac{1}{30}}{4} \\ &= \frac{1}{120}, \\ \zeta(-5) &= \frac{-\frac{1}{42}}{6} \\ &= -\frac{1}{252}, \\ \zeta(-7) &= \frac{\frac{1}{30}}{8} \\ &= \frac{1}{240},\end{aligned}\]
etc.

\Sect{71}{§~71.\SourceMark{71}}{Introduction of the function $\Xi(z)$.}{§ 71. Introduction of the function Ξ(z).}

If in the entire function $\xi(s)$ we introduce a new complex variable $z$ in place of $s$ by the equation
\[s = \frac{1}{2} + zi\]
\Pg{288}and set
\[\begin{aligned} \xi(s) &= \xi(\frac{1}{2} + zi) \\ &= \Xi(z),\end{aligned}\]
then, since
\[\begin{aligned} \xi(1-s) &= \xi(\frac{1}{2} - zi) \\ &= \Xi(-z),\end{aligned}\]
the functional equation
\[\xi(1-s) = \xi(s)\]
becomes
\[\Xi(-z) = \Xi(z),\]
that is, $\Xi(z)$ is an even entire function
\[\Xi(z) = \sum\limits_{n=0}^{\infty} a_n z^{2n}.\]

What do we know about the zeros of $\xi(s)$, that is, of $\Xi(z)$? By
\[\frac{s(s-1)}{2} \Gamma\left(\frac{s}{2}\right) \pi^{-\frac{s}{2}} \zeta(s) = \xi(s),\]
every zero of $\xi(s)$ is a zero of a factor on the left. $\Gamma\left(\frac{s}{2}\right) \pi^{-\frac{s}{2}}$ has no zero; neither $s = 0$ nor $s = 1$ is a zero of $\xi(s)$, since $\Gamma\left(\frac{s}{2}\right)$ has a pole at the former and $\zeta(s)$ at the latter; nor are the negative zeros (of the first order) $-2q$ of $\zeta(s)$, since $\Gamma\left(\frac{s}{2}\right)$ has a pole there. Result: The zeros of $\xi(s)$ are identical with the zeros of $\zeta(s)$ lying in the strip $0 \leq \sigma \leq 1$, which, incidentally, are not real and do not lie on the boundary of the strip; of course every multiple zero occurs with the same multiplicity in both functions. In particular
\[\xi(\frac{1}{2}) \neq 0,\]
that is,
\[a_0 = \Xi(0) \neq 0.\]

Thus $\Xi(z)$ can have only zeros $z_0$ that are not purely imaginary and whose imaginary part lies between $-\frac{1}{2}$ and $\frac{1}{2}$ (in fact, excl. the endpoints), and the zeros $s_0$ of $\zeta(s)$ in the strip $0 \leq \sigma \leq 1$ are precisely the points
\[s_0 = \frac{1}{2} + z_0 i.\]

Whether there really are any zeros of $\Xi(z)$, that is, any zeros of $\zeta(s)$ that are not negative, we will soon decide.

\Pg{289}For now we will content ourselves with establishing that $\Xi(z)$, that is, $\xi(s)$, is certainly not constant, nor is it an integral rational function. For in that case we would have, for some $m$ and with $s$ positive,
\[\lim\limits_{s=\infty} \frac{\xi(s)}{s^m} = 0;\]
but for $s > 1$ we have
\[\begin{aligned} \xi(s) &= \frac{s(s-1)}{2} \Gamma\left(\frac{s}{2}\right) \pi^{-\frac{s}{2}} \zeta(s) \\ &> \frac{s(s-1)}{2} \int\limits_0^{\infty} e^{-u} u^{\frac{s}{2}-1} du \cdot \pi^{-\frac{s}{2}} \cdot 1 \\ &> \frac{s(s-1)}{2} \int\limits_s^{\infty} e^{-u} u^{\frac{s}{2}-1} du \cdot \pi^{-\frac{s}{2}} \\ &> \frac{s(s-1)}{2} s^{\frac{s}{2}-1} \int\limits_s^{\infty} e^{-u} du \cdot \pi^{-\frac{s}{2}} \\ &= \frac{s-1}{2} s^{\frac{s}{2}} e^{-s} \pi^{-\frac{s}{2}} \\ &= e^{\log(s-1) - \log 2 + \frac{s}{2} \log s - s - \frac{s}{2} \log \pi},\end{aligned}\]
which from a certain point on exceeds $s^m$.

Thus in
\[\Xi(z) = \sum\limits_{n=0}^{\infty} a_n z^{2n}\]
infinitely many of the $a_n$ are different from zero; if we now set
\[z^2 = x,\]
$\Xi(z)$ becomes an entire, nonrational function of $x$:
\[\begin{aligned} \Xi(z) &= g(x) \\ &= \sum\limits_{n=0}^{\infty} a_n x^n.\end{aligned}\]

I also note that the $a_n$ are all real. Indeed,
\[\xi(s) = \xi(1-s),\]
so in particular, for real $v$,
\[\xi(\frac{1}{2} + vi) = \xi(\frac{1}{2} - vi);\]
since on the other hand $\xi(\frac{1}{2} + vi)$ is the conjugate of $\xi(\frac{1}{2} - vi)$, $\xi(\frac{1}{2} + vi)$ is real, and so $\Xi(z)$ is real for real $z$.

\Sect{72}{\Pg{290}§~72.\SourceMark{72}}{Another proof of the possibility of continuing the zeta function throughout the plane, and of the functional equation.}{§ 72. Another proof of the possibility of continuing the zeta function throughout the plane, and of the functional equation.}

In general I give only one proof of each theorem that comes up, and for the prime number theorem, for example, I will leave both Hadamard's and de la Vallée Poussin's proofs unmentioned; but because the two fundamental properties of the zeta function are important and what follows is simple, I will give one more proof of each here. The one for the functional equation in particular is very interesting, for although it is longer than the one given in \Go{\Here-s-70}{§~70}, it is more elementary because it avoids the \Example{140}theta formula.

\RunIn{Another proof of the possibility of continuation:} For $s > 0$, $n > 0$ we have
\[\begin{aligned} \Gamma(s) &= \int\limits_0^{\infty} e^{-x} x^{s-1} dx \\ &= \int\limits_0^{\infty} e^{-nx} (nx)^{s-1} n dx, \\ \frac{1}{n^s} &= \frac{1}{\Gamma(s)} \int\limits_0^{\infty} e^{-nx} x^{s-1} dx,\end{aligned}\]
so for $s > 1$, on summing over $n$, since all the terms are positive, we get
\FA{72-1}\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{1}{n^s} &= \frac{1}{\Gamma(s)} \int\limits_0^{\infty} x^{s-1} \sum\limits_{n=1}^{\infty} e^{-nx} dx, \\ \zeta(s) &= \frac{1}{\Gamma(s)} \int\limits_0^{\infty} \frac{x^{s-1}}{e^x - 1} dx.\end{aligned} \tag{1}\]

The integral obviously converges uniformly in every bounded domain of the half-plane $\sigma > 1$; hence, since
\[\int\limits_0^{\eta} \frac{x^{s-1}}{e^x - 1} dx \qquad (\eta > 0)\]
is obviously regular for $\sigma > 1$, the integral represents a function regular for $\sigma > 1$. $\frac{1}{\Gamma(s)}$ is an entire function, so \FR{72-1}{(1)} holds for $\sigma > 1$\footnote{This can also be established directly by using the integral form of the gamma function for complex $s$ in the half-plane $\sigma > 1$ as well.}. To continue $\zeta(s)$, we need only continue the function defined for $\sigma > 1$ \Pg{291}by
\[\int\limits_0^\infty \frac{x^{s-1}}{e^x-1}dx.\]
(Of course the result should be that this function is meromorphic throughout the plane and regular at every point other than $1, 0, -1, -3, -5, \cdots$.)

For $\sigma > 1$ we have
\[\int\limits_0^\infty \frac{x^{s-1}}{e^x-1}dx = \int\limits_0^1 \frac{x^{s-1}}{e^x-1}dx + \int\limits_1^\infty \frac{x^{s-1}}{e^x-1}dx.\]

Here
\FA{72-2}\[\int\limits_1^\infty \frac{x^{s-1}}{e^x-1}dx \tag{2}\]
obviously converges for all $s$ and is, in every bounded domain, the uniform limit of the entire function
\[\int\limits_1^\eta \frac{x^{s-1}}{e^x-1}dx\]
for $\eta = \infty$. Thus \FR{72-2}{(2)} represents an entire function.

Now for $0 < |x| < 2\pi$,
\[\frac{1}{e^x-1}\]
is a regular analytic function of $x$ with a pole of the first order at $x = 0$. Hence for $0 < |x| < 2\pi$ we have
\[\frac{1}{e^x-1} = \frac{c}{x} + c_0 + c_1x + c_2x^2 + \cdots;\]
this holds in particular for $0 < x \leq 1$, and in such a way that the series
\[c_0 + c_1x + c_2x^2 + \cdots\]
converges uniformly for $0 \leq x \leq 1$. Thus for $\sigma > 1$ we may carry out the integration in
\[\int\limits_0^1 \frac{x^{s-1}}{e^x-1}dx = \int\limits_0^1 (cx^{s-2} + c_0x^{s-1} + c_1x^s + c_2x^{s+1} + \cdots)dx\]
term by term, so that
\[\int\limits_0^1 \frac{x^{s-1}}{e^x-1}dx = \frac{c}{s-1} + \frac{c_0}{s} + \frac{c_1}{s+1} + \frac{c_2}{s+2} + \cdots.\]

\Pg{292}Here we also have
\[c_0 = -\frac{1}{2},\quad c_2 = c_4 = c_6 = \cdots = 0,\]
since
\[\frac{1}{e^x-1} + \frac{1}{2}\]
is an odd function of $x$:
\[\begin{aligned} \frac{1}{e^{-x}-1} + \frac{1}{2} &= \frac{e^x}{1-e^x} + \frac{1}{2} \\ &= -1 + \frac{1}{1-e^x} + \frac{1}{2} \\ &= -\frac{1}{e^x-1} - \frac{1}{2}.\end{aligned}\]
Now the right-hand side of the equation
\FA{72-3}\[\int\limits_0^1 \frac{x^{s-1}}{e^x-1}dx = \frac{c}{s-1} + \frac{c_0}{s} + \frac{c_1}{s+1} + \frac{c_3}{s+3} + \frac{c_5}{s+5} + \cdots \tag{3}\]
converges uniformly in every bounded domain of the plane if the points $1, 0, -1, -3, -5, \cdots$ are removed whenever they lie in that domain. For the power series
\[c_0 + c_1x + c_2x^2 + \cdots\]
has radius of convergence $2\pi$, so that
\[\sum\limits_{n=0}^{\infty} |c_n|\]
converges. Thus the right-hand side of \FR{72-3}{(3)} represents a function meromorphic throughout the plane, regular at every point other than $1, 0, -1, -3, -5, \cdots$ and having at most a pole of the first order at each of these exceptional points. So the function defined for $\sigma > 1$ by
\[\frac{1}{\Gamma(s)}\int\limits_0^1 \frac{x^{s-1}}{e^x-1}dx\]
is regular throughout the plane except at $s = 1$, and so is the function defined by
\[\frac{1}{\Gamma(s)}\int\limits_0^\infty \frac{x^{s-1}}{e^x-1}dx\]
for $\sigma > 1$, namely $\zeta(s)$.

\Pg{293}From the representation we have found, valid throughout the plane,
\[\zeta(s) = \frac{1}{\Gamma(s)}\left(\frac{c}{s-1} + \frac{c_0}{s} + \frac{c_1}{s+1} + \frac{c_3}{s+3} + \frac{c_5}{s+5} + \cdots\right) + \frac{1}{\Gamma(s)}\int\limits_1^\infty \frac{x^{s-1}}{e^x-1}dx,\]
we get once again the values of $\zeta(-m)$ that we already know for integers $m \geq 0$: It is well known\footnote{This agrees with the notation $B_q$ in \Go{\Here-s-70}{§~70} for the coefficients of the series
\[\operatorname{ctg} s = \frac{1}{s} - 2s\sum\limits_{q=1}^{\infty} \frac{2^{2q-1}B_q}{(2q)!}s^{2(q-1)} \qquad (0 < |s| < \pi);\]
for if we set $s = -\frac{xi}{2}$ in this equation, it follows in the domain $0 < |x| < 2\pi$ that
\[\begin{aligned} \operatorname{ctg}\left(-\frac{xi}{2}\right) &= \frac{2i}{x} - \sum\limits_{q=1}^{\infty} \frac{2^{2q}B_q}{(2q)!}\frac{(-xi)^{2q-1}}{2^{2q-1}}, \\ i\frac{e^x+1}{e^x-1} &= \frac{2i}{x} + \sum\limits_{q=1}^{\infty} (-1)^{q-1}\frac{B_q}{(2q)!}2ix^{2q-1}, \\ \frac{1}{e^x-1} &= -\frac{1}{2} + \frac{1}{x} + \sum\limits_{q=1}^{\infty} \frac{(-1)^{q-1}B_q}{(2q)!}x^{2q-1}.\end{aligned}\]
} that in the expansion we have
\[\begin{aligned} \frac{1}{e^x-1} &= \frac{c}{x} + \sum\limits_{n=0}^{\infty} c_nx^n \qquad (0 < |x| < 2\pi) \\ c &= 1, \\ c_0 &= -\frac{1}{2}\end{aligned}\]
and, for integers $q \geq 1$,
\[\begin{aligned} c_{2q} &= 0, \\ c_{2q-1} &= (-1)^{q-1}\frac{B_q}{(2q)!}.\end{aligned}\]
Furthermore, at the pole $-m$ the residue of $\Gamma(s)$ is $\frac{(-1)^m}{m!}$, since
\[\begin{aligned} \Gamma(s) &= \frac{\pi}{\Gamma(1-s)\sin \pi s}, \\ \lim\limits_{s=-m}(s+m)\Gamma(s) &= \frac{\pi}{\Gamma(1+m)}\lim\limits_{s=-m}\frac{s+m}{\sin \pi s} \\ &= \frac{(-1)^m}{m!}.\end{aligned}\]
\Pg{294}Hence we get
\[\begin{aligned} \lim\limits_{s=1}(s-1)\zeta(s) &= 1, \\ \zeta(0) &= -\frac{1}{2}\end{aligned}\]
and, for integers $q \geq 1$,
\[\begin{aligned} \zeta(-2q) &= 0, \\ \zeta(-(2q-1)) &= \frac{(2q-1)!}{-1}(-1)^{q-1}\frac{B_q}{(2q)!} \\ &= \frac{(-1)^qB_q}{2q},\end{aligned}\]
as we already found in \Go{\Here-s-70}{§~70}.

\textbf{Proof of the functional equation:} For $0 < s < 2$ we have
\[\int\limits_0^\infty \frac{x^{s-1}}{1+x^2}dx = \frac{\pi}{2\sin\frac{s\pi}{2}},\]
which is proved as follows. By a formula already used in \Go{\Here-s-70}{§~70}, we have throughout the plane
\[\begin{aligned} \operatorname{ctg} s &= \frac{1}{s} - 2s\sum\limits_{n=1}^{\infty} \frac{1}{\pi^2n^2-s^2} \\ &= \frac{1}{s} + \sum\limits_{n=1}^{\infty}\left(-\frac{1}{n\pi-s} + \frac{1}{n\pi+s}\right),\end{aligned}\]
so
\[\operatorname{ctg} s = \frac{1}{s} - \frac{1}{\pi-s} + \frac{1}{\pi+s} - \frac{1}{2\pi-s} + \frac{1}{2\pi+s} - \cdots\]
(which of course is now only conditionally convergent), and consequently
\[\begin{aligned} \operatorname{tg} s &= \operatorname{ctg}\left(\frac{\pi}{2}-s\right) \\ &= \frac{1}{\frac{\pi}{2}-s} - \frac{1}{\frac{\pi}{2}+s} + \frac{1}{3\frac{\pi}{2}-s} - \frac{1}{3\frac{\pi}{2}+s} + \cdots, \\ \frac{\frac{\pi}{2}}{\sin\frac{s\pi}{2}} &= \frac{\pi}{2}\frac{1+\operatorname{tg}^2\frac{s\pi}{4}}{2\operatorname{tg}\frac{s\pi}{4}} \\ &= \frac{\pi}{4}\operatorname{tg}\frac{s\pi}{4} + \frac{\pi}{4}\operatorname{ctg}\frac{s\pi}{4} \\ &= \left(\frac{1}{2-s} - \frac{1}{2+s} + \frac{1}{6-s} - \frac{1}{6+s} + \cdots\right) + \left(\frac{1}{s} - \frac{1}{4-s} + \frac{1}{4+s} - \frac{1}{8-s} + \frac{1}{8+s} - \cdots\right) \\ &= \frac{1}{s} + \frac{1}{2-s} - \frac{1}{2+s} - \frac{1}{4-s} + \frac{1}{4+s} + \frac{1}{6-s} - \frac{1}{6+s} - \frac{1}{8-s} + \frac{1}{8+s} + \cdots.\end{aligned}\]
\Pg{295}On the other hand, for $0 < s < 2$ the integral
\[\int\limits_0^\infty \frac{x^{s-1}}{1+x^2}\,dx\]
obviously converges, and we can write it as follows:
\[\begin{aligned}{}&= \int\limits_0^1 \frac{x^{s-1}}{1+x^2}\,dx + \int\limits_1^\infty \frac{x^{s-1}}{1+x^2}\,dx \\ &= \int\limits_0^1 \frac{x^{s-1}}{1+x^2}\,dx + \int\limits_1^0 \frac{\left(\frac{1}{y}\right)^{s-1}}{1+\frac{1}{y^2}} \left(-\frac{dy}{y^2}\right) \\ &= \int\limits_0^1 \frac{x^{s-1}}{1+x^2}\,dx + \int\limits_0^1 \frac{x^{1-s}}{1+x^2}\,dx \\ &= \int\limits_0^1 (x^{s-1} - x^{s+1} + x^{s+3} - \cdots)\,dx + \int\limits_0^1 (x^{1-s} - x^{3-s} + x^{5-s} - \cdots)\,dx.\end{aligned}\]
We may integrate both series term by term all the way to 1 by Abel's continuity theorem for power series, since the series obtained by indefinite integration,
\[\frac{x^s}{s} - \frac{x^{s+2}}{s+2} + \frac{x^{s+4}}{s+4} - \cdots\]
and
\[\frac{x^{2-s}}{2-s} - \frac{x^{4-s}}{4-s} + \frac{x^{6-s}}{6-s} - \cdots,\]
apart from the factor $x^s$ in the first and $x^{-s}$ in the second, are ordinary power series that converge for $x = 1$. So we get
\[\begin{aligned} \int\limits_0^\infty \frac{x^{s-1}}{1+x^2}\,dx &= \left(\frac{1}{s} - \frac{1}{s+2} + \frac{1}{s+4} - \cdots\right) + \left(\frac{1}{2-s} - \frac{1}{4-s} + \frac{1}{6-s} - \cdots\right) \\ &= \frac{1}{s} + \frac{1}{2-s} - \frac{1}{2+s} - \frac{1}{4-s} + \frac{1}{4+s} + \frac{1}{6-s} - \cdots \\ &= \frac{\pi}{2\sin\frac{s\pi}{2}}.\end{aligned}\]

\Pg{296}Now
\[\begin{aligned} \int\limits_0^\infty \frac{x^{s-1}}{1+x^2}\,dx &= \int\limits_\infty^0 \frac{\left(\frac{1}{y}\right)^{s-1}}{1+\frac{1}{y^2}} \left(-\frac{dy}{y^2}\right) \\ &= \int\limits_0^\infty \frac{y^{1-s}}{1+y^2}\,dy,\end{aligned}\]
so for every integer $n \geq 1$ we have
\[\begin{aligned} \frac{\pi}{2\sin\frac{s\pi}{2}} &= \int\limits_0^\infty \frac{y^{1-s}}{1+y^2}\,dy \\ &= \int\limits_0^\infty \frac{\left(\frac{x}{n}\right)^{1-s}}{1+\left(\frac{x}{n}\right)^2}\,\frac{dx}{n} \\ &= n^s \int\limits_0^\infty \frac{x^{1-s}}{n^2+x^2}\,dx, \\ \frac{1}{n^s} &= \frac{2\sin\frac{s\pi}{2}}{\pi} \int\limits_0^\infty \frac{x^{1-s}}{n^2+x^2}\,dx.\end{aligned}\]
This held for $0 < s < 2$, and for $1 < s < 2$ it gives, since the sum of the left-hand side over $n = 1, 2, \cdots$ converges,
\[\begin{aligned} \zeta(s) &= \sum\limits_{n=1}^\infty \frac{1}{n^s} \\ &= \frac{2\sin\frac{s\pi}{2}}{\pi} \sum\limits_{n=1}^\infty \int\limits_0^\infty \frac{x^{1-s}}{n^2+x^2}\,dx.\end{aligned}\]
This equation also holds in the complex strip $1 < \sigma < 2$, where, for such an $s = \sigma + ti$, the sum of the integrals of the absolute values on the right is exactly the sum above for $s = \sigma$; and since
\[\sum\limits_{n=1}^\infty \int\limits_0^\infty \left|\frac{x^{1-s}}{n^2+x^2}\right|\,dx\]
\Pg{297}converges, we may also interchange summation and integration. Thus for $1 < \sigma < 2$ we have
\[\zeta(s) = \frac{2\sin\frac{s\pi}{2}}{\pi} \int\limits_0^\infty x^{1-s} \sum\limits_{n=1}^\infty \frac{1}{n^2+x^2}\,dx.\]

Now, as we know\footnote{This is identical to the formula
\[\operatorname{ctg} s = \frac{1}{s} - 2s \sum\limits_{n=1}^\infty \frac{1}{\pi^2 n^2 - s^2};\]
in that formula we need only set $s = \pi i x$.}, at every point on the path of integration we have
\[\pi\,\frac{e^{2\pi x}+1}{e^{2\pi x}-1} = \frac{1}{x} + 2x \sum\limits_{n=1}^\infty \frac{1}{n^2+x^2},\]
so
\[\sum\limits_{n=1}^\infty \frac{1}{n^2+x^2} = \left(\pi\,\frac{e^{2\pi x}+1}{e^{2\pi x}-1} - \frac{1}{x}\right) \frac{1}{2x},\]
and hence for $1 < \sigma < 2$,
\FA{72-4}\[\begin{aligned} \zeta(s) &= \frac{\sin\frac{s\pi}{2}}{\pi} \int\limits_0^\infty \left(\pi\,\frac{e^{2\pi x}+1}{e^{2\pi x}-1} - \frac{1}{x}\right) x^{-s}\,dx \\ &= \frac{\sin\frac{s\pi}{2}}{\pi} \int\limits_0^\infty \left(\pi\,\frac{e^x+1}{e^x-1} - \frac{2\pi}{x}\right) \left(\frac{x}{2\pi}\right)^{-s} \frac{dx}{2\pi} \\ &= (2\pi)^{s-1} \sin\frac{s\pi}{2} \int\limits_0^\infty \left(\frac{e^x+1}{e^x-1} - \frac{2}{x}\right) x^{-s}\,dx \\ &= (2\pi)^{s-1} \sin\frac{s\pi}{2} \left(\int\limits_0^1 \left(\frac{e^x+1}{e^x-1} - \frac{2}{x}\right) x^{-s}\,dx + \int\limits_1^\infty \left(\frac{e^x+1}{e^x-1} - \frac{2}{x}\right) x^{-s}\,dx\right).\end{aligned} \tag{4}\]

On the other hand, as we established above, for $\sigma > 1$ we have
\FA{72-5}\[\begin{aligned} \zeta(s) &= \frac{1}{\Gamma(s)} \int\limits_0^\infty \frac{x^{s-1}}{e^x-1}\,dx \\ &= \frac{1}{2\Gamma(s)} \left(\int\limits_0^1 \frac{2x^{s-1}}{e^x-1}\,dx + \int\limits_1^\infty \frac{2x^{s-1}}{e^x-1}\,dx\right),\end{aligned} \tag{5}\]
\Pg{298}and for $0 < |x| < 2\pi$ we have
\[\frac{1}{e^x-1} = \frac{1}{x} - \frac{1}{2} + c_1 x + c_3 x^3 + c_5 x^5 + \cdots;\]
hence, if we set
\[2c_n = b_n,\]
we have
\FA{72-6}\[\frac{2}{e^x-1} = \frac{2}{x} - 1 + b_1 x + b_3 x^3 + b_5 x^5 + \cdots \tag{6}\]
and
\FA{72-7}\[\frac{e^x+1}{e^x-1} - \frac{2}{x} = b_1 x + b_3 x^3 + b_5 x^5 + \cdots, \tag{7}\]
where
\[|b_1| + |b_3| + |b_5| + \cdots\]
converges.

For $\sigma < 2$, \FR{72-7}{(7)} gives the first integral in \FR{72-4}{(4)} as follows:
\FA{72-8}\[\begin{aligned} \int\limits_0^1 \left(\frac{e^x+1}{e^x-1} - \frac{2}{x}\right) x^{-s}\,dx &= \int\limits_0^1 \sum\limits_{n=1}^\infty b_{2n-1} x^{2n-1} x^{-s}\,dx \\ &= \sum\limits_{n=1}^\infty \frac{b_{2n-1}}{2n-s};\end{aligned} \tag{8}\]
for $\sigma > 1$, \FR{72-6}{(6)} gives the first integral in \FR{72-5}{(5)} as follows:
\FA{72-9}\[\begin{aligned} \int\limits_0^1 \frac{2x^{s-1}}{e^x-1}\,dx &= \int\limits_0^1 \left(\frac{2}{x} - 1 + \sum\limits_{n=1}^\infty b_{2n-1} x^{2n-1}\right) x^{s-1}\,dx \\ &= \frac{2}{s-1} - \frac{1}{s} + \sum\limits_{n=1}^\infty \frac{b_{2n-1}}{s+2n-1};\end{aligned} \tag{9}\]
further, for $\sigma > 1$, we have for the last integral in \FR{72-4}{(4)}
\FA{72-10}\[\begin{aligned} \int\limits_1^\infty \left(\frac{e^x+1}{e^x-1} - \frac{2}{x}\right) x^{-s}\,dx &= \int\limits_1^\infty \left(\frac{2}{e^x-1} - \frac{2}{x} + 1\right) x^{-s}\,dx \\ &= \int\limits_1^\infty \frac{2x^{-s}}{e^x-1}\,dx - \frac{1}{1-s} - \frac{2}{s}.\end{aligned} \tag{10}\]

The right-hand sides of \FR{72-8}{(8)} and \FR{72-9}{(9)} represent meromorphic functions throughout the plane, and the second integral in \FR{72-5}{(5)} and the integral in \FR{72-10}{(10)} represent entire functions; thus throughout the plane (excl. the poles) we get from \FR{72-4}{(4)}, \FR{72-8}{(8)}, \Pg{299}and \FR{72-10}{(10)}
\FA{72-11}\[\zeta(s) = (2\pi)^{s-1} \sin\frac{s\pi}{2} \left( \sum\limits_{n=1}^{\infty} \frac{b_{2n-1}}{2n-s} - \frac{1}{1-s} - \frac{2}{s} + 2 \int\limits_{1}^{\infty} \frac{x^{-s}}{e^x - 1}\, dx \right), \tag{11}\]
and from \FR{72-5}{(5)} and \FR{72-9}{(9)}
\FA{72-12}\[\zeta(s) = \frac{1}{2\Gamma(s)} \left( \sum\limits_{n=1}^{\infty} \frac{b_{2n-1}}{s+2n-1} - \frac{1}{s} - \frac{2}{1-s} + 2 \int\limits_{1}^{\infty} \frac{x^{s-1}}{e^x - 1}\, dx \right). \tag{12}\]
The expressions in parentheses in \FR{72-11}{(11)} and \FR{72-12}{(12)} are interchanged when we replace $s$ by $1 - s$; hence
\[\begin{aligned} \frac{\zeta(s)}{(2\pi)^{s-1} \sin\frac{s\pi}{2}} &= \zeta(1-s)\, 2\Gamma(1-s), \\ \zeta(1-s) &= \frac{\zeta(s)}{2(2\pi)^{s-1} \sin\frac{s\pi}{2}\, \Gamma(1-s)} \\ &= \frac{\zeta(s)}{2(2\pi)^{s-1} \sin\frac{s\pi}{2}}\, \frac{\Gamma(s) \sin s\pi}{\pi} \\ &= \frac{2}{(2\pi)^s} \cos\frac{s\pi}{2}\, \Gamma(s)\, \zeta(s).\end{aligned}\]

\setcounter{footnote}{0}\PaperStart{17}{16. On the existence of the non-real zeros of ζ(s) and the representation of the entire function (s-1)ζ(s) as a product.}
\PartTitle{Chapter Sixteen.}{On the existence of the \Example{90}non-real zeros of $\zeta(s)$ and the representation of the entire function $(s-1)\zeta(s)$ as a product.}

\Sect{73}{§~73.\SourceMark{73}}{Lemma on the real part of an analytic function.}{§ 73. Lemma on the real part of an analytic function.}

\textbf{Theorem:} {\itshape Let the analytic function $F(s)$ be regular for $|s - s_0| \leq r$, and let $A$ be the maximum of $\Re F(s)$ for $|s - s_0| = r$, that is, for $|s - s_0| \leq r$. Set
\[F(s_0) = \beta + \gamma i,\]
that is,
\[\begin{aligned} \Re F(s_0) &= \beta, \\ \Im F(s_0) &= \gamma.\end{aligned}\]
Let
\[0 < \varrho < r.\]
\Pg{300}Then for $|s - s_0| \leq \varrho$ we have
\[|F(s)| \leq |\gamma| + |\beta| \frac{r+\varrho}{r-\varrho} + 2A \frac{\varrho}{r-\varrho}\]
and
\[|\Re F(s)| \leq |\beta| \frac{r+\varrho}{r-\varrho} + 2A \frac{\varrho}{r-\varrho}.\]
\par}

\textbf{Proof:} 1. If $F(s)$ is constant, then
\[\begin{aligned} \beta &= A, \\ |\Re F(s)| &= |\beta| \\ &= |\beta| \frac{r+\varrho}{r-\varrho} - 2|\beta| \frac{\varrho}{r-\varrho} \\ &\leq |\beta| \frac{r+\varrho}{r-\varrho} + 2A \frac{\varrho}{r-\varrho}, \\ |F(s)| &\leq |\gamma| + |\Re F(s)| \\ &\leq |\gamma| + |\beta| \frac{r+\varrho}{r-\varrho} + 2A \frac{\varrho}{r-\varrho}.\end{aligned}\]

2. If $F(s)$ is not constant, then, as we know,
\[\beta < A,\]
so the function
\[\begin{aligned} H(s) &= \frac{F(s) - \beta - \gamma i}{F(s) + \beta - \gamma i - 2A} \\ &= \frac{F(s) - A - (\beta + \gamma i - A)}{F(s) - A + (\beta - \gamma i - A)}\end{aligned}\]
is regular for $|s - s_0| \leq r$, since if the denominator vanished we would have
\[\begin{aligned} 0 &= \Re F(s) - A + \beta - A \\ &\leq A - A + \beta - A, \\ A &\leq \beta.\end{aligned}\]
Further,
\[H(s_0) = 0\]
and, for $|s - s_0| \leq r$,
\[|H(s)| \leq 1;\]
to see the latter, note that if $\bar{z}_0$ denotes the conjugate of $z_0$, then
\[z = u + vi, \quad u \leq 0\]
together with
\[z_0 = u_0 + v_0 i, \quad u_0 < 0\]
\Pg{301}implies
\[\begin{aligned} \left| \frac{z - z_0}{z + \bar{z}_0} \right|^2 &= \frac{(u - u_0)^2 + (v - v_0)^2}{(u + u_0)^2 + (v - v_0)^2} \\ &\leq 1,\end{aligned}\]
since the denominator is the numerator plus $4uu_0$.

Consequently
\[\frac{H(s)}{s - s_0}\]
is regular for $|s - s_0| \leq r$, and for $|s - s_0| = r$ we have
\[\left| \frac{H(s)}{s - s_0} \right| \leq \frac{1}{r};\]
hence, if $0 < \varrho < r$, then\footnote{This is the main trick in the proof.} for $|s - s_0| = \varrho$ we have
\FA{73-1}\[\begin{aligned} \left| \frac{H(s)}{s - s_0} \right| &\leq \frac{1}{r}, \\ |H(s)| &\leq \frac{\varrho}{r}.\end{aligned} \tag{1}\]
Thus \FR{73-1}{(1)} also holds for $|s - s_0| \leq \varrho$.

Now by the definition of $H(s)$,
\FA{73-2}\[\begin{aligned} F(s) &= \frac{\beta + \gamma i + (\beta - \gamma i - 2A) H(s)}{1 - H(s)} \\ &= \beta + \gamma i - \frac{2(A - \beta) H(s)}{1 - H(s)},\end{aligned} \tag{2}\]
so for $|s - s_0| \leq \varrho$ we have
\[\begin{aligned} |F(s)| &\leq |\beta| + |\gamma| + \frac{2(A - \beta) \frac{\varrho}{r}}{1 - \frac{\varrho}{r}} \\ &\leq |\beta| + |\gamma| + \frac{2A\varrho}{r - \varrho} + \frac{2|\beta|\varrho}{r - \varrho} \\ &= |\gamma| + |\beta| \frac{r+\varrho}{r-\varrho} + 2A \frac{\varrho}{r-\varrho}.\end{aligned}\]

On the other hand, from \FR{73-2}{(2)} we can go on as follows:
\[\begin{aligned} \Re F(s) &= \beta - 2(A - \beta) \Re \left( \frac{H(s)}{1 - H(s)} \right), \\ |\Re F(s)| &\leq |\beta| + 2(A - \beta) \left| \frac{H(s)}{1 - H(s)} \right| \\ &\leq |\beta| + 2(A + |\beta|) \frac{\frac{\varrho}{r}}{1 - \frac{\varrho}{r}} \\ &= |\beta| \frac{r+\varrho}{r-\varrho} + 2A \frac{\varrho}{r-\varrho}.\end{aligned}\]

\Pg{302}In particular, for $\varrho = \frac{r}{2}$ the theorem just proved gives
\FA{73-3}\[|F(s)| \leq |\gamma| + 3|\beta| + 2A, \tag{3}\]
that is: if we know an upper estimate for $\Re F(s)$ on the circle $|s - s_0| = r$ and the value of the function at the center, we have an upper estimate for the absolute value (that is, in addition to the given upper estimate for the real part, a lower estimate for the real part and an upper and a lower estimate for the imaginary part) on the circle $|s - s_0| = \frac{r}{2}$.

Among the consequences I single out the following

\textbf{Theorem:} {\itshape Let $F(s)$ be an entire function; let the constant $\Theta$ be such that on infinitely many circles $|s| = r$, including circles of arbitrarily large radius, we have throughout (that is, for all the corresponding \Example{5}amplitudes)
\[\Re F(s) < ar^{\Theta},\]
where $a$ is another constant. Then $F(s)$ is an entire rational function whose degree does not exceed $\Theta$.\par}

In particular, if $\Theta < 1$, the theorem says that $F(s)$ is a constant.

\textbf{Proof:} By \FR{73-3}{(3)}, for those infinitely many $r$, among which there are arbitrarily large ones, our assumption
\[\begin{aligned} A &= A(r) \\ &< ar^{\Theta}\end{aligned}\]
gives on the circle $|s| = \frac{r}{2}$
\[|F(s)| < |\gamma| + 3|\beta| + 2ar^{\Theta},\]
and hence, in the expansion
\FA{73-4}\[\begin{aligned} F(s) &= \sum\limits_{n=0}^{\infty} e_n s^n \\ |e_n| &< \frac{|\gamma| + 3|\beta| + 2ar^{\Theta}}{\left( \frac{r}{2} \right)^n}.\end{aligned} \tag{4}\]
Thus for every $n > \Theta$, since the right-hand side of \FR{73-4}{(4)} is arbitrarily small for all sufficiently large $r$ and the left-hand side is independent of $r$, we must have
\[e_n = 0;\]
that is, $F(s)$ is an entire rational function of degree $\leq \Theta$.

\Sect{74}{\Pg{303}§~74.\SourceMark{74}}{Lemmas from the theory of entire transcendental functions.}{§ 74. Lemmas from the theory of entire transcendental functions.}

\textbf{Theorem:} {\itshape Let $\xi_1$, $\xi_2, \cdots$ be a sequence of infinitely many complex numbers\footnote{Repeated numbers are to be counted as often as they occur.}, none of which is $0$, such that, if we set
\[|\xi_\nu| = r_\nu,\]
the series
\[\sum\limits_{\nu=1}^{\infty} \frac{1}{r_\nu^\eta}\]
converges for all $\eta > \vartheta$, where $\vartheta < 1$, so that
\[h(x) = \prod\limits_{\nu=1}^{\infty} \left(1 - \frac{x}{\xi_\nu}\right)\]
is an entire function. Then for every $\Theta > \vartheta$ there are infinitely many circles $|x| = r$, including circles of arbitrarily large radius, on which we have throughout
\[|h(x)| > e^{-r^\Theta}.\]
\par}

Put another way: For every $\Theta > \vartheta$ and every $\omega$, there is an $r = r(\Theta, \omega) > \omega$ with the stated property.

\textbf{Proof:} We may assume that the $\xi_\nu$ are arranged in order of increasing $r_\nu$:
\[0 < r_1 \leq r_2 \leq r_3 \leq \cdots.\]
By hypothesis, on setting
\[\eta = 1,\]
the series
\FA{74-1}\[\sum\limits_{n=1}^{\infty} \frac{1}{r_n} \tag{1}\]
converges; hence for infinitely many $n$ we have
\[r_{n+1} > r_n + 2,\]
that is, there is, time and again, an annulus of width $2$ centered at $0$ and free of roots. For if for all $n \geq N$ we had
\[r_{n+1} \leq r_n + 2,\]
\Pg{304}then for all $l \geq 0$ we would have
\[r_{N+l} \leq r_N + 2l,\]
so \FR{74-1}{(1)} would diverge.

Further, for all $r \geq \frac{r_1}{2}$ let $q = q(r)$ be defined as the least positive integer for which
\[r_q \leq 2r \leq r_{q+1}.\]
As $r$ increases, $q$ never decreases, and it becomes infinite with $r$. Since
\[\sum\limits_{n=1}^{\infty} \frac{1}{r_n^\eta}\]
converges for all $\eta > \vartheta$, we have\footnote{That the convergence of $\sum\limits_{n=1}^{\infty} a_n$ with $a_n \geq a_{n+1}$, $a_n > 0$ implies
\[\lim\limits_{n=\infty} n\,a_n = 0\]
follows at once from
\[\sum\limits_{\nu=\frac{n}{2}}^{n} a_\nu \geq \sum\limits_{\nu=\frac{n}{2}}^{n} a_n = \left(n - \left[\frac{n}{2}\right] + 1\right) a_n > \frac{1}{2}\, n a_n.\]
}, for every $\eta > \vartheta$,
\[\lim\limits_{n=\infty} \frac{n}{r_n^\eta} = 0.\]
Thus given $\eta > \vartheta$, from a certain $n$ on we have
\[n < r_n^\eta;\]
hence from a certain $r$ on we have
\[\begin{aligned} q &< r_q^\eta \\ &\leq (2r)^\eta.\end{aligned}\]

Now we are given a
\[\Theta > \vartheta;\]
I take $\eta$ to be any number for which
\[\eta < 1\]
and
\[\vartheta < \eta < \Theta\]
hold. Then there are infinitely many $r$, including arbitrarily large ones, for which the following four conditions \Pg{305}hold:
\[r > \frac{1}{2},\]
\[q < (2r)^\eta,\]
\FA{74-2}\[(2r)^\eta \log(2r) + (2r)^\eta \sum\limits_{\nu=1}^{\infty} \frac{1}{r_\nu^\eta} < r^\Theta, \tag{2}\]
\[|x - \xi_\nu| > 1 \text{ for } |x| = r \text{ and all } \nu \geq 1.\]
For the first three of these conditions are satisfied for all sufficiently large $r$, and the fourth for every
\[r = \frac{r_n + r_{n+1}}{2}\]
when
\[r_{n+1} > r_n + 2,\]
which, as we saw above, happens infinitely often.

For each such $r$, let the product
\[h(x) = \prod\limits_{\nu=1}^{\infty} \left(1 - \frac{x}{\xi_\nu}\right),\]
where $|x| = r$, be split into two parts at $\nu = q$:
\[\begin{aligned} h(x) &= \prod\limits_{\nu=1}^{q} \left(1 - \frac{x}{\xi_\nu}\right) \prod\limits_{\nu=q+1}^{\infty} \left(1 - \frac{x}{\xi_\nu}\right) \\ &= \prod\nolimits_1 \prod\nolimits_2.\end{aligned}\]

For every factor in $\prod\nolimits_1$ we have
\[\begin{aligned} \left|1 - \frac{x}{\xi_\nu}\right| &= \frac{|x - \xi_\nu|}{|\xi_\nu|} \\ &> \frac{1}{|\xi_\nu|} \\ &= \frac{1}{r_\nu};\end{aligned}\]
thus
\[\begin{aligned} \left|\prod\nolimits_1\right| &> \frac{1}{r_1 \cdots r_q} \\ &\geq \frac{1}{r_q^q} \\ &\geq \frac{1}{(2r)^q} \\ &> \frac{1}{(2r)^{(2r)^\eta}} \\ &= e^{-(2r)^\eta \log(2r)}.\end{aligned}\]

\Pg{306}In $\prod\nolimits_2$, by the definition of $q$, we have
\[\begin{aligned} \left|\frac{x}{\xi_\nu}\right| &= \frac{r}{r_\nu} \\ &\leq \frac{r}{r_{q+1}} \\ &\leq \frac{1}{2},\end{aligned}\]
so, since for $0 < u \leq \frac{1}{2}$ we have
\[\begin{aligned} 1 - u &= e^{-u-\frac{u^2}{2}-\frac{u^3}{3}-\cdots} \\ &> e^{-u-u^2-u^3-\cdots} \\ &= e^{-\frac{u}{1-u}} \\ &\geq e^{-2u},\end{aligned}\]
it follows that
\[\begin{aligned} \left|1 - \frac{x}{\xi_\nu}\right| &\geq 1 - \frac{r}{r_\nu} \\ &> e^{-2\frac{r}{r_\nu}};\end{aligned}\]
hence
\[\begin{aligned} \left|\prod\nolimits_2\right| &> e^{-2r\sum\limits_{\nu=q+1}^{\infty} \frac{1}{r_\nu}} \\ &= e^{-2r\sum\limits_{\nu=q+1}^{\infty} \frac{1}{r_\nu^\eta} \frac{1}{r_\nu^{1-\eta}}} \\ &> e^{-\frac{2r}{r_{q+1}^{1-\eta}} \sum\limits_{\nu=q+1}^{\infty} \frac{1}{r_\nu^\eta}} \\ &> e^{-\frac{2r}{(2r)^{1-\eta}} \sum\limits_{\nu=1}^{\infty} \frac{1}{r_\nu^\eta}} \\ &= e^{-(2r)^\eta \sum\limits_{\nu=1}^{\infty} \frac{1}{r_\nu^\eta}}, \\ |h(x)| &= \left|\prod\nolimits_1\right| \left|\prod\nolimits_2\right| \\ &> e^{-(2r)^\eta \log(2r) - (2r)^\eta \sum\limits_{\nu=1}^{\infty} \frac{1}{r_\nu^\eta}},\end{aligned}\]
and thus by \FR{74-2}{(2)}
\[|h(x)| > e^{-r^\Theta},\]
which was to be proved.

\Pg{307}\textbf{Theorem:} {\itshape Let $g(x)$ be an entire, nonrational function, and let
\[g(0) \neq 0.\]
Suppose there is a $\vartheta < 1$ such that for all $r \geq 0$ and all real $\varphi$ we have
\FA{74-3}\[|g(re^{\varphi i})| < Be^{r^{\vartheta}}, \tag{3}\]
where $B$ denotes a constant. Then $g(x)$ has infinitely many zeros $\xi_1, \xi_2, \cdots$, for which
\[\sum\limits_{\nu=1}^{\infty} \frac{1}{|\xi_\nu|}\]
converges, and moreover
\[g(x) = g(0) \prod\limits_{\nu=1}^{\infty} \left(1 - \frac{x}{\xi_\nu}\right).\]
\par}

In short, hypothesis \FR{74-3}{(3)} says that on the circle $|x| = r$ we have uniformly
\[g(x) = O(e^{r^{\vartheta}});\]
of course $\vartheta$ must therefore be positive, since otherwise $g(x)$ would be constant.

\textbf{Proof:} 1. Suppose $g(x)$ has no zeros or finitely many zeros. Then in the first case
\[g(x) = e^{k(x)},\]
and in the second
\[g(x) = e^{k(x)} \prod\limits_{\nu=1}^{n} \left(1 - \frac{x}{\xi_\nu}\right),\]
where $k(x)$ is an entire function. In either case, for all sufficiently large $r$ we have
\[|g(x)| \geq |e^{k(x)}| \cdot 1,\]
so
\[\begin{aligned} e^{\Re k(x)} &\leq |g(x)| \\ &< Be^{r^{\vartheta}}, \\ \Re k(x) &< \log B + r^{\vartheta},\end{aligned}\]
and thus for all sufficiently large $r$,
\[\Re k(x) < 2r^{\vartheta}.\]
By the theorem at the end of the \Go{\Here-s-73}{preceding section}, whose hypotheses are met here over an even wider range than necessary (for all sufficiently large $r$ instead of only for suitably chosen arbitrarily large $r$), it follows from
\[\vartheta < 1\]
\Pg{308}that $k(x)$ is a constant; that is, $g(x)$ would be an entire rational function, contrary to the hypothesis.

2. Thus $g(x)$ has infinitely many zeros. I first show that
\[\sum\limits_{\nu=1}^{\infty} \frac{1}{|\xi_\nu|}\]
converges, and indeed that
\[\sum\limits_{\nu=1}^{\infty} \frac{1}{|\xi_\nu|^{\eta}}\]
converges for all $\eta > \vartheta$. Let the zeros be arranged in order of increasing absolute value; that is, on setting
\[|\xi_\nu| = r_\nu,\]
let
\[0 < r_1 \leq r_2 \leq \cdots.\]
Let $n$ be any integer $\geq 1$. If we set
\[\left(1 - \frac{x}{\xi_1}\right) \cdots \left(1 - \frac{x}{\xi_n}\right) = G(x),\]
then
\[\frac{g(x)}{G(x)}\]
is an entire function. On the circle
\[|x| = 3r_n,\]
we have by hypothesis
\[|g(x)| < Be^{(3r_n)^{\vartheta}},\]
and further
\[\begin{aligned} |G(x)| &= \prod\limits_{\nu=1}^{n} \left|1 - \frac{x}{\xi_\nu}\right| \\ &\geq \prod\limits_{\nu=1}^{n} \left(\frac{3r_n}{r_\nu} - 1\right) \\ &\geq \prod\limits_{\nu=1}^{n} (3 - 1) \\ &= 2^n,\end{aligned}\]
hence
\[\left|\frac{g(x)}{G(x)}\right| < \frac{Be^{(3r_n)^{\vartheta}}}{2^n};\]
\Pg{309}now
\[|g(0)| = \left|\frac{g(0)}{G(0)}\right|\]
is no greater than the maximum of
\[\left|\frac{g(x)}{G(x)}\right|\]
for
\[|x| = 3r_n,\]
so
\[\begin{aligned} |g(0)| &< B \frac{e^{(3r_n)^{\vartheta}}}{2^n}, \\ n \log 2 + \log |g(0)| - \log B &< (3r_n)^{\vartheta}.\end{aligned}\]
Thus for all $n$ from a certain point on we have
\[\begin{aligned} (3r_n)^{\vartheta} &> \frac{n}{2}, \\ r_n^{\vartheta} &> \frac{n}{3^{\vartheta} \cdot 2} \\ &> \frac{n}{6}, \\ \frac{1}{r_n} &< \left(\frac{6}{n}\right)^{\frac{1}{\vartheta}}.\end{aligned}\]
For $\eta > \vartheta$, from that point on we have
\[\frac{1}{r_n^{\eta}} < \frac{6^{\frac{\eta}{\vartheta}}}{n^{\frac{\eta}{\vartheta}}},\]
so
\[\sum\limits_{n=1}^{\infty} \frac{1}{r_n^{\eta}}\]
converges.

In particular
\[\sum\limits_{n=1}^{\infty} \frac{1}{r_n}\]
converges, so
\[g(x) = e^{k(x)} \prod\limits_{\nu=1}^{\infty} \left(1 - \frac{x}{\xi_\nu}\right),\]
\Pg{310}where $k(x)$ is an entire function. It remains to prove that $k(x)$ is constant and hence that
\[e^{k(x)} = g(0).\]

Choose $\Theta$ so that
\[\vartheta < \Theta < 1;\]
then by the first theorem of this section we can find a family of circles $|x| = r$ with radii increasing to infinity on which
\[\left|\prod\limits_{\nu=1}^{\infty} \left(1 - \frac{x}{\xi_\nu}\right)\right| > e^{-r^{\Theta}};\]
on these circles we have
\[\begin{aligned} Be^{r^{\vartheta}} &> |g(x)| \\ &= e^{\Re k(x)} \left|\prod\limits_{\nu=1}^{\infty} \left(1 - \frac{x}{\xi_\nu}\right)\right| \\ &> e^{\Re k(x)} e^{-r^{\Theta}}, \\ \Re k(x) &< \log B + r^{\vartheta} + r^{\Theta}.\end{aligned}\]
Thus for infinitely many $r$, including arbitrarily large ones, we have on the circle $|x| = r$
\[\Re k(x) < 2r^{\Theta}.\]
So by the last theorem of \Go{\Here-s-73}{§~73}, $k(x)$ is constant, which proves the assertion
\[g(x) = g(0) \prod\limits_{\nu=1}^{\infty} \left(1 - \frac{x}{\xi_\nu}\right).\]

\Sect{75}{§~75.\SourceMark{75}}{The representation of the particular entire function $\Xi(\sqrt{x})$ as a product.}{§ 75. The representation of the particular entire function Ξ(√x) as a product.}

I claim that the hypotheses of the theorem just proved are met by the entire function $g(x)$ that was related to $\zeta(s)$ in \Go{\Here-s-71}{§~71} by the equations
\[\begin{aligned} s &= \frac{1}{2} + zi, \\ \frac{s(s-1)}{2} \zeta(s) \Gamma\left(\frac{s}{2}\right) \pi^{-\frac{s}{2}} &= \Xi(z), \\ z^2 &= x, \\ \Xi(z) &= g(x),\end{aligned}\]
\Pg{311}that is, by
\[s = \frac{1}{2} + \sqrt{x}\, i\]
and
\FA{75-1}\[\frac{s(s-1)}{2}\, \zeta(s)\, \Gamma\left(\frac{s}{2}\right) \pi^{-\frac{s}{2}} = g(x). \tag{1}\]
To each $x \neq 0$ there correspond two distinct values of $s$ whose sum is 1; but then the left-hand side of \FR{75-1}{(1)} does have the same value for two such $s$.

It was already established in \Go{\Here-s-71}{§~71} that $g(x)$ is an entire transcendental function, not a rational one, and that
\[g(0) \neq 0.\]
So I have to verify that there are a $\vartheta < 1$ and a $B$ such that
\FA{75-2}\[|g(x)| < Be^{r^{\vartheta}} \tag{2}\]
holds identically, where we have set
\[r = |x|.\]
For every $\vartheta > \frac{1}{2}$ (with a suitable choice of the corresponding $B$), we will find that \FR{75-2}{(2)} holds, that is, that
\[g(x) = O(e^{r^{\vartheta}}).\]

Let us assume at once that $|x| = r > 10$. Since the left-hand side of \FR{75-1}{(1)} has the same value for both values
\[s = \frac{1}{2} + \sqrt{x}\, i\]
corresponding to $x$, I choose $s$ so that
\[\sigma \geq \frac{1}{2},\]
which I can always do. Moreover,
\[\begin{aligned} |s| &\geq \sqrt{|x|} - \frac{1}{2} \\ &> 2\end{aligned}\]
and
\[\begin{aligned} |s| &\leq \frac{1}{2} + \sqrt{|x|} \\ &= \frac{1}{2} + \sqrt{r} \\ &< 2\sqrt{r},\end{aligned}\]
so, since $\sigma \geq \frac{1}{2} > 0$,
\[|\zeta(s)| = \left| 1 + \frac{1}{s-1} - s \sum\limits_{n=1}^{\infty} \int\limits_{0}^{1} \frac{u\,du}{(n+u)^{s+1}} \right|\]
\Pg{312}\[\begin{aligned}{}&< 1 + \frac{1}{2-1} + 2\sqrt{r} \sum\limits_{n=1}^{\infty} \frac{1}{n^{\frac{3}{2}}} \\ &< a_1 \sqrt{r}.\end{aligned}\]
Further, for $\sigma \geq \frac{1}{2}$ we have
\[\begin{aligned} \left| \Gamma\left(\frac{s}{2}\right) \right| &= \left| \int\limits_{0}^{\infty} e^{-u} u^{\frac{s}{2}-1}\, du \right| \\ &\leq \int\limits_{0}^{\infty} e^{-u} u^{\frac{\sigma}{2}-1}\, du \\ &= \int\limits_{0}^{1} e^{-u} u^{\frac{\sigma}{2}-1}\, du + \int\limits_{1}^{\infty} e^{-u} u^{\frac{\sigma}{2}-1}\, du \\ &< \int\limits_{0}^{1} e^{-u} u^{-\frac{3}{4}}\, du + \int\limits_{1}^{\infty} e^{-u} u^{\sigma-1}\, du \\ &< a_2 + \int\limits_{1}^{\infty} e^{-u} u^{[\sigma]}\, du \\ &< a_2 + \Gamma([\sigma]+1) \\ &= a_2 + [\sigma]!,\end{aligned}\]
so for $\frac{1}{2} \leq \sigma < 1$ we have
\[\left| \Gamma\left(\frac{s}{2}\right) \right| < a_2 + 1,\]
and for $\sigma \geq 1$,
\[\begin{aligned} \left| \Gamma\left(\frac{s}{2}\right) \right| &< a_2 + [\sigma]^{[\sigma]} \\ &\leq a_2 + \sigma^{\sigma}.\end{aligned}\]
Putting the two cases together, for $\sigma \geq \frac{1}{2}$ we have
\[\left| \Gamma\left(\frac{s}{2}\right) \right| < a_3 + \sigma^{\sigma}.\]
In our domain $|x| = r > 10$, $\sigma \geq \frac{1}{2}$, we therefore have
\[\begin{aligned} \left| \Gamma\left(\frac{s}{2}\right) \right| &< a_3 + |s|^{\sigma} \\ &< a_3 + (2\sqrt{r})^{\sigma} \\ &\leq a_3 + (2\sqrt{r})^{|s|} \\ &< a_3 + (2\sqrt{r})^{2\sqrt{r}} \\ &= a_3 + e^{2\sqrt{r}\,(\log 2 + \frac{1}{2} \log r)},\end{aligned}\]
\Pg{313}so for every $\delta > 0$,
\[\left| \Gamma\left(\frac{s}{2}\right) \right| < a_4 e^{r^{\frac{1}{2}+\delta}}.\]
Hence for $r > 10$ we have
\[\begin{aligned} |g(x)| &= \left| \frac{s(s-1)}{2}\, \zeta(s)\, \Gamma\left(\frac{s}{2}\right) \pi^{-\frac{s}{2}} \right| \\ &< \frac{2\sqrt{r}(2\sqrt{r}+1)}{2}\, a_1 \sqrt{r}\, a_4 e^{r^{\frac{1}{2}+\delta}} \pi^{-\frac{1}{4}} \\ &< a_5 e^{r^{\frac{1}{2}+2\delta}},\end{aligned}\]
that is, for $\vartheta > \frac{1}{2}$,
\[g(x) = O\left(e^{r^{\vartheta}}\right).\]
Thus by the last theorem of \Go{\Here-s-74}{§~74} the function $g(x)$ has infinitely many zeros, and
\[g(x) = g(0) \prod\limits_{\nu=1}^{\infty} \left(1 - \frac{x}{\xi_{\nu}}\right),\]
with
\[\sum\limits_{\nu=1}^{\infty} \frac{1}{|\xi_{\nu}|}\]
convergent, and indeed
\[\sum\limits_{\nu=1}^{\infty} \frac{1}{|\xi_{\nu}|^{\eta}}\]
convergent for all $\eta > \frac{1}{2}$.

\Sect{76}{§~76.\SourceMark{76}}{The representation of $(s-1)\zeta(s)$ as a product.}{§ 76. The representation of (s-1)ζ(s) as a product.}

Since the complex zeros
\[\varrho = \beta + \gamma i\]
of $\zeta(s)$ are related to the zeros $\xi = \xi_{\nu}$ of $g(x)$ by the equation
\[\varrho = \frac{1}{2} + \sqrt{\xi}\, i,\]
with two $\varrho$ corresponding to each $\xi$, and since
\[|\varrho| \geq \sqrt{|\xi|} - \frac{1}{2},\]
\Pg{314}we have proved that $\zeta(s)$ has infinitely many complex zeros $\varrho$ in the strip
\[0 \leq \sigma \leq 1,\]
for which
\[\sum\limits_{\varrho} \frac{1}{|\varrho|^2}\]
converges, and indeed
\[\sum\limits_{\varrho} \frac{1}{|\varrho|^{\varkappa}}\]
converges for all $\varkappa > 1$\footnote{Incidentally, it will turn out later that
\[\sum\limits_{\varrho} \frac{1}{|\varrho|}\]
diverges.}.

Further,
\[\begin{aligned} \zeta(s) &= \frac{2}{s(s-1)} \frac{1}{\Gamma\left(\frac{s}{2}\right)} \pi^{\frac{s}{2}} g(x) \\ &= \frac{1}{s-1} \frac{1}{\Gamma\left(\frac{s}{2}+1\right)} \pi^{\frac{s}{2}} g(-(s-\tfrac{1}{2})^2) \\ &= \frac{1}{s-1} \frac{1}{\Gamma\left(\frac{s}{2}+1\right)} \pi^{\frac{s}{2}} g(0) \prod\limits_{\nu=1}^{\infty} \left(1 + \frac{(s-\frac{1}{2})^2}{\xi_{\nu}}\right) \\ &= \frac{1}{s-1} \frac{1}{\Gamma\left(\frac{s}{2}+1\right)} \pi^{\frac{s}{2}} g(0) \prod\limits_{\nu=1}^{\infty} \left(1 + \frac{s-\frac{1}{2}}{-\sqrt{\xi_{\nu}}\, i}\right) \left(1 + \frac{s-\frac{1}{2}}{\sqrt{\xi_{\nu}}\, i}\right),\end{aligned}\]
where $-\sqrt{\xi_{\nu}}$ and $\sqrt{\xi_{\nu}}$ denote the two values in either order. If we denote the roots of $\zeta(s)$ other than $-2$, $-4$, $\cdots$ by $\varrho_1$, $\varrho_2$, $\cdots$, in an order such that $\frac{1}{2} \pm \sqrt{\xi_{\nu}}\, i$ occupy places $(2\nu-1)$ and $2\nu$, then
\[\begin{aligned} \prod\limits_{\nu=1}^{\infty} \left(1 + \frac{s-\frac{1}{2}}{-\sqrt{\xi_{\nu}}\, i}\right) \left(1 + \frac{s-\frac{1}{2}}{\sqrt{\xi_{\nu}}\, i}\right) &= \prod\limits_{\nu=1}^{\infty} \left(1 - \frac{s-\frac{1}{2}}{\varrho_{2\nu-1}-\frac{1}{2}}\right) \left(1 - \frac{s-\frac{1}{2}}{\varrho_{2\nu}-\frac{1}{2}}\right) \\ &= \prod\limits_{\nu=1}^{\infty} \frac{\varrho_{2\nu-1}-s}{\varrho_{2\nu-1}-\frac{1}{2}} \cdot \frac{\varrho_{2\nu}-s}{\varrho_{2\nu}-\frac{1}{2}} \\ &= \prod\limits_{n=1}^{\infty} \frac{\varrho_n-s}{\varrho_n-\frac{1}{2}} \\ &= \prod\limits_{n=1}^{\infty} \frac{\varrho_n}{\varrho_n-\frac{1}{2}} \left(1 - \frac{s}{\varrho_n}\right).\end{aligned}\]
\Pg{315}Since
\[\sum\limits_{\nu=1}^{\infty}\frac{1}{|\xi_\nu|}\]
converges and we have
\[\begin{aligned}\frac{1}{\varrho_{2\nu-1}}+\frac{1}{\varrho_{2\nu}}&=\frac{1}{\frac{1}{2}+\sqrt{\xi_\nu}\,i}+\frac{1}{\frac{1}{2}-\sqrt{\xi_\nu}\,i}\\&=\frac{1}{\frac{1}{4}+\xi_\nu},\end{aligned}\]
it follows that
\[\sum\limits_{n=1}^{\infty}\frac{1}{\varrho_n}\]
converges; since, further,
\[\sum\limits_{n=1}^{\infty}\frac{1}{|\varrho_n|^2}\]
converges, so does
\[\prod\limits_{n=1}^{\infty}\frac{1}{1-\frac{1}{2\varrho_n}}=\prod\limits_{n=1}^{\infty}\frac{\varrho_n}{\varrho_n-\frac{1}{2}},\]
and we have
\[\zeta(s)=\frac{c}{s-1}\,\frac{1}{\Gamma\left(\frac{s}{2}+1\right)}\,\pi^{\frac{s}{2}}\prod\limits_{n=1}^{\infty}\left(1-\frac{s}{\varrho_n}\right),\]
where the value of $\zeta(0)$ gives the constant $c$:
\[\begin{gathered}\zeta(0)=-\frac{1}{2}\\c=\frac{1}{2}.\end{gathered}\]

It is more convenient to write the product in a way that ensures it converges independently of the order of the factors. Adding the factors
\[e^{\frac{s}{\varrho_n}}\]
that do this requires adding the factor
\[e^{-s\sum\limits_{n=1}^{\infty}\frac{1}{\varrho_n}}\]
in front of the product, and thus gives
\FA{76-1}\[(s-1)\,\zeta(s)=\frac{1}{2}\,e^{bs}\,\frac{1}{\Gamma\left(\frac{s}{2}+1\right)}\prod\limits_{\varrho}\left(1-\frac{s}{\varrho}\right)e^{\frac{s}{\varrho}},\tag{1}\]
\Pg{316}where $b$ denotes a constant $\left(\frac{1}{2}\log\pi-\sum\limits_{n=1}^{\infty}\frac{1}{\varrho_n}\right)$ and $\varrho$ runs in any order through all the non-real roots $\beta+\gamma i$ of $\zeta(s)$. In view of
\[\begin{gathered}\frac{1}{\Gamma(s)}=e^{Cs}\,s\prod\limits_{n=1}^{\infty}\left(1+\frac{s}{n}\right)e^{-\frac{s}{n}},\\\begin{aligned}\frac{1}{\Gamma\left(\frac{s}{2}+1\right)}&=\frac{1}{\frac{s}{2}\,\Gamma\left(\frac{s}{2}\right)}\\&=e^{\frac{C}{2}s}\prod\limits_{n=1}^{\infty}\left(1+\frac{s}{2n}\right)e^{-\frac{s}{2n}}\end{aligned},\end{gathered}\]
the Weierstrass representation of the entire function $(s-1)\,\zeta(s)$ as a product is therefore
\[(s-1)\,\zeta(s)=\frac{1}{2}\,e^{Bs}\prod\limits_{n=1}^{\infty}\left(1+\frac{s}{2n}\right)e^{-\frac{s}{2n}}\prod\limits_{\varrho}\left(1-\frac{s}{\varrho}\right)e^{\frac{s}{\varrho}},\]
where we have set
\[B=b+\frac{C}{2}.\]

For applications, \FR{76-1}{(1)} is the most convenient. This relation further gives
\FA{76-2}\[\frac{\zeta'(s)}{\zeta(s)}=b-\frac{1}{s-1}-\frac{1}{2}\,\frac{\Gamma'\left(\frac{s}{2}+1\right)}{\Gamma\left(\frac{s}{2}+1\right)}+\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right),\tag{2}\]
where the sum on the right converges absolutely. At the zeros and the pole of $\zeta(s)$, both sides of \FR{76-2}{(2)} do indeed have a pole of the first order.

The value of the constant $b$ does not matter at all in what follows. But it is easy to determine. For at $s=0$ \FR{76-2}{(2)} gives
\[\begin{aligned}\frac{\zeta'(0)}{\zeta(0)}&=b+1-\frac{1}{2}\,\frac{\Gamma'(1)}{\Gamma(1)},\\-2\zeta'(0)&=b+1+\frac{1}{2}C,\end{aligned}\]
and the value of $\zeta'(0)$ follows easily from the functional equation
\[\zeta(1-s)=\frac{2}{(2\pi)^s}\cos\frac{s\pi}{2}\,\Gamma(s)\,\zeta(s);\]
\Pg{317}for this gives
\[-\frac{\zeta'(1-s)}{\zeta(1-s)}=-\log 2\pi-\frac{\pi}{2}\operatorname{tg}\frac{s\pi}{2}+\frac{\Gamma'(s)}{\Gamma(s)}+\frac{\zeta'(s)}{\zeta(s)},\]
and hence, since in a neighborhood of $s=1$ we have
\[\begin{aligned}\operatorname{tg}\frac{s\pi}{2}&=-\frac{2}{\pi}\,\frac{1}{s-1}+A_1(s-1)+A_3(s-1)^3+\cdots,\\\frac{\zeta'(s)}{\zeta(s)}&=-\frac{1}{s-1}+C+\cdots,\end{aligned}\]
we get
\[\begin{aligned}-\frac{\zeta'(0)}{\zeta(0)}&=-\log 2\pi-C+C,\\2\,\zeta'(0)&=-\log 2\pi,\\b&=\log 2\pi-1-\frac{1}{2}C.\end{aligned}\]

\setcounter{footnote}{0}\PaperStart{18}{17. Proof of the non-vanishing of ζ(s) in as large a part of the strip 0≤σ≤1 as possible.}
\PartTitle{Chapter Seventeen.}{Proof of the non-vanishing of $\zeta(s)$ in as large a part of the strip $0\leq\sigma\leq 1$ as possible.}

\Sect{77}{§~77.\SourceMark{77}}{Lemma on the gamma function.}{§ 77. Lemma on the gamma function.}

\textbf{Theorem:} {\itshape For $0\leq\sigma\leq 2$, $t\geq 2$, we have
\[\left|\frac{\Gamma'(s)}{\Gamma(s)}\right|<c_1+\log t,\]
and hence a fortiori
\[\left|\frac{\Gamma'(s)}{\Gamma(s)}\right|<c_2\log t.\]
\par}

The second estimate is enough for the applications immediately following.

\textbf{Proof:} From
\[\frac{1}{\Gamma(s)}=e^{Cs}\,s\prod\limits_{n=1}^{\infty}\left(1+\frac{s}{n}\right)e^{-\frac{s}{n}}\]
it follows that
\[\begin{aligned}-\frac{\Gamma'(s)}{\Gamma(s)}&=C+\frac{1}{s}+\sum\limits_{n=1}^{\infty}\left(\frac{1}{s+n}-\frac{1}{n}\right)\\&=C+\frac{1}{s}-s\sum\limits_{n=1}^{\infty}\frac{1}{n(s+n)}.\end{aligned}\]
\Pg{318}Hence for $0\leq\sigma\leq 2$, $t\geq 2$, we have
\[\begin{aligned}\left|\frac{\Gamma'(s)}{\Gamma(s)}\right|&<C+\frac{1}{2}+(\sigma+t)\sum\limits_{n=1}^{\infty}\frac{1}{n\sqrt{(\sigma+n)^2+t^2}}\\&<1+1+(2+t)\sum\limits_{n=1}^{\infty}\frac{1}{n\sqrt{n^2+t^2}}\\&<2+(2+t)\sum\limits_{n=1}^{t}\frac{1}{n\sqrt{t^2}}+(2+t)\sum\limits_{n=t+1}^{\infty}\frac{1}{n\sqrt{n^2}}\\&=2+\frac{2+t}{t}\sum\limits_{n=1}^{t}\frac{1}{n}+(2+t)\sum\limits_{n=t+1}^{\infty}\frac{1}{n^2}\\&=2+\left(1+O\left(\frac{1}{t}\right)\right)(\log t+O(1))+O\left(t\cdot\frac{1}{t}\right)\\&=\log t+O(1),\end{aligned}\]
which was to be proved.

\Sect{78}{§~78.\SourceMark{78}}{Proof of the non-vanishing of $\zeta(s)$ in a domain whose width is of order $\frac{1}{\log t}$.}{§ 78. Proof of the non-vanishing of ζ(s) in a domain whose width is of order 1/(log t).}

From equation \FR{76-2}{(2)} of \Go{\Here-s-76}{§~76} it follows that for $\sigma>1$,
\[\sum\limits_{p,m}\frac{\log p}{p^{ms}}=-b+\frac{1}{s-1}+\frac{1}{2}\,\frac{\Gamma'\left(\frac{s}{2}+1\right)}{\Gamma\left(\frac{s}{2}+1\right)}-\sum\limits_{\varrho}\left(\frac{1}{s-\varrho}+\frac{1}{\varrho}\right),\]
so on taking the real part we have
\FA{78-1}\[\left\{\begin{aligned}{}&\sum\limits_{p,m}\frac{\log p\cos(mt\log p)}{p^{m\sigma}}=-b+\frac{\sigma-1}{(\sigma-1)^2+t^2}\\&\quad+\frac{1}{2}\Re\left(\frac{\Gamma'\left(\frac{\sigma}{2}+1+\frac{t}{2}i\right)}{\Gamma\left(\frac{\sigma}{2}+1+\frac{t}{2}i\right)}\right)-\sum\limits_{\varrho}\left(\frac{\sigma-\beta}{(\sigma-\beta)^2+(t-\gamma)^2}+\frac{\beta}{\beta^2+\gamma^2}\right).\end{aligned}\right..\tag{1}\]

For $1<\sigma\leq 2$, $t\geq 4$, since
\[\begin{gathered}0<\frac{3}{2}<\frac{\sigma}{2}+1\leq 2,\\\frac{t}{2}\geq 2,\end{gathered}\]
\Pg{319}the theorem of \Go{\Here-s-77}{§~77} gives
\[\begin{aligned} \tfrac{1}{2}\Re\left(\frac{\Gamma'\left(\frac{\sigma}{2}+1+\frac{t}{2}i\right)}{\Gamma\left(\frac{\sigma}{2}+1+\frac{t}{2}i\right)}\right) &\leq \tfrac{1}{2}\left|\frac{\Gamma'\left(\frac{\sigma}{2}+1+\frac{t}{2}i\right)}{\Gamma\left(\frac{\sigma}{2}+1+\frac{t}{2}i\right)}\right| \\ &< \tfrac{1}{2}c_2\log\frac{t}{2} \\ &< c_2\log t;\end{aligned}\]
thus for $1<\sigma\leq 2$, $t\geq 2$, we have
\[\tfrac{1}{2}\Re\left(\frac{\Gamma'\left(\frac{\sigma}{2}+1+\frac{t}{2}i\right)}{\Gamma\left(\frac{\sigma}{2}+1+\frac{t}{2}i\right)}\right) < c_3\log t,\]
and hence by \FR{78-1}{(1)}, for $1<\sigma\leq 2$, $t\geq 2$,
\FA{78-2}\[\sum\limits_{p,m}\frac{\log p\cos(mt\log p)}{p^{m\sigma}} < c_4\log t-\sum\limits_{\varrho}\left(\frac{\sigma-\beta}{(\sigma-\beta)^2+(t-\gamma)^2}+\frac{\beta}{\beta^2+\gamma^2}\right). \tag{2}\]

Now every term in $\sum\limits_{\varrho}$ is $\geq 0$, since
\[0\leq\beta\leq 1;\]
so the whole sum is $\geq 0$, and consequently for $1<\sigma\leq 2$, $t\geq 2$, we have
\[\sum\limits_{p,m}\frac{\log p\cos(mt\log p)}{p^{m\sigma}} < c_4\log t\]
and
\FA{78-3}\[-\Re\left(\frac{\zeta'(\sigma+ti)}{\zeta(\sigma+ti)}\right) < c_4\log t. \tag{3}\]

Now let $\beta+\gamma i$ denote a particular zero of $\zeta(s)$ with $\gamma\geq 2$, and set $t=\gamma$ in \FR{78-2}{(2)}. Then $\sum\limits_{\varrho}$ has a term
\[\frac{\sigma-\beta}{(\sigma-\beta)^2}+\frac{\beta}{\beta^2+\gamma^2}\geq\frac{1}{\sigma-\beta};\]
since all the other terms are $\geq 0$, for $1<\sigma\leq 2$ we have
\[\sum\limits_{p,m}\frac{\log p\cos(m\gamma\log p)}{p^{m\sigma}} < c_4\log\gamma-\frac{1}{\sigma-\beta}\]
and
\[\frac{1}{\sigma-\beta} < c_4\log\gamma-\sum\limits_{p,m}\frac{\log p\cos(m\gamma\log p)}{p^{m\sigma}},\]
where $c_4$ is thus independent of the particular ordinate $\gamma$ ($\geq 2$) of the zero.

Now identically
\[-\cos\varphi\leq\tfrac{3}{4}+\tfrac{1}{4}\cos 2\varphi;\]
\Pg{320}so for $1<\sigma\leq 2$ and all zeros $\beta+\gamma i$ with $\gamma\geq 2$ we have
\[\begin{aligned} \frac{1}{\sigma-\beta} &< c_4\log\gamma+\tfrac{3}{4}\sum\limits_{p,m}\frac{\log p}{p^{m\sigma}}+\tfrac{1}{4}\sum\limits_{p,m}\frac{\log p\cos(2m\gamma\log p)}{p^{m\sigma}} \\ &= c_4\log\gamma-\tfrac{3}{4}\frac{\zeta'(\sigma)}{\zeta(\sigma)}-\tfrac{1}{4}\Re\left(\frac{\zeta'(\sigma+2\gamma i)}{\zeta(\sigma+2\gamma i)}\right).\end{aligned}\]

By \FR{78-3}{(3)} we have
\[\begin{aligned} -\tfrac{1}{4}\Re\left(\frac{\zeta'(\sigma+2\gamma i)}{\zeta(\sigma+2\gamma i)}\right) &< \tfrac{1}{4}c_4\log(2\gamma) \\ &< c_5\log\gamma.\end{aligned}\]
Further, for $1<\sigma\leq 2$ we have
\[-\frac{\zeta'(\sigma)}{\zeta(\sigma)} < \frac{1}{\sigma-1}+c_6;\]
hence for $1<\sigma\leq 2$ we have
\FA{78-4}\[\frac{1}{\sigma-\beta} < \tfrac{3}{4}\frac{1}{\sigma-1}+c_7\log\gamma. \tag{4}\]

\FR{78-4}{(4)} first tells us once more (as we already learned much more simply in \Go{\Here-s-45}{§~45}) that
\[\beta<1;\]
indeed, if
\[\beta=1,\]
\FR{78-4}{(4)} could no longer hold for small $\sigma-1$.

Further, if we set
\[\sigma=1+\frac{g}{\log\gamma},\]
where
\[0<\frac{g}{\log 2}\leq 1\]
(so that
\[1<\sigma\leq 2\text{)}\] and the constant $g$ is still to be specified more precisely, then \FR{78-4}{(4)} gives
\[\frac{1}{1-\beta+\frac{g}{\log\gamma}} < \left(\frac{3}{4g}+c_7\right)\log\gamma,\]
\[1-\beta+\frac{g}{\log\gamma} > \frac{1}{\frac{3}{4g}+c_7}\frac{1}{\log\gamma},\]
\[\begin{aligned} 1-\beta &> \left(\frac{1}{\frac{3}{4g}+c_7}-g\right)\frac{1}{\log\gamma} \\ &= \frac{\frac{1}{4}-c_7g}{\frac{3}{4g}+c_7}\frac{1}{\log\gamma}.\end{aligned}\]
\Pg{321}For all sufficiently small $g$, the factor multiplying $\frac{1}{\log \gamma}$ on the right is positive; and this proves the \textbf{theorem}:

{\itshape There is a positive constant $a$ such that for
\[\begin{gathered} t \geq 2, \quad \sigma \geq 1 - \frac{1}{a} \frac{1}{\log t} \\ \zeta(s) \neq 0.\end{gathered}\]
\par}

\Sect{79}{§~79.\SourceMark{79}}{A more precise estimate of the constant $a$.}{§ 79. A more precise estimate of the constant a.}

The proof of the prime number theorem in Chapter Twelve already suggests\footnote{This is not self-evident, since at that point we required in the domain not only
\[\zeta(s) \neq 0\]
but also a particular upper estimate for $\left|\frac{\zeta'(s)}{\zeta(s)}\right|$.} that the smaller the constant $a$ in the preceding theorem, the more precise the estimate for the prime-counting function $\pi(x)$ will be; the lower bound 2 for $t$ can safely be replaced by any larger number $t_0$. So we seek as small an $a$ as possible for which there is a $t_0$ such that for
\[\begin{gathered} t \geq t_0, \quad \sigma \geq 1 - \frac{1}{a} \frac{1}{\log t} \\ \zeta(s) \neq 0.\end{gathered}\]
In other words: we seek as small an $a$ as possible such that the domain
\[t \geq 2, \quad \sigma \geq 1 - \frac{1}{a} \frac{1}{\log t}\]
does not contain infinitely many zeros of $\zeta(s)$.

I am far from being able to give the greatest lower bound of the $a$ with this property, or even to say whether it is $> 0$ or $= 0$. But I will at least carry the investigation far enough to give a definite $a$ smaller than any that has appeared in the literature so far, and I will start at once from the general approach suggested by an arbitrary cosine inequality in the sense of \Go{\Here-s-65}{§~65}:
\[a_0 + a_1 \cos \varphi + \cdots + a_n \cos n\varphi \geq 0,\]
where
\[0 < a_0 < a_1, \; a_2 \geq 0, \; \cdots, \; a_n \geq 0.\]

\Pg{322}If I now apply the sharper version of the theorem in \Go{\Here-s-77}{§~77}, relation \FR{78-1}{(1)} of the \Go{\Here-s-78}{preceding section} gives, for $1 < \sigma \leq 2$, $t \geq 2$,
\FA{79-1}\[\sum\limits_{p,m} \frac{\log p \cos (m t \log p)}{p^{m\sigma}} < \frac{1}{2} \log t + b_1 - \sum\limits_{\varrho} \left( \frac{\sigma - \beta}{(\sigma - \beta)^2 + (t - \gamma)^2} + \frac{\beta}{\beta^2 + \gamma^2} \right), \tag{1}\]
and hence, to begin with,
\FA{79-2}\[- \Re \left( \frac{\zeta'(\sigma + ti)}{\zeta(\sigma + ti)} \right) < \frac{1}{2} \log t + b_1. \tag{2}\]

For $t = \gamma \geq 2$, where $\gamma$ is the ordinate of a $\varrho$, \FR{79-1}{(1)} further gives, in the interval $1 < \sigma \leq 2$,
\[\begin{gathered} \sum\limits_{p,m} \frac{\log p \cos (m\gamma \log p)}{p^{m\sigma}} < \frac{1}{2} \log \gamma + b_1 - \frac{1}{\sigma - \beta}, \\ \frac{1}{\sigma - \beta} < \frac{1}{2} \log \gamma + b_1 - \sum\limits_{p,m} \frac{\log p \cos (m\gamma \log p)}{p^{m\sigma}} \\ \leq \frac{1}{2} \log \gamma + b_1 + \sum\limits_{p,m} \frac{\log p \left( \frac{a_0}{a_1} + \frac{a_2}{a_1} \cos (2m\gamma \log p) + \cdots + \frac{a_n}{a_1} \cos (nm\gamma \log p) \right)}{p^{m\sigma}} \\ = \frac{1}{2} \log \gamma + b_1 - \frac{a_0}{a_1} \frac{\zeta'(\sigma)}{\zeta(\sigma)} - \frac{a_2}{a_1} \Re \left( \frac{\zeta'(\sigma + 2\gamma i)}{\zeta(\sigma + 2\gamma i)} \right) - \cdots - \frac{a_n}{a_1} \Re \left( \frac{\zeta'(\sigma + n\gamma i)}{\zeta(\sigma + n\gamma i)} \right).\end{gathered}\]
So, since $n$ is fixed, \FR{79-2}{(2)} gives for $1 < \sigma \leq 2$ the inequality
\[\begin{aligned} \frac{1}{\sigma - \beta} &< b_2 + \left( \frac{1}{2} + \frac{1}{2} \frac{a_2}{a_1} + \cdots + \frac{1}{2} \frac{a_n}{a_1} \right) \log \gamma + \frac{a_0}{a_1} \frac{1}{\sigma - 1} \\ &= b_2 + \frac{a_0}{a_1} \frac{1}{\sigma - 1} + \frac{a_1 + a_2 + \cdots + a_n}{2a_1} \log \gamma.\end{aligned}\]

If we set
\[\varkappa = \frac{a_0}{a_1}\]
and let $\lambda$ be any number $> \frac{a_1 + a_2 + \cdots + a_n}{2a_1}$, then for all sufficiently large ordinates $\gamma$ of zeros and for $1 < \sigma \leq 2$ we have
\FA{79-3}\[\frac{1}{\sigma - \beta} < \varkappa \frac{1}{\sigma - 1} + \lambda \log \gamma. \tag{3}\]

In this inequality put
\[\sigma = 1 + \frac{g}{\log \gamma},\]
where the positive constant $g$ is still to be chosen. For every $g$ we have $1 < \sigma \leq 2$ for all sufficiently large $\gamma$, so \FR{79-3}{(3)} can then be \Pg{323}applied:
\[\begin{aligned} \frac{1}{1 - \beta + \frac{g}{\log \gamma}} &< \left( \frac{\varkappa}{g} + \lambda \right) \log \gamma, \\ 1 - \beta + \frac{g}{\log \gamma} &> \frac{1}{\frac{\varkappa}{g} + \lambda} \frac{1}{\log \gamma}, \\ 1 - \beta &> \left( \frac{1}{\frac{\varkappa}{g} + \lambda} - g \right) \frac{1}{\log \gamma} \\ &= \frac{1 - \varkappa - \lambda g}{\frac{\varkappa}{g} + \lambda} \frac{1}{\log \gamma}.\end{aligned}\]

I now choose the constant $g$ so that
\[\frac{1 - \varkappa - \lambda g}{\frac{\varkappa}{g} + \lambda} = \frac{1}{\frac{\varkappa}{g} + \lambda} - g\]
is as large as possible. From
\[\begin{aligned} 0 &= \frac{d}{dg} \left( \frac{1}{\frac{\varkappa}{g} + \lambda} - g \right) \\ &= \frac{1}{\left( \frac{\varkappa}{g} + \lambda \right)^2} \frac{\varkappa}{g^2} - 1\end{aligned}\]
it follows that
\[\begin{aligned} \frac{\varkappa}{(\varkappa + \lambda g)^2} &= 1, \\ g &= \frac{\sqrt{\varkappa} - \varkappa}{\lambda},\end{aligned}\]
a positive quantity since
\[0 < a_0 < a_1.\]
The maximum is
\[\frac{1 - \sqrt{\varkappa}}{\lambda} - \frac{\sqrt{\varkappa} - \varkappa}{\lambda} = \frac{(1 - \sqrt{\varkappa})^2}{\lambda};\]
thus for all sufficiently large $\gamma (\gamma \geq t_0)$ we have
\[1 - \beta > \frac{(1 - \sqrt{\varkappa})^2}{\lambda} \frac{1}{\log \gamma}.\]
In other words: the $a$ in our problem may be any number
\[\begin{aligned}{}&> \frac{\frac{a_1 + a_2 + \cdots + a_n}{2a_1}}{\left( 1 - \sqrt{\frac{a_0}{a_1}} \right)^2} \\ &= \frac{a_1 + a_2 + \cdots + a_n}{2 (\sqrt{a_1} - \sqrt{a_0})^2}.\end{aligned}\]
\Pg{324}In the \Go{\Here-s-78}{preceding section} we had
\[\begin{gathered} n = 2, \; a_0 = 3, \; a_1 = 4, \; a_2 = 1, \\ \begin{aligned} \frac{a_1 + a_2}{2 (\sqrt{a_1} - \sqrt{a_0})^2} &= \frac{5}{2 (2 - \sqrt{3})^2} \\ &= \frac{5 (2 + \sqrt{3})^2}{2} \\ &= \frac{5}{2} (7 + 4 \sqrt{3}) \\ &= \frac{35}{2} + 10 \sqrt{3} \\ &= 34, 82 \cdots. \end{aligned}.\end{gathered}\]

Using the cubic inequality from \Go{\Here-s-65}{§~65},
\[5 + 8 \cos \varphi + 4 \cos 2\varphi + \cos 3\varphi \geq 0,\]
we find that $a$ may be any number
\[\begin{aligned}{}&> \frac{13}{2 (\sqrt{8} - \sqrt{5})^2} \\ &= \frac{13}{2 (13 - 4 \sqrt{10})} \\ &= \frac{13 (13 + 4 \sqrt{10})}{18} \\ &= 18, 52 \cdots.\end{aligned}\]

\setcounter{footnote}{0}\PaperStart{19}{18. Application to the prime number problem.}
\PartTitle{Chapter Eighteen.}{Application to the prime number problem.}

\Sect{80}{§~80.\SourceMark{80}}{Estimates for $\zeta(s)$ and $\frac{\zeta'(s)}{\zeta(s)}$.}{§ 80. Estimates for ζ(s) and ζ'(s)/ζ(s).}

Let the number $a > 0$ be such that for
\[\begin{gathered} t \geq t_0, \quad \sigma \geq 1 - \frac{1}{a} \frac{1}{\log t} \\ \zeta(s) \neq 0.\end{gathered}\]
The aim of this chapter is to prove that then, for all
\[\alpha < \frac{1}{\sqrt{a}},\]
we have
\FA{80-1}\[\pi(x) = \operatorname{Li}(x) + O\left(x e^{-\alpha \sqrt{\log x}}\right). \tag{1}\]

\Pg{325}Since the foregoing does give us an $a$, this will prove \FR{80-1}{(1)} for some $\alpha > 0$, and with it, for every $\delta > 0$, the relation
\[\pi(x) = \operatorname{Li}(x) + O\left(xe^{-\sqrt[2+\delta]{\log x}}\right),\]
which sharpens the results of \Go{\Here-s-65}{§~65}.

This section must begin with a few lemmas on $\zeta(s)$ and $\frac{\zeta'(s)}{\zeta(s)}$.

\textbf{Theorem:} {\itshape If $c$ denotes any positive constant, then for
\[\begin{gathered} t \geq 3,\ \sigma \geq 1 - \frac{c}{\log t} \\ |\zeta(s)| < c_1 \log t.\end{gathered}\]
\par}

\textbf{Proof:} Choose $t_0 \geq 3$ so that
\[\frac{c}{\log t_0} < 1;\]
then for $t \geq t_0$, $\sigma \geq 1 - \frac{c}{\log t}$ we have $\sigma > 0$, so by \Go{\Here-s-46}{§~46} the equation
\[\zeta(s) = \sum\limits_{n=1}^{t+1} \frac{1}{n^s} + \frac{1}{s-1} \frac{1}{([t]+1)^{s-1}} - s \sum\limits_{n=t+1}^{\infty} \int\limits_0^1 \frac{u\,du}{(n+u)^{s+1}}\]
holds. Hence for $t \geq t_0$, $1 - \frac{c}{\log t} \leq \sigma \leq 2$, we have
\[\begin{aligned} |\zeta(s)| &< \sum\limits_{n=1}^{t+1} \frac{1}{n^{1-\frac{c}{\log t}}} + \frac{1}{t} \frac{1}{([t]+1)^{-\frac{c}{\log t}}} + (2+t) \sum\limits_{n=t+1}^{\infty} \int\limits_0^1 \frac{du}{(n+u)^{2-\frac{c}{\log t}}} \\ &= O((t+1)^{\frac{c}{\log t}} \log t) + O\left(\frac{1}{t}(t+1)^{\frac{c}{\log t}}\right) + O\left(t \int\limits_t^{\infty} \frac{du}{u^{2-\frac{c}{\log t}}}\right) \\ &= O(\log t) + O\left(t \frac{1}{1-\frac{c}{\log t}} \frac{1}{t^{1-\frac{c}{\log t}}}\right) \\ &= O(\log t) + O(1) \\ &= O(\log t).\end{aligned}\]
For $\sigma \geq 2$, $|\zeta(s)|$ is in fact below a finite bound, and the same is true in the finite domain
\[3 \leq t \leq t_0,\ 1 - \frac{c}{\log t} \leq \sigma \leq 2.\]

\Pg{326}\textbf{Theorem:} {\itshape If for $t \geq t_0$ (where $t_0 \geq 3$), $\sigma \geq 1 - \frac{1}{a} \frac{1}{\log t}$ we have
\[\zeta(s) \neq 0,\]
then, given any positive
\[b < \frac{1}{a},\]
for $t \geq t_0$, $\sigma \geq 1 - \frac{b}{\log t}$ we have
\[\left|\frac{\zeta'(s)}{\zeta(s)}\right| < c_2 \log^3 t.\]
\par}

The 3 in the exponent in the assertion will not matter in what follows; there would be no point in reducing it. What matters is simply that for every positive
\[b < \frac{1}{a}\]
some finite power of $\log t$ gives an upper bound for
\[\left|\frac{\zeta'(s)}{\zeta(s)}\right|\]
in the domain of the assertion.

\textbf{Proof:} Between $b$ and $\frac{1}{a}$ insert two numbers $b_1$ and $b_2$:
\[b < b_1 < b_2 < \frac{1}{a}.\]

The function defined for $\sigma > 1$ by the Dirichlet series
\[\sum\limits_{p,m} \frac{1}{mp^{ms}},\]
namely
\[\Zeta(s) = \log \zeta(s),\]
is also regular for $t \geq t_0$, $1 \geq \sigma \geq 1 - \frac{1}{a} \frac{1}{\log t}$. I apply the inequality in the first theorem of \Go{\Here-s-73}{§~73},
\FA{80-2}\[|F(s)| \leq |\gamma| + |\beta| \frac{r+\varrho}{r-\varrho} + 2A \frac{\varrho}{r-\varrho}, \tag{2}\]
with
\[\begin{aligned} F(s) &= \Zeta(s), \\ s_0 &= 2 + ti, \\ r &= 1 + \frac{b_2}{\log t}, \\ \varrho &= 1 + \frac{b_1}{\log t}.\end{aligned}\]
\Pg{327}I can do this for all sufficiently large $t$. For all points $u + vi$ of the circle $|s - s_0| \leq r$ lie, for sufficiently large $t$ (for $t \geq t_1$), in the domain
\[v \geq t_0,\ u \geq 1 - \frac{1}{a} \frac{1}{\log v},\]
since
\[t - 1 - \frac{b_2}{\log t} \leq v \leq t + 1 + \frac{b_2}{\log t}\]
and
\FA{80-3}\[u \geq 1 - \frac{b_2}{\log t}, \tag{3}\]
where for all sufficiently large $t$ the right-hand side of \FR{80-3}{(3)} certainly exceeds
\[1 - \frac{1}{a} \frac{1}{\log\left(t + 1 + \frac{b_2}{\log t}\right)}.\]

Thus for $t \geq t_1$ we have, in view of
\[\Re \Zeta(s) = \log |\zeta(s)|\]
and by the preceding theorem,
\[\begin{aligned} A &< c_3 + \log \log \left(t + 1 + \frac{b_2}{\log t}\right) \\ &< c_4 \log \log t.\end{aligned}\]
Since we also have
\[\begin{aligned} |\beta| &\leq \log \zeta(2) \\ &= c_5, \\ |\gamma| &\leq \log \zeta(2) \\ &= c_5,\end{aligned}\]
\FR{80-2}{(2)} gives, in the circle $|s - s_0| \leq \varrho$, that is, in the circle $|s - (2 + ti)| \leq 1 + \frac{b_1}{\log t}$, and thus in particular for $s = \sigma + ti$, $1 - \frac{b_1}{\log t} \leq \sigma \leq 2$,
\[\begin{aligned} |\Zeta(s)| &< c_5 + c_5 \frac{r+\varrho}{r-\varrho} + 2c_4 \log \log t \frac{\varrho}{r-\varrho} \\ &= c_5 + c_5 \frac{2 + \frac{b_1+b_2}{\log t}}{\frac{b_2-b_1}{\log t}} + 2c_4 \log \log t \frac{1 + \frac{b_1}{\log t}}{\frac{b_2-b_1}{\log t}} \\ &< c_6 \log t \log \log t \\ &< c_6 \log^2 t.\end{aligned}\]
So for $s = \sigma + ti$, $t \geq t_0$, $\sigma \geq 1 - \frac{b_1}{\log t}$, we have
\[|\Zeta(s)| < c_7 \log^2 t.\]

\Pg{328}Now for $\sigma \geq 1 - \frac{b}{\log t}$ the circle about $s$ with radius $\frac{b_1-b}{2 \log t}$ lies in the domain
\[v \geq t_0,\ u \geq 1 - \frac{b_1}{\log v}\]
as long as $t$ is sufficiently large ($t \geq t_2$), since
\[\begin{gathered} t - \frac{b_1-b}{2 \log t} \leq v \leq t + \frac{b_1-b}{2 \log t}, \\ \begin{aligned} u &\geq 1 - \frac{b}{\log t} - \frac{b_1-b}{2 \log t} \\ &= 1 - \frac{b+b_1}{2} \frac{1}{\log t} \end{aligned},\end{gathered}\]
and from a certain $t$ on this last bound is
\[> 1 - b_1 \frac{1}{\log\left(t + \frac{b_1-b}{2 \log t}\right)}.\]
So for $t \geq t_2$, $\sigma \geq 1 - \frac{b}{\log t}$,
\[|\Zeta'(s)| = \left|\frac{\zeta'(s)}{\zeta(s)}\right|\]
is at most the maximum of $|\Zeta(s)|$ on the circle about $s$ with radius $\frac{b_1-b}{2 \log t}$, divided by the radius; that is,
\[\begin{aligned} \left|\frac{\zeta'(s)}{\zeta(s)}\right| &< \frac{c_7 \log^2 \left(t + \frac{b_1-b}{2} \frac{1}{\log t}\right)}{\frac{b_1-b}{2} \frac{1}{\log t}} \\ &< c_8 \log^3 t.\end{aligned}\]
Thus for $t \geq t_0$, $\sigma \geq 1 - \frac{b}{\log t}$, we have
\[\left|\frac{\zeta'(s)}{\zeta(s)}\right| < c_2 \log^3 t,\]
which was to be proved.

\Sect{81}{§~81.\SourceMark{81}}{Application to the prime-counting function $\pi(x)$.}{§ 81. Application to the prime-counting function π(x).}

The considerations in \Go{\Here-s-65}{§~65}, together with the theorem in \Go{\Here-s-78}{§~78} and the second theorem in \Go{\Here-s-80}{§~80}, already give, for all $\delta > 0$,
\[\pi(x) = \operatorname{Li}(x) + O\left(xe^{-\sqrt[2+\delta]{\log x}}\right).\]
\Pg{329}More precisely, however, and as precisely as the present state of knowledge allows, we have the following

\textbf{Theorem:} {\itshape Let the constant $a$ be such that for $t \geq t_0$, $\sigma \geq 1 - \frac{1}{a}\,\frac{1}{\log t}$ we have
\[\zeta(s) \neq 0;\]
for example,\footnote{Or $a = 18{.}53$. Cf. the end of \Go{\Here-s-79}{§~79}.} let $a = 20$. Then we have, for all
\[\begin{gathered} \alpha < \frac{1}{\sqrt{a}} \\ \pi(x) = \operatorname{Li}(x) + O\left(xe^{-\alpha\sqrt{\log x}}\right);\end{gathered}\]
thus, for example,
\[\pi(x) = \operatorname{Li}(x) + O\left(xe^{-\frac{1}{5}\sqrt{\log x}}\right).\]
\par}

\textbf{Proof:} We may assume $t_0$ is $\geq 3$. Let
\[\alpha < \frac{1}{\sqrt{a}}\]
be fixed. Between $\alpha^2$ and $\frac{1}{a}$ insert two numbers $b_0$ and $b$:
\[\alpha^2 < b_0 < b < \frac{1}{a}.\]

By the second theorem of the \Go{\Here-s-80}{preceding section}, for $t \geq t_0$, $\sigma \geq 1 - \frac{b}{\log t}$, we have
\[\left|\frac{\zeta'(s)}{\zeta(s)}\right| < c_2 \log^3 t,\]
and hence for $|t| \geq t_0$, $\sigma \geq 1 - \frac{b}{\log |t|}$,
\[\left|\frac{\zeta'(s)}{\zeta(s)}\right| < c_2 \log^3 |t|.\]

Choose $\Theta$ so that
\[\begin{gathered} 0 < \Theta < 1, \\ \Theta > 1 - \frac{b}{\log t_0}\end{gathered}\]
and so that for $-t_0 \leq t \leq t_0$, $\sigma \geq \Theta$ we have
\[\zeta(s) \neq 0;\]
thus, excl. $s = 1$, $\frac{\zeta'(s)}{\zeta(s)}$ is regular there.

\Pg{330}We have (cf. \Go{\Here-s-50}{§~50})
\[2\pi i \sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n} = -\int\limits_{2-x^2 i}^{2+x^2 i} \frac{x^s}{s^2}\,\frac{\zeta'(s)}{\zeta(s)}\,ds + O(1).\]

Assuming $x > \sqrt{t_0}$, apply Cauchy's theorem to the integrand
\[\frac{x^s}{s^2}\,\frac{\zeta'(s)}{\zeta(s)}\]
and to the following path of integration $ABCDEFGHA$, on and inside which, by what has been proved, the integrand is regular except for the pole $s = 1$ with residue $-x$:
\[\begin{aligned} A &= 2 - x^2 i, \\ B &= 2 + x^2 i = \bar{A}, \\ C &= 1 - \frac{b}{\log(x^2)} + x^2 i, \\ D &= 1 - \frac{b}{\log t_0} + t_0 i, \\ E &= \Theta + t_0 i, \\ F &= \Theta - t_0 i = \bar{E}, \\ G &= 1 - \frac{b}{\log t_0} - t_0 i = \bar{D}, \\ H &= 1 - \frac{b}{\log(x^2)} - x^2 i = \bar{C}.\end{aligned}\]
Here $AB$, $BC$, $DE$, $EF$, $FG$, and $HA$ are straight, and $CD$ and $GH$ follow the curve
\[\sigma = 1 - \frac{b}{\log |t|}.\]
Then
\FA{81-1}\[2\pi i \sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n} = 2\pi i x + \int\limits_{B}^{C} + \int\limits_{C}^{D} + \int\limits_{D}^{E} + \int\limits_{E}^{F} + \int\limits_{F}^{G} + \int\limits_{G}^{H} + \int\limits_{H}^{A} + O(1). \tag{1}\]

Here
\[\begin{gathered} \int\limits_{D}^{E} + \int\limits_{E}^{F} + \int\limits_{F}^{G} = O(x^{\Theta}), \\ \left|\int\limits_{B}^{C}\right| = \left|\int\limits_{H}^{A}\right|\end{gathered}\]
\Pg{331}\[\begin{aligned}{}&= O\int\limits_{1-\frac{b}{\log t_0}}^{2} \frac{x^2}{x^4} \log^3 x\, d\sigma \\ &= O\left(\frac{\log^3 x}{x^2}\right), \\ \left|\int\limits_{C}^{D}\right| &= \left|\int\limits_{G}^{H}\right| \\ &= O\int\limits_{t_0}^{x^2} \frac{x^{1-\frac{b}{\log t}}}{t^2} \log^3 t\, dt \\ &= O\left(x \log^3 x \int\limits_{2}^{x^2} \frac{x^{-\frac{b}{\log t}}}{t^2}\, dt\right).\end{aligned}\]
Now
\[\int\limits_{2}^{x^2} \frac{x^{-\frac{b}{\log t}}}{t^2}\, dt = \int\limits_{2}^{x^2} \frac{x^{-\frac{b}{\log t}}}{t^{1-\frac{1}{\log x}}}\,\frac{dt}{t^{1+\frac{1}{\log x}}};\]
for fixed $x > e$, the function of $t$
\[\frac{x^{-\frac{b}{\log t}}}{t^{1-\frac{1}{\log x}}} = e^{-\frac{b\log x}{\log t}-\left(1-\frac{1}{\log x}\right)\log t},\]
which is positive for $t > 1$ and vanishes in both limits, $\lim\limits_{t=1}$ and $\lim\limits_{t=\infty}$, attains its maximum at the root of
\[\begin{aligned} 0 &= \frac{d}{dt}\left(\frac{b\log x}{\log t} + \left(1 - \frac{1}{\log x}\right)\log t\right) \\ &= -\frac{b\log x}{t\log^2 t} + \frac{1-\frac{1}{\log x}}{t}, \\ \log^2 t &= \frac{b\log x}{1-\frac{1}{\log x}}, \\ \log t &= \sqrt{\frac{b\log x}{1-\frac{1}{\log x}}}.\end{aligned}\]
\Pg{332}The maximum is
\[\begin{aligned} e^{-b\log x\sqrt{\frac{1-\frac{1}{\log x}}{b\log x}}-\left(1-\frac{1}{\log x}\right)\sqrt{\frac{b\log x}{1-\frac{1}{\log x}}}} &= e^{-2\sqrt{b}\sqrt{\log x}\sqrt{1-\frac{1}{\log x}}} \\ &= O\left(e^{-2\sqrt{b}\sqrt{\log x}}\right),\end{aligned}\]
since
\[\begin{aligned} \sqrt{\log x}\sqrt{1-\frac{1}{\log x}} &= \sqrt{\log x}\left(1 + O\left(\frac{1}{\log x}\right)\right) \\ &= \sqrt{\log x} + O\left(\frac{1}{\sqrt{\log x}}\right) \\ &= \sqrt{\log x} + O(1).\end{aligned}\]
Hence
\[\begin{aligned} \int\limits_{2}^{x^2} \frac{x^{-\frac{b}{\log t}}}{t^2}\, dt &= O\left(e^{-2\sqrt{b}\sqrt{\log x}} \int\limits_{2}^{x^2} \frac{dt}{t^{1+\frac{1}{\log x}}}\right) \\ &= O\left(e^{-2\sqrt{b}\sqrt{\log x}} \int\limits_{1}^{\infty} \frac{dt}{t^{1+\frac{1}{\log x}}}\right) \\ &= O\left(\log x\, e^{-2\sqrt{b}\sqrt{\log x}}\right),\end{aligned}\]
and so, on substituting all the estimates for the integrals into \FR{81-1}{(1)}, we get
\[\begin{aligned} \sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n} &= x + O\left(x \log^4 x\, e^{-2\sqrt{b}\sqrt{\log x}}\right), \\ &= x + O\left(xe^{-2\sqrt{b_0}\sqrt{\log x}}\right).\end{aligned}\]

It follows, on setting
\[\delta = \delta(x) = e^{-\sqrt{b_0}\sqrt{\log x}},\]
that
\[\begin{gathered} \sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n} = x + O(\delta^2 x), \\ \sum\limits_{n=1}^{x+\delta x} \Lambda(n) \log \frac{x+\delta x}{n} = x + \delta x + O(\delta^2 x), \\ \log(1+\delta) \sum\limits_{n=1}^{x} \Lambda(n) + \sum\limits_{n=x+1}^{x+\delta x} \Lambda(n) \log \frac{x+\delta x}{n} = \delta x + O(\delta^2 x)\end{gathered}\]
\Pg{333}and
\[\begin{aligned} \log(1+\delta)\psi(x) &= \delta x + O(\delta^2 x) + O\sum\limits_{n=x+1}^{x+\delta x}\log n\log(1+\delta) \\ &= \delta x + O(\delta^2 x) + O(\delta x\log(x+\delta x)\cdot\delta) \\ &= \delta x + O(\delta^2 x) + O(\delta^2 x\log x) \\ &= \delta x + O(\delta^2 x\log x), \\ \psi(x) &= \frac{\delta}{\log(1+\delta)}x + O(\delta x\log x) \\ &= x + O(\delta x) + O(\delta x\log x) \\ &= x + O\left(xe^{-\sqrt{b_0}\sqrt{\log x}}\log x\right).\end{aligned}\]
Thus we have, since
\[\begin{gathered} \alpha < \sqrt{b_0} \\ \psi(x) = x + O\left(xe^{-\alpha\sqrt{\log x}}\right), \\ \vartheta(x) = x + O\left(xe^{-\alpha\sqrt{\log x}}\right).\end{gathered}\]
From this it finally follows that
\[\begin{aligned} \pi(x) &= \sum\limits_{n=2}^{x}\frac{1}{\log n} + O\sum\limits_{n=2}^{x}ne^{-\alpha\sqrt{\log n}}\left(\frac{1}{\log n} - \frac{1}{\log(n+1)}\right) + O\left(\frac{xe^{-\alpha\sqrt{\log x}}}{\log x}\right) \\ &= \operatorname{Li}(x) + O\left(xe^{-\alpha\sqrt{\log x}}\right) + O\int\limits_{1}^{x}e^{-\alpha\sqrt{\log u}}du \\ &= \operatorname{Li}(x) + O\left(xe^{-\alpha\sqrt{\log x}}\right) + O\int\limits_{1}^{xe^{-\alpha\sqrt{\log x}}}e^{-\alpha\sqrt{\log u}}du + O\int\limits_{xe^{-\alpha\sqrt{\log x}}}^{x}e^{-\alpha\sqrt{\log u}}du \\ &= \operatorname{Li}(x) + O\left(xe^{-\alpha\sqrt{\log x}}\right) + O\left(xe^{-\alpha\sqrt{\log x}}\right) + O\left(xe^{-\alpha\sqrt{\log x-\alpha\sqrt{\log x}}}\right) \\ &= \operatorname{Li}(x) + O\left(xe^{-\alpha\sqrt{\log x}}\right).\end{aligned}\]

\setcounter{footnote}{0}\PaperStart{20}{19. Proof of exact formulas for certain finite sums over primes.}
\PartTitle{Chapter Nineteen.}{Proof of exact formulas for certain finite sums over primes.}

\Sect{82}{§~82.\SourceMark{82}}{Lemmas on the gamma function.}{§ 82. Lemmas on the gamma function.}

In this chapter, among other things, the exact formula for $f(x)$ from \Go{\Here-s-5}{§~5} of the Introduction will be proved, and at the same time a more general \Pg{334}one for
\[f(x, r) = \sideset{}{'}\sum\limits_{p^m \leq x}\frac{1}{m}\frac{1}{p^{mr}},\]
where $r$ is a complex parameter (in $f(x)$ it has the value $0$), and where the prime on $\sideset{}{'}\sum$ indicates that if $x = p_0^{m_0}$, the last term is to be counted only $\frac{1}{2}$ times. Along the way I will also develop a formula for
\[\begin{aligned} -\frac{\partial}{\partial r}f(x, r) &= F(x, r) \\ &= \sideset{}{'}\sum\limits_{p^m \leq x}\frac{\log p}{p^{mr}},\end{aligned}\]
where again, if $x = p_0^{m_0}$, the last term contains the factor $\frac{1}{2}$; in particular ($r = 0$), we have
\[F(x, 0)\left\{\begin{array}{ll} = \psi(x) & \text{for } x \neq p^m \text{ for all } p, m, \\ = \psi(x) - \frac{1}{2}\log p_0 & \text{for } x = p_0^{m_0} \end{array}\right..\]

These exact formulas, by the way, are not the most important laws of prime number theory; for they are correspondingly complicated and contain infinite series in which the zeros of $\zeta(s)$ occur, about which we still know rather little. The problem of proving these formulas owes its fame more to the difficulty of establishing the correctness of the results despite how little is known about the complex zeros $\varrho$ than to what the formulas now tell us about the law of the primes, which finds a much more succinct expression in this equation, asymptotic but all the shorter for it:
\[\pi(x) \sim \frac{x}{\log x}.\]

In this section I will prove only one lemma on the gamma function, which has already appeared in part (in \Go{\Here-s-77}{§~77}).

\textbf{Theorem:} {\itshape For $-1 \leq \sigma \leq 2$, $t \geq 2$ and for $\sigma \geq 2$, $t \geq 0$, we have
\[\left|\frac{\Gamma'(s)}{\Gamma(s)}\right| < c_1\log|s|.\]
\par}

\textbf{Proof:} From
\[\frac{\Gamma'(s)}{\Gamma(s)} = -C - \frac{1}{s} + s\sum\limits_{n=1}^{\infty}\frac{1}{n(s+n)}\]
it follows for the above $s$, all of which of course have absolute value $\geq 2$, that
\[\left|\frac{\Gamma'(s)}{\Gamma(s)}\right| < 1 + \frac{1}{2} + |s|\sum\limits_{n=1}^{\infty}\frac{1}{n|s+n|}.\]
\Pg{335}So, since
\[\begin{aligned} |s+n| &\geq |s+1|, \\ |s+n| &\geq n-1\end{aligned}\]
holds throughout, we have
\[\begin{aligned} \left|\frac{\Gamma'(s)}{\Gamma(s)}\right| &< 2 + |s|\sum\limits_{n=1}^{|s|}\frac{1}{n|s+1|} + |s|\sum\limits_{n=|s|+1}^{\infty}\frac{1}{n(n-1)} \\ &< 2 + \frac{|s|}{|s+1|}c_2\log|s| + |s|\frac{c_3}{|s|} \\ &< c_1\log|s|.\end{aligned}\]

I add one more lemma, on the function $\operatorname{ctg}$:

\textbf{Theorem:} {\itshape 1. For $t \leq -1$ and 2. for $t \leq 0$, $\sigma = -z$, where $z$ is an odd integer $\geq 3$, we have
\[\left|\operatorname{ctg}\frac{s\pi}{2}\right| < c_4.\]
\par}

Here $c_4$ is to be independent of $z$ as well.

\textbf{Proof:} We have
\[\begin{aligned} \operatorname{ctg}\frac{s\pi}{2} &= \frac{\cos\frac{s\pi}{2}}{\sin\frac{s\pi}{2}} \\ &= i\,\frac{e^{\frac{s\pi}{2}i} + e^{-\frac{s\pi}{2}i}}{e^{\frac{s\pi}{2}i} - e^{-\frac{s\pi}{2}i}} \\ &= i\,\frac{e^{s\pi i} + 1}{e^{s\pi i} - 1}, \\ \left|\operatorname{ctg}\frac{s\pi}{2}\right| &= \left|\frac{e^{\pi i(\sigma+ti)} + 1}{e^{\pi i(\sigma+ti)} - 1}\right|.\end{aligned}\]

1. For $t \leq -1$ we therefore have
\[\begin{aligned} \left|\operatorname{ctg}\frac{s\pi}{2}\right| &\leq \frac{e^{-\pi t} + 1}{e^{-\pi t} - 1} \\ &\leq \frac{e^{\pi} + 1}{e^{\pi} - 1}.\end{aligned}\]

2. For $\sigma = -z\,(z = 3,5, \cdots)$, $t \leq 0$, we have
\[e^{\pi i(\sigma+ti)} = -e^{-\pi t},\]
hence
\[\begin{aligned} \left|\operatorname{ctg}\frac{s\pi}{2}\right| &= \frac{e^{-\pi t} - 1}{e^{-\pi t} + 1} \\ &< 1.\end{aligned}\]

\Sect{83}{\Pg{336}§~83.\SourceMark{83}}{An estimate for $\left|\frac{\zeta'(s)}{\zeta(s)}\right|$.}{§ 83. An estimate for |ζ'(s)/ζ(s)|.}

\textbf{Theorem:} {\itshape 1. For $\sigma \leq -1$, $|t| \geq 1$ and 2. for $\sigma = -z\,(z = 3, 5, \cdots)$, $t \gtreqless 0$, we have
\[\left|\frac{\zeta'(s)}{\zeta(s)}\right| < c_5\log|s|.\]
\par}

\textbf{Proof:} By the functional equation
\[\zeta(1-s) = \frac{2}{(2\pi)^s}\cos\frac{s\pi}{2}\,\Gamma(s)\zeta(s),\]
we have
\[\begin{gathered} \zeta(s) = \frac{2}{(2\pi)^{1-s}}\sin\frac{s\pi}{2}\,\Gamma(1-s)\zeta(1-s), \\ \frac{\zeta'(s)}{\zeta(s)} = \log(2\pi) + \frac{\pi}{2}\operatorname{ctg}\frac{s\pi}{2} - \frac{\Gamma'(1-s)}{\Gamma(1-s)} - \frac{\zeta'(1-s)}{\zeta(1-s)}.\end{gathered}\]
By symmetry it is enough to consider 1. the quadrant $\sigma \leq -1$, $t \leq -1$ and 2. the \Example{58}half-lines $\sigma = -z$, $t \leq 0$. Then $s$ lies in the domain for which the second theorem of \Go{\Here-s-82}{§~82} was proved, and $1-s$ in the region where the first theorem of \Go{\Here-s-82}{§~82} holds. Further, for $\sigma \leq -1$ (and so certainly for all $s$ under consideration), we have
\[\left|\frac{\zeta'(1-s)}{\zeta(1-s)}\right| \leq \sum\limits_{p,m}\frac{\log p}{p^{2m}}.\]
Hence for all $s$ in the assertion we have
\[\begin{aligned} \left|\frac{\zeta'(s)}{\zeta(s)}\right| &< \log(2\pi) + \frac{\pi}{2}c_4 + c_1\log|1-s| + c_6 \\ &< c_7\log|1-s|,\end{aligned}\]
and this is
\[< c_5\log|s|,\]
since in that domain the quantity
\[\left|\frac{1-s}{s}\right|\]
is below a finite bound $c_8$, so that
\[\begin{aligned} \log|1-s| &< \log(c_8|s|) \\ &= \log c_8 + \log|s| \\ &< c_9\log|s|.\end{aligned}\]

\Sect{84}{\Pg{337}§~84.\SourceMark{84}}{Lemmas on the distribution of the complex zeros of $\zeta(s)$.}{§ 84. Lemmas on the distribution of the complex zeros of ζ(s).}

\textbf{Theorem:} {\itshape Let $T > 0$, and let $N(T)$ be the number of zeros
\[\varrho = \beta + \gamma i\]
of $\zeta(s)$ whose ordinate $\gamma$ belongs to the interval
\[0 < \gamma \leq T.\]
Then
\[N(T + 1) - N(T) = O(\log T).\]
\par}

\textbf{Proof:} In \Go{\Here-s-76}{§~76} the identity
\[\frac{\zeta'(s)}{\zeta(s)} = b - \frac{1}{s - 1} - \frac{1}{2} \frac{\Gamma'\left(\frac{s}{2} + 1\right)}{\Gamma\left(\frac{s}{2} + 1\right)} + \sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right)\]
was proved, that is,
\FA{84-1}\[\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) = \frac{\zeta'(s)}{\zeta(s)} - b + \frac{1}{s - 1} + \frac{1}{2} \frac{\Gamma'\left(\frac{s}{2} + 1\right)}{\Gamma\left(\frac{s}{2} + 1\right)}. \tag{1}\]
For $s = 2 + Ti$ we have
\[\left| \frac{\zeta'(s)}{\zeta(s)} \right| \leq - \frac{\zeta'(2)}{\zeta(2)}\]
and, by the first theorem of \Go{\Here-s-82}{§~82}, which on account of
\[\frac{s}{2} + 1 = 2 + \frac{T}{2} i\]
applies for $T \geq 4$,
\[\frac{\Gamma'\left(\frac{s}{2} + 1\right)}{\Gamma\left(\frac{s}{2} + 1\right)} = O(\log T).\]
So for $s = 2 + Ti$ we have
\[\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) = O(\log T),\]
and a fortiori
\[\sum\limits_{\varrho} \Re \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) = O(\log T).\]
Since
\Pg{338}\[\begin{aligned} \Re \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) &= \frac{2 - \beta}{(2 - \beta)^2 + (T - \gamma)^2} + \frac{\beta}{\beta^2 + \gamma^2} \\ &\geq \frac{2 - \beta}{(2 - \beta)^2 + (T - \gamma)^2} \\ &> \frac{1}{4 + (T - \gamma)^2} \\ &\geq \frac{1}{4} \frac{1}{1 + (T - \gamma)^2},\end{aligned}\]
it follows that
\FA{84-2}\[\sum\limits_{\varrho} \frac{1}{1 + (T - \gamma)^2} = O(\log T). \tag{2}\]
In the sum on the left there are
\[N(T + 1) - N(T)\]
terms for which
\[T < \gamma \leq T + 1;\]
each of them is
\[\begin{aligned}{}&\geq \frac{1}{1 + 1} \\ &= \frac{1}{2}.\end{aligned}\]
This part of the sum is therefore
\[\geq \frac{N(T + 1) - N(T)}{2},\]
so
\[N(T + 1) - N(T) = O(\log T).\]

For constant $A \gtreqless 0$ and constant $B > A$, the theorem just proved gives
\FA{84-3}\[\begin{aligned} N(T + B) - N(T + A) &= \sum\limits_{n = 0}^{B - A - 1} \{N(T + A + n + 1) - N(T + A + n)\} \\ &\quad + \{N(T + B) - N(T + A + [B - A])\} \\ &= O(\log T),\end{aligned} \tag{3}\]
and further
\[\begin{aligned} N(T) &= N(1) + \sum\limits_{n = 2}^{T} \{N(n) - N(n - 1)\} + \{N(T) - N([T])\} \\ &= O \sum\limits_{n = 2}^{T} \log n + O(\log T) \\ &= O(T \log T).\end{aligned}\]

\textbf{Theorem:} {\itshape If $\varrho$ in $\sideset{}{'}\sum\limits_{\varrho}$ runs over exactly those roots for which
\[| T - \gamma | \geq 1,\]
\Pg{339}then
\[\sideset{}{'}\sum\limits_{\varrho} \frac{1}{(T - \gamma)^2} = O(\log T).\]
\par}

\textbf{Proof:} We have
\[\begin{aligned} \sum\limits_{\varrho} \frac{1}{1 + (T - \gamma)^2} &\geq \sideset{}{'}\sum\limits_{\varrho} \frac{1}{1 + (T - \gamma)^2} \\ &\geq \sideset{}{'}\sum\limits_{\varrho} \frac{1}{(T - \gamma)^2 + (T - \gamma)^2} \\ &= \frac{1}{2} \sideset{}{'}\sum\limits_{\varrho} \frac{1}{(T - \gamma)^2},\end{aligned}\]
and by \FR{84-2}{(2)} this proves the assertion.

\textbf{Theorem:} {\itshape For $s = \sigma + Ti$, $-1 \leq \sigma \leq 2$, we have
\[\sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) = O(\log T).\]
\par}

\textbf{Proof:} From \FR{84-1}{(1)} we obtain the equation
\[\sum\limits_{\varrho} \left(\frac{1}{s + 3 - \varrho} + \frac{1}{\varrho}\right) = \frac{\zeta'(s + 3)}{\zeta(s + 3)} - b + \frac{1}{s + 2} + \frac{1}{2} \frac{\Gamma'\left(\frac{s}{2} + \frac{5}{2}\right)}{\Gamma\left(\frac{s}{2} + \frac{5}{2}\right)}.\]
For the $s$ in question we have
\[\begin{gathered} \Re(s + 3) \geq 2, \\ \Re\left(\frac{s}{2} + \frac{5}{2}\right) \geq 2,\end{gathered}\]
and therefore
\[\begin{aligned} \left| \sum\limits_{\varrho} \left(\frac{1}{s + 3 - \varrho} + \frac{1}{\varrho}\right) \right| &< c_{10} + \frac{1}{2} c_1 \log \left| \frac{s}{2} + \frac{5}{2} \right| \\ &< c_{11} \log | s |.\end{aligned}\]
The terms of this $\sum\limits_{\varrho}$ that do not belong to $\sideset{}{'}\sum\limits_{\varrho}$ are, by \FR{84-3}{(3)},
\[\begin{aligned}{}&\leq N(T + 1) - N(T - 1) \\ &= O(\log T)\end{aligned}\]
in number; in absolute value each of those terms is
\[\begin{aligned}{}&\leq 1 + \frac{1}{| \varrho |} \\ &\leq 1 + c_{12},\end{aligned}\]
since for $\frac{1}{| \varrho |}$ there is a fixed upper bound $c_{12}$. Therefore
\Pg{340}\[\begin{aligned} \left| \sum\limits_{\varrho} \left(\frac{1}{s + 3 - \varrho} + \frac{1}{\varrho}\right) - \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s + 3 - \varrho} + \frac{1}{\varrho}\right) \right| &< c_{13} \log | s |, \\ \left| \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s + 3 - \varrho} + \frac{1}{\varrho}\right) \right| &< c_{11} \log | s | + c_{13} \log | s | \\ &= c_{14} \log | s |,\end{aligned}\]
so
\[\begin{aligned} \left| \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) \right| &= \left| \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s + 3 - \varrho} + \frac{1}{\varrho}\right) + \left( \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) - \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s + 3 - \varrho} + \frac{1}{\varrho}\right) \right) \right| \\ &\leq \left| \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s + 3 - \varrho} + \frac{1}{\varrho}\right) \right| + \left| \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} - \frac{1}{s + 3 - \varrho}\right) \right| \\ &< c_{14} \log | s | + \sideset{}{'}\sum\limits_{\varrho} \frac{3}{| s - \varrho | | s + 3 - \varrho |} \\ &\leq c_{14} \log | s | + \sideset{}{'}\sum\limits_{\varrho} \frac{3}{| \Im(s - \varrho) | | \Im(s + 3 - \varrho) |} \\ &= c_{14} \log | s | + \sideset{}{'}\sum\limits_{\varrho} \frac{3}{| T - \gamma | | T - \gamma |} \\ &= c_{14} \log | s | + 3 \sideset{}{'}\sum\limits_{\varrho} \frac{1}{(T - \gamma)^2},\end{aligned}\]
and hence, by the preceding theorem,
\[\begin{aligned} \left| \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) \right| &< c_{14} \log | s | + O(\log T) \\ &< c_{14} \log (2 + T) + c_{15} \log T \\ &< c_{16} \log T, \\ \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) &= O(\log T).\end{aligned}\]

\Sect{85}{§~85.\SourceMark{85}}{Further lemmas on $\frac{\zeta'(s)}{\zeta(s)}$.}{§ 85. Further lemmas on ζ'(s)/ζ(s).}

In particular, by the first theorem of \Go{\Here-s-84}{§~84} there is a constant $c_{17}$ such that for every integer $g \geq 2$ the interval of ordinates
\[g < t < g + 1\]
contains at most $c_{17} \log g - 1$ zeros. If we divide the interval $(g \cdots g + 1)$ into $[c_{17} \log g]$ equal parts, at least one of these subintervals must therefore have no $\gamma$ in its interior. If we \Pg{341}denote the midpoint of one such interval by $T_g$ --- thus introducing one number for each index, $T_2$, $T_3$, $\cdots$ --- then for every $g \geq 2$ and every ordinate $\gamma$ of a zero we have
\[\begin{aligned} |T_g - \gamma| &\geq \frac{1}{2[c_{17} \log g]} \\ &\geq \frac{1}{2 c_{17} \log g} \\ &> \frac{1}{2 c_{17} \log T_g} \\ &= \frac{1}{c_{18} \log T_g}.\end{aligned}\]
The constant $c_{18}$ is independent of $g$ and $\gamma$.

Let the numbers $T_g$ now be chosen once and for all. Then we have the following

\textbf{Theorem:} {\itshape For $t = T_g$ we have
\[\left|\frac{\zeta'(s)}{\zeta(s)}\right| < c_{19} \log^2 |s|.\]
\par}

\textbf{Proof:} 1. For $\sigma \leq -1$, $t = T_g$, we already have by the theorem in \Go{\Here-s-83}{§~83}
\[\begin{aligned} \left|\frac{\zeta'(s)}{\zeta(s)}\right| &< c_5 \log |s| \\ &< c_{20} \log^2 |s|.\end{aligned}\]

2. For $-1 \leq \sigma \leq 2$, $t = T_g$, we have
\[\frac{\zeta'(s)}{\zeta(s)} = b - \frac{1}{s - 1} - \frac{1}{2} \frac{\Gamma'\left(\frac{s}{2} + 1\right)}{\Gamma\left(\frac{s}{2} + 1\right)} + \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) + \sideset{}{''}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right),\]
where $\sum\limits_{\varrho}$ is split into $\sideset{}{'}\sum\limits_{\varrho} + \sideset{}{''}\sum\limits_{\varrho}$ so that
\[\begin{aligned} |T_g - \gamma| &\geq 1 \text{ in } \sideset{}{'}\sum, \\ |T_g - \gamma| &< 1 \text{ in } \sideset{}{''}\sum.\end{aligned}\]
By \Go{\Here-s-84}{§~84}, \FR{84-3}{(3)}, $\sideset{}{''}\sum\limits_{\varrho}$ contains only $O(\log T_g)$ terms\footnote{The symbol $O$ refers to a function of the integral variable $g$.}, and since
\[|s - \varrho| \geq |T_g - \gamma|,\]
each of them, by the definition of the numbers $T_g$, is
\[\begin{aligned}{}&< c_{18} \log T_g + \frac{1}{|\varrho|} \\ &\leq c_{18} \log T_g + c_{12}.\end{aligned}\]
\Pg{342}Hence, uniformly for $-1 \leq \sigma \leq 2$, we have
\[\sideset{}{''}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) = O(\log^2 T_g).\]
Further, by the first theorem of \Go{\Here-s-82}{§~82},
\[\frac{\Gamma'\left(\frac{s}{2} + 1\right)}{\Gamma\left(\frac{s}{2} + 1\right)} = O(\log T_g),\]
and by the last theorem of \Go{\Here-s-84}{§~84},
\[\sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) = O(\log T_g);\]
this gives
\[\begin{aligned} \frac{\zeta'(s)}{\zeta(s)} &= O(1) + O\left(\frac{1}{T_g}\right) + O(\log T_g) + O(\log T_g) + O(\log^2 T_g) \\ &= O(\log^2 T_g), \\ \left|\frac{\zeta'(s)}{\zeta(s)}\right| &< c_{21} \log^2 |s|.\end{aligned}\]

3. For $\sigma \geq 2$, $t = T_g$, we have
\[\begin{aligned} \left|\frac{\zeta'(s)}{\zeta(s)}\right| &\leq -\frac{\zeta'(2)}{\zeta(2)} \\ &= c_{22} \\ &< c_{22} \log^2 |s|.\end{aligned}\]

\Sect{86}{§~86.\SourceMark{86}}{On representing the finite sum of coefficients of an absolutely convergent Dirichlet series by a definite integral.}{§ 86. On representing the finite sum of coefficients of an absolutely convergent Dirichlet series by a definite integral.}

\textbf{Theorem:} {\itshape Let $a > 0$, $T > 0$, $U > 0$, and let $V = \operatorname{Min.}(T, U)$ be the smaller of the two numbers $T$, $U$ (or their common value if they are equal). Then\par}

{\itshape 1. if $y > 1$,
\[\left|\int\limits_{a - Ui}^{a + Ti} \frac{y^s}{s} ds - 2\pi i\right| \leq \frac{2}{V} \frac{y^a}{\log y};\]
\par}

\Pg{343}{\itshape 2. if $0 < y < 1$,
\[\begin{aligned} \left|\int\limits_{a - Ui}^{a + Ti} \frac{y^s}{s} ds\right| &\leq \frac{2}{V} \frac{y^a}{-\log y} \\ &= \frac{2}{V} \frac{y^a}{\log \frac{1}{y}}.\end{aligned}\]
\par}

\textbf{Proof:} 1. Let
\[y > 1.\]
I apply Cauchy's theorem to
\[\int \frac{y^s}{s} ds\]
and to the rectangle with vertices $a - Ui$, $a + Ti$, $b + Ti$, and $b - Ui$, where $b < 0$. Since the pole $s = 0$ with residue 1 lies inside it, we have
\[\begin{aligned} \int\limits_{a - Ui}^{a + Ti} \frac{y^s}{s} ds - 2\pi i &= \int\limits_{a - Ui}^{b - Ui} \frac{y^s}{s} ds + \int\limits_{b - Ui}^{b + Ti} \frac{y^s}{s} ds + \int\limits_{b + Ti}^{a + Ti} \frac{y^s}{s} ds, \\ \left|\int\limits_{a - Ui}^{a + Ti} \frac{y^s}{s} ds - 2\pi i\right| &\leq \int\limits_{b}^{a} \frac{y^\sigma}{U} d\sigma + (T + U) \frac{y^b}{-b} + \int\limits_{b}^{a} \frac{y^\sigma}{T} d\sigma \\ &\leq \frac{2}{V} \int\limits_{b}^{a} y^\sigma d\sigma + (T + U) \frac{y^b}{-b} \\ &\leq \frac{2}{V} \int\limits_{-\infty}^{a} y^\sigma d\sigma + (T + U) \frac{y^b}{-b} \\ &= \frac{2}{V} \frac{y^a}{\log y} + (T + U) \frac{y^b}{-b}.\end{aligned}\]
This holds for all $b < 0$, so passage to the limit $b = -\infty$ gives
\[\left|\int\limits_{a - Ui}^{a + Ti} \frac{y^s}{s} ds - 2\pi i\right| \leq \frac{2}{V} \frac{y^a}{\log y}.\]

2. Let
\[0 < y < 1.\]
I apply Cauchy's theorem to the above rectangle, but now $b$ denotes a number $> a$. Since the pole of the integrand lies outside this rectangle, \Pg{344}we have
\[\begin{aligned} \int\limits_{a - Ui}^{a + Ti} \frac{y^s}{s} ds &= \int\limits_{a - Ui}^{b - Ui} \frac{y^s}{s} ds + \int\limits_{b - Ui}^{b + Ti} \frac{y^s}{s} ds + \int\limits_{b + Ti}^{a + Ti} \frac{y^s}{s} ds, \\ \left|\int\limits_{a - Ui}^{a + Ti} \frac{y^s}{s} ds\right| &\leq \int\limits_{a}^{b} \frac{y^\sigma}{U} d\sigma + (T + U) \frac{y^b}{b} + \int\limits_{a}^{b} \frac{y^\sigma}{T} d\sigma \\ &\leq \frac{2}{V} \int\limits_{a}^{b} y^\sigma d\sigma + (T + U) \frac{y^b}{b} \\ &\leq \frac{2}{V} \int\limits_{a}^{\infty} y^\sigma d\sigma + (T + U) \frac{y^b}{b} \\ &= \frac{2}{V} \frac{y^a}{-\log y} + (T + U) \frac{y^b}{b},\end{aligned}\]
so passage to the limit $b = \infty$ gives
\[\left|\int\limits_{a - Ui}^{a + Ti} \frac{y^s}{s} ds\right| \leq \frac{2}{V} \frac{y^a}{-\log y}.\]

This theorem shows that the infinite integral
\[\int\limits_{a - \infty i}^{a + \infty i} \frac{y^s}{s} ds = \lim_{\substack{T = \infty \\ U = \infty}} \int\limits_{a - Ui}^{a + Ti} \frac{y^s}{s} ds,\]
where $a > 0$, converges for $y > 1$ and $0 < y < 1$ and has the value
\[\int\limits_{a - \infty i}^{a + \infty i} \frac{y^s}{s} ds \left\{ \begin{array}{ll} = 2\pi i & \text{for } y > 1, \\ = 0 & \text{for } 0 < y < 1. \end{array} \right..\]

For $y = 1$ the integral certainly does not converge, since
\[\begin{aligned} \int\limits_{a - Ui}^{a + Ti} \frac{ds}{s} &= \int\limits_{-U}^{T} \frac{i dt}{a + ti} \\ &= \int\limits_{-U}^{T} \frac{t dt}{a^2 + t^2} + ia \int\limits_{-U}^{T} \frac{dt}{a^2 + t^2},\end{aligned}\]
whose real part has no limit for $T = \infty$, $U = \infty$ if $T$ and $U$ go to infinity independently; if, however, we set $U = T$ from the start, \Pg{345}then
\[\begin{aligned} \int\limits_{a-Ti}^{a+Ti} \frac{ds}{s} &= \int\limits_{-T}^{T} \frac{t\,dt}{a^2+t^2} + ia \int\limits_{-T}^{T} \frac{dt}{a^2+t^2} \\ &= ia \int\limits_{-T}^{T} \frac{dt}{a^2+t^2}\end{aligned}\]
has, for $T = \infty$, the limit
\[\begin{aligned} ia \int\limits_{-\infty}^{\infty} \frac{dt}{a^2+t^2} &= ia \int\limits_{-\infty}^{\infty} \frac{a\,du}{a^2+(au)^2} \\ &= i \int\limits_{-\infty}^{\infty} \frac{du}{1+u^2} \\ &= 2i \int\limits_{0}^{\infty} \frac{du}{1+u^2} \\ &= \pi i,\end{aligned}\]
with the following estimate of the remainder:
\[\begin{aligned} \left| \int\limits_{a-Ti}^{a+Ti} \frac{ds}{s} - \pi i \right| &= \left| ia \int\limits_{T}^{\infty} \frac{dt}{a^2+t^2} + ia \int\limits_{-\infty}^{-T} \frac{dt}{a^2+t^2} \right| \\ &\leq 2a \int\limits_{T}^{\infty} \frac{dt}{a^2+t^2} \\ &< 2a \int\limits_{T}^{\infty} \frac{dt}{t^2} \\ &= \frac{2a}{T}.\end{aligned}\]

For all $y > 0$, then, we have found that
\[\lim_{T=\infty} \int\limits_{a-Ti}^{a+Ti} \frac{y^s}{s}\,ds\]
exists and has the values
\FA{86-1}\[= 2\pi i \quad \text{for } y > 1 \tag{1}\]
\FA{86-2}\[= \pi i \quad \text{for } y = 1 \tag{2}\]
\[= 0 \quad \text{for } 0 < y < 1.\]
\Pg{346}More precisely, for $y > 1$ we have
\[\left| \int\limits_{a-Ti}^{a+Ti} \frac{y^s}{s}\,ds - 2\pi i \right| \leq \frac{2}{T} \frac{y^a}{\log y},\]
for $y = 1$ we have
\[\left| \int\limits_{a-Ti}^{a+Ti} \frac{y^s}{s}\,ds - \pi i \right| \leq \frac{2}{T} a,\]
and for $y < 1$ we have
\FA{86-3}\[\left| \int\limits_{a-Ti}^{a+Ti} \frac{y^s}{s}\,ds \right| \leq \frac{2}{T} \frac{y^a}{-\log y}. \tag{3}\]

\textbf{Theorem:} {\itshape Let $a > 0$, let
\[\sum\limits_{n=1}^{\infty} \frac{|b_n|}{n^a}\]
be convergent, so that
\[D(s) = \sum\limits_{n=1}^{\infty} \frac{b_n}{n^s}\]
is a Dirichlet series absolutely convergent for $\sigma = a$, and let $x > 0$. Set
\[f(x) \left\{ \begin{aligned}{}&= \sum\limits_{n=1}^{x} b_n && \text{for nonintegral } x, \\ &= \sum\limits_{n=1}^{x} b_n - \frac{b_x}{2} && \text{for integral } x \end{aligned} \right..\]
Then
\[\lim_{T=\infty} \int\limits_{a-Ti}^{a+Ti} \frac{x^s}{s} D(s)\,ds = 2\pi i f(x).\]
\par}

By the way, $D(s)$ need not be regular on the line $\sigma = a$ in question; the hypotheses imply this only for $\sigma > a$.

The considerations in \Go{\Here-s-50}{§~50} establish only the relation
\[\int\limits_{a-\infty i}^{a+\infty i} \frac{x^s}{s^2} D(s)\,ds = 2\pi i \sum\limits_{n=1}^{x} b_n \log \frac{x}{n},\]
which is much easier to prove because the integral is absolutely convergent.

\Pg{347}\textbf{Proof:} Since we may integrate term by term from $a - Ti$ to $a + Ti$ by uniform convergence, we have
\[\begin{aligned} \int\limits_{a-Ti}^{a+Ti} \frac{x^s}{s} D(s)\,ds &= \int\limits_{a-Ti}^{a+Ti} \frac{x^s}{s} \sum\limits_{n=1}^{\infty} \frac{b_n}{n^s}\,ds \\ &= \sum\limits_{n=1}^{\infty} b_n \int\limits_{a-Ti}^{a+Ti} \frac{\left(\frac{x}{n}\right)^s}{s}\,ds \\ &= \sum\limits_{n=1}^{x} b_n \int\limits_{a-Ti}^{a+Ti} \frac{\left(\frac{x}{n}\right)^s}{s}\,ds + \sum\limits_{n=x+1}^{\infty} b_n \int\limits_{a-Ti}^{a+Ti} \frac{\left(\frac{x}{n}\right)^s}{s}\,ds.\end{aligned}\]

Now by \FR{86-1}{(1)}, in the terms of the first sum for which $n < x$ (that is, in all of them except possibly the last, if $x$ is an integer), we have
\[\lim_{T=\infty} \int\limits_{a-Ti}^{a+Ti} \frac{\left(\frac{x}{n}\right)^s}{s}\,ds = 2\pi i,\]
and by \FR{86-2}{(2)}, in the term $n = x$ if there is one (it occurs for integral $x$), we have
\[\lim_{T=\infty} \int\limits_{a-Ti}^{a+Ti} \frac{\left(\frac{x}{n}\right)^s}{s}\,ds = \pi i.\]
So in any case
\[\begin{aligned} \lim_{T=\infty} \sum\limits_{n=1}^{x} b_n \int\limits_{a-Ti}^{a+Ti} \frac{\left(\frac{x}{n}\right)^s}{s}\,ds &= \sum\limits_{n=1}^{x} b_n \lim_{T=\infty} \int\limits_{a-Ti}^{a+Ti} \frac{\left(\frac{x}{n}\right)^s}{s}\,ds \\ &= 2\pi i f(x),\end{aligned}\]
and the assertion of the theorem reduces to
\[\lim_{T=\infty} \sum\limits_{n=x+1}^{\infty} b_n \int\limits_{a-Ti}^{a+Ti} \frac{\left(\frac{x}{n}\right)^s}{s}\,ds = 0.\]

Now by \FR{86-3}{(3)}, since here
\[0 < \frac{x}{n} < 1,\]
\Pg{348}for $n \geq [x] + 1$ we have
\[\begin{aligned} \left| \int\limits_{a-Ti}^{a+Ti} \frac{\left(\frac{x}{n}\right)^s}{s}\,ds \right| &\leq \frac{2}{T} \frac{\left(\frac{x}{n}\right)^a}{-\log \frac{x}{n}} \\ &\leq \frac{2}{T} \frac{x^a}{\log \left(\frac{[x]+1}{x}\right)} \frac{1}{n^a},\end{aligned}\]
and hence
\[\left| \sum\limits_{n=x+1}^{\infty} b_n \int\limits_{a-Ti}^{a+Ti} \frac{\left(\frac{x}{n}\right)^s}{s}\,ds \right| \leq \frac{2}{T} \frac{x^a}{\log \left(\frac{[x]+1}{x}\right)} \sum\limits_{n=x+1}^{\infty} \frac{|b_n|}{n^a},\]
whose right-hand side has, for $T = \infty$, the limit $0$.

\Sect{87}{§~87.\SourceMark{87}}{Application to the representation and calculation of $F(x, r)$.}{§ 87. Application to the representation and calculation of F(x, r).}

For the function $F(x, r)$ introduced in \Go{\Here-s-82}{§~82}, where for now I take $r$ to be real, we therefore have the following, since the corresponding Dirichlet series
\[\begin{aligned} \sum\limits_{p, m} \frac{\frac{\log p}{p^{mr}}}{p^{ms}} &= \sum\limits_{n=1}^{\infty} \frac{\frac{\Lambda(n)}{n^r}}{n^s} \\ &= \sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^{r+s}} \\ &= -\frac{\zeta'(r+s)}{\zeta(r+s)}\end{aligned}\]
certainly converges absolutely for $\sigma > 1 - r$: If we set
\[a = \operatorname{Max.}(1, 2 - r),\]
that is,
\[\begin{aligned} a &= 1 && \text{for } r \geq 1, \\ a &= 2 - r && \text{for } r \leq 1\end{aligned}\]
(so that $a > 0$ and $a > 1 - r$), then for $x > 0$ \Pg{349}we have
\[\begin{aligned} -2\pi i F(x, r) &= -2\pi i \sideset{}{'}\sum\limits_{p^m \leq x} \frac{\log p}{p^{mr}} \\ &= \lim_{T=\infty} \int\limits_{a-Ti}^{a+Ti} \frac{x^s}{s} \frac{\zeta'(r+s)}{\zeta(r+s)} ds \\ &= \lim_{T=\infty} \int\limits_{a+r-Ti}^{a+r+Ti} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds \\ &= \lim_{T=\infty} \int\limits_{b-Ti}^{b+Ti} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds,\end{aligned}\]
where
\[b = \operatorname{Max.}(2, 1+r),\]
that is,
\[\begin{array}{lll} b = 1+r & \text{for} & r \geq 1, \\ b = 2 & \text{for} & r \leq 1.\end{array}\]
In particular, if $T$ runs only through the discrete sequence of values $T_g (g = 2, 3, \cdots)$, this gives
\FA{87-1}\[-2\pi i F(x, r) = \lim_{g=\infty} \int\limits_{b-T_g i}^{b+T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds. \tag{1}\]

For now I take the real $r$ to be different from $1, -2, -4, -6, \cdots$; the cases $r = 1, -2, -4, -6, \cdots$ will follow afterward from the final formula by \Example{54}passage to the limit, since the left-hand side of \FR{87-1}{(1)} is continuous.

Let $x > 1$. I apply Cauchy's integral theorem to the integrand in \FR{87-1}{(1)} and to the rectangle with vertices $b \pm T_g i$, $-z \pm T_g i$, where $z$ is to be chosen as an odd integer $\geq 3$ and $\geq -r+1$. The integrand is meromorphic in the whole plane, and certainly none of its singular points lies on the boundary of this rectangle. For the pole of the first order $s = r$ with residue
\[\frac{\zeta'(r)}{\zeta(r)}\]
(we assumed $r$ different from the poles of $\frac{\zeta'(s)}{\zeta(s)}$) lies in the rectangle because
\[-z \leq r-1 < r < b,\]
and since $-z$ is not a zero of $\zeta(s)$ and the ordinates $\pm T_g$ are free of such zeros as well, there is no singular \Pg{350}point of the integrand on the boundary. In the interior are the following singular points, all poles of the first order:

1) $s = r$ with residue $\frac{\zeta'(r)}{\zeta(r)}$,

2) $s = 1$ with residue $-\frac{x^{1-r}}{1-r}$,

3) $s = -2, -4, \cdots, -z+1$, that is, $s = -2q$ for $q = 1, 2, \cdots, \left[\frac{z}{2}\right]$, with residue
\[\frac{x^{-2q-r}}{-2q-r},\]

4) the non-real $\varrho$ for which
\[-T_g < \gamma < T_g,\]
with residue
\[\frac{x^{\varrho-r}}{\varrho-r}.\]

Hence
\FA{87-2}\[\left\{\begin{aligned}{}&\frac{1}{2\pi i} \int\limits_{b-T_g i}^{b+T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds = -\frac{x^{1-r}}{1-r} + \sum\limits_{q=1}^{\frac{z}{2}} \frac{x^{-2q-r}}{-2q-r} + \sum\limits_{-T_g < \gamma < T_g} \frac{x^{\varrho-r}}{\varrho-r} + \frac{\zeta'(r)}{\zeta(r)} \\ &+ \frac{1}{2\pi i} \int\limits_{b-T_g i}^{-z-T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds + \frac{1}{2\pi i} \int\limits_{-z-T_g i}^{-z+T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds + \frac{1}{2\pi i} \int\limits_{-z+T_g i}^{b+T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds. \end{aligned}\right.. \tag{2}\]

In \FR{87-2}{(2)} I now let $z$ become infinite --- through odd values --- and claim that each of the four terms in question on the right (those depending on $z$) has a limit.

First, as for the next-to-last integral on the right, the path has the fixed length $2T_g$, and on it, by the theorem in \Go{\Here-s-83}{§~83}, we have
\[\begin{aligned} \left|\frac{\zeta'(s)}{\zeta(s)}\right| &< c_5 \log|s|, \\ \left|\frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)}\right| &< \frac{x^{-z-r}}{z+r} c_5 \log|s| \\ &< \frac{x^{-z-r}}{1} c_5 \log(z+T_g),\end{aligned}\]
a bound independent of the points $s$ on the path of integration and with limit $0$ for $z = \infty$. Hence
\[\lim_{z=\infty} \int\limits_{-z-T_g i}^{-z+T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds = 0.\]

\Pg{351}For the other two integrals on the right in \FR{87-2}{(2)}, wherever $\sigma \leq -1$, the theorem in \Go{\Here-s-83}{§~83} again gives
\[\begin{aligned} \left|\frac{\zeta'(s)}{\zeta(s)}\right| &< c_5 \log|s|, \\ \left|\frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)}\right| &< \frac{x^{\sigma-r}}{|s-r|} c_5 \log|s|.\end{aligned}\]
Since for $s = \sigma \pm T_g i$ we have
\[\lim_{\sigma=-\infty} \frac{\log|s|}{|s-r|} = 0,\]
a fortiori on the part $\sigma \leq -1$ of the line $t = T_g$ or $t = -T_g$,
\[\frac{\log|s|}{|s-r|}\]
is below a finite bound. Since
\[\int\limits_{-\infty}^{-1} x^{\sigma} d\sigma\]
converges, these two integrals can be extended to $\sigma = -\infty$, and so they certainly have a limit as $z$ increases through odd values.

Finally, since $x > 1$, we have the limit
\[\lim_{z=\infty} \sum\limits_{q=1}^{\frac{z}{2}} \frac{x^{-2q-r}}{-2q-r} = -\sum\limits_{q=1}^{\infty} \frac{x^{-2q-r}}{2q+r}.\]

Passage to the limit $z = \infty$ therefore gives
\FA{87-3}\[\left\{\begin{aligned} \frac{1}{2\pi i} \int\limits_{b-T_g i}^{b+T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds = &-\frac{x^{1-r}}{1-r} - \sum\limits_{q=1}^{\infty} \frac{x^{-2q-r}}{2q+r} + \sum\limits_{-T_g < \gamma < T_g} \frac{x^{\varrho-r}}{\varrho-r} + \frac{\zeta'(r)}{\zeta(r)} \\ &-\frac{1}{2\pi i} \int\limits_{-\infty-T_g i}^{b-T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds + \frac{1}{2\pi i} \int\limits_{-\infty+T_g i}^{b+T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds. \end{aligned}\right.. \tag{3}\]

Now I let $g$ become infinite (through integer values). I cannot show directly that the sum on the right in \FR{87-3}{(3)} that depends on $g$ has a limit, but I can show this for the left-hand side and the two integrals on the right that depend on $g$. That in turn shows that the sum
\[\sum\limits_{-T_g < \gamma < T_g} \frac{x^{\varrho-r}}{\varrho-r}\]
has a limit too.

\Pg{352}First, by \FR{87-1}{(1)}, the left-hand side of \FR{87-3}{(3)} approaches the limit $-F(x, r)$. Further, in both integrals on the right, by the theorem in \Go{\Here-s-85}{§~85}, we have
\[\begin{aligned} \left|\frac{\zeta'(s)}{\zeta(s)}\right| &< c_{19} \log^2|s|, \\ \left|\frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)}\right| &< c_{19} x^{\sigma-r} \frac{\log^2|s|}{|s-r|}.\end{aligned}\]
Thus, provided only that
\[g > 2|r|,\]
we have
\[\begin{aligned} |s| &> 2|r|, \\ |s-r| &\geq |s| - |r| \\ &> \frac{|s|}{2} \\ \left|\frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)}\right| &< 2c_{19} x^{\sigma-r} \frac{\log^2|s|}{|s|}.\end{aligned}\]
Now $\frac{\log^2 y}{y}$ decreases for $y > e^2$ as $y$ increases, and
\[|s| \geq T_g,\]
so for $g > \operatorname{Max.}(2|r|, 8)$ we have
\[\left|\frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)}\right| < 2c_{19} x^{\sigma-r} \frac{\log^2 T_g}{T_g},\]
\FA{87-4}\[\left|\int\limits_{-\infty+T_g i}^{b+T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds\right| < 2c_{19} \frac{\log^2 T_g}{T_g} x^{-r} \int\limits_{-\infty}^{b} x^{\sigma} d\sigma, \tag{4}\]
and likewise
\FA{87-5}\[\left|\int\limits_{-\infty-T_g i}^{b-T_g i} \frac{x^{s-r}}{s-r} \frac{\zeta'(s)}{\zeta(s)} ds\right| < 2c_{19} \frac{\log^2 T_g}{T_g} x^{-r} \int\limits_{-\infty}^{b} x^{\sigma} d\sigma. \tag{5}\]
The (common) right-hand side of \FR{87-4}{(4)} and \FR{87-5}{(5)} has, for $g = \infty$, the limit $0$. Hence both integrals on the right in \FR{87-3}{(3)} have limit $0$.

Thus \FR{87-3}{(3)} gives, on passage to the limit $g = \infty$,
\FA{87-6}\[F(x, r) = \frac{x^{1-r}}{1-r} + \sum\limits_{q=1}^{\infty} \frac{x^{-2q-r}}{2q+r} - \lim_{g=\infty} \sum\limits_{-T_g < \gamma < T_g} \frac{x^{\varrho-r}}{\varrho-r} - \frac{\zeta'(r)}{\zeta(r)}. \tag{6}\]

It is now easy to prove that the infinite series
\FA{87-7}\[\sum\limits_{\varrho}\frac{x^{\varrho-r}}{\varrho-r},\tag{7}\]
ordered by increasing absolute value of the ordinates\footnote{The order of the $\varrho$ whose ordinates have the same absolute value does not matter.}, \Pg{353}converges. Since we know that
\[\lim_{g=\infty}\sum\limits_{-T_g<\gamma<T_g}\frac{x^{\varrho-r}}{\varrho-r}\]
exists, it remains only to show that
\FA{87-8}\[\lim_{g=\infty}\sum\limits_{g\leq|\gamma|\leq g+1}\left|\frac{x^{\varrho-r}}{\varrho-r}\right|=0.\tag{8}\]
This is sufficient: any sum of consecutive terms (from the beginning)
\[\sum\limits_{n=1}^{\nu}\frac{x^{\varrho_n-r}}{\varrho_n-r},\]
where the ordinate of $\varrho_\nu$ has absolute value greater than 2, differs, after all, from some
\[\sum\limits_{-T_g<\gamma<T_g}\frac{x^{\varrho-r}}{\varrho-r}\]
by a group of terms lying entirely in a pair of segments $-(g+1)\leq\gamma\leq-g$, $g\leq\gamma\leq g+1$. Now
\[\sum\limits_{g\leq|\gamma|\leq g+1}\left|\frac{x^{\varrho-r}}{\varrho-r}\right|\]
has only $O(\log g)$ terms; each is $\leq\frac{x^{1-r}}{g}$. This proves the assertion \FR{87-8}{(8)} and with it the convergence\footnote{Of course \FR{87-8}{(8)} also shows that the series \FR{87-7}{(7)} may be ordered by increasing absolute values of the $\varrho$, the order of the $\varrho$ of equal absolute value being immaterial. For the circle $|s|\leq r$, when $r>1$, intersects the line $\sigma=0$ at $\pm ri$ and the line $\sigma=1$ at $1\pm\sqrt{r^2-1}\cdot i$; it therefore contains all $\varrho$ for which $|\gamma|\leq\sqrt{r^2-1}$, and all $\varrho$ in the circle have $|\gamma|\leq r$. Since by \FR{87-8}{(8)} we certainly have
\[\lim_{r=\infty}\sum\limits_{\sqrt{r^2-1}\leq|\gamma|\leq r}\left|\frac{x^{\varrho-r}}{\varrho-r}\right|=0,\]
this proves the assertion.} of \FR{87-7}{(7)}, and \FR{87-6}{(6)} now gives the final formula
\FA{87-9}\[F(x,r)=\frac{x^{1-r}}{1-r}+\sum\limits_{q=1}^{\infty}\frac{x^{-2q-r}}{2q+r}-\sum\limits_{\varrho}\frac{x^{\varrho-r}}{\varrho-r}-\frac{\zeta'(r)}{\zeta(r)}\tag{9}\]
\Pg{354}for all real $r$ for which
\[\frac{\zeta'(r)}{\zeta(r)}\]
makes sense, that is, with $r=1,-2,-4,-6,\cdots$ excluded.

Now the left-hand side of \FR{87-9}{(9)} is defined and continuous for all real $r$. The value at $r=1$ or at $r=-2q_0$ is therefore the limit of the right-hand side as $r$ approaches the value $r_0$ in question. The sum
\[\sum\limits_{\varrho}\frac{x^{\varrho-r}}{\varrho-r}\]
is uniformly convergent on every finite interval of $r$
\[r_1\leq r\leq r_2,\]
since
\[\frac{x^{\varrho-r}}{\varrho-r}=x^{-r}\frac{x^{\varrho}}{\varrho}+\frac{x^{\varrho-r}r}{\varrho(\varrho-r)}\]
and
\[\left|\frac{x^{\varrho-r}r}{\varrho(\varrho-r)}\right|\leq\frac{x^{1-r_1}\operatorname{Max.}(|r_1|,|r_2|)}{|\gamma|\cdot|\gamma|},\]
where the right-hand side is the general positive term of a convergent series and is independent of $r$. Thus
\[\lim_{r=r_0}\sum\limits_{\varrho}\frac{x^{\varrho-r}}{\varrho-r}=\sum\limits_{\varrho}\frac{x^{\varrho-r_0}}{\varrho-r_0}.\]
Also, on every finite segment
\[r_1\leq r\leq r_2,\]
the series
\[\sideset{}{'}\sum\limits_{q=1}^{\infty}\frac{x^{-2q-r}}{2q+r}\]
is uniformly convergent, the prime indicating that all terms for which $2q+r$ belongs to the interval $(r_1\cdots r_2)$ are to be left out of the sum; for when $q>\operatorname{Max.}(|r_1|,|r_2|)$, we have
\[\frac{x^{-2q-r}}{2q+r}<\frac{x^{-2q-r_1}}{q}.\]
Hence
\FA{87-10}\[\begin{aligned}F(x,1)&=\lim_{r=1}F(x,r)\\&=\sum\limits_{q=1}^{\infty}\frac{x^{-2q-1}}{2q+1}-\sum\limits_{\varrho}\frac{x^{\varrho-1}}{\varrho-1}+\lim_{r=1}\left(\frac{x^{1-r}}{1-r}-\frac{\zeta'(r)}{\zeta(r)}\right),\end{aligned}\tag{10}\]
\Pg{355}and for $q_0=1,2,3,\cdots$,
\FA{87-11}\[\begin{aligned}F(x,-2q_0)&=\lim_{r=-2q_0}F(x,r)\\&=\frac{x^{1+2q_0}}{1+2q_0}+\sum\limits_{\substack{q=1\\q\neq q_0}}^{\infty}\frac{x^{-2q+2q_0}}{2q-2q_0}-\sum\limits_{\varrho}\frac{x^{\varrho+2q_0}}{\varrho+2q_0}+\lim_{r=-2q_0}\left(\frac{x^{-2q_0-r}}{2q_0+r}-\frac{\zeta'(r)}{\zeta(r)}\right).\end{aligned}\tag{11}\]
In other words: \FR{87-9}{(9)} is valid for all real $r$ if, in the cases $r=1$ and $r=-2q_0$, the sum of the two meaningless terms is taken to mean the limit as $r$ approaches the value in question.

By the way, in \FR{87-10}{(10)} we have
\[\begin{aligned}{}&\lim_{r=1}\left(\frac{x^{1-r}}{1-r}-\frac{\zeta'(r)}{\zeta(r)}\right)\\&=\lim_{r=1}\left(\left(-\frac{1}{r-1}+\log x-\frac{\log^2 x}{2}(r-1)+\cdots\right)+\left(\frac{1}{r-1}-C+e_1(r-1)+\cdots\right)\right)\\&=\log x-C,\end{aligned}\]
and in \FR{87-11}{(11)}, if we set
\[\lim_{r=-2q_0}\left(-\frac{\zeta'(r)}{\zeta(r)}+\frac{1}{2q_0+r}\right)=B_{-2q_0},\]
we have
\[\begin{aligned}\lim_{r=-2q_0}\left(\frac{x^{-2q_0-r}}{2q_0+r}-\frac{\zeta'(r)}{\zeta(r)}\right)&=\lim_{r=-2q_0}\left(\left(\frac{1}{2q_0+r}-\log x+\cdots\right)-\left(\frac{1}{2q_0+r}-B_{-2q_0}+\cdots\right)\right)\\&=-\log x+B_{-2q_0}.\end{aligned}\]

It is easy to see that formula \FR{87-9}{(9)} for $F(x,r)$ is also valid, with the same granum salis, if $r$ denotes any complex number. For the left-hand side $F(x,r)$ of \FR{87-9}{(9)} is, for fixed $x$, an entire transcendental function of $r$. Further, in every finite circle
\[|r|<c\]
in the $r$-plane, both series on the right-hand side of \FR{87-9}{(9)} are evidently uniformly convergent if the terms for which $2q+r$ or $\varrho-r$ lies in that circle are omitted. For in
\[\frac{x^{\varrho-r}}{\varrho-r}=x^{-r}\frac{x^{\varrho}}{\varrho}+\frac{x^{\varrho-r}r}{\varrho(\varrho-r)},\]
as long as $|\gamma|$ is sufficiently large, the absolute value of the second term in the circle $|r|<c$ is
\[\left|\frac{x^{\varrho-r}r}{\varrho(\varrho-r)}\right|<\frac{x^{1+c}c}{|\gamma|\left|\frac{\gamma}{2}\right|},\]
\Pg{356}which gives the uniform convergence of
\[\sideset{}{'}\sum\limits_{\varrho}\frac{x^{\varrho-r}r}{\varrho(\varrho-r)},\]
and hence of
\[\sideset{}{'}\sum\limits_{\varrho}\frac{x^{\varrho-r}}{\varrho-r}=x^{-r}\sideset{}{'}\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho}+\sideset{}{'}\sum\limits_{\varrho}\frac{x^{\varrho-r}r}{\varrho(\varrho-r)};\]
and in the series
\[\sideset{}{'}\sum\limits_{q=1}^{\infty}\frac{x^{-2q-r}}{2q+r},\]
from a certain $q$ on, we have
\[\left|\frac{x^{-2q-r}}{2q+r}\right|<\frac{x^{-2q+c}}{q}.\]
The right-hand side of \FR{87-9}{(9)} therefore represents a regular function in the whole plane with the poles of $\frac{\zeta'(r)}{\zeta(r)}$ removed; consequently \FR{87-9}{(9)} holds in this punctured plane as well. And finally we see that \FR{87-9}{(9)} still holds when $r$ coincides with $\nu$ zeros $\varrho_0$ (a zero of order $\nu$, $\nu\geq 1$) of the zeta function, provided only that the part which is meaningless for $r=\varrho_0$,
\[-\nu\frac{x^{\varrho_0-r}}{\varrho_0-r}-\frac{\zeta'(r)}{\zeta(r)},\]
is given the meaning
\[\lim_{r=\varrho_0}\left(-\nu\frac{x^{\varrho_0-r}}{\varrho_0-r}-\frac{\zeta'(r)}{\zeta(r)}\right),\]
that is, the value
\[-\nu\log x+B_{\varrho_0},\]
where we have set
\[B_{\varrho_0}=\lim_{r=\varrho_0}\left(-\frac{\zeta'(r)}{\zeta(r)}+\frac{\nu}{-\varrho_0+r}\right).\]

Thus \FR{87-9}{(9)} holds for all complex $r$, provided that in the cases
\[r=1,\;-2q_0,\;\varrho\]
the group of finitely many meaningless terms that occurs is taken to mean its limit.

\Sect{88}{\Pg{357}§~88.\SourceMark{88}}{Passing to $f(x, r)$.}{§ 88. Passing to f(x, r).}

By definition we had
\[\begin{aligned} f(x, r) &= \sideset{}{'}\sum\limits_{p^m \leq x} \frac{1}{m p^{mr}}, \\ F(x, r) &= \sideset{}{'}\sum\limits_{p^m \leq x} \frac{\log p}{p^{mr}},\end{aligned}\]
where in both sums the term with $p_0^{m_0} = x$, if there is one, is given the factor $\frac{1}{2}$. We have
\[F(x, r) = -\frac{\partial}{\partial r} f(x, r),\]
so for real $R$,
\[f(x, R) = -\int\limits_0^R F(x, r)\, dr + c(x),\]
where the constant of integration (with respect to $r$), $c(x)$, is readily found from
\[\begin{aligned} \lim\limits_{R = \infty} f(x, R) &= 0 \\ &= -\int\limits_0^\infty F(x, r)\, dr + c(x)\end{aligned}\]
to be
\[c(x) = \int\limits_0^\infty F(x, r)\, dr,\]
so that
\[f(x, R) = \int\limits_R^\infty F(x, r)\, dr.\]
In particular, then,
\[\begin{aligned} f(x) &= f(x, 0) \\ &= \int\limits_0^\infty F(x, r)\, dr.\end{aligned}\]

Let $x$ be $> 1$.

I. I will first give an explicit representation of $f(x, R)$ for $-2 < R < 1$. Identity \FR{87-9}{(9)} of the \Go{\Here-s-87}{preceding section} holds along the path from $r = R$ to $r = \infty$, except at the point $r = 1$, which lies above $R$. Now for positive $h$ decreasing to zero we have
\[f(x, R) = \lim\limits_{h = 0} \left( \int\limits_R^{1 - h} F(x, r)\, dr + \int\limits_{1 + h}^\infty F(x, r)\, dr \right).\]
But each of the two sums in that identity \FR{87-9}{(9)},
\[F(x, r) = \frac{x^{1 - r}}{1 - r} + \sum\limits_{q = 1}^\infty \frac{x^{-2q - r}}{2q + r} - \sum\limits_{\varrho} \frac{x^{\varrho - r}}{\varrho - r} - \frac{\zeta'(r)}{\zeta(r)},\]
\Pg{358}has a meaning even at the point $r = 1$, so there is no need to introduce $h$ provisionally for them, and we have
\FA{88-1}\[\left\{ \begin{aligned} f(x, R) = {} & \lim\limits_{h = 0} \left( \int\limits_R^{1 - h} \left( \frac{x^{1 - r}}{1 - r} - \frac{\zeta'(r)}{\zeta(r)} \right) dr + \int\limits_{1 + h}^\infty \left( \frac{x^{1 - r}}{1 - r} - \frac{\zeta'(r)}{\zeta(r)} \right) dr \right) \\ & + \int\limits_R^\infty \left( \sum\limits_{q = 1}^\infty \frac{x^{-2q - r}}{2q + r} - \sum\limits_{\varrho} \frac{x^{\varrho - r}}{\varrho - r} \right) dr; \end{aligned} \right.; \tag{1}\]
for we may integrate both $\frac{x^{1 - r}}{1 - r}$ and $\frac{\zeta'(r)}{\zeta(r)}$ up to $\infty$, and hence their difference as well. We have
\[\begin{aligned} \int\limits_{1 + h}^\infty \frac{\zeta'(r)}{\zeta(r)}\, dr &= -\int\limits_{1 + h}^\infty \sum\limits_{p, m} \frac{\log p}{p^{mr}}\, dr \\ &= -\sum\limits_{p, m} \frac{1}{m p^{m(1 + h)}} \\ &= -\log \zeta(1 + h) \\ &= -\Zeta(1 + h).\end{aligned}\]
Further, let $\Zeta(R)$ denote the value that the function
\[\begin{aligned} \Zeta(s) &= \log \zeta(s) \\ &= \sum\limits_{p, m} \frac{1}{m p^{ms}},\end{aligned}\]
one-valued for $\sigma > 1$, takes at the point $R$ when continued along the real axis with an upward \Example{14}indentation to avoid the singular point $s = 1$. Then
\FA{88-2}\[-\Zeta(R) = \lim\limits_{h = 0} \left( \int\limits_R^{1 - h} \frac{\zeta'(r)}{\zeta(r)}\, dr + \int\limits_{1 - h}^{1 + h} \frac{\zeta'(r)}{\zeta(r)}\, dr + \int\limits_{1 + h}^\infty \frac{\zeta'(r)}{\zeta(r)}\, dr \right), \tag{2}\]
where the first and third integrals are taken along straight paths and the second along the upper semicircle of radius $h$. Now since
\[\begin{aligned} \lim\limits_{h = 0} \int\limits_{1 - h}^{1 + h} \frac{\zeta'(r)}{\zeta(r)}\, dr &= -\lim\limits_{h = 0} \int\limits_{1 - h}^{1 + h} \frac{dr}{r - 1} \\ &= -\lim\limits_{h = 0} \int\limits_{\pi}^{0} \frac{h e^{\varphi i} i\, d\varphi}{h e^{\varphi i}} \\ &= -\lim\limits_{h = 0} (-\pi i) \\ &= \pi i,\end{aligned}\]
\Pg{359}it follows from \FR{88-2}{(2)} that for the following part of the right-hand side of \FR{88-1}{(1)} we have
\[\begin{aligned} \lim\limits_{h = 0} \left( -\int\limits_R^{1 - h} \frac{\zeta'(r)}{\zeta(r)}\, dr - \int\limits_{1 + h}^\infty \frac{\zeta'(r)}{\zeta(r)}\, dr \right) &= \Zeta(R) + \pi i \\ &= \log \zeta(R) + \pi i;\end{aligned}\]
this real number equals the real value of
\[\log (-\zeta(R)).\]
Further,
\[\begin{aligned} \lim\limits_{h = 0} \left( \int\limits_R^{1 - h} \frac{x^{1 - r}}{1 - r}\, dr + \int\limits_{1 + h}^\infty \frac{x^{1 - r}}{1 - r}\, dr \right) &= \lim\limits_{h = 0} \left( \int\limits_{-\infty}^{-h} \frac{x^y}{y}\, dy + \int\limits_h^{1 - R} \frac{x^y}{y}\, dy \right) \\ &= \lim\limits_{h = 0} \left( \int\limits_0^{x^{-h}} \frac{du}{\log u} + \int\limits_{x^h}^{x^{1 - R}} \frac{du}{\log u} \right),\end{aligned}\]
and so, since
\[\begin{aligned} \lim\limits_{h = 0} \int\limits_{2 - x^{-h}}^{x^h} \frac{du}{\log u} &= \lim\limits_{h = 0} \int\limits_{1 + h \log x + \cdots}^{1 + h \log x + \cdots} \frac{du}{\log u} \\ &= 0,\end{aligned}\]
we have
\[\begin{aligned} \lim\limits_{h = 0} \left( \int\limits_R^{1 - h} \frac{x^{1 - r}}{1 - r}\, dr + \int\limits_{1 + h}^\infty \frac{x^{1 - r}}{1 - r}\, dr \right) &= \lim\limits_{h = 0} \left( \int\limits_0^{x^{-h}} \frac{du}{\log u} + \int\limits_{2 - x^{-h}}^{x^{1 - R}} \frac{du}{\log u} \right) \\ &= \lim\limits_{\delta = 0} \left( \int\limits_0^{1 - \delta} \frac{du}{\log u} + \int\limits_{1 + \delta}^{x^{1 - R}} \frac{du}{\log u} \right),\end{aligned}\]
that is, by the definition in \Go{\Here-s-4}{§~4},
\[= \operatorname{Li}(x^{1 - R}).\]

I further assert that each of the two infinite series $\sum\limits_{q = 1}^\infty \frac{x^{-2q - r}}{2q + r}$ and $\sum\limits_{\varrho} \frac{x^{\varrho - r}}{\varrho - r}$ can be integrated on its own, term by term, from $r = R$ to $r = \infty$. For
\[\sum\limits_{\varrho} \frac{x^{\varrho - r}}{\varrho - r}\]
this follows from
\[\frac{x^{\varrho - r}}{\varrho - r} = x^{-r} \frac{x^{\varrho}}{\varrho} + \frac{x^{\varrho - r} r}{\varrho(\varrho - r)};\]
\Pg{360}for in the first term on the right we can take out the factor $x^{-r}$, which gives
\[\int\limits_R^\infty x^{-r} \sum\limits_{\varrho} \frac{x^{\varrho}}{\varrho}\, dr = \sum\limits_{\varrho} \frac{x^{\varrho}}{\varrho} \int\limits_R^\infty x^{-r}\, dr,\]
and by the bound
\[\left| \frac{x^{\varrho - r} r}{\varrho(\varrho - r)} \right| \leq \frac{x^{1 - r} |r|}{\gamma^2}\]
the second can be integrated up to $r = \infty$, term by term, since
\[\int\limits_R^\infty x^{-r} |r|\, dr\]
converges. For
\[\sum\limits_{q = 1}^\infty \frac{x^{-2q - r}}{2q + r}\]
this follows still more easily from
\[\left| \frac{x^{-2q - r}}{2q + r} \right| \leq \frac{x^{-2q}}{2q + R} x^{-r}.\]

So from \FR{88-1}{(1)} I get
\[f(x, R) = \operatorname{Li}(x^{1 - R}) + \log (-\zeta(R)) + \sum\limits_{q = 1}^\infty \int\limits_R^\infty \frac{x^{-2q - r}}{2q + r}\, dr - \sum\limits_{\varrho} \int\limits_R^\infty \frac{x^{\varrho - r}}{\varrho - r}\, dr.\]

Some things here can still be simplified. Taking into account the definition of $\operatorname{Li}(e^w)$ in \Go{\Here-s-5}{§~5}, we have
\[\begin{aligned} \int\limits_R^\infty \frac{x^{\varrho - r}}{\varrho - r}\, dr &= \int\limits_{-\infty + \gamma i}^{\varrho - R} \frac{x^y}{y}\, dy \\ &= \int\limits_{-\infty + \gamma i \log x}^{(\varrho - R) \log x} \frac{e^s}{s}\, ds \\ &= \operatorname{Li}(x^{\varrho - R}) \mp \pi i,\end{aligned}\]
where the sign $-$ applies for $\gamma > 0$ and the sign $+$ for $\gamma < 0$.

Finally,
\[\begin{aligned} \sum\limits_{q = 1}^\infty \int\limits_R^\infty \frac{x^{-2q - r}}{2q + r}\, dr &= \sum\limits_{q = 1}^\infty \int\limits_{2q + R}^\infty \frac{x^{-s}}{s}\, ds \\ &= \sum\limits_{q = 1}^\infty \int\limits_1^\infty \frac{x^{-(2q + R) u}}{u}\, du,\end{aligned}\]
\Pg{361}so, since all the terms are positive and we may therefore interchange summation and integration,
\[\begin{aligned} \sum\limits_{q=1}^{\infty}\int\limits_{R}^{\infty}\frac{x^{-2q-r}}{2q+r}dr &= \int\limits_{1}^{\infty}\sum\limits_{q=1}^{\infty}\frac{x^{-(2q+R)u}}{u}du \\ &= \int\limits_{1}^{\infty}\frac{x^{-Ru}}{u}\frac{x^{-2u}}{1-x^{-2u}}du \\ &= \int\limits_{1}^{\infty}\frac{x^{-Ru}}{u}\frac{1}{x^{2u}-1}du \\ &= \int\limits_{x}^{\infty}\frac{y^{-R}}{y\log y(y^2-1)}dy.\end{aligned}\]

So for $-2<R<1$ the result is:
\FA{88-3}\[\left\{\begin{aligned}{}&f(x,R)=\operatorname{Li}(x^{1-R})+\log(-\zeta(R)) \\ &-\sum\limits_{\varrho}\left(\operatorname{Li}(x^{\varrho-R})\mp\pi i\right)+\int\limits_{x}^{\infty}\frac{y^{-R}}{y\log y(y^2-1)}dy. \end{aligned}\right.. \tag{3}\]

In particular, for $R=0$ we have, on account of
\[-\zeta(0)=\frac{1}{2},\]
\[\begin{aligned} f(x)&=f(x,0) \\ &=\operatorname{Li}(x)-\sum\limits_{\varrho}\left(\operatorname{Li}(x^{\varrho})\mp\pi i\right)+\int\limits_{x}^{\infty}\frac{dy}{(y^2-1)y\log y}-\log 2.\end{aligned}\]
So if the roots $\varrho$ are grouped into pairs $\varrho',\varrho''$, with $\varrho''=1-\varrho'$, we have
\[f(x)=\operatorname{Li}(x)-\sum\limits_{\varrho',\varrho''}\left(\operatorname{Li}(x^{\varrho'})+\operatorname{Li}(x^{\varrho''})\right)+\int\limits_{x}^{\infty}\frac{1}{(y^2-1)y\log y}dy-\log 2,\]
as already announced in \Go{\Here-s-5}{§~5} of the introduction.

I will now give a representation of $f(x,R)$ for all complex $R$ as well, again directly\footnote{Of course it could also be derived from $f(x,R)$, $-2<R<1$, since $f(x,R)$ is an entire function of $R$ and all the terms on the right in \FR{88-3}{(3)} need only be studied as analytic functions of $R$ and continued along simultaneous paths.} from $F(x,r)$ in the same way. It is enough to consider an $R$ different from 1 and from all $-2q$ and $\varrho$; \Pg{362}at an $R$ thus excluded, $f(x,R)$ is simply the limit of the expression that otherwise holds\footnote{Of course it is easy to check that this precaution is needed for only finitely many terms, while in the others $R$ can be substituted directly.}.

II. First let $R$ be real, $<-2$, and different from $-4,-6,\cdots,-2q,\cdots$. Let $q_0$ be the integer for which
\[-2(q_0+1)<R<-2q_0.\]

Then
\[\begin{aligned} f(x,R)&=\int\limits_{R}^{\infty}F(x,r)dr \\ &=\int\limits_{R}^{\infty}\left(\frac{x^{1-r}}{1-r}+\sum\limits_{q=1}^{\infty}\frac{x^{-2q-r}}{2q+r}-\sum\limits_{\varrho}\frac{x^{\varrho-r}}{\varrho-r}-\frac{\zeta'(r)}{\zeta(r)}\right)dr \\ &=\int\limits_{R}^{\infty}\left(\frac{x^{1-r}}{1-r}+\sum\limits_{q=1}^{q_0}\frac{x^{-2q-r}}{2q+r}-\frac{\zeta'(r)}{\zeta(r)}\right)dr+\sum\limits_{q=q_0+1}^{\infty}\int\limits_{R}^{\infty}\frac{x^{-2q-r}}{2q+r}dr-\sum\limits_{\varrho}\int\limits_{R}^{\infty}\frac{x^{\varrho-r}}{\varrho-r}dr.\end{aligned}\]

In this formula,
\[\begin{aligned}{}&\int\limits_{R}^{\infty}\left(\frac{x^{1-r}}{1-r}+\sum\limits_{q=1}^{q_0}\frac{x^{-2q-r}}{2q+r}-\frac{\zeta'(r)}{\zeta(r)}\right)dr \\ &=\lim\limits_{h=0}\left(\int\limits_{R}^{1-h}\frac{x^{1-r}}{1-r}dr+\int\limits_{1+h}^{\infty}\frac{x^{1-r}}{1-r}dr\right)+\sum\limits_{q=1}^{q_0}\left(\int\limits_{R}^{-2q-h}\frac{x^{-2q-r}}{2q+r}dr+\int\limits_{-2q+h}^{\infty}\frac{x^{-2q-r}}{2q+r}dr\right) \\ &-\lim\limits_{h=0}\left(\int\limits_{R}^{-2q_0-h}\frac{\zeta'(r)}{\zeta(r)}dr+\int\limits_{-2q_0+h}^{-2(q_0-1)-h}\frac{\zeta'(r)}{\zeta(r)}dr+\cdots+\int\limits_{-4+h}^{-2-h}\frac{\zeta'(r)}{\zeta(r)}dr+\int\limits_{-2+h}^{1-h}\frac{\zeta'(r)}{\zeta(r)}dr+\int\limits_{1+h}^{\infty}\frac{\zeta'(r)}{\zeta(r)}dr\right) \\ &=\operatorname{Li}(x^{1-R})-\sum\limits_{q=1}^{q_0}\operatorname{Li}(x^{-2q-R})+\log\zeta(R)-(q_0-1)\pi i,\end{aligned}\]
where $\log\zeta(R)$ denotes the value on continuation along the real axis with upward indentations around the singular points.

Further,
\[\int\limits_{R}^{\infty}\frac{x^{\varrho-r}}{\varrho-r}dr=\operatorname{Li}(x^{\varrho-R})\mp\pi i,\]
\Pg{363}where the sign $-$ applies for $\gamma>0$ and the sign $+$ for $\gamma<0$. Finally,
\[\begin{aligned} \sum\limits_{q=q_0+1}^{\infty}\int\limits_{R}^{\infty}\frac{x^{-2q-r}}{2q+r}dr&=\int\limits_{1}^{\infty}\sum\limits_{q=q_0+1}^{\infty}\frac{x^{-(2q+R)u}}{u}du \\ &=\int\limits_{1}^{\infty}\frac{x^{-(2q_0+R)u}}{u}\frac{x^{-2u}}{1-x^{-2u}}du \\ &=\int\limits_{x}^{\infty}\frac{y^{-2q_0-R}}{y\log y(y^2-1)}dy.\end{aligned}\]

So the result is:
\[\begin{aligned}{}&f(x,R)=\operatorname{Li}(x^{1-R})-\sum\limits_{q=1}^{q_0}\operatorname{Li}(x^{-2q-R})+\log\zeta(R) \\ &-(q_0-1)\pi i-\sum\limits_{\varrho}\left(\operatorname{Li}(x^{\varrho-R})\mp\pi i\right)+\int\limits_{x}^{\infty}\frac{y^{-2q_0-R}}{y\log y(y^2-1)}dy.\end{aligned}\]
Eo ipso it is clear from the fact that the result is real (and can also be seen directly) that here
\[\log\zeta(R)-(q_0-1)\pi i=\log|\zeta(R)|,\]
where $\log$ on the right denotes the real value.

III. For $R>1$ the procedure gives
\[f(x,R)=\int\limits_{R}^{\infty}\frac{x^{1-r}}{1-r}dr+\log\zeta(R)-\sum\limits_{\varrho}\left(\operatorname{Li}(x^{\varrho-R})\mp\pi i\right)+\int\limits_{x}^{\infty}\frac{y^{-R}}{y\log y(y^2-1)}dy,\]
and the two integrals here can still be combined:
\[\begin{aligned} \int\limits_{R}^{\infty}\frac{x^{1-r}}{1-r}dr&=\int\limits_{-\infty}^{1-R}\frac{x^s}{s}ds \\ &=-\int\limits_{1}^{\infty}\frac{x^{-(R-1)u}}{u}du \\ &=-\int\limits_{x}^{\infty}\frac{y^{-(R-1)}}{y\log y}dy,\end{aligned}\]
so
\[\int\limits_{R}^{\infty}\frac{x^{1-r}}{1-r}dr+\int\limits_{x}^{\infty}\frac{y^{-R}}{y\log y(y^2-1)}dy=\int\limits_{x}^{\infty}\frac{y^{-R}}{y\log y}\left(\frac{1}{y^2-1}-y\right)dy.\]

\Pg{364}IV. Let $R=R_1+R_2i$ be non-real and different from every $\varrho$. If no $\varrho$ has ordinate $R_2$, then integrating horizontally gives
\[\begin{aligned} f(x,R)&=\int\limits_{R}^{\infty+R_2i}F(x,r)dr \\ &=\int\limits_{R}^{\infty+R_2i}\frac{x^{1-r}}{1-r}dr+\sum\limits_{q=1}^{\infty}\int\limits_{R}^{\infty+R_2i}\frac{x^{-2q-r}}{2q+r}dr-\sum\limits_{\varrho}\int\limits_{R}^{\infty+R_2i}\frac{x^{\varrho-r}}{\varrho-r}dr-\int\limits_{R}^{\infty+R_2i}\frac{\zeta'(r)}{\zeta(r)}dr \\ &=\left(\operatorname{Li}(x^{1-R})\mp\pi i\right)-\sum\limits_{q=1}^{\infty}\left(\operatorname{Li}(x^{-2q-R})\mp\pi i\right)-\sum\limits_{\varrho}\left(\operatorname{Li}(x^{\varrho-R})\mp\pi i\right)+\log\zeta(R),\end{aligned}\]
where $-$ or $+$ applies according as the exponent of $x$ in the preceding $\operatorname{Li}$ has positive or negative ordinate, and where $\log\zeta(R)$ denotes the value on direct continuation along the line of ordinate $R_2$.

V. Finally, take $R=R_1+R_2i$ and suppose the roots of ordinate $R_2$, assumed to differ from $R$, are
\[\varrho=\varrho'_1,\cdots,\varrho'_{\alpha}\]
with abscissa $<R_1$, and
\[\varrho=\varrho''_1,\cdots,\varrho''_{\beta}\]
with abscissa $>R_1$ (where we may have $\alpha$ or $\beta=0$, so that the corresponding terms then do not appear). If $\sideset{}{'}\sum\limits_{\varrho}$ refers to the remaining $\varrho$, we get
\[\begin{aligned}{}&f(x,R)=\left(\operatorname{Li}(x^{1-R})\mp\pi i\right)-\sum\limits_{q=1}^{\infty}\left(\operatorname{Li}(x^{-2q-R})\mp\pi i\right) \\ &-\sideset{}{'}\sum\limits_{\varrho}\left(\operatorname{Li}(x^{\varrho-R})\mp\pi i\right)-\sum\limits_{\nu=1}^{\alpha}\int\limits_{-\infty}^{\varrho'_{\nu}-R}\frac{x^s}{s}ds-\sum\limits_{\nu=1}^{\beta}\operatorname{Li}(x^{\varrho''_{\nu}-R})+\log\zeta(R)-\beta\pi i,\end{aligned}\]
where $\log\zeta(R)$ denotes the value on continuation along the line of ordinate $R_2$ with upward indentations.

\Sect{89}{§~89.\SourceMark{89}}{On the nature of the convergence of $\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho}$.}{§ 89. On the nature of the convergence of Σ xϱ/(ϱ).}

The formula for $F(x,r)$ is the clearer one, since it does not bring in the integrals, so I will take it as the starting point for what follows. It is enough to take $r=0$, since after all the \Pg{365}series
\[\sum\limits_{\varrho}\frac{x^{\varrho-r}}{\varrho-r}\]
that occurs in the general case differs from
\[x^{-r}\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho}\]
only by the expression
\[\sum\limits_{\varrho}\frac{x^{\varrho-r}r}{\varrho(\varrho-r)},\]
which for fixed $r$ is uniformly convergent for $x_0 \leq x \leq x_1$, where $x_1 > x_0 > 1$; indeed,
\[\begin{aligned}\left|\frac{x^{\varrho-r}r}{\varrho(\varrho-r)}\right| &\leq \frac{x^{1-\Re(r)}|r|}{|\varrho||\varrho-r|}\\ &\leq \frac{|r|\operatorname{Max.}(x_0^{1-\Re(r)}, x_1^{1-\Re(r)})}{|\varrho||\varrho-r|}.\end{aligned}\]
So I consider the formula
\[\begin{aligned}F(x, 0) &= x + \sum\limits_{q=1}^{\infty}\frac{x^{-2q}}{2q} - \sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho} - \frac{\zeta'(0)}{\zeta(0)}\\ &= x - \frac{1}{2}\log\left(1 - \frac{1}{x^2}\right) - \log 2\pi - \sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho}.\end{aligned}\]
For values that are not prime powers the left-hand side is the function $\psi(x)$; for $x = p_0^{m_0}$ it equals $\psi(x) - \frac{1}{2}\log p_0$. It is therefore continuous for nonintegral $x > 1$ and also for integers that are not prime powers, but discontinuous on both sides at prime powers. The same therefore holds for the series ordered by increasing absolute value of the ordinates\footnote{By the way, according to \Go{\Here-s-76}{§~76} this series also converges for $x = 1$, but it is discontinuous there from the right, since as $x$ decreases to 1,
\[\lim\limits_{x=1}\log\left(1 - \frac{1}{x^2}\right) = -\infty.\]
It converges for $0 < x < 1$ as well, since
\[\frac{x^{\varrho}}{\varrho} = \frac{\left(\frac{1}{x}\right)^{-\varrho}}{\varrho} = x\frac{\left(\frac{1}{x}\right)^{1-\varrho}}{\varrho} = -x\frac{\left(\frac{1}{x}\right)^{1-\varrho}}{1-\varrho} + x\frac{\left(\frac{1}{x}\right)^{1-\varrho}}{\varrho(1-\varrho)}\]
and $1 - \varrho$ runs through all the complex roots as $\varrho$ does.}
\[\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho}.\]
\Pg{366}Since this series represents a function that is discontinuous on both sides at all prime powers, it is not uniformly convergent in any interval $x_0 \leq x \leq x_1$ that contains at least one prime power in its interior or at an endpoint. The fact established above that the sum of the series is continuous does not settle whether the series converges uniformly in an interval free of prime powers, but I will now show that it always does.

Let
\[1 < x_0 < x_1,\]
then, and suppose that the interval
\[x_0 \leq x \leq x_1\]
is free of prime powers. Then by the first theorem of \Go{\Here-s-86}{§~86}, for $T > 0$,
\[\begin{aligned}{}&\left|\int\limits_{2-Ti}^{2+Ti}\frac{x^s}{s}\sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^s}\,ds - 2\pi i F(x, 0)\right|\\ &\quad\leq \left|\sum\limits_{n=1}^{x}\Lambda(n)\left(\int\limits_{2-Ti}^{2+Ti}\frac{\left(\frac{x}{n}\right)^s}{s}\,ds - 2\pi i\right)\right| + \left|\sum\limits_{n=x+1}^{\infty}\Lambda(n)\int\limits_{2-Ti}^{2+Ti}\frac{\left(\frac{x}{n}\right)^s}{s}\,ds\right|\\ &\quad\leq \sum\limits_{n<x_0}\Lambda(n)\frac{2}{T}\frac{\left(\frac{x}{n}\right)^2}{\log\frac{x}{n}} + \sum\limits_{n>x_1}\Lambda(n)\frac{2}{T}\frac{\left(\frac{x}{n}\right)^2}{\log\frac{n}{x}};\end{aligned}\]
if $\eta$ is chosen positive and smaller than both the distance from the interval $(x_0 \cdots x_1)$ to 1 and its distance to the nearest prime power, then in the nonzero terms of the first sum on the right we have
\[\frac{1}{\log\frac{x}{n}} < \frac{1}{\log\frac{x_0}{x_0-\eta}},\]
and in those of the second,
\[\frac{1}{\log\frac{n}{x}} < \frac{1}{\log\frac{x_1+\eta}{x_1}};\]
hence
\[\left|\int\limits_{2-Ti}^{2+Ti}\frac{x^s}{s}\sum\limits_{n=1}^{\infty}\frac{\Lambda(n)}{n^s}\,ds - 2\pi i F(x, 0)\right| < \frac{2x_1^2}{T}\frac{1}{\log\frac{x_0}{x_0-\eta}}\sum\limits_{n<x_0}\frac{\Lambda(n)}{n^2} + \frac{2x_1^2}{T}\frac{1}{\log\frac{x_1+\eta}{x_1}}\sum\limits_{n>x_1}\frac{\Lambda(n)}{n^2},\]
so that the left-hand side converges uniformly to 0 on the interval $x_0 \leq x \leq x_1$ as $T$ tends to infinity.

\Pg{367}So in formula \FR{87-3}{(3)} of \Go{\Here-s-87}{§~87}, where we are to set
\[r = 0,\ b = 2,\]
the left-hand side converges uniformly to $-F(x, 0)$ on the interval $(x_0 \cdots x_1)$ for $g = \infty$. Thus everything is proved if I show that the two integrals in that formula \FR{87-3}{(3)},
\[\int\limits_{-\infty \pm T_g i}^{2 \pm T_g i}\frac{x^s}{s}\frac{\zeta'(s)}{\zeta(s)}\,ds,\]
converge uniformly to zero as $g$ tends to infinity through integer values. Indeed, by \Go{\Here-s-87}{§~87}, \FR{87-4}{(4)} and \FR{87-5}{(5)},
\[\begin{aligned}\left|\int\limits_{-\infty \pm T_g i}^{2 \pm T_g i}\frac{x^s}{s}\frac{\zeta'(s)}{\zeta(s)}\,ds\right| &< 2c_{19}\frac{\log^2 T_g}{T_g}\int\limits_{-\infty}^{2}x^{\sigma}d\sigma\\ &= 2c_{19}\frac{\log^2 T_g}{T_g}\frac{x^2}{\log x}\\ &< 2c_{19}\frac{\log^2 T_g}{T_g}\frac{x_1^2}{\log x_0},\end{aligned}\]
from which the assertion follows. I hardly need to stress that the uniform existence of
\[\lim\limits_{g=\infty}\sum\limits_{-T_g<\gamma<T_g}\frac{x^{\varrho}}{\varrho},\]
which is what we have proved so far, really does imply the uniform convergence of
\[\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho},\]
because of the uniform existence\footnote{This follows from
\[\left|\frac{x^{\varrho}}{\varrho}\right| \leq \frac{x_1}{g}.\]
} of
\[\lim\limits_{g=\infty}\sum\limits_{g \leq |\gamma| \leq g+1}\left|\frac{x^{\varrho}}{\varrho}\right| = 0.\]

The fact that
\[\sum\limits_{\varrho}\frac{x^{\varrho}}{\varrho}\]
\Pg{368}fails to converge uniformly precisely in the neighborhood of the primes and the higher prime powers, and in the neighborhood of no other point $> 1$, points to an arithmetical connection between the complex roots $\varrho$ of the zeta function and the primes $p$. I have no idea what that connection is.

\setcounter{footnote}{0}\PaperStart{21}{20. A more precise estimate of the number N(T) of zeros of ζ(s) in the rectangle 0 < σ< 1, 0 < t ≤T.}
\PartTitle{Chapter Twenty.}{A more precise estimate of the number $N(T)$ of zeros of $\zeta(s)$ in the rectangle $0 < \sigma < 1$, $0 < t \leq T$.}

\Sect{90}{§~90.\SourceMark{90}}{Lemmas on the gamma function.}{§ 90. Lemmas on the gamma function.}

By \Go{\Here-s-84}{§~84},
\[N(T) = O(T\log T).\]

In this chapter I will now prove that, more precisely,
\[N(T) = \frac{1}{2\pi}T\log T - \frac{1+\log(2\pi)}{2\pi}T + O(\log T).\]

To do so I must first estimate the gamma function much more precisely than has been necessary so far.

\AtKey{\Here-th-993}\textbf{Theorem 1:} {\itshape For positive $\omega$,
\[\Re\left(\frac{\Gamma'(\omega i)}{\Gamma(\omega i)}\right) = \log\omega + O\left(\frac{1}{\omega}\right).\]
\par}

\textbf{Proof:} From
\[\frac{\Gamma'(s)}{\Gamma(s)} = -C - \frac{1}{s} + \sum\limits_{n=1}^{\infty}\left(\frac{1}{n} - \frac{1}{s+n}\right)\]
we get
\[\begin{aligned}\Re\left(\frac{\Gamma'(\omega i)}{\Gamma(\omega i)}\right) &= -C + \sum\limits_{n=1}^{\infty}\left(\frac{1}{n} - \frac{n}{n^2+\omega^2}\right)\\ &= -C + \sum\limits_{n=1}^{\omega^2}\left(\frac{1}{n} - \frac{n}{n^2+\omega^2}\right) + \omega^2\sum\limits_{n=\omega^2+1}^{\infty}\frac{1}{n(n^2+\omega^2)}\\ &= -C + \sum\limits_{n=1}^{\omega^2}\frac{1}{n} - \sum\limits_{n=1}^{\omega^2}\frac{n}{n^2+\omega^2} + O\left(\omega^2\sum\limits_{n=\omega^2+1}^{\infty}\frac{1}{n^3}\right)\\ &= -C + 2\log\omega + C + O\left(\frac{1}{\omega^2}\right) - \int\limits_{0}^{\omega^2}\frac{u\,du}{u^2+\omega^2} + O\left(\frac{1}{\omega}\right) + O\left(\frac{\omega^2}{\omega^4}\right)\end{aligned}\]
\Pg{369}(since $\frac{u}{u^2+\omega^2}$ attains its maximum $\frac{1}{2\omega}$ at $u=\omega$)
\[\begin{aligned}{}&= 2\log\omega + O\left(\frac{1}{\omega}\right) - \frac{1}{2}\log(\omega^4+\omega^2) + \frac{1}{2}\log(\omega^2) \\ &= 2\log\omega + O\left(\frac{1}{\omega}\right) - 2\log\omega + O\left(\frac{1}{\omega^2}\right) + \log\omega \\ &= \log\omega + O\left(\frac{1}{\omega}\right).\end{aligned}\]

\AtKey{\Here-th-995}\textbf{Theorem 2:} For $-1 \leq \sigma \leq 2$ we have, \emph{uniformly},
\[\frac{\Gamma'(\sigma+\omega i)}{\Gamma(\sigma+\omega i)} = O(\log\omega).\]
This was already proved in \Go{\Here-s-82}{§~82}.

\AtKey{\Here-th-996}\textbf{Theorem 3:} {\itshape For fixed $\sigma_0$ on the segment $-1 \leq \sigma \leq 2$,
\[\int\limits_{1}^{\omega} \Re\left(\frac{\Gamma'(\sigma_0+ti)}{\Gamma(\sigma_0+ti)}\right) dt = \omega\log\omega - \omega + O(\log\omega).\]
\par}

\textbf{Proof:} 1. For $\sigma_0 = 0$ we get by Theorem \Go{\Here-th-993}{1}
\[\begin{aligned} \int\limits_{1}^{\omega} \Re\left(\frac{\Gamma'(ti)}{\Gamma(ti)}\right) dt &= \int\limits_{1}^{\omega} \left(\log t + O\left(\frac{1}{t}\right)\right) dt \\ &= \int\limits_{1}^{\omega} \log t\,dt + O\int\limits_{1}^{\omega} \frac{dt}{t} \\ &= \omega\log\omega - \omega + O(\log\omega).\end{aligned}\]

2. For another $\sigma$ in the interval $(-1 \cdots 2)$, apply Cauchy's theorem to the rectangle with vertices $\sigma_0+i$, $\sigma_0+\omega i$, $\omega i$, $i$:
\[\int\limits_{\sigma_0+i}^{\sigma_0+\omega i} \frac{\Gamma'(s)}{\Gamma(s)}\,ds = \int\limits_{\sigma_0+i}^{i} \frac{\Gamma'(s)}{\Gamma(s)}\,ds + \int\limits_{i}^{\omega i} \frac{\Gamma'(s)}{\Gamma(s)}\,ds + \int\limits_{\omega i}^{\sigma_0+\omega i} \frac{\Gamma'(s)}{\Gamma(s)}\,ds.\]

In the third integral on the right, whose path has length $\leq 2$, the integrand is uniformly $O(\log\omega)$ by Theorem \Go{\Here-th-995}{2}; hence this integral is $= O(\log\omega)$, and the first integral is independent of $\omega$. It follows that
\[\begin{gathered} \int\limits_{\sigma_0+i}^{\sigma_0+\omega i} \frac{\Gamma'(s)}{\Gamma(s)}\,ds = \int\limits_{i}^{\omega i} \frac{\Gamma'(s)}{\Gamma(s)}\,ds + O(\log\omega), \\ \Im\int\limits_{\sigma_0+i}^{\sigma_0+\omega i} \frac{\Gamma'(s)}{\Gamma(s)}\,ds = \Im\int\limits_{i}^{\omega i} \frac{\Gamma'(s)}{\Gamma(s)}\,ds + O(\log\omega),\end{gathered}\]
\Pg{370}so
\[\int\limits_{1}^{\omega} \Re\left(\frac{\Gamma'(\sigma_0+ti)}{\Gamma(\sigma_0+ti)}\right) dt = \int\limits_{1}^{\omega} \Re\left(\frac{\Gamma'(ti)}{\Gamma(ti)}\right) dt + O(\log\omega),\]
and therefore, by the result in the first case,
\[\int\limits_{1}^{\omega} \Re\left(\frac{\Gamma'(\sigma_0+ti)}{\Gamma(\sigma_0+ti)}\right) dt = \omega\log\omega - \omega + O(\log\omega).\]

I recall also the theorem proved in \Go{\Here-s-84}{§~84},
\FA{90-1}\[N(T+1) - N(T) = O(\log T), \tag{1}\]
and the theorem proved there as well: If $s = \sigma + Ti$, $-1 \leq \sigma \leq 2$, and $\sideset{}{'}\sum$ indicates that $|T-\gamma| \geq 1$, then uniformly
\FA{90-2}\[\sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right) = O(\log T). \tag{2}\]

\Sect{91}{§~91.\SourceMark{91}}{Proof of the relation for $N(T)$.}{§ 91. Proof of the relation for N(T).}

To prove the relation for $N(T)$, we may assume that no zero has ordinate $T$. (In fact, formula \FR{90-1}{(1)} of the \Go{\Here-s-90}{preceding section} shows that it would suffice to prove the estimate for just one $T$ in the interval $g \leq T \leq g+1$ for each integer $g \geq 2$.)

Then
\[2\pi i N(T) = \int \frac{\zeta'(s)}{\zeta(s)}\,ds,\]
with the integral taken in the positive direction around the rectangle with vertices $2$, $2+Ti$, $-1+Ti$, $-1$, the point $1$ being avoided on the lower side by a small upper semicircle. The lower portion $(-1 \cdots 2)$ is independent of $T$; for the right-hand portion $(2 \cdots 2+Ti)$ we have
\[\begin{aligned} \int\limits_{2}^{2+Ti} \frac{\zeta'(s)}{\zeta(s)}\,ds &= \sum\limits_{p,m} \frac{1}{mp^{m(2+Ti)}} - \sum\limits_{p,m} \frac{1}{mp^{2m}} \\ &= O(1);\end{aligned}\]
so
\[2\pi i N(T) = \int\limits_{2+Ti}^{-1+Ti} \frac{\zeta'(s)}{\zeta(s)}\,ds + \int\limits_{-1+Ti}^{-1} \frac{\zeta'(s)}{\zeta(s)}\,ds + O(1),\]
\Pg{371}and therefore, since $N(T)$ is real,
\FA{91-1}\[2\pi N(T) = \Im\int\limits_{2+Ti}^{-1+Ti} \frac{\zeta'(s)}{\zeta(s)}\,ds + \Im\int\limits_{-1+Ti}^{-1} \frac{\zeta'(s)}{\zeta(s)}\,ds + O(1). \tag{1}\]

On the vertical portion $(-1+Ti \cdots -1)$, apply the functional equation
\[\zeta(s) = \frac{\Gamma\left(\frac{1-s}{2}\right)}{\Gamma\left(\frac{s}{2}\right)} \pi^{-\frac{1}{2}+s} \zeta(1-s);\]
this gives
\[\begin{gathered} \frac{\zeta'(s)}{\zeta(s)} = -\frac{1}{2} \frac{\Gamma'\left(\frac{1-s}{2}\right)}{\Gamma\left(\frac{1-s}{2}\right)} - \frac{1}{2} \frac{\Gamma'\left(\frac{s}{2}\right)}{\Gamma\left(\frac{s}{2}\right)} + \log\pi - \frac{\zeta'(1-s)}{\zeta(1-s)}, \\ \frac{\zeta'(-1+ti)}{\zeta(-1+ti)} = -\frac{1}{2} \frac{\Gamma'\left(1-\frac{t}{2}i\right)}{\Gamma\left(1-\frac{t}{2}i\right)} - \frac{1}{2} \frac{\Gamma'\left(-\frac{1}{2}+\frac{t}{2}i\right)}{\Gamma\left(-\frac{1}{2}+\frac{t}{2}i\right)} + \log\pi - \frac{\zeta'(2-ti)}{\zeta(2-ti)}, \\ \Im\int\limits_{-1+Ti}^{-1} \frac{\zeta'(s)}{\zeta(s)}\,ds = \int\limits_{T}^{0} \Re\left(\frac{\zeta'(-1+ti)}{\zeta(-1+ti)}\right) dt \\ = -\frac{1}{2}\int\limits_{T}^{0} \Re\left(\frac{\Gamma'\left(1-\frac{t}{2}i\right)}{\Gamma\left(1-\frac{t}{2}i\right)}\right) dt - \frac{1}{2}\int\limits_{T}^{0} \Re\left(\frac{\Gamma'\left(-\frac{1}{2}+\frac{t}{2}i\right)}{\Gamma\left(-\frac{1}{2}+\frac{t}{2}i\right)}\right) dt - T\log\pi + \Im\int\limits_{2-Ti}^{2} \frac{\zeta'(s)}{\zeta(s)}\,ds \\ = \int\limits_{0}^{\frac{T}{2}} \Re\left(\frac{\Gamma'(1-ui)}{\Gamma(1-ui)}\right) du + \int\limits_{0}^{\frac{T}{2}} \Re\left(\frac{\Gamma'(-\frac{1}{2}+ui)}{\Gamma(-\frac{1}{2}+ui)}\right) du - T\log\pi + O(1).\end{gathered}\]

By Theorem \Go{\Here-th-996}{3} of the \Go{\Here-s-90}{preceding section},
\[\begin{aligned} \int\limits_{0}^{\frac{T}{2}} \Re\left(\frac{\Gamma'(1-ui)}{\Gamma(1-ui)}\right) du &= \int\limits_{0}^{\frac{T}{2}} \Re\left(\frac{\Gamma'(1+ui)}{\Gamma(1+ui)}\right) du \\ &= \frac{T}{2}\log\frac{T}{2} - \frac{T}{2} + O(\log T)\end{aligned}\]
and
\[\int\limits_{0}^{\frac{T}{2}} \Re\left(\frac{\Gamma'(-\frac{1}{2}+ui)}{\Gamma(-\frac{1}{2}+ui)}\right) du = \frac{T}{2}\log\frac{T}{2} - \frac{T}{2} + O(\log T);\]
\Pg{372}so for the second integral in \FR{91-1}{(1)} I get
\[\Im\int\limits_{-1+Ti}^{-1} \frac{\zeta'(s)}{\zeta(s)}\,ds = T\log\frac{T}{2} - T - T\log\pi + O(\log T).\]
Therefore
\[N(T) = \frac{1}{2\pi} T\log T - \frac{1+\log(2\pi)}{2\pi} T + O(\log T) + \frac{1}{2\pi} \Im\int\limits_{2+Ti}^{-1+Ti} \frac{\zeta'(s)}{\zeta(s)}\,ds,\]
and the formula for $N(T)$ announced in \Go{\Here-s-5}{§~5} of the introduction and at the beginning of \Go{\Here-s-90}{§~90} is proved once I have shown that
\[\Im\int\limits_{2+Ti}^{-1+Ti} \frac{\zeta'(s)}{\zeta(s)}\,ds = O(\log T).\]

Now by \Go{\Here-s-76}{§~76},
\[\frac{\zeta'(s)}{\zeta(s)} = b - \frac{1}{s-1} - \frac{1}{2} \frac{\Gamma'\left(\frac{s}{2}+1\right)}{\Gamma\left(\frac{s}{2}+1\right)} + \sideset{}{'}\sum\limits_{\varrho} \left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right) + \sideset{}{''}\sum\limits_{\varrho} \left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right),\]
where $|T-\gamma| \geq 1$ in $\sideset{}{'}\sum\limits_{\varrho}$ and $|T-\gamma| < 1$ in $\sideset{}{''}\sum\limits_{\varrho}$. Along the path the first term is uniformly $O(1)$, the second $O\left(\frac{1}{T}\right)$, the third $O(\log T)$ by \Go{\Here-s-90}{§~90}, Theorem \Go{\Here-th-995}{2}, and the fourth also $O(\log T)$ by \Go{\Here-s-90}{§~90}, \FR{90-2}{(2)}. So a fortiori the imaginary part of the integral of these four terms is $O(\log T)$. The fifth term is a sum of $O(\log T)$ terms, and since
\[\left|\Im\int\limits_{2+Ti}^{-1+Ti} \frac{1}{s-\varrho}\,ds\right| < \pi,\]
its contribution is
\[\Im\int\limits_{2+Ti}^{-1+Ti} \sideset{}{''}\sum\limits_{\varrho} \left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right) ds = O(\log T),\]
and that proves everything.

\Sect{92}{§~92.\SourceMark{92}}{Studies on the preceding proof.}{§ 92. Studies on the preceding proof.}

The deepest step in the preceding proof is to show that
\FA{92-1}\[\Im\int\limits_{2+Ti}^{-1+Ti} \frac{\zeta'(s)}{\zeta(s)}\,ds = O(\log T), \tag{1}\]
\Pg{373}that is, to show, with $\log\zeta(s)$ denoting the \Example{163}branch defined for $\sigma > 1$ by the Dirichlet series
\[\sum\limits_{p,m}\frac{1}{mp^{ms}}\Sic{16},\]
that on continuation along the line of ordinate $T$ we have
\[\Im\log\zeta(-1+Ti) = O(\log T).\]

To do this, even after
\FA{92-2}\[N(T+1) - N(T) = O(\log T) \tag{2}\]
had been established, we called again on the partial fraction decomposition of $\frac{\zeta'(s)}{\zeta(s)}$, that is, in particular, on the existence of $\zeta(s)$ in the whole plane. I now point out that we can get from \FR{92-2}{(2)} alone to \FR{92-1}{(1)}, even without knowing that $\zeta(s)$ exists in the whole plane, provided only that we know from some source\footnote{That is, the theorem also holds for any other function in place of $\zeta(s)$, provided only that it meets the hypotheses, whether it exists in the whole plane or not.} that for $\sigma \geq -\frac{3}{2}$, $\zeta(s)$ is regular\footnote{Of course the number $-\frac{3}{2}$ is not essential; it could be replaced by any other number $< -1$.} and is
\[= O(t^a);\footnotemark{}\postdisplaypenalty10000 \]\footnotetext{This certainly holds by the relation from \Go{\Here-s-67}{§~67}, valid for $\sigma > -2$,
\[\zeta(s) - 1 - \frac{1}{s-1} = -\frac{s}{2!}(\zeta(s+1)-1) - \frac{s(s+1)}{3!}(\zeta(s+2)-1) - \frac{s(s+1)(s+2)}{3!}\sum\limits_{n=1}^{\infty}\int\limits_{0}^{1}\frac{u^3\,du}{(n+u)^{s+3}},\]
since for $\sigma \geq -\frac{3}{2}$ the last sum is $= O(1)$. For that relation gives first, for $\sigma \geq \frac{1}{2}$,
\[\begin{aligned}\zeta(s) &= O(t) + O(t^2) + O(t^3)\\ &= O(t^3),\end{aligned}\]
then, for $\sigma \geq -\frac{1}{2}$,
\[\begin{aligned}\zeta(s) &= O(t\cdot t^3) + O(t^2) + O(t^3)\\ &= O(t^4),\end{aligned}\]
and finally, for $\sigma \geq -\frac{3}{2}$,
\[\begin{aligned}\zeta(s) &= O(t\cdot t^4) + O(t^2\cdot t^3) + O(t^3)\\ &= O(t^5).\end{aligned}\]
More precise estimates do not matter here.} also that all the zeros in this half-plane belong to the strip $0 \leq \sigma \leq 1$ and are such that the number with ordinate between $T$ (excl.) and $T+1$ (incl.) is
\[N(T+1) - N(T) = O(\log T);\]
\Pg{374}and further that for a branch of $\log\zeta(s)$ defined to be one-valued in the half-plane $\sigma > 1$ we have
\[\log\zeta(2+Ti) = O(\log T).\footnotemark{}\postdisplaypenalty10000 \]\footnotetext{By the way, we even have
\[\log\zeta(2+Ti) = O(1).\]
For other functions, though, only $O(\log T)$ is required.}

Before the proof I give a lemma:

\textbf{Theorem:} {\itshape The rational integral function
\[F(x) = x^n + a_1x^{n-1} + \cdots + a_n\]
with real coefficients cannot satisfy the relations
\[-2 < F(x) < 2\]
throughout $-2 \leq x \leq 2$.\par}

\textbf{Proof:} As is well known, $\cos ny$ is a rational integral function of $\cos y$, in fact
\[\cos ny = 2^{n-1}\cos^n y + b_1\cos^{n-1} y + \cdots + b_n,\]
so
\[\begin{aligned}G(x) &= 2\cos\left(n \operatorname{arc\,cos}\frac{x}{2}\right)\\ &= x^n + c_1x^{n-1} + \cdots + c_n.\end{aligned}\]
For
\[x = 2, \quad 2\cos\frac{\pi}{n}, \quad 2\cos\frac{2\pi}{n}, \cdots, \quad 2\cos\frac{\lambda\pi}{n}, \cdots, \quad 2\cos\frac{n\pi}{n} = -2\]
we have
\[G(x) = 2, \quad -2, \quad 2, \cdots, \quad 2(-1)^{\lambda}, \cdots, \quad 2(-1)^n.\]
Now if the given function $F(x)$ satisfied
\[|F(x)| < 2\]
throughout $-2 \leq x \leq 2$, then at the above $n+1$ particular values of $x$ we would have, in alternation,
\[F(x) < G(x), \quad F(x) > G(x), \quad F(x) < G(x), \cdots.\]
The function $F(x) - G(x)$, of degree $(n-1)$ or less, would thus have at least one root in each of the $n$ intervals, which is impossible.

\textbf{Consequence:} {\itshape In each given interval $x_0 \leq x \leq x_0+4$ there is an $x$ for which
\[|F(x)| \geq 2.\]
\par}

\Pg{375}Indeed, the substitution
\[x = x_0 + 2 + z\]
turns $F(x)$ into a rational integral function of degree $n$ in $z$, with leading coefficient 1.

I now turn to working out what I sketched at the beginning of this section, putting it in the following general form:

\textbf{Theorem:} {\itshape Let the analytic function $f(s)$ be regular for $\sigma \geq -\frac{3}{2}$, $t \geq 1$\footnote{Of course the number 1 here is not essential either.}. Suppose that there, uniformly,
\[f(s) = O(t^a).\]
Let all roots, if any, in that domain have their abscissas between 0 (incl.) and 1 (incl.). Let $N(T)$ be the number of those roots whose ordinates are between 1 (incl.) and $T$ (incl.). Suppose that
\[N(T+1) - N(T) = O(\log T).\]
Suppose further that, if $\log f(s)$ denotes any branch that is one-valued for $\sigma > 1$, $t \geq 1$, then
\[\log f(2+Ti) = O(\log T),\]
that is, suppose that along any path in that domain,
\[\int\limits_{2+i}^{2+Ti}\frac{f'(s)}{f(s)}ds = O(\log T).\]
\par}

{\itshape Then along the straight path, assumed to be free of roots,
\[\Im\int\limits_{2+Ti}^{-1+Ti}\frac{f'(s)}{f(s)}ds = O(\log T);\]
in other words, if we continue along the line of ordinate $T$, then
\[\Im\log f(-1+Ti) = O(\log T),\]
that is,
\[\text{argument of } f(-1+Ti) = O(\log T).\]
\par}

\textbf{Proof:} Let $T \geq 9$; let $s_1, \cdots, s_n$ be the roots of $f(s)$, if any (multiple roots counted with their multiplicity), that belong to the half-plane $\sigma \geq -\frac{3}{2}$, that is, to the strip $0 \leq \sigma \leq 1$, and whose ordinates also lie between $T-8$ (incl.) and $T+8$ (incl.); $n = n(T)$ \Pg{376}depends on $T$ and is $\geq 0$. Let $t_1, \cdots, t_n$ be the ordinates of these zeros. By the hypothesis
\[N(T+1) - N(T) = O(\log T),\]
we have
\[n = n(T) = O(\log T).\]

By the consequence of the preceding theorem, I can, for every $T \geq 9$ for which the corresponding $n \geq 1$, choose a $T_1 = T_1(T)$ between $T-8$ (incl.) and $T-4$ (incl.) such that
\[\begin{aligned}|(T_1-t_1)\cdots(T_1-t_n)| &\geq 2\\ &> 1,\end{aligned}\]
since
\[(x-t_1)\cdots(x-t_n)\]
is, after all, a rational integral function of $x$ with leading coefficient 1. A fortiori, for $s = \sigma + T_1i$, $-\frac{3}{2} \leq \sigma \leq \frac{11}{2}$, we have
\FA{92-3}\[|(s-s_1)\cdots(s-s_n)| \geq 1. \tag{3}\]
In the case $n = 0$, let $T_1$ be any number between $T-8$ and $T-4$. I likewise choose $T_2 = T_2(T)$ in the case $n \geq 1$ so that
\FA{92-4}\[T+4 \leq T_2 \leq T+8 \tag{4}\]
and
\[\begin{aligned}|(T_2-t_1)\cdots(T_2-t_n)| &\geq 2\\ &> 1;\end{aligned}\]
for $s = \sigma + T_2i$, $-\frac{3}{2} \leq \sigma \leq \frac{11}{2}$, \FR{92-3}{(3)} then holds a fortiori. In the case $n = 0$, let $T_2$ be chosen arbitrarily in the interval \FR{92-4}{(4)}.

I now consider the function
\[g(s) = \frac{f(s)}{(s-s_1)\cdots(s-s_n)};\]
for $n = 0$ let $g(s)$ simply mean $f(s)$, that is, let the denominator be 1, so that \FR{92-3}{(3)} still holds on the segments above. $g(s)$ is regular and nonzero for $\sigma > 1$, $t \geq 1$, and in the adjoining rectangle with vertices $-\frac{3}{2} + (T \pm 8)i$, $1 + (T \pm 8)i$, including its boundary. Let
\[\begin{aligned}h(s) &= \log g(s)\\ &= \log f(s) - \sum\limits_{\nu=1}^{n}\log(s-s_{\nu})\end{aligned}\]
denote a branch that is one-valued and regular there. On the lines $\sigma = -\frac{3}{2}$, $\sigma = \frac{11}{2}$, since each of the zeros $s_1, \cdots, s_n$ has abscissa between 0 (incl.) and 1 (incl.), we have
\[|s-s_1| > 1, \cdots, |s-s_n| > 1,\]
\Pg{377}so \FR{92-3}{(3)} holds there too. Hence on the whole boundary of the rectangle with vertices $-\frac{3}{2}+T_1i$, $-\frac{3}{2}+T_2i$, $\frac{11}{2}+T_1i$, $\frac{11}{2}+T_2i$ we have
\[|g(s)|\leq|f(s)|.\]
By hypothesis
\[f(s)=O(T^a)\]
there, among other places, so
\[g(s)=O(T^a),\]
and consequently on the boundary of that rectangle, for all $T\geq 9$,
\[\begin{aligned}\Re h(s)&=\log|g(s)|\\&<c_1\log T,\end{aligned}\]
where $c_1$ is independent of $T$. Therefore in the interior of this rectangle too,
\[\Re h(s)<c_1\log T;\]
this inequality holds in particular on the circle
\[|s-2-Ti|=\frac{7}{2},\]
no part of which extends outside that rectangle. At the center of this circle we have, by hypothesis,
\[\log f(2+Ti)=O(\log T),\]
so
\[\begin{aligned}|h(2+Ti)|&=|\log f(2+Ti)-\sum\limits_{\nu=1}^{n}\log(2+Ti-s_\nu)|\\&\leq O(\log T)+\sum\limits_{\nu=1}^{n}|\log(2+Ti-s_\nu)|\\&=O(\log T),\end{aligned}\]
since
\[n=O(\log T)\]
and for each $\nu$ the bounds
\[\sqrt{8^2+2^2}\geq|2+Ti-s_\nu|\geq 1\]
give, uniformly,
\[|\log(2+Ti-s_\nu)|<c_2.\]

By the theorem of \Go{\Here-s-73}{§~73},
\[|F(s)|\leq|\gamma|+|\beta|\frac{r+\varrho}{r-\varrho}+2A\frac{\varrho}{r-\varrho},\]
setting
\Pg{378}\[\begin{aligned}F(s)&=h(s),\\s_0&=2+Ti,\\r&=\frac{7}{2},\\\varrho&=3\end{aligned}\]
therefore gives, for
\[\begin{aligned}|s-s_0|&\leq\varrho\\|h(s)|&<c_3\log T+c_4\log T+c_5\log T\\&=c_6\log T,\end{aligned}\]
and in particular at the point $-1+Ti$,
\[\begin{aligned}|\Im h(-1+Ti)|&\leq|h(-1+Ti)|\\&<c_6\log T,\\|\Im\log f(-1+Ti)-\Im\log(-1+Ti-s_1)-\cdots-\Im\log(-1+Ti-s_n)|&<c_6\log T.\end{aligned}\]
So the uniformly valid inequality
\[|\Im\log(-1+Ti-s_\nu)|<c_7,\]
together with the bound for the number of roots, gives
\[\begin{aligned}n&=O(\log T)\\\Im\log f(-1+Ti)&=O(\log T),\\\Im\int\limits_{2+Ti}^{-1+Ti}\frac{f'(s)}{f(s)}\,ds&=O(\log T),\end{aligned}\]
which was to be proved.\footnote{By the way, at the same time we even get
\[\log f(-1+Ti)=O(\log T);\]
but for the present purpose the statement in the text is all that is needed.}

\setcounter{footnote}{0}\PaperStart{22}{21. On the relations between the least upper bound of the real parts of the zeros of the zeta function and the estimate for the number of primes.}
\PartTitle{Chapter Twenty-One.}{On the relations between the least upper bound of the real parts of the zeros of the zeta function and the estimate for the number of primes.}

\Sect{93}{§~93.\SourceMark{93}}{Proof of a general theorem on Dirichlet series.}{§ 93. Proof of a general theorem on Dirichlet series.}

As for the location of the non-real zeros of $\zeta(s)$, we know that they all lie in the strip $0<\sigma<1$ and even in the domain
\[\frac{1}{b\log(2+|t|)}\leq\sigma\leq 1-\frac{1}{b\log(2+|t|)},\]
\Pg{379}where $b$ is a certain positive constant. But whether or not there are zeros whose abscissas are arbitrarily close to $1$, we do not know. All we know about the least upper bound $\Theta$ of their real parts is that
\[\frac{1}{2}\leq\Theta\leq 1;\]
if
\[\Theta=\frac{1}{2},\]
then all $\varrho$ have real part $\frac{1}{2}$.

Now let $\Theta'$ be, on the other hand, the greatest lower bound of the numbers $\eta$ for which
\[\pi(x)=\operatorname{Li}(x)+O(x^\eta);\]
then in this section I will prove the theorem
\[\Theta'=\Theta.\]

One half of this theorem,
\[\Theta\leq\Theta',\]
is almost trivial. For
\[\pi(x)=\operatorname{Li}(x)+O(x^\eta)\]
implies to begin with that $\eta\geq 0$ and that the Dirichlet series
\[\begin{aligned}\sum\limits_{n=1}^{\infty}\frac{a_n}{n^s}&=\log\zeta(s)-\sum\limits_{m=2}^{\infty}\sum\limits_{p}\frac{1}{mp^{ms}}-\int\limits_{s}^{\infty}(\zeta(u)-1)\,du\\&=\sum\limits_{p}\frac{1}{p^s}-\sum\limits_{n=2}^{\infty}\frac{1}{n^s\log n},\end{aligned}\]
where
\[\begin{aligned}a_1&=0,\\a_n&=1-\frac{1}{\log n}\text{ for }n=p,\\a_n&=\phantom{1}-\frac{1}{\log n}\text{ otherwise},\end{aligned}\]
converges for $\sigma>\eta$; hence
\[\log\zeta(s)-\sum\limits_{m=2}^{\infty}\sum\limits_{p}\frac{1}{mp^{ms}}\]
is regular for $\sigma>\eta$ (excl. $s=1$). So
\[\eta\geq\frac{1}{2},\]
since
\[\sum\limits_{m=2}^{\infty}\sum\limits_{p}\frac{1}{mp^{ms}}=\frac{1}{2}\sum\limits_{p}\frac{1}{p^{2s}}+\sum\limits_{m=3}^{\infty}\sum\limits_{p}\frac{1}{mp^{ms}}\]
\Pg{380}is singular at $s=\frac{1}{2}$. For $\sigma>\eta$ (excl. $s=1$), then,
\[\log\zeta(s)\]
is regular, and consequently for $\sigma>\eta$ we have
\[\zeta(s)\neq 0.\]
This means
\[\Theta\leq\eta,\]
that is, since this held for all $\eta>\Theta'$,
\[\Theta\leq\Theta'.\]

The other half of the theorem (trivial only when $\Theta=1$),
\[\Theta'\leq\Theta,\]
is much harder to prove. It rests on the following general theorem on Dirichlet series, which does not even require that the function in question exist in the whole plane:

\textbf{Theorem:} {\itshape Let $p$ run through a class of integers\footnote{They need not be the primes.}, each $>1$ and allowed to occur with finite multiplicity, but subject to the condition that
\[\sum\limits_{p}\frac{1}{p^s}\]
converges for $s>1$. Thus for $\sigma>1$,
\FA{93-1}\[\begin{aligned}\prod\limits_{p}\frac{1}{1-\frac{1}{p^s}}&=\prod\limits_{p}\left(1+\frac{1}{p^s}+\frac{1}{p^{2s}}+\cdots\right)\\&=\sum\limits_{n=1}^{\infty}\frac{b_n}{n^s}\end{aligned}\tag{1}\]
is an absolutely convergent Dirichlet series. Let the function $f(s)$ defined by \FR{93-1}{(1)}, regular and nonvanishing for $\sigma>1$, have a pole of the first order at the point $s=1$, be otherwise regular and nonzero for $\sigma>\eta$, where
\[\frac{1}{2}\leq\eta<1,\]
and satisfy for $\sigma>\eta$ the relation
\[f(s)=O(t^c),\]
where $c$ is a constant. Then for every $\delta>0$ the number of $p\leq x$ is
\[\pi(x)=\int\limits_{2}^{x}\frac{du}{\log u}+O(x^{\eta+\delta}),\]
\Pg{381}and even
\[\pi(x) = \int\limits_2^x \frac{du}{\log u} + O(x^{\eta} \log^3 x).\]
\par}

\textbf{Proof:} By hypothesis, for $\sigma > \eta$, $t \geq 2$,
\[\Zeta(s) = \log f(s)\]
is regular and
\[\begin{aligned} \Re \Zeta(s) &= \log |f(s)| \\ &< c_1 \log t.\end{aligned}\]
Let
\[x \geq 3,\]
so that we always have
\[\log x > 1.\]
Then for
\[t \geq 4, \; s_0 = 2 + ti, \; r = 2 - \eta - \frac{1}{4 \log x}, \; \varrho = 2 - \eta - \frac{1}{2 \log x}\]
we have in the circle $|s - s_0| \leq \varrho$ (since all points of the circle $|s - s_0| \leq r$ have abscissas $> \eta$ and ordinates $\geq 2$)
\FA{93-2}\[\begin{aligned} |\Zeta(s)| &< |\Zeta(2 + ti)| + |\Zeta(2 + ti)| \frac{r + \varrho}{r - \varrho} + 2 c_1 \log(t + 2) \frac{\varrho}{r - \varrho} \\ &< c_2 + c_2 \frac{r + \varrho}{r - \varrho} + c_3 \log t \frac{\varrho}{r - \varrho} \\ &< c_2 + c_2 \frac{4}{\frac{1}{4 \log x}} + c_3 \log t \frac{2}{\frac{1}{4 \log x}} \\ &< c_4 \log x \log t,\end{aligned} \tag{2}\]
where all the constants are independent of $t (\geq 4)$ and $x (\geq 3)$. In particular, \FR{93-2}{(2)} holds for
\[t \geq 4, \; \eta + \frac{1}{2 \log x} \leq \sigma \leq 2,\]
and hence, for
\FA{93-3}\[\begin{gathered} t \geq 4, \; \sigma \geq \eta + \frac{1}{2 \log x} \\ |\Zeta(s)| < c_5 \log x \log t.\end{gathered} \tag{3}\]

For $t \geq 5$, $\sigma \geq \eta + \frac{1}{\log x}$ I apply \FR{93-3}{(3)} to the circle about $s$ of radius $\frac{1}{2 \log x}$, which I may do since all its points have abscissas $\geq \eta + \frac{1}{2 \log x}$ and ordinates $> 4$; this \Pg{382}gives
\FA{93-4}\[\begin{aligned} |\Zeta'(s)| &= \left| \frac{f'(s)}{f(s)} \right| \\ &< \frac{c_5 \log x \log (t + 1)}{\frac{1}{2 \log x}} \\ &< c_6 \log^2 x \log t.\end{aligned} \tag{4}\]

Now by \Go{\Here-s-86}{§~86}, if we set
\[\begin{aligned} -\frac{\Zeta'(s)}{\Zeta(s)} &= \sum\limits_{p, m} \frac{\log p}{p^{ms}} \\ &= \sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^s}\footnotemark{}\end{aligned}\postdisplaypenalty10000 \]\footnotetext{This $\Lambda(n)$ is thus a generalization of the usual $\Lambda(n)$, namely $\sum\limits_{p^m = n} \log p$.} and our $x \geq 3$ is an integer, we have
\[\begin{aligned}{}&\left| -\int\limits_{4 - x^4 i}^{4 + x^4 i} \frac{x^s}{s} \frac{\Zeta'(s)}{\Zeta(s)} ds - 2 \pi i \sum\limits_{n=1}^{x-1} \Lambda(n) - \pi i \Lambda(x) \right| \leq \left| \sum\limits_{n=1}^{x-1} \Lambda(n) \left( \int\limits_{4 - x^4 i}^{4 + x^4 i} \frac{x^s}{s} \frac{1}{n^s} ds - 2 \pi i \right) \right| \\ &\qquad + \left| \Lambda(x) \left( \int\limits_{4 - x^4 i}^{4 + x^4 i} \frac{x^s}{s} \frac{1}{x^s} ds - \pi i \right) \right| + \left| \sum\limits_{n=x+1}^{\infty} \Lambda(n) \int\limits_{4 - x^4 i}^{4 + x^4 i} \frac{x^s}{s} \frac{1}{n^s} ds \right| \\ &\qquad \leq \sum\limits_{n=1}^{x-1} \Lambda(n) \frac{2 \left( \frac{x}{n} \right)^4}{x^4 \log \frac{x}{n}} + \Lambda(x) \frac{8}{x^4} + \sum\limits_{n=x+1}^{\infty} \Lambda(n) \frac{2 \left( \frac{x}{n} \right)^4}{x^4 \log \frac{n}{x}} \\ &\qquad = 2 \sum\limits_{n=1}^{x-1} \frac{\Lambda(n)}{n^4} \frac{1}{\log \frac{x}{n}} + \frac{8 \Lambda(x)}{x^4} + 2 \sum\limits_{n=x+1}^{\infty} \frac{\Lambda(n)}{n^4} \frac{1}{\log \frac{n}{x}}.\end{aligned}\]
Since
\[\sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^2}\]
converges, we have
\[\Lambda(n) = O(n^2),\]
so as $x$ \Pg{383}increases through integer values,
\[\begin{aligned}{}&-\int\limits_{4 - x^4 i}^{4 + x^4 i} \frac{x^s}{s} \frac{\Zeta'(s)}{\Zeta(s)} ds - 2 \pi i \sum\limits_{n=1}^{x-1} \Lambda(n) - \pi i \Lambda(x) \\ &= O \sum\limits_{n=1}^{x-1} \frac{1}{n^2} \frac{1}{\log \frac{x}{n}} + O \left( \frac{1}{x^2} \right) + O \sum\limits_{n=x+1}^{\infty} \frac{1}{n^2} \frac{1}{\log \frac{n}{x}} \\ &= O \sum\limits_{n=1}^{\frac{x}{2}} \frac{1}{n^2} \frac{1}{\log \frac{x}{n}} + O \sum\limits_{n=\frac{x}{2}+1}^{x-1} \frac{1}{n^2} \frac{1}{\log \frac{x}{n}} + O \sum\limits_{n=x+1}^{\frac{3}{2}x} \frac{1}{n^2} \frac{1}{\log \frac{n}{x}} + O \sum\limits_{n=\frac{3}{2}x+1}^{\infty} \frac{1}{n^2} \frac{1}{\log \frac{n}{x}} + O \left( \frac{1}{x^2} \right) \\ &= O \sum\limits_{n=1}^{\frac{x}{2}} \frac{1}{n^2} \frac{1}{\log 2} + O \left( \frac{1}{x^2} \sum\limits_{n=\frac{x}{2}+1}^{x-1} \frac{1}{\log \frac{x}{n}} \right) + O \left( \frac{1}{x^2} \sum\limits_{n=x+1}^{\frac{3}{2}x} \frac{1}{\log \frac{n}{x}} \right) \\ &\qquad\qquad + O \sum\limits_{n=\frac{3}{2}x+1}^{\infty} \frac{1}{n^2} \frac{1}{\log \frac{3}{2}} + O \left( \frac{1}{x^2} \right) \\ &= O(1) + O \left( \frac{1}{x^2} \sum\limits_{k=1}^{\frac{x}{2}} \frac{1}{\log \frac{x}{x - k}} \right) + O \left( \frac{1}{x^2} \sum\limits_{k=1}^{\frac{x}{2}} \frac{1}{\log \frac{x + k}{x}} \right) + O \left( \frac{1}{x} \right) + O \left( \frac{1}{x^2} \right) \\ &= O(1) + O \left( \frac{1}{x^2} \sum\limits_{k=1}^{\frac{x}{2}} \frac{1}{-\log \left( 1 - \frac{k}{x} \right)} \right) + O \left( \frac{1}{x^2} \sum\limits_{k=1}^{\frac{x}{2}} \frac{1}{\log \left( 1 + \frac{k}{x} \right)} \right) \\ &= O(1) + O \left( \frac{1}{x^2} \sum\limits_{k=1}^{\frac{x}{2}} \frac{1}{\frac{k}{x}} \right) + O \left( \frac{1}{x^2} \sum\limits_{k=1}^{\frac{x}{2}} \frac{1}{\frac{k}{x}} \right) \\ &= O(1) + O \left( \frac{1}{x^2} x \log x \right) + O \left( \frac{1}{x^2} x \log x \right) \\ &= O(1).\end{aligned}\]

Thus if for integer $x$ we set
\[\sideset{}{'}\sum\limits_{n=1}^{x} \Lambda(n) = \sum\limits_{n=1}^{x-1} \Lambda(n) + \frac{1}{2} \Lambda(x),\]
we have
\[\sideset{}{'}\sum\limits_{n=1}^{x} \Lambda(n) = -\frac{1}{2 \pi i} \int\limits_{4 - x^4 i}^{4 + x^4 i} \frac{x^s}{s} \frac{\Zeta'(s)}{\Zeta(s)} ds + O(1).\]

\Pg{384}Now for integer $x \geq 3$ apply Cauchy's theorem to the rectangle with vertices $4 \pm x^4 i$, $\eta + \frac{1}{\log x} \pm x^4 i$. For all sufficiently large\footnote{All we need, after all, is
\[\eta + \frac{1}{\log x} < 1.\]
} $x$, the integrand
\[\frac{x^s}{s} \frac{\Zeta'(s)}{\Zeta(s)}\]
is regular on and inside this rectangle, except for the pole $s = 1$ in its interior, with residue $-x$. This gives
\[\begin{aligned} \sideset{}{'}\sum\limits_{n=1}^{x} \Lambda(n) = x + O(1) &- \frac{1}{2 \pi i} \int\limits_{4 - x^4 i}^{\eta + \frac{1}{\log x} - x^4 i} \frac{x^s}{s} \frac{\Zeta'(s)}{\Zeta(s)} ds - \frac{1}{2 \pi i} \int\limits_{\eta + \frac{1}{\log x} - x^4 i}^{\eta + \frac{1}{\log x} + x^4 i} \frac{x^s}{s} \frac{\Zeta'(s)}{\Zeta(s)} ds \\ &- \frac{1}{2 \pi i} \int\limits_{\eta + \frac{1}{\log x} + x^4 i}^{4 + x^4 i} \frac{x^s}{s} \frac{\Zeta'(s)}{\Zeta(s)} ds.\end{aligned}\]
On the right the first and third integrals each have a path of length $< 4$, and the absolute value of the integrand there is, by \FR{93-4}{(4)},
\[\begin{aligned}{}&< \frac{x^4}{x^4} c_6 \log^2 x \log (x^4) \\ &= O(\log^3 x);\end{aligned}\]
the integrals are therefore
\[= O(\log^3 x).\]
By \FR{93-4}{(4)} the second integral is
\[\begin{aligned}{}&= O \int\limits_1^{x^4} \frac{x^{\eta + \frac{1}{\log x}}}{t} \log^2 x \log t \, dt \\ &= O \left( x^{\eta} \log^2 x \int\limits_1^{x^4} \frac{\log t}{t} dt \right) \\ &= O(x^{\eta} \log^2 x \log^2 (x^4)) \\ &= O(x^{\eta} \log^4 x);\end{aligned}\]
\Pg{385}so for integer $x$ we get
\[\sideset{}{'}\sum\limits_{n=1}^{x} \Lambda(n) = x + O(x^{\eta} \log^4 x).\]

Thus for $x$ increasing continuously we have by comparison
\[\begin{gathered} \sideset{}{'}\sum\limits_{n=1}^{[x]} \Lambda(n) \leq \sum\limits_{n=1}^{x} \Lambda(n) \leq \sideset{}{'}\sum\limits_{n=1}^{[x]+1} \Lambda(n) \\ \sum\limits_{n=1}^{x} \Lambda(n) = x + O(x^{\eta} \log^4 x), \\ \sum\limits_{p^m \leq x} \log p = x + O(x^{\eta} \log^4 x),\end{gathered}\]
hence first
\[\sum\limits_{p \leq x} \log p = O(x)\]
and, more sharply,
\[\begin{aligned} \sum\limits_{p \leq x} \log p &= \sum\limits_{p^m \leq x} \log p - \left( \sum\limits_{p \leq \sqrt{x}} \log p + \sum\limits_{p \leq \sqrt[3]{x}} \log p + \cdots \right) \\ &= \sum\limits_{p^m \leq x} \log p + O\left(\log x \sum\limits_{p \leq \sqrt{x}} \log p\right) \\ &= \sum\limits_{p^m \leq x} \log p + O\left(\log x \cdot \sqrt{x}\right) \\ &= x + O(x^{\eta} \log^4 x) + O\left(\sqrt{x} \log x\right) \\ &= x + O(x^{\eta} \log^4 x).\end{aligned}\]

From this it finally follows that
\[\begin{aligned} \pi(x) &= \sum\limits_{n=2}^{x} \frac{1}{\log n} + O \sum\limits_{n=2}^{x} n^{\eta} \log^4 n \left( \frac{1}{\log n} - \frac{1}{\log (n+1)} \right) + O\left( \frac{x^{\eta} \log^4 x}{\log x} \right) \\ &= \int\limits_{2}^{x} \frac{du}{\log u} + O\left(\log^2 x \sum\limits_{n=2}^{x} n^{\eta-1}\right) + O(x^{\eta} \log^3 x) \\ &= \int\limits_{2}^{x} \frac{du}{\log u} + O(x^{\eta} \log^3 x).\end{aligned}\]

\Sect{94}{§~94.\SourceMark{94}}{A sharper estimate in the particular case of the zeta function.}{§ 94. A sharper estimate in the particular case of the zeta function.}

In the particular case of the primes and the zeta function, if
\[\frac{1}{2} \leq \Theta < 1,\]
\Pg{386}that is, if there exists an $\eta < 1$, we can sharpen the final formula of the \Go{\Here-s-93}{preceding section} to
\[\pi(x) = \int\limits_{2}^{x} \frac{du}{\log u} + O(x^{\eta} \log x)\]
as follows.

By the formulas of \Go{\Here-s-86}{§~86}, if $x > 1$ is an integer and $T > 0$, then
\[\begin{aligned}{}&\left| -\int\limits_{2-Ti}^{2+Ti} \frac{x^s}{s} \frac{\zeta'(s)}{\zeta(s)} ds - 2\pi i F(x, 0) \right| \leq \sum\limits_{n=1}^{x-1} \Lambda(n) \frac{2}{T} \frac{\left(\frac{x}{n}\right)^2}{\log \frac{x}{n}} + \frac{4\Lambda(x)}{T} + \sum\limits_{n=x+1}^{\infty} \Lambda(n) \frac{2}{T} \frac{\left(\frac{x}{n}\right)^2}{\log \frac{n}{x}} \\ &= \frac{2x^2}{T} \sum\limits_{n=1}^{x-1} \frac{\Lambda(n)}{n^2} \frac{1}{\log \frac{x}{n}} + \frac{4\Lambda(x)}{T} + \frac{2x^2}{T} \sum\limits_{n=x+1}^{\infty} \frac{\Lambda(n)}{n^2} \frac{1}{\log \frac{n}{x}}.\end{aligned}\]
This is
\[< c_7 \frac{x^2}{T},\]
where $c_7$ is independent of $x$ and $T$; for using an auxiliary argument from the \Go{\Here-s-93}{preceding section} we get for the individual terms
\[\begin{aligned} \sum\limits_{n=1}^{x-1} \frac{\Lambda(n)}{n^2} \frac{1}{\log \frac{x}{n}} &\leq \sum\limits_{n=1}^{x-1} \frac{\log n}{n^2} \frac{1}{\log \frac{x}{n}} \\ &\leq \sum\limits_{n=1}^{\frac{x}{2}} \frac{\log n}{n^2} \frac{1}{\log 2} + \sum\limits_{n=\frac{x}{2}+1}^{x-1} \frac{\log n}{n^2} \frac{1}{\log \frac{x}{n}} \\ &= O(1) + O\left( \frac{\log x}{x^2} \sum\limits_{n=\frac{x}{2}+1}^{x-1} \frac{1}{\log \frac{x}{n}} \right) \\ &= O(1) + O\left( \frac{\log x}{x^2} \cdot x \log x \right) \\ &= O(1), \\ \Lambda(x) &\leq \log x \\ &= O(x^2),\end{aligned}\]
\Pg{387}\[\begin{aligned} \sum\limits_{n=x+1}^{\infty} \frac{\Lambda(n)}{n^2} \frac{1}{\log \frac{n}{x}} &\leq \sum\limits_{n=x+1}^{\infty} \frac{\log n}{n^2} \frac{1}{\log \frac{n}{x}} \\ &\leq \sum\limits_{n=x+1}^{\frac{3}{2}x} \frac{\log n}{n^2} \frac{1}{\log \frac{n}{x}} + \sum\limits_{n=\frac{3}{2}x+1}^{\infty} \frac{\log n}{n^2} \frac{1}{\log \frac{3}{2}} \\ &= O\left( \frac{\log x}{x^2} \sum\limits_{n=x+1}^{\frac{3}{2}x} \frac{1}{\log \frac{n}{x}} \right) + O \int\limits_{\frac{3}{2}x}^{\infty} \frac{\log u \, du}{u^2} \\ &= O\left( \frac{\log x}{x^2} \cdot x \log x \right) + O\left( \frac{\log x}{x} \right) \\ &= O\left( \frac{\log^2 x}{x} \right) \\ &= O(1).\end{aligned}\]
So for integer $x > 1$ and $T > 0$ we find
\[\left| -\int\limits_{2-Ti}^{2+Ti} \frac{x^s}{s} \frac{\zeta'(s)}{\zeta(s)} ds - 2\pi i F(x, 0) \right| < c_7 \frac{x^2}{T}.\]

Now let $T$ denote the $T_g$ value (in the sense of \Go{\Here-s-85}{§~85}) in the interval $x^2 < T < x^2 + 1$. This gives
\[F(x, 0) = -\frac{1}{2\pi i} \int\limits_{2-T_{x^2}i}^{2+T_{x^2}i} \frac{x^s}{s} \frac{\zeta'(s)}{\zeta(s)} ds + O(1)\]
and hence, by \Go{\Here-s-87}{§~87}, \FR{87-3}{(3)},
\FA{94-1}\[\left\{ \begin{aligned} |F(x, 0) - x| \leq O(1) &+ \sum\limits_{q=1}^{\infty} \frac{x^{-2q}}{2q} + \left| \sum\limits_{-T_{x^2} < \gamma < T_{x^2}} \frac{x^{\varrho}}{\varrho} \right| + \left| \frac{\zeta'(0)}{\zeta(0)} \right| \\ &+ \left| \int\limits_{-\infty-T_{x^2}i}^{2-T_{x^2}i} \frac{x^s}{s} \frac{\zeta'(s)}{\zeta(s)} ds \right| + \left| \int\limits_{-\infty+T_{x^2}i}^{2+T_{x^2}i} \frac{x^s}{s} \frac{\zeta'(s)}{\zeta(s)} ds \right|. \end{aligned} \right.. \tag{1}\]
By \Go{\Here-s-87}{§~87}, \FR{87-4}{(4)} and \FR{87-5}{(5)}, the absolute value of each of the two integrals here is
\[\begin{aligned}{}&< c_8 \frac{\log^2 (x^2)}{x^2} \int\limits_{-\infty}^{2} x^{\sigma} d\sigma \\ &= 4 c_8 \log x.\end{aligned}\]
\Pg{388}So \FR{94-1}{(1)} gives
\[\begin{aligned} F(x, 0) &= x + O(1) + O\left( \frac{1}{x^2} \right) + O \sum\limits_{0 < \gamma \leq x^2+1} \frac{x^{\eta}}{\gamma} + O(1) + O(\log x) \\ &= x + O(\log x) + O\left( x^{\eta} \sum\limits_{0 < \gamma \leq x^2+1} \frac{1}{\gamma} \right);\end{aligned}\]
since the number of $\gamma$ in the interval $n \leq \gamma \leq n + 1$ is
\[O(\log n),\]
we have
\[\begin{aligned} \sum\limits_{0 < \gamma \leq x^2+1} \frac{1}{\gamma} &= O \sum\limits_{n=1}^{x^2} \frac{\log n}{n} \\ &= O(\log^2 x).\end{aligned}\]
So we get
\[F(x, 0) = x + O(x^{\eta} \log^2 x),\]
first for integer $x$, hence also for $x$ increasing continuously. Therefore
\[\begin{aligned} \psi(x) &= x + O(x^{\eta} \log^2 x), \\ \vartheta(x) &= x + O(x^{\eta} \log^2 x),\end{aligned}\]
and from this it finally follows that
\[\begin{aligned} \pi(x) &= \sum\limits_{n=2}^{x} \frac{1}{\log n} + O \sum\limits_{n=2}^{x} n^{\eta} \log^2 n \left( \frac{1}{\log n} - \frac{1}{\log (n+1)} \right) + O\left( \frac{x^{\eta} \log^2 x}{\log x} \right) \\ &= \operatorname{Li}(x) + O \sum\limits_{n=2}^{x} n^{\eta-1} + O(x^{\eta} \log x) \\ &= \operatorname{Li}(x) + O(x^{\eta} \log x).\end{aligned}\]

In particular, we have thus found that if it is true that all the non-real zeros of $\zeta(s)$ have real part $\frac{1}{2}$, then the number of primes up to $x$ is
\[\begin{aligned} \pi(x) &= \operatorname{Li}(x) + O\left(\sqrt{x} \log x\right) \\ &= \int\limits_{2}^{x} \frac{du}{\log u} + O\left(\sqrt{x} \log x\right) \\ &= \sum\limits_{n=2}^{x} \frac{1}{\log n} + O\left(\sqrt{x} \log x\right).\end{aligned}\]

\OpenBook{book-2}{\Pg{389}BOOK TWO.}{ON THE PRIMES IN AN ARITHMETIC PROGRESSION.}{BOOK TWO. ON THE PRIMES IN AN ARITHMETIC PROGRESSION}

\OpenPart{part-5}{\Pg{391}Part Five.}{Application of Dirichlet series with real variables.}{Part Five. Application of Dirichlet series with real variables}

\setcounter{footnote}{0}\PaperStart{23}{22. Lemmas from number theory.}
\PartTitle{Chapter Twenty-Two.}{Lemmas from number theory.}

\Sect{95}{§~95.\SourceMark{95}}{\Example{107}Primitive roots modulo a prime.}{§ 95. Primitive roots modulo a prime.}

I assume the following as known from the elements of number theory: If $p$ is a prime, then there is (at least) one integer $g$ not divisible by $p$ such that any two of the powers
\[g^0, g^1, g^2, \cdots, g^{p-2}\]
are incongruent modulo $p$, so that, apart from order, they are congruent to
\[1, 2, 3, \cdots, p - 1,\]
that is, they represent the
\[\varphi(p) = p - 1\]
\Example{138}residue classes modulo $p$ relatively prime to $p$.

So every integer $n$ relatively prime to $p$ (that is, not divisible by $p$) gives a definite $\nu$ such that
\FA{95-1}\[n \equiv g^{\nu} \pmod{p} \tag{1}\]
and
\FA{95-2}\[0 \leq \nu \leq p - 2. \tag{2}\]
If $\nu$ is subject only to congruence \FR{95-1}{(1)}, without the additional conditions \FR{95-2}{(2)}, then $\nu$ is uniquely determined modulo $\varphi(p) = p - 1$; for from
\[g^{\nu'} \equiv g^{\nu} \pmod{p}\]
it follows, if
\[\nu' > \nu,\]
\Pg{392}that
\[\begin{aligned} g^{\nu} g^{\nu'-\nu} &\equiv g^{\nu} \pmod{p}, \\ g^{\nu'-\nu} &\equiv 1 \pmod{p}, \\ \nu' - \nu &\equiv 0 \pmod{p - 1},\end{aligned}\]
and conversely for
\[\begin{aligned} \nu' &> \nu, \\ \nu' - \nu &\equiv 0 \pmod{p - 1}\end{aligned}\]
the congruence
\[g^{\nu'} \equiv g^{\nu} \pmod{p}\]
holds.

Such an integer $g$, relatively prime to $p$, for which
\[g^0, g^1, \cdots, g^{p-2}\]
are incongruent, or, what amounts to exactly the same thing, for which, among all powers of $g$ with positive exponent, the first that is congruent to 1 is given by
\[g^{p-1} \equiv 1 \pmod{p},\]
is called a primitive root modulo $p$.

I will not assume it known from number theory for which composite moduli $k$ there is a similar representation of the $\varphi(k)$ classes of numbers relatively prime to the modulus; instead I will develop these considerations, with proofs, as far as they are needed here.

\Sect{96}{§~96.\SourceMark{96}}{Primitive roots modulo a power of an odd prime.}{§ 96. Primitive roots modulo a power of an odd prime.}

Let $p$ be an odd prime and $\lambda \geq 2$, so that
\[k = p^{\lambda}\]
is a power of an odd prime with exponent at least 2. Then we have the following

\textbf{Theorem:} {\itshape There is a number $G$ relatively prime to $p^{\lambda}$ such that the
\[\begin{aligned} \varphi(k) &= \varphi(p^{\lambda}) \\ &= p^{\lambda-1}(p - 1)\end{aligned}\]
numbers
\FA{96-1}\[1, G, G^2, \cdots, G^{p^{\lambda-1}(p-1)-1} \tag{1}\]
are pairwise incongruent modulo $p^{\lambda}$ and thus represent all the relatively prime residue classes modulo $p^{\lambda}$.\par}

Such a $G$ is called a primitive root modulo $p^{\lambda}$.

\Pg{393}\textbf{Proof:} It is enough to show that there is a $G$ for which $\varphi(p^{\lambda}) = p^{\lambda-1}(p - 1)$\Sic{17} is the least positive exponent $\nu$ such that
\FA{96-2}\[G^{\nu} \equiv 1 \pmod{p^{\lambda}}. \tag{2}\]
For by Fermat's theorem, \FR{96-2}{(2)} holds in any case for $\nu = \varphi(p^{\lambda})$, and if it holds for no smaller positive $\nu$, certainly no two numbers in the list \FR{96-1}{(1)} can be congruent, since
\[\begin{gathered} G^{\nu_1} \equiv G^{\nu_2} \pmod{p^{\lambda}}, \\ 0 \leq \nu_1 < \nu_2 \leq \varphi(p^{\lambda}) - 1\end{gathered}\]
would imply
\[G^{\nu_2-\nu_1} \equiv 1 \pmod{p^{\lambda}},\]
where
\[1 \leq \nu_2 - \nu_1 \leq \varphi(p^{\lambda}) - 1;\]
this would contradict the assumption that no $\nu < \varphi(p^{\lambda})$ satisfies the congruence \FR{96-2}{(2)}.

Let $g$ be a primitive root modulo $p$. It is easy to prove that there is an integer $m$ for which
\[(g + mp)^{p-1} - 1\]
is divisible by $p$ (as follows for every $m$ from
\[g^{p-1} - 1 \equiv 0 \pmod{p}\text{)}\] but not by $p^2$. Indeed, for every $m$ we have
\[\begin{aligned} (g + mp)^{p-1} - 1 &= g^{p-1} + (p - 1)g^{p-2}mp + \binom{p-1}{2}g^{p-3}m^2p^2 + \cdots - 1 \\ &\equiv g^{p-1} - 1 + (p - 1)g^{p-2}mp \pmod{p^2},\end{aligned}\]
and thus
\[\frac{(g + mp)^{p-1} - 1}{p} \equiv \frac{g^{p-1} - 1}{p} + (p - 1)g^{p-2}m \pmod{p}.\]
Since $(p - 1)g^{p-2}$ is relatively prime to $p$, the congruence
\[\frac{g^{p-1} - 1}{p} + (p - 1)g^{p-2}m \equiv 1 \pmod{p}\]
can be solved for $m$; for such an $m$ we therefore have
\[\frac{(g + mp)^{p-1} - 1}{p} \equiv 1 \pmod{p},\]
that is, certainly
\[\begin{aligned} \frac{(g + mp)^{p-1} - 1}{p} &\not\equiv 0 \pmod{p}, \\ (g + mp)^{p-1} - 1 &\not\equiv 0 \pmod{p^2}, \\ (g + mp)^{p-1} &\not\equiv 1 \pmod{p^2}.\end{aligned}\]

\Pg{394}If we set
\[g + mp = G,\]
we now have a number that satisfies two conditions:

1. $\nu = p - 1$ is the least positive number for which
\[G^{\nu} \equiv 1 \pmod{p},\]
that is, $G$ belongs to the exponent $p - 1$ modulo $p$.

2. We have
\[G^{p-1} \not\equiv 1 \pmod{p^2}.\]

I assert: This $G$ satisfies the conditions of the theorem to be proved for $\lambda = 2$ and also for every larger $\lambda$, and this establishes the theorem. What we have to prove is that for every positive
\[\nu < \varphi(p^{\lambda}) = p^{\lambda-1}(p - 1),\]
\[G^{\nu} \not\equiv 1 \pmod{p^{\lambda}}.\]
Now let $\nu = \eta$ be the least positive exponent for which
\[G^{\nu} \equiv 1 \pmod{p^{\lambda}}.\]
Then
\[\varphi(p^{\lambda}) \equiv 0 \pmod{\eta},\]
for otherwise we would have
\[\varphi(p^{\lambda}) = q\eta + q_1, \quad 1 \leq q_1 \leq \eta - 1,\]
and hence, since
\[\begin{aligned} G^{q\eta} G^{q_1} &= G^{\varphi(p^{\lambda})} \\ &\equiv 1 \pmod{p^{\lambda}},\end{aligned}\]
we would already have
\[G^{q_1} \equiv 1 \pmod{p^{\lambda}}.\]
The assertion, then, is that
\[\eta = \varphi(p^{\lambda}).\]

Otherwise $\eta$ would be a \Example{31}proper divisor of $p^{\lambda-1}(p - 1)$; on the other hand, $\eta$ would have to be a multiple of $p - 1$, since $G$ belongs to the exponent $p - 1$ modulo $p$. So $\eta$ would have the form
\FA{96-3}\[\eta = p^{\varkappa}(p - 1), \quad 0 \leq \varkappa \leq \lambda - 2. \tag{3}\]

Since
\[G^{p-1} \not\equiv 1 \pmod{p^2},\]
and hence certainly
\[G^{p-1} \not\equiv 1 \pmod{p^{\lambda}},\]
we would in fact have
\[1 \leq \varkappa \leq \lambda - 2\]
\Pg{395}in \FR{96-3}{(3)}. In any case we would have
\[p^{\lambda-2}(p-1) \equiv 0 \pmod{\eta},\]
and hence
\FA{96-4}\[G^{p^{\lambda-2}(p-1)} \equiv 1 \pmod{p^\lambda}. \tag{4}\]

Now
\[G^{p-1} = 1 + h_0 p \qquad (h_0 \not\equiv 0 \pmod{p}).\]
Raising to the $p$th power gives
\[\begin{aligned} G^{p(p-1)} &= (1 + h_0 p)^p \\ &= 1 + p h_0 p + \frac{p(p-1)}{2} h_0^2 p^2 + \cdots \\ &= 1 + h_0 p^2 + k p^3,\end{aligned}\]
where all the terms of the $p$th power of the binomial from the third on have been combined into $k p^3$; each is, after all, a multiple of $p^3$. Since
\[h_0 + k p = h_1\]
is not divisible by $p$, it follows that
\[G^{p(p-1)} = 1 + h_1 p^2 \qquad (h_1 \not\equiv 0 \pmod{p}).\]
I assert that for all $\varrho \geq 0$ we have
\FA{96-5}\[G^{p^{\varrho}(p-1)} = 1 + h_\varrho p^{\varrho+1} \qquad (h_\varrho \not\equiv 0 \pmod{p}). \tag{5}\]
Suppose this has already been proved for a particular $\varrho \geq 1$; raising \FR{96-5}{(5)} to the $p$th power then gives
\[\begin{aligned} G^{p^{\varrho+1}(p-1)} &= (1 + h_\varrho p^{\varrho+1})^p \\ &= 1 + h_\varrho p^{\varrho+2} + k_{\varrho+1} p^{2(\varrho+1)},\end{aligned}\]
so if we set
\[h_\varrho + k_{\varrho+1} p^{\varrho} = h_{\varrho+1},\]
we get
\[G^{p^{\varrho+1}(p-1)} = 1 + h_{\varrho+1} p^{\varrho+2} \qquad (h_{\varrho+1} \not\equiv 0 \pmod{p}\Sic{18}),\]
and this proves \FR{96-5}{(5)} in general. For
\[\varrho = \lambda - 2,\]
which is $\geq 0$, \FR{96-5}{(5)} gives
\[G^{p^{\lambda-2}(p-1)} \not\equiv 1 \pmod{p^\lambda},\]
whereas \FR{96-4}{(4)} gave the opposite conclusion from the assumption
\[\eta < \varphi(p^\lambda).\]
That assumption was therefore untenable, and this proves the theorem.

\Pg{396}Thus to each residue class modulo $p^\lambda$ relatively prime to $p^\lambda$ there corresponds a number $\nu$, uniquely determined modulo $\varphi(p^\lambda)$, such that every number in the residue class is
\[\equiv G^\nu \pmod{p^\lambda}.\]

\Sect{97}{§~97.\SourceMark{97}}{Residue classes modulo $2^\lambda$.}{§ 97. Residue classes modulo 2λ.}

For the prime powers
\[k = 2^\lambda,\]
things are different if $\lambda \geq 3$.

For $\lambda = 2$, that is, $k = 4$, the residue classes $4M + 1$, $4M + 3$ can still be represented by
\[3^0, \; 3^1.\]

Already for $\lambda = 3$, that is, $k = 8$, there is no longer a number relatively prime to 8 for which the 4th (the $\varphi(k)$th) power is the first to be $\equiv 1 \pmod{8}$; for
\[1^2 \equiv 1, \; 3^2 \equiv 1, \; 5^2 \equiv 1, \; 7^2 \equiv 1 \pmod{8}.\]

In general, if $\lambda \geq 3$, every odd number $n$ satisfies
\FA{97-1}\[\begin{aligned} n^{2^{\lambda-2}} &= n^{\frac{1}{2}\varphi(2^\lambda)} \\ &\equiv 1 \pmod{2^\lambda},\end{aligned} \tag{1}\]
so it is impossible to represent all $\varphi(2^\lambda)$ relatively prime residue classes by powers of one of them. Indeed, \FR{97-1}{(1)} was established above for $\lambda = 3$; suppose it is true for $\lambda$. The following step from $\lambda$ to $\lambda + 1$ then proves it in general. We have
\[n^{2^{\lambda-2}} = 1 + M 2^\lambda,\]
so
\[\begin{aligned} n^{2^{\lambda-1}} &= (1 + M 2^\lambda)^2 \\ &= 1 + M 2^{\lambda+1} + M^2 2^{2\lambda} \\ &\equiv 1 \pmod{2^{\lambda+1}}.\end{aligned}\]

But for $\lambda \geq 3$ we have the following theorem, which at least lets us represent half, $2^{\lambda-2}$, of all $2^{\lambda-1} = \varphi(2^\lambda)$ residue classes relatively prime to $2^\lambda$ by the powers of a single number.

\textbf{Theorem:} {\itshape Any two of the numbers
\[5^0, \; 5^1, \; \cdots, \; 5^{2^{\lambda-2}-1}\]
are incongruent modulo $2^\lambda$.\par}

\Pg{397}\textbf{Proof:} It is enough to show that $2^{\lambda-2}$ is the least positive number $\nu = \eta$ for which
\[5^\nu \equiv 1 \pmod{2^\lambda}.\]

Indeed, by successive squaring we get
\[\begin{aligned} 5 &= 1 + 1 \cdot 2^2 \\ &= 1 + h_0 2^2 \qquad (h_0 \equiv 1 \pmod{2}), \\ 5^2 &= 1 + 2 h_0 2^2 + h_0^2 2^4 \\ &= 1 + h_1 2^3 \qquad (h_1 \equiv 1 \pmod{2}), \\ 5^4 &= 1 + 2 h_1 2^3 + h_1^2 2^6 \\ &= 1 + h_2 2^4 \qquad (h_2 \equiv 1 \pmod{2}), \\ &\ldots.\end{aligned}\]
Suppose we have already proved that
\FA{97-2}\[5^{2^{\varrho}} = 1 + h_\varrho 2^{\varrho+2} \qquad (h_\varrho \equiv 1 \pmod{2}). \tag{2}\]
Then squaring gives
\[\begin{aligned} 5^{2^{\varrho+1}} &= 1 + 2 h_\varrho 2^{\varrho+2} + h_\varrho^2 2^{2\varrho+4} \\ &= 1 + h_{\varrho+1} 2^{\varrho+3} \qquad (h_{\varrho+1} \equiv 1 \pmod{2}),\end{aligned}\]
so \FR{97-2}{(2)} holds in general. For $\varrho = \lambda - 2$, \FR{97-2}{(2)} gives
\[5^{2^{\lambda-2}} \equiv 1 \pmod{2^\lambda},\]
which we already knew; for $\varrho = \lambda - 3$, \FR{97-2}{(2)} gives
\[5^{2^{\lambda-3}} = 1 + h_{\lambda-3} 2^{\lambda-1} \qquad (h_{\lambda-3} \equiv 1 \pmod{2}),\]
so
\FA{97-3}\[5^{2^{\lambda-3}} \not\equiv 1 \pmod{2^\lambda}. \tag{3}\]
Hence $\eta = 2^{\lambda-2}$; for $\eta$ is in any case a divisor of $2^{\lambda-2}$, and thus of the form $2^\varkappa$ with $\varkappa \leq \lambda - 2$, and
\[5^{2^{\varkappa}} \equiv 1 \pmod{2^\lambda}\]
would imply, for $\varkappa \leq \lambda - 3$, that
\[5^{2^{\lambda-3}} \equiv 1 \pmod{2^\lambda},\]
contrary to \FR{97-3}{(3)}.

This proves the theorem.

All $2^{\lambda-1}$ relatively prime residue classes modulo $2^\lambda$ can be represented with the help of the following theorem:

\Pg{398}\textbf{Theorem:} {\itshape The $2^{\lambda-1}$ odd numbers
\FA{97-4}\[\left\{ \begin{array}{rrrcr} 5^0, & 5^1, & 5^2, & \cdots, & 5^{2^{\lambda-2}-1}, \\ -5^0, & -5^1, & -5^2, & \cdots, & -5^{2^{\lambda-2}-1} \end{array} \right. \tag{4}\]
are pairwise incongruent modulo $2^\lambda$.\par}

\textbf{Proof:} For two numbers in the first row of \FR{97-4}{(4)}, this has been proved by the preceding theorem; for two numbers in the second row of \FR{97-4}{(4)}, it follows from that theorem too, since
\[-5^{\nu_1} \equiv -5^{\nu_2} \pmod{2^\lambda}\]
gives the congruence
\[5^{\nu_1} \equiv 5^{\nu_2} \pmod{2^\lambda}.\]
Finally, if a number in the first row were congruent to one in the second,
\[5^{\nu_1} \equiv -5^{\nu_2} \pmod{2^\lambda},\]
then, since $\lambda \geq 3 > 2$, reducing modulo 4 would give the contradiction
\[1 \equiv -1 \pmod{4}.\]

Thus every number $n$ relatively prime to $2^\lambda$, that is, every odd number, can be represented for $\lambda \geq 3$ in the form
\FA{97-5}\[n \equiv (-1)^\alpha 5^\beta \pmod{2^\lambda}. \tag{5}\]
Here $\alpha$ and $\beta$ are uniquely determined if we require
\FA{97-6}\[0 \leq \alpha \leq 1 \tag{6}\]
and
\FA{97-7}\[0 \leq \beta \leq 2^{\lambda-2} - 1. \tag{7}\]

Thus every odd $n$ is assigned a unique pair of numbers $\alpha$, $\beta$, and of course two odd numbers $n_1$ and $n_2$ congruent modulo $2^\lambda$ are assigned the same pair. So to each relatively prime residue class modulo $2^\lambda$ there corresponds a pair $\alpha$, $\beta$ from the respective ranges \FR{97-6}{(6)} and \FR{97-7}{(7)}, and conversely to each pair from the ranges \FR{97-6}{(6)}, \FR{97-7}{(7)} there corresponds a relatively prime residue class.

If we compare the result of the simpler case $\lambda = 2$, that is, $2^\lambda = 4$, with this result, we find that it is already included here, since
\[n \equiv (-1)^\alpha \pmod{2^2}, \quad \alpha = 0 \text{ or } 1\]
and by \FR{97-7}{(7)} $\beta$ can take only the value 0.

If we want all the solutions $\alpha$, $\beta$ of \FR{97-5}{(5)} without the additional conditions \FR{97-6}{(6)}, \FR{97-7}{(7)}, then obviously $\alpha$ is uniquely determined modulo 2 and $\beta$ modulo $2^{\lambda-2} = \frac{1}{2}\varphi(2^\lambda)$. For if $\alpha_1$, $\beta_1$ and $\alpha_2$, $\beta_2$ are the least residues of the respective pairs $\alpha'$, $\beta'$ and $\alpha''$, $\beta''$, with the first entry taken modulo 2 and the second modulo $2^{\lambda-2}$, then
\[(-1)^{\alpha'} 5^{\beta'} \equiv (-1)^{\alpha''} 5^{\beta''} \pmod{2^\lambda}\]
\Pg{399}implies
\[\begin{gathered}(-1)^{\alpha_1}5^{\beta_1} \equiv (-1)^{\alpha_2}5^{\beta_2} \pmod{2^{\lambda}},\\ \alpha_1 = \alpha_2,\\ \beta_1 = \beta_2.\end{gathered}\]

\Sect{98}{§~98.\SourceMark{98}}{Residue classes modulo $k$.}{§ 98. Residue classes modulo k.}

Now let $k$ be an arbitrary positive integer, and so the product of an arbitrary number of prime powers\footnote{Here primes are counted among the prime powers.}, possibly including a power of 2. Thus $k$ has the form
\[k = 2^{\lambda} p_1^{\lambda_1} \cdots p_r^{\lambda_r},\]
where $p_1, \cdots, p_r$ denote the distinct odd prime factors and $\lambda$ may also be zero.

The preceding sections have dealt with the cases
\[\lambda = 0,\ r = 1 \text{ (an odd prime or a power of one)}\]
and
\[\lambda \geq 1,\ r = 0 \text{ (the prime 2 or a power of it)}.\]
Moreover, the case
\[\lambda = 0,\ r = 0 \qquad (k = 1)\]
is trivial. Even so, I want to include these special cases once again in the general case. So let $k$ be an arbitrary integer $\geq 1$.

Let $n$ be an arbitrary number relatively prime to $k$. Then $n$ is relatively prime to every prime dividing $k$.

Using \Go{\Here-s-95}{§§~95}--\Go{\Here-s-96}{96}, choose for the powers (with exponent $\geq 1$) of odd primes $p_1^{\lambda_1}, \cdots, p_r^{\lambda_r}$ primitive roots $G_1$, $G_2, \cdots, G_r$, respectively. The choice is arbitrary, but it is to be kept fixed from now on. (For instance, let $G_1, G_2, \cdots$ be the least positive primitive root in each case.) Of course, if $k = 2^{\lambda}$, so that $r = 0$, we do not introduce these numbers.

Now if $n$ is an arbitrary number relatively prime to $k$, then by \Go{\Here-s-95}{§§~95}--\Go{\Here-s-96}{96} there is a unique system of integers $\alpha_1, \cdots, \alpha_r$ satisfying
\Pg{400}\FA{98-1}\[\left\{\begin{array}{ll} n \equiv G_1^{\alpha_1} \pmod{p_1^{\lambda_1}}, & 0 \leq \alpha_1 \leq \varphi(p_1^{\lambda_1}) - 1, \\ \dots & \dots \\ n \equiv G_r^{\alpha_r} \pmod{p_r^{\lambda_r}}, & 0 \leq \alpha_r \leq \varphi(p_r^{\lambda_r}) - 1 \end{array}\right.. \tag{1}\]

Similarly, if $\lambda \geq 3$, $\alpha$ and $\beta$ are uniquely determined by the congruence with its additional conditions
\FA{98-2}\[n \equiv (-1)^{\alpha} 5^{\beta} \pmod{2^{\lambda}},\ 0 \leq \alpha \leq 1,\quad 0 \leq \beta \leq \frac{1}{2}\varphi(2^{\lambda}) - 1. \tag{2}\]
If $\lambda = 2$, $\alpha$ is uniquely determined by
\FA{98-3}\[n \equiv (-1)^{\alpha} \pmod{2^{\lambda}},\quad 0 \leq \alpha \leq 1. \tag{3}\]
If $\lambda = 1$ or $\lambda = 0$, there is nothing to say here, since there is then only one class of relatively prime residues modulo 2 or 1, as the case may be.

In this way, to every number $n$ relatively prime to $k$ there corresponds a system of $r$, $r + 1$, or $r + 2$ numbers
\FA{98-4}\[\alpha_1,\ \alpha_2,\ \cdots,\ \alpha_r,\ \alpha,\ \beta. \tag{4}\]
For $\lambda = 2$, the number $\beta$ simply does not appear; for $\lambda = 1$ and $\lambda = 0$, neither $\alpha$ nor $\beta$ appears. For $r = 0$, $\lambda \geq 3$, only $\alpha$ and $\beta$ are present; for $r = 0$, $\lambda = 2$, only $\alpha$ is present; and for $r = 0$, $\lambda = 1$ (that is, $k = 2$) and $r = 0$, $\lambda = 0$ (that is, $k = 1$), nothing at all is present. By the way, those last cases $k = 2$ and $k = 1$, in which the list \FR{98-4}{(4)} contains nothing, are trivial; for the primes $\equiv 1 \pmod{2}$ are all the primes except 2, and the primes $\equiv 1 \pmod{1}$ are all the primes, so in these two cases there is no more to prove than is already known from general prime number theory.

Let the list \FR{98-4}{(4)} be called the \Example{66}system of indices of $n$ modulo $k$. Two numbers congruent modulo $k$ and relatively prime to $k$ have the same system of indices, since they are a fortiori congruent modulo $p_1^{\lambda_1}$, modulo $p_2^{\lambda_2}$, $\cdots,$ modulo $p_r^{\lambda_r}$, modulo $2^{\lambda}$. The relatively prime residue classes modulo $k$ and the systems of indices are in one-to-one correspondence; for conversely every system of indices gives a residue class modulo $k$, since, given the system of indices, that is, given the right-hand sides, the $r$ or $r + 1$ congruences \FR{98-1}{(1)} and \FR{98-2}{(2)} can always be solved for the unknown $n$.

The number of relatively prime residue classes modulo $k$ is $\varphi(k)$, which of course agrees with the number
\[\varphi(p_1^{\lambda_1}) \cdots \varphi(p_r^{\lambda_r})\varphi(2^{\lambda})\]
of systems of indices.

\Pg{401}If the numbers \FR{98-4}{(4)} are subject only to the congruences in \FR{98-1}{(1)}, \FR{98-2}{(2)}, \FR{98-3}{(3)}, without the accompanying inequalities, then the following are uniquely determined: $\alpha_1$ modulo $\varphi(p_1^{\lambda_1}), \cdots, \alpha_r$ modulo $\varphi(p_r^{\lambda_r})$, $\alpha$ modulo 2, and $\beta$ modulo $\frac{1}{2}\varphi(2^{\lambda})$; conversely every system \FR{98-4}{(4)} without the inequalities gives a residue class modulo $k$.

From now on I shall always use the abbreviation
\[\varphi(k) = h.\]

\Sect{99}{§~99.\SourceMark{99}}{Introduction of the characters.}{§ 99. Introduction of the characters.}

I now define (with $k$ fixed) $h$ arithmetical functions of $n$, that is, functions with a uniquely determined value for every positive integer $n$. Of course I call two functions distinct if they do not agree at every positive integer $n$. For now, though, these $h$ functions will appear to depend not only on $k$ but also on the choice of the numbers $G_1, \cdots, G_r$; later it will turn out that $k$ alone determines them uniquely.

I want, then, to define as many functions as there are systems of indices, and for the moment I express this by attaching to the function symbol $\chi(n)$ an arbitrary system of indices\footnote{I deliberately use different letters here from those in the \Go{\Here-s-98}{preceding section}.}
\[a_1,\ a_2,\ \cdots,\ a_r,\ a,\ b,\]
where
\[\begin{aligned}{}&0 \leq a_1 \leq \varphi(p_1^{\lambda_1}) - 1,\\ &\dots\\ &0 \leq a_r \leq \varphi(p_r^{\lambda_r}) - 1,\\ &0 \leq a \leq 1,\\ &0 \leq b \leq \frac{1}{2}\varphi(2^{\lambda}) - 1,\end{aligned}\]
so that I denote any one of the $h$ functions by
\[\chi_{(a_1, a_2, \cdots, a_r, a, b)}(n).\]
I now define this arbitrary function as follows.

For short, let
\[\begin{aligned}{}&\varrho_1 = e^{\frac{2\pi i}{\varphi\left(p_1^{\lambda_1}\right)}},\\ &\dots\\ &\varrho_r = e^{\frac{2\pi i}{\varphi\left(p_r^{\lambda_r}\right)}}\end{aligned}\]
\Pg{402}and, in addition, if $\lambda \geq 2$,
\[\varrho_{r+1} = -1,\]
and if $\lambda \geq 3$,
\[\begin{aligned} \varrho_{r+2} &= e^{\frac{2\pi i}{\frac{1}{2}\varphi(2^{\lambda})}}\\ &= e^{\frac{2\pi i}{2^{\lambda-2}}}.\footnotemark{}\end{aligned}\postdisplaypenalty10000 \]\footnotetext{From now on I shall not always point out separately that in the simpler cases $r = 0$ and $\lambda < 3$ certain terms do not occur at all.} Thus $\varrho_1$ is a $\varphi(p_1^{\lambda_1})$th \Example{36}root of unity, specifically one whose powers
\[\varrho_1^0,\ \varrho_1^1,\ \cdots,\ \varrho_1^{\varphi\left(p_1^{\lambda_1}\right)-1}\]
give all the $\varphi(p_1^{\lambda_1})$th roots of unity, a so-called \Example{106}primitive $\varphi(p_1^{\lambda_1})$th root of unity, namely the one whose amplitude is positive and as small as possible; $\cdots$; $\varrho_{r+1}$ is the primitive 2nd root of unity, and $\varrho_{r+2}$ is a particular primitive $\frac{1}{2}\varphi(2^{\lambda})$th root of unity (the one with smallest positive amplitude).

The definition of $\chi_{(a_1, a_2, \cdots, a_r, a, b)}(n)$ is then as follows:

1) For all $n$ that have a non-trivial common divisor with $k$,
\[\chi_{(a_1\, a_2, \cdots, a_r, a, b)}(n) = 0.\]

2) If $n$ is relatively prime to $k$ and has the system of indices
\[\alpha_1,\ \alpha_2,\ \cdots,\ \alpha_r,\ \alpha,\ \beta,\]
then
\[\chi_{(a_1, a_2, \cdots, a_r, a, b)}(n) = \varrho_1^{a_1\alpha_1}\varrho_2^{a_2\alpha_2} \cdots \varrho_r^{a_r\alpha_r}\varrho_{r+1}^{a\alpha}\varrho_{r+2}^{b\beta}.\]

This defines the $h$ functions uniquely; I have only to prove that they are distinct. That is, I assert that if I take two of them,
\[\chi_{(a_1, a_2, \cdots, a_r, a, b)}(n)\]
and
\[\chi_{(a'_1, a'_2, \cdots, a'_r, a', b')}(n),\]
and the equalities
\[a_1 = a'_1,\ \cdots,\ a_r = a'_r,\ a = a',\ b = b'\]
do not all hold at once, then there is an integer $n$ such that
\[\chi_{(a_1, a_2, \cdots, a_r, a, b)}(n) \neq \chi_{(a'_1, a'_2, \cdots, a'_r, a', b')}(n).\]

\Pg{403}Indeed:

I. Suppose two corresponding entries among the first $r$ indices are different:
\[a_\nu \gtrless a'_\nu, \quad 0 \leq a_\nu \leq \varphi(p_\nu^{\lambda_\nu}) - 1, \quad 0 \leq a'_\nu \leq \varphi(p_\nu^{\lambda_\nu}) - 1.\]
Then I choose a number $n$ that satisfies the congruence
\[n \equiv G_\nu \pmod{p_\nu^{\lambda_\nu}}\]
and the congruences
\[\begin{aligned} n &\equiv 1 \pmod{p_\mu^{\lambda_\mu}} \qquad (1 \leq \mu \leq r, \; \mu \gtrless \nu), \\ n &\equiv 1 \pmod{2^\lambda}.\end{aligned}\]
This $n$ has the system of indices
\[\alpha_\nu = 1; \; \alpha_\mu = 0 \text{ for } 1 \leq \mu \leq r, \; \mu \gtrless \nu; \; \alpha = 0; \; \beta = 0.\]
So for this number $n$ we have
\[\begin{aligned} \chi_{(a_1, a_2, \cdots, a_r, a, b)}(n) &= \varrho_\nu^{a_\nu}, \\ \chi_{(a'_1, a'_2, \cdots, a'_r, a', b')}(n) &= \varrho_\nu^{a'_\nu},\end{aligned}\]
and these two expressions are indeed distinct, since no two of the powers
\[\varrho_\nu^0, \; \varrho_\nu^1, \; \cdots, \; \varrho_\nu^{\varphi(p_\nu^{\lambda_\nu}) - 1}\]
are equal.

II. Suppose $\lambda \geq 2$ and
\[a \gtrless a', \; 0 \leq a \leq 1, \; 0 \leq a' \leq 1.\]
Then I choose $n$ so that
\[\begin{aligned} n &\equiv 1 \pmod{p_\nu^{\lambda_\nu}} \qquad (\nu = 1, 2, \cdots, r), \\ n &\equiv -1 \pmod{2^\lambda}.\end{aligned}\]
We then have
\[\alpha_1 = 0, \; \cdots, \; \alpha_r = 0, \; \alpha = 1, \; \beta = 0,\]
so
\[\begin{aligned} \chi_{(a_1, a_2, \cdots, a_r, a, b)}(n) &= \varrho_{r+1}^{a}, \\ \chi_{(a'_1, a'_2, \cdots, a'_r, a', b')}(n) &= \varrho_{r+1}^{a'},\end{aligned}\]
and these two values do not agree.

III. Suppose $\lambda \geq 3$ and
\[b \gtrless b', \; 0 \leq b \leq \frac{1}{2}\varphi(2^\lambda) - 1, \; 0 \leq b' \leq \frac{1}{2}\varphi(2^\lambda) - 1.\]
I choose $n$ so that
\[\begin{aligned} n &\equiv 1 \pmod{p_\nu^{\lambda_\nu}} \qquad (\nu = 1, 2, \cdots, r), \\ n &\equiv 5 \pmod{2^\lambda},\end{aligned}\]
\Pg{404}and thus it has the system of indices
\[\alpha_1 = 0, \; \cdots, \; \alpha_r = 0, \; \alpha = 0, \; \beta = 1.\]
Then
\[\chi_{(a_1, a_2, \cdots, a_r, a, b)}(n) = \varrho_{r+2}^{b}\]
is different from
\[\chi_{(a'_1, a'_2, \cdots, a'_r, a', b')}(n) = \varrho_{r+2}^{b'}.\]

Since by hypothesis at least one of the three cases I, II, and III occurs, this proves the assertion that the $h$ functions we have introduced are distinct.

I shall now denote these $h$ arithmetical functions for short by
\FA{99-1}\[\chi_1(n), \; \chi_2(n), \; \cdots, \; \chi_h(n), \tag{1}\]
an arbitrary one by
\[\chi_\varkappa(n) \qquad (\varkappa = 1, \; \cdots, \; h),\]
and, where there can be no misunderstanding, more briefly still by
\[\chi(n);\]
I shall prove four theorems about them with very short and elegant statements. Then the reader may soon forget the rather complicated definition of these functions altogether and need only remember that a system of $h$ distinct functions with the four properties has been proved to exist. The numbering \FR{99-1}{(1)} is to be almost entirely arbitrary, subject only to putting the function
\[\chi_{(0, 0, \cdots, 0)}(n)\]
first. Thus this $\chi_1(n)$ is $0$ when
\[(n, k) > 1,\]
but $1$ when
\[(n, k) = 1.\]

The $h$ functions $\chi_\varkappa(n)$ are called characters, and $\chi_1(n)$ is called the \Example{59}principal character.

In the two (trivial) cases $k = 1$ and $k = 2$, where there is only one relatively prime residue class, that is, where $h = 1$, a single function $\chi_1(n)$ (the principal character) is to be introduced. For $k = 1$ it has the value $1$ for all $n$; for $k = 2$ it has the value $1$ for all $n$ relatively prime to $2$, that is, all odd $n$, and the value $0$ otherwise.

\Sect{100}{\Pg{405}§~100.\SourceMark{100}}{Properties of the characters.}{§ 100. Properties of the characters.}

\AtKey{\Here-th-1109}\textbf{Theorem 1:} {\itshape For two positive\footnote{The functions are automatically defined by the residue class for all $n \leq 0$ as well; but in what follows this will be used only in passing, in \Go{\Here-s-127}{§~127}. Of course all the properties still hold.} integers $n$, $n'$ we have
\FA{100-1}\[\chi(nn') = \chi(n)\chi(n'). \tag{1}\]
\par}

This “multiplication law” is thus asserted for each of the $h$ functions.

\textbf{Proof:} 1. If at least one of the numbers $n$ and $n'$ has a non-trivial common divisor with $k$, then $nn'$ also has a non-trivial common divisor with $k$; so \FR{100-1}{(1)} holds, since both sides are zero.

2. If the numbers $n$ and $n'$ are both relatively prime to $k$, then $nn'$ is also relatively prime to $k$. Let $n$ have the system of indices
\[\alpha_1, \cdots, \alpha_r, \alpha, \beta\]
and $n'$ the system of indices
\[\alpha'_1, \cdots, \alpha'_r, \alpha', \beta'.\]
Then
\[\begin{array}{ll} n \equiv G_1^{\alpha_1} \pmod{p_1^{\lambda_1}}, & n' \equiv G_1^{\alpha'_1} \pmod{p_1^{\lambda_1}}, \\ \dots & \dots \\ n \equiv G_r^{\alpha_r} \pmod{p_r^{\lambda_r}}, & n' \equiv G_r^{\alpha'_r} \pmod{p_r^{\lambda_r}}, \\ n \equiv (-1)^\alpha 5^\beta \pmod{2^\lambda}, & n' \equiv (-1)^{\alpha'} 5^{\beta'} \pmod{2^\lambda}.\end{array}\]
It follows that
\[\begin{array}{l} nn' \equiv G_1^{\alpha_1 + \alpha'_1} \pmod{p_1^{\lambda_1}}, \\ \dots \\ nn' \equiv G_r^{\alpha_r + \alpha'_r} \pmod{p_r^{\lambda_r}}, \\ nn' \equiv (-1)^{\alpha + \alpha'} 5^{\beta + \beta'} \pmod{2^\lambda}.\end{array}\]
Thus $nn'$ has the system of indices
\[\alpha''_1, \; \alpha''_2, \; \cdots, \; \alpha''_r, \; \alpha'', \; \beta'',\]
where
\FA{100-2}\[\left\{ \begin{array}{ll} \alpha''_1 \equiv \alpha_1 + \alpha'_1 \pmod{\varphi(p_1^{\lambda_1})}, & 0 \leq \alpha''_1 \leq \varphi(p_1^{\lambda_1}) - 1, \\ \dots & \dots \\ \alpha''_r \equiv \alpha_r + \alpha'_r \pmod{\varphi(p_r^{\lambda_r})}, & 0 \leq \alpha''_r \leq \varphi(p_r^{\lambda_r}) - 1, \\ \alpha'' \equiv \alpha + \alpha' \pmod{2}, & 0 \leq \alpha'' \leq 1, \\ \beta'' \equiv \beta + \beta' \pmod{\frac{1}{2}\varphi(2^\lambda)}, & 0 \leq \beta'' \leq \frac{1}{2}\varphi(2^\lambda) - 1 \end{array} \right.. \tag{2}\]
\Pg{406}Since $\varrho_1, \cdots, \varrho_{r+1}, \varrho_{r+2}$ are, respectively, $\varphi(p_1^{\lambda_1})$th, $\cdots$, $2$nd, and $\frac{1}{2}\varphi(2^\lambda)$th roots of unity, the congruences \FR{100-2}{(2)} give
\FA{100-3}\[\left\{ \begin{aligned} \varrho_1^{\alpha''_1} &= \varrho_1^{\alpha_1 + \alpha'_1} \\ &= \varrho_1^{\alpha_1} \varrho_1^{\alpha'_1}, \\ \dots &\dots \\ \varrho_r^{\alpha''_r} &= \varrho_r^{\alpha_r + \alpha'_r} \\ &= \varrho_r^{\alpha_r} \varrho_r^{\alpha'_r}, \\ \varrho_{r+1}^{\alpha''} &= \varrho_{r+1}^{\alpha + \alpha'} \\ &= \varrho_{r+1}^{\alpha} \varrho_{r+1}^{\alpha'}, \\ \varrho_{r+2}^{\beta''} &= \varrho_{r+2}^{\beta + \beta'} \\ &= \varrho_{r+2}^{\beta} \varrho_{r+2}^{\beta'}. \end{aligned} \right.. \tag{3}\]
Now by definition
\[\begin{aligned} \chi_{(a_1, \cdots, a_r, a, b)}(n) &= \varrho_1^{a_1 \alpha_1} \cdots \varrho_r^{a_r \alpha_r} \varrho_{r+1}^{a \alpha} \varrho_{r+2}^{b \beta}, \\ \chi_{(a_1, \cdots, a_r, a, b)}(n') &= \varrho_1^{a_1 \alpha'_1} \cdots \varrho_r^{a_r \alpha'_r} \varrho_{r+1}^{a \alpha'} \varrho_{r+2}^{b \beta'}, \\ \chi_{(a_1, \cdots, a_r, a, b)}(nn') &= \varrho_1^{a_1 \alpha''_1} \cdots \varrho_r^{a_r \alpha''_r} \varrho_{r+1}^{a \alpha''} \varrho_{r+2}^{b \beta''},\end{aligned}\]
so we can see from the equations \FR{100-3}{(3)} that the assertion
\[\chi(nn') = \chi(n)\chi(n')\]
is correct.

\AtKey{\Here-th-1113}\textbf{Theorem 2:} {\itshape If $n \equiv n' \pmod{k}$, then
\[\chi(n) = \chi(n').\]
\par}

\textbf{Proof:} 1. If one of the two numbers $n$ and $n'$ has a non-trivial common divisor with $k$, then the other also has a non-trivial common divisor with $k$, and
\[\begin{aligned} \chi(n) &= 0 \\ &= \chi(n').\end{aligned}\]

2. If $n$ and $n'$ are relatively prime to $k$, then, because $n$ and $n'$ have the same system of indices, we have by definition
\[\chi(n) = \chi(n').\]

\AtKey{\Here-th-1116}\textbf{Theorem 3:} {\itshape If $n$ runs through a complete \Example{127}residue system modulo $k$, then for $\varkappa = 1$, that is, for the principal character,
\[\sum\limits_{n} \chi_\varkappa(n) = h,\]
\Pg{407}but for $\varkappa = 2, \cdots, h$, that is, for all the other characters,
\[\sum\limits_{n} \chi_\varkappa(n) = 0.\]
\par}

\textbf{Proof:} 1. In the case $\varkappa = 1$, we have by definition
\[\chi_\varkappa(n) = 0\]
for those $n$ that have a non-trivial common divisor with $k$, but
\[\chi_\varkappa(n) = 1\]
for the $n$ relatively prime to $k$. There are $h$ such relatively prime $n$ in a complete residue system; so
\[\sum\limits_{n} \chi_1(n) = h.\]

2. Suppose $\varkappa > 1$, that is, suppose that at least one of the numbers
\[a_1, \cdots, a_r, a, b\]
in
\[\chi_\varkappa(n) = \chi_{(a_1, \cdots, a_r, a, b)}(n)\]
is $> 0$. We have
\[\chi_\varkappa(n) = 0\]
for $n$ not relatively prime to $k$; otherwise the value is a product of roots of unity of degrees $\varphi(p_1^{\lambda_1}), \cdots, \varphi(p_r^{\lambda_r}), 2, \frac{1}{2}\varphi(2^\lambda)$, and so is in any case itself an $h$th root of unity. Thus exactly $h$ nonzero summands remain in
\[\sum\limits_{n} \chi_\varkappa(n),\]
and we get
\[\sum\limits_{n} \chi_\varkappa(n) = \sum\limits_{\alpha_1=0}^{\varphi(p_1^{\lambda_1})-1} \cdots \sum\limits_{\alpha_r=0}^{\varphi(p_r^{\lambda_r})-1} \sum\limits_{\alpha=0}^{1} \sum\limits_{\beta=0}^{\frac{1}{2}\varphi(2^\lambda)-1} \varrho_1^{a_1\alpha_1} \cdots \varrho_r^{a_r\alpha_r} \varrho_{r+1}^{a\alpha} \varrho_{r+2}^{b\beta}.\]
Since the summations are independent of one another, this sum can be written as a product of individual sums:
\FA{100-4}\[\sum\limits_{n} \chi_\varkappa(n) = \sum\limits_{\alpha_1=0}^{\varphi(p_1^{\lambda_1})-1} (\varrho_1^{a_1})^{\alpha_1} \cdots \sum\limits_{\alpha_r=0}^{\varphi(p_r^{\lambda_r})-1} (\varrho_r^{a_r})^{\alpha_r} \cdot \sum\limits_{\alpha=0}^{1} (\varrho_{r+1}^{a})^{\alpha} \cdot \sum\limits_{\beta=0}^{\frac{1}{2}\varphi(2^\lambda)-1} (\varrho_{r+2}^{b})^{\beta}. \tag{4}\]

Now if $\varrho$ is an $m$th root of unity, then
\FA{100-5}\[\sum\limits_{\mu=0}^{m-1} \varrho^\mu \left\{ \begin{array}{ll} = 1 + 1 + \cdots + 1 = m & \text{for } \varrho = 1, \\ = \frac{1 - \varrho^m}{1 - \varrho} = 0 & \text{for } \varrho \neq 1. \end{array} \right.. \tag{5}\]
\Pg{408}In \FR{100-4}{(4)} every sum on the right has the form \FR{100-5}{(5)}; since $a_1, \cdots, b$ are not all $0$, we have at least one of the roots of unity $\varrho_1^{a_1}, \cdots, \varrho_{r+2}^{b} \neq 1$, so the corresponding sum on the right is $= 0$. It follows, as asserted, that
\[\sum\limits_{n} \chi_\varkappa(n) = 0.\]

This proof for $\varkappa > 1$ can also be given as follows: Since $\chi_\varkappa(n)$ is not the principal character, there is an $n'$ relatively prime to $k$ such that
\[\chi_\varkappa(n') \neq 1.\]
Since $nn'$ runs through a complete residue system as $n$ does,
\[\begin{aligned} \chi_\varkappa(n') \sum\limits_{n} \chi_\varkappa(n) &= \sum\limits_{n} \chi_\varkappa(nn') \\ &= \sum\limits_{n} \chi_\varkappa(n), \\ (\chi_\varkappa(n') - 1) \sum\limits_{n} \chi_\varkappa(n) &= 0, \\ \sum\limits_{n} \chi_\varkappa(n) &= 0.\end{aligned}\]

\AtKey{\Here-th-1121}\textbf{Theorem 4:} {\itshape If $n$ is held fixed and the sum
\FA{100-6}\[\sum\limits_{\varkappa=1}^{h} \chi_\varkappa(n) \tag{6}\]
is taken over all $h$ functions, then
\[\sum\limits_{\varkappa=1}^{h} \chi_\varkappa(n) = h \text{ for } n \equiv 1 \pmod{k},\]
whereas
\[\sum\limits_{\varkappa=1}^{h} \chi_\varkappa(n) = 0 \text{ for } n \not\equiv 1 \pmod{k},\]
that is, for all $k - 1$ other residue classes modulo $k$.\par}

\textbf{Proof:} The proof is entirely analogous to that of Theorem \Go{\Here-th-1116}{3}, because the definition of the functions $\chi(n)$ (for $n$ relatively prime to $k$) is symmetric in the two lists of numbers $a_1, \cdots, a_r, a, b$ and $\alpha_1, \cdots, \alpha_r, \alpha, \beta$.

1. Suppose
\[(n, k) > 1;\]
then every term of the sum \FR{100-6}{(6)} vanishes, so its value is $= 0$.

2. Suppose
\[n \equiv 1 \pmod{k}.\]
Then $n$ has the system of indices
\[\alpha_1 = 0, \alpha_2 = 0, \cdots, \alpha_r = 0, \alpha = 0, \beta = 0.\]
\Pg{409}Hence for each of the $h$ functions
\[\begin{aligned} \chi_{(a_1, a_2, \cdots, a_r, a, b)}(n) &= \varrho_1^{a_1\alpha_1} \cdots \varrho_{r+2}^{b\beta} \\ &= 1,\end{aligned}\]
so
\[\sum\limits_{\varkappa=1}^{h} \chi_\varkappa(n) = h.\]

3. Suppose
\[(n, k) = 1\]
but
\[n \not\equiv 1 \pmod{k}.\]
Then the indices of $n$ are not all $0$, and we get
\[\begin{aligned} \sum\limits_{\varkappa=1}^{h} \chi_\varkappa(n) &= \sum\limits_{a_1=0}^{\varphi(p_1^{\lambda_1})-1} \cdots \sum\limits_{a_r=0}^{\varphi(p_r^{\lambda_r})-1} \sum\limits_{a=0}^{1} \sum\limits_{b=0}^{\frac{1}{2}\varphi(2^\lambda)-1} \varrho_1^{a_1\alpha_1} \cdots \varrho_r^{a_r\alpha_r} \varrho_{r+1}^{a\alpha} \varrho_{r+2}^{b\beta} \\ &= \sum\limits_{a_1=0}^{\varphi(p_1^{\lambda_1})-1} (\varrho_1^{\alpha_1})^{a_1} \cdots \sum\limits_{a_r=0}^{\varphi(p_r^{\lambda_r})-1} (\varrho_r^{\alpha_r})^{a_r} \cdot \sum\limits_{a=0}^{1} (\varrho_{r+1}^{\alpha})^{a} \cdot \sum\limits_{b=0}^{\frac{1}{2}\varphi(2^\lambda)-1} (\varrho_{r+2}^{\beta})^{b}.\end{aligned}\]
Since at least one of the numbers
\[\varrho_1^{\alpha_1}, \cdots, \varrho_{r+2}^{\beta}\]
differs from $1$, at least one of the sums on the right vanishes; hence
\[\sum\limits_{\varkappa=1}^{h} \chi_\varkappa(n) = 0,\]
which was to be proved.

I now assert\footnote{I do not, by the way, need this at all in what follows; but it sheds a clearer light on the characters.} that the set of our $h$ functions is independent of the choice of $G_1, \cdots, G_r$, and for this it is obviously (a fortiori) enough to prove the following theorem:

\textbf{Theorem:} {\itshape If an arithmetical function $\chi(n)$ satisfies Theorems \Go{\Here-th-1109}{1} and \Go{\Here-th-1113}{2}, is zero for every $n$ not relatively prime to $k$, and is nonzero for $n = 1$, then $\chi(n)$ is one of the $h$ functions
\[\chi_1(n), \cdots, \chi_h(n)\]
that we constructed above from an arbitrarily chosen system $G_1, \cdots, G_r$.\par}

\textbf{Proof:} So we assume that all numbers in a residue class modulo $k$ have the same value of $\chi(n)$, namely zero for every residue class \Pg{410}not relatively prime to the modulus and a nonzero value for the class $n = 1 + Mk$; we assume, further, that
\[\chi(nn') = \chi(n)\chi(n').\]

Let the $r + 2$ (or $r, r + 1$) numbers\footnote{These numbers already appeared in \Go{\Here-s-99}{§~99}.}
\[n_1, \cdots, n_r, n_{r+1}, n_{r+2}\]
be defined by the conditions
\[\begin{array}{ll} n_1 \equiv G_1 \pmod{p_1^{\lambda_1}}, & n_1 \equiv 1 \pmod{p_2^{\lambda_2} \cdots p_r^{\lambda_r} 2^\lambda}, \\ \dots & \dots \\ n_r \equiv G_r \pmod{p_r^{\lambda_r}}, & n_r \equiv 1 \pmod{p_1^{\lambda_1} \cdots p_{r-1}^{\lambda_{r-1}} 2^\lambda},\end{array}\]
where $G_1, \cdots, G_r$ is our old system of primitive roots modulo $p_1^{\lambda_1}, \cdots, p_r^{\lambda_r}$; the other conditions are
\[\begin{array}{ll} n_{r+1} \equiv -1 \pmod{2^\lambda}, & n_{r+1} \equiv 1 \pmod{p_1^{\lambda_1} \cdots p_r^{\lambda_r}}, \\ n_{r+2} \equiv 5 \pmod{2^\lambda}, & n_{r+2} \equiv 1 \pmod{p_1^{\lambda_1} \cdots p_r^{\lambda_r}}.\end{array}\]
Then
\[n_1^{\varphi(p_1^{\lambda_1})} \equiv 1 \pmod{p_1^{\lambda_1}}\]
and
\[n_1^{\varphi(p_1^{\lambda_1})} \equiv 1 \pmod{p_2^{\lambda_2} \cdots p_r^{\lambda_r} 2^\lambda},\]
so
\[n_1^{\varphi(p_1^{\lambda_1})} \equiv 1 \pmod{k},\]
and likewise
\[\begin{aligned} n_2^{\varphi(p_2^{\lambda_2})} &\equiv 1 \pmod{k}, \\ \dots &\dots \\ n_r^{\varphi(p_r^{\lambda_r})} &\equiv 1 \pmod{k}, \\ n_{r+1}^2 &\equiv 1 \pmod{k}, \\ n_{r+2}^{\frac{1}{2}\varphi(2^\lambda)} &\equiv 1 \pmod{k}.\end{aligned}\]
Since
\[\begin{aligned} \chi(1) &= \chi(1 \cdot 1) \\ &= \chi(1)\chi(1)\end{aligned}\]
and
\[\chi(1) \neq 0,\]
we have
\[\chi(1) = 1;\]
hence
\[\begin{aligned} (\chi(n_1))^{\varphi(p_1^{\lambda_1})} &= \chi\left(n_1^{\varphi(p_1^{\lambda_1})}\right) \\ &= \chi(1) \\ &= 1,\end{aligned}\]
\Pg{411}so $\chi(n_1)$ is a $\varphi(p_1^{\lambda_1})$th root of unity, and consequently
\[\chi(n_1) = \varrho_1^{a_1},\]
where
\[0 \leq a_1 \leq \varphi(p_1^{\lambda_1}) - 1.\]
Similarly,
\[\begin{array}{rl} \chi(n_2) = \varrho_2^{a_2}, & 0 \leq a_2 \leq \varphi(p_2^{\lambda_2}) - 1, \\ \dots & \dots \\ \chi(n_r) = \varrho_r^{a_r}, & 0 \leq a_r \leq \varphi(p_r^{\lambda_r}) - 1, \\ \chi(n_{r+1}) = \varrho_{r+1}^{a}, & 0 \leq a \leq 1, \\ \chi(n_{r+2}) = \varrho_{r+2}^{b}, & 0 \leq b \leq \frac{1}{2}\varphi(2^{\lambda}) - 1.\end{array}\]

Now if $n$ is an arbitrary number relatively prime to $k$ with the system of indices
\[\alpha_1, \cdots, \alpha_r, \alpha, \beta,\]
then, since
\[\begin{aligned} n &\equiv G_1^{\alpha_1} \pmod{p_1^{\lambda_1}}, \\ \dots &\dots \\ n &\equiv G_r^{\alpha_r} \pmod{p_r^{\lambda_r}}, \\ n &\equiv (-1)^{\alpha} 5^{\beta} \pmod{2^{\lambda}},\end{aligned}\]
we obviously have
\[n \equiv n_1^{\alpha_1} \cdots n_r^{\alpha_r} n_{r+1}^{\alpha} n_{r+2}^{\beta} \pmod{k},\]
and hence
\[\begin{aligned} \chi(n) &= \chi(n_1^{\alpha_1}) \cdots \chi(n_r^{\alpha_r}) \chi(n_{r+1}^{\alpha}) \chi(n_{r+2}^{\beta}) \\ &= \varrho_1^{a_1 \alpha_1} \cdots \varrho_r^{a_r \alpha_r} \varrho_{r+1}^{a \alpha} \varrho_{r+2}^{b \beta};\end{aligned}\]
so $\chi(n)$ really is one of our old $h$ functions.

By the way, the numbers just denoted by
\[n_1, \cdots, n_r, n_{r+1}, n_{r+2}\]
do something else as well. The expression
\[n_1^{\alpha_1} \cdots n_{r+2}^{\beta}\]
represents all the residue classes relatively prime to $k$, and each only once, when $\alpha_1, \cdots, \beta$ independently run through their ranges. That all these classes can be represented at all by products of powers of certain ones among them would be trivial: we could simply take all $h$ classes as those certain ones. But the representation above is unique when each exponent is restricted to a particular interval.

\Sect{101}{\Pg{412}§~101.\SourceMark{101}}{Division of the characters into three classes.}{§ 101. Division of the characters into three classes.}

So for $k$ there is one completely determined system of $h$ characters. We now divide these $h$ arithmetical functions into three classes, all three of which are certainly present for every $k$ except 1, 2, 3, 4, 6, 8, 12, and 24, whereas for $k = 3$, $k = 4$, $k = 6$, $k = 8$, $k = 12$, and $k = 24$ the third is absent, and in the trivial cases $k = 1$, $k = 2$ only the first is present.

1. The first class consists of the “principal character” $\chi_1(n)$ alone, which is always 0 or 1.

2. The second class consists of the characters that are real for every $n$ (hence $= 0, \pm 1$) but are not always $= 0$ or $+ 1$. In other words, these are the real (that is, everywhere real) characters distinct from the principal character. For these characters, then, the roots of unity
\[\varrho_1^{a_1}, \cdots, \varrho_r^{a_r}, \varrho_{r+1}^{a}, \varrho_{r+2}^{b}\]
must be chosen so that they are real, that is, $= \pm 1$, and not all $+ 1$. In other words, we must have
\[\begin{aligned} a_1 &= 0 \text{ or } \frac{1}{2}\varphi(p_1^{\lambda_1}), \\ \dots &\dots \\ a_r &= 0 \text{ or } \frac{1}{2}\varphi(p_r^{\lambda_r}), \\ a &= 0 \text{ or } 1, \\ b &= 0 \text{ or } \frac{1}{4}\varphi(2^{\lambda}),\end{aligned}\]
but the value 0 must not be chosen every time.

3. The third class consists of the “complex” characters; by these I mean those that are not real throughout, that is, those that are non-real for at least one $n$ (and thus for at least one residue class). These complex characters can be paired by the following observation. If for a complex character we write
\[\chi_{\varkappa}(n) = u_{\varkappa}(n) + i v_{\varkappa}(n),\]
where $u_{\varkappa}(n)$ is the real part, then obviously for some other $\varkappa'$ we have
\[\chi_{\varkappa'}(n) = u_{\varkappa}(n) - i v_{\varkappa}(n),\]
that is, the character $\chi_{\varkappa'}(n)$ is the conjugate of $\chi_{\varkappa}(n)$ throughout. Indeed, suppose that for the $n$ with the system of indices $\alpha_1, \cdots, \beta$ we have
\[\begin{aligned} \chi_{\varkappa}(n) &= \chi_{(a_1, a_2, \cdots, a_r, a, b)}(n) \\ &= \varrho_1^{a_1 \alpha_1} \cdots \varrho_{r+2}^{b \beta};\end{aligned}\]
\Pg{413}then $\varkappa$ corresponds to the system $a_1, \cdots, b$. Now set
\[\begin{aligned} a_1' &= \left\{ \begin{array}{ll} \varphi(p_1^{\lambda_1}) - a_1 & \text{for } 1 \leq a_1 \leq \varphi(p_1^{\lambda_1}) - 1, \\ 0 & \text{for } a_1 = 0, \end{array} \right. \\ \dots &\dots \\ a' &= \left\{ \begin{array}{ll} 2 - a & \text{for } a = 1, \\ 0 & \text{for } a = 0, \end{array} \right. \\ b' &= \left\{ \begin{array}{ll} \frac{1}{2}\varphi(2^{\lambda}) - b & \text{for } 1 \leq b \leq \frac{1}{2}\varphi(2^{\lambda}) - 1, \\ 0 & \text{for } b = 0 \end{array} \right..\end{aligned}\]
Since the conjugate of a root of unity $\varrho$ is $\varrho^{-1}$ and here we have
\[\begin{array}{lll} \varrho_1^{a_1'} & = \varrho_1^{-a_1} & \text{for } 0 \leq a_1 \leq \varphi(p_1^{\lambda_1}) - 1, \\ \dots & \dots & \dots \\ \varrho_{r+2}^{b'} & = \varrho_{r+2}^{-b} & \text{for } 0 \leq b \leq \frac{1}{2}\varphi(2^{\lambda}) - 1,\end{array}\]
it follows that, for every $n$ relatively prime to $k$, the number
\[\chi_{(a_1', \cdots, b')}(n) = \varrho_1^{a_1' \alpha_1} \cdots \varrho_{r+2}^{b' \beta}\]
really is the conjugate of the number
\[\chi_{(a_1, \cdots, b)}(n) = \varrho_1^{a_1 \alpha_1} \cdots \varrho_{r+2}^{b \beta};\]
and for the other $n$, of course, both functions are 0, so they are certainly complex conjugates.

The two functions $\chi_{\varkappa}(n)$ and $\chi_{\varkappa'}(n)$ in such a pair are distinct, because by hypothesis $\chi_{\varkappa}(n)$ (as a character of the third kind) is non-real for at least one $n$, and so differs from its complex conjugate there.

That the function
\[u_{\varkappa}(n) - i v_{\varkappa}(n)\]
is a character along with
\[u_{\varkappa}(n) + i v_{\varkappa}(n)\]
also follows, by the way, from the fact that it satisfies Theorems \Go{\Here-th-1109}{1} and \Go{\Here-th-1113}{2} of \Go{\Here-s-100}{§~100}, is zero for $(n, k) > 1$, and is nonzero for $n = 1$.

In general, when $\chi(n)$ is a character, I write $\bar{\chi}(n)$ for the \Example{74}conjugate character. For \Example{22}characters of the first and second kinds, of course,
\[\bar{\chi}(n) = \chi(n).\]

That all three classes are present in the cases other than 1, 2, 3, 4, 6, 8, 12, and 24 (as announced at the start of this section) can be seen as follows: The third \Pg{414}class is present as soon as
\[\varphi(p^{\lambda}) = p^{\lambda - 1}(p - 1) > 2\]
for some prime power $p^{\lambda}$ dividing $k$, or
\[\frac{1}{2}\varphi(2^{\lambda}) = 2^{\lambda - 2} > 2\]
for the power $2^{\lambda}$ dividing $k$. If the third class is absent, then the only primes that may occur are 3, at most once, and 2, at most three times. The numbers $2^{\lambda}\, 3^{\lambda'}$, where $0 \leq \lambda \leq 3$ and $0 \leq \lambda' \leq 1$, give the exceptional cases above.

\setcounter{footnote}{0}\PaperStart{24}{23. The Dirichlet series Lϰ(s).}
\PartTitle{Chapter Twenty-Three.}{The Dirichlet series $L_{\varkappa}(s)$.}

\Sect{102}{§~102.\SourceMark{102}}{Definition and region of convergence.}{§ 102. Definition and region of convergence.}

I now consider, for real $s > 1$, the $h$ infinite series corresponding to the $h$ characters:
\FA{102-1}\[L_{\varkappa}(s) = \sum\limits_{n=1}^{\infty} \frac{\chi_{\varkappa}(n)}{n^s}. \tag{1}\]

Since
\[\left| \frac{\chi_{\varkappa}(n)}{n^s} \right| \leq \frac{1}{n^s},\]
each of these series converges for $s > 1$.

I divide the series \FR{102-1}{(1)} into series of the first, second, and third kinds, according to the characters from which they are formed.

The series of the first kind is
\[L_1(s) = \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{1}{n^s},\]
where the sign $\sum'$ indicates that only those $n$ relatively prime to $k$ are to be included. It is obviously divergent for $s = 1$, for already the subseries (corresponding to the $n \equiv 1 \pmod{k}$)
\[\frac{1}{1} + \frac{1}{k + 1} + \frac{1}{2k + 1} + \cdots\]
\Pg{415}has terms no smaller than the corresponding terms of the divergent series
\[\frac{1}{k} + \frac{1}{2k} + \frac{1}{3k} + \cdots,\]
which is formed by multiplying all the terms of the divergent harmonic series by $\frac{1}{k}$.

It follows easily from the divergence of
\[\sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{1}{n}\]
that, as $s$ approaches $1$ from the right, the function (of a real argument) $L_1(s)$ grows without bound. For given $g > 0$, there is an $x$ such that
\[\sideset{}{'}\sum\limits_{n=1}^{x} \frac{1}{n} > 2g.\]
Now since
\[\lim_{s=1} \sideset{}{'}\sum\limits_{n=1}^{x} \frac{1}{n^s} = \sideset{}{'}\sum\limits_{n=1}^{x} \frac{1}{n},\]
there is an $\varepsilon = \varepsilon(g)$ such that for all $s$ between $1$ (excl.) and $1 + \varepsilon$ (excl.) we have
\[\sideset{}{'}\sum\limits_{n=1}^{x} \frac{1}{n^s} > \sideset{}{'}\sum\limits_{n=1}^{x} \frac{1}{n} - g,\]
and hence
\[\sideset{}{'}\sum\limits_{n=1}^{x} \frac{1}{n^s} > g.\]
For those $s$ it follows a fortiori that
\[\begin{aligned} L_1(s) &= \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{1}{n^s} \\ &> \sideset{}{'}\sum\limits_{n=1}^{x} \frac{1}{n^s} \\ &> g,\end{aligned}\]
that is, $L_1(s)$ grows without bound as $s$ decreases to $1$.

For series of the second and third kinds we now have the following

\Pg{416}\textbf{Theorem:} {\itshape If $\varkappa = 2, \cdots, h$, the series
\[L_\varkappa(s) = \sum\limits_{n=1}^{\infty} \frac{\chi_\varkappa(n)}{n^s}\]
converges for all $s > 0$, is continuous and differentiable there, and may be differentiated term by term there; moreover, $L'_\varkappa(s)$ is continuous for $s > 0$.\par}

In the case of a series of the third kind, we are dealing here with a complex-valued function of the real variable $s$; that is, if we set
\[\begin{gathered} \chi_\varkappa(n) = u_\varkappa(n) + i v_\varkappa(n), \\ \sum\limits_{n=1}^{\infty} \frac{u_\varkappa(n)}{n^s} = U_\varkappa(s), \\ \sum\limits_{n=1}^{\infty} \frac{v_\varkappa(n)}{n^s} = V_\varkappa(s),\end{gathered}\]
the assertion
\FA{102-2}\[L'_\varkappa(s) = - \sum\limits_{n=1}^{\infty} \frac{\chi_\varkappa(n) \log n}{n^s} \tag{2}\]
splits into the two assertions
\FA{102-3}\[U'_\varkappa(s) = - \sum\limits_{n=1}^{\infty} \frac{u_\varkappa(n) \log n}{n^s} \tag{3}\]
and
\FA{102-4}\[V'_\varkappa(s) = - \sum\limits_{n=1}^{\infty} \frac{v_\varkappa(n) \log n}{n^s}, \tag{4}\]
and it is further asserted --- all for $s > 0$ --- that the two real-valued functions $U'_\varkappa(s)$ and $V'_\varkappa(s)$ are continuous. What we have here, then, are Dirichlet series with complex coefficients and a variable that for now is still real.

\textbf{Proof:} For $s = 0$ the series $L_\varkappa(s)$ is certainly divergent, since the general term $\chi_\varkappa(n)$ does not have limit $0$. But
\[\sum\limits_{n=1}^{x} \chi_\varkappa(n) = O(1),\]
since by Theorem \Go{\Here-th-1116}{3} of \Go{\Here-s-100}{§~100} the sum of any $k$ consecutive terms $\chi_\varkappa(n)$ vanishes. Hence
\[\sum\limits_{n=1}^{x} u_\varkappa(n) = O(1)\]
\Pg{417}and\footnote{For series of the second kind we simply have
\[\begin{gathered} v_\varkappa(n) = 0, \\ V_\varkappa(s) = 0.\end{gathered}\]
}
\[\sum\limits_{n=1}^{x} v_\varkappa(n) = O(1).\]
Thus by \Go{\Here-s-29}{§§~29}--\Go{\Here-s-30}{30} the series $U_\varkappa(s)$ and $V_\varkappa(s)$ converge for $s > 0$ and are continuous functions there; the series $L_\varkappa(s)$ is therefore convergent and continuous there too.

Furthermore, by the general properties of Dirichlet series in \Go{\Here-s-30}{§~30}, $U'_\varkappa(s)$ and $V'_\varkappa(s)$ exist for $s > 0$, are given by equations \FR{102-3}{(3)} and \FR{102-4}{(4)}, and are continuous. Hence \FR{102-2}{(2)} holds for $s > 0$, and $L'_\varkappa(s)$ is continuous there.

This proves the theorem; in particular, as $s$ decreases to $1$, it gives
\FA{102-5}\[\lim_{s=1} L_\varkappa(s) = \sum\limits_{n=1}^{\infty} \frac{\chi_\varkappa(n)}{n} \tag{5}\]
and
\FA{102-6}\[\lim_{s=1} L'_\varkappa(s) = - \sum\limits_{n=1}^{\infty} \frac{\chi_\varkappa(n) \log n}{n}. \tag{6}\]

\Sect{103}{§~103.\SourceMark{103}}{The fundamental identity.}{§ 103. The fundamental identity.}

As with $\zeta(s)$, the $L_\varkappa(s)$ $(\varkappa = 1, \cdots, h)$ can be represented by infinite products. I claim the following

\textbf{Theorem:} {\itshape For $s > 1$ we have
\[L_\varkappa(s) = \prod\limits_{p} \frac{1}{1 - \frac{\chi_\varkappa(p)}{p^s}}.\]
\par}

\textbf{Proof:} For complex $u$ with $|u| < 1$ we have
\[\frac{1}{1 - u} = 1 + u + u^2 + u^3 + \cdots,\]
so for $s > 1$, since
\[\left| \frac{\chi_\varkappa(p)}{p^s} \right| < \frac{1}{2},\]
we \Pg{418}have
\[\begin{aligned} \frac{1}{1 - \frac{\chi_\varkappa(p)}{p^s}} &= \sum\limits_{m=0}^{\infty} \frac{(\chi_\varkappa(p))^m}{p^{ms}}\Sic{19} \\ &= \sum\limits_{m=0}^{\infty} \frac{\chi_\varkappa(p^m)}{p^{ms}}, \\ \prod\limits_{p \leq x} \frac{1}{1 - \frac{\chi_\varkappa(p)}{p^s}} &= \prod\limits_{p \leq x} \sum\limits_{m=0}^{\infty} \frac{\chi_\varkappa(p^m)}{p^{ms}}.\end{aligned}\]
The product of finitely many absolutely convergent series may be rearranged in any order; since
\[\chi_\varkappa(n) \chi_\varkappa(n') = \chi_\varkappa(nn'),\]
we therefore have
\[\prod\limits_{p \leq x} \sum\limits_{m=0}^{\infty} \frac{\chi_\varkappa(p^m)}{p^{ms}} = \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\chi_\varkappa(n)}{n^s},\]
where $n$ runs through all numbers whose prime factors are all $\leq x$. Now
\[\sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\chi_\varkappa(n)}{n^s} = \sum\limits_{n=1}^{x} \frac{\chi_\varkappa(n)}{n^s} + \sideset{}{'}\sum\limits_{n=x+1}^{\infty} \frac{\chi_\varkappa(n)}{n^s},\]
hence
\[\begin{gathered} \prod\limits_{p \leq x} \frac{1}{1 - \frac{\chi_\varkappa(p)}{p^s}} - \sum\limits_{n=1}^{x} \frac{\chi_\varkappa(n)}{n^s} = \sideset{}{'}\sum\limits_{n=x+1}^{\infty} \frac{\chi_\varkappa(n)}{n^s}, \\ \left| \prod\limits_{p \leq x} \frac{1}{1 - \frac{\chi_\varkappa(p)}{p^s}} - \sum\limits_{n=1}^{x} \frac{\chi_\varkappa(n)}{n^s} \right| < \sum\limits_{n=x+1}^{\infty} \frac{1}{n^s}, \\ \lim_{x=\infty} \left( \prod\limits_{p \leq x} \frac{1}{1 - \frac{\chi_\varkappa(p)}{p^s}} - \sum\limits_{n=1}^{x} \frac{\chi_\varkappa(n)}{n^s} \right) = 0, \\ \prod\limits_{p} \frac{1}{1 - \frac{\chi_\varkappa(p)}{p^s}} = L_\varkappa(s).\end{gathered}\]

This theorem tells us, among other things, that for $s > 1$ we have
\[L_\varkappa(s) \neq 0.\]
This is trivial only for $\varkappa = 1$.

\Pg{419}I point out explicitly that for series of the second and third kinds too, the convergence of the product
\[\prod\limits_{p}\frac{1}{1-\frac{\chi_{\varkappa}(p)}{p^s}}\]
is asserted and proved here only for $s>1$. For $s=1$ it can still be proved\footnote{Cf. \Go{\Here-s-109}{§~109}.}; given the present state of knowledge, we cannot say for a single value of $k$ whether it converges for any $s<1$.

\textbf{Theorem:} For $s>1$ \emph{we have}
\[L_{\varkappa}(s)=e^{\sum\limits_{p,m}\frac{1}{m}\frac{\chi_{\varkappa}(p^m)}{p^{ms}}}.\]

\textbf{Proof:} The double series in the exponent is certainly absolutely convergent for $s>1$, since
\[\left|\frac{1}{m}\frac{\chi_{\varkappa}(p^m)}{p^{ms}}\right|\leq\frac{1}{m}\frac{1}{p^{ms}}.\]
The identity
\[\frac{1}{1-u}=e^{\sum\limits_{m=1}^{\infty}\frac{u^m}{m}},\]
valid for $|u|<1$ (where $u$ is complex), therefore gives
\[\begin{aligned} e^{\sum\limits_{p,m}\frac{1}{m}\frac{\chi_{\varkappa}(p^m)}{p^{ms}}}&=e^{\sum\limits_{p}\sum\limits_{m=1}^{\infty}\frac{1}{m}\frac{\chi_{\varkappa}(p^m)}{p^{ms}}}\\ &=\prod\limits_{p}e^{\sum\limits_{m=1}^{\infty}\frac{1}{m}\left(\frac{\chi_{\varkappa}(p)}{p^s}\right)^m}\\ &=\prod\limits_{p}\frac{1}{1-\frac{\chi_{\varkappa}(p)}{p^s}}\\ &=L_{\varkappa}(s).\end{aligned}\]

If we arrange the double series in the exponent as a Dirichlet series, we have
\[\sum\limits_{p,m}\frac{\chi_{\varkappa}(p^m)}{mp^{ms}}=\sum\limits_{n=1}^{\infty}\frac{H(n)}{n^s},\]
\Pg{420}where
\[\begin{aligned} H(1)&=0,\\ H(n)&=\frac{\chi_{\varkappa}(n)}{m}\quad\text{for } n=p^m,\ m\geq 1,\\ H(n)&=0\qquad\text{otherwise}.\end{aligned}\]
It follows from
\[L_{\varkappa}(s)=e^{\sum\limits_{n=1}^{\infty}\frac{H(n)}{n^s}}\]
that for $s>1$ we have
\FA{103-1}\[\begin{aligned} L'_{\varkappa}(s)&=-e^{\sum\limits_{n=1}^{\infty}\frac{H(n)}{n^s}}\sum\limits_{n=1}^{\infty}\frac{H(n)\log n}{n^s},\\ \frac{L'_{\varkappa}(s)}{L_{\varkappa}(s)}&=-\sum\limits_{n=1}^{\infty}\frac{H(n)\log n}{n^s}\\ &=-\sum\limits_{p,m}\frac{\chi_{\varkappa}(p^m)\log p}{p^{ms}},\end{aligned}\tag{1}\]
with the terms in any order.

Let $l$ now be an arbitrary positive number relatively prime to $k$; the aim of this whole chapter and the next is to show that the sequence $ky+l$ $(y=0,1,\cdots)$ contains infinitely many primes. We may assume without loss of generality that
\[1\leq l\leq k.\]

Choose $b$ so that
\[bl\equiv 1\pmod{k},\]
and multiply equation \FR{103-1}{(1)}, in which we assume $s>1$, by $\chi_{\varkappa}(b)$ for each $\varkappa$; then add these $h$ equations. This gives
\FA{103-2}\[\begin{aligned} \sum\limits_{\varkappa=1}^{h}\chi_{\varkappa}(b)\frac{L'_{\varkappa}(s)}{L_{\varkappa}(s)}&=-\sum\limits_{\varkappa=1}^{h}\chi_{\varkappa}(b)\sum\limits_{p,m}\frac{\chi_{\varkappa}(p^m)\log p}{p^{ms}}\\ &=-\sum\limits_{p,m}\frac{\log p}{p^{ms}}\sum\limits_{\varkappa=1}^{h}\chi_{\varkappa}(bp^m).\end{aligned}\tag{2}\]
Now by Theorem \Go{\Here-th-1121}{4} of \Go{\Here-s-100}{§~100},
\[\sum\limits_{\varkappa=1}^{h}\chi_{\varkappa}(n)\]
\Pg{421}is nonzero, and in that case $=h$, if and only if
\[n\equiv 1\pmod{k}.\]
So by \FR{103-2}{(2)}, for $s>1$ we have
\FA{103-3}\[\begin{aligned}{}&-\sum\limits_{\varkappa=1}^{h}\chi_{\varkappa}(b)\frac{L'_{\varkappa}(s)}{L_{\varkappa}(s)}=h\sideset{}{'}\sum\limits_{p,m}\frac{\log p}{p^{ms}}\\ &=h\sideset{}{'}\sum\limits_{p}\frac{\log p}{p^s}+h\sideset{}{'}\sum\limits_{p}\frac{\log p}{p^{2s}}+\cdots+h\sideset{}{'}\sum\limits_{p}\frac{\log p}{p^{ms}}+\cdots,\end{aligned}\tag{3}\]
where in the first sum $p$ runs through all primes, if there are any, for which $pb\equiv 1\pmod{k}$, that is, which are $\equiv l\pmod{k}$, $\cdots$, and in the $m$th sum through all primes, if there are any, for which $p^mb\equiv 1\pmod{k}$, that is, $p^m\equiv l\pmod{k}$. Whether there are any such primes is left open for now. That the first sum contains infinitely many terms is precisely the assertion for whose proof the fundamental formula \FR{103-3}{(3)} supplies the key. Since
\[\begin{aligned} \chi_{\varkappa}(b)\chi_{\varkappa}(l)&=\chi_{\varkappa}(1)\\ &=1,\end{aligned}\]
I write \FR{103-3}{(3)} more briefly as follows:
\FA{103-4}\[-\sum\limits_{\varkappa=1}^{h}\frac{1}{\chi_{\varkappa}(l)}\frac{L'_{\varkappa}(s)}{L_{\varkappa}(s)}=h\sum\limits_{p^m\equiv l}\frac{\log p}{p^{ms}};\tag{4}\]
this means just that $p$, $m$ run through all pairs of positive integers for which $p$ is prime and
\[p^m\equiv l\pmod{k}.\]

Before I can make effective use of this formula \FR{103-4}{(4)}, I have to go a long way around. The task is to assemble the material we need to see how the left-hand side of \FR{103-4}{(4)} behaves as $s$ decreases to 1.

In \Go{\Here-s-104}{§~104} I will prove that the first term on the left-hand side of \FR{103-4}{(4)}, namely
\[-\frac{1}{\chi_1(l)}\frac{L'_1(s)}{L_1(s)}=-\frac{L'_1(s)}{L_1(s)},\]
then grows without bound. In \Go{\Here-s-105}{§~105} I will show that the terms corresponding to characters of the third kind have a finite limit at $s=1$. By formulas \FR{102-5}{(5)} and \FR{102-6}{(6)} of \Go{\Here-s-102}{§~102}, it is enough for this to show that
\FA{103-5}\[\sum\limits_{n=1}^{\infty}\frac{\chi_{\varkappa}(n)}{n}\neq 0.\tag{5}\]
\Pg{422}In \Go{\Here-s-106}{§~106} I will prove the same for the series corresponding to characters of the second kind. This proof of \FR{103-5}{(5)} for real characters is the main difficulty in the whole proof of the theorem on arithmetic progressions. The results of \Go{\Here-s-104}{§§~104}--\Go{\Here-s-106}{106} establish that
\[\lim\limits_{s=1}\left(-\sum\limits_{\varkappa=1}^{h}\frac{1}{\chi_{\varkappa}(l)}\frac{L'_{\varkappa}(s)}{L_{\varkappa}(s)}\right)=+\infty,\]
so by \FR{103-4}{(4)}
\[\lim\limits_{s=1}\sum\limits_{p^m\equiv l}\frac{\log p}{p^{ms}}=+\infty.\]
Now
\[\sum\limits_{\substack{p^m\equiv l\\ m\geq 2}}\frac{\log p}{p^{ms}}\]
is a Dirichlet series that converges for $s>\frac{1}{2}$ and hence has a finite limit at $s=1$, so we have now established that
\[\lim\limits_{s=1}\sum\limits_{p\equiv l}\frac{\log p}{p^s}=+\infty;\]
but this proves that the series
\[\sum\limits_{p\equiv l}\frac{\log p}{p^s}\]
contains infinitely many terms, that is:

{\itshape There are infinitely many primes in the arithmetic progression $ky+l$.\par}

\setcounter{footnote}{0}\PaperStart{25}{24. Proof of the theorem that there are infinitely many primes in an arithmetic progression.}
\PartTitle{Chapter Twenty-Four.}{Proof of the theorem that there are infinitely many primes in an arithmetic progression.}

\Sect{104}{§~104.\SourceMark{104}}{Discussion of $\frac{L'_1(s)}{L_1(s)}$.}{§ 104. Discussion of L'1(s)/L1(s).}

By identity \FR{103-1}{(1)} of \Go{\Here-s-103}{§~103}, for $s>1$ we have
\[-\frac{L'_1(s)}{L_1(s)}=\sideset{}{'}\sum\limits_{p,m}\frac{\log p}{p^{ms}},\]
\Pg{423}where $p$ runs through all primes that do not divide $k$. So
\[\begin{aligned} -\frac{L'_1(s)}{L_1(s)} &= -\frac{\zeta'(s)}{\zeta(s)} - \sum\limits_{\substack{p,m \\ p|k}} \frac{\log p}{p^{ms}} \\ &= -\frac{\zeta'(s)}{\zeta(s)} - \sum\limits_{p|k} \frac{\log p}{p^s-1},\end{aligned}\]
which of course also follows from
\[\begin{aligned} L_1(s) &= \prod\limits_{p} \frac{1}{1-\frac{\chi_1(p)}{p^s}} \\ &= \sideset{}{'}\prod\limits_{p} \frac{1}{1-\frac{1}{p^s}} \\ &= \prod\limits_{p} \frac{1}{1-\frac{1}{p^s}} \prod\limits_{p|k} \left(1-\frac{1}{p^s}\right) \\ &= \zeta(s) \prod\limits_{p|k} \left(1-\frac{1}{p^s}\right).\end{aligned}\]
The finite sum
\[\sum\limits_{p|k} \frac{\log p}{p^s-1}\]
approaches its limit at $s=1$,
\[\sum\limits_{p|k} \frac{\log p}{p-1};\]
$-\frac{\zeta'(s)}{\zeta(s)}$ becomes infinite, as we already know from \Go{\Here-s-34}{§~34}; hence
\[\begin{aligned}{}&\lim_{s=1} \left(-\frac{L'_1(s)}{L_1(s)}\right) = +\infty, \\ &\lim_{s=1} \left(-\frac{1}{\chi_1(l)} \frac{L'_1(s)}{L_1(s)}\right) = +\infty.\end{aligned}\]

For what follows we need a sharper statement of the fact that $L_1(s)$ becomes infinite at $s=1$.

\textbf{Theorem:} {\itshape As $s$ decreases to 1,
\[\lim_{s=1} (s-1) L_1(s) = \frac{h}{k}.\]
\par}

Incidentally, to prove the theorem on arithmetic progressions it would suffice to establish that
\[\limsup_{s=1} (s-1) L_1(s)\]
is finite.

\Pg{424}\textbf{Proof:} We have
\[(s-1) L_1(s) = (s-1) \zeta(s) \cdot \prod\limits_{p|k} \left(1-\frac{1}{p^s}\right),\]
so
\[\begin{aligned} \lim_{s=1} (s-1) L_1(s) &= \lim_{s=1} (s-1) \zeta(s) \cdot \lim_{s=1} \prod\limits_{p|k} \left(1-\frac{1}{p^s}\right) \\ &= 1 \cdot \prod\limits_{p|k} \left(1-\frac{1}{p}\right) \\ &= \frac{\varphi(k)}{k} \\ &= \frac{h}{k}.\end{aligned}\]

\Sect{105}{§~105.\SourceMark{105}}{Non-vanishing of the complex series at $s=1$.}{§ 105. Non-vanishing of the complex series at s=1.}

\textbf{Theorem:} {\itshape For every series of the third kind we have
\[\begin{aligned} L_\varkappa(1) &= \sum\limits_{n=1}^{\infty} \frac{\chi_\varkappa(n)}{n} \\ &\neq 0.\end{aligned}\]
\par}

\textbf{Proof:} Let $L_\lambda(s)$ denote the series corresponding to the conjugate character. If we set
\[\begin{aligned} \chi_\varkappa(n) &= u(n) + iv(n), \\ \sum\limits_{n=1}^{\infty} \frac{u(n)}{n^s} &= U(s), \\ \sum\limits_{n=1}^{\infty} \frac{v(n)}{n^s} &= V(s),\end{aligned}\]
then
\[\begin{aligned} \chi_\lambda(n) &= u(n) - iv(n), \\ L_\varkappa(s) &= U(s) + iV(s), \\ L_\lambda(s) &= U(s) - iV(s).\end{aligned}\]

Since $U(s)$ and $V(s)$ are differentiable at 1, we see by combining the two equations
\[\lim_{s=1} \frac{\sum\limits_{n=1}^{\infty} \frac{u(n)}{n^s} - \sum\limits_{n=1}^{\infty} \frac{u(n)}{n}}{s-1} = U'(1)\]
\Pg{425}and
\[\lim_{s=1} \frac{\sum\limits_{n=1}^{\infty} \frac{v(n)}{n^s} - \sum\limits_{n=1}^{\infty} \frac{v(n)}{n}}{s-1} = V'(1)\]
that the limit
\[\lim_{s=1} \frac{L_\varkappa(s) - L_\varkappa(1)}{s-1} = L'_\varkappa(1)\]
exists, and likewise the limit
\[\lim_{s=1} \frac{L_\lambda(s) - L_\lambda(1)}{s-1} = L'_\lambda(1).\]

Suppose now that
\[L_\varkappa(1) = 0;\]
then we would have
\[\begin{aligned} U(1) &= 0, \\ V(1) &= 0, \\ L_\lambda(1) &= 0,\end{aligned}\]
and so the two limits
\[\lim_{s=1} \frac{L_\varkappa(s)}{s-1} = L'_\varkappa(1)\]
and
\[\lim_{s=1} \frac{L_\lambda(s)}{s-1} = L'_\lambda(1)\]
would exist.

The product
\[L_2(s) L_3(s) \cdots L_h(s),\]
each factor of which has a limit at $s=1$, would therefore contain at least two factors whose quotients by $s-1$ have limits. Thus
\[\lim_{s=1} \frac{L_2(s) \cdots L_h(s)}{(s-1)^2}\]
would exist. Since, moreover, by \Go{\Here-s-104}{§~104}
\[\lim_{s=1} (s-1) L_1(s)\]
exists, we would have
\[\begin{aligned} L_1(s) L_2(s) \cdots L_h(s) &= (s-1) \cdot (s-1) L_1(s) \cdot \frac{L_2(s) \cdots L_h(s)}{(s-1)^2} \\ \lim_{s=1} L_1(s) L_2(s) \cdots L_h(s) &= 0 \cdot \lim_{s=1} (s-1) L_1(s) \cdot \lim_{s=1} \frac{L_2(s) \cdots L_h(s)}{(s-1)^2} \\ &= 0.\end{aligned}\]
\Pg{426}But by the second theorem of \Go{\Here-s-103}{§~103} we have, for $s>1$ and $\varkappa = 1, \cdots, h$,
\[L_\varkappa(s) = e^{\sum\limits_{p,m} \frac{\chi_\varkappa(p^m)}{mp^{ms}}},\]
so for $s>1$ we have
\[\begin{aligned} L_1(s) \cdots L_h(s) &= \prod\limits_{\varkappa=1}^{h} L_\varkappa(s) \\ &= e^{\sum\limits_{p,m} \frac{1}{mp^{ms}} \sum\limits_{\varkappa=1}^{h} \chi_\varkappa(p^m)}.\end{aligned}\]
Hence, since the inner sum is nonzero, and in that case $=h$, if and only if
\[p^m \equiv 1 \pmod{k},\]
the product satisfies
\FA{105-1}\[\begin{aligned} L_1(s) \cdots L_h(s) &= e^{h \sum\limits_{p^m \equiv 1} \frac{1}{mp^{ms}}} \\ &> e^0 \\ &= 1\end{aligned} \tag{1}\]
and so cannot have limit zero at $s=1$.

This proves the theorem.

The identity \FR{105-1}{(1)} we proved along the way, which, incidentally, is entirely equivalent to the special case $l=1$ of identity \FR{103-4}{(4)} in \Go{\Here-s-103}{§~103}, shows, since each term in the exponent on the right increases as $s$ decreases, that in fact either
\[\lim_{s=1} L_1(s) \cdots L_h(s) = +\infty\]
or there is a finite, positive limit
\[\lim_{s=1} L_1(s) \cdots L_h(s).\]

\Sect{106}{§~106.\SourceMark{106}}{Non-vanishing of the real series at $s=1$.}{§ 106. Non-vanishing of the real series at s=1.}

For series of the second kind nothing at all follows from the fact just pointed out; for if
\[L_\varkappa(1) = 0\]
\Pg{427}for a series of the second kind, we have no other series that would vanish as a result, and the existence of
\[\lim\limits_{s=1} L_1(s)L_2(s) \cdots L_h(s) = \lim\limits_{s=1}(s-1)L_1(s)\frac{L_2(s)\cdots L_h(s)}{s-1}\]
leads to no contradiction; it means only that the second of the alternatives at the end of \Go{\Here-s-105}{§~105} would occur.

I will now give two ways of proving the following theorem, both taking the same course up to a certain point:

\textbf{Theorem:} {\itshape If $\chi(n)$ is a real character other than the principal character, then
\[\begin{aligned} L = {} & \sum\limits_{n=1}^{\infty}\frac{\chi(n)}{n} \\ \neq {} & 0.\end{aligned}\]
\par}

\textbf{Proofs:} We use only the fact that $\chi(n)$ is an arithmetical function satisfying the following 4 conditions:

1. If $n$ is relatively prime to $k$, then
\[\chi(n) = \pm 1.\]

2. If $n$ and $k$ have a common divisor greater than 1, then
\[\chi(n) = 0.\]

3. We have
\[\chi(nn') = \chi(n)\chi(n').\]

4. We have
\[\sum\limits_{n}\chi(n) = 0\]
when $n$ runs through a complete residue system modulo $k$.

Conditions 1 and 3 give
\[\begin{aligned} \chi(1) &= \chi(1)\chi(1), \\ \chi(1) &= 1.\end{aligned}\]

For brevity, let us now denote by $f(n)$ the arithmetical function that depends on $\chi(n)$ and is given by
\[\sum\limits_{d|n}\chi(d).\]
If $n$ and $n'$ are relatively prime, then obviously
\[f(nn') = f(n)f(n').\]
For all the divisors of $nn'$ are formed by multiplying a divisor $d$ of $n$ by a divisor $d'$ of $n'$, the two chosen independently, so \Pg{428}that
\[\begin{aligned} f(nn') &= \sum\limits_{\substack{d|n \\ d'|n'}}\chi(dd') \\ &= \sum\limits_{\substack{d|n \\ d'|n'}}\chi(d)\chi(d') \\ &= \sum\limits_{d|n}\chi(d)\sum\limits_{d'|n'}\chi(d') \\ &= f(n)f(n').\end{aligned}\]

Thus for
\[n = p_1^{\lambda_1} \cdots p_{\varrho}^{\lambda_{\varrho}},\]
where $p_1, \cdots, p_{\varrho}$ are the distinct primes dividing $n$ (counting the prime 2 as well when $n$ is even), we have
\FA{106-1}\[f(n) = f(p_1^{\lambda_1}) \cdots f(p_{\varrho}^{\lambda_{\varrho}}). \tag{1}\]

A factor $f(p^{\lambda})$ of this sort can easily be written out explicitly from the definition of $f(n)$. To begin with, by definition
\[f(p^{\lambda}) = \chi(1) + \chi(p) + \cdots + \chi(p^{\lambda}).\]

1) Now if $\chi(p) = 1$, then
\[\begin{aligned} f(p^{\lambda}) &= 1 + 1 + \cdots + 1 \\ &= \lambda + 1.\end{aligned}\]

2) If $\chi(p) = -1$, then
\[f(p^{\lambda}) = 1 - 1 + 1 - 1 + \cdots + (-1)^{\lambda},\]
so
\[\begin{aligned} f(p^{\lambda}) &= 1 \text{ for even } \lambda, \\ f(p^{\lambda}) &= 0 \text{ for odd } \lambda.\end{aligned}\]

3) If $\chi(p) = 0$, then
\[\begin{aligned} f(p^{\lambda}) &= 1 + 0 + \cdots + 0 \\ &= 1.\end{aligned}\]

Hence in all cases
\[f(p^{\lambda}) \geq 0,\]
and therefore by \FR{106-1}{(1)}, in all cases
\FA{106-2}\[f(n) \geq 0. \tag{2}\]
It follows at the same time that for all square $n$ we have
\FA{106-3}\[f(n) \geq 1; \tag{3}\]
for then every $\lambda$ is even, so that for no $p^{\lambda}$ can the second subcase of 2) occur, the only one in which $f(p^{\lambda})$ vanishes.

\Pg{429}On the other hand, it follows from property 4 of $\chi(n)$ that
\[\sum\limits_{n=1}^{x}\chi(n) = S(x)\]
satisfies, for every $x$, the inequality
\FA{106-4}\[|S(x)| \leq k.\footnotemark{} \tag{4}\postdisplaypenalty10000 \]\footnotetext{Of course, we even have
\[|S(x)| \leq \frac{h}{2} < \frac{k}{2}\cdot.\]
} Hence for integral $x \geq 1$ we have
\FA{106-5}\[\begin{aligned} \sum\limits_{n=x}^{\infty}\frac{\chi(n)}{n} &= \sum\limits_{n=x}^{\infty}\frac{S(n)-S(n-1)}{n} \\ &= \sum\limits_{n=x}^{\infty}S(n)\left(\frac{1}{n}-\frac{1}{n+1}\right) - \frac{S(x-1)}{x}, \\ \left|\sum\limits_{n=x}^{\infty}\frac{\chi(n)}{n}\right| &\leq k\sum\limits_{n=x}^{\infty}\left(\frac{1}{n}-\frac{1}{n+1}\right) + \frac{k}{x} \\ &= \frac{2k}{x}\cdot.\end{aligned} \tag{5}\]

From here I take two different paths, both of which lead to the goal.

I. From \FR{106-4}{(4)} it follows that for integral $x \geq 1$ we have
\FA{106-6}\[\begin{aligned} \sum\limits_{n=1}^{x}n\chi(n) &= \sum\limits_{n=1}^{x}n(S(n)-S(n-1)) \\ &= \sum\limits_{n=1}^{x-1}S(n)(n-(n+1)) + xS(x) \\ &= -\sum\limits_{n=1}^{x-1}S(n) + xS(x), \\ \left|\sum\limits_{n=1}^{x}n\chi(n)\right| &\leq \sum\limits_{n=1}^{x-1}k + kx \\ &< 2kx.\end{aligned} \tag{6}\]

From $f(n)$ we define a new arithmetical\footnote{There is no need to consider $g(n)$ for nonintegral $n$.} function $g(n)$ by the equation
\[\begin{aligned} g(n) &= \sum\limits_{\nu=1}^{n}2(n-\nu)f(\nu) \\ &= 2(n-1)f(1) + 2(n-2)f(2) + \cdots + 2(n-n)f(n).\end{aligned}\]
\Pg{430}By \FR{106-2}{(2)} and \FR{106-3}{(3)} we have
\[\begin{aligned} g(n) &\geq \sum\limits_{q=1}^{\sqrt{n}}2(n-q^2)\cdot 1 \\ &\geq \sum\limits_{q=1}^{\sqrt{\frac{n}{2}}}2\left(n-\frac{n}{2}\right) \\ &= n\left[\sqrt{\frac{n}{2}}\right],\end{aligned}\]
so from a certain point on
\FA{106-7}\[g(n) > \frac{1}{2}n\sqrt{n}. \tag{7}\]

On the other hand, for all $n \geq 1$ we have
\[\begin{aligned} g(n) &= \sum\limits_{\nu=1}^{n}2(n-\nu)\sum\limits_{d|\nu}\chi(d) \\ &= \sum\limits_{cd\leq n}2(n-cd)\chi(d),\end{aligned}\]
where $c$, $d$ run through all pairs of positive integers whose product is $\leq n$. I count these pairs as follows. First let $c$ run through the values $1, 2, \cdots, [n^{\frac{1}{3}}]$ and let $d$ run, for each $c$, through the values $1, 2, \cdots, \left[\frac{n}{c}\right]$; second let $d = 1, 2, \cdots, [n^{\frac{2}{3}}]$ and correspondingly $c = 1, 2, \cdots, \left[\frac{n}{d}\right]$; third, subtract the pairs --- so far counted twice --- for which both $c \leq [n^{\frac{1}{3}}]$ and $d \leq [n^{\frac{2}{3}}]$. This gives
\[g(n) = \sum\nolimits_1 + \sum\nolimits_2 - \sum\nolimits_3,\]
where
\[\begin{aligned} \sum\nolimits_1 &= \sum\limits_{c=1}^{n^{\frac{1}{3}}}\sum\limits_{d=1}^{\frac{n}{c}}2(n-cd)\chi(d), \\ \sum\nolimits_2 &= \sum\limits_{d=1}^{n^{\frac{2}{3}}}\sum\limits_{c=1}^{\frac{n}{d}}2(n-cd)\chi(d), \\ \sum\nolimits_3 &= \sum\limits_{c=1}^{n^{\frac{1}{3}}}\sum\limits_{d=1}^{n^{\frac{2}{3}}}2(n-cd)\chi(d).\end{aligned}\]

\Pg{431}Using \FR{106-4}{(4)} and \FR{106-6}{(6)}, we get
\[\begin{aligned} \sum\nolimits_1 &= \sum\limits_{c=1}^{n^{\frac{1}{3}}} \left( 2n \sum\limits_{d=1}^{\frac{n}{c}} \chi(d) - 2c \sum\limits_{d=1}^{\frac{n}{c}} d\chi(d) \right) \\ &< \sum\limits_{c=1}^{n^{\frac{1}{3}}} \left( 2nk + 2c \cdot 2k \left[ \frac{n}{c} \right] \right) \\ &\leq \sum\limits_{c=1}^{n^{\frac{1}{3}}} 6nk \\ &\leq 6kn^{\frac{4}{3}}.\end{aligned}\]

Further,
\[\begin{aligned} \sum\nolimits_2 &= \sum\limits_{d=1}^{n^{\frac{2}{3}}} \chi(d) \sum\limits_{c=1}^{\frac{n}{d}} (2n - 2cd) \\ &= \sum\limits_{d=1}^{n^{\frac{2}{3}}} \chi(d) \left( 2n \left[ \frac{n}{d} \right] - d \left[ \frac{n}{d} \right]^2 - d \left[ \frac{n}{d} \right] \right),\end{aligned}\]
so if we set
\[\left[ \frac{n}{d} \right] = \frac{n}{d} - \vartheta,\]
where
\[0 \leq \vartheta = \vartheta(n, d) < 1,\]
then
\[\begin{aligned} \sum\nolimits_2 &= \sum\limits_{d=1}^{n^{\frac{2}{3}}} \chi(d) \left\{ 2n \left( \frac{n}{d} - \vartheta \right) - d \left( \frac{n^2}{d^2} - \frac{2n\vartheta}{d} + \vartheta^2 \right) - d \left( \frac{n}{d} - \vartheta \right) \right\} \\ &= \sum\limits_{d=1}^{n^{\frac{2}{3}}} \chi(d) \left( \frac{n^2}{d} - n + d(\vartheta - \vartheta^2) \right) \\ &= n^2 \sum\limits_{d=1}^{n^{\frac{2}{3}}} \frac{\chi(d)}{d} - n \sum\limits_{d=1}^{n^{\frac{2}{3}}} \chi(d) + \sum\limits_{d=1}^{n^{\frac{2}{3}}} \chi(d) d(\vartheta - \vartheta^2) \\ &< Ln^2 - n^2 \sum\limits_{d=n^{\frac{2}{3}}+1}^{\infty} \frac{\chi(d)}{d} + kn + \sum\limits_{d=1}^{n^{\frac{2}{3}}} d,\end{aligned}\]
\Pg{432}and hence by \FR{106-5}{(5)}
\[\begin{aligned} \sum\nolimits_2 &< Ln^2 + n^2 \frac{2k}{[n^{\frac{2}{3}}] + 1} + kn + \frac{1}{2}([n^{\frac{2}{3}}]^2 + [n^{\frac{2}{3}}]) \\ &< Ln^2 + n^2 \frac{2k}{n^{\frac{2}{3}}} + kn^{\frac{4}{3}} + \frac{k}{2}(n^{\frac{4}{3}} + n^{\frac{4}{3}}) \\ &= Ln^2 + 4kn^{\frac{4}{3}}.\end{aligned}\]

Finally, by \FR{106-4}{(4)} and \FR{106-6}{(6)},
\[\begin{aligned} \sum\nolimits_3 &= 2n \sum\limits_{c=1}^{n^{\frac{1}{3}}} 1 \sum\limits_{d=1}^{n^{\frac{2}{3}}} \chi(d) - 2 \sum\limits_{c=1}^{n^{\frac{1}{3}}} c \sum\limits_{d=1}^{n^{\frac{2}{3}}} d\chi(d) \\ &> 2n[n^{\frac{1}{3}}](-k) - 2 \cdot \frac{1}{2}([n^{\frac{1}{3}}]^2 + [n^{\frac{1}{3}}])2k[n^{\frac{2}{3}}] \\ &\geq -2kn \cdot n^{\frac{1}{3}} - (n^{\frac{2}{3}} + n^{\frac{2}{3}})2kn^{\frac{2}{3}} \\ &= -6kn^{\frac{4}{3}}.\end{aligned}\]

So for all $n \geq 1$ we have
\[\begin{aligned} g(n) &= \sum\nolimits_1 + \sum\nolimits_2 - \sum\nolimits_3 \\ &< 6kn^{\frac{4}{3}} + Ln^2 + 4kn^{\frac{4}{3}} + 6kn^{\frac{4}{3}} \\ &= Ln^2 + 16kn^{\frac{4}{3}};\end{aligned}\]
together with \FR{106-7}{(7)}, this gives for all sufficiently large $n$
\[\begin{gathered} \frac{1}{2}n\sqrt{n} < Ln^2 + 16kn^{\frac{4}{3}}, \\ \frac{1}{2}n^{\frac{1}{6}} < Ln^{\frac{2}{3}} + 16k.\end{gathered}\]
But this is impossible if
\[L = 0,\]
since for all $n \geq 32^6k^6$ we have
\[\frac{1}{2}n^{\frac{1}{6}} \geq 16k.\]
Therefore
\[L \neq 0,\]
which was to be proved.

Incidentally, the argument at the same time gives even
\[L > 0;\]
but this is nothing new now, for when $s > 1$ we have
\[\begin{aligned} L(s) &= \prod\limits_{p} \frac{1}{1 - \frac{\chi(p)}{p^s}} \\ &> 0,\end{aligned}\]
\Pg{433}so from the outset, by continuity, the only possible cases were
\[L = 0\]
and
\[L > 0.\]

II. The second proof proceeds from \FR{106-5}{(5)} as follows. Let $x$ vary continuously. By \FR{106-4}{(4)},
\[\sum\limits_{n=1}^{x} \chi(n) = O(1),\]
and by \FR{106-5}{(5)},
\[\sum\limits_{n=x}^{\infty} \frac{\chi(n)}{n} = O\left( \frac{1}{x} \right);\]
moreover, since
\[\sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s}\]
converges for $s > 0$, we have
\[\sum\limits_{n=1}^{x} \frac{\chi(n)}{\sqrt{n}} = O(1)\]
and
\[\begin{aligned} \sum\limits_{n=x}^{\infty} \frac{\chi(n)}{\sqrt{n}} &= \sum\limits_{n=x}^{\infty} \frac{S(n) - S(n-1)}{\sqrt{n}} \\ &= \sum\limits_{n=x}^{\infty} S(n) \left( \frac{1}{\sqrt{n}} - \frac{1}{\sqrt{n+1}} \right) - \frac{S(x-1)}{\sqrt{[x]}} \\ &= O \sum\limits_{n=x}^{\infty} \left( \frac{1}{\sqrt{n}} - \frac{1}{\sqrt{n+1}} \right) + O\left( \frac{1}{\sqrt{x}} \right) \\ &= O\left( \frac{1}{\sqrt{x}} \right).\end{aligned}\]
Further, by the general argument in \Go{\Here-s-27}{§~27},
\[\sum\limits_{n=1}^{x} \frac{1}{\sqrt{n}} = 2\sqrt{x} + B + O\left( \frac{1}{\sqrt{x}} \right),\]
where $B$ is a constant\footnote{This also follows immediately from
\[\begin{aligned} \sqrt{n} - \sqrt{n-1} &= \sqrt{n} \left( 1 - \left( 1 - \frac{1}{n} \right)^{\frac{1}{2}} \right) \\ &= \frac{1}{2\sqrt{n}} + O\left( \frac{1}{n^{\frac{3}{2}}} \right).\end{aligned}\]
}.

\Pg{434}I now consider (in place of the $g(n)$ of the preceding proof) the function
\[G(x) = \sum\limits_{n=1}^{x} \frac{f(n)}{\sqrt{n}}.\]

On the one hand, by \FR{106-2}{(2)} and \FR{106-3}{(3)},
\[\begin{aligned} G(x) &\geq \sum\limits_{q=1}^{\sqrt{x}} \frac{1}{\sqrt{q^2}} \\ &= \sum\limits_{q=1}^{\sqrt{x}} \frac{1}{q},\end{aligned}\]
so
\[\lim\limits_{x=\infty} G(x) = +\infty.\]

On the other hand,
\[\begin{aligned} G(x) &= \sum\limits_{n=1}^{x} \frac{1}{\sqrt{n}} \sum\limits_{d|n} \chi(d) \\ &= \sum\limits_{cd \leq x} \frac{\chi(d)}{\sqrt{cd}} \\ &= \sum\limits_{c=1}^{\sqrt{x}} \frac{1}{\sqrt{c}} \sum\limits_{d=1}^{\frac{x}{c}} \frac{\chi(d)}{\sqrt{d}} + \sum\limits_{d=1}^{\sqrt{x}} \frac{\chi(d)}{\sqrt{d}} \sum\limits_{c=1}^{\frac{x}{d}} \frac{1}{\sqrt{c}} - \sum\limits_{c=1}^{\sqrt{x}} \frac{1}{\sqrt{c}} \sum\limits_{d=1}^{\sqrt{x}} \frac{\chi(d)}{\sqrt{d}} \\ &= \sum\limits_{c=1}^{\sqrt{x}} \frac{1}{\sqrt{c}} \sum\limits_{d=\sqrt{x}+1}^{\frac{x}{c}} \frac{\chi(d)}{\sqrt{d}} + \sum\limits_{d=1}^{\sqrt{x}} \frac{\chi(d)}{\sqrt{d}} \sum\limits_{c=1}^{\frac{x}{d}} \frac{1}{\sqrt{c}} \\ &= O \sum\limits_{c=1}^{\sqrt{x}} \frac{1}{\sqrt{c}} \frac{1}{\sqrt[4]{x}} + \sum\limits_{d=1}^{\sqrt{x}} \frac{\chi(d)}{\sqrt{d}} \left( 2\sqrt{\frac{x}{d}} + B \right) + O \sum\limits_{d=1}^{\sqrt{x}} \frac{1}{\sqrt{d}} \sqrt{\frac{d}{x}} \\ &= O\left( \frac{1}{\sqrt[4]{x}} \sqrt[4]{x} \right) + 2\sqrt{x} \sum\limits_{d=1}^{\sqrt{x}} \frac{\chi(d)}{d} + B \cdot O(1) + O\left( \frac{1}{\sqrt{x}} \sqrt{x} \right) \\ &= 2\sqrt{x} \left( L + O\left( \frac{1}{\sqrt{x}} \right) \right) + O(1) \\ &= 2L\sqrt{x} + O(1).\end{aligned}\]

Hence
\[\lim\limits_{x=\infty} (2L\sqrt{x} + O(1)) = \infty,\]
\Pg{435}which would be incompatible with
\[L = 0.\]

This proves the theorem on arithmetic progressions, as already explained at the end of \Go{\Here-s-103}{§~103}, and a little more too, namely
\[\lim_{s=1} \sum\limits_{p \equiv l} \frac{\log p}{p^s} = + \infty,\]
and thus the divergence of
\[\sum\limits_{p \equiv l} \frac{\log p}{p}.\]
This is a little more, for there could be infinitely many primes in the progression and
\[\sum\limits_{p \equiv l} \frac{\log p}{p}\]
could still converge.

\setcounter{footnote}{0}\PaperStart{26}{25. Additions and consequences.}
\PartTitle{Chapter Twenty-Five.}{Additions and consequences.}

\Sect{107}{§~107.\SourceMark{107}}{Representation of $L_{\varkappa}(1)$ in closed form.}{§ 107. Representation of Lϰ(1) in closed form.}

It is not uninteresting to establish that, for every character of the second or third kind, the number
\[L_{\varkappa}(1) = \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n}\]
can be represented in closed form, that is, as a finite combination of classical constants and elementary functions; though not even its non-vanishing can be seen from this expression.

By Abel's continuity theorem for power series\footnote{“If $\sum\limits_{n=0}^{\infty} a_n$ converges, then as $x$ increases to 1 we have
\[\lim_{x=1} \sum\limits_{n=0}^{\infty} a_n x^n = \sum\limits_{n=0}^{\infty} a_n.\text{“}.\]
”}, as $x$ \Pg{436}increases to 1 we have
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n} &= \lim_{x=1} \sum\limits_{n=1}^{\infty} \frac{\chi(n) x^n}{n} \\ &= \lim_{x=1} \int\limits_0^x \sum\limits_{n=1}^{\infty} \chi(n) u^{n-1} du \\ &= \int\limits_0^1 \sum\limits_{n=1}^{\infty} \chi(n) u^{n-1} du \\ &= \int\limits_0^1 \sum\limits_{l=1}^{k} \chi(l) \sum\limits_{m=0}^{\infty} u^{l+mk-1} du \\ &= \int\limits_0^1 \sum\limits_{l=1}^{k} \chi(l) \frac{u^{l-1}}{1 - u^k} du \\ &= \int\limits_0^1 \frac{\sum\limits_{l=1}^{k} \chi(l) u^{l-1}}{1 - u^k} du;\end{aligned}\]
this integral of a rational function with roots of unity as coefficients naturally gives an expression of the kind asserted; writing it out is of no interest to us.

\Sect{108}{§~108.\SourceMark{108}}{Elementary proof of the theorem on arithmetic progressions for $l = 1$ and $l = k - 1$.}{§ 108. Elementary proof of the theorem on arithmetic progressions for l = 1 and l = k - 1.}

For $l = 1$ and $l = k - 1$, that is, for any $k$ and the progressions
\[ky + 1\]
and
\[ky' + (k - 1) = ky - 1,\]
we can prove that there are infinitely many primes without Dirichlet's method of infinite series.

Before dealing with the case $l = 1$, we need a few very simple preliminary observations about the roots of the equation
\[x^k = 1.\]
In this work on analysis we may go ahead and use the roots
\[x = e^{\frac{2 \lambda \pi i}{k}} \qquad (\lambda = 0, 1, \cdots, k - 1);\]
\Pg{437}elsewhere it would be of interest to separate the transcendental from the algebraic. Each of these roots is such that among its powers
\[x, x^2, x^3, \cdots\]
the first to have the value 1 is the $n$th, where $1 \leq n \leq k$; this $n$ is the least positive number for which
\[k \mid n \lambda,\]
that is,
\[\frac{k}{(k, \lambda)} \Big| n \frac{\lambda}{(k, \lambda)},\]
hence
\[\frac{k}{(k, \lambda)} \Big| n;\]
so
\[n = \frac{k}{(k, \lambda)},\]
and in any event
\[n \mid k.\]
Conversely, of course, for $n \mid k$ every $n$th root of unity is also a $k$th root of unity. When $\lambda = 1$ (and more generally when $(k, \lambda) = 1$), we have $n = k$; that is, at least one root of
\[x^k = 1\]
belongs to the exponent $k$. If $\xi_1, \cdots, \xi_{\nu}$ are the roots belonging to the exponent $n$ and we set
\[(x - \xi_1) \cdots (x - \xi_{\nu}) = F_n(x),\]
then obviously
\[x^k - 1 = \prod\limits_{n \mid k} F_n(x),\]
so
\[x^k - 1 = F_k(x) G_k(x),\]
where we have set
\[G_k(x) = \prod\limits_{\substack{n \mid k \\ n < k}} F_n(x).\]
The polynomial $F_k(x)$, which is of degree one or higher\footnote{Of course, its degree is $\varphi(k)$.}, has rational integer coefficients, for example because $G_k(x)$ is the least common multiple with leading coefficient 1 of all the functions
\[x^n - 1\]
for $n \mid k$, $n < k$.

\Pg{438}When $x$ is an integer and is neither $+1$ nor $-1$,
\[F_k(x) G_k(x) \neq 0\]
shows that $F_k(x)$ and $G_k(x)$ are nonzero integers.

\AtKey{\Here-th-1224}\textbf{Lemma 1:} {\itshape If $n \mid k$, $n < k$ (that is, if $n$ is a proper divisor of $k$), and $x$ is an integer other than $\pm 1$, then every common divisor of the two numbers $\frac{x^k - 1}{x^n - 1}$ and $x^n - 1$ divides $k$.\par}

\textbf{Proof:} If we set
\[\begin{aligned} \frac{k}{n} &= d, \\ x^n - 1 &= y,\end{aligned}\]
then
\[\begin{aligned} \frac{x^k - 1}{x^n - 1} &= \frac{(y + 1)^d - 1}{y} \\ &= y^{d-1} + \binom{d}{1} y^{d-2} + \cdots + \binom{d}{2} y + d \\ &\equiv d \pmod{y = x^n - 1},\end{aligned}\]
so
\[\begin{aligned} \left(\frac{x^k - 1}{x^n - 1}, x^n - 1\right) \Big| d, \\ \left(\frac{x^k - 1}{x^n - 1}, x^n - 1\right) \Big| k.\end{aligned}\]

\AtKey{\Here-th-1226}\textbf{Lemma 2:} {\itshape If $x$ is an integer different from both $+1$ and $-1$, then every common prime factor of $F_k(x)$ and $G_k(x)$ divides $k$.\par}

\textbf{Proof:} From
\[p \mid G_k(x) = \prod\limits_{\substack{n \mid k \\ n < k}} F_n(x)\]
it follows that for at least one proper divisor $n$ of $k$,
\[p \mid F_n(x),\]
and hence
\[p \mid x^n - 1.\]
On the other hand,
\[p \mid F_k(x)\]
implies, since
\[F_k(x) \Big| \frac{x^k - 1}{x^n - 1},\]
that
\[p \Big| \frac{x^k - 1}{x^n - 1};\]
\Pg{439}so by Lemma \Go{\Here-th-1224}{1},
\[p \mid k,\]
and this proves Lemma \Go{\Here-th-1226}{2}.

We now have the following

\textbf{Proof of the theorem on arithmetic progressions for} $l = 1$: Let
\[k > 1\]
be given. Lemma \Go{\Here-th-1226}{2} shows that for every positive $x$ divisible by $k$,
\[(F_k(x),\ G_k(x)) = 1;\]
for since
\[\begin{aligned} F_k(x)\,G_k(x) &= x^k - 1 \\ &\equiv -1 \pmod{k},\end{aligned}\]
certainly neither $F_k(x)$ nor $G_k(x)$ has a prime factor dividing $k$. Now choose $x$ to be a multiple of $k$ such that we also have
\[F_k(x) \neq 1\]
and
\[F_k(x) \neq -1;\]
this is possible since each of the two equations
\[F_k(x) = 1\]
and
\[F_k(x) = -1\]
has only finitely many roots altogether. Then $F_k(x)$ has at least one prime factor $p$; this prime does not divide $G_k(x)$. That is, for every proper divisor $n$ of $k$,
\[x^n - 1 \not\equiv 0 \pmod{p}.\]
Thus $x$ belongs to the exponent $k$ modulo $p$. By Fermat's theorem, therefore,
\[\begin{gathered} k \mid p - 1, \\ p \equiv 1 \pmod{k}.\end{gathered}\]

Thus the progression $ky + 1$ contains at least one prime $p$ for every given $k$. If we apply this to the progression
\[k'y' + 1 = pky' + 1 \qquad (k' = pk),\]
it contains a prime $p'$, which is eo ipso distinct from $p$ and is also $\equiv 1 \pmod{k}$. Now
\[k''y'' + 1 = pp'ky'' + 1 \qquad (k'' = p'k')\]
\Pg{440}gives a new prime $\equiv 1 \pmod{k}$, and so on. Hence there are infinitely many primes
\[ky + 1.\]

Let us also give several lemmas before the elementary proof of the theorem on arithmetic progressions for $l = k - 1$.

\AtKey{\Here-th-1232}\textbf{Lemma 3:} {\itshape Let
\[\Phi(x) = c_0 x^n + \cdots + c_n\]
be a polynomial with integral coefficients. Suppose that the equation
\[\Phi(x) = 0\]
has at least one real root of odd multiplicity. Then the form $\Phi$ has infinitely many \Example{108}prime divisors
\[4y - 1,\]
that is, for infinitely many primes
\[p \equiv -1 \pmod{4}\]
the congruence
\[\Phi(x) \equiv 0 \pmod{p}\]
has an integral solution.\par}

\textbf{Proof:} Without loss of generality we may assume
\[c_0 > 0.\]
By hypothesis, $\Phi(x)$ can take negative values for real $x$, and so also for rational $x$. There is therefore a pair of integers $r$, $R$, with
\[R > 0,\]
such that
\[\Phi\left(\frac{r}{R}\right) < 0,\]
hence
\[\begin{aligned} R^n\,\Phi\left(\frac{r}{R}\right) &= c_0 r^n + c_1 R r^{n-1} + \cdots + c_n R^n \\ &< 0.\end{aligned}\]
Thus the polynomial in $x$ with integral coefficients
\[\Psi(x) = c_0 x^n + c_1 R x^{n-1} + \cdots + c_n R^n\]
is negative at $x = r$:
\[\Psi(r) < 0.\]
\Pg{441}We introduce one more function of $x$,
\[\begin{aligned} H(x) &= \frac{\Psi(-\Psi(r)x + r)}{-\Psi(r)} \\ &= H_0 x^n + H_1 x^{n-1} + \cdots + H_n,\end{aligned}\]
whose coefficients are rational integers and satisfy the conditions
\[\begin{aligned} H_0 &= c_0(-\Psi(r))^{n-1} \\ &> 0, \\ H_n &= -1.\end{aligned}\]

Every prime divisor of the form $H$ is also a prime divisor of the form $\Psi$ (of course, not necessarily for the same $x$). For
\[p \mid H(x)\]
gives
\[p \mid -H(x)\,\Psi(r) = \Psi(-\Psi(r)x + r).\]

On the other hand, it follows from
\[\begin{aligned} \Psi(xR) &= c_0(xR)^n + c_1 R(xR)^{n-1} + \cdots + c_n R^n \\ &= R^n(c_0 x^n + c_1 x^{n-1} + \cdots + c_n) \\ &= R^n\,\Phi(x)\end{aligned}\]
that every prime divisor of the form $\Psi$ that does not divide $R$ is also a prime divisor of the form $\Phi$. For if
\[\begin{gathered} \Psi(x_1) \equiv 0 \pmod{p}, \\ (p, R) = 1,\end{gathered}\]
then, since $x_2$ can be chosen so that
\[x_2 R \equiv x_1 \pmod{p},\]
we have
\[\begin{aligned} \Psi(x_2 R) &\equiv 0 \pmod{p}, \\ R^n\,\Phi(x_2) &\equiv 0 \pmod{p}, \\ \Phi(x_2) &\equiv 0 \pmod{p}.\end{aligned}\]

Therefore all prime divisors of the form $H$ that do not divide $R$ are prime divisors of the form $\Phi$.

Now for every integral $T > 0$ we have
\[\begin{aligned} H(4T) &\equiv H_n \pmod{4T} \\ &\equiv -1 \pmod{4T},\end{aligned}\]
so $H(4T)$ is divisible by a prime $4y - 1$, since every number $4m - 1$ contains at least one such prime. The form $H$ therefore has infinitely many prime divisors $4y - 1$; for if we already know of
\[p_1, \cdots, p_\varrho,\]
\Pg{442}take $T$ divisible by these $\varrho$ primes; then $H(4T)$ certainly contains a new prime factor $4y - 1$.

Now since, by what we have just shown, all but finitely many prime divisors of the form $H$ are also prime divisors of the form $\Phi$, there are infinitely many prime divisors $4y - 1$ of the form $\Phi$, and this proves Lemma \Go{\Here-th-1232}{3}.

For each positive integer $m$, let two polynomials $U_m(x)$ and $V_m(x)$ with integral coefficients be defined by the equation
\[(x + i)^m = U_m(x) + i\,V_m(x),\]
so that
\[\begin{aligned} U_m(x) &= \frac{(x + i)^m + (x - i)^m}{2}, \\ V_m(x) &= \frac{(x + i)^m - (x - i)^m}{2i}.\end{aligned}\]
Then the following theorems hold.

\AtKey{\Here-th-1240}\textbf{Lemma 4:} {\itshape If $m \mid q$, then every prime divisor of the form $V_m$ is a prime divisor of the form $V_q$, and for the same $x$.\par}

\textbf{Proof:} If we set
\[\frac{q}{m} = d,\]
then
\[\begin{aligned} U_q(x) + i\,V_q(x) &= (x + i)^q \\ &= ((x + i)^m)^d \\ &= (U_m(x) + i\,V_m(x))^d,\end{aligned}\]
so
\[V_q(x) = V_m(x)\left(\binom{d}{1}(U_m(x))^{d-1} - \binom{d}{3}(U_m(x))^{d-3}(V_m(x))^2 + \cdots\right);\]
hence the function $V_q(x)$ is divisible by the function $V_m(x)$, and for every $x$ the number $V_q(x)$ is a multiple of the number $V_m(x)$.

\AtKey{\Here-th-1242}\textbf{Lemma 5:} {\itshape A prime
\[p \equiv -1 \pmod{4}\]
cannot divide both $U_m(x)$ and $V_m(x)$ for the same $x$.\par}

\textbf{Proof:} From
\[\begin{aligned}{}&p \mid U_m(x), \\ &p \mid V_m(x)\end{aligned}\]
it would follow that
\[\begin{aligned}{}&p \mid (U_m(x))^2 + (V_m(x))^2, \\ &p \mid (x^2 + 1)^m, \\ &p \mid x^2 + 1,\end{aligned}\]
\Pg{443}which is incompatible with
\[p \equiv -1 \pmod{4}.\]

\AtKey{\Here-th-1244}\textbf{Lemma 6:} {\itshape If a prime
\[p \equiv -1 \pmod{4}\]
divides both $V_n(x)$ and $\frac{V_k(x)}{V_n(x)}$ for the same $x$, where $n$ is a proper divisor of $k$, then
\[p \mid k.\]
\par}

\textbf{Proof:} If we set
\[\frac{k}{n} = d,\]
we have by what precedes
\[\frac{V_k(x)}{V_n(x)} = d(U_n(x))^{d-1} - \binom{d}{3}(U_n(x))^{d-3}(V_n(x))^2 + \cdots.\]
From the hypotheses
\[p \mid V_n(x)\]
and
\[p \left| \frac{V_k(x)}{V_n(x)} \right.\]
it follows that
\[p \mid d(U_n(x))^{d-1}.\]
By Lemma \Go{\Here-th-1242}{5}, the assumption gives
\[\begin{gathered} p \equiv -1 \pmod{4} \\ U_n(x) \not\equiv 0 \pmod{p},\end{gathered}\]
and hence
\[\begin{gathered} p \mid d, \\ p \mid k.\end{gathered}\]

\AtKey{\Here-th-1246}\textbf{Lemma 7:} {\itshape Let $p$ be a prime with
\[p \equiv -1 \pmod{4}.\]
Then for every $x$ we have
\[V_{p+1}(x) \equiv 0 \pmod{p}.\]
\par}

\textbf{Proof:} We have
\[\begin{aligned} V_{p+1}(x) &= \frac{(x+i)^{p+1} - (x-i)^{p+1}}{2i} \\ &= \binom{p+1}{1}x^p - \binom{p+1}{3}x^{p-2} + \cdots - \binom{p+1}{p}x,\end{aligned}\]
\Pg{444}so, since all the intervening binomial coefficients are divisible by $p$,
\[\begin{aligned} V_{p+1}(x) &\equiv \binom{p+1}{1}x^p - \binom{p+1}{p}x & &\pmod{p} \\ &\equiv (p+1)x^p - (p+1)x & &\pmod{p} \\ &\equiv x^p - x & &\pmod{p} \\ &\equiv 0 & &\pmod{p}.\end{aligned}\]

\AtKey{\Here-th-1248}\textbf{Lemma 8:} {\itshape Suppose the prime
\[p \equiv -1 \pmod{4}\]
is such that for a particular $x$ it divides $V_k(x)$ but does not divide any $V_n(x)$ with $n$ a proper divisor of $k$. Then
\[p \equiv -1 \pmod{k}.\]
\par}

\textbf{Proof:} Set
\[(p+1, k) = n.\]
Then
\[n \mid k.\]
Two positive integers $u$ and $v$ can be chosen so that
\[u(p+1) - vk = n,\]
that is,
\[n + vk = u(p+1).\]
Now
\[\begin{aligned} (U_n(x) + iV_n(x))(U_{vk}(x) + iV_{vk}(x)) &= (x+i)^n(x+i)^{vk} \\ &= (x+i)^{n+vk} \\ &= (x+i)^{u(p+1)} \\ &= U_{u(p+1)}(x) + iV_{u(p+1)}(x),\end{aligned}\]
so
\FA{108-1}\[U_n(x)V_{vk}(x) + V_n(x)U_{vk}(x) = V_{u(p+1)}(x). \tag{1}\]
By Lemma \Go{\Here-th-1246}{7},
\[p \mid V_{p+1}(x),\]
and consequently by Lemma \Go{\Here-th-1240}{4},
\[p \mid V_{u(p+1)}(x).\]
Given the hypothesis
\[p \mid V_k(x),\]
Lemma \Go{\Here-th-1240}{4} gives
\[p \mid V_{vk}(x),\]
and Lemma \Go{\Here-th-1242}{5} gives
\[U_{vk}(x) \not\equiv 0 \pmod{p}.\]
\Pg{445}So \FR{108-1}{(1)} implies
\[\begin{gathered} p \mid V_n(x)U_{vk}(x), \\ p \mid V_n(x).\end{gathered}\]
Since by hypothesis this holds for no proper divisor $n$ of $k$, we have
\[\begin{gathered} n = k, \\ (p+1, k) = k, \\ k \mid p+1, \\ p \equiv -1 \pmod{k},\end{gathered}\]
as asserted.

This gives the following

\textbf{Proof of the theorem on arithmetic progressions for} $l = k - 1$: Let $W_k(x)$ denote the least common multiple of the functions $V_n(x)$ for all proper divisors $n$ of $k$; to make it unique, take the one with relatively prime integral coefficients and positive leading coefficient. Consider the polynomial
\[\Phi(x) = c\frac{V_k(x)}{W_k(x)},\]
where the nonzero constant $c$ is chosen so that $\Phi(x)$ has integral coefficients. The equation
\[V_m(x) = 0\]
means
\[\begin{aligned} (x+i)^m - (x-i)^m &= 0, \\ \left(\frac{x+i}{x-i}\right)^m &= 1.\end{aligned}\]
Therefore the roots of the equation
\[\Phi(x) = 0\]
are those $x$ determined by
\[\begin{aligned} \frac{x+i}{x-i} &= \varrho, \\ x &= i\frac{\varrho+1}{\varrho-1}\end{aligned}\]
with a primitive $k$th root of unity $\varrho$; it therefore has at least one simple real root (indeed, it has only such roots)\footnote{The exact number is $\varphi(k)$.}. Thus by Lemma \Go{\Here-th-1232}{3}, the form $\Phi$ has infinitely many prime divisors
\[p \equiv -1 \pmod{4}.\]
\Pg{446}If $n$ denotes any proper divisor of $k$, then by
\[\Phi(x)\frac{W_k(x)}{V_n(x)} = c\frac{V_k(x)}{V_n(x)}\]
all but finitely many of these are also divisors of the form $\frac{V_k}{V_n}$ for the same $x$. By Lemma \Go{\Here-th-1244}{6} only finitely many of these primes can, for the same $x$, divide $V_n(x)$. So the form $V_k$ has infinitely many prime divisors $p \equiv -1 \pmod{4}$ which for the same $x$ divide none of the $V_n(x)$. By Lemma \Go{\Here-th-1248}{8} these primes $p$ all satisfy the congruence
\[p \equiv -1 \pmod{k}.\]
Hence there are infinitely many primes
\[ky - 1.\]

Obviously these elementary methods do show that there are infinitely many primes $ky + 1$ and $ky - 1$, but not the divergence, proved in the preceding chapter, of
\[\sum\limits_{p \equiv 1 \pmod{k}} \frac{\log p}{p}\]
and
\[\sum\limits_{p \equiv -1 \pmod{k}} \frac{\log p}{p}.\]

\Sect{109}{§~109.\SourceMark{109}}{On the series $\sum\limits_{p} \frac{\chi(p)}{p}$.}{§ 109. On the series Σ χ(p)/p.}

\textbf{Theorem:} {\itshape For every \Example{23}character modulo $k$ other than the principal character, the series
\[\sum\limits_{p} \frac{\chi(p)}{p}\]
converges.\par}

We must beware of the following argument, which more than one author has fallen for and which, if it were sound, would compress the whole of prime number theory into a few deductions. For $s > 1$, the corresponding function is given by
\[\begin{aligned} L(s) &= e^{\sum\limits_{p,m} \frac{\chi(p^m)}{m p^{ms}}} \\ &= e^{\sum\limits_{p} \frac{\chi(p)}{p^s} + \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{\chi(p^m)}{m p^{ms}}};\end{aligned}\]
\Pg{447}so, the argument goes, since the limit
\[\lim_{s=1} \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{\chi(p^m)}{m\,p^{ms}} = \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{\chi(p^m)}{m\,p^m}\]
exists, the non-vanishing in
\[\begin{gathered} L(1) \neq 0 \\ \sum\limits_{p} \frac{\chi(p)}{p}\end{gathered}\]
implies that the series written there converges. In fact, of course, all we may conclude is this: the limit
\[\begin{aligned} \lim_{s=1} \sum\limits_{p,m} \frac{\chi(p^m)}{m\,p^{ms}} &= \lim_{s=1} \int\limits_{\infty}^{s} \frac{L'(u)}{L(u)}\,du \\ &= \int\limits_{\infty}^{1} \frac{L'(u)}{L(u)}\,du\end{aligned}\]
exists, so the limit
\[\lim_{s=1} \sum\limits_{p} \frac{\chi(p)}{p^s}\]
exists, and \textbf{if}
\[\sum\limits_{p} \frac{\chi(p)}{p}\]
\textbf{converges,} its sum equals that limit.

\textbf{Proof:} For $s > 1$ we have
\[\begin{gathered} -L'(s) = -\frac{L'(s)}{L(s)}\,L(s), \\ \sum\limits_{n=1}^{\infty} \frac{\chi(n)\log n}{n^s} = \sum\limits_{p,m} \frac{\chi(p^m)\log p}{p^{ms}} \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s};\end{gathered}\]
that is, by the uniqueness theorem\footnote{It was proved in \Go{\Here-s-35}{§~35} for series with real coefficients and consequently also holds for series with complex coefficients.} (as can also be verified directly without introducing Dirichlet series),
\[\begin{aligned} \sum\limits_{n=1}^{x} \frac{\chi(n)\log n}{n} &= \sum\limits_{p^m n \leq x} \frac{\chi(p^m)\log p\;\chi(n)}{p^m n} \\ &= \sum\limits_{p^m \leq x} \frac{\chi(p^m)\log p}{p^m} \sum\limits_{n=1}^{\frac{x}{p^m}} \frac{\chi(n)}{n}.\end{aligned}\]
\Pg{448}The estimate for the inner sum then gives
\[\begin{aligned} \sum\limits_{n=1}^{x} \frac{\chi(n)}{n} &= L + O\left(\frac{1}{x}\right) \\ \sum\limits_{n=1}^{x} \frac{\chi(n)\log n}{n} &= L \sum\limits_{p^m \leq x} \frac{\chi(p^m)\log p}{p^m} + O \sum\limits_{p^m \leq x} \frac{\log p}{p^m}\,\frac{p^m}{x} \\ &= L \sum\limits_{p^m \leq x} \frac{\chi(p^m)\log p}{p^m} + O\left(\frac{1}{x} \sum\limits_{p^m \leq x} \log p\right),\end{aligned}\]
and the estimate for the sum over prime powers gives
\[\begin{aligned} \psi(x) &= O(x) \\ \sum\limits_{n=1}^{x} \frac{\chi(n)\log n}{n} &= L \sum\limits_{p^m \leq x} \frac{\chi(p^m)\log p}{p^m} + O\left(\frac{1}{x}\,\psi(x)\right) \\ &= L \sum\limits_{p \leq x} \frac{\chi(p)\log p}{p} + L \sum\limits_{\substack{p^m \leq x \\ m \geq 2}} \frac{\chi(p^m)\log p}{p^m} + O(1) \\ &= L \sum\limits_{p \leq x} \frac{\chi(p)\log p}{p} + O(1).\end{aligned}\]
Now
\[\sum\limits_{n=1}^{x} \frac{\chi(n)\log n}{n} = O(1),\]
so
\[L \sum\limits_{p \leq x} \frac{\chi(p)\log p}{p} = O(1).\]
Since
\[L \neq 0,\]
we therefore have
\[\sum\limits_{p \leq x} \frac{\chi(p)\log p}{p} = O(1);\]
hence by the general theorem on series in \Go{\Here-s-30}{§~30},
\[\sum\limits_{p} \frac{\chi(p)}{p}\]
converges, and of course more precisely
\[\sum\limits_{p \leq x} \frac{\chi(p)}{p} = \sum\limits_{p} \frac{\chi(p)}{p} + O\left(\frac{1}{\log x}\right).\]

In particular, then, the series ($k = 4$)
\[-\frac{1}{3} + \frac{1}{5} - \frac{1}{7} - \frac{1}{11} + \frac{1}{13} + \frac{1}{17} - \cdots\]
converges.

\Pg{449}Now we may go on to conclude that
\[\sum\limits_{p} \frac{\chi(p)}{p} = \lim_{s=1} \sum\limits_{p} \frac{\chi(p)}{p^s},\]
and the limit for the terms at higher prime powers then gives
\[\begin{aligned} \sum\limits_{p} \sum\limits_{m=2}^{\infty} \frac{\chi(p^m)}{m\,p^m} &= \lim_{s=1} \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{\chi(p^m)}{m\,p^{ms}} \\ \sum\limits_{p} \sum\limits_{m=1}^{\infty} \frac{\chi(p^m)}{m\,p^m} &= \lim_{s=1} \sum\limits_{p,m} \frac{\chi(p^m)}{m\,p^{ms}}, \\ e^{\sum\limits_{p} \sum\limits_{m=1}^{\infty} \frac{\chi(p^m)}{m\,p^m}} &= \lim_{s=1} e^{\sum\limits_{p,m} \frac{\chi(p^m)}{m\,p^{ms}}} \\ &= \lim_{s=1} L(s) \\ &= L(1), \\ L(1) &= \prod\limits_{p} e^{\sum\limits_{m=1}^{\infty} \frac{\chi(p^m)}{m\,p^m}} \\ &= \prod\limits_{p} \frac{1}{1 - \frac{\chi(p)}{p}},\end{aligned}\]
as already announced in \Go{\Here-s-103}{§~103}.

In particular ($k = 4$), then,
\[\begin{aligned} \frac{1}{1 + \frac{1}{3}}\,\frac{1}{1 - \frac{1}{5}}\,\frac{1}{1 + \frac{1}{7}}\,\frac{1}{1 + \frac{1}{11}} \cdots &= 1 - \frac{1}{3} + \frac{1}{5} - \frac{1}{7} + \frac{1}{9} - \cdots \\ &= \frac{\pi}{4}.\end{aligned}\]

\Sect{110}{§~110.\SourceMark{110}}{On the sums $\sum\limits_{\substack{p \equiv l \\ p \leq x}} \frac{\log p}{p}$ and $\sum\limits_{\substack{p \equiv l \\ p \leq x}} \frac{1}{p}$.}{§ 110. On the sums Σ log p/p and Σ 1/p.}

In the \Go{\Here-s-109}{preceding section} we found that for every \Example{89}non-principal character
\[\sum\limits_{p \leq x} \frac{\chi_{\varkappa}(p)\log p}{p} = O(1).\]
\Pg{450}By \Go{\Here-s-26}{§~26}, for the principal character we have
\[\begin{aligned} \sum\limits_{p \leq x} \frac{\chi_1(p)\log p}{p} &= \sum\limits_{p \leq x} \frac{\log p}{p} - \sum\limits_{p | k} \frac{\log p}{p} + o(1) \\ &= \log x + O(1).\end{aligned}\]
So, since
\[\begin{gathered} bl \equiv 1 \pmod{k} \\ \frac{1}{\chi_{\varkappa}(l)} = \chi_{\varkappa}(b),\end{gathered}\]
multiplying by $\frac{1}{\chi_{\varkappa}(l)}$ and adding over all the characters ($\varkappa = 1, \cdots, h$) gives
\[\begin{aligned} \sum\limits_{\varkappa=1}^{h} \frac{1}{\chi_{\varkappa}(l)} \sum\limits_{p \leq x} \frac{\chi_{\varkappa}(p)\log p}{p} &= \log x + O(1), \\ \sum\limits_{p \leq x} \frac{\log p}{p} \sum\limits_{\varkappa=1}^{h} \frac{\chi_{\varkappa}(p)}{\chi_{\varkappa}(l)} &= \log x + O(1), \\ h \sum\limits_{\substack{p \equiv l \\ p \leq x}} \frac{\log p}{p} &= \log x + O(1), \\ \sum\limits_{\substack{p \equiv l \\ p \leq x}} \frac{\log p}{p} &= \frac{1}{h} \log x + O(1).\end{aligned}\]

Likewise, from the relation proved in the \Go{\Here-s-109}{preceding section},
\[\sum\limits_{p \leq x} \frac{\chi_{\varkappa}(p)}{p} = A_{\varkappa} + O\left(\frac{1}{\log x}\right) \qquad (\varkappa = 2, \cdots, h),\]
and the formula proved in \Go{\Here-s-28}{§~28},
\[\sum\limits_{p \leq x} \frac{1}{p} = \log\log x + B + O\left(\frac{1}{\log x}\right),\]
which tells us that
\[\sum\limits_{p \leq x} \frac{\chi_1(p)}{p} = \log\log x + A_1 + O\left(\frac{1}{\log x}\right),\]
we get
\[\begin{aligned} \sum\limits_{\varkappa=1}^{h} \frac{1}{\chi_{\varkappa}(l)} \sum\limits_{p \leq x} \frac{\chi_{\varkappa}(p)}{p} &= \log\log x + \sum\limits_{\varkappa=1}^{h} \frac{A_{\varkappa}}{\chi_{\varkappa}(l)} + O\left(\frac{1}{\log x}\right), \\ \sum\limits_{\substack{p \equiv l \\ p \leq x}} \frac{1}{p} &= \frac{1}{h} \log\log x + A + O\left(\frac{1}{\log x}\right).\end{aligned}\]

\setcounter{footnote}{0}\PaperStart{27}{26. On the number of primes up to x in the progression.}
\PartTitle{\Pg{451}Chapter Twenty-Six.}{On the number of primes up to $x$ in the progression.}

\Sect{111}{§~111.\SourceMark{111}}{On the limits of indetermination of $\frac{\Theta(x)}{x}$ and $\frac{\Pi(x)\log x}{x}$.}{§ 111. On the limits of indetermination of Θ(x)/x and Π(x)log x/x.}

Let
\[\Theta(x) = \sum\limits_{\substack{p \equiv l \\ p \leq x}} \log p\]
and
\[\Pi(x) = \sum\limits_{\substack{p \equiv l \\ p \leq x}} 1;\]
thus $\Pi(x)$ is the number of primes up to $x$ in the progression, and $\Theta(x)$ is the sum of their logarithms.

From identity \FR{103-4}{(4)} of \Go{\Here-s-103}{§~103},
\[-\sum\limits_{\varkappa=1}^{h} \frac{1}{\chi_\varkappa(l)} \frac{L'_\varkappa(s)}{L_\varkappa(s)} = h \sum\limits_{p^m \equiv l} \frac{\log p}{p^{ms}},\]
it follows, on using
\[\begin{gathered} -\frac{L'_1(s)}{L_1(s)} = -\frac{\zeta'(s)}{\zeta(s)} - \sum\limits_{p \mid k} \frac{\log p}{p^s - 1} \\ \lim\limits_{s=1} (s-1) \frac{L'_1(s)}{L_1(s)} = -1\end{gathered}\]
and the fact that
\[L_\varkappa(1) \neq 0 \qquad (\varkappa = 2, \cdots, h)\]
gives for $\varkappa = 2, \cdots, h$ the limit
\[\begin{aligned} \lim\limits_{s=1} (s-1) \frac{L'_\varkappa(s)}{L_\varkappa(s)} &= 0 \cdot \frac{L'_\varkappa(1)}{L_\varkappa(1)} \\ &= 0,\end{aligned}\]
that
\[\begin{gathered} \lim\limits_{s=1} (s-1) \sum\limits_{p^m \equiv l} \frac{\log p}{p^{ms}} = \frac{1}{h}, \\ \lim\limits_{s=1} (s-1) \sum\limits_{p \equiv l} \frac{\log p}{p^s} = \frac{1}{h}.\end{gathered}\]
By the second theorem of \Go{\Here-s-31}{§~31} we therefore have
\[\begin{gathered} \liminf\limits_{x=\infty} \frac{\Theta(x)}{x} \leq \frac{1}{h}, \\ \limsup\limits_{x=\infty} \frac{\Theta(x)}{x} \geq \frac{1}{h},\end{gathered}\]
\Pg{452}so
\[\lim\limits_{x=\infty} \frac{\Theta(x)}{x}\]
either does not exist or is $= \frac{1}{h}$.

Besides, we have
\[\begin{gathered} \Theta(x) \leq \vartheta(x) \\ \limsup\limits_{x=\infty} \frac{\Theta(x)}{x} < \infty,\end{gathered}\]
where the second inequality of course follows from the first.

Further, by the partial summation used in \Go{\Here-s-19}{§~19}, which after all made no use of the definition of the numbers $p$, we see, word for word as there, that
\[\frac{\Pi(x)\log x}{x} - \frac{\Theta(x)}{x} = O\left(\frac{1}{\log x}\right);\]
hence
\[\begin{gathered} \liminf\limits_{x=\infty} \frac{\Pi(x)}{\frac{x}{\log x}} = \liminf\limits_{x=\infty} \frac{\Theta(x)}{x}, \\ \limsup\limits_{x=\infty} \frac{\Pi(x)}{\frac{x}{\log x}} = \limsup\limits_{x=\infty} \frac{\Theta(x)}{x}, \\ \liminf\limits_{x=\infty} \frac{\Pi(x)}{\frac{x}{\log x}} \leq \frac{1}{h} \leq \limsup\limits_{x=\infty} \frac{\Pi(x)}{\frac{x}{\log x}} < \infty.\end{gathered}\]

\Sect{112}{§~112.\SourceMark{112}}{Use of another identity.}{§ 112. Use of another identity.}

This result, that the limits of indetermination of
\[\frac{\Pi(x)\log x}{x}\]
bracket the value $\frac{1}{h}$, also follows directly from the identity valid for $s > 1$,
\[\begin{aligned} \sum\limits_{\varkappa=1}^{h} \frac{1}{\chi_\varkappa(l)} \log L_\varkappa(s) &= \sum\limits_{\varkappa=1}^{h} \frac{1}{\chi_\varkappa(l)} \sum\limits_{p,m} \frac{\chi_\varkappa(p^m)}{m p^{ms}} \\ &= h \sum\limits_{p^m \equiv l} \frac{1}{m p^{ms}},\end{aligned}\]
where $\log L_\varkappa(s)$ denotes the uniquely defined series
\[\sum\limits_{p,m} \frac{\chi_\varkappa(p^m)}{m p^{ms}}.\]
\Pg{453}For when $\varkappa = 2, \cdots, h$ the limit as $s$ decreases to 1 exists:
\[\lim\limits_{s=1} \log L_\varkappa(s) = \int\limits_{\infty}^{1} \frac{L'_\varkappa(s)}{L_\varkappa(s)} \, ds;\]
for $\varkappa = 1$ we have by \Go{\Here-s-36}{§~36}
\[\begin{aligned} \lim\limits_{s=1} \frac{\log L_\varkappa(s)}{\log \frac{1}{s-1}} &= \lim\limits_{s=1} \frac{\sum\limits_{p} \frac{1}{p^s}}{\log \frac{1}{s-1}} \\ &= 1,\end{aligned}\]
so that
\[\begin{gathered} \lim\limits_{s=1} \frac{\sum\limits_{p^m \equiv l} \frac{1}{m p^{ms}}}{\log \frac{1}{s-1}} = \frac{1}{h}, \\ \lim\limits_{s=1} \frac{\sum\limits_{p \equiv l} \frac{1}{p^s}}{\log \frac{1}{s-1}} = \frac{1}{h},\end{gathered}\]
from which the assertion follows by the third theorem of \Go{\Here-s-31}{§~31}.

\Sect{113}{§~113.\SourceMark{113}}{Proof that for $k = 4$ the lower limit of indetermination is positive.}{§ 113. Proof that for k = 4 the lower limit of indetermination is positive.}

We recall from \Go{\Here-s-18}{§~18} that proving
\[\liminf\limits_{x=\infty} \frac{\vartheta(x)}{x} > 0\]
required some quite special devices. Here, along the same lines, we will prove, at least for $k = 4$ (in the two cases $l = 1$ and $l = 3$), the corresponding assertion
\[\liminf\limits_{x=\infty} \frac{\Theta(x)}{x} > 0,\]
that is,
\[\liminf\limits_{x=\infty} \frac{\Pi(x)}{\frac{x}{\log x}} > 0.\]

\Pg{454}To distinguish the cases $4y + 1$ and $4y + 3$ (which must be treated together), set
\[\begin{aligned} \sum\limits_{\substack{p \equiv 1 \\ p \leq x}} \log p &= \Theta_1(x), \\ \sum\limits_{\substack{p \equiv 3 \\ p \leq x}} \log p &= \Theta_2(x),\end{aligned}\]
and further
\[\begin{aligned} \sum\limits_{3 \leq p \leq x} \log p &= \Theta_1(x) + \Theta_2(x) \\ &= \Omega(x), \\ \sum\limits_{q=1}^{\infty} \Omega(\sqrt[q]{x}) &= \Phi(x)\end{aligned}\]
and
\[\begin{aligned} \Phi(\sqrt{x}) + \sum\limits_{q=1}^{\infty} \Theta_1(\sqrt[2q-1]{x}) &= \Theta_1(x) + \left(\Theta_1(\sqrt{x}) + \Theta_2(\sqrt{x})\right) + \Theta_1(\sqrt[3]{x}) \\ &\quad + \left(\Theta_1(\sqrt[4]{x}) + \Theta_2(\sqrt[4]{x})\right) + \cdots \\ &= \Psi_1(x), \\ \sum\limits_{q=1}^{\infty} \Theta_2(\sqrt[2q-1]{x}) &= \Theta_2(x) + \Theta_2(\sqrt[3]{x}) + \cdots \\ &= \Psi_2(x);\end{aligned}\]
then, by
\[\begin{aligned} \Psi_1(x) &= \Theta_1(x) + o(x), \\ \Psi_2(x) &= \Theta_2(x) + o(x),\end{aligned}\]
the two assertions are the same as
\[\begin{gathered} \liminf\limits_{x=\infty} \frac{\Psi_1(x)}{x} > 0, \\ \liminf\limits_{x=\infty} \frac{\Psi_2(x)}{x} > 0.\end{gathered}\]

The defining equations give, if $\chi(n)$ denotes the non-principal character modulo 4,
\[\begin{aligned}{}&\sum\limits_{p^m \leq x} \chi(p^m) \log p = \sum\limits_{p \leq x} \chi(p) \log p + \sum\limits_{p \leq \sqrt{x}} \chi(p^2) \log p + \cdots \\ &= \left(\Theta_1(x) - \Theta_2(x)\right) + \left(\Theta_1(\sqrt{x}) + \Theta_2(\sqrt{x})\right) + \left(\Theta_1(\sqrt[3]{x}) - \Theta_2(\sqrt[3]{x})\right) + \cdots \\ &= \left(\Theta_1(x) - \Theta_2(x)\right) + \Omega(\sqrt{x}) + \left(\Theta_1(\sqrt[3]{x}) - \Theta_2(\sqrt[3]{x})\right) + \Omega(\sqrt[4]{x}) + \cdots \\ &= \left(\Theta_1(x) + \Theta_1(\sqrt[3]{x}) + \cdots\right) - \left(\Theta_2(x) + \Theta_2(\sqrt[3]{x}) + \cdots\right) + \Phi(\sqrt{x}) \\ &= \Psi_1(x) - \Psi_2(x).\end{aligned}\]

\Pg{455}From the relation (cf. \Go{\Here-s-109}{§~109})
\[\sum\limits_{n=1}^{\infty}\frac{\chi(n)\log n}{n^s}=\sum\limits_{p,m}\frac{\chi(p^m)\log p}{p^{ms}}\cdot\sum\limits_{n=1}^{\infty}\frac{\chi(n)}{n^s}\]
it follows that
\[\begin{aligned}\sum\limits_{n=1}^{x}\chi(n)\log n&=\sum\limits_{n=1}^{x}\chi(n)\sum\limits_{p^m\leq\frac{x}{n}}\chi(p^m)\log p\\&=\sum\limits_{n=1}^{x}\chi(n)\left(\Psi_1\left(\frac{x}{n}\right)-\Psi_2\left(\frac{x}{n}\right)\right).\end{aligned}\]
Obviously, for $x\geq 1$, if $y$ is the largest odd number $\leq x$, we have
\[\begin{aligned}\left|\sum\limits_{n=1}^{x}\chi(n)\log n\right|&=|\log 1-\log 3+\log 5-\cdots\pm\log y|\\&\leq\log y\\&\leq\log x,\end{aligned}\]
and so
\[-\log x\leq\sum\limits_{n=1}^{x}\chi(n)\left(\Psi_1\left(\frac{x}{n}\right)-\Psi_2\left(\frac{x}{n}\right)\right)\leq\log x.\]

Since $\Psi_1(x)$ and $\Psi_2(x)$ never decrease as $x$ increases, we have
\FA{113-1}\[\begin{aligned}\Psi_1(x)&\geq\Psi_1(x)-\Psi_1\left(\frac{x}{3}\right)+\Psi_1\left(\frac{x}{5}\right)-\cdots\\&=\sum\limits_{n=1}^{x}\chi(n)\,\Psi_1\left(\frac{x}{n}\right)\\&=\sum\limits_{n=1}^{x}\chi(n)\,\Psi_2\left(\frac{x}{n}\right)+\sum\limits_{n=1}^{x}\chi(n)\left(\Psi_1\left(\frac{x}{n}\right)-\Psi_2\left(\frac{x}{n}\right)\right)\\&\geq\Psi_2(x)-\Psi_2\left(\frac{x}{3}\right)-\log x\end{aligned}\tag{1}\]
and likewise
\FA{113-2}\[\Psi_2(x)\geq\Psi_1(x)-\Psi_1\left(\frac{x}{3}\right)-\log x.\tag{2}\]

Since, with $\psi(x)$ as before, we obviously have
\[\begin{aligned}\Psi_1(x)+\Psi_2(x)&=\sum\limits_{q=1}^{\infty}\Theta_1(\sqrt[q]{x})+\sum\limits_{q=1}^{\infty}\Theta_2(\sqrt[q]{x})\\&=\sum\limits_{q=1}^{\infty}\Omega(\sqrt[q]{x})\\&=\psi(x)-\log 2\left[\frac{\log x}{\log 2}\right]\\&=\psi(x)+o(x),\end{aligned}\]
\Pg{456}and since by \Go{\Here-s-22}{§~22} we have
\[\begin{aligned}\psi(x)&>ax+o(x),\\\psi(x)&<\frac{6}{5}ax+o(x),\end{aligned}\]
it follows that
\FA{113-3}\[\Psi_1(x)+\Psi_2(x)>ax+o(x),\tag{3}\]
\FA{113-4}\[\Psi_1(x)+\Psi_2(x)<\frac{6}{5}ax+o(x).\tag{4}\]
By \FR{113-1}{(1)} and \FR{113-4}{(4)} we have
\[\frac{6}{5}ax+o(x)>2\Psi_2(x)-\Psi_2\left(\frac{x}{3}\right),\]
\FA{113-5}\[\Psi_2(x)-\frac{1}{2}\Psi_2\left(\frac{x}{3}\right)<\frac{3}{5}ax+o(x);\tag{5}\]
by \FR{113-2}{(2)} and \FR{113-4}{(4)}, likewise,
\FA{113-6}\[\Psi_1(x)-\frac{1}{2}\Psi_1\left(\frac{x}{3}\right)<\frac{3}{5}ax+o(x);\tag{6}\]
by \FR{113-1}{(1)} and \FR{113-3}{(3)},
\[2\Psi_1(x)>ax-\Psi_2\left(\frac{x}{3}\right)+o(x),\]
\FA{113-7}\[\Psi_1(x)>\frac{a}{2}x-\frac{1}{2}\Psi_2\left(\frac{x}{3}\right)+o(x);\tag{7}\]
and by \FR{113-2}{(2)} and \FR{113-3}{(3)},
\FA{113-8}\[\Psi_2(x)>\frac{a}{2}x-\frac{1}{2}\Psi_1\left(\frac{x}{3}\right)+o(x).\tag{8}\]

Let $\delta>0$ be given. From a certain point on $(x\geq\xi=\xi(\delta))$, \FR{113-6}{(6)} gives
\[\Psi_1(x)-\frac{1}{2}\Psi_1\left(\frac{x}{3}\right)<\left(\frac{3}{5}a+\delta\right)x;\]
so, if $n$ denotes the largest integer for which
\[\frac{x}{3^n}\geq\xi,\]
we have
\[\begin{aligned}\frac{1}{2}\Psi_1\left(\frac{x}{3}\right)-\frac{1}{4}\Psi_1\left(\frac{x}{3^2}\right)&<\left(\frac{3}{5}a+\delta\right)\frac{1}{2}\frac{x}{3},\\\dots&\dots\\\frac{1}{2^n}\Psi_1\left(\frac{x}{3^n}\right)-\frac{1}{2^{n+1}}\Psi_1\left(\frac{x}{3^{n+1}}\right)&<\left(\frac{3}{5}a+\delta\right)\frac{1}{2^n}\frac{x}{3^n},\end{aligned}\]
and so, on adding,
\[\begin{aligned}\Psi_1(x)-\frac{1}{2^{n+1}}\Psi_1\left(\frac{x}{3^{n+1}}\right)&<\left(\frac{3}{5}a+\delta\right)x\sum\limits_{\nu=0}^{n}\frac{1}{6^\nu}\\&=\left(\frac{3}{5}a+\delta\right)x\sum\limits_{\nu=0}^{\infty}\frac{1}{6^\nu}+o(x),\end{aligned}\]
\Pg{457}\[\begin{aligned}\Psi_1(x)&<\left(\frac{3}{5}a+\delta\right)x\cdot\frac{6}{5}+o(x)+\frac{1}{2^{n+1}}\Psi_1(\xi)\\&=\left(\frac{18}{25}a+\frac{6}{5}\delta\right)x+o(x);\end{aligned}\]
hence
\[\Psi_1(x)<\frac{18}{25}ax+o(x).\]
From \FR{113-5}{(5)} it follows likewise that
\[\Psi_2(x)<\frac{18}{25}ax+o(x).\]

By \FR{113-7}{(7)} we therefore have
\[\begin{aligned}\Psi_1(x)&>\left(\frac{1}{2}-\frac{3}{25}\right)ax+o(x)\\&=\frac{19}{50}ax+o(x),\\\liminf\limits_{x=\infty}\frac{\Psi_1(x)}{x}&\geq\frac{19}{50}a\\&>0,\end{aligned}\]
and by \FR{113-8}{(8)} likewise
\[\begin{aligned}\liminf\limits_{x=\infty}\frac{\Psi_2(x)}{x}&\geq\frac{19}{50}a\\&>0,\end{aligned}\]
and this proves everything.

\OpenPart{part-6}{\Pg{458}Part Six.}{Applying the elements of the theory of functions of a complex variable.}{Part Six. Applying the elements of the theory of functions of a complex variable}

\setcounter{footnote}{0}\PaperStart{28}{27. Properties of the functions Lϰ(s) and K(s).}
\PartTitle{Chapter Twenty-Seven.}{Properties of the functions $L_\varkappa(s)$ and $K(s)$.}

\Sect{114}{§~114.\SourceMark{114}}{Definition of the functions $L_\varkappa(s)$.}{§ 114. Definition of the functions Lϰ(s).}

Let $s=\sigma+ti$ be a complex variable. Then the series
\[L_\varkappa(s)=\sum\limits_{n=1}^{\infty}\frac{\chi_\varkappa(n)}{n^s}\]
converges as a Dirichlet series in the case $\varkappa=1$ for $\sigma>1$ and in the cases $\varkappa=2,\cdots,h$ for $\sigma>0$; there it defines an analytic function and may be differentiated term by term. This follows by \Go{\Here-s-42}{§~42}, since, as we established in \Go{\Here-s-102}{§~102}, $L_1(s)$ converges for real $s>1$ and $L_2(s),\cdots,L_h(s)$ converge for real $s>0$.

For $\sigma>1$ and all $\varkappa=1,\cdots,h$ we have
\[L_\varkappa(s)=\prod\limits_{p}\frac{1}{1-\frac{\chi_\varkappa(p)}{p^s}};\]
for by
\[\left|\frac{\chi_\varkappa(p)}{p^s}\right|\leq\frac{1}{p^\sigma}\]
the product converges there, and from
\[\begin{aligned}\prod\limits_{p\leq x}\frac{1}{1-\frac{\chi_\varkappa(p)}{p^s}}&=\prod\limits_{p\leq x}\left(1+\frac{\chi_\varkappa(p)}{p^s}+\frac{\chi_\varkappa(p^2)}{p^{2s}}+\cdots\right)\\&=\sideset{}{'}\sum\limits_{n=1}^{\infty}\frac{\chi_\varkappa(n)}{n^s}\end{aligned}\]
\Pg{459}we get, just as in \Go{\Here-s-103}{§~103} for $s>1$ but now for $\sigma>1$,
\[\begin{aligned}\lim\limits_{x=\infty}\prod\limits_{p\leq x}\frac{1}{1-\frac{\chi_\varkappa(p)}{p^s}}&=\sum\limits_{n=1}^{\infty}\frac{\chi_\varkappa(n)}{n^s}\\&=L_\varkappa(s).\end{aligned}\]

So for $\sigma>1$ we have
\[L_\varkappa(s)\neq 0.\]

For the first function in particular we have, for $\sigma>1$,
\[\begin{aligned}L_1(s)&=\prod\limits_{p|k}\left(1-\frac{1}{p^s}\right)\prod\limits_{p}\frac{1}{1-\frac{1}{p^s}}\\&=\prod\limits_{p|k}\left(1-\frac{1}{p^s}\right)\zeta(s);\end{aligned}\]
so by the properties of the zeta function developed in \Go{\Here-s-43}{§~43}, the analytic function $L_1(s)$ defined for $\sigma>1$ by the series
\[\sum\limits_{n=1}^{\infty}\frac{\chi_1(n)}{n^s}\]
is regular for $\sigma>0$ except for the pole of the first order at $s=1$ with residue $\frac{h}{k}$.

Further, for all $\varkappa$ $(=1,\cdots,h)$ we have in the half-plane $\sigma>1$
\[\begin{aligned}L_\varkappa(s)&=\prod\limits_{p}\frac{1}{1-\frac{\chi_\varkappa(p)}{p^s}}\\&=\prod\limits_{p}e^{\sum\limits_{m=1}^{\infty}\frac{\chi_\varkappa(p^m)}{mp^{ms}}}\\&=e^{\sum\limits_{p,m}\frac{\chi_\varkappa(p^m)}{mp^{ms}}},\end{aligned}\]
where the series in the exponent is absolutely convergent.

\Sect{115}{§~115.\SourceMark{115}}{Non-vanishing of the functions $L_\varkappa(s)$ for $\sigma=1$.}{§ 115. Non-vanishing of the functions Lϰ(s) for σ=1.}

\textbf{Theorem:} For $\sigma=1$ we \emph{have}
\[L_\varkappa(s)\neq 0.\]

\textbf{Proof:} 1. For the principal character, $\varkappa=1$, this follows, in view of
\[L_1(s)=\prod\limits_{p|k}\left(1-\frac{1}{p^s}\right)\zeta(s),\]
\Pg{460}from the non-vanishing\footnote{The zeros of $1-\frac{1}{p^s}$ are $s=\frac{2n\pi}{\log p}i$, where $n\gtreqless 0$ is an integer.} of
\[1-\frac{1}{p^s}\]
on the line $\sigma=1$ and from the non-vanishing of $\zeta(s)$ on that line, established in \Go{\Here-s-45}{§~45}.

2. Let $\varkappa=2,\cdots,h$. For $s=1$ non-vanishing was proved in \Go{\Here-s-105}{§§~105}--\Go{\Here-s-106}{106}; so let $s=1+ti$, $t\gtrless 0$. For $\sigma>1$, $t\gtreqless 0$, we have
\[\begin{aligned}L_\varkappa(s)&=e^{\sum\limits_{p,m}\frac{\chi_\varkappa(p^m)}{mp^{ms}}},\\|L_\varkappa(s)|&=e^{\Re\sum\limits_{p,m}\frac{\chi_\varkappa(p^m)}{mp^{ms}}}\\&=e^{\sum\limits_{p,m}\frac{\Re(\chi_\varkappa(p^m)p^{-mti})}{mp^{m\sigma}}}.\end{aligned}\]

For all $p^m$ relatively prime to $k$, the character $\chi_\varkappa(p^m)$ has the form
\[\chi_\varkappa(p^m)=e^{\omega(p^m)i},\]
where $\omega(p^m)$ is real\footnote{By the way, $\frac{\omega(p^m)}{\pi}$ is rational.}. This gives
\[\chi_\varkappa(p^m)p^{-mti}=e^{(\omega(p^m)-mt\log p)i}.\]
Thus, if $\sideset{}{'}\sum$ indicates that only the $p$ not \Example{12}dividing $k$ are taken into account, we have
\[|L_\varkappa(s)|=e^{\sideset{}{'}\sum\limits_{p,m}\frac{\cos(\omega(p^m)-mt\log p)}{mp^{m\sigma}}}.\]

Now for all real $\varphi$ we have the inequality already used in \Go{\Here-s-45}{§~45} for a similar purpose,
\[\cos\varphi\geq-\frac{3}{4}-\frac{1}{4}\cos 2\varphi;\]
this gives for $\sigma>1$, $t\gtreqless 0$,
\[|L_\varkappa(s)|\geq e^{-\frac{3}{4}\sideset{}{'}\sum\limits_{p,m}\frac{1}{mp^{m\sigma}}-\frac{1}{4}\sideset{}{'}\sum\limits_{p,m}\frac{\cos(2\omega(p^m)-2mt\log p)}{mp^{m\sigma}}}.\]
Here we have
\[\begin{aligned}e^{-\sideset{}{'}\sum\limits_{p,m}\frac{1}{mp^{m\sigma}}}&\geq e^{-\sum\limits_{p,m}\frac{1}{mp^{m\sigma}}}\\&=\frac{1}{\zeta(\sigma)}\end{aligned}\]
\Pg{461}and
\[\begin{aligned}e^{-\sideset{}{'}\sum\limits_{p,m}\frac{\cos(2\omega(p^m)-2mt\log p)}{mp^{m\sigma}}}&=e^{-\sideset{}{'}\sum\limits_{p,m}\Re\left(\frac{e^{2i\omega(p^m)}}{mp^{m(\sigma+2ti)}}\right)}\\&=e^{-\sum\limits_{p,m}\Re\left(\frac{\chi_\varkappa^2(p^m)}{mp^{m(\sigma+2ti)}}\right)}\\&=e^{-\Re\sum\limits_{p,m}\frac{\chi_\varkappa^2(p^m)\Sic{20}}{mp^{m(\sigma+2ti)}}}\\&=\frac{1}{\left|e^{\sum\limits_{p,m}\frac{\chi_\varkappa^2(p^m)}{mp^{m(\sigma+2ti)}}}\right|}.\end{aligned}\]
Now
\[\chi_\varkappa^2(n)\]
is obviously also one of the $h$ characters, for example (without going back to the more precise definition) because this function meets the hypotheses of the last theorem of \Go{\Here-s-100}{§~100}. Let
\[\chi_\varkappa^2(n)=\chi_\lambda(n),\]
where $\lambda$ is thus one of the numbers $1,\cdots,h$ and is, by the way, different from $\varkappa$, since otherwise $\chi_\varkappa(n)$ would be the principal character. Then
\[e^{-\sideset{}{'}\sum\limits_{p,m}\frac{\cos(2\omega(p^m)-2mt\log p)}{mp^{m\sigma}}}=\frac{1}{|L_\lambda(\sigma+2ti)|},\]
so for $\sigma>1$, $t\gtreqless 0$, we have
\[|L_\varkappa(s)|\geq\frac{1}{(\zeta(\sigma))^{\frac{3}{4}}|L_\lambda(\sigma+2ti)|^{\frac{1}{4}}},\]
and hence for $1<\sigma\leq 2$, $t\gtreqless 0$,
\FA{115-1}\[\begin{aligned}|L_\varkappa(s)|&>\frac{(\sigma-1)^{\frac{3}{4}}}{2^{\frac{3}{4}}|L_\lambda(\sigma+2ti)|^{\frac{1}{4}}},\\\frac{|L_\varkappa(s)|}{\sigma-1}&>\frac{1}{2(\sigma-1)^{\frac{1}{4}}|L_\lambda(\sigma+2ti)|^{\frac{1}{4}}}.\end{aligned}\tag{1}\]

If here $t\gtrless 0$ is fixed and $\sigma$ decreases to 1, the right-hand side grows\footnote{Of course this does not mean monotonic growth, but only $\lim\limits_{\sigma=1}=\infty$.} beyond all bounds, since the denominator has the limit
\[2\cdot 0\cdot|L_\lambda(1+2ti)|^{\frac{1}{4}}=0;\]
\Pg{462}on the other hand, in the case
\[\begin{gathered}L_\varkappa(1+ti)=0\\\lim\limits_{\sigma=1}\frac{|L_\varkappa(\sigma+ti)|}{\sigma-1}=|L'_\varkappa(1+ti)|\end{gathered}\]
would be finite, so the only possibility is
\[L_\varkappa(1+ti)\neq 0.\]

\Sect{116}{§~116.\SourceMark{116}}{Upper estimates for $|L_\varkappa(s)|$ and $|L'_\varkappa(s)|$.}{§ 116. Upper estimates for |Lϰ(s)| and |L'ϰ(s)|.}

\textbf{Theorem:} For $\sigma\geq 1-\frac{1}{\log t}$ we have
\[\begin{aligned}L_\varkappa(s)&=O(\log t),\\L'_\varkappa(s)&=O(\log^2 t).\end{aligned}\]

\textbf{Proof:} If $t>e$, then $L_\varkappa(s)$ is certainly defined in the domain $\sigma>1-\frac{1}{\log t}$.

1. When $\varkappa=1$, the assertion follows from
\[L_\varkappa(s)=\zeta(s)\prod\limits_{p|k}\left(1-\frac{1}{p^s}\right)\]
and the corresponding properties of $\zeta(s)$ established earlier (cf. \Go{\Here-s-46}{§~46}); for the extra factor
\[\prod\limits_{p|k}\left(1-\frac{1}{p^s}\right)\]
is a Dirichlet series with finitely many terms, so for $\sigma>0$ it and its derivative are of the form
\[O(1).\]

2. When $\varkappa=2,\cdots,h$, we have
\[\begin{aligned}|S(x)|&=\left|\sum\limits_{n=1}^{x}\chi_\varkappa(n)\right|\\&\leq k,\end{aligned}\]
so for $t>e$, $2\geq\sigma\geq 1-\frac{1}{\log t}$,
\[\begin{aligned}L_\varkappa(s)&=\sum\limits_{n=1}^{\infty}\frac{\chi_\varkappa(n)}{n^s}\\&=\sum\limits_{n=1}^{t}\frac{\chi_\varkappa(n)}{n^s}+\sum\limits_{n=t+1}^{\infty}S(n)\left(\frac{1}{n^s}-\frac{1}{(n+1)^s}\right)-\frac{S(t)}{([t]+1)^s}\end{aligned}\]
\Pg{463}\[\begin{aligned}{}&= O\sum\limits_{n=1}^{t}\frac{1}{n^{1-\frac{1}{\log t}}} + O\left(t\sum\limits_{n=t+1}^{\infty}\frac{1}{n^{2-\frac{1}{\log t}}}\right) + O\left(\frac{1}{t^{1-\frac{1}{\log t}}}\right) \\ &= O(\log t) + O(1) + O\left(\frac{1}{t}\right) \\ &= O(\log t),\end{aligned}\]
and since for $\sigma \geq 2$ we have
\[\begin{aligned} |L_\varkappa(s)| &\leq \sum\limits_{n=1}^{\infty}\frac{1}{n^2} \\ &= O(1),\end{aligned}\]
it follows that for $\sigma \geq 1 - \frac{1}{\log t}$ we have
\[L_\varkappa(s) = O(\log t).\]

As for
\[L'_\varkappa(s) = -\sum\limits_{n=1}^{\infty}\frac{\chi_\varkappa(n)\log n}{n^s},\]
for $x \geq 1$ we have
\[\begin{aligned} R(x) &= \sum\limits_{n=1}^{x}\chi_\varkappa(n)\log n\Sic{21} \\ &= \sum\limits_{n=1}^{x}(S(n) - S(n-1))\log n \\ &= \sum\limits_{n=1}^{x}S(n)(\log n - \log(n+1)) + S(x)\log([x]+1) \\ &= O\sum\limits_{n=1}^{x}(\log(n+1) - \log n) + O(\log x) \\ &= O(\log x),\end{aligned}\]
so for $t > e$, $2 \geq \sigma \geq 1 - \frac{1}{\log t}$,
\[\begin{aligned} -L'_\varkappa(s) &= \sum\limits_{n=1}^{t}\frac{\chi_\varkappa(n)\log n}{n^s} + \sum\limits_{n=t+1}^{\infty}R(n)\left(\frac{1}{n^s} - \frac{1}{(n+1)^s}\right) - \frac{R(t)}{([t]+1)^s} \\ &= O\sum\limits_{n=1}^{t}\frac{\log n}{n^{1-\frac{1}{\log t}}} + O\left(t\sum\limits_{n=t+1}^{\infty}\frac{\log n}{n^{2-\frac{1}{\log t}}}\right) + O\left(\frac{\log t}{t^{1-\frac{1}{\log t}}}\right) \\ &= O(\log^2 t) + O\left(t\cdot\frac{\log t}{t}\right) + O\left(\frac{\log t}{t}\right) \\ &= O(\log^2 t),\end{aligned}\]
\Pg{464}and hence for $\sigma \geq 1 - \frac{1}{\log t}$,
\[L'_\varkappa(s) = O(\log^2 t).\]

The second part of the theorem just proved can also be written as follows: There is an absolute constant $c_1$ (with $k$ fixed) such that for $\varkappa = 1, 2, \cdots, h$ in the domain $t \geq 3$, $\sigma \geq 1 - \frac{1}{\log t}$ we have
\[|L'_\varkappa(s)| < c_1\log^2 t.\]
It follows that for $t \geq 3$, $\sigma_1 \geq 1 - \frac{1}{\log t}$, $\sigma_2 \geq 1 - \frac{1}{\log t}$,
\[\begin{aligned} |L_\varkappa(\sigma_2 + ti) - L_\varkappa(\sigma_1 + ti)| &= \left|\int\limits_{\sigma_1+ti}^{\sigma_2+ti}L'_\varkappa(s)\,ds\right| \\ &\leq c_1|\sigma_2 - \sigma_1|\log^2 t.\end{aligned}\]

\Sect{117}{§~117.\SourceMark{117}}{Lower estimates for $|L_\varkappa(s)|$.}{§ 117. Lower estimates for |Lϰ(s)|.}

I could start from formula \FR{115-1}{(1)} of \Go{\Here-s-115}{§~115}; but to get somewhat sharper estimates, I will base the argument on a different auxiliary formula, along the lines of the argument in \Go{\Here-s-65}{§~65}.

Let $\varkappa = 1, \cdots, h$. Both
\[\chi_\varkappa^2(n)\]
and
\[\chi_\varkappa^3(n)\]
are always characters modulo $k$ as well; say
\[\begin{aligned} \chi_\varkappa^2(n) &= \chi_\lambda(n), \\ \chi_\varkappa^3(n) &= \chi_\nu(n).\end{aligned}\]
For $p^m$ relatively prime to $k$, write
\[\chi_\varkappa(p^m) = e^{\omega(p^m)i};\]
then $\omega(p^m)$ is real and
\[\begin{aligned} e^{2\omega(p^m)i} &= \chi_\lambda(p^m), \\ e^{3\omega(p^m)i} &= \chi_\nu(p^m).\end{aligned}\]

In the domain $\sigma > 1$, $t \gtreqless 0$ we have
\[\begin{aligned} |L_\varkappa(s)| &= e^{\Re\sum\limits_{p,m}\frac{\chi_\varkappa(p^m)}{mp^{ms}}} \\ &= e^{\sideset{}{'}\sum\limits_{p,m}\frac{\cos(\omega(p^m) - mt\log p)}{mp^{m\sigma}}}.\end{aligned}\]
\Pg{465}For all real $\varphi$ we have (cf. \Go{\Here-s-65}{§~65})
\[\cos\varphi \geq -\frac{5}{8} - \frac{1}{2}\cos 2\varphi - \frac{1}{8}\cos 3\varphi;\]
so in the domain above we have
\[\begin{aligned} |L_\varkappa(s)| &\geq e^{-\frac{5}{8}\sideset{}{'}\sum\limits_{p,m}\frac{1}{mp^{m\sigma}} - \frac{1}{2}\sideset{}{'}\sum\limits_{p,m}\frac{\cos(2\omega(p^m) - 2mt\log p)}{mp^{m\sigma}} - \frac{1}{8}\sideset{}{'}\sum\limits_{p,m}\frac{\cos(3\omega(p^m) - 3mt\log p)}{mp^{m\sigma}}} \\ &\geq \frac{1}{(\zeta(\sigma))^{\frac{5}{8}}|L_\lambda(\sigma + 2ti)|^{\frac{1}{2}}|L_\nu(\sigma + 3ti)|^{\frac{1}{8}}};\end{aligned}\]
for $t \geq 3$, $1 < \sigma \leq 2$ we therefore have, with the help of the first part of the theorem in \Go{\Here-s-116}{§~116},
\FA{117-1}\[\begin{aligned} |L_\varkappa(s)| &> \frac{(\sigma - 1)^{\frac{5}{8}}}{c_2\log^{\frac{1}{2}}(2t)\log^{\frac{1}{8}}(3t)} \\ &> \frac{(\sigma - 1)^{\frac{5}{8}}}{c_3\log^{\frac{5}{8}}t},\end{aligned} \tag{1}\]
and so, using the final formula of the \Go{\Here-s-116}{preceding section},
\[\begin{aligned} |L_\varkappa(1 + ti)| &\geq |L_\varkappa(\sigma + ti)| - |L_\varkappa(\sigma + ti) - L_\varkappa(1 + ti)| \\ &> \frac{(\sigma - 1)^{\frac{5}{8}}}{c_3\log^{\frac{5}{8}}t} - c_1(\sigma - 1)\log^2 t \\ &= \frac{(\sigma - 1)^{\frac{5}{8}}}{c_3\log^{\frac{5}{8}}t}(1 - c_1c_3(\sigma - 1)^{\frac{3}{8}}\log^{\frac{21}{8}}t).\end{aligned}\]
Here I determine $\sigma$ by
\[c_1c_3(\sigma - 1)^{\frac{3}{8}}\log^{\frac{21}{8}}t = \frac{1}{2},\]
that is, I set
\[\sigma = 1 + \frac{1}{(2c_1c_3)^{\frac{8}{3}}}\frac{1}{\log^7 t},\]
which, if $c_1$ and $c_3$ are chosen greater than 1, is indeed less than 2 for all $t \geq 3$. This gives, with a suitable choice of $c_4 > 1$,
\FA{117-2}\[\begin{aligned} |L_\varkappa(1 + ti)| &> \frac{1}{c_4}\frac{1}{\log^{\frac{35}{8}}t}\frac{1}{\log^{\frac{5}{8}}t} \\ &= \frac{1}{c_4}\frac{1}{\log^5 t},\end{aligned} \tag{2}\]
and so
\[\frac{1}{L_\varkappa(1 + ti)} = O(\log^5 t).\]

\Pg{466}From \FR{117-2}{(2)} it follows further that for $t \geq 3$, $1 - \frac{1}{2c_1c_4}\frac{1}{\log^7 t} \leq \sigma \leq 1 + \frac{1}{2c_1c_4}\frac{1}{\log^7 t}$,
\[\begin{aligned} |L_\varkappa(s)| &\geq |L_\varkappa(1 + ti)| - |L_\varkappa(s) - L_\varkappa(1 + ti)| \\ &> \frac{1}{c_4}\frac{1}{\log^5 t} - |\sigma - 1|c_1\log^2 t \\ &\geq \frac{1}{c_4}\frac{1}{\log^5 t} - \frac{1}{2c_4}\frac{1}{\log^5 t} \\ &= \frac{1}{2c_4}\frac{1}{\log^5 t}.\end{aligned}\]
For $t \geq 3$, $1 + \frac{1}{2c_1c_4}\frac{1}{\log^7 t} \leq \sigma \leq 2$, we have by \FR{117-1}{(1)}
\[\begin{aligned} |L_\varkappa(s)| &> \frac{1}{(2c_1c_4)^{\frac{5}{8}}}\frac{1}{\log^{\frac{35}{8}}t}\frac{1}{c_3}\frac{1}{\log^{\frac{5}{8}}t} \\ &= \frac{1}{c_5}\frac{1}{\log^5 t};\end{aligned}\]
for $t \geq 3$, $\sigma \geq 2$, we have
\[\begin{aligned} \left|\frac{1}{L_\varkappa(s)}\right| &\leq \sum\limits_{n=1}^{\infty}\frac{1}{n^2}, \\ |L_\varkappa(s)| &> \frac{1}{c_6} \\ &> \frac{1}{c_6}\frac{1}{\log^5 t}.\end{aligned}\]

So we have found the following: For $t \geq 3$, $\sigma \geq 1 - \frac{1}{c_7}\frac{1}{\log^7 t}$, we have
\[|L_\varkappa(s)| > \frac{1}{c_8\log^5 t};\]
this means in particular that $L_\varkappa(s)$ does not vanish in that part of the plane, and, assuming $c_7 > 1$, we also have there
\[\begin{aligned} \left|\frac{L'_\varkappa(s)}{L_\varkappa(s)}\right| &< c_1c_8\log^7 t \\ &= c_9\log^7 t.\end{aligned}\]

Of course all the constants that occur can be chosen uniformly for all $\varkappa = 1, \cdots, h$. Then for $t \leq -3$, $\sigma \geq 1 - \frac{1}{c_7}\frac{1}{\log^7(-t)}$ we have
\[\left|\frac{L'_\varkappa(s)}{L_\varkappa(s)}\right| < c_9\log^7(-t),\]
since
\[\frac{L'_\varkappa(\sigma + ti)}{L_\varkappa(\sigma + ti)}\]
\Pg{467}is conjugate to a certain
\[\frac{L'_{\varrho}(\sigma - ti)}{L_{\varrho}(\sigma - ti)}.\]

\Sect{118}{§~118.\SourceMark{118}}{Properties of the function $K(s)$.}{§ 118. Properties of the function K(s).}

Let $K(s)$ denote the analytic function defined for $\sigma > 1$ by the Dirichlet series
\[\sum\limits_{p \equiv l} \frac{\log p}{p^s}.\]
For $\sigma > 1$ we have
\[\sum\limits_{p^m \equiv l} \frac{\log p}{p^{ms}} = - \frac{1}{h} \sum\limits_{\varkappa = 1}^{h} \frac{1}{\chi_{\varkappa}(l)} \frac{L'_{\varkappa}(s)}{L_{\varkappa}(s)};\]
the left-hand side differs from $K(s)$ by a function which for $\sigma > \frac{3}{4}$ (being a Dirichlet series absolutely convergent for $\sigma > \frac{1}{2}$) is
\[= O(1).\]
Thus the estimate of $\left| \frac{L'_{\varkappa}(s)}{L_{\varkappa}(s)} \right|$ found at the end of the \Go{\Here-s-117}{preceding section}, together with the non-vanishing of $L_{\varkappa}(1 + ti)$ and the known behavior at $s = 1$, tells us the following:

{\itshape 1. $K(s)$ has a pole of the first order at $s = 1$ with residue $\frac{1}{h}$.\par}

{\itshape 2. $K(s)$ is otherwise regular for $\sigma = 1$.\par}

{\itshape 3. There are two positive constants $c$ and $b$ such that for $|t| \geq 3$, $\sigma \geq 1 - \frac{1}{c} \frac{1}{\log^7 |t|}$ we have
\[|K(s)| < b \log^7 |t|.\]
\par}

\setcounter{footnote}{0}\PaperStart{29}{28. Prime number laws.}
\PartTitle{Chapter Twenty-Eight.}{Prime number laws.}

\Sect{119}{§~119.\SourceMark{119}}{Application of Cauchy's integral theorem and final formulas for $\Theta(x)$ and $\Pi(x)$.}{§ 119. Application of Cauchy's integral theorem and final formulas for Θ(x) and Π(x).}

Apart from the change in the residue to $\frac{1}{h}$ (compared with the earlier case), the function $K(s)$ thus satisfies exactly the conditions that \Pg{468}the function $\frac{\zeta'(s)}{\zeta(s)}$ satisfied by the theorem at the end of \Go{\Here-s-48}{§~48}, with the 9 still used there replaced here by the sharper 7 (a change made later for $\frac{\zeta'(s)}{\zeta(s)}$ in \Go{\Here-s-65}{§~65}); so in applying Cauchy's integral theorem as before and then passing to $\Theta(x)$ and $\Pi(x)$, everything stays the same except for the numerical factor $\frac{1}{h}$ that comes into the main term. Thus for all $\gamma > 8$ we have
\[\Theta(x) = \frac{1}{h} x + O\left(x e^{-\sqrt[\gamma]{\log x}}\right),\]
and for all $\gamma > 8$ we have
\[\begin{aligned} \Pi(x) &= \frac{1}{h} \int\limits_{2}^{x} \frac{du}{\log u} + O\left(x e^{-\sqrt[\gamma]{\log x}}\right) \\ &= \frac{1}{h} \operatorname{Li}(x) + O\left(x e^{-\sqrt[\gamma]{\log x}}\right) \\ &= \frac{1}{h} \sum\limits_{n = 2}^{x} \frac{1}{\log n} + O\left(x e^{-\sqrt[\gamma]{\log x}}\right).\end{aligned}\]

In fact, along the way, applying Cauchy's integral theorem word for word as before first gives, for all $\gamma > 8$,
\[\sum\limits_{\substack{p \equiv l \\ p \leq x}} \log p \log \frac{x}{p} = \frac{1}{h} x + O\left(x e^{-\sqrt[\gamma]{\log x}}\right),\]
from which everything else follows word for word as before, except for the factor $\frac{1}{h}$ that occurs throughout.

Of course the number 8 here can be replaced by the constant $U + 2$, where $U$ has the meaning given in \Go{\Here-s-65}{§~65}; for after all we can start from any cosine inequality in the sense used there.

\Sect{120}{§~120.\SourceMark{120}}{Interpretation of the result.}{§ 120. Interpretation of the result.}

It has now been proved that for every $q$ we have
\[\lim\limits_{x = \infty} \frac{\log^q x}{x} \left( \Pi(x) - \frac{1}{h} \operatorname{Li}(x) \right) = 0,\]
and, to a first approximation, \Pg{469}that
\[\begin{aligned} \Pi(x) &\sim \frac{1}{h} \operatorname{Li}(x) \\ &\sim \frac{1}{h} \frac{x}{\log x}.\end{aligned}\]
So the consequence stated at the end of \Go{\Here-s-10}{§~10} of the Introduction,
\[\lim\limits_{x = \infty} \frac{\pi_{\nu}(x)}{\pi_{\nu'}(x)} = 1,\]
has passed into the reader's hands.

So, for example, the numbers of primes $4y + 1$ and $4y + 3$ are asymptotically equal. In fact the example $k = 4$ is especially well suited to illustrating all the considerations in Book Two. There are then two characters with the corresponding series
\[\begin{aligned} L_1(s) &= 1 + \frac{1}{3^s} + \frac{1}{5^s} + \frac{1}{7^s} + \cdots, \\ L_2(s) &= 1 - \frac{1}{3^s} + \frac{1}{5^s} - \frac{1}{7^s} + \cdots.\end{aligned}\]
By the way, not one of the asymptotic laws is any easier to prove in the case $k = 4$ than in the general case, apart, of course, from the non-vanishing, trivial here, of the series
\[L_2(1) = 1 - \frac{1}{3} + \frac{1}{5} - \frac{1}{7} + \cdots.\]

\Sect{121}{§~121.\SourceMark{121}}{Consequences.}{§ 121. Consequences.}

In particular, from
\[\Pi(x) \sim \frac{1}{h} \frac{x}{\log x}\]
it follows that for $\varepsilon > 0$ we have
\[\Pi(x + \varepsilon x) - \Pi(x) \sim \frac{1}{h} \frac{\varepsilon x}{\log x},\]
so that the number of primes $ky + l$ between $x$ (excl.) and $(1 + \varepsilon)x$ (incl.) grows to infinity with $x$.

I also prove the following

\textbf{Theorem:} {\itshape For every character other than the principal character, every real $q$, and every real $t$,
\[\sum\limits_{p} \frac{\chi(p) \log^q p}{p^{1 + ti}}\]
is convergent.\par}

\Pg{470}In \Go{\Here-s-109}{§~109} boundedness was proved for $q = 1$, $t = 0$, and hence convergence for $q < 1$, $t = 0$. For $q < 0$ the assertion is trivial, since the series is absolutely convergent by \Go{\Here-s-4}{§~4} (series \FR{4-31}{(31)} and \FR{4-32}{(32)}).

\textbf{Proof:} We may assume $q > 0$ for the proof; proving the assertion for any $q$ proves it, of course, for every smaller $q$. If we set
\[\Chi(x) = \sum\limits_{p \leq x} \chi(p),\]
we get
\[\Chi(x) = \sum\limits_{l = 1}^{k} \chi(l) \, \Pi_l(x),\]
where $\Pi_l(x)$ is the number of primes $ky + l \leq x$, so with a fixed $\gamma$ (e.g. $\gamma = 8$) we have
\[\Chi(x) = \sum\limits_{l = 1}^{k} \chi(l)\Sic{22} \left( \frac{1}{h} \operatorname{Li}(x) + O\left(x e^{-\sqrt[\gamma]{\log x}}\right) \right);\]
indeed, for $(k, l) = 1$ we have
\[\Pi_l(x) = \frac{1}{h} \operatorname{Li}(x) + O\left(x e^{-\sqrt[\gamma]{\log x}}\right),\]
and for $(k, l) > 1$ we have
\[\chi(l) = 0.\]
It follows further that
\[\begin{aligned} \Chi(x) &= \frac{1}{h} \operatorname{Li}(x) \sum\limits_{l = 1}^{k} \chi(l)\Sic{23} + O\left(x e^{-\sqrt[\gamma]{\log x}}\right) \\ &= O\left(x e^{-\sqrt[\gamma]{\log x}}\right).\end{aligned}\]
For a given $q$, then, if we set
\[\Psi(x) = \sum\limits_{p \leq x} \chi(p) \log^q p,\]
we have for $x \geq 2$
\[\begin{aligned} \Psi(x) &= \sum\limits_{n = 2}^{x} (\Chi(n) - \Chi(n - 1)) \log^q n \\ &= \sum\limits_{n = 2}^{x} \Chi(n) (\log^q n - \log^q (n + 1)) + \Chi(x) \log^q ([x] + 1) \\ &= O\left(x e^{-\sqrt[\gamma]{\log x}} \sum\limits_{n = 2}^{x} (\log^q (n + 1) - \log^q n)\right) + O\left(x e^{-\sqrt[\gamma]{\log x}} \log^q x\right) \\ &= O\left(x e^{-\sqrt[\gamma]{\log x}} \log^q x\right),\end{aligned}\]
\Pg{471}of which I need only
\[\Psi(x) = O\left(\frac{x}{\log^2 x}\right).\]

We must prove that
\[\sum\limits_{n=1}^{\infty} \frac{\Psi(n) - \Psi(n-1)}{n^s}\]
converges for $\sigma = 1$. Indeed, there we have, for integers $v, w$ $(w \geq v \geq 2)$,
\[\begin{aligned} \sum\limits_{n=v}^{w} \frac{\Psi(n) - \Psi(n-1)}{n^s} &= \sum\limits_{n=v}^{w} \Psi(n) \left(\frac{1}{n^s} - \frac{1}{(n+1)^s}\right) - \frac{\Psi(v-1)}{v^s} + \frac{\Psi(w)}{(w+1)^s} \\ &= \sum\limits_{n=v}^{w} O\left(\frac{n}{\log^2 n}\right) O\left(\frac{1}{n^2}\right) + \frac{O\left(\frac{v}{\log^2 v}\right)}{v} + \frac{O\left(\frac{w}{\log^2 w}\right)}{w},\end{aligned}\]
which, since
\[\sum\limits_{n=2}^{\infty} \frac{1}{n \log^2 n}\]
converges, has limit $0$ for $v = \infty$, $w = \infty$.

Of course, by \Go{\Here-s-30}{§~30} we now have
\[\sum\limits_{p} \frac{\chi(p) \log^q p}{p^{1+ti}} = \lim_{\varepsilon=0} \sum\limits_{p} \frac{\chi(p) \log^q p}{p^{1+\varepsilon+ti}};\]
thus in particular for $t \gtreqless 0$ and integral $q \geq 0$, if $\sum\limits_{p,m}$ on the left is ordered by increasing $p^m$, we get on approaching from the right
\[\begin{aligned} \sum\limits_{p,m} \frac{\chi(p^m) \log^q p \cdot m^{q-1}}{p^{m(1+ti)}} &= \sum\limits_{p} \frac{\chi(p) \log^q p}{p^{1+ti}} + \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{\chi(p^m) \log^q p \cdot m^{q-1}}{p^{m(1+ti)}} \\ &= \lim_{s=1+ti} \sum\limits_{p} \frac{\chi(p) \log^q p}{p^s} + \lim_{s=1+ti} \sum\limits_{m=2}^{\infty} \sum\limits_{p} \frac{\chi(p^m) \log^q p \cdot m^{q-1}}{p^{ms}} \\ &= \lim_{s=1+ti} \sum\limits_{p,m} \frac{\chi(p^m) \log^q p \cdot m^{q-1}}{p^{ms}} \\ &= (-1)^q \lim_{s=1+ti} \frac{d^q}{ds^q} \log L(s),\end{aligned}\]
so if we write
\[\log L(s) = Z(s),\]
we \Pg{472}have
\[\sum\limits_{p,m} \frac{\chi(p^m) \log^q p \cdot m^{q-1}}{p^{m(1+ti)}} = (-1)^q Z^{(q)}(1+ti),\]
for example $(q = 1,\ t \gtreqless 0)$
\[\sum\limits_{p,m} \frac{\chi(p^m) \log p}{p^{m(1+ti)}} = -\frac{L'(1+ti)}{L(1+ti)},\]
and more specifically $(q = 1,\ t = 0)$
\[\sum\limits_{p,m} \frac{\chi(p^m) \log p}{p^m} = -\frac{L'(1)}{L(1)};\]
in \Go{\Here-s-109}{§~109} only boundedness, not convergence, had been proved for the series on the left.

\setcounter{footnote}{0}\PaperStart{30}{29. A function-theoretic proof of the non-vanishing of the real series L.}
\PartTitle{Chapter Twenty-Nine.}{A function-theoretic proof of the non-vanishing of the real series $L$.}

\Sect{122}{§~122.\SourceMark{122}}{Examining the Dirichlet series with coefficient $f(n) - L$.}{§ 122. Examining the Dirichlet series with coefficient f(n) - L.}

With tools from the theory of functions, the non-vanishing of the series
\[L = \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n}\]
corresponding to a real non-principal character can be proved even more simply (not more briefly, but with less artifice) than it was above in \Go{\Here-s-106}{§~106}.

As there, set
\[f(n) = \sum\limits_{d|n} \chi(d).\]
Then for $\sigma > 1$ we have
\[\sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s} \sum\limits_{n=1}^{\infty} \frac{1}{n^s} = \sum\limits_{n=1}^{\infty} \frac{f(n)}{n^s},\]
\Pg{473}and so for $\sigma > 1$,
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{f(n)}{n^s} &= L(s)\zeta(s) \\ &= \prod\limits_{p} \frac{1}{1 - \frac{\chi(p)}{p^s}} \prod\limits_{p} \frac{1}{1 - \frac{1}{p^s}}.\end{aligned}\]
If the primes $p$ are denoted by $p'$, $p''$, $p'''$ according as
\[\begin{aligned} \chi(p') &= 1, \\ \chi(p'') &= -1, \\ \chi(p''') &= 0,\end{aligned}\]
then for $\sigma > 1$ we have
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{f(n)}{n^s} &= \prod\limits_{p'} \frac{1}{1 - \frac{1}{p'^s}} \prod\limits_{p''} \frac{1}{1 + \frac{1}{p''^s}} \prod\limits_{p'} \frac{1}{1 - \frac{1}{p'^s}} \prod\limits_{p''} \frac{1}{1 - \frac{1}{p''^s}} \prod\limits_{p'''} \frac{1}{1 - \frac{1}{p'''^s}} \\ &= \prod\limits_{p'} \frac{1}{\left(1 - \frac{1}{p'^s}\right)^2} \prod\limits_{p''} \frac{1}{1 - \frac{1}{p''^{2s}}} \prod\limits_{p'''} \frac{1}{1 - \frac{1}{p'''^s}} \\ &= \prod\limits_{p'} \left(1 + \frac{1}{p'^s} + \frac{1}{p'^{2s}} + \cdots\right)^2 \prod\limits_{p''} \left(1 + \frac{1}{p''^{2s}} + \frac{1}{p''^{4s}} + \cdots\right) \prod\limits_{p'''} \left(1 + \frac{1}{p'''^s} + \frac{1}{p'''^{2s}} + \cdots\right),\end{aligned}\]
which makes evident the result worked out in \Go{\Here-s-106}{§~106},
\[\begin{aligned} f(n) &\geq 0, \\ f(q^2) &\geq 1 \qquad (q = 1, 2, 3, \cdots).\end{aligned}\]

If we set
\[\sum\limits_{n=1}^{x} \chi(n) = S(x),\]
then, since
\[S(x) = O(1),\]
we have
\[\sum\limits_{n=1}^{x} \frac{\chi(n)}{n} = L + O\left(\frac{1}{x}\right)\]
and
\[\begin{aligned} \sum\limits_{n=1}^{x} f(n) &= \sum\limits_{cd \leq x} \chi(c) \cdot 1 \\ &= \sum\limits_{c=1}^{\sqrt{x}} \chi(c) \left[\frac{x}{c}\right] + \sum\limits_{d=1}^{\sqrt{x}} \sum\limits_{c=1}^{\frac{x}{d}} \chi(c) - \sum\limits_{c=1}^{\sqrt{x}} \chi(c) \sum\limits_{d=1}^{\sqrt{x}} 1\end{aligned}\]
\Pg{474}\[\begin{aligned}{}&= \sum\limits_{c=1}^{\sqrt{x}} \chi(c) \frac{x}{c} + O \sum\limits_{c=1}^{\sqrt{x}} 1 + O \sum\limits_{d=1}^{\sqrt{x}} 1 + O(1 \cdot \sqrt{x}) \\ &= x\left(L + O\left(\frac{1}{\sqrt{x}}\right)\right) + O(\sqrt{x}) \\ &= Lx + O(\sqrt{x}), \\ \sum\limits_{n=1}^{x} (f(n) - L) &= O(\sqrt{x}).\end{aligned}\]

Thus by \Go{\Here-s-32}{§~32} the Dirichlet series
\[\sum\limits_{n=1}^{\infty} \frac{f(n) - L}{n^s},\]
which is absolutely convergent for $\sigma > 1$, converges for $s > \frac{1}{2}$ and hence for $\sigma > \frac{1}{2}$. For $\sigma > 1$, and hence for $\sigma > \frac{1}{2}$, it agrees with
\[L(s)\zeta(s) - L\zeta(s) = (L(s) - L(1))\zeta(s).\]

\Sect{123}{§~123.\SourceMark{123}}{Proof that $L \neq 0$.}{§ 123. Proof that L ≠0.}

Now if
\[L = 0,\]
then for $\sigma > \frac{1}{2}$ we would have
\[L(s)\zeta(s) = \sum\limits_{n=1}^{\infty} \frac{f(n)}{n^s},\]
and so for real $s > \frac{1}{2}$,
\[\begin{aligned} L(s)\zeta(s) &\geq \sum\limits_{q=1}^{\infty} \frac{1}{q^{2s}} \\ &= \zeta(2s).\end{aligned}\]
But as $s$ decreases to $\frac{1}{2}$, the limit on the left exists,
\[\lim_{s=\frac{1}{2}} L(s)\zeta(s) = L(\tfrac{1}{2})\zeta(\tfrac{1}{2}),\]
whereas on the right we have
\[\lim_{s=\frac{1}{2}} \zeta(2s) = +\infty.\]
So the only possibility is
\[L \neq 0.\]

\OpenPart{part-7}{\Pg{475}Part Seven.}{Theory of generalized zeta functions with applications to the prime number problem.}{Part Seven. Theory of generalized zeta functions with applications to the prime number problem}

\setcounter{footnote}{0}\PaperStart{31}{30. The possibility of continuation of the functions Lϰ(s) throughout the plane and the functional equation.}
\PartTitle{Chapter Thirty.}{The possibility of continuation of the functions $L_{\varkappa}(s)$ throughout the plane and the functional equation.}

\Sect{124}{§~124.\SourceMark{124}}{Proving the possibility of continuation by successive integration by parts.}{§ 124. Proving the possibility of continuation by successive integration by parts.}

Throughout, $k$ is given and fixed. The earlier theory of the zeta function tells us all about the possibility of continuation of the function
\[L_1(s) = \prod\limits_{p \mid k} \left(1 - \frac{1}{p^s}\right) \zeta(s)\]
corresponding to the principal character; $L_1(s)$ has a pole of the first order at the point $s = 1$ with residue $\frac{h}{k}$ and is regular everywhere else; that is,
\[(s - 1) L_1(s)\]
and
\[L_1(s) - \frac{\frac{h}{k}}{s - 1}\]
are entire functions.

For all the remaining functions $L_{\varkappa}(s)$ $(\varkappa = 2, \cdots, h)$, defined for $\sigma > 0$ by
\[\sum\limits_{n=1}^{\infty} \frac{\chi_{\varkappa}(n)}{n^s},\]
I assert the following

\textbf{Theorem:} {\itshape $L_{\varkappa}(s)$ $(\varkappa = 2, \cdots, h)$ is an entire transcendental function.\par}

\Pg{476}\textbf{Proof:} Since for $\sigma > 1$ we have
\[\begin{aligned} L_{\varkappa}(s) &= \sum\limits_{l=1}^{k-1} \chi_{\varkappa}(l) \sum\limits_{n=0}^{\infty} \frac{1}{(l + nk)^s} \\ &= \frac{1}{k^s} \sum\limits_{l=1}^{k-1} \chi_{\varkappa}(l) \sum\limits_{n=0}^{\infty} \frac{1}{\left(n + \frac{l}{k}\right)^s},\end{aligned}\]
it is obviously enough to prove the following: For every fixed $\vartheta$, with $0 \leq \vartheta < 1$, the series
\[\sum\limits_{n=1}^{\infty} \frac{1}{(n + \vartheta)^s},\]
which is absolutely convergent in the half-plane $\sigma > 1$ and uniformly convergent in the half-plane $\sigma > 1 + \delta$ $(\delta > 0)$, defines a function $\mathfrak{z}(s)$ that has a pole of the first order at $s = 1$ with residue $1$ and is regular everywhere else in the plane. For then
\[\sum\limits_{n=1}^{\infty} \frac{1}{\left(n + \frac{l}{k}\right)^s}\]
has this property for every $l$ in question; thus $L_{\varkappa}(s)$ is regular everywhere, with the possible exception of $s = 1$; but by
\[\sum\limits_{l=1}^{k-1} \chi_{\varkappa}(l) = 0\]
(or by what we already know) this point too is a regular point.

So to begin with $\mathfrak{z}(s)$ is regular for $\sigma > 1$ and is defined by the series
\[\mathfrak{z}(s) = \sum\limits_{n=1}^{\infty} \frac{1}{(n + \vartheta)^s}.\]

Now for $s \neq 1$, $n = 1, 2, 3, \cdots$, we have
\[\begin{aligned} -s \int \frac{u\,du}{(n + \vartheta + u)^{s+1}} &= \frac{u}{(n + \vartheta + u)^s} - \int \frac{du}{(n + \vartheta + u)^s} \\ &= \frac{u}{(n + \vartheta + u)^s} + \frac{1}{s - 1} \frac{1}{(n + \vartheta + u)^{s-1}}, \\ -s \int\limits_0^1 \frac{u\,du}{(n + \vartheta + u)^{s+1}} &= \frac{1}{(n + \vartheta + 1)^s} - \frac{1}{s - 1} \left(\frac{1}{(n + \vartheta)^{s-1}} - \frac{1}{(n + \vartheta + 1)^{s-1}}\right),\end{aligned}\]
\Pg{477}so for $\sigma > 1$,
\FA{124-1}\[-s \sum\limits_{n=1}^{\infty} \int\limits_0^1 \frac{u\,du}{(n + \vartheta + u)^{s+1}} = \mathfrak{z}(s) - \frac{1}{(\vartheta + 1)^s} - \frac{1}{s - 1} \frac{1}{(\vartheta + 1)^{s-1}}. \tag{1}\]
The left-hand side of \FR{124-1}{(1)} represents a function regular for $\sigma > 0$, since for $\sigma > \delta$ $(\delta > 0)$ the series converges uniformly by
\[\left| \int\limits_0^1 \frac{u\,du}{(n + \vartheta + u)^{s+1}} \right| \leq \frac{1}{n^{\sigma+1}};\]
hence the right-hand side is regular for $\sigma > 0$, and so is
\[\mathfrak{z}(s) - \frac{1}{s - 1} \frac{1}{(\vartheta + 1)^{s-1}},\]
and therefore so is
\[\mathfrak{z}(s) - \frac{1}{s - 1}.\]

Next we get
\[\begin{aligned} \int \frac{u\,du}{(n + \vartheta + u)^{s+1}} &= \frac{u^2}{2(n + \vartheta + u)^{s+1}} + \frac{s + 1}{2} \int \frac{u^2\,du}{(n + \vartheta + u)^{s+2}}, \\ \int\limits_0^1 \frac{u\,du}{(n + \vartheta + u)^{s+1}} &= \frac{1}{2(n + \vartheta + 1)^{s+1}} + \frac{s + 1}{2} \int\limits_0^1 \frac{u^2\,du}{(n + \vartheta + u)^{s+2}},\end{aligned}\]
and so, at first for $\sigma > 0$,
\[\mathfrak{z}(s) - \frac{1}{(\vartheta + 1)^s} - \frac{1}{s - 1} \frac{1}{(\vartheta + 1)^{s-1}} = -\frac{s}{2} \left(\mathfrak{z}(s + 1) - \frac{1}{(\vartheta + 1)^{s+1}}\right) - \frac{s(s + 1)}{2} \sum\limits_{n=1}^{\infty} \int\limits_0^1 \frac{u^2\,du}{(n + \vartheta + u)^{s+2}}.\]
On the right, the first term is regular for $\sigma > -1$ by the result of the preceding step; the second term is also regular there by
\[\left| \int\limits_0^1 \frac{u^2\,du}{(n + \vartheta + u)^{s+2}} \right| \leq \frac{1}{n^{\sigma+2}}.\]
Hence
\[\mathfrak{z}(s) - \frac{1}{s - 1}\]
is regular for $\sigma > -1$.

In general this gives, for each integer $q \geq 0$, the identity
\[\begin{aligned}{}&\mathfrak{z}(s) - \frac{1}{(\vartheta + 1)^s} - \frac{1}{s - 1} \frac{1}{(\vartheta + 1)^{s-1}} = -\frac{s}{2!} \left(\mathfrak{z}(s + 1) - \frac{1}{(\vartheta + 1)^{s+1}}\right) \\ &- \frac{s(s + 1)}{3!} \left(\mathfrak{z}(s + 2) - \frac{1}{(\vartheta + 1)^{s+2}}\right) - \cdots - \frac{s(s + 1) \cdots (s + q)}{(q + 2)!} \left(\mathfrak{z}(s + q + 1) - \frac{1}{(\vartheta + 1)^{s+q+1}}\right) \\ &- \frac{s(s + 1) \cdots (s + q + 1)}{(q + 2)!} \sum\limits_{n=1}^{\infty} \int\limits_0^1 \frac{u^{q+2}\,du}{(n + \vartheta + u)^{s+q+2}},\end{aligned}\]
valid at first in the domain $\sigma > 1$. \Pg{478}Suppose it has already been proved that $(s - 1)\mathfrak{z}(s)$ is regular for $\sigma > -q$. Then by
\[\left| \int\limits_0^1 \frac{u^{q+2}\,du}{(n + \vartheta + u)^{s+q+2}} \right| \leq \frac{1}{n^{\sigma+q+2}}\]
this identity shows that $(s - 1)\mathfrak{z}(s)$ is regular for $\sigma > -q - 1$. Hence $(s - 1)\mathfrak{z}(s)$, and so also
\[\mathfrak{z}(s) - \frac{1}{s - 1},\]
is an entire function; consequently so is
\[L_{\varkappa}(s)\]
for $\varkappa = 2, \cdots, h$, and the theorem stated at the beginning of this section is proved.

\Sect{125}{§~125.\SourceMark{125}}{Dividing all characters into two classes.}{§ 125. Dividing all characters into two classes.}

We now divide, on quite a different basis from before, all $h$ characters
\[\chi_1(n), \cdots, \chi_h(n)\]
into two classes, called primitive and \Example{145}imprimitive characters.

Let $\chi(n)$ be a character modulo $k$, and $K$ a proper divisor of $k$:
\[K \mid k,\ K < k.\]
Then to each residue class modulo $K$ there correspond several, namely $\frac{k}{K}$, residue classes modulo $k$. A residue class modulo $k$ relatively prime to $k$ is part of a residue class modulo $K$ relatively prime to $K$; every residue class modulo $K$ not relatively prime to $K$ splits entirely into residue classes modulo $k$ not relatively prime to $k$. But the other way around, the numbers in a residue class modulo $K$ relatively prime to $K$ need not all be relatively prime to $k$. \Pg{479}Example: $k = 15$, $K = 5$, residue class $z \equiv 2 \pmod{5}$; here 2 and 7 are relatively prime to 15, but 12 is not. In any case, in every residue class modulo $K$ relatively prime to $K$,
\[z \equiv K_0 \pmod{K},\]
there are numbers relatively prime to $k$; for if $p, p', \cdots$ denote the prime factors of $k$, if any, that do not divide $K$, then the congruences
\[\begin{aligned} z &\equiv K_0 \pmod{K}, \\ z &\equiv 1 \pmod{pp' \cdots}\end{aligned}\]
are compatible, and every number $z$ so determined is relatively prime to $k$.

Each residue class modulo $K$, as we said, gives several residue classes modulo $k$; the numbers in the given residue class modulo $K$ split into \Example{154}full residue classes modulo $k$, which may or may not be relatively prime to $k$. Moreover, as we proved, the first category is present if and only if the given residue class modulo $K$ is relatively prime to $K$; in that case, among the numbers $n$ in the residue class modulo $K$, some have
\[(n, k) > 1,\]
that is,
\[\chi(n) = 0,\]
and others have
\[(n, k) = 1,\]
that is,
\[|\chi(n)| = 1,\]
but it is not always\footnote{Of course we can have $|\chi(n)| = 1$ throughout, namely when $K$ contains every prime factor of $k$.} the case that
\[\chi(n) = 0.\]
Now if $\chi(n)$ has one and the same value for all those numbers that are relatively prime to $k$, we say that $\chi(n)$ is an imprimitive character modulo $k$. The precise definition --- a little difficult to take in --- is thus as follows:

\textbf{Definition:} {\itshape $\chi(n)$ is called an imprimitive character modulo $k$ if there is a proper divisor $K$ of $k$ such that whenever
\[n \equiv n' \pmod{K}, \ (n, k) = 1, \ (n', k) = 1\]
we have
\[\chi(n) = \chi(n').\]
Otherwise --- if there is no such $K$ --- $\chi(n)$ is called a \Example{33}primitive character modulo $k$.\par}

\Pg{480}\textbf{Examples:} 1. Let $k = 1$. 1 has no proper divisor; so the --- only --- character (which is also the principal character) is a primitive character.

2. Let $k > 1$. Then the principal character is imprimitive; for $K = 1$ has the property that for
\[\begin{gathered} n \equiv n' \pmod{1}, \ (n, k) = 1, \ (n', k) = 1 \\ \chi(n) = \chi(n');\end{gathered}\]
indeed, for $(n, k) = 1$, $(n', k) = 1$, we have
\[\begin{aligned} \chi(n) &= 1, \\ \chi(n') &= 1.\end{aligned}\]

3. Let $k$ be any prime. Then every character other than the principal character is primitive. For otherwise we would have $K = 1$ and so, for $(n, k) = 1$, $(n', k) = 1$,
\[\chi(n) = \chi(n'),\]
that is, for $(n, k) = 1$,
\[\begin{aligned} \chi(n) &= \chi(1) \\ &= 1.\end{aligned}\]

4. Let $k = 8$. Then the character
\[\chi(n) = 0, 1, 0, -1, 0, 1, 0, -1 \text{ for } n \equiv 0, 1, 2, 3, 4, 5, 6, 7 \pmod{8}\]
is imprimitive. For $K = 4$ has this property: Given
\[n \equiv n' \pmod{4}, \ (n, 8) = 1, \ (n', 8) = 1,\]
we have
\[\chi(n) = \chi(n');\]
indeed,
\[\begin{aligned} \chi(1) &= \chi(5), \\ \chi(3) &= \chi(7).\end{aligned}\]

Every imprimitive character $\chi(n)$ modulo $k$, where the proper divisor $K$ of $k$ has the property in question, namely that for
\[\begin{gathered} n \equiv n' \pmod{K}, \ (n, k) = 1, \ (n', k) = 1 \\ \chi(n) = \chi(n'),\end{gathered}\]
gives rise by the following supplementary definition to a definite character $\Chi(n)$ modulo $K$. Define:

1. For every number $n$ in every residue class modulo $K$ not relatively prime to $K$, set
\[\Chi(n) = 0.\]

\Pg{481}2. For every number $n$ in a residue class modulo $K$ relatively prime to $K$, $\Chi(n) =$ the common value of $\chi(n)$ for all numbers relatively prime to $k$ that belong to that residue class.\footnote{As we saw above, there are such numbers.}

Then $\Chi(n)$ is a character modulo $K$. For first, obviously,
\[\Chi(n) = \Chi(n') \text{ for } n \equiv n' \pmod{K};\]
second, obviously,
\[\begin{aligned} \Chi(1) &= 1 \\ &\neq 0.\end{aligned}\]
Third, for arbitrary $n_1$, $n_2$, we have
\[\Chi(n_1 n_2) = \Chi(n_1) \Chi(n_2).\]
For if $n_1 n_2$ is not relatively prime to $K$, both sides are $0$. If on the other hand
\[(n_1, K) = 1\]
and
\[(n_2, K) = 1,\]
choose $n_3$ so that
\[n_3 \equiv n_1 \pmod{K}, \ (n_3, k) = 1,\]
and $n_4$ so that
\[n_4 \equiv n_2 \pmod{K}, \ (n_4, k) = 1;\]
then
\[n_3 n_4 \equiv n_1 n_2 \pmod{K}, \ (n_3 n_4, k) = 1,\]
and so
\[\begin{aligned} \Chi(n_1 n_2) &= \chi(n_3 n_4) \\ &= \chi(n_3) \chi(n_4) \\ &= \Chi(n_1) \Chi(n_2).\end{aligned}\]

If $\chi(n)$ is an imprimitive character modulo $k$, there may be several proper divisors $K_\nu (\nu = 1, 2, \cdots)$ with this property: For
\[n \equiv n' \pmod{K_\nu}, \ (n, k) = 1, \ (n', k) = 1\]
we have
\[\chi(n) = \chi(n').\]
Among all such $K_\nu$ there is a smallest one; for this smallest $K_\nu = K$ we now have the following

\textbf{Theorem:} {\itshape The character modulo $K$ denoted above by $\Chi(n)$ is a primitive character modulo $K$.\footnote{By the way, one can also prove that only for this one divisor of $k$ is the corresponding $\Chi(n)$ primitive. But we do not need that.}\par}

\Pg{482}\textbf{Proof:} Otherwise there would be a proper divisor $K'$ of $K$ such that for
\[\begin{gathered} n \equiv n' \pmod{K'}, \ (n, K) = 1, \ (n', K) = 1 \\ \Chi(n) = \Chi(n').\end{gathered}\]
From this it would follow that for
\[n \equiv n' \pmod{K'}, \ (n, k) = 1, \ (n', k) = 1\]
we have
\[\begin{aligned} \Chi(n) &= \Chi(n'), \\ \chi(n) &= \chi(n');\end{aligned}\]
so $K$ would not be the smallest divisor of $k$ with the property in question.

Thus every imprimitive character modulo $k$ belongs to a definite primitive character modulo $K$, if $K$ denotes that least divisor.

The principal character modulo $k$ belongs to the character modulo $K = 1$. Every other imprimitive character modulo $k$ leads to a $K > 1$, and the character it gives modulo this $K$, for which $\Chi(n)$ is a primitive character, is certainly not the principal character.

Now let
\[L_\varkappa(s) = \sum\limits_{n=1}^{\infty} \frac{\chi_\varkappa(n)}{n^s}\]
be the function corresponding to the character $\chi(n) = \chi_\varkappa(n)$; it is now more convenient to include the characters in the notation by writing
\[L(s, \chi),\]
and only when there is no danger of misunderstanding to write simply, as before,
\[L(s).\]

If $\bar{\chi}$ denotes the conjugate character to $\chi$, it is obvious from symmetry that if $\chi$ is primitive, $\bar{\chi}$ is primitive, and if $\chi$ is imprimitive and belongs to $K$, then $\bar{\chi}$ is imprimitive and also belongs to $K$, in such a way that the conjugate character to $\Chi$, $\bar{\Chi}$, corresponds to $\bar{\chi}$.

If $\chi(n)$ is an imprimitive character modulo $k$ and belongs to $K$, then obviously for $\sigma > 1$ we have
\[\begin{aligned} L(s, \chi) &= \prod\limits_{p} \frac{1}{1 - \frac{\chi(p)}{p^s}} \\ &= \prod\limits_{p} \frac{1}{1 - \frac{\Chi(p)}{p^s}} \prod\limits_{p|k} \left(1 - \frac{\Chi(p)}{p^s}\right) \\ &= \prod\limits_{p|k} \left(1 - \frac{\Chi(p)}{p^s}\right) \sum\limits_{n=1}^{\infty} \frac{\Chi(n)}{n^s},\end{aligned}\]
\Pg{483}and hence
\[=\prod\limits_{\nu=1}^{\mathfrak{c}}\left(1-\frac{\varepsilon_\nu}{p_\nu^s}\right)L_0(s,X),\]
where $L_0(s,X)$ denotes one of our $L$-functions modulo $K$, the one belonging to the primitive character $X(n)$ modulo $K$, and the product in front contains exactly as many factors as there are primes that divide $k$ but not $K$. (For the prime factors of $K$ we have $X(p)=0$, so there is no need to include the corresponding factor.) Here the $p_\nu$ are primes, the $\varepsilon_\nu$ roots of unity. $\mathfrak{c}$ can also be $=0$, namely when $K$ contains all the prime factors of $k$; then the product means $1$.

This reduces the theory of the functions $L(s,\chi)$ to that of these functions with a primitive character. For $k=1$ this is settled by $\zeta(s)$. So we are entitled to assume now that in
\[\begin{aligned}L(s)&=L(s,\chi)\\&=\sum\limits_{n=1}^{\infty}\frac{\chi(n)}{n^s},\end{aligned}\]
$k>1$ and $\chi(n)$ is a primitive character and hence certainly not the principal character. Eo ipso we have $k\geq 3$ here.

\Sect{126}{§~126.\SourceMark{126}}{Lemma on primitive characters.}{§ 126. Lemma on primitive characters.}

\textbf{Theorem:} {\itshape Let $\chi(n)$ be a primitive character modulo $k$ and suppose
\[(k,m)>1.\]
Then
\[\sum\limits_{n=1}^{k}\chi(n)e^{\frac{2\pi mni}{k}}=0,\]
that is, setting
\[e^{\frac{2\pi mi}{k}}=\eta,\]
we have
\[\sum\limits_{n=1}^{k}\chi(n)\eta^n=0.\]
\par}

The hypotheses require, among other things, that
\[k>2\]
\Pg{484}and that $\chi(n)$ not be the principal character. For
\[k\mid m\]
the assertion is not new, but is equivalent to the familiar formula
\[\sum\limits_{n=1}^{k}\chi(n)=0.\]

\textbf{Proof:} By hypothesis there is a $K$ such that both
\[K\mid k,\ K<k\]
and
\[\eta^K=1\]
hold.

Let
\FA{126-1}\[(r,k)=1. \tag{1}\]
Then, since $nr$ runs through a complete residue system modulo $k$ as $n$ does, we have
\[\begin{aligned}\sum\limits_{n=1}^{k}\chi(n)\eta^n&=\sum\limits_{n=1}^{k}\chi(nr)\eta^{nr}\\&=\chi(r)\sum\limits_{n=1}^{k}\chi(n)\eta^{nr}.\end{aligned}\]
Suppose that in addition to \FR{126-1}{(1)} we have
\[r\equiv 1\pmod{K}.\]
Then
\FA{126-2}\[\begin{gathered}\eta^r=\eta,\\\sum\limits_{n=1}^{k}\chi(n)\eta^n=\chi(r)\sum\limits_{n=1}^{k}\chi(n)\eta^n,\\(1-\chi(r))\sum\limits_{n=1}^{k}\chi(n)\eta^n=0.\end{gathered} \tag{2}\]

Now suppose
\FA{126-3}\[\sum\limits_{n=1}^{k}\chi(n)\eta^n\neq 0; \tag{3}\]
I will show that $\chi(n)$ would then be an imprimitive character modulo $k$, and this proves the theorem. From \FR{126-3}{(3)} it follows by \FR{126-2}{(2)} that
\[\chi(r)=1\]
for
\[(r,k)=1,\ r\equiv 1\pmod{K}.\]

I claim that for
\[n\equiv n'\pmod{K},\ (n,k)=1,\ (n',k)=1\]
\Pg{485}we would have
\[\chi(n)=\chi(n').\]
Indeed, choose $n_1$ so that
\[nn_1\equiv 1\pmod{k}.\]
Then
\[\begin{aligned}(n_1,k)&=1,\$nn_1,k)&=1,\\nn_1&\equiv 1\pmod{K}.\end{aligned}\]
$nn_1$ is therefore an $r$ in the above sense; hence
\[\begin{aligned}\chi(nn_1)&=1,\\\chi(n)\chi(n_1)&=1.\end{aligned}\]
Likewise,
\[(n'n_1,k)=1\]
and
\[\begin{aligned}n'n_1&\equiv nn_1\pmod{K}\\&\equiv 1\pmod{K},\end{aligned}\]
so $n'n_1$ is an $r$:
\[\begin{aligned}\chi(n'n_1)&=1,\\\chi(n')\chi(n_1)&=1\\&=\chi(n)\chi(n_1),\\\chi(n)&=\chi(n').\end{aligned}\]
Thus $\chi(n)$ would be an imprimitive character, and the theorem is proved.

As for the sum
\[\sum\limits_{n=1}^{k}\chi(n)e^{\frac{2\pi mni}{k}}\]
with primitive $\chi(n)$ and those $m$ for which
\[(k,m)=1,\]
we have
\[\begin{aligned}\sum\limits_{n=1}^{k}\chi(n)e^{\frac{2\pi mni}{k}}&=\frac{1}{\chi(m)}\sum\limits_{n=1}^{k}\chi(mn)e^{\frac{2\pi mni}{k}}\\&=\bar{\chi}(m)\sum\limits_{n=1}^{k}\chi(n)e^{\frac{2\pi ni}{k}},\end{aligned}\]
where
\[\sum\limits_{n=1}^{k}\chi(n)e^{\frac{2\pi ni}{k}}\]
is a constant $\tau(k,\chi)$ determined by $k$ and $\chi$ alone.

\Pg{486}Thus in all cases, whether or not $k$ is relatively prime to $m$, we have
\[\sum\limits_{n=1}^{k}\chi(n)e^{\frac{2\pi mni}{k}}=\bar{\chi}(m)\tau(k,\chi),\]
since in the case
\[(k,m)>1\]
the factor satisfies
\[\bar{\chi}(m)=0.\]

\Sect{127}{§~127.\SourceMark{127}}{The functions $\Psi(x,\chi)$.}{§ 127. The functions Ψ(x,χ).}

I first recall the identity proved in \Go{\Here-s-69}{§~69} for the purpose at hand, valid for $x>0$, $\alpha\gtreqless 0$:
\FA{127-1}\[\sum\limits_{m=-\infty}^{\infty}e^{-(m+\alpha)^2\pi x}=\frac{1}{\sqrt{x}}\sum\limits_{m=-\infty}^{\infty}e^{-\frac{m^2\pi}{x}}\cos(2m\pi\alpha). \tag{1}\]
I call the left-hand side $\psi_1(\alpha,x)$:
\[\psi_1(\alpha,x)=\sum\limits_{m=-\infty}^{\infty}e^{-(m+\alpha)^2\pi x}.\]

I further define, again for $x>0$, $\alpha\gtreqless 0$, the function $\psi_2(\alpha,x)$ by the series
\[\psi_2(\alpha,x)=\sum\limits_{m=-\infty}^{\infty}(m+\alpha)e^{-(m+\alpha)^2\pi x},\]
which is obviously convergent there.

With $x$ fixed, this series converges uniformly on every finite segment of the $\alpha$-axis, since on any given finite segment of the $\alpha$-axis, for all $m$ sufficiently large in absolute value,
\[|(m+\alpha)e^{-(m+\alpha)^2\pi x}|<2|m|e^{-\left(\frac{m}{2}\right)^2\pi x}.\]
Hence
\[\psi_2(\alpha,x)=-\frac{1}{2\pi x}\frac{\partial}{\partial\alpha}\psi_1(\alpha,x).\]

The right-hand side of \FR{127-1}{(1)} can also be differentiated term by term with respect to $\alpha$, since the resulting series
\[\sum\limits_{m=-\infty}^{\infty}e^{-\frac{m^2\pi}{x}}(-2m\pi\sin(2m\pi\alpha))\]
converges uniformly on every segment of the $\alpha$-axis by
\[|\sin(2m\pi\alpha)|\leq 1.\]
\Pg{487}Hence
\[\begin{aligned} \psi_2(\alpha, x) &= -\frac{1}{2\pi x}(-2\pi)\frac{1}{\sqrt{x}}\sum\limits_{m=-\infty}^{\infty} m e^{-\frac{m^2\pi}{x}}\sin(2m\pi\alpha) \\ &= \frac{1}{x\sqrt{x}}\sum\limits_{m=-\infty}^{\infty} m e^{-\frac{m^2\pi}{x}}\sin(2m\pi\alpha),\end{aligned}\]
and so, since the summand is an even function of $m$ and vanishes for $m = 0$,
\[\psi_2(\alpha, x) = \frac{2}{x\sqrt{x}}\sum\limits_{m=1}^{\infty} m e^{-\frac{m^2\pi}{x}}\sin(2m\pi\alpha).\]

Now let $k > 1$ and let $\chi(n)$ be a primitive character modulo $k$. The whole investigation that follows takes a different course according as
\[\chi(k-1) = 1\]
or
\[\chi(k-1) = -1;\]
one of these two cases must occur, since
\[\begin{aligned} (\chi(k-1))^2 &= \chi((k-1)^2) \\ &= \chi(k^2 - 2k + 1) \\ &= \chi(1) \\ &= 1.\end{aligned}\]

For $x > 0$ and each such $\chi(n)$, let a function of $x$ be defined by the obviously convergent series
\[\begin{aligned} \Psi(x) = \Psi(x, \chi) &= 2\sum\limits_{m=1}^{\infty}\chi(m) e^{-\frac{m^2\pi x}{k}} & &\text{for } \chi(k-1) = 1, \\ \Psi(x) = \Psi(x, \chi) &= 2\sum\limits_{m=1}^{\infty}\chi(m) m e^{-\frac{m^2\pi x}{k}} & &\text{for } \chi(k-1) = -1.\end{aligned}\]
This function is certainly not identically $0$, since for large $x$ the first term predominates.

Now $\Psi(x, \chi)$ satisfies a functional equation, and in deriving it we must treat the two cases separately.

I first point out that if $\chi(n)$ is primitive, so is $\bar{\chi}(n)$, and that, since the value is real,
\[\bar{\chi}(k-1) = \chi(k-1).\]

\Pg{488}If for $m \leq 0$ the symbol $\chi(m)$ is given the meaning fixed by the residue class modulo $k$, the alternatives above can also be written
\[\chi(-1) = \pm 1.\]
In view of
\[\begin{aligned} \chi(0) &= \chi(k) \\ &= 0, \\ \chi(-m) &= \chi(-1)\chi(m),\end{aligned}\]
the defining equations for $\Psi(x)$ can then also be written as follows:
\[\begin{aligned} \Psi(x) = \Psi(x, \chi) &= \sum\limits_{m=-\infty}^{\infty}\chi(m) e^{-\frac{m^2\pi x}{k}} & &\text{for } \chi(-1) = 1, \\ \Psi(x) = \Psi(x, \chi) &= \sum\limits_{m=-\infty}^{\infty}\chi(m) m e^{-\frac{m^2\pi x}{k}} & &\text{for } \chi(-1) = -1;\end{aligned}\]
indeed, in the first case $\chi(m)$, and in the second $m\chi(m)$, is an even function of $m$ that vanishes for $m = 0$.

1. Let
\[\chi(-1) = 1.\]
Then
\[\begin{aligned} \Psi(x, \chi) &= \sum\limits_{n=1}^{k}\chi(n)\sum\limits_{\lambda=-\infty}^{\infty} e^{-\frac{(n+\lambda k)^2\pi x}{k}} \\ &= \sum\limits_{n=1}^{k}\chi(n)\sum\limits_{\lambda=-\infty}^{\infty} e^{-\left(\lambda+\frac{n}{k}\right)^2\pi k x} \\ &= \sum\limits_{n=1}^{k}\chi(n)\psi_1\left(\frac{n}{k}, kx\right),\end{aligned}\]
so by the functional equation for $\psi_1$ we have
\[\begin{aligned} \Psi(x, \chi) &= \sum\limits_{n=1}^{k}\chi(n)\frac{1}{\sqrt{kx}}\sum\limits_{m=-\infty}^{\infty} e^{-\frac{m^2\pi}{kx}}\cos\left(\frac{2nm\pi}{k}\right) \\ &= \frac{1}{\sqrt{kx}}\sum\limits_{n=1}^{k}\chi(n)\left(1 + 2\sum\limits_{m=1}^{\infty} e^{-\frac{m^2\pi}{kx}}\cos\left(\frac{2nm\pi}{k}\right)\right),\end{aligned}\]
\Pg{489}and hence, taking the vanishing sum into account,
\[\begin{aligned} \sum\limits_{n=1}^{k}\chi(n) &= 0 \\ \Psi(x, \chi) &= \frac{2}{\sqrt{kx}}\sum\limits_{n=1}^{k}\chi(n)\sum\limits_{m=1}^{\infty} e^{-\frac{m^2\pi}{kx}}\cos\left(\frac{2nm\pi}{k}\right) \\ &= \frac{2}{\sqrt{kx}}\sum\limits_{m=1}^{\infty} e^{-\frac{m^2\pi}{kx}}\sum\limits_{n=1}^{k}\chi(n)\cos\left(\frac{2nm\pi}{k}\right).\end{aligned}\]
Now
\[\sum\limits_{n=1}^{k}\chi(n)\sin\left(\frac{2nm\pi}{k}\right) = 0,\]
since by
\[\begin{aligned} \chi(k-n) &= \chi(-n) \\ &= \chi(-1)\chi(n) \\ &= \chi(n)\end{aligned}\]
the terms $n$ and $k - n$ cancel and since the term $n = \frac{k}{2}$, present when $k$ is even, vanishes in any case. Thus
\[\Psi(x, \chi) = \frac{2}{\sqrt{kx}}\sum\limits_{m=1}^{\infty} e^{-\frac{m^2\pi}{kx}}\sum\limits_{n=1}^{k}\chi(n) e^{\frac{2nm\pi i}{k}},\]
and consequently, by the result of the \Go{\Here-s-126}{preceding section}, writing $\tau(\chi)$ for short in place of $\tau(k, \chi)$, we have
\[\begin{aligned} \Psi(x, \chi) &= \frac{2\tau(\chi)}{\sqrt{kx}}\sum\limits_{m=1}^{\infty}\bar{\chi}(m) e^{-\frac{m^2\pi}{kx}} \\ &= \frac{\tau(\chi)}{\sqrt{kx}}\Psi\left(\frac{1}{x}, \bar{\chi}\right) \\ &= \frac{\varepsilon(\chi)}{\sqrt{x}}\Psi\left(\frac{1}{x}, \bar{\chi}\right),\end{aligned}\]
where
\[\varepsilon(\chi) = \frac{\tau(\chi)}{\sqrt{k}}\]
is a constant independent of $x$. I claim that its absolute value is $1$. Applying the functional equation we have found to
\[\Psi(x, \bar{\chi})\]
\Pg{490}gives
\[\Psi(x, \bar{\chi}) = \frac{\varepsilon(\bar{\chi})}{\sqrt{x}}\Psi\left(\frac{1}{x}, \chi\right),\]
so if we replace $x$ here by $\frac{1}{x}$, we have
\[\Psi\left(\frac{1}{x}, \bar{\chi}\right) = \varepsilon(\bar{\chi})\sqrt{x}\,\Psi(x, \chi),\]
and hence
\[\begin{aligned} \Psi(x, \chi) &= \frac{\varepsilon(\chi)}{\sqrt{x}}\varepsilon(\bar{\chi})\sqrt{x}\,\Psi(x, \chi) \\ &= \varepsilon(\chi)\varepsilon(\bar{\chi})\Psi(x, \chi).\end{aligned}\]
Thus, since $\Psi(x, \chi)$ is not identically $0$,
\[\varepsilon(\chi)\varepsilon(\bar{\chi}) = 1.\]
Now $\varepsilon(\bar{\chi})$ is the conjugate of $\varepsilon(\chi)$: for
\[\begin{aligned} \tau(\chi) &= \sum\limits_{n=1}^{k}\chi(n) e^{\frac{2\pi n i}{k}} \\ &= \sum\limits_{n=1}^{k}\chi(n)\cos\frac{2n\pi}{k}\end{aligned}\]
is the conjugate of
\[\begin{aligned} \sum\limits_{n=1}^{k}\bar{\chi}(n)\cos\frac{2n\pi}{k} &= \sum\limits_{n=1}^{k}\bar{\chi}(n) e^{\frac{2\pi n i}{k}} \\ &= \tau(\bar{\chi}),\end{aligned}\]
and
\[\begin{aligned} \varepsilon(\chi) &= \frac{\tau(\chi)}{\sqrt{k}}, \\ \varepsilon(\bar{\chi}) &= \frac{\tau(\bar{\chi})}{\sqrt{k}}.\end{aligned}\]
Hence
\[\begin{aligned} 1 &= \varepsilon(\chi)\varepsilon(\bar{\chi}) \\ &= |\varepsilon(\chi)|^2\Sic{24},\end{aligned}\]
as claimed.

2. Let
\[\chi(-1) = -1.\]
Then
\[\begin{aligned} \Psi(x, \chi) &= \sum\limits_{n=1}^{k}\chi(n)\sum\limits_{\lambda=-\infty}^{\infty}(n + \lambda k) e^{-\frac{(n+\lambda k)^2\pi x}{k}} \\ &= k\sum\limits_{n=1}^{k}\chi(n)\sum\limits_{\lambda=-\infty}^{\infty}\left(\lambda + \frac{n}{k}\right) e^{-\left(\lambda+\frac{n}{k}\right)^2\pi k x}\end{aligned}\]
\Pg{491}\[\begin{aligned}{}&= k\sum\limits_{n=1}^{k}\chi(n)\,\psi_2\left(\frac{n}{k}, kx\right) \\ &= k\sum\limits_{n=1}^{k}\chi(n)\frac{2}{kx\sqrt{kx}}\sum\limits_{m=1}^{\infty} m e^{-\frac{m^2\pi}{kx}}\sin\left(\frac{2nm\pi}{k}\right) \\ &= \frac{2}{x\sqrt{kx}}\sum\limits_{m=1}^{\infty} m e^{-\frac{m^2\pi}{kx}}\sum\limits_{n=1}^{k}\chi(n)\sin\left(\frac{2nm\pi}{k}\right).\end{aligned}\]
Now
\[\sum\limits_{n=1}^{k}\chi(n)\cos\left(\frac{2nm\pi}{k}\right) = 0;\]
for the terms $n$ and $k-n$ cancel, and the term $n = \frac{k}{2}$, present when $k$ is even, has, by
\[\begin{aligned} \left(\frac{k}{2}, k\right) &= \frac{k}{2} \\ &> 1,\end{aligned}\]
the vanishing factor $\chi\left(\frac{k}{2}\right)$. Hence
\[\begin{aligned} \Psi(x,\chi) &= \frac{2}{ix\sqrt{kx}}\sum\limits_{m=1}^{\infty} m e^{-\frac{m^2\pi}{kx}}\sum\limits_{n=1}^{k}\chi(n)e^{\frac{2nm\pi i}{k}} \\ &= -\frac{2i\tau(\chi)}{x\sqrt{kx}}\sum\limits_{m=1}^{\infty}\bar{\chi}(m) m e^{-\frac{m^2\pi}{kx}} \\ &= \frac{-i\tau(\chi)}{x\sqrt{kx}}\Psi\left(\frac{1}{x},\bar{\chi}\right) \\ &= \frac{\varepsilon(\chi)}{x\sqrt{x}}\Psi\left(\frac{1}{x},\bar{\chi}\right),\end{aligned}\]
where we have set
\[\varepsilon(\chi) = \frac{-i\tau(\chi)}{\sqrt{k}}.\]
In this functional equation too,
\[|\varepsilon(\chi)| = 1;\]
for it gives
\[\begin{aligned} \Psi\left(\frac{1}{x},\bar{\chi}\right) &= \varepsilon(\bar{\chi})x\sqrt{x}\,\Psi(x,\chi), \\ \Psi(x,\chi) &= \frac{\varepsilon(\chi)}{x\sqrt{x}}\varepsilon(\bar{\chi})x\sqrt{x}\,\Psi(x,\chi) \\ &= \varepsilon(\chi)\varepsilon(\bar{\chi})\Psi(x,\chi),\end{aligned}\]
\Pg{492}so, since $\Psi(x,\chi)$ does not vanish identically,
\[\varepsilon(\chi)\varepsilon(\bar{\chi}) = 1,\]
and here too $\varepsilon(\bar{\chi})$ is the conjugate of $\varepsilon(\chi)$, as the following argument shows. We have
\[\begin{aligned} \tau(\chi) &= \sum\limits_{n=1}^{k}\chi(n)e^{\frac{2\pi ni}{k}} \\ &= i\sum\limits_{n=1}^{k}\chi(n)\sin\frac{2n\pi}{k},\end{aligned}\]
which is the conjugate of
\[\begin{aligned} -i\sum\limits_{n=1}^{k}\bar{\chi}(n)\sin\frac{2n\pi}{k} &= -\sum\limits_{n=1}^{k}\bar{\chi}(n)e^{\frac{2\pi ni}{k}} \\ &= -\tau(\bar{\chi}),\end{aligned}\]
so
\[\varepsilon(\chi) = \frac{-i\tau(\chi)}{\sqrt{k}}\]
is the conjugate of
\[\begin{aligned} \frac{i(-\tau(\bar{\chi}))}{\sqrt{k}}\Sic{25} &= \frac{-i\tau(\bar{\chi})}{\sqrt{k}} \\ &= \varepsilon(\bar{\chi}).\end{aligned}\]

In both cases, incidentally, the equation
\[|\varepsilon(\chi)| = 1,\]
that is,
\[\begin{gathered} \frac{|\tau(\chi)|}{\sqrt{k}} = 1, \\ \left|\sum\limits_{n=1}^{k}\chi(n)e^{\frac{2\pi ni}{k}}\right| = \sqrt{k},\end{gathered}\]
can be proved directly as follows. For each $k$th root of unity
\[\eta_m = e^{\frac{2m\pi i}{k}} \qquad (m = 0, 1, \cdots, k-1),\]
set
\[\sum\limits_{n=1}^{k}\chi(n)\eta_m^n = f(\eta_m).\]
We have to prove that
\[|f(\eta_1)|^2 = k,\]
that is, that
\[\sum\limits_{n=1}^{k}\chi(n)\eta_1^n \cdot \sum\limits_{n=1}^{k}\bar{\chi}(n)\eta_1^{-n} = k.\]

\Pg{493}Now for each $m = 0, 1, \cdots, k-1$ we consider the corresponding expression
\[\begin{aligned} g(\eta_m) &= |f(\eta_m)|^2 \\ &= \sum\limits_{n=1}^{k}\chi(n)\eta_m^n \cdot \sum\limits_{n=1}^{k}\bar{\chi}(n)\eta_m^{-n} \\ &= \sum\limits_{n=1}^{k}\chi(n)\eta_m^n \cdot \sum\limits_{q=1}^{k}\bar{\chi}(q)\eta_m^{-q}.\end{aligned}\]

If, whenever
\[(q, k) = 1,\]
we determine $q'$ by the congruence
\[qq' \equiv 1 \pmod{k},\]
then
\[\begin{aligned} \chi(q)\chi(q') &= 1, \\ \bar{\chi}(q) &= \chi(q');\end{aligned}\]
hence
\[g(\eta_m) = \sum\limits_{n}\chi(n)\eta_m^n \cdot \sum\limits_{q}\chi(q')\eta_m^{-q},\]
where $n$ and $q$ each run through a residue system modulo $k$ of numbers relatively prime to $k$, so
\FA{127-2}\[g(\eta_m) = \sum\limits_{n,q}\chi(nq')\eta_m^{n-q}. \tag{2}\]

Now, as we established in \Go{\Here-s-126}{§~126}, for each $m = 0, 1, \cdots, k-1$ we have
\[f(\eta_m) = \bar{\chi}(m)f(\eta_1),\]
so
\[g(\eta_m) = |f(\eta_m)|^2 \left\{\begin{array}{ll} = 0 & \text{for } (m, k) > 1, \\ = g(\eta_1) & \text{for } (m, k) = 1. \end{array}\right..\]
Hence
\FA{127-3}\[\sum\limits_{m=0}^{k-1}g(\eta_m) = \varphi(k)g(\eta_1). \tag{3}\]

On the other hand, \FR{127-2}{(2)} gives
\[\sum\limits_{m=0}^{k-1}g(\eta_m) = \sum\limits_{n,q}\chi(nq')\sum\limits_{m=0}^{k-1}\eta_m^{n-q}.\]
As is well known,
\[\sum\limits_{m=0}^{k-1}\eta_m^r \left\{\begin{array}{l} = k \text{ for } r \equiv 0 \pmod{k}, \\ = 0 \text{ for } r \not\equiv 0 \pmod{k}. \end{array}\right..\]
\Pg{494}Hence
\[\begin{aligned} \sum\limits_{m=0}^{k-1}g(\eta_m) &= k\sum\limits_{n}\chi(nn') \\ &= k\sum\limits_{n}\chi(1) \\ &= k\varphi(k),\end{aligned}\]
and so, in conjunction with \FR{127-3}{(3)},
\[\begin{aligned} \varphi(k)g(\eta_1) &= k\varphi(k), \\ g(\eta_1) &= k,\end{aligned}\]
which was to be proved.

\Sect{128}{§~128.\SourceMark{128}}{The functions $\xi(s,\chi)$ and the functional equation for $L(s,\chi)$.}{§ 128. The functions ξ(s,χ) and the functional equation for L(s,χ).}

Let $\chi$ still be a primitive character modulo $k > 2$.

1. Let
\[\chi(-1) = 1.\]
For $\sigma > 1$ it follows from
\[\begin{aligned} \Gamma\left(\frac{s}{2}\right) &= \int\limits_{0}^{\infty}e^{-x}x^{\frac{s}{2}-1}\,dx \\ &= \int\limits_{0}^{\infty}e^{-\frac{n^2\pi x}{k}}\left(\frac{n^2\pi x}{k}\right)^{\frac{s}{2}-1}\frac{n^2\pi}{k}\,dx\end{aligned}\]
that
\FA{128-1}\[\left(\frac{\pi}{k}\right)^{-\frac{s}{2}}\Gamma\left(\frac{s}{2}\right)\frac{1}{n^s} = \int\limits_{0}^{\infty}e^{-\frac{n^2\pi x}{k}}x^{\frac{s}{2}-1}\,dx. \tag{1}\]
So, on multiplying by $\chi(n)$ and summing, since everything converges absolutely, we have
\[\left(\frac{\pi}{k}\right)^{-\frac{s}{2}}\Gamma\left(\frac{s}{2}\right)L(s,\chi) = \int\limits_{0}^{\infty}x^{\frac{s}{2}-1}\sum\limits_{n=1}^{\infty}\chi(n)e^{-\frac{n^2\pi x}{k}}\,dx.\]
Let the analytic function $\xi(s,\chi)$ of $s$ (in the present case 1) be defined --- for the time being for $\sigma > 1$ --- by
\[\xi(s,\chi) = \left(\frac{\pi}{k}\right)^{-\frac{s}{2}}\Gamma\left(\frac{s}{2}\right)L(s,\chi);\]
\Pg{495}then in this half-plane we have
\[\xi(s, \chi) = \frac{1}{2}\int\limits_{0}^{\infty} \Psi(x, \chi) x^{\frac{s}{2}-1}\,dx.\]

2. Let
\[\chi(-1) = -1.\]
Then for $\sigma > 1$, if we write $s + 1$ for $s$ in \FR{128-1}{(1)}, we have
\[\left(\frac{\pi}{k}\right)^{-\frac{s+1}{2}} \Gamma\left(\frac{s+1}{2}\right) \frac{1}{n^s} = \int\limits_{0}^{\infty} n e^{-\frac{n^2 \pi x}{k}} x^{\frac{s-1}{2}}\,dx.\]
So, on multiplying by $\chi(n)$ and summing, since the integral of the sum of the absolute values converges, we have
\[\left(\frac{\pi}{k}\right)^{-\frac{s+1}{2}} \Gamma\left(\frac{s+1}{2}\right) L(s, \chi) = \int\limits_{0}^{\infty} x^{\frac{s-1}{2}} \sum\limits_{n=1}^{\infty} \chi(n)\, n e^{-\frac{n^2 \pi x}{k}}\,dx.\]
Let the analytic function $\xi(s, \chi)$ (in the present case 2) be defined --- for the time being for $\sigma > 1$ --- by
\[\xi(s, \chi) = \left(\frac{\pi}{k}\right)^{-\frac{s+1}{2}} \Gamma\left(\frac{s+1}{2}\right) L(s, \chi);\]
then for $\sigma > 1$ we have
\[\xi(s, \chi) = \frac{1}{2}\int\limits_{0}^{\infty} \Psi(x, \chi) x^{\frac{s-1}{2}}\,dx.\]

From here on I can combine the two cases into one. I define
\[\begin{aligned} \mathfrak{a} &= 0 \text{ when } \chi(-1) = 1, \\ \mathfrak{a} &= 1 \text{ when } \chi(-1) = -1,\end{aligned}\]
so in both cases I set, for $\sigma > 1$,
\[\left(\frac{\pi}{k}\right)^{-\frac{s+\mathfrak{a}}{2}} \Gamma\left(\frac{s+\mathfrak{a}}{2}\right) L(s, \chi) = \xi(s, \chi),\]
and in both cases I have found, for $\sigma > 1$, that
\FA{128-2}\[\xi(s, \chi) = \frac{1}{2}\int\limits_{0}^{\infty} \Psi(x, \chi) x^{\frac{s+\mathfrak{a}}{2}-1}\,dx. \tag{2}\]
\Pg{496}The functional equation for $\Psi$ in the two cases can now be written as a single formula:
\FA{128-3}\[\Psi(x, \chi) = \frac{\varepsilon(\chi)}{x^{\frac{1}{2}+\mathfrak{a}}} \Psi\left(\frac{1}{x}, \bar{\chi}\right), \tag{3}\]
where
\[|\varepsilon(\chi)| = 1.\]

Now split the right-hand side of \FR{128-2}{(2)} as follows:
\[\xi(s, \chi) = \frac{1}{2}\int\limits_{0}^{1} \Psi(x, \chi) x^{\frac{s+\mathfrak{a}}{2}-1}\,dx + \frac{1}{2}\int\limits_{1}^{\infty} \Psi(x, \chi) x^{\frac{s+\mathfrak{a}}{2}-1}\,dx.\]
By \FR{128-3}{(3)} we have here
\[\begin{aligned} \int\limits_{0}^{1} \Psi(x, \chi) x^{\frac{s+\mathfrak{a}}{2}-1}\,dx &= \varepsilon(\chi)\int\limits_{0}^{1} \Psi\left(\frac{1}{x}, \bar{\chi}\right) x^{\frac{s+\mathfrak{a}}{2}-1-\frac{1}{2}-\mathfrak{a}}\,dx \\ &= \varepsilon(\chi)\int\limits_{\infty}^{1} \Psi(y, \bar{\chi}) y^{-\frac{s+\mathfrak{a}}{2}+1+\frac{1}{2}+\mathfrak{a}} \left(-\frac{dy}{y^2}\right) \\ &= \varepsilon(\chi)\int\limits_{1}^{\infty} \Psi(x, \bar{\chi}) x^{\frac{1-s+\mathfrak{a}}{2}-1}\,dx,\end{aligned}\]
so
\FA{128-4}\[\xi(s, \chi) = \frac{1}{2}\int\limits_{1}^{\infty} \Psi(x, \chi) x^{\frac{s+\mathfrak{a}}{2}-1}\,dx + \frac{1}{2}\varepsilon(\chi)\int\limits_{1}^{\infty} \Psi(x, \bar{\chi}) x^{\frac{1-s+\mathfrak{a}}{2}-1}\,dx. \tag{4}\]

Now on every bounded domain of the $s$-plane the right-hand side of \FR{128-4}{(4)} is the uniform limit of an entire function (namely, the function with upper limits of integration $\eta$ instead of $\infty$, with the limit taken for $\eta = \infty$); thus $\xi(s, \chi)$ is an entire function, and consequently
\[L(s, \chi) = \left(\frac{\pi}{k}\right)^{\frac{s+\mathfrak{a}}{2}} \frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} \xi(s, \chi)\]
is too, as we had already proved in \Go{\Here-s-124}{§~124} by another route.

At the same time we see that for $\mathfrak{a} = 0$ the function $L(s, \chi)$ vanishes at
\[s = 0, -2, -4, \cdots,\]
and for $\mathfrak{a} = 1$ at
\[s = -1, -3, -5, \cdots,\]
\Pg{497}in each case to order one plus the order of the zero of $\xi(s, \chi)$ at the point in question, if there is one. Further: the remaining zeros of $L(s, \chi)$, if any, are identical with those of $\xi(s, \chi)$.

Now for the main point! $\xi(s, \chi)$, and hence $L(s, \chi)$, satisfies a functional equation. For if we write $1 - s$ in place of $s$ in \FR{128-4}{(4)} and at the same time $\bar{\chi}$ in place of $\chi$, we get
\[\begin{aligned} \xi(1 - s, \bar{\chi}) &= \frac{1}{2}\int\limits_{1}^{\infty} \Psi(x, \bar{\chi}) x^{\frac{1-s+\mathfrak{a}}{2}-1}\,dx + \frac{1}{2}\varepsilon(\bar{\chi})\int\limits_{1}^{\infty} \Psi(x, \chi) x^{\frac{s+\mathfrak{a}}{2}-1}\,dx \\ &= \frac{1}{\varepsilon(\chi)} \xi(s, \chi),\end{aligned}\]
since after all
\[\frac{1}{\varepsilon(\chi)} = \varepsilon(\bar{\chi}).\]
Thus
\FA{128-5}\[\xi(s, \chi) = \varepsilon(\chi)\xi(1 - s, \bar{\chi}), \tag{5}\]
that is:

{\itshape The function $\xi$ is unchanged up to a constant factor of absolute value $1$ when we replace $s$ by $1 - s$ and at the same time $\chi$ by $\bar{\chi}$.\par}

Since $L(s, \chi)$ differs from $\xi(s, \chi)$ only by trivial factors (that is, factors belonging to the classical analytic functions), this is a functional equation between $L(s, \chi)$ and $L(1 - s, \bar{\chi})$.

It follows from \FR{128-5}{(5)}, since for $\sigma > 1$ we have
\[L(s, \chi) \neq 0\]
and hence
\[\begin{gathered} \xi(s, \chi) \neq 0, \\ \xi(s, \bar{\chi}) \neq 0,\end{gathered}\]
that for $\sigma < 0$ we have
\[\xi(s, \chi) \neq 0.\]
Thus all the zeros of $\xi(s, \chi)$ lie in the strip
\[0 \leq \sigma \leq 1.\]
Moreover,
\[L(1, \chi) \neq 0,\]
so
\[\begin{gathered} \xi(1, \chi) \neq 0, \\ \xi(1, \bar{\chi}) \neq 0, \\ \xi(0, \chi) \neq 0.\end{gathered}\]
\Pg{498}Thus $L(s, \chi)$ has in the half-plane $\sigma < 0$ only the trivial roots of the first order
\[\begin{array}{rll} -2q & (q \geq 1 \text{ and integral}) & \text{for } \mathfrak{a} = 0, \\ -(2q - 1) & (q \geq 1 \text{ and integral}) & \text{for } \mathfrak{a} = 1,\end{array}\]
or, combined,
\[\mathfrak{a} - 2q \qquad (q \geq 1 \text{ and integral});\]
in addition, $L(s)$ has $0$ as a zero of the first order for $\mathfrak{a} = 0$. All other zeros of $L(s)$, if any, lie in the strip
\[0 \leq \sigma \leq 1\]
and are distinct from $0$ and $1$.

Incidentally --- though this does not matter for what comes next --- \Go{\Here-s-115}{§~115} gives, for $\sigma = 1$,
\[L(s, \chi) \neq 0,\]
so for $\sigma = 1$ we have
\[\begin{gathered} \xi(s, \chi) \neq 0, \\ \xi(s, \bar{\chi}) \neq 0,\end{gathered}\]
hence for $\sigma = 0$ we have
\[\xi(s, \chi) \neq 0,\]
and thus for $\sigma = 0$, $t \gtrless 0$,
\[L(s, \chi) \neq 0.\]

Thus all the non-trivial zeros of $L(s, \chi)$ (that is, all those other than $\mathfrak{a} - 2q$ and, for $\mathfrak{a} = 0$, $0$) lie in the strip
\[0 < \sigma < 1.\]

\setcounter{footnote}{0}\PaperStart{32}{31. The representation of the entire functions L(s, χ) or (s - 1) L(s, χ) as a product for primitive and imprimitive characters.}
\PartTitle{Chapter Thirty-One.}{The representation of the entire functions $L(s, \chi)$ or $(s - 1) L(s, \chi)$ as a product for primitive and imprimitive characters.}

\Sect{129}{§~129.\SourceMark{129}}{Lemmas on entire functions.}{§ 129. Lemmas on entire functions.}

\textbf{Theorem:} {\itshape Let
\[1 \leq \vartheta < 2,\]
and let $\xi_1, \xi_2, \cdots$ be an infinite sequence of nonzero complex numbers such that for every $\delta > 0$ \Pg{499}the series
\[\sum\limits_{n=1}^{\infty}\frac{1}{|\xi_n|^{\vartheta+\delta}}=\sum\limits_{n=1}^{\infty}\frac{1}{r_n^{\vartheta+\delta}}\]
converges. Then for each $\delta>0$ the entire function
\[f(x)=\prod\limits_{n=1}^{\infty}\left(1-\frac{x}{\xi_n}\right)e^{\frac{x}{\xi_n}}\]
satisfies the inequality
\[|f(x)|<e^{r^{\vartheta+\delta}}\]
for all sufficiently large $r=|x|$ and all corresponding amplitudes.\par}

\textbf{Proof:} Without loss of generality, let
\[0<r_1\leq r_2\leq r_3\leq\cdots.\]
For $r\geq\frac{r_1}{2}$ let $q=q(r)$ be the least integer satisfying the inequalities
\[r_q\leq 2r\leq r_{q+1},\]
and split the product $f(x)$, which as we know defines an entire function, into
\[\begin{aligned} f(x)&=\prod\limits_{n=1}^{q}\left(1-\frac{x}{\xi_n}\right)e^{\frac{x}{\xi_n}}\prod\limits_{n=q+1}^{\infty}\left(1-\frac{x}{\xi_n}\right)e^{\frac{x}{\xi_n}}\\ &=\Pi_1\Pi_2.\end{aligned}\]
Then
\[\begin{aligned} |\Pi_1|&\leq\prod\limits_{n=1}^{q}\left(1+\frac{r}{r_n}\right)e^{\frac{r}{r_n}}\\ &<\prod\limits_{n=1}^{q}e^{\frac{r}{r_n}}e^{\frac{r}{r_n}}\\ &=e^{2r\sum\limits_{n=1}^{q}\frac{1}{r_n}}\\ &=e^{2r\sum\limits_{n=1}^{q}\frac{1}{r_n^{\vartheta+\frac{\delta}{4}}}r_n^{\vartheta-1+\frac{\delta}{4}}}\\ &\leq e^{2r\,r_q^{\vartheta-1+\frac{\delta}{4}}\sum\limits_{n=1}^{q}\frac{1}{r_n^{\vartheta+\frac{\delta}{4}}}}\end{aligned}\]
\Pg{500}\[\begin{aligned}{}&\leq e^{2r(2r)^{\vartheta-1+\frac{\delta}{4}}\sum\limits_{n=1}^{q}\frac{1}{r_n^{\vartheta+\frac{\delta}{4}}}}\\ &<e^{(2r)^{\vartheta+\frac{\delta}{4}}\sum\limits_{n=1}^{\infty}\frac{1}{r_n^{\vartheta+\frac{\delta}{4}}}},\end{aligned}\]
so from a certain $r$ on we have
\[|\Pi_1|<e^{r^{\vartheta+\frac{\delta}{2}}}.\]

Further, for $|u|\leq\frac{1}{2}$ we have
\[\begin{aligned} |(1-u)e^u|&=\left|e^{-\frac{u^2}{2}-\frac{u^3}{3}-\cdots}\right|\\ &\leq e^{|u|^2+|u|^3+\cdots}\\ &=e^{\frac{|u|^2}{1-|u|}}\\ &\leq e^{2|u|^2}.\end{aligned}\]
In $\Pi_2$ we always have
\[\begin{aligned} \left|\frac{x}{\xi_n}\right|&=\frac{r}{r_n}\\ &\leq\frac{1}{2};\end{aligned}\]
hence
\FA{129-1}\[|\Pi_2|\leq e^{2\sum\limits_{n=q+1}^{\infty}\left(\frac{r}{r_n}\right)^2}.\tag{1}\]
In the case\footnote{Incidentally, it would suffice to consider this case, since once the assertion of the theorem holds for a given $\delta$, it holds for every larger one.}
\[\vartheta+\frac{\delta}{4}<2\]
we therefore have
\[\begin{aligned} |\Pi_2|&<e^{2\sum\limits_{n=q+1}^{\infty}\left(\frac{r}{r_n}\right)^{\vartheta+\frac{\delta}{4}}}\\ &=e^{2r^{\vartheta+\frac{\delta}{4}}\sum\limits_{n=q+1}^{\infty}\frac{1}{r_n^{\vartheta+\frac{\delta}{4}}}}\\ &<e^{2r^{\vartheta+\frac{\delta}{4}}\sum\limits_{n=1}^{\infty}\frac{1}{r_n^{\vartheta+\frac{\delta}{4}}}},\end{aligned}\]
\Pg{501}so from a certain $r$ on,
\[|\Pi_2|<e^{r^{\vartheta+\frac{\delta}{2}}}.\]
In the case
\[\vartheta+\frac{\delta}{4}\geq 2,\]
\FR{129-1}{(1)} further gives, for $r\geq 1$,
\[\begin{aligned} |\Pi_2|&<e^{2r^2\sum\limits_{n=1}^{\infty}\frac{1}{r_n^2}}\\ &\leq e^{2r^{\vartheta+\frac{\delta}{4}}\sum\limits_{n=1}^{\infty}\frac{1}{r_n^2}},\end{aligned}\]
so again from a certain $r$ on,
\[|\Pi_2|<e^{r^{\vartheta+\frac{\delta}{2}}}.\]

For all sufficiently large $r$ we therefore have, in either case,
\[\begin{aligned} |f(x)|&=|\Pi_1||\Pi_2|\\ &<e^{2r^{\vartheta+\frac{\delta}{2}}},\end{aligned}\]
which from a certain $r$ on is
\[<e^{r^{\vartheta+\delta}}.\]

\textbf{Theorem:} {\itshape Let $g(x)$ be an entire function with
\[g(0)\neq 0\]
and
\[g(x)=O(e^{r^{\vartheta}}),\]
where
\[1\leq\vartheta<2.\]
Then either
\[g(x)=Ae^{Bx}\]
or
\[\begin{aligned} g(x)&=Ae^{Bx}\prod\limits_{n=1}^{\nu}\left(1-\frac{x}{\xi_n}\right)e^{\frac{x}{\xi_n}}\\ &=Ae^{B'x}\prod\limits_{n=1}^{\nu}\left(1-\frac{x}{\xi_n}\right),\end{aligned}\]
\Pg{502}or else $g(x)$ has infinitely many roots $\xi_n$ for which
\FA{129-2}\[\sum\limits_{n=1}^{\infty}\frac{1}{r_n^{\vartheta+\delta}}\tag{2}\]
converges for every $\delta>0$, and in that case
\[g(x)=Ae^{Bx}\prod\limits_{n=1}^{\infty}\left(1-\frac{x}{\xi_n}\right)e^{\frac{x}{\xi_n}}.\]
That is, in the \Example{116}representation as a product, not only do convergence factors of the first degree suffice in the product (as follows from the convergence of \FR{129-2}{(2)} for $\delta=2-\vartheta$), but the factor in front of the product also has only a linear function in the exponent.\par}

\textbf{Proof:} I show first that in the case of infinitely many roots the series \FR{129-2}{(2)} converges. Let the roots be ordered by increasing absolute value. For any fixed $n$ set
\[G(x)=\left(1-\frac{x}{\xi_1}\right)\cdots\left(1-\frac{x}{\xi_n}\right).\]
Then for $|x|=3r_n$ we have by hypothesis
\[\begin{aligned} |g(x)|&<ae^{(3r_n)^{\vartheta}},\\ \left|\frac{g(x)}{G(x)}\right|&<\frac{ae^{(3r_n)^{\vartheta}}}{2^n},\end{aligned}\]
so
\[\begin{aligned} |g(0)|&<\frac{ae^{(3r_n)^{\vartheta}}}{2^n},\\ n\log 2+\log|g(0)|&<\log a+(3r_n)^{\vartheta}\\ &<\log a+9r_n^{\vartheta},\end{aligned}\]
and hence from a certain $n$ on,
\[\begin{aligned} 9r_n^{\vartheta}&>\frac{n}{2},\\ r_n^{\vartheta}&>\frac{n}{18},\\ \frac{1}{r_n}&<\frac{18^{\frac{1}{\vartheta}}}{n^{\frac{1}{\vartheta}}}.\end{aligned}\]
\Pg{503}Consequently for $\delta > 0$ we have
\[\frac{1}{r_n^{\vartheta+\delta}} < \frac{18^{\frac{\vartheta+\delta}{\vartheta}}}{n^{\frac{\vartheta+\delta}{\vartheta}}},\]
which proves that \FR{129-2}{(2)} converges for every $\delta > 0$.

Since this shows in particular that
\[\sum\limits_{n=1}^{\infty} \frac{1}{r_n^2}\]
converges, in the case of infinitely many roots we have
\FA{129-3}\[g(x) = e^{k(x)} \prod\limits_{n=1}^{\infty} \left(1 - \frac{x}{\xi_n}\right) e^{\frac{x}{\xi_n}}, \tag{3}\]
where $k(x)$ is an entire function; in the case of finitely many roots we certainly have
\FA{129-4}\[g(x) = e^{k(x)} \prod\limits_{n=1}^{\nu} \left(1 - \frac{x}{\xi_n}\right), \tag{4}\]
and in the case of no roots
\FA{129-5}\[g(x) = e^{k(x)}, \tag{5}\]
with $k(x)$ entire each time. It remains to prove that in \FR{129-3}{(3)}, \FR{129-4}{(4)}, and \FR{129-5}{(5)}, $k(x)$ is a linear function.

In each of the three cases, set
\[g(x) = e^{k(x)} f(x).\]

So in the case of infinitely many roots
\[f(x) = \prod\limits_{n=1}^{\infty} \left(1 - \frac{x}{\xi_n}\right) e^{\frac{x}{\xi_n}},\]
and consequently
\[\begin{aligned} f(x) f(-x) &= \prod\limits_{n=1}^{\infty} \left( \left(1 - \frac{x}{\xi_n}\right) e^{\frac{x}{\xi_n}} \left(1 + \frac{x}{\xi_n}\right) e^{-\frac{x}{\xi_n}} \right) \\ &= \prod\limits_{n=1}^{\infty} \left(1 - \frac{x^2}{\xi_n^2}\right)\end{aligned}\]
is an entire function of $y = x^2$, namely
\[\prod\limits_{n=1}^{\infty} \left(1 - \frac{y}{\xi_n^2}\right);\]
\Pg{504}it has the roots $y = \xi_n^2$, for which the sum of the reciprocals of the $\left(\frac{\vartheta}{2} + \delta\right)$th powers converges absolutely for every $\delta > 0$. $\frac{\vartheta}{2}$ is less than 1. Therefore, given $\delta > 0$, by the first theorem of \Go{\Here-s-74}{§~74} there are infinitely many circles about $y = 0$, that is, infinitely many circles about $x = 0$, including arbitrarily large ones, such that
\[\left| \prod\limits_{n=1}^{\infty} \left(1 - \frac{y}{\xi_n^2}\right) \right| > e^{-|y|^{\frac{\vartheta}{2} + \frac{\delta}{2}}},\]
that is,
\[|f(x)| |f(-x)| > e^{-r^{\vartheta+\delta}}.\]
Further, by the preceding theorem, for all sufficiently large $r$ we have
\[|f(x)| < e^{r^{\vartheta+\delta}},\]
and so also
\[|f(-x)| < e^{r^{\vartheta+\delta}};\]
consequently, for suitably chosen arbitrarily large $r$,
\[\begin{aligned} |f(x)| &> \frac{e^{-r^{\vartheta+\delta}}}{|f(-x)|} \\ &> e^{-2r^{\vartheta+\delta}}.\end{aligned}\]
In the case of finitely many roots we certainly have, for all sufficiently large $r$,
\[\begin{aligned} |f(x)| &= \left| \prod\limits_{n=1}^{\nu} \left(1 - \frac{x}{\xi_n}\right) \right| \\ &> 1 \\ &> e^{-2r^{\vartheta+\delta}},\end{aligned}\]
and in the case of no roots, for all $r > 0$,
\[\begin{aligned} |f(x)| &= 1 \\ &> e^{-2r^{\vartheta+\delta}}.\end{aligned}\]

In every case, then, for suitably chosen arbitrarily large $r$ we have
\[|f(x)| > e^{-2r^{\vartheta+\delta}}.\]
On these circles
\[\begin{aligned} a e^{r^{\vartheta+\delta}} &> |g(x)| \\ &= e^{\Re k(x)} |f(x)| \\ &> e^{\Re k(x)} e^{-2r^{\vartheta+\delta}}, \\ \Re k(x) &< 3 r^{\vartheta+\delta} + \log a.\end{aligned}\]
\Pg{505}Thus by the last theorem of \Go{\Here-s-73}{§~73}, in
\[k(x) = \sum\limits_{n=0}^{\infty} k_n x^n\]
we have, for all $n \geq 2$,
\[k_n = 0,\]
which was to be proved.

\Sect{130}{§~130.\SourceMark{130}}{Application to $\xi(s, \chi)$.}{§ 130. Application to ξ(s, χ).}

I claim that for a primitive character modulo $k > 1$ the corresponding function
\[\xi(s, \chi),\]
which by \Go{\Here-s-128}{§~128} is entire and does not vanish at $s = 0$, satisfies the hypothesis of the last theorem, and in fact for all $\vartheta > 1$. So I claim that for every $\vartheta > 1$, with $|s| = r$, we have
\FA{130-1}\[\xi(s, \chi) = O(e^{r^{\vartheta}}). \tag{1}\]

Because of
\[\xi(s, \chi) = \varepsilon(\chi) \xi(1 - s, \bar{\chi}),\]
I need to establish \FR{130-1}{(1)} only for $\sigma \geq \frac{1}{2}$. Now
\[\xi(s, \chi) = \left(\frac{\pi}{k}\right)^{-\frac{s+\mathfrak{a}}{2}} \Gamma\left(\frac{s+\mathfrak{a}}{2}\right) L(s, \chi),\]
so for $\sigma \geq \frac{1}{2}$ we have
\[\xi(s, \chi) = \left(\frac{\pi}{k}\right)^{-\frac{s+\mathfrak{a}}{2}} \Gamma\left(\frac{s+\mathfrak{a}}{2}\right) \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s}.\]
Here for $\sigma \geq \frac{1}{2}$ we have
\[\left|\left(\frac{\pi}{k}\right)^{-\frac{s+\mathfrak{a}}{2}}\right|\Sic{26} \leq e^{\frac{r+1}{2} \left| \log \frac{\pi}{k} \right|};\]
further, by \Go{\Here-s-75}{§~75}, provided only that for a given $\delta > 0$ the number $r$ is sufficiently large,
\[\begin{aligned} \left| \Gamma\left(\frac{s+\mathfrak{a}}{2}\right) \right| &\leq \Gamma\left(\frac{\sigma+\mathfrak{a}}{2}\right) \\ &< e^{r^{1+\delta}}.\end{aligned}\]
\Pg{506}Finally, for $\sigma \geq \frac{1}{2}$,
\[\begin{aligned} \left| \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s} \right| &= \left| \sum\limits_{n=1}^{\infty} S(n) \left(\frac{1}{n^s} - \frac{1}{(n+1)^s}\right) \right| \\ &\leq |s| \sum\limits_{n=1}^{\infty} k \frac{1}{n^{\frac{3}{2}}} \\ &= k \zeta(\tfrac{3}{2}) r.\end{aligned}\]
This gives
\[\xi(s, \chi) = O\left(e^{r^{1+2\delta}}\right),\]
and so for all $\vartheta > 1$,
\[\xi(s, \chi) = O\left(e^{r^{\vartheta}}\right).\]

Thus by the second theorem of the \Go{\Here-s-129}{preceding section},
\FA{130-2}\[\xi(s, \chi) = A e^{Bs} \prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}}, \tag{2}\]
where in the case of infinitely many $\varrho$ the series
\[\sum\limits_{\varrho} \frac{1}{|\varrho|^{1+\delta}}\]
converges for all $\delta > 0$.

It is easy to see that there are infinitely many $\varrho$. For otherwise by \FR{130-2}{(2)} we would have, for a constant $c_1$,
\[\xi(s, \chi) = O(e^{c_1 r});\]
and since
\[\left| \frac{1}{L(s, \chi)} \right| < c_2 \text{ for } s \geq 2,\]
for real $s$ increasing to infinity we would have
\[\begin{aligned} \Gamma\left(\frac{s+\mathfrak{a}}{2}\right) &= \xi(s, \chi) \left(\frac{\pi}{k}\right)^{\frac{s+\mathfrak{a}}{2}} \frac{1}{L(s, \chi)} \\ &= O(e^{c_3 s}),\end{aligned}\]
that is,
\[\Gamma(s) = O(e^{c_4 s}),\]
whereas in fact, for example, for integral $s > 0$ we have
\[\begin{aligned} \Gamma(s) &= (s-1)! \\ &= e^{\log((s-1)!)} \\ &= e^{s \log s + O(s)}.\end{aligned}\]

\Pg{507}This also proves the existence of infinitely many non-\Example{142}trivial zeros of $L(s, \chi)$.

Whether perhaps
\FA{130-3}\[\sum\limits_{\varrho} \frac{1}{|\varrho|} \tag{3}\]
already converges, that is, whether convergence factors of the first degree are unnecessary in the product, may for the time being be left open. We shall soon find as a by-product that \FR{130-3}{(3)} diverges.

For the corresponding $L(s, \chi)$ it follows from \FR{130-2}{(2)} that
\FA{130-4}\[\begin{aligned} L(s, \chi) &= \left(\frac{\pi}{k}\right)^{\frac{s+\mathfrak{a}}{2}} \frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} A e^{Bs} \prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}} \\ &= a e^{bs} \frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} \prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}}.\end{aligned} \tag{4}\]
If we want the canonical representation of the entire function $L(s, \chi)$ as a product, for $\mathfrak{a} = 0$ we must put
\[\begin{aligned} \frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} &= \frac{1}{\Gamma\left(\frac{s}{2}\right)} \\ &= e^{\frac{Cs}{2}} \frac{s}{2} \prod\limits_{n=1}^{\infty} \left(1 + \frac{s}{2n}\right) e^{-\frac{s}{2n}};\end{aligned}\]
for $\mathfrak{a} = 1$ we have
\[\begin{aligned} \frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} &= \frac{1}{\Gamma\left(\frac{s+1}{2}\right)} \\ &= e^{\frac{C(s+1)}{2}} \frac{s+1}{2} \prod\limits_{n=1}^{\infty} \left(1 + \frac{s+1}{2n}\right) e^{-\frac{s+1}{2n}} \\ &= e^{\frac{C(s+1)}{2}} \frac{s+1}{2} \prod\limits_{n=1}^{\infty} \left(1 + \frac{s}{2n+1}\right) e^{-\frac{s}{2n} + \log \frac{2n+1}{2n} - \frac{1}{2n}} \\ &= e^{\frac{C(s+1)}{2}} \frac{s+1}{2} e^{s \sum\limits_{n=1}^{\infty} \left(\frac{1}{2n+1} - \frac{1}{2n}\right) + \sum\limits_{n=1}^{\infty} \left(\log \left(1 + \frac{1}{2n}\right) - \frac{1}{2n}\right)} \prod\limits_{n=1}^{\infty} \left(1 + \frac{s}{2n+1}\right) e^{-\frac{s}{2n+1}} \\ &= a_0 e^{b_0 s} \prod\limits_{n=0}^{\infty} \left(1 + \frac{s}{2n+1}\right) e^{-\frac{s}{2n+1}};\end{aligned}\]
\Pg{508}so in any case
\FA{130-5}\[L(s, \chi) = \mathfrak{A} e^{\mathfrak{B}s} s^{1-\mathfrak{a}} \prod\limits_{n=1}^{\infty} \left(1 - \frac{s}{s_n}\right) e^{\frac{s}{s_n}}, \tag{5}\]
where $s_n$ runs through all the nonzero roots of $L(s, \chi)$ in arbitrary order.

\FR{130-5}{(5)} is the canonical representation of $L(s, \chi)$ as a product; but \FR{130-4}{(4)} is much more practical for what follows, since the trivial roots $\leq 0$ are separated from the mysterious roots in the strip
\[0 < \sigma < 1\]
(whose existence has been proved, but whose more precise location is shrouded in the deepest darkness).

For an arbitrary non-principal character, even an imprimitive one, we established in \Go{\Here-s-125}{§~125} that
\[L(s, \chi) = \prod\limits_{\nu=1}^{\mathfrak{c}} \left(1 - \frac{\varepsilon_\nu}{p_\nu^s}\right) L_0(s, \Chi),\]
where $L_0$ is an $L$ in the sense above, so that \FR{130-4}{(4)} and \FR{130-5}{(5)} hold for it. Each of the finitely many factors
\[1 - \frac{\varepsilon_\nu}{p_\nu^s}\]
is obviously
\[= O(e^{cr}),\]
so --- as of course one can also prove more directly, given the simple arrangement of the roots --- by the second theorem of \Go{\Here-s-129}{§~129} it has, in the case $\varepsilon_\nu \neq 1$, the product form
\[A_0 e^{B_0 s} \prod\limits_{n=1}^{\infty} \left(1 - \frac{s}{z_n}\right) e^{\frac{s}{z_n}},\]
and in the case $\varepsilon_\nu = 1$, the product form
\[A_0 e^{B_0 s} s \prod\limits_{n=1}^{\infty} \left(1 - \frac{s}{z_n}\right) e^{\frac{s}{z_n}}.\]
Hence here\footnote{I use $a$, $b$, $\mathfrak{A}$, and $\mathfrak{B}$ again in the corresponding places.}, by \FR{130-4}{(4)} and as a generalization of \FR{130-4}{(4)}, we have
\FA{130-6}\[L(s, \chi) = a e^{bs} \frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} s^{\mathfrak{d}} \prod\limits_{\varrho} \left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}}, \tag{6}\]
\Pg{509}where $\mathfrak{d}$ denotes the number of occurrences of $\varepsilon_\nu = 1$ and $\varrho$ runs through, in arbitrary order, all the zeros of $L(s, \chi)$ distinct from $0$ and from every zero of $\frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)}$; further, by \FR{130-5}{(5)} and with \FR{130-5}{(5)} as a special case, we have
\FA{130-7}\[L(s, \chi) = \mathfrak{A} e^{\mathfrak{B}s} s^{1-\mathfrak{a}+\mathfrak{d}} \prod\limits_{n=1}^{\infty} \left(1 - \frac{s}{s_n}\right) e^{\frac{s}{s_n}}, \tag{7}\]
where $s_n$ runs through all the nonzero zeros of $L(s, \chi)$ in arbitrary order.

Thus \FR{130-6}{(6)} and \FR{130-7}{(7)} hold for every non-principal character modulo $k$.

Now, by the functional equation of \Go{\Here-s-128}{§~128} for $L_0(s, \Chi)$, our general $L(s, \chi)$ satisfies the following functional equation. Let the non-principal character $\chi$ give rise to the primitive character $\Chi$ modulo $K \mid k$, which is eo ipso non-principal too\footnote{If $\chi$ is already primitive, then simply $K = k$.}; in any case
\[\Chi(-1) = \chi(-1).\]
Let $\mathfrak{a}$ have the value $0$ or $1$ according as $\chi(-1) = 1$ or $= -1$. If we then set
\FA{130-8}\[L(s, \chi) = \prod\limits_{\nu=1}^{\mathfrak{c}} \left(1 - \frac{\varepsilon_\nu}{p_\nu^s}\right) \left(\frac{\pi}{K}\right)^{\frac{s+\mathfrak{a}}{2}} \frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} \xi(s, \chi), \tag{8}\]
we have
\[\xi(s, \chi) = \varepsilon(\chi) \xi(1 - s, \bar{\chi}),\]
where
\[|\varepsilon(\chi)| = 1.\]
And this is indeed a functional equation between $L(s, \chi)$ and $L(1 - s, \bar{\chi})$.

We now bring the principal character into the formulas as well. For it we have
\[L(s, \chi) = \prod\limits_{p \mid k} \left(1 - \frac{1}{p^s}\right) \zeta(s).\]
The product in front is also of the form
\[\prod\limits_{\nu=1}^{\mathfrak{c}} \left(1 - \frac{\varepsilon_\nu}{p_\nu^s}\right).\]
\Pg{510}As for $\zeta(s)$, we proved in \Go{\Here-s-70}{§~70} that the function
\[\begin{aligned} \frac{s(s-1)}{2} \zeta(s) \Gamma\left(\frac{s}{2}\right) \pi^{-\frac{s}{2}} &= \xi(s) \\ &= \xi(s, \chi)\end{aligned}\]
is an entire function that is unchanged when $s$ and $1 - s$ are interchanged, so it certainly satisfies the relation
\[\xi(s, \chi) = \varepsilon(\chi) \xi(1 - s, \bar{\chi})\]
with
\[|\varepsilon(\chi)| = 1.\]
Thus the analogue of \FR{130-8}{(8)} holds for the principal character with the additional factor $\frac{2}{s(s-1)}$ on the right. For the principal character, then, with $K = 1$, $\mathfrak{a} = 0$, we have
\[L(s, \chi) = \prod\limits_{\nu=1}^{\mathfrak{c}} \left(1 - \frac{\varepsilon_\nu}{p_\nu^s}\right) \left(\frac{\pi}{K}\right)^{\frac{s+\mathfrak{a}}{2}} \frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} \xi(s, \chi) \frac{2}{s(s-1)};\]
by the theorems of \Go{\Here-s-76}{§~76} the analogues of \FR{130-6}{(6)} and \FR{130-7}{(7)} hold as well, with the additional factor $\frac{1}{s(s-1)}$ on the right.

Finally, to give a single formula for all $h$ characters, I define
\[\begin{aligned} \mathfrak{b} &= 1 \text{ for the principal character,} \\ \mathfrak{b} &= 0 \text{ for all other characters,},\end{aligned}\]
write $L_\chi(s)$ again, or more briefly still $L(s)$, in place of $L(s, \chi)$, and $\xi(s)$ in place of $\xi(s, \chi)$, and have thus found as the overall result of this chapter:

{\itshape We have
\FA{130-9}\[L(s) = \frac{2^{\mathfrak{b}}}{s^{\mathfrak{b}}(s-1)^{\mathfrak{b}}} \prod\limits_{\nu=1}^{\mathfrak{c}} \left(1 - \frac{\varepsilon_\nu}{p_\nu^s}\right) \left(\frac{\pi}{K}\right)^{\frac{s+\mathfrak{a}}{2}} \frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} \xi(s), \tag{9}\]
where the letters have the following meanings:
\[\begin{gathered} \mathfrak{a} = 0 \text{ or } 1, \\ \mathfrak{b} = 0 \text{ or } 1, \\ \mathfrak{c} \geq 0 \text{ and integral,} \\ K \mid k, \\ \text{the } p_\nu \text{ primes,} \\ \text{the } \varepsilon_\nu \text{ roots of unity,},\end{gathered}\]
\Pg{511}with $\xi(s)$ an entire function satisfying the functional equation
\[\xi(s) = \varepsilon\bar{\xi}(1 - s),\]
where $\bar{\xi}(s)$ is the function corresponding to the $L(s)$ whose character is conjugate to $\chi$, and $\varepsilon$ is a constant of absolute value 1.\par}

{\itshape We have
\FA{130-10}\[L(s) = \frac{1}{s^{\mathfrak{b}}(s-1)^{\mathfrak{b}}}\, a e^{bs} \frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)}\, s^{\mathfrak{d}} \prod\limits_{\varrho}\left(1 - \frac{s}{\varrho}\right) e^{\frac{s}{\varrho}}, \tag{10}\]
where $\mathfrak{d}$ is the number\footnote{If we recall where the $\varepsilon_\nu$ came from, we see that $\mathfrak{d}$ is the number of prime factors $p$ of $k$ for which
\[\Chi(p) = 1.\]
} of occurrences of $\varepsilon_\nu = 1$ and $\varrho$ runs through all the zeros of $L(s)$ that are not $\leq 0$.\par}

{\itshape We have
\[L(s) = \frac{1}{s^{\mathfrak{b}}(s-1)^{\mathfrak{b}}}\, \mathfrak{A} e^{\mathfrak{B}s} s^{1-\mathfrak{a}+\mathfrak{d}} \prod\limits_{n=1}^{\infty}\left(1 - \frac{s}{s_n}\right) e^{\frac{s}{s_n}},\]
where $s_n$ runs through all the nonzero zeros of $L(s)$.\par}

The denominator $s$ for the principal character is of course only apparent, since it cancels against the zero of $\frac{1}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)}$.

The functional equation also gives
\[\begin{aligned} \xi'(s) &= -\varepsilon\bar{\xi}'(1 - s), \\ \frac{\xi'(s)}{\xi(s)} &= -\frac{\bar{\xi}'(1 - s)}{\bar{\xi}(1 - s)}.\end{aligned}\]

\setcounter{footnote}{0}\PaperStart{33}{32. Proof of the non-vanishing of Lϰ(s) in a certain part of the critical strip, with application to the prime number problem.}
\PartTitle{Chapter Thirty-Two.}{Proof of the non-vanishing of $L_\varkappa(s)$ in a certain part of the critical strip, with application to the prime number problem.}

\Sect{131}{§~131.\SourceMark{131}}{Delimiting the domain.}{§ 131. Delimiting the domain.}

From the formula labeled \FR{130-10}{(10)} above it follows for every one of the $h$ functions $L_\varkappa(s)$ $(\varkappa = 1, \cdots, h)$ \Pg{512}that
\[\frac{L'(s)}{L(s)} = \frac{\mathfrak{d}-\mathfrak{b}}{s} - \frac{\mathfrak{b}}{s-1} + b - \frac{1}{2}\frac{\Gamma'\left(\frac{s+\mathfrak{a}}{2}\right)}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} + \sum\limits_{\varrho}\left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right),\]
where $\varrho$ runs through all the zeros of $L(s)$ in the strip $0 \leq \sigma \leq 1$, excl. the zero $s = 0$ if there is one. Thus for $1 < \sigma \leq 2$, $t \geq 2$, by the theorem of \Go{\Here-s-77}{§~77},
\FA{131-1}\[\begin{aligned} \Re \sum\limits_{p,\,m} \frac{\chi(p^m)\log p}{p^{ms}} &= \Re\left(-\frac{L'(s)}{L(s)}\right) \\ &= \sum\limits_{p,\,m} \frac{\log p\,\Re\left(\chi(p^m)p^{-mti}\right)}{p^{m\sigma}} \\ &< -\sum\limits_{\varrho}\Re\left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right) + \frac{1}{2}\log t + c_1 \\ &= -\sum\limits_{\varrho}\left(\frac{\sigma-\beta}{(\sigma-\beta)^2+(t-\gamma)^2} + \frac{\beta}{\beta^2+\gamma^2}\right) + \frac{1}{2}\log t + c_1.\end{aligned} \tag{1}\]

First, since
\[\frac{\sigma-\beta}{(\sigma-\beta)^2+(t-\gamma)^2} + \frac{\beta}{\beta^2+\gamma^2} > 0,\]
it follows that for $1 < \sigma \leq 2$, $t \geq 2$,
\FA{131-2}\[\Re\left(-\frac{L'(s)}{L(s)}\right) < \frac{1}{2}\log t + c_1. \tag{2}\]
Let $c_1$, $c_2$, etc. be chosen once and for all so that the same constants work for all $h$ functions $L(s)$.

Further, let $\beta + \gamma i$ be a particular root with $\gamma \geq 2$. Then for $1 < \sigma \leq 2$ it follows from \FR{131-1}{(1)} that
\[\Re\left(-\frac{L'(\sigma+\gamma i)}{L(\sigma+\gamma i)}\right) < -\frac{1}{\sigma-\beta} + \frac{1}{2}\log\gamma + c_1,\]
so
\[\frac{1}{\sigma-\beta} < \frac{1}{2}\log\gamma + c_1 - \sum\limits_{p,\,m} \frac{\log p\,\Re\left(\chi(p^m)p^{-m\gamma i}\right)}{p^{m\sigma}}.\]

Now let
\[a_0 + a_1\cos\varphi + \cdots + a_n\cos n\varphi \geq 0\]
be an arbitrary cosine inequality in the sense of \Go{\Here-s-65}{§§~65} and \Go{\Here-s-79}{79}, so that it holds identically and satisfies the side conditions
\[0 < a_0 < a_1, \; a_2 \geq 0, \; \cdots, \; a_n \geq 0.\]
For $(N, k) = 1$ set
\[\chi(N) = e^{\omega(N)i},\]
\Pg{513}where $\omega(N)$ is determined up to an arbitrary additive multiple of $2\pi$. Now for $(N, k) = 1$ define
\[\begin{aligned} \chi_{(2)}(N) &= \chi^2(N) = e^{2\omega(N)i}, \\ \dots &\dots \\ \chi_{(n)}(N) &= \chi^n(N) = e^{n\omega(N)i},\end{aligned}\]
and for $(N, k) > 1$ put
\[\begin{aligned} \chi_{(2)}(N) &= \chi^2(N) = 0, \\ \dots &\dots \\ \chi_{(n)}(N) &= \chi^n(N) = 0.\end{aligned}\]
Then
\[\chi_{(2)}(N), \; \cdots, \; \chi_{(n)}(N)\]
are obviously characters modulo $k$ as well. Now, denoting the corresponding functions\footnote{Of course, some of these may be the same.} by
\[L_{(2)}(s), \; \cdots, \; L_{(n)}(s),\]
we find for $1 < \sigma \leq 2$, with only primes that do not divide $k$ included in $\sideset{}{'}\sum$, that
\[\begin{aligned}{}&\frac{1}{\sigma-\beta} < \frac{1}{2}\log\gamma + c_1 - \sideset{}{'}\sum\limits_{p,\,m} \frac{\log p\cos\left(\omega(p^m) - m\gamma\log p\right)}{p^{m\sigma}} \\ &\leq \frac{1}{2}\log\gamma + c_1 + \sideset{}{'}\sum\limits_{p,\,m} \frac{\log p\left(\frac{a_0}{a_1} + \frac{a_2}{a_1}\cos\left(2\omega(p^m) - 2m\gamma\log p\right) + \cdots + \frac{a_n}{a_1}\cos\left(n\omega(p^m) - nm\gamma\log p\right)\right)}{p^{m\sigma}} \\ &= \frac{1}{2}\log\gamma + c_1 + \frac{a_0}{a_1}\sideset{}{'}\sum\limits_{p,\,m}\frac{\log p}{p^{m\sigma}} + \frac{a_2}{a_1}\Re\sideset{}{'}\sum\limits_{p,\,m}\frac{\log p\,\chi_{(2)}(p^m)}{p^{m(\sigma+2\gamma i)}} + \cdots + \frac{a_n}{a_1}\Re\sideset{}{'}\sum\limits_{p,\,m}\frac{\log p\,\chi_{(n)}(p^m)}{p^{m(\sigma+n\gamma i)}} \\ &\leq \frac{1}{2}\log\gamma + c_1 - \frac{a_0}{a_1}\frac{\zeta'(\sigma)}{\zeta(\sigma)} - \frac{a_2}{a_1}\Re\left(\frac{L'_{(2)}(\sigma+2\gamma i)}{L_{(2)}(\sigma+2\gamma i)}\right) - \cdots - \frac{a_n}{a_1}\Re\left(\frac{L'_{(n)}(\sigma+n\gamma i)}{L_{(n)}(\sigma+n\gamma i)}\right).\end{aligned}\]
We can apply \FR{131-2}{(2)} to each of the functions $L_{(2)}(s), \cdots, L_{(n)}(s)$. For all roots of the given $L(s)$ with $\gamma \geq 2$ and for $1 < \sigma \leq 2$ we therefore have
\[\frac{1}{\sigma-\beta} < c_2 + \frac{a_0}{a_1}\frac{1}{\sigma-1} + \frac{a_1+a_2+\cdots+a_n}{2a_1}\log\gamma.\]
From this it follows, word for word as in \Go{\Here-s-79}{§~79}: For every
\[a > \frac{a_1+a_2+\cdots+a_n}{2\left(\sqrt{a_1}-\sqrt{a_0}\right)^2}\]
\Pg{514}there is a $t_0$ such that for $\varkappa = 1, \cdots, h$, $t \geq t_0$, $\sigma \geq 1 - \frac{1}{a}\frac{1}{\log t}$,
\[L(s) \neq 0.\]
By symmetry, for $t \leq -t_0$, $\sigma \geq 1 - \frac{1}{a}\frac{1}{\log(-t)}$, we also have
\[L(s) \neq 0.\]

Thus by \Go{\Here-s-79}{§~79}, for example,
\[a = 20\]
has this property.

\Sect{132}{§~132.\SourceMark{132}}{Application to the prime number problem.}{§ 132. Application to the prime number problem.}

\textbf{Theorem:} {\itshape If $b > 0$, then for $\varkappa = 1, \cdots, h$, $t \geq 2$, $\sigma \geq 1 - \frac{b}{\log t}$ we have
\[|L(s)| < c_3\log t.\]
\par}

\textbf{Proof:} For $\varkappa = 1$ this follows from the first theorem of \Go{\Here-s-80}{§~80}, since
\[L(s) = \prod\limits_{p|k}\left(1 - \frac{1}{p^s}\right)\zeta(s).\]

For $\varkappa = 2, \cdots, h$, from a certain $t$ on (namely, for $t > e^b$), $\sigma > 0$ in the above domain, so
\[\begin{aligned} L(s) &= \sum\limits_{n=1}^{\infty}\frac{\chi(n)}{n^s} \\ &= \sum\limits_{n=1}^{t}\frac{\chi(n)}{n^s} + \sum\limits_{n=t+1}^{\infty}\frac{S(n)-S(n-1)}{n^s} \\ &= \sum\limits_{n=1}^{t}\frac{\chi(n)}{n^s} + \sum\limits_{n=t+1}^{\infty}S(n)\left(\frac{1}{n^s} - \frac{1}{(n+1)^s}\right) - \frac{S(t)}{([t]+1)^s} \\ &= O\sum\limits_{n=1}^{t}\frac{1}{n^{1-\frac{b}{\log t}}} + O\left(t\sum\limits_{n=t+1}^{\infty}\frac{1}{n^{2-\frac{b}{\log t}}}\right) + O\left(\frac{1}{t^{1-\frac{b}{\log t}}}\right) \\ &= O(\log t) + O(1) + O\left(\frac{1}{t}\right) \\ &= O(\log t),\end{aligned}\]
as claimed.

\Pg{515}Now it follows, word for word as in \Go{\Here-s-80}{§~80}, that if a positive $a$ has the property at the end of \Go{\Here-s-131}{§~131} (as $a = 20$ does, for example) and $t_0 \geq 3$, then for every $b < \frac{1}{a}$ in the domain $t \geq t_0$, $\sigma \geq 1 - \frac{b}{\log t}$ we have
\[\left|\frac{L'(s)}{L(s)}\right| < c_4 \log^3 t;\]
choose $t_0$ to be $> e^{2b}$ so that this domain lies in the half-plane $\sigma > \frac{1}{2}$.

Let $(k, l) = 1$ and let the progression $ky + l$ be given. From the relation valid for $\sigma > 1$ (cf. \Go{\Here-s-118}{§~118}),
\[\begin{aligned} K(s) &= \sum\limits_{p \equiv l} \frac{\log p}{p^s} \\ &= -\frac{1}{h} \sum\limits_{\varkappa = 1}^{h} \frac{1}{\chi_\varkappa(l)} \frac{L'_\varkappa(s)}{L_\varkappa(s)} - \sum\limits_{\substack{p^m \equiv l \\ m \geq 2}} \frac{\log p}{p^{ms}},\end{aligned}\]
it follows that for each $b < \frac{1}{a}$, for $|t| \geq t_0$, $\sigma \geq 1 - \frac{b}{\log |t|}$, the function $K(s)$ is regular and
\[|K(s)| < c_5 \log^3 |t|;\]
further, by \Go{\Here-s-118}{§~118}, $K(s)$ has at $s = 1$ a pole of the first order with residue $\frac{1}{h}$ and is otherwise regular for $\sigma = 1$.

Thus here too, word for word as in \Go{\Here-s-81}{§~81}, we find that for every $\alpha < \frac{1}{\sqrt{a}}$,
\[\begin{aligned} \Theta(x) &= \frac{1}{h} x + O\left(x e^{-\alpha \sqrt{\log x}}\right), \\ \Pi(x) &= \frac{1}{h} \operatorname{Li}(x) + O\left(x e^{-\alpha \sqrt{\log x}}\right).\end{aligned}\]

So, for example,
\[\Pi(x) = \frac{1}{h} \operatorname{Li}(x) + O\left(x e^{-\sqrt[3]{\log x}}\right),\]
and even
\[\Pi(x) = \frac{1}{h} \operatorname{Li}(x) + O\left(x e^{-0,2 \sqrt{\log x}}\right).\]

\setcounter{footnote}{0}\PaperStart{34}{33. The exact prime number formula for the arithmetic progression.}
\PartTitle{\Pg{516}Chapter Thirty-Three.}{The exact prime number formula for the arithmetic progression.}

\Sect{133}{§~133.\SourceMark{133}}{A lemma on $\frac{L'(s)}{L(s)}$.}{§ 133. A lemma on L'(s)/L(s).}

I now want to derive, as in Chapter 19, an exact formula for the function closely related to $\Pi(x)$:
\FA{133-1}\[\sideset{}{'}\sum\limits_{\substack{p^m \equiv l\Sic{27} \\ p^m \leq x}} \frac{1}{m}, \tag{1}\]
where for $x = p_0^{m_0}$ the last term is to be counted only $\frac{1}{2}$ times. For a change I take a slightly different route. I do not take the detour through the sums analogous to $F(x, r)$, but that means I must be more careful in applying Cauchy's theorem, since the integrand is not one-valued in the rectangle in question.

In place of \FR{133-1}{(1)}, for each character we need only consider
\[f(x) = f(x, \chi) = \sideset{}{'}\sum\limits_{p^m \leq x} \frac{\chi(p^m)}{m},\]
since the expression \FR{133-1}{(1)} is, after all,
\[= \frac{1}{h} \sum\limits_{\varkappa = 1}^{h} \frac{1}{\chi_\varkappa(l)} f(x, \chi_\varkappa).\]

For $\sigma > 1$,
\[\log L(s) = \sum\limits_{p, m} \frac{\chi(p^m)}{m p^{ms}}\]
is a one-valued regular function, and by \Go{\Here-s-86}{§~86}, for $x > 0$,
\[2 \pi i f(x) = \lim\limits_{T = \infty} \int\limits_{2 - Ti}^{2 + Ti} \frac{x^s}{s} \log L(s) ds.\]

\textbf{Theorem:} {\itshape For $\sigma \leq -1$, $|t| \geq 1$, and for $\sigma = -z + \mathfrak{a}$ $(z = 3, 5, 7, \cdots)$,
\[\left|\frac{L'(s)}{L(s)}\right| < c_1 \log |s|.\]
\par}

\Pg{517}\textbf{Proof:} By formula \FR{130-9}{(9)} of \Go{\Here-s-130}{§~130},
\[\begin{aligned} \frac{L'(s)}{L(s)} &= \frac{1}{2} \log \frac{\pi}{K} - \frac{\mathfrak{b}}{s} - \frac{\mathfrak{b}}{s - 1} + \sum\limits_{\nu = 1}^{\mathfrak{c}} \frac{\varepsilon_\nu \log p_\nu}{p_\nu^s - \varepsilon_\nu} - \frac{1}{2} \frac{\Gamma'\left(\frac{s + \mathfrak{a}}{2}\right)}{\Gamma\left(\frac{s + \mathfrak{a}}{2}\right)} + \frac{\xi'(s)}{\xi(s)}, \\ \frac{L'(1 - s)}{L(1 - s)} &= \frac{1}{2} \log \frac{\pi}{K} + \frac{\mathfrak{b}}{s - 1} + \frac{\mathfrak{b}}{s} + \sum\limits_{\nu = 1}^{\mathfrak{c}} \frac{\varepsilon_\nu \log p_\nu}{p_\nu^{1 - s} - \varepsilon_\nu} - \frac{1}{2} \frac{\Gamma'\left(\frac{1 - s + \mathfrak{a}}{2}\right)}{\Gamma\left(\frac{1 - s + \mathfrak{a}}{2}\right)} + \frac{\xi'(1 - s)}{\xi(1 - s)},\end{aligned}\]
so, using the functional equation
\[\frac{\xi'(1 - s)}{\xi(1 - s)} = -\frac{\bar{\xi}'(s)}{\bar{\xi}(s)}\]
and writing $\bar{L}(s)$ for the function corresponding to the conjugate character, we have
\FA{133-2}\[\begin{aligned} \frac{L'(1 - s)}{L(1 - s)} &= \frac{1}{2} \log \frac{\pi}{K} + \frac{\mathfrak{b}}{s - 1} + \frac{\mathfrak{b}}{s} + \sum\limits_{\nu = 1}^{\mathfrak{c}} \frac{\varepsilon_\nu \log p_\nu}{p_\nu^{1 - s} - \varepsilon_\nu} - \frac{1}{2} \frac{\Gamma'\left(\frac{1 - s + \mathfrak{a}}{2}\right)}{\Gamma\left(\frac{1 - s + \mathfrak{a}}{2}\right)} \\ &\quad + \frac{1}{2} \log \frac{\pi}{K} - \frac{\mathfrak{b}}{s} - \frac{\mathfrak{b}}{s - 1} + \sum\limits_{\nu = 1}^{\mathfrak{c}} \frac{\bar{\varepsilon}_\nu \log p_\nu}{p_\nu^s - \bar{\varepsilon}_\nu} - \frac{1}{2} \frac{\Gamma'\left(\frac{s + \mathfrak{a}}{2}\right)}{\Gamma\left(\frac{s + \mathfrak{a}}{2}\right)} - \frac{\bar{L}'(s)}{\bar{L}(s)} \\ &= \log \frac{\pi}{K} + \sum\limits_{\nu = 1}^{\mathfrak{c}} \frac{\varepsilon_\nu \log p_\nu}{p_\nu^{1 - s} - \varepsilon_\nu} + \sum\limits_{\nu = 1}^{\mathfrak{c}} \frac{\bar{\varepsilon}_\nu \log p_\nu}{p_\nu^s - \bar{\varepsilon}_\nu} - \frac{1}{2} \frac{\Gamma'\left(\frac{1 - s + \mathfrak{a}}{2}\right)}{\Gamma\left(\frac{1 - s + \mathfrak{a}}{2}\right)} - \frac{1}{2} \frac{\Gamma'\left(\frac{s + \mathfrak{a}}{2}\right)}{\Gamma\left(\frac{s + \mathfrak{a}}{2}\right)} - \frac{\bar{L}'(s)}{\bar{L}(s)}.\end{aligned} \tag{2}\]

Now
\[\begin{aligned} \frac{\Gamma\left(\frac{s + \mathfrak{a}}{2}\right)}{\Gamma\left(\frac{1 - s + \mathfrak{a}}{2}\right)} &= \frac{1}{\pi} \Gamma\left(\frac{s + \mathfrak{a}}{2}\right) \Gamma\left(\frac{1 + s - \mathfrak{a}}{2}\right) \sin \left(\pi \left(\frac{1 - s + \mathfrak{a}}{2}\right)\right) \\ &= \frac{1}{\pi} \Gamma\left(\frac{s + \mathfrak{a}}{2}\right) \Gamma\left(\frac{1 + s - \mathfrak{a}}{2}\right) \cos \frac{(s - \mathfrak{a}) \pi}{2} \\ &= \frac{1}{\pi} \Gamma\left(\frac{s}{2}\right) \Gamma\left(\frac{1 + s}{2}\right) \cos \frac{(s - \mathfrak{a}) \pi}{2} \\ &= \frac{1}{\pi} \frac{2 \sqrt{\pi}}{2^s} \Gamma(s) \cos \frac{(s - \mathfrak{a}) \pi}{2} \\ &= \frac{\Gamma(s) \cos \frac{(s - \mathfrak{a}) \pi}{2}}{2^{s - 1} \sqrt{\pi}},\end{aligned}\]
\Pg{518}so for the expression that occurs in \FR{133-2}{(2)} we have
\[-\frac{1}{2} \frac{\Gamma'\left(\frac{1 - s + \mathfrak{a}}{2}\right)}{\Gamma\left(\frac{1 - s + \mathfrak{a}}{2}\right)} - \frac{1}{2} \frac{\Gamma'\left(\frac{s + \mathfrak{a}}{2}\right)}{\Gamma\left(\frac{s + \mathfrak{a}}{2}\right)} = -\frac{\Gamma'(s)}{\Gamma(s)} + \frac{\pi}{2} \operatorname{tg} \frac{(s - \mathfrak{a}) \pi}{2} + \log 2.\]
Here, if the estimate is understood to refer to increasing $|s|$, we have for $\sigma \geq 2$, by \Go{\Here-s-82}{§~82},
\[-\frac{\Gamma'(s)}{\Gamma(s)} = O(\log |s|);\]
further, for $t \leq -1$,
\[\begin{aligned} \left|\operatorname{tg} \frac{(s - \mathfrak{a}) \pi}{2}\right| &= \left|\frac{e^{\pi i (\sigma - \mathfrak{a} + ti)} - 1}{e^{\pi i (\sigma - \mathfrak{a} + ti)} + 1}\right| \\ &\leq \frac{e^{-\pi t} + 1}{e^{-\pi t} - 1} \\ &\leq \frac{e^\pi + 1}{e^\pi - 1},\end{aligned}\]
so for $t \geq 1$ we likewise have
\[\left|\operatorname{tg} \frac{(s - \mathfrak{a}) \pi}{2}\right| \leq \frac{e^\pi + 1}{e^\pi - 1},\]
and for $\sigma = 4 - \mathfrak{a}, 6 - \mathfrak{a}, \cdots, 1 + z - \mathfrak{a}, \cdots$ together with $t \leq 0$ we have
\[\begin{aligned} \left|\operatorname{tg} \frac{(s - \mathfrak{a}) \pi}{2}\right| &= \frac{e^{-\pi t} - 1}{e^{-\pi t} + 1} \\ &< 1,\end{aligned}\]
so for $\sigma = 1 + z - \mathfrak{a}$ $(z = 3, 5, \cdots)$, $t \geq 0$, we likewise have
\[\left|\operatorname{tg} \frac{(s - \mathfrak{a}) \pi}{2}\right| < 1.\]
Further, for $\sigma \geq 2$,
\[\begin{aligned} \left|\sum\limits_{\nu = 1}^{\mathfrak{c}} \frac{\varepsilon_\nu \log p_\nu}{p_\nu^{1 - s} - \varepsilon_\nu}\right| &\leq \sum\limits_{\nu = 1}^{\mathfrak{c}} \frac{\log p_\nu}{1 - \frac{1}{p_\nu}}, \\ \left|\sum\limits_{\nu = 1}^{\mathfrak{c}} \frac{\bar{\varepsilon}_\nu \log p_\nu}{p_\nu^s - \bar{\varepsilon}_\nu}\right| &\leq \sum\limits_{\nu = 1}^{\mathfrak{c}} \frac{\log p_\nu}{p_\nu^2 - 1}\end{aligned}\]
\Pg{519}and
\[\left|-\frac{\overline{L}'(s)}{\overline{L}(s)}\right| \leq \sum\limits_{p,m} \frac{\log p}{p^{2m}}.\]

So \FR{133-2}{(2)} gives, for $\sigma \geq 2$, $|t| \geq 1$, and for $\sigma = 1 + z - \mathfrak{a}$, $t \gtreqless 0$,
\[\frac{L'(1-s)}{L(1-s)} = O(\log|s|),\]
and consequently, for $\sigma \leq -1$, $|t| \geq 1$, and for $\sigma = -z + \mathfrak{a}$, $t \gtreqless 0$,
\[\begin{aligned} \frac{L'(s)}{L(s)} &= O(\log|1-s|) \\ &= O(\log|s|),\end{aligned}\]
which was to be proved.

\Sect{134}{§~134.\SourceMark{134}}{Lemmas on $N(T)$.}{§ 134. Lemmas on N(T).}

Let $N(T)$ now be the number of zeros $\varrho$ of $L(s)$ whose ordinate lies between $0$ (excl.) and $T$ (incl.). Here the zeros are not symmetric about the real axis; but it is still enough to consider the zeros in the upper half-plane, since there are none or only finitely many on the real axis between $0$ and $1$, and the zeros in the lower half-plane are conjugate to those of $\overline{L}(s)$ in the upper half-plane.

\AtKey{\Here-th-1468}\textbf{Theorem 1:} {\itshape We have
\[N(T+1) - N(T) = O(\log T).\]
\par}

It follows that there are also only $O(\log T)$ zeros in the interval of ordinates from $-T$ (excl.) to $-(T+1)$ (incl.).

\textbf{Proof:} By the identity
\FA{134-1}\[\frac{L'(s)}{L(s)} = \frac{\mathfrak{d}-\mathfrak{b}}{s} - \frac{\mathfrak{b}}{s-1} + b - \frac{1}{2}\frac{\Gamma'\left(\frac{s+\mathfrak{a}}{2}\right)}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} + \sum\limits_{\varrho}\left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right), \tag{1}\]
already used for another purpose in \Go{\Here-s-131}{§~131}, we have
\[\sum\limits_{\varrho}\left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right) = \frac{L'(s)}{L(s)} + \frac{\mathfrak{b}-\mathfrak{d}}{s} + \frac{\mathfrak{b}}{s-1} - b + \frac{1}{2}\frac{\Gamma'\left(\frac{s+\mathfrak{a}}{2}\right)}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)}.\]
\Pg{520}So for $s = 2 + Ti$ we have
\[\sum\limits_{\varrho}\left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right) = O(\log T).\]

From this, Theorem \Go{\Here-th-1468}{1} follows word for word as in \Go{\Here-s-84}{§~84}, and so do the following two theorems:

\AtKey{\Here-th-1472}\textbf{Theorem 2:}
\[\sum\limits_{|T-\gamma| \geq 1} \frac{1}{(T-\gamma)^2} = O(\log T).\]

\AtKey{\Here-th-1473}\textbf{Theorem 3:} For $s = \sigma + Ti$, $-1 \leq \sigma \leq 2$, \emph{we have}
\[\sum\limits_{|T-\gamma| \geq 1}\left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right) = O(\log T).\]

By symmetry, for $s = \sigma - Ti$, $-1 \leq \sigma \leq 2$, we likewise have
\[\sum\limits_{|-T-\gamma| \geq 1}\left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right) = O(\log T).\]

\Sect{135}{§~135.\SourceMark{135}}{The numbers $T_g$ and a lemma on $\log L(s)$.}{§ 135. The numbers Tg and a lemma on log L(s).}

Now, as in \Go{\Here-s-85}{§~85}, let us introduce numbers $T_g$ $(g = 2, 3, \cdots)$, where $g < T_g < g + 1$; here we must take care that $T_g$ and $-T_g$ are at a distance of at least $\frac{1}{c_2 \log T_g}$ from the ordinate of every zero, which is indeed possible by Theorem \Go{\Here-th-1468}{1} of \Go{\Here-s-134}{§~134}.

With these numbers taken as fixed, I prove the following

\textbf{Theorem:} {\itshape 1. If we continue the function
\[\log L(s) = \sum\limits_{p,m} \frac{\chi(p^m)}{m\, p^{ms}},\]
regular for $\sigma > 1$, to the left along the line at ordinate $T_g$ $(g = 2, 3, \cdots)$ or at ordinate $-T_g$, then for $\sigma \leq 2$, $t = T_g$ in the first case and for $\sigma \leq 2$, $t = -T_g$ in the second, we have
\[|\log L(s)| < c_3 (3 - \sigma) \log^2|s|.\]
2. If for an odd $z \geq 3$ we continue the value found for
\[\log L(-z + \mathfrak{a} + T_g i)\]
downward along the vertical line $\sigma = -(z - \mathfrak{a})$, then for $\sigma = -z + \mathfrak{a}$, $T_g \geq t \geq -T_g$, we have
\[|\log L(s)| < c_4 (z + T_g) \log^2(z + T_g).\]
\par}

\Pg{521}\textbf{Proof:} 1. For $-1 \leq \sigma \leq 2$, $t = \pm T_g$, by formula \FR{134-1}{(1)} of \Go{\Here-s-134}{§~134} we have
\[\frac{L'(s)}{L(s)} = \frac{\mathfrak{d}-\mathfrak{b}}{s} - \frac{\mathfrak{b}}{s-1} + b - \frac{1}{2}\frac{\Gamma'\left(\frac{s+\mathfrak{a}}{2}\right)}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)} + \sideset{}{'}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right) + \sideset{}{''}\sum\limits_{\varrho}\left(\frac{1}{s-\varrho} + \frac{1}{\varrho}\right),\]
where $|\pm T_g - \gamma| \geq 1$ for the terms in $\sideset{}{'}\sum$, and $< 1$ for those in $\sideset{}{''}\sum$. On the right the first three terms are $O(1)$, the fourth is $O(\log|s|)$, and the fifth is also $O(\log|s|)$ by Theorem \Go{\Here-th-1473}{3} of the \Go{\Here-s-134}{preceding section}; the sixth has, by Theorem \Go{\Here-th-1468}{1} of the \Go{\Here-s-134}{preceding section}, $O(\log T_g)$ terms, which by the definition of the numbers $T_g$ are uniformly $O(\log T_g)$. Hence for $-1 \leq \sigma \leq 2$, $t = \pm T_g$, we have
\[\left|\frac{L'(s)}{L(s)}\right| < c_5 \log^2|s|.\]

For $\sigma \leq -1$, $t = \pm T_g$, by the theorem of \Go{\Here-s-133}{§~133},
\[\begin{aligned} \left|\frac{L'(s)}{L(s)}\right| &< c_1 \log|s| \\ &< c_6 \log^2|s|.\end{aligned}\]

Thus for $\sigma \leq 2$, $t = \pm T_g$,
\[\left|\frac{L'(s)}{L(s)}\right| < c_7 \log^2|s|.\]

Now
\[|\log L(s)| = \left|\log L(2 \pm T_g i) + \int\limits_{2 \pm T_g i}^{s} \frac{L'(u)}{L(u)}\, du\right|;\]
on the path from $s$ to $2 \pm T_g i$ the absolute value of the integrand is
\[\begin{aligned}{}&< c_7 \log^2(\operatorname{Max.}(|s|, |2 \pm T_g i|)) \\ &< c_8 \log^2|s|,\end{aligned}\]
so
\[\begin{aligned} |\log L(s)| &< c_9 + (2 - \sigma) c_8 \log^2|s| \\ &< c_3 (3 - \sigma) \log^2|s|.\end{aligned}\]

2. For $\sigma = -z + \mathfrak{a}$, $T_g \geq t \geq -T_g$, we therefore have, by applying the theorem of \Go{\Here-s-133}{§~133} once more,
\[\begin{aligned}{}&|\log L(s)| = \left|\log L(-z + \mathfrak{a} + T_g i) + \int\limits_{-z+\mathfrak{a}+T_g i}^{s} \frac{L'(u)}{L(u)}\, du\right| \\ &< c_3 (3 + z - \mathfrak{a}) \log^2|-z + \mathfrak{a} + T_g i| + 2 T_g c_1 \log|-z + \mathfrak{a} + T_g i| \\ &< c_4 (z + T_g) \log^2(z + T_g),\end{aligned}\]
where, as required, $c_4$ is independent of $z$ and $g$.

\Sect{136}{\Pg{522}§~136.\SourceMark{136}}{Application of Cauchy's integral theorem.}{§ 136. Application of Cauchy's integral theorem.}

Now let $x > 1$, let $g$ be an integer $\geq 2$, and let $z$ be an odd number $\geq 3$. Apply Cauchy's theorem to the integrand $\frac{x^s}{s} \log L(s)$, traversing in the positive direction the rectangle with vertices $2 \pm T_g i$, $-z + \mathfrak{a} \pm T_g i$. The rectangle is cut open along each horizontal line $t = \gamma$ $(\gamma \gtrless 0)$ in the interval of ordinates $(-T_g \cdots T_g)$ that contains at least one zero of $L(s)$, from $-z + \mathfrak{a} + \gamma i$ to the rightmost zero, and along the real axis from $-z + \mathfrak{a}$ to $1$ for the principal character, and for a non-principal character to $0$ or to the largest positive zero if there are any. Then the integrand is regular in the interior of this simply connected region. On the boundary it has a pole (for $1 - \mathfrak{a} + \mathfrak{d} - \mathfrak{b} = 0$) or an algebraic-logarithmic infinity (for $1 - \mathfrak{a} + \mathfrak{d} - \mathfrak{b} > 0$) at $s = 0$, and logarithmic infinities at:

1. For the principal character, $s = 1$ (otherwise not),

2. any real zeros of $L(s)$ between $0$ (excl.) and $1$ (excl.),

3. $s = -2 + \mathfrak{a}, -4 + \mathfrak{a}, \cdots, -2\left[\frac{z}{2}\right] + \mathfrak{a} = -z + 1 + \mathfrak{a}$,

4. the $\varrho$ for which $-T_g < \gamma < 0$ or $0 < \gamma < T_g$.

When we apply Cauchy's theorem, if we traverse both edges of each cut, we may integrate right up to each logarithmic branch point (that is, to the points in the four categories above); only at the point $0$ must we make a detour above and below. That is, let us avoid it by two semicircles (around it), one above and one below, of radius $\delta$, with $\delta$ chosen so small that every other singular point lies outside.

Cauchy's theorem gives, for the full circuit,
\[\int \frac{x^s}{s} \log L(s)\, ds = 0.\]

We treat the cut with ordinate $\gamma$ in the same way whether the ordinate is positive or negative: let the distinct zeros lying on it, taken from left to right, be $\varrho_1, \cdots, \varrho_\nu$, with orders $\lambda_1, \cdots, \lambda_\nu$. Since
\[\log L(s) - \lambda_n \log(s - \varrho_n) \qquad (n = 1, \cdots, \nu)\]
\Pg{523}is regular at $\varrho_n$, we have, if $\varrho_0$ denotes the endpoint $-z+\mathfrak{a}+\gamma i$ of the cut, the following contribution to the integral from both edges of the segment from $\varrho_{n-1}$ to $\varrho_n$:
\[2\pi i(\lambda_n+\lambda_{n+1}+\cdots+\lambda_\nu)\int\limits_{\varrho_{n-1}}^{\varrho_n}\frac{x^s}{s}ds;\]
so the integral over both edges of the whole cut is
\[2\pi i\left(\lambda_1\int\limits_{-z+\mathfrak{a}+\gamma i}^{\varrho_1}\frac{x^s}{s}ds+\cdots+\lambda_\nu\int\limits_{-z+\mathfrak{a}+\gamma i}^{\varrho_\nu}\frac{x^s}{s}ds\right)=2\pi i\sum\limits_{\varrho}\int\limits_{-z+\mathfrak{a}+\gamma i}^{\varrho}\frac{x^s}{s}ds,\]
the sum extending over all $\varrho$ with ordinate $\gamma$, with multiple $\varrho$ counted the corresponding number of times.

On the cut along the real axis, each negative zero $-2q+\mathfrak{a}\left(q=1,\cdots,\left[\frac{z}{2}\right]\right)$ also gives the corresponding contribution
\[2\pi i\int\limits_{-z+\mathfrak{a}}^{-2q+\mathfrak{a}}\frac{x^s}{s}ds;\]
for each zero $\mathfrak{r}$ to the right of $0$ (where multiple $\mathfrak{r}$ are counted with multiplicity), the segment from $-z+\mathfrak{a}$ to $\mathfrak{r}$ (excl. the part from $-\delta$ to $\delta$) likewise gives the contribution
\FA{136-1}\[2\pi i\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{\mathfrak{r}}\frac{x^s}{s}ds\right);\tag{1}\]
for $1$, since
\[\log L(s)+\mathfrak{b}\log(s-1)\]
is regular there, the contribution is
\FA{136-2}\[-2\pi i\mathfrak{b}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{1}\frac{x^s}{s}ds\right).\tag{2}\]
In addition, for the point $0$, which is a zero of $L(s)$ of order $(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})$\footnote{Of course $1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b}=0$ is possible, namely for $\mathfrak{a}=0$, $\mathfrak{b}=1$, $\mathfrak{d}=0$ and for $\mathfrak{a}=1$, $\mathfrak{b}=0$, $\mathfrak{d}=0$.}, we must add the contribution
\FA{136-3}\[2\pi i(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds\tag{3}\]
\Pg{524}to that of the horizontal cut. Finally, for the two semicircles around $0$ we must add
\FA{136-4}\[\int\limits_{-\delta}^{\delta}\frac{x^s}{s}\log L(s)ds+\int\limits_{\delta}^{-\delta}\frac{x^s}{s}\log L(s)ds,\tag{4}\]
where the first integral is along the upper semicircle and the second along the lower (whereas all the preceding integrals
\[\int\frac{x^s}{s}ds\]
are to be taken along straight paths).

The horizontal cut (incl. the two semicircles) thus gives the following contribution, since the result is independent of $\delta$ and since expression \FR{136-1}{(1)} and expression \FR{136-2}{(2)}, and hence also the sum of expressions \FR{136-3}{(3)} and \FR{136-4}{(4)}, have limits as $\delta$ decreases to $0$:
\FA{136-5}\[\left\{\begin{aligned}{}&\qquad\qquad 2\pi i\sum\limits_{q=1}^{\frac{z}{2}}\int\limits_{-z+\mathfrak{a}}^{-2q+\mathfrak{a}}\frac{x^s}{s}ds\\&+2\pi i\sum\limits_{\mathfrak{r}}\lim\limits_{\delta=0}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{\mathfrak{r}}\frac{x^s}{s}ds\right)-2\pi i\mathfrak{b}\lim\limits_{\delta=0}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{1}\frac{x^s}{s}ds\right)\\&+\lim\limits_{\delta=0}\left(\int\limits_{-\delta}^{\delta}\frac{x^s}{s}\log L(s)ds+\int\limits_{\delta}^{-\delta}\frac{x^s}{s}\log L(s)ds+2\pi i(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds\right).\end{aligned}\right..\tag{5}\]

As for the last $\lim\limits_{\delta=0}$ in \FR{136-5}{(5)}, it can be calculated as follows, first in the case $1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b}=0$. It then reads
\[\lim\limits_{\delta=0}\left(\int\limits_{-\delta}^{\delta}\frac{x^s}{s}\log L(s)ds+\int\limits_{\delta}^{-\delta}\frac{x^s}{s}\log L(s)ds\right);\]
$L(0)$ is not $0$, so every branch of $\log L(s)$ is regular near $s=0$. Let $\log L(0)$ denote the value the function takes when continued along the real axis out of the half-plane $\sigma>1$, avoiding by detours above them the singular points $1$ and $\mathfrak{r}$, if present. Then near $s=0$ we have for the first integral
\[\log L(s)=\log L(0)+\alpha_1s+\alpha_2s^2+\cdots,\]
\Pg{525}and for the second, if $\mathfrak{e}$ denotes the number of positive zeros of $L(s)$,
\[\log L(s)=\log L(0)-2(\mathfrak{e}-\mathfrak{b})\pi i+\alpha_1s+\alpha_2s^2+\cdots;\]
so for the first integral we have
\[\frac{x^s}{s}\log L(s)=\frac{\log L(0)}{s}+\beta_0+\beta_1s+\cdots,\]
and for the second
\[\frac{x^s}{s}\log L(s)=\frac{\log L(0)-2(\mathfrak{e}-\mathfrak{b})\pi i}{s}+\gamma_0+\gamma_1s+\cdots.\]
Hence the first integral has the limit
\[\begin{aligned}\lim\limits_{\delta=0}\int\limits_{-\delta}^{\delta}\frac{x^s}{s}\log L(s)ds&=\lim\limits_{\delta=0}\log L(0)\int\limits_{-\delta}^{\delta}\frac{ds}{s}\\&=-\log L(0)\pi i,\end{aligned}\]
and the second the limit
\[\begin{aligned}\lim\limits_{\delta=0}\int\limits_{\delta}^{-\delta}\frac{x^s}{s}\log L(s)ds&=\lim\limits_{\delta=0}(\log L(0)-2(\mathfrak{e}-\mathfrak{b})\pi i)\int\limits_{\delta}^{-\delta}\frac{ds}{s}\\&=-(\log L(0)-2(\mathfrak{e}-\mathfrak{b})\pi i)\pi i.\end{aligned}\]
Thus in the case $L(0)\neq 0$ the last limit in \FR{136-5}{(5)} is
\[2\pi i(-\log L(0)+(\mathfrak{e}-\mathfrak{b})\pi i).\]

In the case
\[L(0)=0,\]
that is,
\[1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b}>0,\]
we have, above the axis in a neighborhood of $s=0$,
\[\log L(s)=(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\log s+\lambda+\alpha_1s+\alpha_2s^2+\cdots,\]
where $\log s$ denotes the value above and we have
\[\begin{aligned}\lambda&=\lim\limits_{s=0}\log\frac{L(s)}{s^{1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b}}}\\&=\lim\limits_{s=0}(\log L(s)-(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\log s)\end{aligned}\]
when we continue along the real axis toward $0$ with upward indentations around any preceding singular points. In a neighborhood of $s=0$ below the axis we have
\[\log L(s)=(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\log s+(\lambda-2(\mathfrak{e}-\mathfrak{b})\pi i)+\alpha_1s+\alpha_2s^2+\cdots,\]
\Pg{526}where $\log s$ denotes the value below. Hence above we have
\[\frac{x^s}{s}\log L(s)=(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\frac{x^s}{s}\log s+\frac{\lambda}{s}+\beta_0+\beta_1s+\cdots,\]
and below
\[\frac{x^s}{s}\log L(s)=(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\frac{x^s}{s}\log s+\frac{\lambda-2(\mathfrak{e}-\mathfrak{b})\pi i}{s}+\gamma_0+\gamma_1s+\cdots.\]
So the last limit in \FR{136-5}{(5)} is
\[2\pi i(-\lambda+(\mathfrak{e}-\mathfrak{b})\pi i)+(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\lim\limits_{\delta=0}\left(\int\limits_{-\delta}^{-\delta}\frac{x^s}{s}\log s ds+2\pi i\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds\right).\]
In this expression we have
\[\begin{aligned}\lim\limits_{\delta=0}\left(\int\limits_{-\delta}^{-\delta}\frac{x^s}{s}\log s ds+2\pi i\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds\right)&=\lim\limits_{\delta=0}\left(\int\limits_{-\delta}^{-\delta}\frac{\log s}{s}ds+2\pi i\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds\right)\\&=\lim\limits_{\delta=0}\left(\int\limits_{\pi}^{-\pi}\frac{\log\delta+\varphi i}{\delta e^{\varphi i}}\delta e^{\varphi i}id\varphi+2\pi i\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds\right)\\&=\lim\limits_{\delta=0}\left(i\int\limits_{\pi}^{-\pi}(\log\delta+\varphi i)d\varphi+2\pi i\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds\right)\\&=2\pi i\lim\limits_{\delta=0}\left(-\log\delta+\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds\right).\end{aligned}\]

The total contribution of the horizontal cut with the semicircles is thus in every case, with $\mathfrak{r}$ running through the real roots $\geq 0$ of $L(s)$, of which $\mathfrak{e}$ are positive,
\[\begin{aligned}{}&2\pi i\sum\limits_{q=1}^{\frac{z}{2}}\int\limits_{-z+\mathfrak{a}}^{-2q+\mathfrak{a}}\frac{x^s}{s}ds+2\pi i\sum\limits_{\mathfrak{r}}\lim\limits_{\delta=0}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{\mathfrak{r}}\frac{x^s}{s}ds\right)\\&-2\pi i\mathfrak{b}\lim\limits_{\delta=0}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{1}\frac{x^s}{s}ds\right)+2\pi i(-\log L(0)+(\mathfrak{e}-\mathfrak{b})\pi i),\end{aligned}\]
where in the case
\[L(0)=0\]
\Pg{527}the meaningless combination corresponding to the term or terms $\mathfrak{r}=0$,
\[\sum\limits_{\mathfrak{r}=0}\lim_{\delta=0}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{\mathfrak{r}}\frac{x^s}{s}ds\right)-\log L(0),\]
means
\[\lim_{\delta=0}\left(\sum\limits_{\mathfrak{r}=0}\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds-\log L(\delta)\right).\]
Indeed, in the case
\[L(0)=0,\]
the expression that takes the place of that combination is
\[\begin{aligned}{}&-\lambda+(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\lim_{\delta=0}\left(-\log\delta+\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds\right)\\ &=-\lim_{\delta=0}(\log L(\delta)-(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\log\delta)+(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\lim_{\delta=0}\left(-\log\delta+\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds\right)\\ &=\lim_{\delta=0}\left((1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds-\log L(\delta)\right)\\ &=\lim_{\delta=0}\left(\sum\limits_{\mathfrak{r}=0}\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds-\log L(\delta)\right).\end{aligned}\]

From now on let $\varrho$ denote only the non-real roots, so that the $\mathfrak{r}$ are kept separate. Applying Cauchy's theorem has then given the following: if I, II, III, IV denote the four sides of the rectangle, counted from $2-T_g i$ upward, with III excluding the cuts traversed along the way, then
\FA{136-6}\[\left\{\begin{aligned}{}&-\int\limits_{\mathrm{I}}-\int\limits_{\mathrm{II}}-\int\limits_{\mathrm{III}}-\int\limits_{\mathrm{IV}}=2\pi i\sum\limits_{-T_g<\gamma<T_g}\int\limits_{-z+\mathfrak{a}+\gamma i}^{\varrho}\frac{x^s}{s}ds+2\pi i\sum\limits_{q=1}^{\frac{z}{2}}\int\limits_{-z+\mathfrak{a}}^{-2q+\mathfrak{a}}\frac{x^s}{s}ds\\ &+2\pi i\sum\limits_{\mathfrak{r}}\lim_{\delta=0}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{\mathfrak{r}}\frac{x^s}{s}ds\right)-2\pi i\mathfrak{b}\lim_{\delta=0}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{1}\frac{x^s}{s}ds\right)\\ &+2\pi i(-\log L(0)+(\mathfrak{e}-\mathfrak{b})\pi i),\end{aligned}\right.,\tag{6}\]
where in the case
\[L(0)=0\]
\Pg{528}the point $0$, by the earlier conventions, is counted $(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})$ times as a value of $\mathfrak{r}$ (but $\mathfrak{e}$ still denotes only the number of $\mathfrak{r}>0$), and the now meaningless combination
\[(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\lim_{\delta=0}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{0}\frac{x^s}{s}ds\right)-\log L(0)\]
means the limit
\[\lim_{\delta=0}\left((1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds-\log L(\delta)\right)\]
for positive, decreasing $\delta$, where $\log L(\delta)$ denotes the value on the upper edge.

\Sect{137}{§~137.\SourceMark{137}}{Passage to the limit $z=\infty$.}{§ 137. Passage to the limit z=∞.}

I now pass to the limit $z=\infty$ in formula \FR{136-6}{(6)} of the \Go{\Here-s-136}{preceding section}, with $z$ running through odd values. I is independent of $z$. On III, $\log L(s)$ denotes the value in the second part of the theorem in \Go{\Here-s-135}{§~135}, with an error whose absolute value is at most $2\pi$ times the number of roots in the rectangle, that is,
\[<2\pi\left(N(T_g)+\bar{N}(T_g)+\frac{z}{2}+\mathfrak{e}+1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b}\right),\]
where $\bar{N}(T_g)$ denotes the number of zeros of $\bar{L}(s)$ with positive ordinate $<T_g$. Hence on III we have
\[\begin{aligned}{}&\left|\frac{x^s}{s}\log L(s)\right|\\ &<\frac{x^{-z+\mathfrak{a}}}{|s|}(c_4(z+T_g)\log^2(z+T_g)+2\pi N(T_g)+2\pi\bar{N}(T_g)+\pi z+2\pi(\mathfrak{e}+1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b}))\\ &<c_{10}x^{-z+\mathfrak{a}}((z+T_g)\log^2(z+T_g)+N(T_g)+\bar{N}(T_g)).\end{aligned}\]
So for $z=\infty$ the integrand has the limit $0$ uniformly; since the length of the path is independent of $z$, the integral has the limit $0$.

I claim further that the integrals over II and IV each have a limit for $z=\infty$ and can simply be extended along the infinite lines $t=\pm T_g$ between $\sigma=2$ and $\sigma=-\infty$. Indeed, by the first part of the theorem in \Go{\Here-s-135}{§~135}, for $t=\pm T_g$, $\sigma\leq 2$, we have
\FA{137-1}\[\begin{aligned}\left|\frac{x^s}{s}\log L(s)\right|&<\frac{x^{\sigma}}{|s|}c_3(3-\sigma)\log^2|s|\\ &<c_{11}x^{\sigma}(3-\sigma).\end{aligned}\tag{1}\]

\Pg{529}Further, on the right-hand side of formula \FR{136-6}{(6)} of the \Go{\Here-s-136}{preceding section}, each of the finitely many terms
\[\int\limits_{-z+\mathfrak{a}+\gamma i}^{\varrho}\frac{x^s}{s}ds\]
converges to
\[\int\limits_{-\infty+\gamma i}^{\varrho}\frac{x^s}{s}ds=\operatorname{Li}(x^{\varrho})\mp\pi i,\]
depending on whether $\gamma>0$ or $\gamma<0$; likewise, each of the finitely many terms
\[\lim_{\delta=0}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{\mathfrak{r}}\frac{x^s}{s}ds\right)\]
converges to
\[\operatorname{Li}(x^{\mathfrak{r}}).\]
Further,
\[\lim_{\delta=0}\left(\int\limits_{-z+\mathfrak{a}}^{-\delta}\frac{x^s}{s}ds+\int\limits_{\delta}^{1}\frac{x^s}{s}ds\right)\]
converges to
\[\operatorname{Li}(x).\]
Finally, since all the elements are negative, we have
\[\begin{aligned}\lim_{z=\infty}\sum\limits_{q=1}^{\frac{z}{2}}\int\limits_{-z+\mathfrak{a}}^{-2q+\mathfrak{a}}\frac{x^s}{s}ds&=\sum\limits_{q=1}^{\infty}\int\limits_{-\infty}^{-2q+\mathfrak{a}}\frac{x^s}{s}ds\\ &=-\sum\limits_{q=1}^{\infty}\int\limits_{1}^{\infty}\frac{x^{(-2q+\mathfrak{a})u}}{u}du\\ &=-\int\limits_{1}^{\infty}\frac{x^{\mathfrak{a}u}du}{u(x^{2u}-1)}\\ &=-\int\limits_{x}^{\infty}\frac{y^{\mathfrak{a}}dy}{y\log y(y^2-1)}\\ &=-\int\limits_{x}^{\infty}\frac{dy}{y^{1-\mathfrak{a}}\log y(y^2-1)}.\end{aligned}\]

\Pg{530}Thus the passage to the limit $z=\infty$ has given
\FA{137-2}\[\left\{\begin{aligned}{}&-\mathfrak{b}\operatorname{Li}(x)+\sum\limits_{-T_g<\gamma<T_g}(\operatorname{Li}(x^{\varrho})\mp\pi i)-\int\limits_{x}^{\infty}\frac{dy}{y^{1-\mathfrak{a}}\log y(y^2-1)}\\ &+\sum\limits_{\mathfrak{r}}\operatorname{Li}(x^{\mathfrak{r}})-\log L(0)+(\mathfrak{e}-\mathfrak{b})\pi i\\ &=-\frac{1}{2\pi i}\left(\int\limits_{-\infty-T_g i}^{2-T_g i}\frac{x^s}{s}\log L(s)ds+\int\limits_{2-T_g i}^{2+T_g i}\frac{x^s}{s}\log L(s)ds+\int\limits_{2+T_g i}^{-\infty+T_g i}\frac{x^s}{s}\log L(s)ds\right).\end{aligned}\right..\tag{2}\]
In this formula, in the case
\[L(0)=0,\]
the meaningless combination
\[(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\operatorname{Li}(x^0)-\log L(0)\]
denotes the limit
\[\lim_{\delta=0}\left((1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\int\limits_{-\infty}^{-\delta}\frac{x^s}{s}ds-\log L(\delta)\right);\]
this can also be written in the form
\[\lim_{\delta=0}((1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\operatorname{Li}(x^{\delta})-\log L(\delta)).\]
Indeed, we have\footnote{For we have
\[\operatorname{Li}(x^{\delta})=\lim_{\varepsilon=0}\left(\int\limits_{-\infty}^{-\varepsilon}\frac{x^s}{s}ds+\int\limits_{\varepsilon}^{\delta}\frac{x^s}{s}ds\right),\]
so
\[\int\limits_{-\infty}^{-\delta}\frac{x^s}{s}ds-\operatorname{Li}(x^{\delta})=-\lim_{\varepsilon=0}\left(\int\limits_{-\delta}^{-\varepsilon}\frac{x^s}{s}ds+\int\limits_{\varepsilon}^{\delta}\frac{x^s}{s}ds\right);\]
this has the limit $0$ for $\delta=0$, since for $\delta>0$, $\varepsilon>0$ we have
\[\int\limits_{-\delta}^{-\varepsilon}\frac{ds}{s}+\int\limits_{\varepsilon}^{\delta}\frac{ds}{s}=0.\]
}
\[\lim_{\delta=0}\left(\int\limits_{-\infty}^{-\delta}\frac{x^s}{s}ds-\operatorname{Li}(x^{\delta})\right)=0.\]

\Sect{138}{§~138.\SourceMark{138}}{Passage to the limit $g=\infty$ and final formula.}{§ 138. Passage to the limit g=∞ and final formula.}

I now pass to the limit $g=\infty$. The second integral on the right-hand side of \Go{\Here-s-137}{§~137}, \FR{137-2}{(2)} converges to $2\pi i f(x)$ \Pg{531}by \Go{\Here-s-133}{§~133}. The first and third integrals on the right converge to zero, since along the path we have, by \Go{\Here-s-137}{§~137}, \FR{137-1}{(1)},
\[\begin{aligned}\left|\frac{x^s}{s}\log L(s)\right| &< \frac{x^\sigma}{|s|}\,c_3(3-\sigma)\log^2|s| \\ &< c_{12}\,\frac{\log^2 T_g}{T_g}\,x^\sigma(3-\sigma);\end{aligned}\]
so the absolute value of each of the two integrals is
\[< c_{12}\,\frac{\log^2 T_g}{T_g}\int\limits_{-\infty}^{2} x^\sigma(3-\sigma)\,d\sigma,\]
which for $g=\infty$ has the limit $0$.

I therefore get
\[\begin{aligned}f(x) = {}&\mathfrak{b}\operatorname{Li}(x) - \lim_{g=\infty}\sum\limits_{-T_g<\gamma<T_g}(\operatorname{Li}(x^\varrho)\mp\pi i) \\ &+\int\limits_{x}^{\infty}\frac{dy}{y^{1-\mathfrak{a}}\log y\,(y^2-1)} - \sum\limits_{\mathfrak{r}}\operatorname{Li}(x^{\mathfrak{r}}) + \log L(0) + (\mathfrak{b}-\mathfrak{e})\pi i;\end{aligned}\]
and since this proves the existence of
\[\lim_{g=\infty}\sum\limits_{-T_g<\gamma<T_g}(\operatorname{Li}(x^\varrho)\mp\pi i),\]
the convergence of the series
\[\sum\limits_{\varrho}(\operatorname{Li}(x^\varrho)\mp\pi i),\]
ordered by increasing absolute value of $\gamma$, now follows easily. For we have
\[\lim_{g=\infty}\sum\limits_{g\leq|\gamma|\leq g+1}|\operatorname{Li}(x^\varrho)\mp\pi i| = 0\]
by
\[\begin{aligned}|\operatorname{Li}(x^\varrho)\mp\pi i| &= \left|\int\limits_{-\infty+\gamma i}^{\varrho}\frac{x^s}{s}\,ds\right| \\ &\leq \int\limits_{-\infty}^{1}\frac{x^\sigma}{g}\,d\sigma \\ &= \frac{x}{g\log x}\end{aligned}\]
and Theorem \Go{\Here-th-1468}{1} of \Go{\Here-s-134}{§~134}.

\Pg{532}This proves the final formula:
\[\begin{aligned}f(x) = {}&\mathfrak{b}\operatorname{Li}(x) - \sum\limits_{\varrho}(\operatorname{Li}(x^\varrho)\mp\pi i) + \int\limits_{x}^{\infty}\frac{dy}{y^{1-\mathfrak{a}}\log y\,(y^2-1)} \\ &-\sum\limits_{\mathfrak{r}}\operatorname{Li}(x^{\mathfrak{r}}) + \log L(0) + (\mathfrak{b}-\mathfrak{e})\pi i,\end{aligned}\]
where, to say it once more, in the case
\[L(0)=0,\]
what is meant by
\[-(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\operatorname{Li}(x^0)+\log L(0)\]
is the limit
\[\lim_{\delta=0}(-(1-\mathfrak{a}+\mathfrak{d}-\mathfrak{b})\operatorname{Li}(x^\delta)+\log L(\delta)),\]
and $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{d}$, $\mathfrak{e}$ have the following meanings:

$\mathfrak{a}=0$ for $\chi(-1)=1$,

$\mathfrak{a}=1$ for $\chi(-1)=-1$;

$\mathfrak{b}=1$ for the principal character,

$\mathfrak{b}=0$ for every other character;

$\mathfrak{d}=$ the number of primes dividing $k$ for which $\Chi(p)=1$;

$\mathfrak{e}=$ the number of positive roots of $L(s)$, and where $\log L(0)$ or $\log L(\delta)$ denotes the value reached by continuing along the real axis with upward indentations around the singular points.

\setcounter{footnote}{0}\PaperStart{35}{34. A more precise estimate of N(T).}
\PartTitle{Chapter Thirty-Four.}{A more precise estimate of $N(T)$.}

\Sect{139}{§~139.\SourceMark{139}}{Reduction to $N_0(T)$.}{§ 139. Reduction to N0(T).}

I will now estimate $N(T)$ as precisely as possible, along the lines of Chapter 20. For the principal character, $N(T)$ is obviously the old $N(T)$ plus the number of roots with positive ordinate $\leq T$ of the finitely many factors
\[1-\frac{1}{p^s};\]
since each such factor has
\[\frac{\log p}{2\pi}\,T+O(1)\]
\Pg{533}zeros in the interval of ordinates
\[0<t\leq T,\]
we have
\[N(T)=\frac{1}{2\pi}\,T\log T-\frac{1+\log(2\pi)-\sum\limits_{\nu=1}^{\mathfrak{c}}\log p_\nu}{2\pi}\,T+O(\log T).\]

I shall get the same result
\[N(T)=\frac{1}{2\pi}\,T\log T+AT+O(\log T),\]
with $A$ constant, for every other $L(s)$. Since the number of zeros of
\[\prod\limits_{\nu=1}^{\mathfrak{c}}\left(1-\frac{\varepsilon_\nu}{p_\nu^s}\right)\]
in the interval of ordinates
\[0<t\leq T\]
is obviously
\[\frac{\sum\limits_{\nu=1}^{\mathfrak{c}}\log p_\nu}{2\pi}\,T+O(1),\]
I need only prove that the number $N_0(T)$ of zeros $\varrho$ of $\xi(s)$ with positive ordinate $\leq T$ has the form
\[N_0(T)=\frac{1}{2\pi}\,T\log T+A_0T+O(\log T),\]
where $A_0$ is a constant which I shall also determine.

This implies in particular that
\[\sum\limits_{\varrho}\frac{1}{|\varrho|},\]
summed over all the roots of $\xi(s)$, diverges, as was announced in \Go{\Here-s-130}{§~130} and as could, incidentally, also be proved directly\footnote{For if that series converged, then, with $|s|=r$, we would have
\[\begin{aligned}\left|\prod\limits_{\varrho}\left(1-\frac{s}{\varrho}\right)\right| &\leq \prod\limits_{\varrho}\left(1+\frac{r}{|\varrho|}\right) \\ &\leq e^{r\sum\limits_{\varrho}\frac{1}{|\varrho|}},\end{aligned}\]
and so, by \Go{\Here-s-130}{§~130}, \FR{130-2}{(2)},
\[\xi(s,\chi)=O\left(e^{c_1r}\right),\]
which gives a contradiction just as it did there.}.

\Sect{140}{\Pg{534}§~140.\SourceMark{140}}{Proof of the theorem on $N_0(T)$.}{§ 140. Proof of the theorem on N0(T).}

We may assume without loss of generality that $T$ is not the ordinate of a zero. Let $\delta>0$ be chosen smaller than every positive ordinate of a zero. Then
\[2\pi N_0(T)=\Im\int\frac{\xi'(s)}{\xi(s)}\,ds,\]
where the integral is taken in the positive direction around the rectangle with vertices $2+\delta i$, $2+Ti$, $-1+Ti$, $-1+\delta i$.

The bottom segment $(-1+\delta i\cdots 2+\delta i)$ is independent of $T$.

On the right-hand segment $(2+\delta i\cdots 2+Ti)$ we use the identity that follows from \Go{\Here-s-130}{§~130}, \FR{130-9}{(9)} ($\mathfrak{b}$ is $0$ here),
\FA{140-1}\[\frac{L'(s)}{L(s)}=\frac{1}{2}\log\frac{\pi}{K}+\sum\limits_{\nu=1}^{\mathfrak{c}}\sum\limits_{m=1}^{\infty}\frac{\varepsilon_\nu^m\log p_\nu}{p_\nu^{ms}}-\frac{1}{2}\,\frac{\Gamma'\left(\frac{s+\mathfrak{a}}{2}\right)}{\Gamma\left(\frac{s+\mathfrak{a}}{2}\right)}+\frac{\xi'(s)}{\xi(s)}.\tag{1}\]
By Theorem \Go{\Here-th-996}{3} of \Go{\Here-s-90}{§~90} on $\Gamma(s)$, and since $\frac{L'(s)}{L(s)}$ on the left and the second term on the right are absolutely convergent Dirichlet series, this gives
\[\begin{aligned}\Im\int\limits_{2+\delta i}^{2+Ti}\frac{\xi'(s)}{\xi(s)}\,ds &= O(1)+\Im\int\limits_{2}^{2+Ti}\frac{\xi'(s)}{\xi(s)}\,ds \\ &= -\frac{1}{2}\,T\log\frac{\pi}{K}+\frac{T}{2}\log\frac{T}{2}-\frac{T}{2}+O(\log T).\end{aligned}\]

On the left-hand segment $(-1+Ti\cdots-1+\delta i)$, since
\[\frac{\xi'(s)}{\xi(s)}=-\frac{\bar{\xi}'(1-s)}{\bar{\xi}(1-s)},\]
we have
\[\begin{aligned}\Im\int\limits_{-1+Ti}^{-1+\delta i}\frac{\xi'(s)}{\xi(s)}\,ds &= O(1)+\Im\int\limits_{-1+Ti}^{-1}\frac{\xi'(s)}{\xi(s)}\,ds \\ &= O(1)-\Im\int\limits_{-1+Ti}^{-1}\frac{\bar{\xi}'(1-s)}{\bar{\xi}(1-s)}\,ds \\ &= O(1)+\Im\int\limits_{2-Ti}^{2}\frac{\bar{\xi}'(s)}{\bar{\xi}(s)}\,ds,\end{aligned}\]
\Pg{535}and thus, by the calculation above, which of course goes through in the same way in the lower half-plane,
\[= -\frac{1}{2} T \log \frac{\pi}{K} + \frac{T}{2} \log \frac{T}{2} - \frac{T}{2} + O(\log T).\]

On the horizontal segment at the top $(2 + Ti \cdots -1 + Ti)$, with $\varrho$ running through all the roots of $\xi(s)$, we have by \Go{\Here-s-130}{§~130}, \FR{130-2}{(2)},
\[\begin{aligned} \frac{\xi'(s)}{\xi(s)} &= B + \sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) \\ &= B + \sum\limits_{|T - \gamma| \geq 1} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) + \sum\limits_{|T - \gamma| < 1} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right).\end{aligned}\]
By \FR{140-1}{(1)}, for $s = 2 + Ti$ we have
\[\begin{aligned} \frac{\xi'(s)}{\xi(s)} &= O(\log T), \\ \sum\limits_{\varrho} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) &= O(\log T).\end{aligned}\]
Thus, although here, unlike in \Go{\Here-s-134}{§~134}, $\varrho$ runs only through the roots of $\xi(s)$ and not also those of
\[\prod\limits_{\nu = 1}^{c} \left(1 - \frac{\varepsilon_{\nu}}{p_{\nu}^{s}}\right)\]
(excl. $s = 0$ if present), we have along the horizontal path, as in Theorem 3 there,
\[\sum\limits_{|T - \gamma| \geq 1} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) = O(\log T);\]
further,
\[\sum\limits_{|T - \gamma| < 1} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right)\]
has only $O(\log T)$ terms, so that
\[\begin{aligned} \Im \int\limits_{2 + Ti}^{-1 + Ti} \sum\limits_{|T - \gamma| < 1} \left(\frac{1}{s - \varrho} + \frac{1}{\varrho}\right) ds &= \sum\limits_{|T - \gamma| < 1} \left(\Im \int\limits_{2 + Ti}^{-1 + Ti} \frac{ds}{s - \varrho} + \Im \left(\frac{-3}{\varrho}\right)\right) \\ &= O(\log T).\end{aligned}\]
The top segment thus gives the contribution
\[O(\log T),\]
and with it the final formula
\[N_0(T) = \frac{1}{2\pi} T \log T - \frac{1 + \log \frac{2\pi}{K}}{2\pi} T + O(\log T).\]

\OpenPart{part-8}{\Pg{536}Part Eight.}{Applications of the theory of primes in an arithmetic progression.}{Part Eight. Applications of the theory of primes in an arithmetic progression}

\setcounter{footnote}{0}\PaperStart{36}{35. On the decomposition of numbers into squares.}
\PartTitle{Chapter Thirty-Five.}{On the decomposition of numbers into squares.}

\Sect{141}{§~141.\SourceMark{141}}{Lemmas from the theory of definite binary quadratic forms.}{§ 141. Lemmas from the theory of definite binary quadratic forms.}

In this chapter and the next two, which after all are meant only as examples of how prime number theory can be applied and will not be used again later, I make an exception and draw on the theory of \Example{118}quadratic residues --- a subject covered in every textbook of elementary number theory. From a chapter not covered in the elementary textbooks, the one on the reduction of definite ternary quadratic forms, I develop in extenso everything I need here; since by way of introduction I do give analogous proofs of what I need from the theory of definite binary quadratic forms, the reader need know nothing about binary quadratic forms (even though they are usually covered in elementary texts).

\textbf{Definition:} {\itshape If $a, b, c$ are integers and $x$ and $y$ are integral variables,
\[ax^2 + 2bxy + cy^2\]
is called a binary quadratic form and is denoted by
\[(a, b, c).\footnotemark{}\postdisplaypenalty10000 \]\footnotetext{There is hardly any danger of confusion with the notation $(u, v)$ for the greatest common divisor of two numbers.}
\par}

If in place of $x$ and $y$ we introduce new variables by the equations with integral coefficients
\[\begin{aligned} x &= \alpha\xi + \beta\eta, \\ y &= \gamma\xi + \delta\eta,\end{aligned}\]
\Pg{537}we get
\[\begin{aligned}{}& ax^2 + 2bxy + cy^2 = a(\alpha\xi + \beta\eta)^2 + 2b(\alpha\xi + \beta\eta)(\gamma\xi + \delta\eta) + c(\gamma\xi + \delta\eta)^2 \\ & = (a\alpha^2 + 2b\alpha\gamma + c\gamma^2)\xi^2 + 2(a\alpha\beta + b(\alpha\delta + \beta\gamma) + c\gamma\delta)\xi\eta + (a\beta^2 + 2b\beta\delta + c\delta^2)\eta^2;\end{aligned}\]
that is, the substitution
\[\begin{pmatrix} \alpha & \beta \\ \gamma & \delta\end{pmatrix}\]
takes the form $(a, b, c)$ to $(a', b', c')$, where for brevity we have set
\[\begin{aligned} a' &= a\alpha^2 + 2b\alpha\gamma + c\gamma^2, \\ b' &= a\alpha\beta + b(\alpha\delta + \beta\gamma) + c\gamma\delta, \\ c' &= a\beta^2 + 2b\beta\delta + c\delta^2.\end{aligned}\]
In the language of matrix algebra we can write this more briefly and more elegantly as
\FA{141-1}\[\begin{pmatrix} a' & b' \\ b' & c' \end{pmatrix} = \begin{pmatrix} \alpha & \gamma \\ \beta & \delta \end{pmatrix} \begin{pmatrix} a & b \\ b & c \end{pmatrix} \begin{pmatrix} \alpha & \beta \\ \gamma & \delta \end{pmatrix}, \tag{1}\]
or in short
\[\begin{pmatrix} a' & b' \\ b' & c' \end{pmatrix} = S' \begin{pmatrix} a & b \\ b & c \end{pmatrix} S,\]
where $S'$ denotes the transpose of the substitution $S$; for indeed we have
\[\begin{aligned} a' &= \alpha(a\alpha + b\gamma) + \gamma(b\alpha + c\gamma), \\ b' &= \alpha(a\beta + b\delta) + \gamma(b\beta + c\delta) \\ &= \beta(a\alpha + b\gamma) + \delta(b\alpha + c\gamma), \\ c' &= \beta(a\beta + b\delta) + \delta(b\beta + c\delta).\end{aligned}\]

If
\[D = \begin{vmatrix} a & b \\ b & c\end{vmatrix}\]
is called the discriminant\footnote{For the application to ternary forms that follows, it is convenient here to call $ac - b^2$ the discriminant rather than $b^2 - ac$\Sic{28}, which is usual in elementary number theory.} of the form $(a, b, c)$, then for the form $(a', b', c')$ we have
\[D' = \begin{vmatrix} a & b \\ b & c \end{vmatrix} \begin{vmatrix} \alpha & \beta \\ \gamma & \delta \end{vmatrix}^2.\]
In particular, if for the determinant of the substitution we have
\[\begin{vmatrix} \alpha & \beta \\ \gamma & \delta \end{vmatrix} = 1,\]
\Pg{538}then
\[D' = D.\]

\textbf{Definition:} {\itshape Two forms $(a, b, c)$, $(a', b', c')$ are called \Example{8}equivalent if there is a substitution
\[S = \begin{pmatrix} \alpha & \beta \\ \gamma & \delta\end{pmatrix}\]
with determinant 1 that takes the first to the second.\par}

This definition is obviously symmetric; for in the case
\[\alpha\delta - \beta\gamma = 1\Sic{29},\]
\FR{141-1}{(1)} gives, since we then have
\[\begin{aligned} \begin{pmatrix} \alpha & \beta \\ \gamma & \delta \end{pmatrix}^{-1} &= \begin{pmatrix} \delta & -\beta \\ -\gamma & \alpha \end{pmatrix}, \\ \begin{pmatrix} \alpha & \gamma \\ \beta & \delta \end{pmatrix}^{-1} &= \begin{pmatrix} \delta & -\gamma \\ -\beta & \alpha \end{pmatrix},\end{aligned}\]
the equation
\[\begin{pmatrix} a & b \\ b & c \end{pmatrix}\Sic{30} = \begin{pmatrix} \delta & -\gamma \\ -\beta & \alpha \end{pmatrix} \begin{pmatrix} a' & b' \\ b' & c' \end{pmatrix} \begin{pmatrix} \delta & -\beta \\ -\gamma & \alpha \end{pmatrix},\]
where we also have
\[\begin{vmatrix} \delta & -\beta \\ -\gamma & \alpha \end{vmatrix} = 1.\]
By what precedes, equivalent forms in any case have the same discriminant.

The definition of equivalence also meets the condition that every form is equivalent to itself; for $(a, b, c)$ is taken to itself by the substitution $\begin{pmatrix} 1 & 0 \\ 0 & 1 \end{pmatrix}$:
\[\begin{pmatrix} 1 & 0 \\ 0 & 1 \end{pmatrix} \begin{pmatrix} a & b \\ b & c \end{pmatrix} \begin{pmatrix} 1 & 0 \\ 0 & 1 \end{pmatrix} = \begin{pmatrix} a & b \\ b & c \end{pmatrix}.\]

We also have the following

\textbf{Theorem:} {\itshape If two forms are equivalent to a third, they are equivalent to each other.\par}

\textbf{Proof:} Let $(a, b, c)$, $(a', b', c')$, $(a'', b'', c'')$ be the forms. Let the substitution $S$ take $(a, b, c)$ to $(a', b', c')$; let the substitution $T$ take $(a', b', c')$ to $(a'', b'', c'')$. Let $S$ and $T$ have determinant 1. Then we \Pg{539}have
\[\begin{aligned} \begin{pmatrix} a' & b' \\ b' & c' \end{pmatrix} &= S' \begin{pmatrix} a & b \\ b & c \end{pmatrix} S,\Sic{31} \\ \begin{pmatrix} a'' & b'' \\ b'' & c'' \end{pmatrix} &= T' \begin{pmatrix} a' & b' \\ b' & c' \end{pmatrix}\Sic{32} T \\ &= T'S' \begin{pmatrix} a & b \\ b & c \end{pmatrix} ST \\ &= (ST)' \begin{pmatrix} a & b \\ b & c \end{pmatrix} ST,\end{aligned}\]
where $ST$ is an integral substitution with determinant $1$.

So all forms of discriminant $D$ fall into classes of equivalent forms.

Two equivalent forms certainly represent the same numbers.

We are interested here only in the case
\[D > 0,\]
that is,
\[ac - b^2 > 0.\]
Then we always have
\[a \neq 0,\ c \neq 0,\]
and further
\[\begin{aligned} a(ax^2 + 2bxy + cy^2) &= (ax + by)^2 + Dy^2 \\ &\geq 0;\end{aligned}\]
so apart from $0$ the quadratic form represents either only positive or only negative numbers, according to the sign of $a$. It represents $0$ only for $x = 0$ and $y = 0$. It is enough to consider the former case, since $(a, b, c)$ and the form $(-a, -b, -c)$ have the same discriminant. Conversely, it is only in the case
\[D > 0,\ a > 0\]
that the form represents only numbers $\geq 0$ and represents the number $0$ only for the single set of values
\[x = 0,\ y = 0;\]
this follows at once from
\[a(ax^2 + 2bxy + cy^2) = (ax + by)^2 + Dy^2.\]

In the case
\[D > 0,\ a > 0\]
we speak of positive definite (binary integral quadratic), or simply definite, forms of positive discriminant\footnote{Any form would be positive definite, that is, always $\geq 0$, if it satisfied either the conditions $D \geq 0$, $a > 0$ or the conditions $D = 0$, $a = 0$, $c \geq 0$.}.

\Pg{540}\textbf{Theorem:} {\itshape Every definite form $(a, b, c)$ of positive discriminant is equivalent to at least one form $(a', b', c')$ for which
\[2|b'| \leq a' \leq c'.\]
\par}

\textbf{Proof:} Let $a''$ be the least positive number \Example{24}representable by the given form. Then there are two integers $\alpha$, $\gamma$ such that
\[a'' = a\alpha^2 + 2b\alpha\gamma + c\gamma^2.\]
Here $\alpha$ and $\gamma$ are relatively prime; for if they had a common divisor $d > 1$, then
\[\frac{a''}{d^2} = a\left(\frac{\alpha}{d}\right)^2 + 2b\,\frac{\alpha}{d}\,\frac{\gamma}{d} + c\left(\frac{\gamma}{d}\right)^2\]
would be representable by the given form, so $a''$ would not be the least such number.

We can therefore choose $\beta$ and $\delta$ so that
\[\alpha\delta - \beta\gamma = 1.\]
So the substitution $\begin{pmatrix} \alpha & \beta \\ \gamma & \delta \end{pmatrix}$ takes $(a, b, c)$ to $(a'', b'', c'')$, where $a''$ is the least positive representable number. Now apply to $(a'', b'', c'')$ a substitution $\begin{pmatrix} 1 & \beta'' \\ 0 & 1 \end{pmatrix}$, which in any case has determinant $1$ and in which $\beta''$ is still to be chosen. It gives $(a', b', c')$, where
\[\begin{aligned} a' &= a'', \\ b' &= a''\beta'' + b''.\end{aligned}\]
So the first coefficient $a'$ is still the least representable number. I can choose $\beta''$ so that
\[\begin{aligned} |b'| &\leq \frac{a''}{2} \\ &= \frac{a'}{2}.\end{aligned}\]
Since $c'$\Sic{33} is representable by $(a', b', c')$, we have
\[a' \leq c';\]
hence
\[2|b'| \leq a' \leq c',\]
so the required inequalities are satisfied.

\Pg{541}\textbf{Definition:} {\itshape A definite form $(a, b, c)$ of positive discriminant is called reduced if
\[2|b| \leq a \leq c.\]
\par}

We have thus proved that every form is equivalent to at least one \Example{120}reduced form, that is, that every class contains at least one reduced form.

\textbf{Theorem:} {\itshape In every reduced form we have
\[a \leq \frac{2}{\sqrt{3}} \sqrt{D}.\]
\par}

\textbf{Proof:} From
\[ac - b^2 = D\]
we get, by the reduction relations,
\[\begin{aligned} a^2 &\leq ac \\ &= b^2 + D \\ &\leq \frac{a^2}{4} + D, \\ \tfrac{3}{4}\,a^2 &\leq D, \\ a &\leq \frac{2}{\sqrt{3}} \sqrt{D}.\end{aligned}\]

For
\[D = 1\]
in particular, we thus have in every reduced form
\[\begin{aligned} a &\leq \frac{2}{\sqrt{3}}, \\ a &= 1, \\ |b| &\leq \frac{a}{2} \\ &= \frac{1}{2}, \\ b &= 0, \\ c &= \frac{b^2 + 1}{a} \\ &= 1;\end{aligned}\]
that is, there is only one reduced form of discriminant $1$, namely $(1, 0, 1)$. So every positive number representable by a form of discriminant $1$ is representable by the form $x^2 + y^2$, that is, can be decomposed into two squares.

\Pg{542}That is enough for us; but rather than break off at the most interesting point in this theory, I would still like to tell the reader unfamiliar with the theory of quadratic forms that the last theorem, in view of
\[\begin{aligned} 2|b| &\leq a \\ &\leq \frac{2}{\sqrt{3}} \sqrt{D}, \\ c &= \frac{b^2 + D}{a},\end{aligned}\]
gives the following at once: For each $D > 0$ there are only finitely many reduced forms; consequently, the class number of the definite binary quadratic forms of a given positive discriminant is finite.

\Sect{142}{§~142.\SourceMark{142}}{Lemmas on definite ternary quadratic forms.}{§ 142. Lemmas on definite ternary quadratic forms.}

\textbf{Definition:} {\itshape If
\[\begin{pmatrix} a_{11} & a_{12} & a_{13} \\ a_{21} & a_{22} & a_{23} \\ a_{31} & a_{32} & a_{33}\end{pmatrix}\]
is a symmetric matrix, so that
\[a_{12} = a_{21},\ a_{13} = a_{31},\ a_{23} = a_{32},\]
then
\[\sum\limits_{\mu,\nu=1}^{3} a_{\mu\nu}x_{\mu}x_{\nu} = a_{11}x_1^2 + 2a_{12}x_1x_2 + a_{22}x_2^2 + 2a_{13}x_1x_3 + 2a_{23}x_2x_3 + a_{33}x_3^2\]
is called a ternary quadratic form.\par}

For our purposes here, the coefficients and variables are integers.

Under the substitution
\[S = \begin{pmatrix} \alpha_{11} & \alpha_{12} & \alpha_{13} \\ \alpha_{21} & \alpha_{22} & \alpha_{23} \\ \alpha_{31} & \alpha_{32} & \alpha_{33} \end{pmatrix},\]
whose entries we take to be integers, that is, under the equations
\[\begin{aligned} x_1 &= \alpha_{11}\xi_1 + \alpha_{12}\xi_2 + \alpha_{13}\xi_3, \\ x_2 &= \alpha_{21}\xi_1 + \alpha_{22}\xi_2 + \alpha_{23}\xi_3, \\ x_3 &= \alpha_{31}\xi_1 + \alpha_{32}\xi_2 + \alpha_{33}\xi_3,\end{aligned}\]
\Pg{543}the form goes over to the new form
\[\sum\limits_{\mu,\nu=1}^{3} a'_{\mu\nu}\xi_\mu\xi_\nu,\]
where
\FA{142-1}\[\begin{pmatrix} a'_{11} & a'_{12} & a'_{13} \\ a'_{21} & a'_{22} & a'_{23} \\ a'_{31} & a'_{32} & a'_{33} \end{pmatrix} = S' \begin{pmatrix} a_{11} & a_{12} & a_{13} \\ a_{21} & a_{22} & a_{23} \\ a_{31} & a_{32} & a_{33} \end{pmatrix} S, \tag{1}\]
as we can see at once from
\[\begin{gathered} \sum\limits_{\mu,\nu=1}^{3} a_{\mu\nu}x_\mu x_\nu = \sum\limits_{\mu,\nu=1}^{3} a_{\mu\nu} \sum\limits_{\varrho=1}^{3} \alpha_{\mu\varrho}\xi_\varrho \sum\limits_{\sigma=1}^{3} \alpha_{\nu\sigma}\xi_\sigma, \\ a'_{\varrho\sigma} = \sum\limits_{\mu,\nu=1}^{3} \alpha_{\mu\varrho} a_{\mu\nu} \alpha_{\nu\sigma}.\end{gathered}\]

If we set
\[\begin{vmatrix} a_{11} & a_{12} & a_{13} \\ a_{21} & a_{22} & a_{23} \\ a_{31} & a_{32} & a_{33} \end{vmatrix} = D\]
and call it the discriminant of the form, then in the case
\[|S| = 1\]
the discriminant of the new form is given by
\[\begin{aligned} D' &= 1 \cdot D \cdot 1 \\ &= D.\end{aligned}\]

\textbf{Definition:} {\itshape Two forms are called equivalent if there is a substitution with determinant 1 that takes one to the other.\par}

So equivalent forms have the same discriminant; the definition of equivalence puts both forms on an equal footing, since \FR{142-1}{(1)} obviously gives
\[\begin{pmatrix} a_{11} & a_{12} & a_{13} \\ a_{21} & a_{22} & a_{23} \\ a_{31} & a_{32} & a_{33} \end{pmatrix} = (S^{-1})' \begin{pmatrix} a'_{11} & a'_{12} & a'_{13} \\ a'_{21} & a'_{22} & a'_{23} \\ a'_{31} & a'_{32} & a'_{33} \end{pmatrix} S^{-1}\]
and we have
\[|S^{-1}| = 1.\]

As with binary forms, the definition of equivalence here too meets the further conditions:

\Pg{544}1. Every form is equivalent to itself.

2. Two forms that are equivalent to a third are equivalent to each other.

So all forms of discriminant $D$ fall into classes of equivalent forms.

Two equivalent forms of course represent the same numbers.

Now suppose a given form
\[F(x_1, x_2, x_3) = \sum\limits_{\mu,\nu=1}^{3} a_{\mu\nu}x_\mu x_\nu\]
represents only numbers $\geq 0$ and represents the number $0$ only for the single set of values
\[x_1 = 0,\ x_2 = 0,\ x_3 = 0.\]
When does this happen? We have
\[\begin{aligned} a_{11}F = (a_{11}x_1 + a_{12}x_2 + a_{13}x_3)^2 &+ (a_{11}a_{22} - a_{12}^2)x_2^2 \\ &+ 2(a_{11}a_{23} - a_{12}a_{13})x_2x_3 + (a_{11}a_{33} - a_{13}^2)x_3^2.\end{aligned}\]
It is necessary that
\[a_{11} > 0,\]
for $a_{11}$ is a representable number, hence $\geq 0$, and if
\[a_{11} = 0,\]
then $0$ would also be representable for
\[x_1 = 1,\ x_2 = 0,\ x_3 = 0.\]
Further,
\[(a_{11}a_{22} - a_{12}^2)x_2^2 + 2(a_{11}a_{23} - a_{12}a_{13})x_2x_3 + (a_{11}a_{33} - a_{13}^2)x_3^2\]
must be a positive definite binary form with positive discriminant; for if this form were ever $\leq 0$ without $x_2$ and $x_3$ both vanishing, it would certainly be so for a set of values for which
\[a_{11}x_1 + a_{12}x_2 + a_{13}x_3 = 0\]
could be solved in integers for $x_1$. So $F$ could either take negative values or, without
\[x_1 = x_2 = x_3 = 0\]
holding at the same time, take the value $0$. The following conditions are therefore necessary:
\[\begin{array}{ll} 1) & a_{11} > 0, \\ 2) & a_{11}a_{22} - a_{12}^2 > 0, \\ 3) & \text{The discriminant of the quadratic form } > 0.\end{array}\]

\Pg{545}Obviously, these conditions 1), 2), 3) are also sufficient when taken together.

The discriminant of the quadratic form is
\[\begin{aligned}{}&(a_{11}a_{22} - a_{12}^2)(a_{11}a_{33} - a_{13}^2) - (a_{11}a_{23} - a_{12}a_{13})^2 \\ &= a_{11}^2a_{22}a_{33} - a_{11}a_{12}^2a_{33} - a_{11}a_{22}a_{13}^2 + a_{12}^2a_{13}^2 - a_{11}^2a_{23}^2 + 2a_{11}a_{12}a_{13}a_{23} - a_{12}^2a_{13}^2 \\ &= a_{11}(a_{11}a_{22}a_{33} - a_{11}a_{23}^2 + 2a_{12}a_{13}a_{23} - a_{12}^2a_{33} - a_{13}^2a_{22}) \\ &= a_{11}D.\end{aligned}\]
So the conditions are
\[\begin{array}{ll} 1) & a_{11} > 0, \\ 2) & \begin{vmatrix} a_{11} & a_{12} \\ a_{21} & a_{22} \end{vmatrix} > 0, \\ 3) & \begin{vmatrix} a_{11} & a_{12} & a_{13} \\ a_{21} & a_{22} & a_{23} \\ a_{31} & a_{32} & a_{33} \end{vmatrix} > 0.\end{array}\]

\textbf{Theorem:} {\itshape Every ternary form that vanishes only when all the variables are $0$ and is positive otherwise is equivalent to at least one form
\[F(\xi_1, \xi_2, \xi_3) = \sum\limits_{\mu,\nu=1}^{3} a_{\mu\nu}\xi_\mu\xi_\nu\]
for which we have
\[\begin{aligned} a_{11} &\leq \frac{4}{3}\sqrt[3]{D}, \\ 2|a_{12}| &\leq a_{11}, \\ 2|a_{13}| &\leq a_{11}\end{aligned}\]
and for which
\[a_{11}F - (a_{11}\xi_1 + a_{12}\xi_2 + a_{13}\xi_3)^2\]
is a reduced quadratic form.\par}

\textbf{Proof:} We can first replace the given form by one whose first coefficient is the least positive representable number. For if $a'_{11}$ is this number, the numbers $\alpha_{11}$, $\alpha_{21}$, $\alpha_{31}$ representing it in
\[a'_{11} = F(\alpha_{11}, \alpha_{21}, \alpha_{31})\]
are relatively prime, since otherwise
\[\frac{a'_{11}}{d^2} \qquad (d > 1)\]
\Pg{546}would already be representable. So the other six $\alpha_{\mu\nu}$ can be chosen so that
\[\begin{pmatrix} \alpha_{11} & \alpha_{12} & \alpha_{13} \\ \alpha_{21} & \alpha_{22} & \alpha_{23} \\ \alpha_{31} & \alpha_{32} & \alpha_{33}\end{pmatrix}\]
is a substitution with determinant 1. For if we write
\[(\alpha_{11}, \alpha_{21}) = g\]
for the \Example{56}greatest common divisor of $\alpha_{11}$ and $\alpha_{21}$, we first choose $\alpha_{12}$ and $\alpha_{22}$ so that
\[\alpha_{11}\alpha_{22} - \alpha_{12}\alpha_{21} = g,\]
and then, as is possible because
\[(g, \alpha_{31}) = 1,\]
choose $k$ and $q$ so that
\[gk - \alpha_{31}q = 1.\]
Then we have
\[\begin{aligned} \begin{vmatrix} \alpha_{11} & \alpha_{12} & \frac{\alpha_{11}}{g}q \\ \alpha_{21} & \alpha_{22} & \frac{\alpha_{21}}{g}q \\ \alpha_{31} & 0 & k \end{vmatrix} &= \alpha_{31}\left(\frac{\alpha_{12}\alpha_{21}}{g}q - \frac{\alpha_{11}\alpha_{22}}{g}q\right) + k(\alpha_{11}\alpha_{22} - \alpha_{12}\alpha_{21}) \\ &= kg - q\alpha_{31} \\ &= 1.\end{aligned}\]

The given form is therefore equivalent to a form
\[G = \sum\limits_{\mu,\nu=1}^{3} a'_{\mu\nu}x_\mu x_\nu\]
in which $a'_{11}$ is the least positive representable number. To $G$ I now apply a substitution
\[\begin{pmatrix} 1 & r & s \\ 0 & \alpha & \beta \\ 0 & \gamma & \delta\end{pmatrix}\]
with
\[\alpha\delta - \beta\gamma = 1;\]
it has determinant 1 whatever $r$ and $s$ may be. In the form
\[F = \sum\limits_{\mu,\nu=1}^{3} a_{\mu\nu}\xi_\mu\xi_\nu\]
\Pg{547}that results from $G$ we have, in particular,
\[\begin{aligned} a_{11} &= a'_{11}, \\ a_{12} &= ra'_{11} + \alpha a'_{12} + \gamma a'_{13}, \\ a_{13} &= sa'_{11} + \beta a'_{12} + \delta a'_{13},\end{aligned}\]
so
\[a_{11}\xi_1 + a_{12}\xi_2 + a_{13}\xi_3 = a'_{11}x_1 + a'_{12}x_2 + a'_{13}x_3.\]
We have
\[\begin{aligned} a'_{11}G(x_1, x_2, x_3) &= (a'_{11}x_1 + a'_{12}x_2 + a'_{13}x_3)^2 + \text{a definite quadratic} \\ &\qquad \text{form in } x_2, x_3 \text{ with positive discriminant,} \\ a_{11}F(\xi_1, \xi_2, \xi_3) &= (a_{11}\xi_1 + a_{12}\xi_2 + a_{13}\xi_3)^2 + \text{a definite quadratic} \\ &\qquad \text{form in } \xi_2, \xi_3 \text{ with positive discriminant;};\end{aligned}\]
the substitution $\begin{pmatrix} \alpha & \beta \\ \gamma & \delta \end{pmatrix}$ takes the quadratic form in $x_2, x_3$ to the quadratic form in $\xi_2$, $\xi_3$. We can choose $\alpha$, $\beta$, $\gamma$, $\delta$ so that this quadratic form in $\xi_2$, $\xi_3$,
\[(a_{11}a_{22} - a_{12}^2)\xi_2^2 + 2(a_{11}a_{23} - a_{12}a_{13})\xi_2\xi_3 + (a_{11}a_{33} - a_{13}^2)\xi_3^2,\]
is reduced. Since it has discriminant $a_{11}D$, we then have
\[\begin{gathered} 2|a_{11}a_{23} - a_{12}a_{13}| \leq a_{11}a_{22} - a_{12}^2 \leq a_{11}a_{33} - a_{13}^2, \\ a_{11}a_{22} - a_{12}^2 \leq \frac{2}{\sqrt{3}}\sqrt{a_{11}D}.\end{gathered}\]
We can then choose $r$ so that
\[\begin{aligned} |a_{12}| &= |ra'_{11} + \alpha a'_{12} + \gamma a'_{13}| \\ &\leq \frac{1}{2}a'_{11} \\ &= \frac{1}{2}a_{11},\end{aligned}\]
and $s$ so that
\[\begin{aligned} |a_{13}| &= |sa'_{11} + \beta a'_{12} + \delta a'_{13}| \\ &\leq \frac{1}{2}a'_{11} \\ &= \frac{1}{2}a_{11}.\end{aligned}\]
Since $a_{11}$ is the least positive representable number and $a_{22}$ is representable as well, we have
\[a_{11} \leq a_{22},\]
\Pg{548}so
\[\begin{aligned} a_{11}^2 &\leq a_{11}a_{22} \\ &= a_{11}a_{22} - a_{12}^2 + a_{12}^2 \\ &\leq \frac{2}{\sqrt{3}}\sqrt{a_{11}D} + \frac{1}{4}a_{11}^2, \\ \frac{3}{4}a_{11}^2 &\leq \frac{2}{\sqrt{3}}\sqrt{a_{11}D}, \\ a_{11}^{\frac{3}{2}} &\leq \frac{8}{3\sqrt{3}}D^{\frac{1}{2}}, \\ a_{11} &\leq \frac{4}{3}\sqrt[3]{D}.\end{aligned}\]

This proves the theorem; of course it shows that the class number is finite; for, given $D$, it allows only finitely many sets of values for $a_{11}$, $a_{12}$, $a_{13}$, and then, by the theory of binary forms, only finitely many sets of values for
\[a_{11}a_{22} - a_{12}^2,\ a_{11}a_{23} - a_{12}a_{13},\ a_{11}a_{33} - a_{13}^2,\]
hence for $a_{22}$, $a_{23}$, $a_{33}$.

But we need only the case $D = 1$.

\textbf{Theorem:} {\itshape Every ternary form of discriminant 1 in $x_1$, $x_2$, $x_3$ that vanishes only when $x_1 = x_2 = x_3 = 0$ and is positive otherwise is equivalent to the form $\xi_1^2 + \xi_2^2 + \xi_3^2$; that is, every number representable by such a form can be decomposed into three squares.\par}

\textbf{Proof:} By the preceding theorem the given form is equivalent to a form $F$ in which we have
\[0 < a_{11} \leq \frac{4}{3},\]
hence
\[a_{11} = 1,\]
and further
\[\begin{aligned} 2|a_{12}| &\leq 1, \\ 2|a_{13}| &\leq 1,\end{aligned}\]
hence
\[\begin{aligned} a_{12} &= 0, \\ a_{13} &= 0,\end{aligned}\]
and in which, moreover,
\[a_{11}F - (a_{11}\xi_1 + a_{12}\xi_2 + a_{13}\xi_3)^2 = a_{22}\xi_2^2 + 2a_{23}\xi_2\xi_3 + a_{33}\xi_3^2\]
is a reduced quadratic form of discriminant 1. By \Go{\Here-s-141}{§~141}, then, the only possibility \Pg{549}is
\[\begin{aligned} a_{22} &= 1, \\ a_{23} &= 0, \\ a_{33} &= 1,\end{aligned}\]
that is,
\[F = \xi_1^2 + \xi_2^2 + \xi_3^2.\]

\Sect{143}{§~143.\SourceMark{143}}{On the decomposition of numbers into two squares.}{§ 143. On the decomposition of numbers into two squares.}

The theorems of this section can be proved without the theory of quadratic forms; but to prepare for what follows, I deliberately give these proofs.

\textbf{Theorem:} {\itshape If a positive integer can be decomposed into two squares, that is, if it is representable by the form $x^2 + y^2$, then it contains no prime factor of the form $4m + 3$ to an odd power.\par}

\textbf{Proof:} If
\[x^2 + y^2 \equiv 0 \pmod{p^w},\]
where
\[p \equiv 3 \pmod{4}\]
and
\[w \geq 1,\]
then $x$ and $y$ are divisible by $p$. For otherwise neither number would be divisible by $p$, so if $z$ is determined by
\[yz \equiv 1 \pmod{p},\]
we would have
\[\begin{gathered} (xz)^2 + 1 \equiv 0 \pmod{p}, \\ \left(\frac{-1}{p}\right) = 1.\end{gathered}\]
Thus, on setting
\[\begin{aligned} x &= p\xi, \\ y &= p\eta,\end{aligned}\]
we have
\[x^2 + y^2 = p^2(\xi^2 + \eta^2),\]
so $x^2 + y^2$ is divisible by $p^2$. If we still have
\[\xi^2 + \eta^2 \equiv 0 \pmod{p},\]
the same reasoning shows that $\xi^2 + \eta^2$ is divisible by $p^2$, hence $x^2 + y^2$ by $p^4$, etc. So $x^2 + y^2$ cannot be exactly divisible by an odd power of $p$.

\Pg{550}Conversely we have the following

\textbf{Theorem:} {\itshape If the positive number $n$ contains no prime factor of the form $4m + 3$ to an odd power, then $n$ can be decomposed into two squares:
\[n = x^2 + y^2.\]
\par}

\textbf{Proof:} By hypothesis, $n$ has the form $v^2n_1$, where $n_1$ has no prime factor of the form $4m + 3$ and contains no square of a prime at all. So $-1$ is a quadratic residue modulo $n_1$; that is, the congruence
\[-1 \equiv z^2 \pmod{n_1}\]
is solvable:
\[\begin{gathered} n_1n_2 - 1 = z^2, \\ n_1n_2 - z^2 = 1.\end{gathered}\]
Consequently $(n_1, z, n_2)$ is a quadratic form of discriminant 1, so it is equivalent to $(1, 0, 1)$; since $n_1$ is representable by the former, it is representable by the latter:
\[n_1 = x_1^2 + y_1^2.\]
Hence
\[\begin{aligned} n &= (vx_1)^2 + (vy_1)^2 \\ &= x^2 + y^2.\end{aligned}\]

\Sect{144}{§~144.\SourceMark{144}}{On the decomposition of numbers into three squares.}{§ 144. On the decomposition of numbers into three squares.}

\textbf{Theorem:} {\itshape If $n$ can be decomposed into three squares, then $n$ is not of the form $8m + 7$, nor of any of the forms $4(8m + 7)$, $4^2(8m + 7)$, $\cdots$, $4^a(8m + 7)$.\par}

\textbf{Proof:} 1) $n = 8m + 7$ is not representable by the form $x^2 + y^2 + z^2$, since every square leaves one of the remainders 0, 1, 4 modulo 8 and for the sum of three squares there are only the following possibilities modulo 8:
\[\begin{aligned} 0 + 0 + 0 &\equiv 0, \\ 0 + 0 + 1 &\equiv 1, \\ 0 + 1 + 1 &\equiv 2, \\ 1 + 1 + 1 &\equiv 3, \\ 0 + 0 + 4 &\equiv 4, \\ 0 + 4 + 4 &\equiv 0, \\ 4 + 4 + 4 &\equiv 4, \\ 1 + 1 + 4 &\equiv 6, \\ 1 + 4 + 4 &\equiv 1, \\ 0 + 1 + 4 &\equiv 5.\end{aligned}\]
So the sum can never be $\equiv 7$.

\Pg{551}2) If for some $a \geq 1$ we have
\[n = 4^a(8m + 7) = x^2 + y^2 + z^2,\]
then the table above shows that $x$, $y$, $z$ must be even; so we would have
\[\begin{aligned} 4^{a-1}(8m + 7) &= x_1^2 + y_1^2 + z_1^2, \\ \dots &\dots \\ 8m + 7 &= x_a^2 + y_a^2 + z_a^2.\end{aligned}\]

Conversely, we have the following

\textbf{Theorem:} {\itshape If the positive number $n$ is not of the form $4^a(8m + 7)$ $(a \geq 0)$, then $n$ can be decomposed into three squares.\par}

\textbf{Proof:} Without loss of generality, we may assume that $n$ is odd or twice an odd number; for once the assertion is proved for $n$, it is proved for $4n$, $16n$, $\cdots$. So we may assume without loss of generality that
\[n \equiv 1, 2, 3, 5, 6 \pmod{8}.\]

By \Go{\Here-s-142}{§~142}, we need only prove that there is a ternary form
\[\sum\limits_{\mu, \nu = 1}^{3} a_{\mu\nu} x_\mu x_\nu\]
of discriminant 1, vanishing only for $x_1 = x_2 = x_3 = 0$ and otherwise positive, by which $n$ is representable; for then $n$ is representable by $\xi_1^2 + \xi_2^2 + \xi_3^2$. So the following four relations must be satisfied:
\[\left\{ \begin{gathered} n = a_{11}x_1^2 + 2a_{12}x_1x_2 + a_{22}x_2^2 + 2a_{13}x_1x_3 + 2a_{23}x_2x_3 + a_{33}x_3^2, \\ \begin{aligned} a_{11} &> 0, \\ a_{11}a_{22} - a_{12}^2 &> 0, \\ \begin{vmatrix} a_{11} & a_{12} & a_{13} \\ a_{21} & a_{22} & a_{23} \\ a_{31} & a_{32} & a_{33} \end{vmatrix} &= 1. \end{aligned} \end{gathered} \right..\]

We can even take
\[a_{13} = 1,\ a_{23} = 0,\ x_1 = 0,\ x_2 = 0,\ x_3 = 1.\]
Then we must have
\[\left\{ \begin{aligned} n &= a_{33}, \\ a_{11} &> 0, \\ a_{11}a_{22} - a_{12}^2 &> 0, \\ \begin{vmatrix} a_{11} & a_{12} & 1 \\ a_{21} & a_{22} & 0 \\ 1 & 0 & a_{33} \end{vmatrix} &= (a_{11}a_{22} - a_{12}^2)n - a_{22} = 1, \end{aligned} \right.,\]
\Pg{552}that is,
\[\left\{ \begin{aligned} a_{11} &> 0, \\ \Delta = a_{11}a_{22} - a_{12}^2 &> 0, \\ a_{22} &= \Delta n - 1. \end{aligned} \right..\]
Here, for $n > 1$ (the value $n = 1$ is trivial),
\[a_{11} > 0\]
already follows from the other two relations, since
\[\Delta > 0\]
implies
\[\begin{aligned} a_{22} &= \Delta n - 1 \\ &> 0, \\ a_{11}a_{22} &> 0, \\ a_{11} &> 0.\end{aligned}\]
So we need
\[\left\{ \begin{aligned} \Delta &= a_{11}a_{22} - a_{12}^2 > 0, \\ a_{22} &= \Delta n - 1. \end{aligned} \right..\]
These are two relations for determining integral unknowns. The first says only that $\Delta$ is $> 0$ and that $-\Delta$ is a quadratic residue modulo $a_{22}$. So all I have to prove is this:

Given $n$, if $n > 1$ and the remainder modulo 8 is one of 1, 2, 3, 5, 6, there is a $\Delta > 0$ such that $-\Delta$ is a quadratic residue modulo $\Delta n - 1$.

1. Suppose
\[n \equiv 2 \text{ or } 6 \pmod{8}.\]
Then I will show even more: there is an odd prime
\[p = \Delta n - 1,\]
with $\Delta$ odd, such that
\[\left(\frac{-\Delta}{p}\right) = 1.\]

Since $\Delta$ is to be odd, we certainly need
\[p \equiv 1 \pmod{4};\]
for every such $p$ we have
\[\begin{aligned} \left(\frac{-\Delta}{p}\right) &= \left(\frac{\Delta}{p}\right) \\ &= \left(\frac{p}{\Delta}\right)\end{aligned}\]
\Pg{553}\[\begin{aligned}{}&= \left(\frac{\Delta n - 1}{\Delta}\right) \\ &= \left(\frac{-1}{\Delta}\right).\end{aligned}\]
So we need only choose
\[\Delta = 4v + 1\]
so that
\[\begin{aligned} \Delta n - 1 &= (4v + 1)n - 1 \\ &= 4nv + n - 1\end{aligned}\]
is prime, which, since
\[(4n, n - 1) = 1,\]
is possible by the theorem on arithmetic progressions.

2. Suppose
\[n \equiv 1 \text{ or } 3 \text{ or } 5 \pmod{8}.\]
Then I will show the following: there is an odd prime $p$ such that
\[2p = \Delta n - 1\]
and $-\Delta$ is a quadratic residue modulo $p$, hence also modulo $2p$, that is,
\[\left(\frac{-\Delta}{p}\right) = 1.\]

If $\Delta n - 1$ is to be twice an odd number in the first place, we must choose as follows modulo 8:
\[\begin{aligned} \Delta &\equiv 3 \text{ or } 7 & \text{for } n &\equiv 1, \\ \Delta &\equiv 1 \text{ or } 5 & \text{for } n &\equiv 3, \\ \Delta &\equiv 7 \text{ or } 3 & \text{for } n &\equiv 5.\end{aligned}\]
For the first $\Delta$ listed in each of the last three lines, we always have
\[p \equiv 1 \pmod{4};\]
for the last,
\[p \equiv 3 \pmod{4}.\]
In any case, since
\[\begin{aligned} \left(\frac{-\Delta}{p}\right) &= (-1)^{\frac{p-1}{2}} \left(\frac{\Delta}{p}\right) \\ &= (-1)^{\frac{p-1}{2} + \frac{p-1}{2}\frac{\Delta-1}{2}} \left(\frac{p}{\Delta}\right) \\ &= (-1)^{\frac{p-1}{2} + \frac{p-1}{2}\frac{\Delta-1}{2} + \frac{\Delta^2-1}{8}} \left(\frac{2p}{\Delta}\right)\end{aligned}\]
\Pg{554}\[\begin{aligned}{}&= (-1)^{\frac{p-1}{2}\frac{\Delta+1}{2} + \frac{\Delta^2-1}{8}} \left(\frac{\Delta n - 1}{\Delta}\right) \\ &= (-1)^{\frac{p-1}{2}\frac{\Delta+1}{2} + \frac{\Delta^2-1}{8} + \frac{\Delta-1}{2}},\end{aligned}\]
we have
\[\begin{aligned}{}&\text{for } n \equiv 1 \pmod{8},\ \Delta \equiv 3 \pmod{8}\colon\ p \equiv 1 \pmod{4},\ \left(\frac{-\Delta}{p}\right) = 1; \\ &\text{for } n \equiv 3 \pmod{8},\ \Delta \equiv 1 \pmod{8}\colon\ p \equiv 1 \pmod{4},\ \left(\frac{-\Delta}{p}\right) = 1; \\ &\text{for } n \equiv 5 \pmod{8},\ \Delta \equiv 3 \pmod{8}\colon\ p \equiv 3 \pmod{4},\ \left(\frac{-\Delta}{p}\right) = 1.\end{aligned}\]
Thus in each of the three cases
\[\left(\frac{-\Delta}{p}\right) = 1.\]
So we need only show that a prime occurs in the class of numbers
\[\frac{1}{2}(\Delta n - 1),\]
as $\Delta$ runs through its values $8v + \varepsilon$ ($\varepsilon = 1$ or $\varepsilon = 3$), that is, among the numbers
\[4vn + \frac{1}{2}(n\varepsilon - 1).\]
This follows from the theorem that there are infinitely many primes in every arithmetic progression $ky + l$ with $k$ and $l$ relatively prime; here we do indeed have
\[(4n, \frac{1}{2}(n\varepsilon - 1)) = 1,\]
for if
\[(4n, \frac{1}{2}(n\varepsilon - 1)) = d,\]
then, since $\frac{n\varepsilon - 1}{2}$ is odd, we have
\[\begin{aligned}{}&d \mid n, \\ &d \mid n\varepsilon - 1, \\ &d \mid 1, \\ &d = 1.\end{aligned}\]

The stated theorem is thus fully proved.

It follows easily from this that every positive number $n$ can be decomposed into four squares (which, by the way, is much easier to prove directly); for if $n$ is not of the form $4^a(8m + 7)$, then $n$ can even be decomposed into three squares; if
\[n = 8m + 7,\]
\Pg{555}then by the preceding theorem $n-1$ can certainly be decomposed into three squares, and hence $n$ into four squares; if
\[n=4^a(8m+7),\]
then, by what we have just proved,
\[\frac{n}{4^a}=\frac{n}{(2^a)^2}\]
can be decomposed into four squares, and so can $n$.

For what follows, I also call particular attention to the fact that, by what we have proved, the positive numbers in the following twelve residue classes modulo 16 can all be decomposed into three squares:
\[n\equiv 1, 2, 3, 4, 5, 6, 8, 9, 10, 11, 13, 14 \pmod{16}.\]
In fact, the numbers $\equiv 1, 3, 5, 9, 11, 13$ are odd and not of the form $8m+7$, the numbers $\equiv 2, 6, 10, 14$ are each twice an odd number, and the numbers $\equiv 4, 8$ are each four times a number of the form $4\nu+1$ or $4\nu+2$, so they are certainly not of the form $4^a(8m+7)$.

\setcounter{footnote}{0}\PaperStart{37}{36. On the decomposition of numbers into cubes.}
\PartTitle{Chapter Thirty-Six.}{On the decomposition of numbers into cubes.}

\Sect{145}{§~145.\SourceMark{145}}{Introduction and lemmas.}{§ 145. Introduction and lemmas.}

Using the theorem in \Go{\Here-s-144}{§~144} and the deepest properties of the primes in arithmetic progressions, I will prove the following theorem in this chapter:

\textbf{Theorem:} {\itshape From a certain point on, every positive integer is representable as a sum of at most 8 positive cubes.\par}

I give two preliminary lemmas in this section.

\AtKey{\Here-th-1602}\textbf{Lemma 1:} If $p$ is a prime and
\[p\equiv 2 \pmod{3},\]
then every number not divisible by $p$ is a cubic residue\footnote{Of course I am not using the theory of cubic residues, only the notion: the congruence
\[v\equiv z^3 \pmod{p^3}\]
is solvable.} mod. $p^3$.

\Pg{556}\textbf{Proof:} If $a_1, a_2, \cdots, a_{\varphi(p^3)}$ denote the residue classes modulo $p^3$ that are relatively prime to $p^3$, then $a_1^3, \cdots, a_{\varphi(p^3)}^3$ again represent $\varphi(p^3)$ residue classes modulo $p^3$ that are relatively prime to the modulus. We need only prove that these are distinct, that is, that
\FA{145-1}\[a^3\equiv b^3 \pmod{p^3},\ (a,p)=1,\ (b,p)=1 \tag{1}\]
implies
\[a\equiv b \pmod{p^3},\]
to be able to say: Every residue class relatively prime to the modulus is the \Example{80}cube of a residue class (itself relatively prime to the modulus). In fact, if $c$ is determined by
\[a\equiv bc \pmod{p^3},\]
then \FR{145-1}{(1)} gives
\FA{145-2}\[c^3\equiv 1 \pmod{p^3}. \tag{2}\]
Certainly $c$ belongs to an exponent that divides
\[\varphi(p^3)=p^2(p-1),\]
but by \FR{145-2}{(2)} also divides 3. Since
\[p\equiv 2 \pmod{3},\]
this exponent is 1; that is, we have\footnote{Another proof: We have
\[p^3\mid (c-1)(c^2+c+1).\]
If $c-1$ were not divisible by $p^3$, we would have
\[p\mid c^2+c+1;\]
for $p=2$ this is impossible, and for $p>3$ it would follow from
\[p\mid 4c^2+4c+4=(2c+1)^2+3\]
that
\[\left(\frac{-3}{p}\right)=1,\]
which is not the case.}
\[c\equiv 1 \pmod{p^3}.\]

\AtKey{\Here-th-1604}\textbf{Lemma 2:} For every number $a$ there is a $\gamma$ such that $a-\gamma^3$ leaves one of the remainders
\[6, 12, 18, 24, 30, 36, 48, 54, 60, 66, 78, 84\]
modulo 96.

\Pg{557}\textbf{Proof:} Set
\par\medskip{\centering \begin{tabular}{r|rrrrrrrrrrrr} $\gamma=$ & \multicolumn{12}{l}{for $a\equiv$} \\ 0 & 6, & 12, & 18, & 24, & 30, & 36, & 48, & 54, & 60, & 66, & 78, & 84; \\ 1 & 7, & 13, & 19, & 25, & 31, & 37, & 49, & 55, & 61, & 67, & 79, & 85; \\ 2 & 14, & 20, & 26, & 32, & 38, & 44, & 56, & 62, & 68, & 74, & 86, & 92; \\ 3 & 33, & 39, & 45, & 51, & 57, & 63, & 75, & 81, & 87, & 93, & 9, & 15; \\ 4 & 70, & 76, & 82, & 88, & 94, & 4, & 16, & 22, & 28, & 34, & 46, & 52; \\ 5 & 35, & 41, & 47, & 53, & 59, & 65, & 77, & 83, & 89, & 95, & 11, & 17; \\ 6 & 42, & 72, & 90; & & & & & & & & & \\ 7 & 73, & 91, & 43; & & & & & & & & & \\ 8 & 50, & 80, & 2; & & & & & & & & & \\ 9 & 69, & 21, & 27; & & & & & & & & & \\ 10 & 58, & 64, & 10; & & & & & & & & & \\ 11 & 5, & 23, & 71; & & & & & & & & & \\ 13 & 1; & & & & & & & & & & & \\ 14 & 8; & & & & & & & & & & & \\ 15 & 3; & & & & & & & & & & & \\ 17 & 29; & & & & & & & & & & & \\ 18 & 0; & & & & & & & & & & & \\ 22 & 40. & & & & & & & & & & & \end{tabular}\par}\medskip\noindent 

\Sect{146}{§~146.\SourceMark{146}}{Proof of the theorem.}{§ 146. Proof of the theorem.}

We know from \Go{\Here-s-121}{§~121} that if
\[(k,l)=1\]
and $\varepsilon>0$ is given, then the number of primes $ky+l$ between $x$ (excl.) and $x+\varepsilon x$ (incl.) tends to infinity as $x$ increases.

In particular, for $k=3$, $l=2$, $\varepsilon=\sqrt[9]{\frac{12}{8}}-1$: For all sufficiently large integers $n$ there are at least ten primes $p$ satisfying the conditions
\FA{146-1}\[\sqrt[9]{\frac{n}{12}}<p\leq\sqrt[9]{\frac{n}{8}} \tag{1}\]
and
\FA{146-2}\[p\equiv 2 \pmod{3}. \tag{2}\]
For all sufficiently large $n$, at least one of any ten such primes does not divide $n$, since their product is $>\left(\frac{n}{12}\right)^{\frac{10}{9}}$, and so from a certain point on is $>n$. Let $p$ denote such a prime, which therefore does not divide $n$ and satisfies \FR{146-1}{(1)}, \FR{146-2}{(2)}.

\Pg{558}From \FR{146-1}{(1)} we have
\[8p^9\leq n<12p^9,\]
and from \FR{146-2}{(2)}, by Lemma \Go{\Here-th-1602}{1} of \Go{\Here-s-145}{§~145}, we see that $n$ is a cubic residue modulo $p^3$. So there is a $\beta$ such that
\[0<\beta<p^3\]
and
\[n-\beta^3=p^3M.\]
Here we have
\[\begin{aligned}{}&7p^9<p^3M<12p^9,\\ &7p^6<M<12p^6.\end{aligned}\]

Now set
\[M=6p^6+M_1;\]
then
\[p^6<M_1<6p^6.\]
By Lemma \Go{\Here-th-1604}{2} of \Go{\Here-s-145}{§~145}, we can subtract a $\gamma^3$ $(0\leq\gamma<96)$ from $M_1$ so that
\[M_1-\gamma^3=M_2\]
leaves one of the remainders
\[6, 12, 18, 24, 30, 36, 48, 54, 60, 66, 78, 84\]
modulo 96. We have
\[\begin{aligned} M_2&\leq M_1\\ &<6p^6\end{aligned}\]
and, for all sufficiently large $n$,
\[\begin{aligned} M_2&>p^6-96^3\\ &>0.\end{aligned}\]
Since
\[\begin{aligned} \frac{M_2}{6}&=M_3\\ &\equiv 1, 2, 3, 4, 5, 6, 8, 9, 10, 11, 13, 14 \pmod{16},\end{aligned}\]
it follows from the closing remark of \Go{\Here-s-144}{§~144} that $M_3$, which is positive for all sufficiently large $n$, can be decomposed into three squares:
\[M_3=A^2+B^2+C^2,\]
where, since
\[M_3<p^6,\]
the inequalities
\[\begin{aligned}{}&-p^3<A<p^3,\\ &-p^3<B<p^3,\\ &-p^3<C<p^3\end{aligned}\]
hold.

\Pg{559}Then
\[\begin{aligned} n &= \beta^3 + p^3 M \\ &= \beta^3 + p^3(6p^6 + M_1) \\ &= \beta^3 + p^3(6p^6 + \gamma^3 + M_2) \\ &= \beta^3 + p^3(6p^6 + \gamma^3 + 6M_3) \\ &= \beta^3 + (p\gamma)^3 + p^3(6p^6 + 6A^2 + 6B^2 + 6C^2) \\ &= \beta^3 + (p\gamma)^3 + (p^3 + A)^3 + (p^3 - A)^3 + (p^3 + B)^3 + (p^3 - B)^3 \\ &\qquad\qquad + (p^3 + C)^3 + (p^3 - C)^3,\end{aligned}\]
so the given number $n$ can be decomposed into 8 nonnegative cubes.

\setcounter{footnote}{0}\PaperStart{38}{37. On the greatest prime divisor of certain products.}
\PartTitle{Chapter Thirty-Seven.}{On the greatest prime divisor of certain products.}

\Sect{147}{§~147.\SourceMark{147}}{Proof of a theorem on the prime divisors of the product $(1 + 1^2)(1 + 2^2) \cdots (1 + x^2)$.}{§ 147. Proof of a theorem on the prime divisors of the product (1 + 1²)(1 + 2²) …(1 + x²).}

\textbf{Theorem:} {\itshape Let $x$ be an integer $\geq 1$. If $P_x$ is the greatest prime divisor of
\FA{147-1}\[\prod\limits_{n=1}^{x}(1 + n^2) = (1 + 1^2)(1 + 2^2) \cdots (1 + x^2), \tag{1}\]
then
\[\lim\limits_{x=\infty} \frac{P_x}{x} = \infty.\]
\par}

\textbf{Proof:} Since the congruence
\[y^2 \equiv -1 \pmod{p}\]
has no root for $p \equiv 3 \pmod{4}$, one root modulo $p$ for $p = 2$, and two roots modulo $p$ for $p \equiv 1 \pmod{4}$, the number of factors of the product \FR{147-1}{(1)} that are divisible by $p$ is as follows: 1. in the case $p \equiv 3 \pmod{4}$,
\[0;\]
2. in the case $p = 2$,
\[\leq \frac{x+1}{2};\]
\Pg{560}3. in the case $p \equiv 1 \pmod{4}$,
\[\begin{aligned}{}&\leq 2\left(\left[\frac{x}{p}\right] + 1\right) \\ &\leq \frac{2x}{p} + 2.\end{aligned}\]
For $p^m$ $(m > 1)$, the number of factors of \FR{147-1}{(1)} divisible by this number is as follows (since the numbers of roots of the congruence modulo $p^m$ are 0, 0, 2): 1. in the case $p \equiv 3 \pmod{4}$,
\[0;\]
2. in the case $p = 2$,
\[0;\]
3. in the case $p \equiv 1 \pmod{4}$,
\[\begin{aligned}{}&\leq 2\left(\left[\frac{x}{p^m}\right] + 1\right) \\ &\leq \frac{2x}{p^m} + 2.\end{aligned}\]

Therefore, if --- contrary to the hypothesis --- for a fixed $g$ we had
\[P_x \leq gx\]
for infinitely many $x$, then for these $x$ we would have
\[\begin{aligned} \log \prod\limits_{n=1}^{x}(1 + n^2) &= \sum\limits_{n=1}^{x} \log(1 + n^2) \\ &\leq \log 2\, \frac{x+1}{2} + \sum\limits_{\substack{p \equiv 1 \\ p \leq gx}} \log p \left(\left(\frac{2x}{p} + 2\right) + \left(\frac{2x}{p^2} + 2\right) + \cdots\right),\end{aligned}\]
where the expression in parentheses is to be continued only as long as
\[p^m \leq 1 + x^2,\]
so that it has at most
\[\frac{\log(1 + x^2)}{\log p}\]
terms. Hence for those infinitely many $x$ we would have
\[\begin{aligned} \log \prod\limits_{n=1}^{x}(1 + n^2) &\leq O(x) + \sum\limits_{\substack{p \equiv 1 \\ p \leq gx}} \log p \left(\frac{2x}{p} + \frac{2x}{p^2} + \cdots \text{ad inf.}\right) + O \sum\limits_{p \leq gx} \log p\, \frac{\log x}{\log p} \\ &= O(x) + 2x \sum\limits_{\substack{p \equiv 1 \\ p \leq gx}} \frac{\log p}{p - 1} + O(\log x\, \pi(gx)) \\ &= O(x) + 2x \sum\limits_{\substack{p \equiv 1 \\ p \leq gx}} \frac{\log p}{p} + O\left(\log x\, \frac{x}{\log x}\right);\end{aligned}\]
\Pg{561}by \Go{\Here-s-110}{§~110} we have
\[\sum\limits_{\substack{p \equiv 1 \\ p \leq gx}} \frac{\log p}{p} = \frac{1}{2} \log x + O(1);\]
hence for those infinitely many $x$ we would have
\[\sum\limits_{n=1}^{x} \log(1 + n^2) \leq x \log x + O(x).\]
On the other hand,
\[\begin{aligned} \sum\limits_{n=1}^{x} \log(1 + n^2) &\geq 2 \sum\limits_{n=1}^{x} \log n \\ &\sim 2x \log x,\end{aligned}\]
and we have reached a contradiction.

\Sect{148}{§~148.\SourceMark{148}}{Application to a Diophantine equation\footnote{In this section I use the elements of the theory of complex integers $a + bi$.}.}{§ 148. Application to a Diophantine equation.}

\textbf{Theorem:} {\itshape The number
\[i(i - 1)(i - 2) \cdots (i - x)\]
can be real or purely imaginary for only finitely many positive integers $x$.\par}

\textbf{Proof:} If for some $x$ that number is real or purely imaginary, then
\[(-i)(-i - 1)(-i - 2) \cdots (-i - x)\]
is real or purely imaginary as well, and hence so is
\[(1 + i)(2 + i) \cdots (x + i);\]
we then have
\[(1 + i)(2 + i) \cdots (x + i) = \pm (1 - i)(2 - i) \cdots (x - i).\]
So the product
\[Q_n = (1 + n)(2 + n) \cdots (x + n),\]
where $1 \leq n \leq x$, is
\[\begin{aligned}{}&\equiv (1 - i)(2 - i) \cdots (x - i) && \pmod{n + i} \\ &\equiv \pm (1 + i)(2 + i) \cdots (x + i) && \pmod{n + i} \\ &\equiv 0 && \pmod{n + i}.\end{aligned}\]
The real number $Q_n$ would therefore be divisible by $n + i$.

\Pg{562}Now let $p$ be a real prime and suppose
\[p \mid (1 + 1^2)(1 + 2^2) \cdots (1 + x^2);\]
then there is an $n$ such that
\[1 \leq n \leq x\]
and
\[p \mid 1 + n^2,\]
that is,
\[p \mid (n + i)(n - i);\]
if the \Example{160}decomposition of $p$ into complex prime factors is
\[p = \mathfrak{p}\bar{\mathfrak{p}},\]
the two factors can be ordered so that
\[\mathfrak{p} \mid n + i.\]
Then by the above we have
\[\mathfrak{p} \mid Q_n = (1 + n) \cdots (x + n),\]
and hence also
\[p \mid (1 + n) \cdots (x + n),\]
so
\[p \leq 2x.\]
Thus every prime factor of
\[(1 + 1^2)(1 + 2^2) \cdots (1 + x^2)\]
is $\leq 2x$, which, by the theorem of the \Go{\Here-s-147}{preceding section}, is impossible for all sufficiently large $x$.

\Sect{149}{§~149.\SourceMark{149}}{Generalization of the theorem to the product $(A + 1^2)(A + 2^2) \cdots (A + x^2)$.}{§ 149. Generalization of the theorem to the product (A + 1²)(A + 2²) …(A + x²).}

\textbf{Theorem:} {\itshape Let $A$ be $\geq 1$, and let $x \geq 1$. If $P_x$ is the greatest prime factor of
\[\prod\limits_{n=1}^{x}(A + n^2),\]
then
\[\lim\limits_{x=\infty} \frac{P_x}{x} = \infty.\]
\par}

\textbf{Proof:} Let $g$ be a constant and suppose
\FA{149-1}\[P_x \leq gx \tag{1}\]
holds infinitely often. We will derive a contradiction from this.

\Pg{563}The congruence
\[y^2 \equiv -A \pmod{p^m},\]
as is well known\footnote{In this section, whose result is never used in what follows, I draw on more background in number theory than usual. By the way, it would be enough just to know that the congruence is unsolvable for the primes in at least one of those $h$ residue classes; for with $h - 1$ instead of $\frac{h}{2}$ the proof below still goes through.}, is solvable for the primes in half of the $h = \varphi(4A)$ residue classes relatively prime to $4A$ and unsolvable in the other half; when it is solvable, it has two solutions modulo $p^m$.

The powers $p^m (m \geq 1)$ of the finitely many primes dividing $4A$ contribute only $O(x)$ to the decomposition of
\[\log \prod\limits_{n=1}^{x} (A + n^2) = \sum\limits_{n=1}^{x} \log (A + n^2).\]
For with $A$ and $p$ fixed, the number of solutions modulo $p^m$ of
\[y^2 \equiv -A \pmod{p^m}\]
is below a bound\footnote{For if $p = 2$ and $A$ is odd, the congruence is known to have no more than four roots modulo $p^m$. If, on the other hand, the prime $p \geq 2$ divides $A$, there are two cases to distinguish. If $p$ divides it with odd multiplicity, the congruence is unsolvable from a certain $m$ on. If $p$ occurs to exactly the $2v$th power in $A = p^{2v} B$, then for $m > 2v$, on setting $y = p^v z$, the congruence becomes
\[z^2 \equiv -B \pmod{p^{m-2v}},\]
so it then has at most four roots $y$ modulo $p^v \cdot p^{m-2v} = p^{m-v}$, that is, at most $4p^v$ roots modulo $p^m$.} $C_p$ independent of $m$; hence the contribution of each such prime is
\[\begin{aligned}{}&\leq C_p \log p \sum\limits_{m=1}^{\frac{\log (A + x^2)}{\log p}} \left( \left[ \frac{x}{p^m} \right] + 1 \right) \\ &= O \sum\limits_{m=1}^{\infty} \frac{x}{p^m} + O(\log x) \\ &= O(x).\end{aligned}\]

So, when $x$ runs through the solutions of \FR{149-1}{(1)} and $\sideset{}{'}\sum$ refers to the $\frac{h}{2}$ residue classes to which primes correspond, \Pg{564}we have
\[\begin{aligned} \sum\limits_{n=1}^{x} \log (A + n^2) &\leq O(x) + \sideset{}{'}\sum\limits_{p \leq gx} \log p \left( \left( \frac{2x}{p} + 2 \right) + \left( \frac{2x}{p^2} + 2 \right) + \cdots \right) \\ &\leq O(x) + 2x \sideset{}{'}\sum\limits_{p \leq gx} \frac{\log p}{p - 1} + O \sum\limits_{p \leq gx} \log p \, \frac{\log x}{\log p} \\ &= O(x) + 2x \sideset{}{'}\sum\limits_{p \leq gx} \frac{\log p}{p} + O(\log x \, \pi(gx)) \\ &= O(x) + 2x \sideset{}{'}\sum\limits_{p \leq gx} \frac{\log p}{p};\end{aligned}\]
by \Go{\Here-s-110}{§~110}, for each residue class modulo $4A$ relatively prime to the modulus, we have
\[\sum\limits_{\substack{p \equiv l \\ p \leq gx}} \frac{\log p}{p} = \frac{1}{h} \log x + O(1);\]
so as $x$ runs through the solutions of \FR{149-1}{(1)} we have
\[\begin{aligned} \sum\limits_{n=1}^{x} \log (A + n^2) &\leq O(x) + 2x \left( \frac{h}{2} \cdot \frac{1}{h} \log x + O(1) \right) \\ &= x \log x + O(x),\end{aligned}\]
which contradicts
\[\begin{aligned} \sum\limits_{n=1}^{x} \log (A + n^2) &\geq 2 \sum\limits_{n=1}^{x} \log n \\ &\sim 2x \log x.\end{aligned}\]

\OpenBook{book-3}{\Pg{565}BOOK THREE.}{THE FUNCTION $\mu(n)$ AND THE DISTRIBUTION OF SQUARE-FREE NUMBERS.}{BOOK THREE. THE FUNCTION μ(n) AND THE DISTRIBUTION OF SQUARE-FREE NUMBERS}

\OpenPart{part-9}{\Pg{567}Part Nine.}{Historical introduction to Book Three.}{Part Nine. Historical introduction to Book Three}

\setcounter{footnote}{0}\PaperStart{39}{38. Historical introduction to Book Three.}
\PartTitle{Chapter Thirty-Eight.}{Historical introduction to Book Three.}

\Sect{150}{§~150.\SourceMark{150}}{Historical introduction to Book Three.}{§ 150. Historical introduction to Book Three.}

\textbf{Definition:} {\itshape A square-free number is a positive integer divisible by no square other than $1$, that is, by no square of a prime:
\[1,\ 2,\ 3,\ 5,\ 6,\ \cdots.\]
\par}

\textbf{Definition:} {\itshape We write $\mu(n)$ for the following arithmetical function:
\[\begin{array}{ll} \mu(1) = 1, & \\ \mu(n) = 0 & \text{for non-square-free } n, \\ \mu(n) = (-1)^{\varrho} & \text{for a square-free } n, \text{ that}\end{array}\]
is made up of $\varrho$ distinct prime factors.\par}

Thus
\[\begin{aligned} \mu(1) &= 1, \\ \mu(2) &= -1, \\ \mu(3) &= -1, \\ \mu(4) &= 0, \\ \mu(5) &= -1, \\ \mu(6) &= 1, \\ \mu(7) &= -1, \\ \mu(8) &= 0, \\ \mu(9) &= 0, \\ \mu(10) &= 1,\end{aligned}\]
etc.

\Pg{568}Euler\footnote{\Go{\Here-b-Euler-2}{\textbf{2,}} p. 229.} conjectured in 1748, with a heuristic proof, that the series
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n} = 1 - \frac{1}{2} - \frac{1}{3} - \frac{1}{5} + \frac{1}{6} - \cdots\]
converges with sum $= 0$.

Möbius\footnote{\Go{\Here-b-Mobius-1}{\textbf{1a,}} p. 122; \Go{\Here-b-Mobius-1}{\textbf{1b,}} p. 611.} conjectured in 1832 that
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n) \log n}{n}\]
converges with sum $= -1$, likewise giving a heuristic argument.

In 1884 Mr. Gram\footnote{\Go{\Here-b-Gram-1}{\textbf{1,}} pp. 197--198.} proved that
\[\sum\limits_{n=1}^{x} \frac{\mu(n)}{n} = O(1).\]

Not until 1897, using Hadamard's theorems on the representation of
\[(s-1)\zeta(s)\]
as a product, was Mr. von Mangoldt\footnote{\textbf{4; 5.}} able to prove Euler's assertion that
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n} = 0,\]
that is, on setting
\[\sum\limits_{n=1}^{x} \frac{\mu(n)}{n} = g(x),\]
that
\FA{150-1}\[g(x) = o(1); \tag{1}\]
at the same time he proved, on setting
\[\sum\limits_{n=1}^{x} \mu(n) = M(x),\]
that
\FA{150-2}\[M(x) = o(x). \tag{2}\]

\Pg{569}In 1899 I proved\footnote{\Go{\Here-b-Landau-1}{\textbf{1.}}} Euler's conjecture \FR{150-1}{(1)} and relation \FR{150-2}{(2)} by elementary deductions from the prime number theorem, without bringing in the theory of the zeta function again.

At the same time, in 1899, Mr. de la Vallée Poussin's groundbreaking paper\footnote{\Go{\Here-b-DelaValleePoussin-9}{\textbf{9.}}} appeared, sharpening the prime number theorem to
\FA{150-3}\[\pi(x) = \operatorname{Li}(x) + O\left(xe^{-\alpha\sqrt{\log x}}\right); \tag{3}\]
with this, as he explained in the final chapter\footnote{pp. 63--67.}, Mr. de la Vallée Poussin was able to prove even
\[g(x) = O\left(\frac{1}{\log x}\right)\]
in place of \FR{150-1}{(1)}.

Still in 1899, I went on to deduce\footnote{\Go{\Here-b-Landau-2}{\textbf{2.}}} from \FR{150-3}{(3)}, by a chain of elementary arguments, that
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n) \log n}{n} = -1,\]
that is, I proved Möbius's assertion. Likewise in 1901, by pushing my chain of elementary deductions as far as it would go, I went on to deduce\footnote{\Go{\Here-b-Landau-6}{\textbf{6.}}} from \FR{150-3}{(3)} that
\[g(x) = o\left(\frac{1}{\log x}\right),\]
and even, for a certain constant $c$, that
\[g(x) = O\left(\frac{1}{\log x\, e^{c\sqrt{\log\log x}}}\right);\]
at the same time I proved that
\[M(x) = O\left(\frac{x}{\log x\, e^{c\sqrt{\log\log x}}}\right)\]
and, on setting
\[f(x) = \sum\limits_{n=1}^{x} \frac{\mu(n) \log n}{n},\]
\Pg{570}that
\[f(x) = -1 + O\left(e^{-c\sqrt{\log\log x}}\right).\]

In 1903 I\footnote{\Go{\Here-b-Landau-14}{\textbf{14.}}} had to leave the usual way of treating prime number problems and apply my methods ab ovo, in order at last to prove --- with the same degree of approximation as in those problems --- that for every $q$ we have
\FA{150-4}\[g(x) = O\left(\frac{1}{\log^q x}\right), \tag{4}\]
\FA{150-5}\[f(x) = -1 + O\left(\frac{1}{\log^q x}\right), \tag{5}\]
and
\FA{150-6}\[M(x) = O\left(\frac{x}{\log^q x}\right). \tag{6}\]
In fact, I proved
\FA{150-7}\[M(x) = O\left(xe^{-\sqrt[12]{\log x}}\right), \tag{7}\]
from which \FR{150-6}{(6)} follows at once, and \FR{150-4}{(4)} and \FR{150-5}{(5)} easily. In \FR{150-7}{(7)} I could at that time have replaced $12$ by any number $> 10$, but I could not have brought it down any further.

Not until 1908 did I prove\footnote{\Go{\Here-b-Landau-34}{\textbf{34,}} pp. 250--252.} that for a suitably chosen constant $\alpha$ we have
\[M(x) = O\left(xe^{-\alpha\sqrt{\log x}}\right),\]
which gives the corresponding improved estimate of the remainder for $g(x)$ and $f(x)$, and so in particular
\[g(x) = O\left(e^{-\sqrt[\gamma]{\log x}}\right)\]
and
\[f(x) = -1 + O\left(e^{-\sqrt[\gamma]{\log x}}\right)\]
for all $\gamma > 2$.

Alongside these properties of $\mu(n)$ it was possible to prove the properties --- given more or less particular emphasis by the authors in question --- of the function $\lambda(n)$, which is defined as follows:
\[\begin{array}{ll} \lambda(1) = 1, & \\ \lambda(n) = (-1)^{\varrho} & \text{when } \varrho \text{ prime factors (repeated ones counted repeatedly) make up } n\text{:}\end{array}\]
\Pg{571}\[\begin{aligned} \lambda(1) &= 1, \\ \lambda(2) &= -1, \\ \lambda(3) &= -1, \\ \lambda(4) &= 1, \\ \lambda(5) &= -1, \\ \lambda(6) &= 1, \\ \lambda(7) &= -1, \\ \lambda(8) &= -1, \\ \lambda(9) &= 1, \\ \lambda(10) &= 1,\end{aligned}\]
etc.

In particular, Euler\footnote{\Go{\Here-b-Euler-1}{\textbf{1,}} p. 186.} had already given a heuristic argument that
\[\sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n} = 0.\]

In what follows I will first prove the theorems about $\mu(n)$ and then, by a certain transformation, quickly derive from them the corresponding properties of $\lambda(n)$.

In particular, the summatory function satisfies
\[\begin{aligned} L(x) &= \sum\limits_{n=1}^{x} \lambda(n) \\ &= O\left(x e^{-\alpha\sqrt{\log x}}\right).\end{aligned}\]
Even the first non-trivial estimate, first proved by Mr. von Mangoldt,
\[L(x) = o(x),\]
expresses an important law of number theory:

{\itshape Up to $x$ there are asymptotically as many numbers made up of an even number of prime factors as there are numbers made up of an odd number of primes.\par}

The corresponding theorem about $M(x)$, first proved by Mr. von Mangoldt,
\FA{150-2b}\[M(x) = o(x), \tag{2}\]
\Pg{572}means the following, if we add the fact (to be proved later\footnote{In \Go{\Here-s-152}{§~152}.}) that the number of square-free numbers up to $x$ is
\[Q(x) = \frac{6}{\pi^2} x + o(x),\]
so that
\[\lim_{x=\infty} \frac{Q(x)}{x}\]
exists and is $> 0$:

{\itshape Among the square-free numbers up to $x$, there are asymptotically as many made up of an even number of prime factors as are made up of an odd number.\par}

Theorem \FR{150-2b}{(2)} also admits a geometric interpretation, which of course does nothing to help prove it. As is well known, the sum of the primitive $n$th roots of unity has exactly the value we denoted above by $\mu(n)$. To prove this, let us denote that sum for the moment by $\mathfrak{m}(n)$:

1. We have
\[\mathfrak{m}(1) = 1.\]

2. For $n = p$ (a prime), the equation satisfied by the primitive $n$th roots of unity is
\[\begin{aligned} \frac{x^p - 1}{x - 1} &= x^{p-1} + x^{p-2} + \cdots + 1 \\ &= 0,\end{aligned}\]
so the sum of the roots is
\[\mathfrak{m}(p) = -1.\]

3. For $n = p^{\nu} (\nu \geq 2)$ that equation is
\[\begin{aligned} \frac{x^{p^{\nu}} - 1}{x^{p^{\nu-1}} - 1} &= x^{p^{\nu-1}(p-1)} + x^{p^{\nu-1}(p-2)} + \cdots + 1 \\ &= 0,\end{aligned}\]
so, since the term with $x^{p^{\nu-1}(p-1)-1}$ is missing, we have
\[\mathfrak{m}(p^{\nu}) = 0.\]

4. If
\[(n_1, n_2) = 1,\]
then
\[\mathfrak{m}(n_1 n_2) = \mathfrak{m}(n_1)\mathfrak{m}(n_2);\]
\Pg{573}for, as is well known, the $\varphi(n_1 n_2) = \varphi(n_1)\varphi(n_2)$ primitive $n_1 n_2$th roots of unity are formed by multiplying one of the $\varphi(n_1)$ primitive $n_1$th roots by one of the $\varphi(n_2)$ primitive $n_2$th roots.

Thus in general, if the decomposition of $n$ into prime powers is
\[n = p_1^{\nu_1} \cdots p_{\varrho}^{\nu_{\varrho}},\]
we have
\[\mathfrak{m}(n) = \mathfrak{m}\left(p_1^{\nu_1}\right) \cdots \mathfrak{m}\left(p_{\varrho}^{\nu_{\varrho}}\right),\]
so that if there is even one $\nu \geq 2$, we have
\[\mathfrak{m}(n) = 0,\]
and if all $\nu = 1$, we have
\[\mathfrak{m}(n) = (-1)^{\varrho}.\]
Consequently we always have
\[\mathfrak{m}(n) = \mu(n).\]

Therefore, for $x \geq 1$,
\[M(x) = \sum\limits_{n=1}^{x} \mu(n)\]
is the sum of all primitive 1st, 2nd, $\cdots$, $[x]$th roots of unity, that is, the sum of all numbers that are roots of unity of degree $\leq x$, each one (if it is a root of unity of several degrees) counted only once. Thus $M(x)$ is the sum of the complex values of the vertices of the regular 1-gon, 2-gon, 3-gon, $\cdots$, $[x]$-gon inscribed in the unit circle, with each of these polygons inscribed starting at the point 1 and each geometric point counted only once. Since there are $\varphi(n)$ primitive $n$th roots of unity, if we set
\[\sum\limits_{n=1}^{x} \varphi(n) = \Phi(x),\]
the center of gravity of this system of points is therefore
\[\frac{M(x)}{\Phi(x)}.\]
Now it is easy to prove that
\[\Phi(x) \sim \frac{3}{\pi^2} x^2,\]
as will be shown later\footnote{Cf. \Go{\Here-s-152}{§~152}.}; hence, by
\[x \frac{M(x)}{\Phi(x)} = \frac{\frac{M(x)}{x}}{\frac{\Phi(x)}{x^2}},\]
\Pg{574}theorem \FR{150-2b}{(2)} is exactly equivalent to
\[\lim_{x=\infty} x \frac{M(x)}{\Phi(x)} = 0,\]
that is, if $x$ is taken to be an integer, to the following fact:

{\itshape If we construct all the regular polygons up to the $x$-gon in a circle, starting from a fixed point on the circumference, the center of gravity of the resulting system of points approaches the center of the circle so closely that even when the figure is enlarged $x$-fold it moves into the center for $x = \infty$.\par}

\OpenPart{part-10}{\Pg{575}Part Ten.}{Elementary methods (including the use of real Dirichlet series).}{Part Ten. Elementary methods (including the use of real Dirichlet series)}

\setcounter{footnote}{0}\PaperStart{40}{39. Identities for μ(n).}
\PartTitle{Chapter Thirty-Nine.}{Identities for $\mu(n)$.}

\Sect{151}{§~151.\SourceMark{151}}{Fundamental properties.}{§ 151. Fundamental properties.}

\textbf{Theorem:} {\itshape We have
\FA{151-1}\[\sum\limits_{d \mid n} \mu(d) \left\{ \begin{aligned}{}&= 1 \text{ for } n = 1, \\ &= 0 \text{ for } n > 1. \end{aligned} \right.. \tag{1}\]
\par}

\textbf{Proofs:} 1. For $n = 1$ the sum is
\[\mu(1) = 1.\]
For $n > 1$ let the decomposition of $n$ into prime powers be
\[n = p_1^{\nu_1} \cdots p_\varrho^{\nu_\varrho}.\]
Then
\[\sum\limits_{d \mid n} \mu(d)\]
has $2^\varrho$ nonvanishing terms, corresponding to the divisors
\[d = p_1^{\beta_1} \cdots p_\varrho^{\beta_\varrho} \quad (\beta_1 = 0, 1; \cdots; \beta_\varrho = 0, 1).\]
The sum is therefore, if we take first $d = 1$, then the $\binom{\varrho}{1}$ numbers $d = p_\varkappa$, then the $\binom{\varrho}{2}$ numbers $d = p_\varkappa p_{\varkappa'}, \cdots$,
\[\begin{aligned} 1 - \varrho + \binom{\varrho}{2} - \cdots &= (1 - 1)^\varrho \\ &= 0.\end{aligned}\]

\Pg{576}2. The theorem follows from the identity\footnote{As so often, we can verify it from
\[\begin{aligned} \prod\limits_{p \leq x} \left(1 - \frac{1}{p^s}\right) &= \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} \\ &= \sum\limits_{n=1}^{x} \frac{\mu(n)}{n^s} + \sideset{}{'}\sum\limits_{n=x+1}^{\infty} \frac{\mu(n)}{n^s}.\end{aligned}\]
} valid for $s > 1$:
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} = \prod\limits_{p} \left(1 - \frac{1}{p^s}\right);\]
for by this identity we have, for $s > 1$,
\FA{151-2}\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} &= \frac{1}{\zeta(s)}, \\ 1 &= \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} \cdot \zeta(s) \\ &= \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} \sum\limits_{n=1}^{\infty} \frac{1}{n^s}.\end{aligned} \tag{2}\]
Hence by the uniqueness theorem of \Go{\Here-s-35}{§~35},
\[\sum\limits_{d \mid n} \mu(d) \cdot 1\]
equals the coefficient of $\frac{1}{n^s}$ on the left, that is, $1$ for $n = 1$ and $0$ otherwise.

\textbf{Theorem:} {\itshape For all $x \geq 1$ we have
\[\sum\limits_{n=1}^{x} \mu(n) \left[\frac{x}{n}\right] = 1.\]
\par}

\textbf{Proofs:} 1. If we sum \FR{151-1}{(1)} over $n = 1, \cdots, [x]$, we get
\FA{151-3}\[\begin{aligned} 1 &= \sum\limits_{n=1}^{x} \sum\limits_{d \mid n} \mu(d) \\ &= \sum\limits_{dm \leq x} \mu(d) \cdot 1 \\ &= \sum\limits_{d=1}^{x} \mu(d) \sum\limits_{m=1}^{\frac{x}{d}} 1\end{aligned} \tag{3}\]
\Pg{577}\[\begin{aligned}{}&= \sum\limits_{d=1}^{x} \mu(d) \left[\frac{x}{d}\right] \\ &= \sum\limits_{n=1}^{x} \mu(n) \left[\frac{x}{n}\right].\end{aligned}\]

2. The assertion follows from \FR{151-2}{(2)} by equating the sums of the first $[x]$ coefficients on the two sides, which leads straight to \FR{151-3}{(3)}.

\Sect{152}{§~152.\SourceMark{152}}{Inversion formulas.}{§ 152. Inversion formulas.}

\textbf{Theorem:} {\itshape Let $F(n)$ be any arithmetical function, and let $G(n)$ be defined from it by the equation
\FA{152-1}\[G(n) = \sum\limits_{d \mid n} F(d). \tag{1}\]
Then
\[F(n) = \sum\limits_{d \mid n} \mu(d) G\left(\frac{n}{d}\right).\]
\par}

It is clear, to begin with, that $G(n)$ in turn determines $F(n)$ uniquely, since \FR{152-1}{(1)} gives
\[F(n) = G(n) - \sum\limits_{\substack{d \mid n \\ d < n}} F(d),\]
which is a recursion formula.

\textbf{Proof:} From \FR{152-1}{(1)} it follows that
\[\begin{aligned} G\left(\frac{n}{d}\right) &= \sum\limits_{l \mid \frac{n}{d}} F(l), \\ \mu(d) G\left(\frac{n}{d}\right) &= \mu(d) \sum\limits_{l \mid \frac{n}{d}} F(l), \\ \sum\limits_{d \mid n} \mu(d) G\left(\frac{n}{d}\right) &= \sum\limits_{d \mid n} \mu(d) \sum\limits_{l \mid \frac{n}{d}} F(l) \\ &= \sum\limits_{dl \mid n} \mu(d) F(l) \\ &= \sum\limits_{l \mid n} F(l) \sum\limits_{d \mid \frac{n}{l}} \mu(d) \\ &= F(n),\end{aligned}\]
\Pg{578}since by the first theorem of \Go{\Here-s-151}{§~151} the inner sum
\[\sum\limits_{d \mid \frac{n}{l}} \mu(d)\]
has the value $1$ only for $\frac{n}{l} = 1$, that is, for $l = n$, and has the value $0$ otherwise.

\textbf{Example:} As is well known,
\[n = \sum\limits_{d \mid n} \varphi(d),\]
and indeed
\FA{152-2}\[\begin{aligned} \varphi(n) &= \sum\limits_{d \mid n} \mu(d) \frac{n}{d} \\ &= n \sum\limits_{d \mid n} \frac{\mu(d)}{d},\end{aligned} \tag{2}\]
which of course is nothing other than the familiar expression
\[\varphi(n) = n \prod\limits_{p \mid n} \left(1 - \frac{1}{p}\right).\]
From \FR{152-2}{(2)} it follows further that
\[\begin{aligned} \Phi(x) &= \sum\limits_{n=1}^{x} \varphi(n) \\ &= \sum\limits_{n=1}^{x} n \sum\limits_{d \mid n} \frac{\mu(d)}{d} \\ &= \sum\limits_{dm \leq x} m \mu(d) \\ &= \sum\limits_{d=1}^{x} \mu(d) \sum\limits_{m=1}^{\frac{x}{d}} m \\ &= \frac{1}{2} \sum\limits_{d=1}^{x} \mu(d) \left(\left[\frac{x}{d}\right]^2 + \left[\frac{x}{d}\right]\right),\end{aligned}\]
so for $x \geq 1$, by the second theorem of \Go{\Here-s-151}{§~151},
\[\begin{aligned} \Phi(x) &= \frac{1}{2} \sum\limits_{d=1}^{x} \mu(d) \left[\frac{x}{d}\right]^2 + \frac{1}{2} \\ &= \frac{1}{2} \sum\limits_{d=1}^{x} \mu(d) \left(\frac{x}{d} - \Theta\right)^2 + \frac{1}{2},\end{aligned}\]
\Pg{579}where
\[0 \leq \Theta = \Theta(d, x) < 1.\]
Consequently
\FA{152-3}\[\begin{aligned} \Phi(x) &= \frac{1}{2} \sum\limits_{d=1}^{x} \mu(d) \frac{x^2}{d^2} + O \sum\limits_{d=1}^{x} 1 \cdot \frac{x}{d} + O \sum\limits_{d=1}^{x} 1 + \frac{1}{2} \\ &= \frac{x^2}{2} \sum\limits_{d=1}^{x} \frac{\mu(d)}{d^2} + O(x \log x), \\ \lim_{x=\infty} \frac{\Phi(x)}{x^2} &= \frac{1}{2} \sum\limits_{d=1}^{\infty} \frac{\mu(d)}{d^2} \\ &= \frac{1}{2\zeta(2)} \\ &= \frac{3}{\pi^2},\end{aligned} \tag{3}\]
as announced in \Go{\Here-s-150}{§~150}. Incidentally, by \FR{152-3}{(3)}, since
\[\begin{aligned} \sum\limits_{d=1}^{x} \frac{\mu(d)}{d^2} &= \sum\limits_{d=1}^{\infty} \frac{\mu(d)}{d^2} - \sum\limits_{d=x+1}^{\infty} \frac{\mu(d)}{d^2} \\ &= \sum\limits_{d=1}^{\infty} \frac{\mu(d)}{d^2} + O \sum\limits_{n=x+1}^{\infty} \frac{1}{n^2} \\ &= \frac{6}{\pi^2} + O\left(\frac{1}{x}\right),\end{aligned}\]
we have more precisely
\FA{152-4}\[\Phi(x) = \frac{3}{\pi^2} x^2 + O(x \log x). \tag{4}\]

Although the estimates found by elementary means in prime number theory have all been greatly sharpened, even with every tool at our disposal nothing has come to light for $\Phi(x)$ beyond this very natural estimate \FR{152-4}{(4)}.

\textbf{Theorem:} {\itshape Let $F(x)$ be any function defined for all\footnote{Not just for integral $x \geq 1$.} $x \geq 1$, and define $G(x)$ by the equation
\[G(x) = \sum\limits_{n=1}^{x} F\left(\frac{x}{n}\right).\]
\Pg{580}Then for $x \geq 1$ we have
\[F(x) = \sum\limits_{n=1}^{x} \mu(n) G\left(\frac{x}{n}\right).\]
\par}

\textbf{Proof:} For $1 \leq n \leq x$ we have
\[\begin{aligned} G\left(\frac{x}{n}\right) &= \sum\limits_{m=1}^{\frac{x}{n}} F\left(\frac{x}{nm}\right), \\ \sum\limits_{n=1}^{x} \mu(n) G\left(\frac{x}{n}\right) &= \sum\limits_{n=1}^{x} \mu(n) \sum\limits_{m=1}^{\frac{x}{n}} F\left(\frac{x}{nm}\right) \\ &= \sum\limits_{k=1}^{x} F\left(\frac{x}{k}\right) \sum\limits_{n | k} \mu(n) \\ &= F(x).\end{aligned}\]

If $F(x)$ is defined for $0 < x < 1$ to be $0$, the identity we have found still holds for all $x > 0$.

\textbf{Examples:} 1. Let $\psi(x)$ and $T(x)$ have their usual meanings. From
\[T(x) = \sum\limits_{n=1}^{x} \psi\left(\frac{x}{n}\right)\]
it follows for $x > 0$ that
\[\psi(x) = \sum\limits_{n=1}^{x} \mu(n) T\left(\frac{x}{n}\right).\]
This, incidentally, is nothing other than a translation of the equation
\[\begin{gathered} -\frac{\zeta'(s)}{\zeta(s)} = \frac{1}{\zeta(s)} \cdot (-\zeta'(s)), \\ \sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^s} = \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} \cdot \sum\limits_{n=1}^{\infty} \frac{\log n}{n^s}.\end{gathered}\]

2. If we classify all the numbers up to $x$ by their greatest square divisor $q^2$, there are obviously exactly
\[Q\left(\frac{x}{q^2}\right)\]
\Pg{581}such numbers for each $q^2$; for the quotient of each number $\leq x$ by its greatest square divisor $q^2$ is square-free and $\leq \frac{x}{q^2}$. Hence for $x > 0$ we have
\[\begin{aligned} [x] &= \sum\limits_{q=1}^{\sqrt{x}} Q\left(\frac{x}{q^2}\right), \\ [x^2] &= \sum\limits_{q=1}^{x} Q\left(\left(\frac{x}{q}\right)^2\right).\end{aligned}\]
If, then, we set
\[\begin{aligned} F(x) &= Q(x^2), \\ G(x) &= [x^2],\end{aligned}\]
the theorem gives
\FA{152-5}\[\begin{aligned} Q(x^2) &= \sum\limits_{n=1}^{x} \mu(n) \left[\frac{x^2}{n^2}\right], \\ Q(x) &= \sum\limits_{n=1}^{\sqrt{x}} \mu(n) \left[\frac{x}{n^2}\right].\end{aligned} \tag{5}\]
(Of course, for
\[\mathfrak{G}(x) = \sum\limits_{n=1}^{\sqrt{x}} \mathfrak{F}\left(\frac{x}{n^2}\right)\]
the inversion formula
\[\mathfrak{F}(x) = \sum\limits_{n=1}^{\sqrt{x}} \mu(n) \mathfrak{G}\left(\frac{x}{n^2}\right)\]
could also be proved directly.)

From \FR{152-5}{(5)} it follows further that
\[\begin{aligned} Q(x) &= \sum\limits_{n=1}^{\sqrt{x}} \mu(n) \frac{x}{n^2} + O \sum\limits_{n=1}^{\sqrt{x}} 1 \cdot 1 \\ &= x \sum\limits_{n=1}^{\sqrt{x}} \frac{\mu(n)}{n^2} + O(\sqrt{x}),\end{aligned}\]
so
\[\begin{aligned} \lim_{x=\infty} \frac{Q(x)}{x} &= \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^2} \\ &= \frac{6}{\pi^2},\end{aligned}\]
\Pg{582}as announced in \Go{\Here-s-150}{§~150}, and more precisely
\[\begin{aligned} Q(x) &= x\left(\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^2} + O\left(\frac{1}{\sqrt{x}}\right)\right) + O(\sqrt{x}) \\ &= \frac{6}{\pi^2} x + O(\sqrt{x}).\end{aligned}\]

\setcounter{footnote}{0}\PaperStart{41}{40. On sums involving μ(n).}
\PartTitle{Chapter Forty.}{On sums involving $\mu(n)$.}

\Sect{153}{§~153.\SourceMark{153}}{On $g(x)$.}{§ 153. On g(x).}

\textbf{Theorem:} {\itshape We have
\[\sum\limits_{n=1}^{x} \frac{\mu(n)}{n} = O(1).\]
\par}

That is, the series
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n}\]
either converges or fluctuates between finite bounds.

\textbf{Proof:} From the identity
\FA{153-1}\[\sum\limits_{n=1}^{x} \mu(n) \left[\frac{x}{n}\right] = 1, \tag{1}\]
valid for $x \geq 1$, it follows that
\[\begin{aligned} 1 &= \sum\limits_{n=1}^{x} \mu(n) \frac{x}{n} + O \sum\limits_{n=1}^{x} 1 \\ &= x \sum\limits_{n=1}^{x} \frac{\mu(n)}{n} + O(x) \\ &= x g(x) + O(x), \\ x g(x) &= O(x), \\ g(x) &= O(1).\end{aligned}\]

Incidentally, this gives without any trouble the estimate
\[\left| \sum\limits_{n=1}^{x} \frac{\mu(n)}{n} \right| \leq 1.\]
\Pg{583}For when $x \geq 1$ is an integer, dropping the square brackets in \FR{153-1}{(1)} causes no error in the term $n = 1$ and in each of the remaining $x - 1$ terms causes an error whose absolute value is $< 1$, so for integral $x \geq 1$ we get
\[\begin{aligned} \left| \sum\limits_{n=1}^{x} \mu(n) \frac{x}{n} \right| &\leq 1 + x - 1 \\ &= x,\end{aligned}\]
and hence for all $x$ we get
\[|g(x)| \leq 1.\]

\textbf{Theorem:} {\itshape If
\[\lim\limits_{x=\infty} g(x)\]
exists, its value is 0. More precisely,
\[\begin{gathered} \liminf\limits_{x=\infty} g(x) \leq 0, \\ \limsup\limits_{x=\infty} g(x) \geq 0.\end{gathered}\]
\par}

\textbf{Proof:} We have
\FA{153-2}\[\begin{aligned} 1 &= \sum\limits_{k=1}^{x} \frac{1}{k} \sum\limits_{n|k} \mu(n) \\ &= \sum\limits_{nm \leq x} \frac{\mu(n)}{nm} \\ &= \sum\limits_{m=1}^{x} \frac{1}{m} \sum\limits_{n=1}^{\frac{x}{m}} \frac{\mu(n)}{n} \\ &= \sum\limits_{m=1}^{x} \frac{1}{m} g\left(\frac{x}{m}\right).\end{aligned} \tag{2}\]

1. If for all $x \geq \xi$ we had
\[g(x) > \delta,\]
where $\delta > 0$ and $\xi \geq 1$, then for all $x \geq \xi$ we would have
\[1 = \sum\limits_{m=1}^{\frac{x}{\xi}} \frac{1}{m} g\left(\frac{x}{m}\right) + \sum\limits_{m=\frac{x}{\xi}+1}^{x} \frac{1}{m} g\left(\frac{x}{m}\right)\]
\Pg{584}\[\begin{aligned}{}&> \delta \sum\limits_{m=1}^{\frac{x}{\xi}} \frac{1}{m} - \sum\limits_{m=\frac{x}{\xi}+1}^{x} \frac{1}{m} \\ &\sim \delta \log x\end{aligned}\]
(since
\[\sum\limits_{m=\frac{x}{\xi}+1}^{x} \frac{1}{m} = O(1)\text{),}\] which is a contradiction.

2. If for $x \geq \xi$ we had
\[g(x) < -\delta,\]
where $\delta > 0$ and $\xi \geq 1$, then for all $x \geq \xi$ we would have
\[\begin{aligned} -1 &= -\sum\limits_{m=1}^{\frac{x}{\xi}} \frac{1}{m} g\left(\frac{x}{m}\right) - \sum\limits_{m=\frac{x}{\xi}+1}^{x} \frac{1}{m} g\left(\frac{x}{m}\right) \\ &> \delta \sum\limits_{m=1}^{\frac{x}{\xi}} \frac{1}{m} - \sum\limits_{m=\frac{x}{\xi}+1}^{x} \frac{1}{m} \\ &\sim \delta \log x,\end{aligned}\]
which is also impossible.

This proves the theorem.

Incidentally, it also follows from
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} &= \frac{1}{\zeta(s)} \qquad (s > 1), \\ \lim\limits_{s=1} \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} &= 0,\end{aligned}\]
by the continuity theorem for Dirichlet series, that
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n}\]
either diverges or converges with sum $= 0$.

\Pg{585}If we look at identity \FR{153-2}{(2)}, we can even see that
\FA{153-3}\[\liminf\limits_{x=\infty} g(x) \log x \leq 0 \tag{3}\]
and
\[\limsup\limits_{x=\infty} g(x) \log x \geq 0.\]
For if, for example, \FR{153-3}{(3)} did not hold, then with a suitable choice of $\delta > 0$ we would have, for $x > \xi$ (where $\xi \geq 3$),
\[g(x) > \frac{\delta}{\log x},\]
and hence
\FA{153-4}\[\begin{aligned} 1 &> \delta \sum\limits_{m=1}^{\frac{x}{\xi}} \frac{1}{m} \frac{1}{\log \frac{x}{m}} - \sum\limits_{m=\frac{x}{\xi}+1}^{x} \frac{1}{m} \\ &= \delta \sum\limits_{m=1}^{\frac{x}{\xi}} \frac{1}{m} \frac{1}{\log \frac{x}{m}} + O(1).\end{aligned} \tag{4}\]
By
\[\begin{aligned} \frac{d}{du} \left( \frac{1}{u} \frac{1}{\log x - \log u} \right) &= -\frac{1}{u^2} \frac{1}{\log x - \log u} + \frac{1}{u^2} \frac{1}{(\log x - \log u)^2} \\ &= \frac{-\log \frac{x}{eu}}{u^2 (\log x - \log u)^2},\end{aligned}\]
the function
\[\frac{1}{u} \frac{1}{\log x - \log u}\]
decreases as $u$ increases for $1 \leq u < \frac{x}{e}$; therefore
\[\begin{aligned} \sum\limits_{m=1}^{\frac{x}{\xi}} \frac{1}{m} \frac{1}{\log \frac{x}{m}} &= O\left(\frac{1}{\log x}\right) + \int\limits_{1}^{\frac{x}{\xi}} \frac{du}{u(\log x - \log u)} \\ &= O\left(\frac{1}{\log x}\right) + \int\limits_{0}^{\log x - \log \xi} \frac{dv}{\log x - v} \\ &= O\left(\frac{1}{\log x}\right) + \log \log x - \log \log \xi \\ &\sim \log \log x,\end{aligned}\]
which contradicts \FR{153-4}{(4)}.

\Sect{154}{\Pg{586}§~154.\SourceMark{154}}{$M(x)$ and $f(x)$.}{§ 154. M(x) and f(x).}

Curiously enough, from
\FA{154-1}\[g(x) = O(1) \tag{1}\]
we can deduce nothing more precise about $M(x)$ than the trivial estimate
\[M(x) = O(x);\]
for partial summation gives, for $x \geq 1$,
\[\begin{aligned} M(x) &= \sum\limits_{n=1}^{x} \mu(n) \\ &= \sum\limits_{n=1}^{x} n(g(n) - g(n - 1)) \\ &= \sum\limits_{n=1}^{x} g(n)(n - (n + 1)) + g(x)([x] + 1) \\ &= O \sum\limits_{n=1}^{x} 1 + O(x) \\ &= O(x).\end{aligned}\]

But \FR{154-1}{(1)} tells us more about $f(x)$ than the trivial estimate
\[\begin{aligned} f(x) &= O \sum\limits_{n=1}^{x} \frac{\log n}{n} \\ &= O(\log^2 x),\end{aligned}\]
namely
\[f(x) = O(\log x),\]
as follows: For $x \geq 1$ we have
\[\begin{aligned} f(x) &= \sum\limits_{n=1}^{x} \frac{\mu(n) \log n}{n} \\ &= \sum\limits_{n=1}^{x} \log n (g(n) - g(n - 1)) \\ &= \sum\limits_{n=1}^{x} g(n)(\log n - \log(n + 1)) + g(x) \log([x] + 1) \\ &= O \sum\limits_{n=1}^{x} (\log(n + 1) - \log n) + O(\log x) \\ &= O(\log x).\end{aligned}\]

\Pg{587}\textbf{Theorem:} {\itshape The series
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)\log n}{n}\]
either diverges or converges with sum $= -1$.\par}

\textbf{Proof:} For $s > 1$ we have
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} = \frac{1}{\zeta(s)},\]
so
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)\log n}{n^s} = \frac{\zeta'(s)}{\zeta^2(s)}.\]
Since
\[\lim_{s=1} \frac{\zeta'(s)}{\zeta^2(s)} = -1,\]
the assertion follows by the continuity theorem for Dirichlet series.

\textbf{Theorem:} {\itshape We have
\[\begin{gathered} \liminf_{x=\infty} \frac{M(x)}{x} \leq 0, \\ \limsup_{x=\infty} \frac{M(x)}{x} \geq 0.\end{gathered}\]
\par}

\textbf{Proof:} The assertion follows from
\[\begin{gathered} \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} = \frac{1}{\zeta(s)}, \\ \begin{aligned} \lim_{s=1} (s-1) \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} &= \lim_{s=1} (s-1) \frac{1}{\zeta(s)} \\ &= 0 \cdot 0 \\ &= 0 \end{aligned}\end{gathered}\]
by the second theorem of \Go{\Here-s-31}{§~31}.

\OpenPart{part-11}{\Pg{588}Part Eleven.}{Use of the classical tools of the theory of functions.}{Part Eleven. Use of the classical tools of the theory of functions}

\setcounter{footnote}{0}\PaperStart{42}{41. Elementary consequences of the prime number theorem.}
\PartTitle{Chapter Forty-One.}{Elementary consequences of the prime number theorem.}

\Sect{155}{§~155.\SourceMark{155}}{Proof of $M(x) = o(x)$.}{§ 155. Proof of M(x) = o(x).}

The prime number theorem is one of the theorems proved in Part Three without using the modern theorems on entire functions or the existence of the zeros of the zeta function. From it we shall now deduce the

\textbf{Theorem:}
\[M(x) = o(x).\]

\textbf{Proof:} Set
\[\sum\limits_{n=1}^{x} \mu(n) \log n = H(x).\]
Then for $\sigma > 1$ we have
\FA{155-1}\[\begin{aligned} -\frac{\zeta'(s)}{\zeta^2(s)} &= \frac{1}{\zeta(s)} \cdot \left(-\frac{\zeta'(s)}{\zeta(s)}\right) \\ -\sum\limits_{n=1}^{\infty} \frac{\mu(n)\log n}{n^s} &= \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} \sum\limits_{n=1}^{\infty} \frac{\Lambda(n)}{n^s},\end{aligned} \tag{1}\]
so
\[\begin{aligned} -H(x) &= \sum\limits_{n=1}^{x} \mu(n) \sum\limits_{m=1}^{\frac{x}{n}} \Lambda(m) \\ &= \sum\limits_{n=1}^{x} \mu(n)\,\psi\left(\frac{x}{n}\right).\end{aligned}\]

\Pg{589}From
\[\psi(x) = x + o(x)\]
it now follows that, given $\delta > 0$, we have for all $x \geq \xi = \xi(\delta)$, where we choose $\xi \geq 1$,
\[|\psi(x) - x| < \delta x,\]
that is, for $x \geq \xi$ and $n \leq \frac{x}{\xi}$,
\[\left|\psi\left(\frac{x}{n}\right) - \frac{x}{n}\right| < \delta \frac{x}{n}.\]
Hence for $x \geq \xi$ we have
\[\begin{gathered} \begin{aligned} |H(x)| &\leq \left|\sum\limits_{n=1}^{\frac{x}{\xi}} \mu(n)\,\psi\left(\frac{x}{n}\right)\right| + \left|\sum\limits_{n=\frac{x}{\xi}+1}^{x} \mu(n)\,\psi\left(\frac{x}{n}\right)\right| \\ &\leq \left|\sum\limits_{n=1}^{\frac{x}{\xi}} \mu(n) \left(\psi\left(\frac{x}{n}\right) - \frac{x}{n}\right)\right| + \left|\sum\limits_{n=1}^{\frac{x}{\xi}} \mu(n) \frac{x}{n}\right| + \left|\sum\limits_{n=\frac{x}{\xi}+1}^{x} \mu(n)\,\psi\left(\frac{x}{n}\right)\right| \\ &< \delta \sum\limits_{n=1}^{\frac{x}{\xi}} \frac{x}{n} + x \left|g\left(\frac{x}{\xi}\right)\right| + \sum\limits_{n=\frac{x}{\xi}+1}^{x} \psi(\xi) \\ &\leq \delta x \sum\limits_{n=1}^{x} \frac{1}{n} + x + x\,\psi(\xi) \\ &\sim \delta x \log x, \end{aligned} \\ \limsup_{x=\infty} \frac{|H(x)|}{x \log x} \leq \delta.\end{gathered}\]
Since this holds for every $\delta > 0$, we have
\[\begin{gathered} \lim_{x=\infty} \frac{H(x)}{x \log x} = 0, \\ H(x) = o(x \log x),\end{gathered}\]
and from this it follows further for $x \geq 2$ that
\[\begin{aligned} M(x) &= 1 + \sum\limits_{n=2}^{x} \frac{H(n) - H(n-1)}{\log n} \\ &= 1 + \sum\limits_{n=2}^{x} H(n) \left(\frac{1}{\log n} - \frac{1}{\log(n+1)}\right) + \frac{H(x)}{\log([x]+1)}\end{aligned}\]
\Pg{590}\FA{155-2}\[\begin{aligned}{}&= \sum\limits_{n=2}^{x} o\left(\frac{n \log n}{n \log^2 n}\right) + o(x) \\ &= \sum\limits_{n=2}^{x} O\left(\frac{1}{\log n}\right) + o(x) \\ &= O \sum\limits_{n=2}^{x} \frac{1}{\log n} + o(x) \\ &= o(x).\end{aligned} \tag{2}\]

Incidentally, it is not possible to go on from here to
\FA{155-3}\[g(x) = o(1) \tag{3}\]
by partial summation; for partial summation gives, for $x \geq 1$,
\[\begin{aligned} g(x) &= \sum\limits_{n=1}^{x} \frac{M(n) - M(n-1)}{n} \\ &= \sum\limits_{n=1}^{x} M(n) \left(\frac{1}{n} - \frac{1}{n+1}\right) + \frac{M(x)}{[x]+1} \\ &= o \sum\limits_{n=1}^{x} \frac{1}{n} + o(1) \\ &= o(\log x),\end{aligned}\]
which is less than we already knew from the wholly elementary method.

The point is that \FR{155-3}{(3)} goes deeper than \FR{155-2}{(2)}; conversely, we can pass from relation \FR{155-3}{(3)} (which is proved in the next section) to \FR{155-2}{(2)} by partial summation: From \FR{155-3}{(3)} it follows for $x \geq 1$ that
\[\begin{aligned} M(x) &= \sum\limits_{n=1}^{x} n(g(n) - g(n-1)) \\ &= \sum\limits_{n=1}^{x} g(n)(n - (n+1)) + g(x)([x]+1) \\ &= \sum\limits_{n=1}^{x} o(1) + o(x) \\ &= o(x).\end{aligned}\]

\Sect{156}{\Pg{591}§~156.\SourceMark{156}}{Proof of $g(x) = o(1)$.}{§ 156. Proof of g(x) = o(1).}

\textbf{Theorem:} {\itshape We have
\[g(x) = o(1).\]
\par}

\textbf{Proof:} We have
\[\begin{aligned} 1 &= \sum\limits_{nm \leq x} \frac{\mu(n)}{nm} \\ &= \sum\limits_{n=1}^{x} \frac{\mu(n)}{n} \sum\limits_{m=1}^{\frac{x}{n}} \frac{1}{m},\end{aligned}\]
so the estimate for the inner sum gives
\[\begin{aligned} \sum\limits_{m=1}^{y} \frac{1}{m} &= \log y + C + O\left(\frac{1}{y}\right) \\ 1 &= \sum\limits_{n=1}^{x} \frac{\mu(n)}{n} \left(\log \frac{x}{n} + C\right) + O \sum\limits_{n=1}^{x} \frac{1}{n} \frac{n}{x} \\ &= (\log x + C) g(x) - f(x) + O(1), \\ \log x\, g(x) - f(x) &= - C g(x) + O(1) \\ &= O(1).\end{aligned}\]
This shows that the assertion
\[g(x) = o(1)\]
is equivalent to the assertion
\[f(x) = o(\log x),\]
which is easier to tackle.

Now by \Go{\Here-s-155}{§~155}, \FR{155-1}{(1)}, we have
\[\begin{aligned} - f(x) &= \sum\limits_{n=1}^{x} \frac{\Lambda(n)}{n} \sum\limits_{m=1}^{\frac{x}{n}} \frac{\mu(m)}{m} \\ &= \sum\limits_{n=1}^{x} \frac{\Lambda(n)}{n} g\left(\frac{x}{n}\right) \\ &= \sum\limits_{n=1}^{x} \frac{\psi(n) - \psi(n-1)}{n} g\left(\frac{x}{n}\right).\end{aligned}\]
I set
\[\psi(x) = x + x\varepsilon(x),\]
\Pg{592}so that
\[\varepsilon(x) = o(1),\]
and define
\[\varepsilon(0) = 0;\]
then we get
\[\begin{aligned} - f(x) &= \sum\limits_{n=1}^{x} \frac{1}{n} g\left(\frac{x}{n}\right) + \sum\limits_{n=1}^{x} \frac{n\varepsilon(n) - (n-1)\varepsilon(n-1)}{n} g\left(\frac{x}{n}\right) \\ &= \sum\limits_{n=1}^{x} \frac{1}{n} g\left(\frac{x}{n}\right) + \sum\limits_{n=1}^{x} n\varepsilon(n) \left(\frac{g\left(\frac{x}{n}\right)}{n} - \frac{g\left(\frac{x}{n+1}\right)}{n+1}\right).\end{aligned}\]
Now by \Go{\Here-s-153}{§~153}, \FR{153-2}{(2)},
\[\sum\limits_{n=1}^{x} \frac{1}{n} g\left(\frac{x}{n}\right) = 1,\]
so
\[\begin{aligned} - f(x) &= 1 + \sum\limits_{n=1}^{x} \varepsilon(n) \left(g\left(\frac{x}{n}\right) - g\left(\frac{x}{n+1}\right)\right) + \sum\limits_{n=1}^{x} \frac{\varepsilon(n)}{n+1} g\left(\frac{x}{n+1}\right) \\ &= 1 + \sum\nolimits_1 + \sum\nolimits_2.\end{aligned}\]

Here
\[\left|\sum\nolimits_1\right| \leq \sum\limits_{n=1}^{x} |\varepsilon(n)| \sum\limits_{m=\frac{x}{n+1}+1}^{\frac{x}{n}} \frac{1}{m}.\]
Given $\delta > 0$, there is an integer $\nu = \nu(\delta) \geq 1$ such that for all $n > \nu$ we have
\[|\varepsilon(n)| < \delta;\]
for all $n$ we have
\[|\varepsilon(n)| < c;\]
hence for $x > \nu$ we get
\[\begin{aligned} \left|\sum\nolimits_1\right| &< c \sum\limits_{n=1}^{\nu} \sum\limits_{m=\frac{x}{n+1}+1}^{\frac{x}{n}} \frac{1}{m} + \delta \sum\limits_{n=\nu+1}^{x} \sum\limits_{m=\frac{x}{n+1}+1}^{\frac{x}{n}} \frac{1}{m} \\ &= c \sum\limits_{m=\frac{x}{\nu+1}+1}^{x} \frac{1}{m} + \delta \sum\limits_{m=1}^{\frac{x}{\nu+1}} \frac{1}{m} \\ &\sim \delta \log x,\end{aligned}\]
\Pg{593}and therefore
\[\sum\nolimits_1 = o(\log x).\]

Finally,
\[\begin{aligned} \sum\nolimits_2 &= \sum\limits_{n=1}^{x} \frac{o(1)}{n} \\ &= o \sum\limits_{n=1}^{x} \frac{1}{n} \\ &= o(\log x),\end{aligned}\]
so
\[\begin{aligned} f(x) &= o(\log x), \\ g(x) &= o(1).\end{aligned}\]

\setcounter{footnote}{0}\PaperStart{43}{42. Direct application of the zeta function.}
\PartTitle{Chapter Forty-Two.}{Direct application of the zeta function.}

\Sect{157}{§~157.\SourceMark{157}}{The function $M(x)$.}{§ 157. The function M(x).}

According to \Go{\Here-s-65}{§~65}, the function defined for $\sigma > 1$ by the Dirichlet series
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s},\]
namely
\[K(s) = \frac{1}{\zeta(s)},\]
has the following properties:

{\itshape $K(s)$ is regular in the part of the plane to the right of the continuous curve
\[\begin{aligned} \sigma &= 1 - \frac{1}{c \log^7 t} & &\text{for } t \geq 3, \\ \sigma &= 1 - \frac{1}{c \log^7 3} & &\text{for } -3 \leq t \leq 3, \\ \sigma &= 1 - \frac{1}{c \log^7 (-t)} & &\text{for } t \leq -3,\end{aligned}\]
including the curve itself, and for $|t| \geq 3$, $\sigma \geq 1 - \frac{1}{c \log^7 |t|}$ we have
\[|K(s)| < b \log^5 |t|.\]
\par}

\Pg{594}Cauchy's theorem can be applied just as in \Go{\Here-s-65}{§~65}, with the simplification that here $s = 1$ is regular. Since the estimates of the boundary integral carry over word for word, this application of Cauchy's theorem to
\[\sum\limits_{n=1}^{x} \mu(n) \log \frac{x}{n} = \frac{1}{2\pi i} \int\limits_{2-\infty i}^{2+\infty i} \frac{x^s}{s^2} \frac{1}{\zeta(s)} ds\]
gives, for every $\varepsilon > 0$,
\[\sum\limits_{n=1}^{x} \mu(n) \log \frac{x}{n} = O\left(x e^{-\sqrt[8+\varepsilon]{\log x}}\right);\]
setting
\[\delta = e^{-\sqrt[8+2\varepsilon]{\log x}},\]
we deduce further that
\[\begin{aligned} \sum\limits_{n=1}^{x+\delta x} \mu(n) \log \frac{(1+\delta)x}{n} &= O\left(x e^{-\sqrt[8+\varepsilon]{\log x}}\right), \\ \log(1+\delta) M(x) + \sum\limits_{n=x+1}^{x+\delta x} \mu(n) \log \frac{(1+\delta)x}{n} &= O\left(x e^{-\sqrt[8+\varepsilon]{\log x}}\right), \\ \log(1+\delta) M(x) &= O\left(x e^{-\sqrt[8+\varepsilon]{\log x}}\right) + O(\delta x \log(1+\delta)) \\ &= O(\delta^2 x), \\ M(x) &= O(\delta x),\end{aligned}\]
and hence for $\gamma > 8$ (and, incidentally, just as well for all $\gamma > U + 2$, so also for $\gamma = 8$) that
\[M(x) = O\left(x e^{-\sqrt[\gamma]{\log x}}\right),\]
in particular, for every $q$,
\[M(x) = O\left(\frac{x}{\log^q x}\right).\]

\Sect{158}{§~158.\SourceMark{158}}{$g(x)$ and $f(x)$.}{§ 158. g(x) and f(x).}

It follows further from the result of the \Go{\Here-s-157}{preceding section} that for every real $q$ and every real $t$ the series
\[\sum\limits_{n=2}^{\infty} \frac{\mu(n) \log^q n}{n^{1+ti}}\]
\Pg{595}converges; the argument is word for word the same as the one in \Go{\Here-s-121}{§~121} that deduced from
\[\sum\limits_{p \leq x} \chi(p) = O\left(x e^{-\sqrt[\gamma]{\log x}}\right)\]
the convergence of
\[\sum\limits_{p} \frac{\chi(p) \log^q p}{p^{1+ti}}.\]
I repeat the argument here, especially since this third book is also written for a reader who has skipped the second book with its number-theoretic developments concerning characters and wishes to learn only the laws of the distribution of the primes in general, not those of their distribution in arithmetic progressions.

From
\[M(x) = O\left(\frac{x}{\log^{q+2} x}\right)\]
it follows for $x \geq 2$ that
\FA{158-1}\[\begin{aligned} M_q(x) &= \sum\limits_{n=2}^{x} \mu(n) \log^q n \\ &= \sum\limits_{n=2}^{x} (M(n) - M(n-1)) \log^q n \\ &= \sum\limits_{n=2}^{x} M(n) (\log^q n - \log^q (n+1)) - \log^q 2 + M(x) \log^q ([x]+1) \\ &= O \sum\limits_{n=2}^{x} \frac{n}{\log^{q+2} n} \frac{\log^{q-1} n}{n} + O\left(\frac{x}{\log^2 x}\right) \\ &= O \sum\limits_{n=2}^{x} \frac{1}{\log^3 n} + O\left(\frac{x}{\log^2 x}\right) \\ &= O\left(\frac{x}{\log^2 x}\right),\end{aligned} \tag{1}\]
and hence for integers $v$ and $w$, with $w \geq v \geq 2$, that
\FA{158-2}\[\begin{aligned} \sum\limits_{n=v}^{w} \frac{\mu(n) \log^q n}{n^{1+ti}} &= \sum\limits_{n=v}^{w} \frac{M_q(n) - M_q(n-1)}{n^{1+ti}} \\ &= \sum\limits_{n=v}^{w} M_q(n) \left(\frac{1}{n^{1+ti}} - \frac{1}{(n+1)^{1+ti}}\right) - \frac{M_q(v-1)}{v^{1+ti}} + \frac{M_q(w)}{(w+1)^{1+ti}} \\ &= \sum\limits_{n=v}^{w} O\left(\frac{n}{\log^2 n} \cdot \frac{1}{n^2}\right) + O\left(\frac{1}{\log^2 v}\right) + O\left(\frac{1}{\log^2 w}\right),\end{aligned} \tag{2}\]
which has limit $0$ for $v = \infty$, $w = \infty$.

\Pg{596}More precisely, from
\[M(x) = O\left(x e^{-\sqrt[U+2+\varepsilon]{\log x}}\right),\]
where $\varepsilon$ denotes an arbitrary positive constant, we get by \FR{158-1}{(1)}
\[\begin{aligned} M_q(x) &= O \sum\limits_{n=2}^{x} n e^{-\sqrt[U+2+\varepsilon]{\log n}} \frac{\log^{q-1} n}{n} + O\left(x \log^q x e^{-\sqrt[U+2+\varepsilon]{\log x}}\right) \\ &= O \sum\limits_{n=2}^{x} e^{-\sqrt[U+2+2\varepsilon]{\log n}} + O\left(x e^{-\sqrt[U+2+2\varepsilon]{\log x}}\right) \\ &= O \sum\limits_{n=2}^{\sqrt{x}} 1 + O \sum\limits_{n=\sqrt{x}+1}^{x} e^{-\sqrt[U+2+2\varepsilon]{\log (\sqrt{x})}} + O\left(x e^{-\sqrt[U+2+2\varepsilon]{\log x}}\right) \\ &= O(\sqrt{x}) + O\left(x e^{-\frac{1}{\sqrt[U+2+2\varepsilon]{2}} \sqrt[U+2+2\varepsilon]{\log x}}\right) + O\left(x e^{-\sqrt[U+2+2\varepsilon]{\log x}}\right) \\ &= O\left(x e^{-\sqrt[U+2+3\varepsilon]{\log x}}\right),\end{aligned}\]
and hence by \FR{158-2}{(2)} the estimate of the remainder
\[\begin{aligned} \sum\limits_{n=x+1}^{\infty} \frac{\mu(n) \log^q n}{n^{1+ti}} &= O \sum\limits_{n=x+1}^{\infty} n e^{-\sqrt[U+2+3\varepsilon]{\log n}} \frac{1}{n^2} + O\left(e^{-\sqrt[U+2+3\varepsilon]{\log x}}\right) \\ &= O \sum\limits_{n=x+1}^{\infty} e^{-\sqrt[U+2+4\varepsilon]{\log n}} \frac{1}{n \log^2 n} + O\left(e^{-\sqrt[U+2+3\varepsilon]{\log x}}\right) \\ &= O\left(e^{-\sqrt[U+2+4\varepsilon]{\log x}} \sum\limits_{n=x+1}^{\infty} \frac{1}{n \log^2 n}\right) + O\left(e^{-\sqrt[U+2+3\varepsilon]{\log x}}\right) \\ &= O\left(e^{-\sqrt[U+2+4\varepsilon]{\log x}}\right).\end{aligned}\]
It follows that for all $\gamma > U + 2$ we have
\[\sum\limits_{n=2}^{x} \frac{\mu(n) \log^q n}{n^{1+ti}} = \sum\limits_{n=2}^{\infty} \frac{\mu(n) \log^q n}{n^{1+ti}} + O\left(e^{-\sqrt[\gamma]{\log x}}\right).\]

In particular, setting $t = 0$, $q = 0$, we have
\[\sum\limits_{n=2}^{x} \frac{\mu(n)}{n} = \sum\limits_{n=2}^{\infty} \frac{\mu(n)}{n} + O\left(e^{-\sqrt[\gamma]{\log x}}\right),\]
\Pg{597}and consequently
\[g(x) = O\left(e^{-\sqrt[\gamma]{\log x}}\right);\]
for $t = 0$, $q = 1$ we have
\[f(x) = -1 + O\left(e^{-\sqrt[\gamma]{\log x}}\right).\]

I want to emphasize one more point: by the continuity theorem for Dirichlet series, the convergence of
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s}\]
proved in this section on the whole line $\sigma = 1$ implies the equation
\[\frac{1}{\zeta(s)} = \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s}\]
on that same line.

\setcounter{footnote}{0}\PaperStart{44}{43. The prime number theorem as a consequence of Σ (μ(n) log n)/n = -1.}
\PartTitle{Chapter Forty-Three.}{The prime number theorem as a consequence of $\sum\limits_{n=1}^{\infty} \frac{\mu(n) \log n}{n} = -1$.}

\Sect{159}{§~159.\SourceMark{159}}{The significance of this fact.}{§ 159. The significance of this fact.}

The prime number theorem alone did give us above that
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n}\]
converges, but not that
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n) \log n}{n}\]
converges. This theorem goes deeper than the prime number theorem; conversely, as will be shown in the next section, the prime number theorem can be deduced from it by elementary means. This shows quite clearly why Chebyshev and his successors did not reach their goal of proving the prime number theorem by elementary means from the identities
\[T(x) = \sum\limits_{n=1}^{x} \psi\left(\frac{x}{n}\right)\]
\Pg{598}and
\[\psi(x) = \sum\limits_{n=1}^{x} \mu(n) T\left(\frac{x}{n}\right).\]
The initial terms of the expressions $U(x)$ in the sense of \Go{\Here-s-21}{§§~21} to \Go{\Here-s-23}{23} come down precisely to those of
\[\sum\limits_{n} \mu(n) T\left(\frac{x}{n}\right);\]
the constant that is to become $1$ as sharper and sharper expressions are used is precisely an aggregate that agrees in its initial terms with
\FA{159-1}\[\sum\limits_{n=1}^{\infty} \frac{-\mu(n) \log n}{n} \tag{1}\]
the more closely, the more terms the expression $U(x)$ contains. But that the series \FR{159-1}{(1)} converges at all cannot at present be deduced by elementary means even from the prime number theorem alone (though it is supposed to serve in proving that very theorem when Chebyshev's method is used).

\Sect{160}{§~160.\SourceMark{160}}{Proof of the implication by a general limit theorem.}{§ 160. Proof of the implication by a general limit theorem.}

I will go from
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n) \log n}{n} = -1\]
to the prime number theorem in much greater generality from the start, so as to get something new out of it as well, by proving a limit theorem whose statement is almost entirely free of number theory.

I recall the following concept, introduced some time ago into the theory of functions of real variables, where it has proved useful (the reader need not know it already, incidentally, since I use only its definition, none of its properties): A real function $f(x)$ defined for $a \leq x \leq b$ $(b > a)$ is said to be of bounded \Example{98}variation on this interval if there is a number $g$ such that for every choice of arbitrarily many division points
\[a \leq x_1 < x_2 < \cdots < x_n \leq b\]
\Pg{599}the inequality
\FA{160-1}\[|f(x_1) - f(x_2)| + |f(x_2) - f(x_3)| + \cdots + |f(x_{n-1}) - f(x_n)| < g \tag{1}\]
is satisfied.

That is, the “variation sum” on the left side of \FR{160-1}{(1)} has a finite least upper bound.

The functions of bounded variation on the interval $(a \cdots b)$ certainly include the following two classes:

1. Functions that are constant on the portion of each segment $g \leq x < g + 1$, with $g$ an integer, that lies in the interval $(a \cdots b)$.

2. Functions that never decrease as $x$ increases in the interval $(a \cdots b)$; in fact, for these functions
\[\begin{aligned} |f(x_1) - f(x_2)| + \cdots + |f(x_{n-1}) - f(x_n)| &= f(x_n) - f(x_1) \\ &\leq f(b) - f(a).\end{aligned}\]

We now have the following theorem, in which $\psi(x)$ and $T(x)$ need by no means have the particular meanings they have in the prime number problem:

\textbf{Theorem:} {\itshape Let $\psi(x)$ be a real (continuous or discontinuous) function of $x$ defined for all $x \geq 1$. Let $\psi(x)$ be such that the function it defines for $x \geq 1$ by the equation
\[T(x) = \sum\limits_{n=1}^{x} \psi\left(\frac{x}{n}\right)\]
satisfies the following two conditions.\par}

{\itshape First, we are to have
\FA{160-2}\[T(x) = x \log x + bx + O(\omega(x)), \tag{2}\]
where $b$ is a constant and $\omega(x)$ is a function of $x$ that from a certain point $\xi$ on is positive, never decreases, and is such that the integral
\[\int\limits_{\xi}^{\infty} \frac{\omega(x)}{x^2}\, dx\]
converges.\par}

{\itshape Second, for each finite $y > 1$, $T(x)$ is to be of bounded variation on the interval $1 \leq x \leq y$.\par}

{\itshape Then
\[\lim_{x=\infty} \frac{\psi(x)}{x} = 1.\]
\par}

\Pg{600}Before the proof I want to point out several important special cases of this theorem, each of which still includes the case of the prime number problem.

The first hypothesis on $T(x)$ certainly holds in the following cases:
\[\begin{aligned} \omega(x) &= \log x, \\ \omega(x) &= x^{\Theta} \qquad (0 < \Theta < 1), \\ \omega(x) &= \frac{x}{\log^2 x}, \\ \omega(x) &= \frac{x}{\log^{1+\delta} x} \qquad (\delta > 0), \\ \omega(x) &= \frac{x}{\log x\, (\log \log x)^{1+\delta}} \qquad (\delta > 0),\end{aligned}\]
etc.

The second hypothesis is satisfied in particular in the following two cases:

1. If $\psi(x)$ is constant on each segment $g \leq x < g + 1$ (where $g \geq 1$ is an integer). In fact, $T(x)$ is then obviously constant on each segment $g \leq x < g + 1$ as well.

2. If $T(x)$ never decreases as $x$ increases for $x \geq 1$, and thus in particular if this holds for $\psi(x)$ and $\psi(x) \geq 0$.

\textbf{Proof:} Without loss of generality we may assume $\xi = 1$; otherwise we can simply define the function $\omega(x)$ suitably on the segment $(1 \cdots \xi)$.

The assumed convergence of
\[\int\limits_{1}^{\infty} \frac{\omega(x)}{x^2}\, dx\]
and the assumption that $\omega(x)$ never decreases as $x$ increases, right from the start ($x = 1$), imply, by
\[\begin{aligned} \int\limits_{x}^{2x} \frac{\omega(u)}{u^2}\, du &\geq \frac{\omega(x)}{4x^2} \cdot x \\ &= \frac{\omega(x)}{4x},\end{aligned}\]
that
\[\lim_{x=\infty} \frac{\omega(x)}{x} = 0,\]
so hypothesis \FR{160-2}{(2)} gives
\[\lim_{x=\infty} \frac{T(x)}{x \log x} = 1.\]

\Pg{601}For $y > 1$ let $V(y)$ denote the least upper bound of the variation sum of $T(x)$ on the interval $(1 \cdots y)$, and for $y = 1$ let it have the value $0$. Then $V(y)$ obviously never decreases as $y$ increases. Thus either
\[\lim_{y=\infty} V(y)\]
exists (and is finite), or
\[\lim_{y=\infty} V(y) = \infty.\]
Clearly it is the latter case, for
\[V(y) \geq |T(y) - T(1)|\]
and
\[\lim_{y=\infty} T(y) = \infty.\]

I define the function $z = z(x)$ for all $x \geq 1$ as half the least upper bound of the values $y$ for which
\[V(y) \leq \log x.\]
Obviously $z = z(x)$ never decreases as $x$ increases and grows to infinity with $x$. We have further
\[\begin{aligned} V(\sqrt{x}) &\geq |T(\sqrt{x}) - T(1)| \\ &\sim \frac{1}{2} \sqrt{x} \log x,\end{aligned}\]
so from a certain point on
\[V(\sqrt{x}) > \log x;\]
consequently, since
\[V(z) \leq \log x,\]
for all sufficiently large $x$ we have
\[z < \sqrt{x}.\]

Take $x$ large enough from the outset ($x > \alpha$) that
\[1 < z < \sqrt{x},\]
and hence
\[x > \frac{x}{z} > \sqrt{x}.\]

From
\[T(x) = \sum\limits_{n=1}^{x} \psi\left(\frac{x}{n}\right)\]
\Pg{602}we get, by the second theorem of \Go{\Here-s-152}{§~152},
\[\psi(x) = \sum\limits_{n=1}^{x} \mu(n)\, T\left(\frac{x}{n}\right),\]
and hence
\[\begin{aligned} \psi(x) &= \sum\limits_{n=1}^{\frac{x}{z}} \mu(n)\, T\left(\frac{x}{n}\right) + \sum\limits_{n=\frac{x}{z}+1}^{x} \mu(n)\, T\left(\frac{x}{n}\right) \\ &= \sum\nolimits_1 + \sum\nolimits_2.\end{aligned}\]

Here
\FA{160-3}\[\begin{aligned} \sum\nolimits_1 &= \sum\limits_{n=1}^{\frac{x}{z}} \mu(n) \left(\frac{x}{n} \log \frac{x}{n} + b \frac{x}{n}\right) + O \sum\limits_{n=1}^{\frac{x}{z}} \omega\left(\frac{x}{n}\right) \\ &= (x \log x + bx)\, g\left(\frac{x}{z}\right) - x f\left(\frac{x}{z}\right) + O \sum\limits_{n=1}^{\frac{x}{z}} \omega\left(\frac{x}{n}\right).\end{aligned} \tag{3}\]

Since
\[f(x) = -1 + o(1),\]
we have
\[g(x) = o\left(\frac{1}{\log x}\right);\]
for the convergence of
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n) \log n}{n}\]
implies, by the second theorem of \Go{\Here-s-30}{§~30}, the convergence of
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n}.\]
Hence by \Go{\Here-s-153}{§~153} we have
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n} = 0,\]
so for $x \geq 1$ we get
\[\begin{aligned} g(x) &= -\sum\limits_{n=x+1}^{\infty} \frac{(1 + f(n)) - (1 + f(n-1))}{\log n} \\ &= -\sum\limits_{n=x+1}^{\infty} (1 + f(n)) \left(\frac{1}{\log n} - \frac{1}{\log(n+1)}\right) + \frac{1 + f(x)}{\log([x] + 1)}\end{aligned}\]
\Pg{603}\[\begin{aligned}{}&= o\sum\limits_{n=x+1}^{\infty}\left(\frac{1}{\log n}-\frac{1}{\log(n+1)}\right)+o\left(\frac{1}{\log x}\right)\\ &= o\left(\frac{1}{\log x}\right).\end{aligned}\]

As $\omega\left(\frac{x}{u}\right)$ is moreover positive for $1\leq u\leq\frac{x}{z}$ and never increases as $u$ increases, \FR{160-3}{(3)} gives
\[\sum\nolimits_1=(x\log x+bx)o\left(\frac{1}{\log\frac{x}{z}}\right)+x+xo(1)+O(\omega(x))+O\int\limits_{1}^{\frac{x}{z}}\omega\left(\frac{x}{u}\right)du.\]
Thus, since we established above that
\[\omega(x)=o(x),\]
we get
\[\begin{aligned} \sum\nolimits_1 &= o\left(x\log x\frac{1}{\log(\sqrt{x})}\right)+x+o(x)+o(x)+O\left(x\int\limits_{z}^{x}\frac{\omega(v)}{v^2}\,dv\right)\\ &= x+o(x)+O\left(x\int\limits_{z}^{x}\frac{\omega(v)}{v^2}\,dv\right),\end{aligned}\]
and so, since
\[\begin{gathered} \lim\limits_{x=\infty}\int\limits_{z}^{x}\frac{\omega(v)}{v^2}\,dv=0\\ \sum\nolimits_1=x+o(x).\end{gathered}\]

For $\sum_2$ I first note that from
\[g(x)=o\left(\frac{1}{\log x}\right)\]
it follows for $x\geq 1$ that
\[\begin{aligned} M(x) &= \sum\limits_{n=1}^{x}n(g(n)-g(n-1))\\ &= \sum\limits_{n=1}^{x}g(n)(n-(n+1))+g(x)([x]+1)\\ &= \sum\limits_{n=2}^{x}o\left(\frac{1}{\log n}\right)+o\left(\frac{x}{\log x}\right)\\ &= o\sum\limits_{n=2}^{x}\frac{1}{\log n}+o\left(\frac{x}{\log x}\right)\\ &= o\left(\frac{x}{\log x}\right).\end{aligned}\]

\Pg{604}Hence
\[\begin{aligned} \sum\nolimits_2 &= \sum\limits_{n=\frac{x}{z}+1}^{x}(M(n)-M(n-1))\,T\left(\frac{x}{n}\right)\\ &= \sum\limits_{n=\frac{x}{z}+1}^{x-1}M(n)\left(T\left(\frac{x}{n}\right)-T\left(\frac{x}{n+1}\right)\right)-M\left(\frac{x}{z}\right)T\left(\frac{x}{\left[\frac{x}{z}\right]+1}\right)+M(x)\,T\left(\frac{x}{[x]}\right)\\ &= o\sum\limits_{n=\frac{x}{z}+1}^{x-1}\frac{n}{\log n}\left|T\left(\frac{x}{n}\right)-T\left(\frac{x}{n+1}\right)\right|+o\left(\frac{x}{\log x}\right)O\left(V\left(\frac{x}{\frac{x}{z}}\right)\right)+o\left(\frac{x}{\log x}\right)\\ &= o\left(\frac{x}{\log x}\sum\limits_{n=\frac{x}{z}+1}^{x-1}\left|T\left(\frac{x}{n}\right)-T\left(\frac{x}{n+1}\right)\right|\right)+o\left(\frac{x}{\log x}\,V(z)\right)+o\left(\frac{x}{\log x}\right)\\ &= o\left(\frac{x}{\log x}\,V(z)\right)+o\left(\frac{x}{\log x}\,V(z)\right)+o\left(\frac{x}{\log x}\right)\\ &= o\left(\frac{x}{\log x}\log x\right)+o\left(\frac{x}{\log x}\right)\\ &= o(x).\end{aligned}\]

Putting the two together gives
\[\begin{aligned} \psi(x) &= \sum\nolimits_1+\sum\nolimits_2\\ &= x+o(x),\end{aligned}\]
which was to be proved.

\setcounter{footnote}{0}\PaperStart{45}{44. The function Q(x).}
\PartTitle{Chapter Forty-Four.}{The function $Q(x)$.}

\Sect{161}{§~161.\SourceMark{161}}{Identities and elementary estimates.}{§ 161. Identities and elementary estimates.}

We already proved, as an example in \Go{\Here-s-152}{§~152}, that for $x\geq 0$ we have
\FA{161-1}\[Q(x)=\sum\limits_{n=1}^{\sqrt{x}}\mu(n)\left[\frac{x}{n^2}\right],\tag{1}\]
and consequently
\FA{161-2}\[Q(x)=\frac{6}{\pi^2}x+O(\sqrt{x}).\tag{2}\]

\Pg{605}Behind relation \FR{161-1}{(1)} lies an identity for Dirichlet series. For $s>1$, if $q$ runs through the square-free numbers, we have
\[\begin{aligned} \sum\limits_{q}\frac{1}{q^s} &= \prod\limits_{p}\left(1+\frac{1}{p^s}\right)\\ &= \prod\limits_{p}\frac{1-\frac{1}{p^{2s}}}{1-\frac{1}{p^s}}\\ &= \frac{\zeta(s)}{\zeta(2s)}\\ &= \sum\limits_{n=1}^{\infty}\frac{1}{n^s}\sum\limits_{n=1}^{\infty}\frac{\mu(n)}{n^{2s}}.\end{aligned}\]

For $x\geq 0$ we read off directly from this that
\[\begin{aligned} Q(x) &= \sum\limits_{n^2m\leq x}\mu(n)\\ &= \sum\limits_{n=1}^{\sqrt{x}}\mu(n)\left[\frac{x}{n^2}\right],\end{aligned}\]
and also, incidentally, that
\[\begin{aligned} Q(x) &= \sum\limits_{m=1}^{x}\sum\limits_{n=1}^{\sqrt{\frac{x}{m}}}\mu(n)\\ &= \sum\limits_{m=1}^{x}M\left(\sqrt{\frac{x}{m}}\right).\end{aligned}\]

Similarly, from
\[\begin{gathered} \zeta(s)=\zeta(2s)\sum\limits_{q}\frac{1}{q^s},\\ \sum\limits_{n=1}^{\infty}\frac{1}{n^s}=\sum\limits_{n=1}^{\infty}\frac{1}{n^{2s}}\sum\limits_{q}\frac{1}{q^s}\end{gathered}\]
we get, for $x\geq 0$, the identity
\[\begin{aligned} [x] &= \sum\limits_{n^2q\leq x}1\\ &= \sum\limits_{n=1}^{\sqrt{x}}\sum\limits_{q\leq\frac{x}{n^2}}1\\ &= \sum\limits_{n=1}^{\sqrt{x}}Q\left(\frac{x}{n^2}\right),\end{aligned}\]
\Pg{606}and also, incidentally,
\[\begin{aligned} [x] &= \sum\limits_{q\leq x}\sum\limits_{n=1}^{\sqrt{\frac{x}{q}}}1\\ &= \sum\limits_{q\leq x}\left[\sqrt{\frac{x}{q}}\right].\end{aligned}\]

Let $Q_1(x)$ denote the number of square-free numbers up to $x$ for which
\[\mu(n)=+1,\]
and $Q_2(x)$ the number for which
\[\mu(n)=-1,\]
that is, for which the number of prime factors is even or odd, respectively. Then \FR{161-2}{(2)} gives
\[Q_1(x)+Q_2(x)\sim\frac{6}{\pi^2}x.\]
Now, since
\[\begin{aligned} Q_1(x)-Q_2(x) &= M(x)\\ &= o(x),\end{aligned}\]
we have
\[\begin{aligned} Q_1(x) &\sim \frac{3}{\pi^2}x,\\ Q_2(x) &\sim \frac{3}{\pi^2}x,\\ Q_1(x) &\sim Q_2(x),\end{aligned}\]
as announced in \Go{\Here-s-150}{§~150}.

\Sect{162}{§~162.\SourceMark{162}}{A more precise estimate for $Q(x)$ with the aid of $M(x)=o(x)$.}{§ 162. A more precise estimate for Q(x) with the aid of M(x)=o(x).}

I will now prove the following, using only
\[M(x)=o(x),\]
since that is possible:

\textbf{Theorem:}
\[Q(x)=\frac{6}{\pi^2}x+o(\sqrt{x}).\]

\textbf{Proof:} Let $x\geq 1$, and let $\eta(x)$ be the greatest value of
\[\sqrt{\frac{|M(z)|}{z}}\]
for all $z\geq\sqrt[4]{x}$. Such a greatest value exists, of course, since
\FA{162-1}\[\lim\limits_{z=\infty}\frac{|M(z)|}{z}=0\tag{1}\]
\Pg{607}and on every interval $g \leq z < g + 1$ with integral endpoints the expression
\[\frac{|M(z)|}{z}\]
is greatest at $g$. By \FR{162-1}{(1)},
\[\lim_{x=\infty} \eta(x) = 0.\]
Let also
\[\delta(x) = \text{max.}\left(\frac{1}{\sqrt[4]{x}},\ \eta(x)\right);\]
then $\delta(x)$ is positive and
\[\lim_{x=\infty} \delta(x) = 0.\]

Take $x$ large enough from the outset that $\delta < 1$. We have
\FA{162-2}\[\begin{aligned} Q(x) &= \sum\limits_{n^2 m \leq x} \mu(n) \\ &= \sum\limits_{n=1}^{\delta\sqrt{x}} \mu(n) \sum\limits_{m=1}^{\frac{x}{n^2}} 1 + \sum\limits_{m=1}^{\frac{1}{\delta^2}} \sum\limits_{n=1}^{\sqrt{\frac{x}{m}}} \mu(n) - \sum\limits_{n=1}^{\delta\sqrt{x}} \mu(n) \sum\limits_{m=1}^{\frac{1}{\delta^2}} 1 \\ &= \sum\limits_{n=1}^{\delta\sqrt{x}} \mu(n)\left[\frac{x}{n^2}\right] + \sum\limits_{m=1}^{\frac{1}{\delta^2}} M\left(\sqrt{\frac{x}{m}}\right) - M(\delta\sqrt{x})\left[\frac{1}{\delta^2}\right].\end{aligned} \tag{2}\]

Here
\[\begin{aligned} \sum\limits_{n=1}^{\delta\sqrt{x}} \mu(n)\left[\frac{x}{n^2}\right] &= \sum\limits_{n=1}^{\delta\sqrt{x}} \mu(n)\frac{x}{n^2} + O(\delta\sqrt{x}) \\ &= x\sum\limits_{n=1}^{\delta\sqrt{x}} \frac{\mu(n)}{n^2} + o(\sqrt{x}) \\ &= x\left(\frac{6}{\pi^2} - \sum\limits_{n=\delta\sqrt{x}+1}^{\infty} \frac{\mu(n)}{n^2}\right) + o(\sqrt{x}) \\ &= \frac{6}{\pi^2}x + o(\sqrt{x}) - x\sum\limits_{n=\delta\sqrt{x}+1}^{\infty} \frac{M(n) - M(n-1)}{n^2} \\ &= \frac{6}{\pi^2}x + o(\sqrt{x}) - x\sum\limits_{n=\delta\sqrt{x}+1}^{\infty} M(n)\left(\frac{1}{n^2} - \frac{1}{(n+1)^2}\right) + x\frac{M(\delta\sqrt{x})}{([\delta\sqrt{x}]+1)^2}.\end{aligned}\]
\Pg{608}Since in the sum on the right we have
\[\begin{aligned} n &> \delta\sqrt{x} \\ &\geq \sqrt[4]{x},\end{aligned}\]
the absolute value of the first factor is
\[\begin{aligned} |M(n)| &= \left|\frac{M(n)}{n}\right| n \\ &\leq (\eta(x))^2 n \\ &\leq (\delta(x))^2 n,\end{aligned}\]
and similarly in the last individual term we have
\[\begin{aligned} |M(\delta\sqrt{x})| &\leq (\delta(x))^2 \delta\sqrt{x} \\ &= (\delta(x))^3 \sqrt{x}.\end{aligned}\]
Thus
\[\begin{aligned} \sum\limits_{n=1}^{\delta\sqrt{x}} \mu(n)\left[\frac{x}{n^2}\right] &= \frac{6}{\pi^2}x + o(\sqrt{x}) + O\left(\delta^2 x \sum\limits_{n=\delta\sqrt{x}+1}^{\infty} n \cdot \frac{1}{n^3}\right) + O\left(x\frac{\delta^3\sqrt{x}}{\delta^2 x}\right) \\ &= \frac{6}{\pi^2}x + o(\sqrt{x}) + O\left(\frac{\delta^2 x}{\delta\sqrt{x}}\right) + O(\delta\sqrt{x}) \\ &= \frac{6}{\pi^2}x + o(\sqrt{x}) + O(\delta\sqrt{x}) \\ &= \frac{6}{\pi^2}x + o(\sqrt{x}).\end{aligned}\]

In
\[\sum\limits_{m=1}^{\frac{1}{\delta^2}} M\left(\sqrt{\frac{x}{m}}\right)\]
too, every argument of $M$ that occurs is
\[\begin{aligned} \sqrt{\frac{x}{m}} &\geq \delta\sqrt{x} \\ &\geq \sqrt[4]{x},\end{aligned}\]
so
\[\left|M\left(\sqrt{\frac{x}{m}}\right)\right| \leq (\delta(x))^2 \sqrt{\frac{x}{m}};\]
this gives
\[\sum\limits_{m=1}^{\frac{1}{\delta^2}} M\left(\sqrt{\frac{x}{m}}\right) = O\left(\delta^2\sqrt{x} \sum\limits_{m=1}^{\frac{1}{\delta^2}} \frac{1}{\sqrt{m}}\right)\]
\Pg{609}\[\begin{aligned}{}&= O\left(\delta^2\sqrt{x}\,\frac{1}{\delta}\right) \\ &= O(\delta\sqrt{x}) \\ &= o(\sqrt{x}).\end{aligned}\]

Finally,
\[\begin{aligned} M(\delta\sqrt{x})\left[\frac{1}{\delta^2}\right] &= O\left(\delta^3\sqrt{x}\,\frac{1}{\delta^2}\right) \\ &= O(\delta\sqrt{x}) \\ &= o(\sqrt{x}).\end{aligned}\]

Putting these together, we thus get from \FR{162-2}{(2)}
\[\begin{aligned} Q(x) &= \frac{6}{\pi^2}x + o(\sqrt{x}) + o(\sqrt{x}) + o(\sqrt{x}) \\ &= \frac{6}{\pi^2}x + o(\sqrt{x}).\end{aligned}\]

\OpenPart{part-12}{\Pg{610}Part Twelve.}{Application of the theorems on the zeros of the zeta function.}{Part Twelve. Application of the theorems on the zeros of the zeta function}

\setcounter{footnote}{0}\PaperStart{46}{45. Lemmas on 1/ζ(s).}
\PartTitle{Chapter Forty-Five.}{Lemmas on $\frac{1}{\zeta(s)}$.}

\Sect{163}{§~163.\SourceMark{163}}{Lemmas on $\frac{1}{\zeta(s)}$.}{§ 163. Lemmas on 1/ζ(s).}

\textbf{Theorem:} {\itshape Let the positive $a$ have the meaning given to it in \Go{\Here-s-79}{§§~79}--\Go{\Here-s-80}{80}: For $t \geq t_0$ (where $t_0 \geq 3$), $\sigma \geq 1 - \frac{1}{a}\frac{1}{\log t}$, we have
\[\zeta(s) \neq 0.\]
Then for every positive $b < \frac{1}{a}$, for $t \geq t_0$, $\sigma \geq 1 - \frac{b}{\log t}$, we have
\[\left|\frac{1}{\zeta(s)}\right| < \log^{c_1} t.\]
\par}

This is not something that already follows from the earlier results; for the relation
\[\log \zeta(s) = O(\log t \log\log t),\]
proved in passing in \Go{\Here-s-80}{§~80}, gives only
\[\begin{aligned} \frac{1}{\zeta(s)} &= O(t^{c \log\log t}) \\ &= O((\log t)^{c \log t}).\end{aligned}\]

\textbf{Proof:} Choose $b_1$ so that
\[b < b_1 < \frac{1}{a}.\]

In the formula of \Go{\Here-s-73}{§~73},
\[|\Re F(s)| \leq |\beta|\frac{r + \varrho}{r - \varrho} + 2A\frac{\varrho}{r - \varrho} \quad \text{for } |s - s_0| \leq \varrho < r,\]
\Pg{611}I set
\[\begin{aligned} F(s) &= \log \zeta(s), \\ s_0 &= 1 + \frac{1}{\log t} + ti, \\ r &= \frac{1 + b_1}{\log t}, \\ \varrho &= \frac{1 + b}{\log t}.\end{aligned}\]
For $t \geq t_1$, where $t_1$ can be suitably chosen, all points $u + vi$ in the circle $|s - s_0| \leq r$ belong to the domain
\[v \geq t_0,\ u \geq 1 - \frac{1}{a} \frac{1}{\log v},\]
and we also have
\[\begin{aligned} |\beta| &= \left| \Re \log \zeta\left(1 + \frac{1}{\log t} + ti\right) \right| \\ &\leq \left| \log \zeta\left(1 + \frac{1}{\log t} + ti\right) \right| \\ &\leq \log \zeta\left(1 + \frac{1}{\log t}\right) \\ &< \log (c_2 \log t) \\ &< c_3 \log \log t.\end{aligned}\]
Moreover, since by \Go{\Here-s-80}{§~80} we have for $\sigma \geq 1 - \frac{1}{a} \frac{1}{\log t}$
\[\zeta(s) = O(\log t),\]
that is, for $t \geq 3$, $\sigma \geq 1 - \frac{1}{a} \frac{1}{\log t}$,
\[\begin{aligned} \Re \log \zeta(s) &= \log |\zeta(s)| \\ &< c_4 \log \log t,\end{aligned}\]
we have
\[\begin{aligned} A &< c_4 \log \log \left(t + \frac{1 + b_1}{\log t}\right) \\ &< c_5 \log \log t.\end{aligned}\]
Hence for $|s - s_0| \leq \varrho$ we have
\[\begin{aligned} |\Re \log \zeta(s)| &< c_3 \log \log t \frac{\frac{2 + b + b_1}{\log t}}{\frac{b_1 - b}{\log t}} + 2 c_5 \log \log t \frac{\frac{1 + b}{\log t}}{\frac{b_1 - b}{\log t}} \\ &= c_6 \log \log t,\end{aligned}\]
so in particular for $s = \sigma + ti$, $t \geq t_1$, $1 - \frac{b}{\log t} \leq \sigma \leq 1 + \frac{1}{\log t}$,
\[|\Re \log \zeta(s)| < c_6 \log \log t.\]
\Pg{612}For $t \geq t_1$, $\sigma \geq 1 + \frac{1}{\log t}$ we have
\[\begin{aligned} |\Re \log \zeta(s)| &\leq |\log \zeta(s)| \\ &\leq \log \zeta\left(1 + \frac{1}{\log t}\right) \\ &< c_3 \log \log t.\end{aligned}\]
Therefore for $t \geq t_1$, $\sigma \geq 1 - \frac{b}{\log t}$, we have
\[|\Re \log \zeta(s)| < c_7 \log \log t,\]
and consequently for $t \geq t_0$, $\sigma \geq 1 - \frac{b}{\log t}$,
\[\begin{aligned} |\Re \log \zeta(s)| &< c_1 \log \log t, \\ \left| \log |\zeta(s)| \right| &< c_1 \log \log t, \\ \log |\zeta(s)| &> - c_1 \log \log t, \\ |\zeta(s)| &> \frac{1}{\log^{c_1} t}, \\ \frac{1}{|\zeta(s)|} &< \log^{c_1} t.\end{aligned}\]

\setcounter{footnote}{0}\PaperStart{47}{46. Applications to M(x), g(x), and f(x).}
\PartTitle{Chapter Forty-Six.}{Applications to $M(x)$, $g(x)$, and $f(x)$.}

\Sect{164}{§~164.\SourceMark{164}}{Applications to $M(x)$, $g(x)$, and $f(x)$.}{§ 164. Applications to M(x), g(x), and f(x).}

We can therefore apply Cauchy's theorem just as in \Go{\Here-s-81}{§~81}: in
\FA{164-1}\[\left| \frac{1}{\zeta(s)} \right| < \log^{c_1} t \tag{1}\]
the value of the exponent is quite immaterial, and all that matters is the constant $b$ of the domain $t \geq t_0$, $\sigma \geq 1 - \frac{b}{\log t}$ in which \FR{164-1}{(1)} holds. This gives, for all
\[\alpha < \sqrt{b},\]
\Pg{613}that is, for all
\[\alpha < \frac{1}{\sqrt{a}},\]
the relation
\FA{164-2}\[M(x) = O\left(x e^{-\alpha \sqrt{\log x}}\right); \tag{2}\]
for since $s = 1$ is a regular point, the term $x$ that occurred there does not appear here.

Here, for example, $\alpha$ can be the constant $\frac{1}{5}$.

From \FR{164-2}{(2)} it follows for the same $\alpha < \frac{1}{\sqrt{a}}$ that
\[g(x) = O\left(e^{-\alpha \sqrt{\log x}}\right)\]
and
\[f(x) = - 1 + O\left(e^{-\alpha \sqrt{\log x}}\right).\]
Indeed, just as in \Go{\Here-s-158}{§~158}, from \FR{164-2}{(2)} we can now deduce the convergence of
\[\sum\limits_{n=2}^{\infty} \frac{\mu(n) \log^q n}{n^{1+ti}} \qquad (q \gtreqless 0,\ t \gtreqless 0),\]
with the estimate of the remainder
\[\sum\limits_{n=x+1}^{\infty} \frac{\mu(n) \log^q n}{n^{1+ti}} = O\left(e^{-\alpha \sqrt{\log x}}\right);\]
for if, given a positive $\alpha < \frac{1}{\sqrt{a}}$, we choose the numbers $\alpha_1$ and $\alpha_2 < \alpha_1$ between $\alpha$ and $\frac{1}{\sqrt{a}}$, then for our earlier
\[M_q(x) = \sum\limits_{n=2}^{x} \mu(n) \log^q n\]
we now get
\[\begin{aligned} M_q(x) &= O \sum\limits_{n=2}^{x} n e^{-\alpha_1 \sqrt{\log n}} \frac{\log^{q-1} n}{n} + O\left(x \log^q x e^{-\alpha_1 \sqrt{\log x}}\right) \\ &= O\left(x e^{-\alpha_1 \sqrt{\log x}} \sum\limits_{n=2}^{x} \frac{\log^{q-1} n}{n}\right) + O\left(x e^{-\alpha_2 \sqrt{\log x}}\right) \\ &= O\left(x e^{-\alpha_2 \sqrt{\log x}}\right),\end{aligned}\]
and from \Pg{614}this
\[\begin{aligned} \sum\limits_{n=x+1}^{\infty} \frac{\mu(n) \log^q n}{n^{1+ti}} &= O \sum\limits_{n=x+1}^{\infty} \frac{1}{n} e^{-\alpha_2 \sqrt{\log n}} + O\left(e^{-\alpha_2 \sqrt{\log x}}\right) \\ &= O \sum\limits_{n=x+1}^{\infty} \frac{1}{n} e^{-\alpha \sqrt{\log n}} \frac{1}{\log^2 n} + O\left(e^{-\alpha_2 \sqrt{\log x}}\right) \\ &= O\left(e^{-\alpha \sqrt{\log x}} \sum\limits_{n=x+1}^{\infty} \frac{1}{n} \frac{1}{\log^2 n}\right) + O\left(e^{-\alpha_2 \sqrt{\log x}}\right) \\ &= O\left(e^{-\alpha \sqrt{\log x}}\right).\end{aligned}\]

\setcounter{footnote}{0}\PaperStart{48}{47. Further theorems on 1/ζ(s).}
\PartTitle{Chapter Forty-Seven.}{Further theorems on $\frac{1}{\zeta(s)}$.}

\Sect{165}{§~165.\SourceMark{165}}{Further theorems on $\frac{1}{\zeta(s)}$.}{§ 165. Further theorems on 1/ζ(s).}

The theorem of \Go{\Here-s-163}{§~163}, without any more specific value for $c_1$, was enough for our purposes here. But it does seem of interest to work out, in particular, the upper estimate of
\[\frac{1}{|\zeta(1 + ti)|}\]
as precisely as the tools at hand allow. In \Go{\Here-s-65}{§~65} we had found
\[\frac{1}{\zeta(1 + ti)} = O(\log^5 t),\]
or at the very best
\[\frac{1}{\zeta(1 + ti)} = O(\log^{U-1} t),\]
which I will now sharpen considerably with the following

\textbf{Theorem:} {\itshape We have
\[\frac{1}{\zeta(1 + ti)} = O(\log t \, \log \log t).\]
\par}

\textbf{Proof:} In
\[|\Re F(s)| \leq |\beta| \frac{r + \varrho}{r - \varrho} + 2 A \frac{\varrho}{r - \varrho}\]
I \Pg{615}set
\[\begin{aligned} F(s) &= \log \zeta(s), \\ s_0 &= 1 + \frac{1}{\log t \, \log\log t} + ti, \\ r &= \frac{1}{2a \log t} + \frac{1}{\log t \, \log\log t}, \\ \varrho &= \frac{1}{\log t \, \log\log t}.\end{aligned}\]
For $t \geq t_1$ all points $u + vi$ in the circle $|s - s_0| \leq r$ belong to the domain
\[v \geq t_0, \quad u \geq 1 - \frac{1}{a} \frac{1}{\log v},\]
as required. Further,
\[\begin{aligned} |\beta| &\leq \left| \log \zeta (1 + \frac{1}{\log t \, \log\log t} + ti) \right| \\ &\leq \log \zeta \left( 1 + \frac{1}{\log t \, \log\log t} \right) \\ &< \log (c_8 \log t \, \log\log t) \\ &= \log\log t + \log\log\log t + c_9,\end{aligned}\]
and since for $\sigma \geq 1 - \frac{1}{a} \frac{1}{\log t}$ we have
\[\zeta(s) = O(\log t),\]
and hence for $t \geq 3$, $\sigma \geq 1 - \frac{1}{a} \frac{1}{\log t}$ we have
\[\Re \log \zeta(s) < \log\log t + c_{10},\]
it follows that
\[\begin{aligned} A &< \log\log \left( t + \frac{1}{2a \log t} + \frac{1}{\log t \, \log\log t} \right) + c_{10} \\ &< \log\log t + c_{11}.\end{aligned}\]

Therefore for $t \geq t_1$ in the circle $|s - s_0| \leq \varrho$, and so in particular at the point $s = 1 + ti$, we have
\[\begin{aligned} |\Re \log \zeta(s)| &< (\log\log t + \log\log\log t + c_9) \frac{\frac{1}{2a} + \frac{2}{\log\log t}}{\frac{1}{2a}} \\ &\qquad + 2 (\log\log t + c_{11}) \frac{\frac{1}{\log\log t}}{\frac{1}{2a}} \\ &< \log\log t + \log\log\log t + c_{12},\end{aligned}\]
\Pg{616}and hence
\[\begin{aligned} \Re \log \zeta(1 + ti) &= \log |\zeta(1 + ti)| \\ &> - \log\log t - \log\log\log t - c_{12}, \\ |\zeta(1 + ti)| &> \frac{1}{c_{13} \log t \log\log t}, \\ \frac{1}{\zeta(1 + ti)} &= O(\log t \log\log t).\end{aligned}\]

Together with
\[\zeta(1 + ti) = O(\log t),\]
this gives the most precise estimates known for the zeta function on the line $\sigma = 1$, from above and below.

\OpenPart{part-13}{\Pg{617}Part Thirteen.}{The function $\lambda(n)$.}{Part Thirteen. The function λ(n)}

\setcounter{footnote}{0}\PaperStart{49}{48. Identities.}
\PartTitle{Chapter Forty-Eight.}{Identities.}

\Sect{166}{§~166.\SourceMark{166}}{Identities.}{§ 166. Identities.}

For $\lambda(n)$ I will not go back over the full reach of each method in turn, but give only the first arithmetical properties and then go straight to proving, with the help of an identity between $\lambda(n)$ and $\mu(n)$, the sharpest theorem about
\[L(x) = \sum\limits_{n=1}^{x} \lambda(n),\]
namely
\[L(x) = O\left( x e^{-\alpha \sqrt{\log x}} \right).\]

By its definition (cf. \Go{\Here-s-150}{§~150}), $\lambda(n)$ satisfies the equation
\[\lambda(ab) = \lambda(a) \lambda(b)\]
for every pair of values $a$, $b$; this is not true of $\mu(n)$.

The \Example{37}generating function for $\lambda(n)$ is the following Dirichlet series, convergent for $s > 1$\footnote{Here, as always, this is not to say that 1 is the exact boundary of convergence. Deciding the exact region of convergence of this series and of the corresponding series for $\mu(n)$ is one of the most important unsolved problems of prime number theory.}:
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n^s} &= \prod\limits_{p} \left( 1 - \frac{1}{p^s} + \frac{1}{p^{2s}} - \cdots \right) \\ &= \prod\limits_{p} \frac{1}{1 + \frac{1}{p^s}}\end{aligned}\]
\Pg{618}\[\begin{aligned}{}&= \prod\limits_{p} \frac{1 - \frac{1}{p^s}}{1 - \frac{1}{p^{2s}}} \\ &= \frac{\zeta(2s)}{\zeta(s)}.\end{aligned}\]

This shows that
\[\lim\limits_{s=1} \sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n^s} = 0;\]
so the series
\[\sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n}\]
is either divergent or has sum $0$.

Further, for $s > 1$ we have
\[\begin{aligned} -\sum\limits_{n=1}^{\infty} \frac{\lambda(n) \log n}{n^s} &= - \frac{\zeta(2s) \, \zeta'(s)}{\zeta^2(s)} + \frac{2 \zeta'(2s)}{\zeta(s)}, \\ \lim\limits_{s=1} \sum\limits_{n=1}^{\infty} \frac{\lambda(n) \log n}{n^s} &= - \zeta(2) \\ &= - \frac{\pi^2}{6},\end{aligned}\]
so
\[\sum\limits_{n=1}^{\infty} \frac{\lambda(n) \log n}{n}\]
is either divergent or $= - \frac{\pi^2}{6}$.

The identity
\[\begin{gathered} \sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n^s} \, \zeta(s) = \zeta(2s), \\ \sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n^s} \sum\limits_{n=1}^{\infty} \frac{1}{n^s} = \sum\limits_{n=1}^{\infty} \frac{1}{n^{2s}}\end{gathered}\]
gives
\[\sum\limits_{m|n} \lambda(m) \left\{ \begin{array}{ll} = 1 & \text{for squares,} \\ = 0 & \text{for non-squares} \end{array} \right.\]
and, for all $x \geq 0$,
\Pg{619}\[\begin{aligned} \sum\limits_{n=1}^{x} \lambda(n)\left[\frac{x}{n}\right] &= \sum\limits_{n=1}^{\sqrt{x}} 1 \\ &= [\sqrt{x}].\end{aligned}\]

The identity
\FA{166-1}\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n^s} &= \frac{1}{\zeta(s)}\,\zeta(2s) \\ &= \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} \sum\limits_{n=1}^{\infty} \frac{1}{n^{2s}}\end{aligned} \tag{1}\]
gives
\FA{166-2}\[\lambda(n) = \sum\limits_{m^2 \mid n} \mu\left(\frac{n}{m^2}\right), \tag{2}\]
where $m$ thus runs through all the numbers whose squares divide $n$.

We can see \FR{166-2}{(2)} directly as follows: the sum on the right actually has only one nonzero term, namely the one corresponding to the largest square divisor $m^2$ of $n$. But for this divisor, since $\frac{n}{m^2}$ is square-free, we have
\[\begin{aligned} \lambda(n) &= \lambda(m^2)\,\lambda\left(\frac{n}{m^2}\right) \\ &= \lambda(m^2)\,\mu\left(\frac{n}{m^2}\right) \\ &= \mu\left(\frac{n}{m^2}\right).\end{aligned}\]

Further, by \FR{166-1}{(1)} or \FR{166-2}{(2)},
\[\begin{aligned} L(x) &= \sum\limits_{n=1}^{x} \lambda(n) \\ &= \sum\limits_{n=1}^{x} \sum\limits_{m^2 \mid n} \mu\left(\frac{n}{m^2}\right) \\ &= \sum\limits_{lm^2 \leq x} \mu(l),\end{aligned}\]
where $l$, $m$ thus run through all pairs of numbers for which $lm^2 \leq x$. It follows in turn that for $x \geq 0$ we have
\[L(x) = \sum\limits_{m=1}^{\sqrt{x}} \sum\limits_{l=1}^{\frac{x}{m^2}} \mu(l)\]
\Pg{620}\[\begin{aligned}{}&= \sum\limits_{m=1}^{\sqrt{x}} M\left(\frac{x}{m^2}\right) \\ &= \sum\limits_{n=1}^{\sqrt{x}} M\left(\frac{x}{n^2}\right),\end{aligned}\]
where of course the sum can also be extended to $n = \infty$.

\setcounter{footnote}{0}\PaperStart{50}{49. Estimates of L(x) and consequences.}
\PartTitle{Chapter Forty-Nine.}{Estimates of $L(x)$ and consequences.}

\Sect{167}{§~167.\SourceMark{167}}{Estimates of $L(x)$ and consequences.}{§ 167. Estimates of L(x) and consequences.}

From the relation
\[M(x) = O\left(xe^{-\alpha\sqrt{\log x}}\right),\]
proved in \Go{\Here-s-164}{§~164} for certain positive values of $\alpha$, we get
\[\begin{aligned} L(x) &= \sum\limits_{n=1}^{\sqrt{x}} M\left(\frac{x}{n^2}\right) \\ &= O\sum\limits_{n=1}^{\sqrt{x}} \frac{x}{n^2}\,e^{-\alpha\sqrt{\log x - 2\log n}} \\ &= O\left(x\sum\limits_{n=1}^{e^{\alpha\sqrt{\log x}}} \frac{1}{n^2}\,e^{-\alpha\sqrt{\log x - 2\log n}}\right) + O\left(x\sum\limits_{n=e^{\alpha\sqrt{\log x}}+1}^{\sqrt{x}} \frac{1}{n^2}\,e^{-\alpha\sqrt{\log x - 2\log n}}\right) \\ &= O\left(xe^{-\alpha\sqrt{\log x - 2\alpha\sqrt{\log x}}} \sum\limits_{n=1}^{e^{\alpha\sqrt{\log x}}} \frac{1}{n^2}\right) + O\left(x\sum\limits_{n=e^{\alpha\sqrt{\log x}}+1}^{\sqrt{x}} \frac{1}{n^2}\right) \\ &= O\left(xe^{-\alpha\sqrt{\log x - 2\alpha\sqrt{\log x}}}\right) + O\left(x\sum\limits_{n=e^{\alpha\sqrt{\log x}}+1}^{\infty} \frac{1}{n^2}\right) \\ &= O\left(xe^{-\alpha\sqrt{\log x}}\right) + O\left(xe^{-\alpha\sqrt{\log x}}\right) \\ &= O\left(xe^{-\alpha\sqrt{\log x}}\right).\end{aligned}\]

\Pg{621}So if $L_1(x)$ and $L_2(x)$ count the numbers $\leq x$ for which
\[\lambda(n) = 1\]
and
\[\lambda(n) = -1,\]
respectively, we have
\[\begin{aligned} L_1(x) - L_2(x) &= L(x) \\ &= o(x);\end{aligned}\]
on the other hand, for $x \geq 0$ we have
\[\begin{aligned} L_1(x) + L_2(x) &= [x] \\ &\sim x,\end{aligned}\]
and consequently
\[\begin{aligned} L_1(x) &\sim \frac{1}{2}\,x, \\ L_2(x) &\sim \frac{1}{2}\,x, \\ L_1(x) &\sim L_2(x).\end{aligned}\]

Further, from
\[L(x) = O\left(xe^{-\alpha\sqrt{\log x}}\right)\]
it follows, just as for $\mu(n)$ in \Go{\Here-s-164}{§~164}, that for $q \gtreqless 0$, $t \gtreqless 0$ the series
\[\sum\limits_{n=2}^{\infty} \frac{\lambda(n)\log^q n}{n^{1+ti}}\]
converges and that for all $\alpha < \frac{1}{\sqrt{a}}$ (e.g., $\alpha = 0.2$) we have
\[\sum\limits_{n=x+1}^{\infty} \frac{\lambda(n)\log^q n}{n^{1+ti}} = O\left(e^{-\alpha\sqrt{\log x}}\right).\]

\OpenBook{book-4}{\Pg{623}BOOK FOUR.}{THE FUNCTION $\mu(n)$ AND THE DISTRIBUTION OF SQUARE-FREE NUMBERS IN AN ARITHMETIC PROGRESSION.}{BOOK FOUR. THE FUNCTION μ(n) AND THE DISTRIBUTION OF SQUARE-FREE NUMBERS IN AN ARITHMETIC PROGRESSION}

\OpenPart{part-14}{\Pg{625}Part Fourteen.}{Historical introduction to Book Four.}{Part Fourteen. Historical introduction to Book Four}

\setcounter{footnote}{0}\PaperStart{51}{50. Historical introduction to Book Four.}
\PartTitle{Chapter Fifty.}{Historical introduction to Book Four.}

\Sect{168}{§~168.\SourceMark{168}}{Historical introduction to Book Four.}{§ 168. Historical introduction to Book Four.}

In 1904, heuristic considerations led Mr. Kluyver\footnote{\textbf{6; 7.}} to conjecture that for every arithmetic progression $ky + l$,
\FA{168-1}\[\sum\limits_{n \equiv l} \frac{\mu(n)}{n} \tag{1}\]
converges. In 1905 I\footnote{\textbf{18; 19.}} was able to prove the convergence of \FR{168-1}{(1)}, along with the much more far-reaching relation
\FA{168-2}\[\sum\limits_{\substack{n = 1 \\ n \equiv l}}^{x} \mu(n) = O\left(x e^{-\sqrt[\gamma]{\log x}}\right); \tag{2}\]
here I will prove even
\FA{168-3}\[\sum\limits_{\substack{n = 1 \\ n \equiv l}}^{x} \mu(n) = O\left(x e^{-\alpha \sqrt{\log x}}\right), \tag{3}\]
where, in addition, the constant $\alpha$ is independent of $k$ and $l$ and can, for example, be taken $= \frac{1}{5}$. From \FR{168-3}{(3)}, or even from \FR{168-2}{(2)}, it follows of course (cf. the corresponding inference in \Go{\Here-s-158}{§~158}) that
\[\sum\limits_{\substack{n = 2 \\ n \equiv l}}^{\infty} \frac{\mu(n) \log^q n}{n^{1 + ti}}\]
converges for every real pair of values $q$, $t$.

These laws hold for $\lambda(n)$ too. For a change, and also because it works better at one particular \Pg{626}point, in this fourth book I will first prove all those laws for $\lambda(n)$ by my methods and then use an identity to transfer them to $\mu(n)$.

Let me point out at once that here (unlike in Book Two, whose results are used in many places) I must also treat the case in which $k$ and $l$ have a greatest common divisor $d > 1$. Only if $d$ has a square factor $> 1$ would the theorems in question about $\mu(n)$ be trivial, because
\[\mu(ky + l) = 0.\]

Since for square-free $d$ it is easy to prove\footnote{Cf. \Go{\Here-s-174}{§~174}.} that the number of square-free numbers up to $x$ in the progression is $\sim cx$, where $c > 0$, here too the main result
\[\sum\limits_{\substack{n = 1 \\ n \equiv l}}^{x} \mu(n) = o(x)\]
can be interpreted as follows:

{\itshape Up to $x$ in the arithmetic progression $ky + l$, where $(k, l)$ is square-free, there are asymptotically as many square-free numbers made up of an even number of prime factors as there are made up of an odd number.\par}

In what follows, we may assume without loss of generality that $1 \leq l \leq k$.

\OpenPart{part-15}{\Pg{627}Part Fifteen.}{On the distribution of the signs $\lambda(n)$ in an arithmetic progression.}{Part Fifteen. On the distribution of the signs λ(n) in an arithmetic progression}

\setcounter{footnote}{0}\PaperStart{52}{51. Reduction to another problem.}
\PartTitle{Chapter Fifty-One.}{Reduction to another problem.}

\Sect{169}{§~169.\SourceMark{169}}{Reduction from $d > 1$ to $d = 1$.}{§ 169. Reduction from d > 1 to d = 1.}

The goal is
\[\sum\limits_{\substack{n = 1 \\ n \equiv l}}^{x} \lambda(n) = O\left(x e^{-\alpha \sqrt{\log x}}\right).\]
Suppose this has already been proved in every case in which
\[(k, l) = 1.\]

Now suppose we are given a case in which
\[(k, l) = d > 1,\]
and put
\[\begin{aligned} k &= d\mathfrak{k}, \\ l &= d\mathfrak{l}.\end{aligned}\]
Then for $s > 1$ we have
\[\begin{aligned} \sum\limits_{n \equiv l} \frac{\lambda(n)}{n^s} &= \sum\limits_{y = 0}^{\infty} \frac{\lambda(ky + l)}{(ky + l)^s} \\ &= \frac{\lambda(d)}{d^s} \sum\limits_{y = 0}^{\infty} \frac{\lambda(\mathfrak{k}y + \mathfrak{l})}{(\mathfrak{k}y + \mathfrak{l})^s} \\ &= \frac{\lambda(d)}{d^s} \sum\limits_{n \equiv \mathfrak{l} \pmod{\mathfrak{k}}} \frac{\lambda(n)}{n^s},\end{aligned}\]
\Pg{628}that is (as we can also see directly),
\[\sum\limits_{\substack{n = 1 \\ n \equiv l \pmod{k}}}^{x} \lambda(n) = \lambda(d) \sum\limits_{\substack{n = 1 \\ n \equiv \mathfrak{l} \pmod{\mathfrak{k}}}}^{\frac{x}{d}} \lambda(n),\]
from which the asserted reduction follows:
\[\sum\limits_{\substack{n = 1 \\ n \equiv l \pmod{k}}}^{x} \lambda(n) = O\left(x e^{-\alpha \sqrt{\log x}}\right).\]

\Sect{170}{§~170.\SourceMark{170}}{Reduction to another class of sums.}{§ 170. Reduction to another class of sums.}

I may therefore assume without loss of generality that
\[(k, l) = 1;\]
then, if we put
\[\sum\limits_{n = 1}^{\infty} \frac{\chi_{\varkappa}(n) \lambda(n)}{n^s} = K_{\varkappa}(s),\]
we obviously have
\[\begin{gathered} \sum\limits_{n \equiv l} \frac{\lambda(n)}{n^s} = \frac{1}{h} \sum\limits_{\varkappa = 1}^{h} \frac{1}{\chi_{\varkappa}(l)} K_{\varkappa}(s), \\ \sum\limits_{\substack{n = 1 \\ n \equiv l}}^{x} \lambda(n) = \frac{1}{h} \sum\limits_{\varkappa = 1}^{h} \frac{1}{\chi_{\varkappa}(l)} \sum\limits_{n = 1}^{x} \chi_{\varkappa}(n) \lambda(n).\end{gathered}\]

The investigation thus reduces to proving the relation
\[\sum\limits_{n = 1}^{x} \chi_{\varkappa}(n) \lambda(n) = O\left(x e^{-\alpha \sqrt{\log x}}\right)\]
for an arbitrary\footnote{For the principal character, by the way, this could easily be deduced by elementary means from the results of Part 13.} character modulo $k$.

\setcounter{footnote}{0}\PaperStart{53}{52. Lemmas on the generating function and proof of the main theorem.}
\PartTitle{\Pg{629}Chapter Fifty-Two.}{Lemmas on the generating function and proof of the main theorem.}

\Sect{171}{§~171.\SourceMark{171}}{Lemmas.}{§ 171. Lemmas.}

The summatory function
\[\sum\limits_{n=1}^{x} \chi_{\varkappa}(n)\lambda(n) = \sum\limits_{n=1}^{x} \chi(n)\lambda(n)\]
has as its generating Dirichlet series, convergent for $\sigma > 1$,
\FA{171-1}\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{\chi(n)\lambda(n)}{n^s} &= \prod\limits_{p} \left(1 - \frac{\chi(p)}{p^s} + \frac{\chi(p^2)}{p^{2s}} - \cdots\right) \\ &= \prod\limits_{p} \frac{1}{1 + \frac{\chi(p)}{p^s}} \\ &= \prod\limits_{p} \frac{1 - \frac{\chi(p)}{p^s}}{1 - \frac{\chi(p^2)}{p^{2s}}} \\ &= \prod\limits_{p} \frac{1}{1 - \frac{\chi(p^2)}{p^{2s}}} \frac{1}{L_{\varkappa}(s)},\end{aligned} \tag{1}\]
where $L_{\varkappa}(s)$ is the function from Book Two.

The argument of \Go{\Here-s-163}{§~163} applies word for word here: from the result of \Go{\Here-s-131}{§~131} it follows that for every $b < \frac{1}{a}$ we have, in the domain $\sigma \geq 1 - \frac{b}{\log t}$,
\[\frac{1}{L_{\varkappa}(s)} = O(\log^c t).\]
Since for $\sigma > \frac{1}{2} + \delta$, $\delta > 0$ we have
\[\prod\limits_{p} \frac{1}{1 - \frac{\chi(p^2)}{p^{2s}}} = O(1),\]
the function defined by the generating Dirichlet series \FR{171-1}{(1)}, which is regular at $s = 1$, therefore satisfies the conditions that $\frac{\zeta'(s)}{\zeta(s)}$ satisfied in \Go{\Here-s-81}{§~81} and $\frac{1}{\zeta(s)}$ in \Go{\Here-s-164}{§~164}.

\Sect{172}{\Pg{630}§~172.\SourceMark{172}}{Proof of the theorem.}{§ 172. Proof of the theorem.}

So Cauchy's theorem, applied word for word as in \Go{\Here-s-81}{§§~81} and \Go{\Here-s-164}{164}, gives
\[\sum\limits_{n=1}^{x} \chi(n)\lambda(n) = O\left(x e^{-\alpha\sqrt{\log x}}\right),\]
and hence, by what precedes, the announced relation
\[\sum\limits_{\substack{n=1 \\ n \equiv l}}^{x} \lambda(n) = O\left(x e^{-\alpha\sqrt{\log x}}\right)\]
for all pairs of values $k$, $l$, even when they are not relatively prime, giving the convergence of
\[\sum\limits_{\substack{n=2 \\ n \equiv l}}^{\infty} \frac{\lambda(n)\log^q n}{n^{1+ti}}\]
for all real $q$, $t$, with the estimate of the remainder
\[\sum\limits_{\substack{n=x+1 \\ n \equiv l}}^{\infty} \frac{\lambda(n)\log^q n}{n^{1+ti}} = O\left(e^{-\alpha\sqrt{\log x}}\right).\]

Here $\alpha$ is any number $< \frac{1}{\sqrt{a}}$, so we can take, for example,
\[\alpha = 0.2.\]

Since the count of the numbers $ky + l \leq x$ is obviously
\[\frac{x}{k} + O(1) \sim \frac{x}{k},\]
the relation
\[\sum\limits_{\substack{n=1 \\ n \equiv l}}^{x} \lambda(n) = o(x),\]
one of those we have found, can also be interpreted as follows:

{\itshape Up to $x$ in the arithmetic progression $ky + l$, there are asymptotically as many numbers made up of an even number of prime factors as there are made up of an odd number.\par}

Here repeated prime factors are counted with their multiplicity.

\OpenPart{part-16}{\Pg{631}Part Sixteen.}{On the distribution of the values of $\mu(n)$ in an arithmetic progression.}{Part Sixteen. On the distribution of the values of μ(n) in an arithmetic progression}

\setcounter{footnote}{0}\PaperStart{54}{53. The sum Σ μ(n) in the progression.}
\PartTitle{Chapter Fifty-Three.}{The sum $\sum\limits_{n \leq x} \mu(n)$ in the progression.}

\Sect{173}{§~173.\SourceMark{173}}{The sum $\sum\limits_{n \leq x} \mu(n)$ in the progression.}{§ 173. The sum Σ μ(n) in the progression.}

Now let
\[(k, l) = d\]
be either $= 1$ or $> 1$, but in either case square-free\footnote{Otherwise $\mu(ky + l)$ would always be 0.}. For $s > 1$ we have
\[\frac{1}{\zeta(s)} = \frac{1}{\zeta(2s)} \frac{\zeta(2s)}{\zeta(s)},\]
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} = \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^{2s}} \sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n^s};\]
hence
\[\mu(n) = \sum\limits_{m^2 | n} \mu(m)\lambda\left(\frac{n}{m^2}\right),\]
and so
\[\begin{aligned} \sum\limits_{\substack{n=1 \\ n \equiv l}}^{x} \mu(n) &= \sum\limits_{\substack{n=1 \\ n \equiv l}}^{x} \sum\limits_{m^2 | n} \mu(m)\lambda\left(\frac{n}{m^2}\right) \\ &= \sum\limits_{\substack{m^2 g \leq x \\ m^2 g \equiv l}} \mu(m)\lambda(g) \\ &= \sum\limits_{m=1}^{\sqrt{x}} \mu(m) \sum\limits_{\substack{g=1 \\ m^2 g \equiv l}}^{\frac{x}{m^2}} \lambda(g).\end{aligned}\]
\Pg{632}For those $m$ for which
\[m^2 g \equiv l \pmod{k}\]
has no solution in $g$, the inner sum is simply zero. So for each fixed $m$ the inner sum is either 0 or one $L_v\left(\frac{x}{m^2}\right)$ or the sum of several such terms, where
\[L_v(x) = \sum\limits_{\substack{n=1 \\ n \equiv v}}^{x} \lambda(n)\]
and $v$ runs through the roots between 1 and $k$ of the congruence
\[m^2 v \equiv l \pmod{k}.\]
More precisely, the inner sum is $\sum\limits_{v} L_v\left(\frac{x}{m^2}\right)$ or 0, depending on whether or not
\[(m^2, k) | l.\]
In any case there is a constant $b$ such that for all $x \geq 1$ and all $m \leq \sqrt{x}$ the inner sum in absolute value is
\[\leq b \frac{x}{m^2} e^{-\alpha\sqrt{\log\frac{x}{m^2}}}.\]
Hence
\[\sum\limits_{\substack{n=1 \\ n \equiv l}}^{x} \mu(n) = O \sum\limits_{m=1}^{\sqrt{x}} \frac{x}{m^2} e^{-\alpha\sqrt{\log x - 2\log m}},\]
and so, by the calculation in \Go{\Here-s-167}{§~167},
\[= O\left(x e^{-\alpha\sqrt{\log x}}\right).\]

Here $\alpha$ may be the number $0.2$, for example.

Thus for real $q$, $t$ the series
\[\sum\limits_{\substack{n=2 \\ n \equiv l}}^{\infty} \frac{\mu(n)\log^q n}{n^{1+ti}}\]
converges, and for all $\alpha < \frac{1}{\sqrt{a}}$ we have
\[\sum\limits_{\substack{n=x+1 \\ n \equiv l}}^{\infty} \frac{\mu(n)\log^q n}{n^{1+ti}} = O\left(e^{-\alpha\sqrt{\log x}}\right).\]

\setcounter{footnote}{0}\PaperStart{55}{54. The square-free numbers in the progression.}
\PartTitle{\Pg{633}Chapter Fifty-Four.}{The square-free numbers in the progression.}

\Sect{174}{§~174.\SourceMark{174}}{Lemma on $Q(x; k, l)$.}{§ 174. Lemma on Q(x; k, l).}

\textbf{Definition:} {\itshape Let $Q(x; k, l)$ denote the number of square-free numbers $\leq x$ that are $\equiv l \pmod{k}$.\par}

If
\[(k, l) = d\]
is not square-free, then obviously
\[Q(x; k, l) = 0.\]

Otherwise we have the following

\textbf{Theorem:} {\itshape If $d$ is square-free,
\[\lim\limits_{x=\infty} \frac{Q(x; k, l)}{x}\]
exists and is positive.\par}

\textbf{Proof:} As always, we may assume $1 \leq l \leq k$.

1. Suppose
\[d = 1,\]
that is,
\[(k, l) = 1.\]
For a positive integer $n$, let $A(x; k, l, n)$ denote the number of integers $y \geq 0$ for which
\[ky + l \equiv 0 \pmod{n}\]
and
\[ky + l \leq x,\]
that is, the number of positive multiples of $n$ up to $x$ in the progression. If
\[(n, k) > 1,\]
then identically
\[A(x; k, l, n) = 0.\]
If
\[(n, k) = 1,\]
the congruence has exactly one root modulo $n$; so for all $x \geq l$ the number of roots in the interval
\[0 \leq y \leq \frac{x - l}{k}\]
\Pg{634}is either
\[\left[\frac{x - l + k}{nk}\right]\]
or
\[\left[\frac{x - l + k}{nk}\right] + 1;\]
hence for all $x > 0$ we have
\[A(x; k, l, n) = \frac{x}{nk} + \Theta,\]
where
\[-1 < \Theta = \Theta(x; k, l, n) < 2.\]

Now we have
\[\sum\limits_{m^2 | n} \mu(m) \left\{\begin{aligned}{}&= 1 \quad \text{for square-free } n, \\ &= 0 \quad \text{for non-square-free } n, \end{aligned}\right.,\]
so
\[\begin{aligned} Q(x; k, l) &= \sum\limits_{\substack{z=1 \\ z \equiv l}}^{x} \sum\limits_{m^2 | z} \mu(m) \\ &= \sum\limits_{m=1}^{\sqrt{x}} \mu(m) A(x; k, l, m^2) \\ &= \sideset{}{'}\sum\limits_{m=1}^{\sqrt{x}} \mu(m) \frac{x}{m^2 k} + O(\sqrt{x}),\end{aligned}\]
where $m$ runs through the numbers relatively prime to $k$, and hence
\[\begin{aligned} Q(x; k, l) &= \frac{x}{k} \sideset{}{'}\sum\limits_{m=1}^{\sqrt{x}} \frac{\mu(m)}{m^2} + O(\sqrt{x}) \\ &= \frac{x}{k} \left( \sideset{}{'}\sum\limits_{m=1}^{\infty} \frac{\mu(m)}{m^2} + O\left(\frac{1}{\sqrt{x}}\right) \right) + O(\sqrt{x}) \\ &= \frac{x}{k} \sideset{}{'}\prod\limits_{p} \left(1 - \frac{1}{p^2}\right) + O(\sqrt{x}) \\ &\sim \frac{x}{k} \prod\limits_{p} \left(1 - \frac{1}{p^2}\right) \frac{1}{\prod\limits_{p | k} \left(1 - \frac{1}{p^2}\right)} \\ &= \frac{6}{\pi^2} \frac{1}{k \prod\limits_{p | k} \left(1 - \frac{1}{p^2}\right)} x.\end{aligned}\]

\Pg{635}It deserves mention that this positive limit
\[\lim\limits_{x=\infty} \frac{Q(x; k, l)}{x} = \frac{6}{\pi^2} \frac{1}{k \prod\limits_{p | k} \left(1 - \frac{1}{p^2}\right)}\]
is independent of $l$.

2. Suppose
\[\begin{aligned} (k, l) &= d \\ &> 1\end{aligned}\]
and $d$ is square-free; put
\[\begin{aligned} k &= d\mathfrak{k}, \\ l &= d\mathfrak{l}.\end{aligned}\]
The square-free numbers
\[ky + l \leq x\]
are precisely the numbers $d(\mathfrak{k}y + \mathfrak{l})$ for which $\mathfrak{k}y + \mathfrak{l}$ is square-free, $\leq \frac{x}{d}$, and relatively prime to $d$.

The numbers $\mathfrak{k}y + \mathfrak{l}$ that are relatively prime to $d$ form certain full residue classes modulo
\[\mathfrak{k}d = k;\]
for if $\delta$ is any number relatively prime to $d$, then
\[z \equiv \mathfrak{l} \pmod{\mathfrak{k}}\]
and
\[z \equiv \delta \pmod{d}\]
are either incompatible or are satisfied together by a full residue class modulo the least common multiple of $\mathfrak{k}$ and $d$, that is, by one or more full residue classes modulo $\mathfrak{k}d = k$. Let $\varrho$ be the number of residue classes modulo $k$ that are $\equiv \mathfrak{l} \pmod{\mathfrak{k}}$ and relatively prime to $d$. The value of $\varrho$ does not matter here; what matters is to establish that
\[\varrho > 0.\]
Let $p', p'', \cdots$ be the prime factors of $d$, if any, that do not divide $\mathfrak{k}$. A number $\equiv \mathfrak{l} \pmod{\mathfrak{k}}$ is relatively prime to $d$ if and only if it is relatively prime to $p'p'' \cdots$; for a prime factor of $d$ that divides $\mathfrak{k}$ does not divide any number $\mathfrak{k}y + \mathfrak{l}$, since
\[(\mathfrak{k}, \mathfrak{l}) = 1.\]
Since $\mathfrak{k}$ is relatively prime to $p'p'' \cdots$, the two congruences
\[z \equiv \mathfrak{l} \pmod{\mathfrak{k}}\]
\Pg{636}and
\[z \equiv 1 \pmod{p'p'' \cdots}\]
are compatible, which proves that $\varrho > 0$\footnote{For this, $d$ need not be square-free.}.

If $l_1, \cdots, l_\varrho$ denote the $\varrho$ residue classes whose numbers are $\equiv \mathfrak{l} \pmod{\mathfrak{k}}$ and relatively prime to $d$, then by the above
\[Q(x; k, l) = \sum\limits_{\nu=1}^{\varrho} Q\left(\frac{x}{d}; k, l_\nu\right),\]
and so, since
\[(k, l_\nu) = 1,\]
the result of the first case gives
\[\begin{aligned} \lim\limits_{x=\infty} \frac{Q(x; k, l)}{x} &= \frac{6}{\pi^2} \frac{\varrho}{dk \prod\limits_{p | k} \left(1 - \frac{1}{p^2}\right)} \\ &> 0.\end{aligned}\]

Although the value of $\varrho$ does not matter, let us calculate it all the same\footnote{Cf. the preceding note.}. $\varrho$ counts the numbers
\FA{174-1}\[\mathfrak{l}, \mathfrak{l} + \mathfrak{k}, \mathfrak{l} + 2\mathfrak{k}, \cdots, \mathfrak{l} + (d - 1)\mathfrak{k} \tag{1}\]
that are relatively prime to $d$; so if $p', p'', \cdots$ denote the prime factors of $d$ that do not divide $\mathfrak{k}$, then $\varrho$ counts the numbers in \FR{174-1}{(1)} that are relatively prime to
\[p'p'' \cdots = P.\footnotemark{}\postdisplaypenalty10000 \]\footnotetext{If every prime factor of $d$ divides $\mathfrak{k}$, then of course $P = 1$ and $\varrho = d$.} Now
\[0, 1, \cdots, d - 1\]
gives $\frac{d}{P}$ complete residue systems modulo $P$; since
\[(\mathfrak{k}, P) = 1,\]
\[0 \cdot \mathfrak{k}, 1 \cdot \mathfrak{k}, \cdots, (d - 1)\mathfrak{k}\]
gives $\frac{d}{P}$ such systems too, and so does the sequence \FR{174-1}{(1)}. Hence
\[\begin{aligned} \varrho &= \frac{d}{P} \varphi(P) \\ &= d \prod\limits_{p | P} \left(1 - \frac{1}{p}\right).\end{aligned}\]

\Sect{175}{\Pg{637}§~175.\SourceMark{175}}{Application to the distribution of the values of $\mu(n)$ in the progression.}{§ 175. Application to the distribution of the values of μ(n) in the progression.}

Suppose $(k, l)$ is square-free. Let $M_1(x; k, l)$ and $M_2(x; k, l)$ count the square-free numbers $\leq x$ that are $\equiv l \pmod{k}$ and are made up of an even and an odd number of prime factors, respectively. Then by the results of the last two sections,
\[\begin{aligned} M_1(x; k, l) - M_2(x; k, l) &= \sum\limits_{\substack{n = 1 \\ n \equiv l}}^{x} \mu(n) \\ &= o(x), \\ M_1(x; k, l) + M_2(x; k, l) &= Q(x; k, l) \\ &\sim cx,\end{aligned}\]
where
\[c > 0,\]
so
\[\begin{aligned} M_1(x; k, l) &\sim \frac{c}{2} x, \\ M_2(x; k, l) &\sim \frac{c}{2} x, \\ M_1(x; k, l) &\sim M_2(x; k, l),\end{aligned}\]
and this proves the theorem stated at the end of \Go{\Here-s-168}{§~168}.

\OpenBook{book-5}{\Pg{639}BOOK FIVE.}{OTHER PRIME NUMBER PROBLEMS.}{BOOK FIVE. OTHER PRIME NUMBER PROBLEMS}

\OpenPart{part-17}{\Pg{641}Part Seventeen.}{Historical introduction to Book Five.}{Part Seventeen. Historical introduction to Book Five}

\setcounter{footnote}{0}\PaperStart{56}{55. Historical introduction to Book Five.}
\PartTitle{Chapter Fifty-Five.}{Historical introduction to Book Five.}

\Sect{176}{§~176.\SourceMark{176}}{Historical introduction to Book Five.}{§ 176. Historical introduction to Book Five.}

The further prime number problems that concern us in this book are by no means ones we can solve by applying the results and methods of the first four books directly\footnote{One could pose any number of problems of that sort, for example: to estimate the number of numbers $ky + l \leq x$ made up of exactly $\nu$ prime factors, etc., etc.}. We need instead a series of further considerations of a general kind, particularly about the use, made only occasionally\footnote{In \Go{\Here-s-64}{§~64} and in Chapter 33.} so far, of Dirichlet series that define \Example{86}many-valued functions when the path of the variable is not restricted. Once a few typical problems have been settled by the modified methods, it is easy to devise further groups of questions and answer them without trouble. I do not intend to pile up needless examples here; rather, I confine myself almost entirely to settling problems that had stood unsolved in the literature before I took them up (these are, moreover, rather heterogeneous and so represent the different types well).

In Part Eighteen, following one of my publications\footnote{\Go{\Here-b-Landau-43}{\textbf{43.}}} from 1909, I prove that a conjecture stated as early as 1900 by Mr. Lehmer\footnote{\Go{\Here-b-Lehmer-1}{\textbf{1.}}} is true; I had to correct his wording a little and was able to sharpen it considerably:

\Pg{642}{\itshape Suppose we are given $\lambda$ distinct residue classes relatively prime to $k$: $ky + l_1, \cdots, ky + l_\lambda$. Let
\[\Theta(n) = 1 \quad \text{or} \quad = 0\]
according as each prime factor of $n$ belongs to one of those $\lambda$ classes or not; let $\nu(n)$ be the number of distinct prime factors of $n$. Put
\[\varphi(k) = h.\]
Then
\[\lim_{x = \infty} \frac{\sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n)}{\frac{x}{(\log x)^{1 - \frac{2\lambda}{h}}}}\]
exists and is $> 0$.\par}

The question had been suggested to Mr. Lehmer by a very special case in which the theory of quadratic forms already gave a proof by elementary means. Let
\[k = 4,\ \lambda = 1,\ l_1 = 1.\]
Then Mr. Lehmer could conclude from the theory of quadratic forms\footnote{Specifically, for odd $n > 1$, he used here the interpretation of
\[2^{\nu(n)} \Theta(n)\]
as the number of representations of $n$ as a sum of two relatively prime squares of positive integers.} that
\[\lim_{x = \infty} \frac{\sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n)}{x} = \frac{1}{\pi}.\]
He settled the cases
\[k = 3,\ \lambda = 1,\ l_1 = 1\]
and
\[k = 6,\ \lambda = 1,\ l_1 = 1\]
in the same way.

By the way, even
\[k = 4,\ \lambda = 1,\ l_1 = 3\]
required my transcendental methods; I\footnote{\Go{\Here-b-Landau-17}{\textbf{17.}}} had settled this case, for which Mr. Lehmer had conjectured
\[\lim_{x = \infty} \frac{\sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n)}{x} = \frac{2}{\pi},\]
\Pg{643}along with the cases
\[k = 3,\ \lambda = 1,\ l_1 = 2\]
and
\[k = 6,\ \lambda = 1,\ l_1 = 5,\]
that is, all the remaining cases with $h = 2$, $\lambda = 1$, as early as 1904. For these, certain tools introduced later (using the relations between $\Re F(s)$ and $|F(s)|$ in the sense of \Go{\Here-s-73}{§~73} and introducing many-valued integrands) were not yet needed.

Further, as an immediate corollary of the lemmas for the preceding problem, I prove a result that is also in that paper\footnote{\Go{\Here-b-Landau-43}{\textbf{43.}}} of 1909: under the above hypotheses
\[\lim_{x = \infty} \frac{\sum\limits_{n=1}^{x} \Theta(n)}{\frac{x}{(\log x)^{1 - \frac{\lambda}{h}}}}\]
exists and is $> 0$. The same holds if we replace $\Theta(n)$ by a function defined as follows: $1$ if each prime factor of $n$ either is of one of the forms $ky + l_1, \cdots, ky + l_\lambda$ or divides $k$ or, if it falls into neither of these two categories, occurs with even multiplicity; $0$ for the remaining $n$.

In particular, as I\footnote{\Go{\Here-b-Landau-38}{\textbf{38.}} This case was a little easier to settle, since for $h = 2$ there are no complex characters.} had already worked out in 1908: as is well known\footnote{Cf. \Go{\Here-s-143}{§~143}.}, $n$ can be written as a sum of two squares if and only if every prime factor $4y + 3$, if any, occurs with even multiplicity.
\[\sum\limits_{n=1}^{x} \Theta(n)\]
with $\Theta(n)$ in the sense of the last definition, for $k = 4$, $\lambda = 1$, $l_1 = 1$, is therefore the number of integers up to $x$ that can be written as a sum of two squares, and by the theorem announced this number is therefore
\[\sim b \frac{x}{\sqrt{\log x}},\]
where
\[b > 0.\]
\Pg{644}This supplemented a fact long known in elementary number theory. As is well known\footnote{Cf. \Go{\Here-s-144}{§~144}.}, every number is a sum of four squares; even three suffice if and only if the number is not of the form $4^a(8y + 7)$ ($a \geq 0$, $y \geq 0$); even two if and only if it contains no prime factor $4y + 3$ to an odd power; and even one if and only if it is a square. Let $A(x)$, $B(x)$, $C(x)$, and $D(x)$ denote the counts of integers $\leq x$ that are sums of 1, 2, 3, and 4 squares, respectively. Then obviously for $x \geq 1$ we have
\[\begin{aligned} A(x) &= [\sqrt{x}] \\ &\sim \sqrt{x},\end{aligned}\]
and also
\[\begin{aligned} D(x) &= [x] \\ &\sim x.\end{aligned}\]
As for $C(x)$, it is easy to derive for $x \geq 7$ the formula
\[[x] - C(x) = \left[\frac{x + 1}{8}\right] + \left[\frac{\frac{x}{4} + 1}{8}\right] + \left[\frac{\frac{x}{4^2} + 1}{8}\right] + \cdots + \left[\frac{\frac{x}{4^z} + 1}{8}\right],\]
where
\[z = \left[\frac{\log x - \log 7}{\log 4}\right],\]
and hence
\[\begin{aligned} x - C(x) &= \frac{x + 1}{8} + \frac{\frac{x}{4} + 1}{8} + \frac{\frac{x}{4^2} + 1}{8} + \cdots + \frac{\frac{x}{4^z} + 1}{8} + O(z) \\ &= \frac{1}{8}\left(x + \frac{x}{4} + \frac{x}{4^2} + \cdots + \frac{x}{4^z}\right) + O(z) \\ &= \frac{x}{8}\left(1 + \frac{1}{4} + \frac{1}{4^2} + \cdots \text{ad inf.}\right) + O\left(\frac{x}{4^z}\right) + O(z) \\ &= \frac{x}{6} + O(1) + O(\log x), \\ C(x) &\sim \frac{5}{6}\, x.\end{aligned}\]
But no asymptotic comparison of $B(x)$ with an elementary function of a positive argument was known until I proved
\[B(x) \sim b \frac{x}{\sqrt{\log x}}.\]

\Pg{645}If we also put
\[\begin{aligned} \mathfrak{A}(x) &= A(x),\\ \mathfrak{B}(x) &= B(x) - A(x),\\ \mathfrak{C}(x) &= C(x) - B(x),\\ \mathfrak{D}(x) &= D(x) - C(x),\end{aligned}\]
that is, if $\mathfrak{A}(x)$, $\mathfrak{B}(x)$, $\mathfrak{C}(x)$, $\mathfrak{D}(x)$ count the integers $\leq x$ that require exactly 1, 2, 3, 4 squares to represent, this means that
\[\begin{aligned} \mathfrak{A}(x) &\sim \sqrt{x},\\ \mathfrak{B}(x) &\sim b\frac{x}{\sqrt{\log x}},\\ \mathfrak{C}(x) &\sim \frac{5}{6}x,\\ \mathfrak{D}(x) &\sim \frac{1}{6}x.\end{aligned}\]

In Part Nineteen, following a paper of mine\footnote{\Go{\Here-b-Landau-33}{\textbf{33.}}} (1907), I prove --- in keeping with the historical problem, leaving aside everything beyond the bare proof of convergence and the evaluation of the sums --- the convergence of

1. all the series in the famous fifteenth chapter of the first volume of Euler's\footnote{\Go{\Here-b-Euler-2}{\textbf{2.}}} “Introductio in analysin infinitorum” that depend on the distribution of the primes; a few were left as late as 1907, and I was the first to prove their convergence, after the other series not settled by general convergence theorems had been dealt with by Mr. Mertens\footnote{\Go{\Here-b-Mertens-2}{\textbf{2.}}} (1874) and Mr. von Mangoldt\footnote{\textbf{4; 5.}} (1897);

2. all the series that occur in Möbius\footnote{\Go{\Here-b-Mobius-1}{\textbf{1.}}} (1832);

3. all the series in a paper by Cesàro\footnote{\Go{\Here-b-Cesaro-5}{\textbf{5.}}} (1885) for which what he gave as a proof of convergence of
\[\sum\limits_{n=1}^{\infty} a_n\]
was in every instance only a proof that the limit
\[\lim_{s=0} \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
exists;

\Pg{646}4. a few series that Mr. Kluyver\footnote{Cf. my paper \Go{\Here-b-Landau-33}{\textbf{33,}} pp. 145--153.} had put to me by letter, with values he had found by heuristic means.

As I said, I will not pile new problems on top of these mostly classical ones.

In Part Nineteen, where I no longer use complex integration but derive all the results from earlier ones by elementary means, I begin, to make the presentation as unified as possible, with a general chapter on the multiplication of Dirichlet series\footnote{That is also the title of my paper \Go{\Here-b-Landau-33}{\textbf{33,}} in which the above proofs of convergence were first given.}.

In Part Twenty I turn to a quite different kind of prime number problem. In 1853 Chebyshev\footnote{\Go{\Here-b-Tschebyschef-5}{\textbf{5.}}} published the following words without proof:

“Si de la totalité des nombres premiers de la forme $4n + 3$, on retranche celle des nombres premiers de la forme $4n + 1$, et que l'on divise ensuite cette différence par la quantité $\frac{\sqrt{x}}{\log x}$, on trouvera plusieurs valeurs de $x$ telles, que ce quotient s'approchera de l'unité aussi près qu'on le voudra.”

In formulas: if $f(x)$ is the number of primes $4n + 1 \leq x$ and $g(x)$ is the number of primes $4n + 3 \leq x$, then given $\delta$ and $\xi$ there is an $x = x(\xi, \delta) > \xi$ such that
\[\left| \frac{g(x) - f(x)}{\frac{\sqrt{x}}{\log x}} - 1 \right| < \delta,\]
that is,
\[1 - \delta < \frac{g(x) - f(x)}{\frac{\sqrt{x}}{\log x}} < 1 + \delta.\]

This assertion goes in quite a different direction from the earlier theorems on primes in arithmetic progressions, which in the present case culminate in
\[g(x) - f(x) = O\left(x e^{-\alpha\sqrt{\log x}}\right).\]

There is still no \textbf{elementary} proof of that assertion; Chebyshev's announcement that he had one seems to me all \Pg{647}the more likely to rest on a mistake because two other assertions\footnote{If $\chi(p) = 0, 1, -1$ for $p = 2$, $p \equiv 1 \pmod{4}$, $p \equiv 3 \pmod{4}$, respectively (that is, if $\chi(n)$ is the non-principal character modulo 4), the assertions are
\[1.\qquad \lim_{\delta = +0} \sum\limits_{p} \chi(p) e^{-p\delta} = -\infty;\]
\par\noindent 2. if the series
\[\sum\limits_{p} \chi(p) f(p)\]
converges, where $f(x)$ decreases monotonically, then
\[\lim_{x = \infty} \sqrt{x} f(x) = 0.\]
}, which he states at the same time as following from the same identity\footnote{The identity he alludes to is, of course,
\[\sum\limits_{n=1}^{x} \chi(n) \log n = \sum\limits_{p^m n \leq x} \chi(p^m) \log p\, \chi(n).\]
}, have to this day not been proved even with all the tools at our disposal (nor, by the way, have they been refuted). But Chebyshev's statement above has already been proved twice by methods of the theory of functions: first in 1891 by Mr. Phragmén\footnote{\Go{\Here-b-Phragmen-1}{\textbf{1.}}}, and a second time in 1905, more simply, by me\footnote{\Go{\Here-b-Landau-21}{\textbf{21.}}}.

In Part Twenty I set out my proof, which rests on a general theorem\footnote{It was first proved in my paper \Go{\Here-b-Landau-21}{\textbf{21.}}} about Dirichlet series with coefficients $\geq 0$:

{\itshape If the finite number $\alpha$ is the abscissa of convergence of a Dirichlet series
\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
whose coefficients are $\geq 0$, then $\alpha$ is a singular point of the analytic function that the series defines for $\sigma > \alpha$.\par}

What makes this theorem significant is that a Dirichlet series need not have a singular point at all on its line of convergence, as we see, for example, from the entire function
\[1 - \frac{1}{2^s} + \frac{1}{3^s} - \frac{1}{4^s} + \cdots = (1 - 2^{1-s})\zeta(s).\]

\Pg{648}Because of its historical importance, I will first prove Phragmén's theorem (conjectured by Chebyshev), which concerns the special case
\[k = 4,\]
and then make a few remarks on the case of arbitrary $k$. Then I use the same method to prove a series of similar theorems about $\pi(x)$ (“certain inequalities hold infinitely often”), which were first proved, with an only slightly narrower scope but not as simply, by Mr. Schmidt\footnote{\Go{\Here-b-Schmidt-1}{\textbf{1.}}}.

\OpenPart{part-18}{\Pg{649}Part Eighteen.}{On the function $\sum\limits_{n=1}^{x} 2^{\nu(n)}\Theta(n)$.}{Part Eighteen. On the function Σ 2ν(n)Θ(n)}

\setcounter{footnote}{0}\PaperStart{57}{56. The generating Dirichlet series and its analytic properties.}
\PartTitle{Chapter Fifty-Six.}{The generating Dirichlet series and its analytic properties.}

\Sect{177}{§~177.\SourceMark{177}}{Introduction of the Dirichlet series $\mathfrak{F}(s)$.}{§ 177. Introduction of the Dirichlet series F(s).}

Let $\Theta(n)$ denote the number 1 or the number 0, according as each of the $\nu(n)$ prime factors of $n$ belongs to one of the $\lambda$ arithmetic progressions
\[ky + l_1, \cdots, ky + l_\lambda\]
or not, where $l_1, \cdots, l_\lambda$ are certain distinct numbers in the interval $(1 \cdots k)$, relatively prime to $k$, and $\lambda$ has one of the values $1, 2, \cdots, h = \varphi(k)$. Here $\Theta(1)$ is understood to have the value 1.

Obviously for $\sigma > 1$ we have
\[\begin{aligned} \mathfrak{F}(s) &= \sum\limits_{n=1}^{\infty} \frac{2^{\nu(n)}\,\Theta(n)}{n^s} \\ &= \prod\limits_{q} \left(1 + \frac{2}{q^s} + \frac{2}{q^{2s}} + \cdots + \frac{2}{q^{ms}} + \cdots\right),\end{aligned}\]
where $q$ runs through all the prime factors that belong to one of the $\lambda$ progressions; hence for $\sigma > 1$ we have
\[\begin{aligned} \mathfrak{F}(s) &= \prod\limits_{q} \frac{1 + \frac{1}{q^s}}{1 - \frac{1}{q^s}} \\ &= \prod\limits_{v=1}^{\lambda} \prod\limits_{p \equiv l_v} \frac{1 + \frac{1}{p^s}}{1 - \frac{1}{p^s}}.\end{aligned}\]

\Sect{178}{\Pg{650}§~178.\SourceMark{178}}{Relation to $L_\varkappa(s)$.}{§ 178. Relation to Lϰ(s).}

For each individual factor of this kind,
\[\prod\limits_{p \equiv l} \frac{1 + \frac{1}{p^s}}{1 - \frac{1}{p^s}},\]
which thus gives the generating function in the case of a single $l$ (that is, $\lambda = 1$),
\[\begin{aligned} f(s) &= \prod\limits_{p \equiv l} \frac{1 + \frac{1}{p^s}}{1 - \frac{1}{p^s}} \\ &= \prod\limits_{p \equiv l} \frac{1}{\left(1 - \frac{1}{p^s}\right)^2} \prod\limits_{p \equiv l} \left(1 - \frac{1}{p^{2s}}\right)\end{aligned}\]
is a regular, non-vanishing function for $\sigma > 1$. Let $\log f(s)$ be defined to be real for $s > 1$. Then, if $g_1(s), g_2(s), \cdots$ denote Dirichlet series all absolutely convergent in the half-plane $\sigma > \frac{1}{2}$, we have
\[\begin{aligned} \log f(s) &= -2 \sum\limits_{p \equiv l} \log\left(1 - \frac{1}{p^s}\right) + \sum\limits_{p \equiv l} \log\left(1 - \frac{1}{p^{2s}}\right) \\ &= 2 \sum\limits_{p \equiv l} \frac{1}{p^s} + g_1(s).\end{aligned}\]

But now we have
\[\sum\limits_{p \equiv l} \frac{1}{p^s} = \frac{1}{h} \sum\limits_{\varkappa=1}^{h} \frac{1}{\chi_\varkappa(l)} \log L_\varkappa(s) + g_2(s);\]
so
\[\log f(s) = \frac{2}{h} \sum\limits_{\varkappa=1}^{h} \frac{1}{\chi_\varkappa(l)} \log L_\varkappa(s) + g_3(s),\]
and hence, if we write this for $l = l_1, \cdots, l_\lambda$ and add,
\[\begin{aligned} \log \mathfrak{F}(s) &= \frac{2}{h} \sum\limits_{v=1}^{\lambda} \sum\limits_{\varkappa=1}^{h} \frac{1}{\chi_\varkappa(l_v)} \log L_\varkappa(s) + g_4(s) \\ &= e_1 \log L_1(s) + \cdots + e_h \log L_h(s) + g_4(s),\end{aligned}\]
\Pg{651}where $e_1, \cdots, e_h$ are constants and in particular
\[\begin{aligned} e_1 &= \frac{2}{h} \sum\limits_{v=1}^{\lambda} \frac{1}{\chi_1(l_v)} \\ &= \frac{2\lambda}{h}.\end{aligned}\]

\Sect{179}{§~179.\SourceMark{179}}{Analytic properties of $\mathfrak{F}(s)$.}{§ 179. Analytic properties of F(s).}

By \Go{\Here-s-131}{§~131}, with a suitable choice of $t_0 \geq 3$ and $a > 0$, for $t \geq t_0$, $\sigma \geq 1 - \frac{1}{a \log t}$ we have
\[L_\varkappa(s) \neq 0.\]
From this we can draw a conclusion just as we did for $\log \zeta(s)$ in \Go{\Here-s-163}{§~163}: if
\[0 < b < \frac{1}{a},\]
then for $t \geq t_0$, $\sigma \geq 1 - \frac{b}{\log t}$ we have
\[|\Re \log L_\varkappa(s)| < c_1 \log\log t.\]
We even get
\[|\log L_\varkappa(s)| < c_2 \log\log t;\]
for if, instead of the formula from \Go{\Here-s-73}{§~73} used there,
\[|\Re F(s)| \leq |\beta| \frac{r + \varrho}{r - \varrho} + 2A \frac{\varrho}{r - \varrho},\]
we use the other formula from \Go{\Here-s-73}{§~73} needed here,
\[|F(s)| \leq |\gamma| + |\beta| \frac{r + \varrho}{r - \varrho} + 2A \frac{\varrho}{r - \varrho},\]
we have just the one additional term
\[\begin{aligned} |\gamma| &= \left|\Im \log L_\varkappa\left(1 + \frac{1}{\log t} + ti\right)\right| \\ &\leq \left|\log L_\varkappa\left(1 + \frac{1}{\log t} + ti\right)\right| \\ &\leq \log \zeta\left(1 + \frac{1}{\log t}\right) \\ &= O(\log\log t).\end{aligned}\]
\Pg{652}We can choose $c_2$ uniformly for all $\varkappa = 1, \cdots, h$. Then for $|t| \geq t_0$, $\sigma \geq 1 - \frac{b}{\log |t|}$, $\varkappa = 1, \cdots, h$, we have
\[|\log L_\varkappa(s)| < c_2 \log\log |t|,\]
that is, since with a suitable choice of $t_0$ this domain lies in the half-plane $\sigma > \frac{1}{2}$,
\[\begin{gathered} |\log \mathfrak{F}(s)| < c_3 \log\log |t|, \\ \Re \log \mathfrak{F}(s) < c_3 \log\log |t|, \\ |\mathfrak{F}(s)| < \log^{c_3} |t|.\end{gathered}\]

Since I want to calculate only the leading term in the present prime number problem, I decrease $b$, replacing it by a smaller positive number $b_0 < \frac{1}{2}$ chosen so that for
\[|t| \geq 3, \; \sigma \geq 1 - \frac{b_0}{\log |t|}\]
and for
\[\begin{gathered} |t| \leq 3, \; \sigma \geq 1 - \frac{b_0}{\log 3} = \vartheta \\ L_\varkappa(s) \neq 0.\end{gathered}\]
Thus we have proved the following:

{\itshape There are two positive constants $b_0 < \frac{1}{2}$ and $c_4$ such that in the domain cut open from $\vartheta$ to 1,
\[\begin{aligned}{}&\sigma \geq 1 - \frac{b_0}{\log t} && \text{for } t \geq 3, \\ &\sigma \geq \vartheta = 1 - \frac{b_0}{\log 3} && \text{for } 3 \geq t \geq -3, \\ &\sigma \geq 1 - \frac{b_0}{\log(-t)} && \text{for } t \leq -3,\end{aligned}\]
$\mathfrak{F}(s)$ is regular and for
\[|t| \geq 3, \; \sigma \geq 1 - \frac{b_0}{\log |t|}\]
satisfies the relation
\[|\mathfrak{F}(s)| < \log^{c_4} |t|.\]
\par}

Since
\[\log \mathfrak{F}(s) = \frac{2\lambda}{h} \log L_1(s) + e_2 \log L_2(s) + \cdots + e_h \log L_h(s) + g_4(s),\]
$\mathfrak{F}(s)$ is also regular on the cut, excl. $s = 1$, and on the lower edge its value is its value on the upper edge times
\[e^{\frac{2\lambda}{h} 2\pi i}.\]
\Pg{653}At the point $s = 1$, and so throughout the uncut domain,
\[\log \mathfrak{F}(s) - \frac{2\lambda}{h} \log \frac{1}{s-1}\]
is regular. In a neighborhood of $s = 1$ the function $\mathfrak{F}(s)$ has the expansion
\[\begin{aligned} \mathfrak{F}(s) &= \frac{1}{(s-1)^{\frac{2\lambda}{h}}} (A_0 + A_1(s-1) + A_2(s-1)^2 + \cdots) \\ &= \frac{1}{(s-1)^{\frac{2\lambda}{h}}} \mathfrak{P}(s-1),\end{aligned}\]
where
\[A_0 \neq 0.\]

\setcounter{footnote}{0}\PaperStart{58}{57. Proof of the main theorem.}
\PartTitle{Chapter Fifty-Seven.}{Proof of the main theorem.}

\Sect{180}{§~180.\SourceMark{180}}{Complex integration.}{§ 180. Complex integration.}

Since we now have
\[\sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n) \log \frac{x}{n} = \frac{1}{2\pi i} \int\limits_{2-x^2 i}^{2+x^2 i} \frac{x^s}{s^2} \mathfrak{F}(s)\, ds + O(1),\]
the familiar application of Cauchy's theorem (cf. \Go{\Here-s-81}{§~81}), in which we need only insert here 1. the upper edge of the cut from $\vartheta$ to $1 - \delta$ (where $\delta$ is positive and sufficiently small), 2. then, starting at $1 - \delta$, the circle with center $1$ and radius $\delta$, traversed in the negative direction back to $1 - \delta$, and 3. finally, the lower edge of the cut from $1 - \delta$ to $\vartheta$, gives, by the properties of $\mathfrak{F}(s)$ collected in the \Go{\Here-s-179}{preceding section},
\[-2\pi i \sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n) \log \frac{x}{n} = \int\limits_{\vartheta}^{\vartheta} \frac{x^s}{s^2} \mathfrak{F}(s)\, ds + O\left(x e^{-\alpha \sqrt{\log x}}\right),\]
where $(\vartheta \cdots \vartheta)$ denotes the three-part path just described\footnote{The precaution of going around $1$ on a circle is unnecessary in the case $\frac{2\lambda}{h} < 1$, that is, $\lambda < \frac{h}{2}$. We can then safely integrate along the upper edge from $\vartheta$ all the way to $1$ and then back along the lower edge to $\vartheta$.} and $\alpha$ is a positive constant.

\Pg{654}Now the expansion given at the end of the \Go{\Here-s-179}{preceding section} holds in a neighborhood of $s = 1$. If $(s-1)^{\frac{2\lambda}{h}}$ is taken to be real for $s > 1$, then $A_0, A_1, \cdots$ are real coefficients. On each edge of the cut, $(s-1)^{\frac{2\lambda}{h}}$ then has a definite value; the amplitudes are $e^{\pm \frac{2\lambda}{h} \pi i}$. For $\frac{\mathfrak{F}(s)}{s^2}$ we get, on both edges, with the corresponding value of $(s-1)^{\frac{2\lambda}{h}}$,
\[\frac{\mathfrak{F}(s)}{s^2} = \frac{1}{(s-1)^{\frac{2\lambda}{h}}} (A_0 + B_1(s-1) + B_2(s-1)^2 + \cdots).\]
Now on the segment $\vartheta \leq s \leq 1$ we have
\[\begin{gathered} |B_2(s-1)^2 + B_3(s-1)^3 + \cdots| \leq B(s-1)^2, \\ \left| x^s \frac{B_2(s-1)^2 + \cdots}{(s-1)^{\frac{2\lambda}{h}}} \right| \leq B x^s (1-s)^{2-\frac{2\lambda}{h}},\end{gathered}\]
so the remainder can be integrated all the way to $s = 1$ and contributes
\[O \int\limits_{0}^{1} x^s (1-s)^{2-\frac{2\lambda}{h}}\, ds\]
on the way there and back. Hence
\[\int\limits_{\vartheta}^{\vartheta} \frac{x^s}{s^2} \mathfrak{F}(s)\, ds = A_0 \int\limits_{\vartheta}^{\vartheta} \frac{x^s}{(s-1)^{\frac{2\lambda}{h}}}\, ds + B_1 \int\limits_{\vartheta}^{\vartheta} \frac{x^s}{(s-1)^{\frac{2\lambda}{h}-1}}\, ds + O \int\limits_{0}^{1} x^s (1-s)^{2-\frac{2\lambda}{h}}\, ds,\]
where the first two integrals on the right are to be taken along the three-part path.

Thus, if we set
\[\frac{2\lambda}{h} = \eta,\]
then, since
\[x^{\vartheta} = O\left(x e^{-\alpha \sqrt{\log x}}\right),\]
we have
\FA{180-1}\[\left\{ \begin{aligned} -2\pi i \sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n) \log \frac{x}{n} = A_0 \int\limits_{0}^{0} \frac{x^s}{(s-1)^{\eta}}\, ds &+ B_1 \int\limits_{0}^{0} \frac{x^s}{(s-1)^{\eta-1}}\, ds \\ &+ O \int\limits_{0}^{1} x^s (1-s)^{2-\eta}\, ds + O\left(x e^{-\alpha \sqrt{\log x}}\right), \end{aligned} \right., \tag{1}\]
\Pg{655}where the first two integrals are to be taken along the upper edge from $0$ to $1 - \delta$, around the circle centered at $1$ in the negative direction back to $1 - \delta$, and then along the lower edge to $0$.

I now distinguish four cases according to $\eta$:
\[\begin{array}{ll} 1. & 0 < \eta < 1, \\ 2. & \eta = 1, \\ 3. & 1 < \eta < 2, \\ 4. & \eta = 2.\end{array}\]

1. Let
\[0 < \lambda < \frac{h}{2},\]
that is,
\[0 < \eta < 1.\]
Both integrals can then be taken all the way to $1$, and we have, more simply,
\[\begin{aligned}{}&-2\pi i \sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n) \log \frac{x}{n} = A_0 \left(e^{-\pi i \eta} - e^{\pi i \eta}\right) \int\limits_{0}^{1} \frac{x^s}{(1-s)^{\eta}}\, ds \\ &+ O \int\limits_{0}^{1} x^s (1-s)^{1-\eta}\, ds + O \int\limits_{0}^{1} x^s (1-s)^{2-\eta}\, ds + O\left(x e^{-\alpha \sqrt{\log x}}\right) \\ &= \gamma \int\limits_{0}^{1} \frac{x^s}{(1-s)^{\eta}}\, ds + O \int\limits_{0}^{1} x^s (1-s)^{1-\eta}\, ds + O\left(x e^{-\alpha \sqrt{\log x}}\right),\end{aligned}\]
where
\[\gamma \neq 0\]
and $(1-s)^{\eta}$ denotes the real value. Now
\[\begin{aligned} \int\limits_{0}^{1} \frac{x^s}{(1-s)^{\eta}}\, ds &= \int\limits_{0}^{1} \frac{x^{1-u}}{u^{\eta}}\, du \\ &= x \int\limits_{0}^{1} e^{-u \log x} u^{-\eta}\, du \\ &= \frac{x}{(\log x)^{1-\eta}} \int\limits_{0}^{\log x} e^{-v} v^{-\eta}\, dv \\ &\sim \frac{x}{(\log x)^{1-\eta}} \Gamma(1-\eta)\end{aligned}\]
\Pg{656}and
\[\begin{aligned} O \int\limits_{0}^{1} x^s (1-s)^{1-\eta}\, ds &= O\left(x \int\limits_{0}^{1} e^{-u \log x} u^{1-\eta}\, du\right) \\ &= O\left(\frac{x}{(\log x)^{2-\eta}}\right),\end{aligned}\]
so
\FA{180-2}\[\lim\limits_{x=\infty} \frac{\sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n) \log \frac{x}{n}}{\frac{x}{(\log x)^{1-\eta}}} = b, \tag{2}\]
where
\[\begin{aligned} b &= -\frac{\gamma}{2\pi i} \Gamma(1-\eta) \\ &\neq 0,\end{aligned}\]
and so eo ipso --- without any closer discussion of whether it is real or what sign it has\footnote{This discussion is of course very simple.} ---
\[b > 0.\]

I will now find the same result \FR{180-2}{(2)}, with
\[b > 0,\]
in the other three cases before drawing any further conclusions.

2. Let
\[\lambda = \frac{h}{2},\]
that is,
\[\eta = 1.\]
Then $\mathfrak{F}(s)$ simply has a pole of the first order at the point $s = 1$, and the path from $0$ around $1$ and back gives in any case
\[-2\pi i b x\]
with
\[b \neq 0,\]
and hence \FR{180-2}{(2)} with
\[b > 0.\]

3. Let
\[\frac{h}{2} < \lambda < h;\]
then
\[1 < \eta < 2,\]
and in \FR{180-1}{(1)} at least the second integral can be taken all the way to the point $s = 1$:
\Pg{657}\FA{180-3}\[\left\{\begin{aligned} -2\pi i\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)\log\frac{x}{n}=A_0\int\limits_0^0\frac{x^s}{(s-1)^{\eta}}ds+O\int\limits_0^1x^s(1-s)^{1-\eta}ds\\ +O\left(xe^{-\alpha\sqrt{\log x}}\right). \end{aligned}\right..\tag{3}\]

Integration by parts gives
\[\begin{aligned} \int\frac{x^s}{(s-1)^{\eta}}ds&=-\frac{1}{\eta-1}\frac{x^s}{(s-1)^{\eta-1}}+\frac{1}{\eta-1}\log x\int\frac{x^s}{(s-1)^{\eta-1}}ds,\\ \int\limits_0^0\frac{x^s}{(s-1)^{\eta}}ds&=O(1)+\frac{1}{\eta-1}\log x\int\limits_0^0\frac{x^s}{(s-1)^{\eta-1}}ds\\ &=O(1)+\gamma_0\log x\int\limits_0^1\frac{x^s}{(1-s)^{\eta-1}}ds,\end{aligned}\]
where
\[\gamma_0\neq 0;\]
since $0<\eta-1<1$, we have by case 1
\[\int\limits_0^1\frac{x^s}{(1-s)^{\eta-1}}ds\sim\frac{x}{(\log x)^{2-\eta}}\Gamma(2-\eta);\]
furthermore, by case 1,
\[O\int\limits_0^1x^s(1-s)^{1-\eta}ds=O\left(\frac{x}{(\log x)^{2-\eta}}\right).\]
Thus \FR{180-3}{(3)} shows that \FR{180-2}{(2)} holds here too, with
\[b>0.\]

4. Let
\[\begin{aligned} \lambda&=h,\\ \eta&=2;\end{aligned}\]
then $s=1$ is a pole of the second order of $\frac{\mathfrak{F}(s)}{s^2}$. From
\[\frac{\mathfrak{F}(s)}{s^2}=\frac{A_0}{(s-1)^2}+\frac{B_1}{s-1}+\cdots,\]
with
\[A_0\neq 0,\]
it follows that
\[\begin{aligned} \frac{x^s\mathfrak{F}(s)}{s^2}&=(x+(s-1)x\log x+\cdots)\frac{\mathfrak{F}(s)}{s^2}\\ &=\frac{A_0x}{(s-1)^2}+\frac{A_0x\log x+B_1x}{s-1}+\cdots,\end{aligned}\]
\Pg{658}where the residue is
\[A_0x\log x+B_1x.\]
So in this case
\[\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)\log\frac{x}{n}=A_0x\log x+B_1x+O\left(xe^{-\alpha\sqrt{\log x}}\right),\]
hence
\[\begin{aligned} \lim\limits_{x=\infty}\frac{\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)\log\frac{x}{n}}{\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}}&=A_0\\ &=b,\end{aligned}\]
where
\[b\neq 0,\]
that is,
\[b>0,\]
just as \FR{180-2}{(2)} requires.

Thus in every case we have found
\FA{180-4}\[\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)\log\frac{x}{n}=b\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}+o\left(\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}\right),\tag{4}\]
where
\[b>0;\]
written another way:
\[\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)\log\frac{x}{n}\sim b\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}.\]

\Sect{181}{§~181.\SourceMark{181}}{Passage to the final formula.}{§ 181. Passage to the final formula.}

It follows further, for a given constant $\delta>0$, that
\[\begin{aligned} \sum\limits_{n=1}^{x+\delta x}2^{\nu(n)}\Theta(n)\log\frac{x+\delta x}{n}&\sim b\frac{x+\delta x}{(\log(x+\delta x))^{1-\frac{2\lambda}{h}}}\\ &\sim b\frac{x+\delta x}{(\log x)^{1-\frac{2\lambda}{h}}},\end{aligned}\]
\Pg{659}that is,
\[\sum\limits_{n=1}^{x+\delta x}2^{\nu(n)}\Theta(n)\log\frac{x+\delta x}{n}=b\frac{x+\delta x}{(\log x)^{1-\frac{2\lambda}{h}}}+o\left(\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}\right),\]
so subtracting \FR{180-4}{(4)} of \Go{\Here-s-180}{§~180} gives
\[\begin{gathered} \log(1+\delta)\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)+\sum\limits_{n=x+1}^{x+\delta x}2^{\nu(n)}\Theta(n)\log\frac{x+\delta x}{n}\\ =b\delta\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}+o\left(\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}\right).\end{gathered}\]
Since
\[\begin{aligned} 0&\leq\sum\limits_{n=x+1}^{x+\delta x}2^{\nu(n)}\Theta(n)\log\frac{x+\delta x}{n}\\ &\leq\log(1+\delta)\sum\limits_{n=x+1}^{x+\delta x}2^{\nu(n)}\Theta(n),\end{aligned}\]
we have on the one hand
\[\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)\leq b\frac{\delta}{\log(1+\delta)}\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}+o\left(\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}\right),\]
and on the other hand
\[\sum\limits_{n=1}^{x+\delta x}2^{\nu(n)}\Theta(n)\geq b\frac{\delta}{\log(1+\delta)}\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}+o\left(\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}\right),\]
so, if we write $\frac{x}{1+\delta}$ in place of $x$,
\[\begin{aligned} \sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)&\geq b\frac{\delta}{\log(1+\delta)}\frac{\frac{x}{1+\delta}}{\left(\log\frac{x}{1+\delta}\right)^{1-\frac{2\lambda}{h}}}+o\left(\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}\right)\\ &=b\frac{\delta}{(1+\delta)\log(1+\delta)}\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}+o\left(\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}\right).\end{aligned}\]
Hence we have, first,
\[\limsup\limits_{x=\infty}\frac{\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)}{\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}}\leq b\frac{\delta}{\log(1+\delta)},\]
\Pg{660}\[\limsup\limits_{x=\infty}\frac{\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)}{\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}}\leq b;\]
second,
\[\begin{aligned} \liminf\limits_{x=\infty}\frac{\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)}{\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}}&\geq b\frac{\delta}{(1+\delta)\log(1+\delta)},\\ \liminf\limits_{x=\infty}\frac{\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)}{\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}}&\geq b;\end{aligned}\]
and thus
\[\lim\limits_{x=\infty}\frac{\sum\limits_{n=1}^{x}2^{\nu(n)}\Theta(n)}{\frac{x}{(\log x)^{1-\frac{2\lambda}{h}}}}=b.\]

Here is how to find the value of the positive constant $b$. We have the following theorem.

\textbf{Theorem:} {\itshape Suppose the Dirichlet series
\[F(s)=\sum\limits_{n=1}^{\infty}\frac{a_n}{n^s}\]
converges for $s>1$, and there is an $\eta>0$ such that
\[\lim\limits_{x=\infty}\frac{\sum\limits_{n=1}^{x}a_n}{\frac{x}{(\log x)^{1-\eta}}}=b\]
exists\footnote{Of course the first hypothesis follows from this.}. Then, as $s$ decreases to 1,
\[\lim\limits_{s=1}(s-1)^{\eta}F(s)=b\Gamma(\eta).\]
\par}

We had the special case $\eta=1$ in \Go{\Here-s-31}{§~31}.

\Pg{661}\textbf{Proof:} If we set
\[\sum\limits_{n=1}^{x} a_n = S(x),\]
then for $s > 1$ we have
\[\begin{aligned} F(s) &= \sum\limits_{n=1}^{\infty} \frac{S(n) - S(n-1)}{n^s} \\ &= \sum\limits_{n=1}^{\infty} S(n) \left(\frac{1}{n^s} - \frac{1}{(n+1)^s}\right).\end{aligned}\]
Now we have (even for all complex\footnote{For complex $s$, relation \FR{181-1}{(1)}, which we are about to derive, will be used in \Go{\Here-s-198}{§~198}.} $s$)
\[\begin{aligned} \frac{1}{n^s} - \frac{1}{(n+1)^s} &= s \int\limits_{n}^{n+1} \frac{du}{u^{s+1}}, \\ \frac{1}{n^s} - \frac{1}{(n+1)^s} - \frac{s}{n^{s+1}} &= s \int\limits_{n}^{n+1} \left(\frac{1}{u^{s+1}} - \frac{1}{n^{s+1}}\right) du \\ &= s(s+1) \int\limits_{n}^{n+1} du \int\limits_{u}^{n} \frac{dv}{v^{s+2}},\end{aligned}\]
so
\FA{181-1}\[\left| \frac{1}{n^s} - \frac{1}{(n+1)^s} - \frac{s}{n^{s+1}} \right| \leq |s| |s+1| \frac{1}{n^{\sigma+2}}. \tag{1}\]
Consequently, for $s > 1$,
\[\left| \frac{1}{n^s} - \frac{1}{(n+1)^s} - \frac{s}{n^{s+1}} \right| \leq \frac{s(s+1)}{n^3};\]
thus if for $s > 1$ we set
\[\begin{aligned} F(s) - s \sum\limits_{n=1}^{\infty} \frac{S(n)}{n^{s+1}} &= \sum\limits_{n=1}^{\infty} S(n) \left(\frac{1}{n^s} - \frac{1}{(n+1)^s} - \frac{s}{n^{s+1}}\right) \\ &= G(s),\end{aligned}\]
then
\[\begin{gathered} |G(s)| \leq s(s+1) \sum\limits_{n=1}^{\infty} \frac{|S(n)|}{n^3}, \\ \lim\limits_{s=1} (s-1)^{\eta} G(s) = 0,\end{gathered}\]
\Pg{662}that is,
\FA{181-2}\[\lim\limits_{s=1} \left( (s-1)^{\eta} F(s) - (s-1)^{\eta} s \sum\limits_{n=1}^{\infty} \frac{S(n)}{n^{s+1}} \right) = 0. \tag{2}\]

By hypothesis
\[S(n) = b \frac{n}{(\log n)^{1-\eta}} + o\left(\frac{n}{(\log n)^{1-\eta}}\right),\]
so, as is easy to see,
\[\sum\limits_{n=1}^{\infty} \frac{S(n)}{n^{s+1}} = b \sum\limits_{n=2}^{\infty} \frac{1}{n^s (\log n)^{1-\eta}} + H(s),\]
where
\[\lim\limits_{s=1} \frac{H(s)}{\sum\limits_{n=2}^{\infty} \frac{1}{n^s (\log n)^{1-\eta}}} = 0,\]
that is,
\FA{181-3}\[\lim\limits_{s=1} \frac{\sum\limits_{n=1}^{\infty} \frac{S(n)}{n^{s+1}}}{\sum\limits_{n=2}^{\infty} \frac{1}{n^s (\log n)^{1-\eta}}} = b. \tag{3}\]

Now, for a given $\eta$, there is a fixed integer $v$ such that for $u \geq v$ the function of $u > 1$ given by
\[u^s (\log u)^{1-\eta}\]
is strictly increasing in $u$, whatever the value of $s > 1$; for its derivative with respect to $u$, namely
\[s u^{s-1} (\log u)^{1-\eta} + (1-\eta) u^{s-1} (\log u)^{-\eta},\]
is (assuming also that $u$ is $> 1$) positive whenever
\[s \log u + 1 - \eta > 0,\]
and so certainly whenever
\[\log u + 1 - \eta > 0.\]
Therefore
\[\frac{1}{v^s (\log v)^{1-\eta}} + \int\limits_{v}^{\infty} \frac{du}{u^s (\log u)^{1-\eta}} > \sum\limits_{n=v}^{\infty} \frac{1}{n^s (\log n)^{1-\eta}} > \int\limits_{v}^{\infty} \frac{du}{u^s (\log u)^{1-\eta}};\]
consequently, if the sign $\sim$ denotes asymptotic equality as $s$ decreases \Pg{663}to 1,
\[\begin{aligned} \sum\limits_{n=2}^{\infty} \frac{1}{n^s (\log n)^{1-\eta}} &\sim \sum\limits_{n=v}^{\infty} \frac{1}{n^s (\log n)^{1-\eta}} \\ &\sim \int\limits_{v}^{\infty} \frac{du}{u^s (\log u)^{1-\eta}} \\ &\sim \int\limits_{e}^{\infty} \frac{du}{u^s (\log u)^{1-\eta}} \\ &= \int\limits_{1}^{\infty} \frac{e^z dz}{e^{zs} z^{1-\eta}} \\ &= \int\limits_{1}^{\infty} e^{-z(s-1)} z^{\eta-1} dz \\ &= \frac{1}{(s-1)^{\eta}} \int\limits_{s-1}^{\infty} e^{-w} w^{\eta-1} dw, \\ (s-1)^{\eta} \sum\limits_{n=2}^{\infty} \frac{1}{n^s (\log n)^{1-\eta}} &\sim \int\limits_{s-1}^{\infty} e^{-w} w^{\eta-1} dw \\ &\sim \int\limits_{0}^{\infty} e^{-w} w^{\eta-1} dw \\ &= \Gamma(\eta).\end{aligned}\]

Thus, by \FR{181-3}{(3)},
\[\begin{gathered} \lim\limits_{s=1} (s-1)^{\eta} \sum\limits_{n=1}^{\infty} \frac{S(n)}{n^{s+1}} = b\, \Gamma(\eta), \\ \lim\limits_{s=1} (s-1)^{\eta} s \sum\limits_{n=1}^{\infty} \frac{S(n)}{n^{s+1}} = b\, \Gamma(\eta),\end{gathered}\]
and hence by \FR{181-2}{(2)},
\[\lim\limits_{s=1} (s-1)^{\eta} F(s) = b\, \Gamma(\eta),\]
as asserted.

In our problem
\[\begin{aligned} \log \mathfrak{F}(s) = \frac{2\lambda}{h} \log \frac{1}{s-1} &+ \frac{2\lambda}{h} \log ((s-1) L_1(s)) \\ &+ e_2 \log L_2(s) + \cdots + e_h \log L_h(s) + g_4(s),\end{aligned}\]
\Pg{664}so
\[\begin{aligned} \lim\limits_{s=1} \left( \log \mathfrak{F}(s) - \frac{2\lambda}{h} \log \frac{1}{s-1} \right) = {} & \frac{2\lambda}{h} \lim\limits_{s=1} \log ((s-1) L_1(s)) \\ & + e_2 \log L_2(1) + \cdots + e_h \log L_h(1) + g_4(1).\end{aligned}\]
It follows that
\[\lim\limits_{s=1} (s-1)^{\frac{2\lambda}{h}} \mathfrak{F}(s)\]
is $e$ raised to the preceding expression, and hence that $b$ is this value divided by $\Gamma\left(\frac{2\lambda}{h}\right)$.

Since
\[L_1(s) = \prod\limits_{p | k} \left(1 - \frac{1}{p^s}\right) \zeta(s),\]
we also have here
\[\begin{aligned} \lim\limits_{s=1} \log ((s-1) L_1(s)) &= \log \frac{h}{k} + \lim\limits_{s=1} \log ((s-1) \zeta(s)) \\ &= \log \frac{h}{k}.\end{aligned}\]

By the way, in the case $\eta = 2$ (but not in the case\footnote{This is in fact the most interesting of all the cases that require the transcendental method.} $\eta = 1$, where the integrand likewise has nothing more than a pole at $s = 1$), the result
\[\sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n) \sim b x \log x\]
can be reached by entirely elementary means.

In the case $\eta = 2$ ($\lambda = h$) we have
\[\sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n) = \sideset{}{'}\sum\limits_{n=1}^{x} 2^{\nu(n)},\]
the sum running over all $n \leq x$ relatively prime to $k$. Here, for $s > 1$, we have
\[\mathfrak{F}(s) = \sideset{}{'}\prod\limits_{p} \frac{1}{\left(1 - \frac{1}{p^s}\right)^2} \sideset{}{'}\prod\limits_{p} \left(1 - \frac{1}{p^{2s}}\right),\]
where $p$ runs through all primes that do not divide $k$.

If we first consider
\[\zeta^2(s) = \prod\limits_{p} \frac{1}{\left(1 - \frac{1}{p^s}\right)^2}\]
\Pg{665}\[\begin{aligned}{}&= \sum\limits_{n=1}^{\infty} \frac{1}{n^s} \cdot \sum\limits_{m=1}^{\infty} \frac{1}{m^s} \\ &= \sum\limits_{n=1}^{\infty} \frac{\tau(n)}{n^s},\end{aligned}\]
then as $x$ increases the corresponding summatory function is given by
\[\begin{aligned} P(x) &= \sum\limits_{n=1}^{x} \tau(n) \\ &= \sum\limits_{nm \leq x} 1 \\ &= \sum\limits_{n=1}^{\sqrt{x}} \sum\limits_{m=1}^{\frac{x}{n}} 1 + \sum\limits_{m=1}^{\sqrt{x}} \sum\limits_{n=1}^{\frac{x}{m}} 1 - \sum\limits_{n=1}^{\sqrt{x}} 1 \cdot \sum\limits_{m=1}^{\sqrt{x}} 1 \\ &= \sum\limits_{n=1}^{\sqrt{x}} \left[\frac{x}{n}\right] + \sum\limits_{m=1}^{\sqrt{x}} \left[\frac{x}{m}\right] - [\sqrt{x}] \cdot [\sqrt{x}] \\ &= 2 \sum\limits_{n=1}^{\sqrt{x}} \left[\frac{x}{n}\right] - [\sqrt{x}]^2 \\ &= 2 \sum\limits_{n=1}^{\sqrt{x}} \frac{x}{n} + O \sum\limits_{n=1}^{\sqrt{x}} 1 - (\sqrt{x} + O(1))^2 \\ &= 2x \left(\frac{1}{2} \log x + C + O\left(\frac{1}{\sqrt{x}}\right)\right) + O(\sqrt{x}) - x \\ &= x \log x + (2C - 1) x + O(\sqrt{x}).\end{aligned}\]

Now
\[\begin{aligned} \mathfrak{F}(s) &= \zeta^2(s) \sideset{}{'}\prod\limits_{p} \left(1 - \frac{1}{p^{2s}}\right) \prod\limits_{p | k} \left(1 - \frac{1}{p^s}\right)^2 \\ &= \zeta^2(s) \prod\limits_{p} \left(1 - \frac{1}{p^{2s}}\right) \prod\limits_{p | k} \frac{1 - \frac{1}{p^s}}{1 + \frac{1}{p^s}} \\ &= \zeta^2(s) \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^{2s}} \prod\limits_{p | k} \frac{1 - \frac{1}{p^s}}{1 + \frac{1}{p^s}}.\end{aligned}\]

For $s > 1$ we have
\[\zeta^2(s) \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^{2s}} = \sum\limits_{n=1}^{\infty} \frac{c_n}{n^s},\]
\Pg{666}and the summatory function for the right-hand side\footnote{For $\mu(n)$ we use only the trivial estimate $|\mu(n)| \leq 1$.} is
\[\begin{aligned} R(x) &= \sum\limits_{n=1}^{x} c_n \\ &= \sum\limits_{n=1}^{\sqrt{x}} \mu(n) P\left(\frac{x}{n^2}\right) \\ &= \sum\limits_{n=1}^{\sqrt{x}} \mu(n) \left(\frac{x}{n^2} \log \frac{x}{n^2} + (2C - 1) \frac{x}{n^2}\right) + O \sum\limits_{n=1}^{\sqrt{x}} \sqrt{\frac{x}{n^2}} \\ &= x \log x \sum\limits_{n=1}^{\sqrt{x}} \frac{\mu(n)}{n^2} - 2x \sum\limits_{n=1}^{\sqrt{x}} \frac{\mu(n) \log n}{n^2} + (2C - 1) x \sum\limits_{n=1}^{\sqrt{x}} \frac{\mu(n)}{n^2} + O\left(\sqrt{x} \sum\limits_{n=1}^{\sqrt{x}} \frac{1}{n}\right) \\ &= x \log x \left(\frac{6}{\pi^2} + O\left(\frac{1}{\sqrt{x}}\right)\right) - 2x \left(\sum\limits_{n=1}^{\infty} \frac{\mu(n) \log n}{n^2} + O\left(\frac{\log x}{\sqrt{x}}\right)\right) \\ &\qquad + (2C - 1) x \left(\frac{6}{\pi^2} + O\left(\frac{1}{\sqrt{x}}\right)\right) + O(\sqrt{x} \log x) \\ &= \frac{6}{\pi^2} x \log x + Ex + O(\sqrt{x} \log x).\end{aligned}\]

From
\[\mathfrak{F}(s) = \sum\limits_{n=1}^{\infty} \frac{c_n}{n^s} \sum\limits_{n=1}^{\infty} \frac{d_n}{n^s},\]
where
\[\sum\limits_{n=1}^{\infty} \frac{d_n}{n^s} = \prod\limits_{p | k} \left(1 - \frac{2}{p^s} + \frac{2}{p^{2s}} - \frac{2}{p^{3s}} + \cdots\right)\]
represents a Dirichlet series that converges absolutely and does not vanish for $s > 0$, it now follows that
\[\begin{aligned} \sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n) &= \sum\limits_{n=1}^{x} d_n R\left(\frac{x}{n}\right) \\ &= \sum\limits_{n=1}^{x} d_n \left(\frac{6}{\pi^2} \frac{x}{n} \log \frac{x}{n} + E \frac{x}{n}\right) + O \sum\limits_{n=1}^{x} |d_n| \sqrt{\frac{x}{n}} \log \frac{x}{n} \\ &= \left(\frac{6}{\pi^2} x \log x + Ex\right) \sum\limits_{n=1}^{x} \frac{d_n}{n} - \frac{6}{\pi^2} x \sum\limits_{n=1}^{x} \frac{d_n \log n}{n} + O\left(\sqrt{x} \log x \sum\limits_{n=1}^{x} \frac{|d_n|}{\sqrt{n}}\right),\end{aligned}\]
\Pg{667}and so a fortiori
\[\begin{aligned} \sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n) &\sim \frac{6}{\pi^2} \sum\limits_{n=1}^{\infty} \frac{d_n}{n} x \log x \\ &= \frac{6}{\pi^2} \prod\limits_{p | k} \frac{1 - \frac{1}{p}}{1 + \frac{1}{p}} x \log x.\end{aligned}\]

\setcounter{footnote}{0}\PaperStart{59}{58. Extension of the hypotheses.}
\PartTitle{Chapter Fifty-Eight.}{Extension of the hypotheses.}

\Sect{182}{§~182.\SourceMark{182}}{A different definition of $\Theta(n)$.}{§ 182. A different definition of Θ(n).}

Let $\Theta(n)$ still always be $1$ or $0$, but let it be $0$ only when $n$ has at least one prime factor that occurs to an odd power and belongs to one of the $h - \lambda$ residue classes relatively prime to $k$ other than $ky + l_1, \cdots, ky + l_\lambda$. If $l_{\lambda+1}, \cdots, l_h$ represent these residue classes, the generating function is evidently
\[\begin{aligned}{}&\sum\limits_{n=1}^{\infty} \frac{2^{\nu(n)} \Theta(n)}{n^s} \\ &= \prod\limits_{v=1}^{\lambda} \prod\limits_{p \equiv l_v} \left(1 + \frac{2}{p^s} + \frac{2}{p^{2s}} + \cdots\right) \cdot \prod\limits_{p | k} \left(1 + \frac{2}{p^s} + \frac{2}{p^{2s}} + \cdots\right) \cdot \prod\limits_{v=\lambda+1}^{h} \prod\limits_{p \equiv l_v} \left(1 + \frac{2}{p^{2s}} + \frac{2}{p^{4s}} + \cdots\right) \\ &= \prod\limits_{v=1}^{\lambda} \prod\limits_{p \equiv l_v} \frac{1 + \frac{1}{p^s}}{1 - \frac{1}{p^s}} \cdot \prod\limits_{p | k} \frac{1 + \frac{1}{p^s}}{1 - \frac{1}{p^s}} \cdot \prod\limits_{v=\lambda+1}^{h} \prod\limits_{p \equiv l_v} \frac{1 + \frac{1}{p^{2s}}}{1 - \frac{1}{p^{2s}}}.\end{aligned}\]
Thus the only change to the old $\mathfrak{F}(s)$ is an added factor whose logarithm is a Dirichlet series absolutely convergent for $s > \frac{1}{2}$. So the analytic properties of $\mathfrak{F}(s)$ remain unchanged, and so does the final formula
\[\lim\limits_{x=\infty} \frac{\sum\limits_{n=1}^{x} 2^{\nu(n)} \Theta(n)}{\frac{x}{(\log x)^{1 - \frac{2\lambda}{h}}}} > 0.\]
\Pg{668}The limit is the old limit times
\[\prod\limits_{p | k} \frac{1 + \frac{1}{p}}{1 - \frac{1}{p}} \prod\limits_{v=\lambda+1}^{h} \prod\limits_{p \equiv l_v} \frac{1 + \frac{1}{p^2}}{1 - \frac{1}{p^2}}.\]

\Sect{183}{§~183.\SourceMark{183}}{Analogous treatment of the sum $\sum\limits_{n=1}^{x} \Theta(n)$.}{§ 183. Analogous treatment of the sum Σ Θ(n).}

I assume that $\Theta(n)$ satisfies either the first or the second definition above. In the first case, the generating function for $\Theta(n)$ (in place of the earlier $2^{\nu(n)} \Theta(n)$) is then
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{\Theta(n)}{n^s} &= \prod\limits_{v=1}^{\lambda} \prod\limits_{p \equiv l_v} \left(1 + \frac{1}{p^s} + \frac{1}{p^{2s}} + \cdots\right) \\ &= \prod\limits_{v=1}^{\lambda} \prod\limits_{p \equiv l_v} \frac{1}{1 - \frac{1}{p^s}} \\ &= \prod\limits_{v=1}^{\lambda} e^{\sum\limits_{p \equiv l_v} \frac{1}{p^s} + g_1(s)} \\ &= \prod\limits_{v=1}^{\lambda} e^{\frac{1}{h} \sum\limits_{\varkappa=1}^{h} \frac{1}{\chi_\varkappa(l_v)} \log L_\varkappa(s) + g_2(s)} \\ &= e^{e_1 \log L_1(s) + \cdots + e_h \log L_h(s) + g_3(s)},\end{aligned}\]
where the only change from before is that
\[e_1 = \frac{\lambda}{h}\]
$\left(\text{not } \frac{2\lambda}{h}\right)$. In the second case the only addition is the factor
\[\prod\limits_{p | k} \left(1 + \frac{1}{p^s} + \frac{1}{p^{2s}} + \cdots\right) \prod\limits_{v=\lambda+1}^{h} \prod\limits_{p \equiv l_v\Sic{35}} \left(1 + \frac{1}{p^{2s}} + \frac{1}{p^{4s}} + \cdots\right) = e^{g_4(s)},\]
which changes nothing.

Thus the work of Chapters 56--57 gives
\[\lim\limits_{x=\infty} \frac{\sum\limits_{n=1}^{x} \Theta(n)}{\frac{x}{(\log x)^{1 - \frac{\lambda}{h}}}} > 0.\]

\Pg{669}In particular, for
\[k = 4,\ \lambda = 1,\ l_1 = 1,\]
under the second definition of $\Theta(n)$, we get for the function $B(x)$ defined in \Go{\Here-s-176}{§~176}
\[B(x) \sim b\,\frac{x}{\sqrt{\log x}},\]
where by \Go{\Here-s-181}{§~181} $b$ has the value
\[b = \frac{1}{\Gamma\left(\frac{1}{2}\right)} \lim_{s=1} \left(\sqrt{s-1} \prod\limits_{p\equiv 1} \frac{1}{1-\frac{1}{p^s}}\, \frac{1}{1-\frac{1}{2^s}} \prod\limits_{p\equiv 3} \frac{1}{1-\frac{1}{p^{2s}}}\right),\]
which can be put in another form as follows. For $s > 1$ we have
\[\begin{aligned} \zeta(s) &= \frac{1}{1-\frac{1}{2^s}} \prod\limits_{p\equiv 1} \frac{1}{1-\frac{1}{p^s}} \prod\limits_{p\equiv 3} \frac{1}{1-\frac{1}{p^s}}, \\ L(s) &= \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s} \\ &= 1 - \frac{1}{3^s} + \frac{1}{5^s} - \frac{1}{7^s} + \cdots \\ &= \prod\limits_{p\equiv 1} \frac{1}{1-\frac{1}{p^s}} \prod\limits_{p\equiv 3} \frac{1}{1+\frac{1}{p^s}}, \\ \zeta(s)\,L(s) &= \frac{1}{1-\frac{1}{2^s}} \left(\prod\limits_{p\equiv 1} \frac{1}{1-\frac{1}{p^s}}\right)^2 \prod\limits_{p\equiv 3} \frac{1}{1-\frac{1}{p^{2s}}}, \\ \lim_{s=1}\,(s-1)\,\zeta(s)\,L(s) &= L(1) \\ &= \frac{\pi}{4}, \\ \frac{\sqrt{\pi}}{2} &= \lim_{s=1} \left(\sqrt{s-1} \prod\limits_{p\equiv 1} \frac{1}{1-\frac{1}{p^s}}\right) \sqrt{\frac{1}{\frac{1}{2}}} \sqrt{\prod\limits_{p\equiv 3} \frac{1}{1-\frac{1}{p^2}}}, \\ b &= \frac{1}{\sqrt{\pi}}\, \frac{\sqrt{\pi}}{2}\, \frac{1}{\sqrt{2}} \sqrt{\prod\limits_{p\equiv 3} \left(1-\frac{1}{p^2}\right)}\, \frac{1}{\frac{1}{2}} \prod\limits_{p\equiv 3} \frac{1}{1-\frac{1}{p^2}} \\ &= \frac{1}{\sqrt{2}} \sqrt{\prod\limits_{p\equiv 3} \frac{1}{1-\frac{1}{p^2}}}.\end{aligned}\]

\OpenPart{part-19}{\Pg{670}Part Nineteen.}{Proof of convergence for some classical series in prime number theory.}{Part Nineteen. Proof of convergence for some classical series in prime number theory}

\setcounter{footnote}{0}\PaperStart{60}{59. A lemma on Dirichlet multiplication of infinite series.}
\PartTitle{Chapter Fifty-Nine.}{A lemma on \Example{26}Dirichlet multiplication of infinite series.}

\Sect{184}{§~184.\SourceMark{184}}{The notion of Dirichlet multiplication.}{§ 184. The notion of Dirichlet multiplication.}

Let
\FA{184-1}\[\sum\limits_{n=1}^{\infty} \alpha_n \tag{1}\]
and
\FA{184-2}\[\sum\limits_{n=1}^{\infty} \beta_n \tag{2}\]
be two convergent series. If both converge absolutely, then, as is well known, the series
\[\sum\limits_{n,\,m=1}^{\infty} \alpha_n \beta_m\]
converges in any ordering of its terms and is equal to the product of the two given series. In particular, the series
\[\alpha_1 \beta_1 + (\alpha_1 \beta_2 + \alpha_2 \beta_1) + (\alpha_1 \beta_3 + \alpha_2 \beta_2 + \alpha_3 \beta_1) + (\alpha_1 \beta_4 + \alpha_2 \beta_3 + \alpha_3 \beta_2 + \alpha_4 \beta_1) + \cdots,\]
in which terms with the same sum of indices are grouped together, converges, as does the series
\[\alpha_1 \beta_1 + (\alpha_1 \beta_2 + \alpha_2 \beta_1) + (\alpha_1 \beta_3 + \alpha_3 \beta_1) + (\alpha_1 \beta_4 + \alpha_2 \beta_2 + \alpha_4 \beta_1) + \cdots,\]
in which terms with the same product of indices are grouped together. We can write the latter series as
\FA{184-3}\[\sum\limits_{n=1}^{\infty} \gamma_n, \tag{3}\]
\Pg{671}where
\[\gamma_n = \sum\limits_{l \mid n} \alpha_l \beta_{\frac{n}{l}}.\]

I call \FR{184-3}{(3)} the formal \Example{28}Dirichlet product of the series \FR{184-1}{(1)} and \FR{184-2}{(2)} even without the hypothesis of absolute convergence of \FR{184-1}{(1)} and \FR{184-2}{(2)}, and I look for sufficient conditions for \FR{184-3}{(3)} to converge. As we have just seen, absolute convergence of \FR{184-1}{(1)} and \FR{184-2}{(2)} is one such sufficient condition.

The first rule of multiplication, the "Cauchy" rule (constant sum of indices), comes from the fact that when we multiply the two power series
\[\sum\limits_{n=1}^{\infty} \alpha_n x^n\]
and
\[\sum\limits_{n=1}^{\infty} \beta_n x^n\]
and group the terms with the same powers, we get
\[\sum\limits_{n=2}^{\infty} \sum\limits_{l=1}^{n-1} \alpha_l \beta_{n-l} x^n.\]
Similarly, for the second rule I speak of Dirichlet multiplication because, in the case of absolute convergence,
\[\sum\limits_{n=1}^{\infty} \frac{\alpha_n}{n^s} \cdot \sum\limits_{n=1}^{\infty} \frac{\beta_n}{n^s} = \sum\limits_{n=1}^{\infty} \frac{\gamma_n}{n^s},\]
where $\gamma_n$ has the meaning given above.

\Sect{185}{§~185.\SourceMark{185}}{On Dirichlet multiplication of a convergent series and an absolutely convergent series.}{§ 185. On Dirichlet multiplication of a convergent series and an absolutely convergent series.}

We now have the following theorem.

\textbf{Theorem:} {\itshape If
\[\sum\limits_{n=1}^{\infty} \alpha_n = A\]
converges absolutely and
\[\sum\limits_{n=1}^{\infty} \beta_n = B\]
\Pg{672}converges, then
\[\sum\limits_{n=1}^{\infty} \gamma_n,\]
where we set
\[\gamma_n = \sum\limits_{l \mid n} \alpha_l \beta_{\frac{n}{l}},\]
converges and
\[\sum\limits_{n=1}^{\infty} \gamma_n = AB.\]
\par}

\textbf{Proof:} Set
\[\begin{aligned} \sum\limits_{n=1}^{u} \alpha_n &= A(u), \\ \sum\limits_{n=1}^{u} |\alpha_n| &= \mathfrak{A}(u), \\ \sum\limits_{n=1}^{u} \beta_n &= B(u).\end{aligned}\]
The hypotheses give us, among other things, a $g$ such that for every $u$ we have
\[\mathfrak{A}(u) < g\]
and
\[|B(u)| < g.\]
Let $\delta > 0$ be given. Then by hypothesis there is a $\lambda = \lambda(\delta) \geq 1$ such that for all $q \geq \lambda$ and all $r \geq 0$ we have, first,
\[\sum\limits_{n=q}^{q+r} |\alpha_n| < \frac{\delta}{6g},\]
second,
\[|B(q+r) - B(q)| < \frac{\delta}{3g},\]
and third,
\[|A(q)\,B(q) - AB| < \frac{\delta}{3}.\]

Now we have
\[\begin{aligned} \sum\limits_{n=1}^{x} \gamma_n &= \sum\limits_{lm \leq x} \alpha_l \beta_m \\ &= \sum\limits_{l=1}^{x} \alpha_l B\left(\frac{x}{l}\right)\end{aligned}\]
\Pg{673}and
\[\begin{aligned} \sum\limits_{n=1}^{x} \gamma_n - A(x)\,B(x) &= \sum\limits_{l=1}^{x} \alpha_l \left( B\left(\frac{x}{l}\right) - B(x) \right) \\ &= \sum\limits_{l=1}^{\sqrt{x}} \alpha_l \left( B\left(\frac{x}{l}\right) - B(x) \right) + \sum\limits_{l=\sqrt{x}+1}^{x} \alpha_l \left( B\left(\frac{x}{l}\right) - B(x) \right).\end{aligned}\]
Thus for $x \geq \lambda^2$, since every argument of a $B$ in the first sum is then at least $\lambda$ and every index of an $\alpha$ in the second sum is greater than $\lambda$, we have
\[\begin{aligned} \left| \sum\limits_{n=1}^{x} \gamma_n - A(x)\,B(x) \right| &\leq \frac{\delta}{3g} \sum\limits_{l=1}^{\sqrt{x}} |\alpha_l| + 2g \sum\limits_{l=\sqrt{x}+1}^{x} |\alpha_l| \\ &< \frac{\delta}{3g}\, g + 2g\, \frac{\delta}{6g} \\ &= \frac{2}{3}\,\delta, \\ \left| \sum\limits_{n=1}^{x} \gamma_n - AB \right| &\leq \left| \sum\limits_{n=1}^{x} \gamma_n - A(x)\,B(x) \right| + |A(x)\,B(x) - AB| \\ &< \frac{2}{3}\,\delta + \frac{1}{3}\,\delta \\ &= \delta, \\ \lim_{x=\infty} \sum\limits_{n=1}^{x} \gamma_n &= AB,\end{aligned}\]
which was to be proved.

\setcounter{footnote}{0}\PaperStart{61}{60. Euler's series.}
\PartTitle{Chapter Sixty.}{Euler's series.}

\Sect{186}{§~186.\SourceMark{186}}{Euler's series.}{§ 186. Euler's series.}

In Euler\footnote{\Go{\Here-b-Euler-1}{\textbf{1}}, pp. 182--183; \Go{\Here-b-Euler-2}{\textbf{2}}, p. 244.} we find the following in print:
\FA{186-1}\[1 + \frac{1}{3} - \frac{1}{5} + \frac{1}{7} + \frac{1}{9} + \frac{1}{11} - \frac{1}{13} - \frac{1}{15} - \cdots = \frac{\pi}{2}, \tag{1}\]
where, according to his explanations and his supposed proof, the left-hand side in modern notation is the series
\[\sum\limits_{n=1}^{\infty} \frac{\chi(n)\,\lambda(n)}{n},\]
\Pg{674}and $\chi(n)$ here denotes the non-principal character modulo 4:
\[\chi(n) = 0,\ 1,\ 0,\ -1 \text{ for } n \equiv 0,\ 1,\ 2,\ 3 \pmod{4}.\]
I proved the convergence of this series in \Go{\Here-s-172}{§~172}; its value --- which now takes no trouble to find --- comes out as follows: For $s > 1$ we have
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{\chi(n)\,\lambda(n)}{n^s} &= \prod\limits_{p} \left( 1 - \frac{\chi(p)}{p^s} + \frac{\chi(p^2)}{p^{2s}} - \cdots \right) \\ &= \prod\limits_{p} \frac{1}{1 + \frac{\chi(p)}{p^s}} \\ &= \prod\limits_{p} \frac{1 - \frac{\chi(p)}{p^s}}{1 - \frac{\chi(p^2)}{p^{2s}}} \\ &= \frac{1}{\sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s}} \prod\limits_{p} \frac{1}{1 - \frac{\chi(p^2)}{p^{2s}}} \\ &= \frac{1}{\sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s}} \prod\limits_{p} \frac{1}{1 - \frac{1}{p^{2s}}} \cdot \left( 1 - \frac{1}{2^{2s}} \right) \\ &= \left( 1 - \frac{1}{2^{2s}} \right) \frac{\zeta(2s)}{\sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s}} \\ &= \left( 1 - \frac{1}{2^{2s}} \right) \frac{1 + \frac{1}{2^{2s}} + \frac{1}{3^{2s}} + \frac{1}{4^{2s}} + \cdots}{1 - \frac{1}{3^s} + \frac{1}{5^s} - \frac{1}{7^s} + \cdots},\end{aligned}\]
hence
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{\chi(n)\,\lambda(n)}{n} &= \lim_{s=1} \sum\limits_{n=1}^{\infty} \frac{\chi(n)\,\lambda(n)}{n^s} \\ &= \left( 1 - \frac{1}{2^2} \right) \frac{1 + \frac{1}{2^2} + \frac{1}{3^2} + \frac{1}{4^2} + \cdots}{1 - \frac{1}{3} + \frac{1}{5} - \frac{1}{7} + \cdots} \\ &= \frac{3}{4}\, \frac{\frac{\pi^2}{6}}{\frac{\pi}{4}} \\ &= \frac{\pi}{2}.\end{aligned}\]

\Pg{675}Dirichlet multiplication of equation \FR{186-1}{(1)}, written in the form
\FA{186-2}\[1 + 0 + \frac{1}{3} + 0 - \frac{1}{5} + 0 + \frac{1}{7} + \cdots = \frac{\pi}{2}, \tag{2}\]
by
\[1 + \frac{1}{2} + 0 + \frac{1}{4} + 0 + 0 + 0 + \frac{1}{8} + \cdots = 2,\]
whose left-hand side converges absolutely, gives by the theorem of \Go{\Here-s-185}{§~185} the further equation that appears without proof in Euler\footnote{\Go{\Here-b-Euler-2}{\textbf{2}}, p. 245.}:
\FA{186-3}\[1 + \frac{1}{2} + \frac{1}{3} + \frac{1}{4} - \frac{1}{5} + \frac{1}{6} + \frac{1}{7} + \frac{1}{8} + \frac{1}{9} - \frac{1}{10} + \cdots = \pi, \tag{3}\]
in which $\frac{1}{n}$ on the left has the sign $\chi(v)\,\lambda(v)$, where $v$ is the greatest odd divisor of $n$.

Likewise, from \FR{186-2}{(2)}, by Dirichlet multiplication by the absolutely convergent series
\[1 - \frac{1}{2} + 0 + \frac{1}{4} + 0 + 0 + 0 - \frac{1}{8} + \cdots = \frac{2}{3},\]
we get the equation that Euler\footnote{\Go{\Here-b-Euler-2}{\textbf{2}}, p. 245.} derived heuristically:
\[1 - \frac{1}{2} + \frac{1}{3} + \frac{1}{4} - \frac{1}{5} - \frac{1}{6} + \frac{1}{7} - \frac{1}{8} + \frac{1}{9} + \frac{1}{10} + \cdots = \frac{\pi}{3},\]
in which $\frac{1}{n}$ on the left has the sign $\chi(v)\,\lambda(n)$, where $v$ is the greatest odd divisor of $n$.

Finally, from \FR{186-3}{(3)}, by Dirichlet multiplication by
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{a_n}{n} &= \frac{1 + \frac{1}{5}}{1 - \frac{1}{5}} \\ &= \frac{3}{2},\end{aligned}\]
where
\[\begin{aligned} a_1 &= 1, \\ a_{5^\varrho} &= 2 \qquad (\varrho \geq 1)\end{aligned}\]
and otherwise
\[a_n = 0,\]
we get the equation left unproved in Euler\footnote{\Go{\Here-b-Euler-2}{\textbf{2}}, p. 246.}:
\[1 + \frac{1}{2} + \frac{1}{3} + \frac{1}{4} + \frac{1}{5} + \frac{1}{6} + \frac{1}{7} + \frac{1}{8} + \frac{1}{9} + \cdots = \frac{3\pi}{2},\]
\Pg{676}whose left-hand side arises formally from the infinite product
\[\frac{1}{(1 - \frac{1}{2})(1 - \frac{1}{3})(1 - \frac{1}{5})(1 - \frac{1}{7})(1 - \frac{1}{11})(1 + \frac{1}{13})(1 + \frac{1}{17}) \cdots},\]
where 2, 5, and the primes $4y + 3$ have the minus sign, and the other primes the plus sign\footnote{The convergence of this product follows from the convergence, proved in \Go{\Here-s-109}{§~109}, of
\[\sum\limits_{p} \frac{\chi(p)}{p}.\]
Of course this tells us nothing at all about Euler's sum.}.

\setcounter{footnote}{0}\PaperStart{62}{61. Möbius's series.}
\PartTitle{Chapter Sixty-One.}{Möbius's series.}

\Sect{187}{§~187.\SourceMark{187}}{Möbius's series.}{§ 187. Möbius's series.}

Besides the relation
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n) \log n}{n} = -1,\]
which came up earlier\footnote{In \Go{\Here-s-150}{§~150} and § \Go{\Here-s-158}{158}.}, we find in Möbius\footnote{\Go{\Here-b-Mobius-1}{\textbf{1a}}, p. 123; \Go{\Here-b-Mobius-1}{\textbf{1b}}, p. 612.} --- with a supposed but incorrect proof --- the equation
\[1 + \frac{1}{3} - \frac{1}{5} + \frac{1}{7} + \frac{1}{11} - \frac{1}{13} - \frac{1}{15} - \frac{1}{17} + \cdots = \frac{4}{\pi},\]
whose left-hand side is
\[\sum\limits_{n=1}^{\infty} \frac{\chi(n)\,\mu(n)}{n}\]
for the non-principal character modulo 4. Convergence was proved in \Go{\Here-s-173}{§~173}; the value $\frac{4}{\pi}$ is correct, as follows from the calculation valid for $s > 1$:
\Pg{677}\[\begin{aligned} \sum\limits_{n=1}^{\infty}\frac{\chi(n)\mu(n)}{n^s} &= \prod\limits_{p}\left(1-\frac{\chi(p)}{p^s}\right) \\ &= \frac{1}{L(s)} \\ &= \frac{1}{\sum\limits_{n=1}^{\infty}\frac{\chi(n)}{n^s}} \\ &= \frac{1}{1-\frac{1}{3^s}+\frac{1}{5^s}-\frac{1}{7^s}+\cdots}.\end{aligned}\]

\setcounter{footnote}{0}\PaperStart{63}{62. Cesàro's series.}
\PartTitle{Chapter Sixty-Two.}{Cesàro's series.}

\Sect{188}{§~188.\SourceMark{188}}{Series with $\lambda(n)2^{\nu(n)}$.}{§ 188. Series with λ(n)2ν(n).}

Besides series that have already come up here, there are four more kinds. Let $\nu(n)$ again be the number of distinct prime factors of $n$. In this section we will deal with the series\footnote{\Go{\Here-b-Cesaro-5}{\textbf{5a,}} p. 319; \Go{\Here-b-Cesaro-5}{\textbf{5b,}} p. 85.}
\FA{188-1}\[\frac{\lambda(1)2^{\nu(1)}}{1}-\frac{\lambda(3)2^{\nu(3)}}{3}+\frac{\lambda(5)2^{\nu(5)}}{5}-\frac{\lambda(7)2^{\nu(7)}}{7}+\cdots, \tag{1}\]
which, with $k=4$, $\chi(n)=$ the non-principal character, arises formally from the series that converges for $s>1$:
\[\begin{aligned} \frac{\lambda(1)2^{\nu(1)}}{1^s}-\frac{\lambda(3)2^{\nu(3)}}{3^s}+\frac{\lambda(5)2^{\nu(5)}}{5^s}-\frac{\lambda(7)2^{\nu(7)}}{7^s}+\cdots &= \sum\limits_{n=1}^{\infty}\frac{\chi(n)\lambda(n)2^{\nu(n)}}{n^s} \\ &= \prod\limits_{p}\left(1-\frac{2\chi(p)}{p^s}+\frac{2\chi(p^2)}{p^{2s}}-\cdots\right) \\ &= \prod\limits_{p}\frac{1-\frac{\chi(p)}{p^s}}{1+\frac{\chi(p)}{p^s}}\end{aligned}\]
\Pg{678}\[\begin{aligned}{}&= \prod\limits_{p}\frac{\left(1-\frac{\chi(p)}{p^s}\right)^2}{1-\frac{\chi(p^2)}{p^{2s}}} \\ &= \frac{1}{(L(s))^2}\prod\limits_{p}\frac{1}{1-\frac{1}{p^{2s}}}\left(1-\frac{1}{2^{2s}}\right) \\ &= \left(1-\frac{1}{4^s}\right)\frac{\zeta(2s)}{(L(s))^2}\cdot.\end{aligned}\]
For now this shows only that, if series \FR{188-1}{(1)} converges, its value is
\[\begin{aligned} \left(1-\frac{1}{4}\right)\frac{\frac{\pi^2}{6}}{\left(\frac{\pi}{4}\right)^2} &= \frac{3}{4}\,\frac{\pi^2\cdot 16}{6\cdot\pi^2} \\ &= 2.\end{aligned}\]

I will go straight to the general case and prove for every $k$ and every character that
\FA{188-2}\[\sum\limits_{n=1}^{\infty}\frac{\chi(n)\lambda(n)2^{\nu(n)}}{n} \tag{2}\]
converges. For $s>1$ we have, as above,
\[\begin{aligned} \sum\limits_{n=1}^{\infty}\frac{\chi(n)\lambda(n)2^{\nu(n)}}{n^s} &= \prod\limits_{p}\frac{\left(1-\frac{\chi(p)}{p^s}\right)^2}{1-\frac{\chi(p^2)}{p^{2s}}} \\ &= \left(\prod\limits_{p}\left(1-\frac{\chi(p)}{p^s}\right)\right)^2\prod\limits_{p}\frac{1}{1-\frac{\chi(p^2)}{p^{2s}}}\cdot.\end{aligned}\]
Since the right-hand side of
\[\prod\limits_{p}\frac{1}{1-\frac{\chi(p^2)}{p^2}}=\sum\limits_{n=1}^{\infty}\frac{\chi(n^2)}{n^2}\]
converges absolutely, by the theorem of \Go{\Here-s-185}{§~185} I need only prove that the Dirichlet series for
\[\left(\prod\limits_{p}\left(1-\frac{\chi(p)}{p^s}\right)\right)^2=\left(\sum\limits_{n=1}^{\infty}\frac{\chi(n)\mu(n)}{n^s}\right)^2\]
\Pg{679}converges at the point $s=1$. So I need only prove that the Dirichlet "square" of the convergent series
\[\sum\limits_{n=1}^{\infty}\frac{\chi(n)\mu(n)}{n}\]
converges. Of course the theorem of \Go{\Here-s-185}{§~185} is of no use for this.

By \Go{\Here-s-173}{§~173},
\[\sum\limits_{n=1}^{x}\frac{\chi(n)\mu(n)}{n}=A+o\left(\frac{1}{\log x}\right).\]
Now if
\[\sum\limits_{n=1}^{\infty}\alpha_n\]
is any convergent series for which
\[\alpha_n=O\left(\frac{1}{n}\right)\]
and
\[\begin{aligned} A(x) &= \sum\limits_{n=1}^{x}\alpha_n \\ &= A+o\left(\frac{1}{\log x}\right)\end{aligned}\]
hold, then, setting
\[\gamma_n=\sum\limits_{l|n}\alpha_l\alpha_{\frac{n}{l}},\]
we get
\[\begin{aligned} \sum\limits_{n=1}^{x}\gamma_n &= \sum\limits_{lm\leq x}\alpha_l\alpha_m \\ &= \sum\limits_{l=1}^{\sqrt{x}}\alpha_l\sum\limits_{m=1}^{\frac{x}{l}}\alpha_m+\sum\limits_{m=1}^{\sqrt{x}}\alpha_m\sum\limits_{l=1}^{\frac{x}{m}}\alpha_l-\sum\limits_{l=1}^{\sqrt{x}}\alpha_l\cdot\sum\limits_{m=1}^{\sqrt{x}}\alpha_m \\ &= \sum\limits_{l=1}^{\sqrt{x}}\alpha_l A\left(\frac{x}{l}\right)+\sum\limits_{m=1}^{\sqrt{x}}\alpha_m A\left(\frac{x}{m}\right)-A(\sqrt{x})A(\sqrt{x}) \\ &= 2\sum\limits_{l=1}^{\sqrt{x}}\alpha_l A\left(\frac{x}{l}\right)-\left(A(\sqrt{x})\right)^2\end{aligned}\]
\Pg{680}and
\[\begin{aligned} \sum\limits_{n=1}^{x}\gamma_n-\left(A(\sqrt{x})\right)^2 &= 2\sum\limits_{l=1}^{\sqrt{x}}\alpha_l\left(A\left(\frac{x}{l}\right)-A(\sqrt{x})\right) \\ &= o\left(\frac{1}{\log x}\sum\limits_{l=1}^{\sqrt{x}}\frac{1}{l}\right) \\ &= o(1), \\ \sum\limits_{n=1}^{\infty}\gamma_n &= A^2.\end{aligned}\]

The convergence of \FR{188-2}{(2)} is therefore proved.

\Sect{189}{§~189.\SourceMark{189}}{Series with $\varphi(n)$.}{§ 189. Series with φ(n).}

From the equation valid for $s>2$,
\[\begin{aligned} \frac{\varphi(1)}{1^s}-\frac{\varphi(3)}{3^s}+\frac{\varphi(5)}{5^s}-\frac{\varphi(7)}{7^s}+\cdots &= \sum\limits_{n=1}^{\infty}\frac{\chi(n)\varphi(n)}{n^s} \\ &= \prod\limits_{p}\left(1+\frac{\chi(p)\varphi(p)}{p^s}+\frac{\chi(p^2)\varphi(p^2)}{p^{2s}}+\cdots\right) \\ &= \prod\limits_{p}\left(1+\frac{(p-1)\chi(p)}{p^s}+\frac{p(p-1)\chi(p^2)}{p^{2s}}+\cdots\right) \\ &= \prod\limits_{p}\left(1+\frac{\frac{(p-1)\chi(p)}{p^s}}{1-\frac{\chi(p)}{p^{s-1}}}\right) \\ &= \prod\limits_{p}\left(1+\frac{(p-1)\chi(p)}{p(p^{s-1}-\chi(p))}\right) \\ &= \prod\limits_{p}\frac{p^s-p\chi(p)+p\chi(p)-\chi(p)}{p(p^{s-1}-\chi(p))} \\ &= \prod\limits_{p}\frac{p^s-\chi(p)}{p(p^{s-1}-\chi(p))} \\ &= \prod\limits_{p}\frac{1-\frac{\chi(p)}{p^s}}{1-\frac{\chi(p)}{p^{s-1}}} \\ &= \frac{L(s-1)}{L(s)},\end{aligned}\]
\Pg{681}we get
\[\begin{aligned}\lim_{s=2}\left(\frac{\varphi(1)}{1^s}-\frac{\varphi(3)}{3^s}+\frac{\varphi(5)}{5^s}-\frac{\varphi(7)}{7^s}+\cdots\right)&=\frac{L(1)}{L(2)}\\&=\frac{\pi}{4L(2)}.\end{aligned}\]

That
\[\frac{\varphi(1)}{1^2}-\frac{\varphi(3)}{3^2}+\frac{\varphi(5)}{5^2}-\frac{\varphi(7)}{7^2}+\cdots=\frac{\pi}{4L(2)}\]
really holds\footnote{As Cesàro (\Go{\Here-b-Cesaro-5}{\textbf{5a,}} p. 319; \Go{\Here-b-Cesaro-5}{\textbf{5b,}} p. 85) concludes without justification.}, that is, that the series on the left converges, can be shown straight away in general, for
\[\sum\limits_{n=1}^{\infty}\frac{\chi(n)\varphi(n)}{n^2}\]
with any non-principal character modulo $k$, and even for
\[\sum\limits_{n=1}^{\infty}\frac{\chi(n)\varphi(n)}{n^s}\]
for all $s>1$ and every non-principal character modulo $k$, by the following argument. For $s>2$ we have, as calculated above, for each such character
\[\begin{aligned}\sum\limits_{n=1}^{\infty}\frac{\chi(n)\varphi(n)}{n^s}&=L(s-1)\frac{1}{L(s)}\\&=\sum\limits_{n=1}^{\infty}\frac{\chi(n)}{n^{s-1}}\sum\limits_{n=1}^{\infty}\frac{\chi(n)\mu(n)}{n^s}.\end{aligned}\]
For $s>1$ both factors on the right converge, the second absolutely, and by the theorem of \Go{\Here-s-185}{§~185} that proves everything.

\Sect{190}{§~190.\SourceMark{190}}{Series with $2^{\nu(n)}$.}{§ 190. Series with 2ν(n).}

From the equation valid for $s>1$,
\[\begin{aligned}\frac{2^{\nu(1)}}{1^s}-\frac{2^{\nu(3)}}{3^s}+\frac{2^{\nu(5)}}{5^s}-\frac{2^{\nu(7)}}{7^s}+\cdots&=\sum\limits_{n=1}^{\infty}\frac{\chi(n)2^{\nu(n)}}{n^s}\\&=\prod\limits_{p}\left(1+\frac{2\chi(p)}{p^s}+\frac{2\chi(p^2)}{p^{2s}}+\cdots\right)\end{aligned}\]
\Pg{682}\[\begin{aligned}{}&=\prod\limits_{p}\frac{1+\frac{\chi(p)}{p^s}}{1-\frac{\chi(p)}{p^s}}\\&=\prod\limits_{p}\frac{1-\frac{\chi(p^2)}{p^{2s}}}{\left(1-\frac{\chi(p)}{p^s}\right)^2}\\&=(L(s))^2\prod\limits_{p}\left(1-\frac{\chi(p^2)}{p^{2s}}\right)\\&=(L(s))^2\prod\limits_{p}\left(1-\frac{1}{p^{2s}}\right)\frac{1}{1-\frac{1}{2^{2s}}}\\&=\frac{4^s}{4^s-1}\,\frac{(L(s))^2}{\zeta(2s)},\end{aligned}\]
we get
\[\begin{aligned}\lim_{s=1}\left(\frac{2^{\nu(1)}}{1^s}-\frac{2^{\nu(3)}}{3^s}+\frac{2^{\nu(5)}}{5^s}-\frac{2^{\nu(7)}}{7^s}+\cdots\right)&=\frac{4}{4-1}\,\frac{\frac{\pi^2}{16}}{\frac{\pi^2}{6}}\\&=\frac{1}{2}.\end{aligned}\]

I prove that
\[\frac{2^{\nu(1)}}{1}-\frac{2^{\nu(3)}}{3}+\frac{2^{\nu(5)}}{5}-\frac{2^{\nu(7)}}{7}+\cdots=\frac{1}{2}\]
holds\footnote{Cf. (without a proof of convergence) Cesàro \Go{\Here-b-Cesaro-5}{\textbf{5a,}} p. 319; \Go{\Here-b-Cesaro-5}{\textbf{5b,}} p. 85.} by showing, in general for every non-principal character modulo $k$, that
\FA{190-1}\[\sum\limits_{n=1}^{\infty}\frac{\chi(n)2^{\nu(n)}}{n}\tag{1}\]
converges. Since for $s>1$ we have in this general case too
\[\sum\limits_{n=1}^{\infty}\frac{\chi(n)2^{\nu(n)}}{n^s}=(L(s))^2\prod\limits_{p}\left(1-\frac{\chi(p^2)}{p^{2s}}\right),\]
where the product represents a Dirichlet series that converges absolutely for $s>\frac{1}{2}$, we need only establish the convergence of the formal square
\[(L(1))^2=\sum\limits_{n=1}^{\infty}\frac{\chi(n)}{n}\cdot\sum\limits_{n=1}^{\infty}\frac{\chi(n)}{n}.\]
\Pg{683}This follows from the auxiliary argument at the end of \Go{\Here-s-188}{§~188}, whose hypotheses
\[\begin{gathered}\alpha_n=O\left(\frac{1}{n}\right),\\\sum\limits_{n=x+1}^{\infty}\alpha_n=o\left(\frac{1}{\log x}\right)\end{gathered}\]
are more than satisfied here, since
\[\begin{gathered}\alpha_n=\frac{\chi(n)}{n},\\\sum\limits_{n=x+1}^{\infty}\alpha_n=O\left(\frac{1}{x}\right).\end{gathered}\]

By the way, a general theorem that we will prove later in \Go{\Here-s-214}{§~214} gives the convergence of
\[(L(s))^2,\]
and so of
\[\sum\limits_{n=1}^{\infty}\frac{\chi(n)2^{\nu(n)}}{n^s},\]
for all $s>\frac{1}{2}$.

The convergence of \FR{190-1}{(1)} proved here gives in particular, for
\[\begin{gathered}k=5,\\\chi(n)=0,\ 1,\ i,\ -i,\ -1\text{ for }n\equiv 0,\ 1,\ 2,\ 3,\ 4\pmod{5},\end{gathered}\]
the convergence of
\[\frac{2^{\nu(1)}}{1}+i\,\frac{2^{\nu(2)}}{2}-i\,\frac{2^{\nu(3)}}{3}-\frac{2^{\nu(4)}}{4}+\frac{2^{\nu(6)}}{6}+\cdots,\]
and hence of both series\footnote{Cf. (heuristically) Cesàro \Go{\Here-b-Cesaro-5}{\textbf{5a,}} p. 321; \Go{\Here-b-Cesaro-5}{\textbf{5b,}} p. 87.}
\[\begin{gathered}\frac{2^{\nu(1)}}{1}-\frac{2^{\nu(4)}}{4}+\frac{2^{\nu(6)}}{6}-\frac{2^{\nu(9)}}{9}+\cdots,\\\frac{2^{\nu(2)}}{2}-\frac{2^{\nu(3)}}{3}+\frac{2^{\nu(7)}}{7}-\frac{2^{\nu(8)}}{8}+\cdots.\end{gathered}\]

\Sect{191}{\Pg{684}§~191.\SourceMark{191}}{Series with $\lambda(n)f(n)$.}{§ 191. Series with λ(n)f(n).}

Let $f(n)$ be the number of decompositions of $n$ into two positive squares. As is well known\footnote{In this particular application of general theorems I use this familiar fact from number theory, which belongs to the theory of quadratic forms but can also be proved by direct methods.}, $f(n)$ for non-square $n$ is the excess of the number of divisors $4y+1$ of $n$ over the number of divisors $4y+3$ of $n$; for square $n$ it is less by 1. Hence for $s>1$ we have
\FA{191-1}\[\begin{aligned}\sum\limits_{n=1}^{\infty}\frac{\lambda(n)f(n)}{n^s}&=\left(\frac{\lambda(1)}{1^s}+\frac{\lambda(2)}{2^s}+\frac{\lambda(3)}{3^s}+\cdots\right)\left(\frac{\lambda(1)}{1^s}-\frac{\lambda(3)}{3^s}+\frac{\lambda(5)}{5^s}-\cdots\right)-\sum\limits_{n=1}^{\infty}\frac{\lambda(n^2)}{n^{2s}}\\&=\sum\limits_{n=1}^{\infty}\frac{\lambda(n)}{n^s}\sum\limits_{n=1}^{\infty}\frac{\chi(n)\lambda(n)}{n^s}-\zeta(2s),\end{aligned}\tag{1}\]
and so
\[\begin{aligned}\lim_{s=1}\sum\limits_{n=1}^{\infty}\frac{\lambda(n)f(n)}{n^s}&=\sum\limits_{n=1}^{\infty}\frac{\lambda(n)}{n}\cdot\sum\limits_{n=1}^{\infty}\frac{\chi(n)\lambda(n)}{n}-\zeta(2)\\&=0\cdot\sum\limits_{n=1}^{\infty}\frac{\chi(n)\lambda(n)}{n}-\frac{\pi^2}{6}\\&=-\frac{\pi^2}{6}.\end{aligned}\]

To prove the convergence\footnote{The proof is missing in Cesàro (\Go{\Here-b-Cesaro-5}{\textbf{5a,}} p. 317; \Go{\Here-b-Cesaro-5}{\textbf{5b,}} p. 83).} of
\[\sum\limits_{n=1}^{\infty}\frac{\lambda(n)f(n)}{n},\]
we have to prove that the Dirichlet product of the two conditionally convergent series
\[\sum\limits_{n=1}^{\infty}\frac{\lambda(n)}{n}\cdot\sum\limits_{n=1}^{\infty}\frac{\chi(n)\lambda(n)}{n}\]
converges. I will give this proof for every $k$ and every character, as follows.

The argument at the end of \Go{\Here-s-188}{§~188} gives, more generally, the following theorem for the product of two different convergent series.

\Pg{685}\textbf{Theorem:} {\itshape Let
\[\begin{aligned} \alpha_n &= O\left(\frac{1}{n}\right), \\ A(x) &= \sum\limits_{n=1}^{x} \alpha_n \\ &= A + o\left(\frac{1}{\log x}\right), \\ \beta_n &= O\left(\frac{1}{n}\right), \\ B(x) &= \sum\limits_{n=1}^{x} \beta_n \\ &= B + o\left(\frac{1}{\log x}\right).\end{aligned}\]
Then, with
\[\gamma_n = \sum\limits_{l | n} \alpha_l \beta_{\frac{n}{l}},\]
we have
\[\sum\limits_{n=1}^{\infty} \gamma_n = AB.\]
\par}

\textbf{Proof:}
\[\begin{aligned} C(x) &= \sum\limits_{n=1}^{x} \gamma_n \\ &= \sum\limits_{lm \leq x} \alpha_l \beta_m \\ &= \sum\limits_{l=1}^{\sqrt{x}} \alpha_l B\left(\frac{x}{l}\right) + \sum\limits_{m=1}^{\sqrt{x}} \beta_m A\left(\frac{x}{m}\right) - A(\sqrt{x}) B(\sqrt{x}), \\ C(x) - A(\sqrt{x}) B(\sqrt{x}) &= \sum\limits_{l=1}^{\sqrt{x}} \alpha_l \left(B\left(\frac{x}{l}\right) - B(\sqrt{x})\right) + \sum\limits_{m=1}^{\sqrt{x}} \beta_m \left(A\left(\frac{x}{m}\right) - A(\sqrt{x})\right) \\ &= o\left(\frac{1}{\log x} \sum\limits_{l=1}^{\sqrt{x}} \frac{1}{l}\right) + o\left(\frac{1}{\log x} \sum\limits_{m=1}^{\sqrt{x}} \frac{1}{m}\right) \\ &= o(1), \\ \lim_{x=\infty} C(x) &= \lim_{x=\infty} A(\sqrt{x}) B(\sqrt{x}) \\ &= AB.\end{aligned}\]

\Pg{686}This theorem gives the proof we want, since by \Go{\Here-s-172}{§~172} the relations
\[\begin{aligned} \frac{\lambda(n)}{n} &= O\left(\frac{1}{n}\right), \\ \sum\limits_{n=x+1}^{\infty} \frac{\lambda(n)}{n} &= o\left(\frac{1}{\log x}\right), \\ \frac{\chi(n) \lambda(n)}{n} &= O\left(\frac{1}{n}\right), \\ \sum\limits_{n=x+1}^{\infty} \frac{\chi(n) \lambda(n)}{n} &= o\left(\frac{1}{\log x}\right)\end{aligned}\]
hold.

Differentiating \FR{191-1}{(1)} for $s > 1$ gives
\[\begin{aligned} -\sum\limits_{n=1}^{\infty} \frac{\lambda(n) f(n) \log n}{n^s} = &-\sum\limits_{n=1}^{\infty} \frac{\lambda(n) \log n}{n^s} \sum\limits_{n=1}^{\infty} \frac{\chi(n) \lambda(n)}{n^s} \\ &- \sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n^s} \sum\limits_{n=1}^{\infty} \frac{\chi(n) \lambda(n) \log n}{n^s} - 2\zeta'(2s),\end{aligned}\]
so
\[\begin{aligned} \lim_{s=1} \sum\limits_{n=1}^{\infty} \frac{\lambda(n) f(n) \log n}{n^s} &= \sum\limits_{n=1}^{\infty} \frac{\lambda(n) \log n}{n} \sum\limits_{n=1}^{\infty} \frac{\chi(n) \lambda(n)}{n} \\ &\quad + \sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n} \sum\limits_{n=1}^{\infty} \frac{\chi(n) \lambda(n) \log n}{n} + 2\zeta'(2) \\ &= -\frac{\pi^2}{6} \frac{\pi}{2} + 2\zeta'(2) \\ &= -\frac{\pi^3}{12} + 2\zeta'(2).\end{aligned}\]
The following proof of convergence\footnote{Which Cesàro (\Go{\Here-b-Cesaro-5}{\textbf{5a}}, p. 317; \Go{\Here-b-Cesaro-5}{\textbf{5b}}, p. 83) was unable to give.} of
\[\sum\limits_{n=1}^{\infty} \frac{\lambda(n) f(n) \log n}{n}\]
requires us twice to justify Dirichlet multiplication of conditionally convergent series; each time it is allowed by the theorem we get from the one proved above by changing the hypotheses as follows:
\[\begin{aligned} \alpha_n &= O\left(\frac{\log n}{n}\right), \\ A(x) &= A + o\left(\frac{1}{\log^2 x}\right)\end{aligned}\]
\Pg{687}\[\begin{aligned} \beta_n &= O\left(\frac{\log n}{n}\right), \\ B(x) &= B + o\left(\frac{1}{\log^2 x}\right).\end{aligned}\]
The new lemma is correct, since the proof above works with the modification
\[o\left(\frac{1}{\log^2 x} \sum\limits_{l=1}^{\sqrt{x}} \frac{\log l}{l}\right) = o(1),\]
and the hypotheses of the new lemma hold for the series at hand because of the relations established in \Go{\Here-s-172}{§~172}:
\[\begin{aligned} \sum\limits_{n=x+1}^{\infty} \frac{\lambda(n) \log n}{n} &= o\left(\frac{1}{\log^2 x}\right), \\ \sum\limits_{n=x+1}^{\infty} \frac{\chi(n) \lambda(n)}{n} &= o\left(\frac{1}{\log^2 x}\right), \\ \sum\limits_{n=x+1}^{\infty} \frac{\lambda(n)}{n} &= o\left(\frac{1}{\log^2 x}\right), \\ \sum\limits_{n=x+1}^{\infty} \frac{\chi(n) \lambda(n) \log n}{n} &= o\left(\frac{1}{\log^2 x}\right).\end{aligned}\]

\setcounter{footnote}{0}\PaperStart{64}{63. Mr. Kluyver's series.}
\PartTitle{Chapter Sixty-Three.}{Mr. Kluyver's series.}

\Sect{192}{§~192.\SourceMark{192}}{Reduction to characters.}{§ 192. Reduction to characters.}

We are now to prove the convergence of the series
\[\sum\limits_{n=1}^{\infty} \frac{\mu(n) \nu(n)}{n},\]
and more generally of
\FA{192-1}\[\sum\limits_{n \equiv l \pmod{k}} \frac{\mu(n) \nu(n)}{n} = \sum\limits_{y=0}^{\infty} \frac{\mu(ky+l) \nu(ky+l)}{ky+l} \tag{1}\]
for $1 \leq l \leq k$.

\Pg{688}For this we need only prove the convergence of
\FA{192-2}\[\sum\limits_{n=1}^{\infty} \frac{\chi(n) \mu(n) \nu(n)}{n} \tag{2}\]
for every $k$ and every character. For in the case
\[(k, l) = 1,\]
the convergence of \FR{192-1}{(1)} follows from this at once by multiplying by $\frac{1}{\chi(l)}$ and summing over all characters. In the case
\[(k, l) = d > 1,\]
for $s > 1$, if $\mathfrak{k}$, $\mathfrak{l}$, $\varrho$, $l_1, \cdots, l_\varrho$ have the meanings given in \Go{\Here-s-174}{§~174}, we have
\[\sum\limits_{y=0}^{\infty} \frac{\mu(ky+l) \nu(ky+l)}{(ky+l)^s} = \sideset{}{'}\sum\limits_{y=0}^{\infty} \frac{\mu(d) \mu(\mathfrak{k}y+\mathfrak{l}) (\nu(d) + \nu(\mathfrak{k}y+\mathfrak{l}))}{d^s (\mathfrak{k}y+\mathfrak{l})^s},\]
where $\sideset{}{'}\sum$ indicates that
\[(\mathfrak{k}y + \mathfrak{l}, d) = 1,\]
so that
\[\sum\limits_{n \equiv l} \frac{\mu(n) \nu(n)}{n^s} = \frac{\mu(d) \nu(d)}{d^s} \sum\limits_{\alpha=1}^{\varrho} \sum\limits_{n \equiv l_\alpha} \frac{\mu(n)}{n^s} + \frac{\mu(d)}{d^s} \sum\limits_{\alpha=1}^{\varrho} \sum\limits_{n \equiv l_\alpha} \frac{\mu(n) \nu(n)}{n^s},\]
where for $s = 1$ each of the finitely many components on the right converges, and so does series \FR{192-1}{(1)}.

So we are to prove the convergence of \FR{192-2}{(2)} in general. The proof will rest on the identity valid for $s > 1$:
\FA{192-3}\[-\sum\limits_{n=1}^{\infty} \frac{\chi(n) \mu(n) \nu(n)}{n^s} = \sum\limits_{n=1}^{\infty} \frac{\chi(n) \gamma(n)}{n^s} \sum\limits_{n=1}^{\infty} \frac{\chi(n) \mu(n)}{n^s}, \tag{3}\]
where
\[\begin{aligned} \gamma(1) &= 0, \\ \gamma(n) &= 1 \qquad \text{for primes and prime powers,}\end{aligned}\]
and otherwise
\[\gamma(n) = 0.\]
The correctness of \FR{192-3}{(3)} follows from
\[\sum\limits_{l | n} \chi(l) \gamma(l) \chi\left(\frac{n}{l}\right) \mu\left(\frac{n}{l}\right) = \chi(n) \sum\limits_{l | n} \gamma(l) \mu\left(\frac{n}{l}\right);\]
for here, for square-free $n = p_1 \cdots p_\nu$, we have
\[\begin{aligned} \sum\limits_{l | n} \gamma(l) \mu\left(\frac{n}{l}\right) &= \nu(-1)^{\nu-1} \\ &= -\mu(n) \nu(n).\end{aligned}\]
\Pg{689}For non-square-free $n = p_1^{\alpha_1} \cdots p_\nu^{\alpha_\nu}$, on the other hand, with, say, $\alpha_1 \geq 2$, a term in
\[\sum\limits_{l | n} \gamma(l) \mu\left(\frac{n}{l}\right)\]
can be nonzero only when $l$ is a power of $p_1$, and there are at most the two terms
\[\gamma(p_1^{\alpha_1}) \mu\left(\frac{n}{p_1^{\alpha_1}}\right) = \mu\left(\frac{n}{p_1^{\alpha_1}}\right)\]
and
\[\gamma(p_1^{\alpha_1 - 1}) \mu\left(\frac{n}{p_1^{\alpha_1 - 1}}\right) = - \mu\left(\frac{n}{p_1^{\alpha_1}}\right);\]
their sum is zero in any case, so here too
\[\sum\limits_{l | n} \gamma(l) \mu\left(\frac{n}{l}\right) = - \mu(n) \nu(n).\]

\Sect{193}{§~193.\SourceMark{193}}{Treatment of the principal character.}{§ 193. Treatment of the principal character.}

For the principal character, by \Go{\Here-s-192}{§~192}, \FR{192-3}{(3)}, what we must prove is the convergence of the Dirichlet product of the divergent series
\[\sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\gamma(n)}{n}\]
and the convergent series
\[\sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n},\]
where $n$ runs through the numbers relatively prime to $k$. Once the convergence of
\[\sum\limits_{n=1}^{\infty} \frac{\chi(n) \mu(n) \nu(n)}{n} = \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\mu(n) \nu(n)}{n}\]
has been proved, we should in any case expect its value to be $0$, since
\Pg{690}\[\begin{aligned} \lim_{s=1} \frac{1}{\log \frac{1}{s-1}} \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\gamma(n)}{n^s} &= \lim_{s=1} \frac{1}{\log \frac{1}{s-1}} \sideset{}{'}\sum\limits_{p, m} \frac{1}{p^{ms}} \\ &= 1, \\ \lim_{s=1} \frac{1}{s-1} \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} &= \lim_{s=1} \frac{1}{(s-1) \zeta(s)} \frac{1}{\prod\limits_{p | k} \left(1 - \frac{1}{p^s}\right)} \\ &= 1 \cdot \frac{1}{\frac{h}{k}} \\ &= \frac{k}{h},\end{aligned}\]
so that
\[\lim_{s=1} \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\gamma(n)}{n^s} \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} = 0.\]

Now by \Go{\Here-s-28}{§~28} we have
\[\begin{aligned} \sum\limits_{n=1}^{x} \frac{\gamma(n)}{n} &= \sum\limits_{p^m \leq x} \frac{1}{p^m} \\ &= \sum\limits_{p \leq x} \frac{1}{p} + a + o(1) \\ &= \log \log x + b + o(1),\end{aligned}\]
and on the other hand
\[\begin{aligned} \sideset{}{'}\sum\limits_{n=1}^{x} \frac{\mu(n)}{n} &= \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n} + o\left(\frac{1}{\log x}\right) \\ &= \lim_{s=1} \sideset{}{'}\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} + o\left(\frac{1}{\log x}\right) \\ &= o\left(\frac{1}{\log x}\right).\end{aligned}\]
Thus if we set
\[\begin{aligned} \alpha_n &= \frac{\chi(n) \gamma(n)}{n}, \\ \beta_n &= \frac{\chi(n) \mu(n)}{n}, \\ c_n &= \frac{\chi(n) \mu(n) \nu(n)}{n},\end{aligned}\]
\Pg{691}we have
\[\begin{aligned} - \sum\limits_{n=1}^{x} c_n &= - \sideset{}{'}\sum\limits_{n=1}^{x} \frac{\mu(n) \nu(n)}{n} \\ &= \sum\limits_{n=1}^{x} \alpha_n \sum\limits_{m=1}^{\frac{x}{n}} \beta_m \\ &= \sum\limits_{n=1}^{\frac{x}{\log x}} \alpha_n \sum\limits_{m=1}^{\frac{x}{n}} \beta_m + \sum\limits_{n=\frac{x}{\log x}+1}^{x} \alpha_n \sum\limits_{m=1}^{\frac{x}{n}} \beta_m \\ &= o \sum\limits_{n=1}^{\frac{x}{\log x}} \frac{\gamma(n)}{n} \frac{1}{\log \frac{x}{n}} + O \sum\limits_{n=\frac{x}{\log x}+1}^{x} \frac{\gamma(n)}{n} \\ &= o\left(\frac{1}{\log \log x} \sum\limits_{n=1}^{\frac{x}{\log x}} \frac{\gamma(n)}{n}\right) + O \sum\limits_{n=\frac{x}{\log x}+1}^{x} \frac{\gamma(n)}{n} \\ &= o\left(\frac{1}{\log \log x} \log \log \left(\frac{x}{\log x}\right)\right) + O\left(\log \log x + b - \log \log \left(\frac{x}{\log x}\right) - b\right) + o(1) \\ &= o(1) + O\left(\log \frac{\log x}{\log x - \log \log x}\right) + o(1) \\ &= o(1),\end{aligned}\]
hence
\[\sum\limits_{n=1}^{\infty} c_n = 0.\]

\Sect{194}{§~194.\SourceMark{194}}{Treatment of the non-principal characters.}{§ 194. Treatment of the non-principal characters.}

For a non-principal character we must prove the convergence of the Dirichlet product of the two series that converge (by \Go{\Here-s-109}{§~109} and § \Go{\Here-s-173}{173}),
\[\sum\limits_{n=1}^{\infty} \frac{\chi(n) \gamma(n)}{n} = \sum\limits_{p} \frac{\chi(p)}{p} + \sum\limits_{\substack{p, m \\ m \geq 2}} \frac{\chi(p^m)}{p^m}\]
and
\[\sum\limits_{n=1}^{\infty} \frac{\chi(n) \mu(n)}{n}.\]
\Pg{692}This follows from the theorem of \Go{\Here-s-191}{§~191}, whose hypotheses are satisfied because, by \Go{\Here-s-121}{§~121} and § \Go{\Here-s-173}{173}, the relations
\[\sum\limits_{n=x+1}^{\infty} \frac{\chi(n) \gamma(n)}{n} = o\left(\frac{1}{\log x}\right)\]
and
\[\sum\limits_{n=x+1}^{\infty} \frac{\chi(n) \mu(n)}{n} = o\left(\frac{1}{\log x}\right)\]
hold.

\Sect{195}{§~195.\SourceMark{195}}{Consequences.}{§ 195. Consequences.}

For nonintegral $y$ set
\[P(y) = y - [y] - \frac{1}{2},\]
and for integral $y$ set
\[P(y) = 0;\]
this is a function of period $1$. Now that we have proved the convergence of
\[\sum\limits_{n \equiv l} \frac{\mu(n) \nu(n)}{n}\]
in general, it follows that for every value commensurable with $\pi$,
\[\psi = \frac{2a}{k} \pi,\]
where $k$ may be taken positive and relatively prime to $a$, the series
\FA{195-1}\[\sum\limits_{n=1}^{\infty} \frac{\mu(n) \nu(n)}{n} P\left(\frac{n\psi}{2\pi}\right) \tag{1}\]
converges, since
\[P\left(\frac{n\psi}{2\pi}\right),\]
as a function of $n$, has period $k$.

Furthermore,
\[\left| \sin \frac{n\psi}{2} \right|\]
has period $k$, so that if $k$ is not square-free, the series
\FA{195-2}\[\sum\limits_{n=1}^{\infty} \frac{\mu(n) \nu(n)}{n} \log \left| \sin \frac{n\psi}{2} \right| \tag{2}\]
\Pg{693}also converges; this series is understood to have its terms for non-square-free $n$ taken as zero. In the remaining terms the logarithm certainly makes sense; for
\[\sin \frac{n\psi}{2} = 0\]
requires
\[\begin{gathered} \sin \frac{na}{k} \pi = 0, \\ k \mid n,\end{gathered}\]
so in that case we always have
\[\mu(n) = 0.\]

The aim of this section is now to prove that the values of series \FR{195-1}{(1)} and \FR{195-2}{(2)} agree with those of two other series, namely, to establish the equations
\FA{195-3}\[\pi \sum\limits_{n=1}^{\infty} \frac{\mu(n)\nu(n)}{n} P\left(\frac{n\psi}{2\pi}\right) = \sum\limits_{n=1}^{\infty} \frac{\gamma(n)}{n} \sin n\psi \tag{3}\]
and
\FA{195-4}\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)\nu(n)}{n} \log \left| \sin \frac{n\psi}{2} \right| = \sum\limits_{n=1}^{\infty} \frac{\gamma(n)}{n} \cos n\psi, \tag{4}\]
where
\[\psi = \frac{2a}{k} \pi, \quad k > 0, \quad (a, k) = 1\]
and, in \FR{195-4}{(4)}, $k$ must also have a square divisor $> 1$.

I begin by proving the convergence of the series on the right in \FR{195-3}{(3)} and \FR{195-4}{(4)}. Set
\[\begin{aligned} e^{\frac{2\pi a i}{k}} &= e^{\psi i} \\ &= \varepsilon.\end{aligned}\]
Then the relation from \Go{\Here-s-110}{§~110} valid for $(k, l) = 1$,
\[\sum\limits_{p \equiv l} \frac{1}{p} = \frac{1}{h} \log \log x + A + o(1),\]
gives, if $l_1, \cdots, l_h$ form a residue system of numbers relatively prime to the modulus $k$,
\[\begin{aligned} \sum\limits_{p \leq x} \frac{\varepsilon^p}{p} &= \varepsilon^{l_1} \sum\limits_{\substack{p \equiv l_1 \\ p \leq x}} \frac{1}{p} + \cdots + \varepsilon^{l_h} \sum\limits_{\substack{p \equiv l_h \\ p \leq x}} \frac{1}{p} + \sum\limits_{\substack{p \mid k \\ p \leq x}} \frac{\varepsilon^p}{p} \\ &= \left(\varepsilon^{l_1} + \cdots + \varepsilon^{l_h}\right) \frac{1}{h} \log \log x + B + o(1).\end{aligned}\]
\Pg{694}Thus, since the sum of the primitive $k$th roots of unity is
\[\varepsilon^{l_1} + \cdots + \varepsilon^{l_h} = \mu(k),\]
we have
\[\begin{aligned} \sum\limits_{p \leq x} \frac{\varepsilon^p}{p} &= \sum\limits_{p \leq x} \frac{e^{\frac{2\pi p a i}{k}}}{p} \\ &= \sum\limits_{p \leq x} \frac{e^{p\psi i}}{p} \\ &= \sum\limits_{p \leq x} \frac{\cos p\psi}{p} + i \sum\limits_{p \leq x} \frac{\sin p\psi}{p} \\ &= \frac{\mu(k)}{h} \log \log x + B + o(1), \\ \sum\limits_{p \leq x} \frac{\cos p\psi}{p} &= \frac{\mu(k)}{h} \log \log x + B_1 + o(1), \\ \sum\limits_{p \leq x} \frac{\sin p\psi}{p} &= B_2 + o(1).\end{aligned}\]
Therefore
\[\sum\limits_{p} \frac{\sin p\psi}{p}\]
always converges, and so does
\[\sum\limits_{n=1}^{\infty} \frac{\gamma(n)}{n} \sin n\psi;\]
and for all non-square-free $k$,
\[\sum\limits_{p} \frac{\cos p\psi}{p}\]
converges, and so does
\[\sum\limits_{n=1}^{\infty} \frac{\gamma(n)}{n} \cos n\psi.\]

Both sides of \FR{195-3}{(3)} and \FR{195-4}{(4)} therefore converge.

To establish these relations, I now let $l$ be any integer and start from the equation valid for $s > 1$:
\FA{195-5}\[\sum\limits_{m \equiv l \pmod{k}} \frac{\mu(m)\nu(m)}{m^s} \sum\limits_{n=1}^{\infty} \frac{\varepsilon^{ln}}{n^s} = \sum\limits_{n=1}^{\infty} \frac{c_n}{n^s}, \tag{5}\]
\Pg{695}where
\[c_n = \sum\limits_{\substack{m \equiv l \\ m \mid n}} \mu(m)\nu(m) \varepsilon^{l \frac{n}{m}}.\]
Here for every $m \equiv l$ we have
\[\varepsilon^{l \frac{n}{m}} = \varepsilon^n;\]
for if we set
\[m = Mk + l,\]
then
\[\begin{aligned} \varepsilon^{l \frac{n}{m}} &= \varepsilon^{(m - Mk) \frac{n}{m}} \\ &= \varepsilon^{n - Mk \frac{n}{m}} \\ &= \varepsilon^n.\end{aligned}\]
So
\[c_n = \varepsilon^n \sum\limits_{\substack{m \equiv l \\ m \mid n}} \mu(m)\nu(m).\]

Summing equation \FR{195-5}{(5)} over $l = 1, 2, \cdots, k$ gives, for $s > 1$,
\[\begin{aligned} \sum\limits_{l=1}^{k} \sum\limits_{m \equiv l} \frac{\mu(m)\nu(m)}{m^s} \sum\limits_{n=1}^{\infty} \frac{\varepsilon^{ln}}{n^s} &= \sum\limits_{l=1}^{k} \sum\limits_{n=1}^{\infty} \frac{\varepsilon^n \sum\limits_{\substack{m \equiv l \\ m \mid n}} \mu(m)\nu(m)}{n^s} \\ &= \sum\limits_{n=1}^{\infty} \frac{\varepsilon^n}{n^s} \sum\limits_{m \mid n} \mu(m)\nu(m).\end{aligned}\]

Now for $s > 1$ we have
\[-\sum\limits_{n=1}^{\infty} \frac{\mu(n)\nu(n)}{n^s} = \sum\limits_{n=1}^{\infty} \frac{\gamma(n)}{n^s} \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s},\]
so
\[\begin{aligned} -\sum\limits_{n=1}^{\infty} \frac{\gamma(n)}{n^s} &= \sum\limits_{n=1}^{\infty} \frac{\mu(n)\nu(n)}{n^s} \sum\limits_{n=1}^{\infty} \frac{1}{n^s}, \\ -\gamma(n) &= \sum\limits_{m \mid n} \mu(m)\nu(m),\end{aligned}\]
hence
\FA{195-6}\[-\sum\limits_{l=1}^{k} \sum\limits_{m \equiv l} \frac{\mu(m)\nu(m)}{m^s} \sum\limits_{n=1}^{\infty} \frac{\varepsilon^{ln}}{n^s} = \sum\limits_{n=1}^{\infty} \frac{\gamma(n)\varepsilon^n}{n^s}. \tag{6}\]

1. Let $k$ have a square divisor. At $s = 1$ the right-hand side of \FR{195-6}{(6)} converges, as established above; on the left, in each of the finitely many terms $l = 1, \cdots, k$, the first factor
\[\sum\limits_{m \equiv l} \frac{\mu(m)\nu(m)}{m}\]
\Pg{696}converges, as was likewise proved above. We need consider only those $l$ for which $(k, l)$ is square-free, since otherwise the first factor vanishes; thus $\frac{la}{k}$ is certainly not an integer, and the second factor converges:
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{\varepsilon^{ln}}{n} &= \sum\limits_{n=1}^{\infty} \frac{e^{nl\psi i}}{n} \\ &= -\log(1 - e^{l\psi i}),\end{aligned}\]
where we mean the branch of the logarithm whose imaginary part lies between $-\pi$ and $\pi$ (and then eo ipso even between $-\frac{\pi}{2}$ and $\left.\frac{\pi}{2}\right)$. In this sense, for real $\alpha$ not a multiple of $2\pi$,
\[-\log(1 - e^{\alpha i}) = -\log\left(2 \left| \sin \frac{\alpha}{2} \right|\right) - \pi i P\left(\frac{\alpha}{2\pi}\right),\]
so here
\[\sum\limits_{n=1}^{\infty} \frac{\varepsilon^{ln}}{n} = -\log\left(2 \left| \sin \frac{l\psi}{2} \right|\right) - \pi i P\left(\frac{l\psi}{2\pi}\right).\]
Thus \FR{195-6}{(6)} gives, on passing to the limit $s = 1$,
\[\sum\limits_{n=1}^{\infty} \frac{\gamma(n)\varepsilon^n}{n} = \sum\limits_{l=1}^{k} \sum\limits_{m \equiv l} \frac{\mu(m)\nu(m)}{m} \log\left(2 \left| \sin \frac{l\psi}{2} \right|\right) + \pi i \sum\limits_{l=1}^{k} \sum\limits_{m \equiv l} \frac{\mu(m)\nu(m)}{m} P\left(\frac{l\psi}{2\pi}\right).\]
So, since with $l = 1, \cdots, k$ and $m \equiv l$ the index $m$ simply runs through all the positive integers and we may add $k$ convergent series term by term, we get, using
\[\begin{aligned} \sum\limits_{l=1}^{k} \sum\limits_{m \equiv l} \frac{\mu(m)\nu(m)}{m} \log 2 &= \log 2 \sum\limits_{m=1}^{\infty} \frac{\mu(m)\nu(m)}{m} \\ &= 0,\end{aligned}\]
\[\sum\limits_{n=1}^{\infty} \frac{\gamma(n)\varepsilon^n}{n} = \sum\limits_{n=1}^{\infty} \frac{\mu(n)\nu(n)}{n} \log \left| \sin \frac{n\psi}{2} \right| + \pi i \sum\limits_{n=1}^{\infty} \frac{\mu(n)\nu(n)}{n} P\left(\frac{n\psi}{2\pi}\right),\]
from which the asserted equations \FR{195-3}{(3)} and \FR{195-4}{(4)} follow on separating the real and imaginary parts.

2. Let $k$ be square-free. Then first take the imaginary part in \FR{195-6}{(6)}:
\[-\sum\limits_{l=1}^{k} \sum\limits_{m \equiv l} \frac{\mu(m)\nu(m)}{m^s} \sum\limits_{n=1}^{\infty} \frac{\sin ln\psi}{n^s} = \sum\limits_{n=1}^{\infty} \frac{\gamma(n) \sin n\psi}{n^s}.\]
We can now pass to the limit $s = 1$, since all the series that occur converge, and we get the asserted relation \FR{195-3}{(3)}.

\OpenPart{part-20}{\Pg{697}Part Twenty.}{A theorem on Dirichlet series with coefficients $\geq 0$ and its applications to prime number theory.}{Part Twenty. A theorem on Dirichlet series with coefficients ≥0 and its applications to prime number theory}

\setcounter{footnote}{0}\PaperStart{65}{64. Proof of the theorem.}
\PartTitle{Chapter Sixty-Four.}{Proof of the theorem.}

\Sect{196}{§~196.\SourceMark{196}}{First formulation.}{§ 196. First formulation.}

\textbf{Theorem:} {\itshape Suppose that for $n = 1, 2, \cdots$ we have
\[a_n \geq 0,\]
and that the Dirichlet series
\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
converges for\footnote{As always, this is not to say that $\sigma = \gamma$ is the exact line of convergence. On the contrary: what will be proved here is precisely that the series converges beyond it.} $\sigma > \gamma$. Suppose the function $f(s)$ defined by the series for $\sigma > \gamma$ is regular at the point $s = \gamma$; then the series converges beyond the point $s = \gamma$, that is, its abscissa of convergence is $< \gamma$.\par}

That the series converges at the point $s = \gamma$ would be very easy to show here, where all the coefficients are $\geq 0$, because the limit from the right
\[\lim\limits_{s=\gamma} \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
exists; but that is not enough.

\textbf{Proof:} In a neighborhood of $s = \gamma + 1$, specifically for $|s - (\gamma + 1)| < r$, where $r > 1$, the function $f(s)$ is regular by hypothesis, so
\[\begin{aligned} f(s) &= \sum\limits_{n=0}^{\infty} (s - \gamma - 1)^n \frac{f^{(n)}(\gamma + 1)}{n!} \\ &= \sum\limits_{n=0}^{\infty} \frac{(s - \gamma - 1)^n}{n!} \sum\limits_{\nu=1}^{\infty} \frac{(-1)^n a_\nu \log^n \nu}{\nu^{\gamma+1}} \\ &= \sum\limits_{n=0}^{\infty} \frac{(\gamma + 1 - s)^n}{n!} \sum\limits_{\nu=1}^{\infty} \frac{a_\nu \log^n \nu}{\nu^{\gamma+1}}.\end{aligned}\]
\Pg{698}Since for $\gamma + 1 \geq s > \gamma + 1 - r$ all the terms of this double series are real and nonnegative, the series we get by interchanging the order of summation also converges there:
\[\begin{aligned} \sum\limits_{\nu=1}^{\infty} \frac{a_\nu}{\nu^{\gamma+1}} \sum\limits_{n=0}^{\infty} \frac{(\gamma + 1 - s)^n \log^n \nu}{n!} &= \sum\limits_{\nu=1}^{\infty} \frac{a_\nu}{\nu^{\gamma+1}} e^{(\gamma+1-s)\log \nu} \\ &= \sum\limits_{\nu=1}^{\infty} \frac{a_\nu}{\nu^s}.\end{aligned}\]
Thus, since $r > 1$, the given Dirichlet series converges beyond the point $\gamma$, which was to be proved.

\textbf{Consequence:} If
\[a_n \geq 0\]
is assumed only from a certain $n = n_0$ on, the theorem evidently still holds, since dropping the first $n_0 - 1$ terms, that is, an entire function, brings us back to the preceding case. In short: the line of convergence of a Dirichlet series whose coefficients are $\geq 0$ from a certain point on, if it lies at a finite abscissa, meets the real axis at a singular point of the function.

\Sect{197}{§~197.\SourceMark{197}}{Second formulation.}{§ 197. Second formulation.}

\textbf{Theorem:} {\itshape Suppose that for all $n \geq n_0$ we have
\[a_n \geq 0,\]
and that the series
\FA{197-1}\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s} \tag{1}\]
converges for $s > \alpha$. Suppose
\[\beta < \alpha\]
and that the function defined by series \FR{197-1}{(1)} for $\sigma > \alpha$, when continued along the real axis, is regular for $\alpha \geq s > \beta$. Then series \FR{197-1}{(1)} converges for $\sigma > \beta$.\par}

It follows at the same time that the function is regular for $\sigma > \beta$.

\textbf{Proof:} Let $\gamma$ be the abscissa of convergence of \FR{197-1}{(1)}. By hypothesis
\[\gamma \leq \alpha;\]
the assertion is that
\[\gamma \leq \beta.\]

\Pg{699}If we had
\[\beta < \gamma \leq \alpha,\]
then $f(s)$ would be regular at $\gamma$, so by the theorem of the \Go{\Here-s-196}{preceding section} the abscissa of convergence would be $< \gamma$, a contradiction.

\setcounter{footnote}{0}\PaperStart{66}{65. The excess of the number of primes of the form 4y + 3 over the number of primes of the form 4y + 1.}
\PartTitle{Chapter Sixty-Five.}{The excess of the number of primes of the form $4y + 3$ over the number of primes of the form $4y + 1$.}

\Sect{198}{§~198.\SourceMark{198}}{A lemma on a function $F(s)$.}{§ 198. A lemma on a function F(s).}

In what follows I use $R_1(s)$, $R_2(s), \cdots$, numbered consecutively, to denote functions of $s$ that are regular for $\sigma > 1$ and, when continued along the real axis, for $1 \geq s \geq \frac{1}{2}$.

First, then, the function defined for $\sigma > 1$ by
\[\begin{aligned} \log \left(1 - \frac{1}{3^s} + \frac{1}{5^s} - \frac{1}{7^s} + \cdots\right) &= \log L(s) \\ &= \sum\limits_{p,m} \frac{\chi(p^m)}{m p^{ms}}\end{aligned}\]
($k = 4$, $\chi(n)$ the non-principal character)
\[= R_1(s),\]
since for $1 \geq s \geq \frac{1}{2}$ we have
\[1 - \frac{1}{3^s} + \frac{1}{5^s} - \frac{1}{7^s} + \cdots > 0.\]

Further, for $\sigma > 1$ we plainly have
\[\sum\limits_{p,m} \frac{\chi(p^m)}{m p^{ms}} = \sum\limits_{p} \frac{\chi(p)}{p^s} + \frac{1}{2} \sum\limits_{p} \frac{\chi(p^2)}{p^{2s}} + R_2(s),\]
so
\[\begin{aligned} \sum\limits_{p} \frac{\chi(p)}{p^s} &= -\frac{1}{2} \sum\limits_{p} \frac{\chi(p^2)}{p^{2s}} + R_3(s) \\ &= -\frac{1}{2} \sum\limits_{p} \frac{1}{p^{2s}} + R_4(s).\end{aligned}\]

On the other hand,
\[\begin{aligned} \log ((s - \tfrac{1}{2}) \zeta(2s)) &= \log \zeta(2s) + \log \left(s - \frac{1}{2}\right) \\ &= R_5(s)\end{aligned}\]
\Pg{700}and
\[\log \zeta(2s) = \sum\limits_{p} \frac{1}{p^{2s}} + R_6(s),\]
so
\[\begin{aligned} \sum\limits_{p} \frac{1}{p^{2s}} &= -\log \left(s - \frac{1}{2}\right) + R_7(s), \\ \sum\limits_{p} \frac{\chi(p)}{p^s} &= \frac{1}{2} \log \left(s - \frac{1}{2}\right) + R_8(s).\end{aligned}\]
Of course this is not to say that the series on the left converges for $s > \frac{1}{2}$. For $\sigma = 1$, as it happens, convergence is still known.

Now let $f(x)$ be the number of primes $4y + 1 \leq x$, and $g(x)$ the number of primes $4y + 3 \leq x$, and put
\[g(x) - f(x) = P(x).\]
Then for $\sigma > 1$ we have
\[\begin{aligned} \sum\limits_{p} \frac{\chi(p)}{p^s} &= -\sum\limits_{n=2}^{\infty} \frac{P(n) - P(n - 1)}{n^s} \\ &= -\sum\limits_{n=2}^{\infty} P(n) \left(\frac{1}{n^s} - \frac{1}{(n + 1)^s}\right).\end{aligned}\]
Now in \Go{\Here-s-181}{§~181}, \FR{181-1}{(1)}, we worked out that
\FA{198-1}\[\left| \frac{1}{n^s} - \frac{1}{(n + 1)^s} - \frac{s}{n^{s+1}} \right| \leq |s| \, |s + 1| \frac{1}{n^{\sigma+2}}; \tag{1}\]
since
\[\sum\limits_{n=2}^{\infty} P(n) \left(\frac{1}{n^s} - \frac{1}{(n + 1)^s} - \frac{s}{n^{s+1}}\right)\]
thus represents a regular function for $\sigma > 0$, we have for $\sigma > 1$
\[\begin{aligned} \sum\limits_{p} \frac{\chi(p)}{p^s} &= -s \sum\limits_{n=2}^{\infty} \frac{P(n)}{n^{s+1}} + R_9(s), \\ \sum\limits_{n=2}^{\infty} \frac{P(n)}{n^{s+1}} &= -\frac{1}{2s} \log \left(s - \frac{1}{2}\right) + R_{10}(s).\end{aligned}\]

Further, for $\sigma > \frac{1}{2}$ we have
\[\begin{aligned} \sum\limits_{n=2}^{\infty} \frac{\frac{\sqrt{n}}{\log n}}{n^{s+1}} &= \sum\limits_{n=2}^{\infty} \frac{1}{\log n \cdot n^{s+\frac{1}{2}}} \\ &= \sum\limits_{n=2}^{\infty} \frac{1}{\log n} \left(\frac{1}{n^{s+\frac{1}{2}}} - \frac{1}{n^{2+\frac{1}{2}}}\right) + c\end{aligned}\]
\Pg{701}\[\begin{aligned}{}&= \int\limits_{s}^{2} (\zeta(u + \tfrac{1}{2}) - 1)\, du + c \\ &= \int\limits_{s}^{2} \frac{du}{u - \frac{1}{2}} + R_{11}(s) \\ &= - \log \left( s - \frac{1}{2} \right) + R_{12}(s).\end{aligned}\]

So for $\sigma > 1$, if we define an analytic function $F(s)$ there by
\[F(s) = \sum\limits_{n=2}^{\infty} \frac{P(n) - \frac{\sqrt{n}}{\log n}}{n^{s+1}},\]
we have
\[\begin{aligned} F(s) &= \left( - \frac{1}{2s} + 1 \right) \log \left( s - \frac{1}{2} \right) + R_{10}(s) - R_{12}(s) \\ &= \frac{1}{s} \left( s - \frac{1}{2} \right) \log \left( s - \frac{1}{2} \right) + R_{13}(s).\end{aligned}\]

The function $F(s)$ is therefore regular on direct continuation for $1 \geq s > \frac{1}{2}$ and singular for $s = \frac{1}{2}$, but in such a way that its limit exists as $s$ decreases to $\frac{1}{2}$.

\Sect{199}{§~199.\SourceMark{199}}{Proof of the theorem on $P(x)$.}{§ 199. Proof of the theorem on P(x).}

We are now to prove the theorem:

\textbf{Theorem:} {\itshape Given $\delta > 0$, the inequality
\[\left| \frac{P(x)}{\frac{\sqrt{x}}{\log x}} - 1 \right| < \delta\]
holds again and again; that is, for some $x = x(\xi, \delta) > \xi$ we have
\[- \delta \frac{\sqrt{x}}{\log x} < P(x) - \frac{\sqrt{x}}{\log x} < \delta \frac{\sqrt{x}}{\log x} \cdot.\]
\par}

\textbf{Proof:} If the theorem were false, then from a certain point on
\[Q(x) = \frac{P(x)}{\frac{\sqrt{x}}{\log x}} - 1\]
would never lie in the interval
\FA{199-1}\[- \delta < Q(x) < \delta. \tag{1}\]
\Pg{702}Now $Q(x)$, as a function of the continuous variable $x > 1$, is continuous between any two consecutive integers and continuous from the right at each integer; on passing through an integer it either remains continuous\footnote{Namely, when $n$ is not a prime $> 2$.} or makes a jump
\[\lim\limits_{\varepsilon = 0} (Q(x) - Q(x - \varepsilon))\]
that is exactly
\[= \pm \frac{1}{\frac{\sqrt{x}}{\log x}}\]
and so has limit $0$ for $x = \infty$. So if from a certain point on \FR{199-1}{(1)} never holds again, then either for all sufficiently large $x$ we must have
\[Q(x) \geq \delta\]
or for all sufficiently large $x$ we must have
\[Q(x) \leq - \delta.\]
For once $x$ is large enough, $Q(x)$ simply cannot get across $(- \delta \cdots \delta)$ without entering its interior.

1. Suppose that for $x \geq n_0$ ($n_0 \geq 2$ and integral)
\FA{199-2}\[Q(x) \geq \delta. \tag{2}\]
Then the Dirichlet series
\FA{199-3}\[F(s) = \sum\limits_{n=2}^{\infty} \frac{P(n) - \frac{\sqrt{n}}{\log n}}{n^{s+1}}, \tag{3}\]
convergent for $\sigma > 1$, satisfies the hypotheses of the theorem in \Go{\Here-s-197}{§~197} with $\alpha = 1$, $\beta = \frac{1}{2}$. Hence the series \FR{199-3}{(3)} converges for $s > \frac{1}{2}$; there we would have
\FA{199-4}\[\begin{aligned} F(s) &\geq - \sum\limits_{n=2}^{n_0 - 1} \frac{\left| P(n) - \frac{\sqrt{n}}{\log n} \right|}{n^{s+1}} + \sum\limits_{n=n_0}^{\infty} \frac{\delta \frac{\sqrt{n}}{\log n}}{n^{s+1}} \\ &\geq - \sum\limits_{n=2}^{n_0 - 1} \frac{\left| P(n) - \frac{\sqrt{n}}{\log n} \right|}{n^{\frac{3}{2}}} + \delta \sum\limits_{n=n_0}^{\infty} \frac{1}{n^{s + \frac{1}{2}} \log n} \cdot.\end{aligned} \tag{4}\]
Now by the result of the \Go{\Here-s-198}{preceding section} the limit
\[\lim\limits_{s = \frac{1}{2}} F(s)\]
\Pg{703}exists. But the right-hand side of \FR{199-4}{(4)} grows beyond all bounds as $s$ decreases to $\frac{1}{2}$; for
\[\sum\limits_{n=2}^{\infty}\frac{1}{n\log n}\]
diverges. Given $\omega$, this divergence gives, for a suitable $y$,
\[\begin{gathered}\sum\limits_{n=n_0}^{y}\frac{1}{n\log n}>\omega,\\ \lim\limits_{s=\frac{1}{2}}\sum\limits_{n=n_0}^{y}\frac{1}{n^{s+\frac{1}{2}}\log n}>\omega,\\ \begin{aligned}\liminf\limits_{s=\frac{1}{2}}\sum\limits_{n=n_0}^{\infty}\frac{1}{n^{s+\frac{1}{2}}\log n}&\geq\liminf\limits_{s=\frac{1}{2}}\sum\limits_{n=n_0}^{y}\frac{1}{n^{s+\frac{1}{2}}\log n}\\ &>\omega,\end{aligned};\end{gathered}\]
that is,
\[\lim\limits_{s=\frac{1}{2}}\sum\limits_{n=2}^{\infty}\frac{1}{n^{s+\frac{1}{2}}\log n}=\infty.\]
So \FR{199-4}{(4)} contains a contradiction; hence the assumption \FR{199-2}{(2)} is inadmissible.

2. Suppose that for $x\geq n_0$ ($n_0\geq 2$ and integral)
\[Q(x)\leq-\delta.\]
Then considering
\[\begin{aligned}-F(s)&=\sum\limits_{n=2}^{\infty}\frac{-\left(P(n)-\frac{\sqrt{n}}{\log n}\right)}{n^{s+1}}\\ &=\sum\limits_{n=2}^{\infty}\frac{-Q(n)\frac{\sqrt{n}}{\log n}}{n^{s+1}}\\ &=\sum\limits_{n=2}^{\infty}\frac{-Q(n)}{n^{s+\frac{1}{2}}\log n}\end{aligned}\]
gives exactly the same contradiction.

Of course, we prove in just the same way that, for example, even
\[-\frac{\delta}{\log\log x}<Q(x)<\frac{\delta}{\log\log x}\]
\Pg{704}holds again and again. For at every $x>1$, as $\varepsilon$ decreases to 0, we have on the one hand
\[\lim\limits_{\varepsilon=0}\log\log(x+\varepsilon)\,Q(x+\varepsilon)=\log\log x\,Q(x),\]
and on the other
\[\begin{aligned}\lim\limits_{\varepsilon=0}\log\log(x-\varepsilon)\,Q(x-\varepsilon)&=\log\log x\lim\limits_{\varepsilon=0}Q(x-\varepsilon)\\ &=\log\log x\left(Q(x)+O\left(\frac{\log x}{\sqrt{x}}\right)\right)\\ &=\log\log x\,Q(x)+o(1);\end{aligned}\]
and the series
\[\sum\limits_{n=3}^{\infty}\frac{1}{n\log n\log\log n}\]
diverges, which is all that matters in the proof here.

Naturally, for suitably chosen integral $x=n$ we also have, again and again,
\[-\delta<Q(n)<\delta,\]
and for infinitely many integers $n$ we have even
\[-\frac{\delta}{\log\log n}<Q(n)<\frac{\delta}{\log\log n},\]
since after all
\[\begin{aligned}{}&\log\log x\,Q(x)-\log\log[x]\,Q([x])\\ &=(\log\log x-\log\log[x])\,Q(x)+(Q(x)-Q([x]))\log\log[x]\\ &=O\left(\frac{1}{x\log x}\right)O(\sqrt{x})+P(x)\left(\frac{1}{\frac{\sqrt{x}}{\log x}}-\frac{1}{\frac{\sqrt{[x]}}{\log[x]}}\right)\log\log[x]\\ &=O\left(\frac{1}{\sqrt{x}\log x}\right)+O\left(\frac{x}{\log x}\cdot\frac{\log x}{x\sqrt{x}}\log\log x\right)\\ &=O\left(\frac{\log\log x}{\sqrt{x}}\right)\\ &=o(1).\end{aligned}\]

\Sect{200}{§~200.\SourceMark{200}}{Remarks on arbitrary $k$.}{§ 200. Remarks on arbitrary k.}

It goes without saying that the theorem on $P(n)$ remains valid if $P(x)$\Sic{36} denotes the excess of the number of primes $6y+5\leq x$ over the number of primes $6y+1\leq x$. For here too $h=2$, and for $\frac{1}{2}\leq s\leq 1$ \Pg{705}the series
\[\begin{aligned}L(s)&=\sum\limits_{n=1}^{\infty}\frac{\chi(n)}{n^s}\\ &=1-\frac{1}{5^s}+\frac{1}{7^s}-\frac{1}{11^s}+\cdots\end{aligned}\]
is nonzero because its signs alternate, so $\log L(s)$ is regular there, and everything else is entirely unchanged.

In the general case of two arithmetic progressions modulo $k$ to be compared, we cannot say that the functions $L_{\varkappa}(s)$ do not vanish for $\frac{1}{2}\leq s\leq 1$, but only that they do not vanish for $s=1$. That is, for a given $k$ there is at any rate a $\Theta<1$ such that for $\Theta<s\leq 1$ none of the $h$ functions vanishes. Now take $\Theta$ to be precisely the largest of the real zeros of all $h$ functions taken together. Then in any case
\[\Theta<1,\]
and we have the following, stated from the outset in the slightly sharper form for integral $n$:

\textbf{Theorem:} {\itshape Let $l$ and $l'$ be two numbers incongruent modulo $k$, both relatively prime to $k$, let $f(x)$ be the number of primes $ky+l\leq x$, and let $g(x)$ be the number of primes $ky+l'\leq x$. Then, given $\delta>0$, for suitably chosen arbitrarily large integers $n$ we have:\par}

{\itshape 1. in the case $\Theta<\frac{1}{2}$, if $\lambda$ and $\lambda'$ denote the numbers of solutions modulo $k$ of
\[x^2\equiv l\pmod{k}\]
and
\[x^2\equiv l'\pmod{k}\]
respectively,
\[\left|\frac{g(n)-f(n)}{\frac{\sqrt{n}}{\log n}}+\frac{\lambda'-\lambda}{h}\right|<\delta;\]
\par}

{\itshape 2. in the case $\Theta=\frac{1}{2}$, if $L_{\varkappa}(s)$ vanishes to order $a_{\varkappa}$ at $\frac{1}{2}$,
\[\left|\frac{g(n)-f(n)}{\frac{\sqrt{n}}{\log n}}+\frac{1}{h}\left(2\sum\limits_{\varkappa=1}^{h}a_{\varkappa}\left(\frac{1}{\chi_{\varkappa}(l')}-\frac{1}{\chi_{\varkappa}(l)}\right)+\lambda'-\lambda\right)\right|<\delta;\]
\par}

{\itshape 3. in the case $\frac{1}{2}<\Theta<1$, if $L_{\varkappa}(s)$ vanishes to order $a_{\varkappa}$ at $\Theta$,
\[\left|\frac{g(n)-f(n)}{\frac{n^{\Theta}}{\log n}}+\frac{1}{\Theta h}\sum\limits_{\varkappa=1}^{h}a_{\varkappa}\left(\frac{1}{\chi_{\varkappa}(l')}-\frac{1}{\chi_{\varkappa}(l)}\right)\right|<\delta.\]
\par}

\Pg{706}\textbf{Proof:} For $\sigma>1$ we have
\[\sum\limits_{\substack{p,m\\ p^m\equiv l}}\frac{1}{mp^{ms}}=\frac{1}{h}\sum\limits_{\varkappa=1}^{h}\frac{1}{\chi_{\varkappa}(l)}\log L_{\varkappa}(s)\]
and
\[\sum\limits_{\substack{p,m\\ p^m\equiv l'}}\frac{1}{mp^{ms}}=\frac{1}{h}\sum\limits_{\varkappa=1}^{h}\frac{1}{\chi_{\varkappa}(l')}\log L_{\varkappa}(s).\]

1. In the case $\Theta<\frac{1}{2}$, then, for $\sigma>1$ we have
\[\begin{aligned}\sum\limits_{\substack{p,m\\ p^m\equiv l}}\frac{1}{mp^{ms}}&=\frac{1}{h}\log\frac{1}{s-1}+R_1(s),\\ \sum\limits_{p\equiv l}\frac{1}{p^s}+\frac{1}{2}\sum\limits_{p^2\equiv l}\frac{1}{p^{2s}}&=\frac{1}{h}\log\frac{1}{s-1}+R_2(s),\\ \sum\limits_{p\equiv l'}\frac{1}{p^s}+\frac{1}{2}\sum\limits_{p^2\equiv l'}\frac{1}{p^{2s}}&=\frac{1}{h}\log\frac{1}{s-1}+R_3(s),\\ \sum\limits_{n=2}^{\infty}\frac{f(n)-f(n-1)-g(n)+g(n-1)}{n^s}&=\sum\limits_{p\equiv l}\frac{1}{p^s}-\sum\limits_{p\equiv l'}\frac{1}{p^s}\\ &=-\frac{1}{2}\sum\limits_{p^2\equiv l}\frac{1}{p^{2s}}+\frac{1}{2}\sum\limits_{p^2\equiv l'}\frac{1}{p^{2s}}+R_4(s)\\ &=-\frac{1}{2}\sum\limits_{\nu=1}^{\lambda}\sum\limits_{p\equiv l_{\nu}}\frac{1}{p^{2s}}+\frac{1}{2}\sum\limits_{\nu=1}^{\lambda'}\sum\limits_{p\equiv l'_{\nu}}\frac{1}{p^{2s}}+R_4(s),\end{aligned}\]
where $l_1,\cdots,l_{\lambda},l'_1,\cdots,l'_{\lambda'}$ denote the residue classes in question. Now since for every residue class $\varrho$ we have
\[\begin{aligned}\sum\limits_{p\equiv\varrho}\frac{1}{p^{2s}}&=\frac{1}{h}\log\frac{1}{2s-1}+R_5(s)\\ &=-\frac{1}{h}\log\left(s-\frac{1}{2}\right)+R_6(s),\end{aligned}\]
it follows that
\[\sum\limits_{n=2}^{\infty}\frac{f(n)-f(n-1)-g(n)+g(n-1)}{n^s}=-\frac{1}{2h}(\lambda'-\lambda)\log\left(s-\frac{1}{2}\right)+R_7(s).\]
Put
\[g(n)-f(n)=P(n),\]
\Pg{707}so that the left-hand side of the preceding equation becomes
\[-\sum\limits_{n=2}^{\infty}\frac{P(n)-P(n-1)}{n^s};\]
then from the relation established in \Go{\Here-s-198}{§~198}, which of course holds for our $P(n)$ too,
\[s\sum\limits_{n=2}^{\infty}\frac{P(n)}{n^{s+1}}=\sum\limits_{n=2}^{\infty}\frac{P(n)-P(n-1)}{n^s}+R_8(s),\]
we get
\[\begin{aligned}\sum\limits_{n=2}^{\infty}\frac{P(n)}{n^{s+1}}&=\frac{1}{s}\sum\limits_{n=2}^{\infty}\frac{P(n)-P(n-1)}{n^s}+R_9(s)\\&=\frac{\lambda'-\lambda}{2h}\frac{1}{s}\log\left(s-\frac{1}{2}\right)+R_{10}(s).\end{aligned}\]
Combining this with the relation already used in \Go{\Here-s-198}{§~198},
\[\sum\limits_{n=2}^{\infty}\frac{\frac{\sqrt{n}}{\log n}}{n^{s+1}}=-\log\left(s-\frac{1}{2}\right)+R_{11}(s),\]
we find that the function $F(s)$ defined by the Dirichlet series
\[\sum\limits_{n=2}^{\infty}\frac{P(n)+\frac{\lambda'-\lambda}{h}\frac{\sqrt{n}}{\log n}}{n^{s+1}}\]
in the half-plane $\sigma>1$ satisfies
\[\begin{aligned}F(s)&=\left(\frac{\lambda'-\lambda}{2h}\frac{1}{s}-\frac{\lambda'-\lambda}{h}\right)\log\left(s-\frac{1}{2}\right)+R_{12}(s)\\&=-\frac{\lambda'-\lambda}{h}\frac{1}{s}\left(s-\frac{1}{2}\right)\log\left(s-\frac{1}{2}\right)+R_{12}(s);\end{aligned}\]
hence $F(s)$ is regular for $1\geq s>\frac{1}{2}$ and, for $s=\frac{1}{2}$, is either regular $(\lambda=\lambda')$ or singular $(\lambda\gtrless\lambda')$, but in either case the limit
\[\lim\limits_{s=\frac{1}{2}}F(s)\]
exists.

Now the change in the function
\[Q(n)=\frac{P(n)}{\frac{\sqrt{n}}{\log n}}+\frac{\lambda'-\lambda}{h}\]
\Pg{708}on passing from $n$ to $n+1$ is
\[\begin{aligned}Q(n+1)-Q(n)&=\frac{P(n+1)}{\frac{\sqrt{n+1}}{\log(n+1)}}-\frac{P(n)}{\frac{\sqrt{n}}{\log n}}\\&=\frac{P(n)+O(1)}{\frac{\sqrt{n+1}}{\log(n+1)}}-\frac{P(n)}{\frac{\sqrt{n}}{\log n}}\\&=P(n)\left(\frac{\log(n+1)}{\sqrt{n+1}}-\frac{\log n}{\sqrt{n}}\right)+O\left(\frac{\log n}{\sqrt{n}}\right)\\&=O\left(\frac{n}{\log n}\frac{\log n}{n\sqrt{n}}\right)+O\left(\frac{\log n}{\sqrt{n}}\right)\\&=O\left(\frac{\log n}{\sqrt{n}}\right)\\&=o(1).\end{aligned}\]
So if the assertion were false, that is, if from a certain point on we never had
\[-\delta<Q(n)<\delta,\]
then either for all sufficiently large $n$ we would have
\[Q(n)\geq\delta\]
or for all sufficiently large $n$ we would have
\[Q(n)\leq-\delta.\]

From here the proof concludes as in \Go{\Here-s-199}{§~199}, and the first part of the theorem is proved.

In the example treated in \Go{\Here-s-198}{§§~198}--\Go{\Here-s-199}{199} we have
\[k=4,\ h=2,\ l=1,\ l'=3,\ \lambda=2,\ \lambda'=0.\]

2. In the case $\Theta=\frac{1}{2}$, let $L_{\varkappa}(s)\,(\varkappa=1,\cdots,h)$ vanish to order $a_{\varkappa}$ at $s=\frac{1}{2}$, so that not all the $a_{\varkappa}$ are zero; incidentally, we certainly have
\[a_1=0.\]
Then
\[\sum\limits_{\substack{p,m\\p^m\equiv l}}\frac{1}{mp^{ms}}=\frac{1}{h}\log\frac{1}{s-1}+\frac{1}{h}\sum\limits_{\varkappa=1}^{h}\frac{a_{\varkappa}}{\chi_{\varkappa}(l)}\log\left(s-\frac{1}{2}\right)+R_{13}(s);\]
hence
\[\sum\limits_{\substack{p,m\\m\geq 3\\p^m\equiv l}}\frac{1}{mp^{ms}}=R_{14}(s)\]
\Pg{709}together with
\[\frac{1}{2}\sum\limits_{p^2\equiv l}\frac{1}{p^{2s}}=-\frac{\lambda}{2h}\log\left(s-\frac{1}{2}\right)+R_{15}(s)\]
gives
\[\sum\limits_{p\equiv l}\frac{1}{p^s}=\frac{1}{h}\log\frac{1}{s-1}+\frac{1}{h}\left(\sum\limits_{\varkappa=1}^{h}\frac{a_{\varkappa}}{\chi_{\varkappa}(l)}+\frac{\lambda}{2}\right)\log\left(s-\frac{1}{2}\right)+R_{16}(s),\]
and likewise
\[\sum\limits_{p\equiv l'}\frac{1}{p^s}=\frac{1}{h}\log\frac{1}{s-1}+\frac{1}{h}\left(\sum\limits_{\varkappa=1}^{h}\frac{a_{\varkappa}}{\chi_{\varkappa}(l')}+\frac{\lambda'}{2}\right)\log\left(s-\frac{1}{2}\right)+R_{17}(s),\]
so
\[\begin{aligned}\sum\limits_{n=2}^{\infty}\frac{f(n)-f(n-1)-g(n)+g(n-1)}{n^s}=&-\frac{1}{h}\left(\sum\limits_{\varkappa=1}^{h}a_{\varkappa}\left(\frac{1}{\chi_{\varkappa}(l')}-\frac{1}{\chi_{\varkappa}(l)}\right)+\frac{\lambda'-\lambda}{2}\right)\log\left(s-\frac{1}{2}\right)\\&+R_{18}(s),\end{aligned}\]
from which, since only the numerical factor of $\log\left(s-\frac{1}{2}\right)$ has changed, everything else now follows as above.

3. In the case $\frac{1}{2}<\Theta<1$, we now depart from the previous convention and let $R_{19}(s),\cdots$ denote functions that are regular for $\sigma>1$ and $\Theta\leq s\leq 1$. Then, if $L_{\varkappa}(s)$ vanishes to order $a_{\varkappa}$ at $\Theta$, we have
\[\begin{aligned}\sum\limits_{\substack{p,m\\p^m\equiv l}}\frac{1}{mp^{ms}}&=\frac{1}{h}\log\frac{1}{s-1}+\frac{1}{h}\sum\limits_{\varkappa=1}^{h}\frac{a_{\varkappa}}{\chi_{\varkappa}(l)}\log(s-\Theta)+R_{19}(s),\\\sum\limits_{p\equiv l}\frac{1}{p^s}&=\sum\limits_{\substack{p,m\\p^m\equiv l}}\frac{1}{mp^{ms}}+R_{20}(s)\\&=\frac{1}{h}\log\frac{1}{s-1}+\frac{1}{h}\sum\limits_{\varkappa=1}^{h}\frac{a_{\varkappa}}{\chi_{\varkappa}(l)}\log(s-\Theta)+R_{21}(s),\\\sum\limits_{p\equiv l'}\frac{1}{p^s}&=\frac{1}{h}\log\frac{1}{s-1}+\frac{1}{h}\sum\limits_{\varkappa=1}^{h}\frac{a_{\varkappa}}{\chi_{\varkappa}(l')}\log(s-\Theta)+R_{22}(s),\\\sum\limits_{n=2}^{\infty}\frac{f(n)-f(n-1)-g(n)+g(n-1)}{n^s}&=\frac{1}{h}\sum\limits_{\varkappa=1}^{h}a_{\varkappa}\left(\frac{1}{\chi_{\varkappa}(l)}-\frac{1}{\chi_{\varkappa}(l')}\right)\log(s-\Theta)+R_{23}(s),\\\sum\limits_{n=2}^{\infty}\frac{P(n)}{n^{s+1}}&=\frac{1}{h}\sum\limits_{\varkappa=1}^{h}a_{\varkappa}\left(\frac{1}{\chi_{\varkappa}(l')}-\frac{1}{\chi_{\varkappa}(l)}\right)\frac{1}{s}\log(s-\Theta)+R_{24}(s),\end{aligned}\]
\Pg{710}from which, since
\[\begin{aligned}\sum\limits_{n=2}^{\infty}\frac{\frac{n^{\Theta}}{\log n}}{n^{s+1}}&=\sum\limits_{n=2}^{\infty}\frac{1}{n^{s+1-\Theta}\log n}\\&=\int\limits_{s}^{2}(\zeta(u+1-\Theta)-1)du+c\\&=-\log(s-\Theta)+R_{25}(s),\end{aligned}\]
it follows that
\[\begin{aligned}F(s)&=\sum\limits_{n=2}^{\infty}\frac{P(n)+\frac{1}{\Theta h}\sum\limits_{\varkappa=1}^{h}a_{\varkappa}\left(\frac{1}{\chi_{\varkappa}(l')}-\frac{1}{\chi_{\varkappa}(l)}\right)\frac{n^{\Theta}}{\log n}}{n^{s+1}}\\&=-\frac{1}{h}\sum\limits_{\varkappa=1}^{h}a_{\varkappa}\left(\frac{1}{\chi_{\varkappa}(l')}-\frac{1}{\chi_{\varkappa}(l)}\right)\frac{1}{\Theta}\cdot\frac{1}{s}(s-\Theta)\log(s-\Theta)+R_{26}(s).\end{aligned}\]

Now the change in the function
\[Q(n)=\frac{P(n)}{\frac{n^{\Theta}}{\log n}}+\frac{1}{\Theta h}\sum\limits_{\varkappa=1}^{h}a_{\varkappa}\left(\frac{1}{\chi_{\varkappa}(l')}-\frac{1}{\chi_{\varkappa}(l)}\right)\]
on passing from $n$ to $n+1$ is
\[\begin{aligned}\frac{P(n)+O(1)}{\frac{(n+1)^{\Theta}}{\log(n+1)}}-\frac{P(n)}{\frac{n^{\Theta}}{\log n}}&=P(n)\left(\frac{\log(n+1)}{(n+1)^{\Theta}}-\frac{\log n}{n^{\Theta}}\right)+O\left(\frac{\log n}{n^{\Theta}}\right)\\&=O\left(\frac{n}{\log n}\frac{\log n}{n^{\Theta+1}}\right)+O\left(\frac{\log n}{n^{\Theta}}\right)\\&=O\left(\frac{\log n}{n^{\Theta}}\right)\\&=o(1),\end{aligned}\]
from which everything else follows as above.

If we are content with a less complicated comparison function, we can of course dispense with the long constant in the statement of the theorem and conclude, for example, on putting
\[\Theta_1=\operatorname{Max}\left(\tfrac{1}{2},\Theta\right),\]
that in all cases there are infinitely many integers $n$ for which
\[\frac{|g(n)-f(n)|}{n^{\Theta_1}}<\delta.\]
Indeed, the statement
\[\left|\frac{g(n)-f(n)}{\frac{n^{\Theta_1}}{\log n}}-B\right|<\delta,\]
which holds in all three cases of the theorem with a constant $B$, \Pg{711}further gives
\[\begin{aligned}\left|\frac{g(n)-f(n)}{n^{\Theta_1}}-\frac{B}{\log n}\right|&<\frac{\delta}{\log n},\\ \left|\frac{g(n)-f(n)}{n^{\Theta_1}}\right|&<\frac{|B|+\delta}{\log n},\end{aligned}\]
and for all sufficiently large $n$ the last bound is less than $\delta$.

\setcounter{footnote}{0}\PaperStart{67}{66. Theorems on π(x).}
\PartTitle{Chapter Sixty-Six.}{Theorems on $\pi(x)$.}

\Sect{201}{§~201.\SourceMark{201}}{Statement of the assertions.}{§ 201. Statement of the assertions.}

Let $\pi(x)$ be the number of primes $\leq x$, and let
\[\begin{aligned}\varrho(x)&=\pi(x)+\frac{1}{2}\pi(\sqrt{x})+\frac{1}{3}\pi(\sqrt[3]{x})+\cdots\\ &=\sum\limits_{p^m\leq x}\frac{1}{m}.\end{aligned}\]

The most precise result known\footnote{Cf. \Go{\Here-s-81}{§~81}.} for $\pi(x)$ and $\varrho(x)$ is
\[\begin{aligned}\pi(x)&=\int\limits_2^x\frac{du}{\log u}+O\left(xe^{-\alpha\sqrt{\log x}}\right),\\ \varrho(x)&=\int\limits_2^x\frac{du}{\log u}+O\left(xe^{-\alpha\sqrt{\log x}}\right).\end{aligned}\]

It is also known\footnote{Cf. \Go{\Here-s-94}{§~94}.}, though the result may be worthless (namely, if in fact $\Theta=1$): if $\Theta$ denotes the least upper bound of the real parts of the zeros of $\zeta(s)$, then
\[\begin{aligned}\pi(x)&=\int\limits_2^x\frac{du}{\log u}+O(x^{\Theta}\log x),\\ \varrho(x)&=\int\limits_2^x\frac{du}{\log u}+O(x^{\Theta}\log x).\end{aligned}\]

\Pg{712}Finally, it is easy to see\footnote{For $\pi(x)$ this was already proved in \Go{\Here-s-93}{§~93}.} that for $\beta<\frac{1}{2}$ we can have neither
\[\pi(x)=\int\limits_2^x\frac{du}{\log u}+O(x^{\beta})\]
nor
\[\varrho(x)=\int\limits_2^x\frac{du}{\log u}+O(x^{\beta});\]
for the former would give
\[\pi(x)-\sum\limits_{n=2}^{x}\frac{1}{\log n}=O(x^{\beta})\]
and the latter
\[\varrho(x)-\sum\limits_{n=2}^{x}\frac{1}{\log n}=O(x^{\beta}),\]
and this would mean that the functions defined by the corresponding Dirichlet series,
\FA{201-1}\[\log\zeta(s)-\sum\limits_{m=2}^{\infty}\frac{1}{m}\sum\limits_{p}\frac{1}{p^{ms}}+\int\limits_{\infty}^{s}(\zeta(u)-1)\,du\tag{1}\]
and
\[\log\zeta(s)+\int\limits_{\infty}^{s}(\zeta(u)-1)\,du,\]
were regular for $\sigma\geq\frac{1}{2}$, which is not the case at the complex roots of $\zeta(s)$, of which there are infinitely many in that half-plane (and for \FR{201-1}{(1)} not at $s=\frac{1}{2}$ either).

In quite a different direction, we now have the following four deeper

\textbf{Theorems:} {\itshape 1. Given $\delta>0$, we have again and again
\[\varrho(x)-\int\limits_2^x\frac{du}{\log u}>x^{\Theta-\delta}\]
and again and again
\[\varrho(x)-\int\limits_2^x\frac{du}{\log u}<-x^{\Theta-\delta}.\]
\par}

\Pg{713}{\itshape 2. We have again and again
\[\pi(x)-\int\limits_2^x\frac{du}{\log u}+\frac{1}{2}\int\limits_2^{\sqrt{x}}\frac{du}{\log u}>x^{\Theta-\delta}\]
and again and again
\[\pi(x)-\int\limits_2^x\frac{du}{\log u}+\frac{1}{2}\int\limits_2^{\sqrt{x}}\frac{du}{\log u}<-x^{\Theta-\delta}.\]
\par}

{\itshape 3. Let $c$ be greater than the smallest absolute value of a non-real zero of $\zeta(s)$. Then we have again and again
\[\varrho(x)-\int\limits_2^x\frac{du}{\log u}>\frac{1}{c}\,\frac{\sqrt{x}}{\log x}\]
and again and again
\[\varrho(x)-\int\limits_2^x\frac{du}{\log u}<-\frac{1}{c}\,\frac{\sqrt{x}}{\log x}.\]
\par}

{\itshape 4. We have again and again
\[\pi(x)-\int\limits_2^x\frac{du}{\log u}+\frac{1}{2}\int\limits_2^{\sqrt{x}}\frac{du}{\log u}>\frac{1}{c}\,\frac{\sqrt{x}}{\log x}\]
and again and again
\[\pi(x)-\int\limits_2^x\frac{du}{\log u}+\frac{1}{2}\int\limits_2^{\sqrt{x}}\frac{du}{\log u}<-\frac{1}{c}\,\frac{\sqrt{x}}{\log x}.\]
\par}

By way of orientation, I note at once that in the case
\[\frac{1}{2}<\Theta\leq 1\]
Theorems 3 and 4 are contained in 1 and 2, respectively, and so need a separate proof only in the case
\[\Theta=\frac{1}{2}.\]
In this case Theorems 3 and 4 plainly say more than 1 and 2.

\Sect{202}{\Pg{714}§~202.\SourceMark{202}}{Proof of the first theorem.}{§ 202. Proof of the first theorem.}

Of course, we need only prove the assertions for
\FA{202-1}\[P(x)=\varrho(x)-\sum\limits_{n=2}^{x}\frac{1}{\log n}\tag{1}\]
in place of
\[\varrho(x)-\int\limits_2^x\frac{du}{\log u}.\]
The generating Dirichlet series for \FR{202-1}{(1)}, already used in \Go{\Here-s-201}{§~201}, is
\[\sum\limits_{p,m}\frac{1}{mp^{ms}}-\sum\limits_{n=2}^{\infty}\frac{1}{n^s\log n}=\log\zeta(s)+\int\limits_{\infty}^{s}(\zeta(u)-1)\,du.\]

If $R_1(s)$, $R_2(s)$, $\cdots$ denote functions that are regular for $\sigma>1$ and, on direct continuation, for $1\geq s\geq\Theta$\footnote{In the --- by no means trivial --- case in which $\Theta=1$ in fact, this simply means: “regular for $s=1$.”}, we have\footnote{In fact, the following function is regular even for $s>-2$.}
\[\log\zeta(s)+\int\limits_{\infty}^{s}(\zeta(u)-1)\,du=R_1(s),\]
so for $\sigma>1$ we have
\[\begin{gathered}\sum\limits_{n=1}^{\infty}\frac{P(n)-P(n-1)}{n^s}=R_1(s),\\ \sum\limits_{n=1}^{\infty}P(n)\left(\frac{1}{n^s}-\frac{1}{(n+1)^s}\right)=R_1(s),\end{gathered}\]
and therefore, applying relation \FR{198-1}{(1)} in \Go{\Here-s-198}{§~198},
\[\begin{gathered}s\sum\limits_{n=1}^{\infty}\frac{P(n)}{n^{s+1}}=R_2(s),\\ \sum\limits_{n=1}^{\infty}\frac{P(n)}{n^{s+1}}=R_3(s).\end{gathered}\]

I. Suppose now that from a certain $n$ on
\[P(n)\leq n^{\Theta-\delta}.\]
\Pg{715}Since
\[\sum\limits_{n=1}^{\infty}\frac{n^{\Theta-\delta}}{n^{s+1}}=R_4(s),\footnotemark{}\postdisplaypenalty10000 \]\footnotetext{In fact, it is a Dirichlet series convergent for $\sigma>\Theta-\delta$.} for $\sigma>1$ we would have
\[\sum\limits_{n=1}^{\infty}\frac{n^{\Theta-\delta}-P(n)}{n^{s+1}}=R_5(s).\]
So, since from a certain $n$ on all the coefficients of this Dirichlet series are $\geq 0$, by the theorem in \Go{\Here-s-196}{§~196}
\[\sum\limits_{n=1}^{\infty}\frac{n^{\Theta-\delta}-P(n)}{n^{s+1}}\]
would converge past $\Theta$. Now since
\[\sum\limits_{n=1}^{\infty}\frac{n^{\Theta-\delta}}{n^{s+1}}\]
certainly does so,
\[\sum\limits_{n=1}^{\infty}\frac{P(n)}{n^{s+1}}\]
would converge past $\Theta$. Finally, since by relation \FR{198-1}{(1)} in \Go{\Here-s-198}{§~198}
\[\sum\limits_{n=1}^{\infty}P(n)\left(\frac{1}{n^s}-\frac{1}{(n+1)^s}\right)-s\sum\limits_{n=1}^{\infty}\frac{P(n)}{n^{s+1}}\]
defines a regular function for $\sigma>0$,
\[\log\zeta(s)+\int\limits_{\infty}^{s}(\zeta(u)-1)\,du\]
would be regular for $\sigma>\Theta-\varepsilon$, where $\varepsilon>0$, which contradicts the definition of $\Theta$.

II. If from a certain $n$ on
\[P(n)\geq-n^{\Theta-\delta},\]
we finish the argument in the same way, starting from
\[\sum\limits_{n=1}^{\infty}\frac{n^{\Theta-\delta}+P(n)\Sic{37}}{n^{s+1}}=R_6(s).\]

\Sect{203}{\Pg{716}§~203.\SourceMark{203}}{Proof of the second theorem.}{§ 203. Proof of the second theorem.}

It is enough to prove the relations in question for
\[P(x)=\pi(x)-\sum\limits_{n=2}^{x}\frac{1}{\log n}+\frac{1}{2}\sum\limits_{n=2}^{x}\frac{1}{\sqrt{n}\log n}\]
in place of
\[\pi(x)-\int\limits_{2}^{x}\frac{du}{\log u}+\frac{1}{2}\int\limits_{2}^{\sqrt{x}}\frac{du}{\log u};\]
for we have
\[\begin{aligned}\sum\limits_{n=2}^{x}\frac{1}{\log n}&=\int\limits_{2}^{x}\frac{du}{\log u}+O(1),\\ \sum\limits_{n=2}^{x}\frac{1}{\sqrt{n}\log n}&=\int\limits_{2}^{x}\frac{du}{\sqrt{u}\log u}+O(1)\\ &=\int\limits_{\sqrt{2}}^{\sqrt{x}}\frac{2v\,dv}{v\cdot 2\log v}+O(1)\\ &=\int\limits_{2}^{\sqrt{x}}\frac{dv}{\log v}+O(1).\end{aligned}\]

For the $P(x)$ above, the corresponding Dirichlet series is
\[\begin{gathered}\begin{aligned}{}&\sum\limits_{n=1}^{\infty}\frac{P(n)-P(n-1)}{n^s}=\sum\limits_{p}\frac{1}{p^s}-\sum\limits_{n=2}^{\infty}\frac{1}{n^s\log n}+\frac{1}{2}\sum\limits_{n=2}^{\infty}\frac{1}{n^{s+\frac{1}{2}}\log n}\\ &=\log\zeta(s)-\frac{1}{2}\sum\limits_{p}\frac{1}{p^{2s}}+R_7(s)+\int\limits_{\infty}^{s}(\zeta(u)-1)\,du-\frac{1}{2}\int\limits_{\infty}^{s}\left(\zeta\left(u+\frac{1}{2}\right)-1\right)du\\ &=\log\frac{1}{s-1}+R_8(s)-\frac{1}{2}\log\frac{1}{s-\frac{1}{2}}-\log\frac{1}{s-1}+\frac{1}{2}\log\frac{1}{s-\frac{1}{2}}\\ &=R_8(s)\\ &=\sum\limits_{n=1}^{\infty}P(n)\left(\frac{1}{n^s}-\frac{1}{(n+1)^s}\right)\\ &=s\sum\limits_{n=1}^{\infty}\frac{P(n)}{n^{s+1}}+R_9(s),\end{aligned}\\ \sum\limits_{n=1}^{\infty}\frac{P(n)}{n^{s+1}}=R_{10}(s).\end{gathered}\]

\Pg{717}From this it follows, word for word as in the proof of the first theorem, that neither
\[P(n)\leq n^{\Theta-\delta}\]
for $n\geq n_0$ nor
\[P(n)\geq-n^{\Theta-\delta}\]
for $n\geq n_0$ can hold.

\Sect{204}{§~204.\SourceMark{204}}{Proof of the third and fourth theorems.}{§ 204. Proof of the third and fourth theorems.}

As already noted above, we may assume
\[\Theta=\frac{1}{2},\]
since otherwise there is nothing new to prove. If $f(x)$ has the meaning it had in \Go{\Here-s-202}{§~202} or § \Go{\Here-s-203}{203}, then by the results there the function $F(s)$ defined for $\sigma>1$ by
\[\sum\limits_{n=1}^{\infty}\frac{P(n)}{n^{s+1}}\]
is regular also for $1\geq s\geq\frac{1}{2}$, and it is regular in the whole half-plane $\sigma>\frac{1}{2}$, since by hypothesis this holds there, excl. $s=1$, for $\log\zeta(s)$ and hence for the function defined for $\sigma>1$ by
\[\sum\limits_{p}\frac{1}{p^s}.\]
Now the function defined for $\sigma>1$ by
\[\sum\limits_{p}\frac{1}{p^s}+\frac{1}{2}\sum\limits_{p}\frac{1}{p^{2s}}-\log\zeta(s)\]
is regular for $\sigma>\frac{1}{3}$, so the function defined for $\sigma>1$ by
\[\sum\limits_{p}\frac{1}{p^s}-\log\zeta(s)\]
is regular for $s=\frac{1}{2}+ti$\Sic{38}, $t\gtrless 0$; hence $F(s)$ has infinitely many logarithmic singularities on the line $\sigma=\frac{1}{2}$, namely the complex zeros of $\zeta(s)$. If $\frac{1}{2}+\gamma i$ is one such zero of order $\varkappa$, then
\[F(s)-\frac{\varkappa}{s}\log(s-\frac{1}{2}-\gamma i)\]
is regular at the point $s=\frac{1}{2}+\gamma i$, so in particular, as $\varepsilon$ decreases to zero, we have
\[\lim\limits_{\varepsilon=0}\frac{F(\frac{1}{2}+\varepsilon+\gamma i)}{\log\varepsilon}=\frac{\varkappa}{\frac{1}{2}+\gamma i}.\]
\Pg{718}Specifically, choose a zero $\frac{1}{2}+\gamma i$ of smallest absolute value. Then the $c$ in the assertion is $>\sqrt{\frac{1}{4}+\gamma^2}$.

Now if from a certain $n$ on we always had
\[P(n)\leq\frac{1}{c}\frac{\sqrt{n}}{\log n}\]
or always had
\[P(n)\geq-\frac{1}{c}\frac{\sqrt{n}}{\log n},\]
then, since
\[\sum\limits_{n=2}^{\infty}\frac{\sqrt{n}}{cn^{s+1}\log n}=-\frac{1}{c}\int\limits_{\infty}^{s+\frac{1}{2}}(\zeta(u)-1)\,du\]
is regular for $\sigma>\frac{1}{2}$, so that the function defined for $\sigma>1$ by
\FA{204-1}\[\sum\limits_{n=2}^{\infty}\frac{\frac{\sqrt{n}}{c\log n}-P(n)}{n^{s+1}}\tag{1}\]
or by
\FA{204-2}\[\sum\limits_{n=2}^{\infty}\frac{\frac{\sqrt{n}}{c\log n}+P(n)}{n^{s+1}}\tag{2}\]
is regular for $\sigma>\frac{1}{2}$, the Dirichlet series \FR{204-1}{(1)} or \FR{204-2}{(2)}, as the case may be, would converge for $\sigma>\frac{1}{2}$ by the theorem in \Go{\Here-s-197}{§~197}. Hence for $\sigma>\frac{1}{2}$ we would have
\[\begin{aligned}F(s)&=\sum\limits_{n=1}^{\infty}\frac{P(n)}{n^{s+1}}\\ &=\sum\limits_{n=2}^{\infty}\frac{P(n)}{n^{s+1}}.\end{aligned}\]

We would therefore have
\[\lim\limits_{\varepsilon=0}\frac{1}{\log\varepsilon}\sum\limits_{n=2}^{\infty}\frac{P(n)}{n^{\frac{3}{2}+\varepsilon+\gamma i}}=\frac{\varkappa}{\frac{1}{2}+\gamma i}.\]
Further, since $\zeta(s+\frac{1}{2})$, and hence $\int\limits_{\infty}^{s+\frac{1}{2}}(\zeta(u)-1)\,du$, is regular for $s=\frac{1}{2}+\gamma i$, we have
\[\lim\limits_{\varepsilon=0}\frac{1}{\log\varepsilon}\sum\limits_{n=2}^{\infty}\frac{\sqrt{n}}{cn^{\frac{3}{2}+\varepsilon+\gamma i}\log n}=0,\]
\Pg{719}so
\[\lim_{\varepsilon=0}\frac{1}{\log\varepsilon}\sum\limits_{n=2}^{\infty}\frac{\frac{\sqrt{n}}{c\log n}\mp P(n)}{n^{\frac{3}{2}+\varepsilon+\gamma i}}=\mp\frac{\varkappa}{\frac{1}{2}+\gamma i}.\]

On the other hand, $F(s)$ is regular for $s=\frac{1}{2}$, and $\int\limits_{\infty}^{s+\frac{1}{2}}(\zeta(u)-1)\,du$ becomes infinite there like $\log\left(s-\frac{1}{2}\right)$, so that
\[\begin{gathered}\lim_{\varepsilon=0}\frac{1}{\log\varepsilon}\sum\limits_{n=2}^{\infty}\frac{P(n)}{n^{\frac{3}{2}+\varepsilon}}=0,\\ \lim_{\varepsilon=0}\frac{1}{\log\varepsilon}\sum\limits_{n=2}^{\infty}\frac{\sqrt{n}}{cn^{\frac{3}{2}+\varepsilon}\log n}=-\frac{1}{c},\end{gathered}\]
and hence
\[\lim_{\varepsilon=0}\frac{1}{\log\varepsilon}\sum\limits_{n=2}^{\infty}\frac{\frac{\sqrt{n}}{c\log n}\mp P(n)}{n^{\frac{3}{2}+\varepsilon}}=-\frac{1}{c}.\]

Now since we assume
\[\frac{\sqrt{n}}{c\log n}\mp P(n)\geq 0\]
for $n\geq n_0$, the first of the following two relations would imply the second:
\[\begin{gathered}\left|\frac{1}{n^{\frac{3}{2}+\varepsilon+\gamma i}}\right|=\frac{1}{n^{\frac{3}{2}+\varepsilon}}\\ \lim_{\varepsilon=0}\frac{1}{-\log\varepsilon}\left|\sum\limits_{n=2}^{\infty}\frac{\frac{\sqrt{n}}{c\log n}\mp P(n)}{n^{\frac{3}{2}+\varepsilon+\gamma i}}\right|\leq\lim_{\varepsilon=0}\frac{1}{-\log\varepsilon}\left|\sum\limits_{n=2}^{\infty}\frac{\frac{\sqrt{n}}{c\log n}\mp P(n)}{n^{\frac{3}{2}+\varepsilon}}\right|.\end{gathered}\]
This gives
\[\begin{aligned}\frac{\varkappa}{\left|\frac{1}{2}+\gamma i\right|}&\leq\frac{1}{c},\\ \frac{1}{c}&\geq\frac{1}{\left|\frac{1}{2}+\gamma i\right|},\\ \sqrt{\frac{1}{4}+\gamma^2}&\geq c,\end{aligned}\]
contrary to the assumption.

\OpenBook{book-6}{\Pg{721}BOOK SIX.}{THEORY OF DIRICHLET SERIES.}{BOOK SIX. THEORY OF DIRICHLET SERIES}

\OpenPart{part-21}{\Pg{723}Part Twenty-One.}{Historical introduction to Book Six.}{Part Twenty-One. Historical introduction to Book Six}

\setcounter{footnote}{0}\PaperStart{68}{67. Historical introduction to Book Six.}
\PartTitle{Chapter Sixty-Seven.}{Historical introduction to Book Six.}

\Sect{205}{§~205.\SourceMark{205}}{Historical introduction to Book Six.}{§ 205. Historical introduction to Book Six.}

In the course of this work, theorems on Dirichlet series with complex variables have often been proved, usually only as far as was needed at the point in question. I will first bring together again the theorems that have come up so far; this will be no mere repetition, since here, instead of the special type
\FA{205-1}\[\sum\limits_{n=1}^{\infty}\frac{a_n}{n^s}, \tag{1}\]
I will treat from the outset the general type
\FA{205-2}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}, \tag{2}\]
where the $\lambda_n$ are real and
\[\begin{gathered} \lambda_1 < \lambda_2 < \cdots < \lambda_n < \lambda_{n+1} < \cdots, \\ \lim_{n=\infty} \lambda_n = \infty.\end{gathered}\]
This includes the special Dirichlet series \FR{205-1}{(1)} for
\[\lambda_n = \log n,\]
but also the ordinary power series for
\[\lambda_n = n.\]

Besides the theorems whose special cases for
\[\lambda_n = \log n\]
they have already met, the reader will get to know a great many other important theorems in this book, and along the way, \Pg{724}in particular, some properties of the Riemann zeta function that have not been discussed before.

I note the following about the history:

Mr. Jensen\footnote{\Go{\Here-b-Jensen-1}{\textbf{1.}}} discovered in 1884 that the domain of convergence of the series \FR{205-2}{(2)} is a half-plane.

Mr. Cahen\footnote{\Go{\Here-b-Cahen-3}{\textbf{3.}}} was the first, in 1894, to study Dirichlet series as functions of a complex argument, and he proved many fundamental facts. But then the part of his paper that concerns the general theory of Dirichlet series contains a series of fallacies of the most varied kinds and, obtained with their help, so great a number of deep and remarkable laws that it took fourteen years before it became possible to establish, for every single one of Cahen's results, whether it is right or wrong.

In 1908 a number of these still remained. They were finally settled:

1. by Mr. Hadamard\footnote{\textbf{9; 10.}} for one theorem (though only under a restrictive hypothesis),

2. by Mr. Perron\footnote{\Go{\Here-b-Perron-1}{\textbf{1.}}} for all the theorems (or non-theorems) but one, which neither Mr. Hadamard nor Mr. Perron could settle, as they specifically mention, and finally

3. by me\footnote{\Go{\Here-b-Landau-34}{\textbf{34,}} p. 264--266.} for this remaining problem: to decide (the answer was negative) whether it is true or false that the product formed formally from two Dirichlet series that converge in the same half-plane and have a domain of absolute convergence always converges in that half-plane.

Many more problems have since been added to Cahen's, in particular the question, so far only partly clarified by me\footnote{\Go{\Here-b-Landau-34}{\textbf{34,}} p. 252--255; \Go{\Here-b-Landau-42}{\textbf{42,}} p. 53--58; \Go{\Here-b-Landau-46}{\textbf{46.}}} and Mr. Schnee\footnote{\Go{\Here-b-Schnee-2}{\textbf{2.}}}, of the connection between the summatory function
\[\sum\limits_{n=1}^{x} a_n\]
and the way in which the function defined by the Dirichlet series \FR{205-1}{(1)} or \FR{205-2}{(2)} becomes infinite, if at all, on vertical lines.

\Pg{725}I want to present all this here as a whole and start at once with the general $\lambda_n$ type. This puts some things in a clearer light even in the special case
\[\lambda_n = \log n;\]
for example, since the function symbol for the logarithm earlier played two roles in
\[\frac{1}{2\pi i}\int\limits_{2-\infty i}^{2+\infty i}\frac{x^s}{s^2}\frac{\zeta'(s)}{\zeta(s)}ds = -\sum\limits_{p^m \leq x}\log p \log\frac{x}{p^m} \qquad (x > 0),\]
this identity takes on a much sharper meaning when, assuming convergence of
\[\sum\limits_{n=1}^{\infty} |a_n| e^{-2\lambda_n},\]
it is generalized in \Go{\Here-s-241}{§~241} to
\[\frac{1}{2\pi i}\int\limits_{2-\infty i}^{2+\infty i}\frac{x^s}{s^2}\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} ds = \sum\limits_{\lambda_n \leq \log x} a_n (\log x - \lambda_n) \qquad (x > 0),\]
that is, to
\[\frac{1}{2\pi i}\int\limits_{2-\infty i}^{2+\infty i}\frac{e^{xs}}{s^2}\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} ds = \sum\limits_{\lambda_n \leq x} a_n (x - \lambda_n) \qquad (x \gtreqless 0).\]

\OpenPart{part-22}{\Pg{726}Part Twenty-Two.}{Foundations of the theory.}{Part Twenty-Two. Foundations of the theory}

\setcounter{footnote}{0}\PaperStart{69}{68. The domain of convergence of a Dirichlet series.}
\PartTitle{Chapter Sixty-Eight.}{The domain of convergence of a Dirichlet series.}

\Sect{206}{§~206.\SourceMark{206}}{Existence of the half-planes of conditional and absolute convergence.}{§ 206. Existence of the half-planes of conditional and absolute convergence.}

\AtKey{\Here-th-2091}\textbf{Theorem 1}\footnote{Cf. \Go{\Here-s-42}{§~42} for the special case $\lambda_n = \log n$.}\textbf{:} {\itshape Suppose
\FA{206-1}\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{1}\]
converges for $s = s_0$, or suppose only that as $x$ increases
\[\sum\limits_{n=1}^{x} a_n e^{-\lambda_n s_0} = O(1).\]
Suppose that
\[\Re(s_1) > \Re(s_0).\]
Then
\[f(s_1)\]
converges.\par}

\textbf{Proof:} If we put
\[\sum\limits_{n=1}^{x} a_n e^{-\lambda_n s_0} = S(x),\]
then by hypothesis
\[|S(x)| < A,\]
so for integers $v, w$ with $w \geq v \geq 1$ we have
\[\begin{aligned}{}&\sum\limits_{n=v}^{w} a_n e^{-\lambda_n s} = \sum\limits_{n=v}^{w} (S(n) - S(n-1)) e^{-\lambda_n (s-s_0)} \\ &= \sum\limits_{n=v}^{w} S(n) \left(e^{-\lambda_n (s-s_0)} - e^{-\lambda_{n+1} (s-s_0)}\right) - S(v-1) e^{-\lambda_v (s-s_0)} + S(w) e^{-\lambda_{w+1} (s-s_0)}\end{aligned}\]
\Pg{727}and
\[\left|\sum\limits_{n=v}^{w} a_n e^{-\lambda_n s}\right| < A \sum\limits_{n=v}^{w} \left| e^{-\lambda_n (s-s_0)} - e^{-\lambda_{n+1}(s-s_0)} \right| + A e^{-\lambda_v \Re(s-s_0)} + A e^{-\lambda_{w+1} \Re(s-s_0)}.\]
Now we have
\[\begin{gathered} e^{-\lambda_n (s-s_0)} - e^{-\lambda_{n+1}(s-s_0)} = (s-s_0) \int\limits_{\lambda_n}^{\lambda_{n+1}} e^{-u(s-s_0)}\,du, \\ \left| e^{-\lambda_n (s-s_0)} - e^{-\lambda_{n+1}(s-s_0)} \right| \leq |s-s_0| \int\limits_{\lambda_n}^{\lambda_{n+1}} e^{-u \Re(s-s_0)}\,du,\end{gathered}\]
hence
\[\begin{aligned} \left|\sum\limits_{n=v}^{w} a_n e^{-\lambda_n s}\right| &< A\,|s-s_0| \sum\limits_{n=v}^{w} \int\limits_{\lambda_n}^{\lambda_{n+1}} e^{-u \Re(s-s_0)}\,du + A e^{-\lambda_v \Re(s-s_0)} + A e^{-\lambda_{w+1} \Re(s-s_0)} \\ &= A\,|s-s_0| \int\limits_{\lambda_v}^{\lambda_{w+1}} e^{-u \Re(s-s_0)}\,du + A e^{-\lambda_v \Re(s-s_0)} + A e^{-\lambda_{w+1} \Re(s-s_0)}.\end{aligned}\]
So if
\[s \neq s_0,\]
we have
\FA{206-2}\[\left\{ \begin{aligned} \left|\sum\limits_{n=v}^{w} a_n e^{-\lambda_n s}\right| &< A \frac{|s-s_0|}{\Re(s-s_0)} e^{-\lambda_v \Re(s-s_0)} - A \frac{|s-s_0|}{\Re(s-s_0)} e^{-\lambda_{w+1} \Re(s-s_0)} \\ &\quad + A e^{-\lambda_v \Re(s-s_0)} + A e^{-\lambda_{w+1} \Re(s-s_0)}. \end{aligned} \right.. \tag{2}\]

Now by hypothesis
\[\Re(s_1) > \Re(s_0),\]
so
\[\begin{gathered} \lim_{v=\infty} e^{-\lambda_v \Re(s_1-s_0)} = 0, \\ \lim_{w=\infty} e^{-\lambda_{w+1} \Re(s_1-s_0)} = 0;\end{gathered}\]
thus \FR{206-2}{(2)} shows that
\[f(s_1)\]
converges, and this proves Theorem \Go{\Here-th-2091}{1}.

Thus a Dirichlet series that converges at one point converges at every point with a greater abscissa.

A Dirichlet series need not converge anywhere, and it may converge everywhere, as was already established in \Go{\Here-s-42}{§~42} by the two examples
\[\sum\limits_{n=1}^{\infty} \frac{n!}{n^s} = \sum\limits_{n=1}^{\infty} n!\, e^{-s \log n}\]
\Pg{728}and
\[\sum\limits_{n=1}^{\infty} \frac{\frac{1}{n!}}{n^s} = \sum\limits_{n=1}^{\infty} \frac{1}{n!} e^{-s \log n}.\]

\AtKey{\Here-th-2096}\textbf{Theorem 2}\footnote{Cf. \Go{\Here-s-42}{§~42} for the special case $\lambda_n = \log n$.}\textbf{:} {\itshape If a Dirichlet series \FR{206-1}{(1)} converges somewhere but not everywhere, then there is a number $\alpha$ such that \FR{206-1}{(1)} diverges for $\sigma < \alpha$ and converges for $\sigma > \alpha$.\par}

\textbf{Proof:} From Theorem \Go{\Here-th-2091}{1} we argue word for word as in \Go{\Here-s-42}{§~42}: dividing the real points into points of divergence and points of convergence determines a cut $\alpha$ with the required properties.

$\alpha$ is called the abscissa of convergence, and $\sigma = \alpha$ the line of convergence. For $\alpha = \infty$ we include the extreme case “convergence nowhere,” and for $\alpha = -\infty$ the extreme case “convergence everywhere.”

\AtKey{\Here-th-2099}\textbf{Theorem 3}\footnote{Cf. \Go{\Here-s-42}{§~42} for the special case $\lambda_n = \log n$.}\textbf{:} {\itshape If a Dirichlet series \FR{206-1}{(1)} converges absolutely at $s_0$ and
\[\Re(s_1) > \Re(s_0),\]
then \FR{206-1}{(1)} is absolutely convergent at $s_1$.\par}

\textbf{Proof:} From a certain $n$ on (namely, for $\lambda_n \geq 0$), we have the estimate
\[\begin{aligned} \left| a_n e^{-\lambda_n s_1} \right| &= \left| a_n e^{-\lambda_n s_0} \right| \left| e^{-\lambda_n (s_1-s_0)} \right| \\ &\leq \left| a_n e^{-\lambda_n s_0} \right|,\end{aligned}\]
and the assertion follows at once.

A Dirichlet series need not converge absolutely anywhere, and it may converge absolutely everywhere, as the two examples above show.

\AtKey{\Here-th-2102}\textbf{Theorem 4}\footnote{Cf. \Go{\Here-s-42}{§~42} for the special case $\lambda_n = \log n$.}\textbf{:} {\itshape If a Dirichlet series \FR{206-1}{(1)} converges absolutely somewhere but not everywhere, then there is a number $\beta$ such that \FR{206-1}{(1)} does not converge absolutely for $\sigma < \beta$ and converges absolutely for $\sigma > \beta$.\par}

\textbf{Proof:} As in Theorem \Go{\Here-th-2096}{2}.

It is natural to denote the two extreme cases by $\beta = -\infty$ and $\beta = \infty$.

Now as we saw in \Go{\Here-s-42}{§~42}, whenever the special Dirichlet series, for which
\[\lambda_n = \log n,\]
\Pg{729}have a \Example{79}half-plane of convergence, they always have a half-plane of absolute convergence as well; indeed, the distance between the two lines $\sigma = \alpha$ and $\sigma = \beta$ was always at most 1. This property, which makes many proofs easier, no longer holds for general Dirichlet series; for example, we plainly have\footnote{In general we can always write
\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} = \sum\limits_{n=1}^{\infty} \frac{a_n}{l_n^s},\]
where the $l_n = e^{\lambda_n}$ are positive and increase monotonically to infinity.}
\[\begin{gathered} \sum\limits_{n=2}^{\infty} \frac{(-1)^n}{(\log n)^s} = \sum\limits_{n=2}^{\infty} (-1)^n e^{-s \log\log n} \\ \alpha = 0,\end{gathered}\]
since for $s > 0$ the absolute values of the terms, whose signs alternate, converge monotonically to zero, and for $s \leq 0$ the terms do not have limit 0; moreover, for that series
\[\beta = \infty,\]
since
\[\sum\limits_{n=2}^{\infty} \frac{1}{(\log n)^s}\]
diverges for all real $s$.

The following table will show that in the relations
\[-\infty \leq \alpha \leq \beta \leq \infty\]
every logically conceivable case, as far as the equality signs are concerned, is possible; if
\[\alpha < \beta,\]
then
\[\alpha < \sigma < \beta\]
is called the strip of conditional convergence. For
\[\alpha = \beta,\]
as always happens for ordinary power series (in $e^{-s}$), where
\[\lambda_n = n,\]
the strip has shrunk to nothing.

\Pg{730}\textbf{First example:} We have
\[-\infty = \alpha = \beta\]
for
\[\sum\limits_{n=1}^{\infty} \frac{\frac{1}{n!}}{n^s}.\]

\textbf{Second example:} We have
\[-\infty = \alpha < \beta < \infty\]
for
\[\sum\limits_{n=2}^{\infty} \frac{\frac{(-1)^n}{n}}{(\log n)^s}.\]
For with real $s$ the series clearly converges, since the terms have alternating signs and their absolute values decrease monotonically to zero from a certain point on; the series of absolute values diverges for $s \leq 1$ and converges for $s > 1$, so that
\[\begin{gathered} \alpha = -\infty, \\ \beta = 1.\end{gathered}\]

\textbf{Third example:} We have
\[-\infty = \alpha < \beta = \infty\]
for
\[\sum\limits_{n=2}^{\infty} \frac{\frac{(-1)^n}{\sqrt{n}}}{(\log n)^s};\]
for with real $s$ fixed the series plainly converges for the reason given in the preceding example, and the series of absolute values is not convergent for any real $s$.

\textbf{Fourth example:} We have
\[-\infty < \alpha = \beta < \infty\]
for
\[\sum\limits_{n=1}^{\infty} \frac{1}{n^s};\]
for here
\[\begin{gathered} \alpha = 1, \\ \beta = 1.\end{gathered}\]

\textbf{Fifth example:} We have
\[-\infty < \alpha < \beta < \infty\]
\Pg{731}for
\[\sum\limits_{n=1}^{\infty} \frac{(-1)^{n+1}}{n^s};\]
for in this case
\[\begin{aligned} \alpha &= 0, \\ \beta &= 1.\end{aligned}\]

\textbf{Sixth example:} We have
\[-\infty < \alpha < \beta = \infty\]
for the series already given above,
\[\sum\limits_{n=2}^{\infty} \frac{(-1)^n}{(\log n)^s};\]
for here
\[\begin{aligned} \alpha &= 0, \\ \beta &= \infty.\end{aligned}\]

\textbf{Seventh example:} We have
\[-\infty < \alpha = \beta = \infty\]
for
\[\sum\limits_{n=1}^{\infty} \frac{n!}{n^s}.\]

\Sect{207}{§~207.\SourceMark{207}}{On the location of the abscissas of convergence $\alpha$ and $\beta$.}{§ 207. On the location of the abscissas of convergence α and β.}

Suppose $\alpha$ is finite; since the substitution
\[s = s' + c\]
changes the Dirichlet series
\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\]
into another Dirichlet series
\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n c} e^{-\lambda_n s'}\]
with variable $s'$, in seeking an explicit expression for $\alpha$ we can assume without loss of generality that
\[\alpha > 0.\]
We then have the following

\AtKey{\Here-th-2116}\Pg{732}\textbf{Theorem 5}\footnote{Cf. \Go{\Here-s-32}{§~32} for the special case $\lambda_n = \log n$; there the $a_n$ were still assumed to be real. Evidently the following proof also applies in the case $\alpha = 0$ if the series diverges for $s = 0$ or converges to a nonzero value.}\textbf{:} {\itshape If the abscissa of convergence of a Dirichlet series is $> 0$, it is given by the formula
\[\alpha = \limsup\limits_{x=\infty} \frac{\log \left| \sum\limits_{n=1}^{x} a_n \right|}{\lambda_x}.\]
\par}

Here $x$ is to run through integral values. The theorem will turn out to be true in the case $\alpha = \infty$ too.

\textbf{Proof:} 1. We must prove the following: if we put
\[\limsup\limits_{x=\infty} \frac{\log \left| \sum\limits_{n=1}^{x} a_n \right|}{\lambda_x} = L,\]
an expression that is nonnegative because the series is assumed to diverge for $s = 0$, then for finite $L$ and $\delta > 0$ the series
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\]
converges for $s = L + \delta$; this then means that
\[\alpha \leq L.\]

Indeed, if we put
\[\sum\limits_{n=1}^{x} a_n = A(x),\]
then from a certain integral $x$ on, that is, for $x \geq \xi = \xi(\delta)$, we have first
\[\lambda_x > 0\]
and second
\[\begin{gathered} \frac{\log |A(x)|}{\lambda_x} < L + \frac{\delta}{2}, \\ |A(x)| < e^{\lambda_x \left(L + \frac{\delta}{2}\right)};\end{gathered}\]
hence by
\[\begin{gathered} \sum\limits_{n=v}^{w} a_n e^{-\lambda_n s} = \sum\limits_{n=v}^{w} (A(n) - A(n-1)) e^{-\lambda_n s} \\ = \sum\limits_{n=v}^{w} A(n) \left(e^{-\lambda_n s} - e^{-\lambda_{n+1} s}\right) - A(v-1) e^{-\lambda_v s} + A(w) e^{-\lambda_{w+1} s},\end{gathered}\]
\Pg{733}for $w \geq v \geq \xi + 1$ we have
\[\begin{aligned} \left| \sum\limits_{n=v}^{w} a_n e^{-\lambda_n (L+\delta)} \right| &< \sum\limits_{n=v}^{w} e^{\lambda_n \left(L + \frac{\delta}{2}\right)} \left(e^{-\lambda_n (L+\delta)} - e^{-\lambda_{n+1} (L+\delta)}\right) \\ &\quad + e^{\lambda_{v-1} \left(L + \frac{\delta}{2}\right) - \lambda_v (L+\delta)} + e^{\lambda_w \left(L + \frac{\delta}{2}\right) - \lambda_{w+1} (L+\delta)} \\ &< \frac{1}{L+\delta} \sum\limits_{n=v}^{w} e^{\lambda_n \left(L + \frac{\delta}{2}\right)} \int\limits_{\lambda_n}^{\lambda_{n+1}} e^{-u(L+\delta)} du + e^{\lambda_v \left(L + \frac{\delta}{2}\right) - \lambda_v (L+\delta)} + e^{\lambda_{w+1} \left(L + \frac{\delta}{2}\right) - \lambda_{w+1} (L+\delta)} \\ &< \frac{1}{L+\delta} \sum\limits_{n=v}^{w} \int\limits_{\lambda_n}^{\lambda_{n+1}} e^{u \left(L + \frac{\delta}{2}\right)} e^{-u(L+\delta)} du + e^{-\lambda_v \frac{\delta}{2}} + e^{-\lambda_{w+1} \frac{\delta}{2}} \\ &= \frac{1}{L+\delta} \int\limits_{\lambda_v}^{\lambda_{w+1}} e^{-u \frac{\delta}{2}} du + e^{-\lambda_v \frac{\delta}{2}} + e^{-\lambda_{w+1} \frac{\delta}{2}},\end{aligned}\]
whose right-hand side has limit $0$ for $v = \infty$, $w = \infty$, and this proves the convergence of $f(L + \delta)$.

2. We must prove the following: if $f(s)$ converges for a real $s_0 > 0$, and if $\delta > 0$, then from a certain point on we have
\[\frac{\log \left| \sum\limits_{n=1}^{x} a_n \right|}{\lambda_x} < s_0 + \delta,\]
that is, for all sufficiently large $x$ we have
\[|A(x)| < e^{\lambda_x (s_0 + \delta)};\]
for this proves, in the case $\alpha > 0$, precisely the relation
\[L \leq \alpha.\]

Indeed, if we put
\[\sum\limits_{n=1}^{x} a_n e^{-\lambda_n s_0} = B(x),\]
then for all $x = 1, 2, 3, \cdots$ we have
\[\begin{aligned} A(x) &= \sum\limits_{n=1}^{x} a_n e^{-\lambda_n s_0} e^{\lambda_n s_0} \\ &= \sum\limits_{n=1}^{x} (B(n) - B(n-1)) e^{\lambda_n s_0} \\ &= \sum\limits_{n=1}^{x-1} B(n) \left(e^{\lambda_n s_0} - e^{\lambda_{n+1} s_0}\right) + B(x) e^{\lambda_x s_0},\end{aligned}\]
\Pg{734}so by
\[|B(x)| < B\]
we have
\[\begin{aligned} |A(x)| &< B \sum\limits_{n=1}^{x-1} \left(e^{\lambda_{n+1} s_0} - e^{\lambda_n s_0}\right) + B e^{\lambda_x s_0} \\ &= B \left(e^{\lambda_x s_0} - e^{\lambda_1 s_0}\right) + B e^{\lambda_x s_0} \\ &< 2 B e^{\lambda_x s_0},\end{aligned}\]
and hence for all sufficiently large $x$,
\[|A(x)| < e^{\lambda_x (s_0 + \delta)}.\]

This completes the proof of the theorem.

Applied to
\[\sum\limits_{n=1}^{\infty} |a_n| e^{-\lambda_n s},\]
it gives at once the following

\AtKey{\Here-th-2124}\textbf{Theorem 6}\footnote{Cf. \Go{\Here-s-32}{§~32} for the special case $\lambda_n = \log n$.}\textbf{:} {\itshape If the abscissa $\beta$ of absolute convergence is $> 0$, then
\[\beta = \limsup\limits_{x=\infty} \frac{\log \sum\limits_{n=1}^{x} |a_n|}{\lambda_x}.\]
\par}

We also have the following

\AtKey{\Here-th-2126}\textbf{Theorem 7}\footnote{Cf. \Go{\Here-s-42}{§~42} for the special case $\lambda_n = \log n$.}\textbf{:} {\itshape For every Dirichlet series,
\[\beta - \alpha \leq \limsup\limits_{x=\infty} \frac{\log x}{\lambda_x}.\]
\par}

\textbf{Proof:} Put
\[\limsup\limits_{x=\infty} \frac{\log x}{\lambda_x} = l;\]
in any case $l$ is $\geq 0$. In the case
\[l = \infty\]
there is nothing to prove. So assume $l$ is finite; the assertion then says that if $f(s_0)$ converges, $f(s_0 + l + \delta)$ converges absolutely for $\delta > 0$.

Indeed, by hypothesis, as $n$ increases we have
\[\begin{aligned} a_n e^{-\lambda_n s_0} &= O(1), \\ a_n e^{-\lambda_n (s_0 + l + \delta)} &= O\left(e^{\lambda_n (-l-\delta)}\right).\end{aligned}\]
\Pg{735}Since
\[\log n < \lambda_n \left(l + \frac{\delta}{2}\right)\]
for all sufficiently large $n$, it follows that
\[\begin{aligned} a_n e^{-\lambda_n (s_0 + l + \delta)} &= O\left(e^{-\log n \frac{l + \delta}{l + \frac{\delta}{2}}}\right) \\ &= O\left(\frac{1}{n^{\frac{l + \delta}{l + \frac{\delta}{2}}}}\right).\end{aligned}\]
This proves the assertion, because
\[\frac{l + \delta}{l + \frac{\delta}{2}} > 1.\]

\textbf{Example:} For
\[\lambda_n = n,\]
and more generally for
\[\lim_{n = \infty} \frac{\log n}{\lambda_n} = 0,\]
we have
\[l = 0,\]
so there is no strip of conditional convergence; this is, after all, a familiar property of the power series
\[\sum\limits_{n=1}^{\infty} a_n e^{-ns} = \sum\limits_{n=1}^{\infty} a_n y^n,\]
where the line of convergence $\sigma = \alpha = \beta$ corresponds to the circle $|y| = e^{-\alpha} = e^{-\beta}$.

\setcounter{footnote}{0}\PaperStart{70}{69. Uniform convergence and the analytic character of Dirichlet series.}
\PartTitle{Chapter Sixty-Nine.}{Uniform convergence and the analytic character of Dirichlet series.}

\Sect{208}{§~208.\SourceMark{208}}{Behavior in the interior of the half-plane of convergence.}{§ 208. Behavior in the interior of the half-plane of convergence.}

\AtKey{\Here-th-2132}\textbf{Theorem 8}\footnote{Cf. \Go{\Here-s-42}{§~42} for the special case $\lambda_n = \log n$.}: {\itshape A Dirichlet series converges uniformly in every rectangle
\[a \leq \sigma \leq b, \quad c \leq t \leq d\]
\Pg{736}lying entirely in its half-plane of convergence, that is, where
\[a > \alpha.\]
\par}

The two cases relevant to this theorem are $\alpha = -\infty$ and $-\infty < \alpha < \infty$, and of course it shows that the series converges uniformly in every bounded domain\footnote{Here “domain” is to mean any “closed” set of points, that is, one that contains its accumulation points.} lying wholly in the half-plane of convergence.

\textbf{Proof:} Let $s_0$ be chosen so that
\[\alpha < \Re(s_0) < a.\]
By formula \FR{206-2}{(2)} in \Go{\Here-s-206}{§~206}, in the half-plane
\[\Re(s) > \Re(s_0)\]
we have for all integers $v \geq 1$
\[\left| \sum\limits_{n=v}^{\infty} a_n e^{-\lambda_n s} \right| \leq A \frac{|s - s_0|}{\Re(s - s_0)} e^{-\lambda_v \Re(s - s_0)} + A e^{-\lambda_v \Re(s - s_0)},\]
so in the given rectangle, where
\[\begin{aligned} \Re(s - s_0) &\geq a - \Re(s_0) \\ &= \varepsilon \\ &> 0\end{aligned}\]
and, with a suitable choice of $B$,
\[|s - s_0| < B,\]
we have for all sufficiently large $v$ (namely, those for which $\lambda_v > 0$)
\[\left| \sum\limits_{n=v}^{\infty} a_n e^{-\lambda_n s} \right| < \frac{AB}{\varepsilon} e^{-\lambda_v \varepsilon} + A e^{-\lambda_v \varepsilon},\]
whose right-hand side is independent of $s$ and has limit $0$ for $v = \infty$.

\AtKey{\Here-th-2135}\textbf{Theorem 9}\footnote{Cf. \Go{\Here-s-42}{§~42} for $\lambda_n = \log n$.}: {\itshape A Dirichlet series represents a regular analytic function in its half-plane of convergence, and there it may be differentiated term by term arbitrarily often.\par}

\textbf{Proof:} This follows immediately from Theorem \Go{\Here-th-2132}{8}. Thus in the case $\alpha = -\infty$ and in the case $-\infty < \alpha < \infty$ we have for $\sigma > \alpha$
\[f^{(\nu)}(s) = (-1)^{\nu} \sum\limits_{n=1}^{\infty} a_n \lambda_n^{\nu} e^{-\lambda_n s}.\]

\Sect{209}{\Pg{737}§~209.\SourceMark{209}}{Behavior at the boundary of the domain of convergence.}{§ 209. Behavior at the boundary of the domain of convergence.}

\AtKey{\Here-th-2138}\textbf{Theorem 10}\footnote{Cf. the first theorem of \Go{\Here-s-30}{§~30} for $\lambda_n = \log n$, with real $a_n$ and real $s$.}: {\itshape If $f(s)$ converges at the point $s_0$, then $f(s)$ converges uniformly for all $s = s_0 + \varepsilon$ with $\varepsilon \geq 0$, and so in particular it is continuous from the right at the point $s_0$.\par}

The latter --- continuity from the right --- was already established by Theorem \Go{\Here-th-2132}{8} when $s_0$ lies in the interior of the domain of convergence, but it is new when $s_0$ lies on the line of convergence. As for the former --- uniform convergence --- Theorem \Go{\Here-th-2132}{8} has so far spoken of it only for a bounded subinterval $\varepsilon_2 \geq \varepsilon \geq \varepsilon_1$ in the interior, with $\varepsilon_1 > 0$.

\textbf{Proof:} Set
\[f(s_0) = b\]
and
\[\sum\limits_{n=1}^{x} a_n e^{-\lambda_n s_0} = A(x).\]
Then for $s = s_0 + \varepsilon$, with $\varepsilon \geq 0$, and for every integer $v \geq 1$, we have
\[\begin{aligned} \sum\limits_{n=v}^{\infty} a_n e^{-\lambda_n (s_0 + \varepsilon)} &= \sum\limits_{n=v}^{\infty} ((A(n) - b) - (A(n - 1) - b)) e^{-\lambda_n \varepsilon} \\ &= \sum\limits_{n=v}^{\infty} (A(n) - b)(e^{-\lambda_n \varepsilon} - e^{-\lambda_{n+1} \varepsilon}) - (A(v - 1) - b) e^{-\lambda_v \varepsilon}.\end{aligned}\]
For every
\[n \geq \xi = \xi(\delta)\]
we have
\[|A(n) - b| < \delta\]
and
\[\lambda_n > 0;\]
every $v \geq \xi + 1$ therefore gives
\[\begin{aligned} \left| \sum\limits_{n=v}^{\infty} a_n e^{-\lambda_n (s_0 + \varepsilon)} \right| &< \delta \sum\limits_{n=v}^{\infty} (e^{-\lambda_n \varepsilon} - e^{-\lambda_{n+1} \varepsilon}) + \delta e^{-\lambda_v \varepsilon} \\ &\leq 2 \delta e^{-\lambda_v \varepsilon} \\ &\leq 2 \delta,\end{aligned}\]
which proves that $f(s)$ converges uniformly for $\varepsilon \geq 0$.

A little more general is

\AtKey{\Here-th-2142}\textbf{Theorem 11:} {\itshape If $f(s)$ converges at the point $s_0 = \sigma_0 + t_0 i$, then $f(s)$ converges uniformly in every sector \Pg{738}whose vertex is $s_0$ and whose sides make angles between $-\frac{\pi}{2}$ (excl.) and $\frac{\pi}{2}$ (excl.) with the horizontal ray drawn to the right from the point $s_0$ and given by $s = s_0 + \varepsilon$, $\varepsilon \geq 0$.\par}

In particular, it follows that for every countable set of points
\[s_1, s_2, \cdots, s_n, \cdots\]
lying in such a sector and satisfying
\[\lim_{n = \infty} s_n = s_0,\]
we have
\[\lim_{n = \infty} f(s_n) = f(s_0).\]
It also follows that on every ray coming in from the right half-plane and ending at $s_0$, $f(s)$ tends to $f(s_0)$, and likewise on every curve of the form
\[s = \sigma + t(\sigma) i,\]
where
\[\sigma > \sigma_0\]
and, as $\sigma$ decreases to $\sigma_0$,
\[\lim_{\sigma = \sigma_0} t(\sigma) = t_0\]
and
\[\limsup_{\sigma = \sigma_0} \frac{|t(\sigma) - t_0|}{\sigma - \sigma_0} < \infty.\]

\textbf{Proof:} In general,
\[e^{-\lambda_n s} - e^{-\lambda_{n+1} s} = s \int\limits_{\lambda_n}^{\lambda_{n+1}} e^{-us} \, du,\]
so for $\sigma \neq 0$, in particular for $\sigma > 0$, we have
\[\begin{aligned} \left| e^{-\lambda_n s} - e^{-\lambda_{n+1} s} \right| &\leq |s| \int\limits_{\lambda_n}^{\lambda_{n+1}} e^{-u\sigma} \, du \\ &= \frac{|s|}{\sigma} (e^{-\lambda_n \sigma} - e^{-\lambda_{n+1} \sigma}).\end{aligned}\]
Now let $b$ and $A(x)$ have the meaning they had in the preceding proof. For $s = s_0 + \varepsilon + \eta i$, with
\[\varepsilon > 0\]
and
\[\frac{|\eta|}{\varepsilon} \leq c\]
\Pg{739}(this is the sector), and for every integer $v \geq 1$, we have
\[\sum\limits_{n=v}^{\infty} a_n e^{-\lambda_n(s_0+\varepsilon+\eta i)} = \sum\limits_{n=v}^{\infty} (A(n)-b)\left(e^{-\lambda_n(\varepsilon+\eta i)} - e^{-\lambda_{n+1}(\varepsilon+\eta i)}\right) - (A(v-1)-b)e^{-\lambda_v(\varepsilon+\eta i)},\]
so for $v \geq \xi + 1$, where $\xi = \xi(\delta)$ has the same meaning as before,
\[\begin{aligned} \left|\sum\limits_{n=v}^{\infty} a_n e^{-\lambda_n(s_0+\varepsilon+\eta i)}\right| &< \delta \sum\limits_{n=v}^{\infty} \left| e^{-\lambda_n(\varepsilon+\eta i)} - e^{-\lambda_{n+1}(\varepsilon+\eta i)} \right| + \delta e^{-\lambda_v \varepsilon} \\ &< \delta \frac{|\varepsilon+\eta i|}{\varepsilon} \sum\limits_{n=v}^{\infty} \left(e^{-\lambda_n \varepsilon} - e^{-\lambda_{n+1} \varepsilon}\right) + \delta \\ &= \delta \sqrt{1+\left(\frac{\eta}{\varepsilon}\right)^2} e^{-\lambda_v \varepsilon} + \delta \\ &< \delta \sqrt{1+c^2} + \delta \\ &\leq 2\delta \sqrt{1+c^2},\end{aligned}\]
which proves the assertion.

Thus a Dirichlet series that converges at a point on the boundary line is continuous from the right when approached from within the sector, which can also be described by
\[\begin{gathered} s = s_0 + re^{\varphi i}, \\ r > 0, \\ -\frac{\pi}{2} + \Delta \leq \varphi \leq \frac{\pi}{2} - \Delta',\end{gathered}\]
where $\Delta$ and $\Delta'$ are arbitrarily small but fixed positive quantities with sum $\leq \pi$.

We have thus also proved that if $f(s)$ converges for $s = s_0$ and $M > 0$ is given, then $f(s)$ converges uniformly for
\[\sigma \geq \sigma_0, \quad -M(\sigma-\sigma_0) \leq t - t_0 \leq M(\sigma-\sigma_0).\]

Still more general is

\AtKey{\Here-th-2148}\textbf{Theorem 12:} {\itshape If $f(s)$ converges for $s_0$ and $M > 0$ is given, then $f(s)$ converges uniformly for
\[\sigma \geq \sigma_0, \quad -(e^{M(\sigma-\sigma_0)} - 1) \leq t - t_0 \leq e^{M(\sigma-\sigma_0)} - 1.\]
\par}

Obviously this domain cannot be contained in a sector of the kind above, no matter how small $M$ is, since the boundary curve is too steep.

\textbf{Proof:} Let $A(x)$ have the meaning given above. Then, if $C_1, \cdots$ denote absolute constants (that is, independent of $x$, $s$, and $N$, and depending at most on the given quantities $a_n$, $s_0$, and $M$), we have
\[|A(x)| < C_1,\]
\Pg{740}and for every integer $N \geq 1$ and $\sigma > \sigma_0$,
\[\begin{aligned}{}& f(s) - \sum\limits_{n=1}^{N} a_n e^{-\lambda_n s} = \sum\limits_{n=N+1}^{\infty} (A(n) - A(n-1)) e^{-\lambda_n(s-s_0)} \\ &= \sum\limits_{n=N+1}^{\infty} A(n) \left(e^{-\lambda_n(s-s_0)} - e^{-\lambda_{n+1}(s-s_0)}\right) - A(N) e^{-\lambda_{N+1}(s-s_0)}, \\ & \left|f(s) - \sum\limits_{n=1}^{N} a_n e^{-\lambda_n s}\right| \leq C_1 \sum\limits_{n=N+1}^{\infty} \left|e^{-\lambda_n(s-s_0)} - e^{-\lambda_{n+1}(s-s_0)}\right| + C_1 e^{-\lambda_{N+1}(\sigma-\sigma_0)} \\ &\leq C_1 \frac{|s-s_0|}{\sigma-\sigma_0} \sum\limits_{n=N+1}^{\infty} \left(e^{-\lambda_n(\sigma-\sigma_0)} - e^{-\lambda_{n+1}(\sigma-\sigma_0)}\right) + C_1 e^{-\lambda_{N+1}(\sigma-\sigma_0)} \\ &= C_1 \frac{|s-s_0|}{\sigma-\sigma_0} e^{-\lambda_{N+1}(\sigma-\sigma_0)} + C_1 e^{-\lambda_{N+1}(\sigma-\sigma_0)} \\ &\leq 2C_1 \frac{|s-s_0|}{\sigma-\sigma_0} e^{-\lambda_{N+1}(\sigma-\sigma_0)}.\end{aligned}\]
If in addition
\[-(e^{M(\sigma-\sigma_0)} - 1) \leq t - t_0 \leq e^{M(\sigma-\sigma_0)} - 1,\]
then
\[\begin{aligned} |s-s_0| &= |\sigma-\sigma_0+(t-t_0)i| \\ &\leq \sigma-\sigma_0+|t-t_0| \\ &\leq \sigma-\sigma_0+e^{M(\sigma-\sigma_0)}-1 \\ &< \frac{M(\sigma-\sigma_0)}{M} + e^{M(\sigma-\sigma_0)} \\ &< \frac{e^{M(\sigma-\sigma_0)}}{M} + e^{M(\sigma-\sigma_0)} \\ &< C_2 e^{M(\sigma-\sigma_0)},\end{aligned}\]
so
\[\begin{aligned} \left|f(s) - \sum\limits_{n=1}^{N} a_n e^{-\lambda_n s}\right| &< 2C_1 \frac{C_2 e^{M(\sigma-\sigma_0)}}{\sigma-\sigma_0} e^{-\lambda_{N+1}(\sigma-\sigma_0)} \\ &= C_3 \frac{e^{(M-\lambda_{N+1})(\sigma-\sigma_0)}}{\sigma-\sigma_0}.\end{aligned}\]

Let
\[\delta > 0\]
be given, and choose $N_0$ so that
\[\lambda_{N_0+1} > M.\]
Then choose an $\omega = \omega(\delta)$ greater than $\sigma_0$ so that for $\sigma \geq \omega(\delta)$ we have
\[C_3 \frac{e^{(M-\lambda_{N_0+1})(\sigma-\sigma_0)}}{\sigma-\sigma_0} < \delta;\]
\Pg{741}then for
\[\begin{gathered} N \geq N_0, \sigma \geq \omega, \; -\left(e^{M(\sigma-\sigma_0)} - 1\right) \leq t - t_0 \leq e^{M(\sigma-\sigma_0)} - 1 \\ \begin{aligned} \left|f(s) - \sum\limits_{n=1}^{N} a_n e^{-\lambda_n s}\right| &< C_3 \frac{e^{(M-\lambda_{N_0+1})(\sigma-\sigma_0)}}{\sigma-\sigma_0} \\ &< \delta. \end{aligned}.\end{gathered}\]
Since the bounded domain
\[\sigma_0 \leq \sigma \leq \omega, \; -\left(e^{M(\sigma-\sigma_0)} - 1\right) \leq t - t_0 \leq e^{M(\sigma-\sigma_0)} - 1\]
lies in a sector in the sense of Theorem \Go{\Here-th-2142}{11}, there is an $N_1 = N_1(\delta)$ such that for $N \geq N_1$ we have uniformly in that domain
\[\left|f(s) - \sum\limits_{n=1}^{N} a_n e^{-\lambda_n s}\right| < \delta.\]
Thus for $N \geq N_2 = N_2(\delta) = \operatorname{Max.}(N_0, N_1)$ we have, throughout the given domain,
\[\begin{gathered} \sigma \geq \sigma_0, \; -\left(e^{M(\sigma-\sigma_0)} - 1\right) \leq t - t_0 \leq e^{M(\sigma-\sigma_0)} - 1 \\ \left|f(s) - \sum\limits_{n=1}^{N} a_n e^{-\lambda_n s}\right| < \delta,\end{gathered}\]
and this proves the theorem.

This theorem immediately gives the following

\textbf{Addition:} {\itshape If $\varepsilon > 0$ and $M \gtreqless 0$ are given, then the series converges uniformly for
\[\sigma \geq \sigma_0 + \varepsilon, \; -e^{M\sigma} \leq t \leq e^{M\sigma}.\]
\par}

Indeed, if $M > 0$, then by the original formulation the series converges uniformly for
\[\sigma \geq \sigma_0, \; t_0 - (e^{2M(\sigma-\sigma_0)} - 1) \leq t \leq t_0 + e^{2M(\sigma-\sigma_0)} - 1,\]
and for all sufficiently large $\sigma$ we have
\[\begin{aligned} e^{M\sigma} &< t_0 + e^{2M(\sigma-\sigma_0)} - 1, \\ t_0 - (e^{2M(\sigma-\sigma_0)} - 1) &< -e^{M\sigma};\end{aligned}\]
this proves the new formulation for $M > 0$, and hence for all real $M$.

When there is a half-plane of absolute convergence, we have the almost trivial

\AtKey{\Here-th-2156}\textbf{Theorem 13:} {\itshape If $f(s)$ converges absolutely for $s_0$, then $f(s)$ converges uniformly for $\sigma \geq \sigma_0$.\par}

\Pg{742}\textbf{Proof:} For $\lambda_n \geq 0$, $\sigma \geq \sigma_0$, we have the estimate
\[\begin{aligned} |a_n e^{-\lambda_n s}| &= |a_n| e^{-\lambda_n \sigma} \\ &= |a_n| e^{-\lambda_n \sigma_0} e^{-\lambda_n(\sigma-\sigma_0)} \\ &\leq |a_n| e^{-\lambda_n \sigma_0},\end{aligned}\]
from which this follows immediately.

Theorem \Go{\Here-th-2156}{13} of course implies that in the special case of Dirichlet series with a region of absolute convergence, Theorem \Go{\Here-th-2148}{12} says no more than was already known from Theorem \Go{\Here-th-2142}{11}.

\setcounter{footnote}{0}\PaperStart{71}{70. The zeros in the half-plane of convergence.}
\PartTitle{Chapter Seventy.}{The zeros in the half-plane of convergence.}

\Sect{210}{§~210.\SourceMark{210}}{The uniqueness theorem.}{§ 210. The uniqueness theorem.}

\AtKey{\Here-th-2161}\textbf{Theorem 14}\footnote{Cf. \Go{\Here-s-35}{§~35} for $\lambda_n = \log n$.}\textbf{:} {\itshape If for $s > \gamma$ we have
\[\sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s} = \sum\limits_{n=1}^{\infty} c_n e^{-\lambda_n s},\]
then
\[b_n = c_n \qquad (n \geq 1).\]
\par}

{\itshape In other words, if for $s > \gamma$ we have
\FA{210-1}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} = 0, \tag{1}\]
then
\[a_n = 0 \qquad (n \geq 1).\]
\par}

The two formulations say the same thing; for under the hypotheses of the first formulation,
\[b_n - c_n = a_n\]
satisfies those of the second. The theorem says that if not all the coefficients of a Dirichlet series are $0$, then not all the points of the real axis to the right of a point can be roots, so\footnote{For $s = s' + c$ turns the series into a Dirichlet series again even for complex $c$.} neither can all the points of any horizontal line to the right of a point.

\Pg{743}\textbf{Proof:} We need only prove that \FR{210-1}{(1)} implies
\[a_1 = 0;\]
for repeating this argument then gives
\[a_2 = 0,\]
etc.

By Theorem \Go{\Here-th-2138}{10}, the Dirichlet series
\[\sum\limits_{n=1}^{\infty} a_n e^{-(\lambda_n - \lambda_1)s} = a_1 + a_2 e^{-(\lambda_2 - \lambda_1)s} + \cdots,\]
which converges and has the value $0$ for $s > \gamma$, converges uniformly for $s \geq \gamma + 1$. If
\[a_1 \neq 0,\]
there would therefore be an $N$ such that for $s \geq \gamma + 1$ we have
\[\left| \sum\limits_{n=N+1}^{\infty} a_n e^{-(\lambda_n - \lambda_1)s} \right| < \left| \frac{a_1}{2} \right|.\]
It then follows from \FR{210-1}{(1)} that
\[\left| \sum\limits_{n=1}^{N} a_n e^{-(\lambda_n - \lambda_1)s} \right| < \left| \frac{a_1}{2} \right|,\]
and hence
\[\begin{gathered} \left| a_1 + \sum\limits_{n=2}^{N} a_n e^{-(\lambda_n - \lambda_1)s} \right| < \left| \frac{a_1}{2} \right|, \\ \left| \sum\limits_{n=2}^{N} a_n e^{-(\lambda_n - \lambda_1)s} \right| > \left| \frac{a_1}{2} \right|,\end{gathered}\]
for all $s \geq \gamma + 1$. This contradicts the fact that for positive $s$ increasing to infinity,
\[\lim\limits_{s=\infty} \sum\limits_{n=2}^{N} a_n e^{-(\lambda_n - \lambda_1)s} = 0.\]

It is obvious that to make the inference above from \FR{210-1}{(1)} to
\[a_1 = 0,\]
that is,
\[a_n = 0 \qquad (n \geq 1),\]
it is enough that for infinitely many $s > \gamma$, including arbitrarily large ones, we have
\[f(s) = 0.\]
This proves the sharper statement:

\AtKey{\Here-th-2167}\Pg{744}\textbf{Theorem 15:} {\itshape If for suitably chosen arbitrarily large real $s$ we have
\[f(s) = 0,\]
then every coefficient satisfies
\[a_n = 0.\]
\par}

This of course shows that if the two $\lambda$-sequences $\lambda'_n$ and $\lambda''_n$ are not assumed identical, the equation
\[\sum\limits_{n=1}^{\infty} b_n e^{-\lambda'_n s} = \sum\limits_{n=1}^{\infty} c_n e^{-\lambda''_n s},\]
assumed to hold for the infinitely many $s$ in question, where only nonzero $b$, $c$ are written down, implies
\[b_n = c_n, \quad \lambda'_n = \lambda''_n.\]
For if we put the $\lambda'_n$, $\lambda''_n$ together in increasing order and denote them by $\lambda_1, \lambda_2, \cdots$, subtraction gives
\[\sum\limits_{\nu=1}^{\infty} a_\nu e^{-\lambda_\nu s} = 0,\]
where
\FA{210-2}\[a_\nu = b_m \quad \text{for } \lambda_\nu = \lambda'_m, \text{ but } \lambda_\nu \neq \text{any } \lambda'', \tag{2}\]
\FA{210-3}\[a_\nu = - c_n \quad \text{for } \lambda_\nu = \lambda''_n, \text{ but } \lambda_\nu \neq \text{any } \lambda', \tag{3}\]
and
\FA{210-4}\[a_\nu = b_m - c_n \quad \text{for } \lambda_\nu = \lambda'_m = \lambda''_n. \tag{4}\]
By Theorem \Go{\Here-th-2167}{15} we always have
\[a_\nu = 0;\]
but since
\[b_m \neq 0\]
and
\[c_n \neq 0\]
are both assumed to hold throughout, \FR{210-2}{(2)} and \FR{210-3}{(3)} cannot occur; that is, the two sequences $\lambda'$ and $\lambda''$ are identical. It then follows from \FR{210-4}{(4)} that the coefficients $b_n$ and $c_n$ are identical.

Theorem \Go{\Here-th-2167}{15} can also be stated as follows: If $f(s)$ has a domain of convergence and not all the coefficients vanish, then there is an $s_0$ such that for $s > s_0$ we have
\[f(s) \neq 0.\]
By the way, it follows that if $\alpha_0 > \alpha$ is chosen\footnote{$\alpha$ is the abscissa of convergence.}, there are at most finitely many zeros on the infinite segment $s > \alpha_0$; for if there were infinitely many, they would have to accumulate at a finite point, and the analytic function would be singular there\footnote{Of course one can also get by with differential calculus here.}.

\Sect{211}{\Pg{745}§~211.\SourceMark{211}}{More precise theorems on the location of the zeros.}{§ 211. More precise theorems on the location of the zeros.}

Sharper still is

\AtKey{\Here-th-2172}\textbf{Theorem 16:} {\itshape Let $f(s)$ converge for $s = s_0 = \sigma_0 + t_0 i$, and let $\varepsilon > 0$ and $M \gtreqless 0$ be given arbitrarily\footnote{$\varepsilon$ arbitrarily small, $M$ arbitrarily large.}; then the domain
\FA{211-1}\[\sigma \geq \sigma_0 + \varepsilon, \quad - e^{M\sigma} \leq t \leq e^{M\sigma} \tag{1}\]
contains at most finitely many zeros, unless all the coefficients of the series vanish.\par}

\textbf{Proof:} Suppose the coefficients of $f(s)$ do not all vanish and there are infinitely many zeros $s$ in the domain \FR{211-1}{(1)}. They cannot accumulate at a finite point, since $f(s)$ is regular for $\sigma \geq \sigma_0 + \varepsilon$. They would thus accumulate at infinity; that is, there would be arbitrarily large $\sigma$ for which
\[s = \sigma + ti,\]
with a $t$ in the range
\[- e^{M\sigma} \leq t \leq e^{M\sigma},\]
is a zero.

We may assume without loss of generality that
\[a_1 \neq 0.\]
The theorem will be proved once we have shown that for all sufficiently large $\sigma$ the function $f(s)$ is nonzero in the domain
\[\begin{gathered} s = \sigma + ti, \\ - e^{M\sigma} \leq t \leq e^{M\sigma}.\end{gathered}\]

By the addition to Theorem \Go{\Here-th-2148}{12}, the series
\[\sum\limits_{n=1}^{\infty} a_n e^{-(\lambda_n - \lambda_1)s} = a_1 + \sum\limits_{n=2}^{\infty} a_n e^{-(\lambda_n - \lambda_1)s}\]
converges uniformly for
\[\sigma \geq \sigma_0 + \varepsilon, \quad - e^{M\sigma} \leq t \leq e^{M\sigma}.\]
Hence there is an $N$ such that for all those $s$ we have
\[\left| \sum\limits_{n=N+1}^{\infty} a_n e^{-(\lambda_n - \lambda_1)s} \right| < \left| \frac{a_1}{2} \right|,\]
\Pg{746}and consequently
\[\left| \sum\limits_{n=2}^{\infty} a_n e^{-(\lambda_n - \lambda_1)s} \right| < \left| \sum\limits_{n=2}^{N} a_n e^{-(\lambda_n - \lambda_1)s} \right| + \left| \frac{a_1}{2} \right|.\]
In view of
\[\left| \sum\limits_{n=2}^{N} a_n e^{-(\lambda_n - \lambda_1)s} \right| \leq \sum\limits_{n=2}^{N} | a_n | e^{-(\lambda_n - \lambda_1)\sigma},\]
there is thus a $\sigma_1$ such that for
\[\begin{aligned} \sigma &\geq \sigma_1, \quad - e^{M\sigma} \leq t \leq e^{M\sigma} \\ \left| \sum\limits_{n=2}^{\infty} a_n e^{-(\lambda_n - \lambda_1)s} \right| &< \left| \frac{a_1}{2} \right| + \left| \frac{a_1}{2} \right| \\ &= | a_1 |,\end{aligned}\]
and hence
\[\begin{aligned} \left| \sum\limits_{n=1}^{\infty} a_n e^{-(\lambda_n - \lambda_1)s} \right| &\geq | a_1 | - \left| \sum\limits_{n=2}^{\infty} a_n e^{-(\lambda_n - \lambda_1)s} \right| \\ &> | a_1 | - | a_1 | \\ &= 0, \\ \sum\limits_{n=1}^{\infty} a_n e^{-(\lambda_n - \lambda_1)s} &\neq 0, \\ \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} &\neq 0,\end{aligned}\]
and this proves Theorem \Go{\Here-th-2172}{16}.

It says that for every Dirichlet series that does not vanish identically and for every $M$, a $\sigma_1$ can be found so that there is no zero in the domain
\[\sigma \geq \sigma_1, \quad | t | \leq e^{M\sigma}.\footnotemark{}\postdisplaypenalty10000 \]\footnotetext{It hardly needs pointing out that by considering $f(s) - a$ instead of $f(s)$, all these theorems can be stated for $a$-points instead of zeros.} This does not rule out zeros with arbitrarily large abscissas. For series with a half-plane of absolute convergence (for which, if there is a half-plane of convergence, finiteness of
\[\limsup\limits_{x=\infty} \frac{\log x}{\lambda_x}\]
is sufficient by Theorem \Go{\Here-th-2126}{7}, but of course not necessary, since we are free to choose the $a_n$), this is, however, ruled out by the following theorem:

\AtKey{\Here-th-2177}\Pg{747}\textbf{Theorem 17:} {\itshape If the Dirichlet series
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\]
does not vanish identically and has a half-plane of absolute convergence, then there is a $\sigma_1$ such that for
\[\begin{gathered} \sigma > \sigma_1 \\ f(s) \neq 0.\end{gathered}\]
\par}

\textbf{Proof:} We may assume without loss of generality that
\[a_1 \neq 0.\]
Let the series converge absolutely for $s = \eta$. Then for $\sigma > \eta$ we have
\[\begin{aligned} |f(s) - a_1 e^{-\lambda_1 s}| &\leq \sum\limits_{n=2}^{\infty} |a_n| e^{-\lambda_n \eta} |e^{-\lambda_n (s-\eta)}| \\ &\leq e^{-\lambda_2 (\sigma-\eta)} \sum\limits_{n=2}^{\infty} |a_n| e^{-\lambda_n \eta} \\ &= c e^{-\lambda_2 \sigma}, \\ |f(s)| &\geq |a_1| e^{-\lambda_1 \sigma} - c e^{-\lambda_2 \sigma},\end{aligned}\]
from which, since $\lambda_1 < \lambda_2$, it follows for all $s$ with sufficiently large abscissa that
\[f(s) \neq 0.\]

For what comes next I start from a fact known from the theory of the zeta function. The non-vanishing of
\[\zeta(s) = \sum\limits_{n=1}^{\infty} \frac{1}{n^s}\]
for $\sigma > 1$ was made evident by the exponential representation
\[\zeta(s) = e^{\sum\limits_{p,m} \frac{1}{m} \frac{1}{p^{ms}}}.\]
The corresponding theorem in general is

\AtKey{\Here-th-2180}\textbf{Theorem 18:} {\itshape If the Dirichlet series
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \qquad (a_1 \neq 0)\]
has a half-plane of absolute convergence, then there is a $G$ such that, for a suitable $\lambda'$-sequence
\[\lambda'_1, \lambda'_2, \lambda'_3, \cdots (\lambda'_n < \lambda'_{n+1}, \lim\limits_{n=\infty} \lambda'_n = \infty)\]
\Pg{748}and a sequence of coefficients
\[a'_1, a'_2, a'_3, \cdots,\]
the Dirichlet series
\[g(s) = \sum\limits_{n=1}^{\infty} a'_n e^{-\lambda'_n s}\]
converges absolutely for $\sigma > G$ and we have there
\[f(s) = e^{-\lambda_1 s} e^{g(s)}.\]
\par}

\textbf{Proof:} We have
\[\begin{aligned} \frac{f(s)}{a_1 e^{-\lambda_1 s}} &= 1 + \frac{a_2}{a_1} e^{-(\lambda_2-\lambda_1)s} + \frac{a_3}{a_1} e^{-(\lambda_3-\lambda_1)s} + \cdots \\ &= 1 + b_1 e^{-\nu_1 s} + b_2 e^{-\nu_2 s} + \cdots,\end{aligned}\]
where
\[\begin{gathered} 0 < \nu_1 < \nu_2 < \cdots, \\ \lim\limits_{n=\infty} \nu_n = \infty.\end{gathered}\]
By hypothesis this series converges absolutely in a half-plane. In fact, for $\sigma > G$, if this $G$ is suitably chosen, the sum of the absolute values of the terms from the second on satisfies
\FA{211-2}\[|b_1| e^{-\nu_1 \sigma} + |b_2| e^{-\nu_2 \sigma} + \cdots < 1; \tag{2}\]
thus for $\sigma > G$ the quotient $\frac{f(s)}{a_1 e^{-\lambda_1 s}}$ is nonzero, that is,
\[\log \frac{f(s)}{a_1 e^{-\lambda_1 s}} = \log f(s) - \log a_1 + \lambda_1 s\]
is regular, and moreover
\[\begin{aligned} \log f(s) - \log a_1 + \lambda_1 s = (b_1 e^{-\nu_1 s} + b_2 e^{-\nu_2 s} + \cdots) &- \frac{1}{2} (b_1 e^{-\nu_1 s} + b_2 e^{-\nu_2 s} + \cdots)^2 \\ &+ \frac{1}{3} (b_1 e^{-\nu_1 s} + b_2 e^{-\nu_2 s} + \cdots)^3 - \cdots.\end{aligned}\]
For $\sigma > G$, \FR{211-2}{(2)} allows us to multiply out each power and arrange the whole as we please. With a suitable arrangement of the terms we get a Dirichlet series
\[\sum\limits_{n=1}^{\infty} c_n e^{-\mu_n s},\]
in which the $\mu_n$ are the sums
\[\nu_{m_1} + \nu_{m_2} + \cdots + \nu_{m_\varrho},\]
ordered increasingly, with any number of summands, which may \Pg{749}be equal or distinct. For only such terms occur; it is also evident that the distinct numbers
\[\nu_{m_1} + \nu_{m_2} + \cdots + \nu_{m_\varrho}\]
accumulate only at infinity and that each one that occurs corresponds to only finitely many terms in the expansion of the series
\[\sum\limits_{m=1}^{\infty} \frac{(-1)^{m+1}}{m} (b_1 e^{-\nu_1 s} + b_2 e^{-\nu_2 s} + \cdots)^m,\]
where the $m$th power is understood to be multiplied out, that is, written as a Dirichlet series.

Thus for $\sigma > G$ we have
\[\begin{gathered} \log f(s) - \log a_1 + \lambda_1 s = \sum\limits_{n=1}^{\infty} c_n e^{-\mu_n s}, \\ f(s) = e^{\log a_1 - \lambda_1 s + \sum\limits_{n=1}^{\infty} c_n e^{-\mu_n s}},\end{gathered}\]
where $\log a_1$ can also be included in the Dirichlet series in the exponent.

For the special Dirichlet series
\[\lambda_n = \log n,\]
in the proof we have
\[\begin{aligned} \nu_n &= \lambda_{n+1} \\ &= \log (n+1)\end{aligned}\]
and also
\[\mu_n = \log (n+1),\]
since adding the numbers $\log (n+1)$ gives numbers of the same kind. Thus every Dirichlet series of the special type
\[f(s) = \frac{a_1}{1^s} + \frac{a_2}{2^s} + \frac{a_3}{3^s} + \cdots (a_1 \neq 0)\]
that has a domain of convergence can be represented for $\sigma > G$ in the form
\[\begin{aligned} f(s) &= e^{\log a_1 + \sum\limits_{n=1}^{\infty} \frac{c_n}{(n+1)^s}} \\ &= e^{\sum\limits_{n=1}^{\infty} \frac{d_n}{n^s}}.\end{aligned}\]

\OpenPart{part-23}{\Pg{750}Part Twenty-Three.}{The multiplication problem.}{Part Twenty-Three. The multiplication problem}

\setcounter{footnote}{0}\PaperStart{72}{71. The Dirichlet product of a convergent series and an absolutely convergent series.}
\PartTitle{Chapter Seventy-One.}{The Dirichlet product of a convergent series and an absolutely convergent series.}

\Sect{212}{§~212.\SourceMark{212}}{The concept of Dirichlet multiplication under a $\lambda$-rule.}{§ 212. The concept of Dirichlet multiplication under a λ-rule.}

Let two Dirichlet series convergent for $\sigma > \sigma_0$ be given. Without loss of generality they may be taken in the form
\[\begin{aligned} f(s) &= \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}, \\ g(s) &= \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s},\end{aligned}\]
with the same $\lambda$-sequence; for if originally
\[\begin{aligned} f(s) &= \sum\limits_{n=1}^{\infty} a'_n e^{-\lambda'_n s}, \\ g(s) &= \sum\limits_{n=1}^{\infty} b'_n e^{-\lambda''_n s},\end{aligned}\]
we need only put the $\lambda'$ and $\lambda''$ together and, in $f(s)$ and $g(s)$, give coefficient $0$ to the terms that do not actually occur.

Formally --- leaving convergence aside, though it is certainly assured, for example, when $f(s)$ and $g(s)$ converge absolutely for the $s$ in question --- the product of the two series can be represented as a Dirichlet series
\[f(s) g(s) = \sum\limits_{n=1}^{\infty} c_n e^{-\nu_n s},\]
\Pg{751}where $\nu_n$ runs through all the distinct sums
\[\lambda_l + \lambda_m \quad \left(\begin{aligned} l &= 1, 2, \cdots \\ m &= 1, 2, \cdots \end{aligned}\right)\]
in increasing order, and
\[c_n = \sum\limits_{\lambda_l + \lambda_m = \nu_n} a_l b_m.\]

\textbf{Definition:} {\itshape Let
\FA{212-1}\[\sum\limits_{n=1}^{\infty} \alpha_n \tag{1}\]
and
\FA{212-2}\[\sum\limits_{n=1}^{\infty} \beta_n \tag{2}\]
be two arbitrary series; since we are proceeding entirely formally, we need not even assume that they converge. If a fixed sequence $\lambda_n$ $(n = 1, 2, \cdots)$ is given, with
\[\begin{gathered} \lambda_1 < \lambda_2 < \lambda_3 < \cdots, \\ \lim\limits_{n=\infty} \lambda_n = \infty,\end{gathered}\]
the Dirichlet product of the two series under the $\lambda_n$-rule means the series
\FA{212-3}\[\sum\limits_{n=1}^{\infty} \gamma_n, \tag{3}\]
where
\[\gamma_n = \sum\limits_{\lambda_l + \lambda_m = \nu_n} \alpha_l \beta_m.\]
\par}

If \FR{212-1}{(1)} and \FR{212-2}{(2)} converge absolutely, \FR{212-3}{(3)} certainly converges and equals their product, since \FR{212-3}{(3)} contains all the terms
\[\alpha_l \beta_m \quad \left(\begin{aligned} l &= 1, 2, \cdots \\ m &= 1, 2, \cdots \end{aligned}\right),\]
each exactly once.

By this definition, of course, for each $s$ the series above
\FA{212-4}\[\sum\limits_{n=1}^{\infty} c_n e^{-\nu_n s} \tag{4}\]
is the Dirichlet product of
\FA{212-5}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{5}\]
\Pg{752}and
\FA{212-6}\[\sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}; \tag{6}\]
for
\[\begin{aligned} \sum\limits_{\lambda_l + \lambda_m = \nu_n} a_l e^{-\lambda_l s} b_m e^{-\lambda_m s} &= e^{-\nu_n s} \sum\limits_{\lambda_l + \lambda_m = \nu_n} a_l b_m \\ &= c_n e^{-\nu_n s}.\end{aligned}\]

\Sect{213}{§~213.\SourceMark{213}}{A sufficient condition for the convergence of the Dirichlet product.}{§ 213. A sufficient condition for the convergence of the Dirichlet product.}

We now have (in the notation \FR{212-1}{(1)}, etc., of \Go{\Here-s-212}{§~212})

\AtKey{\Here-th-2194}\textbf{Theorem 19}\footnote{Cf. \Go{\Here-s-185}{§~185} for the special case $\lambda_n = \log n$.}: {\itshape If \FR{212-1}{(1)} converges absolutely and \FR{212-2}{(2)} converges, then the Dirichlet product \FR{212-3}{(3)} converges and equals the product of the sums of the two series.\par}

In particular, it gives:

{\itshape If in a half-plane \FR{212-5}{(5)} converges absolutely and \FR{212-6}{(6)} converges, then \FR{212-4}{(4)} converges there and equals the product of the sums of the two series.\par}

In fact, I shall prove a little more, namely:

{\itshape The series
\[\sum\limits_{l, m} \alpha_l \beta_m\]
converges when its terms are arranged by increasing $\lambda_l + \lambda_m$, whatever the order of the terms with the same $\lambda_l + \lambda_m$, and is
\[= \sum\limits_{l=1}^{\infty} \alpha_l \cdot \sum\limits_{m=1}^{\infty} \beta_m.\]
\par}

The original formulation spoke only of the sum of the sums of the terms with the same $\lambda_l + \lambda_m$, so that in each case these terms were grouped together in parentheses.

\textbf{Proof:} Let
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \alpha_n &= A, \\ \sum\limits_{n=1}^{\infty} \beta_n &= B\end{aligned}\]
\Pg{753}and
\[\begin{aligned} \sum\limits_{n=1}^{x} |\alpha_n| &= \mathfrak{A}(x), \\ \sum\limits_{n=1}^{x} \alpha_n &= A(x), \\ \sum\limits_{n=1}^{x} \beta_n &= B(x).\end{aligned}\]
A definite ordering of all the
\[\alpha_l \beta_m\]
is given, and all we know about it is that no term with a larger
\[\lambda_l + \lambda_m\]
ever precedes one with a smaller value. Then every partial sum
\[\sum \alpha_l \beta_m,\]
if $\alpha_x$ is the $\alpha$ with the highest index that occurs, has the form
\[S = \sum\limits_{l=1}^{x} \alpha_l (\beta_1 + \beta_2 + \cdots + \beta_{\psi(x, l)});\]
the crucial point is that whenever
\[\alpha_l \beta_m\]
occurs, so does
\[\alpha_l \beta_{m'}\]
for all
\[m' < m.\]
I shall prove that if $\delta$ is given, there is an integer $\xi = \xi(\delta)$ such that every partial sum of the form $S$ that contains, among other terms, the $\xi^2$ terms
\[\alpha_l \beta_m \quad \left(\begin{aligned} l &= 1, \cdots, \xi \\ m &= 1, \cdots, \xi \end{aligned}\right)\footnotemark{}\postdisplaypenalty10000 \]\footnotetext{That is, if $x \geq \xi$ and for each $l = 1, 2, \cdots, \xi$ we have
\[\psi(x, l) \geq \xi.\]
} satisfies the relation
\[|S - AB| < \delta.\]
This will prove that the series in question converges to $AB$.

By hypothesis there is a $g$ such that for every $x$ we have
\[\mathfrak{A}(x) < g\]
\Pg{754}and
\[|B(x)| < g.\]
Given $\delta$, I choose $\xi = \xi(\delta) \geq 1$ so that, on the one hand, for every $v \geq \xi$ and any $w \geq v$, we have
\[\sum\limits_{n=v}^{w} |\alpha_n| < \frac{\delta}{6g}\]
and
\[\begin{aligned} \left| \sum\limits_{n=v+1}^{w} \beta_n\Sic{39} \right| &= |B(w) - B(v)|\Sic{40} \\ &< \frac{\delta}{3g},\end{aligned}\]
and, on the other hand, for every $x \geq \xi$, we have
\[|A(x) B(x) - AB| < \frac{\delta}{3}.\]

I now assume $x \geq \xi$ and also $\psi(x, l) \geq \xi$ for $l = 1, 2, \cdots, \xi$. We have
\[\begin{gathered} S = \sum\limits_{l=1}^{x} \alpha_l B(\psi(x, l)), \\ S - A(x) B(x) = \sum\limits_{l=1}^{x} \alpha_l \bigl(B(\psi(x, l)) - B(x)\bigr) \\ = \sum\limits_{l=1}^{\xi} \alpha_l \bigl(B(\psi(x, l)) - B(x)\bigr) + \sum\limits_{l=\xi+1}^{x} \alpha_l \bigl(B(\psi(x, l)) - B(x)\bigr);\end{gathered}\]
since in the first of these two sums every argument of $B$ is at least $\xi$, and in the second sum every index of an $\alpha$ is greater than $\xi$, we have
\[\begin{aligned} |S - A(x) B(x)| &\leq \sum\limits_{l=1}^{\xi} |\alpha_l| \frac{\delta}{3g} + \sum\limits_{l=\xi+1}^{x} |\alpha_l| (g + g) \\ &= \frac{\delta}{3g} \sum\limits_{l=1}^{\xi} |\alpha_l| + 2g \sum\limits_{l=\xi+1}^{x} |\alpha_l| \\ &< \frac{\delta}{3g} g + 2g \frac{\delta}{6g} \\ &= \frac{2\delta}{3},\end{aligned}\]
so
\[\begin{aligned} |S - AB| &\leq |S - A(x) B(x)| + |A(x) B(x) - AB| \\ &< \frac{2\delta}{3} + \frac{\delta}{3} \\ &= \delta,\end{aligned}\]
which was to be proved.

\setcounter{footnote}{0}\PaperStart{73}{72. The Dirichlet product of two convergent series.}
\PartTitle{\Pg{755}Chapter Seventy-Two.}{The Dirichlet product of two convergent series.}

\Sect{214}{§~214.\SourceMark{214}}{A general theorem.}{§ 214. A general theorem.}

I shall first prove a theorem of great generality, with many parameters, and then in the following section single out important, simpler special cases, so that we need not prove them directly.

\AtKey{\Here-th-2206}\textbf{Theorem 20:} {\itshape Let $\varrho$, $\varrho'$, $\tau$, $\tau'$ be four constants with
\[\begin{aligned} \tau &\geq 0,\\ \tau' &\geq 0,\\ \tau + \tau' &> 0,\\ \varrho + \tau &\geq \varrho',\\ \varrho' + \tau' &\geq \varrho;\end{aligned}\]
let
\FA{214-1}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{1}\]
converge for $s = \varrho$ and converge absolutely for $s = \varrho + \tau$; let
\FA{214-2}\[\sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s} \tag{2}\]
converge for $s = \varrho'$ and converge absolutely for $s = \varrho' + \tau'$. Then the Dirichlet product
\FA{214-3}\[\sum\limits_{n=1}^{\infty} c_n e^{-\nu_n s} \tag{3}\]
converges for
\[s = \frac{\varrho\tau' + \varrho'\tau + \tau\tau'}{\tau + \tau'}.\]
\par}

\textbf{Proof:} For $\tau = 0$ the theorem says nothing new; for in that case, since $\varrho \geq \varrho'$, Theorem \Go{\Here-th-2194}{19} already gives the convergence of \FR{214-3}{(3)} for
\[\begin{aligned} s &= \varrho\\ &= \frac{\varrho\tau' + \varrho'\tau + \tau\tau'}{\tau + \tau'}.\end{aligned}\]
\Pg{756}The same is true for $\tau' = 0$. We may therefore assume
\[\begin{aligned} \tau &> 0,\\ \tau' &> 0,\end{aligned}\]
which takes the place of the first three of the five inequalities assumed.

For brevity put
\[\begin{aligned} \frac{\varrho\tau' + \varrho'\tau + \tau\tau'}{\tau + \tau'} &= \omega,\\ \frac{\tau}{\tau + \tau'} &= \eta,\\ \frac{\tau'}{\tau + \tau'} &= \eta'.\end{aligned}\]

We have
\[\begin{gathered} \eta + \eta' = 1,\\ 0 < \eta < 1,\\ 0 < \eta' < 1.\end{gathered}\]

By the hypothesis
\[\tau + \varrho - \varrho' \geq 0,\]
we have
\[\begin{aligned} \sum\limits_{\lambda_n \leq x} |a_n| e^{-\lambda_n \varrho'} &= \sum\limits_{\lambda_n \leq x} |a_n| e^{-\lambda_n(\varrho + \tau)} e^{\lambda_n(\tau + \varrho - \varrho')}\\ &\leq e^{x(\tau + \varrho - \varrho')} \sum\limits_{\lambda_n \leq x} |a_n| e^{-\lambda_n(\varrho + \tau)},\end{aligned}\]
so, since
\[\sum\limits_{n=1}^{\infty} |a_n| e^{-\lambda_n(\varrho + \tau)}\]
converges,
\[\sum\limits_{\lambda_n \leq x} |a_n| e^{-\lambda_n \varrho'} = O(e^{x(\tau + \varrho - \varrho')}),\]
and likewise
\[\sum\limits_{\lambda_n \leq x} |b_n| e^{-\lambda_n \varrho} = O(e^{x(\tau' + \varrho' - \varrho)}).\]

Moreover, since
\[\begin{aligned} \omega - \varrho &= \frac{\varrho\tau' + \varrho'\tau + \tau\tau'}{\tau + \tau'} - \varrho\\ &= \frac{(\varrho' - \varrho)\tau + \tau\tau'}{\tau + \tau'}\\ &= \frac{\tau}{\tau + \tau'}(\tau' + \varrho' - \varrho)\\ &\geq 0,\end{aligned}\]
\Pg{757}the series
\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n \omega}\]
(series \FR{214-1}{(1)} for $s = \omega$) converges. More precisely, if $\lambda_y$ is the first $\lambda_n$ greater than $x$ and we put
\[\sum\limits_{n=m}^{\infty} a_n e^{-\lambda_n \varrho} = R(m),\]
then for $\omega > \varrho$ we have
\[\begin{aligned} \sum\limits_{\lambda_n > x} a_n e^{-\lambda_n \omega} &= \sum\limits_{n=y}^{\infty} a_n e^{-\lambda_n \omega}\\ &= \sum\limits_{n=y}^{\infty} a_n e^{-\lambda_n \varrho} e^{-\lambda_n(\omega - \varrho)}\\ &= \sum\limits_{n=y}^{\infty} (R(n) - R(n+1)) e^{-\lambda_n(\omega - \varrho)}\\ &= \sum\limits_{n=y+1}^{\infty} R(n) (e^{-\lambda_n(\omega - \varrho)} - e^{-\lambda_{n-1}(\omega - \varrho)}) + R(y) e^{-\lambda_y(\omega - \varrho)}\\ &= o \sum\limits_{n=y+1}^{\infty} \left(e^{-\lambda_{n-1}(\omega - \varrho)} - e^{-\lambda_n(\omega - \varrho)}\right) + o\left(e^{-\lambda_y(\omega - \varrho)}\right)\\ &= o\left(e^{-\lambda_y(\omega - \varrho)}\right)\\ &= o\left(e^{-x(\omega - \varrho)}\right),\end{aligned}\]
which of course is also true when $\omega = \varrho$; likewise
\[\sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n \omega}\]
(series \FR{214-2}{(2)} for $s = \omega$) converges, and
\[\sum\limits_{\lambda_n > x} b_n e^{-\lambda_n \omega} = o(e^{-x(\omega - \varrho')}).\]

Of course the theorem needs proof only if neither of the two series \FR{214-1}{(1)} and \FR{214-2}{(2)} converges absolutely for $s = \omega$. Now
\[\begin{aligned}{}&\sum\limits_{\nu_n \leq x} c_n e^{-\nu_n \omega} = \sum\limits_{\lambda_l + \lambda_m \leq x} a_l e^{-\lambda_l \omega} b_m e^{-\lambda_m \omega}\\ &= \sum\limits_{\lambda_l \leq \eta' x} a_l e^{-\lambda_l \omega} \sum\limits_{\lambda_m \leq x - \lambda_l} b_m e^{-\lambda_m \omega} + \sum\limits_{\lambda_m \leq \eta x} b_m e^{-\lambda_m \omega} \sum\limits_{\lambda_l \leq x - \lambda_m} a_l e^{-\lambda_l \omega} - \sum\limits_{\lambda_l \leq \eta' x} a_l e^{-\lambda_l \omega} \cdot \sum\limits_{\lambda_m \leq \eta x} b_m e^{-\lambda_m \omega},\end{aligned}\]
\Pg{758}and
\[\begin{aligned}{}&\sum\limits_{\nu_n \leq x} c_n e^{-\nu_n \omega} - \sum\limits_{\lambda_l \leq \eta' x} a_l e^{-\lambda_l \omega} \cdot \sum\limits_{m=1}^{\infty} b_m e^{-\lambda_m \omega} - \sum\limits_{l=1}^{\infty} a_l e^{-\lambda_l \omega} \cdot \sum\limits_{\lambda_m \leq \eta x} b_m e^{-\lambda_m \omega}\\ &\qquad\qquad + \sum\limits_{\lambda_l \leq \eta' x} a_l e^{-\lambda_l \omega} \cdot \sum\limits_{\lambda_m \leq \eta x} b_m e^{-\lambda_m \omega}\\ &\quad = - \sum\limits_{\lambda_l \leq \eta' x} a_l e^{-\lambda_l \omega} \sum\limits_{\lambda_m > x - \lambda_l} b_m e^{-\lambda_m \omega} - \sum\limits_{\lambda_m \leq \eta x} b_m e^{-\lambda_m \omega} \sum\limits_{\lambda_l > x - \lambda_m} a_l e^{-\lambda_l \omega}\\ &\quad = o \sum\limits_{\lambda_l \leq \eta' x} |a_l| e^{-\lambda_l \omega} e^{-(x - \lambda_l)(\omega - \varrho')} + o \sum\limits_{\lambda_m \leq \eta x} |b_m| e^{-\lambda_m \omega} e^{-(x - \lambda_m)(\omega - \varrho)}\\ &\quad = o\left(e^{-x(\omega - \varrho')} \sum\limits_{\lambda_l \leq \eta' x} |a_l| e^{-\lambda_l \varrho'}\right) + o\left(e^{-x(\omega - \varrho)} \sum\limits_{\lambda_m \leq \eta x} |b_m| e^{-\lambda_m \varrho}\right)\\ &\quad = o\left(e^{-x(\omega - \varrho') + \eta' x(\tau + \varrho - \varrho')}\right) + o\left(e^{-x(\omega - \varrho) + \eta x(\tau' + \varrho' - \varrho)}\right)\\ &\quad = o(1),\end{aligned}\]
the last step following from
\[\begin{aligned} -(\omega - \varrho) + \eta(\tau' + \varrho' - \varrho) &= -\frac{\tau}{\tau + \tau'}(\tau' + \varrho' - \varrho) + \frac{\tau}{\tau + \tau'}(\tau' + \varrho' - \varrho)\\ &= 0\end{aligned}\]
together with
\[-(\omega - \varrho') + \eta'(\tau + \varrho - \varrho') = 0.\]
Hence
\[\begin{aligned}{}&\sum\limits_{n=1}^{\infty} c_n e^{-\nu_n \omega} - \sum\limits_{l=1}^{\infty} a_l e^{-\lambda_l \omega} \cdot \sum\limits_{m=1}^{\infty} b_m e^{-\lambda_m \omega} - \sum\limits_{l=1}^{\infty} a_l e^{-\lambda_l \omega} \cdot \sum\limits_{m=1}^{\infty} b_m e^{-\lambda_m \omega}\\ &\qquad\qquad + \sum\limits_{l=1}^{\infty} a_l e^{-\lambda_l \omega} \cdot \sum\limits_{m=1}^{\infty} b_m e^{-\lambda_m \omega} = 0,\\ &\qquad\qquad\qquad \sum\limits_{n=1}^{\infty} c_n e^{-\nu_n \omega} = \sum\limits_{l=1}^{\infty} a_l e^{-\lambda_l \omega} \cdot \sum\limits_{m=1}^{\infty} b_m e^{-\lambda_m \omega},\end{aligned}\]
which was to be proved.

\Sect{215}{§~215.\SourceMark{215}}{Special cases of the general theorem.}{§ 215. Special cases of the general theorem.}

For
\[\varrho' = \varrho,\]
Theorem \Go{\Here-th-2206}{20} gives, and so proves,

\AtKey{\Here-th-2215}\textbf{Theorem 21:} {\itshape Let
\[\begin{aligned} \tau &\geq 0,\\ \tau' &\geq 0,\\ \tau + \tau' &> 0,\end{aligned}\]
\Pg{759}and let
\FA{215-1}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{1}\]
and
\FA{215-2}\[\sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s} \tag{2}\]
converge for $s = \varrho$, with \FR{215-1}{(1)} converging absolutely for $s = \varrho + \tau$ and \FR{215-2}{(2)} for $s = \varrho + \tau'$. Then
\FA{215-3}\[\sum\limits_{n=1}^{\infty} c_n e^{-\nu_n s} \tag{3}\]
converges for
\[s = \varrho + \frac{\tau\tau'}{\tau + \tau'}.\]
\par}

More special still, if we also set
\[\tau' = \tau:\]

\AtKey{\Here-th-2217}\textbf{Theorem 22:} {\itshape Let
\[\tau > 0,\]
and suppose \FR{215-1}{(1)} converges for $s = \varrho$ and converges absolutely for $s = \varrho + \tau$, and likewise for \FR{215-2}{(2)}. Then \FR{215-3}{(3)} converges for
\[s = \varrho + \frac{\tau}{2}.\]
\par}

\Sect{216}{§~216.\SourceMark{216}}{Further theorems for special $\lambda_n$-sequences.}{§ 216. Further theorems for special λn-sequences.}

Let the $\lambda_n$-sequence be such that
\[\limsup\limits_{x=\infty} \frac{\log x}{\lambda_x} = l\]
is finite. Then by Theorem \Go{\Here-th-2126}{7}, if a corresponding Dirichlet series converges for $\varrho$, it converges absolutely for $\varrho + l + \delta$ for every $\delta > 0$, but not necessarily\footnote{Example: $\sum\limits_{n=2}^{\infty} \frac{(-1)^n}{n^s \log n}$ converges for $s = 0$ but does not converge absolutely for $s = 1$.} for $\varrho + l$.

Thus if, for example,
\FA{216-1}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{1}\]
\Pg{760}and
\FA{216-2}\[\sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s} \tag{2}\]
converge for $s = \varrho$, they converge absolutely for all
\[s > \varrho + l,\]
so by Theorem \Go{\Here-th-2217}{22},
\FA{216-3}\[\sum\limits_{n=1}^{\infty} c_n e^{-\nu_n s} \tag{3}\]
converges for all
\[s > \varrho + \frac{l}{2}.\]
But with the further restriction\footnote{Inequality \FR{216-4}{(4)} does not follow from
\[\limsup\limits_{x=\infty} \frac{\log x}{\lambda_x} = l,\]
since as an upper estimate this requires only that, given $\delta$, for all sufficiently large $x$ we have
\[\log x < l\lambda_x + \delta\lambda_x.\]
At any rate, \FR{216-4}{(4)} implies $l > 0$.}
\FA{216-4}\[\log x < l\lambda_x + A, \tag{4}\]
where $A$ is constant, we have

\AtKey{\Here-th-2221}\textbf{Theorem 23:} {\itshape Suppose \FR{216-4}{(4)} holds and \FR{216-1}{(1)} converges for $s = \varrho$, and likewise \FR{216-2}{(2)}. Then \FR{216-3}{(3)} converges for $s = \varrho + \frac{l}{2}$.\par}

I shall go straight to a more general theorem that includes Theorem \Go{\Here-th-2221}{23}:

\AtKey{\Here-th-2223}\textbf{Theorem 24:} {\itshape Suppose \FR{216-4}{(4)} holds, \FR{216-1}{(1)} converges for $s = \varrho$, \FR{216-2}{(2)} converges for $s = \varrho'$, and
\[\begin{gathered} \varrho + l > \varrho', \\ \varrho' + l > \varrho.\end{gathered}\]
Then \FR{216-3}{(3)} converges for
\[s = \frac{\varrho + \varrho'}{2} + \frac{l}{2}.\]
\par}

At the same time I shall prove

\AtKey{\Here-th-2225}\textbf{Theorem 25:} {\itshape Suppose \FR{216-4}{(4)} holds, \FR{216-1}{(1)} converges for $s = \varrho$ and converges absolutely for $s = \varrho + \tau$, and \FR{216-2}{(2)} converges for $s = \varrho'$. Suppose also that
\[\begin{gathered} \tau \geq 0, \\ \varrho + \tau \geq \varrho', \\ \varrho' + l > \varrho.\end{gathered}\]
\Pg{761}Then \FR{216-3}{(3)} converges for
\[s = \frac{\varrho l + \varrho'\tau + \tau l}{\tau + l}.\]
\par}

\textbf{Proofs:} For Theorem \Go{\Here-th-2225}{25} we may assume that $\tau$ is positive, since otherwise it says nothing new.

Theorem \Go{\Here-th-2223}{24} is not contained in Theorem \Go{\Here-th-2206}{20} with $\tau = \tau' = l$ (or in Theorem \Go{\Here-th-2225}{25} with $\tau = l$), nor is Theorem \Go{\Here-th-2225}{25} contained in Theorem \Go{\Here-th-2206}{20} with $\tau' = l$, since under the hypotheses of these theorems the corresponding series \FR{216-1}{(1)} or \FR{216-2}{(2)} need not converge absolutely at the points in question. But recall that in the proof of Theorem \Go{\Here-th-2206}{20} we used the absolute convergence of \FR{216-1}{(1)} at $\varrho + \tau$ or of \FR{216-2}{(2)} at $\varrho' + \tau'$ only to infer the corresponding estimate,
\FA{216-5}\[\sum\limits_{\lambda_n \leq x} |a_n| e^{-\lambda_n \varrho'} = O(e^{x(\tau + \varrho - \varrho')}) \tag{5}\]
or
\FA{216-6}\[\sum\limits_{\lambda_n \leq x} |b_n| e^{-\lambda_n \varrho} = O(e^{x(\tau' + \varrho' - \varrho)}). \tag{6}\]
If in Theorem \Go{\Here-th-2223}{24} we take $\tau$ and $\tau'$ to mean the number $l$, and in Theorem \Go{\Here-th-2225}{25} take $\tau'$ to mean the number $l$, then \FR{216-5}{(5)} and \FR{216-6}{(6)} still hold, and so does everything that follows; we need only justify \FR{216-6}{(6)} in this case as follows (and \FR{216-5}{(5)} in the corresponding way): Since \FR{216-2}{(2)} converges at $s = \varrho'$, we have
\FA{216-7}\[\begin{gathered} b_n e^{-\lambda_n \varrho'} = O(1), \\ \begin{aligned} \sum\limits_{\lambda_n \leq x} |b_n| e^{-\lambda_n \varrho} &= \sum\limits_{\lambda_n \leq x} |b_n| e^{-\lambda_n \varrho'} e^{\lambda_n(\varrho' - \varrho)} \\ &= O \sum\limits_{\lambda_n \leq x} e^{\lambda_n(\varrho' - \varrho)}. \end{aligned}.\end{gathered} \tag{7}\]
Now by \FR{216-4}{(4)} the number of $\lambda_n \leq x$ is
\FA{216-8}\[O(e^{lx}); \tag{8}\]
for \FR{216-4}{(4)} gives, for every integer $n \geq 1$,
\FA{216-9}\[\lambda_n > \frac{1}{l} \log n - \frac{A}{l}, \tag{9}\]
and hence for positive integers
\[\begin{gathered} y > e^A e^{lx} \\ \begin{aligned} \lambda_y &> \frac{1}{l}(A + lx) - \frac{A}{l} \\ &= x. \end{aligned}.\end{gathered}\]
\Pg{762}From \FR{216-7}{(7)} we get

1. for $\varrho' - \varrho \geq 0$, using \FR{216-8}{(8)},
\[\begin{aligned} \sum\limits_{\lambda_n \leq x} |b_n| e^{-\lambda_n \varrho} &= O\left(e^{x(\varrho' - \varrho)} \sum\limits_{\lambda_n \leq x} 1\right) \\ &= O(e^{x(\varrho' - \varrho)} e^{lx}) \\ &= O(e^{x(l + \varrho' - \varrho)});\end{aligned}\]

2. for $\varrho' - \varrho < 0$, using \FR{216-9}{(9)},
\[\begin{aligned} \sum\limits_{\lambda_n \leq x} |b_n| e^{-\lambda_n \varrho} &= O \sum\limits_{\lambda_n \leq x} e^{\frac{1}{l} \log n (\varrho' - \varrho)} \\ &= O \sum\limits_{\lambda_n \leq x} n^{\frac{\varrho' - \varrho}{l}},\end{aligned}\]
so by \FR{216-8}{(8)}, since
\[\frac{\varrho' - \varrho}{l} > -1,\]
we have
\[\begin{aligned} \sum\limits_{\lambda_n \leq x} |b_n| e^{-\lambda_n \varrho} &= O\left((e^{lx})^{1 + \frac{\varrho' - \varrho}{l}}\right) \\ &= O(e^{x(l + \varrho' - \varrho)}).\end{aligned}\]

This proves Theorems \Go{\Here-th-2221}{23}, \Go{\Here-th-2223}{24}, and \Go{\Here-th-2225}{25}. They apply, for example, to the special type
\[\lambda_n = \log n,\]
where
\[l = 1\]
and which was the only type considered in the first five Books.

Now let the $\lambda_n$-sequence again be arbitrary ($\lambda_n < \lambda_{n+1}$, $\lim\limits_{n=\infty} \lambda_n = \infty$).

\Sect{217}{§~217.\SourceMark{217}}{Further general theorems.}{§ 217. Further general theorems.}

\AtKey{\Here-th-2233}\textbf{Theorem 26:} {\itshape If two series
\FA{217-1}\[\sum\limits_{n=1}^{\infty} \alpha_n = A \tag{1}\]
and
\FA{217-2}\[\sum\limits_{n=1}^{\infty} \beta_n = B \tag{2}\]
\Pg{763}converge and we set, under the $\lambda$-rule,
\[\gamma_n = \sum\limits_{\lambda_l + \lambda_m = \nu_n} \alpha_l \beta_m\]
and
\[\sum\limits_{\nu_n \leq x} \gamma_n = C(x),\]
then
\[\lim_{x = \infty} \frac{1}{x} \int\limits_0^x C(y)\, dy\]
exists and is
\[= AB.\]
\par}

\textbf{Proof:} Set
\[\sum\limits_{\lambda_n \leq x} \alpha_n = A(x)\]
and
\[\sum\limits_{\lambda_n \leq x} \beta_n = B(x);\]
then
\FA{217-3}\[\begin{aligned} C(x) &= \sum\limits_{\lambda_l + \lambda_m \leq x} \alpha_l \beta_m \\ &= \sum\limits_{\lambda_l \leq x - \lambda_1} \alpha_l \sum\limits_{\lambda_m \leq x - \lambda_l} \beta_m \\ &= \sum\limits_{\lambda_l \leq x - \lambda_1} \alpha_l B(x - \lambda_l).\end{aligned} \tag{3}\]
We can just as well let the sum run over all $l$ up to $\infty$, since for $x - \lambda_l < \lambda_1$ the factor $B(x - \lambda_l)$ is zero. If $\lambda_1 \geq 0$, we can simply extend it up to $x$; but $\lambda_1$ can also be negative, which makes no essential difference but was allowed from the start. From \FR{217-3}{(3)} it further follows\footnote{The bounded, piecewise continuous functions that now occur are integrable because of these properties.} that for $x \geq 2\lambda_1$ we have
\[\begin{aligned} \int\limits_{2\lambda_1}^x C(y)\, dy &= \int\limits_{2\lambda_1}^x \sum\limits_{\lambda_l \leq y - \lambda_1} \alpha_l B(y - \lambda_l)\, dy \\ &= \sum\limits_{\lambda_l \leq x - \lambda_1} \alpha_l \int\limits_{\lambda_l + \lambda_1}^x B(y - \lambda_l)\, dy \\ &= \sum\limits_{\lambda_l \leq x - \lambda_1} \alpha_l \int\limits_{\lambda_1}^{x - \lambda_l} B(u)\, du.\end{aligned}\]
\Pg{764}On the other hand,
\[\begin{aligned} \int\limits_{\lambda_1}^{x - \lambda_1} A(y)\, B(x - y)\, dy &= \int\limits_{\lambda_1}^{x - \lambda_1} \sum\limits_{\lambda_l \leq y} \alpha_l B(x - y)\, dy \\ &= \sum\limits_{\lambda_l \leq x - \lambda_1} \alpha_l \int\limits_{\lambda_l}^{x - \lambda_1} B(x - y)\, dy \\ &= \sum\limits_{\lambda_l \leq x - \lambda_1} \alpha_l \int\limits_{\lambda_1}^{x - \lambda_l} B(u)\, du.\end{aligned}\]
It follows that
\FA{217-4}\[\int\limits_{2\lambda_1}^x C(y)\, dy = \int\limits_{\lambda_1}^{x - \lambda_1} A(y)\, B(x - y)\, dy. \tag{4}\]

By hypothesis the limits
\[\lim_{x = \infty} A(x) = A\]
and
\[\lim_{x = \infty} B(x) = B\]
exist. From
\[A(y) B(x - y) = AB + (A(y) - A) B + A \cdot (B(x - y) - B) + (A(y) - A)(B(x - y) - B)\]
and
\[\begin{aligned}{}&\int\limits_{\lambda_1}^{x - \lambda_1} A(y) B(x - y)\, dy = AB \cdot (x - 2\lambda_1) + B \int\limits_{\lambda_1}^{x - \lambda_1} (A(y) - A)\, dy \\ &+ A \int\limits_{\lambda_1}^{x - \lambda_1} (B(x - y) - B)\, dy + \int\limits_{\lambda_1}^{x - \lambda_1} (A(y) - A)(B(x - y) - B)\, dy,\end{aligned}\]
since obviously
\[\int\limits_{\lambda_1}^{x - \lambda_1} (A(y) - A)\, dy = o(x),\]
\[\int\limits_{\lambda_1}^{x - \lambda_1} (B(x - y) - B)\, dy = o(x),\]
and
\[\int\limits_{\lambda_1}^{x - \lambda_1} (A(y) - A)(B(x - y) - B)\, dy = o(x),\]
it follows that
\[\lim_{x = \infty} \frac{1}{x} \int\limits_{\lambda_1}^{x - \lambda_1} A(y)\, B(x - y)\, dy = AB,\]
\Pg{765}and hence by \FR{217-4}{(4)} that
\[\lim_{x = \infty} \frac{1}{x} \int\limits_{2\lambda_1}^x C(y)\, dy = AB\]
and
\[\lim_{x = \infty} \frac{1}{x} \int\limits_0^x C(y)\, dy = AB.\]

\AtKey{\Here-th-2236}\textbf{Theorem 27:} {\itshape If \FR{217-1}{(1)}, \FR{217-2}{(2)}, and
\FA{217-5}\[\sum\limits_{n = 1}^{\infty} \gamma_n = C \tag{5}\]
converge, then
\[C = AB.\]
\par}

\textbf{Proof:} By the preceding theorem, since \FR{217-1}{(1)} and \FR{217-2}{(2)} converge, we have
\[\lim_{x = \infty} \frac{1}{x} \int\limits_0^x (C(y) - C)\, dy = AB - C.\]
Now by hypothesis
\[C(y) = C + o(1),\]
so
\[\begin{aligned} \lim_{x = \infty} \frac{1}{x} \int\limits_0^x (C(y) - C)\, dy &= 0, \\ AB - C &= 0, \\ C &= AB.\end{aligned}\]

Thus if, in particular, two Dirichlet series
\FA{217-6}\[\sum\limits_{n = 1}^{\infty} a_n e^{-\lambda_n s} \tag{6}\]
and
\FA{217-7}\[\sum\limits_{n = 1}^{\infty} b_n e^{-\lambda_n s}, \tag{7}\]
as well as their Dirichlet product
\[\sum\limits_{n = 1}^{\infty} c_n e^{-\nu_n s},\]
converge in a half-plane $\sigma > \eta$, then in that half-plane
\FA{217-8}\[\sum\limits_{n = 1}^{\infty} c_n e^{-\nu_n s} = \sum\limits_{n = 1}^{\infty} a_n e^{-\lambda_n s} \cdot \sum\limits_{n = 1}^{\infty} b_n e^{-\lambda_n s}. \tag{8}\]

\Pg{766}If the two series \FR{217-6}{(6)}, \FR{217-7}{(7)} have a half-plane of absolute convergence, this follows more quickly by function-theoretic reasoning: Since \FR{217-8}{(8)} is true in the half-plane of absolute convergence, \FR{217-8}{(8)} must be true for $\sigma > \eta$; for the two sides represent the same analytic function there.

\AtKey{\Here-th-2240}\textbf{Theorem 28:} {\itshape If \FR{217-1}{(1)} and \FR{217-2}{(2)} converge and, in addition,
\[\lim_{n = \infty} \frac{\nu_n}{\nu_n - \nu_{n-1}} \gamma_n = 0,\]
then \FR{217-5}{(5)} converges, and (which now says nothing new) we have
\[C = AB.\]
\par}

\textbf{Proof:} By Theorem \Go{\Here-th-2233}{26},
\[\begin{aligned} AB &= \lim_{x = \infty} \frac{1}{x} \int\limits_{\nu_1}^x \sum\limits_{\nu_n \leq y} \gamma_n\, dy \\ &= \lim_{x = \infty} \frac{1}{x} \sum\limits_{\nu_n \leq x} \gamma_n \int\limits_{\nu_n}^x dy \\ &= \lim_{x = \infty} \frac{1}{x} \sum\limits_{\nu_n \leq x} \gamma_n (x - \nu_n) \\ &= \lim_{x = \infty} \left( \sum\limits_{\nu_n \leq x} \gamma_n - \frac{1}{x} \sum\limits_{\nu_n \leq x} \gamma_n \nu_n \right) \\ &= \lim_{x = \infty} \left( C(x) - \frac{1}{x} \sum\limits_{\nu_n \leq x} \gamma_n \nu_n \right).\end{aligned}\]
Now by hypothesis
\[\gamma_n \nu_n = o(\nu_n - \nu_{n-1}),\]
so
\[\begin{aligned} \sum\limits_{\nu_n \leq x} \gamma_n \nu_n &= o \sum\limits_{\nu_n \leq x} (\nu_n - \nu_{n-1}) \\ &= o(x),\end{aligned}\]
and consequently
\[AB = \lim_{x = \infty} C(x),\]
which was to be proved.

None of these theorems answers the question whether the Dirichlet product of two Dirichlet series convergent for $\sigma > \eta$ and having \Pg{767}a domain of absolute convergence might always converge for $\sigma > \eta$. To answer that question (in the negative, even for the type $\lambda_n = \log n$), I shall have to go quite far afield in the next chapter.

\setcounter{footnote}{0}\PaperStart{74}{73. A special property of the zeta function with an application to the multiplication problem.}
\PartTitle{Chapter Seventy-Three.}{A special property of the zeta function with an application to the multiplication problem.}

\Sect{218}{§~218.\SourceMark{218}}{A lemma on the gamma function.}{§ 218. A lemma on the gamma function.}

\textbf{Lemma:} {\itshape For fixed $\sigma$ we have
\[\lim_{t=\infty} \frac{|\Gamma(\sigma+ti)|}{e^{-\frac{\pi}{2}t} t^{\sigma-\frac{1}{2}}} = \sqrt{2\pi}.\]
\par}

In fact, all we shall need of this is
\[\Gamma(\sigma+ti) = O\left(e^{-\frac{\pi}{2}t} t^{\sigma-\frac{1}{2}}\right).\]

\textbf{Proof:} 1. For $\sigma = 0$, $t > 0$, we have
\[\begin{aligned} \Gamma(ti)\,\Gamma(1-ti) &= \frac{\pi}{\sin(\pi ti)}, \\ -ti\,\Gamma(ti)\,\Gamma(-ti) &= \frac{2\pi i}{e^{-\pi t}-e^{\pi t}}, \\ -ti\,|\Gamma(ti)|^2 &= \frac{2\pi i}{e^{-\pi t}-e^{\pi t}}, \\ \frac{t\,|\Gamma(ti)|^2}{e^{-\pi t}} &= \frac{-2\pi}{e^{-\pi t}(e^{-\pi t}-e^{\pi t})} \\ &= \frac{2\pi}{1-e^{-2\pi t}}, \\ \lim_{t=\infty} \frac{|\Gamma(ti)|^2}{e^{-\pi t}t^{-1}} &= 2\pi, \\ \lim_{t=\infty} \frac{|\Gamma(ti)|}{e^{-\frac{\pi}{2}t} t^{-\frac{1}{2}}} &= \sqrt{2\pi}.\end{aligned}\]

\Pg{768}2. To show that the assertion holds in general, it is enough to establish that
\[\lim_{t=\infty} \frac{|\Gamma(\sigma+ti)|}{t^{\sigma}|\Gamma(ti)|} = 1.\]
The asserted limit relation then follows by multiplying this equation by the preceding one.

We have
\[\begin{aligned} \frac{1}{\Gamma(s)} &= e^{Cs} s \prod\limits_{n=1}^{\infty} \left(1+\frac{s}{n}\right) e^{-\frac{s}{n}} \\ &= e^{s\sum\limits_{n=1}^{\infty}\left(\frac{1}{n}-\log\left(\frac{n+1}{n}\right)\right)} s \prod\limits_{n=1}^{\infty} \left(1+\frac{s}{n}\right) e^{-\frac{s}{n}} \\ &= s \prod\limits_{n=1}^{\infty} \frac{1+\frac{s}{n}}{\left(1+\frac{1}{n}\right)^s},\end{aligned}\]
so for $t > 0$,
\[\begin{aligned} \frac{\Gamma(ti)}{\Gamma(\sigma+ti)} &= \frac{\sigma+ti}{ti} \prod\limits_{n=1}^{\infty} \frac{1+\frac{\sigma+ti}{n}}{1+\frac{ti}{n}} \left(1+\frac{1}{n}\right)^{-\sigma} \\ &= \left(1+\frac{\sigma}{ti}\right) \prod\limits_{n=1}^{\infty} \left(1+\frac{\sigma}{ti+n}\right) \left(1+\frac{1}{n}\right)^{-\sigma}\end{aligned}\]
and
\FA{218-1}\[\log\left|\frac{\Gamma(ti)}{\Gamma(\sigma+ti)}\right| = \Re\log\left(1+\frac{\sigma}{ti}\right) + \sum\limits_{n=1}^{\infty} \left(\Re\log\left(1+\frac{\sigma}{ti+n}\right) - \sigma\log\left(1+\frac{1}{n}\right)\right). \tag{1}\]

On the other hand, for $t > 0$ we have
\[\begin{aligned} ti\left(1+\frac{1}{ti}\right) \prod\limits_{n=1}^{m} \frac{1+\frac{1}{ti+n}}{1+\frac{1}{n}} &= ti\left(1+\frac{1}{ti}\right) \frac{ti+m+1}{ti+1}\,\frac{1}{m+1} \\ &= \frac{ti+m+1}{m+1},\end{aligned}\]
and consequently
\[ti\left(1+\frac{1}{ti}\right) \prod\limits_{n=1}^{\infty} \frac{\left(1+\frac{1}{ti+n}\right)}{1+\frac{1}{n}} = 1,\]
\Pg{769}\[\Re\log(ti) + \Re\log\left(1+\frac{1}{ti}\right) + \sum\limits_{n=1}^{\infty} \left(\Re\log\left(1+\frac{1}{ti+n}\right) - \log\left(1+\frac{1}{n}\right)\right) = 0,\]
and
\FA{218-2}\[\sigma\log t + \Re\left(\sigma\log\left(1+\frac{1}{ti}\right)\right) + \sum\limits_{n=1}^{\infty} \left(\Re\left(\sigma\log\left(1+\frac{1}{ti+n}\right)\right) - \sigma\log\left(1+\frac{1}{n}\right)\right) = 0; \tag{2}\]
so by \FR{218-1}{(1)} and \FR{218-2}{(2)},
\FA{218-3}\[\begin{aligned} \log\left|\frac{t^{\sigma}\Gamma(ti)}{\Gamma(\sigma+ti)}\right| &= \Re\log\left(1+\frac{\sigma}{ti}\right) - \Re\left(\sigma\log\left(1+\frac{1}{ti}\right)\right) \\ &\quad + \Re\sum\limits_{n=1}^{\infty} \left(\log\left(1+\frac{\sigma}{ti+n}\right) - \sigma\log\left(1+\frac{1}{ti+n}\right)\right) \\ &= \Re\sum\limits_{n=0}^{\infty} \left(\log\left(1+\frac{\sigma}{ti+n}\right) - \sigma\log\left(1+\frac{1}{ti+n}\right)\right).\end{aligned} \tag{3}\]

For $t > \operatorname{Max.}(|\sigma|, 1)$ we can put in this equation, for each $n \geq 0$,
\[\begin{aligned} \log\left(1+\frac{\sigma}{ti+n}\right) &= \frac{\sigma}{ti+n} - \frac{1}{2}\left(\frac{\sigma}{ti+n}\right)^2 + \cdots, \\ \log\left(1+\frac{1}{ti+n}\right) &= \frac{1}{ti+n} - \frac{1}{2}\left(\frac{1}{ti+n}\right)^2 + \cdots.\end{aligned}\]
Now for $|y| \leq \frac{1}{2}$ we have
\[\begin{aligned} |\log(1+y)-y| &\leq \frac{|y|^2}{2} + \frac{|y|^3}{3} + \cdots \\ &\leq \frac{|y|^2}{2} + \frac{|y|^3}{2} + \cdots \\ &= \frac{|y|^2}{2(1-|y|)} \\ &\leq |y|^2.\end{aligned}\]
For $t > 2\operatorname{Max.}(|\sigma|, 1)$ we therefore have, for each $n \geq 0$,
\[\begin{aligned} \left|\log\left(1+\frac{\sigma}{ti+n}\right) - \sigma\log\left(1+\frac{1}{ti+n}\right)\right| &\leq \frac{|\sigma|^2}{|ti+n|^2} + \frac{|\sigma|}{|ti+n|^2} \\ &= \frac{|\sigma|^2+|\sigma|}{t^2+n^2},\end{aligned}\]
and hence
\FA{218-4}\[\left|\sum\limits_{n=0}^{\infty} \Biggl(\log\left(1+\frac{\sigma}{ti+n}\right) - \sigma\log\left(1+\frac{1}{ti+n}\right)\right| \leq (|\sigma|^2+|\sigma|) \sum\limits_{n=0}^{\infty} \frac{1}{t^2+n^2}. \tag{4}\]
\Pg{770}The right-hand side here has limit 0 for $t = \infty$, since
\[\begin{aligned} \sum\limits_{n=0}^{\infty} \frac{1}{t^2+n^2} &< \sum\limits_{n=0}^{t} \frac{1}{t^2} + \sum\limits_{n=t+1}^{\infty} \frac{1}{n^2} \\ &= O\left(\frac{t}{t^2}\right) + O\left(\frac{1}{t}\right) \\ &= O\left(\frac{1}{t}\right).\end{aligned}\]
Thus by \FR{218-3}{(3)},
\[\begin{aligned} \lim_{t=\infty} \log\left|\frac{t^{\sigma}\Gamma(ti)}{\Gamma(\sigma+ti)}\right| &= 0, \\ \lim_{t=\infty} \frac{|\Gamma(\sigma+ti)|}{t^{\sigma}|\Gamma(ti)|} &= 1,\end{aligned}\]
which proves the lemma.

\textbf{Addition:} A glance at the preceding proof shows that in every strip of finite width $\sigma_1 \leq \sigma \leq \sigma_2$ the equation
\[\lim_{t=\infty} \frac{|\Gamma(\sigma+ti)|}{e^{-\frac{\pi}{2}t} t^{\sigma-\frac{1}{2}}} = \sqrt{2\pi}\]
holds uniformly. Indeed, in view of the calculations above it is enough to establish that for $\sigma_1 \leq \sigma \leq \sigma_2$ we have uniformly
\[\lim_{t=\infty} \log\left|\frac{t^{\sigma}\Gamma(ti)}{\Gamma(\sigma+ti)}\right| = 0,\]
and this follows from \FR{218-3}{(3)} and relation \FR{218-4}{(4)}, valid for $t > 2\operatorname{Max.}(|\sigma_1|, |\sigma_2|, 1)$.

In particular, for $\sigma_1 \leq \sigma \leq \sigma_2$ we thus have uniformly
\[\Gamma(\sigma+ti) = O\left(e^{-\frac{\pi}{2}t} t^{\sigma-\frac{1}{2}}\right).\]

\Sect{219}{§~219.\SourceMark{219}}{Lemmas on Dirichlet series of the special type.}{§ 219. Lemmas on Dirichlet series of the special type.}

\textbf{First lemma}\footnote{This lemma will reappear later as Theorem \Go{\Here-th-2404}{43} on general Dirichlet series.}\textbf{:} {\itshape If
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
converges for $\sigma > \alpha$, then for fixed $\sigma > \alpha$ we have
\[f(\sigma+ti) = o(t).\]
\par}

\Pg{771}\textbf{Proof:} Putting
\[\begin{gathered} \sigma = \alpha + \delta \quad (\delta > 0), \\ \sum\limits_{n=1}^{x} \frac{a_n}{n^{\alpha + \frac{\delta}{2}}} = S(x),\end{gathered}\]
we have
\[S(x) = O(1),\]
so for $t > 0$ we have
\[\begin{aligned} f(\sigma + ti) &= f(\alpha + \delta + ti) \\ &= \sum\limits_{n=1}^{t} \frac{a_n}{n^{\alpha + \delta + ti}} + \sum\limits_{n=t+1}^{\infty} \frac{S(n) - S(n-1)}{n^{\frac{\delta}{2} + ti}} \\ &= \sum\limits_{n=1}^{t} \frac{a_n}{n^{\alpha + \delta + ti}} + \left(\frac{\delta}{2} + ti\right) \sum\limits_{n=t+1}^{\infty} S(n) \int\limits_{n}^{n+1} \frac{du}{u^{1 + \frac{\delta}{2} + ti}} - \frac{S(t)}{([t] + 1)^{\frac{\delta}{2} + ti}} \\ &= O \sum\limits_{n=1}^{t} \frac{n^{\alpha + \frac{\delta}{2}}}{n^{\alpha + \delta}} + O\left(t \sum\limits_{n=t+1}^{\infty} \frac{1}{n^{1 + \frac{\delta}{2}}}\right) + O\left(t^{-\frac{\delta}{2}}\right) \\ &= O \sum\limits_{n=1}^{t} \frac{1}{n^{\frac{\delta}{2}}} + O\left(t^{1 - \frac{\delta}{2}}\right) + O\left(t^{-\frac{\delta}{2}}\right) \\ &= O \sum\limits_{n=1}^{t} \frac{1}{n^{\frac{\delta}{2}}} + O\left(t^{1 - \frac{\delta}{2}}\right).\end{aligned}\]
If $0 < \delta < 2$, the sum here satisfies
\[\begin{aligned} \sum\limits_{n=1}^{t} \frac{1}{n^{\frac{\delta}{2}}} &= O\left(t^{1 - \frac{\delta}{2}}\right) \\ &= o(t);\end{aligned}\]
for $\delta \geq 2$ we have a fortiori
\[\sum\limits_{n=1}^{t} \frac{1}{n^{\frac{\delta}{2}}} = o(t).\]
Hence in any case
\[f(\sigma + ti) = o(t).\]

\Pg{772}\textbf{Second lemma:} {\itshape If
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}\]
converges for $\sigma > \alpha$, then for every fixed $\sigma > \alpha$ the limit
\[\lim\limits_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\sigma + ti)dt\]
exists and is $= a_1$.\par}

\textbf{Proof:} Since $f(s)$ converges uniformly on the straight segment from $\sigma - \omega i$ to $\sigma + \omega i$ $(\omega > 0)$, we have
\[\begin{aligned} \int\limits_{-\omega}^{\omega} f(\sigma + ti)dt &= \sum\limits_{n=1}^{\infty} \int\limits_{-\omega}^{\omega} a_n \frac{dt}{n^{\sigma + ti}} \\ &= \sum\limits_{n=1}^{\infty} \frac{a_n}{n^{\sigma}} \int\limits_{-\omega}^{\omega} e^{-ti \log n} dt.\end{aligned}\]
Here for $n = 1$ we have
\[\begin{aligned} \int\limits_{-\omega}^{\omega} e^{-ti \log n} dt &= \int\limits_{-\omega}^{\omega} dt \\ &= 2\omega,\end{aligned}\]
and for $n > 1$,
\[\begin{aligned} \int\limits_{-\omega}^{\omega} e^{-ti \log n} dt &= \frac{e^{-\omega i \log n} - e^{\omega i \log n}}{-i \log n} \\ &= \frac{i}{\log n} \left(\frac{1}{n^{\omega i}} - \frac{1}{n^{-\omega i}}\right),\end{aligned}\]
so
\[\int\limits_{-\omega}^{\omega} f(\sigma + ti)dt = 2a_1\omega + i \sum\limits_{n=2}^{\infty} \frac{a_n}{n^{\sigma + \omega i} \log n} - i \sum\limits_{n=2}^{\infty} \frac{a_n}{n^{\sigma - \omega i} \log n}.\]
Now
\[\sum\limits_{n=2}^{\infty} \frac{a_n}{n^s \log n}\]
is a Dirichlet series convergent for $\sigma > \alpha$; so by the preceding lemma, for our particular $\sigma$, as $\omega$ increases,
\[\sum\limits_{n=2}^{\infty} \frac{a_n}{n^{\sigma + \omega i} \log n} = o(\omega),\]
\Pg{773}and by symmetry\footnote{$\sum\limits_{n=2}^{\infty} \frac{a_n}{n^{\sigma - \omega i} \log n}$ is the complex conjugate of $\sum\limits_{n=2}^{\infty} \frac{\bar{a}_n}{n^{\sigma + \omega i} \log n}$, and $\sum\limits_{n=2}^{\infty} \frac{\bar{a}_n}{n^s \log n}$ also converges for $\sigma > \alpha$. Of course, under the hypotheses of the first lemma, one could also prove directly from the start that
\[f(\sigma - ti) = o(t).\]
} we have
\[\sum\limits_{n=2}^{\infty} \frac{a_n}{n^{\sigma - \omega i} \log n} = o(\omega),\]
hence
\[\begin{aligned} \int\limits_{-\omega}^{\omega} f(\sigma + ti)dt &= 2a_1\omega + o(\omega), \\ \lim\limits_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\sigma + ti)dt &= a_1.\end{aligned}\]

\textbf{Consequence:} {\itshape If for some $\sigma > \alpha$ the limit
\[\lim\limits_{t = \infty} f(\sigma \pm ti) = L\]
exists, then
\[L = a_1.\]
\par}

Indeed, in that case
\[\lim\limits_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\sigma + ti)dt = L.\]

\Sect{220}{§~220.\SourceMark{220}}{Proof that the product of two Dirichlet series of type $\lambda_n = \log n$ that converge in a half-plane does not always converge in the same half-plane.}{§ 220. Proof that the product of two Dirichlet series of type λn = log n that converge in a half-plane does not always converge in the same half-plane.}

We consider in particular the series
\[(1 - 2^{1-s})\zeta(s) = 1 - \frac{1}{2^s} + \frac{1}{3^s} - \frac{1}{4^s} + \cdots,\]
which converges for $\sigma > 0$, and may reason as follows: If it is true that two convergent Dirichlet series of type $\lambda_n = \log n$ may be multiplied in the region of convergence, then arbitrarily many may be multiplied there, so that, for example, any one of them may be raised to the 8th power; thus, in particular, if we set
\[((1 - 2^{1-s})\zeta(s))^8 = f(s),\]
\Pg{774}this Dirichlet series would converge for $\sigma > 0$, and so by the first lemma of \Go{\Here-s-219}{§~219} we would have
\[\begin{aligned} f\left(\frac{1}{4} + ti\right) &= o(t) \\ &= O(t), \\ \left(1 - 2^{\frac{3}{4} - ti}\right) \zeta\left(\frac{1}{4} + ti\right) &= O\left(t^{\frac{1}{8}}\right);\end{aligned}\]
since
\[\left| 1 - 2^{\frac{3}{4} - ti} \right| \geq 2^{\frac{3}{4}} - 1,\]
it would follow that
\FA{220-1}\[\zeta\left(\frac{1}{4} + ti\right) = O\left(t^{\frac{1}{8}}\right). \tag{1}\]

Now
\[\zeta(1 - s) = \frac{2}{(2\pi)^s} \Gamma(s) \cos \frac{s\pi}{2} \zeta(s),\]
so on substituting
\[s = \frac{1}{4} + ti\]
we have
\[\zeta\left(\frac{3}{4} - ti\right) = \frac{2}{(2\pi)^{\frac{1}{4} + ti}} \Gamma\left(\frac{1}{4} + ti\right) \cos\left(\frac{\pi}{2}\left(\frac{1}{4} + ti\right)\right) \zeta\left(\frac{1}{4} + ti\right).\]
Here
\[\frac{2}{(2\pi)^{\frac{1}{4} + ti}} = O(1),\]
and by the lemma of \Go{\Here-s-218}{§~218},
\[\Gamma\left(\frac{1}{4} + ti\right) = O\left(e^{-\frac{\pi}{2}t} t^{-\frac{1}{4}}\right);\]
we also have
\[\begin{aligned} \cos\left(\frac{\pi}{2}\left(\frac{1}{4} + ti\right)\right) &= \frac{1}{2}\left(e^{-\frac{\pi}{2}t + \frac{\pi}{8}i} + e^{\frac{\pi}{2}t - \frac{\pi}{8}i}\right) \\ &= O\left(e^{\frac{\pi}{2}t}\right)\end{aligned}\]
and --- per absurdum --- by \FR{220-1}{(1)},
\[\zeta\left(\frac{1}{4} + ti\right) = O\left(t^{\frac{1}{8}}\right).\]
Thus we would have
\[\zeta\left(\frac{3}{4} - ti\right) = O\left(t^{-\frac{1}{8}}\right),\]
\Pg{775}and hence also
\[\zeta\left(\frac{3}{4} + ti\right) = O\left(t^{-\frac{1}{8}}\right),\]
\[\lim_{t = \infty} \zeta\left(\frac{3}{4} \pm ti\right) = 0,\]
and, on setting
\[(1 - 2^{1-s})\zeta(s) = g(s),\]
\[\lim_{t = \infty} g\left(\frac{3}{4} \pm ti\right) = 0.\]

By the consequence at the end of the \Go{\Here-s-219}{preceding section}, the first coefficient in $g(s)$ would therefore have to be $0$, whereas it is $= 1$.

This proves that our assumption is inadmissible.

\OpenPart{part-24}{\Pg{776}Part Twenty-Four.}{A mean value theorem.}{Part Twenty-Four. A mean value theorem}

\setcounter{footnote}{0}\PaperStart{75}{74. The theorem in the region of absolute convergence.}
\PartTitle{Chapter Seventy-Four.}{The theorem in the region of absolute convergence.}

\Sect{221}{§~221.\SourceMark{221}}{Proof of the theorem.}{§ 221. Proof of the theorem.}

\AtKey{\Here-th-2269}\textbf{Theorem 29:} {\itshape Let
\[f(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
be absolutely convergent for $\sigma = \beta$ and
\[g(s) = \sum\limits_{n=1}^{\infty} c_n e^{-\lambda_n s}\]
for $\sigma = \gamma$; then the limit
\[\lim_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\beta + ti) g(\gamma - ti)\, dt\]
exists and its value is
\[= \sum\limits_{n=1}^{\infty} b_n c_n e^{-\lambda_n(\beta + \gamma)}.\]
\par}

This does not include the second lemma of \Go{\Here-s-219}{§~219}, but it does include the special case of that lemma for a $\sigma$ at which $f(s)$ is absolutely convergent; for all we need do in the statement of Theorem \Go{\Here-th-2269}{29} is take
\[\begin{aligned} f(s) &= \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}, \\ g(s) &= 1 \\ &= \frac{1}{1^s},\end{aligned}\]
\Pg{777}that is,
\[\begin{aligned} \lambda_n &= \log n, \\ b_n &= a_n, \\ c_1 &= 1, \\ c_n &= 0 \text{ for } n \geq 2.\end{aligned}\]

Incidentally, Theorem \Go{\Here-th-2269}{29} also covers the case where $\sigma = \beta$ or $\sigma = \gamma$ is the boundary line of absolute convergence, provided only that the series in question is absolutely convergent there.

\textbf{Proof:} In the double series
\[f(\beta + ti) g(\gamma - ti) = \sum\limits_{n=1}^{\infty} \sum\limits_{m=1}^{\infty} b_n c_m e^{-\lambda_n(\beta + ti)} e^{-\lambda_m(\gamma - ti)}\]
the sum of the absolute values converges, and does so uniformly for all $t$, since of course
\[|b_n c_m e^{-\lambda_n(\beta + ti)} e^{-\lambda_m(\gamma - ti)}| = |b_n| e^{-\lambda_n \beta} \cdot |c_m| e^{-\lambda_m \gamma}.\]
We may therefore write
\[f(\beta + ti) g(\gamma - ti) = \sum\limits_{n=1}^{\infty} b_n c_n e^{-\lambda_n(\beta + \gamma)} + \underset{n \gtrless m}{\sum\limits_{n=1}^{\infty} \sum\limits_{m=1}^{\infty}} b_n c_m e^{-\lambda_n \beta} e^{-\lambda_m \gamma} e^{(\lambda_m - \lambda_n)ti}\]
and, for $\omega > 0$, integrate term by term from $t = -\omega$ to $t = \omega$:
\[\begin{aligned} \int\limits_{-\omega}^{\omega} f(\beta + ti) g(\gamma - ti)\, dt = 2\omega &\sum\limits_{n=1}^{\infty} b_n c_n e^{-\lambda_n(\beta + \gamma)} \\ + &\underset{n \gtrless m}{\sum\limits_{n=1}^{\infty} \sum\limits_{m=1}^{\infty}} b_n c_m e^{-\lambda_n \beta} e^{-\lambda_m \gamma} \int\limits_{-\omega}^{\omega} e^{(\lambda_m - \lambda_n)ti}\, dt;\end{aligned}\]
hence by the formula
\[\begin{aligned} \int\limits_{-\omega}^{\omega} e^{(\lambda_m - \lambda_n)ti}\, dt &= \frac{1}{i(\lambda_m - \lambda_n)} \left(e^{(\lambda_m - \lambda_n)\omega i} - e^{-(\lambda_m - \lambda_n)\omega i}\right) \\ &= \frac{2 \sin(\omega(\lambda_m - \lambda_n))}{\lambda_m - \lambda_n},\end{aligned}\]
which holds for $n \gtrless m$, we have
\[\begin{aligned} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\beta + ti) g(\gamma - ti)\, dt = &\sum\limits_{n=1}^{\infty} b_n c_n e^{-\lambda_n(\beta + \gamma)} \\ + &\underset{n \gtrless m}{\sum\limits_{n=1}^{\infty} \sum\limits_{m=1}^{\infty}} b_n c_m e^{-\lambda_n \beta} e^{-\lambda_m \gamma} \frac{\sin(\omega(\lambda_m - \lambda_n))}{\omega(\lambda_m - \lambda_n)}.\end{aligned}\]
\Pg{778}The double series on the right is uniformly convergent for all $\omega > 0$, since we always have
\[\left| \frac{\sin(\omega(\lambda_m - \lambda_n))}{\omega(\lambda_m - \lambda_n)} \right| < 1\]
and
\[\sum\limits_{n=1}^{\infty} \sum\limits_{m=1}^{\infty} |b_n| e^{-\lambda_n \beta} |c_m| e^{-\lambda_m \gamma}\]
converges; further, because of the $\omega$ in the denominator, each term of the double series has limit $0$ for $\omega = \infty$; so the double series has limit $0$ for $\omega = \infty$, and, as asserted,
\[\lim_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\beta + ti) g(\gamma - ti)\, dt = \sum\limits_{n=1}^{\infty} b_n c_n e^{-\lambda_n(\beta + \gamma)}.\]

The left-hand side is in a sense the mean value of the function
\[f(\beta + ti) g(\gamma - ti)\]
for real $t$.

\Sect{222}{§~222.\SourceMark{222}}{Special cases of the theorem.}{§ 222. Special cases of the theorem.}

\AtKey{\Here-th-2275}\textbf{Theorem 30:} {\itshape Let
\[f(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
be absolutely convergent for $\sigma = \beta$ and $\sigma = \gamma$; then
\[\lim_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\beta + ti) f(\gamma - ti)\, dt = \sum\limits_{n=1}^{\infty} b_n^2 e^{-\lambda_n(\beta + \gamma)}.\]
\par}

\textbf{Proof:} In Theorem \Go{\Here-th-2269}{29} set
\[\begin{aligned} c_n &= b_n, \\ g(s) &= f(s).\end{aligned}\]

\AtKey{\Here-th-2277}\textbf{Theorem 31:} {\itshape Let
\[f(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
and
\[g(s) = \sum\limits_{n=1}^{\infty} c_n e^{-\lambda_n s}\]
\Pg{779}be absolutely convergent for $\sigma = \beta$; then
\[\lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\beta + ti) g(\beta - ti)\, dt = \sum\limits_{n=1}^{\infty} b_n c_n e^{-2\lambda_n \beta}.\]
\par}

\textbf{Proof:} In Theorem \Go{\Here-th-2269}{29} set
\[\gamma = \beta.\]

\AtKey{\Here-th-2279}\textbf{Theorem 32:} {\itshape Let
\[f(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
be absolutely convergent for $\sigma = \beta$. Then
\[\lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} |f(\beta + ti)|^2\, dt = \sum\limits_{n=1}^{\infty} |b_n|^2 e^{-2\lambda_n \beta}.\]
\par}

\textbf{Proof:} In Theorem \Go{\Here-th-2277}{31} set
\[c_n = \bar{b}_n;\]
this gives
\[\lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\beta + ti) g(\beta - ti)\, dt = \sum\limits_{n=1}^{\infty} b_n \bar{b}_n e^{-2\lambda_n \beta},\]
and hence, since
\[\begin{aligned} f(\beta + ti) g(\beta - ti) &= \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n(\beta + ti)} \sum\limits_{n=1}^{\infty} \bar{b}_n e^{-\lambda_n(\beta - ti)} \\ &= |f(\beta + ti)|^2,\end{aligned}\]
we have
\[\lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} |f(\beta + ti)|^2\, dt = \sum\limits_{n=1}^{\infty} |b_n|^2 e^{-2\lambda_n \beta}.\]

\textbf{Examples:} 1. If in Theorem \Go{\Here-th-2275}{30} we set
\[\begin{aligned} f(s) &= \frac{1}{\zeta(s)} \\ &= \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s},\end{aligned}\]
then for $\beta > 1$, $\gamma > 1$ we get
\[\begin{aligned} \lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \frac{1}{\zeta(\beta + ti)} \frac{1}{\zeta(\gamma - ti)}\, dt &= \sum\limits_{n=1}^{\infty} \frac{(\mu(n))^2}{n^{\beta+\gamma}} \\ &= \sum\limits_{q} \frac{1}{q^{\beta+\gamma}},\end{aligned}\]
\Pg{780}where $q$ runs through all square-free numbers, hence
\[\begin{aligned}{}&= \prod\limits_{p} \left(1 + \frac{1}{p^{\beta+\gamma}}\right) \\ &= \prod\limits_{p} \frac{1 - \frac{1}{p^{2(\beta+\gamma)}}}{1 - \frac{1}{p^{\beta+\gamma}}} \\ &= \frac{\zeta(\beta + \gamma)}{\zeta(2\beta + 2\gamma)},\end{aligned}\]
and in particular $(\gamma = \beta)$ for $\beta > 1$ we have
\[\lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \frac{1}{|\zeta(\beta + ti)|^2}\, dt = \frac{\zeta(2\beta)}{\zeta(4\beta)}.\]

2. If in Theorem \Go{\Here-th-2275}{30} we set
\[\begin{aligned} f(s) &= \frac{\zeta(2s)}{\zeta(s)} \\ &= \sum\limits_{n=1}^{\infty} \frac{\lambda(n)}{n^s},\end{aligned}\]
then for $\beta > 1$, $\gamma > 1$ we get
\[\begin{aligned} \lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \frac{\zeta(2\beta + 2ti)}{\zeta(\beta + ti)} \frac{\zeta(2\gamma - 2ti)}{\zeta(\gamma - ti)}\, dt &= \sum\limits_{n=1}^{\infty} \frac{(\lambda(n))^2}{n^{\beta+\gamma}} \\ &= \sum\limits_{n=1}^{\infty} \frac{1}{n^{\beta+\gamma}} \\ &= \zeta(\beta + \gamma),\end{aligned}\]
and in particular $(\gamma = \beta)$ for $\beta > 1$ we have
\[\lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \left|\frac{\zeta(2\beta + 2ti)}{\zeta(\beta + ti)}\right|^2 dt = \zeta(2\beta).\]

3. If in Theorem \Go{\Here-th-2275}{30} we set
\[\begin{aligned} f(s) &= \zeta(s) \\ &= \sum\limits_{n=1}^{\infty} \frac{1}{n^s},\end{aligned}\]
\Pg{781}then for $\beta > 1$, $\gamma > 1$ we get
\[\begin{aligned} \lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \zeta(\beta + ti) \zeta(\gamma - ti)\, dt &= \sum\limits_{n=1}^{\infty} \frac{1}{n^{\beta+\gamma}} \\ &= \zeta(\beta + \gamma),\end{aligned}\]
and in particular $(\gamma = \beta)$ for $\beta > 1$ we have
\[\lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} |\zeta(\beta + ti)|^2\, dt = \zeta(2\beta).\]

4. If, more generally, in Theorem \Go{\Here-th-2275}{30} we set
\[\begin{aligned} f(s) &= \zeta^{(\nu)}(s) \qquad (\nu = 0, 1, 2, \cdots) \\ &= \sum\limits_{n=1}^{\infty} \frac{(-1)^{\nu} \log^{\nu} n}{n^s},\end{aligned}\]
then for $\beta > 1$, $\gamma > 1$ and two values $\nu_1$, $\nu_2$ of $\nu$, equal or different, we get
\[\begin{aligned} \lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \zeta^{(\nu_1)}(\beta + ti) \zeta^{(\nu_2)}(\gamma - ti)\, dt &= \sum\limits_{n=1}^{\infty} \frac{(-1)^{\nu_1+\nu_2} \log^{\nu_1+\nu_2} n}{n^{\beta+\gamma}} \\ &= \zeta^{(\nu_1+\nu_2)}(\beta + \gamma),\end{aligned}\]
and in particular $(\nu_2 = \nu_1 = \nu, \gamma = \beta)$ for $\beta > 1$ we have
\[\lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} |\zeta^{(\nu)}(\beta + ti)|^2\, dt = \zeta^{(2\nu)}(2\beta).\]

\setcounter{footnote}{0}\PaperStart{76}{75. Sufficient conditions for the mean value theorem to hold outside the region of absolute convergence.}
\PartTitle{Chapter Seventy-Five.}{Sufficient conditions for the mean value theorem to hold outside the region of absolute convergence.}

\Sect{223}{§~223.\SourceMark{223}}{Lemmas.}{§ 223. Lemmas.}

The question now is under what hypotheses the law
\[\text{mean value of } f(\beta + ti) g(\gamma - ti) = \sum\limits_{n=1}^{\infty} b_n c_n e^{-\lambda_n(\beta+\gamma)}\]
\Pg{782}established by Theorem \Go{\Here-th-2269}{29} can be extended to the region of conditional convergence of one series or both.

In the investigations of this chapter I make the following restrictive assumption on the $\lambda_n$: For each $\delta > 0$ we have
\FA{223-1}\[\frac{1}{\lambda_{n+1} - \lambda_n} = O\left(e^{e^{\lambda_n \delta}}\right). \tag{1}\]
Thus the $\lambda_n$ are not to lie too close together.

For
\[\lambda_n = \log n,\]
that is, for Dirichlet series in the narrower sense, this restriction \FR{223-1}{(1)} is certainly satisfied, since in that case
\[\begin{aligned} \frac{1}{\lambda_{n+1} - \lambda_n} &= \frac{1}{\log\left(1 + \frac{1}{n}\right)} \\ &= O(n) \\ &= O(e^{\log n}) \\ &= o\left(e^{n^{\delta}}\right).\end{aligned}\]

To get our bearings, let us first establish a property of such sequences $\lambda_n$.

\AtKey{\Here-th-2291}\textbf{Lemma 1:} {\itshape For fixed $\varepsilon > 0$ and as $m$ increases through integral values, we have
\[\int\limits_{\lambda_1}^{\lambda_{m-1}} \frac{e^{-u\varepsilon}}{\lambda_m - u} du = O(1)\]
and
\[\int\limits_{\lambda_{m+1}}^{\infty} \frac{e^{-u\varepsilon}}{u - \lambda_m} du = O(1).\]
\par}

\textbf{Proof:} The convergence of the integral extending to $u = \infty$ is evident.

1. Choose the number $m$ large enough from the outset that
\[\lambda_{m-1} - 1 \geq \lambda_1.\]
Then
\[\begin{aligned} \int\limits_{\lambda_1}^{\lambda_{m-1}} \frac{e^{-u\varepsilon}}{\lambda_m - u} du &= \int\limits_{\lambda_1}^{\lambda_{m-1}-1} \frac{e^{-u\varepsilon}}{\lambda_m - u} du + \int\limits_{\lambda_{m-1}-1}^{\lambda_{m-1}} \frac{e^{-u\varepsilon}}{\lambda_m - u}\, du \\ &< \frac{1}{\lambda_m - \lambda_{m-1} + 1} \int\limits_{\lambda_1}^{\lambda_{m-1}-1} e^{-u\varepsilon}\, du + e^{-(\lambda_{m-1}-1)\varepsilon} \int\limits_{\lambda_{m-1}-1}^{\lambda_{m-1}} \frac{du}{\lambda_m - u}\end{aligned}\]
\Pg{783}\[\begin{aligned}{}&<\int\limits_{\lambda_1}^{\infty}e^{-u\varepsilon}du+e^{\varepsilon}e^{-\lambda_{m-1}\varepsilon}\log\frac{\lambda_m-\lambda_{m-1}+1}{\lambda_m-\lambda_{m-1}}\\ &=\frac{1}{\varepsilon}e^{-\lambda_1\varepsilon}+e^{\varepsilon}e^{-\lambda_{m-1}\varepsilon}\log\left(1+\frac{1}{\lambda_m-\lambda_{m-1}}\right).\end{aligned}\]
Now by \FR{223-1}{(1)} we have
\[\frac{1}{\lambda_m-\lambda_{m-1}}=O\left(e^{e^{\lambda_{m-1}\varepsilon}}\right),\]
so
\[\begin{aligned} 1+\frac{1}{\lambda_m-\lambda_{m-1}}&=O\left(e^{e^{\lambda_{m-1}\varepsilon}}\right),\\ \log\left(1+\frac{1}{\lambda_m-\lambda_{m-1}}\right)&=O\left(e^{\lambda_{m-1}\varepsilon}\right).\end{aligned}\]
Hence
\[\begin{aligned} \int\limits_{\lambda_1}^{\lambda_{m-1}}\frac{e^{-u\varepsilon}}{\lambda_m-u}du&=O(1)+O\left(e^{-\lambda_{m-1}\varepsilon}\right)O\left(e^{\lambda_{m-1}\varepsilon}\right)\\ &=O(1).\end{aligned}\]

2. We have
\[\begin{aligned} \int\limits_{\lambda_{m+1}}^{\infty}\frac{e^{-u\varepsilon}}{u-\lambda_m}du&=\int\limits_{\lambda_{m+1}}^{\lambda_{m+1}+1}\frac{e^{-u\varepsilon}}{u-\lambda_m}du+\int\limits_{\lambda_{m+1}+1}^{\infty}\frac{e^{-u\varepsilon}}{u-\lambda_m}du\\ &<e^{-\lambda_{m+1}\varepsilon}\int\limits_{\lambda_{m+1}}^{\lambda_{m+1}+1}\frac{du}{u-\lambda_m}+\frac{1}{\lambda_{m+1}-\lambda_m+1}\int\limits_{\lambda_{m+1}+1}^{\infty}e^{-u\varepsilon}du\\ &<e^{-\lambda_{m+1}\varepsilon}\log\frac{\lambda_{m+1}-\lambda_m+1}{\lambda_{m+1}-\lambda_m}+\int\limits_{\lambda_1}^{\infty}e^{-u\varepsilon}du\\ &=e^{-\lambda_{m+1}\varepsilon}\log\left(1+\frac{1}{\lambda_{m+1}-\lambda_m}\right)+O(1)\\ &=O\left(e^{-\lambda_{m+1}\varepsilon}e^{\lambda_m\varepsilon}\right)+O(1)\\ &=O(1).\end{aligned}\]

We will also soon need the following:

\AtKey{\Here-th-2296}\textbf{Lemma 2:} {\itshape For $\omega>0$, $z\gtrless 0$, we have
\[\left|\int\limits_{-\omega}^{\omega}tie^{zti}dt\right|<\frac{4\omega}{|z|}.\]
\par}

\Pg{784}\textbf{Proof:}
\[\begin{aligned} \int tie^{zti}dt&=t\frac{e^{zti}}{z}-\frac{1}{z}\int e^{zti}dt,\\ \int\limits_{-\omega}^{\omega}tie^{zti}dt&=\omega\frac{e^{z\omega i}+e^{-z\omega i}}{z}-\frac{1}{z}\int\limits_{-\omega}^{\omega}e^{zti}dt,\\ \left|\int\limits_{-\omega}^{\omega}tie^{zti}dt\right|&<\omega\frac{2}{|z|}+\frac{1}{|z|}2\omega\\ &=\frac{4\omega}{|z|}.\end{aligned}\]

\Sect{224}{§~224.\SourceMark{224}}{Preliminary theorems on Dirichlet series.}{§ 224. Preliminary theorems on Dirichlet series.}

Let us now give some preliminary theorems on Dirichlet series, in all of which the $\lambda_n$ are to satisfy condition \FR{223-1}{(1)} of \Go{\Here-s-223}{§~223} above.\footnote{Incidentally, this condition is not yet used in Theorems \Go{\Here-th-2300}{33} and \Go{\Here-th-2304}{34}. If
\[\limsup\limits_{n=\infty}\frac{\log n}{\lambda_n}=l\]
is finite, $\tau$ in Theorem \Go{\Here-th-2300}{33} can in any case be any number $\geq l$.}

\AtKey{\Here-th-2300}\textbf{Theorem 33:} {\itshape Let
\[f(s)=\sum\limits_{n=1}^{\infty}b_ne^{-\lambda_ns}\]
be convergent for $\sigma>\alpha$ and absolutely convergent for $\sigma>\alpha+\tau$, where $\tau>0$. Let a fixed number $\delta>0$ be given. Then for
\[\alpha+\delta\leq\sigma\leq\alpha+\tau+\delta\]
we have, uniformly,
\[\begin{aligned} f(s)&=f(\sigma+ti)\\ &=O\left(|t|^{1-\frac{\sigma-\alpha-\delta}{\tau}}\right),\end{aligned}\]
the estimate applying as $t$ tends to positive or negative infinity.\par}

Put another way: For $\alpha+\delta\leq\sigma\leq\alpha+\tau+\delta$, $|t|\geq 1$, the quotient
\[\frac{|f(s)|}{|t|^{1-\frac{\sigma-\alpha-\delta}{\tau}}}\]
\Pg{785}lies below an absolutely constant bound, that is, one independent of $\sigma$ and $t$.

\textbf{Proof:} Of course, the theorem needs a proof only if the series is not already absolutely convergent for $\sigma>\alpha$. Let
\[y=y(t)\]
be the integer, tending to infinity as $|t|\geq e^{\lambda_1\tau}$ increases continuously, defined by
\FA{224-1}\[\lambda_y\leq\frac{\log|t|}{\tau}<\lambda_{y+1}.\tag{1}\]

If we set
\[\sum\limits_{\nu=1}^{n}b_{\nu}e^{-\lambda_{\nu}\left(\alpha+\frac{\delta}{2}\right)}=S(n),\]
so that by hypothesis
\[S(n)=O(1),\]
then for $\sigma\geq\alpha+\delta$ we get
\[\begin{aligned} f(s)&=\sum\limits_{n=1}^{y}b_ne^{-\lambda_n(\sigma+ti)}+\sum\limits_{n=y+1}^{\infty}(S(n)-S(n-1))e^{-\lambda_n\left(\sigma-\alpha-\frac{\delta}{2}+ti\right)}\\ &=\sum\limits_{n=1}^{y}b_ne^{-\lambda_n(\sigma+ti)}+\sum\limits_{n=y+1}^{\infty}S(n)\left(e^{-\lambda_n\left(\sigma-\alpha-\frac{\delta}{2}+ti\right)}-e^{-\lambda_{n+1}\left(\sigma-\alpha-\frac{\delta}{2}+ti\right)}\right)\\ &\qquad-S(y)e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}+ti\right)}\\ &=\sum\limits_{n=1}^{y}b_ne^{-\lambda_n(\sigma+ti)}+\left(\sigma-\alpha-\frac{\delta}{2}+ti\right)\sum\limits_{n=y+1}^{\infty}S(n)\int\limits_{\lambda_n}^{\lambda_{n+1}}e^{-u\left(\sigma-\alpha-\frac{\delta}{2}+ti\right)}du\\ &\qquad-S(y)e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}+ti\right)},\\ |f(s)|&\leq\sum\limits_{n=1}^{y}|b_n|e^{-\lambda_n\sigma}+\left|\sigma-\alpha-\frac{\delta}{2}+ti\right|\sum\limits_{n=y+1}^{\infty}|S(n)|\int\limits_{\lambda_n}^{\lambda_{n+1}}e^{-u\left(\sigma-\alpha-\frac{\delta}{2}\right)}du\\ &\qquad+|S(y)|e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}\right)}.\end{aligned}\]
Thus for
\[\alpha+\delta\leq\sigma\leq\alpha+\tau+\delta\]
we have, \Pg{786}uniformly,
\[\begin{aligned} f(s)&=O\sum\limits_{n=1}^{y}|b_n|e^{-\lambda_n\sigma}+O\left(|t|\int\limits_{\lambda_{y+1}}^{\infty}e^{-u\left(\sigma-\alpha-\frac{\delta}{2}\right)}du\right)+O\left(e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}\right)}\right)\\ &=O\sum\limits_{n=1}^{y}|b_n|e^{-\lambda_n(\alpha+\tau+\delta)}e^{\lambda_n(\alpha+\tau+\delta-\sigma)}+O\left(|t|\frac{e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}\right)}}{\sigma-\alpha-\frac{\delta}{2}}\right)\\ &\qquad+O\left(e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}\right)}\right)\\ &=O\left(e^{\lambda_y(\alpha+\tau+\delta-\sigma)}\sum\limits_{n=1}^{y}|b_n|e^{-\lambda_n(\alpha+\tau+\delta)}\right)+O\left(|t|\frac{e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}\right)}}{\frac{\delta}{2}}\right)\\ &\qquad+O\left(e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}\right)}\right)\\ &=O\left(e^{\lambda_y(\alpha+\tau+\delta-\sigma)}\sum\limits_{n=1}^{\infty}|b_n|e^{-\lambda_n(\alpha+\tau+\delta)}\right)+O\left(|t|e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}\right)}\right)\\ &\qquad+O\left(e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}\right)}\right)\\ &=O\left(e^{\lambda_y(\alpha+\tau+\delta-\sigma)}\right)+O\left(|t|e^{-\lambda_{y+1}\left(\sigma-\alpha-\frac{\delta}{2}\right)}\right)\\ &=O\left(e^{\lambda_y(\alpha+\tau+\delta-\sigma)}\right)+O\left(|t|e^{-\lambda_{y+1}(\sigma-\alpha-\delta)}\right),\end{aligned}\]
and hence by \FR{224-1}{(1)},
\[\begin{aligned} f(s)&=O\left(e^{\frac{\log|t|}{\tau}(\alpha+\tau+\delta-\sigma)}\right)+O\left(|t|e^{-\frac{\log|t|}{\tau}(\sigma-\alpha-\delta)}\right)\\ &=O\left(|t|^{\frac{\alpha+\tau+\delta-\sigma}{\tau}}\right)+O\left(|t|^{1-\frac{\sigma-\alpha-\delta}{\tau}}\right)\\ &=O\left(|t|^{1-\frac{\sigma-\alpha-\delta}{\tau}}\right),\end{aligned}\]
which was to be proved.

\AtKey{\Here-th-2304}\textbf{Theorem 34:} {\itshape Let the series
\[f(s)=\sum\limits_{n=1}^{\infty}b_ne^{-\lambda_ns}\]
\Pg{787}be convergent for $\sigma > \alpha$, and let $\beta$ be $> \alpha$ and fixed. Then there are two positive quantities $\delta$ and $A$ such that for all integers $n \geq 1$ we have
\[\left| \sum\limits_{\nu=n}^{\infty} b_\nu e^{-\lambda_\nu \beta} \right| < A e^{-\lambda_n \delta}.\]
\par}

\textbf{Proof:} Let
\[\sum\limits_{n=1}^{\infty} v_n\]
be any convergent series; if for $\nu = 1, 2, \cdots$ we set
\[\sum\limits_{n=\nu}^{\infty} v_n = V_\nu,\]
then
\[\lim\limits_{\nu=\infty} V_\nu = 0\]
and for all $\nu = 1, 2, \cdots$ we have
\[|V_\nu| < B,\]
where $B$ is independent of $\nu$. Let
\[\varepsilon_1 > \varepsilon_2 > \cdots > \varepsilon_\nu > \varepsilon_{\nu+1} > \cdots > 0;\]
then
\[\begin{aligned} \sum\limits_{\nu=n}^{\infty} v_\nu \varepsilon_\nu &= \sum\limits_{\nu=n}^{\infty} (V_\nu - V_{\nu+1}) \varepsilon_\nu \\ &= \sum\limits_{\nu=n+1}^{\infty} V_\nu (\varepsilon_\nu - \varepsilon_{\nu-1}) + V_n \varepsilon_n, \\ \left| \sum\limits_{\nu=n}^{\infty} v_\nu \varepsilon_\nu \right| &< B \sum\limits_{\nu=n+1}^{\infty} (\varepsilon_{\nu-1} - \varepsilon_\nu) + B \varepsilon_n \\ &\leq 2 B \varepsilon_n.\end{aligned}\]

Applying this to
\[\begin{aligned} v_n &= b_n e^{-\lambda_n \frac{\beta+\alpha}{2}}, \\ \varepsilon_n &= e^{-\lambda_n \frac{\beta-\alpha}{2}}\end{aligned}\]
proves the assertion of the theorem; for if we set
\[\delta = \frac{\beta-\alpha}{2},\]
then
\[\varepsilon_n = e^{-\lambda_n \delta}.\]

\AtKey{\Here-th-2307}\Pg{788}\textbf{Theorem 35:} {\itshape Let the series
\[f(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
be convergent for $\sigma > \alpha$; let $\beta$ be $> \alpha$ and fixed. Then for integral $m \geq 1$ we have
\[\lim\limits_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} e^{\lambda_m ti} f(\beta + ti)\, dt = b_m e^{-\lambda_m \beta},\]
and the expression after the limit sign converges to its limit uniformly for all integral $m \geq 1$.\par}

\textbf{Proof:} Set
\[\sum\limits_{\nu=n}^{\infty} b_\nu e^{-\lambda_\nu \beta} = K(n),\]
and choose two positive quantities $A$, $\delta$ according to Theorem \Go{\Here-th-2304}{34} so that we always have
\FA{224-2}\[|K(n)| < A e^{-\lambda_n \delta}. \tag{2}\]

For integers $v$, $w$, with $w \geq v \geq 1$, we get
\[\begin{aligned} \sum\limits_{n=v}^{w} b_n e^{-\lambda_n(\beta+ti)} &= \sum\limits_{n=v}^{w} \bigl(K(n) - K(n+1)\bigr) e^{-\lambda_n ti} \\ &= \sum\limits_{n=v+1}^{w} K(n) \bigl(e^{-\lambda_n ti} - e^{-\lambda_{n-1} ti}\bigr) + K(v) e^{-\lambda_v ti} - K(w+1) e^{-\lambda_w ti} \\ &= -\sum\limits_{n=v+1}^{w} K(n)\, ti \int\limits_{\lambda_{n-1}}^{\lambda_n} e^{-uti}\, du + K(v) e^{-\lambda_v ti} - K(w+1) e^{-\lambda_w ti}.\end{aligned}\]
Multiplying by $e^{\lambda_m ti}$ and integrating with respect to $t$ from $-\omega$ to $\omega$, where $\omega > 0$, gives
\FA{224-3}\[\left\{ \begin{aligned} \int\limits_{-\omega}^{\omega} e^{\lambda_m ti} \sum\limits_{n=v}^{w} b_n e^{-\lambda_n(\beta+ti)}\, dt = {} & -\sum\limits_{n=v+1}^{w} K(n) \int\limits_{\lambda_{n-1}}^{\lambda_n} du \int\limits_{-\omega}^{\omega} ti e^{(\lambda_m-u)ti}\, dt \\ & + K(v) \int\limits_{-\omega}^{\omega} e^{(\lambda_m-\lambda_v)ti}\, dt - K(w+1) \int\limits_{-\omega}^{\omega} e^{(\lambda_m-\lambda_w)ti}\, dt. \end{aligned} \right.. \tag{3}\]

Now assume that $m$ does not belong to the interval from $v$ (incl.) to $w$ (incl.), that is, that either $m < v$ or $m > w$. Then in every integral in the sum on the right we certainly have
\[\lambda_m - u \neq 0;\]
\Pg{789}by Lemma \Go{\Here-th-2480}{2} of the \Go{\Here-s-223}{preceding section}, the absolute value of the general term of that sum (which is zero if $w = v$, that is, occurs only for $w > v$) is therefore
\[\begin{aligned}{}&\leq |K(n)| \int\limits_{\lambda_{n-1}}^{\lambda_n} du \left| \int\limits_{-\omega}^{\omega} ti e^{(\lambda_m-u)ti}\, dt \right| \\ &\leq |K(n)| \int\limits_{\lambda_{n-1}}^{\lambda_n} du\, \frac{4\omega}{|\lambda_m - u|} \\ &= 4 |K(n)|\, \omega \int\limits_{\lambda_{n-1}}^{\lambda_n} \frac{du}{|\lambda_m - u|};\end{aligned}\]
the absolute value of each of the last two integrals in \FR{224-3}{(3)} is
\[\begin{aligned}{}&\leq \int\limits_{-\omega}^{\omega} dt \\ &= 2\omega.\end{aligned}\]
Thus
\[\left| \int\limits_{-\omega}^{\omega} e^{\lambda_m ti} \sum\limits_{n=v}^{w} b_n e^{-\lambda_n(\beta+ti)}\, dt \right| \leq 4\omega \sum\limits_{n=v+1}^{w} |K(n)| \int\limits_{\lambda_{n-1}}^{\lambda_n} \frac{du}{|\lambda_m - u|} + 2 |K(v)|\, \omega + 2 |K(w+1)|\, \omega,\]
and hence by \FR{224-2}{(2)},
\FA{224-4}\[\begin{aligned} \left| \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} e^{\lambda_m ti} \sum\limits_{n=v}^{w} b_n e^{-\lambda_n(\beta+ti)}\, dt \right| &< 2A \sum\limits_{n=v+1}^{w} e^{-\lambda_n \delta} \int\limits_{\lambda_{n-1}}^{\lambda_n} \frac{du}{|\lambda_m - u|} + A e^{-\lambda_v \delta} + A e^{-\lambda_{w+1} \delta} \\ &< 2A e^{-\lambda_{v+1} \frac{\delta}{2}} \sum\limits_{n=v+1}^{w} e^{-\lambda_n \frac{\delta}{2}} \int\limits_{\lambda_{n-1}}^{\lambda_n} \frac{du}{|\lambda_m - u|} + 2A e^{-\lambda_v \delta} \\ &\leq 2A e^{-\lambda_v \frac{\delta}{2}} \sum\limits_{n=v+1}^{w} \int\limits_{\lambda_{n-1}}^{\lambda_n} \frac{e^{-u \frac{\delta}{2}}\, du}{|\lambda_m - u|} + 2A e^{-\lambda_v \delta} \\ &= 2A e^{-\lambda_v \frac{\delta}{2}} \int\limits_{\lambda_v}^{\lambda_w} \frac{e^{-u \frac{\delta}{2}}\, du}{|\lambda_m - u|} + 2A e^{-\lambda_v \delta}.\end{aligned} \tag{4}\]
Now, since by assumption we do not have
\[v \leq m \leq w,\]
we \Pg{790}have
\[\int\limits_{\lambda_v}^{\lambda_w} \frac{e^{-u \frac{\delta}{2}}\, du}{|\lambda_m - u|} \leq \int\limits_{\lambda_1}^{\lambda_{m-1}} \frac{e^{-u \frac{\delta}{2}}}{\lambda_m - u}\, du + \int\limits_{\lambda_{m+1}}^{\infty} \frac{e^{-u \frac{\delta}{2}}}{u - \lambda_m}\, du,\]
where if $m = 1$ the first integral on the right means $0$; thus by Lemma \Go{\Here-th-2478}{1} of the \Go{\Here-s-223}{preceding section},
\FA{224-5}\[\int\limits_{\lambda_v}^{\lambda_w} \frac{e^{-u \frac{\delta}{2}}\, du}{|\lambda_m - u|} < A_1, \tag{5}\]
where $A_1$ is independent of $m$, $v$, $w$. So \FR{224-4}{(4)} and \FR{224-5}{(5)} give
\FA{224-6}\[\begin{aligned} \left| \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} e^{\lambda_m ti} \sum\limits_{n=v}^{w} b_n e^{-\lambda_n(\beta+ti)}\, dt \right| &< 2 A A_1 e^{-\lambda_v \frac{\delta}{2}} + 2A e^{-\lambda_v \delta} \\ &\leq A_2 e^{-\lambda_v \frac{\delta}{2}},\end{aligned} \tag{6}\]
where $A_2$ is independent of $\omega$, $m$, $v$, $w$, provided only that we do not have
\[v \leq m \leq w.\]

This relation \FR{224-6}{(6)} also holds for $w = \infty$, provided only that we do not have
\[v \leq m,\]
that is, provided
\[m < v;\]
for since
\[\sum\limits_{n=v}^{\infty} b_n e^{-\lambda_n(\beta+ti)}\]
converges uniformly for $-\omega \leq t \leq \omega$, we have
\[\frac{1}{2\omega} \int\limits_{-\omega}^{\omega} e^{\lambda_m ti} \sum\limits_{n=v}^{\infty} b_n e^{-\lambda_n(\beta+ti)}\, dt = \lim\limits_{w=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} e^{\lambda_m ti} \sum\limits_{n=v}^{w} b_n e^{-\lambda_n(\beta+ti)}\, dt,\]
and hence
\FA{224-7}\[\left| \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} e^{\lambda_m ti} \sum\limits_{n=v}^{\infty} b_n e^{-\lambda_n(\beta+ti)}\, dt \right| \leq A_2 e^{-\lambda_v \frac{\delta}{2}}. \tag{7}\]

Let $r$ and $m$ be positive integers; then
\FA{224-8}\[f(\beta + ti) - b_m e^{-\lambda_m(\beta+ti)} = \sum\limits_{\substack{n=1 \\ n \gtrless m}}^{r-1} b_n e^{-\lambda_n(\beta+ti)} + \sum\limits_{\substack{n=r \\ n \gtrless m}}^{\infty} b_n e^{-\lambda_n(\beta+ti)}, \tag{8}\]
\Pg{791}where the term $n=m$ is omitted from the first or the second sum according as $m<r$ or $m\geq r$. The segment from $r$ to $\infty$, with $m$ left out if it belongs to the segment, is, for $m<r$, the whole interval from $r$ to $\infty$; for $m=r$, the whole interval from $r+1$ to $\infty$; and for $m>r$, the finite segment from $r$ to $m-1$ plus the whole interval from $m+1$ to $\infty$, which begins after $r$; thus in every case \FR{224-6}{(6)} and \FR{224-7}{(7)} give
\FA{224-9}\[\left|\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}e^{\lambda_m ti}\sum\limits_{\substack{n=r\\ n\gtrless m}}^{\infty}b_n e^{-\lambda_n(\beta+ti)}\,dt\right|\leq 2A_2 e^{-\lambda_r\frac{\delta}{2}}. \tag{9}\]

On the other hand,
\FA{224-10}\[\begin{aligned}\left|\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}e^{\lambda_m ti}\sum\limits_{\substack{n=1\\ n\gtrless m}}^{r-1}b_n e^{-\lambda_n(\beta+ti)}\,dt\right|&=\frac{1}{2\omega}\left|\sum\limits_{\substack{n=1\\ n\gtrless m}}^{r-1}b_n e^{-\lambda_n\beta}\int\limits_{-\omega}^{\omega}e^{(\lambda_m-\lambda_n)ti}\,dt\right|\\ &\leq\frac{1}{\omega}\sum\limits_{\substack{n=1\\ n\gtrless m}}^{r-1}|b_n|e^{-\lambda_n\beta}\frac{|\sin(\omega(\lambda_m-\lambda_n))|}{|\lambda_m-\lambda_n|}\\ &\leq\frac{1}{\omega}\sum\limits_{\substack{n=1\\ n\gtrless m}}^{r-1}|b_n|e^{-\lambda_n\beta}\frac{1}{|\lambda_m-\lambda_n|}.\end{aligned} \tag{10}\]
Let $\eta_r$ denote the least of the differences
\[\lambda_2-\lambda_1,\ \lambda_3-\lambda_2,\ \cdots,\ \lambda_r-\lambda_{r-1};\]
then in each term on the right of \FR{224-10}{(10)} we have
\[\frac{1}{|\lambda_m-\lambda_n|}\leq\frac{1}{\eta_r},\]
so
\FA{224-11}\[\left|\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}e^{\lambda_m ti}\sum\limits_{\substack{n=1\\ n\gtrless m}}^{r-1}b_n e^{-\lambda_n(\beta+ti)}\,dt\right|\leq\frac{1}{\omega}\frac{1}{\eta_r}\sum\limits_{n=1}^{r-1}|b_n|e^{-\lambda_n\beta}. \tag{11}\]

From \FR{224-8}{(8)}, \FR{224-9}{(9)}, and \FR{224-11}{(11)} we get
\FA{224-12}\[\begin{aligned}\left|\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}e^{\lambda_m ti}f(\beta+ti)\,dt-b_m e^{-\lambda_m\beta}\right|&=\left|\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}e^{\lambda_m ti}\left(f(\beta+ti)-b_m e^{-\lambda_m(\beta+ti)}\right)dt\right|\\ &\leq\frac{1}{\omega}\frac{1}{\eta_r}\sum\limits_{n=1}^{r-1}|b_n|e^{-\lambda_n\beta}+2A_2 e^{-\lambda_r\frac{\delta}{2}}.\end{aligned} \tag{12}\]

\Pg{792}Now let $\varepsilon$ be a given positive quantity. Choose $r=r(\varepsilon)$ so that
\[2A_2 e^{-\lambda_r\frac{\delta}{2}}<\frac{\varepsilon}{2};\]
then choose $\omega_0=\omega_0(\varepsilon)$ so that
\[\frac{1}{\omega_0}\frac{1}{\eta_r}\sum\limits_{n=1}^{r-1}|b_n|e^{-\lambda_n\beta}<\frac{\varepsilon}{2}.\]
Then \FR{224-12}{(12)} gives, for all $\omega\geq\omega_0(\varepsilon)$,
\[\begin{aligned}\left|\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}e^{\lambda_m ti}f(\beta+ti)\,dt-b_m e^{-\lambda_m\beta}\right|&<\frac{\varepsilon}{2}+\frac{\varepsilon}{2}\\ &=\varepsilon.\end{aligned}\]
Since the $\omega_0$ we have found is independent of $m$, Theorem \Go{\Here-th-2307}{35} is proved: We have
\[\lim\limits_{\omega=\infty}\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}e^{\lambda_m ti}f(\beta+ti)\,dt=b_m e^{-\lambda_m\beta},\]
uniformly for all $m$.

\AtKey{\Here-th-2316}\textbf{Theorem 36:} {\itshape Let the series
\[f(s)=\sum\limits_{n=1}^{\infty}b_n e^{-\lambda_n s}\]
be convergent for $s>\alpha$, and let $\beta$ be $>\alpha$. Let the series
\[g(s)=\sum\limits_{n=1}^{\infty}c_n e^{-\lambda_n s}\]
be absolutely convergent for $\sigma=\gamma$. Then
\[\lim\limits_{\omega=\infty}\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}f(\beta+ti)g(\gamma-ti)\,dt=\sum\limits_{n=1}^{\infty}b_n c_n e^{-\lambda_n(\beta+\gamma)}.\]
\par}

\textbf{Proof:} That the series
\[\sum\limits_{n=1}^{\infty}b_n c_n e^{-\lambda_n(\beta+\gamma)}\]
converges follows at once from
\[b_n e^{-\lambda_n\beta}=O(1)\]
and the assumed convergence of
\FA{224-13}\[\sum\limits_{n=1}^{\infty}|c_n|e^{-\lambda_n\gamma}. \tag{13}\]

\Pg{793}Now
\[f(\beta+ti)g(\gamma-ti)=\sum\limits_{m=1}^{\infty}c_m e^{-\lambda_m\gamma}e^{\lambda_m ti}f(\beta+ti),\]
so, since this series converges uniformly for $-\omega\leq t\leq\omega$, we have
\[\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}f(\beta+ti)g(\gamma-ti)\,dt=\sum\limits_{m=1}^{\infty}c_m e^{-\lambda_m\gamma}\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}e^{\lambda_m ti}f(\beta+ti)\,dt,\]
and hence
\FA{224-14}\[\left\{\begin{aligned}{}&\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}f(\beta+ti)g(\gamma-ti)\,dt-\sum\limits_{m=1}^{\infty}b_m c_m e^{-\lambda_m(\beta+\gamma)}\\ &=\sum\limits_{m=1}^{\infty}c_m e^{-\lambda_m\gamma}\left(\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}e^{\lambda_m ti}f(\beta+ti)\,dt-b_m e^{-\lambda_m\beta}\right).\end{aligned}\right.. \tag{14}\]

By Theorem \Go{\Here-th-2307}{35} we have, uniformly for all $m$,
\[\lim\limits_{\omega=\infty}\left(\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}e^{\lambda_m ti}f(\beta+ti)\,dt-b_m e^{-\lambda_m\beta}\right)=0.\]
Since \FR{224-13}{(13)} converges, the right-hand side of \FR{224-14}{(14)} therefore has limit $0$ for $\omega=\infty$, and Theorem \Go{\Here-th-2316}{36} is proved.

\Sect{225}{§~225.\SourceMark{225}}{Proof of the main theorem.}{§ 225. Proof of the main theorem.}

To avoid repetition in the proofs, I will first prove just the most complicated theorem of all and then deduce the more straightforward special cases from it.

\AtKey{\Here-th-2322}\textbf{Theorem 37:} {\itshape Let the series
\[f(s)=\sum\limits_{n=1}^{\infty}b_n e^{-\lambda_n s}\]
be convergent for $s>\alpha_1$ and absolutely convergent for $s>\alpha_1+\tau_1$, where $\tau_1>0$. Let the series
\[g(s)=\sum\limits_{n=1}^{\infty}c_n e^{-\lambda_n s}\]
be convergent for $s>\alpha_2$ and absolutely convergent for $s>\alpha_2+\tau_2$, where $\tau_2>0$.\par}

\Pg{794}{\itshape Suppose
\[\begin{gathered}\beta>\alpha_1,\\ \gamma>\alpha_2,\\ \frac{\beta-\alpha_1}{\tau_1}+\frac{\gamma-\alpha_2}{\tau_2}>1.\end{gathered}\]
Then
\[\lim\limits_{\omega=\infty}\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}f(\beta+ti)g(\gamma-ti)\,dt=\sum\limits_{n=1}^{\infty}b_n c_n e^{-\lambda_n(\beta+\gamma)}.\]
\par}

We may assume
\[\beta\leq\alpha_1+\tau_1\]
and
\[\gamma\leq\alpha_2+\tau_2,\]
since otherwise the assertion has already been proved by Theorem \Go{\Here-th-2316}{36}.

Further, since the hypotheses and the assertion are symmetric in $f(s)$ and $g(s)$, we may assume without loss of generality that
\[\tau_1\leq\tau_2.\]

Now choose a positive $\varepsilon$ so small that
\[\begin{aligned}\beta&>\alpha_1+\varepsilon,\\ \gamma&>\alpha_2+\varepsilon\end{aligned}\]
and
\FA{225-1}\[\frac{\beta-\alpha_1}{\tau_1}+\frac{\gamma-\alpha_2}{\tau_2}>1+\varepsilon\left(\frac{1}{\tau_1}+\frac{1}{\tau_2}\right). \tag{1}\]
From this it follows that
\[\begin{aligned}(\beta-\alpha_1)+(\gamma-\alpha_2)-\tau_1&=(\beta-\alpha_1)+(\gamma-\alpha_2)\frac{\tau_1}{\tau_2}-\tau_1+(\gamma-\alpha_2)\left(1-\frac{\tau_1}{\tau_2}\right)\\ &=\left(\frac{\beta-\alpha_1}{\tau_1}+\frac{\gamma-\alpha_2}{\tau_2}-1\right)\tau_1+(\gamma-\alpha_2)\left(1-\frac{\tau_1}{\tau_2}\right)\\ &>\varepsilon\left(1+\frac{\tau_1}{\tau_2}\right)+\varepsilon\left(1-\frac{\tau_1}{\tau_2}\right)\\ &=2\varepsilon.\end{aligned}\]
If we set
\[\begin{aligned}\alpha_1+\tau_1+\varepsilon&=\beta',\\ \beta-\alpha_1+\gamma-\tau_1-\varepsilon&=\gamma',\end{aligned}\]
these numbers satisfy the conditions
\[\begin{aligned}\beta'+\gamma'&=\beta+\gamma,\\ \beta'&>\alpha_1+\tau_1\\ &\geq\beta,\end{aligned}\]
\Pg{795}and $f(s)$ is absolutely convergent for $s = \beta'$, while, since
\FA{225-2}\[\begin{aligned} \gamma' &= (\beta - \alpha_1) + (\gamma - \alpha_2) - \tau_1 + \alpha_2 - \varepsilon \\ &> 2\varepsilon + \alpha_2 - \varepsilon \\ &= \alpha_2 + \varepsilon \\ &> \alpha_2,\end{aligned} \tag{2}\]
$g(s)$ is convergent for $s = \gamma'$ and beyond. So by Theorem \Go{\Here-th-2316}{36},
\[\begin{aligned} \lim_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\beta' + ti) g(\gamma' - ti)\, dt &= \sum\limits_{n=1}^{\infty} b_n c_n e^{-\lambda_n(\beta' + \gamma')} \\ &= \sum\limits_{n=1}^{\infty} b_n c_n e^{-\lambda_n(\beta + \gamma)}.\end{aligned}\]

Thus Theorem \Go{\Here-th-2322}{37} will be proved if we can justify the relation
\FA{225-3}\[\lim_{\omega = \infty} \frac{1}{2\omega} \left( \int\limits_{-\omega}^{\omega} f(\beta + ti) g(\gamma - ti)\, dt - \int\limits_{-\omega}^{\omega} f(\beta' + ti) g(\gamma' - ti)\, dt \right) = 0. \tag{3}\]

Introducing the complex variable $s = \sigma + ti$, we have
\[\int\limits_{-\omega}^{\omega} f(\beta + ti) g(\gamma - ti)\, dt = \frac{1}{i} \int\limits_{\beta - \omega i}^{\beta + \omega i} f(s) g(\beta + \gamma - s)\, ds,\]
where the integral is to be taken along a straight path. The integrand is an analytic function regular for
\FA{225-4}\[\alpha_1 < \sigma < \beta + \gamma - \alpha_2, \tag{4}\]
since for these $s$ we have
\[\alpha_1 < \sigma\]
and
\[\alpha_2 < \beta + \gamma - \sigma.\]
The line
\[\sigma = \beta'\]
belongs to the strip \FR{225-4}{(4)}, since
\[\alpha_1 < \beta'\]
and
\[\begin{aligned} \beta' &= \beta + \gamma - \gamma' \\ &< \beta + \gamma - \alpha_2.\end{aligned}\]
Cauchy's theorem, applied to the integral around the rectangle with vertices $\beta \pm \omega i$, $\beta' \pm \omega i$, therefore \Pg{796}gives
\[\begin{aligned} \int\limits_{\beta - \omega i}^{\beta + \omega i} f(s) g(\beta + \gamma - s)\, ds &= \int\limits_{\beta' - \omega i}^{\beta' + \omega i} f(s) g(\beta + \gamma - s)\, ds + \int\limits_{\beta - \omega i}^{\beta' - \omega i} f(s) g(\beta + \gamma - s)\, ds \\ &+ \int\limits_{\beta' + \omega i}^{\beta + \omega i} f(s) g(\beta + \gamma - s)\, ds.\end{aligned}\]
The two horizontal sides of the rectangle have length $\beta' - \beta$. Thus in the last two integrals the length of the path of integration is independent of $\omega$. I will show that the integrand is uniformly $= O(\omega^{\vartheta})$ at all points of the path of integration, where $\vartheta < 1$; that will prove relation \FR{225-3}{(3)}, and so Theorem \Go{\Here-th-2322}{37}, since
\[\frac{1}{i} \int\limits_{\beta' - \omega i}^{\beta' + \omega i} f(s) g(\beta + \gamma - s)\, ds = \int\limits_{-\omega}^{\omega} f(\beta' + ti) g(\gamma' - ti)\, dt.\]

The promised proof that the relations
\FA{225-5}\[f(\sigma + \omega i) g(\beta + \gamma - \sigma - \omega i) = O(\omega^{\vartheta}) \qquad (\vartheta < 1) \tag{5}\]
and
\FA{225-6}\[f(\sigma - \omega i) g(\beta + \gamma - \sigma + \omega i) = O(\omega^{\vartheta}) \qquad (\vartheta < 1) \tag{6}\]
hold uniformly for $\beta \leq \sigma \leq \beta'$ goes as follows.

By Theorem \Go{\Here-th-2300}{33} we have, uniformly for $\alpha_1 + \varepsilon \leq \sigma \leq \alpha_1 + \tau_1 + \varepsilon$, and so a fortiori for $\beta \leq \sigma \leq \beta'$,
\[f(\sigma \pm \omega i) = O\left( \omega^{1 - \frac{\sigma - \alpha_1}{\tau_1} + \frac{\varepsilon}{\tau_1}} \right);\]
likewise, for $\alpha_2 + \varepsilon \leq \beta + \gamma - \sigma \leq \alpha_2 + \tau_2 + \varepsilon$, and so a fortiori for $\gamma' \leq \beta + \gamma - \sigma \leq \gamma$, that is, for $\beta \leq \sigma \leq \beta'$, Theorem \Go{\Here-th-2300}{33} gives, uniformly,
\[g(\beta + \gamma - \sigma \mp \omega i) = O\left( \omega^{1 - \frac{\beta + \gamma - \sigma - \alpha_2}{\tau_2} + \frac{\varepsilon}{\tau_2}} \right).\]

Thus in the interval $\beta \leq \sigma \leq \beta'$ we have, uniformly,
\[f(\sigma \pm \omega i) g(\beta + \gamma - \sigma \mp \omega i) = O\left( \omega^{2 - \frac{\sigma - \alpha_1}{\tau_1} - \frac{\beta + \gamma - \sigma - \alpha_2}{\tau_2} + \varepsilon \left( \frac{1}{\tau_1} + \frac{1}{\tau_2} \right)} \right).\]
Now the linear function of $\sigma$ in the exponent on the right attains its maximum on the interval $\beta \leq \sigma \leq \beta'$ at one or both of the points $\beta$ and $\beta'$; for $\sigma = \beta$ it has the value
\[2 - \frac{\beta - \alpha_1}{\tau_1} - \frac{\gamma - \alpha_2}{\tau_2} + \varepsilon \left( \frac{1}{\tau_1} + \frac{1}{\tau_2} \right),\]
\Pg{797}which by \FR{225-1}{(1)} is less than 1; for $\sigma = \beta'$ it has the value
\[2 - \frac{\beta' - \alpha_1}{\tau_1} - \frac{\beta + \gamma - \beta' - \alpha_2}{\tau_2} + \varepsilon \left( \frac{1}{\tau_1} + \frac{1}{\tau_2} \right) = 2 - \frac{\beta' - \alpha_1}{\tau_1} - \frac{\gamma' - \alpha_2}{\tau_2} + \varepsilon \left( \frac{1}{\tau_1} + \frac{1}{\tau_2} \right),\]
which by \FR{225-2}{(2)} is
\[\begin{aligned}{}&< 2 - \frac{\beta' - \alpha_1}{\tau_1} - \frac{\varepsilon}{\tau_2} + \varepsilon \left( \frac{1}{\tau_1} + \frac{1}{\tau_2} \right) \\ &= 2 - \frac{\beta' - \alpha_1 - \varepsilon}{\tau_1} \\ &= 1.\end{aligned}\]

So there is a $\vartheta < 1$ such that relations \FR{225-5}{(5)} and \FR{225-6}{(6)} hold uniformly for $\beta \leq \sigma \leq \beta'$, and by what we have already shown, this proves the main theorem, Theorem \Go{\Here-th-2322}{37}.

\Sect{226}{§~226.\SourceMark{226}}{Special cases of the main theorem.}{§ 226. Special cases of the main theorem.}

\AtKey{\Here-th-2334}\textbf{Theorem 38:} {\itshape Let the series
\[f(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
and
\[g(s) = \sum\limits_{n=1}^{\infty} c_n e^{-\lambda_n s}\]
be convergent for $s > \alpha$ and absolutely convergent for $s > \alpha + \tau$, where $\tau > 0$. Then for
\[\begin{aligned} \beta &> \alpha, \\ \gamma &> \alpha, \\ (\beta - \alpha) + (\gamma - \alpha) &> \tau\end{aligned}\]
we have
\[\lim_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\beta + ti) g(\gamma - ti)\, dt = \sum\limits_{n=1}^{\infty} b_n c_n e^{-\lambda_n(\beta + \gamma)}.\]
\par}

\textbf{Proof:} In Theorem \Go{\Here-th-2322}{37} set
\[\begin{aligned} \alpha_1 = \alpha_2 &= \alpha, \\ \tau_1 = \tau_2 &= \tau.\end{aligned}\]

\AtKey{\Here-th-2336}\textbf{Theorem 39:} {\itshape Suppose
\[\limsup_{n = \infty} \frac{\log n}{\lambda_n} = l\]
\Pg{798}is positive and finite. Let the series
\[f(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
be convergent for $s > \alpha_1$, and the series
\[g(s) = \sum\limits_{n=1}^{\infty} c_n e^{-\lambda_n s}\]
for $s > \alpha_2$. Then for
\[\begin{aligned} \beta &> \alpha_1, \\ \gamma &> \alpha_2, \\ (\beta - \alpha_1) + (\gamma - \alpha_2) &> l\end{aligned}\]
we have
\[\lim_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\beta + ti) g(\gamma - ti)\, dt = \sum\limits_{n=1}^{\infty} b_n c_n e^{-\lambda_n(\beta + \gamma)}.\]
\par}

\textbf{Proof:} In Theorem \Go{\Here-th-2322}{37} set
\[\tau_1 = \tau_2 = l.\]

\AtKey{\Here-th-2338}\textbf{Theorem 40:} {\itshape Suppose
\[\limsup_{n = \infty} \frac{\log n}{\lambda_n} = l\]
is positive and finite. Let the series
\[f(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
and
\[g(s) = \sum\limits_{n=1}^{\infty} c_n e^{-\lambda_n s}\]
be convergent for $s > \alpha$. Then for
\[\beta > \alpha + \frac{l}{2}\]
we have
\[\lim_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} f(\beta + ti) g(\beta - ti)\, dt = \sum\limits_{n=1}^{\infty} b_n c_n e^{-2\lambda_n \beta}.\]
\par}

\textbf{Proof:} In Theorem \Go{\Here-th-2336}{39} set
\[\begin{aligned} \alpha_1 = \alpha_2 &= \alpha, \\ \gamma &= \beta.\end{aligned}\]

\AtKey{\Here-th-2340}\textbf{Theorem 41:} {\itshape Let the series
\[f(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
\Pg{799}be convergent for $s > \alpha$ and absolutely convergent for $s > \alpha + \tau$, where $\tau > 0$. Then for
\[\beta > \alpha + \frac{\tau}{2}\]
we have
\[\lim\limits_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} |f(\beta + ti)|^2 dt = \sum\limits_{n=1}^{\infty} |b_n|^2 e^{-2\lambda_n \beta}.\]
\par}

\textbf{Proof:} In Theorem \Go{\Here-th-2334}{38} set
\[\begin{aligned} c_n &= \bar{b}_n, \\ \gamma &= \beta.\end{aligned}\]

\AtKey{\Here-th-2342}\textbf{Theorem 42:} {\itshape Suppose
\[\limsup\limits_{n = \infty} \frac{\log n}{\lambda_n} = l\]
is positive and finite. Let the series
\[f(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
be convergent for $s > \alpha$. Then for
\[\beta > \alpha + \frac{l}{2}\]
we have
\[\lim\limits_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} |f(\beta + ti)|^2 dt = \sum\limits_{n=1}^{\infty} |b_n|^2 e^{-2\lambda_n \beta}.\]
\par}

\textbf{Proof:} In Theorem \Go{\Here-th-2340}{41} set
\[\tau = l,\]
or in Theorem \Go{\Here-th-2338}{40} set
\[c_n = \bar{b}_n.\]

\setcounter{footnote}{0}\PaperStart{77}{76. Mean values for ζ(s) on the boundary of the domain of convergence and outside it.}
\PartTitle{Chapter Seventy-Six.}{Mean values for $\zeta(s)$ on the boundary of the domain of convergence and outside it.}

\Sect{227}{§~227.\SourceMark{227}}{The Dirichlet series $\frac{1}{\zeta(s)}$ and $\frac{\zeta(2s)}{\zeta(s)}$ for $\sigma = 1$.}{§ 227. The Dirichlet series 1/ζ(s) and ζ(2s)/ζ(s) for σ= 1.}

I will now show, for $\zeta(s)$, that all four formulas at the end of \Go{\Here-s-222}{§~222} hold for certain $\beta$, $\gamma$ that are not both $> 1$; for the first two formulas I will prove this for $\beta \geq 1$, $\gamma \geq 1$, and \Pg{800}for the last two for those $\beta$, $\gamma$ that satisfy the conditions $\beta > -\frac{1}{2}$, $\gamma > -\frac{1}{2}$, $\beta + \gamma > 1$, $\beta \neq 1$, $\gamma \neq 1$. In the first two examples we are still dealing with the mean value of a Dirichlet series; but the theorems proved above do not apply, for although we know that the series in question converges on the line $\sigma = 1$, we do not know whether that line is the true line of convergence or not. In the last two examples we will in some cases even be dealing with vertical lines $\sigma = \beta$ and $\sigma = \gamma$ on which the function in question certainly cannot be represented by a Dirichlet series.

First, then, we have to prove that the formula
\FA{227-1}\[\lim\limits_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \frac{1}{\zeta(\beta + ti)} \frac{1}{\zeta(\gamma - ti)} dt = \frac{\zeta(\beta + \gamma)}{\zeta(2\beta + 2\gamma)} \tag{1}\]
holds for $\beta \geq 1$, $\gamma \geq 1$.

For $\beta > 1$, $\gamma > 1$ we already had this.

If only one of the two numbers is $= 1$ and the other is still $> 1$, the result is easily deduced from this. For in that case let (without loss of generality) $\beta = 1$, $\gamma > 1$. Applying Cauchy's theorem to the rectangle with vertices $1 \pm \omega i$, $\frac{1+\gamma}{2} \pm \omega i$ gives
\[\begin{aligned} \int\limits_{1-\omega i}^{1+\omega i} \frac{1}{\zeta(s)} \frac{1}{\zeta(1 + \gamma - s)} ds = {} & \int\limits_{\frac{1+\gamma}{2} - \omega i}^{\frac{1+\gamma}{2} + \omega i} \frac{1}{\zeta(s)} \frac{1}{\zeta(1 + \gamma - s)} ds + \int\limits_{1-\omega i}^{\frac{1+\gamma}{2} - \omega i} \frac{1}{\zeta(s)} \frac{1}{\zeta(1 + \gamma - s)} ds \\ & + \int\limits_{\frac{1+\gamma}{2} + \omega i}^{1+\omega i} \frac{1}{\zeta(s)} \frac{1}{\zeta(1 + \gamma - s)} ds.\end{aligned}\]
The last two integrals have paths of fixed length $\frac{\gamma - 1}{2}$; on both paths, since $\sigma \geq 1$, $1 + \gamma - \sigma \geq \frac{1+\gamma}{2}$, we have by \Go{\Here-s-47}{§~47}, uniformly,
\[\begin{aligned} \frac{1}{\zeta(s)} &= O(\log^c \omega), \\ \frac{1}{\zeta(1 + \gamma - s)} &= O(1),\end{aligned}\]
so we have, with room to spare,
\[\frac{1}{\zeta(s)} \frac{1}{\zeta(1 + \gamma - s)} = o(\omega);\]
\Pg{801}those two integrals are therefore $o(\omega)$, and we get
\[\int\limits_{-\omega}^{\omega} \frac{1}{\zeta(1 + ti)} \frac{1}{\zeta(\gamma - ti)} dt = \int\limits_{-\omega}^{\omega} \frac{1}{\zeta\left(\frac{1+\gamma}{2} + ti\right)} \frac{1}{\zeta\left(\frac{1+\gamma}{2} - ti\right)} dt + o(\omega);\]
but by what we proved earlier, since the series are absolutely convergent,
\[\int\limits_{-\omega}^{\omega} \frac{1}{\zeta\left(\frac{1+\gamma}{2} + ti\right)} \frac{1}{\zeta\left(\frac{1+\gamma}{2} - ti\right)} dt = \frac{\zeta(1 + \gamma)}{\zeta(2 + 2\gamma)} 2\omega + o(\omega),\]
and so assertion \FR{227-1}{(1)} is proved.

The only difficulty left, then, is the case $\beta = 1$, $\gamma = 1$, that is, the proof of the following:

\textbf{Theorem:} {\itshape We have
\[\begin{aligned} \lim\limits_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \frac{1}{|\zeta(1 + ti)|^2} dt &= \frac{\zeta(2)}{\zeta(4)} \\ &= \frac{\frac{\pi^2}{6}}{\frac{\pi^4}{90}} \\ &= \frac{15}{\pi^2}.\end{aligned}\]
\par}

\textbf{Proof:} By \Go{\Here-s-157}{§~157},
\[\begin{aligned} M(x) &= \sum\limits_{n=1}^{x} \mu(n) \\ &= O\left(\frac{x}{\log^5 x}\right),\end{aligned}\]
and by \Go{\Here-s-158}{§~158}, for all $t$,
\[\frac{1}{\zeta(1 + ti)} = \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^{1+ti}};\]
hence, with estimates uniform for $-\omega \leq t \leq \omega$ as $\omega$ increases,
\[\begin{aligned} \frac{1}{\zeta(1 + ti)} &= \sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(n)}{n^{1+ti}} + \sum\limits_{n=e^{\sqrt[3]{\omega}}+1}^{\infty} \frac{M(n) - M(n-1)}{n^{1+ti}} \\ &= \sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(n)}{n^{1+ti}} + (1 + ti) \sum\limits_{n=e^{\sqrt[3]{\omega}}+1}^{\infty} M(n) \int\limits_{n}^{n+1} \frac{du}{u^{2+ti}} - \frac{M\left(e^{\sqrt[3]{\omega}}\right)}{\left(\left[e^{\sqrt[3]{\omega}}\right] + 1\right)^{1+ti}}\end{aligned}\]
\Pg{802}\FA{227-2}\[\begin{aligned}{}&= \sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(n)}{n^{1+ti}} + O\left(\omega \sum\limits_{n=e^{\sqrt[3]{\omega}}+1}^{\infty} \frac{n}{\log^5 n} \frac{1}{n^2}\right) + O\left(\frac{e^{\sqrt[3]{\omega}}}{\left(\sqrt[3]{\omega}\right)^5 e^{\sqrt[3]{\omega}}\Sic{41}}\right) \\ &= \sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(n)}{n^{1+ti}} + O\left(\omega \frac{1}{\log^4 \left(e^{\sqrt[3]{\omega}}\right)}\right) + O\left(\omega^{-\frac{5}{3}}\right) \\ &= \sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(n)}{n^{1+ti}} + O\left(\omega^{-\frac{1}{3}}\right).\end{aligned} \tag{2}\]
Further, by \Go{\Here-s-47}{§~47} we have, with room to spare, uniformly for $-\omega \leq t \leq \omega$,
\FA{227-3}\[\frac{1}{\zeta(1 + ti)} = O\left(\omega^{\frac{1}{6}}\right). \tag{3}\]

Now by the identity
\[AB = (A - A')(B - B') + AB' + A'B - A'B'\]
we have
\[\begin{aligned} \frac{1}{|\zeta(1 + ti)|^2} &= \frac{1}{\zeta(1 + ti)} \frac{1}{\zeta(1 - ti)} \\ &= \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^{1+ti}} \sum\limits_{m=1}^{\infty} \frac{\mu(m)}{m^{1-ti}} \\ &= \sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(n)}{n^{1+ti}} \sum\limits_{m=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(m)}{m^{1-ti}} \\ &\quad + \frac{1}{\zeta(1 + ti)} \left(\frac{1}{\zeta(1 - ti)} - \sum\limits_{m=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(m)}{m^{1-ti}}\right) \\ &+ \left(\frac{1}{\zeta(1 + ti)} - \sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(n)}{n^{1+ti}}\right) \frac{1}{\zeta(1 - ti)} - \left(\frac{1}{\zeta(1 + ti)} - \sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(n)}{n^{1+ti}}\right) \left(\frac{1}{\zeta(1 - ti)} - \sum\limits_{m=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(m)}{m^{1-ti}}\right).\end{aligned}\]
Together with \FR{227-2}{(2)} and \FR{227-3}{(3)}, this gives, uniformly for $-\omega \leq t \leq \omega$,
\[\begin{aligned} \frac{1}{|\zeta(1 + ti)|^2} &= \sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(n)}{n^{1+ti}} \sum\limits_{m=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(m)}{m^{1-ti}} + O\left(\omega^{\frac{1}{6}} \omega^{-\frac{1}{3}}\right) + O\left(\omega^{-\frac{1}{3}} \omega^{\frac{1}{6}}\right) + O\left(\omega^{-\frac{1}{3}} \omega^{-\frac{1}{3}}\right) \\ &= \sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(n)}{n^{1+ti}} \sum\limits_{m=1}^{e^{\sqrt[3]{\omega}}} \frac{\mu(m)}{m^{1-ti}} + O\left(\omega^{-\frac{1}{6}}\right)\end{aligned}\]
\Pg{803}\[\begin{aligned}{}&=\sum\limits_{n=1}^{e^{\sqrt[3]{\omega}}}\frac{(\mu(n))^2}{n^2}+\sum\limits_{\substack{n=1\\ {}}}^{e^{\sqrt[3]{\omega}}}\sum\limits_{\substack{m=1\\ n\gtrless m}}^{e^{\sqrt[3]{\omega}}}\frac{\mu(n)}{n^{1+ti}}\frac{\mu(m)}{m^{1-ti}}+O\left(\omega^{-\frac{1}{6}}\right)\\ &=\sum\limits_{q\leq e^{\sqrt[3]{\omega}}}\frac{1}{q^2}+\sum\limits_{\substack{n=1\\ {}}}^{e^{\sqrt[3]{\omega}}}\sum\limits_{\substack{m=1\\ n\gtrless m}}^{e^{\sqrt[3]{\omega}}}\frac{\mu(n)}{n}\frac{\mu(m)}{m}\left(\frac{m}{n}\right)^{ti}+O\left(\omega^{-\frac{1}{6}}\right),\\ \int\limits_{-\omega}^{\omega}\frac{1}{|\zeta(1+ti)|^2}\,dt&=2\omega\sum\limits_{q\leq e^{\sqrt[3]{\omega}}}\frac{1}{q^2}+\sum\limits_{\substack{n=1\\ {}}}^{e^{\sqrt[3]{\omega}}}\sum\limits_{\substack{m=1\\ n\gtrless m}}^{e^{\sqrt[3]{\omega}}}\frac{\mu(n)}{n}\frac{\mu(m)}{m}\frac{\left(\frac{m}{n}\right)^{\omega i}-\left(\frac{m}{n}\right)^{-\omega i}}{i\log\frac{m}{n}}+O\left(\omega^{\frac{5}{6}}\right),\\ \int\limits_{-\omega}^{\omega}\frac{1}{|\zeta(1+ti)|^2}\,dt-2\omega\sum\limits_{q\leq e^{\sqrt[3]{\omega}}}\frac{1}{q^2}&=O\sum\limits_{\substack{n=1\\ {}}}^{e^{\sqrt[3]{\omega}}}\sum\limits_{\substack{m=1\\ n\gtrless m}}^{e^{\sqrt[3]{\omega}}}\frac{1}{nm}\frac{1}{\left|\log\frac{m}{n}\right|}+O\left(\omega^{\frac{5}{6}}\right).\end{aligned}\]

In the double sum on the right, $m$ and $n$ occur symmetrically, since
\[\left|\log\frac{m}{n}\right|=\left|\log\frac{n}{m}\right|;\]
so it is
\[\begin{aligned} O\sum\limits_{m=2}^{e^{\sqrt[3]{\omega}}}\frac{1}{m}\sum\limits_{n=1}^{m-1}\frac{1}{n}\frac{1}{\log\frac{m}{n}}&=O\sum\limits_{m=2}^{e^{\sqrt[3]{\omega}}}\frac{1}{m}\left(\sum\limits_{n=1}^{\frac{m}{2}}\frac{1}{n}\frac{1}{\log\frac{m}{n}}+\sum\limits_{n=\frac{m}{2}+1}^{m-1}\frac{1}{n}\frac{1}{\log\frac{m}{n}}\right)\\ &=O\sum\limits_{m=2}^{e^{\sqrt[3]{\omega}}}\frac{1}{m}\left(\frac{1}{\log 2}\sum\limits_{n=1}^{\frac{m}{2}}\frac{1}{n}+\frac{1}{\frac{m}{2}}\sum\limits_{n=\frac{m}{2}+1}^{m-1}\frac{1}{\log\frac{m}{n}}\right).\end{aligned}\]
Now as $m$ increases,
\[\sum\limits_{n=1}^{\frac{m}{2}}\frac{1}{n}=O(\log m)\]
and
\[\sum\limits_{n=\frac{m}{2}+1}^{m-1}\frac{1}{\log\frac{m}{n}}=\sum\limits_{k=1}^{m-\left[\frac{m}{2}\right]-1}\frac{1}{\log\frac{m}{m-k}}\]
\Pg{804}\[\begin{aligned}{}&\leq\sum\limits_{k=1}^{\frac{m}{2}}\frac{1}{-\log\left(1-\frac{k}{m}\right)}\\ &\leq\sum\limits_{k=1}^{\frac{m}{2}}\frac{1}{\frac{k}{m}}\\ &=O(m\log m);\end{aligned}\]
that double sum is therefore
\[\begin{aligned}{}&=O\sum\limits_{m=2}^{e^{\sqrt[3]{\omega}}}\frac{1}{m}\left(\log m+\frac{1}{m}\,m\log m\right)\\ &=O\sum\limits_{m=2}^{e^{\sqrt[3]{\omega}}}\frac{\log m}{m}\\ &=O\left(\log^2\left(e^{\sqrt[3]{\omega}}\right)\right)\\ &=O\left(\omega^{\frac{2}{3}}\right),\end{aligned}\]
so
\[\begin{aligned} \int\limits_{-\omega}^{\omega}\frac{1}{|\zeta(1+ti)|^2}\,dt-2\omega\sum\limits_{q\leq e^{\sqrt[3]{\omega}}}\frac{1}{q^2}&=O\left(\omega^{\frac{2}{3}}\right)+O\left(\omega^{\frac{5}{6}}\right)\\ &=o(\omega),\\ \lim\limits_{\omega=\infty}\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}\frac{1}{|\zeta(1+ti)|^2}\,dt&=\sum\limits_{q}\frac{1}{q^2}\\ &=\frac{\zeta(2)}{\zeta(4)}.\end{aligned}\]

\textbf{Theorem:} {\itshape We have
\[\begin{aligned} \lim\limits_{\omega=\infty}\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}\left|\frac{\zeta(2+2ti)}{\zeta(1+ti)}\right|^2dt&=\zeta(2)\\ &=\frac{\pi^2}{6}.\end{aligned}\]
\par}

\textbf{Proof:} This follows word for word in the same way if we replace $\mu(n)$ by $\lambda(n)$ and use the relation from \Go{\Here-s-167}{§~167},
\[\sum\limits_{n=1}^{x}\lambda(n)=O\left(\frac{x}{\log^5 x}\right).\]

\Pg{805}Of course, by the same argument as above, this also establishes that the relation
\[\lim\limits_{\omega=\infty}\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}\frac{\zeta(2\beta+2ti)}{\zeta(\beta+ti)}\frac{\zeta(2\gamma-2ti)}{\zeta(\gamma-ti)}\,dt=\zeta(\beta+\gamma)\]
holds for all $\beta\geq 1$, $\gamma\geq 1$.

It follows from either of the two theorems just proved that we cannot have
\[\lim\limits_{t=\infty}\frac{1}{\zeta(1+ti)}=0,\]
that is, that $\zeta(s)$ cannot "become infinite" on the line $\sigma=1$; of course this does not rule out
\[\limsup\limits_{t=\infty}|\zeta(1+ti)|=\infty,\]
but only
\[\lim\limits_{t=\infty}|\zeta(1+ti)|=\infty.\]
Incidentally, this can also be seen more directly as follows: For straight paths and $\omega>0$,
\[\int\limits_{1-\omega i}^{1+\omega i}\frac{1}{\zeta(s)}\,ds=\int\limits_{1-\omega i}^{2-\omega i}\frac{1}{\zeta(s)}\,ds+\int\limits_{2-\omega i}^{2+\omega i}\frac{1}{\zeta(s)}\,ds+\int\limits_{2+\omega i}^{1+\omega i}\frac{1}{\zeta(s)}\,ds.\]
On the right,
\[\begin{aligned} \int\limits_{2-\omega i}^{2+\omega i}\frac{1}{\zeta(s)}\,ds&=2\omega i+\int\limits_{2-\omega i}^{2+\omega i}\sum\limits_{n=2}^{\infty}\frac{\mu(n)}{n^s}\,ds\\ &=2\omega i-\sum\limits_{n=2}^{\infty}\left(\frac{\mu(n)}{n^{2+\omega i}\log n}-\frac{\mu(n)}{n^{2-\omega i}\log n}\right)\\ &=2\omega i+O(1)\\ &=2\omega i+o(\omega);\end{aligned}\]
by \Go{\Here-s-47}{§~47} we have, uniformly for $1\leq\sigma\leq 2$,
\[\begin{aligned} \frac{1}{\zeta(s)}&=O(\log^c t),\\ &=o(t),\end{aligned}\]
so
\[\int\limits_{2+\omega i}^{1+\omega i}\frac{1}{\zeta(s)}\,ds=o(\omega)\]
\Pg{806}and
\[\int\limits_{1-\omega i}^{2-\omega i}\frac{1}{\zeta(s)}\,ds=o(\omega);\]
hence
\[\int\limits_{1-\omega i}^{1+\omega i}\frac{1}{\zeta(s)}\,ds=2\omega i+o(\omega);\]
but if we had
\[\lim\limits_{t=\infty}\frac{1}{\zeta(1+ti)}=0,\]
then, contrary to this, we would have
\[\int\limits_{1-\omega i}^{1+\omega i}\frac{1}{\zeta(s)}\,ds=o(\omega).\]

\Sect{228}{§~228.\SourceMark{228}}{The mean values of $\zeta(s)$ and $\zeta^{(\nu)}(s)$.}{§ 228. The mean values of ζ(s) and ζ(ν)(s).}

\AtKey{\Here-th-2360}\textbf{Lemma 1:} {\itshape For fixed $\varepsilon>0$ and as $m$ increases through integral values, we have
\[\sum\limits_{n=1}^{m-1}\frac{1}{n^{1+\varepsilon}\log\frac{m}{n}}=O(1)\]
and
\[\sum\limits_{n=m+1}^{\infty}\frac{1}{n^{1+\varepsilon}\log\frac{n}{m}}=O(1),\]
hence
\[\sum\limits_{\substack{n=1\\ n\gtrless m}}^{\infty}\frac{1}{n^{1+\varepsilon}\left|\log\frac{m}{n}\right|}=O(1).\]
\par}

\textbf{Proof:} First,
\[\begin{aligned} \sum\limits_{n=1}^{\frac{m}{2}}\frac{1}{n^{1+\varepsilon}\log\frac{m}{n}}&\leq\frac{1}{\log 2}\sum\limits_{n=1}^{\frac{m}{2}}\frac{1}{n^{1+\varepsilon}}\\ &<\frac{1}{\log 2}\sum\limits_{n=1}^{\infty}\frac{1}{n^{1+\varepsilon}}\\ &=O(1);\end{aligned}\]
\Pg{807}second,
\[\begin{aligned}\sum\limits_{n=\frac{m}{2}+1}^{m-1}\frac{1}{n^{1+\varepsilon}\log\frac{m}{n}}&\leq\frac{1}{\left(\frac{m}{2}\right)^{1+\varepsilon}}\sum\limits_{n=\frac{m}{2}+1}^{m-1}\frac{1}{\log\frac{m}{n}}\\&=\frac{2^{1+\varepsilon}}{m^{1+\varepsilon}}\sum\limits_{k=1}^{m-\left[\frac{m}{2}\right]-1}\frac{1}{\log\frac{m}{m-k}}\\&\leq\frac{2^{1+\varepsilon}}{m^{1+\varepsilon}}\sum\limits_{k=1}^{\frac{m}{2}}\frac{1}{-\log\left(1-\frac{k}{m}\right)}\\&\leq\frac{2^{1+\varepsilon}}{m^{1+\varepsilon}}\sum\limits_{k=1}^{\frac{m}{2}}\frac{1}{\frac{k}{m}}\\&=O\left(\frac{1}{m^{1+\varepsilon}}\,m\log m\right)\\&=o(1)\\&=O(1);\end{aligned}\]
third,
\[\begin{aligned}\sum\limits_{n=m+1}^{2m}\frac{1}{n^{1+\varepsilon}\log\frac{n}{m}}&\leq\frac{1}{m^{1+\varepsilon}}\sum\limits_{n=m+1}^{2m}\frac{1}{\log\frac{n}{m}}\\&=\frac{1}{m^{1+\varepsilon}}\sum\limits_{k=1}^{m}\frac{1}{\log\frac{m+k}{m}}\\&=\frac{1}{m^{1+\varepsilon}}\sum\limits_{k=1}^{m}\frac{1}{\log\left(1+\frac{k}{m}\right)},\end{aligned}\]
and hence, since for $0<u\leq 1$ we have
\[\log(1+u)>\frac{u}{2},\]
\[\begin{aligned}\sum\limits_{n=m+1}^{2m}\frac{1}{n^{1+\varepsilon}\log\frac{n}{m}}&<\frac{2}{m^{1+\varepsilon}}\sum\limits_{k=1}^{m}\frac{1}{\frac{k}{m}}\\&=O\left(\frac{1}{m^{1+\varepsilon}}\,m\log m\right)\\&=O(1);\end{aligned}\]
\Pg{808}fourth,
\[\begin{aligned}\sum\limits_{n=2m+1}^{\infty}\frac{1}{n^{1+\varepsilon}\log\frac{n}{m}}&<\frac{1}{\log 2}\sum\limits_{n=2m+1}^{\infty}\frac{1}{n^{1+\varepsilon}}\\&=O\left(\frac{1}{m^{\varepsilon}}\right)\\&=O(1).\end{aligned}\]

\AtKey{\Here-th-2362}\textbf{Lemma 2:} {\itshape For $\omega\geq 1$, $z\gtrless 0$, $\beta\gtreqless 0$, we have
\[\left|\int\limits_{-\omega}^{\omega}(\beta+ti)e^{zti}\,dt\right|<\frac{(2|\beta|+4)\omega}{|z|}.\]
\par}

\textbf{Proof:} On the one hand,
\[\begin{aligned}\left|\int\limits_{-\omega}^{\omega}\beta e^{zti}\,dt\right|&=\left|\beta\,\frac{e^{z\omega i}-e^{-z\omega i}}{zi}\right|\\&\leq\frac{2|\beta|}{|z|}\\&\leq\frac{2|\beta|\omega}{|z|};\end{aligned}\]
on the other, by Lemma \Go{\Here-th-2296}{2} of \Go{\Here-s-223}{§~223},
\[\left|\int\limits_{-\omega}^{\omega}tie^{zti}\,dt\right|<\frac{4\omega}{|z|}.\]

To avoid repetition, I will prove at once the mean value formula for $\zeta^{(\nu_1)}(s)$ and $\zeta^{(\nu_2)}(s)$, which includes the formula for $\zeta(s)$ as the special case $\nu_1=\nu_2=0$. The essential basis is the following:

\textbf{Theorem:} {\itshape Let the integer $\nu\geq 0$ be fixed, and let $\beta<1$ be positive and fixed. Then, uniformly for all integers $m\geq 1$,
\[\lim\limits_{\omega=\infty}\frac{1}{2\omega}\int\limits_{-\omega}^{\omega}m^{ti}\zeta^{(\nu)}(\beta+ti)\,dt=\frac{(-1)^{\nu}\log^{\nu}m}{m^{\beta}}.\]
\par}

\textbf{Proof:} By \Go{\Here-s-46}{§~46}, for $s=\beta+ti$, $\omega\geq 1$, we have
\[\zeta(s)=\sum\limits_{n=1}^{\omega}\frac{1}{n^s}+\frac{1}{s-1}\frac{1}{[\omega]^{s-1}}-s\sum\limits_{n=\omega}^{\infty}\int\limits_{n}^{n+1}\frac{u-n}{u^{s+1}}\,du\]
\Pg{809}and, more generally,
\[\begin{gathered}\zeta^{(\nu)}(s)=\sum\limits_{n=1}^{\omega}\frac{(-1)^{\nu}\log^{\nu}n}{n^s}+\frac{d^{\nu}}{ds^{\nu}}\left(\frac{1}{s-1}\frac{1}{[\omega]^{s-1}}\right)\\-\nu(-1)^{\nu-1}\sum\limits_{n=\omega}^{\infty}\int\limits_{n}^{n+1}\frac{(u-n)\log^{\nu-1}u}{u^{s+1}}\,du-s(-1)^{\nu}\sum\limits_{n=\omega}^{\infty}\int\limits_{n}^{n+1}\frac{(u-n)\log^{\nu}u}{u^{s+1}}\,du.\end{gathered}\]

Evidently, as $\omega$ increases, we have, uniformly for $-\omega\leq t\leq\omega$,
\[\begin{aligned}\frac{d^{\nu}}{ds^{\nu}}\left(\frac{1}{s-1}\frac{1}{[\omega]^{s-1}}\right)&=\frac{(-1)^{\nu}\nu!}{(s-1)^{\nu+1}}\frac{1}{[\omega]^{s-1}}+\cdots+\frac{1}{s-1}\frac{(-1)^{\nu}\log^{\nu}[\omega]}{[\omega]^{s-1}}\\&=O\left(\frac{1}{1+|t|}\frac{\log^{\nu}\omega}{\omega^{\beta-1}}\right),\end{aligned}\]
and therefore also uniformly in $m$,
\[m^{ti}\frac{d^{\nu}}{ds^{\nu}}\left(\frac{1}{s-1}\frac{1}{[\omega]^{s-1}}\right)=O\left(\frac{1}{1+|t|}\frac{\log^{\nu}\omega}{\omega^{\beta-1}}\right);\]
so uniformly in $m$ as $\omega$ increases,
\[\begin{aligned}\int\limits_{-\omega}^{\omega}m^{ti}\frac{d^{\nu}}{ds^{\nu}}\left(\frac{1}{s-1}\frac{1}{[\omega]^{s-1}}\right)dt&=O\left(\omega^{1-\beta}\log^{\nu}\omega\int\limits_{-\omega}^{\omega}\frac{dt}{1+|t|}\right)\\&=O(\omega^{1-\beta}\log^{\nu+1}\omega)\\&=o(\omega).\end{aligned}\]

Further, as $\omega$ increases, we have uniformly for $-\omega\leq t\leq\omega$ (in fact, for all $t$),
\[\begin{aligned}(-\nu)(-1)^{\nu-1}\sum\limits_{n=\omega}^{\infty}\int\limits_{n}^{n+1}\frac{(u-n)\Sic{42}\log^{\nu-1}u}{u^{s+1}}\,du&=O\sum\limits_{n=\omega}^{\infty}\int\limits_{n}^{n+1}\frac{\log^{\nu-1}u}{u^{\beta+1}}\,du\\&=O\int\limits_{[\omega]}^{\infty}\frac{\log^{\nu-1}u}{u^{\beta+1}}\,du\\&=O(\omega^{-\beta}\log^{\nu-1}\omega),\end{aligned}\]
so, uniformly in $m$ as $\omega$ increases,
\[\begin{aligned}\int\limits_{-\omega}^{\omega}m^{ti}(-\nu)(-1)^{\nu-1}\sum\limits_{n=\omega}^{\infty}\int\limits_{n}^{n+1}\frac{(u-n)\log^{\nu-1}u}{u^{s+1}}\,du\,dt&=O(\omega^{1-\beta}\log^{\nu-1}\omega)\\&=o(\omega).\end{aligned}\]

\Pg{810}So the theorem will be proved if we can show, uniformly in $m$, that
\FA{228-1}\[\left\{\begin{gathered}\int\limits_{-\omega}^{\omega}m^{ti}\left(\sum\limits_{n=1}^{\omega}\frac{(-1)^{\nu}\log^{\nu}n}{n^{\beta+ti}}-(\beta+ti)(-1)^{\nu}\sum\limits_{n=\omega}^{\infty}\int\limits_{n}^{n+1}\frac{(u-n)\log^{\nu}u}{u^{\beta+1+ti}}\,du\right)dt\\-\frac{(-1)^{\nu}\log^{\nu}m}{m^{\beta}}2\omega=o(\omega)\end{gathered}\right..\tag{1}\]

Since the series converges uniformly on the (finite) path of integration, the left-hand side of assertion \FR{228-1}{(1)} can also be written as
\FA{228-2}\[\left\{\begin{gathered}\sum\limits_{\substack{n=1\\n\gtrless m}}^{\omega}\frac{(-1)^{\nu}\log^{\nu}n}{n^{\beta}}\int\limits_{-\omega}^{\omega}\left(\frac{m}{n}\right)^{ti}dt\\-(-1)^{\nu}\sum\limits_{n=\omega}^{\infty}\int\limits_{n}^{n+1}\frac{(u-n)\log^{\nu}u}{u^{\beta+1}}\int\limits_{-\omega}^{\omega}(\beta+ti)\left(\frac{m}{u}\right)^{ti}dt\,du-E(m,\omega)\frac{(-1)^{\nu}\log^{\nu}m}{m^{\beta}}2\omega,\end{gathered}\right.,\tag{2}\]
where $E(m,\omega)$ denotes the number 0 for $m\leq\omega$ and the number 1 for $m>\omega$.

Here the absolute value of the first sum is
\[\left|\sum\limits_{\substack{n=1\\n\gtrless m}}^{\omega}\frac{(-1)^{\nu}\log^{\nu}n}{n^{\beta}}\frac{e^{\omega i\log\frac{m}{n}}-e^{-\omega i\log\frac{m}{n}}}{i\log\frac{m}{n}}\Sic{43}\right|\leq\sum\limits_{\substack{n=1\\n\gtrless m}}^{\omega}\frac{\log^{\nu}n}{n^{\beta}}\frac{2}{\left|\log\frac{m}{n}\right|},\]
so for each constant $\varepsilon>0$ it is, uniformly in $m$,
\[\begin{aligned}{}&=O\left(\log^{\nu}\omega\sum\limits_{\substack{n=1\\n\gtrless m}}^{\omega}\frac{n^{1-\beta+\varepsilon}}{n^{1+\varepsilon}}\frac{1}{\left|\log\frac{m}{n}\right|}\right)\\&=O\left(\omega^{1-\beta+\varepsilon}\log^{\nu}\omega\sum\limits_{\substack{n=1\\n\gtrless m}}^{\omega}\frac{1}{n^{1+\varepsilon}\left|\log\frac{m}{n}\right|}\right)\\&=O\left(\omega^{1-\beta+\varepsilon}\log^{\nu}\omega\sum\limits_{\substack{n=1\\n\gtrless m}}^{\infty}\frac{1}{n^{1+\varepsilon}\left|\log\frac{m}{n}\right|}\right),\end{aligned}\]
and hence by Lemma \Go{\Here-th-2360}{1}, uniformly in $m$,
\[\begin{aligned}{}&=O(\omega^{1-\beta+\varepsilon}\log^{\nu}\omega)\\&=O(\omega^{1-\beta+2\varepsilon}),\end{aligned}\]
\Pg{811}that is, since $\varepsilon$ here was any positive constant,
\[= o(\omega).\]

The terms $n = m - 1$ and $n = m$ in the second sum in \FR{228-2}{(2)}, if present\footnote{That is, for $m \geq [\omega] + 1$ both occur, for $m = [\omega]$ one occurs, and for $m < [\omega]$ neither occurs.}, must be treated separately; each, taken in absolute value, is
\[\begin{aligned}{}&\leq \int\limits_{n}^{n+1} \frac{\log^{\nu} u}{u^{\beta+1}} 2\omega(\beta + \omega)\,du \\ &= O\left(\frac{\log^{\nu} \omega}{\omega^{\beta+1}} \omega^2\right) \\ &= O(\omega^{1-\beta} \log^{\nu} \omega) \\ &= o(\omega).\end{aligned}\]

For the sum that remains, if $\omega \geq 1$, Lemma \Go{\Here-th-2362}{2} gives
\[\left| \sum\limits_{\substack{n=\omega \\ n \gtrless m-1 \\ n \gtrless m}}^{\infty} \int\limits_{n}^{n+1} \frac{(u-n)\log^{\nu} u}{u^{\beta+1}} \int\limits_{-\omega}^{\omega} (\beta + ti)\left(\frac{m}{u}\right)^{ti} dt\,du \right| < \sum\limits_{\substack{n=\omega \\ n \gtrless m-1 \\ n \gtrless m}}^{\infty} \int\limits_{n}^{n+1} \frac{\log^{\nu} u}{u^{\beta+1}} \frac{(2\beta+4)\omega}{\left|\log\frac{m}{u}\right|}\,du;\]
taking any positive constant $\varepsilon$ that is also $< \frac{\beta}{2}$, we find that this is, uniformly in $m$,
\FA{228-3}\[\begin{aligned}{}&= O\left(\omega \sum\limits_{\substack{n=\omega \\ n \gtrless m-1 \\ n \gtrless m}}^{\infty} \int\limits_{n}^{n+1} \frac{1}{u^{\beta+1-\varepsilon}} \frac{du}{\left|\log\frac{m}{u}\right|}\right) \\ &= O\left(\omega \frac{1}{[\omega]^{\beta-2\varepsilon}} \sum\limits_{\substack{n=\omega \\ n \gtrless m-1 \\ n \gtrless m}}^{\infty} \int\limits_{n}^{n+1} \frac{1}{u^{1+\varepsilon}} \frac{du}{\left|\log\frac{m}{u}\right|}\right) \\ &= O\left(\omega^{1-\beta+2\varepsilon} \sum\limits_{\substack{n=1 \\ n \gtrless m-1 \\ n \gtrless m}}^{\infty} \int\limits_{n}^{n+1} \frac{du}{u^{1+\varepsilon}\left|\log\frac{m}{u}\right|}\right) \\ &= O\left(\omega^{1-\beta+2\varepsilon} \left(\int\limits_{1}^{m-1} \frac{du}{u^{1+\varepsilon}\log\frac{m}{u}} + \int\limits_{m+1}^{\infty} \frac{du}{u^{1+\varepsilon}\log\frac{u}{m}}\right)\right),\end{aligned} \tag{3}\]
\Pg{812}where in the case $m = 1$ the first integral is to be replaced by $0$. For the particular type $\lambda_n = \log n$ under consideration, Lemma \Go{\Here-th-2291}{1} of \Go{\Here-s-223}{§~223} reads
\[\int\limits_{0}^{\log(m-1)} \frac{e^{-u\varepsilon}}{\log m - u}\,du + \int\limits_{\log(m+1)}^{\infty} \frac{e^{-u\varepsilon}}{u - \log m}\,du = O(1),\]
where the estimate is for $m$ increasing through integral values, and hence
\[\begin{gathered} \int\limits_{1}^{m-1} \frac{u^{-\varepsilon}}{\log m - \log u} \frac{du}{u} + \int\limits_{m+1}^{\infty} \frac{u^{-\varepsilon}}{\log u - \log m} \frac{du}{u} = O(1), \\ \int\limits_{1}^{m-1} \frac{du}{u^{1+\varepsilon}\log\frac{m}{u}} + \int\limits_{m+1}^{\infty} \frac{du}{u^{1+\varepsilon}\log\frac{u}{m}} = O(1).\end{gathered}\]
The right-hand side of \FR{228-3}{(3)} is therefore, uniformly in $m$,
\[\begin{aligned}{}&= O(\omega^{1-\beta+2\varepsilon}) \\ &= o(\omega).\end{aligned}\]

In view of the definition of $E(m, \omega)$, the absolute value of the last term in \FR{228-2}{(2)} is in any case, uniformly in $m$,
\[\begin{aligned}{}&= O\left(\frac{\log^{\nu} \omega}{\omega^{\beta}} \omega\right) \\ &= O(\omega^{1-\beta} \log^{\nu} \omega) \\ &= o(\omega).\end{aligned}\]

Thus the expression \FR{228-2}{(2)} is uniformly $o(\omega)$, and the theorem is proved.

From this theorem we deduce (word for word as Theorem \Go{\Here-th-2316}{36} was deduced from Theorem \Go{\Here-th-2307}{35} in \Go{\Here-s-224}{§~224}) the following:

\textbf{Consequence:} {\itshape If $0 < \beta < 1$ and the series
\[g(s) = \sum\limits_{n=1}^{\infty} \frac{c_n}{n^s}\]
is absolutely convergent for $\sigma = \gamma$, then
\[\lim\limits_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \zeta^{(\nu)}(\beta + ti) g(\gamma - ti)\,dt = \sum\limits_{n=1}^{\infty} \frac{(-1)^{\nu} c_n \log^{\nu} n}{n^{\beta+\gamma}}.\]
\par}

\Pg{813}In particular, then, for integers $\nu_1 \geq 0$, $\nu_2 \geq 0$ and $0 < \beta < 1$, $\gamma > 1$, we have
\[\begin{aligned} \lim\limits_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \zeta^{(\nu_1)}(\beta + ti) \zeta^{(\nu_2)}(\gamma - ti)\,dt &= \sum\limits_{n=1}^{\infty} \frac{(-1)^{\nu_1+\nu_2} \log^{\nu_1+\nu_2} n}{n^{\beta+\gamma}} \\ &= \zeta^{(\nu_1+\nu_2)}(\beta + \gamma).\end{aligned}\]

Before generalizing this formula, we must give an estimate for the zeta function that is of great interest in its own right and, incidentally, will be sharpened later\footnote{Cf. \Go{\Here-s-240}{§~240}.}. For now the following will more than suffice:

\textbf{Theorem:} {\itshape Let $\tau(\sigma)$ denote the following continuous function, never increasing as $\sigma$ increases:
\[\tau(\sigma) \left\{ \begin{array}{lll} = \frac{1}{2} - \sigma & \text{for} & \sigma \leq 0, \\ = \frac{1}{2} & \text{for} & 0 \leq \sigma \leq \frac{1}{2}, \\ = 1 - \sigma & \text{for} & \frac{1}{2} \leq \sigma \leq 1, \\ = 0 & \text{for} & 1 \leq \sigma. \end{array} \right..\]
Let $\varepsilon > 0$ be fixed, $\eta < 0$ be fixed, and $\nu$ be integral, $\geq 0$, and fixed. Then, uniformly for $\sigma \geq \eta$,
\[\zeta^{(\nu)}(s) = O(t^{\tau(\sigma)+\varepsilon}).\]
\par}

The theorem thus says that for $\sigma \geq \eta$, $t \geq 1$, the quotient
\[\frac{|\zeta^{(\nu)}(s)|}{t^{\tau(\sigma)+\varepsilon}}\]
lies below a fixed bound. Of course, once it holds for $\eta < 0$, the same follows a fortiori for $\eta \geq 0$.

\textbf{Proof:} By \Go{\Here-s-46}{§~46} we have, uniformly for $\sigma \geq 1$,
\FA{228-4}\[\begin{aligned} \zeta(s) &= O(\log t) \\ &= O(t^{\varepsilon}) \\ &= O(t^{\tau(\sigma)+\varepsilon}).\end{aligned} \tag{4}\]

For $\frac{1}{2} \leq \sigma \leq 1$, $t \geq 1$, we have by \Go{\Here-s-46}{§~46}
\[\zeta(s) = \sum\limits_{n=1}^{t+1} \frac{1}{n^s} + \frac{1}{s-1} \frac{1}{([t]+1)^{s-1}} - s \sum\limits_{n=t+1}^{\infty} \int\limits_{n}^{n+1} \frac{(u-n)\,du}{u^{s+1}},\]
\Pg{814}\[\begin{aligned} |\zeta(s)| &< \sum\limits_{n=1}^{t+1} \frac{1}{n^{\sigma}} + \frac{1}{t} \frac{1}{([t]+1)^{\sigma-1}} + (1+t) \sum\limits_{n=t+1}^{\infty} \int\limits_{n}^{n+1} \frac{du}{u^{\sigma+1}} \\ &< \sum\limits_{n=1}^{t+1} \frac{n^{1-\sigma}}{n} + \frac{1}{t}(t+1)^{1-\sigma} + 2t \int\limits_{t}^{\infty} \frac{du}{u^{\sigma+1}} \\ &\leq (t+1)^{1-\sigma} \sum\limits_{n=1}^{t+1} \frac{1}{n} + \frac{1}{t}(t+1)^{1-\sigma} + 2t \frac{1}{\sigma t^{\sigma}};\end{aligned}\]
so uniformly for $\frac{1}{2} \leq \sigma \leq 1$,
\FA{228-5}\[\begin{aligned} \zeta(s) &= O(t^{1-\sigma} \log t) + O(t^{-\sigma}) + O(t^{1-\sigma}) \\ &= O(t^{1-\sigma} \log t) \\ &= O(t^{1-\sigma+\varepsilon}) \\ &= O(t^{\tau(\sigma)+\varepsilon}).\end{aligned} \tag{5}\]

On the other hand, in \Go{\Here-s-218}{§~218} we established that for $\frac{1}{2} \leq \sigma \leq 1 - \eta$ we have, uniformly,
\FA{228-6}\[\Gamma(\sigma + ti) = O\left(e^{-\frac{\pi}{2}t} t^{\sigma-\frac{1}{2}}\right). \tag{6}\]
We also find, uniformly for $\frac{1}{2} \leq \sigma \leq 1 - \eta$,
\FA{228-7}\[\begin{aligned} \cos\left(\frac{\pi}{2}(\sigma + ti)\right) &= \frac{1}{2}\left(e^{-\frac{\pi}{2}t+\frac{\pi}{2}\sigma i} + e^{\frac{\pi}{2}t-\frac{\pi}{2}\sigma i}\right) \\ &= O\left(e^{\frac{\pi}{2}t}\right).\end{aligned} \tag{7}\]

Because of the functional equation
\[\zeta(1 - \sigma - ti) = \frac{2}{(2\pi)^{\sigma+ti}} \Gamma(\sigma + ti) \cos\left(\frac{\pi}{2}(\sigma + ti)\right) \zeta(\sigma + ti),\]
\FR{228-6}{(6)} and \FR{228-7}{(7)} give, uniformly for $\frac{1}{2} \leq \sigma \leq 1 - \eta$,
\[\begin{aligned} |\zeta(1 - \sigma + ti)| &= |\zeta(1 - \sigma - ti)| \\ &= |\zeta(\sigma + ti)|\, O(1)\, O\left(e^{-\frac{\pi}{2}t} t^{\sigma-\frac{1}{2}}\right) O\left(e^{\frac{\pi}{2}t}\right) \\ &= |\zeta(\sigma + ti)|\, O\left(t^{\sigma-\frac{1}{2}}\right),\end{aligned}\]
that is, on writing $1 - \sigma$ in place of $\sigma$, uniformly for $\eta \leq \sigma \leq \frac{1}{2}$,
\FA{228-8}\[|\zeta(\sigma + ti)| = |\zeta(1 - \sigma + ti)|\, O\left(t^{\frac{1}{2}-\sigma}\right). \tag{8}\]

\Pg{815}For $0 \leq \sigma \leq \frac{1}{2}$, \FR{228-8}{(8)} gives by \FR{228-5}{(5)}, uniformly,
\FA{228-9}\[\begin{aligned} \zeta(s) &= O\left(t^{\tau(1-\sigma)+\varepsilon+\frac{1}{2}-\sigma}\right) \\ &= O\left(t^{\sigma+\varepsilon+\frac{1}{2}-\sigma}\right) \\ &= O\left(t^{\frac{1}{2}+\varepsilon}\right) \\ &= O(t^{\tau(\sigma)+\varepsilon}),\end{aligned} \tag{9}\]
and for $\eta \leq \sigma \leq 0$ it gives, uniformly,
\FA{228-10}\[\begin{aligned} \zeta(s) &= O\left(t^{\tau(1-\sigma)+\varepsilon+\frac{1}{2}-\sigma}\right) \\ &= O\left(t^{\frac{1}{2}-\sigma+\varepsilon}\right) \\ &= O(t^{\tau(\sigma)+\varepsilon}).\end{aligned} \tag{10}\]

With \FR{228-4}{(4)}, \FR{228-5}{(5)}, \FR{228-9}{(9)}, and \FR{228-10}{(10)} the assertion
\[\zeta^{(\nu)}(s) = O(t^{\tau(\sigma)+\varepsilon})\]
(uniformly for $\sigma \geq \eta$) is proved first in the case $\nu = 0$. But the general case follows easily from this. For if a $\nu \geq 1$ is given, then by what we have already proved, uniformly for $\sigma \geq \eta - \varepsilon$,
\[\zeta(s) = O(t^{\tau(\sigma)+\varepsilon});\]
for $\sigma \geq \eta$, $t > \varepsilon$, all points of the circle of radius $\varepsilon$ about $\sigma + ti$ have abscissa $\geq \eta - \varepsilon$\Sic{44}, and the circle does not contain the pole 1; hence $\varepsilon^{\nu}|\zeta^{(\nu)}(\sigma + ti)|$ is at most the maximum of $|\zeta(s)|$ on this circle; since the ordinate of every point on the circle is $\leq t + \varepsilon$ and its abscissa $\geq \sigma - \varepsilon$, this maximum is, uniformly in the half-plane $\sigma \geq \eta$,
\[O((t + \varepsilon)^{\tau(\sigma-\varepsilon)+\varepsilon});\]
since the inequality
\[\tau(\sigma - \varepsilon) \leq \tau(\sigma) + \varepsilon\]
evidently holds everywhere, we have, uniformly for $\sigma \geq \eta$,
\[\begin{aligned} \zeta^{(\nu)}(\sigma + ti) &= O((t + \varepsilon)^{\tau(\sigma)+2\varepsilon}) \\ &= O((2t)^{\tau(\sigma)+2\varepsilon}) \\ &= O(2^{\tau(\sigma)+2\varepsilon} t^{\tau(\sigma)+2\varepsilon}) \\ &= O(t^{\tau(\sigma)+2\varepsilon}).\end{aligned}\]
So for $\sigma \geq \eta$ we have, uniformly,
\[\zeta^{(\nu)}(s) = O(t^{\tau(\sigma)+2\varepsilon}),\]
\Pg{816}that is, uniformly,
\[\zeta^{(\nu)}(s) = O(t^{\tau(\sigma)+\varepsilon}),\]
as asserted.

Now at last we come to the following:

\textbf{Theorem:} {\itshape If
\[\begin{aligned} \beta &> -\frac{1}{2}, \\ \gamma &> -\frac{1}{2}, \\ \beta + \gamma &> 1, \\ \beta &\gtrless 1, \\ \gamma &\gtrless 1,\end{aligned}\]
then
\[\lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \zeta^{(\nu_1)}(\beta + ti)\zeta^{(\nu_2)}(\gamma - ti)dt = \zeta^{(\nu_1+\nu_2)}(\beta + \gamma).\]
\par}

\textbf{Proof:} Since for $\beta > 1$, $\gamma > 1$ this is nothing new, we may assume $\gamma < 1$. Choose $\gamma'$ so that
\[\beta + \gamma - 1 < \gamma' < \beta + \gamma\]
and at the same time
\[1 < \gamma';\]
set
\[\beta' = \beta + \gamma - \gamma';\]
then
\[\begin{gathered} \gamma < \gamma', \\ \beta' < \beta, \\ 0 < \beta' < 1,\end{gathered}\]
and so by what precedes,
\[\begin{aligned} \lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \zeta^{(\nu_1)}(\beta' + ti)\zeta^{(\nu_2)}(\gamma' - ti)dt &= \zeta^{(\nu_1+\nu_2)}(\beta' + \gamma') \\ &= \zeta^{(\nu_1+\nu_2)}(\beta + \gamma).\end{aligned}\]
Thus the theorem will be proved if we can establish
\[\int\limits_{-\omega}^{\omega} \zeta^{(\nu_1)}(\beta + ti)\zeta^{(\nu_2)}(\gamma - ti)dt = \int\limits_{-\omega}^{\omega} \zeta^{(\nu_1)}(\beta' + ti)\zeta^{(\nu_2)}(\gamma' - ti)dt + o(\omega),\]
that is,
\FA{228-11}\[\int\limits_{\beta-\omega i}^{\beta+\omega i} \zeta^{(\nu_1)}(s)\zeta^{(\nu_2)}(\beta + \gamma - s)ds - \int\limits_{\beta'-\omega i}^{\beta'+\omega i} \zeta^{(\nu_1)}(s)\zeta^{(\nu_2)}(\beta + \gamma - s)ds = o(\omega). \tag{11}\]
\Pg{817}Applying Cauchy's theorem to the rectangle with vertices $\beta \pm \omega i$, $\beta' \pm \omega i$ gives the left-hand side of \FR{228-11}{(11)} as the sum of the two integrals taken over the horizontal segments plus a constant, namely the sum of any residues at the poles 1 or\footnote{The pole $\beta + \gamma - 1$ certainly belongs to the domain, since
\[\beta' < \beta + \gamma - 1 < \beta;\]
the pole 1 does so only in the case
\[\beta > 1.\]
The two poles may also coincide.} $\beta + \gamma - 1$. Since those horizontal paths have length $\beta - \beta'$, independent of $\omega$, everything is proved if we can show that, uniformly on them,
\FA{228-12}\[\zeta^{(\nu_1)}(s)\zeta^{(\nu_2)}(\beta + \gamma - s) = o(\omega). \tag{12}\]

Now by what we have proved about the zeta function, for $s = \sigma \pm \omega i$ and a given $\varepsilon > 0$ we have, uniformly on the interval $\beta' \leq \sigma \leq \beta$,
\[\zeta^{(\nu_1)}(s)\zeta^{(\nu_2)}(\beta + \gamma - s) = O(\omega^{\tau(\sigma)+\tau(\beta+\gamma-\sigma)+\varepsilon}).\]

First, for $0 \leq \sigma \leq \frac{1}{2}$ (since $\frac{1}{2} < \beta + \gamma - \sigma$), we have
\FA{228-13}\[\begin{aligned} \tau(\sigma) + \tau(\beta + \gamma - \sigma) &\leq \frac{1}{2} + \text{Max. }(1 - \beta - \gamma + \sigma, 0) \\ &\leq \frac{1}{2} + \text{Max. }(\frac{3}{2} - \beta - \gamma, 0) \\ &= \text{Max. }(2 - \beta - \gamma, \frac{1}{2});\end{aligned} \tag{13}\]
second, for $\frac{1}{2} \leq \sigma \leq 1$, wherever $0 \leq \beta + \gamma - \sigma \leq \frac{1}{2}$\footnote{Which occurs only for $\beta + \gamma \leq \frac{3}{2}$.},
\FA{228-14}\[\begin{aligned} \tau(\sigma) + \tau(\beta + \gamma - \sigma) &\leq 1 - \sigma + \frac{1}{2} \\ &= \frac{3}{2} - \sigma \\ &\leq \frac{3}{2} - (\beta + \gamma - \frac{1}{2}) \\ &= 2 - \beta - \gamma,\end{aligned} \tag{14}\]
but wherever $\frac{1}{2} \leq \beta + \gamma - \sigma$,
\FA{228-15}\[\begin{aligned} \tau(\sigma) + \tau(\beta + \gamma - \sigma) &\leq 1 - \sigma + \text{Max. }(1 - \beta - \gamma + \sigma, 0) \\ &= \text{Max. }(2 - \beta - \gamma, 1 - \sigma) \\ &\leq \text{Max. }(2 - \beta - \gamma, \frac{1}{2});\end{aligned} \tag{15}\]
third, a case to consider only if $\beta > 1$, for $1 \leq \sigma \leq \beta$ (since in any case $\beta + \gamma - \sigma \geq \gamma$),
\FA{228-16}\[\begin{aligned} \tau(\sigma) + \tau(\beta + \gamma - \sigma) &= \tau(\beta + \gamma - \sigma) \\ &\leq \tau(\gamma).\end{aligned} \tag{16}\]

\Pg{818}Now each of the constant right-hand sides of \FR{228-13}{(13)}, \FR{228-14}{(14)}, \FR{228-15}{(15)}, and \FR{228-16}{(16)} is less than 1; for \FR{228-13}{(13)}, \FR{228-14}{(14)}, and \FR{228-15}{(15)} this follows from the assumption
\[\beta + \gamma > 1,\]
and for \FR{228-16}{(16)} from the assumption
\[\gamma > -\frac{1}{2}.\]

Thus we can choose a positive $\varepsilon$ so that, uniformly for $\beta' \leq \sigma \leq \beta$,
\[\tau(\sigma) + \tau(\beta + \gamma - \sigma) + \varepsilon\]
lies below a number $< 1$. This proves \FR{228-12}{(12)}, and with it the theorem.

For $\beta = 1$ or $\gamma = 1$ it certainly cannot hold, since the integral
\[\int\limits_{-\omega}^{\omega} \zeta^{(\nu_1)}(\beta + ti)\zeta^{(\nu_2)}(\gamma - ti)dt\]
is then meaningless. Still, the theorem can also be stated in a form that lifts the prohibition on $\beta = 1$ and $\gamma = 1$ but otherwise leaves the hypotheses unchanged, namely, on setting
\[\zeta(s) - \frac{1}{s-1} = Z(s),\]
as
\FA{228-17}\[\lim_{\omega=\infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} Z^{(\nu_1)}(\beta + ti)Z^{(\nu_2)}(\gamma - ti)dt = \zeta^{(\nu_1+\nu_2)}(\beta + \gamma). \tag{17}\]
Indeed, $Z^{(\nu)}(s)$ differs from $\zeta^{(\nu)}(s)$ by the additional term
\[-\frac{(-1)^{\nu}\nu!}{(s-1)^{\nu+1}},\]
which for fixed $\sigma > 0$ and increasing $|t|$ is in any case
\[\begin{aligned}{}&= O\left(\frac{1}{|t|^{\nu+1}}\right) \\ &= O\left(\frac{1}{|t|}\right),\end{aligned}\]
so that as $|t|$ increases, since $\beta > -\frac{1}{2}$, $\gamma > -\frac{1}{2}$, with a suitably chosen positive $\vartheta < 1$ \Pg{819}we have
\[\begin{aligned} Z^{(\nu_1)}(\beta+ti)\,Z^{(\nu_2)}(\gamma-ti) &= \left(\zeta^{(\nu_1)}(\beta+ti)+O\left(\frac{1}{|t|}\right)\right)\left(\zeta^{(\nu_2)}(\gamma-ti)+O\left(\frac{1}{|t|}\right)\right) \\ &= \zeta^{(\nu_1)}(\beta+ti)\,\zeta^{(\nu_2)}(\gamma-ti)+O(|t|^{\vartheta})\,O\left(\frac{1}{|t|}\right)+O\left(\frac{1}{|t|^2}\right) \\ &= \zeta^{(\nu_1)}(\beta+ti)\,\zeta^{(\nu_2)}(\gamma-ti)+O(|t|^{\vartheta-1}),\end{aligned}\]
and this additional term does not matter in view of
\[\begin{aligned} \int\limits_{-\omega}^{\omega} O(|t|^{\vartheta-1})\,dt &= O(\omega^{\vartheta}) \\ &= o(\omega).\end{aligned}\]
So \FR{228-17}{(17)} follows from the old formula with $\zeta(s)$ first for $\beta>1$, $\gamma>1$ and $0<\beta<1$, $\gamma>1$ (and of course also for all the other pairs of values considered there); from this, in turn, we obtain \FR{228-17}{(17)} under the hypotheses of the preceding theorem, without the prohibition on $\beta=1$, $\gamma=1$, by applying Cauchy's theorem, which is now permitted, in the manner of the last proof.

\OpenPart{part-25}{\Pg{820}Part Twenty-Five.}{Representation of the finite sum of the coefficients of a Dirichlet series.}{Part Twenty-Five. Representation of the finite sum of the coefficients of a Dirichlet series}

\setcounter{footnote}{0}\PaperStart{78}{77. Estimates for Dirichlet series.}
\PartTitle{Chapter Seventy-Seven.}{Estimates for Dirichlet series.}

\Sect{229}{§~229.\SourceMark{229}}{A vertical line.}{§ 229. A vertical line.}

Let the $\lambda_n$ now be quite arbitrary again: they need only be distinct and increase monotonically to infinity, with no restriction such as that in \Go{\Here-s-223}{§~223}.

The aim of Part Twenty-Five is to prove, for every Dirichlet series
\[f(s)=\sum\limits_{n=1}^{\infty}a_n e^{-\lambda_n s},\]
that integration along a vertical line $\sigma=\gamma$ in the interior of the region of convergence, with $\gamma>0$, gives
\[\lim_{\omega=\infty}\int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{xs}}{s}f(s)\,ds=2\pi i\sideset{}{'}\sum\limits_{\lambda_n\leq x}a_n,\]
where $\sideset{}{'}\sum$ indicates that if
\[x=\lambda_{n_0}\]
(that is, if $x$ is a $\lambda$), the last term $a_{n_0}$ receives the factor $\frac{1}{2}$.

After some preliminary considerations in Chapter 77, the proof in Chapter 78, for series with a region of absolute convergence and within that region of absolute convergence, will go through exactly as the corresponding proof did earlier for the type
\[\lambda_n=\log n\]
in \Go{\Here-s-86}{§~86}. For series with a region of absolute convergence, it will then be easy, still in Chapter 78, to pass to the strip of conditional convergence.

\Pg{821}The proof in Chapter 79 of the assertion in the general case of series without a region of absolute convergence\footnote{That is, series for which it is not known whether they have a region of absolute convergence.} will be more difficult. It does cover the easier case of Chapter 78, but it is still of interest to give the more direct treatment of that case.

Here in \Go{\Here-s-229}{§~229} we are concerned with the following:

\AtKey{\Here-th-2404}\textbf{Theorem 43:} {\itshape Suppose
\[f(s)=\sum\limits_{n=1}^{\infty}a_n e^{-\lambda_n s}\]
is convergent for $\sigma>\beta$. Then for fixed $\varepsilon>0$ we have
\[f(\beta+\varepsilon+ti)=o(t).\]
\par}

Theorem \Go{\Here-th-2300}{33} had already proved this, but only on the assumption that there is a domain of absolute convergence.

\textbf{Proof:} Put
\[\sum\limits_{n=1}^{m}a_n e^{-\lambda_n\left(\beta+\frac{\varepsilon}{2}\right)}=S(m);\]
then for every integer $m\geq 1$ we have
\[|S(m)|<c.\]
Now if, for $x\geq\lambda_1$, the number $y$ is determined by
\[\lambda_y\leq x<\lambda_{y+1},\]
we have
\[\begin{aligned}{}&f(\beta+\varepsilon+ti)=\sum\limits_{n=1}^{y}a_n e^{-\lambda_n(\beta+\varepsilon+ti)}+\sum\limits_{n=y+1}^{\infty}(S(n)-S(n-1))\,e^{-\lambda_n\left(\frac{\varepsilon}{2}+ti\right)} \\ &=\sum\limits_{n=1}^{y}a_n e^{-\lambda_n(\beta+\varepsilon+ti)}+\left(\frac{\varepsilon}{2}+ti\right)\sum\limits_{n=y+1}^{\infty}S(n)\int\limits_{\lambda_n}^{\lambda_{n+1}}e^{-u\left(\frac{\varepsilon}{2}+ti\right)}\,du-S(y)e^{-\lambda_{y+1}\left(\frac{\varepsilon}{2}+ti\right)}, \\ &|f(\beta+\varepsilon+ti)|\leq\sum\limits_{n=1}^{y}|a_n|\,e^{-\lambda_n(\beta+\varepsilon)}+\sqrt{\frac{\varepsilon^2}{4}+t^2}\;c\sum\limits_{n=y+1}^{\infty}\int\limits_{\lambda_n}^{\lambda_{n+1}}e^{-\frac{\varepsilon}{2}u}\,du+c\,e^{-\lambda_{y+1}\frac{\varepsilon}{2}};\end{aligned}\]
consequently, since
\[a_n=O(e^{\lambda_n(\beta+\varepsilon)}),\]
and leaving open the choice of $x$ as a function of $t$ increasing to infinity, \Pg{822}we have
\[\begin{aligned} f(\beta+\varepsilon+ti)&=O\sum\limits_{n=1}^{y}1+O\left(t\int\limits_{\lambda_{y+1}}^{\infty}e^{-\frac{\varepsilon}{2}u}\,du\right)+O\left(e^{-\frac{\varepsilon}{2}x}\right) \\ &=O(y)+O\left(t\int\limits_{x}^{\infty}e^{-\frac{\varepsilon}{2}u}\,du\right)+O\left(e^{-\frac{\varepsilon}{2}x}\right) \\ &=O(y)+O\left(te^{-\frac{\varepsilon}{2}x}\right).\end{aligned}\]
Let $x=x(t)$ be chosen so that, first, the number of $\lambda_n\leq x$ satisfies
\[y=y(x)=o(t)\]
and, second,
\[\lim_{t=\infty}x=\infty.\]
This is of course possible, and gives the assertion
\[f(\beta+\varepsilon+ti)=o(t).\]

\Sect{230}{§~230.\SourceMark{230}}{A strip and a half-plane.}{§ 230. A strip and a half-plane.}

\AtKey{\Here-th-2408}\textbf{Theorem 44:} {\itshape Suppose
\[f(s)=\sum\limits_{n=1}^{\infty}a_n e^{-\lambda_n s}\]
is convergent for $\sigma>\beta$. Then for fixed $\varepsilon>0$ and fixed $\eta>\beta+\varepsilon$ we have, uniformly in the strip $\beta+\varepsilon\leq\sigma\leq\eta$,
\[f(\sigma+ti)=o(t);\]
that is, the quotient
\[\frac{|f(\sigma+ti)|}{t}\]
is less than $\delta$ for all those $\sigma$ provided only that
\[t\geq t_0=t_0(\delta).\]
\par}

\textbf{Proof:} Let $x=x(t)$ have the same meaning as in the \Go{\Here-s-229}{preceding section}, and likewise $S(m)$ and $y=y(x)$. Then for $\sigma\geq\beta+\varepsilon$ we have
\FA{230-1}\[\left\{\begin{aligned} f(\sigma+ti)=&\sum\limits_{n=1}^{y}a_n e^{-\lambda_n(\sigma+ti)}+\left(\sigma-\beta-\frac{\varepsilon}{2}+ti\right)\sum\limits_{n=y+1}^{\infty}S(n)\int\limits_{\lambda_n}^{\lambda_{n+1}}e^{-u\left(\sigma-\beta-\frac{\varepsilon}{2}+ti\right)}\,du \\ &-S(y)e^{-\lambda_{y+1}\left(\sigma-\beta-\frac{\varepsilon}{2}+ti\right)}. \end{aligned}\right.. \tag{1}\]

\Pg{823}Here we have
\[\left|\sum\limits_{n=1}^{y} a_n e^{-\lambda_n(\sigma+ti)}\right| \leq \sum\limits_{n=1}^{y} |a_n| e^{-\lambda_n\sigma};\]
for the negative $\lambda_n$, of which there are at most finitely many, we have in the interval $\beta+\varepsilon \leq \sigma \leq \eta$
\[|a_n| e^{-\lambda_n\sigma} \leq |a_n| e^{-\lambda_n\eta};\]
for the $\lambda_n \geq 0$ we have in the interval $\beta+\varepsilon \leq \sigma \leq \eta$
\[|a_n| e^{-\lambda_n\sigma} \leq |a_n| e^{-\lambda_n(\beta+\varepsilon)};\]
hence for $\beta+\varepsilon \leq \sigma \leq \eta$ we have
\[\begin{aligned} \sum\limits_{n=1}^{y} a_n e^{-\lambda_n(\sigma+ti)}\Sic{45} &= O\sum\limits_{n=1}^{y} 1 \\ &= O(y) \\ &= o(t).\end{aligned}\]

Further, since for all sufficiently large $t$ we have
\[x > 0,\]
for the second term on the right of \FR{230-1}{(1)} we have
\[\begin{aligned} \left(\sigma-\beta-\frac{\varepsilon}{2}+ti\right)\Sic{46}\sum\limits_{n=y+1}^{\infty} S(n)\int\limits_{\lambda_n}^{\lambda_{n+1}} e^{-u\left(\sigma-\beta-\frac{\varepsilon}{2}+ti\right)}\,du &= O\left(t\sum\limits_{n=y+1}^{\infty}\int\limits_{\lambda_n}^{\lambda_{n+1}} e^{-\frac{\varepsilon}{2}u}\,du\right) \\ &= O\left(t\int\limits_{\lambda_{y+1}}^{\infty} e^{-\frac{\varepsilon}{2}u}\,du\right) \\ &= O\left(t\int\limits_{x}^{\infty} e^{-\frac{\varepsilon}{2}u}\,du\right) \\ &= O\left(te^{-\frac{\varepsilon}{2}x}\right),\end{aligned}\]
and for the third term on the right of \FR{230-1}{(1)},
\[\begin{aligned} -S(y)e^{-\lambda_{y+1}\left(\sigma-\beta-\frac{\varepsilon}{2}+ti\right)} &= O\left(e^{-\lambda_{y+1}\frac{\varepsilon}{2}}\right) \\ &= O\left(e^{-\frac{\varepsilon}{2}x}\right).\end{aligned}\]

So we get
\[\begin{aligned} f(\sigma+ti) &= o(t)+O\left(te^{-\frac{\varepsilon}{2}x}\right)+O\left(e^{-\frac{\varepsilon}{2}x}\right) \\ &= o(t)+o(t)+o(t) \\ &= o(t).\end{aligned}\]

\AtKey{\Here-th-2413}\Pg{824}\textbf{Theorem 45:} {\itshape If $\lambda_1 \geq 0$\footnote{Not otherwise, of course.}, we even have, uniformly for all $\sigma \geq \beta+\varepsilon$,
\[f(\sigma+ti) = o(t).\]
\par}

So $\eta$ has dropped out.

\textbf{Proof:} In dealing with the first term on the right of \FR{230-1}{(1)}, we now have throughout
\[\left|a_n e^{-\lambda_n(\sigma+ti)}\right| < |a_n| e^{-\lambda_n(\beta+\varepsilon)},\]
so for $\sigma \geq \beta+\varepsilon$ that term is
\[O(y) = o(t).\]

For the second term I now argue as follows, taking positive $t$ large enough from the start that $x > 0$:
\[\begin{aligned} \left|\left(\sigma-\beta-\frac{\varepsilon}{2}+ti\right)\sum\limits_{n=y+1}^{\infty} S(n)\int\limits_{\lambda_n}^{\lambda_{n+1}} e^{-u\left(\sigma-\beta-\frac{\varepsilon}{2}+ti\right)}\,du\right| &\leq \left|\sigma-\beta-\frac{\varepsilon}{2}+ti\right| c\sum\limits_{n=y+1}^{\infty}\int\limits_{\lambda_n}^{\lambda_{n+1}} e^{-u\left(\sigma-\beta-\frac{\varepsilon}{2}\right)}\,du \\ &< c\left|\sigma-\beta-\frac{\varepsilon}{2}+ti\right|\int\limits_{x}^{\infty} e^{-u\left(\sigma-\beta-\frac{\varepsilon}{2}\right)}\,du \\ &= c\left|\sigma-\beta-\frac{\varepsilon}{2}+ti\right|\frac{e^{-x\left(\sigma-\beta-\frac{\varepsilon}{2}\right)}}{\sigma-\beta-\frac{\varepsilon}{2}} \\ &\leq c\,\frac{\left|\sigma-\beta-\frac{\varepsilon}{2}+ti\right|}{\sigma-\beta-\frac{\varepsilon}{2}}\,e^{-\frac{\varepsilon}{2}x} \\ &\leq c\,\frac{\sigma-\beta-\frac{\varepsilon}{2}+t}{\sigma-\beta-\frac{\varepsilon}{2}}\,e^{-\frac{\varepsilon}{2}x} \\ &= c\left(1+\frac{t}{\sigma-\beta-\frac{\varepsilon}{2}}\right)e^{-\frac{\varepsilon}{2}x} \\ &\leq c\left(1+\frac{t}{\frac{\varepsilon}{2}}\right)e^{-\frac{\varepsilon}{2}x} \\ &= o(t).\end{aligned}\]

\Pg{825}The third term, as above, is
\[\begin{aligned} O\left(e^{-\lambda_{y+1}\frac{\varepsilon}{2}}\right) &= O\left(e^{-\frac{\varepsilon}{2}x}\right) \\ &= o(t).\end{aligned}\]

This proves
\[\begin{aligned} f(\sigma+ti) &= o(t)+o(t)+o(t) \\ &= o(t).\end{aligned}\]

For series with a region of absolute convergence, Theorem \Go{\Here-th-2300}{33} gives a sharper result; after all, no restrictive assumption on the $\lambda_n$ was used in its proof. As has already been pointed out several times, every series with a region of convergence also has a region of absolute convergence if for its sequence of $\lambda_n$ we have
\[\limsup\limits_{n=\infty}\frac{\log n}{\lambda_n} < \infty.\]

\setcounter{footnote}{0}\PaperStart{79}{78. The representation of the sum of the coefficients for series with a region of absolute convergence.}
\PartTitle{Chapter Seventy-Eight.}{The representation of the sum of the coefficients for series with a region of absolute convergence.}

\Sect{231}{§~231.\SourceMark{231}}{The vertical line in the region of absolute convergence.}{§ 231. The vertical line in the region of absolute convergence.}

\AtKey{\Here-th-2422}\textbf{Theorem 46:} {\itshape If
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\]
is absolutely convergent for $\sigma = \gamma$, where $\gamma > 0$\footnote{$\sigma = \gamma$ may also be the boundary line of absolute convergence, provided only that the series converges absolutely there.}, then for every real $x$ we have
\[\lim\limits_{\omega=\infty}\int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{xs}}{s}f(s)\,ds = 2\pi i\sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n.\]
\par}

\textbf{Proof:} By \Go{\Here-s-86}{§~86}, assuming $\omega > 0$, we have for $z > 0$
\[\left|\int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{zs}}{s}\,ds-2\pi i\right| \leq \frac{2}{\omega}\,\frac{e^{z\gamma}}{z},\]
\Pg{826}for $z = 0$
\[\left|\int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{zs}}{s}\,ds-\pi i\right| \leq \frac{2}{\omega}\gamma,\]
and for $z < 0$
\[\left|\int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{zs}}{s}\,ds\right| \leq \frac{2}{\omega}\,\frac{e^{z\gamma}}{-z}.\]

From
\[\begin{aligned} \int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{xs}}{s}f(s)\,ds &= \int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{xs}}{s}\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\,ds \\ &= \sum\limits_{n=1}^{\infty} a_n\int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{(x-\lambda_n)s}}{s}\,ds\end{aligned}\]
it follows that
\[\int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{xs}}{s}f(s)\,ds-2\pi i\sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n = \sum\limits_{n=1}^{\infty} a_n\left(\int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{(x-\lambda_n)s}}{s}\,ds-\varepsilon_n\pi i\right),\]
where
\[\varepsilon_n = 2,\quad 1,\quad 0\]
according as
\[\lambda_n < x, = x, > x,\]
and hence
\FA{231-1}\[\left|\int\limits_{\gamma-\omega i}^{\gamma+\omega i}\frac{e^{xs}}{s}f(s)\,ds-2\pi i\sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n\right| \leq \frac{2}{\omega}\sum\limits_{\lambda_n < x}|a_n|\frac{e^{(x-\lambda_n)\gamma}}{x-\lambda_n}+\frac{2}{\omega}\gamma\sum\limits_{\lambda_n = x}|a_n|+\frac{2}{\omega}\sum\limits_{\lambda_n > x}|a_n|\frac{e^{(x-\lambda_n)\gamma}}{\lambda_n-x}, \tag{1}\]
where the middle sum is understood to be 0 if there is no $\lambda_n = x$; the last sum really is convergent, since
\[\sum\limits_{n=1}^{\infty}|a_n| e^{-\lambda_n\gamma}\]
converges by hypothesis. Since the right side of \FR{231-1}{(1)} has limit 0 for $\omega = \infty$, the theorem is proved.

\Sect{232}{§~232.\SourceMark{232}}{Passing to another vertical line in the region of convergence.}{§ 232. Passing to another vertical line in the region of convergence.}

\AtKey{\Here-th-2426}\textbf{Theorem 47:} {\itshape Suppose the series
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\]
\Pg{827}has a region of absolute convergence; let $\gamma > 0$, and let the line $\sigma = \gamma$ lie in the interior of the region of convergence, that is, let $\gamma$ be greater than the abscissa of convergence. Then
\[\lim\limits_{\omega=\infty} \int\limits_{\gamma-\omega i}^{\gamma+\omega i} \frac{e^{xs}}{s} f(s)\, ds = 2\pi i \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n.\]
\par}

\textbf{Proof:} Choose $\gamma'$ so that the series $f(s)$ converges absolutely for $\sigma = \gamma'$. Then by Theorem \Go{\Here-th-2422}{46} we have
\[2\pi i \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n = \lim\limits_{\omega=\infty} \int\limits_{\gamma'-\omega i}^{\gamma'+\omega i} \frac{e^{xs}}{s} f(s)\, ds.\]

Applying Cauchy's theorem to the rectangle with vertices $\gamma \pm \omega i$, $\gamma' \pm \omega i$, we get
\[\int\limits_{\gamma-\omega i}^{\gamma+\omega i} \frac{e^{xs}}{s} f(s)\, ds = \int\limits_{\gamma-\omega i}^{\gamma'-\omega i} \frac{e^{xs}}{s} f(s)\, ds + \int\limits_{\gamma'-\omega i}^{\gamma'+\omega i} \frac{e^{xs}}{s} f(s)\, ds + \int\limits_{\gamma'+\omega i}^{\gamma+\omega i} \frac{e^{xs}}{s} f(s)\, ds.\]

By Theorem \Go{\Here-th-2408}{44}, and in fact already by Theorem \Go{\Here-th-2300}{33}, we have uniformly in the first and third integrals
\[f(s) = o(\omega),\]
hence uniformly (for fixed $x$, of course)
\[\frac{e^{xs}}{s} f(s) = o(1);\]
these integrals along paths of fixed length are therefore $o(1)$, so that
\[\begin{aligned} \lim\limits_{\omega=\infty} \int\limits_{\gamma-\omega i}^{\gamma+\omega i} \frac{e^{xs}}{s} f(s)\, ds &= \lim\limits_{\omega=\infty} \int\limits_{\gamma'-\omega i}^{\gamma'+\omega i} \frac{e^{xs}}{s} f(s)\, ds \\ &= 2\pi i \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n.\end{aligned}\]

\setcounter{footnote}{0}\PaperStart{80}{79. The representation of the sum of the coefficients for general Dirichlet series.}
\PartTitle{\Pg{828}Chapter Seventy-Nine.}{The representation of the sum of the coefficients for general Dirichlet series.}

\Sect{233}{§~233.\SourceMark{233}}{The representation.}{§ 233. The representation.}

\AtKey{\Here-th-2432}\textbf{Theorem 48:} {\itshape If the line $\sigma = \gamma$, where $\gamma > 0$, lies in the interior of the region of convergence of
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s},\]
then
\[\lim\limits_{\omega=\infty} \int\limits_{\gamma-\omega i}^{\gamma+\omega i} \frac{e^{xs}}{s} f(s)\, ds = 2\pi i \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n.\]
\par}

\textbf{Proof:} We may assume without loss of generality that
\[x < \lambda_1,\]
since otherwise we need only separate off finitely many terms at the beginning of the series and deduce the assertion from
\[\int\limits_{\gamma-\omega i}^{\gamma+\omega i} \frac{e^{xs}}{s} f(s)\, ds = \int\limits_{\gamma-\omega i}^{\gamma+\omega i} \frac{e^{xs}}{s} \left( \sum\limits_{\lambda_n \leq x} a_n e^{-\lambda_n s} + \sum\limits_{\lambda_n > x} a_n e^{-\lambda_n s} \right) ds.\]

So let
\[x < \lambda_1;\]
then the assertion is
\[\lim\limits_{\omega=\infty} \int\limits_{\gamma-\omega i}^{\gamma+\omega i} \frac{1}{s} \sum\limits_{n=1}^{\infty} a_n e^{(x-\lambda_n)s}\, ds = 0.\]

The assertion takes a still simpler form if we set
\[\lambda_n - x = \nu_n\Sic{47}:\]
If the Dirichlet series
\[g(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\nu_n s},\]
\Pg{829}where $\nu_1 > 0$, converges on $\sigma = \gamma$, where $\gamma > 0$, and beyond it to the left, then
\FA{233-1}\[\lim\limits_{\omega=\infty} \int\limits_{\gamma-\omega i}^{\gamma+\omega i} \frac{g(s)}{s}\, ds = 0. \tag{1}\]

So far we have made only superficial transformations; the heart of the theorem lies in this assertion \FR{233-1}{(1)}.

By Cauchy's theorem, if we take $\omega > 0$ and $z > \gamma$, we have
\[\int\limits_{\gamma-\omega i}^{\gamma+\omega i} \frac{g(s)}{s}\, ds = \int\limits_{\gamma-\omega i}^{z-\omega i} \frac{g(s)}{s}\, ds + \int\limits_{z-\omega i}^{z+\omega i} \frac{g(s)}{s}\, ds + \int\limits_{z+\omega i}^{\gamma+\omega i} \frac{g(s)}{s}\, ds.\]

I shall first prove that for $z = \infty$ the second integral on the right has limit $0$, while the other two converge to finite limits.

Putting
\[\sum\limits_{n=1}^{m} a_n e^{-\nu_n \gamma} = S(m),\]
we have for $\sigma > \gamma$
\[\begin{aligned} g(s) &= \sum\limits_{n=1}^{\infty} (S(n) - S(n-1)) e^{-\nu_n(s-\gamma)} \\ &= \sum\limits_{n=1}^{\infty} S(n) \left( e^{-\nu_n(s-\gamma)} - e^{-\nu_{n+1}(s-\gamma)} \right) \\ &= (s-\gamma) \sum\limits_{n=1}^{\infty} S(n) \int\limits_{\nu_n}^{\nu_{n+1}} e^{-u(s-\gamma)}\, du,\end{aligned}\]
so, since
\[|S(n)| < c,\]
\FA{233-2}\[\begin{aligned} |g(s)| &< c\,|s-\gamma| \sum\limits_{n=1}^{\infty} \int\limits_{\nu_n}^{\nu_{n+1}} e^{-u(\sigma-\gamma)}\, du \\ &= c\,|s-\gamma| \int\limits_{\nu_1}^{\infty} e^{-u(\sigma-\gamma)}\, du \\ &= c\, \frac{|s-\gamma|}{\sigma-\gamma}\, e^{-\nu_1(\sigma-\gamma)}.\end{aligned} \tag{2}\]

\Pg{830}On the segment $(z - \omega i \cdots z + \omega i)$, therefore, we have
\[\left| \frac{g(s)}{s} \right| < \frac{1}{z}\, c\, \frac{z-\gamma+\omega}{z-\gamma}\, e^{-\nu_1(z-\gamma)},\]
a bound independent of the point $s$ on the segment and tending to zero for $z = \infty$ since $\nu_1 > 0$. Hence
\[\lim\limits_{z=\infty} \int\limits_{z-\omega i}^{z+\omega i} \frac{g(s)}{s}\, ds = 0.\]

On the lines $t = \omega$ and $t = -\omega$, \FR{233-2}{(2)} gives for $\sigma > \gamma$
\[\left| \frac{g(s)}{s} \right| < c\, \frac{1}{\sigma}\, \frac{\sigma-\gamma+\omega}{\sigma-\gamma}\, e^{-\nu_1(\sigma-\gamma)},\]
and since $\nu_1 > 0$ this bound can be integrated up to $\sigma = \infty$.

Hence
\[\int\limits_{\gamma-\omega i}^{\gamma+\omega i} \frac{g(s)}{s}\, ds = \int\limits_{\gamma-\omega i}^{\infty-\omega i} \frac{g(s)}{s}\, ds - \int\limits_{\gamma+\omega i}^{\infty+\omega i} \frac{g(s)}{s}\, ds.\]

I now assert that each of the two integrals on the right has limit $0$ for $\omega = \infty$. On both paths of integration, for $\sigma > \gamma$, \FR{233-2}{(2)} gives
\[\begin{aligned} \left| \frac{g(s)}{s} \right| &< c \left| \frac{s-\gamma}{s} \right| \frac{1}{\sigma-\gamma}\, e^{-\nu_1(\sigma-\gamma)} \\ &< c\, \frac{|s|+\gamma}{|s|}\, \frac{1}{\sigma-\gamma}\, e^{-\nu_1(\sigma-\gamma)} \\ &< c\, \frac{|s|+|s|}{|s|}\, \frac{1}{\sigma-\gamma}\, e^{-\nu_1(\sigma-\gamma)} \\ &= 2c\, \frac{1}{\sigma-\gamma}\, e^{-\nu_1(\sigma-\gamma)};\end{aligned}\]
the integrals therefore converge uniformly for $\omega > 0$. Thus we need only prove that for fixed $\eta > \gamma$ we have
\[\lim\limits_{\omega=\infty} \int\limits_{\gamma \pm \omega i}^{\eta \pm \omega i} \frac{g(s)}{s}\, ds = 0.\]
But this follows at once from Theorem \Go{\Here-th-2408}{44}, which gives, uniformly for\Sic{48} $s = \sigma \pm \omega i$, $\gamma \leq \sigma \leq \eta$,
\[g(s) = o(\omega),\]
\Pg{831}so that
\[\begin{aligned} \left|\frac{g(s)}{s}\right| &\leq \frac{|g(s)|}{\omega} \\ &= o(1).\end{aligned}\]
This proves Theorem \Go{\Here-th-2432}{48}.

For completeness, it is desirable to settle whether, when $\gamma < 0$ and $\sigma = \gamma$ again lies in the interior of the domain of convergence $\sigma > \alpha$ of $f(s)$, the limit
\[\lim_{\omega = \infty} \int\limits_{\gamma - \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s} f(s)\, ds\]
exists as well. The answer is given by the following:

\AtKey{\Here-th-2445}\textbf{Theorem 49:} For $\alpha < \gamma < 0$ we \emph{have}
\[\lim_{\omega = \infty} \int\limits_{\gamma - \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s} f(s)\, ds = 2\pi i \left( \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n - f(0) \right).\]

\textbf{Proof:} If $\gamma' > 0$ is chosen, Cauchy's theorem gives, when we take account of the behavior of the integrand at the point $s = 0$,
\[\int\limits_{\gamma - \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s} f(s)\, ds = -2\pi i f(0) + \int\limits_{\gamma - \omega i}^{\gamma' - \omega i} \frac{e^{xs}}{s} f(s)\, ds + \int\limits_{\gamma' - \omega i}^{\gamma' + \omega i} \frac{e^{xs}}{s} f(s)\, ds + \int\limits_{\gamma' + \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s} f(s)\, ds.\]
On the two horizontal sides of this rectangle, Theorem \Go{\Here-th-2408}{44} gives uniformly
\[\begin{aligned} f(s) &= o(\omega), \\ \frac{e^{xs} f(s)}{s} &= o(1);\end{aligned}\]
so the first and third integrals on the right have limit $0$ for $\omega = \infty$, and by Theorem \Go{\Here-th-2432}{48} the second has limit
\[2\pi i \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n,\]
and this proves Theorem \Go{\Here-th-2445}{49}.

Of course the distinguished point $0$ in Theorems \Go{\Here-th-2432}{48} and \Go{\Here-th-2445}{49} can be moved anywhere. If
\[s_0 = u + vi\]
is any complex number and
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\]
\Pg{832}converges on $\sigma = \gamma$ and beyond it to the left, with
\[\gamma \gtrless u,\]
then clearly, on putting
\[s = s' + s_0,\]
we have
\[\begin{aligned} \int\limits_{\gamma - \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s - s_0} f(s)\, ds &= \int\limits_{\gamma - u - (\omega + v) i}^{\gamma - u + (\omega - v) i} \frac{e^{x(s' + s_0)}}{s'} f(s' + s_0)\, ds' \\ &= e^{x s_0} \int\limits_{\gamma - u - (\omega + v) i}^{\gamma - u + (\omega - v) i} \frac{e^{xs'}}{s'} f(s' + s_0)\, ds',\end{aligned}\]
where
\[f(s' + s_0) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s_0} e^{-\lambda_n s'}\]
is a Dirichlet series in the variable $s'$ for which $\gamma - u$ lies to the right of its abscissa of convergence. Hence by Theorems \Go{\Here-th-2432}{48} and \Go{\Here-th-2445}{49} we have
\[\lim_{\omega = \infty} \int\limits_{\gamma - u - \omega i}^{\gamma - u + \omega i} \frac{e^{xs'}}{s'} f(s' + s_0)\, ds' \left\{ \begin{aligned}{}&= 2\pi i \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n e^{-\lambda_n s_0} & &\text{for } \gamma > u, \\ &= 2\pi i \left( \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n e^{-\lambda_n s_0} - f(s_0) \right) & &\text{for } \gamma < u, \end{aligned} \right.,\]
and so
\[\lim_{\omega = \infty} \int\limits_{\gamma - u - (\omega + v) i}^{\gamma - u + (\omega + v) i} \frac{e^{xs'}}{s'} f(s' + s_0)\, ds' \left\{ \begin{aligned}{}&= 2\pi i \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n e^{-\lambda_n s_0} & &\text{for } \gamma > u, \\ &= 2\pi i \left( \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n e^{-\lambda_n s_0} - f(s_0) \right) & &\text{for } \gamma < u. \end{aligned} \right..\]
Now clearly
\[\lim_{\omega = \infty} \int\limits_{\gamma - u + (\omega - v) i}^{\gamma - u + (\omega + v) i} \frac{e^{xs'}}{s'} f(s' + s_0)\, ds' = 0,\]
since the path has the fixed length $2|v|$ and on it, as $\omega$ increases, the integrand is uniformly
\[o(1).\]
This gives us the following:

\AtKey{\Here-th-2448}\textbf{Theorem 50:} {\itshape We have
\[\lim_{\omega = \infty} \int\limits_{\gamma - \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s - s_0} f(s)\, ds \left\{ \begin{aligned}{}&= 2\pi i \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n e^{(x - \lambda_n) s_0} & &\text{for } \gamma > \Re(s_0), \\ &= 2\pi i \left( \sideset{}{'}\sum\limits_{\lambda_n \leq x} a_n e^{(x - \lambda_n) s_0} - e^{x s_0} f(s_0) \right) & &\text{for } \gamma < \Re(s_0), \end{aligned} \right.,\]
provided the Dirichlet series $f(s)$ converges beyond the line $\sigma = \gamma$.\par}

\Sect{234}{\Pg{833}§~234.\SourceMark{234}}{Proof that the converse fails.}{§ 234. Proof that the converse fails.}

Theorem \Go{\Here-th-2432}{48} gave a necessary condition for an analytic function to be expandable for $\sigma > \varepsilon$, where $\varepsilon \geq 0$, as a Dirichlet series
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}.\]
For every real $x$ and every $\gamma > \varepsilon$, the integral
\[\int\limits_{\gamma - \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s} f(s)\, ds\]
had to converge for $\omega = \infty$ to a limit $J(x, \gamma)$ with the following properties:

1) $J(x, \gamma)$ is independent of $\gamma$.

2) $J(x, \gamma) = J(x)$ is constant for
\[\lambda_n < x < \lambda_{n+1} \qquad (n = 1, 2, \cdots).\]

3) $J(x, \gamma) = J(x)$ is zero for
\[x < \lambda_1.\]

4) At the points $\lambda_n$, $J(x, \gamma) = J(x)$ has the value
\[\lim_{\delta = +0} \frac{J(\lambda_n - \delta) + J(\lambda_n + \delta)}{2} = \frac{1}{2} ( \lim_{\delta = +0} J(\lambda_n - \delta) + \lim_{\delta = +0} J(\lambda_n + \delta)).\]

\AtKey{\Here-th-2455}\textbf{Theorem 51:} {\itshape If a function $f(s)$ is such that the limit
\[\lim_{\omega = \infty} \int\limits_{\gamma - \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s} f(s)\, ds = J(x, \gamma)\]
exists for $\gamma > \varepsilon$, where $\varepsilon \geq 0$, and satisfies the four properties just stated, then $f(s)$ need not be of the form
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\]
for $\sigma > \varepsilon$.\par}

\textbf{Proof:} One example is enough to prove an assertion like this. I shall give two different examples. The first is drawn from the theory of the zeta function and can be given very briefly by using the functional equation that happens \Pg{834}to be available there. The second is artificially constructed; it is more elementary, but longer. In both examples $f(s)$ will in fact be representable in a half-plane as a Dirichlet series; it is only that the abscissa of convergence is greater than $\varepsilon$.

1. Let
\[\begin{aligned} f(s) &= (1 - 2^{2-s})\, \zeta(s - 1), \\ \varepsilon &= \frac{3}{4}.\end{aligned}\]
For $\sigma > 1$, but not throughout $\sigma > \frac{3}{4}$, the series
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{(-1)^{n+1} n}{n^s}\]
is convergent; so by the uniqueness theorem $f(s)$ cannot be represented at all by a Dirichlet series
\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\]
convergent for $\sigma > \frac{3}{4}$. I assert that $J(x, \gamma)$ has its four properties all the same. For $\gamma > 1$ this is clear by the general Theorem \Go{\Here-th-2432}{48}; it is enough, then, to prove
\[\begin{gathered} \frac{3}{4} < \gamma < 2 \\ J(x, \gamma) = J(x, 2),\end{gathered}\]
that is, that for fixed $\gamma$ in that interval, fixed $x$, and increasing $\omega$ we have
\[\int\limits_{\gamma - \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s} f(s)\, ds = \int\limits_{2 - \omega i}^{2 + \omega i} \frac{e^{xs}}{s} f(s)\, ds + o(1).\]
Since Cauchy's theorem gives
\[\int\limits_{\gamma - \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s} f(s)\, ds = \int\limits_{2 - \omega i}^{2 + \omega i} \frac{e^{xs}}{s} f(s)\, ds + \int\limits_{\gamma - \omega i}^{2 - \omega i} \frac{e^{xs}}{s} f(s)\, ds + \int\limits_{2 + \omega i}^{\gamma + \omega i} \frac{e^{xs}}{s} f(s)\, ds,\]
we need only establish that for the last two integrals we have, uniformly along the path,
\[\frac{e^{xs}}{s} f(s) = o(1);\]
so it is enough to prove that there, uniformly,
\[f(s) = o(\omega).\]

\Pg{835}Now it was established in \Go{\Here-s-228}{§~228} that for $-\frac{1}{4} \leq \sigma \leq 1$ we have uniformly
\[\zeta(\sigma + \omega i) = o(\omega);\]
hence there, uniformly,
\[\begin{aligned} (1 - 2^{1-\sigma-\omega i})\zeta(\sigma + \omega i) &= o(\omega), \\ f(\sigma + 1 + \omega i) &= o(\omega),\end{aligned}\]
that is, for $\frac{3}{4} \leq \sigma \leq 2$ we have uniformly
\[f(\sigma + \omega i) = o(\omega),\]
and therefore for the above $\gamma$ we have, uniformly for $\gamma \leq \sigma \leq 2$,
\[f(\sigma \pm \omega i) = o(\omega),\]
so that the example does all that is required.

2. We examine the Dirichlet series
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s},\]
whose $\lambda_n$ are determined by the recurrence formulas
\FA{234-1}\[\begin{aligned} \lambda_1 &= 1, \\ \lambda_{2n} &= \lambda_{2n-1} + \frac{e^{-\lambda_{2n-1}}}{n^2} \qquad (n \geq 1), \\ \lambda_{2n+1} &= 1 + \lambda_{2n} \qquad (n \geq 1)\end{aligned} \tag{1}\]
and whose coefficients have the values
\[\begin{aligned} a_{2n-1} &= e^{\lambda_{2n-1}} \qquad (n \geq 1), \\ a_{2n} &= -e^{\lambda_{2n-1}} \qquad (n \geq 1).\end{aligned}\]

From the definition it follows that for $n \geq 1$ we have
\[\lambda_{n+1} > \lambda_n,\]
and hence by \FR{234-1}{(1)}
\[\lim\limits_{n=\infty} \lambda_n = \infty.\]

We shall now see that the series
\FA{234-2}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{2}\]
has boundary line $\sigma = 1$, but that the function it represents is regular for $\sigma > 0$, and that
\[J(x, \gamma)\]
has the four required properties for all $\gamma > 0$.

\Pg{836}We have
\[a_{2n-1} e^{-\lambda_{2n-1}s} = e^{\lambda_{2n-1}(1-s)};\]
so \FR{234-2}{(2)} certainly cannot converge for $\sigma \leq 1$.

Now for $n \geq 1$ we have
\[\begin{aligned} \lambda_{2n+1} &= 1 + \lambda_{2n} \\ &> 1 + \lambda_{2n-1},\end{aligned}\]
so the successive $\lambda$ with odd indices increase by more than 1 each time. Since
\[\lambda_1 = 1,\]
we thus have for $n \geq 1$
\[\lambda_{2n-1} \geq n.\]
For $\sigma > 1$ we therefore have
\[\begin{aligned} |a_{2n-1} e^{-\lambda_{2n-1}s}| &= e^{\lambda_{2n-1}(1-\sigma)} \\ &= e^{-\lambda_{2n-1}(\sigma-1)} \\ &\leq e^{-n(\sigma-1)},\end{aligned}\]
and further
\[\begin{aligned} |a_{2n} e^{-\lambda_{2n}s}| &= e^{\lambda_{2n-1}-\lambda_{2n}\sigma} \\ &< e^{\lambda_{2n-1}-\lambda_{2n-1}\sigma} \\ &= e^{-\lambda_{2n-1}(\sigma-1)} \\ &\leq e^{-n(\sigma-1)}.\end{aligned}\]
Hence \FR{234-2}{(2)} converges (absolutely) for $\sigma > 1$; so 1 is the abscissa of convergence.

For $\sigma > 1$ we have
\[\begin{aligned} f(s) &= \sum\limits_{n=1}^{\infty} \left(a_{2n-1} e^{-\lambda_{2n-1}s} + a_{2n} e^{-\lambda_{2n}s}\right) \\ &= \sum\limits_{n=1}^{\infty} e^{\lambda_{2n-1}} \left(e^{-\lambda_{2n-1}s} - e^{-\lambda_{2n}s}\right).\end{aligned}\]

I now show that this new series converges for $\sigma > 0$, and that it does so uniformly in every bounded domain within this half-plane, so that $f(s)$ is regular for $\sigma > 0$. In fact, for $\sigma > 0$ we have
\[\begin{aligned} \left|e^{\lambda_{2n-1}} \left(e^{-\lambda_{2n-1}s} - e^{-\lambda_{2n}s}\right)\right| &= e^{\lambda_{2n-1}} |s| \left|\int\limits_{\lambda_{2n-1}}^{\lambda_{2n}} e^{-us}\, du\right| \\ &\leq e^{\lambda_{2n-1}} (\lambda_{2n} - \lambda_{2n-1}) |s| \\ &= \frac{|s|}{n^2},\end{aligned}\]
from which the assertion follows.

\Pg{837}Since for $\gamma > 1$ the required properties hold for
\[J(x, \gamma),\]
it remains only to establish that for fixed positive $\gamma < 2$ we have, uniformly for $\gamma \leq \sigma \leq 2$,
\[f(\sigma \pm \omega i) = o(\omega).\]

Now, leaving the choice of a function $x = x(\omega)$ with positive integral values open for the moment, we have for such $s = \sigma \pm \omega i$, for every $\omega > 0$,
\[\begin{aligned} f(s) &= \sum\limits_{n=1}^{x} e^{\lambda_{2n-1}} \left(e^{-\lambda_{2n-1}s} - e^{-\lambda_{2n}s}\right) + \sum\limits_{n=x+1}^{\infty} e^{\lambda_{2n-1}} \left(e^{-\lambda_{2n-1}s} - e^{-\lambda_{2n}s}\right), \\ |f(s)| &\leq \sum\limits_{n=1}^{x} e^{\lambda_{2n-1}} \left(e^{-\lambda_{2n-1}\sigma} + e^{-\lambda_{2n}\sigma}\right) + |s| \sum\limits_{n=x+1}^{\infty} \frac{1}{n^2} \\ &< 2 \sum\limits_{n=1}^{x} e^{\lambda_{2n-1}} + \frac{|s|}{x} \\ &< 2 \sum\limits_{n=1}^{x} e^{\lambda_{2n-1}} + \frac{2 + \omega}{x}.\end{aligned}\]
If $x$ is chosen so that
\[\lim\limits_{\omega=\infty} x = \infty\]
and
\[\sum\limits_{n=1}^{x} e^{\lambda_{2n-1}} = o(\omega),\]
we see that
\[f(\sigma \pm \omega i) = o(\omega),\]
and that proves everything.

\OpenPart{part-26}{\Pg{838}Part Twenty-Six.}{Sufficient conditions for the expansion of functions in Dirichlet series.}{Part Twenty-Six. Sufficient conditions for the expansion of functions in Dirichlet series}

\setcounter{footnote}{0}\PaperStart{81}{80. Principal laws.}
\PartTitle{Chapter Eighty.}{Principal laws.}

\Sect{235}{§~235.\SourceMark{235}}{Statement of the problem.}{§ 235. Statement of the problem.}

The chief application of the Dirichlet series
\FA{235-1}\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s} \tag{1}\]
and of the functions $f(s)$ they define, possibly beyond the region of convergence, was to estimate
\[\sum\limits_{n=1}^{x} a_n\]
from whatever relations might be known for $f(s)$. Suppose, for example, that $\gamma \geq 0$, that the series \FR{235-1}{(1)} converges somewhere, and that for all $\delta > 0$ the relation
\[\sum\limits_{n=1}^{x} a_n = O(x^{\gamma+\delta})\]
can be proved; then by \Go{\Here-s-32}{§~32} and § \Go{\Here-s-42}{42} the series \FR{235-1}{(1)} is convergent for $\sigma > \gamma$, so that $f(s)$ is representable there by the series, and conversely.

I shall now investigate which properties of $f(s)$ --- apart from the regularity in a half-plane that must of course be assumed --- ensure the convergence of \FR{235-1}{(1)} in that half-plane. These are steps toward the great goal, still unattained at the present state of knowledge, of finding which analytic properties of the function $f(s)$ characterize the line of convergence of \FR{235-1}{(1)}; as is well known, this line need neither contain a singular point of $f(s)$ nor have \Pg{839}one arbitrarily close to it, as the example of the entire function defined by
\[\sum\limits_{n=1}^{\infty}\frac{(-1)^{n+1}}{n^s}\]
shows.

I do not confine myself to the type
\[\lambda_n=\log n,\]
but on the other hand I cannot do without restrictions on the $\lambda_n$. Here in Part Twenty-Six I impose the following two restrictions:

1. We have
\[0<\limsup\limits_{n=\infty}\frac{\log n}{\lambda_n}=l<\infty.\]

2. For every given $\delta>0$ we have
\FA{235-2}\[\frac{1}{\lambda_{n+1}-\lambda_n}=O\left(e^{\lambda_n(l+\delta)}\right).\tag{2}\]

These restrictions are plainly more stringent still than the condition
\[\frac{1}{\lambda_{n+1}-\lambda_n}=O\left(e^{e^{\lambda_n\delta}}\right)\]
of \Go{\Here-s-223}{§~223}; but they are met for
\[\lambda_n=\log n,\]
that is, for Dirichlet series in the narrower sense, since in that case we have
\[l=1\]
and
\[\begin{aligned}\frac{1}{\lambda_{n+1}-\lambda_n}&=\frac{1}{\log\left(1+\frac{1}{n}\right)}\\&=O(n)\\&=O(n^{1+\delta})\\&=O\left(e^{\log n(1+\delta)}\right).\end{aligned}\]

To get our bearings, let us first develop three properties of such sequences $\lambda_n$; condition \FR{235-2}{(2)}, incidentally, will not be used until the third lemma.

\AtKey{\Here-th-2478}\Pg{840}\textbf{Lemma 1:} {\itshape For $\varkappa<-l$ the series
\[\sum\limits_{n=1}^{\infty}e^{\lambda_n\varkappa}\]
is convergent.\par}

\textbf{Proof:} Since
\[\limsup\limits_{n=\infty}\frac{\log n}{\lambda_n}=l,\]
we have for every $\delta>0$
\[\begin{aligned}n&=O(e^{(l+\delta)\lambda_n}),\\n^{\frac{1}{l+\delta}}&=O(e^{\lambda_n});\end{aligned}\]
in view of $\varkappa<0$ it follows that
\[e^{\lambda_n\varkappa}=O\left(n^{\frac{\varkappa}{l+\delta}}\right);\]
since
\[\frac{\varkappa}{l}<-1,\]
we can choose $\delta>0$ so that
\[\frac{\varkappa}{l+\delta}<-1,\]
and the assertion follows.

\AtKey{\Here-th-2480}\textbf{Lemma 2:} {\itshape For $\varkappa\geq-l$ and every $\delta>0$ we have
\[\sum\limits_{\lambda_n\leq x}e^{\lambda_n\varkappa}=O\left(e^{x(\varkappa+l+\delta)}\right).\]
\par}

The estimate here is for continuously increasing $x$.

\textbf{Proof:} We have
\[\sum\limits_{\lambda_n\leq x}e^{\lambda_n\varkappa}=\sum\limits_{\lambda_n\leq x}e^{\lambda_n(\varkappa+l+\delta)}e^{\lambda_n(-l-\delta)},\]
so, since
\[\varkappa+l+\delta\Sic{49}>0,\]
Lemma \Go{\Here-th-2478}{1} gives
\[\begin{aligned}\sum\limits_{\lambda_n\leq x}e^{\lambda_n\varkappa}&\leq e^{x(\varkappa+l+\delta)}\sum\limits_{\lambda_n\leq x}e^{\lambda_n(-l-\delta)}\\&<e^{x(\varkappa+l+\delta)}\sum\limits_{n=1}^{\infty}e^{\lambda_n(-l-\delta)}\\&=O\left(e^{x(\varkappa+l+\delta)}\right).\end{aligned}\]

\Pg{841}In particular, for $\varkappa=0$, Lemma \Go{\Here-th-2480}{2} gives the following estimate for the number of $\lambda_n\leq x$:
\[\sum\limits_{\lambda_n\leq x}1=O\left(e^{x(l+\delta)}\right).\]

From now on in this chapter, for $m=1,2,3,\cdots$ we put
\[\frac{\lambda_m+\lambda_{m+1}}{2}=w_m.\]

\AtKey{\Here-th-2485}\textbf{Lemma 3:} {\itshape For fixed $\varkappa<-l$ we have
\[\sum\limits_{n=1}^{\infty}\frac{e^{\lambda_n\varkappa}}{|w_m-\lambda_n|}=O(1).\]
\par}

The estimate here is for $m$ increasing through integral values, and by Lemma \Go{\Here-th-2478}{1} the convergence of the series is clear from the outset, since for fixed $m$ the absolute value of the denominator also grows without bound for $n=\infty$.

\textbf{Proof:} By \FR{235-2}{(2)}, given $\delta>0$, we have
\[\frac{1}{\lambda_{n+1}-\lambda_n}=O\left(e^{\lambda_n\left(l+\frac{\delta}{2}\right)}\right),\]
so for $n\geq n_0=n_0(\delta)$ we have
\[\begin{aligned}\frac{1}{\lambda_{n+1}-\lambda_n}&<e^{\lambda_n(l+\delta)},\\\lambda_{n+1}-\lambda_n&>e^{-\lambda_n(l+\delta)},\end{aligned}\]
and consequently for $n\geq n_0$ and every $v>0$ we have
\FA{235-3}\[\begin{aligned}\lambda_{n+v}-\lambda_n&=\sum\limits_{\nu=n}^{n+v-1}(\lambda_{\nu+1}-\lambda_\nu)\\&>\sum\limits_{\nu=n}^{n+v-1}e^{-\lambda_\nu(l+\delta)}\\&\geq ve^{-\lambda_{n+v-1}(l+\delta)}.\end{aligned}\tag{3}\]

I now split, for each $m$,
\[\sum\limits_{n=1}^{\infty}\frac{e^{\lambda_n\varkappa}}{|w_m-\lambda_n|}\]
into four parts
\[\sum\nolimits_1+\sum\nolimits_2+\sum\nolimits_3+\sum\nolimits_4,\]
where
\[\begin{aligned}\lambda_n&\leq\lambda_m-1&&\text{in }\sum\nolimits_1,\\\lambda_m-1<\lambda_n&\leq\lambda_m&&\text{in }\sum\nolimits_2\end{aligned}\]
\Pg{842}and
\[\begin{aligned}\lambda_{m+1}\leq\lambda_n&<\lambda_{m+1}+1&&\text{in }\sum\nolimits_3,\\\lambda_{m+1}+1\leq\lambda_n&&&\text{in }\sum\nolimits_4.\end{aligned}\]
For every $m\geq 1$, $\sum\nolimits_2$ and $\sum\nolimits_3$ each contain at least one term and only finitely many, $\sum\nolimits_4$ infinitely many, and $\sum\nolimits_1$ either none or finitely many.

In $\sum\nolimits_1$ we have
\[\begin{aligned}|w_m-\lambda_n|&=w_m-\lambda_n\\&>\lambda_m-\lambda_n\\&\geq 1,\end{aligned}\]
and in $\sum\nolimits_4$ we have
\[\begin{aligned}|w_m-\lambda_n|&=\lambda_n-w_m\\&>\lambda_n-\lambda_{m+1}\\&\geq 1;\end{aligned}\]
hence
\[\begin{aligned}\sum\nolimits_1&\leq\sum\limits_{\lambda_n\leq\lambda_m-1}e^{\lambda_n\varkappa}\\&<\sum\limits_{n=1}^{\infty}e^{\lambda_n\varkappa}\\&=O(1),\\\sum\nolimits_4&<\sum\limits_{\lambda_n\geq\lambda_{m+1}+1}e^{\lambda_n\varkappa}\\&<\sum\limits_{n=1}^{\infty}e^{\lambda_n\varkappa}\\&=O(1).\end{aligned}\]

Given $\delta>0$, for every $m\geq m_0=m_0(\delta)$ the index of the first term of $\sum\nolimits_2$ is greater than $n_0=n_0(\delta)$; so by \FR{235-3}{(3)} in every term of $\sum\nolimits_2$ we have
\[\begin{aligned}|w_m-\lambda_n|&=w_m-\lambda_n\\&=\frac{\lambda_{m+1}+\lambda_m}{2}-\lambda_n\\&\geq\frac{\lambda_{m+1}+\lambda_n}{2}-\lambda_n\\&=\frac{\lambda_{m+1}-\lambda_n}{2}\\&\geq\frac{1}{2}(m-n+1)e^{-\lambda_m(l+\delta)}\end{aligned}\]
\Pg{843}and in every term of $\sum_3$ we have
\[\begin{aligned} |w_m - \lambda_n| &= \lambda_n - w_m \\ &= \lambda_n - \frac{\lambda_{m+1} + \lambda_m}{2} \\ &\geq \lambda_n - \frac{\lambda_n + \lambda_m}{2} \\ &= \frac{\lambda_n - \lambda_m}{2} \\ &\geq \frac{1}{2}(n - m)e^{-\lambda_{n-1}(l+\delta)}.\end{aligned}\]
Hence
\[\begin{aligned} \sum\nolimits_2 &= O\left(e^{\lambda_m(l+\delta)} \sum\limits_{\lambda_m - 1 < \lambda_n \leq \lambda_m} \frac{e^{\lambda_n \varkappa}}{m - n + 1}\right) \\ &= O\left(e^{\lambda_m(\varkappa+l+\delta)} \sum\limits_{n=1}^{m} \frac{1}{m - n + 1}\right) \\ &= O\left(e^{\lambda_m(\varkappa+l+\delta)} \sum\limits_{\varrho=1}^{m} \frac{1}{\varrho}\right) \\ &= O(e^{\lambda_m(\varkappa+l+\delta)} \log m) \\ &= O(e^{\lambda_m(\varkappa+l+\delta)} \lambda_m) \\ &= O(e^{\lambda_m(\varkappa+l+2\delta)}).\end{aligned}\]
Since $\delta > 0$ can be chosen so that
\[\varkappa + l + 2\delta < 0,\]
we have proved
\[\sum\nolimits_2 = O(1).\]

For $\sum_3$ we find
\[\begin{aligned} \sum\nolimits_3 &= O \sum\limits_{\lambda_{m+1} \leq \lambda_n < \lambda_{m+1}+1} \frac{e^{\lambda_n \varkappa}}{n - m} e^{\lambda_{n-1}(l+\delta)} \\ &= O\left(e^{\lambda_{m+1}(\varkappa+l+\delta)} \sum\limits_{\lambda_{m+1} \leq \lambda_n < \lambda_{m+1}+1} \frac{1}{n - m}\right) \\ &= O\left(e^{\lambda_{m+1}(\varkappa+l+\delta)} \sum\limits_{\varrho=1}^{h-m} \frac{1}{\varrho}\right),\end{aligned}\]
\Pg{844}where $h$ is the index of the last $\lambda$ in $\sum_3$. Since
\[\lambda_h < \lambda_{m+1} + 1,\]
we have
\[\begin{aligned} \sum\limits_{\varrho=1}^{h-m} \frac{1}{\varrho} &< \sum\limits_{\varrho=1}^{h} \frac{1}{\varrho} \\ &= O(\log h) \\ &= O(\lambda_h) \\ &= O(\lambda_{m+1}) \\ &= O(e^{\lambda_{m+1}\delta}), \\ \sum\nolimits_3 &= O(e^{\lambda_{m+1}(\varkappa+l+2\delta)}),\end{aligned}\]
and so
\[\sum\nolimits_3 = O(1).\]

Putting these together gives
\[\begin{aligned} \sum\limits_{n=1}^{\infty} \frac{e^{\lambda_n \varkappa}}{|w_m - \lambda_n|} &= \sum\nolimits_1 + \sum\nolimits_2 + \sum\nolimits_3 + \sum\nolimits_4 \\ &= O(1) + O(1) + O(1) + O(1) \\ &= O(1),\end{aligned}\]
which was to be proved.

\Sect{236}{§~236.\SourceMark{236}}{Sufficient conditions for convergence in a given half-plane.}{§ 236. Sufficient conditions for convergence in a given half-plane.}

Although a more general theorem (54) than the following Theorem \Go{\Here-th-2495}{52} will be proved in \Go{\Here-s-238}{§~238}, let us first give this important special case to illustrate the somewhat difficult method of proof.

\AtKey{\Here-th-2495}\textbf{Theorem 52:} {\itshape Suppose that for every $\delta > 0$ we have
\[a_n = O(e^{\lambda_n \delta}),\]
so that\footnote{By Lemma \Go{\Here-th-2478}{1}.} the series
\FA{236-1}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{1}\]
\Pg{845}is absolutely convergent for $\sigma > l$. Let the function $f(s)$ that the series defines there be regular for $\sigma > \eta$, and suppose that for every fixed $\delta > 0$ we have, uniformly for $\sigma > \eta$,
\[f(s) = O(|t|^{\delta}).\]
Then \FR{236-1}{(1)} is convergent for $\sigma > \eta$.\par}

\textbf{Proof:} If
\[\eta \geq l,\]
the theorem is trivial; so in the proof we may assume
\[\eta < l.\]

For each $\gamma > \eta$ we have to prove the convergence of
\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n \gamma}\]
or, what comes to exactly the same thing, the existence of
\[\lim_{m=\infty} \sum\limits_{n=1}^{m} a_n e^{-\lambda_n \gamma} = \lim_{m=\infty} \sum\limits_{\lambda_n < w_m} a_n e^{-\lambda_n \gamma};\]
this, incidentally, needs a proof only for $\eta < \gamma \leq l$.

Since the Dirichlet series
\[f(s + \gamma) = \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n \gamma} e^{-\lambda_n s}\]
is absolutely convergent for $\sigma = l - \eta$, because
\[l + \gamma - \eta > l,\]
Theorem \Go{\Here-th-2422}{46} gives
\[2\pi i \sum\limits_{n=1}^{m} a_n e^{-\lambda_n \gamma} = \lim_{\omega=\infty} \int\limits_{l-\eta-\omega i}^{l-\eta+\omega i} \frac{e^{w_m s}}{s} f(s + \gamma) ds.\]
This identity is not enough for the present purpose, however; more precisely, formula \FR{231-1}{(1)} of \Go{\Here-s-231}{§~231} (which occurred in the proof of Theorem \Go{\Here-th-2422}{46}) gives, for $\omega > 0$, the estimate
\[\begin{aligned}{}&\left| \int\limits_{l-\eta-\omega i}^{l-\eta+\omega i} \frac{e^{w_m s}}{s} f(s + \gamma) ds - 2\pi i \sum\limits_{n=1}^{m} a_n e^{-\lambda_n \gamma} \right| \\ &\leq \frac{2}{\omega} \sum\limits_{n=1}^{m} |a_n| e^{-\lambda_n \gamma} \frac{e^{(w_m - \lambda_n)(l-\eta)}}{w_m - \lambda_n} + \frac{2}{\omega} \sum\limits_{n=m+1}^{\infty} |a_n| e^{-\lambda_n \gamma} \frac{e^{(w_m - \lambda_n)(l-\eta)}}{\lambda_n - w_m} \\ &= \frac{2e^{w_m(l-\eta)}}{\omega} \sum\limits_{n=1}^{\infty} |a_n| \frac{e^{-\lambda_n(l+\gamma-\eta)}}{|w_m - \lambda_n|}.\end{aligned}\]
\Pg{846}Since
\[a_n = O\left(e^{\lambda_n \frac{\gamma-\eta}{2}}\right),\]
we have
\[|a_n| e^{-\lambda_n(l+\gamma-\eta)} = O\left(e^{-\lambda_n\left(l+\frac{\gamma-\eta}{2}\right)}\right);\]
so by Lemma \Go{\Here-th-2485}{3} of \Go{\Here-s-235}{§~235} the sum
\[\sum\limits_{n=1}^{\infty} |a_n| \frac{e^{-\lambda_n(l+\gamma-\eta)}}{|w_m - \lambda_n|},\]
which is independent of $\omega$, lies below a bound independent of $m$ as well. Thus if $\omega$ is any positive function of $m$, we have
\FA{236-2}\[2\pi i \sum\limits_{n=1}^{m} a_n e^{-\lambda_n \gamma} = \int\limits_{l-\eta-\omega i}^{l-\eta+\omega i} \frac{e^{w_m s}}{s} f(s + \gamma) ds + O\left(\frac{e^{w_m(l-\eta)}}{\omega}\right), \tag{2}\]
where the estimate is for $m$ increasing through integral values.

I now choose $\omega$ as a function of $m$ so that $\omega$ and even (for a later purpose) $\omega^{\frac{1}{2}}$ tend to infinity faster than $e^{w_m(l-\eta)}$; namely, I put
\[\omega = e^{3w_m(l-\eta)}.\]
Then \FR{236-2}{(2)} gives
\FA{236-3}\[2\pi i \sum\limits_{n=1}^{m} a_n e^{-\lambda_n \gamma} = \int\limits_{l-\eta-\omega i}^{l-\eta+\omega i} \frac{e^{w_m s}}{s} f(s + \gamma) ds + o(1). \tag{3}\]

Now apply Cauchy's integral theorem to the integrand
\[\frac{e^{w_m s}}{s} f(s + \gamma)\]
and the rectangle with vertices $l - \eta \pm \omega i$, $-\frac{\gamma - \eta}{2} \pm \omega i$, on and inside which the integrand is regular by hypothesis, except for the possible\footnote{If $f(\gamma) = 0$, then $s = 0$ is a regular point, so the following formula \FR{236-4}{(4)} is correct in this case too.} pole at $s = 0$ with residue $f(\gamma)$:
\FA{236-4}\[\left\{ \begin{aligned}{}&\int\limits_{l-\eta-\omega i}^{l-\eta+\omega i} \frac{e^{w_m s}}{s} f(s + \gamma) ds = 2\pi i f(\gamma) + \int\limits_{l-\eta-\omega i}^{-\frac{\gamma-\eta}{2}-\omega i} \frac{e^{w_m s}}{s} f(s + \gamma) ds + \int\limits_{-\frac{\gamma-\eta}{2}-\omega i}^{-\frac{\gamma-\eta}{2}+\omega i} \frac{e^{w_m s}}{s} f(s + \gamma) ds \\ &\qquad + \int\limits_{-\frac{\gamma-\eta}{2}+\omega i}^{l-\eta+\omega i} \frac{e^{w_m s}}{s} f(s + \gamma) ds. \end{aligned} \right.. \tag{4}\]

\Pg{847}By hypothesis\footnote{For the moment I am not using the hypothesis involving $O(|t|^{\delta})$ to its full extent.} we have uniformly for $\sigma > \eta$, and hence uniformly for $\sigma \geq \frac{\eta + \gamma}{2}$,
\[f(s) = O\left(|t|^{\frac{1}{2}}\right),\]
that is, uniformly for $\sigma \geq -\frac{\gamma - \eta}{2}$,
\[f(s + \gamma) = O\left(|t|^{\frac{1}{2}}\right);\]
so in the first and third integrals on the right of \FR{236-4}{(4)}, whose paths have fixed lengths, the integrand is uniformly
\[\begin{aligned} O\left(\frac{e^{w_m(l - \eta)}}{\omega}\sqrt{\omega}\right) &= O\left(\frac{e^{w_m(l - \eta)}}{\sqrt{\omega}}\right) \\ &= O\left(e^{-\frac{1}{2}w_m(l - \eta)}\right) \\ &= o(1);\end{aligned}\]
these two integrals therefore have limit 0 for $m = \infty$. From \FR{236-3}{(3)} and \FR{236-4}{(4)} it follows that
\FA{236-5}\[2\pi i\left(\sum\limits_{n=1}^{m} a_n e^{-\lambda_n \gamma} - f(\gamma)\right) = \int\limits_{-\frac{\gamma - \eta}{2} - \omega i}^{-\frac{\gamma - \eta}{2} + \omega i} \frac{e^{w_m s}}{s} f(s + \gamma)\,ds + o(1). \tag{5}\]

Now by hypothesis for every $\delta > 0$ we have on the line $\sigma = -\frac{\gamma - \eta}{2}$
\[f(s + \gamma) = O(|t|^{\delta});\]
hence, for every fixed $\delta > 0$,
\[\begin{aligned} \int\limits_{-\frac{\gamma - \eta}{2} - \omega i}^{-\frac{\gamma - \eta}{2} + \omega i} \frac{e^{w_m s}}{s} f(s + \gamma)\,ds &= O\left(e^{-w_m\frac{\gamma - \eta}{2}} \int\limits_{1}^{\omega} \frac{t^{\delta}}{t}\,dt\right) \\ &= O\left(e^{-w_m\frac{\gamma - \eta}{2}} \omega^{\delta}\right) \\ &= O\left(e^{w_m\left(-\frac{\gamma - \eta}{2} + 3\delta(l - \eta)\right)}\right).\end{aligned}\]
If we put, for example,
\[\delta = \frac{\gamma - \eta}{7(l - \eta)}\]
\Pg{848}in this estimate, we have proved that
\[\int\limits_{-\frac{\gamma - \eta}{2} - \omega i}^{-\frac{\gamma - \eta}{2} + \omega i} \frac{e^{w_m s}}{s} f(s + \gamma)\,ds = o(1).\]
By \FR{236-5}{(5)}, therefore,
\[\sum\limits_{n=1}^{m} a_n e^{-\lambda_n \gamma} = f(\gamma) + o(1),\]
that is, the series
\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n \gamma}\]
is convergent (and of course $= f(\gamma)$).

This proves Theorem \Go{\Here-th-2495}{52}.

I stated Theorem \Go{\Here-th-2495}{52} in the form above because of its analogy with Theorem \Go{\Here-th-2528}{54} below. It is easy to show afterward that the assumption
\[a_n = O(e^{\lambda_n \delta}),\]
which gave absolute convergence of \FR{236-1}{(1)} for $\sigma > l$, can be dropped, provided only that the series \FR{236-1}{(1)} has a domain of convergence at all. So I now assert the following:

\AtKey{\Here-th-2505}\textbf{Theorem 53:} {\itshape Suppose the series
\FA{236-1b}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{1}\]
is convergent in some half-plane. Let the function $f(s)$ that the series defines there be regular for $\sigma > \eta$, and suppose that for every fixed $\delta > 0$ we have, uniformly for $\sigma > \eta$,
\[f(s) = O(|t|^{\delta}).\]
Then \FR{236-1b}{(1)} is convergent for $\sigma > \eta$.\par}

\textbf{Proof:} Let $H$ be any real value such that \FR{236-1b}{(1)} converges for $\sigma > H$; then for all $\delta > 0$ we have
\[a_n = O\left(e^{\lambda_n(H + \delta)}\right).\]
I put
\[a_n e^{-\lambda_n H} = a'_n,\]
so that for every $\delta > 0$ we have
\[a'_n = O\left(e^{\lambda_n \delta}\right),\]
\Pg{849}and in place of $s$ I introduce the new complex variable
\[\begin{aligned} s' &= s - H \\ &= \sigma' + t'i;\end{aligned}\]
then the function defined for $\sigma' > l$ by
\FA{236-6}\[\begin{aligned} f(s) &= \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \\ &= \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n H} e^{-\lambda_n(s - H)} \\ &= \sum\limits_{n=1}^{\infty} a'_n e^{-\lambda_n s'}\end{aligned} \tag{6}\]
is regular for $\sigma' > \eta - H$ and, given $\delta > 0$, satisfies the uniform estimate
\[\begin{aligned}{}&= O(|t|^{\delta}) \\ &= O(|t'|^{\delta}).\end{aligned}\]
Hence by Theorem \Go{\Here-th-2495}{52} the series \FR{236-6}{(6)} converges for
\[\sigma' > \eta - H,\]
that is, the series \FR{236-1b}{(1)} converges for
\[\sigma > \eta.\]

\Sect{237}{§~237.\SourceMark{237}}{Lemmas from the theory of functions.}{§ 237. Lemmas from the theory of functions.}

\textbf{First lemma:} {\itshape Let the analytic function $F(s)$ have the following properties:\par}

{\itshape 1. It is regular in the domain $\sigma_1 \leq \sigma \leq \sigma_2$, $t \geq t_0$, where $\sigma_1, \sigma_2, t_0$ are fixed and $\sigma_2 > \sigma_1$, $t_0 > 0$.\par}

{\itshape 2. On the boundary of this domain, that is, on the finite segment $\sigma_1 \leq \sigma \leq \sigma_2$, $t = t_0$, and on the infinite segments $\sigma = \sigma_1$, $t \geq t_0$, and $\sigma = \sigma_2$, $t \geq t_0$, we have
\FA{237-1}\[|F(s)| \leq C, \tag{1}\]
where $C$ is a constant.\par}

{\itshape 3. In the strip $\sigma_1 \leq \sigma \leq \sigma_2$ we have uniformly
\FA{237-2}\[F(s) = O(t^c), \tag{2}\]
where $c$ is a constant\footnote{Of course, as the following proof shows, it is enough to assume that for every $\delta > 0$ we have uniformly
\[F(s) = O\left(e^{\delta t}\right).\]
}.\par}

\Pg{850}{\itshape Then throughout the region $\sigma_1 \leq \sigma \leq \sigma_2$, $t \geq t_0$, we have
\[|F(s)| \leq C.\]
\par}

\textbf{Proof:} Let $\varepsilon$ be any positive constant. Then the function
\[G(s) = e^{i\varepsilon s} F(s)\]
is regular for $\sigma_1 \leq \sigma \leq \sigma_2$, $t \geq t_0$. In this same region, since $t_0 > 0$, we have
\FA{237-3}\[\begin{aligned} |G(s)| &= e^{-\varepsilon t}|F(s)| \\ &< |F(s)|.\end{aligned} \tag{3}\]
In particular, by \FR{237-1}{(1)} we therefore have on the boundary of the domain
\FA{237-4}\[|G(s)| < C. \tag{4}\]
On the other hand, by \FR{237-2}{(2)} and \FR{237-3}{(3)}, uniformly in the strip $\sigma_1 \leq \sigma \leq \sigma_2$, we have
\[G(s) = O(e^{-\varepsilon t} t^c),\]
so there, uniformly,
\FA{237-5}\[\lim\limits_{t = \infty} G(s) = 0. \tag{5}\]
Thus by \FR{237-4}{(4)} and \FR{237-5}{(5)} every point in the interior of the domain $\sigma_1 \leq \sigma \leq \sigma_2$, $t \geq t_0$, can be enclosed in a rectangle with vertices $\sigma_1 + t_0 i$, $\sigma_2 + t_0 i$, $\sigma_1 + t_1 i$, $\sigma_2 + t_1 i$, on whose boundary we have
\[|G(s)| < C;\]
we need only choose $t_1$ sufficiently large. Hence for every point of the domain we have
\[|G(s)| < C,\]
so by \FR{237-3}{(3)}
\[|F(s)| < C e^{\varepsilon t}.\]
Since this holds for all $\varepsilon > 0$, we have
\[|F(s)| \leq C,\]
which was to be proved.

\textbf{Second lemma:} {\itshape Let
\[\sigma_1 < \sigma_2,\]
and let an analytic function $f(s)$ have the following properties:\par}

{\itshape 1. $f(s)$ is regular for $\sigma_1 \leq \sigma \leq \sigma_2$.\par}

{\itshape 2. For $\sigma = \sigma_1$ we have
\FA{237-6}\[f(s) = O(|t|^k), \tag{6}\]
where $k > 0$ is constant.\par}

\Pg{851}{\itshape 3. For $\sigma = \sigma_2$ we have
\FA{237-7}\[f(s) = O(1). \tag{7}\]
\par}

{\itshape 4. For $\sigma_1 \leq \sigma \leq \sigma_2$ we have uniformly
\FA{237-8}\[f(s) = O(|t|^c), \tag{8}\]
where $c$ is constant\footnote{It would be enough to assume that for every $\delta > 0$ we have
\[f(s) = O(e^{\delta|t|}).\]
}.\par}

{\itshape Then for $\sigma_1 \leq \sigma \leq \sigma_2$ we have uniformly
\FA{237-9}\[f(s) = O\left(|t|^{k\frac{\sigma_2 - \sigma}{\sigma_2 - \sigma_1}}\right). \tag{9}\]
\par}

The exponent decreases linearly from $k$ to $0$.

\textbf{Proof:} We use the special function
\FA{237-10}\[\begin{aligned} g(s) &= \frac{s^{\frac{k}{\sigma_2 - \sigma_1}(\sigma_2 - s)}}{\sin\left(\frac{\pi k}{2(\sigma_2 - \sigma_1)}s\right)} \\ &= \frac{e^{\frac{k}{\sigma_2 - \sigma_1}(\sigma_2 - s)\log s}}{\sin\left(\frac{\pi k}{2(\sigma_2 - \sigma_1)}s\right)},\end{aligned} \tag{10}\]
which, defined for real $s > 0$ by the real logarithm, is meromorphic in the plane cut open along the real axis from $0$ to $-\infty$, and in particular is regular for
\[\sigma_1 \leq \sigma \leq \sigma_2, \quad t > 0\]
and
\[\sigma_1 \leq \sigma \leq \sigma_2, \quad t < 0.\]
For $\sigma_1 \leq \sigma \leq \sigma_2$ we have uniformly as positive $t$ increases
\FA{237-11}\[\begin{aligned} \left|e^{\frac{k}{\sigma_2 - \sigma_1}(\sigma_2 - s)\log s}\right| &= e^{\frac{k}{\sigma_2 - \sigma_1}\Re((\sigma_2 - \sigma - ti)\log(\sigma + ti))} \\ &= e^{\frac{k}{\sigma_2 - \sigma_1}\Re\left((\sigma_2 - \sigma - ti)\left(\log t + \frac{\pi}{2}i + O\left(\frac{1}{t}\right)\right)\right)} \\ &= e^{\frac{k}{\sigma_2 - \sigma_1}\left((\sigma_2 - \sigma)\log t + \frac{\pi}{2}t + O(1)\right)} \\ &= e^{\frac{\pi k}{2(\sigma_2 - \sigma_1)}t}\, t^{k\frac{\sigma_2 - \sigma}{\sigma_2 - \sigma_1}} e^{O(1)}.\end{aligned} \tag{11}\]

\Pg{852}On the other hand,
\[\left|\frac{1}{\sin\left(\frac{\pi k}{2(\sigma_2 - \sigma_1)}s\right)}\right| = \frac{2}{\left|e^{\frac{\pi k}{2(\sigma_2 - \sigma_1)}(-t + \sigma i)} - e^{\frac{\pi k}{2(\sigma_2 - \sigma_1)}(t - \sigma i)}\right|};\]
in the denominator on the right, the first term, since
\[\left|e^{\frac{\pi k}{2(\sigma_2 - \sigma_1)}(-t + \sigma i)}\right| = e^{-\frac{\pi k}{2(\sigma_2 - \sigma_1)}t},\]
has limit $0$ uniformly for $t = \infty$; the quotient of the second term by
\[e^{\frac{\pi k}{2(\sigma_2 - \sigma_1)}t}\]
has absolute value $1$. Hence for $\sigma_1 \leq \sigma \leq \sigma_2$ we have uniformly as positive $t$ increases
\FA{237-12}\[\frac{1}{\sin\left(\frac{\pi k}{2(\sigma_2 - \sigma_1)}s\right)} = e^{-\frac{\pi k}{2(\sigma_2 - \sigma_1)}t} e^{O(1)}. \tag{12}\]

From \FR{237-10}{(10)}, \FR{237-11}{(11)}, and \FR{237-12}{(12)} it follows, uniformly for $\sigma_1 \leq \sigma \leq \sigma_2$ as positive $t$ increases, that
\[g(s) = t^{k\frac{\sigma_2 - \sigma}{\sigma_2 - \sigma_1}} e^{O(1)},\]
and hence as $|t|$ increases that
\[g(s) = |t|^{k\frac{\sigma_2 - \sigma}{\sigma_2 - \sigma_1}} e^{O(1)};\]
that is, there are two positive constants $A$ and $B$ such that for $\sigma_1 \leq \sigma \leq \sigma_2$, $|t| \geq 1$, we have
\FA{237-13}\[A|t|^{k\frac{\sigma_2 - \sigma}{\sigma_2 - \sigma_1}} < |g(s)| < B|t|^{k\frac{\sigma_2 - \sigma}{\sigma_2 - \sigma_1}}. \tag{13}\]

I now put
\[\frac{f(s)}{g(s)} = F(s).\]
With $t_0 = 1$, this function meets all the hypotheses of the first lemma: first, $g(s)$ is nonzero for $\sigma_1 \leq \sigma \leq \sigma_2$, $t \geq 1$, so $F(s)$\Sic{50} is regular there. Second, for $\sigma = \sigma_1$ as $t$ increases, \FR{237-6}{(6)} and the first half of \FR{237-13}{(13)} give
\[\begin{aligned} F(s) &= O\left(\frac{t^k}{t^{k\frac{\sigma_2 - \sigma_1}{\sigma_2 - \sigma_1}}}\right) \\ &= O(1);\end{aligned}\]
\Pg{853}further, for $\sigma = \sigma_2$ as $t$ increases, \FR{237-7}{(7)} and the first half of \FR{237-13}{(13)} give
\[\begin{aligned} F(s) &= O\left(\frac{1}{t^{k\frac{\sigma_2 - \sigma_2}{\sigma_2 - \sigma_1}}}\right) \\ &= O(1).\end{aligned}\]
Third, by \FR{237-8}{(8)} and the first half of \FR{237-13}{(13)}, we have uniformly for $\sigma_1 \leq \sigma \leq \sigma_2$
\[\begin{aligned} F(s) &= O\left(\frac{t^c}{t^{k\frac{\sigma_2 - \sigma}{\sigma_2 - \sigma_1}}}\right) \\ &= O\left(\frac{t^c}{t^0}\right) \\ &= O(t^c).\end{aligned}\]

Thus by the first lemma, for $\sigma_1 \leq \sigma \leq \sigma_2$, $t \geq 1$, we have
\[F(s) = O(1),\]
which, with the second half of \FR{237-13}{(13)}, gives for $\sigma_1 \leq \sigma \leq \sigma_2$
\[f(s) = O\left(t^{k\frac{\sigma_2 - \sigma}{\sigma_2 - \sigma_1}}\right).\]

In just the same way, for $\sigma_1 \leq \sigma \leq \sigma_2$ and negative $t$ we get
\[f(s) = O\left((-t)^{k\frac{\sigma_2 - \sigma}{\sigma_2 - \sigma_1}}\right),\]
and the two together give assertion \FR{237-9}{(9)}.

\Sect{238}{§~238.\SourceMark{238}}{Sufficient conditions for convergence in part of a given half-plane.}{§ 238. Sufficient conditions for convergence in part of a given half-plane.}

\AtKey{\Here-th-2528}\textbf{Theorem 54:} {\itshape Suppose that for every $\delta > 0$ we have
\[a_n = O(e^{\lambda_n \delta}),\]
so that the series
\FA{238-1}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{1}\]
converges absolutely for $\sigma > l$. Let the function $f(s)$ defined there by the series be regular for $\sigma > \eta$; let $k > 0$ be fixed and such that, uniformly for $\sigma > \eta$,
\[f(s) = O(|t|^k).\]
\Pg{854}Then \FR{238-1}{(1)} converges for
\[\sigma > \frac{\eta + kl}{1 + k}.\]
\par}

Of course this includes Theorem \Go{\Here-th-2495}{52}; for under its hypotheses Theorem \Go{\Here-th-2528}{54} says that for every $\delta > 0$ the series \FR{238-1}{(1)} converges for
\[\sigma > \frac{\eta + \delta l}{1 + \delta},\]
which is just to say that it converges for $\sigma > \eta$.

\textbf{Proof:} Since the theorem is trivial for $\eta \geq l$ by
\[\begin{aligned} \frac{\eta + kl}{1 + k} &\geq \frac{l + kl}{1 + k} \\ &= l,\end{aligned}\]
we may assume $\eta < l$. Then for the value in the assertion we have
\[\begin{aligned} \frac{\eta + kl}{1 + k} &< \frac{l + kl}{1 + k} \\ &= l,\end{aligned}\]
but
\[\begin{aligned} \frac{\eta + kl}{1 + k} &> \frac{\eta + k\eta}{1 + k} \\ &= \eta.\end{aligned}\]

Let
\[l \geq \gamma > \frac{\eta + kl}{1 + k};\]
we must then prove the existence of the limit
\[\lim\limits_{m = \infty} \sum\limits_{n=1}^{m} a_n e^{-\lambda_n \gamma} = \lim\limits_{m = \infty} \sum\limits_{\lambda_n < w_m} a_n e^{-\lambda_n \gamma}.\]

I take $\varepsilon < \gamma - \eta$ and $g$ to be positive constants still to be chosen, and set
\[\begin{aligned} \omega &= \omega(m) \\ &= e^{w_m g}.\end{aligned}\]

As in the proof of Theorem \Go{\Here-th-2495}{52} (formula \FR{238-2}{(2)} there, with $\gamma - \varepsilon$ now written in place of $\eta$), we have here\footnote{Indeed, $f(s + \gamma)$ here is a Dirichlet series that converges absolutely for $\sigma = l - \gamma + \varepsilon$.}
\Pg{855}\FA{238-2}\[\begin{aligned} 2\pi i\sum\limits_{n=1}^{m} a_n e^{-\lambda_n\gamma} &= \int\limits_{l-\gamma+\varepsilon-\omega i}^{l-\gamma+\varepsilon+\omega i} \frac{e^{w_m s}}{s} f(s+\gamma)\,ds + O\left(\frac{e^{w_m(l-\gamma+\varepsilon)}}{\omega}\right) \\ &= \int\limits_{l-\gamma+\varepsilon-\omega i}^{l-\gamma+\varepsilon+\omega i} \frac{e^{w_m s}}{s} f(s+\gamma)\,ds + O\left(e^{w_m(l-\gamma-g+\varepsilon)}\right).\end{aligned} \tag{2}\]

Now apply Cauchy's theorem to the rectangle with vertices $l-\gamma+\varepsilon\pm\omega i$, $\eta-\gamma+\varepsilon\pm\omega i$. Since
\[\begin{aligned} (\eta-\gamma+\varepsilon)+\gamma &= \eta+\varepsilon \\ &> \eta\end{aligned}\]
and
\[\begin{aligned} \eta-\gamma+\varepsilon &< 0, \\ l-\gamma+\varepsilon &> 0,\end{aligned}\]
the integrand is regular on and inside the rectangle, with the possible exception of the point $s=0$, which certainly lies inside it. In any case, \FR{238-2}{(2)} gives
\FA{238-3}\[\begin{aligned} 2\pi i\left(\sum\limits_{n=1}^{m} a_n e^{-\lambda_n\gamma} - f(\gamma)\right) &= O\left(e^{w_m(l-\gamma-g+\varepsilon)}\right) + \int\limits_{l-\gamma+\varepsilon-\omega i}^{\eta-\gamma+\varepsilon-\omega i} \frac{e^{w_m s}}{s} f(s+\gamma)\,ds \\ &\quad + \int\limits_{\eta-\gamma+\varepsilon-\omega i}^{\eta-\gamma+\varepsilon+\omega i} \frac{e^{w_m s}}{s} f(s+\gamma)\,ds + \int\limits_{\eta-\gamma+\varepsilon+\omega i}^{l-\gamma+\varepsilon+\omega i} \frac{e^{w_m s}}{s} f(s+\gamma)\,ds \\ &= O\left(e^{w_m(l-\gamma-g+\varepsilon)}\right) + I_1 + I_2 + I_3.\end{aligned} \tag{3}\]

Here
\FA{238-4}\[\begin{aligned} I_2 &= O\left(e^{w_m(\eta-\gamma+\varepsilon)} \int\limits_{1}^{\omega} \frac{t^k}{t}\,dt\right) \\ &= O\left(e^{w_m(\eta-\gamma+\varepsilon)}\,\omega^k\right) \\ &= O\left(e^{w_m(\eta-\gamma+kg+\varepsilon)}\right).\end{aligned} \tag{4}\]

To estimate $I_3$, I apply the second lemma of \Go{\Here-s-237}{§~237} to our $f(s)$, with
\[\begin{aligned} \sigma_1 &= \eta+\varepsilon, \\ \sigma_2 &= l+\varepsilon.\end{aligned}\]
Its hypotheses are obviously satisfied. So, uniformly on the interval $\eta+\varepsilon \leq \sigma \leq l+\varepsilon$,
\[f(s) = O\left(|t|^{k\frac{l+\varepsilon-\sigma}{l-\eta}}\right),\]
\Pg{856}that is, uniformly for $\eta-\gamma+\varepsilon \leq \sigma \leq l-\gamma+\varepsilon$,
\[f(s+\gamma) = O\left(|t|^{k\frac{l-\gamma+\varepsilon-\sigma}{l-\eta}}\right).\]
Hence
\[\begin{aligned} I_3 &= O\int\limits_{\eta-\gamma+\varepsilon}^{l-\gamma+\varepsilon} \frac{e^{w_m\sigma}}{\omega}\,\omega^{k\frac{l-\gamma+\varepsilon-\sigma}{l-\eta}}\,d\sigma \\ &= O\int\limits_{\eta-\gamma+\varepsilon}^{l-\gamma+\varepsilon} e^{w_m\left(\sigma\left(1-\frac{kg}{l-\eta}\right)+\left(-1+\frac{k}{l-\eta}(l-\gamma+\varepsilon)\right)g\right)}\,d\sigma,\end{aligned}\]
and since the linear function of $\sigma$ in the exponent attains its maximum at one end or the other of the interval\footnote{If it is constant, it attains its maximum everywhere, and so certainly at the endpoints as well.}, we have
\FA{238-5}\[\begin{aligned} I_3 &= O\left(\frac{e^{w_m(\eta-\gamma+\varepsilon)}}{\omega}\,\omega^{k\frac{l-\gamma+\varepsilon-(\eta-\gamma+\varepsilon)}{l-\eta}}\right) + O\left(\frac{e^{w_m(l-\gamma+\varepsilon)}}{\omega}\,\omega^{k\frac{l-\gamma+\varepsilon-(l-\gamma+\varepsilon)}{l-\eta}}\right) \\ &= O\left(e^{w_m(\eta-\gamma+\varepsilon)}\,\omega^{k-1}\right) + O\left(e^{w_m(l-\gamma+\varepsilon)}\,\omega^{-1}\right) \\ &= O\left(e^{w_m(\eta-\gamma+(k-1)g+\varepsilon)}\right) + O\left(e^{w_m(l-\gamma-g+\varepsilon)}\right).\end{aligned} \tag{5}\]
The first term on the right in \FR{238-5}{(5)} is negligible compared with the estimate \FR{238-4}{(4)} for $I_2$; the second already occurred in \FR{238-3}{(3)}.

Since by symmetry $I_1$ gives the same estimate \FR{238-5}{(5)}, it follows from \FR{238-3}{(3)}, \FR{238-4}{(4)}, and \FR{238-5}{(5)} that
\FA{238-6}\[\sum\limits_{n=1}^{m} a_n e^{-\lambda_n\gamma} - f(\gamma) = O\left(e^{w_m(l-\gamma-g+\varepsilon)}\right) + O\left(e^{w_m(\eta-\gamma+kg+\varepsilon)}\right). \tag{6}\]

Now choose $g$ so that the two exponents are equal; that is, set
\[g = \frac{l-\eta}{1+k},\]
which is indeed positive. The common value of the exponents in \FR{238-6}{(6)} is then
\[l-\gamma-\frac{l-\eta}{1+k}+\varepsilon = \frac{\eta+kl}{1+k}-\gamma+\varepsilon,\]
and is therefore negative with a suitable choice of the positive $\varepsilon$; this proves Theorem \Go{\Here-th-2528}{54}.

\Pg{857}Since
\[l-\frac{\eta+kl}{1+k} = \frac{l-\eta}{1+k},\]
the theorem can also be interpreted as follows for $\eta<l$. If
\[a_n = O\left(e^{\lambda_n\delta}\right)\]
and $f(s)$ is regular and $O(|t|^k)$ ($k>0$) in a strip of width $D$ beyond $l$, then the series \FR{238-1}{(1)} converges beyond $l$ in a strip of width $\frac{D}{1+k}$.

\AtKey{\Here-th-2540}\textbf{Theorem 55:} {\itshape Let all the hypotheses of Theorem \Go{\Here-th-2528}{54} be satisfied, and in addition let
\[\eta+kl<0.\]
Then the series \FR{238-1}{(1)} converges for
\[\sigma>\eta+kl.\]
\par}

For
\[\eta+kl \geq 0\]
this would also be true, but it would be nothing new, since then
\[\frac{\eta+kl}{1+k} \leq \eta+kl.\]

Since
\[l-(\eta+kl) = D-kl,\]
Theorem \Go{\Here-th-2540}{55} gives convergence beyond $l$ in a strip of width $D-kl$.

\textbf{Proof:} Let $\beta$ be the abscissa of convergence of \FR{238-1}{(1)}; if
\[\beta = -\infty,\]
the assertion is trivial. If $\beta$ is finite, then for every $\delta>0$ we have
\[a_n = O\left(e^{\lambda_n(\beta+\delta)}\right).\]
I set
\[a_n e^{-\lambda_n\beta} = a'_n,\]
so that
\[a'_n = O\left(e^{\lambda_n\delta}\right),\]
and introduce in place of $s$ the new complex variable
\[\begin{aligned} s' &= s-\beta \\ &= \sigma'+t'i.\end{aligned}\]
\Pg{858}Then the analytic function defined for $\sigma'>l$ by
\FA{238-7}\[\begin{aligned} f(s) &= \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \\ &= \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n\beta} e^{-\lambda_n(s-\beta)} \\ &= \sum\limits_{n=1}^{\infty} a'_n e^{-\lambda_n s'} \\ &= g(s')\end{aligned} \tag{7}\]
is regular as a function of $s'$ for
\[\sigma'>\eta-\beta;\]
for
\[\sigma'>\eta-\beta\]
we also have
\[\begin{aligned} g(s') &= O(|t|^k) \\ &= O(|t'|^k).\end{aligned}\]
Hence by Theorem \Go{\Here-th-2528}{54} the series \FR{238-7}{(7)} converges for
\[\sigma'>\frac{\eta-\beta+kl}{1+k},\]
and thus the series \FR{238-1}{(1)} for
\[\sigma>\frac{\eta-\beta+kl}{1+k}+\beta.\]
Therefore
\[\begin{aligned} \beta &\leq \frac{\eta-\beta+kl}{1+k}+\beta, \\ 0 &\leq \frac{\eta-\beta+kl}{1+k}, \\ \beta &\leq \eta+kl,\end{aligned}\]
and this proves Theorem \Go{\Here-th-2540}{55}.

One more interesting consequence follows from Theorem \Go{\Here-th-2528}{54}:

\AtKey{\Here-th-2545}\textbf{Theorem 56:} {\itshape Suppose that for every $\delta>0$ we have
\[a_n = O(e^{\lambda_n\delta}),\]
but that for no $\varepsilon>0$ do we have
\[a_n = O(e^{-\lambda_n\varepsilon});\]
in other words, suppose that
\[\limsup\limits_{n=\infty} \frac{\log|a_n|}{\lambda_n} = 0.\]
\Pg{859}If $E > l$ and for $\sigma > l - E$ we have
\[f(s) = O(|t|^k),\]
then
\[k \geq \frac{E}{l} - 1.\]
\par}

\textbf{Proof:} We may assume that $k$ is $> 0$. By Theorem \Go{\Here-th-2528}{54}, in which we may set $\eta = l - E$, the series \FR{238-1}{(1)} converges for
\[\begin{aligned} \sigma &> \frac{l - E + kl}{1 + k} \\ &= l - \frac{E}{1 + k};\end{aligned}\]
if we now had
\[k < \frac{E}{l} - 1,\]
the bound in question would satisfy
\[\begin{aligned} l - \frac{E}{1 + k} &< l - \frac{E}{\frac{E}{l}} \\ &= 0;\end{aligned}\]
so for some $\varepsilon > 0$ we would have
\[a_n = O(e^{-\lambda_n \varepsilon}),\]
contrary to the assumption.

Taken together, Theorems \Go{\Here-th-2528}{54} and \Go{\Here-th-2540}{55} give convergence of \FR{238-1}{(1)} for
\[\sigma > \operatorname{Min.} \left(\frac{\eta + kl}{1 + k},\ \eta + kl\right).\]
They can easily be put in a form that dispenses with the assumption
\[a_n = O(e^{\lambda_n \delta}):\]

\AtKey{\Here-th-2548}\textbf{Theorem 57:} {\itshape Let the series
\FA{238-1b}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{1}\]
converge for $\sigma > H$. Let the function defined there by the series be regular for $\sigma > \eta$, and suppose that uniformly for $\sigma > \eta$ we have
\[f(s) = O(|t|^k),\]
where $k > 0$. Then \FR{238-1b}{(1)} converges for
\[\sigma > \eta + kl.\]
\par}

\Pg{860}\textbf{Proof:} If we set
\[\begin{aligned} a_n e^{-\lambda_n H} &= a'_n, \\ s' &= s - H \\ &= \sigma' + t'i,\end{aligned}\]
then, since
\[a'_n = O(e^{\lambda_n \delta}),\]
the function of $s'$ defined by
\[\sum\limits_{n=1}^{\infty} a'_n e^{-\lambda_n s'}\]
is regular for $\sigma' > \eta - H$ and has the uniform estimate
\[\begin{aligned}{}&= O(|t|^k) \\ &= O(|t'|^k).\end{aligned}\]
By Theorems \Go{\Here-th-2528}{54} and \Go{\Here-th-2540}{55} the series
\[\sum\limits_{n=1}^{\infty} a'_n e^{-\lambda_n s'}\]
therefore converges for
\[\sigma' > \operatorname{Min.} \left(\frac{\eta - H + kl}{1 + k},\ \eta - H + kl\right),\]
that is, the series \FR{238-1b}{(1)} converges for
\[\begin{aligned} \sigma &> H + \operatorname{Min.} \left(\frac{\eta - H + kl}{1 + k},\ \eta - H + kl\right) \\ &= \operatorname{Min.} \left(\frac{\eta + k(H + l)}{1 + k},\ \eta + kl\right).\end{aligned}\]

The partial result
\[\sigma > \frac{\eta + k(H + l)}{1 + k}\]
is of no use here. For

1. if
\[\eta + kl \geq H,\]
then
\[\begin{aligned} \eta + kH + kl &\geq H + kH, \\ \frac{\eta + k(H + l)}{1 + k} &\geq H;\end{aligned}\]

2. if
\[\eta + kl < H,\]
\Pg{861}then
\[\begin{aligned} \eta - H + kl &< \frac{\eta - H + kl}{1 + k}, \\ \eta + kl &< \frac{\eta + k(H + l)}{1 + k}.\end{aligned}\]

So the result is: \FR{238-1b}{(1)} converges for
\[\sigma > \eta + kl.\]

\setcounter{footnote}{0}\PaperStart{82}{81. Applications.}
\PartTitle{Chapter Eighty-One.}{Applications.}

\Sect{239}{§~239.\SourceMark{239}}{Representation of Dirichlet series that do not vanish in a half-plane.}{§ 239. Representation of Dirichlet series that do not vanish in a half-plane.}

This section is an application of Theorem \Go{\Here-th-2505}{53}.

By Theorem \Go{\Here-th-2180}{18}, any Dirichlet series\footnote{I am deliberately using a different letter here in place of $\lambda$.}
\[f(s) = \sum\limits_{n=1}^{\infty} a_n e^{-l_n s}\]
that converges for $\sigma > \alpha$ and has a domain of absolute convergence can, with $a_1 \neq 0$ (without loss of generality) and no restrictions on the $l_n$, be put in a certain half-plane $\sigma > G$ in the form
\FA{239-1}\[f(s) = e^{-l_1 s + g(s)}, \tag{1}\]
where
\FA{239-2}\[g(s) = \sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s} \tag{2}\]
is a Dirichlet series that converges absolutely there.\footnote{Conversely, of course, if \FR{239-2}{(2)} has a domain of absolute convergence, the right-hand side of \FR{239-1}{(1)} defines a Dirichlet series that converges absolutely there too.} The proof did not show that \FR{239-1}{(1)} holds for $\sigma > \alpha$, nor could it have done so: after all, if, for example, $f(s)$ has a zero in the half-plane $\sigma > \alpha$, the function defined by $g(s)$ for $\sigma > G$ is not even regular for $\sigma > \alpha$. But now, if, as throughout \Pg{862}this Part, the $\lambda_n$ (not the $l_n$) satisfy for the time being (up to and including Theorem \Go{\Here-th-2568}{60}) the restrictions of \Go{\Here-s-235}{§~235},\footnote{It certainly follows that if the series \FR{239-2}{(2)} has a domain of convergence, the series $f(s)$ formed formally according to \FR{239-1}{(1)} has a domain of absolute convergence.} we have the remarkable

\AtKey{\Here-th-2558}\textbf{Theorem 58:} {\itshape If the series
\[\sum\limits_{n=1}^{\infty} a_n e^{-l_n s}\]
converges and is nonzero for $\sigma > \beta$, then the series
\[\sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s}\]
converges for $\sigma > \beta$.\par}

The theorem is surprising because, as is well known, the regularity of a function for $\sigma > \beta$ and the possibility of expanding it in a Dirichlet series for $\sigma > G$ by no means imply that this series converges for $\sigma > \beta$.

Theorem \Go{\Here-th-2558}{58} includes the case $\lambda_n = \log n$, and therefore also the case $l_n = \log n$, that is, the case where the series $f(s)$ we start with is of the type
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}.\]

Instead of proving Theorem \Go{\Here-th-2558}{58}, I will go straight to the proof of the more general

\AtKey{\Here-th-2562}\textbf{Theorem 59:} {\itshape Let the analytic function $f(s)$ defined by the series
\FA{239-3}\[\sum\limits_{n=1}^{\infty} a_n e^{-l_n s} \tag{3}\]
in its domain of convergence be regular and nonzero for $\sigma > \beta$; suppose further that with $\delta > 0$ fixed we have, uniformly for $\sigma \geq \beta + \delta$,
\[f(s) e^{l_1 s} = O(|t|^k)\]
with a constant $k$, or merely that we have, uniformly,
\[f(s) e^{l_1 s} = O\left(e^{|t|^{\varepsilon}}\right)\]
with every constant $\varepsilon$; then the series
\FA{239-4}\[\sum\limits_{n=1}^{\infty} b_n e^{-\lambda_n s} \tag{4}\]
converges for $\sigma > \beta$.\par}

\Pg{863}Thus Theorem \Go{\Here-th-2562}{59} no longer assumes that $f(s)$ converges for $\sigma > \beta$. It obviously includes Theorem \Go{\Here-th-2558}{58}, since by Theorem \Go{\Here-th-2413}{45} the convergence of $f(s)$ for $\sigma > \beta$ implies that in the region $\sigma \geq \beta + \delta$ we have, uniformly,
\[f(s)e^{l_1 s} = o(|t|).\]

\textbf{Proof:} Let $\delta > 0$ and $\varepsilon > 0$ be fixed. For $\sigma \geq \beta + \delta$ we have
\[\left|f(s)e^{l_1 s}\right| < c_1 e^{|t|^{\varepsilon}};\]
so if $g(s)$ denotes the function defined by the series \FR{239-4}{(4)} for $\sigma > G$ and regular for $\sigma > \beta$, then for $\sigma \geq \beta + \delta$ we have
\[\begin{gathered} \left|e^{g(s)}\right| < c_1 e^{|t|^{\varepsilon}}, \\ e^{\Re g(s)} < c_1 e^{|t|^{\varepsilon}}, \\ \Re g(s) < c_2 + |t|^{\varepsilon},\end{gathered}\]
and hence for $\sigma \geq \beta + \delta$, $|t| \geq 1$,
\FA{239-5}\[\Re g(s) < c_3 |t|^{\varepsilon}. \tag{5}\]

In the formula from \Go{\Here-s-73}{§~73},
\FA{239-6}\[|F(s)| \leq |\Im F(s_0)| + |\Re F(s_0)| \frac{r + \varrho}{r - \varrho} + 2A \frac{\varrho}{r - \varrho}, \tag{6}\]
I substitute
\[\begin{gathered} F(s) = g(s), \\ s_0 = \sigma_0 + ti,\end{gathered}\]
where $\sigma_0$ is a fixed number chosen greater than $\beta + 2\delta$ and to the right of the boundary line of absolute convergence of \FR{239-4}{(4)}, and where
\[r = \sigma_0 - \beta - \delta\]
and
\[\varrho = \sigma_0 - \beta - 2\delta.\]
For $|t| \geq 1 + \sigma_0 - \beta - \delta = t_0$, every point with coordinates $u$, $v$ in the circle $|s - s_0| \leq r$ lies in the domain
\[u \geq \beta + \delta, \quad |v| \geq 1.\]
Because of
\[\begin{gathered} |\Re F(s_0)| < c_4, \\ |\Im F(s_0)| < c_5\end{gathered}\]
and the estimate
\[\begin{aligned} A &< c_3 (|t| + \sigma_0 - \beta - \delta)^{\varepsilon} \\ &< c_6 |t|^{\varepsilon},\end{aligned}\]
\Pg{864}which follows from \FR{239-5}{(5)}, formula \FR{239-6}{(6)} gives, in the circle $|s - s_0| \leq \varrho$, and thus in particular for $s = \sigma + ti$, $\beta + 2\delta \leq \sigma \leq \sigma_0$, $|t| \geq t_0$, the bound
\[\begin{aligned} |g(s)| &< c_5 + c_4 \frac{r + \varrho}{r - \varrho}\Sic{51} + 2c_6 |t|^{\varepsilon} \frac{\varrho}{r - \varrho} \\ &< c_7 |t|^{\varepsilon}.\end{aligned}\]
Moreover, of course, for $s = \sigma + ti$, $\sigma \geq \sigma_0$, $|t| \geq t_0$, we have
\[|g(s)| < c_8 |t|^{\varepsilon}.\]
Thus, whatever the fixed positive $\varepsilon$ may be, uniformly for $\sigma \geq \beta + 2\delta$ we have
\[g(s) = O(|t|^{\varepsilon}).\]

By Theorem \Go{\Here-th-2505}{53} the series \FR{239-4}{(4)} therefore converges for $\sigma > \beta + 2\delta$, that is, since $\delta > 0$ was arbitrarily small, for $\sigma > \beta$, and Theorem \Go{\Here-th-2562}{59} is proved.

An interesting consequence is

\AtKey{\Here-th-2568}\textbf{Theorem 60:} {\itshape Let the Dirichlet series \FR{239-3}{(3)} have its boundary line of absolute convergence $\sigma = \gamma$ at a finite abscissa; let the function $f(s)$ defined by \FR{239-3}{(3)} be regular on this line and beyond it in a strip of width greater than $l$, that is, of width $l + \delta$, where $\delta > 0$, and suppose that uniformly for $\sigma > \gamma - l - \delta$ we have
\[f(s)e^{l_1 s} = O\left(e^{|t|^{\varepsilon}}\right);\]
then the half-plane $\sigma > \gamma - l - \delta$ contains at least one zero of $f(s)$.\par}

\textbf{Proof:} If for $\sigma > \gamma - l - \delta$ we had
\[f(s) \neq 0,\]
then by Theorem \Go{\Here-th-2562}{59} the series \FR{239-4}{(4)} would converge for $\sigma > \gamma - l - \delta$ and so would converge absolutely for $s = \gamma - \frac{\delta}{2}$; consequently the series \FR{239-3}{(3)} would converge absolutely for $s = \gamma - \frac{\delta}{2}$. This proves Theorem \Go{\Here-th-2568}{60}.

It holds in particular for series of the special type
\[f(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}.\]
For this type\footnote{Do not forget that $a_1$ was assumed to be nonzero.}, if in addition the hypothesis
\[f(s) = O\left(e^{|t|^{\varepsilon}}\right)\]
\Pg{865}is replaced by the stronger one
\[f(s) = O(|t|^k)\]
for some $k > 0$, it is not without interest to give a simpler proof that does not use Theorem \Go{\Here-th-2562}{59} and so avoids bringing in the theorem from \Go{\Here-s-73}{§~73}.

There is a $G \geq \gamma$ for which $g(s)$ converges absolutely for $\sigma > G$; then for every integer $m \geq 1$ the function
\[(f(s))^{\frac{1}{m}} = e^{\frac{1}{m} g(s)}\]
is regular for $\sigma > G$ and can be expanded as a Dirichlet series $f_m(s)$ of the special type, absolutely convergent there\footnote{Of course, the fact that $(f(s))^{\frac{1}{m}}$ can be expanded as such a series can also be justified by the binomial theorem without introducing $g(s)$, in just the same way that the representation of $f(s)$ as $e^{g(s)}$ was justified in the proof of Theorem \Go{\Here-th-2180}{18}. Indeed, for all sufficiently large $\sigma$,
\[\left|\frac{a_2}{2^s}\right| + \left|\frac{a_3}{3^s}\right| + \cdots < |a_1|,\]
so by applying the binomial series we have
\[\left(a_1 + \frac{a_2}{2^s} + \frac{a_3}{3^s} + \cdots\right)^{\frac{1}{m}} = a_1^{\frac{1}{m}} \left(1 + \frac{1}{m a_1} \left(\frac{a_2}{2^s} + \frac{a_3}{3^s} + \cdots\right) + \cdots\right),\]
where the terms can be rearranged at will.}. Now if the theorem were false, that is, if for $\sigma > \gamma - 1 - \delta$ we had
\[f(s) \neq 0,\]
then the function $f_m(s)$ defined by the series would be regular for $\sigma > \gamma - 1 - \delta$ and
\[O\left(|t|^{\frac{k}{m}}\right).\]
By Theorem \Go{\Here-th-2548}{57} the Dirichlet series $f_m(s)$ therefore converges for
\[\sigma > \gamma - 1 - \delta + \frac{k}{m},\]
that is, provided only that $m$ is chosen sufficiently large, for $\sigma > \gamma - 1 - \frac{\delta}{2}$, and hence in that case it converges absolutely for $s = \gamma - \frac{\delta}{4}$. But then the series for
\[(f_m(s))^m = f(s)\]
would also converge absolutely for $s = \gamma - \frac{\delta}{4}$, contrary to the definition of $\gamma$.

\Pg{866}\textbf{Example:} Let $\chi(n)$ be a non-principal character for an arbitrary modulus, and let
\[L(s) = \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s}\]
be our old Dirichlet series, convergent for $\sigma > 0$ and no further, and absolutely convergent for $\sigma > 1$ and no further. As we proved in \Go{\Here-s-124}{§~124} by partial summation, without using the much deeper functional equation, $L(s)$ defines a function regular for $\sigma > -1$, and the formulas there show that for $\sigma > -\delta$, where $0 < \delta < 1$ and $\delta$ is fixed, it obviously satisfies the estimate
\[L(s) = O(|t|^2)\]
uniformly. Theorem \Go{\Here-th-2568}{60} (indeed, even the special case just proved more simply) thus says that, given $\delta > 0$, the function cannot be nonzero throughout the half-plane $\sigma > -\delta$. In \Go{\Here-s-130}{§~130} we had inferred the existence of the non-trivial roots of $L(s)$ only by means of the functional equation (and that of the trivial ones too, though they could have been found more directly). Now in the case
\[\chi(-1) = 1\]
there is the trivial root $0$; but in the case
\[\chi(-1) = -1,\]
$0$ is of course not a root, and yet here, by applying our general theorem, we have inferred for every $\delta > 0$ the existence of a root of $L(s)$ in the half-plane $\sigma > -\delta$. We know from before that every such root, provided only that $\delta < 1$, in fact lies in the strip $0 < \sigma < 1$.

But now let us use Theorem \Go{\Here-th-2558}{58} to get something new about our particular function $L(s)$ as well. Let $\Theta$ denote the least upper bound of the real parts of the zeros of $L(s)$. By the functional equation,
\[\frac{1}{2} \leq \Theta \leq 1;\]
for otherwise $L(s)$ would be nonzero for $\frac{1}{2} \leq \sigma < 1$, so that all its non-trivial roots would lie in the strip $0 < \sigma < \frac{1}{2}$. But if $\sigma_0 + t_0 i$ is a root of $L(s)$ in that strip, then $1 - \sigma_0 - t_0 i$ is a root of $\bar{L}(s)$, so $1 - \sigma_0 + t_0 i$ is a root of $L(s)$, and the assumption was false.

On the other hand, let $\Theta'$ be the abscissa of convergence of the function corresponding to
\[f(s) = L(s),\]
\Pg{867}namely
\[g(s) = \sum\limits_{p,m} \frac{\chi(p^m)}{m p^{ms}},\]
which satisfies the equation
\[f(s) = e^{g(s)}\]
at least for $\sigma > 1$. Then certainly
\[\Theta \leq \Theta' \leq 1,\]
since
\[\Theta' < \Theta\]
would imply the non-vanishing of $L(s)$ for $\sigma > \Theta'$. By Theorem \Go{\Here-th-2558}{58}, on the other hand, the series $g(s)$ converges for $\sigma > \Theta$, that is,
\[\begin{gathered} \Theta' \leq \Theta, \\ \Theta = \Theta'.\end{gathered}\]

Thus the series
\[\sum\limits_{p,m} \frac{\chi(p^m)}{m p^{ms}}\]
converges exactly up to the least upper bound of the abscissas of its singular points; that is, it converges in the largest possible half-plane that contains no singular point in its interior.

I claim the same for the series
\[\sum\limits_{p} \frac{\chi(p)}{p^s}.\]
Since
\[\Theta = \Theta' \geq \frac{1}{2},\]
it is clear to begin with that this series has an abscissa of convergence $\leq \Theta$; I need only show, then, that there is a singular point arbitrarily close to the line $\sigma = \Theta$. Now for $\sigma > \Theta$ we have
\[\sum\limits_{p} \frac{\chi(p)}{p^s} = \log L(s) - \frac{1}{2} \sum\limits_{p} \frac{\chi^2(p)}{p^{2s}} + R_1(s),\]
where $R_1(s)$ is regular for $\sigma > \frac{1}{3}$. Since $\chi^2(n)$ is again a character, with corresponding function $L_0(s)$, for $\sigma > \frac{1}{2}$ we have
\[\sum\limits_{p} \frac{\chi^2(p)}{p^{2s}} = \log L_0(2s) + R_2(s),\]
where $R_2(s)$ is regular for $\sigma > \frac{1}{4}$. Hence for $\sigma > \Theta$ we have
\[\sum\limits_{p} \frac{\chi(p)}{p^s} = \log L(s) - \frac{1}{2} \log L_0(2s) + R_3(s),\]
\Pg{868}where $R_3(s)$ is regular for $\sigma > \frac{1}{3}$. If $\Theta > \frac{1}{2}$, then since $2\Theta > 1$ it is clear that, for a suitable choice of $\delta > 0$,
\[-\frac{1}{2} \log L_0(2s) + R_3(s)\]
is regular for $\sigma > \Theta - \delta$; thus in the strip $\Theta - \delta < \sigma \leq \Theta$ the function defined by
\[\sum\limits_{p} \frac{\chi(p)}{p^s}\]
has at least one singular point, namely a suitably chosen zero of $L(s)$. If $\Theta = \frac{1}{2}$, then on the line $\sigma = \Theta$, with the possible exception\footnote{$\chi^2(n)$ may of course be the principal character.} of the point $s = \frac{1}{2}$, the function
\[-\frac{1}{2} \log L_0(2s) + R_3(s)\]
is regular, and $\log L(s)$ is singular at infinitely many points on that line. This proves the assertion in either case.

Let me recall in this connection that in \Go{\Here-s-93}{§~93} it was likewise established that the Dirichlet series for
\[\frac{\zeta'(s)}{\zeta(s)} + \zeta(s)\]
converges exactly up to the least upper bound of the abscissas of its singular points.

I do not know whether this is also true of the series on the right-hand side of
\[\frac{1}{\zeta(s)} = \sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s},\]
and in the next section I will get much less with much more effort.

It goes without saying that the theorems of this section can also be stated in terms of $a$-points instead of zeros.

\Sect{240}{§~240.\SourceMark{240}}{Special investigations on the Riemann zeta function.}{§ 240. Special investigations on the Riemann zeta function.}

\textbf{Theorem:} {\itshape Uniformly for $0 \leq \sigma \leq 1$, we have
\[\zeta(s) = O\left(t^{\frac{1-\sigma}{2}} \log t\right).\]
\par}

\Pg{869}\textbf{Preliminary remark:} For our applications to Dirichlet series, by the way,
\[\zeta(s) = O\left(t^{\frac{1-\sigma}{2}+\delta}\right)\]
(for all $\delta > 0$) would suffice; but we certainly had not reached even that in \Go{\Here-s-228}{§~228}. Our result then was
\[\begin{aligned} \zeta(s) &= O\left(t^{\frac{1}{2}+\delta}\right) & &\text{for } 0 \leq \sigma \leq \frac{1}{2}, \\ \zeta(s) &= O(t^{1-\sigma+\delta}) & &\text{for } \frac{1}{2} \leq \sigma \leq 1.\end{aligned}\]

\textbf{Proof:} For $\sigma = 1$, by \Go{\Here-s-46}{§~46}, we have
\[\zeta(s) = O(\log t).\]
This in turn gives, for $\sigma = 0$, by the formula
\[|\zeta(\sigma + ti)| = |\zeta(1 - \sigma + ti)| \, O\left(t^{\frac{1}{2}-\sigma}\right)\]
of \Go{\Here-s-228}{§~228},
\[\zeta(ti) = O(\sqrt{t} \log t),\]
that is, for $\sigma = 0$,
\[\zeta(s) = O\left(t^{\frac{1}{2}} \log t\right).\]
Let $\log s$ denote the branch that is real for $s > 0$ and regular in the half-plane $\sigma \geq 0$, excl. $s = 0$, and set
\[\frac{\zeta(s)}{\log s} = f(s).\]
Then $f(s)$ is regular for $\sigma \geq 0$, excl. $s = 0$, except for the pole (of the second order) at $s = 1$; since uniformly for $0 \leq \sigma \leq 1$ we have
\[\frac{1}{\log s} = O\left(\frac{1}{\log t}\right),\]
it follows that
\[\begin{aligned} f(ti) &= O(\sqrt{t}), \\ f(1 + ti) &= O(1),\end{aligned}\]
and uniformly for $0 \leq \sigma \leq 1$\footnote{By \Go{\Here-s-228}{§~228}, incidentally, $c$ here can be any number $> \frac{1}{2}$.} we have
\[f(s) = O(t^c).\]

By the second lemma of \Go{\Here-s-237}{§~237}, therefore, uniformly for $0 \leq \sigma \leq 1$ we have
\[f(s) = O\left(t^{\frac{1-\sigma}{2}}\right),\]
\Pg{870}so by virtue of the relation
\[\log(\sigma + ti) = O(\log t),\]
which holds uniformly there, we have, uniformly,
\[\zeta(s) = O\left(t^{\frac{1-\sigma}{2}} \log t\right),\]
which was to be proved.

\textbf{Theorem:} {\itshape If the \Example{128}Riemann hypothesis
\[\zeta(s) \neq 0 \qquad \text{for } \sigma > \frac{1}{2}\]
is true, then for a fixed $\eta$ in the interval
\[\frac{1}{2} < \eta < 1\]
and every fixed $\delta > 0$ we have, uniformly in the half-plane $\sigma \geq \eta$,
\[\frac{1}{\zeta(s)} = O\left(t^{\frac{1-\eta}{2\eta-1}+\delta}\right).\]
\par}

\textbf{Proof:} On the assumption that the Riemann hypothesis is true,
\[\begin{aligned} \Zeta(s) &= \log \zeta(s) \\ &= \sum\limits_{p,m} \frac{1}{m p^{ms}}\end{aligned}\]
defines a function regular in the quarter-plane $\sigma > \frac{1}{2}$, $t > 0$. I take $\varepsilon$ to be any fixed number such that
\[0 < \varepsilon < \eta - \frac{1}{2}\]
and, assuming $t \geq 2$, apply the inequality from \Go{\Here-s-73}{§~73},
\[\Re F(s) \geq -|\Re F(s_0)| \frac{r+\varrho}{r-\varrho} - 2A \frac{\varrho}{r-\varrho},\]
with
\[\begin{aligned} F(s) &= \Zeta(s), \\ s_0 &= 1 + \varepsilon + ti, \\ r &= \frac{1}{2}, \\ \varrho &= 1 + \varepsilon - \eta.\end{aligned}\]
We have
\[|\Re \log \zeta(s_0)| < c_1,\]
and since all points in the circle $|s - s_0| \leq r$ lie in the half-plane $\sigma \geq \frac{1}{2} + \varepsilon$, where for $t \geq 1$ the estimate
\[|\zeta(s)| < c_2 t^{\frac{1}{4}}\]
\Pg{871}holds, we have for $t \geq 2$
\[\begin{aligned} A &< \log c_2 + \tfrac{1}{4} \log \left(t + \tfrac{1}{2}\right) \\ &< c_3 + \tfrac{1}{4} \log t.\end{aligned}\]
So in particular for $\eta \leq \sigma \leq 1 + \varepsilon$, $t \geq 2$,
\[\begin{aligned} \Re \log \zeta(\sigma + ti) &> - c_1 \frac{\frac{3}{2} + \varepsilon - \eta}{\eta - \frac{1}{2} - \varepsilon} - \left(2 c_3 + \tfrac{1}{2} \log t\right) \frac{1 + \varepsilon - \eta}{\eta - \frac{1}{2} - \varepsilon} \\ &= - \frac{1 - \eta + \varepsilon}{2\eta - 1 - 2\varepsilon} \log t - c_4, \\ |\zeta(\sigma + ti)| &= e^{\Re \log \zeta(\sigma + ti)} \\ &> \frac{1}{c_5} t^{-\frac{1 - \eta + \varepsilon}{2\eta - 1 - 2\varepsilon}}.\end{aligned}\]
Therefore, uniformly for $\eta \leq \sigma \leq 1 + \varepsilon$,
\[\frac{1}{\zeta(s)} = O\left(t^{\frac{1 - \eta + \varepsilon}{2\eta - 1 - 2\varepsilon}}\right),\]
and hence uniformly for $\sigma \geq \eta$,
\[\frac{1}{\zeta(s)} = O\left(t^{\frac{1 - \eta + \varepsilon}{2\eta - 1 - 2\varepsilon}}\right).\]
Since this holds for every positive $\varepsilon < \eta - \frac{1}{2}$, for every fixed $\delta > 0$ we have, uniformly in the half-plane $\sigma \geq \eta$,
\[\frac{1}{\zeta(s)} = O\left(t^{\frac{1 - \eta}{2\eta - 1} + \delta}\right),\]
as asserted.

\textbf{Theorem:} {\itshape If the Riemann hypothesis
\[\zeta(s) \neq 0 \quad \text{for } \sigma > \tfrac{1}{2}\]
is true, the series
\FA{240-1}\[\sum\limits_{n=1}^{\infty} \frac{\mu(n)}{n^s} \tag{1}\]
converges beyond the line $\sigma = 1$, at least for $\sigma > 2\sqrt{2} - 2 = 0.82 \cdots$.\par}

\textbf{Proof:} Theorem \Go{\Here-th-2528}{54} would apply, for every $\eta$ in the interval $\frac{1}{2} < \eta < 1$, to
\[\begin{aligned} f(s) &= \frac{1}{\zeta(s)}, \\ l &= 1, \\ k &= \frac{1 - \eta}{2\eta - 1} + \delta;\end{aligned}\]
\Pg{872}indeed, by the foregoing, for $\sigma \geq \eta$ we would have, uniformly,
\[f(s) = O\left(|t|^{\frac{1 - \eta}{2\eta - 1} + \delta}\right).\]
Thus Theorem \Go{\Here-th-2528}{54} gives convergence of the series \FR{240-1}{(1)} for
\[\sigma > \frac{\eta + \frac{1 - \eta}{2\eta - 1} + \delta}{1 + \frac{1 - \eta}{2\eta - 1} + \delta},\]
and hence, since $\delta > 0$ here is arbitrary, for
\[\begin{aligned} \sigma &> \frac{\eta + \frac{1 - \eta}{2\eta - 1}}{1 + \frac{1 - \eta}{2\eta - 1}} \\ &= \frac{2\eta^2 - 2\eta + 1}{\eta} \\ &= - 2 + \left(2\eta + \frac{1}{\eta}\right).\end{aligned}\]
The best choice of $\eta$ is obviously
\[\eta = \frac{1}{\sqrt{2}};\]
it gives convergence of \FR{240-1}{(1)} for
\[\sigma > 2\sqrt{2} - 2,\]
and so the relation
\[\sum\limits_{n=1}^{x} \mu(n) = O(x^{0.83}).\]

If the least upper bound $\Theta$ of the real parts of the zeros of the zeta function is greater than $\frac{1}{2}$ and less than 1, the preceding proof obviously gives the following changes at the corresponding steps along the way:
\[\begin{aligned} \Theta &< \eta < 1, \\ 0 &< \varepsilon < \eta - \Theta, \\ r &= 1 - \Theta, \\ |\zeta(s)| &< c_2 t^{\frac{1 - \Theta}{2}}, \\ A &< c_3 + \frac{1 - \Theta}{2} \log t, \\ \frac{1}{\zeta(s)} &= O\left(t^{(1 - \Theta)\frac{1 - \eta}{\eta - \Theta} + \delta}\right);\end{aligned}\]
\Pg{873}convergence of \FR{240-1}{(1)} for
\[\begin{aligned} \sigma &> \frac{\eta + (1 - \Theta) \dfrac{1 - \eta}{\eta - \Theta}}{1 + (1 - \Theta) \dfrac{1 - \eta}{\eta - \Theta}} \\ &= \frac{\eta^2 - \eta + 1 - \Theta}{\Theta\eta + 1 - 2\Theta};\end{aligned}\]
best value: the larger root of
\[\frac{d}{d\eta} \frac{\eta^2 - \eta + 1 - \Theta}{\Theta\eta + 1 - 2\Theta} = 0,\]
that is, of
\[\Theta\eta^2 + (2 - 4\Theta)\eta + (\Theta^2 + \Theta - 1) = 0,\]
hence
\[\eta = \frac{1}{\Theta} \left(2\Theta - 1 + (1 - \Theta)^{\frac{3}{2}}\right);\]
convergence of \FR{240-1}{(1)} for
\[\sigma > \frac{3\Theta - 2 + 2(1 - \Theta)^{\frac{3}{2}}}{\Theta^2}.\]

\OpenPart{part-27}{\Pg{874}Part Twenty-Seven.}{Dirichlet series with positive coefficients.}{Part Twenty-Seven. Dirichlet series with positive coefficients}

\setcounter{footnote}{0}\PaperStart{83}{82. Estimating the sum of the coefficients.}
\PartTitle{Chapter Eighty-Two.}{Estimating the sum of the coefficients.}

\Sect{241}{§~241.\SourceMark{241}}{A theorem with hypotheses on the line $\sigma = \eta$.}{§ 241. A theorem with hypotheses on the line σ= η.}

Let the $\lambda_n$ now again be a completely arbitrary sequence with
\[\begin{gathered} \lambda_1 < \lambda_2 < \cdots < \lambda_n < \lambda_{n+1} < \cdots, \\ \lim\limits_{n = \infty} \lambda_n = \infty.\end{gathered}\]

The theorem of \Go{\Here-s-66}{§~66} has the following counterpart:

\AtKey{\Here-th-2595}\textbf{Theorem 61:} {\itshape Let the series
\FA{241-1}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} \tag{1}\]
have a region of convergence. Suppose that we always have
\[a_n \geq 0,\]
so that \FR{241-1}{(1)} has a region of absolute convergence. Let $f(s)$ be regular for $\sigma \geq \eta$, where $\eta > 0$, except for the pole of the first order at $s = \eta$ with residue $r$, and suppose that uniformly for $\sigma \geq \eta$, as $t$ increases in absolute value, we have
\[f(s) = O(|t|^k),\]
where $k$ is constant. Then
\[\sum\limits_{\lambda_n \leq x} a_n = \frac{r}{\eta} e^{\eta x} + o(e^{\eta x}).\]
\par}

\textbf{Proof:} We may assume that $k$ is $> 0$; let $c$ be a number $> \eta$ --- there is one by hypothesis \Pg{875}--- for which the series converges, that is, converges absolutely. Then, if $\nu$ is chosen to be integral and $> k + 1$,
\[\begin{aligned} \int\limits_{c-\infty i}^{c+\infty i} \frac{e^{xs}}{s^\nu} f(s)\,ds &= \int\limits_{c-\infty i}^{c+\infty i} \frac{e^{xs}}{s^\nu} \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\,ds \\ &= \sum\limits_{n=1}^{\infty} a_n \int\limits_{c-\infty i}^{c+\infty i} \frac{e^{(x-\lambda_n)s}}{s^\nu}\,ds,\end{aligned}\]
and so by Lemma \Go{\Here-th-733}{5} of \Go{\Here-s-66}{§~66}, in which of course the number 2 is not essential and can be replaced by any $c > 0$,
\[= \frac{2\pi i}{(\nu-1)!} \sum\limits_{\lambda_n \leq x} a_n (x-\lambda_n)^{\nu-1}.\]
By Cauchy's theorem the equation
\[\begin{aligned} \int\limits_{c-\omega i}^{c+\omega i} \frac{e^{xs}}{s^\nu} \left(f(s) - \frac{r}{s-\eta}\right) ds &= \int\limits_{c-\omega i}^{\eta-\omega i} \frac{e^{xs}}{s^\nu} \left(f(s) - \frac{r}{s-\eta}\right) ds \\ &+ \int\limits_{\eta-\omega i}^{\eta+\omega i} \frac{e^{xs}}{s^\nu} \left(f(s) - \frac{r}{s-\eta}\right) ds + \int\limits_{\eta+\omega i}^{c+\omega i} \frac{e^{xs}}{s^\nu} \left(f(s) - \frac{r}{s-\eta}\right) ds\end{aligned}\]
holds. Since
\[f(s) = O(|t|^k)\]
and we chose $\nu > k + 1$, all three integrals on the right have limits for $\omega = \infty$, the first and third having limit 0; hence
\[\begin{aligned} \frac{2\pi i}{(\nu-1)!} \sum\limits_{\lambda_n \leq x} a_n (x-\lambda_n)^{\nu-1} &= \int\limits_{c-\infty i}^{c+\infty i} \frac{e^{xs}}{s^\nu} \left(f(s) - \frac{r}{s-\eta}\right) ds + r \int\limits_{c-\infty i}^{c+\infty i} \frac{e^{xs}}{s^\nu} \frac{ds}{s-\eta} \\ &= \int\limits_{\eta-\infty i}^{\eta+\infty i} \frac{e^{xs}}{s^\nu} \left(f(s) - \frac{r}{s-\eta}\right) ds + r \int\limits_{c-\infty i}^{c+\infty i} \frac{e^{xs}}{s^\nu} \frac{ds}{s-\eta}.\end{aligned}\]

Here, as $x$ increases,
\FA{241-2}\[\int\limits_{c-\infty i}^{c+\infty i} \frac{e^{xs}}{s^\nu} \frac{ds}{s-\eta} = 2\pi i\, \frac{e^{\eta x}}{\eta^\nu} + o\,(e^{\eta x}); \tag{2}\]
\Pg{876}for if Cauchy's theorem is applied to the rectangle with vertices $c \pm \omega i$, $b \pm \omega i$, where $\omega > 0$, $b < 0$, the residue at the point $\eta$ is
\[\frac{e^{\eta x}}{\eta^\nu},\]
and that at the point 0 is
\[-\left(\frac{x^{\nu-1}}{(\nu-1)!\,\eta} + \frac{x^{\nu-2}}{(\nu-2)!\,\eta^2} + \cdots + \frac{x}{1!\,\eta^{\nu-1}} + \frac{1}{\eta^\nu}\right) = o\,(e^{\eta x}),\]
so
\[\begin{aligned} \int\limits_{c-\omega i}^{c+\omega i} \frac{e^{xs}}{s^\nu} \frac{ds}{s-\eta} &= \frac{2\pi i}{\eta^\nu} e^{\eta x} + o\,(e^{\eta x}) + \int\limits_{c-\omega i}^{b-\omega i} \frac{e^{xs}}{s^\nu} \frac{ds}{s-\eta} + \int\limits_{b-\omega i}^{b+\omega i} \frac{e^{xs}}{s^\nu} \frac{ds}{s-\eta} + \int\limits_{b+\omega i}^{c+\omega i} \frac{e^{xs}}{s^\nu} \frac{ds}{s-\eta} \\ &= \frac{2\pi i}{\eta^\nu} e^{\eta x} + o\,(e^{\eta x}) + \int\limits_{c-\omega i}^{-\infty-\omega i} \frac{e^{xs}}{s^\nu} \frac{ds}{s-\eta} + \int\limits_{-\infty+\omega i}^{c+\omega i} \frac{e^{xs}}{s^\nu} \frac{ds}{s-\eta},\end{aligned}\]
from which \FR{241-2}{(2)} follows by the estimate
\[\left| \int\limits_{-\infty\pm\omega i}^{c\pm\omega i} \frac{e^{xs}}{s^\nu} \frac{ds}{s-\eta} \right| \leq \frac{1}{\omega^{\nu+1}} \int\limits_{-\infty}^{c} e^{x\sigma}\,d\sigma.\]

Further, by Lemma \Go{\Here-th-731}{4} of \Go{\Here-s-66}{§~66}, in which of course the number 1 is not essential and can be replaced by $\eta$,
\[\int\limits_{\eta-\infty i}^{\eta+\infty i} \frac{e^{xs}}{s^\nu} \left(f(s) - \frac{r}{s-\eta}\right) ds = o\,(e^{\eta x});\]
hence
\[\sum\limits_{\lambda_n \leq x} a_n (x-\lambda_n)^{\nu-1} = \frac{(\nu-1)!}{\eta^\nu} r e^{\eta x} + o(e^{\eta x}),\]
so if we set
\[e^{\eta x} = y,\]
we have
\[\frac{\eta^\nu}{(\nu-1)!} \frac{1}{r} \sum\limits_{\lambda_n \leq \frac{1}{\eta}\log y} a_n \left(\frac{1}{\eta} \log y - \lambda_n\right)^{\nu-1} = y + o(y),\]
where the estimate is for $y$ tending to infinity.

I can now apply Lemma \Go{\Here-th-722}{1} of \Go{\Here-s-66}{§~66}, in which of course the exceptional integer points $1, 2, \ldots$ \Pg{877}may be replaced by an arbitrary sequence $x_1, x_2, \ldots$ increasing monotonically to infinity. Here that lemma gives
\[\begin{aligned} \frac{\eta^{\nu-1}}{(\nu-2)!} \frac{1}{r} \sum\limits_{\lambda_n \leq \frac{1}{\eta}\log y} a_n \left(\frac{1}{\eta} \log y - \lambda_n\right)^{\nu-2} &= y + o(y), \\ \dots & \dots \\ \eta \frac{1}{r} \sum\limits_{\lambda_n \leq \frac{1}{\eta}\log y} a_n &= y + o(y), \\ \sum\limits_{\lambda_n \leq x} a_n &= \frac{r}{\eta} e^{\eta x} + o(e^{\eta x}),\end{aligned}\]
which was to be proved.

\Sect{242}{§~242.\SourceMark{242}}{A theorem with hypotheses extending beyond a line.}{§ 242. A theorem with hypotheses extending beyond a line.}

The arguments of \Go{\Here-s-65}{§~65} have the following counterpart:

\AtKey{\Here-th-2602}\textbf{Theorem 62:} {\itshape Suppose the series
\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s},\]
in which we always have
\[a_n \geq 0,\]
has a domain of convergence. Let the function defined there by the series be regular for $\sigma \geq \eta$, where $\eta > 0$, except for the pole of the first order at $s = \eta$ with residue $r$; let it be regular for
\[|t| \geq t_0, \quad \sigma \geq \eta - \frac{1}{\log^g |t|},\]
where $g > 0$; and suppose that there we have, uniformly,
\[f(s) = O\,(\log^A |t|).\]
Then for all $\delta > 0$ we have
\[\sum\limits_{\lambda_n \leq x} a_n = \frac{r}{\eta} e^{\eta x} + O\left(e^{\eta x - \sqrt[g+1+\delta]{x}}\right).\]
\par}

\textbf{Proof:} As above, setting $\nu = 2$ gives
\[2\pi i \sum\limits_{\lambda_n \leq x} a_n (x-\lambda_n) = \int\limits_{c-\infty i}^{c+\infty i} \frac{e^{xs}}{s^2} f(s)\,ds\]
\Pg{878}and
\[\begin{aligned} 2\pi i \sum\limits_{\lambda_n \leq \log x} a_n (\log x - \lambda_n) &= \int\limits_{c-\infty i}^{c+\infty i} \frac{x^s}{s^2} f(s)\,ds \\ &= \int\limits_{c-x^c i}^{c+x^c i} \frac{x^s}{s^2} f(s)\,ds + O \int\limits_{x^c}^{\infty} \frac{x^c}{t^2}\,dt \\ &= \int\limits_{c-x^c i}^{c+x^c i} \frac{x^s}{s^2} f(s)\,ds + O(1).\end{aligned}\]
When we apply Cauchy's theorem to the path of \Go{\Here-s-65}{§~65}, with only $c$ in place of 2 and $\eta$ in place of 1, all we need to consider, apart from the pole at $s = \eta$, which gives the leading term, are the integral estimates
\[\begin{aligned} \int\limits_{\eta-\frac{1}{(c\log x)^g}}^{c} \frac{x^{\sigma+x^c i}}{(\sigma+x^c i)^2} f(\sigma+x^c i)\,d\sigma &= O\left(\frac{x^c}{x^{2c}} \log^A x\right) \\ &= o(1)\end{aligned}\]
and
\[\int\limits_{t_0}^{x^c} \frac{x^{\eta-\frac{1}{\log^g t}}}{t^2} \log^A t\,dt = O\left(x^\eta e^{-\sqrt[g+1+\delta]{\log x}}\right).\]
Thus for every $k > g + 1$ we get
\[\sum\limits_{\lambda_n \leq \log x} a_n (\log x - \lambda_n) = \frac{r}{\eta^2} x^\eta + O\left(x^\eta e^{-\sqrt[k]{\log x}}\right),\]
\FA{242-1}\[\sum\limits_{\lambda_n \leq x} a_n (x-\lambda_n) = \frac{r}{\eta^2} e^{\eta x} + O(e^{\eta x - \sqrt[k]{x}}). \tag{1}\]

On the one hand, if $\delta$ is a positive constant and we set
\[\varepsilon = \varepsilon(x) = e^{-\sqrt[k+\delta]{x}},\]
then \FR{242-1}{(1)} gives
\[\begin{aligned} \sum\limits_{\lambda_n \leq x+\varepsilon} a_n (x+\varepsilon-\lambda_n) &= \frac{r}{\eta^2} e^{\eta(x+\varepsilon)} + O(e^{\eta(x+\varepsilon)-\sqrt[k]{x+\varepsilon}}) \\ &= \frac{r}{\eta^2} e^{\eta(x+\varepsilon)} + O(e^{\eta x-\sqrt[k]{x}}),\end{aligned}\]
hence, on subtracting relation \FR{242-1}{(1)} from this,
\[\varepsilon \sum\limits_{\lambda_n \leq x} a_n + \sum\limits_{x < \lambda_n \leq x+\varepsilon} a_n (x+\varepsilon-\lambda_n) = \frac{r}{\eta^2} e^{\eta x} (e^{\eta\varepsilon} - 1) + O(e^{\eta x-\sqrt[k]{x}}).\]

\Pg{879}Here
\[\varepsilon \sum\limits_{\lambda_n \leq x} a_n + \sum\limits_{x < \lambda_n \leq x + \varepsilon} a_n (x + \varepsilon - \lambda_n) \geq \varepsilon \sum\limits_{\lambda_n \leq x} a_n,\]
so
\[\begin{aligned} \sum\limits_{\lambda_n \leq x} a_n &\leq \frac{r}{\eta^2} e^{\eta x} \frac{e^{\eta \varepsilon} - 1}{\varepsilon} + O\left(\frac{1}{\varepsilon} e^{\eta x - \sqrt[k]{x}}\right) \\ &= \frac{r}{\eta^2} e^{\eta x} (\eta + O(\varepsilon)\Sic{52}) + O(e^{\eta x - \sqrt[k]{x} + \sqrt[k+\delta]{x}}) \\ &= \frac{r}{\eta} e^{\eta x} + O(e^{\eta x - \sqrt[k+\delta]{x}}) + O(e^{\eta x - \sqrt[k]{x} + \sqrt[k+\delta]{x}}) \\ &= \frac{r}{\eta} e^{\eta x} + O(e^{\eta x - \sqrt[k+\delta]{x}}).\end{aligned}\]

On the other hand, \FR{242-1}{(1)} gives, if we write $x - \varepsilon(x)$ in place of $x$,
\[\begin{aligned} \sum\limits_{\lambda_n \leq x - \varepsilon} a_n (x - \varepsilon - \lambda_n) &= \frac{r}{\eta^2} e^{\eta (x - \varepsilon)} + O(e^{\eta (x - \varepsilon) - \sqrt[k]{x - \varepsilon}}) \\ &= \frac{r}{\eta^2} e^{\eta (x - \varepsilon)} + O(e^{\eta x - \sqrt[k]{x}}),\end{aligned}\]
so on subtracting this relation from \FR{242-1}{(1)},
\[\varepsilon \sum\limits_{\lambda_n \leq x} a_n + \sum\limits_{x - \varepsilon < \lambda_n \leq x} a_n (x - \varepsilon - \lambda_n) = \frac{r}{\eta^2} e^{\eta x} (1 - e^{-\eta \varepsilon}) + O(e^{\eta x - \sqrt[k]{x}});\]
hence, since
\[\varepsilon \sum\limits_{\lambda_n \leq x} a_n + \sum\limits_{x - \varepsilon < \lambda_n \leq x} a_n (x - \varepsilon - \lambda_n) \leq \varepsilon \sum\limits_{\lambda_n \leq x} a_n,\]
we have
\[\begin{aligned} \sum\limits_{\lambda_n \leq x} a_n &\geq \frac{r}{\eta^2} e^{\eta x} \frac{1 - e^{-\eta \varepsilon}}{\varepsilon} + O\left(\frac{1}{\varepsilon} e^{\eta x - \sqrt[k]{x}}\right) \\ &= \frac{r}{\eta} e^{\eta x} + O(e^{\eta x - \sqrt[k+\delta]{x}}).\end{aligned}\]

Putting these together, then, for every $\delta > 0$ we have
\[\sum\limits_{\lambda_n \leq x} a_n = \frac{r}{\eta} e^{\eta x} + O(e^{\eta x - \sqrt[k+\delta]{x}});\]
here $k$ was any number $> g + 1$, so for every $\delta > 0$ we have
\[\sum\limits_{\lambda_n \leq x} a_n = \frac{r}{\eta} e^{\eta x} + O(e^{\eta x - \sqrt[g+1+\delta]{x}}).\]

\setcounter{footnote}{0}\PaperStart{84}{83. The behavior of the function on the line of convergence.}
\PartTitle{\Pg{880}Chapter Eighty-Three.}{The behavior of the function on the line of convergence.}

\Sect{243}{§~243.\SourceMark{243}}{Existence of a singular point on the line of convergence.}{§ 243. Existence of a singular point on the line of convergence.}

\AtKey{\Here-th-2610}\textbf{Theorem 63:} {\itshape Let the series
\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s},\]
in which we always have
\[a_n \geq 0,\]
have its boundary line $\sigma = \alpha$ at a finite abscissa. Then $s = \alpha$ is a singular point of the analytic function $f(s)$ defined by the series for $\sigma > \alpha$.\par}

\textbf{Proof:} Without loss of generality we may assume
\[\lambda_1 \geq 0.\]

In a neighborhood of $s = \alpha + 1$ of radius $r \geq 1$, we have the power series
\[\begin{aligned} f(s) &= \sum\limits_{\nu=0}^{\infty} \frac{(s - \alpha - 1)^{\nu}}{\nu!} f^{(\nu)}(\alpha + 1) \\ &= \sum\limits_{\nu=0}^{\infty} \frac{(s - \alpha - 1)^{\nu}}{\nu!} \sum\limits_{n=1}^{\infty} a_n (-1)^{\nu} \lambda_n^{\nu} e^{-\lambda_n (\alpha + 1)} \\ &= \sum\limits_{\nu=0}^{\infty} \frac{(\alpha + 1 - s)^{\nu}}{\nu!} \sum\limits_{n=1}^{\infty} a_n \lambda_n^{\nu} e^{-\lambda_n (\alpha + 1)}.\end{aligned}\]
If $s = \alpha$ were a regular point, then
\[r > 1,\]
so choosing $\eta$ between $\alpha + 1 - r$ and $\alpha$ would give
\[f(\eta) = \sum\limits_{\nu=0}^{\infty} \frac{(\alpha + 1 - \eta)^{\nu}}{\nu!} \sum\limits_{n=1}^{\infty} a_n \lambda_n^{\nu} e^{-\lambda_n (\alpha + 1)},\]
\Pg{881}and since all the terms in the double series on the right are $\geq 0$, it would follow that
\[\begin{aligned} f(\eta) &= \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n (\alpha + 1)} \sum\limits_{\nu=0}^{\infty} \frac{(\alpha + 1 - \eta)^{\nu} \lambda_n^{\nu}}{\nu!} \\ &= \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n (\alpha + 1)} e^{\lambda_n (\alpha + 1 - \eta)} \\ &= \sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n \eta};\end{aligned}\]
hence, contrary to the hypothesis, $\alpha$ would not be the abscissa of convergence.

Theorem \Go{\Here-th-2610}{63}, now proved, shows among other things that under the hypotheses of Theorems \Go{\Here-th-2595}{61} and \Go{\Here-th-2602}{62} we could have established from the outset that the series in question converges (absolutely) for $\sigma > \eta$.

\Sect{244}{§~244.\SourceMark{244}}{On the zeros on the line of convergence.}{§ 244. On the zeros on the line of convergence.}

\AtKey{\Here-th-2615}\textbf{Theorem 64:} {\itshape Let the series
\FA{244-1}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}, \tag{1}\]
with
\[a_1 > 0\]
and with
\FA{244-2}\[a_n \geq 0 \tag{2}\]
always holding, have abscissa of convergence $\alpha$, and suppose that\footnote{By Theorem \Go{\Here-th-2180}{18}, a representation \FR{244-3}{(3)} holds in any case in some half-plane, possibly a smaller one; to be sure, \FR{244-4}{(4)} need not be satisfied. But \FR{244-4}{(4)} does imply \FR{244-2}{(2)}.} for $\sigma > \alpha$ we have
\FA{244-3}\[\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s} = e^{-\lambda_1 s + \sum\limits_{n=1}^{\infty} b_n e^{-\nu_n s}}, \tag{3}\]
where we always have
\FA{244-4}\[b_n \geq 0. \tag{4}\]
Let the function $f(s)$ defined by \FR{244-1}{(1)} for $\sigma > \alpha$ have a pole of the first order at the point $s = \alpha$ (which is in any case singular by Theorem \Go{\Here-th-2610}{63}) and otherwise be regular for $\sigma = \alpha$. Then for $s = \alpha + ti$, $t \gtrless 0$, we have
\[f(s) \neq 0.\]
\par}

\Pg{882}\textbf{Proof:} For $\sigma > \alpha$, $t \gtreqless 0$, we have
\[\begin{aligned} |f(\sigma + ti)| &= e^{-\lambda_1 \sigma + \sum\limits_{n=1}^{\infty} b_n e^{-\nu_n \sigma} \cos(\nu_n t)}, \\ |f(\sigma + 2ti)| &= e^{-\lambda_1 \sigma + \sum\limits_{n=1}^{\infty} b_n e^{-\nu_n \sigma} \cos(2 \nu_n t)}, \\ f(\sigma) &= e^{-\lambda_1 \sigma + \sum\limits_{n=1}^{\infty} b_n e^{-\nu_n \sigma}},\end{aligned}\]
and so
\[\begin{aligned} |f(\sigma + ti)|^4 |f(\sigma + 2ti)| (f(\sigma))^3 &= e^{-8 \lambda_1 \sigma + \sum\limits_{n=1}^{\infty} b_n e^{-\nu_n \sigma} (3 + 4 \cos(\nu_n t) + \cos(2 \nu_n t))} \\ &\geq e^{-8 \lambda_1 \sigma}, \\ |f(\sigma + ti)| &\geq \frac{e^{-2 \lambda_1 \sigma}}{(f(\sigma))^{\frac{3}{4}} |f(\sigma + 2ti)|^{\frac{1}{4}}},\end{aligned}\]
hence for $\alpha < \sigma < \alpha + 1$, $t \gtreqless 0$,
\FA{244-5}\[\begin{aligned} |f(\sigma + ti)| &> \frac{(\sigma - \alpha)^{\frac{3}{4}}}{c |f(\sigma + 2ti)|^{\frac{1}{4}}}, \\ \frac{|f(\sigma + ti)|}{\sigma - \alpha} &> \frac{1}{c (\sigma - \alpha)^{\frac{1}{4}} |f(\sigma + 2ti)|^{\frac{1}{4}}}.\end{aligned} \tag{5}\]

As $\sigma$ decreases to $\alpha$, the denominator on the right tends to 0 for $t \gtrless 0$; so
\[\begin{gathered} \lim\limits_{\sigma = \alpha} \frac{|f(\sigma + ti)|}{\sigma - \alpha} = \infty, \\ f(\alpha + ti) \neq 0.\end{gathered}\]

The theorem obviously still holds if we drop the assumption
\[a_n \geq 0\]
and require only that
\[b_n \geq 0\]
hold from a certain point on, and even if the hypothesis
\[b_n \geq 0\]
is dropped for an infinite subset such that for that subset
\[\sideset{}{'}\sum |b_n| e^{-\nu_n \alpha}\]
converges. For \FR{244-5}{(5)}, and hence everything that follows, still holds.

\setcounter{footnote}{0}\PaperStart{85}{Sources}
\PartTitle{\Pg{883}}{Sources.}

\QHead{\AtKey{\Here-q-1}\AtKey{\Here-q-2}\AtKey{\Here-q-3}\AtKey{\Here-q-4}\AtKey{\Here-q-5}\AtKey{\Here-q-6}\AtKey{\Here-q-7}\AtKey{\Here-q-8}\AtKey{\Here-q-9}\AtKey{\Here-q-10}\AtKey{\Here-q-11}}{\Go{\Here-s-1}{§§~1--11.}}

All the necessary references are given in this introduction to the work.

\QHead{\AtKey{\Here-q-12}}{\Go{\Here-s-12}{§~12.}}

I first found the notation $O(g(x))$ in Mr. Bachmann's work (\Go{\Here-b-Bachmann-1}{\textbf{1}}, p. 401). The notation $o(g(x))$ added here corresponds to what I used to denote by $\{g(x)\}$ in my papers.

\QHead{\AtKey{\Here-q-13}}{\Go{\Here-s-13}{§~13.}}

Euler already knew these consequences of the divergence of the harmonic series; cf., for example, \Go{\Here-b-Euler-1}{\textbf{1}}, pp. 172--174 and 187 to 188; \Go{\Here-b-Euler-2}{\textbf{2}}, pp. 229 and 235.

\QHead{\AtKey{\Here-q-14}}{\Go{\Here-s-14}{§~14.}}

Legendre \Go{\Here-b-Legendre-2}{\textbf{2}a}, pp. 12--15; \Go{\Here-b-Legendre-2}{\textbf{2}b}, pp. 412--414; \Go{\Here-b-Legendre-4}{\textbf{4}}, vol. 2, pp. 86--89; \Go{\Here-b-Legendre-5}{\textbf{5}}, vol. 2, pp. 84--87.

\QHead{\AtKey{\Here-q-15}}{\Go{\Here-s-15}{§~15.}}

The development of the prime number problem did not even pause at this theorem, which does not lie very deep. It already appears with a heuristic justification in Euler (\Go{\Here-b-Euler-1}{\textbf{1}}, p. 174) and Legendre (\Go{\Here-b-Legendre-2}{\textbf{2}a}, p. 464).

\QHead{\AtKey{\Here-q-16}}{\Go{\Here-s-16}{§~16.}}

For my purposes I do not need to derive the sharper formula for $T(x)$ known as Stirling's formula. For integral $x$, by the way, it reads
\[T(x) = x \log x - x + \frac{1}{2} \log x + \log \sqrt{2\pi} + \frac{\Theta}{12x},\]
where
\[0 < \Theta < 1.\]
For nonintegral $x$, apply this formula to $T([x])$, which of course is the same as $T(x)$.

\QHead{\Pg{884}\AtKey{\Here-q-17}}{\Go{\Here-s-17}{§~17.}}

The basic identity was discovered independently by Chebyshev (\Go{\Here-b-Tschebyschef-4}{\textbf{4}a}, p. 371; \Go{\Here-b-Tschebyschef-4}{\textbf{4}b}, p. 20; \Go{\Here-b-Tschebyschef-4}{\textbf{4}c}, p. 55) and de Polignac (\Go{\Here-b-DePolignac-3}{\textbf{3}}, p. 15). The theorem on the decomposition of $[x]!$ into prime powers, used in the proof, already appears in Legendre (\Go{\Here-b-Legendre-2}{\textbf{2}b}, pp. 8--9; \Go{\Here-b-Legendre-3}{\textbf{3}}, pp. 9--11; \Go{\Here-b-Legendre-4}{\textbf{4}}, vol. 1, pp. 10--11; \Go{\Here-b-Legendre-5}{\textbf{5}}, vol. 1, p. 11).

\QHead{\AtKey{\Here-q-18}}{\Go{\Here-s-18}{§~18.}}

The result was first proved by Chebyshev (\Go{\Here-b-Tschebyschef-4}{\textbf{4}a}, pp. 371--379; \Go{\Here-b-Tschebyschef-4}{\textbf{4}b}, pp. 20--26; \Go{\Here-b-Tschebyschef-4}{\textbf{4}c}, pp. 55--61); the proof given here follows Mr. Mertens (\Go{\Here-b-Mertens-2}{\textbf{2}}, pp. 47--48) more closely.

\QHead{\AtKey{\Here-q-19}}{\Go{\Here-s-19}{§~19.}}

I take the theorem and its proof from my papers \Go{\Here-b-Landau-9}{\textbf{9}}, pp. 142 to 143, and \Go{\Here-b-Landau-34}{\textbf{34}}, pp. 174--175; perhaps more than one reader of Chebyshev had worked this out along similar lines. It was not generally known; nor had it previously been noticed that Chebyshev (cf. \Go{\Here-s-4}{§~4}) proves implicitly, and Sylvester (\Go{\Here-b-Sylvester-8}{\textbf{8}}, p. 9) explicitly, the following: from the then still unproved relation
\[\vartheta(x) \sim x,\]
the prime number theorem
\[\pi(x) \sim \frac{x}{\log x}\]
follows immediately. The theorem in the text says still more.

\QHead{\AtKey{\Here-q-20}}{\Go{\Here-s-20}{§~20.}}

Chebyshev \Go{\Here-b-Tschebyschef-4}{\textbf{4}a}, pp. 379--381; \Go{\Here-b-Tschebyschef-4}{\textbf{4}b}, pp. 26--27; \Go{\Here-b-Tschebyschef-4}{\textbf{4}c}, pp. 61--63.

\QHead{\AtKey{\Here-q-21}\AtKey{\Here-q-22}}{\Go{\Here-s-21}{§§~21--22.}}

I present Chebyshev's proof (\Go{\Here-b-Tschebyschef-4}{\textbf{4}a}, pp. 371--382; \Go{\Here-b-Tschebyschef-4}{\textbf{4}b}, pp. 20 to 28; \Go{\Here-b-Tschebyschef-4}{\textbf{4}c}, pp. 55--64), but I avoid using Stirling's formula, which makes the proof a little more elementary without making it any longer.

\QHead{\AtKey{\Here-q-23}}{\Go{\Here-s-23}{§~23.}}

The following papers deal with these successive tightenings of the bounds: Sylvester \Go{\Here-b-Sylvester-3}{\textbf{3}} and \Go{\Here-b-Sylvester-8}{\textbf{8}}; Petersen \Go{\Here-b-Petersen-1}{\textbf{1}}; Gram \Go{\Here-b-Gram-5}{\textbf{5}}; von Sterneck \Go{\Here-b-VonSterneck-4}{\textbf{4}}; Fanta \Go{\Here-b-Fanta-2}{\textbf{2}}. In the text I have gone no further than some of the arguments in Sylvester \Go{\Here-b-Sylvester-3}{\textbf{3}}. Why I regard that elementary method as hopeless is explained more fully in \Go{\Here-s-159}{§~159}.

\QHead{\Pg{885}\AtKey{\Here-q-24}\AtKey{\Here-q-25}}{\Go{\Here-s-24}{§§~24--25.}}

The proofs given here are taken from my paper \Go{\Here-b-Landau-9}{\textbf{9}}, pp. 140--142. The theorems themselves, however, as the reader knows from \Go{\Here-s-4}{§~4}, are already contained in the results of Chebyshev's paper \Go{\Here-b-Tschebyschef-2}{\textbf{2}}.

\QHead{\AtKey{\Here-q-26}}{\Go{\Here-s-26}{§~26.}}

Mertens \Go{\Here-b-Mertens-2}{\textbf{2}}, pp. 48--49.

\QHead{\AtKey{\Here-q-27}}{\Go{\Here-s-27}{§~27.}}

A classical argument from integral calculus.

\QHead{\AtKey{\Here-q-28}}{\Go{\Here-s-28}{§~28.}}

Mertens \Go{\Here-b-Mertens-2}{\textbf{2}}, pp. 49--52. The proof in the text is more elementary than the one in the corresponding passage there. Incidentally, I do not determine the constant $B$ here; that will be done in \Go{\Here-s-36}{§~36}.

\QHead{\AtKey{\Here-q-29}}{\Go{\Here-s-29}{§~29.}}

Dirichlet proved in \Go{\Here-b-Dirichlet-17}{\textbf{17}} (a, pp. 273--275; b, pp. 252--253; c, pp. 254--256; d, pp. 255--257) and \Go{\Here-b-Dirichlet-18}{\textbf{18}} (pp. 249--250) that a Dirichlet series that converges at a point, or even merely oscillates there between finite bounds, converges to the right of that point. That is the core of the theorem in this section. For now we are speaking only of series with real coefficients and variables.

\QHead{\AtKey{\Here-q-30}}{\Go{\Here-s-30}{§~30.}}

Uniform convergence for $s \geq s_0 + \varepsilon$ ($\varepsilon > 0$), and hence continuity for $s > s_0$, was proved by Dirichlet in \Go{\Here-b-Dirichlet-17}{\textbf{17}} (a, pp. 275--276; b, pp. 253--254; c, pp. 256--257; d, pp. 257--258) and \Go{\Here-b-Dirichlet-18}{\textbf{18}} (pp. 250--251). Differentiability term by term for $s > s_0$, as well as uniform convergence for $s \geq s_0$ and hence continuity from the right at $s_0$, was proved by Mr. Dedekind in the book he edited, Dirichlet \Go{\Here-b-Dirichlet-17}{\textbf{17}}: a, pp. 410--414; b, pp. 374--375; c, pp. 379--381 (cf. \Go{\Here-b-Dirichlet-18}{\textbf{18}}, pp. 371--372); d, pp. 379--381. The first proof of the general theorem on series in \Go{\Here-s-30}{§~30} is in P. du Bois-Reymond, \emph{Neue Lehrsätze über die Summen unendlicher Reihen}, inaugural program, Freiburg i. B. (26 pp.), p. 10; 1870.

\QHead{\AtKey{\Here-q-31}}{\Go{\Here-s-31}{§~31.}}

First theorem: Dirichlet \Go{\Here-b-Dirichlet-14}{\textbf{14}}. Second theorem: Hölder \Go{\Here-b-Holder-1}{\textbf{1}}, p. 547. Third theorem: Berger \Go{\Here-b-Berger-4}{\textbf{4}}, pp. 20--21 (assuming the \Pg{886}existence of $\left.\lim\limits_{x=\infty} \frac{S(x)}{\frac{x}{\log x}}\right)$; Landau \Go{\Here-b-Landau-9}{\textbf{9}}, p. 146. Many theorems of a similar kind are found in Berger \Go{\Here-b-Berger-4}{\textbf{4}}, Pringsheim \Go{\Here-b-Pringsheim-1}{\textbf{1}}, and Franel \Go{\Here-b-Franel-6}{\textbf{6}}.

\QHead{\AtKey{\Here-q-32}}{\Go{\Here-s-32}{§~32.}}

Cahen \Go{\Here-b-Cahen-3}{\textbf{3}}, pp. 89--91. Part of the theorem had already been proved by Stieltjes (\Go{\Here-b-Stieltjes-2}{\textbf{2}}, p. 369).

\QHead{\AtKey{\Here-q-33}}{\Go{\Here-s-33}{§~33.}}

The representation of the zeta function as a product is in Euler (\Go{\Here-b-Euler-1}{\textbf{1}}, pp. 174--175; \Go{\Here-b-Euler-2}{\textbf{2}}, p. 225); the series for $\log \zeta(s)$ that follows from it is often used in Dirichlet's arguments (\Go{\Here-b-Dirichlet-2}{\textbf{2}}; \Go{\Here-b-Dirichlet-4}{\textbf{4}}); the series for $\frac{\zeta'(s)}{\zeta(s)}$ follows immediately from that series.

\QHead{\AtKey{\Here-q-34}}{\Go{\Here-s-34}{§~34.}}

Chebyshev might have reasoned along roughly these lines in \Go{\Here-b-Tschebyschef-2}{\textbf{2}} if he had wanted to prove only the theorem given here. Anyone who knows the second theorem of \Go{\Here-s-31}{§~31} will see at once how the theorem applies to $\psi(x)$.

\QHead{\AtKey{\Here-q-35}}{\Go{\Here-s-35}{§~35.}}

Dirichlet \Go{\Here-b-Dirichlet-17}{\textbf{17}a}, pp. 243--244; \Go{\Here-b-Dirichlet-17}{\textbf{17}b}, pp. 225--226; \Go{\Here-b-Dirichlet-17}{\textbf{17}c}, pp. 227--228; \Go{\Here-b-Dirichlet-17}{\textbf{17}d}, pp. 228--229; \Go{\Here-b-Dirichlet-18}{\textbf{18}}, pp. 220--221.

\QHead{\AtKey{\Here-q-36}}{\Go{\Here-s-36}{§~36.}}

Proof of (Chebyshev's) theorem on the limits of indetermination of $\frac{\pi(x) \log x}{x}$: Landau \Go{\Here-b-Landau-9}{\textbf{9}}, p. 148. Mr. Mertens (\Go{\Here-b-Mertens-2}{\textbf{2}}, pp. 49--52) was the first to determine the constant $B$. It is a little simpler here.

\QHead{\AtKey{\Here-q-37}\AtKey{\Here-q-38}\AtKey{\Here-q-39}}{\Go{\Here-s-37}{§§~37--39.}}

Here I prove the theorems of Chebyshev \Go{\Here-b-Tschebyschef-2}{\textbf{2}}. To avoid his more complicated arguments about the continuity of integrals as functions of a parameter, I have based my treatment of $\zeta(s)$ on the equation
\[(1 - 2^{1-s})\zeta(s) = \sum\limits_{n=1}^{\infty} \frac{(-1)^{n+1}}{n^s}\]
\Pg{887}instead of Chebyshev's integral representation
\[\zeta(s) = \frac{1}{\Gamma(s)} \int\limits_0^\infty \frac{u^{s-1}}{e^u - 1}\, du.\]
That integral representation too will come up later (\Go{\Here-s-72}{§~72}), and will be useful.

\QHead{\AtKey{\Here-q-40}}{\Go{\Here-s-40}{§~40.}}

Riemann (\Go{\Here-b-Riemann-1}{\textbf{1}}; \Go{\Here-b-Riemann-2}{\textbf{2}}) says without further justification (which he no doubt had worked out correctly for himself) that the series
\[\sum\limits_{n=1}^{\infty} \frac{1}{n^s},\]
which converges for $\sigma > 1$, defines a function of the complex variable $s$ there; today we simply justify this by Weierstrass's general theorem.

\QHead{\AtKey{\Here-q-41}}{\Go{\Here-s-41}{§~41.}}

Riemann \Go{\Here-b-Riemann-1}{\textbf{1}}; \Go{\Here-b-Riemann-2}{\textbf{2}}.

\QHead{\AtKey{\Here-q-42}}{\Go{\Here-s-42}{§~42.}}

Scheibner (\Go{\Here-b-Scheibner-2}{\textbf{2}}, pp. 24--25) proves the existence of the half-plane of absolute convergence of a Dirichlet series, as well as the fact that convergence at $s_0$ implies absolute convergence for $\Re(s) > \Re(s_0) + 1$. The existence of the half-plane of convergence of a Dirichlet series was discovered by Mr. Jensen (\Go{\Here-b-Jensen-1}{\textbf{1}}, p. 70). Mr. Cahen (\Go{\Here-b-Cahen-3}{\textbf{3}}, pp. 83 and 93) was the first to point out the uniform convergence and the analytic character of Dirichlet series in the sense of the theorem in the text.

\QHead{\AtKey{\Here-q-43}}{\Go{\Here-s-43}{§~43.}}

Riemann (\Go{\Here-b-Riemann-1}{\textbf{1}}; \Go{\Here-b-Riemann-2}{\textbf{2}}) was the first to prove that $\zeta(s) - \frac{1}{s-1}$ is regular for $\sigma > 0$; Mr. de la Vallée Poussin (\Go{\Here-b-DelaValleePoussin-1}{\textbf{1}}, pp. 6--8) was the first to prove it by the elegant procedure given here. That
\[\lim\limits_{s=1} \left(\zeta(s) - \frac{1}{s-1}\right) = C\]
is already apparent from a formula of Chebyshev's (\Go{\Here-b-Tschebyschef-1}{\textbf{1}a}, p. 210; \Go{\Here-b-Tschebyschef-1}{\textbf{1}b}, p. 204; \Go{\Here-b-Tschebyschef-2}{\textbf{2}a}, p. 142; \Go{\Here-b-Tschebyschef-2}{\textbf{2}b}, p. 342; \Go{\Here-b-Tschebyschef-2}{\textbf{2}c}, p. 30; \Go{\Here-b-Tschebyschef-8}{\textbf{8}}, p. 216).

\QHead{\Pg{888}\AtKey{\Here-q-44}}{\Go{\Here-s-44}{§~44.}}

This is only an immediate consequence of \Go{\Here-s-43}{§~43}.

\QHead{\AtKey{\Here-q-45}}{\Go{\Here-s-45}{§~45.}}

The theorem
\[\zeta(1 + ti) \neq 0\]
was discovered independently by Mr. Hadamard (\Go{\Here-b-Hadamard-4}{\textbf{4}}, pp. 200--202) and Mr. de la Vallée Poussin (\Go{\Here-b-DelaValleePoussin-2}{\textbf{2}}, pp. 224--242). The arrangement of the proof given here follows Mr. Mertens (\Go{\Here-b-Mertens-9}{\textbf{9}}).

\QHead{\AtKey{\Here-q-46}}{\Go{\Here-s-46}{§~46.}}

That
\[\zeta(1 + ti) = O(\log t)\]
was discovered by Mr. Mellin (\Go{\Here-b-Mellin-2}{\textbf{2}}, p. 49); this is the core of the first theorem in this section. The proof of this theorem in the form given here, and of the other two theorems, which are mine, together with their consequences, comes from my papers \Go{\Here-b-Landau-10}{\textbf{10}}, pp. 649--654; \Go{\Here-b-Landau-36}{\textbf{36}}, pp. 750--751.

\QHead{\AtKey{\Here-q-47}}{\Go{\Here-s-47}{§~47.}}

Landau \Go{\Here-b-Landau-10}{\textbf{10}}, pp. 654--655; \Go{\Here-b-Landau-36}{\textbf{36}}, p. 752. That
\[\frac{1}{\zeta(1 + ti)} = O(\log^c t),\]
where $c$ is an absolute constant, is one of my most important lemmas.

\QHead{\AtKey{\Here-q-48}}{\Go{\Here-s-48}{§~48.}}

Landau \Go{\Here-b-Landau-10}{\textbf{10}}, pp. 654--656.

\QHead{\AtKey{\Here-q-49}}{\Go{\Here-s-49}{§~49.}}

A special integral that has long been known.

\QHead{\AtKey{\Here-q-50}}{\Go{\Here-s-50}{§~50.}}

Hadamard \Go{\Here-b-Hadamard-4}{\textbf{4}}, p. 213; Landau \Go{\Here-b-Landau-10}{\textbf{10}}, pp. 657--659.

\QHead{\AtKey{\Here-q-51}}{\Go{\Here-s-51}{§~51.}}

Landau \Go{\Here-b-Landau-10}{\textbf{10}}, pp. 659--661.

\QHead{\Pg{889}\AtKey{\Here-q-52}}{\Go{\Here-s-52}{§~52.}}

Mr. Hadamard (\Go{\Here-b-Hadamard-4}{\textbf{4}}, pp. 217--218) was the first to pass from
\[\sum\limits_{n=1}^{x} \Lambda(n) \log \frac{x}{n} \sim x\]
to
\[\sum\limits_{n=1}^{x} \Lambda(n) \sim x.\]

\QHead{\AtKey{\Here-q-53}\AtKey{\Here-q-54}}{\Go{\Here-s-53}{§§~53--54.}}

The results first proved by Mr. de la Vallée Poussin (\Go{\Here-b-DelaValleePoussin-9}{\textbf{9}}),
\[\begin{aligned} \psi(x) &= x + O\left(x e^{-\sqrt[\gamma]{\log x}}\right), \\ \vartheta(x) &= x + O\left(x e^{-\sqrt[\gamma]{\log x}}\right), \\ \pi(x) &= \operatorname{Li}(x) + O\left(x e^{-\sqrt[\gamma]{\log x}}\right),\end{aligned}\]
I first proved by this route in 1903: \Go{\Here-b-Landau-10}{\textbf{10}}, pp. 662--663; \Go{\Here-b-Landau-13}{\textbf{13}}, pp. 529--532.

\QHead{\AtKey{\Here-q-55}}{\Go{\Here-s-55}{§~55.}}

The formula for $\sum\limits_{p \leq x} \frac{\log p}{p}$ was first proved by Mr. de la Vallée Poussin (\Go{\Here-b-DelaValleePoussin-9}{\textbf{9}}, p. 57). Natural as it is to treat $\sum\limits_{p \leq x} F(p)$ as in the text, at the time such sums were usually treated, needlessly, by using the theory of the zeta function again, rather than by stepping from one result to the next by partial summation.

\QHead{\AtKey{\Here-q-56}}{\Go{\Here-s-56}{§~56.}}

Landau \Go{\Here-b-Landau-3}{\textbf{3}}.

\QHead{\AtKey{\Here-q-57}}{\Go{\Here-s-57}{§~57.}}

Cipolla \Go{\Here-b-Cipolla-1}{\textbf{1}}, where the further chain of theorems indicated in the text is worked out.

\QHead{\AtKey{\Here-q-58}}{\Go{\Here-s-58}{§~58.}}

Landau \Go{\Here-b-Landau-8}{\textbf{8}}. It was Lionnet (\Go{\Here-b-Lionnet-1}{\textbf{1}}) who posed the question.

\QHead{\Pg{890}\AtKey{\Here-q-59}}{\Go{\Here-s-59}{§~59.}}

Landau \Go{\Here-b-Landau-11}{\textbf{11}}.

\QHead{\AtKey{\Here-q-60}}{\Go{\Here-s-60}{§~60.}}

Wigert \Go{\Here-b-Wigert-2}{\textbf{2}}.

\QHead{\AtKey{\Here-q-61}}{\Go{\Here-s-61}{§~61.}}

Landau \Go{\Here-b-Landau-12}{\textbf{12}}.

\QHead{\AtKey{\Here-q-62}}{\Go{\Here-s-62}{§~62.}}

Mr. Shatunovsky (\Go{\Here-b-Schatunowsky-2}{\textbf{2}}) was the first to prove the theorem about the number 30 using Chebyshev's prime number theory; I (\Go{\Here-b-Landau-5}{\textbf{5}}) was the first to prove it without that theory, and the proof by the method of the text is due to Mr. Bonse (\Go{\Here-b-Bonse-1}{\textbf{1}}). The more general theorem was first deduced from Chebyshev's prime number theory by Mr. Maillet (\Go{\Here-b-Maillet-1}{\textbf{1}}), and first proved without it by Mr. Remak (\Go{\Here-b-Remak-1}{\textbf{1}}). In the text I prove it by the quite natural extension of Bonse's method, which Bonse himself already gives for $r = 2$ and $r = 3$. In fact, in the whole problem, for fixed $r$ we have
\[\begin{aligned} p_1 \cdots p_\nu &= e^{\nu \log \nu + o(\nu \log \nu)}, \\ p_{\nu+1}^{r+1} &= e^{(r+1) \log \nu + o(\log \nu)},\end{aligned}\]
so that from a certain point on the first expression is of much higher order, and it is no wonder that this can be established in several elementary ways.

\QHead{\AtKey{\Here-q-63}}{\Go{\Here-s-63}{§~63.}}

First theorem: Piltz \Go{\Here-b-Piltz-1}{\textbf{1}}, pp. 9--11. Second, third, and fourth theorems: Mertens \Go{\Here-b-Mertens-3}{\textbf{3}}. Of course, since
\[\zeta(1 + ti) \neq 0\]
was not yet known at the time, Mr. Mertens formulated the third and fourth theorems so as to speak only of those $t$ for which this inequality holds; he pointed out in particular that he had thus proved the convergence of
\[\sum\limits_{p} \frac{1}{p^{1+ti}}\]
for infinitely many $t$ (more precisely: for all real $t$ with the possible exception of a set with no finite accumulation point).

\QHead{\Pg{891}\AtKey{\Here-q-64}}{\Go{\Here-s-64}{§~64.}}

Landau \Go{\Here-b-Landau-36}{\textbf{36}}, pp. 753--758. The proof of the prime number theorem given in the text, with the estimate in its sharper form, does not yet appear there.

\QHead{\AtKey{\Here-q-65}}{\Go{\Here-s-65}{§~65.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, pp. 185--191; \Go{\Here-b-Landau-40}{\textbf{40}}, pp. 1102--1107. After I had reduced the arithmetical problem in the papers just cited to that of investigating $U$ and proved $5,224 < U \leq 6$ as in the text, my friend I. Schur examined the upper estimate for the constant $U$ more closely and established by means of a few examples, for instance the one mentioned in the text, that
\[U < 6.\]
The best of his examples is
\[\begin{aligned}{}& 56 + 40\sqrt{2} + (93 + 64\sqrt{2}) \cos \varphi + (50 + 32\sqrt{2}) \cos 2\varphi \\ & \qquad + (14 + 8\sqrt{2}) \cos 3\varphi + 2 \cos 6\varphi + \cos 7\varphi \\ & = 2(1 + \cos \varphi)(1 + 2 \cos \varphi)^2 (1 + \sqrt{2} \cos \varphi)^2 (-1 + 2\sqrt{2} + (-1 - \sqrt{2} + 2 \cos \varphi)^2),\end{aligned}\]
where
\[\begin{aligned} \frac{a_0 + a_1 + a_2 + a_3 + a_4 + a_5 + a_6 + a_7}{a_1 - a_0} & = \frac{216 + 144\sqrt{2}}{37 + 24\sqrt{2}} \\ & = 5,915 \cdots,\end{aligned}\]
which shows that
\[U < 5,916.\]

Quite recently Mr. O. Toeplitz took up the problem of improving the lower estimate for $U$, with success, and found the following:

The lower bound $5,224$ given in \Go{\Here-s-65}{§~65} for the expression $\frac{a_0 + a_1 + \cdots + a_n}{a_1 - a_0}$, that is, for $U$, and at the same time the lower bound $5$ found there for $\frac{a_0 + a_1 + a_2 + a_3}{a_1 - a_0}$ can be replaced by $5,49$ as follows.

A device used on p. 252 rests on the fact that, given any particular function
\[G(\varphi) = e_0 + e_1 \cos \varphi + \cdots + e_n \cos n\varphi\]
with real coefficients that is always $\geq 0$, the coefficients of every $g(\varphi)$ in the sense of \Go{\Here-s-65}{§~65} satisfy the inequality
\[2e_0 a_0 + e_1 a_1 + \cdots + e_n a_n \geq 0;\]
\Pg{892}in fact,
\[2e_0 a_0 + e_1 a_1 + \cdots + e_n a_n = \frac{1}{\pi} \int\limits_{-\pi}^{\pi} G(\varphi) g(\varphi) \, d\varphi.\]

Let $\varkappa$ and $\lambda$ be two positive constants, to be chosen later. If we set
\[\begin{aligned} G(\varphi) & = (1 - \cos \varphi)(-1 + \varkappa - 2 \cos \varphi)^2 \\ & = 1 + \varkappa^2 + (-2\varkappa - \varkappa^2) \cos \varphi + 2\varkappa \cos 2\varphi - \cos 3\varphi,\end{aligned}\]
we get
\[2(1 + \varkappa^2)a_0 - (2\varkappa + \varkappa^2)a_1 + 2\varkappa a_2 - a_3 \geq 0,\]
and so a fortiori
\[\begin{gathered} 2(1 + \varkappa^2)a_0 - (2\varkappa + \varkappa^2)a_1 + 2\varkappa a_2 \geq 0, \\ a_2 \geq -\frac{1 + \varkappa^2}{\varkappa} a_0 + \frac{2 + \varkappa}{2} a_1.\end{gathered}\]

If we set
\[\begin{aligned} G(\varphi) & = 2(1 - \cos \varphi)(1 + \cos \varphi)(\lambda - 2 \cos \varphi)^2 \\ & = 1 + \lambda^2 - 2\lambda \cos \varphi - \lambda^2 \cos 2\varphi + 2\lambda \cos 3\varphi - \cos 4\varphi,\end{aligned}\]
we get
\[2(1 + \lambda^2)a_0 - 2\lambda a_1 - \lambda^2 a_2 + 2\lambda a_3 - a_4 \geq 0,\]
and so a fortiori
\[\begin{gathered} 2(1 + \lambda^2)a_0 - 2\lambda a_1 - \lambda^2 a_2 + 2\lambda a_3 \geq 0, \\ a_3 \geq -\frac{1 + \lambda^2}{\lambda} a_0 + a_1 + \frac{\lambda}{2} a_2.\end{gathered}\]

Hence
\[a_0 + a_1 + a_2 + a_3 \geq -\frac{1 - \lambda + \lambda^2}{\lambda} a_0 + 2a_1 + \frac{2 + \lambda}{2} a_2,\]
so, using the inequality found above for $a_2$,
\[a_0 + a_1 + a_2 + a_3 \geq -\left(\frac{1 - \lambda + \lambda^2}{\lambda} + \frac{2 + \lambda}{2} \frac{1 + \varkappa^2}{\varkappa}\right) a_0 + \left(2 + \frac{2 + \lambda}{2} \frac{2 + \varkappa}{2}\right) a_1.\]

Now take
\[\varkappa = 2,27\]
and
\[\lambda = 1,27.\]
Then
\[\begin{aligned} \frac{1 - \lambda + \lambda^2}{\lambda} + \frac{2 + \lambda}{2} \frac{1 + \varkappa^2}{\varkappa} & = 5,48 \cdots \\ & < 5,49\end{aligned}\]
\Pg{893}and
\[\begin{aligned} 2 + \frac{2 + \lambda}{2} \frac{2 + \varkappa}{2} & = 5,49 \cdots \\ & > 5,49;\end{aligned}\]
so we get
\[\begin{aligned} a_0 + a_1 + a_2 + a_3 & > -5,49 a_0 + 5,49 a_1, \\ \frac{a_0 + a_1 + a_2 + a_3}{a_1 - a_0} & > 5,49.\end{aligned}\]
Consequently, if $n \geq 3$,
\[\frac{a_0 + a_1 + \cdots + a_n}{a_1 - a_0} > 5,49;\]
for $n = 2$ we had even established in \Go{\Here-s-65}{§~65} that
\[\frac{a_0 + a_1 + \cdots + a_n}{a_1 - a_0} \geq 7.\]
Thus in every case
\[\frac{a_0 + a_1 + \cdots + a_n}{a_1 - a_0} > 5,49;\]
hence
\[U \geq 5,49\]
and, of course, since $5,49$ could have been replaced by a slightly larger number,
\[U > 5,49.\]

\QHead{\AtKey{\Here-q-66}}{\Go{\Here-s-66}{§~66.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, pp. 218--232; \Go{\Here-b-Landau-36}{\textbf{36}}, pp. 758--764.

\QHead{\AtKey{\Here-q-67}}{\Go{\Here-s-67}{§~67.}}

Carried out along the lines of Mr. de la Vallée Poussin (\Go{\Here-b-DelaValleePoussin-1}{\textbf{1}}, pp. 6--8), who for his purpose needed to take only the first step. The fact itself that
\[\zeta(s) - \frac{1}{s - 1}\]
is an entire function was already proved by Riemann (\Go{\Here-b-Riemann-1}{\textbf{1}}; \Go{\Here-b-Riemann-2}{\textbf{2}}).

\QHead{\AtKey{\Here-q-68}}{\Go{\Here-s-68}{§~68.}}

Jensen \Go{\Here-b-Jensen-2}{\textbf{2}}. The values of $\zeta(-q)$ for $q = 0, 1, 2, \cdots$ were already known from Riemann (\Go{\Here-b-Riemann-1}{\textbf{1}}; \Go{\Here-b-Riemann-2}{\textbf{2}}).

\QHead{\Pg{894}\AtKey{\Here-q-69}}{\Go{\Here-s-69}{§~69.}}

This proof of the auxiliary formula from the theory of theta functions is due to Mr. G. Landsberg: \emph{Zur Theorie der Gaussschen Summen und der linearen Transformation der Thetafunctionen}, Journal für die reine und angewandte Mathematik, vol. 111 (pp. 234--253), pp. 235--238; 1893.

\QHead{\AtKey{\Here-q-70}\AtKey{\Here-q-71}}{\Go{\Here-s-70}{§§~70--71.}}

Riemann \Go{\Here-b-Riemann-1}{\textbf{1}}; \Go{\Here-b-Riemann-2}{\textbf{2}}. This is the second of the proofs Riemann gives there. I do not give the first, so as not to put the reader to unnecessary trouble over contour integrals as analytic functions of a parameter. I point out expressly that my shorthand $\xi(s)$ does not have the same meaning as it does in Riemann. Riemann's $\xi(s)$ is the $\Xi(s) = \xi(\frac{1}{2} + si)$ of \Go{\Here-s-71}{§~71}.

\QHead{\AtKey{\Here-q-72}}{\Go{\Here-s-72}{§~72.}}

Proof of the possibility of continuation: Hermite \Go{\Here-b-Hermite-1}{\textbf{1}}. Proof of the functional equation: Lerch \Go{\Here-b-Lerch-3}{\textbf{3}}, pp. 5--9. Incidentally, formula \FR{72-1}{(1)} was also the starting point for Riemann's first proof.

\QHead{\AtKey{\Here-q-73}}{\Go{\Here-s-73}{§~73.}}

The first theorem is due to Mr. C. Carathéodory; I published it following a letter from him: \Go{\Here-b-Landau-34}{\textbf{34}}, pp. 191--193. The second theorem was first proved (using a less sharp estimate in place of the first theorem) by Mr. Hadamard: \Go{\Here-b-Hadamard-1}{\textbf{1}}, pp. 186--187.

\QHead{\AtKey{\Here-q-74}}{\Go{\Here-s-74}{§~74.}}

These theorems are due to Mr. Hadamard (\Go{\Here-b-Hadamard-1}{\textbf{1}}); the proofs given here use a variety of simplifications by other authors and are carried out in keeping with the present state of the theory of functions.

\QHead{\AtKey{\Here-q-75}}{\Go{\Here-s-75}{§~75.}}

The result was first reached by Mr. Hadamard (\Go{\Here-b-Hadamard-1}{\textbf{1}}, pp. 210--215), using another of his function-theoretic theorems.

\QHead{\Pg{895}\AtKey{\Here-q-76}}{\Go{\Here-s-76}{§~76.}}

This is the immediate interpretation of Hadamard's result from \Go{\Here-s-75}{§~75}.

\QHead{\AtKey{\Here-q-77}}{\Go{\Here-s-77}{§~77.}}

These are quite special cases of estimates that Stieltjes developed in his paper: \emph{Sur le développement de} $\log \Gamma(a)$, Journal de Mathématiques pures et appliquées, Ser. 4, vol. 5, pp. 425--444; 1889.

\QHead{\AtKey{\Here-q-78}}{\Go{\Here-s-78}{§~78.}}

De la Vallée Poussin \Go{\Here-b-DelaValleePoussin-9}{\textbf{9}}, pp. 7--29.

\QHead{\AtKey{\Here-q-79}}{\Go{\Here-s-79}{§~79.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, pp. 245--250.

\QHead{\AtKey{\Here-q-80}}{\Go{\Here-s-80}{§~80.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, pp. 213--214 and pp. 240--241.

\QHead{\AtKey{\Here-q-81}}{\Go{\Here-s-81}{§~81.}}

Landau \Go{\Here-b-Landau-42}{\textbf{42}}, pp. 48--53.

\QHead{\AtKey{\Here-q-82}\AtKey{\Here-q-83}\AtKey{\Here-q-84}\AtKey{\Here-q-85}\AtKey{\Here-q-86}\AtKey{\Here-q-87}\AtKey{\Here-q-88}}{\Go{\Here-s-82}{§§~82--88.}}

The final results of these investigations, that is, the exact formulas for $F(x, r)$ and $f(x, r)$, were first proved by Mr. von Mangoldt (\Go{\Here-b-VonMangoldt-2}{\textbf{2}}). The much shorter proofs given here are mine (\Go{\Here-b-Landau-35}{\textbf{35}} and \Go{\Here-b-Landau-41}{\textbf{41}}). Incidentally, for variety I treat the present case of primes in general in this book by the method used in \Go{\Here-b-Landau-41}{\textbf{41}} for primes in an arithmetic progression (a simplification of von Mangoldt's line of proof), and conversely, later (in \Go{\Here-s-133}{§§~133}--\Go{\Here-s-138}{138}), I treat the case of primes in an arithmetic progression along the lines of the proof given in \Go{\Here-b-Landau-35}{\textbf{35}} and \Go{\Here-b-Landau-41}{\textbf{41}} for the case of primes in general (carrying Riemann's approach through successfully).

\QHead{\AtKey{\Here-q-89}}{\Go{\Here-s-89}{§~89.}}

The proof of uniform convergence in the interval free of primes is new.

\QHead{\Pg{896}\AtKey{\Here-q-90}}{\Go{\Here-s-90}{§~90.}}

Cf. the remarks on \Go{\Here-s-77}{§~77}.

\QHead{\AtKey{\Here-q-91}}{\Go{\Here-s-91}{§~91.}}

This conjecture of Riemann's was first proved by Mr. von Mangoldt (\Go{\Here-b-VonMangoldt-7}{\textbf{7}}), and then by me along the simpler lines given here (\Go{\Here-b-Landau-44}{\textbf{44}}, pp. 425--431).

\QHead{\AtKey{\Here-q-92}}{\Go{\Here-s-92}{§~92.}}

Landau \Go{\Here-b-Landau-44}{\textbf{44}}, pp. 431--435. The algebraic lemma used here was first proved by Chebyshev; cf. p. 225 or p. 302 of his paper: \emph{Sur les questions de minima qui se rattachent à la représentation approximative des fonctions.} a) Mémoires de l'Académie Impériale des Sciences de St.-Pétersbourg\Sic{53}, Sciences mathématiques et physiques, Ser. 6, vol. 7, pp. 199--291; 1859. b) Œuvres, vol. 1, pp. 271--378; 1899. The proof given here was found by Mr. Markov and published on pp. 76--77 of Mr. D. Selivanov's \emph{Lehrbuch der Differenzenrechnung} (Leipzig (Teubner); 1904).

\QHead{\AtKey{\Here-q-93}}{\Go{\Here-s-93}{§~93.}}

Landau \Go{\Here-b-Landau-42}{\textbf{42}}, pp. 53--58.

\QHead{\AtKey{\Here-q-94}}{\Go{\Here-s-94}{§~94.}}

For $\eta = \frac{1}{2}$ the fact was first proved by Mr. von Koch (\Go{\Here-b-VonKoch-6}{\textbf{6}}). The proof in the text is new.

\QHead{\AtKey{\Here-q-95}\AtKey{\Here-q-96}\AtKey{\Here-q-97}\AtKey{\Here-q-98}\AtKey{\Here-q-99}\AtKey{\Here-q-100}\AtKey{\Here-q-101}}{\Go{\Here-s-95}{§§~95--101.}}

This is Dirichlet's classical theory of characters; cf., for example, Dirichlet \Go{\Here-b-Dirichlet-17}{\textbf{17}d}, pp. 331--347.

\QHead{\AtKey{\Here-q-102}\AtKey{\Here-q-103}\AtKey{\Here-q-104}\AtKey{\Here-q-105}}{\Go{\Here-s-102}{§§~102--105.}}

This part of the proof of the theorem on arithmetic progressions does not differ substantially from Dirichlet's approach (\Go{\Here-b-Dirichlet-2}{\textbf{2}a}, pp. 64--70; \Go{\Here-b-Dirichlet-2}{\textbf{2}b}, pp. 336--341; \Go{\Here-b-Dirichlet-4}{\textbf{4}}, pp. 414--421). For the beginner it is probably more convenient to work with $\frac{L'_{\varkappa}(s)}{L_{\varkappa}(s)}$ than with $\log L_{\varkappa}(s)$.

\QHead{\Pg{897}\AtKey{\Here-q-106}}{\Go{\Here-s-106}{§~106.}}

Here I depart substantially from Dirichlet: in the first arrangement of the proof I follow my paper \Go{\Here-b-Landau-23}{\textbf{23}}, pp. 315--319; in the second, Mertens's paper \Go{\Here-b-Mertens-6}{\textbf{6}}, pp. 181--184, and my paper \Go{\Here-b-Landau-34}{\textbf{34}}, pp. 300--302.

\QHead{\AtKey{\Here-q-107}}{\Go{\Here-s-107}{§~107.}}

Dirichlet \Go{\Here-b-Dirichlet-2}{\textbf{2}a}, pp. 66--67; \Go{\Here-b-Dirichlet-2}{\textbf{2}b}, pp. 338--339; \Go{\Here-b-Dirichlet-4}{\textbf{4}}, p. 417.

\QHead{\AtKey{\Here-q-108}}{\Go{\Here-s-108}{§~108.}}

For $l = 1$ this arrangement of the proof is due to Mr. Wendt (\Go{\Here-b-Wendt-1}{\textbf{1}}), and for $l = k - 1$ to Mr. Bauer (\Go{\Here-b-Bauer-4}{\textbf{4}}; \Go{\Here-b-Bauer-5}{\textbf{5}}). Many had already known earlier that the case $l = 1$ can be handled by elementary means; cf. Serret (\Go{\Here-b-Serret-1}{\textbf{1}}, pp. 188--189; a non-trivial step is left to the reader here), Genocchi (\Go{\Here-b-Genocchi-2}{\textbf{2}}, p. 263; \Go{\Here-b-Genocchi-3}{\textbf{3}}, pp. 925--926; \Go{\Here-b-Genocchi-4}{\textbf{4}}, p. 413), Lefébure (\Go{\Here-b-Lefebure-1}{\textbf{1}}, p. 294; \Go{\Here-b-Lefebure-3}{\textbf{3}}, p. 122), Bang (\Go{\Here-b-Bang-1}{\textbf{1}}, p. 133), and Zsigmondy (\Go{\Here-b-Zsigmondy-1}{\textbf{1}}, p. 283). Incidentally, from the standpoint of the cyclotomic field of the $k$th roots of unity, it is quite evident that $l = 1$ can be handled by elementary means. For $l = k - 1$ too, Genocchi (\Go{\Here-b-Genocchi-2}{\textbf{2}}, pp. 264--267; \Go{\Here-b-Genocchi-3}{\textbf{3}}, p. 926; \Go{\Here-b-Genocchi-4}{\textbf{4}}, p. 413) had already given an elementary proof.

\QHead{\AtKey{\Here-q-109}\AtKey{\Here-q-110}}{\Go{\Here-s-109}{§§~109--110.}}

Mertens \Go{\Here-b-Mertens-2}{\textbf{2}}, pp. 58--62.

\QHead{\AtKey{\Here-q-111}\AtKey{\Here-q-112}}{\Go{\Here-s-111}{§§~111--112.}}

These are immediate consequences of the general theorems on real Dirichlet series as applied to Dirichlet's identity. They mark, roughly, the furthest limits that could have been reached by Dirichlet's means.

\QHead{\AtKey{\Here-q-113}}{\Go{\Here-s-113}{§~113.}}

de Polignac \Go{\Here-b-DePolignac-11}{\textbf{11}} (where the bounds found are less sharp, but $\liminf > 0$ is proved for the first time); Mr. Stanevich (\Go{\Here-b-Stanewitsch-3}{\textbf{3}}) rediscovered de Polignac's method and presented it with the result given here, $\frac{19}{50}a$. For arbitrary $k$, the first proof that $\liminf > 0$ came only in more recent times, and then implicitly, with the proof that $\lim = \frac{1}{h}$.

\QHead{\Pg{898}\AtKey{\Here-q-114}}{\Go{\Here-s-114}{§~114.}}

Mr. Hadamard (\Go{\Here-b-Hadamard-4}{\textbf{4}}) and Mr. de la Vallée Poussin (\Go{\Here-b-DelaValleePoussin-1}{\textbf{1}}; \Go{\Here-b-DelaValleePoussin-2}{\textbf{2}}) were the first to use the $L_{\varkappa}(s)$ as analytic functions of $s$ in the theory of arithmetic progressions.

\QHead{\AtKey{\Here-q-115}}{\Go{\Here-s-115}{§~115.}}

The theorem was first proved by Mr. Hadamard (\Go{\Here-b-Hadamard-4}{\textbf{4}}, p. 209) and Mr. de la Vallée Poussin (\Go{\Here-b-DelaValleePoussin-2}{\textbf{2}}, pp. 351--353); I found the simpler proof in the text only recently: \Go{\Here-b-Landau-40}{\textbf{40}}, pp. 1096--1098.

\QHead{\AtKey{\Here-q-116}}{\Go{\Here-s-116}{§~116.}}

Landau \Go{\Here-b-Landau-13}{\textbf{13}}, pp. 512--517.

\QHead{\AtKey{\Here-q-117}\AtKey{\Here-q-118}\AtKey{\Here-q-119}}{\Go{\Here-s-117}{§§~117--119.}}

Landau \Go{\Here-b-Landau-40}{\textbf{40}}, pp. 1098--1101.

\QHead{\AtKey{\Here-q-120}}{\Go{\Here-s-120}{§~120.}}

Landau \Go{\Here-b-Landau-13}{\textbf{13}}, p. 532.

\QHead{\AtKey{\Here-q-121}}{\Go{\Here-s-121}{§~121.}}

Landau \Go{\Here-b-Landau-13}{\textbf{13}}, pp. 533--535.

\QHead{\AtKey{\Here-q-122}\AtKey{\Here-q-123}}{\Go{\Here-s-122}{§§~122--123.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, pp. 297--299.

\QHead{\AtKey{\Here-q-124}}{\Go{\Here-s-124}{§~124.}}

Just as for $\zeta(s)$ in \Go{\Here-s-67}{§~67}, following Mr. de la Vallée Poussin. That $\mathfrak{z}(s) - \frac{1}{s - 1}$ is an entire function was already known to Mr. Kinkelin (\Go{\Here-b-Kinkelin-1}{\textbf{1}}).

\QHead{\AtKey{\Here-q-125}}{\Go{\Here-s-125}{§~125.}}

Lipschitz \Go{\Here-b-Lipschitz-7}{\textbf{7}}, pp. 142--144.

\QHead{\AtKey{\Here-q-126}}{\Go{\Here-s-126}{§~126.}}

For the most important case, $k = p^{\lambda}$, the theorem was proved by Mr. Kinkelin (\Go{\Here-b-Kinkelin-1}{\textbf{1}}, p. 29) and stated without proof by Lipschitz (\Go{\Here-b-Lipschitz-7}{\textbf{7}}, p. 143). It was proved in general by Mr. de la Vallée Poussin (\Go{\Here-b-DelaValleePoussin-2}{\textbf{2}}, pp. 320--321, 323--325, 327--328, \Pg{899}330--332). The proof given here is due to my friend I. Schur and was first published on pp. 430--431 of my paper \Go{\Here-b-Landau-41}{\textbf{41}}.

\QHead{\AtKey{\Here-q-127}\AtKey{\Here-q-128}\AtKey{\Here-q-129}\AtKey{\Here-q-130}}{\Go{\Here-s-127}{§§~127--130.}}

De la Vallée Poussin \Go{\Here-b-DelaValleePoussin-2}{\textbf{2}}, pp. 281--342. The functional equation between $L(s, \chi)$ and $L(1 - s, \bar{\chi})$ was discovered by Mr. Kinkelin (\Go{\Here-b-Kinkelin-1}{\textbf{1}}, pp. 19--32); incidentally, he treats only the cases $k = p^{\lambda}$ and $k = p_1 p_2 \cdots p_{\nu}$ in detail. Lipschitz (\Go{\Here-b-Lipschitz-7}{\textbf{7}}) rediscovered Kinkelin's results and formulated them for arbitrary $k$. The theorems of \Go{\Here-s-129}{§~129} are due to Mr. Hadamard (\Go{\Here-b-Hadamard-1}{\textbf{1}}); on these, cf. the remarks on \Go{\Here-s-74}{§~74}. For the purpose at hand Mr. de la Vallée Poussin uses other theorems of Hadamard's, which makes things a little more involved. Apart from that I follow Mr. de la Vallée Poussin's elegant treatment as closely as possible.

\QHead{\AtKey{\Here-q-131}\AtKey{\Here-q-132}}{\Go{\Here-s-131}{§§~131--132.}}

These relations are proved here for the first time with $a$ and $\alpha$ absolutely constant, that is, \emph{independent} \emph{of} $k$. In one passage of my paper \Go{\Here-b-Landau-44}{\textbf{44}} (pp. 440--444), following Mr. de la Vallée Poussin's model for the general prime number problem, I had proved only that $a$ can be chosen to be constant \emph{for fixed} $k$, and then shown from this by my usual complex integration that \emph{for fixed} $k$ the number $\alpha$ can be chosen to be constant. This result about $\alpha$ would also follow from the one about $a$ by Mr. de la Vallée Poussin's more complicated method. Incidentally, he never worked out that result about $a$ either. But I learn from a letter from Mr. de la Vallée Poussin that he meant exactly the formula
\[\Pi(x) = \frac{1}{h} \operatorname{Li}(x) + O(x e^{-\alpha\sqrt{\log x}}),\]
though with $\alpha$ depending on $k$, in the final paragraph (p. 6) of the introduction to his paper \Go{\Here-b-DelaValleePoussin-9}{\textbf{9}}, a paragraph he never explained in any later publication: “La méthode que nous allons suivre s'étend d'elle-même aux nombres premiers de la progression arithmétique. Nous y reviendrons plus tard.”

\QHead{\AtKey{\Here-q-133}\AtKey{\Here-q-134}\AtKey{\Here-q-135}\AtKey{\Here-q-136}\AtKey{\Here-q-137}\AtKey{\Here-q-138}}{\Go{\Here-s-133}{§§~133--138.}}

Landau \Go{\Here-b-Landau-41}{\textbf{41}}. Cf. the remarks on \Go{\Here-s-82}{§§~82}--\Go{\Here-s-88}{88}.

\QHead{\Pg{900}\AtKey{\Here-q-139}\AtKey{\Here-q-140}}{\Go{\Here-s-139}{§§~139--140.}}

Landau \Go{\Here-b-Landau-44}{\textbf{44}}, pp. 435--440.

\QHead{\AtKey{\Here-q-141}}{\Go{\Here-s-141}{§~141.}}

Classical theorems of elementary number theory; cf. any textbook on the subject.

\QHead{\AtKey{\Here-q-142}}{\Go{\Here-s-142}{§~142.}}

For historical remarks on these questions in elementary number theory see Mr. Bachmann (\Go{\Here-b-Bachmann-2}{\textbf{2}}, pp. 2--3).

\QHead{\AtKey{\Here-q-143}}{\Go{\Here-s-143}{§~143.}}

Cf. the remarks on \Go{\Here-s-141}{§~141}.

\QHead{\AtKey{\Here-q-144}}{\Go{\Here-s-144}{§~144.}}

It is true that Gauss, before Dirichlet, had already proved by elementary methods that numbers $\neq 4^a(8m + 7)$ can be expressed as sums of three squares (for references and details see Mr. Bachmann \Go{\Here-b-Bachmann-2}{\textbf{2}}, pp. 133--146); but the way the theorem on arithmetic progressions is brought in here, which is due to Dirichlet (\Go{\Here-b-Dirichlet-13}{\textbf{13}}; \Go{\Here-b-Dirichlet-16}{\textbf{16}}), gets us to the goal considerably faster. Incidentally, I need that theorem on sums of three squares for Chapter Thirty-Six, so I would have had to develop it anyway for the sake of most readers, even if it had not already been an application of prime number theory in its own right.

\QHead{\AtKey{\Here-q-145}\AtKey{\Here-q-146}}{\Go{\Here-s-145}{§§~145--146.}}

For references on \Example{156}Waring's conjecture, “Every positive integer can be represented as the sum of a fixed number, depending only on $n$, of non-negative $n$th powers,” cf. my paper \Go{\Here-b-Landau-37}{\textbf{37}}, in which I first proved the result of this chapter, and a paper by Mr. Maillet cited there. Since then, by proving Waring's conjecture, Mr. Hilbert has succeeded in reaching a goal that had been pursued for more than a century: \emph{Beweis für die Darstellbarkeit der ganzen Zahlen durch eine feste Anzahl} $n$\textsuperscript{\emph{ter}} \emph{Potenzen (Waringsches Problem)}. a) Nachrichten der Königlichen Gesellschaft der Wissenschaften zu Göttingen, mathematisch-physikalische Klasse, 1909 volume, pp. 17--36. b) Mathematische Annalen, vol. 67, \Pg{901}pp. 281--300; 1909. In the meantime a further paper has appeared by Mr. A. Wieferich (to whom we owe much in the study of Waring's problem): \emph{Zur Darstellung der Zahlen als Summen von 5\textsuperscript{ten} und 7\textsuperscript{ten} Potenzen positiver ganzer Zahlen}, Mathematische Annalen, vol. 67, pp. 61--75; 1909.

\QHead{\AtKey{\Here-q-147}}{\Go{\Here-s-147}{§~147.}}

Markov \Go{\Here-b-Markoff-1}{\textbf{1}} and \Go{\Here-b-Markoff-2}{\textbf{2}}, based on papers left by Chebyshev.

\QHead{\AtKey{\Here-q-148}}{\Go{\Here-s-148}{§~148.}}

Størmer \Go{\Here-b-Stormer-1}{\textbf{1}}.

\QHead{\AtKey{\Here-q-149}}{\Go{\Here-s-149}{§~149.}}

Ivanov \Go{\Here-b-Iwanoff-1}{\textbf{1}}; \Go{\Here-b-Iwanoff-3}{\textbf{3}}, pp. 109--120.

\QHead{\AtKey{\Here-q-150}}{\Go{\Here-s-150}{§~150.}}

All the necessary references are given in this introduction to Book Three.

\QHead{\AtKey{\Here-q-151}}{\Go{\Here-s-151}{§~151.}}

The first theorem is the foundation of Möbius's paper (\Go{\Here-b-Mobius-1}{\textbf{1}}). The second theorem appears with a non-rigorous argument in Meissel (\Go{\Here-b-Meissel-1}{\textbf{1}a}, pp. 3--6; \Go{\Here-b-Meissel-1}{\textbf{1}b}, pp. 301--303); a proof appears in Bugaev (\Go{\Here-b-Bugaieff-2}{\textbf{2}}, p. 179).

\QHead{\AtKey{\Here-q-152}}{\Go{\Here-s-152}{§~152.}}

The first theorem appeared for the first time in 1857, in both the work of Mr. Dedekind (\Go{\Here-b-Dedekind-1}{\textbf{1}}, p. 21) and that of Liouville (\Go{\Here-b-Liouville-1}{\textbf{1}}, p. 111); the asymptotic consequence for $\Phi(x)$ is given by Mr. Mertens (\Go{\Here-b-Mertens-1}{\textbf{1}}, pp. 290--291). The second theorem appears in different notation in Möbius (\Go{\Here-b-Mobius-1}{\textbf{1}a}, p. 107; \Go{\Here-b-Mobius-1}{\textbf{1}b}, pp. 593--594), and the asymptotic consequence for $Q(x)$ in Gegenbauer (\Go{\Here-b-Gegenbauer-6}{\textbf{6}}, p. 47).

\QHead{\AtKey{\Here-q-153}}{\Go{\Here-s-153}{§~153.}}

First theorem: Gram \Go{\Here-b-Gram-1}{\textbf{1}}, pp. 197--198; the rest: Landau \Go{\Here-b-Landau-6}{\textbf{6}}, pp. 573--574.

\QHead{\AtKey{\Here-q-154}}{\Go{\Here-s-154}{§~154.}}

Immediate consequences of theorems mentioned earlier.

\QHead{\AtKey{\Here-q-155}}{\Go{\Here-s-155}{§~155.}}

Landau \Go{\Here-b-Landau-25}{\textbf{25}}, pp. 608--611.

\QHead{\Pg{902}\AtKey{\Here-q-156}}{\Go{\Here-s-156}{§~156.}}

Landau \Go{\Here-b-Landau-1}{\textbf{1}}, pp. 6--15.

\QHead{\AtKey{\Here-q-157}}{\Go{\Here-s-157}{§~157.}}

Landau \Go{\Here-b-Landau-14}{\textbf{14}}, pp. 541--548, with the refinements made possible by \Go{\Here-s-65}{§~65}.

\QHead{\AtKey{\Here-q-158}}{\Go{\Here-s-158}{§~158.}}

Landau \Go{\Here-b-Landau-14}{\textbf{14}}, pp. 549--551, with the refinements.

\QHead{\AtKey{\Here-q-159}}{\Go{\Here-s-159}{§~159.}}

Landau \Go{\Here-b-Landau-25}{\textbf{25}}, pp. 602--605.

\QHead{\AtKey{\Here-q-160}}{\Go{\Here-s-160}{§~160.}}

Landau \Go{\Here-b-Landau-25}{\textbf{25}}, pp. 597--602 (directly, without the general limit theorem); \Go{\Here-b-Landau-39}{\textbf{39}}.

\QHead{\AtKey{\Here-q-161}}{\Go{\Here-s-161}{§~161.}}

Immediate interpretation of the result on $M(x)$.

\QHead{\AtKey{\Here-q-162}}{\Go{\Here-s-162}{§~162.}}

Landau \Go{\Here-b-Landau-25}{\textbf{25}}, pp. 611--613.

\QHead{\AtKey{\Here-q-163}}{\Go{\Here-s-163}{§~163.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, pp. 214--216 and 251.

\QHead{\AtKey{\Here-q-164}}{\Go{\Here-s-164}{§~164.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, pp. 251--252.

\QHead{\AtKey{\Here-q-165}}{\Go{\Here-s-165}{§~165.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, p. 217.

\QHead{\AtKey{\Here-q-166}\AtKey{\Here-q-167}}{\Go{\Here-s-166}{§§~166--167.}}

As already said in \Go{\Here-s-150}{§~150}, every theorem about $\lambda(n)$ counted as proved at the same time as the corresponding theorem about $\mu(n)$, even if the authors did not always need to mention it; after all, the identities that connect them can be read straight off from the corresponding Dirichlet series.

\QHead{\Pg{903}\AtKey{\Here-q-168}}{\Go{\Here-s-168}{§~168.}}

All the necessary references are given in this introduction to Book Four.

\QHead{\AtKey{\Here-q-169}\AtKey{\Here-q-170}\AtKey{\Here-q-171}\AtKey{\Here-q-172}\AtKey{\Here-q-173}\AtKey{\Here-q-174}\AtKey{\Here-q-175}}{\Go{\Here-s-169}{§§~169--175.}}

Landau \Go{\Here-b-Landau-18}{\textbf{18}}; \Go{\Here-b-Landau-19}{\textbf{19}}. In these sections the estimate of the remainder is more precise: the exponent has $\alpha\sqrt{\log x}$ (with an absolute constant $\alpha$) in place of the earlier $\sqrt[\gamma]{\log x}$ (where $\gamma$ depended on $k$).

\QHead{\AtKey{\Here-q-176}}{\Go{\Here-s-176}{§~176.}}

All the necessary references are given in this introduction to Book Five.

\QHead{\AtKey{\Here-q-177}\AtKey{\Here-q-178}\AtKey{\Here-q-179}\AtKey{\Here-q-180}\AtKey{\Here-q-181}\AtKey{\Here-q-182}\AtKey{\Here-q-183}}{\Go{\Here-s-177}{§§~177--183.}}

Landau \Go{\Here-b-Landau-43}{\textbf{43}}. The lemma used to determine the constant in \Go{\Here-s-181}{§~181} is due to Berger (\Go{\Here-b-Berger-4}{\textbf{4}}, pp. 20--21). In treating the particularly simple case $\eta = 2$ directly at the end of \Go{\Here-s-181}{§~181}, I used arguments of Mr. Mertens (\Go{\Here-b-Mertens-1}{\textbf{1}}, pp. 291--294).

\QHead{\AtKey{\Here-q-184}\AtKey{\Here-q-185}\AtKey{\Here-q-186}\AtKey{\Here-q-187}\AtKey{\Here-q-188}\AtKey{\Here-q-189}\AtKey{\Here-q-190}\AtKey{\Here-q-191}}{\Go{\Here-s-184}{§§~184--191.}}

Landau \Go{\Here-b-Landau-33}{\textbf{33}}, pp. 81--107. The theorem of \Go{\Here-s-185}{§~185} is due to Stieltjes (\Go{\Here-b-Stieltjes-3}{\textbf{3}}, p. 214).

\QHead{\AtKey{\Here-q-192}\AtKey{\Here-q-193}\AtKey{\Here-q-194}\AtKey{\Here-q-195}}{\Go{\Here-s-192}{§§~192--195.}}

Landau \Go{\Here-b-Landau-33}{\textbf{33}}, pp. 145--153.

\QHead{\AtKey{\Here-q-196}\AtKey{\Here-q-197}\AtKey{\Here-q-198}\AtKey{\Here-q-199}}{\Go{\Here-s-196}{§§~196--199.}}

Landau \Go{\Here-b-Landau-21}{\textbf{21}}, pp. 536--544.

\QHead{\AtKey{\Here-q-200}}{\Go{\Here-s-200}{§~200.}}

New.

\QHead{\AtKey{\Here-q-201}\AtKey{\Here-q-202}\AtKey{\Here-q-203}\AtKey{\Here-q-204}}{\Go{\Here-s-201}{§§~201--204.}}

Apart from the sharper constant $c$ in my version of the third and fourth theorems --- half as large --- the theorems were first proved by Mr. Schmidt (\Go{\Here-b-Schmidt-1}{\textbf{1}}); the proofs given here, which are considerably simpler, are mine. I give in more detail here what I was able to sketch much more briefly in \Go{\Here-b-Landau-21}{\textbf{21}}, pp. 544--546, for a reader familiar with Schmidt's paper.

\QHead{\AtKey{\Here-q-205}}{\Go{\Here-s-205}{§~205.}}

All the necessary references are given in this introduction to Book Six.

\QHead{\Pg{904}\AtKey{\Here-q-206}}{\Go{\Here-s-206}{§~206.}}

Jensen \Go{\Here-b-Jensen-1}{\textbf{1}}, 70--71.

\QHead{\AtKey{\Here-q-207}}{\Go{\Here-s-207}{§~207.}}

Cahen \Go{\Here-b-Cahen-3}{\textbf{3}}, pp. 89--91. One half of Theorem \Go{\Here-th-2116}{5} had already been proved by Mr. Jensen (\Go{\Here-b-Jensen-3}{\textbf{3}}, p. 835).

\QHead{\AtKey{\Here-q-208}}{\Go{\Here-s-208}{§~208.}}

Cahen \Go{\Here-b-Cahen-3}{\textbf{3}}, pp. 82--84 and 93.

\QHead{\AtKey{\Here-q-209}}{\Go{\Here-s-209}{§~209.}}

Theorem \Go{\Here-th-2138}{10}: Dedekind in Dirichlet \Go{\Here-b-Dirichlet-17}{\textbf{17}a}, pp. 410--414. Theorem \Go{\Here-th-2142}{11}: Cahen \Go{\Here-b-Cahen-3}{\textbf{3}}, pp. 86--87. Theorem \Go{\Here-th-2148}{12}: Perron \Go{\Here-b-Perron-1}{\textbf{1}}, pp. 106--109. Theorem \Go{\Here-th-2156}{13}: Almost trivial.

\QHead{\AtKey{\Here-q-210}}{\Go{\Here-s-210}{§~210.}}

Dirichlet \Go{\Here-b-Dirichlet-17}{\textbf{17}a}, pp. 243--244 and 414.

\QHead{\AtKey{\Here-q-211}}{\Go{\Here-s-211}{§~211.}}

Theorems \Go{\Here-th-2172}{16} and \Go{\Here-th-2177}{17}: Perron \Go{\Here-b-Perron-1}{\textbf{1}}, pp. 106--113. Theorem \Go{\Here-th-2180}{18}: New.

\QHead{\AtKey{\Here-q-212}\AtKey{\Here-q-213}}{\Go{\Here-s-212}{§§~212--213.}}

Landau \Go{\Here-b-Landau-33}{\textbf{33}}, pp. 81--88 and 133--134. The more general theorem on series concerning the sums $S$, proved in place of Theorem \Go{\Here-th-2194}{19}, is due to Stieltjes (\Go{\Here-b-Stieltjes-3}{\textbf{3}}, pp. 210--213).

\QHead{\AtKey{\Here-q-214}\AtKey{\Here-q-215}\AtKey{\Here-q-216}}{\Go{\Here-s-214}{§§~214--216.}}

Special case $\lambda_n = \log n$: Landau \Go{\Here-b-Landau-33}{\textbf{33}}, pp. 111--117; three of these six theorems, 20--25 (namely Theorems \Go{\Here-th-2215}{21}--\Go{\Here-th-2221}{23}), had already been stated for $\lambda_n = \log n$ by Stieltjes (\Go{\Here-b-Stieltjes-2}{\textbf{2}}, p. 369; \Go{\Here-b-Stieltjes-3}{\textbf{3}}, p. 215), without his giving the proof. General case: New.

\QHead{\AtKey{\Here-q-217}}{\Go{\Here-s-217}{§~217.}}

Theorems \Go{\Here-th-2233}{26} and \Go{\Here-th-2236}{27}: Worked out from a letter that Mr. Phragmén wrote to me in August 1907, which supplied what I had asked for in paper \Go{\Here-b-Landau-33}{\textbf{33}}, from p. 133, line 9 from the bottom, to p. 134, line 1 from the top; there, on pp. 132--133, I had proved Theorem \Go{\Here-th-2236}{27} only by the theory of functions and only in the special case $\lambda_n = \log n$. In the meantime Mr. Riesz (\Go{\Here-b-Riesz-2}{\textbf{2}}, p. 20) and Mr. Bohr (\Go{\Here-b-Bohr-2}{\textbf{2}}, p. 255) have independently found and published both theorems. Theorem \Go{\Here-th-2240}{28}: New; in the special case $\lambda_n = \log n$: Landau \Go{\Here-b-Landau-33}{\textbf{33}}, p. 136.

\QHead{\Pg{905}\AtKey{\Here-q-218}}{\Go{\Here-s-218}{§~218.}}

In the paper mentioned in the remarks on \Go{\Here-s-77}{§~77}, Stieltjes proved much more precise estimates for the gamma function.

\QHead{\AtKey{\Here-q-219}}{\Go{\Here-s-219}{§~219.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, pp. 264--265.

\QHead{\AtKey{\Here-q-220}}{\Go{\Here-s-220}{§~220.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, pp. 265--266.

\QHead{\AtKey{\Here-q-221}\AtKey{\Here-q-222}}{\Go{\Here-s-221}{§§~221--222.}}

Hadamard \Go{\Here-b-Hadamard-6}{\textbf{6}}, pp. 60--63.

\QHead{\AtKey{\Here-q-223}\AtKey{\Here-q-224}\AtKey{\Here-q-225}\AtKey{\Here-q-226}}{\Go{\Here-s-223}{§§~223--226.}}

I was the first (\Go{\Here-b-Landau-34}{\textbf{34}}, pp. 269--291) to prove that Hadamard's mean value formula holds beyond the domain of absolute convergence; the theorems given here from Theorem \Go{\Here-th-2307}{35} on, however, are due to Mr. Schnee and extend the region I established. The successive steps can be seen in a typical example: in the case $b_n = O(1)$, Mr. Hadamard proved the formula
\[\lim_{\omega = \infty} \frac{1}{2\omega} \int\limits_{-\omega}^{\omega} \left| \sum\limits_{n=1}^{\infty} \frac{b_n}{n^{\beta + ti}} \right|^2 dt = \sum\limits_{n=1}^{\infty} \frac{|b_n|^2}{n^{2\beta}}\]
for $\beta > 1$, I then proved it for $\beta > \frac{7 - \sqrt{17}}{4}$, and Mr. Schnee has now proved it for $\beta > \frac{1}{2}$, that is, in the largest possible domain in which convergence of the series on the right is assured. I take Mr. Schnee's theorems and methods of proof from the manuscript of his forthcoming paper, which he so kindly made available to me: \emph{Über Mittelwertsformeln in der Theorie der Dirichlet'schen Reihen.} Incidentally, both there and in my work cited above the investigation is carried out only for the special type $\lambda_n = \log n$.

\QHead{\AtKey{\Here-q-227}}{\Go{\Here-s-227}{§~227.}}

Landau \Go{\Here-b-Landau-34}{\textbf{34}}, pp. 294--297.

\QHead{\AtKey{\Here-q-228}}{\Go{\Here-s-228}{§~228.}}

The mean value formulas for $\zeta(s)$ and $\zeta^{(\nu)}(s)$ were first proved by me (\Go{\Here-b-Landau-34}{\textbf{34}}, pp. 292--294) in parts of the region of divergence; \Pg{906}this domain was extended as in the text by Mr. Schnee in his manuscript mentioned in the remarks on \Go{\Here-s-223}{§§~223}--\Go{\Here-s-226}{226}. The estimate of the zeta function used here is due to Mr. Mellin (\Go{\Here-b-Mellin-2}{\textbf{2}}, pp. 47--49).

\QHead{\AtKey{\Here-q-229}\AtKey{\Here-q-230}}{\Go{\Here-s-229}{§§~229--230.}}

Theorems \Go{\Here-th-2404}{43}--\Go{\Here-th-2413}{45} are implicit in Mr. Perron's paper (\Go{\Here-b-Perron-1}{\textbf{1}}, pp. 96--98).

\QHead{\AtKey{\Here-q-231}}{\Go{\Here-s-231}{§~231.}}

In one particular case $(f(s) = \log \zeta(s))$, which, however, is no less general, Riemann (\Go{\Here-b-Riemann-1}{\textbf{1}a}, pp. 675--676; \Go{\Here-b-Riemann-1}{\textbf{1}b}, p. 140; \Go{\Here-b-Riemann-1}{\textbf{1}c}, p. 149; \Go{\Here-b-Riemann-2}{\textbf{2}a}, pp. 12--13; \Go{\Here-b-Riemann-2}{\textbf{2}b}, pp. 170--171) had deduced Theorem \Go{\Here-th-2422}{46} from what is known as Fourier's integral formula
\[\frac{\pi}{2} \lim_{h = +0} (g(x + h) + g(x - h)) = \int\limits_{0}^{\infty} d\mu \int\limits_{-\infty}^{\infty} g(\beta) \cos \mu(\beta - x) d\beta.\]
That was not a proof, for no sufficient conditions for the validity of Fourier's formula had yet been established. Riemann's argument did not become rigorous until 1883, when Mr. C. Jordan (\emph{Cours d'Analyse}, 1st ed., vol. 2, pp. 224--226) set out sufficient conditions that cover Riemann's case. A direct proof of Theorem \Go{\Here-th-2422}{46} was then given by Mr. Phragmén (\Go{\Here-b-Phragmen-2}{\textbf{2}}, pp. 741--744).

\QHead{\AtKey{\Here-q-232}}{\Go{\Here-s-232}{§~232.}}

Hadamard \Go{\Here-b-Hadamard-9}{\textbf{9}}, pp. 328--329.

\QHead{\AtKey{\Here-q-233}}{\Go{\Here-s-233}{§~233.}}

Perron \Go{\Here-b-Perron-1}{\textbf{1}}, 114--125. For my readers, prepared by what precedes, I could greatly shorten Perron's proof of the main result (Theorem \Go{\Here-th-2432}{48}).

\QHead{\AtKey{\Here-q-234}}{\Go{\Here-s-234}{§~234.}}

The first example given to prove the theorem is mine (I communicated it by letter, and it is published in Mr. Perron's paper \Go{\Here-b-Perron-1}{\textbf{1}}, p. 129); the second is due to Mr. Perron (\Go{\Here-b-Perron-1}{\textbf{1}}, pp. 125--129).

\QHead{\AtKey{\Here-q-235}}{\Go{\Here-s-235}{§~235.}}

I was the first to work on the question with success, and a theorem of mine in \Go{\Here-b-Landau-34}{\textbf{34}}, pp. 252--253, was the first to give a partial answer in this direction.

\QHead{\Pg{907}\AtKey{\Here-q-236}}{\Go{\Here-s-236}{§~236.}}

Schnee \Go{\Here-b-Schnee-2}{\textbf{2}}.

\QHead{\AtKey{\Here-q-237}}{\Go{\Here-s-237}{§~237.}}

First lemma: Phragmén and Lindelöf, \emph{Sur une extension d'un principe classique de l'Analyse et sur quelques propriétés des fonctions monogènes dans le voisinage d'un point singulier}, Acta Mathematica, vol. 31 (pp. 381--406), p. 382; 1908. Second lemma: Lindelöf \Go{\Here-b-Lindelof-5}{\textbf{5}}, pp. 346--348.

\QHead{\AtKey{\Here-q-238}}{\Go{\Here-s-238}{§~238.}}

Theorem \Go{\Here-th-2528}{54} in the case $0 < k < 1$: Schnee \Go{\Here-b-Schnee-2}{\textbf{2}}; in the case $k \geq 1$: Landau \Go{\Here-b-Landau-46}{\textbf{46}}, pp. 124--130 and 149--150. Theorem \Go{\Here-th-2540}{55}: Landau \Go{\Here-b-Landau-46}{\textbf{46}}, pp. 130--132 and 150. Theorem \Go{\Here-th-2545}{56}: Oral communication from Mr. Bohr. Theorem \Go{\Here-th-2548}{57}: Immediate consequence of Theorems \Go{\Here-th-2528}{54} and \Go{\Here-th-2540}{55}.

\QHead{\AtKey{\Here-q-239}}{\Go{\Here-s-239}{§~239.}}

New; the more direct argument that I give for a special case after the proof of Theorem \Go{\Here-th-2568}{60} is one I owe to an oral communication from Mr. Bohr.

\QHead{\AtKey{\Here-q-240}}{\Go{\Here-s-240}{§~240.}}

Opening theorem on $\zeta(s)$: Lindelöf \Go{\Here-b-Lindelof-5}{\textbf{5}}, pp. 346--348. The rest: An earlier investigation of mine (\Go{\Here-b-Landau-34}{\textbf{34}}, pp. 262--264), reproduced here using Theorem \Go{\Here-th-2528}{54}, which has since been discovered, and that estimate of Lindelöf's.

\QHead{\AtKey{\Here-q-241}\AtKey{\Here-q-242}}{\Go{\Here-s-241}{§§~241--242.}}

New.

\QHead{\AtKey{\Here-q-243}}{\Go{\Here-s-243}{§~243.}}

Landau \Go{\Here-b-Landau-21}{\textbf{21}}, pp. 536--537.

\QHead{\AtKey{\Here-q-244}}{\Go{\Here-s-244}{§~244.}}

Hadamard \Go{\Here-b-Hadamard-4}{\textbf{4}}, p. 202; the arrangement of the proof given here follows Mr. Mertens (\Go{\Here-b-Mertens-9}{\textbf{9}}).

\setcounter{footnote}{0}\PaperStart{86}{Bibliography}
\PartTitle{\Pg{908}}{Bibliography.}

\AHead{Ajello, C.}

\BEntry{Ajello-1}{1.}{\emph{Sul numero dei numeri primi inferiori ad un dato limite.} Giornale di Matematiche, vol. 34, pp. 14--20; 1896.}

\AHead{Anonymous.}

\BEntry{Anonymous-1}{1.}{\emph{La distribution des nombres premiers.} Revue générale des Sciences pures et appliquées, vol. 19, p. 85; 1908.}

\BEntry{Anonymous-2}{2.}{\emph{La théorie des nombres premiers.} Revue générale des Sciences pures et appliquées, vol. 19, p. 762; 1908.}

\AHead{Ascoli, G.}

\BEntry{Ascoli-1}{1.}{\emph{Sui numeri primi.} Periodico di Matematica per l'insegnamento secondario, ser. 3, vol. 2, pp. 126--128; 1905.}

\AHead{Axer, A.}

\BEntry{Axer-1}{1.}{\emph{Zahlentheoretische Funktionen und deren asymptotische Werte im Gebiete der aus den dritten Einheitswurzeln gebildeten ganzen komplexen Zahlen.} Monatshefte für Mathematik und Physik, vol. 15, pp. 239--291; 1904.}

\AHead{Bachmann, P.}

\BEntry{Bachmann-1}{1.}{\emph{Zahlentheorie. Zweiter Theil. Die analytische Zahlentheorie.} Leipzig (Teubner); 1894.}

\BEntry{Bachmann-2}{2.}{\emph{Zahlentheorie. Vierter Theil. Die Arithmetik der quadratischen Formen. Erste Abtheilung.} Leipzig (Teubner); 1898.}

\BEntry{Bachmann-3}{3.}{Analytische Zahlentheorie. Encyklopädie der mathematischen Wissenschaften mit Einschluss ihrer Anwendungen, vol. 1, pp. 636--674; 1900 to 1904.}

\BEntry{Bachmann-4}{4.}{\emph{Zahlentheorie. Fünfter Teil. Allgemeine Arithmetik der Zahlenkörper.} Leipzig (Teubner); 1905.}

\AHead{Bang, A. S.}

\BEntry{Bang-1}{1.}{Taltheoretiske Undersøgelser. Tidsskrift for Mathematik, ser. 5, vol. 4, pp. 70--80 and 130--137; 1886.}

\BEntry{Bang-2}{2.}{\emph{Om Primtal af bestemte Former.} Nyt Tidsskrift for Mathematik, vol. 2 B, pp. 73--82; 1891.}

\AHead{\Pg{909}Baranowski, A.}

\BEntry{Baranowski-1}{1.}{\emph{Ueber die Formeln zur Berechnung der Anzahl der eine gegebene Grenze nicht übersteigenden Primzahlen.} Anzeiger der Akademie der Wissenschaften in Krakau, year 1894, pp. 280--281.}

\BEntry{Baranowski-2}{2.}{\emph{O wzorach służących do obliczenia liczby liczb pierwszych nie przekraczających danej granicy.} Rozprawy Akademii Umiejętności w Krakowie, wydział matematyczno-przyrodniczy, ser. 2, vol. 8, pp. 192--219; 1895.}

\AHead{Barnes, E. W.}

\BEntry{Barnes-1}{1.}{\emph{The theory of the Gamma function.} The Messenger of Mathematics, ser. 2, vol. 29, pp. 64--128; 1899.}

\BEntry{Barnes-2}{2.}{\emph{The theory of the $G$-function.} The quarterly Journal of pure and applied Mathematics, vol. 31, pp. 264--314; 1900.}

\BEntry{Barnes-3}{3.}{\emph{The Genesis of the Double Gamma Functions.} Proceedings of The London Mathematical Society, ser. 1, vol. 31, pp. 358--381; 1900.}

\BEntry{Barnes-4}{4.}{\emph{The Theory of the Double Gamma Function.} Philosophical Transactions of the Royal Society of London, Series A, vol. 196, pp. 265--387; 1901.}

\BEntry{Barnes-5}{5.}{\emph{A Memoir on Integral Functions.} Philosophical Transactions of the Royal Society of London, Series A, vol. 199, pp. 411--500; 1902.}

\BEntry{Barnes-6}{6.}{\emph{On the Classification of Integral Functions.} Transactions of the Cambridge Philosophical Society, vol. 19, pp. 322--355; 1904.}

\BEntry{Barnes-7}{7.}{\emph{On the Theory of the Multiple Gamma Function.} Transactions of the Cambridge Philosophical Society, vol. 19, pp. 374--425; 1904.}

\AHead{Bartl, E.}

\BEntry{Bartl-1}{1.}{\emph{Zur Theorie der Primzahlen.} Erster Jahres-Bericht des K. K. Real-Obergymnasiums zu Mies, pp. 35--48; 1871.}

\AHead{Baudrimont, A.}

\BEntry{Baudrimont-1}{1.}{\emph{Démonstrations élémentaires relatives à la théorie des nombres premiers.} Mémoires de la Société des Sciences physiques et naturelles de Bordeaux, ser. 1, vol. 3, pp. 419--444; 1864.}

\AHead{Bauer, M.}

\BEntry{Bauer-1}{1.}{\emph{Megjegyzés Dirichlet egyik tételére.} Mathematikai és Physikai Lapok, vol. 4, pp. 331--336; 1895.}

\BEntry{Bauer-2}{2.}{\emph{A számtani haladvány elméletéhez.} Mathematikai és Physikai Lapok, vol. 11, pp. 313--317; 1902.}

\BEntry{Bauer-3}{3.}{\emph{Zur Theorie der arithmetischen Progression.} [Translation of \textbf{2.}] Archiv der Mathematik und Physik, ser. 3, vol. 5, pp. 274--277; 1903.}

\BEntry{Bauer-4}{4.}{\emph{A számtani haladványról.} Mathematikai és Physikai Lapok, vol. 14, pp. 313--315; 1905.}

\BEntry{Bauer-5}{5.}{\emph{Über die arithmetische Reihe.} [Translation of \textbf{4.}] Journal für die reine und angewandte Mathematik, vol. 131, pp. 265--267; 1906.}

\AHead{\Pg{910}Beaupain, J.}

\BEntry{Beaupain-1}{1.}{\emph{Sur une généralisation de la fonction $\zeta(s)$ de Riemann.} Académie Royale de Belgique. Classe des Sciences. Mémoires. Collection in 4\textsuperscript{0}, ser. 2, vol. 1, No. 5, 26 pp.; 1907.}

\AHead{Berger, A.}

\BEntry{Berger-1}{1.}{\emph{Om primtalens förekomst i talserien.} Upsala (Edquist), 29 pp.; 1875.}

\BEntry{Berger-2}{2.}{\emph{Sur quelques applications de la fonction gamma à la théorie des nombres.} Nova Acta Regiae Societatis Scientiarum Upsaliensis, ser. 3, vol. 11, No. 1, 87 pp.; 1883.}

\BEntry{Berger-3}{3.}{\emph{Om rötternas antal till kongruenser af andra graden.} Öfversigt af Kongl. Vetenskaps-Akademiens Förhandlingar, Stockholm, vol. 44, pp. 127--151; 1887--1888.}

\BEntry{Berger-4}{4.}{\emph{Recherches sur les valeurs moyennes dans la théorie des nombres.} Nova Acta Regiae Societatis Scientiarum Upsaliensis, ser. 3, vol. 14, No. 2, 130 pp.; 1891.}

\AHead{Bernstein, F.}

\BEntry{Bernstein-1}{1.}{\emph{Über unverzweigte Abelsche Körper (Klassenkörper) in einem imaginären Grundbereich.} Jahresbericht der Deutschen Mathematiker-Vereinigung, vol. 13, pp. 116--119; 1904.}

\AHead{Berton, V.-I.}

\BEntry{Berton-1}{1.}{\emph{Sur la détermination de limites entre lesquelles se trouve un nombre premier d'une forme donnée. Solution élémentaire dans un cas particulier.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 74, pp. 1390--1393; 1872.}

\AHead{Berwi, N. W.}

\BEntry{Berwi-1}{1.}{\emph{Die Auflösung einiger allgemeinen Fragen der Theorie der zahlentheoretischen Integrale.} Mathematische Sammlung, published by the Mathematical Society in Moscow, vol. 18, pp. 519--585; 1896. [In Russian.]}

\BEntry{Berwi-2}{2.}{\emph{Kurzer Abriss des gegenwärtigen Standes der Theorie der zahlentheoretischen Funktionen.} Mathematische Sammlung, published by the Mathematical Society in Moscow, vol. 19, pp. 182--196; 1896. [In Russian.]}

\BEntry{Berwi-3}{3.}{\emph{Einige zahlentheoretische Anwendungen der Analysis des Unendlichkleinen und analytische Anwendungen der Zahlentheorie. Funktionen mit singulären Linien.} Arbeiten der physikalischen Sektion der Kaiserlichen Gesellschaft der Freunde der Naturkunde, Anthropologie und Ethnographie an der Kaiserlichen Universität zu Moskau, vol. 8, no. 1, pp. 1--28; 1896. [In Russian.]}

\AHead{\Pg{911}Bessel, F. W.}

\BEntry{Bessel-1}{1.}{See under Olbers.}

\BEntry{Bessel-2}{2.}{See under Gauss.}

\AHead{Birkhoff, G. D. and Vandiver, H. S.}

\BEntry{Birkhoff-1}{1.}{\emph{On the Integral Divisors of $a^n-b^n$}. Annals of Mathematics, ser. 2, vol. 5, pp. 173--180; 1903--1904.}

\AHead{Bohr, H.}

\BEntry{Bohr-1}{1.}{\emph{Sur la série de Dirichlet}. Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. 148, pp. 75--80; 1909.}

\BEntry{Bohr-2}{2.}{\emph{Ueber die Summabilität Dirichletscher Reihen}. Nachrichten der Königlichen Gesellschaft der Wissenschaften zu Göttingen, mathematisch-physikalische Klasse, year 1909, pp. 247--262.}

\AHead{Boije af Gennäs, C. O.}

\BEntry{BoijeafGennas-1}{1.}{\emph{Trouver un nombre premier plus grand qu’un nombre premier donné}. Öfversigt af Kongl. Svenska Vetenskaps-Akademiens Förhandlingar, Stockholm, vol. 50, pp. 469--471; 1893--1894.}

\AHead{Bonnet, O.}

\BEntry{Bonnet-1}{1.}{\emph{Note sur la convergence et la divergence des séries}. Journal de Mathématiques pures et appliquées, ser. 1, vol. 8, pp. 73--109; 1843.}

\AHead{Bonse, H.}

\BEntry{Bonse-1}{1.}{\emph{Über eine bekannte Eigenschaft der Zahl 30 und ihre Verallgemeinerung}. Archiv der Mathematik und Physik, ser. 3, vol. 12, pp. 292--295; 1907.}

\AHead{Borel, É.}

\BEntry{Borel-1}{1.}{\emph{Sur les zéros des fonctions entières}. Acta Mathematica, vol. 20, pp. 357--396; 1897.}

\BEntry{Borel-2}{2.}{\emph{Leçons sur les fonctions entières}. Paris (Gauthier-Villars); 1900.}

\AHead{Bourguet, L.}

\BEntry{Bourguet-1}{1.}{\emph{Sur la fonction $\zeta(s)$ de Riemann}. Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. 101, pp. 304--307; 1885.}

\AHead{Braun, J.}

\BEntry{Braun-1}{1.}{\emph{Das Fortschreitungsgesetz der Primzahlen durch eine transcendente Gleichung exakt dargestellt}. Wissenschaftliche Beilage zu dem Jahresbericht des Königlichen Friedrich-Wilhelms-Gymnasiums zu Trier, 90 pp.; 1899.}

\AHead{\Pg{912}Bresslau, H.}

\BEntry{Bresslau-1}{1.}{\emph{Dirichlets Satz von der arithmetischen Reihe für den Körper der dritten Einheitswurzeln}. Inaugural dissertation, 52 pp. Strassburg; 1907.}

\AHead{Brocard, H.}

\BEntry{Brocard-1}{1.}{\emph{Sur la fréquence et la totalité des nombres premiers}. Nouvelle Correspondance mathématique, vol. 5, pp. 1--7, 33--39, 65--71, 113--117, 263--269, 370--373, 437--438 and vol. 6, pp. 255--263, 481--488, 529--542; 1879 and 1880.}

\AHead{Bugaïeff, N. W. {\normalfont[Bugaev]}}

\BEntry{Bugaieff-1}{1.}{\emph{Résolution d’une question numérique}. Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. 74, pp. 449--450; 1872.}

\BEntry{Bugaieff-2}{2.}{\emph{Die Lehre von den zahlentheoretischen Derivierten}. Mathematische Sammlung, published by the Mathematical Society in Moscow, vol. 5, part 1, pp. 1--63 and vol. 6, part 1, pp. 133--180, 199--254, 309--360; 1870 and 1872--1873. [In Russian.]}

\BEntry{Bugaieff-3}{3.}{\emph{Problèmes sur quelques fonctions numériques}. Nouvelles Annales de Mathématiques, ser. 2, vol. 13, pp. 381--383; 1874.}

\BEntry{Bugaieff-4}{4.}{\emph{Théorie des dérivées numériques. (Analyse faite par l’auteur.)} Bulletin des Sciences mathématiques et astronomiques, ser. 1, vol. 10, pp. 13--32; 1876.}

\BEntry{Bugaieff-5}{5.}{\emph{Die Eigenschaften eines Zahlenintegrals nach den Divisoren und seine verschiedenen Anwendungen. Die logarithmischen Zahlenfunktionen}. Mathematische Sammlung, published by the Mathematical Society in Moscow, vol. 13, pp. 757--777; 1888. [In Russian.]}

\BEntry{Bugaieff-6}{6.}{\emph{Sur une intégrale numérique suivant les diviseurs}. Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. 106, pp. 652--653; 1888.}

\AHead{Burhenne, G. H.}

\BEntry{Burhenne-1}{1.}{\emph{Ueber das Gesetz der Primzahlen}. Archiv der Mathematik und Physik, ser. 1, vol. 19, pp. 442--449; 1852.}

\AHead{Cahen, E.}

\BEntry{Cahen-1}{1.}{\emph{Sur la somme des logarithmes des nombres premiers qui ne dépassent pas $x$}. Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. 116, pp. 85--88; 1893.}

\BEntry{Cahen-2}{2.}{\emph{Sur un théorème de M. Stieljes} (sic!). Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. 116, p. 490; 1893.}

\BEntry{Cahen-3}{3.}{\emph{Sur la fonction $\zeta(s)$ de Riemann et sur des fonctions analogues}. a) Annales scientifiques de l’École \Example{93}Normale supérieure, ser. 3, vol. 11, pp. 75--164; 1894. b) Thèse, 93 pp. Paris; 1894.}

\BEntry{Cahen-4}{\Pg{913}4.}{\emph{Sur une généralisation de la formule qui donne la constante d’Euler}. Bulletin de la Société mathématique de France, vol. 22, pp. 227--229; 1894.}

\BEntry{Cahen-5}{5.}{\emph{Région de convergence d’une fonction}. [Answer to question 830 by Franel.] L’Intermédiaire des Mathématiciens, vol. 4, pp. 82--83; 1897.}

\BEntry{Cahen-6}{6.}{\emph{Éléments de la théorie des nombres}. Paris (Gauthier-Villars); 1900.}

\AHead{Cantor, G.}

\BEntry{Cantor-1}{1.}{\emph{Zur Theorie der zahlentheoretischen Functionen}. a) Nachrichten von der Königlichen Gesellschaft der Wissenschaften und der Georg-Augusts-Universität zu Göttingen, year 1880, pp. 161--169. b) Mathematische Annalen, vol. 16, pp. 583--588; 1880.}

\AHead{Catalan, E.}

\BEntry{Catalan-1}{1.}{\emph{Sur la théorie des nombres}. Mémoires de la Société royale des Sciences de Liège. a) ser. 2, vol. 2 (\emph{Mélanges mathématiques}), pp. 133--149; 1867. b) ser. 2, vol. 12, No. 2 (\emph{Mélanges mathématiques}, 407 pp.), pp. 119--134; 1885.}

\BEntry{Catalan-2}{2.}{\emph{Notes du Rédacteur}. Nouvelle Correspondance mathématique, vol. 4, pp. 308--313; 1878.}

\BEntry{Catalan-3}{3.}{\emph{Problèmes et théorèmes d’Arithmétique}. a) Journal de Mathématiques élémentaires, ser. 2, vol. 6, pp. 175--182; 1882. b) Mémoires de la Société royale des Sciences de Liège. $\alpha$) ser. 2, vol. 10, No. 1, 12 pp.; 1883. $\beta$) ser. 2, vol. 12, No. 2 (\emph{Mélanges mathématiques}, 407 pp.), pp. 343--352; 1885.}

\BEntry{Catalan-4}{4.}{\emph{Relations entre deux théorèmes empiriques}. Mémoires de la Société royale des Sciences de Liège, vol. 15, No. 1 (\emph{Mélanges mathématiques}, 275 pp.), pp. 30--31; 1888.}

\BEntry{Catalan-5}{5.}{\emph{Sur le postulatum de Bertrand}. Mémoires de la Société royale des Sciences de Liège, ser. 2, vol. 15, No. 1 (\emph{Mélanges mathématiques}, 275 pp.), pp. 108--111; 1888.}

\AHead{Cesàro, E.}

\BEntry{Cesaro-1}{1.}{\emph{Sur diverses questions d’arithmétique. Premier mémoire}. Mémoires de la Société royale des Sciences de Liège, ser. 2, vol. 10, No. 6, 355 pp.; 1883.}

\BEntry{Cesaro-2}{2.}{\emph{Généralisation de l’identité de MM. Tchébychew et de Polignac}. Nouvelles Annales de Mathématiques, ser. 3, vol. 4, pp. 418--422; 1885.}

\BEntry{Cesaro-3}{3.}{\emph{Étude moyenne du plus grand commun diviseur de deux nombres}. a) Annali di Matematica pura ed applicata, ser. 2, vol. 13, pp. 235--250; 1885. b) Excursions arithmétiques à l’infini [collection of 9 papers that had appeared in that volume of the Annali, Paris, Hermann], pp. 1--16; 1885.}

\BEntry{Cesaro-4}{\Pg{914}4.}{\emph{Le plus grand diviseur carré}. a) Annali di Matematica pura ed applicata, ser. 2, vol. 13, pp. 251--268; 1885. b) Excursions arithmétiques à l’infini, pp. 17--34; 1885.}

\BEntry{Cesaro-5}{5.}{\emph{Sur le rôle arithmétique de $\sin\frac{\pi x}{2}$}. a) Annali di Matematica pura ed applicata, ser. 2, vol. 13, pp. 315--322; 1885. b) Excursions arithmétiques à l’infini, pp. 81--88; 1885.}

\BEntry{Cesaro-6}{6.}{\emph{Sur l’inversion de certaines séries}. a) Annali di Matematica pura ed applicata, ser. 2, vol. 13, pp. 339--351; 1885. b) Excursions arithmétiques à l’infini, pp. 105--117; 1885.}

\BEntry{Cesaro-7}{7.}{\emph{Sull’ uso dell’ integrazione in alcune questioni d’aritmetica}. Rendiconti del Circolo Matematico di Palermo, vol. 1, pp. 293--298; 1887.}

\BEntry{Cesaro-8}{8.}{\emph{Medie ed assintotiche espressioni in aritmetica\Sic{54}}. Giornale di Matematiche, vol. 25, pp. 1--13; 1887.}

\BEntry{Cesaro-9}{9.}{\emph{Sur une fonction arithmétique}. Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. 106, pp. 1340--1343; 1888.}

\BEntry{Cesaro-10}{10.}{\emph{Nuova contribuzione ai principii fondamentali dell’ aritmetica assintotica}. Atti della Reale Accademia delle Scienze Fisiche e Matematiche, Napoli, ser. 2, vol. 6, No. 11, 23 pp.; 1894.}

\BEntry{Cesaro-11}{11.}{\emph{Sur une formule empirique de M. Pervouchine}. Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. 119, pp. 848--849; 1894.}

\BEntry{Cesaro-12}{12.}{\emph{Sulla distribuzione dei numeri primi}. Rendiconto dell’ Accademia delle Scienze Fisiche e Matematiche, Napoli, ser. 3, vol. 2, pp. 297--304; 1896.}

\BEntry{Cesaro-13}{13.}{\emph{Remarques utiles dans les calculs de limites}. Mathesis, ser. 2, vol. 7, pp. 177--183; 1897.}

\BEntry{Cesaro-14}{14.}{\emph{Fréquence des nombres premiers}. [Answer to question 1814 by Majol.] L’Intermédiaire des Mathématiciens, vol. 7, pp. 386--387; 1900.}

\AHead{Christie, R. W. D.}

\BEntry{Christie-1}{1.}{\emph{Sieve for Primes}. Nature, vol. 56, pp. 10--11; 1897.}

\AHead{Cipolla, M.}

\BEntry{Cipolla-1}{1.}{\emph{La determinazione assintotica dell’ $\mathrm{n}$\textsuperscript{imo} numero primo}. Rendiconto dell’ Accademia delle Scienze Fisiche e Matematiche, Napoli, ser. 3, vol. 8, pp. 132--166; 1902.}

\BEntry{Cipolla-2}{2.}{\emph{Su di una classe di polinomi}. Periodico di Matematica per insegnamento secondario, ser. 3, vol. 1, pp. 24--33; 1904.}

\BEntry{Cipolla-3}{3.}{\emph{Estensione delle formole di Meissel-Rogel e di Torelli sulla totalità dei numeri primi che non superano un numero assegnato}. Annali di Matematica pura ed applicata, ser. 3, vol. 11, pp. 253--267; 1905.}

\BEntry{Cipolla-4}{4.}{\emph{Specimen de calculo arithmetico-integrale. Parte I. Operationes fundamentale}. Revista de mathematica, vol. 9, 29 pp.; 1909.}

\AHead{\Pg{915}Comessatti, A.}

\BEntry{Comessatti-1}{1.}{\emph{Una dimostrazione della formola di Meissel}. Periodico di Matematica per l’insegnamento secondario, ser. 3, vol. 3, pp. 183--186; 1906.}

\AHead{Couturier, C.}

\BEntry{Couturier-1}{1.}{\emph{Question 641}. L’Intermédiaire des Mathématiciens, vol. 2, pp. 314--315; 1895.}

\AHead{Curtze, M.}

\BEntry{Curtze-1}{1.}{\emph{Notes diverses sur la série de Lambert et la loi des nombres premiers}. Annali di Matematica pura ed applicata, ser. 2, vol. 1, pp. 285--292; 1867--1868.}

\AHead{Czajkowski, K.}

\BEntry{Czajkowski-1}{1.}{\emph{O mnogości liczb prostych}. Sprawozdanie Dyrekcyi c. k. Gimnazyum w Buczaczu za rok szkolny 1901, pp. 1--35.}

\BEntry{Czajkowski-2}{2.}{\emph{O mnogości liczb prostych}. Sprawozdanie Dyrekcyi c. k. Gimnazyum w Przemyślu za rok szkolny 1904, pp. 1--21.}

\AHead{Dedekind, R.}

\BEntry{Dedekind-1}{1.}{\emph{Abriss einer Theorie der höhern Congruenzen in Bezug auf einen reellen Primzahl-Modulus}. Journal für die reine und angewandte Mathematik, vol. 54, pp. 1--26; 1857.}

\AHead{Desboves, A.}

\BEntry{Desboves-1}{1.}{\emph{Sur un théorème de Legendre et son application à la recherche de limites qui comprennent entre elles des nombres premiers}. Nouvelles Annales de Mathématiques, ser. 1, vol. 14, pp. 281--295; 1855.}

\AHead{Dickson, L. E.}

\BEntry{Dickson-1}{1.}{\emph{A new extension of Dirichlet’s theorem on prime numbers}. The Messenger of Mathematics, ser. 2, vol. 33, pp. 155--161; 1904.}

\AHead{Dirichlet, G. Lejeune.}

\BEntry{Dirichlet-1}{1.}{a) \emph{Über den Satz: dass jede arithmetische Progression, deren erstes Glied und Differenz keinen gemeinschaftlichen Factor haben, unendlich viel Primzahlen enthält}. Bericht über die zur Bekanntmachung geeigneten Verhandlungen der Königlich Preussischen Akademie der Wissenschaften zu Berlin, year 1837, pp. 108--110. b) \emph{Beweis eines Satzes über die arithmetische Progression}. Werke, vol. 1, pp. 307--312; 1889.}

\BEntry{Dirichlet-2}{2.}{\emph{Beweis des Satzes, dass jede unbegrenzte arithmetische Progression, deren erstes Glied und Differenz ganze Zahlen ohne gemeinschaftlichen Factor sind, unendlich viele Primzahlen} \Pg{916}\emph{enthält}. a) Abhandlungen der Königlichen Akademie der Wissenschaften zu Berlin, year 1837, mathematische Abhandlungen, pp. 45--71; 1839. b) Werke, vol. 1, pp. 313--342; 1889.}

\BEntry{Dirichlet-3}{3.}{\emph{Sur l’usage des séries infinies dans la théorie des nombres}. a) Journal für die reine und angewandte Mathematik, vol. 18, pp. 259--274; 1838. b) Werke, vol. 1, pp. 357--374; 1889.}

\BEntry{Dirichlet-4}{4.}{\emph{Démonstration de cette proposition: Toute progression arithmétique dont le premier terme et la raison sont des entiers sans diviseur commun, contient une infinité de nombres premiers}. [Translation of \textbf{2}, by O. Terquem.] Journal de Mathématiques pures et appliquées, ser. 1, vol. 4, pp. 393--422; 1839.}

\BEntry{Dirichlet-5}{5.}{\emph{Recherches sur diverses applications de l’Analyse infinitésimale à la Théorie des Nombres}. a) Journal für die reine und angewandte Mathematik, vol. 19, pp. 324--369 and vol. 21, pp. 1--12, 134--155; 1839 and 1840. b) Werke, vol. 1, pp. 411--496; 1889.}

\BEntry{Dirichlet-6}{6.}{a) \emph{Über eine Eigenschaft der quadratischen Formen}. Bericht über die zur Bekanntmachung geeigneten Verhandlungen der Königlich Preussischen Akademie der Wissenschaften zu Berlin, year 1840, pp. 49--52. b) \emph{Auszug aus einer der Akademie der Wissenschaften zu Berlin am 5\textsuperscript{ten} März 1840 vorgelesenen Abhandlung}. Journal für die reine und angewandte Mathematik, vol. 21, pp. 98--100; 1840. c) \emph{Über eine Eigenschaft der quadratischen Formen}. Werke, vol. 1, pp. 497--502; 1889.}

\BEntry{Dirichlet-7}{7.}{a) \emph{Extrait d’une lettre de M. Lejeune-Dirichlet à M. Liouville}. Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. 10, pp. 285--288; 1840. b) \emph{Extrait d’une lettre de M. Lejeune-Dirichlet à M. Liouville}. Journal de Mathématiques pures et appliquées, ser. 1, vol. 5, pp. 72--74; 1840. c) \emph{Sur la théorie des nombres}. Werke, vol. 1, pp. 619--623; 1889.}

\BEntry{Dirichlet-8}{8.}{\emph{Untersuchungen über die Theorie der complexen Zahlen}. a) Bericht über die zur Bekanntmachung geeigneten Verhandlungen der Königlich Preussischen Akademie der Wissenschaften zu Berlin, year 1841, pp. 190--194. b) Journal für die reine und angewandte Mathematik, vol. 22, pp. 375--378; 1841. c) Werke, vol. 1, pp. 503--508; 1889.}

\BEntry{Dirichlet-9}{9.}{\emph{Untersuchungen über die Theorie der complexen Zahlen}. a) Abhandlungen der Königlichen Akademie der Wissenschaften zu Berlin, year 1841, mathematische Abhandlungen, pp. 141--161; 1843. b) Werke, vol. 1, pp. 509--532; 1889.}

\BEntry{Dirichlet-10}{10.}{\emph{Recherches sur les formes quadratiques à coëfficients et à indéterminées complexes}. a) Journal für die reine und angewandte Mathematik, vol. 24, pp. 291--371; 1842. b) Werke, vol. 1, pp. 533--618; 1889.}

\BEntry{Dirichlet-11}{11.}{\emph{Recherches sur la théorie des nombres complexes}. [Translation of \textbf{9}, by H. Faye.] Journal de Mathématiques pures et appliquées, ser. 1, vol. 9, pp. 245--269; 1844.}

\BEntry{Dirichlet-12}{\Pg{917}12.}{\emph{Über die Bestimmung der mittleren Werthe in der Zahlentheorie}. a) Abhandlungen der Königlichen Akademie der Wissenschaften zu Berlin, year 1849, mathematische Abhandlungen, pp. 69--83; 1851. b) Werke, vol. 2, pp. 49--66; 1897.}

\BEntry{Dirichlet-13}{13.}{\emph{Über die Zerlegbarkeit der Zahlen in drei Quadrate}. a) Journal für die reine und angewandte Mathematik, vol. 40, pp. 228--232; 1850. b) Werke, vol. 2, pp. 89--96; 1897.}

\BEntry{Dirichlet-14}{14.}{\emph{Sur un théorème relatif aux séries}. a) Journal de Mathématiques pures et appliquées, ser. 2, vol. 1, pp. 80--81; 1856. b) Journal für die reine und angewandte Mathematik, vol. 53, pp. 130--132; 1857. c) Werke, vol. 2, pp. 195--200; 1897.}

\BEntry{Dirichlet-15}{15.}{\emph{Sur la détermination des valeurs moyennes dans la théorie des nombres}. [Translation of \textbf{12}, by J. Houël.] Journal de Mathématiques pures et appliquées, ser. 2, vol. 1, pp. 353--370; 1856.}

\BEntry{Dirichlet-16}{16.}{\emph{Sur la possibilité de la décomposition des nombres en trois carrés}. [Translation of \textbf{13}, by J. Houël.] Journal de Mathématiques pures et appliquées, ser. 2, vol. 4, pp. 233--240; 1859.}

\BEntry{Dirichlet-17}{17.}{\emph{Vorlesungen über Zahlentheorie}. Edited, with additions, by R. Dedekind. Braunschweig (Vieweg). a) 1st ed.; 1863. b) 2nd ed.; 1871. c) 3rd ed.; 1879. d) 4th ed.; 1894.}

\BEntry{Dirichlet-18}{18.}{\emph{Lezioni sulla Teoria dei Numeri}. [Translation of \textbf{17} c), by A. Faifofer.] Venice (Tipografia Emiliana); 1881.}

\BEntry{Dirichlet-19}{19.}{\emph{Untersuchungen über verschiedene Anwendungen der Infinitesimalanalysis auf die Zahlentheorie}. [Translation of \textbf{5}, by R. Haussner.] Leipzig (Engelmann), Ostwald’s Klassiker der exakten Wissenschaften, No. 91; 1897.}

\AHead{Dormoy, E.}

\BEntry{Dormoy-1}{1.}{\emph{Formule générale des nombres premiers et théorie des objectifs}. Paris (Dunod), 28 pp.; 1865.}

\BEntry{Dormoy-2}{2.}{\emph{Formule générale des nombres premiers}. Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. 63, pp. 178--181; 1866.}

\AHead{Drach, S. M.}

\BEntry{Drach-1}{1.}{\emph{On the Empirical Law in the Enumeration of Prime Numbers}. The London, Edinburgh, and Dublin Philosophical Magazine and Journal of Science, ser. 3, vol. 24, pp. 192--193; 1844.}

\AHead{Dupré, A.}

\BEntry{Dupre-1}{1.}{\emph{Examen d’une proposition de Legendre relative à la théorie des nombres, ouvrage placé en première ligne par l’académie des sciences dans le concours pour le grand prix de mathématiques en 1858, suivi d’un mémoire sur la résolution des équations numériques}. Paris (Mallet-Bachelier), 132 pp.; 1859.}

\AHead{\Pg{918}Epstein, P.}

\BEntry{Epstein-1}{1.}{\emph{Zur Theorie allgemeiner Zetafunctionen}. Mathematische Annalen, vol. 56, pp. 615--644; 1903.}

\BEntry{Epstein-2}{2.}{\emph{Zur Theorie allgemeiner Zetafunktionen}. II. Mathematische Annalen, vol. 63, pp. 205--216; 1907.}

\AHead{Estienne, J.-E.}

\BEntry{Estienne-1}{1.}{\emph{Note relative au nombre des nombres premiers inférieurs à une limite donnée}. Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. 114, p. 987; 1892.}

\AHead{Euklid. {\normalfont[Euclid]}}

\BEntry{Euklid-1}{1.}{Elementa, vol. 2. Opera omnia [translated and edited by J. L. Heiberg and H. Menge], vol. 2. Leipzig (Teubner); 1884.}

\AHead{Euler, L.}

\BEntry{Euler-1}{1.}{\emph{Variae observationes circa series infinitas}. Commentationes Academiae Scientiarum Imperialis Petropolitanae, vol. 9 (year 1737), pp. 160--188; 1744.}

\BEntry{Euler-2}{2.}{\emph{Introductio in analysin infinitorum}, vol. 1. Lausanne (Bousquet); 1748.}

\BEntry{Euler-3}{3.}{\emph{Remarques sur un beau rapport entre les séries des puissances tant directes que réciproques} (lu en 1749). Histoire de l’Académie Royale des Sciences et Belles-Lettres, vol. 17 (year 1761), pp. 83--106. Berlin; 1768.}

\BEntry{Euler-4}{4.}{\emph{De summa seriei ex numeris primis formatae} $\frac{1}{3}-\frac{1}{5}+\frac{1}{7}+\frac{1}{11}-\frac{1}{13}-\frac{1}{17}+\frac{1}{19}+\frac{1}{23}-\frac{1}{29}+\frac{1}{31}-$ \emph{etc. ubi numeri primi formae} $4n-1$ \emph{habent signum positivum, formae autem} $4n+1$ \emph{signum negativum}. a) Opuscula analytica, vol. 2, pp. 240--256. St. Petersburg; 1785. b) Commentationes arithmeticae collectae, vol. 2, pp. 116--126. St. Petersburg; 1849.}

\BEntry{Euler-5}{5.}{\emph{Continuatio Fragmentorum ex Adversariis mathematicis depromtorum}. Opera postuma mathematica et physica, vol. 1, pp. 487--518. St. Petersburg; 1862.}

\AHead{Fanta, E.}

\BEntry{Fanta-1}{1.}{\emph{Beweis, dass jede lineare Function, deren Coefficienten dem cubischen Kreistheilungskörper entnommene ganze theilerfremde Zahlen sind, unendlich viele Primzahlen dieses Körpers darstellt}. Monatshefte für Mathematik und Physik, vol. 12, pp. 1--44; 1901.}

\BEntry{Fanta-2}{2.}{\emph{Über die Vertheilung der Primzahlen}. Monatshefte für Mathematik und Physik, vol. 12, pp. 299--313; 1901.}

\AHead{\Pg{919}Fatou, P.}

\BEntry{Fatou-1}{1.}{\emph{Sur les séries entières à coefficients entiers}. Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 138, pp. 342--344; 1904.}

\AHead{Foussereau, G.}

\BEntry{Foussereau-1}{1.}{\emph{Sur la fréquence des nombres premiers}. Annales scientifiques de l'École Normale supérieure, ser. 3, vol. 9, pp. 31--34; 1892.}

\AHead{Franel, J.}

\BEntry{Franel-1}{1.}{\emph{Réponse à la question 245}. L'Intermédiaire des Mathématiciens, vol. 2, pp. 153--154; 1895.}

\BEntry{Franel-2}{2.}{\emph{Question 830}. L'Intermédiaire des Mathématiciens, vol. 3, p. 103; 1896.}

\BEntry{Franel-3}{3.}{\emph{Question 858}. L'Intermédiaire des Mathématiciens. a) vol. 3, p. 152; 1896. b) vol. 13, pp. 81--82; 1906.}

\BEntry{Franel-4}{4.}{\emph{Sur la fonction} $\xi(t)$ \emph{de Riemann et son application à l'arithmétique}. Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich, vol. 41, part 2, pp. 7--19; 1896.}

\BEntry{Franel-5}{5.}{\emph{Sur une formule utile dans la détermination de certaines valeurs asymptotiques}. Mathematische Annalen, vol. 51, pp. 369--387; 1899.}

\BEntry{Franel-6}{6.}{\emph{Sur la théorie des séries}. Mathematische Annalen, vol. 52, pp. 529--549; 1899.}

\AHead{Frobenius, G.}

\BEntry{Frobenius-1}{1.}{\emph{Über Beziehungen zwischen den Primidealen eines algebraischen Körpers und den Substitutionen seiner Gruppe}. a) Sitzungsberichte der Königlich Preussischen Akademie der Wissenschaften zu Berlin, year 1896, pp. 689--703. b) Mathematische und naturwissenschaftliche Mittheilungen aus den Sitzungsberichten der Königlich Preussischen Akademie der Wissenschaften zu Berlin, year 1896, pp. 275--289.}

\AHead{Furlan, V.}

\BEntry{Furlan-1}{1.}{\emph{Über das Mertens'sche Postulat} $|\sigma(n)| \leq \sqrt{n}$. Monatshefte für Mathematik und Physik, vol. 18, pp. 235--240; 1907.}

\AHead{Furtwängler, Ph.}

\BEntry{Furtwangler-1}{1.}{\emph{Allgemeiner Existenzbeweis für den Klassenkörper eines beliebigen algebraischen Zahlkörpers}. Mathematische Annalen, vol. 63, pp. 1--37; 1907.}

\AHead{Gauss, C. F.}

\BEntry{Gauss-1}{1.}{a) \emph{Gauss an Encke}. Werke, vol. 2, 1st ed., pp. 444--447. Göttingen; 1863. b) \emph{Gauss an Enke} (sic!). Werke, vol. 2, 2nd ed., pp. 444--447. Göttingen; 1876.}

\BEntry{Gauss-2}{2.}{\emph{Briefwechsel zwischen Gauss und Bessel}. Leipzig (Engelmann); 1880.}

\AHead{\Pg{920}Gazzaniga, P.}

\BEntry{Gazzaniga-1}{1.}{\emph{Gli elementi della teoria dei numeri}. Verona-Padova (Drucker); 1903.}

\AHead{Gegenbauer, L.}

\BEntry{Gegenbauer-1}{1.}{\emph{Über einige zahlentheoretische Functionen}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 89, section 2, pp. 37--79; 1884.}

\BEntry{Gegenbauer-2}{2.}{Zahlentheoretische Relationen. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 89, section 2, pp. 841--850; 1884.}

\BEntry{Gegenbauer-3}{3.}{\emph{Über die Divisoren der ganzen Zahlen}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 91, section 2, pp. 600--621; 1885.}

\BEntry{Gegenbauer-4}{4.}{\emph{Über die ganzen complexen Zahlen von der Form} $a+bi$. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 91, section 2, pp. 1047--1058; 1885.}

\BEntry{Gegenbauer-5}{5.}{Arithmetische Theoreme. Denkschriften der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 49, section 1, pp. 1--36 and section 2, pp. 105--120; 1885.}

\BEntry{Gegenbauer-6}{6.}{\emph{Asymptotische Gesetze der Zahlentheorie}. Denkschriften der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 49, section 1, pp. 37--80; 1885.}

\BEntry{Gegenbauer-7}{7.}{\emph{Zur Theorie der aus den vierten Einheitswurzeln gebildeten complexen Zahlen}. Denkschriften der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 50, section 1, pp. 153--184; 1885.}

\BEntry{Gegenbauer-8}{8.}{Über Primzahlen. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 94, section 2, pp. 903--910; 1887.}

\BEntry{Gegenbauer-9}{9.}{\emph{Über die Anzahl der Primzahlen}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 95, section 2, pp. 94--96; 1887.}

\BEntry{Gegenbauer-10}{10.}{\emph{Note über die Anzahl der Primzahlen}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 97, section 2 a, pp. 374--377; 1889.}

\BEntry{Gegenbauer-11}{11.}{Zahlentheoretische Notiz. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 97, section 2 a, pp. 420--426; 1889.}

\BEntry{Gegenbauer-12}{12.}{\emph{Wahrscheinlichkeiten im Gebiete der aus den vierten Einheitswurzeln gebildeten complexen Zahlen}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 98, section 2 a, pp. 635--646; 1890.}

\BEntry{Gegenbauer-13}{\Pg{921}13.}{\emph{Über complexe Primzahlen}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 98, section 2 a, pp. 1036--1091; 1890.}

\BEntry{Gegenbauer-14}{14.}{Zahlentheoretische Sätze. Denkschriften der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 57, pp. 497--530; 1890.}

\BEntry{Gegenbauer-15}{15.}{\emph{Einige arithmetische Sätze}. Monatshefte für Mathematik und Physik, vol. 1, pp. 39--46; 1890.}

\BEntry{Gegenbauer-16}{16.}{\emph{Über arithmetische Progressionen, in denen Anfangsglied und Differenz theilerfremd sind}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 100, section 2 a, pp. 1018--1053; 1891.}

\BEntry{Gegenbauer-17}{17.}{Arithmetische Relationen. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 100, section 2 a, pp. 1054--1071; 1891.}

\BEntry{Gegenbauer-18}{18.}{\emph{Über die aus den vierten Einheitswurzeln gebildeten primären ganzen complexen Zahlen}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 101, section 2 a, pp. 984--1012; 1892.}

\BEntry{Gegenbauer-19}{19.}{\emph{Über den grössten gemeinsamen Theiler}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 101, section 2 a, pp. 1143--1221; 1892.}

\BEntry{Gegenbauer-20}{20.}{\emph{Über eine Relation des Herrn Nasimof}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 102, section 2 a, pp. 1265--1294; 1892.}

\BEntry{Gegenbauer-21}{21.}{\emph{Über die Tchebychef-de Polygnac'sche} (sic!) Identität. Monatshefte für Mathematik und Physik, vol. 3, pp. 319--335; 1892.}

\BEntry{Gegenbauer-22}{22.}{Arithmetische Untersuchungen. Denkschriften der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 60, pp. 25--62; 1893.}

\BEntry{Gegenbauer-23}{23.}{\emph{Über reelle Primzahlen}. Monatshefte für Mathematik und Physik, vol. 4, pp. 89--93; 1893.}

\BEntry{Gegenbauer-24}{24.}{\emph{Note über Primzahlen}. Monatshefte für Mathematik und Physik, vol. 4, p. 98; 1893.}

\BEntry{Gegenbauer-25}{25.}{\emph{Über die Anzahl der Darstellungen einer ganzen Zahl durch gewisse Formen}. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 103, section 2 a, pp. 115--125; 1894.}

\BEntry{Gegenbauer-26}{26.}{\emph{Bemerkung über reelle Primzahlen}. Monatshefte für Mathematik und Physik, vol. 7, pp. 73--76; 1896.}

\BEntry{Gegenbauer-27}{27.}{\emph{Bemerkung über einen die Anzahl der Primzahlen eines bestimmten Intervalles betreffenden Satz des Herrn J. J. Sylvester}. Monatshefte für Mathematik und Physik, vol. 10, pp. 370--373; 1899.}

\BEntry{Gegenbauer-28}{\Pg{922}28.}{\emph{Zur Theorie der biquadratischen Reste}. Koninglijke Akademie van Wetenschappen te Amsterdam, Verslag van de gewone Vergaderingen der wis- en natuurkundige Afdeeling, vol. 10, pp. 195--207; 1902.}

\BEntry{Gegenbauer-29}{29.}{\emph{On the Theory of the Biquadratic Rest}. [Translation of \textbf{28.}] Koninglijke Akademie van Wetenschappen te Amsterdam, Proceedings of the Section of Sciences, vol. 4, pp. 169--181; 1902.}

\AHead{Genocchi, A.}

\BEntry{Genocchi-1}{1.}{\emph{Formole per determinare quanti siano i numeri primi fino ad un dato limite. (Riemann, Bericht der Akademie der Wissenschaften zu Berlin, November 1859)}. Annali di Matematica pura ed applicata, ser. 1, vol. 3, pp. 52--59; 1860.}

\BEntry{Genocchi-2}{2.}{\emph{Intorno ad alcune forme di numeri primi}. Annali di Matematica pura ed applicata, ser. 2, vol. 2, pp. 256--267; 1868--1869.}

\BEntry{Genocchi-3}{3.}{\emph{Cenni di ricerche intorno ai numeri primi}. Atti della Reale Accademia delle Scienze di Torino, vol. 11, pp. 924--927; 1875--1876.}

\BEntry{Genocchi-4}{4.}{\emph{Sur les diviseurs de certains polynômes et l'existence de certains nombres premiers}. Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 98, pp. 411--413; 1884.}

\AHead{Gibson, G. A.}

\BEntry{Gibson-1}{1.}{\emph{An Extension of Abel's Theorem on the Continuity of a Power Series}. Proceedings of the Edinburgh Mathematical Society, vol. 19, pp. 67--70; 1901.}

\AHead{Glaisher, J. W. L.}

\BEntry{Glaisher-1}{1.}{\emph{On the Law of Distribution of Prime Numbers}. Report on the forty-second Meeting of the British Association for the Advancement of Science; held at Brighton in August 1872. part 2, pp. 19--21; 1873.}

\BEntry{Glaisher-2}{2.}{\emph{On the value of the constant in Legendre's formula for the number of primes inferior to a given number}. Proceedings of the Cambridge Philosophical Society, vol. 3, pp. 296--309; 1880.}

\BEntry{Glaisher-3}{3.}{\emph{Note on the law of frequency of prime numbers}. The Messenger of Mathematics, ser. 2, vol. 23, pp. 97--107; 1894.}

\AHead{Graefe, Fr.}

\BEntry{Graefe-1}{1.}{\emph{Bestimmung der Anzahl aller unter einer gegebenen Zahl} $m$ \emph{liegenden Primzahlen, wenn die unter} $\sqrt{m}$ \emph{liegenden Primzahlen bekannt sind}. Zeitschrift für Mathematik und Physik, vol. 39, pp. 38--50; 1894.}

\AHead{Gram, J. P.}

\BEntry{Gram-1}{1.}{\emph{Undersøgelser angaaende Mængden af Primtal under en given Grænse}. Det Kongelige Danske Videnskabernes Selskabs Skrifter, naturvidenskabelig og mathematisk Afdeling, ser. 6, vol. 2, pp. 183--308; 1881--1886.}

\BEntry{Gram-2}{\Pg{923}2.}{\emph{Rapport sur quelques calculs entrepris par M. Bertelsen et concernant les nombres premiers.} Acta Mathematica, vol. 17, pp. 301--314; 1893.}

\BEntry{Gram-3}{3.}{\emph{Studier over nogle numeriske Funktioner.} Det Kongelige Danske Videnskabernes Selskabs Skrifter, naturvidenskabelig og mathematisk Afdeling, ser. 6, vol. 7, pp. 1--34; 1890--1894.}

\BEntry{Gram-4}{4.}{\emph{Note sur le calcul de la fonction $\zeta(s)$ de Riemann.} Oversigt over det Kongelige Danske Videnskabernes Selskabs Forhandlinger og dets Medlemmers Arbejder, year 1895, pp. 303--308.}

\BEntry{Gram-5}{5.}{\emph{Note sur le problème des nombres premiers.} Oversigt over det Kongelige Danske Videnskabernes Selskabs Forhandlinger, year 1897, pp. 235--251; 1897--1898.}

\BEntry{Gram-6}{6.}{\emph{Note sur les zéros de la fonction $\zeta(s)$ de Riemann.} a) Oversigt over det Kongelige Danske Videnskabernes Selskabs Forhandlinger, year 1902, pp. 3--15. b) Acta Mathematica, vol. 27, pp. 289--304; 1903.}

\AHead{Guibert, Ad.}

\BEntry{Guibert-1}{1.}{\emph{Propriétés relatives à des nombres premiers.} Journal de Mathématiques pures et appliquées, ser. 2, vol. 7, pp. 414--416; 1862.}

\AHead{Günther, S.}

\BEntry{Gunther-1}{1.}{\emph{Ziele und Resultate der neueren mathematisch-historischen Forschung.} Erlangen (Besold); 1876.}

\AHead{Hacks, J.}

\BEntry{Hacks-1}{1.}{\emph{Einige Anwendungen der Function $[x]$.} Acta Mathematica, vol. 14, pp. 329--336; 1890--1891.}

\AHead{Hadamard, J.}

\BEntry{Hadamard-1}{1.}{\emph{Étude sur les propriétés des fonctions entières et en particulier d’une fonction considérée par Riemann.} Journal de Mathématiques pures et appliquées, ser. 4, vol. 9, pp. 171--215; 1893.}

\BEntry{Hadamard-2}{2.}{\emph{Sur les zéros de la fonction $\zeta(s)$ de Riemann.} Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. 122, pp. 1470--1473; 1896.}

\BEntry{Hadamard-3}{3.}{\emph{Sur la fonction $\zeta(s)$.} Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. 123, p. 93; 1896.}

\BEntry{Hadamard-4}{4.}{\emph{Sur la distribution des zéros de la fonction $\zeta(s)$ et ses conséquences arithmétiques.} Bulletin de la Société mathématique de France, vol. 24, pp. 199--220; 1896.}

\BEntry{Hadamard-5}{5.}{\emph{Sur les séries de Dirichlet.} Procès-verbaux des Séances de la Société des Sciences physiques et naturelles de Bordeaux, Année 1896--1897, pp. 41--45; 1897.}

\BEntry{Hadamard-6}{\Pg{924}6.}{\emph{Théorème sur les séries entières.} Acta Mathematica, vol. 22, pp. 55--63; 1899.}

\BEntry{Hadamard-7}{7.}{\emph{Notice sur les travaux scientifiques de M. Jacques Hadamard.} Paris (Gauthier-Villars), 59 pp.; 1901.}

\BEntry{Hadamard-8}{8.}{\emph{Sur les séries de la forme $\sum a_n e^{-\lambda_n z}$.} Nouvelles Annales de Mathématiques, ser. 4, vol. 4, pp. 529--533; 1904.}

\BEntry{Hadamard-9}{9.}{\emph{Sur les séries de Dirichlet.} Rendiconti del Circolo Matematico di Palermo, vol. 25, pp. 326--330; 1908.}

\BEntry{Hadamard-10}{10.}{\emph{Rectification à la Note “Sur les séries de Dirichlet„.} Rendiconti del Circolo Matematico di Palermo, vol. 25, pp. 395--396; 1908.}

\BEntry{Hadamard-11}{11.}{\emph{Sur une propriété fonctionnelle de la fonction $\zeta(s)$ de Riemann.} Bulletin de la Société mathématique de France, vol. 37, pp. 59--60; 1909.}

\AHead{Halphen, G. H.}

\BEntry{Halphen-1}{1.}{\emph{Sur l’approximation des sommes de fonctions numériques.} Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. 96, pp. 634--637; 1883.}

\AHead{Hansen, C.}

\BEntry{Hansen-1}{1.}{\emph{Om en Gruppe hele transcendente Funktioner.} Copenhagen dissertation. Leipzig (printed by Teubner), 66 pp.; 1904.}

\AHead{Hardy, G. H.}

\BEntry{Hardy-1}{1.}{\emph{A Method for determining the Behaviour of certain Classes of Power Series near a singular Point on the Circle of Convergence.} Proceedings of the London Mathematical Society, ser. 2, vol. 3, pp. 381--389; 1905.}

\BEntry{Hardy-2}{2.}{\emph{On Kummer’s series for $\log \Gamma(a)$.} The quarterly Journal of pure and applied Mathematics, vol. 37, pp. 49--53; 1906.}

\BEntry{Hardy-3}{3.}{\emph{On double Fourier series, and especially those which represent the double Zeta-function with real and incommensurable parameters.} The quarterly Journal of pure and applied Mathematics, vol. 37, pp. 53--79; 1906.}

\BEntry{Hardy-4}{4.}{\emph{On the expression of the Double Zeta-Function and Double Gamma-Function in terms of Elliptic Functions.} Transactions of the Cambridge Philosophical Society, vol. 20, pp. 1--35; 1908.}

\BEntry{Hardy-5}{5.}{\emph{Some multiple integrals.} The quarterly Journal of pure and applied Mathematics, vol. 39, pp. 357--375; 1908.}

\AHead{Hargreave, C. J.}

\BEntry{Hargreave-1}{1.}{\emph{Analytical Researches concerning Numbers.} The London, Edinburgh, and Dublin Philosophical Magazine and Journal of Science, ser. 3, vol. 35, pp. 36--53; 1849.}

\BEntry{Hargreave-2}{\Pg{925}2.}{\emph{On the Law of Prime Numbers.} The London, Edinburgh, and Dublin Philosophical Magazine and Journal of Science, ser. 4, vol. 8, pp. 114--122; 1854.}

\AHead{Hayashi, T.}

\BEntry{Hayashi-1}{1.}{\emph{An Expression of the Number of Primes lying between two given Integers.} Archiv der Mathematik und Physik, ser. 3, vol. 1, pp. 246--247; 1901.}

\BEntry{Hayashi-2}{2.}{\emph{On some Theorems concerning with Prime Numbers.} Archiv der Mathematik und Physik, ser. 3, vol. 1, pp. 248--251; 1901.}

\AHead{Herglotz, G.}

\BEntry{Herglotz-1}{1.}{\emph{Über die analytische Fortsetzung gewisser Dirichletscher Reihen.} Mathematische Annalen, vol. 61, pp. 551--560; 1905.}

\AHead{Hermite, Ch.}

\BEntry{Hermite-1}{1.}{\emph{Note au sujet de la Communication de M. Stieltjes «sur une fonction uniforme».} Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. 101, pp. 112--115; 1885.}

\BEntry{Hermite-2}{2.}{\emph{Extrait de quelques lettres de M. Ch. Hermite à M. S. Píncherle} (sic!). Annali di Matematica pura ed applicata, ser. 3, vol. 5, pp. 57--72; 1901.}

\BEntry{Hermite-3}{3.}{\emph{Correspondance d’Hermite et de Stieltjes.} Edited by B. Baillaud and H. Bourget. 2 vols. Paris (Gauthier-Villars); 1905.}

\AHead{Hilbert, D.}

\BEntry{Hilbert-1}{1.}{\emph{Die Theorie der algebraischen Zahlkörper.} Jahresbericht der Deutschen Mathematiker-Vereinigung, vol. 4, pp. 175--546; 1897.}

\BEntry{Hilbert-2}{2.}{Mathematische Probleme. a) Nachrichten der Königlichen Gesellschaft der Wissenschaften zu Göttingen, mathematisch-physikalische Klasse, year 1900, pp. 253--297. b) Archiv der Mathematik und Physik, ser. 3, vol. 1, pp. 44--63 and 213--237; 1901.}

\BEntry{Hilbert-3}{3.}{\emph{Sur les problèmes futurs des Mathématiques.} [Translation of \textbf{2}, by L. Laugel.] Compte rendu du deuxième congrès international des mathématiciens tenu à Paris du 6 au 12 août 1900, pp. 58--114. Paris (Gauthier-Villars); 1902.}

\BEntry{Hilbert-4}{4.}{\emph{Theorie der algebraischen Zahlkörper.} Encyklopädie der mathematischen Wissenschaften mit Einschluss ihrer Anwendungen, vol. 1, pp. 675--698; 1900--1904.}

\BEntry{Hilbert-5}{5.}{\emph{Theorie des Kreiskörpers.} Encyklopädie der mathematischen Wissenschaften mit Einschluss ihrer Anwendungen, vol. 1, pp. 699--714; 1900--1904.}

\AHead{Hoffmann, K. E.}

\BEntry{Hoffmann-1}{1.}{\emph{Ueber die Anzahl der unter einer gegebenen Grenze liegenden Primzahlen.} Archiv der Mathematik und Physik, ser. 1, vol. 64, pp. 333--336; 1879.}

\AHead{\Pg{926}Hölder, O.}

\BEntry{Holder-1}{1.}{\emph{Grenzwerthe von Reihen an der Convergenzgrenze.} Mathematische Annalen, vol. 20, pp. 535--549; 1882.}

\AHead{Holmgren. E.}

\BEntry{HolmgrenE-1}{1.}{\emph{Om primtalens fördelning.} Öfversigt af Kongl. Svenska Vetenskaps-Akademiens Förhandlingar, Stockholm, vol. 59, pp. 221--225; 1902--1903.}

\AHead{Hossfeld, C.}

\BEntry{Hossfeld-1}{1.}{\emph{Bemerkung über eine zahlentheoretische Formel.} Zeitschrift für Mathematik und Physik, vol. 35, pp. 382--384; 1890.}

\AHead{Hurwitz, A.}

\BEntry{Hurwitz-1}{1.}{\emph{Einige Eigenschaften der Dirichlet’schen Functionen $F(s) = \sum \left(\frac{D}{n}\right) \cdot \frac{1}{n^s}$, die bei der Bestimmung der Classenanzahlen binärer quadratischer Formen auftreten.} Zeitschrift für Mathematik und Physik, vol. 27, pp. 86--101; 1882.}

\AHead{Isenkrahe, C.}

\BEntry{Isenkrahe-1}{1.}{\emph{Ueber eine Lösung der Aufgabe, jede Primzahl als Function der vorhergehenden Primzahlen durch einen geschlossenen Ausdruck darzustellen.} Mathematische Annalen, vol. 53, pp. 42--44; 1900.}

\AHead{Iwanoff, I. I. {\normalfont[Ivanov]}}

\BEntry{Iwanoff-1}{1.}{\emph{Über die Primteiler der Zahlen von der Form $A + x^2$.} Nachrichten der Kaiserlichen Akademie der Wissenschaften zu St. Petersburg, ser. 5, vol. 3, pp. 361--366; 1895. [In Russian.]}

\BEntry{Iwanoff-2}{2.}{\emph{Einige Sätze über Primzahlen.} Sitzungsberichte der Mathematischen Gesellschaft zu St. Petersburg, years 1890--1899, pp. 53--54 and 55--56; 1899. [In Russian.]}

\BEntry{Iwanoff-3}{3.}{\emph{Über einige Fragen, welche in Zusammenhang mit der Primzahlrechnung stehen.} St. Petersburg (printing house of the Imperial Academy of Sciences), 120 pp.; 1901. [In Russian.]}

\AHead{Jensen, J. L. W. V.}

\BEntry{Jensen-1}{1.}{Om Rækkers Konvergens. Tidsskrift for Mathematik, ser. 5, vol. 2, pp. 63--72; 1884.}

\BEntry{Jensen-2}{2.}{\emph{Sur la fonction $\zeta(s)$ de Riemann.} Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. 104, pp. 1156--1159; 1887.}

\BEntry{Jensen-3}{3.}{\emph{Sur une généralisation d’un théorème de Cauchy.} Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. 106, pp. 833--836; 1888.}

\BEntry{Jensen-4}{\Pg{927}4.}{\emph{Opgaver til Løsning. 34.} Nyt Tidsskrift for Mathematik, vol. 4 B, p. 54; 1893.}

\BEntry{Jensen-5}{5.}{\emph{Réponse à la question 245.} L'Intermédiaire des Mathématiciens, vol. 2, pp. 346--347; 1895.}

\BEntry{Jensen-6}{6.}{\emph{Sur un nouvel et important théorème de la théorie des fonctions.} Acta Mathematica, vol. 22, pp. 359--364; 1899.}

\AHead{Johnsen, A.}

\BEntry{Johnsen-1}{1.}{Legendres Formel. Nyt Tidsskrift for Matematik, vol. 15 A, pp. 41--44; 1904.}

\AHead{Johnson, W. W.}

\BEntry{Johnson-1}{1.}{\emph{On the distribution of primes.} The Analyst, vol. 2, pp. 9--11; 1875.}

\AHead{Jonquière, A.}

\BEntry{Jonquiere-1}{1.}{\emph{Note sur la série} $\sum\limits_{n=1}^{\infty}\frac{x^n}{n^s}$. Bulletin de la Société mathématique de France, vol. 17, pp. 142--152; 1889.}

\BEntry{Jonquiere-2}{2.}{\emph{Note sur la série} $\sum\limits_{n=1}^{\infty}\frac{x^n}{n^s}$. Öfversigt af Kongl. Svenska Vetenskaps-Akademiens Förhandlingar, Stockholm, vol. 46, pp. 257--268; 1889 to 1890.}

\BEntry{Jonquiere-3}{3.}{\emph{Ueber eine Verallgemeinerung der Bernoulli'schen Funktionen und ihren Zusammenhang mit der verallgemeinerten Riemann'schen Reihe.} Bihang till Kongl. Svenska Vetenskaps-Akademiens Handlingar, Stockholm, vol. 16, part 1, No. 6, 28 pp.; 1890 to 1891.}

\AHead{De Jonquières, E.}

\BEntry{DeJonquieres-1}{1.}{\emph{Formule pour déterminer combien il y a de nombres premiers n'excédant pas un nombre donné.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 95, pp. 1144--1146; 1882.}

\BEntry{DeJonquieres-2}{2.}{\emph{Sur la formule récemment communiquée à l'Académie au sujet des nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 95, pp. 1343--1344; 1882.}

\BEntry{DeJonquieres-3}{3.}{\emph{Addition à une Note sur les nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 96, pp. 231--232; 1883.}

\AHead{Jordan, C.}

\BEntry{Jordan-1}{1.}{\emph{Rapport sur le mémoire de M. Ch.-J. de la Vallée Poussin intitulé: Recherches analytiques sur la théorie des nombres premiers. Première partie: La fonction} $\zeta(s)$ \emph{de Riemann et les nombres premiers en général.} Annales de la Société scientifique de Bruxelles, vol. 20, part 1, pp. 91--96; 1896.}

\AHead{\Pg{928}Jørgensen, N. R.}

\BEntry{Jorgensen-1}{1.}{\emph{Om nogle Integraludtryk for} $\log \Gamma(x)$ \emph{og} $\psi(x)$. Nyt Tidsskrift for Matematik, vol. 19 B, pp. 15--22; 1908.}

\AHead{Kinkelin, H.}

\BEntry{Kinkelin-1}{1.}{\emph{Allgemeine Theorie der harmonischen Reihen, mit Anwendung auf die Zahlen-Theorie.} Programm der Gewerbeschule Basel 1861/1862, pp. 1--32; 1862.}

\AHead{Kluyver, J. C.}

\BEntry{Kluyver-1}{1.}{\emph{Réponse à la question 245.} L'Intermédiaire des Mathématiciens, vol. 2, pp. 155--158; 1895.}

\BEntry{Kluyver-2}{2.}{\emph{Sur les valeurs que prend la fonction} $\zeta(s)$ \emph{de Riemann, pour} $s$ \emph{entier positif et impair.} Bulletin des Sciences mathématiques, ser. 2, vol. 20, part 1, pp. 116--119; 1896.}

\BEntry{Kluyver-3}{3.}{\emph{Benaderingsformules betreffende de priemgetallen beneden eene gegeven grens.} Koninglijke Akademie van Wetenschappen te Amsterdam, Verslag van de\Sic{55} gewone Vergaderingen der wis- en natuurkundige Afdeeling, vol. 8, pp. 672--682; 1900.}

\BEntry{Kluyver-4}{4.}{\emph{Approximation formulae concerning the prime numbers not exceeding a given limit.} [Translation of \textbf{3.}] Koninglijke Akademie van Wetenschappen te Amsterdam, Proceedings of the Section of Sciences, vol. 2, pp. 599--610; 1900.}

\BEntry{Kluyver-5}{5.}{\emph{Verallgemeinerung einer bekannten Formel.} Nieuw Archief voor Wiskunde, ser. 2, vol. 4, pp. 284--291; 1900.}

\BEntry{Kluyver-6}{6.}{\emph{Reeksen, afgeleid uit de reeks} $\sum\frac{\mu(m)}{m}$. Koninglijke Akademie van Wetenschappen te Amsterdam, Verslag van de gewone Vergaderingen der wis- en natuurkundige Afdeeling, vol. 12, pp. 432--439; 1904.}

\BEntry{Kluyver-7}{7.}{\emph{Series derived from the series} $\sum\frac{\mu(m)}{m}$. [Translation of \textbf{6.}] Koninglijke Akademie van Wetenschappen te Amsterdam, Proceedings of the Section of Sciences, vol. 6, pp. 305--312; 1904.}

\AHead{Knopp, K.}

\BEntry{Knopp-1}{1.}{\emph{Grenzwerte von Reihen bei der Annäherung an die Konvergenzgrenze.} Inaugural dissertation, 50 pp. Berlin; 1907.}

\AHead{Von Koch, H.}

\BEntry{VonKoch-1}{1.}{\emph{Sur la détermination du nombre des nombres premiers inférieurs à une quantité donnée.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 118, pp. 850--853; 1894.}

\BEntry{VonKoch-2}{2.}{\emph{Sur la distribution des nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 130, pp. 1243--1246; 1900.}

\BEntry{VonKoch-3}{\Pg{929}3.}{\emph{Remarques sur les facteurs de Möbius.} Öfversigt af Kongl. Svenska Vetenskaps-Akademiens Förhandlingar, Stockholm, vol. 57, pp. 659--668; 1900--1901.}

\BEntry{VonKoch-4}{4.}{\emph{Sur la distribution des nombres premiers.} Öfversigt af Kongl. Svenska Vetenskaps-Akademiens Förhandlingar, Stockholm, vol. 57, pp. 669--674; 1900--1901.}

\BEntry{VonKoch-5}{5.}{\emph{Sur une méthode de décider si un nombre entier donné est premier ou composé.} Öfversigt af Kongl. Svenska Vetenskaps-Akademiens Förhandlingar, Stockholm, vol. 57, pp. 789--794; 1900--1901.}

\BEntry{VonKoch-6}{6.}{\emph{Sur la distribution des nombres premiers.} Acta Mathematica, vol. 24, pp. 159--182; 1901.}

\BEntry{VonKoch-7}{7.}{\emph{Ueber die Riemann'sche Primzahlfunction.} Mathematische Annalen, vol. 55, pp. 441--464; 1902.}

\BEntry{VonKoch-8}{8.}{\emph{Sur la distribution des nombres premiers.} Compte rendu du deuxième congrès international des mathématiciens tenu à Paris du 6 au 12 août 1900, pp. 195--198. Paris (Gauthier-Villars); 1902.}

\BEntry{VonKoch-9}{9.}{\emph{Sur un théorème concernant les nombres premiers.} Arkiv för matematik, astronomi och fysik, vol. 1, pp. 481--488; 1903--1904}

\AHead{Kraus, L.}

\BEntry{Kraus-1}{1.}{\emph{Důkaz věty, že existuje nekonečně mnoho kmenných čísel} $kp+1$, \emph{je-li} $p$ \emph{kmenné.} Časopis pro pěstování mathematiky a fysiky, vol. 15, pp. 61--62; 1886.}

\AHead{Kronecker, L.}

\BEntry{Kronecker-1}{1.}{\emph{Notiz über Potenzreihen.} Monatsberichte der Königlichen Akademie der Wissenschaften zu Berlin for the year 1878, pp. 53--58; 1879.}

\BEntry{Kronecker-2}{2.}{\emph{Über die Irreductibilität von Gleichungen.} a) Monatsberichte der Königlichen Akademie der Wissenschaften zu Berlin for the year 1880, pp. 155--162; 1881. b) Werke, vol. 2, pp. 83--93; 1897.}

\BEntry{Kronecker-3}{3.}{\emph{Vorlesungen über die Theorie der einfachen und der vielfachen Integrale.} Edited by E. Netto. Leipzig (Teubner); 1894.}

\BEntry{Kronecker-4}{4.}{\emph{Vorlesungen über Zahlentheorie.} vol. 1, edited by K. Hensel. Leipzig (Teubner); 1901.}

\AHead{Kulik, J. P.}

\BEntry{Kulik-1}{1.}{\emph{Über die Bestimmung der Anzahl der Primzahlen unterhalb einer gegebenen Zahl.} Abhandlungen der königlichen böhmischen Gesellschaft der Wissenschaften, ser. 5, vol. 2, part 1, pp. 17--18; 1843.}

\AHead{Kummer, E.}

\BEntry{Kummer-1}{1.}{\emph{Neuer elementarer Beweis des Satzes, dass die Anzahl aller Primzahlen eine unendliche ist.} Monatsberichte der Königlichen Akademie der Wissenschaften zu Berlin for the year 1878, pp. 777--778; 1879.}

\AHead{\Pg{930}Van Laar, J. J.}

\BEntry{VanLaar-1}{1.}{\emph{Over het aantal ondeelbare getallen beneden een willekeurig getal. Bepaling eener benedenste grens.} Nieuw Archief voor Wiskunde, ser. 1, vol. 16, pp. 209--214; 1889.}

\AHead{Lachtin, L. K.}

\BEntry{Lachtin-1}{1.}{\emph{Über einen empirischen von I. M. Perwuschin gefundenen zahlentheoretischen Satz.} Mathematische Sammlung, published by the Mathematical Society in Moscow, vol. 16, pp. 460--468; 1892. [In Russian.]}

\AHead{Laeng, F.}

\BEntry{Laeng-1}{1.}{\emph{Nombres entiers} $N$ \emph{jouissant de cette propriété que les} $\varphi(N)$ \emph{nombres premiers à} $N$ \emph{et non supérieurs à} $N$ \emph{soient tous des nombres premiers.} [Answer to question 1656 by de Rocquigny.] L'Intermédiaire des Mathématiciens, vol. 7, pp. 253--254; 1900.}

\AHead{Lafay, A.}

\BEntry{Lafay-1}{1.}{\emph{Note sur la série} $\sum\limits_{1}^{\infty}\frac{1}{n^s}$. Annales de la Faculté des Sciences de Toulouse, ser. 1, vol. 6, part I, 6 pp.; 1892.}

\AHead{Landau, E.}

\BEntry{Landau-1}{1.}{\emph{Neuer Beweis der Gleichung} $\sum\limits_{k=1}^{\infty}\frac{\mu(k)}{k}=0$. Inaugural dissertation, 16 pp. Berlin; 1899.}

\BEntry{Landau-2}{2.}{\emph{Contribution à la théorie de la fonction} $\zeta(s)$ de Riemann. Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 129, pp. 812--815; 1899.}

\BEntry{Landau-3}{3.}{\emph{Sur quelques problèmes relatifs à la distribution des nombres premiers.} Bulletin de la Société mathématique de France, vol. 28, pp. 25--38; 1900.}

\BEntry{Landau-4}{4.}{\emph{Ueber die zahlentheoretische Function} $\varphi(n)$ \emph{und ihre Beziehung zum Goldbachschen Satz.} Nachrichten der Königlichen Gesellschaft der Wissenschaften zu Göttingen, mathematisch-physikalische Klasse, year 1900, pp. 177--186.}

\BEntry{Landau-5}{5.}{\emph{Über einen zahlentheoretischen Satz.} Archiv der Mathematik und Physik, ser. 3, vol. 1, pp. 138--142; 1901.}

\BEntry{Landau-6}{6.}{\emph{Ueber die asymptotischen Werthe einiger zahlentheoretischer Functionen.} Mathematische Annalen, vol. 54, pp. 570--591; 1901.}

\BEntry{Landau-7}{7.}{\emph{Ueber die mittlere Anzahl der Zerlegungen aller Zahlen von 1 bis} $x$ \emph{in drei Factoren.} Mathematische Annalen, vol. 54, pp. 592--601; 1901.}

\BEntry{Landau-8}{8.}{\emph{Solutions de questions proposées.} 1075. Nouvelles Annales de Mathématiques, ser. 4, vol. 1, pp. 281--282; 1901.}

\BEntry{Landau-9}{\Pg{931}9.}{\emph{Ueber die zu einem algebraischen Zahlkörper gehörige Zetafunction und die Ausdehnung der Tschebyschefschen Primzahlentheorie auf das Problem der Vertheilung der Primideale.} Journal für die reine und angewandte Mathematik, vol. 125, pp. 64--188; 1903.}

\BEntry{Landau-10}{10.}{\emph{Neuer Beweis des Primzahlsatzes und Beweis des Primidealsatzes.} Mathematische Annalen, vol. 56, pp. 645--670; 1903.}

\BEntry{Landau-11}{11.}{\emph{Über den Verlauf der zahlentheoretischen Funktion} $\varphi(x)$. Archiv der Mathematik und Physik, ser. 3, vol. 5, pp. 86--91; 1903.}

\BEntry{Landau-12}{12.}{\emph{Über die Maximalordnung der Permutationen gegebenen Grades.} Archiv der Mathematik und Physik, ser. 3, vol. 5, pp. 92--103; 1903.}

\BEntry{Landau-13}{13.}{\emph{Über die Primzahlen einer arithmetischen Progression.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Klasse, vol. 112, section 2a, pp. 493--535; 1903.}

\BEntry{Landau-14}{14.}{\emph{Über die zahlentheoretische Funktion} $\mu(k)$. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Klasse, vol. 112, section 2a, pp. 537--570; 1903.}

\BEntry{Landau-15}{15.}{\emph{Eine Anwendung des Eisensteinschen Satzes auf die Theorie der Gaussschen Differentialgleichung.} Journal für die reine und angewandte Mathematik, vol. 127, pp. 92--102; 1904.}

\BEntry{Landau-16}{16.}{\emph{Über eine Darstellung der Anzahl der \Example{62}Idealklassen eines algebraischen Körpers durch eine unendliche Reihe.} Journal für die reine und angewandte Mathematik, vol. 127, pp. 167--174; 1904.}

\BEntry{Landau-17}{17.}{\emph{Bemerkungen zu Herrn D. N. Lehmer’s Abhandlung in Bd. 22 dieses Journals, S. 293--335.} American Journal of Mathematics, vol. 26, pp. 209--222; 1904.}

\BEntry{Landau-18}{18.}{\emph{Bemerkungen zu der Abhandlung von Herrn Kluyver auf S. 432--439 des Bandes XII, „Reeksen, afgeleid uit de reeks} $\sum\frac{\mu(m)}{m}$“. Koninglijke Akademie van Wetenschappen te Amsterdam, Verslag van de gewone Vergaderingen der wis- en natuurkundige Afdeeling, vol. 13, pp. 71--83; 1905.}

\BEntry{Landau-19}{19.}{\emph{Remarks on the paper of Mr. Kluyver on page 305 of Vol. VI: “Series derived from the series} $\sum\frac{\mu(m)}{m}$”. [Translation of \textbf{18.}] Koninglijke Akademie van Wetenschappen te Amsterdam, Proceedings of the Section of Sciences, vol. 7, pp. 66--77; 1905.}

\BEntry{Landau-20}{20.}{\emph{Sur quelques inégalités dans la théorie de la fonction} $\zeta(s)$ de Riemann. Bulletin de la Société mathématique de France, vol. 33, pp. 229--241; 1905.}

\BEntry{Landau-21}{21.}{\emph{Über einen Satz von Tschebyschef.} Mathematische Annalen, vol. 61, 527--550; 1905.}

\BEntry{Landau-22}{\Pg{932}22.}{\emph{Über einen Satz von Herrn Phragmén.} Acta Mathematica, vol. 30, pp. 195--201; 1906.}

\BEntry{Landau-23}{23.}{\emph{Über das Nichtverschwinden einer Dirichletschen Reihe.} Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften, Berlin, year 1906, pp. 314--320.}

\BEntry{Landau-24}{24.}{\emph{Sur une inégalité de M. Hadamard.} Nouvelles Annales de Mathématiques, ser. 4, vol. 6, pp. 135--140; 1906.}

\BEntry{Landau-25}{25.}{\emph{Über den Zusammenhang einiger neuerer Sätze der analytischen Zahlentheorie.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Klasse, vol. 115, section 2a, pp. 589--632; 1906.}

\BEntry{Landau-26}{26.}{\emph{Euler und die Funktionalgleichung der Riemannschen Zetafunktion.} Bibliotheca Mathematica, ser. 3, vol. 7, pp. 69--79; 1906--1907.}

\BEntry{Landau-27}{27.}{\emph{Über die Grundlagen der Theorie der Fakultätenreihen.} Sitzungsberichte der mathematisch-physikalischen Klasse der Königlich Bayerischen Akademie der Wissenschaften, vol. 36, pp. 151--218; 1907.}

\BEntry{Landau-28}{28.}{\emph{Über die Verteilung der Primideale in den Idealklassen eines algebraischen Zahlkörpers.} Mathematische Annalen, vol. 63, pp. 145--204; 1907.}

\BEntry{Landau-29}{29.}{\emph{Über die Konvergenz einiger Klassen von unendlichen Reihen am Rande des Konvergenzgebietes.} Monatshefte für Mathematik und Physik, vol. 18, pp. 8--28; 1907.}

\BEntry{Landau-30}{30.}{\emph{Der Integrallogarithmus und die Zahlentheorie. Bemerkungen zu dem gleichnamigen § 39 in Herrn Nielsen’s «Theorie des Integrallogarithmus und verwandter Transzendenten».} Rendiconti del Circolo Matematico di Palermo, vol. 23, pp. 126--129; 1907.}

\BEntry{Landau-31}{31.}{\emph{Über einen Konvergenzsatz des Herrn Phragmén.} Arkiv för matematik, astronomi och fysik, vol. 3, No. 17, 10 pp.; 1907.}

\BEntry{Landau-32}{32.}{\emph{Bemerkungen zu einer Arbeit des Herrn V. Furlan.} Rendiconti del Circolo Matematico di Palermo, vol. 23, pp. 367--373; 1907.}

\BEntry{Landau-33}{33.}{\emph{Über die Multiplikation Dirichlet’scher Reihen.} Rendiconti del Circolo Matematico di Palermo, vol. 24, pp. 81--160; 1907.}

\BEntry{Landau-34}{34.}{\emph{Beiträge zur analytischen Zahlentheorie.} Rendiconti del Circolo Matematico di Palermo, vol. 26, pp. 169--302; 1908.}

\BEntry{Landau-35}{35.}{\emph{Neuer Beweis der Riemannschen Primzahlformel.} Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften, Berlin, year 1908, pp. 737--745.}

\BEntry{Landau-36}{36.}{\emph{Zwei neue Herleitungen für die asymptotische Anzahl der Primzahlen unter einer gegebenen Grenze.} Sitzungsberichte der Königlich Preußischen Akademie der Wissenschaften, Berlin, year 1908, pp. 746--764.}

\BEntry{Landau-37}{37.}{\emph{Über eine Anwendung der Primzahltheorie auf das Waringsche Problem in der elementaren Zahlentheorie.} Mathematische Annalen, vol. 66, pp. 102--105; 1909.}

\BEntry{Landau-38}{\Pg{933}38.}{\emph{Über die Einteilung der positiven ganzen Zahlen in vier Klassen nach der Mindestzahl der zu ihrer additiven Zusammensetzung erforderlichen Quadrate.} Archiv der Mathematik und Physik, ser. 3, vol. 13, pp. 305--312; 1908.}

\BEntry{Landau-39}{39.}{\emph{Über einen Grenzwertsatz.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Klasse, vol. 117, section 2a, pp. 1089--1094; 1908.}

\BEntry{Landau-40}{40.}{\emph{Über die Primzahlen in einer arithmetischen Progression und die Primideale in einer Idealklasse.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Klasse, vol. 117, section 2a, pp. 1095--1107; 1908.}

\BEntry{Landau-41}{41.}{\emph{Nouvelle démonstration pour la formule de Riemann sur le nombre des nombres premiers inférieurs à une limite donnée, et démonstration d’une formule plus générale pour le cas des nombres premiers d’une progression arithmétique.} Annales scientifiques de l’École Normale supérieure, ser. 3, vol. 25, pp. 399--442; 1908.}

\BEntry{Landau-42}{42.}{\emph{Neue Beiträge zur analytischen Zahlentheorie.} Rendiconti del Circolo Matematico di Palermo, vol. 27, pp. 46--58; 1909.}

\BEntry{Landau-43}{43.}{\emph{Lösung des Lehmer’schen Problems.} American Journal of Mathematics\Sic{56}, vol. 31, pp. 86--102; 1909.}

\BEntry{Landau-44}{44.}{\emph{Über die Verteilung der Nullstellen der Riemannschen Zetafunktion und einer Klasse verwandter Funktionen.} Mathematische Annalen, vol. 66, pp. 419--445; 1909.}

\BEntry{Landau-45}{45.}{\emph{Bemerkung zu meinem Aufsatze: Über die Grundlagen der Theorie der Fakultätenreihen.} Sitzungsberichte der mathematisch-physikalischen Klasse der Königlich Bayerischen Akademie der Wissenschaften, year 1909, 4 pp.}

\BEntry{Landau-46}{46.}{\emph{Über das Konvergenzproblem der Dirichlet’schen Reihen.} Rendiconti del Circolo Matematico di Palermo, vol. 28, pp. 113--151; 1909.}

\AHead{Laurent, H.}

\BEntry{Laurent-1}{1.}{\emph{Sur la théorie des nombres premiers.} Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. 126, pp. 809--810; 1898.}

\BEntry{Laurent-2}{2.}{\emph{Sur les nombres premiers.} Nouvelles Annales de Mathématiques, ser. 3, vol. 18, pp. 234--241; 1899.}

\BEntry{Laurent-3}{3.}{\emph{Théorie des nombres ordinaires et algébriques.} Paris (Naud); 1904.}

\AHead{Le Besgue, V.-A.}

\BEntry{LeBesgue-1}{1.}{\emph{Théorèmes nouveaux sur l’équation indéterminée} $x^5+y^5=az^5$. Journal de Mathématiques pures et appliquées, ser. 1, vol. 8, pp. 49--70; 1843.}

\BEntry{LeBesgue-2}{\Pg{934}2.}{\emph{Remarques diverses sur les nombres premiers.} Nouvelles Annales de Mathématiques, ser. 1, vol. 15, pp. 130--134 and pp. 236--239; 1856.}

\BEntry{LeBesgue-3}{3.}{\emph{Exercices d’analyse numérique.} Paris (Leiber et Faraguet); 1859.}

\BEntry{LeBesgue-4}{4.}{\emph{Arithmologie élémentaire --- Application à l’algèbre.} Nouvelles Annales de Mathématiques, ser. 2, vol. 1, pp. 219--227, 254--266 and 405--413; 1862.}

\AHead{Lebon, E.}

\BEntry{Lebon-1}{1.}{\emph{Sur le nombre des nombres premiers de 1 à} $\mathrm{N}$. Rendiconti del Circolo Matematico di Palermo, vol. 18, pp. 260--268; 1904.}

\BEntry{Lebon-2}{2.}{\emph{Sur la somme des nombres premiers de 1 à} $\mathrm{N}$. Rendiconti del Circolo Matematico di Palermo, vol. 18, pp. 269--272; 1904.}

\BEntry{Lebon-3}{3.}{1\textsuperscript{0} \emph{Sur le nombre des nombres premiers de 1 à\Sic{57}} $\mathrm{N}$; 2\textsuperscript{0} \emph{Sur la somme des nombres premiers de 1 à} $\mathrm{N}$. Comptes rendus du congrès des sociétés savantes de Paris et des départements tenu à Paris en 1904. Section des Sciences, pp. 2--4; 1904.}

\BEntry{Lebon-4}{4.}{\emph{Sur le nombre des nombres premiers de 1 à} $\mathrm{N}$. Association Française pour l’avancement des sciences. Compte rendu de la 33\textsuperscript{e} session (Grenoble; 1904), pp. 171--181; 1905.}

\BEntry{Lebon-5}{5.}{\emph{Sobre el número de números primos, desde 1 hasta} $\mathrm{N}$. Gaceta de Matemáticas, vol. 3, pp. 160--164; 1905.}

\BEntry{Lebon-6}{6.}{\emph{Sur le nombre des nombres premiers de 1 à} $\mathrm{N}$. Comptes rendus du congrès des sociétés savantes de Paris et des départements tenu à Alger en 1905. Section des Sciences, pp. 29--31; 1905.}

\BEntry{Lebon-7}{7.}{\emph{Sur le nombre des nombres premiers de 1 à} $\mathrm{N}$. Association Française pour l’avancement des sciences. Compte rendu de la 34\textsuperscript{e} session (Cherbourg; 1905), pp. 8--20; 1906.}

\AHead{Lefébure, A.}

\BEntry{Lefebure-1}{1.}{\emph{Sur la composition de polynômes algébriques qui n’admettent que des diviseurs premiers d’une forme déterminée.} Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. 98, pp. 293--294; 1884.}

\BEntry{Lefebure-2}{2.}{\emph{Sur la composition de polynômes qui n’admettent que des diviseurs premiers d’une forme déterminée.} Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Paris, vol. 98, pp. 413--416; 1884.}

\BEntry{Lefebure-3}{3.}{\emph{Mémoire sur la composition de polynômes entiers qui n’admettent que des diviseurs premiers d’une forme déterminée.} Annales scientifiques de l’École normale supérieure, ser. 3, vol. 1, pp. 389--404 and ser. 3, vol. 2, pp. 113--122; 1884 and 1885.}

\AHead{Legendre, A.-M.}

\BEntry{Legendre-1}{1.}{\emph{Recherches d’Analyse indéterminée.} Histoire de l’Académie Royale des Sciences, Paris, year 1785, pp. 465--559; 1788.}

\BEntry{Legendre-2}{\Pg{935}2.}{\emph{Essai sur la théorie des nombres.} a) 1st ed. Paris (Duprat); 1798. b) 2nd ed. Paris (Courcier); 1808.}

\BEntry{Legendre-3}{3.}{\emph{Versuch über die Theorie der Zahlen.} [Translation of the first part of \textbf{2}b), by M. Creizenach.] Frankfurt a. M. (Sauerländer); 1829.}

\BEntry{Legendre-4}{4.}{\emph{Théorie des nombres.} 2 vols. a) [3rd ed. of \textbf{2.}] Paris (Didot); 1830. b) Facsimile reprint [4th ed. of \textbf{2}]. Paris (Hermann); 1900.}

\BEntry{Legendre-5}{5.}{Zahlentheorie. [Translation of \textbf{4}, by H. Maser.] Leipzig (Teubner), 2 vols. a) 1st ed.; 1886. b) 2nd ed.; 1893.}

\AHead{Lehmer, D. N.}

\BEntry{Lehmer-1}{1.}{\emph{Asymptotic Evaluation of certain Totient Sums.} a) American Journal of Mathematics, vol. 22, pp. 293--335; 1900. b) Dissertation, 45 pp. Chicago; 1900.}

\AHead{Lerch, M.}

\BEntry{Lerch-1}{1.}{\emph{Note sur la fonction} $\mathfrak{K}(w, x, s) = \sum\limits_{k=0}^{\infty} \frac{e^{2k\pi ix}}{(w+k)^s}$. Acta Mathematica, vol. 11, pp. 19--24; 1887--1888.}

\BEntry{Lerch-2}{2.}{\emph{Sur certains développements en séries trigonométriques.} Annales de la Faculté des Sciences de Toulouse, ser. 1, vol. 3, part C, 11 pp.; 1889.}

\BEntry{Lerch-3}{3.}{\emph{Základové theorie Malmsténovských řad.} Rozpravy české akademie císaře Františka Josefa pro vědy, slovesnost a umění, 2nd class, vol. 1, No. 27, 70 pp.; 1892.}

\BEntry{Lerch-4}{4.}{\emph{Sur un théorème de Kronecker.} Věstník královské české společnosti náuk, třída mathematicko-přírodovědecká, year 1893, No. 9, 17 pp.}

\BEntry{Lerch-5}{5.}{\emph{Sur une fonction transcendante.} Věstník královské české společnosti náuk, třída mathematicko-přírodovědecká, year 1893, No. 24, 7 pp.}

\BEntry{Lerch-6}{6.}{\emph{Sur deux transcendantes considérées par Legendre.} Věstník královské české společnosti náuk, třída mathematicko-přírodovědecká, year 1893, No. 25, 5 pp.}

\BEntry{Lerch-7}{7.}{\emph{Studie v oboru Malmsténovských řad a invariantů forem kvadratických.} Rozpravy české akademie císaře Františka Josefa pro vědy, slovesnost a umění, 2nd class, vol. 2, No. 4, 12 pp.; 1893.}

\BEntry{Lerch-8}{8.}{\emph{Další studie v oboru Malmsténovských řad.} Rozpravy české akademie císaře Františka Josefa pro vědy, slovesnost a umění, 2nd class, vol. 3, No. 28, 63 pp.; 1894.}

\BEntry{Lerch-9}{9.}{\emph{Příspěvky k theorii funkcí elliptických, nekonečných řad a integrálů omezených (Pokračování).} Rozpravy české akademie císaře Františka Josefa pro vědy, slovesnost a umění, 2nd class, vol. 4, No. 1, 55 pp.; 1895.}

\BEntry{Lerch-10}{10.}{\emph{Sur une intégrale définie qui représente la fonction} $\zeta(s)$ de Riemann. Mathematical Papers read at the International Mathematical Congress held in Connection with the World's Columbian Exposition Chicago 1893, pp. 165--166. New York (Macmillan and Co.); 1896.}

\BEntry{Lerch-11}{\Pg{936}11.}{\emph{Různé výsledky v theorii funkce gamma.} Rozpravy české akademie císaře Františka Josefa pro vědy, slovesnost a umění, 2nd class, vol. 5, No. 14, 37 pp.; 1896.}

\BEntry{Lerch-12}{12.}{\emph{O Abelovské transformaci trigonometrických řad.} Rozpravy české akademie císaře Františka Josefa pro vědy, slovesnost a umění, 2nd class, vol. 5, No. 24, 5 pp.; 1896.}

\BEntry{Lerch-13}{13.}{\emph{Sur quelques formules concernant les fonctions elliptiques et les intégrales Eulériennes.} Věstník královské české společnosti náuk, třída mathematicko-přírodovědecká, year 1897, No. 28, 11 pp.}

\BEntry{Lerch-14}{14.}{\emph{Sur quelques propriétés d'une transcendante uniforme.} Compte rendu du quatrième Congrès scientifique international des catholiques tenu à Fribourg (Suisse) du 16 au 20 août 1897. Septième section. Sciences mathématiques, physiques et naturelles. Fribourg (Œuvre de Saint-Paul), pp. 58--69; 1898.}

\BEntry{Lerch-15}{15.}{\emph{Formule pour le calcul rapide d'un certain potentiel.} Journal de Mathématiques pures et appliquées, ser. 5, vol. 5, pp. 427--433; 1899.}

\BEntry{Lerch-16}{16.}{\emph{Theorie funkce gamma.} Věstník české akademie císaře Františka Josefa pro vědy, slovesnost a umění, vol. 8, pp. 308--324; 1899.}

\BEntry{Lerch-17}{17.}{\emph{O některých konstantách z theorie harmonických řad.} Rozpravy české akademie císaře Františka Josefa pro vědy, slovesnost a umění, 2nd class, vol. 8, No. 35, 9 pp.; 1899.}

\BEntry{Lerch-18}{18.}{\emph{Rychle konvergentní vyjádření některých limit.} Rozpravy české akademie císaře Františka Josefa pro vědy, slovesnost a umění\Sic{58}, 2nd class, vol. 8, No. 36, 9 pp.; 1899.}

\BEntry{Lerch-19}{19.}{\emph{Uwagi o równaniu Gaussa w teoryi funkcyi gamma.} Prace matematyczno-fizyczne, vol. 10, pp. 1--7 and 269--270; 1899.}

\BEntry{Lerch-20}{20.}{\emph{Sur les séries de Dirichlet.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 128, pp. 1310--1311; 1899.}

\BEntry{Lerch-21}{21.}{\emph{Sur la fonction} $\zeta(s)$ \emph{pour les valeurs impaires de l'argument.} Jornal de Sciencias Mathematicas e Astronomicas, vol. 14, pp. 65--69; 1901.}

\BEntry{Lerch-22}{22.}{\emph{Sur la formule fondamentale de Dirichlet qui sert à déterminer le nombre des classes de formes quadratiques binaires définies.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 135, pp. 1314--1315; 1902.}

\BEntry{Lerch-23}{23.}{\emph{Sur le nombre des classes de formes quadratiques binaires d'un discriminant positif fondamental.} Journal de Mathématiques pures et appliquées, ser. 5, vol. 9, pp. 377--401; 1903.}

\BEntry{Lerch-24}{24.}{\emph{De la fonction} $\zeta(s)$. [Answer to questions 2712 and 2713 by Williot.] L'Intermédiaire des Mathématiciens, vol. 11, pp. 108--109; 1904.}

\BEntry{Lerch-25}{25.}{Identité. [Answer to question 1069 by Rosace.] L'Intermédiaire des Mathématiciens, vol. 14, pp. 177--178; 1907.}

\BEntry{Lerch-26}{26.}{\emph{Bemerkungen über eine Formel aus der Theorie der unvollständigen Gammafunktion und des Integrallogarithmus.} Archiv der Mathematik und Physik, ser. 3, vol. 11, pp. 42--51; 1907.}

\BEntry{Lerch-27}{\Pg{937}27.}{\emph{Sur une application de la théorie de la fonction} $R(w, s) = \sum\limits_{\nu=0}^{\infty} \frac{1}{(w+\nu)^s}$. Annaes Scientificos da Academia Polytechnica do Porto, vol. 2, pp. 193--197; 1907.}

\AHead{Levi-Civita, T.}

\BEntry{LeviCivita-1}{1.}{\emph{Di una espressione\Sic{59} analitica atta a rappresentare il numero dei numeri primi compresi in un determinato intervallo.} Atti della Reale Accademia dei Lincei. Rendiconti. Classe di scienze fisiche, matematiche e naturali, ser. 5, vol. 4, Sem. 1, pp. 303--309; 1895.}

\AHead{Lévy, P.}

\BEntry{Levy-1}{1.}{\emph{Sur la densité des nombres premiers inférieurs à une grandeur donnée.} Nouvelles Annales de Mathématiques, ser. 4, vol. 6, pp. 385--392; 1906.}

\AHead{Lewicki, W.}

\BEntry{Lewicki-1}{1.}{\emph{O miejscach zerowych funkcyi} $\zeta(s)$. Wiadomości matematyczne, vol. 8, pp. 59--62; 1904.}

\BEntry{Lewicki-2}{2.}{\emph{Über die Nullpunkte der} $\zeta$-Funktion. Sammelschrift der mathematisch-naturwissenschaftlich-ärztlichen Section der Ševčenko-Gesellschaft der Wissenschaften in Lemberg, vol. 10, No. 3, 3 pp.; 1905. [In Ruthenian.]}

\AHead{Libri, G.}

\BEntry{Libri-1}{1.}{\emph{Mémoire sur la théorie des nombres.} a) Journal für die reine und angewandte Mathematik, vol. 9, pp. 54--80, 169--188 and 261--276; 1832. b) Mémoires présentés par divers Savants à l'Académie Royale des Sciences de l'Institut de France, vol. 5, pp. 1--75; 1838.}

\AHead{Lietzmann, W.}

\BEntry{Lietzmann-1}{1.}{\emph{Der Zusammenhang der Tschebyscheffschen Primzahltheorie mit der modernen analytischen Zahlentheorie.} Mathematisch-naturwissenschaftliche Blätter, vol. 4, pp. 153--156, 188--190 and 201 to 205; 1907.}

\AHead{Lindelöf, E.}

\BEntry{Lindelof-1}{1.}{\emph{Mémoire sur la théorie des fonctions entières de genre fini.} Acta societatis scientiarum fennicae, vol. 31, No. 1, 79 pp.; 1903.}

\BEntry{Lindelof-2}{2.}{\emph{Quelques applications d'une formule sommatoire générale.} Acta societatis scientiarum fennicae, vol. 31, No. 3, 46 pp.; 1903.}

\BEntry{Lindelof-3}{3.}{\emph{Sur une formule sommatoire générale.} Acta Mathematica, vol. 27, pp. 305--311; 1903.}

\BEntry{Lindelof-4}{4.}{\emph{Le calcul des résidus et ses applications à la théorie des fonctions.} Paris (Gauthier-Villars); 1905.}

\BEntry{Lindelof-5}{\Pg{938}5.}{\emph{Quelques remarques sur la croissance de la fonction} $\zeta(s)$. Bulletin des Sciences mathématiques, ser. 2, vol. 32, part 1, pp. 341--356; 1908.}

\BEntry{Lindelof-6}{6.}{\emph{Mémoire sur certaines inégalités dans la théorie des fonctions monogènes et sur quelques propriétés nouvelles de ces fonctions dans le voisinage d'un point singulier essentiel.} Acta societatis scientiarum fennicae, vol. 35, No. 7, 35 pp.; 1909.}

\AHead{Lionnet, F.-J.}

\BEntry{Lionnet-1}{1.}{\emph{Question 1075.} Nouvelles Annales de Mathématiques, ser. 2, vol. 11, p. 190; 1872.}

\AHead{Liouville, J.}

\BEntry{Liouville-1}{1.}{\emph{Sur l'expression} $\varphi(n)$, \emph{qui marque combien la suite} $1, 2, 3, \ldots, n$ \emph{contient de nombres premiers à} $n$. Journal de Mathématiques pures et appliquées, ser. 2, vol. 2, pp. 110--112; 1857.}

\BEntry{Liouville-2}{2.}{\emph{Sur quelques fonctions numériques.} Journal de Mathématiques pures et appliquées, ser. 2, vol. 2, pp. 141--144, 244--248, 377--384 and 425--432; 1857.}

\BEntry{Liouville-3}{3.}{\emph{Sur quelques séries et produits infinis.} Journal de Mathématiques pures et appliquées, ser. 2, vol. 2, pp. 433--440; 1857.}

\AHead{Lipschitz, R.}

\BEntry{Lipschitz-1}{1.}{\emph{Untersuchung einer aus vier Elementen gebildeten Reihe.} Journal für die reine und angewandte Mathematik, vol. 54, pp. 313--328; 1857.}

\BEntry{Lipschitz-2}{2.}{\emph{Sur des séries relatives à la théorie des nombres.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 89, pp. 948--950 and 985--987; 1879.}

\BEntry{Lipschitz-3}{3.}{\emph{Sur une Communication de M. de Jonquières relative aux nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 95, pp. 1344--1346 and vol. 96, pp. 58--61; 1882 and 1883.}

\BEntry{Lipschitz-4}{4.}{\emph{Addition à une Note sur les nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 96, pp. 114--115; 1883.}

\BEntry{Lipschitz-5}{5.}{\emph{Application d'une méthode donnée par Legendre.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 96, pp. 327--329; 1883.}

\BEntry{Lipschitz-6}{6.}{\emph{Beiträge zur Kenntniss der Bernouillischen} (sic!) Zahlen. Journal für die reine und angewandte Mathematik, vol. 96, pp. 1--16; 1884.}

\BEntry{Lipschitz-7}{7.}{\emph{Untersuchungen der Eigenschaften einer Gattung von unendlichen Reihen.} Journal für die reine und angewandte Mathematik, vol. 105, pp. 127--156; 1889.}

\BEntry{Lipschitz-8}{8.}{\emph{Bemerkung zu dem Aufsatze: Untersuchung der Eigenschaften einer Gattung von unendlichen Reihen.} Journal für die reine und angewandte Mathematik, vol. 106, pp. 27--29; 1890.}

\AHead{\Pg{939}Littlewood, J. E.}

\BEntry{Littlewood-1}{1.}{\emph{On the Dirichlet Series and Asymptotic Expansions of Integral Functions of the Zero Order.} Proceedings of the London Mathematical Society, ser. 2, vol. 7, pp. 209--262; 1909.}

\AHead{Lorenz, L.}

\BEntry{Lorenz-1}{1.}{Om Primtalrækken. Tidsskrift for Mathematik, ser. 4, vol. 2, pp. 1--3; 1878.}

\BEntry{Lorenz-2}{2.}{\emph{Analytiske Undersøgelser over Primtalmængderne.} Det Kongelige Danske Videnskabernes Selskabs Skrifter, naturvidenskabelig og mathematisk Afdeling, ser. 6, vol. 5, pp. 427--450; 1889--1891.}

\AHead{Lucas, E.}

\BEntry{Lucas-1}{1.}{\emph{Note sur l'application des séries récurrentes à la recherche de la loi de distribution des nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 82, pp. 165--167; 1876.}

\AHead{Lugli, A.}

\BEntry{Lugli-1}{1.}{\emph{Sul numero dei numeri primi da 1 ad $n$.} Giornale di Matematiche, vol. 26, pp. 86--95; 1888.}

\AHead{Maillet, E.}

\BEntry{Maillet-1}{1.}{\emph{Nombres entiers $N$ jouissant de cette propriété que les $\varphi(N)$ nombres premiers à $N$ et non supérieurs à $N$ soient tous des nombres premiers.} [Answer to question 1656 by de Rocquigny.] L'Intermédiaire des Mathématiciens, vol. 7, p. 254; 1900.}

\AHead{Majol, E.-A.}

\BEntry{Majol-1}{1.}{\emph{Question 1814.} L'Intermédiaire des Mathématiciens, vol. 7, pp. 122--123; 1900.}

\AHead{Malmstén, C. J.}

\BEntry{Malmsten-1}{1.}{\emph{Specimen analyticum, theoremata quaedam nova de integralibus definitis, summatione serierum earumque in alias series transformatione exhibens.} Dissertation, 84 pp. Upsala; 1842.}

\BEntry{Malmsten-2}{2.}{\emph{De integralibus quibusdam definitis, seriebusque infinitis.} Journal für die reine und angewandte Mathematik, vol. 38, pp. 1--39; 1849.}

\AHead{Von Mangoldt, H.}

\BEntry{VonMangoldt-1}{1.}{\emph{Auszug aus einer Arbeit unter dem Titel: Zu Riemann's Abhandlung „Über die Anzahl der Primzahlen unter einer gegebenen Grösse“.} a) Sitzungsberichte der Königlich Preussischen Akademie der Wissenschaften zu Berlin, year 1894, pp. 883--896. b) Mathematische und naturwissenschaftliche Mittheilungen aus den Sitzungsberichten der Königlich Preussischen Akademie der Wissenschaften zu Berlin, year 1894, pp. 337--350.}

\BEntry{VonMangoldt-2}{\Pg{940}2.}{\emph{Zu Riemanns Abhandlung „Ueber die Anzahl der Primzahlen unter einer gegebenen Grösse“.} Journal für die reine und angewandte Mathematik, vol. 114, pp. 255--305; 1895.}

\BEntry{VonMangoldt-3}{3.}{\emph{Extrait d'un travail intitulé Sur le Mémoire de Riemann relatif au nombre des nombres premiers inférieurs à une grandeur donnée.} [Translation of \textbf{1}, by L. Laugel.] Annales scientifiques de l'École Normale supérieure, ser. 3, vol. 13, pp. 61--78; 1896.}

\BEntry{VonMangoldt-4}{4.}{Beweis der Gleichung $\sum\limits_{k=1}^{\infty}\frac{\mu(k)}{k}=0$. a) Sitzungsberichte der Königlich Preussischen Akademie der Wissenschaften zu Berlin, year 1897, pp. 835--852. b) Mathematische und naturwissenschaftliche Mittheilungen aus den Sitzungsberichten der Königlich Preussischen Akademie der Wissenschaften zu Berlin, year 1897, pp. 493--510.}

\BEntry{VonMangoldt-5}{5.}{\emph{Démonstration de l'équation} $\sum\limits_{k=1}^{\infty}\frac{\mu(k)}{k}=0$. [Translation of \textbf{4}, by L. Laugel.] Annales scientifiques de l'École Normale supérieure, ser. 3, vol. 15, pp. 431--454; 1898.}

\BEntry{VonMangoldt-6}{6.}{\emph{Ueber eine Anwendung der Riemannschen Formel für die Anzahl der Primzahlen unter einer gegebenen Grenze.} Journal für die reine und angewandte Mathematik, vol. 119, pp. 65--71; 1898.}

\BEntry{VonMangoldt-7}{7.}{\emph{Zur Verteilung der Nullstellen der Riemannschen Funktion} $\xi(t)$. Mathematische Annalen, vol. 60, pp. 1--19; 1905.}

\AHead{Mansion, P.}

\BEntry{Mansion-1}{1.}{\emph{Démonstration simplifiée du théorème de Dirichlet sur la progression arithmétique; par Ch.-J. de la Vallée Poussin, professeur d'analyse à l'Université de Louvain. Rapport.} Bulletin de l'Académie royale des Sciences, des Lettres et des Beaux-Arts de Belgique, ser. 3, vol. 31, pp. 19--24; 1896.}

\BEntry{Mansion-2}{2.}{\emph{Rapport sur la quatrième partie des Recherches analytiques sur la théorie des nombres premiers de M. Ch.-J. de la Vallée Poussin\Sic{60}.} Annales de la Société scientifique de Bruxelles, vol. 22, part 1, pp. 1--3; 1898.}

\BEntry{Mansion-3}{3.}{\emph{Sur la fonction $\zeta(s)$ de Riemann et le nombre des nombres premiers inférieurs à une limite donnée; par Ch.-J. de la Vallée Poussin. Rapport.} Bulletin de l'Académie royale des Sciences, des Lettres et des Beaux-Arts de Belgique, ser. 3, vol. 36, pp. 10--21; 1898.}

\AHead{Märcker, E. F.}

\BEntry{Marcker-1}{1.}{Ueber Primzahlen. Journal für die reine und angewandte Mathematik, vol. 20, pp. 350--359; 1840.}

\AHead{\Pg{941}Markoff, A. A. {\normalfont[Markov]}}

\BEntry{Markoff-1}{1.}{\emph{Démonstration d'un théorème de Tchébychef. (Extrait des papiers laissés par l'auteur.)} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 120, pp. 1032--1034; 1895.}

\BEntry{Markoff-2}{2.}{\emph{Über die Primteiler der Zahlen von der Form} $1+4x^2$. Nachrichten der Kaiserlichen Akademie der Wissenschaften zu St. Petersburg, ser. 5, vol. 3, pp. 55--58; 1895. [In Russian.]}

\AHead{Mathews, G. B.}

\BEntry{Mathews-1}{1.}{\emph{Theory of numbers}, vol. 1. Cambridge (Deighton, Bell and Co.); 1892.}

\AHead{Meissel, E.}

\BEntry{Meissel-1}{1.}{\emph{Observationes quaedam in theoria numerorum.} a) Berlin (typis A. G. Haynii), 16 pp.; 1850. b) Journal für die reine und angewandte Mathematik, vol. 48, pp. 301--316; 1854.}

\BEntry{Meissel-2}{2.}{\emph{Beiträge zur Analysis der Zahlen.} Programm der Realschule zu Iserlohn, pp. 1--26; 1866.}

\BEntry{Meissel-3}{3.}{\emph{Ueber die exacte Bestimmung der Primzahlenmenge innerhalb gegebener Grenzen.} Bericht über die Provinzial-Gewerbeschule zu Iserlohn von Michaelis 1868 bis Michaelis 1869, pp. 3--14; 1869.}

\BEntry{Meissel-4}{4.}{\emph{Ueber die Bestimmung der Primzahlmenge innerhalb gegebener Grenzen.} Mathematische Annalen, vol. 2, pp. 636--642; 1870.}

\BEntry{Meissel-5}{5.}{\emph{Berechnung der Menge von Primzahlen, welche innerhalb der ersten Hundert Millionen natürlicher Zahlen vorkommen.} Mathematische Annalen, vol. 3, pp. 523--525; 1871.}

\BEntry{Meissel-6}{6.}{Ueber Primzahlmengen. Mathematische Annalen, vol. 21, p. 304; 1883.}

\BEntry{Meissel-7}{7.}{\emph{Über die relative Menge gewisser Formprimzahlen innerhalb beträchtlicher Zahlenräume.} Jahres-Bericht über die Ober-Realschule in Kiel während des Schuljahres $18^{83}|_{84}$, pp. 1--8; 1884.}

\BEntry{Meissel-8}{8.}{\emph{Berechnung der Menge von Primzahlen, welche innerhalb der ersten Milliarde natürlicher Zahlen vorkommen.} Mathematische Annalen, vol. 25, pp. 251--257; 1885.}

\AHead{Mellin, Hj.}

\BEntry{Mellin-1}{1.}{\emph{Über eine Verallgemeinerung der Riemannschen Function} $\zeta(s)$. Acta societatis scientiarum fennicae, vol. 24, No. 10, 50 pp.; 1899.}

\BEntry{Mellin-2}{2.}{\emph{Eine Formel für den Logarithmus transcendenter Funktionen von endlichem Geschlecht.} Acta societatis scientiarum fennicae, vol. 29, No. 4, 50 pp.; 1900.}

\BEntry{Mellin-3}{3.}{\emph{Eine Formel für den Logarithmus transcendenter Functionen von endlichem Geschlecht.} Acta Mathematica, vol. 25, pp. 165--183; 1902.}

\BEntry{Mellin-4}{4.}{\emph{Die Dirichletschen Reihen, die zahlentheoretischen Funktionen und die unendlichen Produkte von endlichem Geschlecht.} Acta societatis scientiarum fennicae, vol. 31, No. 2, 48 pp.; 1903.}

\BEntry{Mellin-5}{\Pg{942}5.}{\emph{Die Dirichlet'schen Reihen, die zahlentheoretischen Funktionen und die unendlichen Produkte von endlichem Geschlecht.} Acta Mathematica, vol. 28, pp. 37--64; 1904.}

\BEntry{Mellin-6}{6.}{\emph{Grundzüge einer einheitlichen Theorie der Gamma- und der hypergeometrischen Funktionen.} Annales academiae scientiarum fennicae, ser. A, vol. 1, No. 3, 54 pp.; 1909.}

\AHead{Merrifield, C. W.}

\BEntry{Merrifield-1}{1.}{\emph{Question 2536.} The Educational Times and Journal of the College of Preceptors, vol. 20, p. 208; 1868.}

\BEntry{Merrifield-2}{2.}{\emph{Solution of the question 2536.} a) Mathematical questions with their solutions, reprinted from the “Educational Times“, ser. 1, vol. 9, pp. 85--86; 1868. b) The Educational Times and Journal of the College of Preceptors, vol. 21, p. 43; 1869.}

\BEntry{Merrifield-3}{3.}{\emph{The Sums of the Series of Reciprocals of the Prime Numbers and of their Powers.} Proceedings of the Royal Society of London, vol. 33, pp. 4--10; 1882.}

\AHead{Mertens, F.}

\BEntry{Mertens-1}{1.}{\emph{Ueber einige asymptotische Gesetze der Zahlentheorie.} Journal für die reine und angewandte Mathematik, vol. 77, pp. 289--338; 1874.}

\BEntry{Mertens-2}{2.}{\emph{Ein Beitrag zur analytischen Zahlentheorie.} Journal für die reine und angewandte Mathematik, vol. 78, pp. 46--62; 1874.}

\BEntry{Mertens-3}{3.}{\emph{Ueber die Convergenz einer aus Primzahlpotenzen gebildeten unendlichen Reihe.} Nachrichten von der Königlichen Gesellschaft der Wissenschaften und der Georg-Augusts-Universität zu Göttingen, year 1887, pp. 265--269.}

\BEntry{Mertens-4}{4.}{Über Dirichlet'sche Reihen. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 104, section 2 a, pp. 1093--1153; 1895.}

\BEntry{Mertens-5}{5.}{\emph{Über das Nichtverschwinden Dirichlet'scher Reihen mit reellen Gliedern.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 104, section 2 a, pp. 1158--1166; 1895.}

\BEntry{Mertens-6}{6.}{\emph{Ueber Multiplication und Nichtverschwinden Dirichletscher Reihen.} Journal für die reine und angewandte Mathematik, vol. 117, pp. 169--184; 1897.}

\BEntry{Mertens-7}{7.}{\emph{Über Dirichlet's Beweis des Satzes, dass jede unbegrenzte ganzzahlige arithmetische Progression, deren Differenz zu ihren Gliedern theilerfremd ist, unendlich viele Primzahlen enthält.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 106, section 2 a, pp. 254--286; 1897.}

\BEntry{Mertens-8}{\Pg{943}8.}{\emph{Über eine zahlentheoretische Function.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 106, section 2a, pp. 761--830; 1897.}

\BEntry{Mertens-9}{9.}{\emph{Über eine Eigenschaft der Riemann'schen $\zeta$-Function.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 107, section 2a, pp. 1429--1434; 1898.}

\BEntry{Mertens-10}{10.}{\emph{Eine asymptotische Aufgabe.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 108, section 2a, pp. 32--37; 1899.}

\BEntry{Mertens-11}{11.}{\emph{Beweis, dass jede lineare Function mit ganzen complexen theilerfremden Coëfficienten unendlich viele complexe Primzahlen darstellt.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 108, section 2a, pp. 517--556; 1899.}

\BEntry{Mertens-12}{12.}{\emph{Über einen Satz von Dirichlet.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 109, section 2a, pp. 415--480; 1900.}

\BEntry{Mertens-13}{13.}{\emph{Dowód, że każda funkcya liniowa o spółczynnikach całkowitych zespolonych i niespółdzielnych przedstawia nieskończenie wiele liczb pierwszych.} [Translation of \textbf{11}.] Prace matematyczno-fizyczne, vol. 11, pp. 194--222; 1900.}

\AHead{Meyer, A.}

\BEntry{Meyer-1}{1.}{\emph{Ueber einen Satz von Dirichlet.} Journal für die reine und angewandte Mathematik, vol. 103, pp. 98--117; 1888.}

\AHead{Minin, A. P.}

\BEntry{Minin-1}{1.}{\emph{Reihe von Funktionen $(n+1-x)$ für die Entwickelung der Funktion $\Theta(n)$, welche die Anzahl der Primzahlen darstellt, welche nicht grösser als $n$ sind.} Arbeiten der physikalischen Sektion der Kaiserlichen Gesellschaft der Freunde der Naturkunde, Anthropologie und Ethnographie an der Kaiserlichen Universität zu Moskau, vol. 9, no. 2 p. 21; 1898. [In Russian.]}

\AHead{Möbius, A. F.}

\BEntry{Mobius-1}{1.}{\emph{Über eine besondere Art von Umkehrung der Reihen.} a) Journal für die reine und angewandte Mathematik, vol. 9, pp. 105--123; 1832. b) Gesammelte Werke, vol. 4, pp. 589--612; 1887.}

\AHead{Moreau, C.}

\BEntry{Moreau-1}{1.}{\emph{Extrait d'une Lettre.} Nouvelles Annales de Mathématiques, ser. 2, vol. 12, pp. 322--324; 1873.}

\AHead{\Pg{944}Moret, F.}

\BEntry{Moret-1}{1.}{\emph{Mémoire sur la théorie des nombres premiers considérés dans les progressions arithmétiques.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 56, pp. 349--350; 1863.}

\AHead{Moschcowitsch, A.}

\BEntry{Moschcowitsch-1}{1.}{\emph{Über eine arithmetische Aufgabe.} Bote der Experimentalphysik und elementaren Mathematik, vol. 25, pp. 270--279; 1901. [In Russian.]}

\AHead{Nielsen, N.}

\BEntry{Nielsen-1}{1.}{\emph{Theorie des Integrallogarithmus und verwandter Transzendenten.} Leipzig (Teubner); 1906.}

\BEntry{Nielsen-2}{2.}{\emph{Sur la convergence uniforme d'une classe de séries infinies.} Annali di Matematica pura ed applicata, ser. 3, vol. 15, pp. 275--282; 1908.}

\BEntry{Nielsen-3}{3.}{\emph{Lehrbuch der unendlichen Reihen.} Leipzig and Berlin (Teubner); 1909.}

\BEntry{Nielsen-4}{4.}{\emph{Note sur les intégrales d'Euler et de Weierstrass concernant la fonction gamma.} Nieuw Archief voor Wiskunde, ser. 2, vol. 8, pp. 315--325; 1909.}

\AHead{Olbers, W. and Bessel, F. W.}

\BEntry{Olbers-1}{1.}{\emph{Briefwechsel zwischen W. Olbers und F. W. Bessel.} Edited by A. Erman. vol. 1. Leipzig (Avenarius and Mendelssohn); 1852.}

\AHead{Oppermann, L.}

\BEntry{Oppermann-1}{1.}{\emph{Om vor Kundskab om Primtallenes Mængde mellem givne Grændser.} Oversigt over det Kongelige Danske Videnskabernes Selskabs Forhandlinger og dets Medlemmers Arbejder, year 1882, pp. 169--179; 1882--1883.}

\BEntry{Oppermann-2}{2.}{\emph{Remarques sur notre connaissance des nombres premiers et de la loi de leur fréquence.} Oversigt over det Kongelige Danske Videnskabernes Selskabs Forhandlinger og dets Medlemmers Arbejder, year 1882, Résumé du Bulletin de l'Académie Royale Danoise des Sciences et des Lettres pour l'année 1882, pp. 9--12; 1882--1883.}

\AHead{Paci, P.}

\BEntry{Paci-1}{1.}{\emph{Sul numero dei numeri primi inferiori ad un dato numero.} Parma (Tipografia della Società fra gli Operai-tipografi), 10 pp.; 1879.}

\AHead{Pascal, E.}

\BEntry{Pascal-1}{1.}{\emph{Repertorio di matematiche superiori (definizioni, formole, teoremi, cenni bibliografici)}, vol. 1. Milan (Hoepli); 1898.}

\BEntry{Pascal-2}{\Pg{945}2.}{\emph{Repertorium der höheren Mathematik (Definitionen, Formeln, Theoreme, Literatur)} [Translation of \textbf{1}, by A. Schepp], vol. 1. Leipzig (Teubner); 1900.}

\BEntry{Pascal-3}{3.}{\emph{Repertoryum matematyki wyższej} [Translation of \textbf{1}, by S. Dickstein], vol. 1. Warsaw (published by the editors of “Wiadomości matematyczne”); 1900.}

\AHead{Pellet, A.}

\BEntry{Pellet-1}{1.}{\emph{Sur la fonction $\Gamma$ et ses analogues.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 136, pp. 1052--1053; 1903.}

\BEntry{Pellet-2}{2.}{\emph{Sur un théorème de Lejeune-Dirichlet.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 136, pp. 1235--1236; 1903.}

\BEntry{Pellet-3}{3.}{\emph{Question 3018.} L'Intermédiaire des Mathématiciens, vol. 13, p. 36; 1906.}

\BEntry{Pellet-4}{4.}{\emph{Produit infini.} [Answer to question 3018 by Pellet.] L'Intermédiaire des Mathématiciens, vol. 13, pp. 254--255; 1906.}

\BEntry{Pellet-5}{5.}{\emph{Sur les fonctions $\zeta$.} Association Française pour l'avancement des sciences. Compte rendu de la 35\textsuperscript{e} session (Lyon; 1906), part 2, pp. 20--25; 1907.}

\BEntry{Pellet-6}{6.}{Identité. [Answer to question 1069 by Rosace.] L'Intermédiaire des Mathématiciens, vol. 14, pp. 175--177; 1907.}

\BEntry{Pellet-7}{7.}{\emph{Sur les fonctions $\zeta(a, s)$.} Association Française pour l'avancement des sciences. Compte rendu de la 37\textsuperscript{e} session (Clermont-Ferrand; 1908), pp. 31--32; 1909.}

\AHead{Perott, J.}

\BEntry{Perott-1}{1.}{\emph{Sur l'infinité de la suite des nombres premiers.} Bulletin des Sciences mathématiques et astronomiques, ser. 2, vol. 5, part 1, pp. 183--184; 1881.}

\BEntry{Perott-2}{2.}{\emph{Remarque au sujet\Sic{61} du théorème d'Euclide sur l'infinité du nombre des nombres premiers.} American Journal of Mathematics, vol. 11, pp. 99--138 and vol. 13, pp. 235--308; 1889 and 1891.}

\AHead{Perron, O.}

\BEntry{Perron-1}{1.}{\emph{Zur Theorie der Dirichletschen Reihen.} Journal für die reine und angewandte Mathematik, vol. 134, pp. 95--143; 1908.}

\AHead{Perwuschin, I. M. {\normalfont[Pervushin]}}

\BEntry{Perwuschin-1}{1.}{\emph{Zahlentheoretische Aufgabe. Eine Formel für Primzahlen.} Nachrichten der physiko-mathematischen Gesellschaft der Kaiserlichen Universität zu Kasan, ser. 2, vol. 1, part 2, pp. 70--71; 1891. [In Russian.]}

\BEntry{Perwuschin-2}{2.}{\emph{Les formules pour la détermination approximative des nombres premiers, de leur somme et de leur différence d'après le numéro de ces nombres.} Nachrichten der physiko-mathematischen Gesellschaft der Kaiserlichen Universität zu Kasan, ser. 2, vol. 4, part 2, pp. 94--96; 1894.}

\BEntry{Perwuschin-3}{\Pg{946}3.}{\emph{Formule pour la détermination approximative des nombres premiers, de leur somme et de leur différence d'après le numéro de ces nombres.} Verhandlungen des ersten internationalen Mathematiker-Kongresses in Zürich vom 9. bis 11. August 1897, pp. 166--167. Leipzig (Teubner); 1898.}

\AHead{Petersen, J.}

\BEntry{Petersen-1}{1.}{Om Primtal. Tidsskrift for Mathematik, ser. 4, vol. 6, pp. 138--143; 1882.}

\BEntry{Petersen-2}{2.}{Mindre Meddelelser. Forhandlingerne ved de Skandinaviske Naturforskeres 14. Møde i Kjøbenhavn den 4--9. Juli 1892, pp. 354--355. Kopenhagen; 1892.}

\BEntry{Petersen-3}{3.}{\emph{Forelæsninger over Funktionsteori.} Copenhagen (Schønberg); 1895.}

\BEntry{Petersen-4}{4.}{\emph{Vorlesungen über Funktionstheorie.} [Translation of \textbf{3}.] Copenhagen (Høst); 1898.}

\AHead{Pexider, J. V.}

\BEntry{Pexider-1}{1.}{\emph{Anzahl der Primzahlen unter einer gegebenen Grenze.} Mitteilungen der Naturforschenden Gesellschaft in Bern, year 1906, pp. 82--91; 1907.}

\AHead{Pfeiffer, E.}

\BEntry{Pfeiffer-1}{1.}{\emph{Über die Periodicität in der Teilbarkeit der Zahlen und über die Verteilung der Klassen positiver quadratischer Formen auf ihre Determinanten.} Jahresbericht der Pfeiffer'schen Lehr- und Erziehungs-Anstalt zu Jena über das Schuljahr von Ostern 1885 bis Ostern 1886, pp. 1--21; 1886.}

\AHead{Phragmén, E.}

\BEntry{Phragmen-1}{1.}{\emph{Sur le logarithme intégral et la fonction $f(x)$ de Riemann.} Öfversigt af Kongl. Vetenskaps-Akademiens Förhandlingar, Stockholm, vol. 48, pp. 599--616; 1891--1892.}

\BEntry{Phragmen-2}{2.}{\emph{Über die Berechnung der einzelnen Glieder der Riemann'schen Primzahlformel.} Öfversigt af Kongl. Vetenskaps-Akademiens Förhandlingar, Stockholm, vol. 48, pp. 721--744; 1891--1892.}

\BEntry{Phragmen-3}{3.}{\emph{Sur la distribution des nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 114, pp. 337--340; 1892.}

\BEntry{Phragmen-4}{4.}{\emph{Sur un théorème de Dirichlet.} Öfversigt af Kongl. Vetenskaps-Akademiens Förhandlingar, Stockholm, vol. 49, pp. 199--206; 1892--1893.}

\BEntry{Phragmen-5}{5.}{\emph{Sur une loi de symétrie relative à certaines formules asymptotiques.} Öfversigt af Kongl. Vetenskaps-Akademiens Förhandlingar, Stockholm, vol. 58, pp. 189--202; 1901--1902.}

\AHead{Piarron de Mondésir, É. S.}

\BEntry{PiarrondeMondesir-1}{1.}{\emph{Sur les nombres premiers. Formules pour le calcul exact de la totalité des nombres premiers compris entre $0$ et un nombre pair quelconque $2N$.} Association Française pour l'avancement des sciences. Compte rendu de la 6\textsuperscript{e} session (Le Havre; 1877), pp. 79--92; 1878.}

\AHead{\Pg{947}Piltz, A.}

\BEntry{Piltz-1}{1.}{\emph{Ueber das Gesetz, nach welchem die mittlere Darstellbarkeit der natürlichen Zahlen als Produkte einer gegebenen Anzahl Faktoren mit der Grösse der Zahlen wächst.} Inaugural dissertation, 31 pp. Berlin; 1881.}

\BEntry{Piltz-2}{2.}{\emph{Über die Häufigkeit der Primzahlen in arithmetischen Progressionen und über verwandte Gesetze.} Habilitationsschrift, 48 pp. Jena; 1884.}

\BEntry{Piltz-3}{3.}{\emph{Ueber zahlentheoretische Interferenzerscheinungen.} Sitzungsberichte der Jenaischen Gesellschaft für Medicin und Naturwissenschaft für das Jahr 1885 (Jenaische Zeitschrift für Naturwissenschaft, vol. 19, Supplement), pp. 42--43; 1885.}

\BEntry{Piltz-4}{4.}{\emph{Eine Mittheilung aus der Zahlentheorie.} Verhandlungen der Gesellschaft Deutscher Naturforscher und Ärzte, 64. Versammlung, part 2, pp. 15--16; 1892.}

\AHead{Pincherle, S.}

\BEntry{Pincherle-1}{1.}{\emph{Sulle funzioni analitiche semplici (sunto).} Rendiconto delle sessioni della R. Accademia delle Scienze dell'Istituto di Bologna, ser. 2, vol. 12, pp. 47--48; 1908.}

\BEntry{Pincherle-2}{2.}{\emph{Alcune spigolature nel campo delle funzioni determinanti.} Atti del IV Congresso Internazionale dei Matematici (Roma, 6--11 Aprile 1908), vol. 2, pp. 44--48. Rome (Tipografia della R. Accademia dei Lincei); 1909.}

\AHead{Poincaré, H.}

\BEntry{Poincare-1}{1.}{\emph{Sur la distribution des nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 113, p. 819; 1891.}

\BEntry{Poincare-2}{2.}{\emph{Extension aux nombres premiers complexes des théorèmes de M. Tchebicheff.} Journal de Mathématiques pures et appliquées, ser. 4, vol. 8, pp. 25--68; 1892.}

\AHead{De Polignac, A.}

\BEntry{DePolignac-1}{1.}{\emph{Recherches nouvelles sur les nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 29, pp. 397--401; 1849.}

\BEntry{DePolignac-2}{2.}{\emph{Rectification à une précédente communication relative à la théorie des nombres.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 29, pp. 738--739; 1849.}

\BEntry{DePolignac-3}{3.}{\emph{Recherches nouvelles sur les nombres premiers.} Paris (Bachelier), 28 pp.; 1851.}

\BEntry{DePolignac-4}{4.}{\emph{Nouvelles recherches sur les nombres premiers.} Journal de Mathématiques pures et appliquées, ser. 1, vol. 19, pp. 305--333; 1854.}

\BEntry{DePolignac-5}{5.}{\emph{Nouvelles recherches sur les nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 45, pp. 406--410 and 431--434; 1857.}

\BEntry{DePolignac-6}{\Pg{948}6.}{\emph{Recherches sur les nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 45, pp. 575--580; 1857.}

\BEntry{DePolignac-7}{7.}{\emph{Recherches nouvelles sur les nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 45, pp. 882--886; 1857.}

\BEntry{DePolignac-8}{8.}{\emph{Sur quelques formules très-générales qui se présentent dans la théorie des nombres premiers.} Mémoires de l'Académie Impériale des Sciences, Inscriptions et Belles-Lettres de Toulouse, ser. 5, vol. 1, pp. 308--334; 1857.}

\BEntry{DePolignac-9}{9.}{\emph{Recherches nouvelles sur les nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 49, pp. 350--352; 1859.}

\BEntry{DePolignac-10}{10.}{\emph{Nouvelles recherches sur les nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 49, pp. 386--390; 1859.}

\BEntry{DePolignac-11}{11.}{\emph{Recherches sur les nombres premiers.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 49, pp. 624--628 and 724--729; 1859.}

\BEntry{DePolignac-12}{12.}{\emph{Sur le nombre de nombres premiers d'une classe déterminée compris entre deux limites finies données.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 50, pp. 575--579; 1860.}

\BEntry{DePolignac-13}{13.}{\emph{Note sur les nombres premiers des différentes classes par rapport à la raison d'une progression arithmétique donnée.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 54, pp. 158--159; 1862.}

\AHead{Poretzky, P. S.}

\BEntry{Poretzky-1}{1.}{\emph{Zur Lehre von den Primzahlen.} Sitzungsberichte der Sektion der physikalisch-mathematischen Wissenschaften der Naturforschenden Gesellschaft an der Kaiserlichen Universität zu Kasan, ser. 1, vol. 6, pp. 52--142; 1888. [In Russian.]}

\AHead{Poukka, K. A.}

\BEntry{Poukka-1}{1.}{\emph{Über die Cauchy'schen reziproken Funktionen und deren Anwendung auf die analytische Fortsetzung der Taylor'schen Reihe.} Dissertation, 49 pp. Helsingfors; 1907.}

\AHead{Preobrajensky, P. W.}

\BEntry{Preobrajensky-1}{1.}{\emph{Über die Anzahl der Primzahlen und zusammengesetzten Zahlen zwischen gegebenen Grenzen.} Mathematische Sammlung, published by the Mathematical Society in Moscow, vol. 13, pp. 707--738; 1888. [In Russian.]}

\BEntry{Preobrajensky-2}{\Pg{949}2.}{\emph{Das Prinzip der Knotenpunkte.} Sitzungsberichte der Sektion der physikalisch-mathematischen Wissenschaften der Naturforschenden Gesellschaft an der Kaiserlichen Universität zu Kasan, ser. 1, vol. 7, pp. 5--41; 1889. [In Russian.]}

\BEntry{Preobrajensky-3}{3.}{\emph{Über ein merkwürdiges Maximum der Riemann'schen Funktion, welche die Anzahl der Primzahlen darstellt, welche nicht grösser als eine gegebene Grösse sind.} Arbeiten der physikalischen Sektion der Kaiserlichen Gesellschaft der Freunde der Naturkunde, Anthropologie und Ethnographie an der Kaiserlichen Universität zu Moskau, vol. 5, no. 1, pp. 27--28; 1892. [In Russian.]}

\AHead{Preyer, W.}

\BEntry{Preyer-1}{1.}{\emph{Über den Ursprung des Zahlbegriffs aus dem Tonsinn und über das Wesen der Primzahlen.} Hamburg and Leipzig (Voss), 36 pp.; 1891.}

\AHead{Pringsheim, A.}

\BEntry{Pringsheim-1}{1.}{\emph{Zur Theorie der Dirichlet'schen Reihen.} Mathematische Annalen, vol. 37, pp. 38--60; 1890.}

\AHead{Remak, R.}

\BEntry{Remak-1}{1.}{\emph{Elementare Verallgemeinerung einer bekannten Eigenschaft der Zahl 30.} Archiv der Mathematik und Physik, ser. 3, vol. 15, pp. 186--193; 1909.}

\AHead{Riemann, B.}

\BEntry{Riemann-1}{1.}{\emph{Ueber die Anzahl der Primzahlen unter einer gegebenen Grösse.} a) Monatsberichte der Königlichen Preussischen Akademie der Wissenschaften zu Berlin for the year 1859, pp. 671--680; 1860. b) Gesammelte mathematische Werke und wissenschaftlicher Nachlass, 1st ed., pp. 136--144; 1876. c) Gesammelte mathematische Werke und wissenschaftlicher Nachlass, 2nd ed., pp. 145--155; 1892.}

\BEntry{Riemann-2}{2.}{\emph{Sur le nombre des nombres premiers inférieurs à une grandeur donnée.} [Translation of \textbf{1}, by L. Laugel.] a) Paris (Gauthier-Villars), 23 pp.; 1895. b) Œuvres mathématiques, pp. 165--176; 1898.}

\AHead{Riesz, M.}

\BEntry{Riesz-1}{1.}{\emph{Sur les séries de Dirichlet.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 148, pp. 1658--1660; 1909.}

\BEntry{Riesz-2}{2.}{\emph{Sur la sommation des séries de Dirichlet.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 149, pp. 18--21; 1909.}

\AHead{De Rocquigny, G.}

\BEntry{DeRocquigny-1}{1.}{\emph{Question 1656.} L'Intermédiaire des Mathématiciens, vol. 6, p. 243; 1899.}

\AHead{\Pg{950}Rogel, F.}

\BEntry{Rogel-1}{1.}{\emph{Die Bestimmung der Anzahl Primzahlen, welche nicht grösser als eine gegebene Zahl sind.} Archiv der Mathematik und Physik, ser. 2, vol. 7, pp. 381--388; 1889.}

\BEntry{Rogel-2}{2.}{\emph{Zur Bestimmung der Anzahl Primzahlen unter gegebenen Grenzen.} Mathematische Annalen, vol. 36, pp. 304--315; 1890.}

\BEntry{Rogel-3}{3.}{Über Primzalmengen (sic!). Sitzungsberichte der königlich böhmischen Gesellschaft der Wissenschaften, mathematisch-naturwissenschaftliche Classe, year 1895, No. 22, 11 pp.}

\BEntry{Rogel-4}{4.}{\emph{Entwicklungen einiger zahlentheoretischen Functionen in unendliche Reihen.} Sitzungsberichte der königlich böhmischen Gesellschaft der Wissenschaften, mathematisch-naturwissenschaftliche Classe, year 1897, No. 46, 26 pp.}

\BEntry{Rogel-5}{5.}{\emph{Transformationen arithmetischer Reihen.} Sitzungsberichte der königlich böhmischen Gesellschaft der Wissenschaften, mathematisch-naturwissenschaftliche Classe, year 1897, No. 51, 31 pp.}

\BEntry{Rogel-6}{6.}{\emph{Recursive Bestimmung der Anzahl Primzahlen unter gegebenen Grenzen.} Sitzungsberichte der königlich böhmischen Gesellschaft der Wissenschaften, mathematisch-naturwissenschaftliche Classe, year 1899, No. 22, 20 pp.}

\BEntry{Rogel-7}{7.}{\emph{Die Bestimmung der Anzal} (sic!) \emph{der unter einer gegebenen Grenze liegenden Primzalen} (sic!). Archiv der Mathematik und Physik, ser. 2, vol. 17, pp. 225--237; 1900.}

\AHead{Rosace\footnote{Pseudonym of E. Cesàro.}}

\BEntry{Rosace-1}{1.}{\emph{Question 1069.} L'Intermédiaire des Mathématiciens, vol. 4, p. 122 and vol. 14, pp. 74--75; 1897 and 1907.}

\AHead{Von Schaper, H.}

\BEntry{VonSchaper-1}{1.}{\emph{Ueber die Theorie der Hadamard'schen Funktionen und ihre Anwendung auf das Problem der Primzahlen.} Inaugural dissertation, 68 pp. Göttingen; 1898.}

\AHead{Schapira, H.}

\BEntry{Schapira-1}{1.}{\emph{Cribrum algebraicum oder die cofunctionale Entstehung der Primzahlen.} Jahresbericht der Deutschen Mathematiker-Vereinigung, vol. 5, no. 1, pp. 69--72; 1901.}

\AHead{Schatunowsky, S. {\normalfont[Shatunovsky]}}

\BEntry{Schatunowsky-1}{1.}{\emph{Aufgabe No. 446.} Bote der Experimentalphysik und elementaren Mathematik, vol. 14, p. 65; 1893. [In Russian.]}

\BEntry{Schatunowsky-2}{2.}{\emph{Lösung der Aufgabe No. 446.} Bote der Experimentalphysik und elementaren Mathematik, vol. 15, pp. 276--278; 1893. [In Russian.]}

\AHead{\Pg{951}Scheffler, H.}

\BEntry{Scheffler-1}{1.}{\emph{Beleuchtung und Beweis eines Satzes aus Legendre's Zahlentheorie.} Leipzig (Förster), 40 pp.; 1893.}

\AHead{Scheibner, W.}

\BEntry{Scheibner-1}{1.}{\emph{Ueber die Anzahl der Primzahlen unter einer beliebigen Grenze.} Zeitschrift für Mathematik und Physik, vol. 5, pp. 233--252; 1860.}

\BEntry{Scheibner-2}{2.}{\emph{Über unendliche Reihen und deren Convergenz.} Leipzig (Hirzel), 48 pp.; 1860.}

\AHead{Schering, E.}

\BEntry{Schering-1}{1.}{\emph{Beweis des Dirichletschen Satzes, dass durch jede eigentlich primitive quadratische Form unendlich viele Primzahlen dargestellt werden.} Gesammelte mathematische Werke, vol. 2, pp. 357--365; 1909.}

\AHead{Scherk, H. F.}

\BEntry{Scherk-1}{1.}{\emph{Bemerkungen über die Bildung der Primzahlen aus einander} Journal für die reine und angewandte Mathematik, vol. 10, pp. 201--208; 1833.}

\AHead{Schlömilch, O.}

\BEntry{Schlomilch-1}{1.}{Lehrsatz. Archiv der Mathematik und Physik, ser. 1, vol. 12, p. 415; 1849.}

\BEntry{Schlomilch-2}{2.}{\emph{Ueber eine Eigenschaft gewisser Reihen.} Zeitschrift für Mathematik und Physik, vol. 3, pp. 130--132; 1858.}

\BEntry{Schlomilch-3}{3.}{\emph{Ueber die Summen von Potenzen der reciproken natürlichen Zahlen.} a) Berichte über die Verhandlungen der Königlich Sächsischen Gesellschaft der Wissenschaften zu Leipzig, mathematisch-physische Classe, vol. 29, pp. 106--109; 1877. b) Zeitschrift für Mathematik und Physik, vol. 23, pp. 135--137; 1878.}

\BEntry{Schlomilch-4}{4.}{\emph{Ueber einen zahlentheoretischen Satz von Legendre.} Zeitschrift für Mathematik und Physik, vol. 40, p. 125; 1895.}

\AHead{Schmidt, E.}

\BEntry{Schmidt-1}{1.}{\emph{Über die Anzahl der Primzahlen unter gegebener Grenze.} Mathematische Annalen, vol. 57, pp. 195--204; 1903.}

\AHead{Schnee, W.}

\BEntry{Schnee-1}{1.}{\emph{Über irreguläre Potenzreihen und Dirichletsche Reihen. I. Teil.} Inaugural dissertation, 80 pp. Berlin; 1908.}

\BEntry{Schnee-2}{2.}{\emph{Zum Konvergenzproblem der Dirichletschen Reihen.} Mathematische Annalen, vol. 66, pp. 337--349; 1909.}

\BEntry{Schnee-3}{3.}{Über Dirichlet'sche Reihen. Rendiconti del Circolo Matematico di Palermo, vol. 27, pp. 87--116; 1909.}

\AHead{\Pg{952}Schönbaum, E.}

\BEntry{Schonbaum-1}{1.}{\emph{Několik kapitol z nauky o číslech.} Časopis pro pěstování mathematiky a fysiky, vol. 34, pp. 265--300; 1905.}

\AHead{Schröder, E.}

\BEntry{Schroder-1}{1.}{\emph{Eine Verallgemeinerung der Mac-Laurin'schen Summenformel nebst Beiträgen zur Kenntniss der Bernoulli'schen Function.} Programm der Kantonsschule in Zürich, 28 pp.; 1867.}

\AHead{Serret, J.-A.}

\BEntry{Serret-1}{1.}{\emph{Note sur un théorème de la théorie des nombres.} Journal de Mathématiques pures et appliquées, ser. 1, vol. 17, pp. 186--189; 1852.}

\BEntry{Serret-2}{2.}{\emph{Cours d'algèbre supérieure.} a) 2nd ed. Paris (Mallet-Bachelier); 1854. b) 3rd ed., vol. 2. Paris (Gauthier-Villars); 1866. c) 4th ed., vol. 2. Paris (Gauthier-Villars); 1879. d) 5th ed., vol. 2. Paris (Gauthier-Villars); 1885.}

\BEntry{Serret-3}{3.}{\emph{Handbuch der höheren Algebra,} vol. 2. [Translation of \textbf{2} b) and \textbf{2} c), by G. Wertheim.] Leipzig (Teubner). a) 1st ed.; 1868. b) 2nd ed.; 1879.}

\AHead{Sierpiński, W.}

\BEntry{Sierpinski-1}{1.}{\emph{O pewnem zagadnieniu z rachunku funkcyj asymptotycznych.} Prace matematyczno-fizyczne, vol. 17, pp. 77--118; 1906.}

\BEntry{Sierpinski-2}{2.}{\emph{O sumowaniu szeregu $\sum\limits_{n>a}^{n\leq b}\tau(n)f(n)$, gdzie $\tau(n)$ oznacza liczbę rozkładów liczby $n$ na sumę kwadratów dwóch liczb całkowitych.} Prace matematyczno-fizyczne, vol. 18, pp. 1--59; 1907.}

\BEntry{Sierpinski-3}{3.}{\emph{O rozkładach liczb całkowitych na różnicę dwóch kwadratów.} Wiadomości matematyczne, vol. 11, Supplement, pp. 89--110; 1907.}

\AHead{Sludsky, T. A.}

\BEntry{Sludsky-1}{1.}{\emph{Note über die Anzahl und die Form der Primzahlen.} Mathematische Sammlung, published by the Mathematical Society in Moscow, vol. 3, part 1, pp. 214--216; 1868. [In Russian.]}

\AHead{Smith, H. J. S.}

\BEntry{Smith-1}{1.}{\emph{On the History of the Researches of Mathematicians on the subject of the series of Prime numbers.} a) Proceedings of the Ashmolean Society, vol. 3, pp. 128--131; 1857. b) Collected Mathematical Papers, vol. 1, pp. 35--37; 1894.}

\BEntry{Smith-2}{2.}{\emph{On the Present State and Prospects of some Branches of Pure Mathematics.} Proceedings of the London Mathematical Society, ser. 1, vol. 8, pp. 6--29; 1876--1877.}

\AHead{\Pg{953}Speckmann, G.}

\BEntry{Speckmann-1}{1.}{\emph{Beiträge zur Zahlenlehre.} Oldenburg (Eschen and Fasting), 64 pp.; 1893.}

\BEntry{Speckmann-2}{2.}{\emph{Beweis des Satzes, dass jede unbegrenzte arithmetische Reihe, in welcher das Anfangsglied zur Differenz relativ prim ist, unendlich viele Primzahlen enthält.} Archiv der Mathematik und Physik, ser. 2, vol. 12, pp. 439--441; 1894.}

\BEntry{Speckmann-3}{3.}{\emph{Zum Beweise des Satzes, dass jede unbegrenzte arithmetische Reihe, in welcher das Anfangsglied zur Differenz relativ prim ist, unendlich viele Primzahlen enthält.} Archiv der Mathematik und Physik, ser. 2, vol. 15, pp. 326--328; 1897.}

\BEntry{Speckmann-4}{4.}{Ueber Primzahlen. Archiv der Mathematik und Physik, ser. 2, vol. 16, pp. 335--336; 1898.}

\BEntry{Speckmann-5}{5.}{\emph{Ueber die Anzahl der Primzahlen innerhalb einer bestimmten Grenze.} Archiv der Mathematik und Physik, ser. 2, vol. 16, p. 447; 1898.}

\BEntry{Speckmann-6}{6.}{Ueber Primzahlmengen. Archiv der Mathematik und Physik, ser. 2, vol. 16, pp. 447--448; 1898.}

\BEntry{Speckmann-7}{7.}{\emph{Formeln für Primzahlen.} Archiv der Mathematik und Physik, ser. 2, vol. 16, p. 448; 1898.}

\BEntry{Speckmann-8}{8.}{Ueber Primzahlen. Archiv der Mathematik und Physik, ser. 2, vol. 17, pp. 119--120; 1900.}

\BEntry{Speckmann-9}{9.}{\emph{Ueber arithmetische Reihen, worin Anfangsglied und Differenz teilerfremd\Sic{62} sind.} Archiv der Mathematik und Physik, ser. 2, vol. 17, pp. 121--122; 1900.}

\AHead{Stäckel, P.}

\BEntry{Stackel-1}{1.}{\emph{Ueber Goldbachs empirisches Theorem: Jede grade Zahl kann als Summe von zwei Primzahlen dargestellt werden.} Nachrichten der Königlichen Gesellschaft der Wissenschaften zu Göttingen, mathematisch-physikalische Klasse, year 1896, pp. 292--299.}

\AHead{Stadigh, V. E. E.}

\BEntry{Stadigh-1}{1.}{\emph{Ein Satz über Funktionen, die algebraische Differentialgleichungen befriedigen, und über die Eigenschaft der Funktion $\zeta(s)$ keiner solchen Gleichung zu genügen.} Dissertation, 46 pp. Helsingfors; 1902.}

\AHead{Stanewitsch, W. I. {\normalfont[Stanevich]}}

\BEntry{Stanewitsch-1}{1.}{\emph{Sur un théorème arithmétique de M. Poincaré.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 114, pp. 109--112; 1892.}

\BEntry{Stanewitsch-2}{2.}{\emph{Über die Note von Poincaré, welche in den Comptes rendus, 14. XII, 1891, t. 113 gedruckt ist und die Verteilung der Primzahlen behandelt.} Sitzungsberichte der Mathematischen Gesellschaft zu St. Petersburg, years 1890--1899, p. 20; 1899. [In Russian.]}

\BEntry{Stanewitsch-3}{\Pg{954}3.}{\emph{Über Primzahlen von der Form $4m+1$ und $4m-1$.} Sammlung des Instituts Kaiser Alexander I der Ingenieure für Verkehrswege, vol. 50, pp. 433--439; 1899. [In Russian.]}

\AHead{Von Sterneck, R. Daublebsky.}

\BEntry{VonSterneck-1}{1.}{\emph{Über einige specielle zahlentheoretische Functionen.} Monatshefte für Mathematik und Physik, vol. 7, pp. 37--48; 1896.}

\BEntry{VonSterneck-2}{2.}{\emph{Empirische Untersuchung über den Verlauf der zahlentheoretischen Function $\sigma(n)=\sum\limits_{x=1}^{x=n}\mu(x)$ im Intervalle von 0 bis 150000.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 106, section 2 a, pp. 835--1024; 1897.}

\BEntry{VonSterneck-3}{3.}{\emph{Bemerkung über die Summierung einiger zahlentheoretischen Functionen.} Monatshefte für Mathematik und Physik, vol. 9, pp. 43--45; 1898.}

\BEntry{VonSterneck-4}{4.}{Zur Tschebyschef'schen Primzahlentheorie. Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 109, section 2 a, pp. 1137--1158; 1900.}

\BEntry{VonSterneck-5}{5.}{\emph{Empirische Untersuchung über den Verlauf der zahlentheoretischen Function $\sigma(n)=\sum\limits_{x=1}^{x=n}\mu(x)$ im Intervalle von 150000 bis 500000.} Sitzungsberichte der kaiserlichen Akademie der Wissenschaften in Wien, mathematisch-naturwissenschaftliche Classe, vol. 110, section 2 a, pp. 1053--1102; 1901.}

\AHead{Stieltjes, T. J.}

\BEntry{Stieltjes-1}{1.}{\emph{Sur une fonction uniforme.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 101, pp. 153--154; 1885.}

\BEntry{Stieltjes-2}{2.}{\emph{Sur une loi asymptotique dans la théorie des nombres.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 101, pp. 368--370; 1885.}

\BEntry{Stieltjes-3}{3.}{\emph{Note sur la multiplication de deux séries.} Nouvelles Annales de Mathématiques, ser. 3, vol. 6, pp. 210--215; 1887.}

\BEntry{Stieltjes-4}{4.}{See under Hermite.}

\AHead{Størmer, C.}

\BEntry{Stormer-1}{1.}{\emph{Une application d'un théorème de Tchebycheff.} Archiv for Mathematik og Naturvidenskab, vol. 24, No. 5, 26 pp.; 1902.}

\AHead{Studnička, F. J.}

\BEntry{Studnicka-1}{1.}{\emph{Poznámka o číslech sudých.} Časopis pro pěstování mathematiky a fysiky, vol. 26, pp. 207--208; 1897.}

\AHead{\Pg{955}Sylvester, J. J.}

\BEntry{Sylvester-1}{1.}{\emph{On the partition of an even number into two primes.} a) The Messenger of Mathematics, ser. 2, vol. 1, pp. 127--128; 1872. b) Proceedings of the London Mathematical Society, ser. 1, vol. 4, pp. 4--6; 1871--1873. c) The collected mathematical papers, vol. 2, pp. 709--711; 1908.}

\BEntry{Sylvester-2}{2.}{\emph{On the theorem that an arithmetical progression which contains more than one, contains an infinite number of prime numbers.} a) The Messenger of Mathematics, ser. 2, vol. 1, pp. 143--144; 1872. b) Proceedings of the London Mathematical Society, ser. 1, vol. 4, pp. 6--8; 1871--1873. c) The collected mathematical papers, vol. 2, pp. 712--713; 1908.}

\BEntry{Sylvester-3}{3.}{\emph{On Tchebycheff's Theorem of the Totality of Prime Numbers comprised within given Limits.} American Journal of Mathematics, vol. 4, pp. 230--247; 1881.}

\BEntry{Sylvester-4}{4.}{\emph{Note sur le théorème de Legendre cité dans une Note insérée dans les Comptes rendus.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 96, pp. 463--465; 1883.}

\BEntry{Sylvester-5}{5.}{\emph{On certain Inequalities relating to Prime Numbers.} Nature, vol. 38, pp. 259--262; 1888.}

\BEntry{Sylvester-6}{6.}{\emph{Preuve élémentaire du théorème de Dirichlet sur les progressions arithmétiques dans le cas où la raison est 8 ou 12.} Comptes rendus hebdomadaires des séances de l'Académie des Sciences, Paris, vol. 106, pp. 1278--1281 and 1385--1386; 1888.}

\BEntry{Sylvester-7}{7.}{\emph{Sur certains cas du théorème de Dirichlet regardant les séries arithmétiques.} Association Française pour l'avancement des sciences. Compte rendu de la 17\textsuperscript{e} session (Oran; 1888), part 2, pp. 118--120; 1888.}

\BEntry{Sylvester-8}{8.}{\emph{On arithmetical series.} The Messenger of Mathematics, ser. 2, vol. 21, pp. 1--19 and 87--120; 1892.}

\BEntry{Sylvester-9}{9.}{\emph{On the Goldbach-Euler Theorem regarding Prime Numbers.} Nature, vol. 55, pp. 196--197; 1896--1897.}

\BEntry{Sylvester-10}{10.}{\emph{On the Goldbach-Euler Theorem concerning Primes.} Nature, vol. 55, p. 269; 1896--1897.}

\AHead{Teege, H.}

\BEntry{Teege-1}{1.}{\emph{Beweis, dass die unendliche Reihe} $\sum\limits_{n=1}^{n=\infty}\left(\frac{P}{n}\right)\frac{1}{n}$ \emph{einen positiven von Null verschiedenen Wert hat.} Mittheilungen der Mathematischen Gesellschaft in Hamburg, vol. 4, no. 1, pp. 1--11; 1901.}

\AHead{Thomas, K.}

\BEntry{Thomas-1}{1.}{\emph{Das System der absoluten Primzahlen. Nebst nothgedrungener Abwehr.} Rudolstadt (Hofbuchdruckerei), 24 pp.; 1860.}

\AHead{\Pg{956}Thue, A.}

\BEntry{Thue-1}{1.}{\emph{Mindre meddelelser. I.} Archiv for Mathematik og Naturvidenskab, vol. 16, pp. 255--265; 1893.}

\BEntry{Thue-2}{2.}{\emph{Mindre meddelelser. II.} Archiv for Mathematik og Naturvidenskab, vol. 19, No. 4, 27 pp.; 1897.}

\AHead{Tonelli, L.}

\BEntry{Tonelli-1}{1.}{\emph{Sulle serie di Dirichlet.} Atti della Reale Accademia dei Lincei. Rendiconti. Classe di scienze fisiche, matematiche e naturali, ser. 5, vol. 18, Sem. 1, pp. 233--338; 1909.}

\AHead{Torelli, G.}

\BEntry{Torelli-1}{1.}{\emph{Sulla totalità dei numeri primi fino a un limite assegnato.} Atti della Reale Accademia delle Scienze Fisiche e Matematiche, Napoli, ser. 2, vol. 11, No. 1, 222 pp.; 1902.}

\BEntry{Torelli-2}{2.}{\emph{Sur quelques théorèmes de M. Poincaré sur les idéaux premiers.} Rendiconti del Circolo Matematico di Palermo, vol. 16, pp. 100--103; 1902.}

\BEntry{Torelli-3}{3.}{\emph{Nuove formole per calcolare la totalità dei numeri primi non superiori a un limite assegnato, contenuti nella serie naturale, o in una progressione aritmetica.} Rendiconto dell'Accademia delle Scienze Fisiche e Matematiche\Sic{63}, Napoli, ser. 3, vol. 10, pp. 350--362; 1904.}

\BEntry{Torelli-4}{4.}{\emph{Nuove formole per calcolare la totalità dei numeri primi non superiori a un limite assegnato, contenuti nella serie naturale, o in una progressione aritmetica. Nota II.} Rendiconto dell'Accademia delle Scienze Fisiche e Matematiche, Napoli, ser. 3, vol. 11, pp. 101--109; 1905.}

\AHead{Tschebyschef, P. {\normalfont[Chebyshev]}}

\BEntry{Tschebyschef-1}{1.}{\emph{Theorie der Kongruenzen.} St. Petersburg. a) 1st ed. (printed by the Imperial Academy of Sciences); 1849. b) 2nd ed. (published by the Society for the Support of Students of the University of St. Petersburg); 1879. c) 3rd ed. (published by the Society for the Support of Students of the University of St. Petersburg); 1901. [In Russian.]}

\BEntry{Tschebyschef-2}{2.}{a) \emph{Sur la fonction qui détermine la totalité des nombres premiers inférieurs à une limite donnée.} Mémoires présentés à l'Académie Impériale des Sciences de St.-Pétersbourg par divers Savants et lus dans ses Assemblées, vol. 6, pp. 141--157; 1851. b) \emph{Sur la totalité des nombres premiers inférieurs à une limite donnée.} Journal de Mathématiques pures et appliquées, ser. 1, vol. 17, pp. 341--365; 1852. c) \emph{Sur la fonction qui détermine la totalité des nombres premiers inférieurs à une limite donnée.} Œuvres\footnote{The Russian edition of the works, which appeared at the same time as the French one, contains Papers \textbf{2}, \textbf{3}, \textbf{4}, \textbf{5}, \textbf{6} and \textbf{7} in Russian translation, and all the passages cited from them have the same page numbers there as in the French edition.}, vol. 1, pp. 27--48; 1899.}

\BEntry{Tschebyschef-3}{\Pg{957}3.}{\emph{Note sur différentes séries.} a) Journal de Mathématiques pures et appliquées, ser. 1, vol. 16, pp. 337--346; 1851. b) Œuvres, vol. 1, pp. 97--108; 1899.}

\BEntry{Tschebyschef-4}{4.}{\emph{Mémoire sur les nombres premiers.} a) Journal de Mathématiques pures et appliquées, ser. 1, vol. 17, pp. 366--390; 1852. b) Mémoires présentés à l'Académie Impériale des Sciences de St.-Pétersbourg par divers Savants et lus dans ses Assemblées, vol. 7, pp. 15--33; 1854. c) Œuvres, vol. 1, pp. 49--70; 1899.}

\BEntry{Tschebyschef-5}{5.}{\emph{Lettre de M. le professeur Tchébychev à M. Fuss, sur un nouveau théorème relatif aux nombres premiers contenus dans les formes} $4n+1$ \emph{et} $4n+3$. a) Bulletin de la Classe physico-mathématique de l'Académie Impériale des Sciences, St. Petersburg vol. 11, p. 208; 1853. b) Œuvres, vol. 1, pp. 697--698; 1899.}

\BEntry{Tschebyschef-6}{6.}{\emph{Sur une transformation de séries numériques.} a) Nouvelle Correspondance mathématique, vol. 4, pp. 305--308; 1878. b) Œuvres, vol. 2, pp. 705--707; 1907.}

\BEntry{Tschebyschef-7}{7.}{\emph{Sur les sommes composées des coefficients des séries à termes positifs.} a) Acta Mathematica, vol. 9, pp. 182--184; 1887. b) Œuvres, vol. 2, pp. 733--735; 1907.}

\BEntry{Tschebyschef-8}{8.}{\emph{Teoria delle congruenze.} [Translation of \textbf{1}, by I. Massarini.] Rome (Loescher); 1895.}

\AHead{Tuxen, C.}

\BEntry{Tuxen-1}{1.}{\emph{Bidrag til Læren om Primtallene.} Tidsskrift for Mathematik, ser. 4, vol. 5, pp. 16--25; 1881.}

\AHead{Vahlen, K. Th.}

\BEntry{Vahlen-1}{1.}{\emph{Untersuchungen über Linearformen, welche unendlich viele Primzahlen enthalten.} Schriften der physikalisch-ökonomischen Gesellschaft zu Königsberg in Pr., vol. 38, Sitzungsberichte, p. 47; 1897.}

\AHead{Valle, G.}

\BEntry{Valle-1}{1.}{\emph{Sulla totalità dei numeri primi compresi fra due limiti dati.} Memorie della Pontificia Accademia dei Nuovi Lincei, vol. 14, pp. 143--161; 1898.}

\AHead{De la Vallée Poussin, Ch.}

\BEntry{DelaValleePoussin-1}{1.}{\emph{Démonstration simplifiée du théorème de Dirichlet sur la progression arithmétique.} Mémoires couronnés et autres mémoires publiés par l'Académie royale des Sciences, des Lettres et des Beaux-Arts de Belgique, vol. 53, No. 6, 32 pp.; 1895--1896.}

\BEntry{DelaValleePoussin-2}{2.}{\emph{Recherches analytiques sur la théorie des nombres premiers. Première partie: La fonction} $\zeta(s)$ \emph{de Riemann et les nombres premiers en général. Deuxième partie: Les fonctions de Dirichlet et les nombres premiers de la forme linéaire} $Mx+N$. \Pg{958}\emph{Troisième partie: Les formes quadratiques de déterminant négatif.} Annales de la Société scientifique de Bruxelles, vol. 20, part 2, pp. 183--256 and 281--397; 1896.}

\BEntry{DelaValleePoussin-3}{3.}{\emph{Résumé de la deuxième et de la troisième partie du Mémoire intitulé: Recherches analytiques sur la théorie des nombres premiers.} Annales de la Société scientifique de Bruxelles, vol. 21, part 1, pp. 1--13; 1897.}

\BEntry{DelaValleePoussin-4}{4.}{\emph{Résumé de la quatrième partie de ses Recherches analytiques sur la théorie des nombres premiers.} Annales de la Société scientifique de Bruxelles, vol. 21, part 1, pp. 60--72; 1897.}

\BEntry{DelaValleePoussin-5}{5.}{\emph{Recherches analytiques sur la théorie des nombres premiers. Quatrième partie: Les nombres premiers représentables par une forme quadratique de déterminant positif. Cinquième partie: Nombres premiers représentables simultanément par une forme linéaire et une forme quadratique.} Annales de la Société scientifique de Bruxelles, vol. 21, part 2, pp. 251--368; 1897.}

\BEntry{DelaValleePoussin-6}{6.}{\emph{Recherches analytiques sur la théorie des nombres premiers.} Compte rendu du quatrième Congrès scientifique international des catholiques tenu à Fribourg (Suisse) du 16 au 20 août 1897. Septième section. Sciences mathématiques et naturelles. Fribourg (Œuvre de Saint-Paul), pp. 101--102; 1898.}

\BEntry{DelaValleePoussin-7}{7.}{\emph{Sur les valeurs moyennes de certaines fonctions arithmétiques.} Annales de la Société scientifique de Bruxelles, vol. 22, part 1, pp. 84--90; 1898.}

\BEntry{DelaValleePoussin-8}{8.}{\emph{Sur la théorie des nombres premiers.} Verhandlungen des ersten internationalen Mathematiker-Kongresses in Zürich vom 9. bis 11. August 1897, pp. 194--195. Leipzig (Teubner); 1898.}

\BEntry{DelaValleePoussin-9}{9.}{\emph{Sur la fonction} $\zeta(s)$ \emph{de Riemann et le nombre des nombres premiers inférieurs à une limite donnée.} Mémoires\Sic{64} couronnés et autres mémoires publiés par l'Académie royale des Sciences, des Lettres et des Beaux-Arts de Belgique, vol. 59, No. 1, 74 pp.; 1899--1900.}

\AHead{Vandiver, H. S.}

\BEntry{Vandiver-1}{1.}{See under Birkhoff.}

\AHead{Varisco, D.}

\BEntry{Varisco-1}{1.}{\emph{Sui numeri primi.} Jesi (Rocchetti), 16 pp.; 1886.}

\AHead{Vecchi, M.}

\BEntry{Vecchi-1}{1.}{\emph{Sulla funzione} $\zeta(s)$ \emph{di Riemann.} Paris (Hermann). I. \emph{Carattere analitico della funzione} $\zeta(s)$, 23 pp.; 1899. II. \emph{Gli zeri della funzione} $\zeta(s)$, 12 pp.; 1899. III. \emph{Il problema della distribuzione dei numeri primi}, 14 pp.; 1900.}

\AHead{\Pg{959}Von Vieth, C. J.}

\BEntry{VonVieth-1}{1.}{\emph{Anwendungen einer vielfach komplexen Grösse auf die Zahlentheorie.} Inaugural dissertation, 50 pp. Leipzig; 1893.}

\AHead{Vollprecht, H.}

\BEntry{Vollprecht-1}{1.}{\emph{Ueber die Bestimmung der Anzahl der Primzahlen bis zu einer gegebenen Zahl $N$ mit Hilfe der Primzahlen, welche kleiner als $\sqrt{N}$ sind.} Zeitschrift für Mathematik und Physik, vol. 40, pp. 118--123; 1895.}

\AHead{Voronoï, G.}

\BEntry{Voronoi-1}{1.}{\emph{Sur un problème du calcul des fonctions asymptotiques.} Journal für die reine und angewandte Mathematik, vol. 126, pp. 241--282; 1903.}

\AHead{Wallner, C. R.}

\BEntry{Wallner-1}{1.}{\emph{Die Verteilung der Primzahlen nach neuen Gesichtspunkten behandelt.} Inaugural dissertation, 53 pp. München; 1905.}

\AHead{Weber, H.}

\BEntry{Weber-1}{1.}{\emph{Beweis des Satzes, dass jede eigentlich primitive quadratische Form unendlich viele Primzahlen darzustellen fähig ist.} Mathematische Annalen, vol. 20, pp. 301--329; 1882.}

\BEntry{Weber-2}{2.}{\emph{Ueber einen in der Zahlentheorie angewandten Satz der Integralrechnung.} Nachrichten der Königlichen Gesellschaft der Wissenschaften zu Göttingen, mathematisch-physikalische Klasse, year 1896, pp. 275--281.}

\BEntry{Weber-3}{3.}{\emph{Ueber Zahlengruppen in algebraischen Körpern.} Mathematische Annalen, vol. 48, pp. 433--473; 1897.}

\BEntry{Weber-4}{4.}{\emph{Ueber Zahlengruppen in algebraischen Körpern. (Zweite Abhandlung.)} Mathematische Annalen, vol. 49, pp. 83--100; 1897.}

\BEntry{Weber-5}{5.}{\emph{Ueber Zahlengruppen in algebraischen Körpern. Dritte Abhandlung. Anwendung auf die complexen Multiplicationen und Theilung der elliptischen Functionen.} Mathematische Annalen, vol. 50, pp. 1--26; 1898.}

\BEntry{Weber-6}{6.}{\emph{Lehrbuch der Algebra}, vol. 2. Braunschweig (Vieweg). a) 1st ed.; 1896. b) 2nd ed.; 1899.}

\BEntry{Weber-7}{7.}{\emph{Über komplexe Primzahlen in Linearformen.} Journal für die reine und angewandte Mathematik, vol. 129, pp. 35--62; 1905.}

\AHead{Wendt, E.}

\BEntry{Wendt-1}{1.}{\emph{Elementarer Beweis des Satzes, dass in jeder unbegrenzten arithmetischen Progression $my+1$ unendlich viele Primzahlen vorkommen.} Journal für die reine und angewandte Mathematik, vol. 115, pp. 85--88; 1895.}

\AHead{\Pg{960}Wertheim, G.}

\BEntry{Wertheim-1}{1.}{\emph{Elemente der Zahlentheorie.} Leipzig (Teubner); 1887.}

\BEntry{Wertheim-2}{2.}{\emph{Anfangsgründe der Zahlenlehre.} Braunschweig (Vieweg); 1902.}

\AHead{Weyr, Ed.}

\BEntry{Weyr-1}{1.}{\emph{Důkaz, že počet čísel kmenných je nekonečně velký.} Časopis pro pěstování mathematiky a fysiky, vol. 11, pp. 53--54; 1882.}

\AHead{Wigert, S.}

\BEntry{Wigert-1}{1.}{\emph{Remarque sur le nombre des nombres premiers inférieurs à une quantité donnée.} Öfversigt af Kongl. Vetenskaps-Akademiens Förhandlingar, Stockholm, vol. 52, pp. 341--347; 1895--1896.}

\BEntry{Wigert-2}{2.}{\emph{Sur l'ordre de grandeur du nombre des diviseurs d'un entier.} Arkiv för matematik, astronomi och fysik, vol. 3, No. 18, 9 pp.; 1906--1907.}

\BEntry{Wigert-3}{3.}{\emph{Sur un théorème de la théorie des fonctions analytiques.} Arkiv för matematik, astronomi och fysik, vol. 5, No. 8, 10 pp.; 1909.}

\AHead{Williot, V.}

\BEntry{Williot-1}{1.}{\emph{Études sur les nombres premiers. Première Partie. La voie de Riemann.} Paris (Hermann), 39 pp.; 1903.}

\BEntry{Williot-2}{2.}{Question 2712. L'Intermédiaire des Mathématiciens, vol. 11, pp. 5--6; 1904.}

\BEntry{Williot-3}{3.}{Question 2713. L'Intermédiaire des Mathématiciens, vol. 11, pp. 6--7; 1904.}

\BEntry{Williot-4}{4.}{\emph{Convergence de la série} $\sum\limits_{n=1}^{\infty}\frac{\mu(n)}{n^s}$ \emph{pour} $s>\frac{1}{2}$. [Answer to question 641 by Couturier.] L'Intermédiaire des Mathématiciens, vol. 11, pp. 12--14; 1904.}

\BEntry{Williot-5}{5.}{Question 3116. L'Intermédiaire des Mathématiciens, vol. 13, p. 258; 1906.}

\AHead{Wirtinger, W.}

\BEntry{Wirtinger-1}{1.}{\emph{Einige Anwendungen der Euler-Maclaurin'schen Summenformel, insbesondere auf eine Aufgabe von Abel.} Acta Mathematica, vol. 26, pp. 255--271; 1902.}

\BEntry{Wirtinger-2}{2.}{\emph{Über eine besondere Dirichletsche Reihe.} Journal für die reine und angewandte Mathematik, vol. 129, pp. 214--219; 1905.}

\AHead{Wolfskehl, P.}

\BEntry{Wolfskehl-1}{1.}{\emph{Nombres entiers $N$ jouissant de cette propriété que les $\varphi(N)$ nombres premiers à $N$ et non supérieurs à $N$ soient tous des nombres premiers.} [Answer to question 1656 by de Rocquigny.] L'Intermédiaire des Mathématiciens, vol. 7, p. 254; 1900.}

\BEntry{Wolfskehl-2}{\Pg{961}2.}{\emph{Ueber eine Aufgabe der elementaren Arithmetik.} Mathematische Annalen, vol. 54, pp. 503--504; 1901.}

\AHead{Zignago, J.}

\BEntry{Zignago-1}{1.}{\emph{Intorno ad un teorema di aritmetica.} Annali di Matematica pura ed applicata, ser. 2, vol. 21, pp. 47--55; 1893.}

\AHead{Zsigmondy, K.}

\BEntry{Zsigmondy-1}{1.}{\emph{Zur Theorie der Potenzreste.} Monatshefte für Mathematik und Physik, vol. 3, pp. 265--284; 1892.}

\BEntry{Zsigmondy-2}{2.}{\emph{Über einige allgemein giltige, additiv gebildete Kriterien für Primzahlen.} Monatshefte für Mathematik und Physik, vol. 5, pp. 123--128; 1894.}

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{German–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{German--English glossary}
\noindent Each entry links to an example in both texts. The two numbers on the right are pages of this reader. Below the terms stand the works in English that use the word; the \Go{sources}{list of these works} follows the notation guide.\par
\medskip
\TermHeading
\TermRow{1}{abschätzen}{to estimate}{in common use}
\TermRow{2}{Abschätzung}{estimate}{in common use}
\TermRow{3}{absolut (unbedingt) konvergent}{absolutely convergent}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-9}{Titchmarsh}}
\TermRow{4}{Abszisse}{abscissa}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-7}{Whittaker--Watson}}
\TermRow{5}{Amplitude, Argument}{amplitude, argument}{\Go{ref-9}{Titchmarsh}, \Go{ref-7}{Whittaker--Watson}}
\TermRow{6}{analytische Funktion}{analytic function}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-9}{Titchmarsh}}
\TermRow{7}{Anzahl der Primzahlen}{number of primes}{\Go{ref-4}{Carmichael}, \Go{ref-3}{Mathews}}
\TermRow{8}{äquivalent}{equivalent}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-9}{Titchmarsh}}
\TermRow{9}{arithmetische Progression; arithmetische Reihe}{arithmetic progression}{\Go{ref-4}{Carmichael}, \Go{ref-6}{Goursat II}}
\TermRow{10}{asymptotisches Gesetz}{asymptotic law}{in common use}
\TermRow{11}{asymptotisch gleich}{asymptotically equal}{\Go{ref-9}{Titchmarsh}, \Go{ref-5}{Dickson}}
\TermRow{12}{aufgehen in}{divide}{in common use}
\TermRow{13}{aufschneiden}{to cut open}{in common use}
\TermRow{14}{Ausbuchtung}{indentation (outward)}{\Go{ref-7}{Whittaker--Watson}}
\TermRow{15}{bedingt konvergent}{conditionally convergent}{\Go{ref-7}{Whittaker--Watson}, \Go{ref-8}{Hardy--Riesz}}
\TermRow{16}{beliebig klein}{arbitrarily small}{\Go{ref-9}{Titchmarsh}, \Go{ref-7}{Whittaker--Watson}}
\TermRow{17}{Bereich}{region}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-9}{Titchmarsh}}
\TermRow{18}{binäre, ternäre quadratische Form}{binary, ternary quadratic form}{\Go{ref-3}{Mathews}, \Go{ref-5}{Dickson}}
\TermRow{19}{Binomialreihe}{binomial series}{in common use}
\TermRow{20}{Cauchyscher Integralsatz}{Cauchy's integral theorem}{in common use}
\TermRow{21}{Charakter}{character}{\Go{ref-10}{Davenport}}
\TermRow{22}{Charakter erster, zweiter, dritter Art}{character of the first, second, third kind}{our rendering; no established English word was found; Landau's own division: the principal character, the other real ones, the complex ones}
\TermRow{23}{Charakter modulo $k$}{character modulo $k$}{\Go{ref-10}{Davenport}}
\TermRow{24}{darstellbar}{representable}{\Go{ref-3}{Mathews}, \Go{ref-5}{Dickson}}
\TermRow{25}{differentiierbar}{differentiable}{\Go{ref-7}{Whittaker--Watson}}
\TermRow{26}{Dirichletsche Multiplikation}{Dirichlet multiplication}{in common use}
\TermRow{27}{Dirichletsche Reihe}{Dirichlet series}{\Go{ref-9}{Titchmarsh}}
\TermRow{28}{Dirichletsches Produkt}{Dirichlet product}{in common use}
\TermRow{29}{Diskriminante}{discriminant}{\Go{ref-7}{Whittaker--Watson}, \Go{ref-3}{Mathews}}
\TermRow{30}{Doppelreihe}{double series}{\Go{ref-7}{Whittaker--Watson}, \Go{ref-6}{Goursat II}}
\TermRow{31}{echter Teiler}{proper divisor}{\Go{ref-5}{Dickson}}
\TermRow{32}{Ecke}{vertex}{\Go{ref-7}{Whittaker--Watson}, \Go{ref-6}{Goursat II}}
\TermRow{33}{eigentlicher Charakter}{primitive character}{\Go{ref-10}{Davenport}; Landau says “proper” and “improper”; the words in use are these}
\TermRow{34}{eindeutig}{one-valued}{\Go{ref-7}{Whittaker--Watson}, \Go{ref-3}{Mathews}}
\TermRow{35}{Eindeutigkeitssatz}{uniqueness theorem}{in common use}
\TermRow{36}{Einheitswurzel}{root of unity}{\Go{ref-5}{Dickson}, \Go{ref-2}{Smith}}
\TermRow{37}{erzeugende Funktion}{generating function}{\Go{ref-5}{Dickson}, \Go{ref-2}{Smith}}
\TermRow{38}{Eulersche Konstante}{Euler's constant}{\Go{ref-9}{Titchmarsh}, \Go{ref-7}{Whittaker--Watson}}
\TermRow{39}{Folge}{sequence}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-9}{Titchmarsh}}
\TermRow{40}{fortsetzbar}{that can be continued}{in common use}
\TermRow{41}{Fortsetzbarkeit}{possibility of continuation}{in common use}
\TermRow{42}{Fortsetzung}{continuation}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-9}{Titchmarsh}}
\TermRow{43}{Fundamentalsatz der Zahlentheorie}{fundamental theorem of number theory}{in common use}
\TermRow{44}{Funktionalgleichung}{functional equation}{\Go{ref-9}{Titchmarsh}, \Go{ref-8}{Hardy--Riesz}}
\TermRow{45}{funktionentheoretisch}{of the theory of functions; function-theoretic}{in common use}
\TermRow{46}{für alle hinreichend großen $x$}{for all sufficiently large $x$}{in common use}
\TermRow{47}{Gammafunktion}{gamma function}{\Go{ref-7}{Whittaker--Watson}, \Go{ref-5}{Dickson}}
\TermRow{48}{ganze (transzendente) Funktion}{entire (transcendental) function}{in common use}
\TermRow{49}{ganze Zahl}{integer}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-9}{Titchmarsh}}
\TermRow{50}{Gebiet}{domain}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-7}{Whittaker--Watson}}
\TermRow{51}{geradliniger Weg}{straight path}{in common use}
\TermRow{52}{gleichmäßig konvergent}{uniformly convergent}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-9}{Titchmarsh}}
\TermRow{53}{gliedweise (Integration, Differentiation)}{term by term}{\Go{ref-9}{Titchmarsh}, \Go{ref-7}{Whittaker--Watson}}
\TermRow{54}{Grenzübergang}{passage to the limit}{\Go{ref-7}{Whittaker--Watson}}
\TermRow{55}{Größenordnung}{order of magnitude}{\Go{ref-7}{Whittaker--Watson}, \Go{ref-5}{Dickson}}
\TermRow{56}{größter gemeinsamer Teiler}{greatest common divisor}{\Go{ref-4}{Carmichael}, \Go{ref-3}{Mathews}}
\TermRow{57}{Halbebene}{half-plane}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-9}{Titchmarsh}}
\TermRow{58}{Halbgerade}{half-line}{in common use}
\TermRow{59}{Hauptcharakter}{principal character}{\Go{ref-10}{Davenport}}
\TermRow{60}{Hilfsmittel}{tool}{in common use}
\TermRow{61}{Hilfssatz}{lemma}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-9}{Titchmarsh}}
\TermRow{62}{Ideal}{ideal}{\Go{ref-1}{Reid}, \Go{ref-5}{Dickson}}
\TermRow{63}{imaginärer Teil}{imaginary part}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-9}{Titchmarsh}}
\TermRow{64}{im Innern}{in the interior}{\Go{ref-7}{Whittaker--Watson}, \Go{ref-6}{Goursat II}}
\TermRow{65}{Index}{index}{\Go{ref-3}{Mathews}, \Go{ref-1}{Reid}}
\TermRow{66}{Indexsystem}{system of indices}{\Go{ref-5}{Dickson}, \Go{ref-1}{Reid}}
\TermRow{67}{Integrallogarithmus}{logarithmic integral}{\Go{ref-7}{Whittaker--Watson}, \Go{ref-3}{Mathews}}
\TermRow{68}{Integrationsweg, Integralweg}{path of integration}{\Go{ref-7}{Whittaker--Watson}, \Go{ref-6}{Goursat II}}
\TermRow{69}{Klasse}{class}{\Go{ref-3}{Mathews}, \Go{ref-2}{Smith}}
\TermRow{70}{Klassenzahl}{class number}{\Go{ref-3}{Mathews}, \Go{ref-1}{Reid}}
\TermRow{71}{kleinstes gemeinsames Vielfaches}{least common multiple}{\Go{ref-4}{Carmichael}, \Go{ref-3}{Mathews}}
\TermRow{72}{kongruent, inkongruent}{congruent, incongruent}{\Go{ref-7}{Whittaker--Watson}, \Go{ref-4}{Carmichael}}
\TermRow{73}{Kongruenz}{congruence}{\Go{ref-4}{Carmichael}, \Go{ref-3}{Mathews}}
\TermRow{74}{konjugierter Charakter}{conjugate character}{\Go{ref-10}{Davenport}}
\TermRow{75}{Konvergenzabszisse}{abscissa of convergence}{\Go{ref-8}{Hardy--Riesz}}
\TermRow{76}{Konvergenzbereich}{region of convergence}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-7}{Whittaker--Watson}}
\TermRow{77}{Konvergenzgebiet}{domain of convergence}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-7}{Whittaker--Watson}}
\TermRow{78}{Konvergenzgerade}{line of convergence}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-9}{Titchmarsh}}
\TermRow{79}{Konvergenzhalbebene}{half-plane of convergence}{\Go{ref-8}{Hardy--Riesz}}
\TermRow{80}{Kubus}{cube}{\Go{ref-9}{Titchmarsh}, \Go{ref-5}{Dickson}}
\TermRow{81}{Kunstgriff}{device}{in common use}
\TermRow{82}{Lehre von der Verteilung der Primzahlen}{theory of the distribution of the prime numbers}{in common use}
\TermRow{83}{Limes, Grenzwert}{limit}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-9}{Titchmarsh}}
\TermRow{84}{Limes superior, oberer Limes, obere Unbestimmtheitsgrenze}{limit superior, upper limit, upper limit of indetermination}{\Go{ref-8}{Hardy--Riesz}; he uses the three words side by side; Hardy and Riesz have “upper limit”}
\TermRow{85}{logarithmische Unendlichkeitsstelle}{logarithmic infinity}{our rendering; no established English word was found}
\TermRow{86}{mehrdeutig}{many-valued}{\Go{ref-7}{Whittaker--Watson}, \Go{ref-3}{Mathews}}
\TermRow{87}{modulo $k$}{modulo $k$}{\Go{ref-5}{Dickson}}
\TermRow{88}{monoton, niemals zunehmend, abnehmend}{monotonic, never increasing, decreasing}{\Go{ref-7}{Whittaker--Watson}, \Go{ref-8}{Hardy--Riesz}}
\TermRow{89}{Nicht-Hauptcharakter}{non-principal character}{\Go{ref-10}{Davenport}}
\TermRow{90}{nicht reelle Nullstelle}{non-real zero}{in common use}
\TermRow{91}{nicht trivial}{non-trivial}{\Go{ref-10}{Davenport}}
\TermRow{92}{Nichtverschwinden}{non-vanishing}{\Go{ref-5}{Dickson}}
\TermRow{93}{Norm}{norm}{\Go{ref-1}{Reid}, \Go{ref-5}{Dickson}}
\TermRow{94}{Nullstelle}{zero}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-9}{Titchmarsh}}
\TermRow{95}{Nullstelle erster Ordnung}{zero of the first order}{in common use}
\TermRow{96}{obere Grenze}{least upper bound}{not to be mixed up with the upper limit}
\TermRow{97}{Ordnung}{order}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-7}{Whittaker--Watson}}
\TermRow{98}{Oszillation, Schwankung}{oscillation, variation}{\Go{ref-7}{Whittaker--Watson}}
\TermRow{99}{partielle Integration}{integration by parts}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-7}{Whittaker--Watson}}
\TermRow{100}{partielle Summation}{partial summation}{\Go{ref-9}{Titchmarsh}, \Go{ref-8}{Hardy--Riesz}}
\TermRow{101}{Pol}{pole}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-9}{Titchmarsh}}
\TermRow{102}{Potenzreihe}{power series}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-7}{Whittaker--Watson}}
\TermRow{103}{Primfaktor}{prime factor}{\Go{ref-4}{Carmichael}, \Go{ref-3}{Mathews}}
\TermRow{104}{Primideal}{prime ideal}{\Go{ref-5}{Dickson}, \Go{ref-1}{Reid}}
\TermRow{105}{Primidealsatz}{prime ideal theorem}{in common use}
\TermRow{106}{primitive $n$te Einheitswurzel}{primitive $n$th root of unity}{\Go{ref-5}{Dickson}}
\TermRow{107}{primitive Wurzel}{primitive root}{\Go{ref-4}{Carmichael}, \Go{ref-3}{Mathews}}
\TermRow{108}{Primteiler}{prime divisor}{\Go{ref-3}{Mathews}, \Go{ref-5}{Dickson}}
\TermRow{109}{Primzahl}{prime, prime number}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-9}{Titchmarsh}}
\TermRow{110}{Primzahlformel (Riemannsche)}{prime number formula (Riemann's)}{our rendering; no established English word was found; in Riemann's paper the formula for $f(x)$}
\TermRow{111}{Primzahlmenge}{number of primes}{\Go{ref-4}{Carmichael}, \Go{ref-3}{Mathews}; the number of the primes, not their set}
\TermRow{112}{Primzahlpotenz}{prime power}{\Go{ref-4}{Carmichael}, \Go{ref-5}{Dickson}}
\TermRow{113}{Primzahlproblem}{prime number problem}{our rendering; no established English word was found; how the primes are distributed}
\TermRow{114}{Primzahlsatz}{prime number theorem}{\Go{ref-8}{Hardy--Riesz}}
\TermRow{115}{Primzahltheorie}{prime number theory}{\Go{ref-9}{Titchmarsh}}
\TermRow{116}{Produktzerlegung, Produktdarstellung}{representation as a product}{in common use}
\TermRow{117}{quadratfrei}{square-free}{in common use}
\TermRow{118}{quadratischer Rest}{quadratic residue}{\Go{ref-4}{Carmichael}, \Go{ref-3}{Mathews}}
\TermRow{119}{Rand}{boundary}{\Go{ref-9}{Titchmarsh}, \Go{ref-7}{Whittaker--Watson}}
\TermRow{120}{reduzierte Form}{reduced form}{\Go{ref-3}{Mathews}, \Go{ref-2}{Smith}}
\TermRow{121}{reeller Teil}{real part}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-9}{Titchmarsh}}
\TermRow{122}{regulär}{regular}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-9}{Titchmarsh}}
\TermRow{123}{Residuum}{residue}{\Go{ref-9}{Titchmarsh}, \Go{ref-7}{Whittaker--Watson}}
\TermRow{124}{Restabschätzung}{estimate of the remainder}{in common use}
\TermRow{125}{Restglied}{remainder term}{\Go{ref-9}{Titchmarsh}}
\TermRow{126}{Restklasse}{residue class}{\Go{ref-1}{Reid}}
\TermRow{127}{Restsystem, vollständiges Restsystem}{residue system, complete residue system}{\Go{ref-1}{Reid}}
\TermRow{128}{Riemannsche Vermutung}{Riemann hypothesis}{\Go{ref-9}{Titchmarsh}}
\TermRow{129}{Schnitt}{cut}{\Go{ref-7}{Whittaker--Watson}, \Go{ref-6}{Goursat II}}
\TermRow{130}{Schranke}{bound}{in common use}
\TermRow{131}{singulärer Punkt, singuläre Stelle}{singular point}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-7}{Whittaker--Watson}}
\TermRow{132}{stetig}{continuous}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-9}{Titchmarsh}}
\TermRow{133}{Strecke}{segment}{\Go{ref-7}{Whittaker--Watson}, \Go{ref-6}{Goursat II}}
\TermRow{134}{Streifen}{strip}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-9}{Titchmarsh}}
\TermRow{135}{summatorische Funktion}{summatory function}{the sum of the $a_n$ up to $x$}
\TermRow{136}{Teiler}{divisor}{\Go{ref-9}{Titchmarsh}, \Go{ref-6}{Goursat II}}
\TermRow{137}{teilerfremd}{relatively prime}{\Go{ref-4}{Carmichael}, \Go{ref-3}{Mathews}}
\TermRow{138}{teilerfremde, gemeinteilige Restklasse}{residue class relatively prime to $k$, residue class not relatively prime to $k$}{our rendering; no established English word was found}
\TermRow{139}{Teilerzahl, Anzahl der Teiler}{number of divisors}{\Go{ref-5}{Dickson}, \Go{ref-9}{Titchmarsh}}
\TermRow{140}{Thetaformel}{theta formula}{our rendering; no established English word was found}
\TermRow{141}{Thetafunktion}{theta function}{\Go{ref-7}{Whittaker--Watson}, \Go{ref-2}{Smith}}
\TermRow{142}{triviale Nullstelle, triviale Wurzel}{trivial zero, trivial root}{\Go{ref-10}{Davenport}}
\TermRow{143}{Ufer (eines Schnittes)}{edge (of a cut)}{in common use}
\TermRow{144}{Umgebung}{neighborhood}{\Go{ref-6}{Goursat II}}
\TermRow{145}{uneigentlicher Charakter}{imprimitive character}{\Go{ref-10}{Davenport}}
\TermRow{146}{unendliche Reihe}{infinite series}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-7}{Whittaker--Watson}}
\TermRow{147}{unendliches Produkt}{infinite product}{\Go{ref-7}{Whittaker--Watson}, \Go{ref-6}{Goursat II}}
\TermRow{148}{Unendlichkeitsstelle}{infinity}{a place where the function becomes infinite}
\TermRow{149}{untere Grenze}{greatest lower bound}{in common use}
\TermRow{150}{verallgemeinerte Zetafunktion}{generalized zeta function}{in common use}
\TermRow{151}{Vertauschung der Summation}{interchanging the summations}{in common use}
\TermRow{152}{Vielfaches, Multiplum}{multiple}{\Go{ref-8}{Hardy--Riesz}, \Go{ref-9}{Titchmarsh}}
\TermRow{153}{Vielfachheit}{multiplicity}{\Go{ref-7}{Whittaker--Watson}, \Go{ref-6}{Goursat II}}
\TermRow{154}{volle Restklasse}{full residue class}{our rendering; no established English word was found}
\TermRow{155}{von einer gewissen Stelle an}{from a certain point on}{in common use}
\TermRow{156}{Waringsche Vermutung}{Waring's conjecture}{in common use}
\TermRow{157}{Wurzel}{root}{\Go{ref-9}{Titchmarsh}, \Go{ref-7}{Whittaker--Watson}; of an equation; Landau keeps it apart from “Nullstelle”}
\TermRow{158}{zahlentheoretische Funktion}{arithmetical function}{\Go{ref-3}{Mathews}, \Go{ref-5}{Dickson}}
\TermRow{159}{Zahlkörper}{number field}{\Go{ref-5}{Dickson}}
\TermRow{160}{Zerlegung in Primfaktoren}{decomposition into prime factors}{in common use}
\TermRow{161}{Zetafunktion}{zeta function}{\Go{ref-9}{Titchmarsh}, \Go{ref-7}{Whittaker--Watson}}
\TermRow{162}{zusammengesetzt}{composite}{\Go{ref-4}{Carmichael}, \Go{ref-3}{Mathews}}
\TermRow{163}{Zweig (einer mehrdeutigen Funktion)}{branch}{\Go{ref-7}{Whittaker--Watson}, \Go{ref-6}{Goursat II}}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both texts keep Landau's notation. The entries below explain the signs that recur, and those that are now written in another way. The links on the right open the printed page on which a sign is introduced.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right; the print has them on the left. They start again in every section. A number in parentheses in the text, as in “from (3) it follows”, leads to the formula. References to sections and to the numbered theorems are links too. The footnotes are numbered through each chapter; the print starts again on every page. Theorems, lemmas and definitions, which the print stresses by spaced letters, stand in italics. Names of persons, also spaced in the print, stand in ordinary type. A small circle marks a \Go{misprints}{misprint}. In the English it appears only where the misprint can be seen there.\par\smallskip
\noindent In the introduction and in the notes on the sources, a bold number after an author's name, or alone where the author is clear, is the number of a work in the bibliography, and leads to it: Landau~\textbf{34} is his thirty-fourth paper there. The word “Sources” in the left margin beside the heading of a section leads to Landau's note on where its content comes from.\par
\Subhead{Limits and orders of magnitude}
\Sym{4}{\([x]\)}{The largest integer \(\leq x\).}
\Sym{15}{\(\limsup\limits_{x=\infty} f(x),\ \liminf\limits_{x=\infty} f(x)\)}{Upper and lower limit. He also calls them the upper and lower limit of indetermination.}
\Sym{31}{\(f(x) = O(g(x))\)}{\(|f(x)|/g(x)\) stays below a fixed bound from some \(x\) on. The sign goes back to Bachmann. It is explained again, with the rules for working with it, in §~12.}
\Sym{61}{\(f(x) = o(g(x))\)}{\(f(x)/g(x)\) tends to 0. Landau introduced this sign.}
\Sym{62}{\(f_1(x) \sim f_2(x)\)}{Asymptotically equal: the quotient tends to 1.}
\Sym{64}{\(\sum\limits_{n=v}^{w} f(n)\)}{The limits need not be integers: the sum runs over the integers from \([v]\) to \([w]\).}
\Sym{65}{\(\sum\limits_{p \leq x} f(p),\ \prod\limits_{p \leq x} f(p)\)}{The letter \(p\) runs through primes only, here through those \(\leq x\).}
\noindent\small In a limit he writes \(x = \infty\) where one now writes \(x \to \infty\), and \(\lim_{\varepsilon=0}\) for \(\varepsilon \to 0\). \(\log\) is the natural logarithm.\normalsize\par
\Subhead{Functions of prime number theory}
\Sym{4}{\(\pi(x)\)}{The number of primes \(\leq x\).}
\Sym{19}{\(\vartheta(x)\)}{The sum of \(\log p\) over the primes \(p \leq x\).}
\Sym{73}{\(\psi(x)\)}{The sum of \(\log p\) over all prime powers \(p^m \leq x\).}
\Sym{71}{\(T(x)\)}{The sum of \(\log n\) over all \(n \leq x\).}
\Sym{27}{\(\operatorname{Li}(x)\)}{The logarithmic integral.}
\Sym{125}{\(\Lambda(n)\)}{\(\log p\) when \(n\) is a power of the prime \(p\), otherwise 0. It is now called von Mangoldt's function.}
\Sym{7}{\(\varphi(k),\ h\)}{The number of residue classes relatively prime to \(k\). In the theory of the arithmetic progression \(h = \varphi(k)\) throughout, and \(l_1, \cdots, l_h\) stand for these classes.}
\Sym{219}{\(\tau(n)\)}{The number of divisors of \(n\), now often written \(d(n)\).}
\Sym{567}{\(\mu(n)\)}{Möbius's function.}
\Sym{568}{\(M(x),\ g(x)\)}{The sums of \(\mu(n)\) and of \(\mu(n)/n\) for \(n \leq x\).}
\Sym{570}{\(\lambda(n),\ L(x)\)}{Liouville's function, \(+1\) or \(-1\) according to whether the number of prime factors is even or odd, repeated ones counted repeatedly; and its sum for \(n \leq x\). \(L(x)\) is not to be mixed up with the series \(L(s)\).}
\Sym{572}{\(Q(x)\)}{The number of square-free numbers \(\leq x\). In a progression \(ky + l\) it is \(Q(x;\,k,\,l)\), p.~633.}
\Sym{642}{\(\nu(n)\)}{In Book Five, the number of different prime factors of \(n\).}
\Subhead{The zeta function}
\Sym{30}{\(s = \sigma + ti\)}{The complex variable. \(\sigma\) is always its real part and \(t\) its imaginary part.}
\Sym{32}{\(\varrho = \beta + \gamma i\)}{A zero of \(\zeta(s)\) with \(0 \leq \beta \leq 1\).}
\Sym{31}{\(N(T)\)}{The number of zeros with \(0 < \gamma \leq T\), counted with their multiplicities.}
\Sym{281}{\(\xi(s)\)}{\(\frac{s(s-1)}{2}\,\Gamma\bigl(\frac{s}{2}\bigr)\pi^{-\frac{s}{2}}\zeta(s)\), an entire function with \(\xi(1-s) = \xi(s)\).}
\Sym{288}{\(\Xi(z)\)}{\(\xi\bigl(\frac{1}{2} + zi\bigr)\). This is the function that Riemann himself called \(\xi(t)\).}
\Sym{239}{\(\Zeta(s)\)}{\(\log \zeta(s)\), as the analytic function that begins with the Dirichlet series for \(\sigma > 1\). The letter is a capital zeta.}
\Sym{334}{\(f(x, r),\ F(x, r)\)}{The sums of \(\frac{1}{m p^{mr}}\) and of \(\frac{\log p}{p^{mr}}\) over the prime powers \(p^m \leq x\). A dash at the sign of summation means that the last term counts one half when \(x\) is itself a prime power.}
\Sym{341}{\(T_g\)}{A number between \(g\) and \(g+1\), chosen so that no ordinate \(\gamma\) of a zero lies close to it.}
\Subhead{Arithmetic progressions}
\Sym{404}{\(\chi_1(n), \cdots, \chi_h(n)\)}{The \(h\) characters modulo \(k\); \(\chi_1(n)\) is the principal character.}
\Sym{414}{\(L_\varkappa(s)\)}{The Dirichlet series \(\sum \chi_\varkappa(n) n^{-s}\), now written \(L(s, \chi)\), as Landau himself does from §~125 on.}
\Sym{480}{\(\Chi(n)\)}{The primitive character that belongs to an imprimitive one. The letter is a capital chi.}
\Sym{451}{\(\Theta(x),\ \Pi(x)\)}{In Book Two, the counterparts of \(\vartheta(x)\) and \(\pi(x)\) for the primes of one progression \(ky + l\).}
\Sym{494}{\(\xi(s, \chi)\)}{The counterpart of \(\xi(s)\) for a primitive character.}
\Subhead{Dirichlet series}
\Sym{723}{\(\sum\limits_{n=1}^{\infty} a_n e^{-\lambda_n s}\)}{The general Dirichlet series of Book Six; the \(\lambda_n\) increase to infinity. For \(\lambda_n = \log n\) it is \(\sum a_n n^{-s}\), the kind that the first five Books use.}
\Sym{728}{\(\alpha,\ \beta\)}{In Book Six, the abscissas of convergence and of absolute convergence.}
\Subhead{Letters}
\noindent \(\Theta\) without an argument often stands for a number between \(-1\) and \(1\), or between 0 and 1, that need not be known more exactly; it may differ from place to place. \(c_1, c_2, \cdots\) are positive constants, numbered anew where a new argument begins. \(\varkappa\), \(\varrho\), \(\varphi\), \(\vartheta\), \(\varepsilon\) have the shapes of the print.\par

\clearpage\Drop{sources}{0}{Works cited in the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Works cited in the glossary}
\noindent The numbers after each work lead back to the glossary entries that name it.\par\medskip
\GRef{1}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}. New York: Macmillan, 1910.}{\Go{g-62}{62}, \Go{g-65}{65}, \Go{g-66}{66}, \Go{g-70}{70}, \Go{g-93}{93}, \Go{g-104}{104}, \Go{g-126}{126}, \Go{g-127}{127}}
\GRef{2}{Henry John Stephen Smith, \emph{Report on the Theory of Numbers} (1859--1865), in his \emph{Collected Mathematical Papers}, vol.~I. Oxford: Clarendon Press, 1894.}{\Go{g-36}{36}, \Go{g-37}{37}, \Go{g-69}{69}, \Go{g-120}{120}, \Go{g-141}{141}}
\GRef{3}{George Ballard Mathews, \emph{Theory of Numbers}, Part~I. Cambridge: Deighton, Bell, 1892.}{\Go{g-7}{7}, \Go{g-18}{18}, \Go{g-24}{24}, \Go{g-29}{29}, \Go{g-34}{34}, \Go{g-56}{56}, \Go{g-65}{65}, \Go{g-67}{67}, \Go{g-69}{69}, \Go{g-70}{70}, \Go{g-71}{71}, \Go{g-73}{73}, \Go{g-86}{86}, \Go{g-103}{103}, \Go{g-107}{107}, \Go{g-108}{108}, \Go{g-111}{111}, \Go{g-118}{118}, \Go{g-120}{120}, \Go{g-137}{137}, \Go{g-158}{158}, \Go{g-162}{162}}
\GRef{4}{Robert Daniel Carmichael, \emph{The Theory of Numbers}. New York: Wiley, 1914.}{\Go{g-7}{7}, \Go{g-9}{9}, \Go{g-56}{56}, \Go{g-71}{71}, \Go{g-72}{72}, \Go{g-73}{73}, \Go{g-103}{103}, \Go{g-107}{107}, \Go{g-111}{111}, \Go{g-112}{112}, \Go{g-118}{118}, \Go{g-137}{137}, \Go{g-162}{162}}
\GRef{5}{Leonard Eugene Dickson, \emph{History of the Theory of Numbers}, vol.~I. Washington: Carnegie Institution, 1919.}{\Go{g-11}{11}, \Go{g-18}{18}, \Go{g-24}{24}, \Go{g-31}{31}, \Go{g-36}{36}, \Go{g-37}{37}, \Go{g-47}{47}, \Go{g-55}{55}, \Go{g-62}{62}, \Go{g-66}{66}, \Go{g-80}{80}, \Go{g-87}{87}, \Go{g-92}{92}, \Go{g-93}{93}, \Go{g-104}{104}, \Go{g-106}{106}, \Go{g-108}{108}, \Go{g-112}{112}, \Go{g-139}{139}, \Go{g-158}{158}, \Go{g-159}{159}}
\GRef{6}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~II, part~I, translated by Earle Raymond Hedrick and Otto Dunkel. Boston: Ginn, 1916.}{\Go{g-9}{9}, \Go{g-30}{30}, \Go{g-32}{32}, \Go{g-64}{64}, \Go{g-68}{68}, \Go{g-129}{129}, \Go{g-133}{133}, \Go{g-136}{136}, \Go{g-144}{144}, \Go{g-147}{147}, \Go{g-153}{153}, \Go{g-163}{163}}
\GRef{7}{Edmund Taylor Whittaker and George Neville Watson, \emph{A Course of Modern Analysis}, third edition. Cambridge: University Press, 1920.}{\Go{g-4}{4}, \Go{g-5}{5}, \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-25}{25}, \Go{g-29}{29}, \Go{g-30}{30}, \Go{g-32}{32}, \Go{g-34}{34}, \Go{g-38}{38}, \Go{g-47}{47}, \Go{g-50}{50}, \Go{g-53}{53}, \Go{g-54}{54}, \Go{g-55}{55}, \Go{g-64}{64}, \Go{g-67}{67}, \Go{g-68}{68}, \Go{g-72}{72}, \Go{g-76}{76}, \Go{g-77}{77}, \Go{g-86}{86}, \Go{g-88}{88}, \Go{g-97}{97}, \Go{g-98}{98}, \Go{g-99}{99}, \Go{g-102}{102}, \Go{g-119}{119}, \Go{g-123}{123}, \Go{g-129}{129}, \Go{g-131}{131}, \Go{g-133}{133}, \Go{g-141}{141}, \Go{g-146}{146}, \Go{g-147}{147}, \Go{g-153}{153}, \Go{g-157}{157}, \Go{g-161}{161}, \Go{g-163}{163}}
\GRef{8}{Godfrey Harold Hardy and Marcel Riesz, \emph{The General Theory of Dirichlet's Series}. Cambridge: University Press, 1915.}{\Go{g-3}{3}, \Go{g-4}{4}, \Go{g-6}{6}, \Go{g-8}{8}, \Go{g-15}{15}, \Go{g-17}{17}, \Go{g-39}{39}, \Go{g-42}{42}, \Go{g-44}{44}, \Go{g-49}{49}, \Go{g-50}{50}, \Go{g-52}{52}, \Go{g-57}{57}, \Go{g-61}{61}, \Go{g-63}{63}, \Go{g-75}{75}, \Go{g-76}{76}, \Go{g-77}{77}, \Go{g-78}{78}, \Go{g-79}{79}, \Go{g-83}{83}, \Go{g-84}{84}, \Go{g-88}{88}, \Go{g-94}{94}, \Go{g-97}{97}, \Go{g-99}{99}, \Go{g-100}{100}, \Go{g-101}{101}, \Go{g-102}{102}, \Go{g-109}{109}, \Go{g-114}{114}, \Go{g-121}{121}, \Go{g-122}{122}, \Go{g-131}{131}, \Go{g-132}{132}, \Go{g-134}{134}, \Go{g-146}{146}, \Go{g-152}{152}}
\GRef{9}{Edward Charles Titchmarsh, \emph{The Zeta-Function of Riemann}. Cambridge: University Press, 1930.}{\Go{g-3}{3}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-8}{8}, \Go{g-11}{11}, \Go{g-16}{16}, \Go{g-17}{17}, \Go{g-27}{27}, \Go{g-38}{38}, \Go{g-39}{39}, \Go{g-42}{42}, \Go{g-44}{44}, \Go{g-49}{49}, \Go{g-52}{52}, \Go{g-53}{53}, \Go{g-57}{57}, \Go{g-61}{61}, \Go{g-63}{63}, \Go{g-78}{78}, \Go{g-80}{80}, \Go{g-83}{83}, \Go{g-94}{94}, \Go{g-100}{100}, \Go{g-101}{101}, \Go{g-109}{109}, \Go{g-115}{115}, \Go{g-119}{119}, \Go{g-121}{121}, \Go{g-122}{122}, \Go{g-123}{123}, \Go{g-125}{125}, \Go{g-128}{128}, \Go{g-132}{132}, \Go{g-134}{134}, \Go{g-136}{136}, \Go{g-139}{139}, \Go{g-152}{152}, \Go{g-157}{157}, \Go{g-161}{161}}
\GRef{10}{Harold Davenport, \emph{Multiplicative Number Theory}. Chicago: Markham, 1967.}{\Go{g-21}{21}, \Go{g-23}{23}, \Go{g-33}{33}, \Go{g-59}{59}, \Go{g-74}{74}, \Go{g-89}{89}, \Go{g-91}{91}, \Go{g-142}{142}, \Go{g-145}{145}}
\clearpage\Drop{misprints}{0}{Misprints of the print}\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Misprints of the print}
\noindent The German text follows the print, misprints included. A small circle in the text marks a misprint and leads to this list, which gives the page of the print, its reading and the reading that is meant. The English translation has the corrected reading. Slips of punctuation are not listed.\par\par\medskip
\MisHead
\Mis{1}{14}{Théorême}{Théorème}{}
\Mis{2}{22}{für bewiesen erklärt}{bewiesen erklärt}{one “für” too many}
\Mis{3}{32}{$- \frac{1 + \log(2\pi)}{2\pi} T$}{$+ \frac{1 + \log(2\pi)}{2\pi} T$}{as formula (1) and the next display require}
\Mis{4}{35}{$\frac{1}{m} \log x \geq 2$}{$\frac{1}{m} \log x \geq \log 2$}{}
\Mis{5}{44}{mit dem}{mit den}{}
\Mis{6}{44}{Ser. 2}{Ser. 4}{the volume of 1892 belongs to the fourth series}
\Mis{7}{76}{$x$}{$x!$}{}
\Mis{8}{86}{$\limsup\frac{\pi(x)\log x}{x}$}{$\limsup_{x=\infty}\frac{\pi(x)\log x}{x}$}{}
\Mis{9}{130}{$\sum\limits_{k=1}^{\infty}\frac{\log k}{k^s(k^s-1)}$}{$\sum\limits_{k=2}^{\infty}\frac{\log k}{k^s(k^s-1)}$}{for $k = 1$ the term has no meaning}
\Mis{10}{139}{$\left\{\left(1+O\left(\frac{1}{\log x}\right)\right.\right\}$}{$\left\{1+O\left(\frac{1}{\log x}\right)\right\}$}{}
\Mis{11}{218}{$\prod\nolimits_1 \leq \prod\limits_{p \leq \log x}\left(1 - \frac{1}{p}\right)$}{$\prod\nolimits_1 \geq \prod\limits_{p \leq \log x}\left(1 - \frac{1}{p}\right)$}{the product on the left has only some of these factors, all less than 1}
\Mis{12}{224}{wie jede Primzahl}{wo jede Primzahl}{}
\Mis{13}{224}{Faktoren}{Summanden}{$n$ is decomposed into a sum}
\Mis{14}{254}{$|x| = r$}{$|z| = r$}{}
\Mis{15}{272}{Augumenten}{Argumenten}{}
\Mis{16}{373}{$\sum\limits_{m}\frac{1}{mp^{ms}}$}{$\sum\limits_{p,m}\frac{1}{mp^{ms}}$}{}
\Mis{17}{393}{$p^{\lambda-1}(\lambda - 1)$}{$p^{\lambda-1}(p - 1)$}{}
\Mis{18}{395}{$h_{\varrho+1} \equiv 0 \pmod{p}$}{$h_{\varrho+1} \not\equiv 0 \pmod{p}$}{}
\Mis{19}{418}{$\sum\limits_{m=1}^{\infty} \frac{(\chi_\varkappa(p))^m}{p^{ms}}$}{$\sum\limits_{m=0}^{\infty} \frac{(\chi_\varkappa(p))^m}{p^{ms}}$}{likewise in the three sums that follow}
\Mis{20}{461}{$\chi_\varkappa^2(pm)$}{$\chi_\varkappa^2(p^m)$}{}
\Mis{21}{463}{$\chi(n)\log n$}{$\chi_\varkappa(n)\log n$}{}
\Mis{22}{470}{$\Chi(x) = \sum\limits_{l = 1}^{h} \chi(l)$}{$\Chi(x) = \sum\limits_{l = 1}^{k} \chi(l)$}{}
\Mis{23}{470}{$\operatorname{Li}(x) \sum\limits_{l = 1}^{h} \chi(l)$}{$\operatorname{Li}(x) \sum\limits_{l = 1}^{k} \chi(l)$}{}
\Mis{24}{490}{$|\varepsilon(\chi)|$}{$|\varepsilon(\chi)|^2$}{}
\Mis{25}{492}{$\frac{i(-\tau(\chi))}{\sqrt{k}}$}{$\frac{i(-\tau(\bar{\chi}))}{\sqrt{k}}$}{}
\Mis{26}{505}{$\left(\frac{\pi}{k}\right)^{-\frac{s+\mathfrak{a}}{2}}$}{$\left|\left(\frac{\pi}{k}\right)^{-\frac{s+\mathfrak{a}}{2}}\right|$}{}
\Mis{27}{516}{$p \equiv l$}{$p^m \equiv l$}{}
\Mis{28}{537}{$bc - a^2$}{$b^2 - ac$}{}
\Mis{29}{538}{$D = 1$}{$\alpha\delta - \beta\gamma = 1$}{the determinant of the substitution is meant; $D$ is the discriminant}
\Mis{30}{538}{$\begin{pmatrix} a & b \\ c & d \end{pmatrix}$}{$\begin{pmatrix} a & b \\ b & c \end{pmatrix}$}{}
\Mis{31}{539}{$S' \begin{pmatrix} a & b \\ c & d \end{pmatrix} S,$}{$S' \begin{pmatrix} a & b \\ b & c \end{pmatrix} S,$}{likewise twice in the lines that follow}
\Mis{32}{539}{$\begin{pmatrix} a' & b' \\ c' & d' \end{pmatrix}$}{$\begin{pmatrix} a' & b' \\ b' & c' \end{pmatrix}$}{}
\Mis{33}{540}{$c''$}{$c'$}{}
\Mis{34}{553}{nnd}{und}{}
\Mis{35}{668}{$p \equiv \lambda_v$}{$p \equiv l_v$}{}
\Mis{36}{704}{$P(n)$}{$P(x)$}{}
\Mis{37}{715}{$n^{\Theta+\delta}+P(n)$}{$n^{\Theta-\delta}+P(n)$}{}
\Mis{38}{717}{$\sigma=\frac{1}{2}+ti$}{$s=\frac{1}{2}+ti$}{}
\Mis{39}{754}{$b_n$}{$\beta_n$}{}
\Mis{40}{754}{$|B_w - B_v|$}{$|B(w) - B(v)|$}{the notation of p. 753}
\Mis{41}{802}{$e^{\sqrt{\omega}}$}{$e^{\sqrt[3]{\omega}}$}{}
\Mis{42}{809}{$\sum\limits_{\nu=\omega}^{\infty}$}{$\sum\limits_{n=\omega}^{\infty}$}{likewise in the next sum}
\Mis{43}{810}{$\frac{e^{\frac{m}{n}\omega i}-e^{-\frac{m}{n}\omega i}}{i\log\frac{m}{n}}$}{$\frac{e^{\omega i\log\frac{m}{n}}-e^{-\omega i\log\frac{m}{n}}}{i\log\frac{m}{n}}$}{the logarithm is missing in both exponents}
\Mis{44}{815}{$\sigma \geq \eta$}{$\geq \eta - \varepsilon$}{}
\Mis{45}{823}{$e^{\lambda_n(\sigma+ti)}$}{$e^{-\lambda_n(\sigma+ti)}$}{}
\Mis{46}{823}{$\left(\sigma-\beta+\frac{\varepsilon}{2}+ti\right)$}{$\left(\sigma-\beta-\frac{\varepsilon}{2}+ti\right)$}{}
\Mis{47}{828}{$x - \lambda_n = \nu_n$}{$\lambda_n - x = \nu_n$}{}
\Mis{48}{830}{gleichmäßig}{gleichmäßig für}{}
\Mis{49}{840}{$\varkappa+\lambda+\delta$}{$\varkappa+l+\delta$}{}
\Mis{50}{852}{$f(s)$}{$F(s)$}{}
\Mis{51}{864}{$c_4 + c_5 \frac{r + \varrho}{r - \varrho}$}{$c_5 + c_4 \frac{r + \varrho}{r - \varrho}$}{by formula (6) and the definitions on p. 863}
\Mis{52}{879}{$o(\varepsilon)$}{$O(\varepsilon)$}{}
\Mis{53}{896}{des St.-Pétersbourg}{de St.-Pétersbourg}{}
\Mis{54}{914}{expressioni, in aritmetica}{espressioni in aritmetica}{}
\Mis{55}{928}{Verslag von de}{Verslag van de}{}
\Mis{56}{933}{American Journal of the Mathematics}{American Journal of Mathematics}{}
\Mis{57}{934}{premiers 1 à}{premiers de 1 à}{}
\Mis{58}{936}{u umění}{a umění}{}
\Mis{59}{937}{expressione}{espressione}{}
\Mis{60}{940}{de Vallée Poussin}{de la Vallée Poussin}{}
\Mis{61}{945}{Remarque du sujet}{Remarque au sujet}{}
\Mis{62}{953}{teilerfemd}{teilerfremd}{}
\Mis{63}{956}{Fisiche et Matematiche}{Fisiche e Matematiche}{}
\Mis{64}{958}{Memoires}{Mémoires}{}
\Subhead{A doubtful reading}
\noindent On \Go{de-p-76}{p.~76} the sum \(T(x)\) has the upper limit \([x]\) in this text. One copy of the print shows traces of the brackets; in the other the limit looks like \(x\), which is what p.~132 has. The meaning is the same.\par
\clearpage\Drop{edition}{0}{Text, sources and credits}\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Text, sources and credits}
\noindent This edition contains the whole of Edmund Landau's \emph{Handbuch der Lehre von der Verteilung der Primzahlen}, published in two volumes in Leipzig and Berlin by B.~G.~Teubner in 1909. The title pages name him as full professor of mathematics at the University of Göttingen. The two volumes have one numbering of pages, 961 in all, after the preface. The first carries the dedication \emph{Meiner lieben Frau gewidmet}, “Dedicated to my dear wife”. The tables of contents of the two volumes are replaced by the \Go{list-1}{contents} of this reader.

\Subhead{Reading the text}
\noindent The contents give the page of each chapter and section in both languages. The letters at the head of a page open the same chapter in the other language. The numbers in the outer margin are the page numbers of the print. Each opens the corresponding page in the other language. References to formulas, sections, numbered theorems and works in the bibliography are links. Landau names his sources at the end of the book, section by section; the word “Sources” in the left margin beside the heading of a section leads there.\par

\Subhead{The printed text}
\noindent The German text was transcribed from scans of the print: the copies of the University of Toronto for \href{https://archive.org/details/handbuchderlehre01landuoft}{volume~I} and \href{https://archive.org/details/handbuchderlehre02landuoft}{volume~II}. One sheet of the second volume, pp.~933--948, and p.~960 are missing or damaged there and were read in another copy. Every page was read twice, independently, and a program compared the two readings. The 1,225~places where they differed were looked at again on enlarged pictures of the print. At 1,094 of them the first reading was kept. The other 131 were looked at once more, in two copies: five were mistakes of the first reading, two, at one place on p.~76, stay \Go{misprints}{doubtful}, and at the others the first reading was right or the two had only written the same thing in different ways. Landau's many primes and small indices were compared one by one in this way. On pp.~189, 193 and 201 the index of a root has lost a digit in the Toronto copy; it was read in \href{https://archive.org/details/handbuchderlehre0000unse}{another copy of volume~I}. On pp.~266, 477, 478, 517, 528 and 706 a formula is wider than the page, and in all copies that were seen one or two signs at the edge are cut off; they are supplied from the sense. Misprints that were noticed are kept and \Go{misprints}{listed}; there are certainly more. The spelling is that of the print. The page and line breaks follow the layout of this reader.\par\smallskip
\noindent The English text is an AI translation of the whole book. The formulas were carried over from the German by a program. All of the English but the bibliography was read beside the German. In the bibliography only the connecting words are translated; the titles stay in their languages, and those of Russian works stand as Landau gives them, in German.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent In December 2026 Anthropic Claude Opus 5.6 at effort low made the first reading of the print and Claude Haiku 5.5 at effort high the second (Message Batches API). Claude Opus 5.6 at effort low decided the places where they differed, and at effort max looked at the open ones on the scan and corrected the text. At effort high it looked up 131 of these places and every entry in the list of misprints once more. OpenAI GPT-6.2 Sol at reasoning effort max translated the book (Batch API), with a description of Landau's way of writing; the English of the preface is by Claude Opus 5.6 at effort max. Claude Opus 5.6 at effort xhigh read the English of the preface and the history beside the German, and the same model at effort medium that of the other chapters. Claude Opus 5.6 at effort max judged their findings, corrected the translation, translated the connecting words of the bibliography and made the glossary, the notation guide and the reader. In a trial with changes of meaning made on purpose, the second of these readers found 27 of 28.\par\smallskip
\noindent Edmund Landau died in 1938, and the book appeared in 1909. It is in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, the translation, the corrections, the editing and the typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary keep their own terms.\par\endgroup

\end{document}